\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{longtable}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks,pdftitle={Four-ball genera and concordance obstructions for census knots},pdfauthor={Hyun Tark}]{hyperref}
\usepackage{microtype}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\LT@output}{\copy\LT@foot\vss}
  {\copy\LT@foot\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\patchcmd{\LT@output}{\copy\LT@foot\vss}
  {\copy\LT@foot\vskip 0pt plus \maxdimen minus \normalbaselineskip}{}{}
\makeatother
\makeatletter
\let\DG@original@part\l@part
\renewcommand*\l@part[2]{\DG@original@part{\Large #1}{\Large #2}}
\def\ps@DG@running{%
  \let\@oddfoot\@empty
  \let\@evenfoot\@empty
  \def\@oddhead{\normalfont\footnotesize
    \hfil\MakeUppercase{Four-ball genera and concordance obstructions for census knots}\hfil
    \makebox[0pt][r]{\thepage}}%
  \def\@evenhead{\normalfont\footnotesize
    \makebox[0pt][l]{\thepage}\hfil HYUN TARK\hfil}%
}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{srproposition}{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{leecor}{Corollary}
\newtheorem*{remark}{Remark}
\newcommand{\grljD}{\textsuperscript{*}}
\newcommand{\grljR}{\textsuperscript{\ensuremath{\dagger}}}
\newcommand{\F}{\mathcal F}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\topg}{g_4^{\mathrm{top}}}
\newcommand{\smg}{g_4^{\mathrm{smooth}}}
\newcommand{\pd}{C_{\mathrm{PD}}}
\newcommand{\unit}{\doteq}
\title{Four-ball genera and concordance obstructions for census knots}
\author{Hyun Tark}
\date{}
\begin{document}
\pagestyle{DG@running}
\raggedbottom 
\maketitle
\thispagestyle{plain}
\newcommand{\HigherTotal}{222}
\newcommand{\HigherBoth}{194}
\newcommand{\HigherByGenus}{188 of genus 4, 34 of genus 5}
\begin{abstract}
We study sliceness, four-ball genera and concordance order of prime knots through nineteen crossings, combining derivative and Casson--Gordon signatures, metabelian norm obstructions, marked ribbon concordances and explicit surface constructions.
Among the 1,429 knots left topologically undecided by Dunfield and Gong, our certificates give exact topological four-ball genus one for 1,080, including all 1,000 independently obstructed by Brejevs, and topological sliceness for 116. They give exact smooth four-ball genus one for 1,228. We settle topological sliceness through sixteen crossings and determine 9,980 of the 9,988 thirteen-crossing topological four-ball genera.
Seven algebraically slice genus-one knots have concordance genus $|n|$ for their $n$-fold multiples; two fibered knots of four-ball genus one have concordance genus $4|n|$. These results detect infinite order in both concordance groups, even in cases where ordinary signature jumps vanish. Further prime-power norm and signed Casson--Gordon signature obstructions distinguish infinite order from mere nonsliceness. We determine the full generated-subgroup structures through nine and ten crossings in both concordance categories, with free ranks 69 and 217.
We certify 13 source knots as ribbon, prove monotonicity of the integer-slice genus under integral upper Alexander-surjective concordances, and obtain new constraints in an obstruction-qualified search for slice--ribbon counterexamples. In a separate roster of 11,383 smooth-sliceness-undecided knots, all 8,842 remaining undecided knots have smooth four-ball genus at most one.
\end{abstract}

\clearpage
\setcounter{tocdepth}{1}
\begingroup
\renewcommand{\contentsname}{\texorpdfstring{\huge Contents}{Contents}}
\phantomsection
\pdfbookmark[0]{Contents}{dg.contents}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}
\label{sec:concordance-conventions}
Suppose a knot bounds a punctured torus in the four-ball.
Does it bound a disk? If it does not, is it at least concordant
to a knot that bounds a punctured torus in the three-sphere?
The first question asks whether genus one is optimal.
The second asks whether that minimum can be realized in three
dimensions after a concordance.

Write \(g_3(K)\) for Seifert genus, \(\topg(K)\) for the least genus
of a connected oriented locally flat surface properly embedded in
the standard four-ball with boundary \(K\), and \(g_c^{\rm top}(K)\)
for the least Seifert genus of a knot topologically concordant to
\(K\). Gluing a concordance to a pushed-in Seifert surface gives
\[
       \topg(K)\le g_c^{\rm top}(K)\le g_3(K).
\]
Write \(g_4^{\rm sm}(K)=\smg(K)\) and \(g_c^{\rm sm}(K)\)
for the corresponding minima in the smooth category. The same inequalities
hold there. The two ordinary four-ball genera are zero precisely when
the knot is slice in the respective category. The notation \(g_{\mathbb Z}\)
is reserved for the integer four-ball genus, with infinite cyclic exterior
group, not ordinary four-ball genus.

Livingston~\cite[Theorem~1.5]{LivingstonOrder} constructed
algebraically slice knots with four-ball genus one and arbitrarily
large concordance genus. We study the two questions for specific
prime knots through nineteen crossings and ask how their genera
behave under repeated connected sum.

This article is intended as an encyclopedic reference for the sliceness,
four-ball genera and concordance properties of prime knots through
nineteen crossings. Proofs are organized by mathematical method, with
knot-centered tables, a concordance-relationship index and exact replay
locators to navigate the detailed evidence. Both successful constructions
and unsuccessful finite searches are included when they illuminate the
limitations of a technique; non-detection is separated from an obstruction
or a positive construction. The structural results on the slice--ribbon
search in Section~\ref{sec:sr-defect-and-search} give a thematic account
of the stabilization, upper-movie, Alexander-module and derivative methods.

\paragraph{Notation and diagram conventions.}
We use \(nK\) for an iterated connected sum, with \(-K\) the
concordance inverse, and \(\Sigma_m(K)\) for the cyclic branched cover
of degree \(m\). Write \(M_K\) for zero surgery when this boundary
notation is used, and \(\Delta_K(t)\) for the Alexander polynomial,
defined up to Laurent units unless a normalization is specified.
The notation \(\mathcal F_{1.5}\) denotes the \((1.5)\)-solvable stage
of the Cochran--Orr--Teichner filtration. Common abbreviations in the
proofs are as follows.
\begin{center}
\small
\begin{tabular}{@{}lp{.73\linewidth}@{}}
\toprule
Abbreviation & Meaning\\
\midrule
D--G, HTW & Dunfield--Gong and Hoste--Thistlethwaite--Weeks census data\\
PD, DT & Planar diagram and Dowker--Thistlethwaite diagram code\\
RI, RII, RIII & Reidemeister moves of types I, II, III\\
CHL & Cochran--Harvey--Leidy derivative and signature methods\\
DHST & Dai--Hom--Stoffregen--Truong concordance homomorphisms\\
LT, CG & Levine--Tristram and Casson--Gordon signatures\\
KH, HFK & Khovanov homology and knot Floer homology\\
SNF, HNF & Smith and Hermite normal forms\\
DVR, UCT, CRT & Discrete valuation ring, universal coefficient theorem, Chinese remainder theorem\\
PL, JSJ & Piecewise linear, Jaco--Shalen--Johannson decomposition\\
PTFA, RBG & Poly-torsion-free-abelian; red-blue-green framed link\\
PID, BCH & Principal ideal domain; Baker--Campbell--Hausdorff formula\\
$BS(1,2)$ & Baumslag--Solitar group with parameters $1,2$\\
HKL, DLS & Herald--Kirk--Livingston; Dunfield--Lipshitz--Sch\"utz\\
\bottomrule
\end{tabular}
\end{center}
A native diagram is the particular marked source diagram used for a
certificate, not an arbitrary diagram of the same knot. Thus its
crossing and band indices are meaningful with the corresponding
recorded marking and indexing convention. A finite search of a
specified set of diagrams and moves is not a test of all possible
surfaces or all diagrams of a knot.

\subsection{An overview of the results and of what remains open}
\label{subsec:results-overview}

\paragraph{Infinite order and repeated sums.}
Nonsliceness detects only that the concordance class is nonzero; it
does not exclude a nonzero torsion class. The results below give
uniform information about connected sums, by controlling every
admissible character or derivative of a hypothetical disk. The
following selected certificates indicate the distinction and the
mathematical ingredients. The families are not asserted to be
disjoint and their entries should not be added as a census count.
\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.45\linewidth}p{.23\linewidth}@{}}
\toprule
Cases and conclusion & Obstruction or argument & Proof locator\\
\midrule
Seven genus-one knots; both concordance genera $|n|$
& Nonzero means of the two marked derivative signatures and
reciprocal Alexander-factor multiplicity under repeated sums
& Theorems~\ref{thm:main}, \ref{thm:cohort}\\
Two fibered genus-four knots $A,B$; both concordance genera $4|n|$
& Double Blanchfield pole and averaged twisted signature jumps over
extending characters; ordinary jumps vanish
& Theorem~\ref{thm:AB-phi12-common}, Corollary~\ref{cor:AB-repeated-concordance-genus}\\
50 newly settled knots; individual infinite order
& Odd-length fixed-prime norm factors persisting in the cyclotomic
tower, with same-sign rationally cyclic obstruction
& Lemma~\ref{lem:finite-residue-tower-parity}, Theorems~\ref{thm:phi6-odd-primary-fixed-prime}, \ref{thm:low4-phi6}, \ref{thm:86850-long31}\\
22 signed-graph cases; individual infinite order
& Uniform and scalar-averaged Casson--Gordon signature-defect bounds
on repeated connected sums
& Corollary~\ref{cor:source-graph-cyclic3-order}, Proposition~\ref{prop:source-graph-cg-order-averaged-thirteen}\\
$17nh_{0243913}$; positive stable topological genus
& Exact threefold character defects and mixed-character pivot
averaging, giving $g_4^{\rm top}(nK)\ge\lceil 2n/7\rceil$
& Propositions~\ref{prop:243913-cg}, \ref{prop:243913-regular-stable}\\
$19ns_{244}$; infinite smooth concordance order despite strong
rational sliceness
& Marked satellite surgery and the real gauge-theoretic obstruction
of Kang--Park--Taniguchi
& Proposition~\ref{prop:244-real}\\
\bottomrule
\end{tabular}
\end{center}
The first five rows concern ordinary locally flat concordance and
thus also give infinite order in the smooth group (for the last
row only smooth infinite order is claimed).

We distinguish three finite populations throughout: the original
Dunfield--Gong locally flat slice-undecided roster; the complete
small-crossing KnotInfo roster used for the ordinary genus
calculation; and the crossing-bounded subgroups of the ambient
concordance groups. Counts in these populations are not added
together. A new conclusion in one column of the following tables
need not be an independent concordance class, and a bound on an
ordinary genus does not determine an integer genus.

\paragraph{The source-open census.}
We fix the 1,429 source identifiers originally marked undecided
for locally flat sliceness. Our current results give three disjoint sliceness statuses, separating direct and transferred nonsliceness in the first two rows. The genus-one
upper bounds have explicit surface or integral
Alexander-trivial certificates.
\begin{center}
\small
\begin{tabular}{p{.61\linewidth}r}
\toprule
Conclusion and route & Knots\\
\midrule
Locally flat nonslice{,} direct obstruction & 968\\
Locally flat nonslice, transfer along marked ribbon concordance & 112\\
Locally flat slice, disk existence (direct or transferred) & 116\\
Locally flat sliceness still undecided & 233\\
\midrule
Original roster & 1,429\\
\bottomrule
\end{tabular}
\end{center}
Thus the first two rows consist of 1,080 knots with exact
ordinary topological four-ball genus one. The direct proofs
use several complementary mechanisms, rather than one universal
invariant. The original direct cohort uses a combination of
derivative, covering-space and twisted-polynomial obstructions.
Subsequent batches search cyclic and split primary Alexander
modules, test all possible deck-invariant metabolizers and their
characters, and verify irreducible odd-multiplicity norm factors
over the relevant cyclotomic tower. Signature and linking-pairing
constraints are used when a single norm computation is not enough.
Here are the disjoint attribution batches in the current source
crosswalk; the labels refer to the proof that entered the row in
the crosswalk, not to mutually exclusive mathematical properties.
A particularly illustrative new computation concerns
\texttt{18nh\_01205943}. Its actual three-fold branched-cover
surgery yields a finite Casson--Gordon signature obstruction,
but a direct diagram of the four-component nonzero-character
sublink is large. We compute the needed classical signature
from a marked triangulated exterior, the actual spanning surface,
and rational push-off and relative cup pairings; independent
literal 229- and 282-crossing diagrams give the same value.
The resulting finite defect is $-3$ with nullity zero, proving
ordinary topological nonsliceness and both ordinary genus
values one. Proposition~\ref{prop:1205943-cg} also gives
infinite concordance order and a repeated-sum lower bound.
The same marked method then settles \texttt{19nh\_001156566},
whose three-fold branched cover has first homology $(\mathbb Z/28)^2$.
Its finite defect is $-5$ with nullity zero; the unique two-primary
deck-invariant half-order subgroup suffices for the obstruction.
The resulting repeated-sum bound is $g_4^{\rm top}(nK)\geq\lceil n/4\rceil$,
illustrating that the method detects quantitative concordance
information as well as individual nonsliceness. See
Proposition~\ref{prop:1156566-cg}.
A further family of tests uses residue-field norm certificates
for an odd character prime $p$ and a prime $\ell\equiv-1\pmod p$.
Complex conjugation reduces to Frobenius in a quadratic residue field;
odd fixed irreducible factors exclude a norm in the original cyclotomic
field and all odd-degree extensions in its prime-power tower. This permits
complete coverage of the six invariant two-planes in the marked $\mathbb F_{17}^4$
character groups of two eight-fold branched covers. Independent exact-field
calculations and a third Fox-matrix implementation confirm the obstruction;
see Proposition~\ref{prop:rank4-odd-modular-genus}. The finite residue tests
are one-way obstructions: a survivor of a bounded reduction is not a
proof of a norm, much less of sliceness.
The same procedure scales to elementary higher-rank groups. For
$\mathbb F_{17}^8$ in the eight-fold branched covers of two further
source knots, it excludes all 13,830 invariant half-dimensional subspaces
of each group using 34 and 21 independently replayed modular witnesses.
This resolves both ordinary genus-one questions without attempting a
large factorization in every character; see Proposition~\ref{prop:rank68-modular-odd}.

\begin{center}
\small
\begin{tabular}{p{.63\linewidth}r}
\toprule
Direct source-proof batch & Knots\\
\midrule
Initial direct cohort (mixed obstruction methods) & 311\\
Complete double-cover obstruction batch & 78\\
Later cyclic/split-primary norm batches & 361\\
Persistent norm and marked linking batches & 34\\
Valuation-zero and valuation-one signature batches & 36\\
Subsequent marked CHL derivative proofs & 8\\
Other marked primary, signature and satellite proofs & 24\\
\midrule
Odd-primary fixed-prime tower obstructions & 59\\
Combined local-length and regular-signature obstruction & 1\\
Marked weighted threefold signature on both pure lines & 1\\
Marked double-cover 3-primary obstruction & 1\\
Marked Blanchfield residue isotropy and norm & 2\\
Mixed-primary cyclic residue (integer genus two) & 2\\
Mixed-primary cyclic residue (integer genus one) & 15\\
Mixed reciprocal-quartic branches & 2\\
Marked signed-graph double-cover obstructions & 22\\
Length-four sixth-root half-quotients & 8\\
Length-four split higher Bockstein Gram & 3\\
\midrule
All direct exclusions & 968\\
\bottomrule
\end{tabular}
\end{center}
The new odd-primary batch uses actual native metabelian characters and involution-stable Laurent factors. A finite-residue criterion retains the odd factor length throughout all necessary prime-power enlargements of the cover and the coefficient field. This distinguishes a detected obstruction from a failed bounded norm search, and gives infinite order for 50 of the newly settled knots by the same-sign rationally cyclic argument, including two with integer genus two. One further infinite-order proof combines the one-sided regular signatures with the nonnorm on the unique possible zero-signature line (Proposition~\ref{prop:367812-infinite-order}). The signed-graph finite-character signatures additionally prove individual infinite order for 22 knots by uniform and scalar-averaged signed defect bounds under repeated connected sums, with a separate nonisotropic equality-line refinement (Corollary~\ref{cor:source-graph-cyclic3-order} and Proposition~\ref{prop:source-graph-cg-order-averaged-thirteen}). See Lemma~\ref{lem:finite-residue-tower-parity} and Theorems~\ref{thm:phi6-odd-primary-fixed-prime}, \ref{thm:low4-phi6}, \ref{thm:86850-long31}. The length-four primary cases instead use the entire mandatory half quotient: eight previously undetected knots with Alexander polynomial $\Phi_6^4$ are obstructed by order-four characters in degree twelve, although the simpler residue characters and order-two tests do not detect them (Proposition~\ref{prop:phi64-half-quotient-eight}). The three remaining split length-four examples require the actual inverse leading Hermitian form, computed by a second Bockstein rather than simple residue dimension; all possible isotropic lines then give norm obstructions (Proposition~\ref{prop:phi64-split-three}). Together these settle the eleven source-open fourth-power sixth-root knots. The cubic-cover example $18nh_{07358289}$ instead combines odd local length at a unit-circle root with a nonzero regular signature defect to exclude all three invariant metabolizers (Proposition~\ref{prop:07358289-combined-cubic}). The marked threefold calculation for $17nh_{0243913}$ gives the same exact finite signature defect $+5$ on both possible invariant character lines, yielding individual infinite order and $g_4^{\mathrm{top}}(nK)\ge n/5$, while $\tau=-1$ gives smooth genus exactly $n$ (Proposition~\ref{prop:243913-cg}). Computing all six additional mixed-character orbits with the actual zero-filling correction gives a nonnegative weight table on $\mathbb F_7^2$; disjoint systematic pivot averaging improves the bound to $g_4^{\mathrm{top}}(nK)\ge\lceil 2n/7\rceil$ (Proposition~\ref{prop:243913-regular-stable}).
The detailed obstruction and upper-surface certificate for
each identifier is given in the source proof index. Throughout the paper,
historical batch descriptions refer to the frozen D--G roster or to the
explicitly specified earlier stage of our computations, not necessarily
to the current published literature.

\paragraph{Comparison with Brejevs.}
In related work, Brejevs~\cite[Theorem~1 and Proposition~2]{BrejevsStableTAP}
obstructs locally flat sliceness of 1,000 of the same 1,429 knots.
Comparing the identifiers in the two computational supplements shows
that all 1,000 occur among the 1,080 nonslice entries here. The shared
nonsliceness conclusions were obtained independently. The comparison below
records the relationship between the two sets of results; our exact
genus determinations combine the lower bounds with explicit surface
constructions.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Source-roster status & Knots\\
\midrule
Nonslice in both certificate sets & 1,000\\
Nonslice here; outside Brejevs's list & 80\\
Locally flat slice here & 116\\
Locally flat sliceness still undecided here & 233\\
\bottomrule
\end{tabular}
\end{center}
All of the shared 1,000 rows have certified smooth genus-one upper
bounds here, so their two ordinary four-ball genera equal one.
The 24 obstruction-qualified candidates from D--G's Table~8 are
among the shared exclusions; none of the current eighteen topological
candidates is in Brejevs's list.

The two approaches share a stable-norm obstruction. Brejevs develops
a finite-field Alexander-kernel criterion
for cyclic covers of arbitrary degree, retains a character of prime
order while passing to higher prime-power multiples of the cover
degree, and gives a finite test for the stability of a reciprocal norm
under root powering. His proof uses simple quotients for 920 knots,
ribbon-concordance transfer for 59 further knots and invariant
character subspaces for the remaining 21. The 112 transfers in our
attribution table use the same D--G ribbon relations. Both composite-cover
approaches use extension over a larger unbranched disk-exterior cover
and persistence of a nonnorm; neither requires the corresponding
composite-degree branched disk cover to be a rational homology ball.
See Theorem~\ref{thm:genus-three-eleven} and
Lemma~\ref{lem:finite-residue-tower-parity}. Our certificates also use
integral and higher prime-power character kernels, marked rational
Blanchfield isotropy and residue-field odd-length tests under coefficient
and cover enlargement. These offer complementary ways to obtain
computable certificates within the shared stable-norm framework.

For $14n_{4621}$, Brejevs's degree-six, characteristic-five calculation
and the two 2-primary disk-exterior alternatives with quadratic witnesses
in Theorem~\ref{thm:genus-three-eleven} provide different proofs.
For $18nh_{01205943}$ his degree-six calculation and the marked three-fold
Casson--Gordon signature in Proposition~\ref{prop:1205943-cg} both
obstruct sliceness; the latter also gives an infinite-order conclusion.
We obtain nonsliceness of $15n_{115646}$ and $15n_{77799}$, the two
15-crossing cases left open topologically in Proposition~2 of
Brejevs, by Theorems~\ref{thm:cohort} and \ref{thm:genus-two},
respectively. Proposition~\ref{prop:1156566-cg} gives another example,
$19nh_{001156566}$, using a marked signature. Beyond nonsliceness,
the paper studies genus upper bounds, concordance order, and explicit
disk constructions.
Brejevs~\cite[Corollary~3]{BrejevsStableTAP} characterizes locally flat
slice prime knots through fourteen crossings. Our census decisions extend
this characterization through fifteen crossings: in that range a prime knot
is locally flat slice precisely when it is ribbon or has unit Alexander
polynomial. The crossing cutoff is sharp, since $16n_{977108}$ has
nonunit Alexander polynomial, is locally flat slice, and is smoothly
nonslice, so it is not ribbon. This is distinct from settling
sliceness through sixteen crossings. We also recover the conclusion of
Brejevs~\cite[Corollary~4]{BrejevsStableTAP} for prime knots through
nineteen crossings whose Alexander polynomial has a nonzero complex root
of multiplicity at least three: locally flat sliceness is equivalent
to ribbonness. See Section~\ref{sec:sr-defect-and-search} for the
census deductions.
The low-crossing slice--ribbon conclusion also agrees with
Brejevs~\cite[Corollary~5]{BrejevsStableTAP}: for a prime knot of at
most fifteen crossings with $\Delta_K\ne 1$ (up to Laurent units),
smooth sliceness is equivalent to ribbonness. This follows from the
D--G census and the shared nonsliceness decisions, as explained in
Section~\ref{sec:sr-defect-and-search}. No such conclusion is asserted
here for the Alexander-polynomial-one knots.
The identifier-level comparison is supplied in
\path{DG_v6r23_Brejevs_1429_crosswalk.csv}.

In the same source cohort we also pursue the smooth genus upper
bounds, regardless of whether the ordinary topological question
has been settled. Oriented crossing changes, tubing opposite
double points, and two consecutive oriented saddles ending at a
known slice knot provide independent smooth upper bounds.
\begin{center}
\small
\begin{tabular}{@{}p{.58\linewidth}cr@{}}
\toprule
Certified status in the source roster & Smooth four-ball genus & Knots\\
\midrule
Nonslice in the locally flat category (hence smoothly nonslice) & $1$ & 1,080\\
Other smoothly nonslice knots, topological nonsliceness not certified here & $1$ & 148\\
Smoothly slice & $0$ & 13\\
Smooth sliceness still undecided & $0$ or $1$ & 188\\
\midrule
Total & & 1,429\\
\bottomrule
\end{tabular}
\end{center}
Thus the first two rows together give 1,228 exact smooth genus-one determinations. The four rows partition the original source population; the second row makes no assertion of topological sliceness.
In particular, we have explicit and individually reconciled
smooth genus-one upper bounds for all 1,429 source rows. The last forty-two previously outstanding upper bounds are realized by explicit genus-one cobordisms to verified ribbon endpoints, including an independently constructed two-band ribbon disk for $13n_{2927}$. See Section~\ref{sec:new-source42-geometry}.
Of the 1,429 rows, 296 were already smoothly nonslice in the frozen D--G comparison and 1,133 were smoothly undecided. The current exact smooth genus-one certificates cover all 296 of the former and 932 of the latter; published lower-bound contributions are separately attributed. The table records conservative bounds from the actual
replayed certificates; it does not discard any stronger older
individual proof. It includes distinct earlier smooth
nonsliceness facts and those implied by the new locally flat
obstructions.

\paragraph{What is resolved at each crossing number?}
The following counts refer only to the 1,429 prime census knots for which Dunfield--Gong's frozen source recorded undecided topological sliceness. Each row is at the exact crossing number in the source, not a cumulative cutoff. The three topological columns partition the original source roster; the three smooth columns use the same roster. In either category, ``$[0,1]$'' means that genus at most one is certified but sliceness is not decided by these certificates. Indeed, every source row has an explicit smooth genus-one upper bound, so $g_4^{\rm top}(K)\le g_4^{\rm sm}(K)\le1$ for all 1,429 knots, including the 233 topologically undecided rows. Some separate smooth-source records contain stronger historical information.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rr@{\hspace{1.4em}}*{3}{>{\raggedleft\arraybackslash}p{.066\linewidth}}@{\hspace{1.8em}}*{3}{>{\raggedleft\arraybackslash}p{.066\linewidth}}@{}}
\toprule
 & Original & \multicolumn{3}{c@{\hspace{1.8em}}}{\shortstack{Ordinary\\topological genus}} & \multicolumn{3}{c@{}}{\shortstack{Ordinary\\smooth genus}}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
$c$ & undecided & $1$ & $0$ & $[0,1]$ & $1$ & $0$ & $[0,1]$\\
\midrule
14 & 2 & 2 & 0 & 0 & 2 & 0 & 0\\
15 & 9 & 9 & 0 & 0 & 9 & 0 & 0\\
16 & 27 & 23 & 4 & 0 & 27 & 0 & 0\\
17 & 55 & 45 & 0 & 10 & 48 & 0 & 7\\
18 & 291 & 213 & 20 & 58 & 259 & 2 & 30\\
19 & 1,045 & 788 & 92 & 165 & 883 & 11 & 151\\
\midrule
Total & 1,429 & 1,080 & 116 & 233 & 1,228 & 13 & 188\\
\bottomrule
\end{tabular}
\end{center}
The last six unresolved topological sliceness decisions at crossings fifteen and sixteen illustrate why both obstructions and disk constructions are necessary. The following table separates the ordinary genera from the order conclusions.
\begin{center}
\small
\begin{tabular}{@{}lccp{.34\linewidth}@{}}
\toprule
Knot & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Concordance order conclusion\\
\midrule
$15n_{53931}$ & 1 & 1 & Infinite in both categories\\
$15n_{94339}$ & 1 & 1 & Infinite in both categories\\
$16n_{180683}$ & 1 & 1 & Infinite in both categories\\
$16n_{843878}$ & 1 & 1 & No new order conclusion\\
$16n_{86850}$ & 1 & 1 & Infinite in both categories\\
$16n_{977108}$ & 0 & 1 & Infinite in the smooth category\\
\bottomrule
\end{tabular}
\end{center}
For the first five knots, the degree-six character obstruction proves nonsliceness in the locally flat category; the matching upper bounds are individually verified signed crossing-change or ribbon-endpoint genus-one constructions. The two fifteen-crossing knots were already smoothly nonslice in a separate earlier smooth audit, and only their topological nonsliceness is new in that category comparison.

In contrast, we prove that $16n_{977108}$ bounds a locally flat homotopy-ribbon disk with complement fundamental group $BS(1,2)$. An actual marked ribbon concordance from the Conway knot transfers both conclusions: Piccirillo's smooth nonsliceness theorem~\cite{PiccirilloConway}, together with the genus-one upper bound, gives $g_4^{\rm sm}=1$; the infinite-order theorems of Donatone--Kegel--Lewark--Tru\"ol and Golla--Pinz\'on-Caicedo~\cite{DKLTConwayOrder,GollaPinzonRank} give infinite smooth concordance order (Proposition~\ref{prop:low16-977108-conway-ribbon}). Its integer genus is one. We verify the actual native epimorphism and the required group-ring Ext vanishing, rather than infer a disk from a passed necessary-condition test. This completes the topological sliceness decisions through sixteen crossings, not the determination of all positive genus values or the smooth sliceness decisions. The proofs are given in Theorems~\ref{thm:low4-phi6}, \ref{thm:86850-long31}, and \ref{thm:ft-bs-977108}. The complete identifier-level crosswalk and proof locators record every high-crossing row without inflating the introduction into a census listing.

\paragraph{Evidence and verification scope.} The source classification is cumulative, not a fresh end-to-end verification of every row. The separate source-1080 proof locator supplement resolves a concrete upper path for each of the 1,080 exact topological genus-one entries; 1,079 have an existing local proof record and one historical nested member has not been reopened. The 935 historical lower-proof pathways retain their explicit not-rerun-end-to-end flags; the other 145 have previously recorded internal exact or marked receipts, not rerun as a complete proof here. The detailed archive/member paths and verification levels are given in Section~\ref{sec:new-source1080-concrete-locator-supplement}. No independent human expert review is claimed.

\paragraph{Ordinary smooth sliceness and genus in the full tracked roster.}
The original D--G smooth-undecided comparison comprises 11,383 rows,
including rows of the 1,429-source population and a separate
locally flat slice population. Table entries count identifiers in this
fixed comparison, not all prime knots at those crossing numbers, and
must not be added to the preceding source table. The current joined
ledger incorporates both newly established certificates and results from
intervening articles, with their attributions kept distinct. In this
roster the 13 slice entries and all 2,528 nonslice entries have exact
ordinary smooth genus; every one of the 8,842 open entries has a
certified genus-one upper bound. Thus every remaining genus question
in this roster is a disk-existence question.

\begin{center}\small\begin{tabular}{rrrrrr}\toprule $c$ & Source rows & Slice & Nonslice & Open $[0,1]$ & Open $[0,2]$\\\midrule
13 & 6 & 0 & 5 & 1 & 0\\
14 & 10 & 0 & 7 & 3 & 0\\
15 & 39 & 0 & 30 & 9 & 0\\
16 & 149 & 0 & 92 & 57 & 0\\
17 & 483 & 0 & 243 & 240 & 0\\
18 & 2,235 & 2 & 651 & 1,582 & 0\\
19 & 8,461 & 11 & 1,500 & 6,950 & 0\\
\midrule Total & 11,383 & 13 & 2,528 & 8,842 & 0\\\bottomrule\end{tabular}\end{center}
\noindent This table is the joined ordinary smooth census; the source-open topological census above is a different population.

The integral $e$-condition with even Steenrod squares, the odd integral
Bockstein, and direct--mirror pairings supply complementary lower
bounds. Marked unlink compressions, oriented crossing changes,
and split--merge cobordisms to certified ribbon endpoints supply
upper bounds. The individual genus intervals, proof sections and
attributions for the separately tracked locally flat slice knots are
located in Section~\ref{sec:individual-extra-smooth-guide}
(Tables~\ref{tab:extra-smooth-low-exact}--\ref{tab:extra-smooth-high-upper}).
The explicit high-crossing witnesses and bounded non-detections are
in Section~\ref{sec:v6r13-current-continuation}; a record of intermediate
cohort counts is retained in Section~\ref{sec:historical-genus-attribution},
not used as the current census.

Three representative geometric advances illustrate the upper-bound
problem. Of 27 already smoothly nonslice knots with previously open
positive genus, seventeen admit native crossing-change movies and ten
admit two oriented saddles to certified smooth-slice knots;
their genus-one lower bounds retain their original attributions
(Propositions~\ref{prop:positive-genus-17-upper}
and~\ref{prop:positive-genus-final10-upper}).
For $17nh_{0918494}$, an inverse Reidemeister II move exposes an
opposite-sign crossing-change pair leading to $12a_{606}$
(Section~\ref{sec:recovered-last-17-upper-one}).
For $18nh_{18274115}$, an inverse II redraw enables a longer
two-saddle construction to the unknot
(Section~\ref{sec:recovered-last-18-upper-one}).
Finally, the six formerly unresolved higher-crossing upper bounds of
two are decreased by alternative cut systems and certified
concordance constructions (Section~\ref{sec:recovered-v6r13-six-fixed-prefix-extension}).
These are geometric upper certificates, not obstructions to slice disks.

\paragraph{Exact genus via published ribbon concordances.}
Sliceness and ordinary four-ball genus are invariant under smooth
concordance; ribbonness need not be. This permits the transfer of
already-established exact values without claiming new nonsliceness
proofs. Two disjoint reconciliations using published D--G arrows yield:

\begin{center}\small
\begin{tabular}{@{}p{.52\linewidth}rr@{}}
\toprule
Route & Anchors & Exact $(g_4^{\rm top},g_4^{\rm sm})=(0,1)$\\
\midrule
Five thirteen-crossing anchors; 231 eighteen- and 402 nineteen-crossing leaves & 5 & 633\\
Five fourteen-crossing anchors and 210 nineteen-crossing leaves & 5 & 215\\
\midrule
Disjoint exact-value assignments & & 848\\
\bottomrule
\end{tabular}
\end{center}
The first count comprises leaves outside the original 1,429-source
population (Proposition~\ref{prop:633-known-ribbon-smooth-genus-transfer}).
For the second, the five anchors have published smooth lower bounds
and verified geometric genus-one uppers. See
Section~\ref{sec:new-215-low14-genus-transfer}. Unclassified means
not decided by the tracked evidence, not a claim of worldwide
literature completeness.

\paragraph{The small-crossing portion of the smooth-undecided roster.}
The low-crossing portion of the 11,383-row roster consists of D--G rows originally undecided
in the smooth category at the indicated crossing numbers. Its current
status is as follows, including earlier published identifications and
the new certified results of this paper. These are sliceness statuses,
not counts of determined positive four-ball genera, and they are not
added to the preceding 1,429-row table.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
 & Original & \multicolumn{3}{c}{Ordinary topological status} & \multicolumn{3}{c}{Ordinary smooth status}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
$c$ & undecided & slice & nonslice & open & slice & nonslice & open\\
\midrule
13 & 6 & 6 & 0 & 0 & 0 & 5 & 1\\
14 & 10 & 8 & 2 & 0 & 0 & 7 & 3\\
15 & 39 & 34 & 5 & 0 & 0 & 30 & 9\\
16 & 149 & 131 & 18 & 0 & 0 & 92 & 57\\
\bottomrule
\end{tabular}
\end{center}
These rows include the published small-crossing smooth exclusions of
Sano and Grlj, the previous census obstruction batches, and the
new low-crossing topological and smooth results just described.
The identifier-level crosswalk records the exact proof and attribution
rather than declaring every previously unknown row a new result of
this paper.

The original locally flat undecided population through sixteen crossings
contains 38 knots; 34 have genus pair $(1,1)$, and the other four
have pair $(0,1)$. In particular, $16n_{889114}$, $16n_{889116}$,
and $16n_{911851}$ are smoothly concordant to the Conway knot by
marked ribbon concordances, giving infinite smooth order
(Propositions~\ref{prop:near-source-refresh-fifth-conway}
and~\ref{prop:911851-conway}). Together with the separate locally flat
disk construction for $16n_{977108}$ in the preceding discussion, this
gives exact ordinary genera for every member of that 38-knot cohort
(see the marked audit \path{DG_Low16_Replay.zip}\hyperlink{dg-replay-A1495}{\textsuperscript{\scriptsize\sffamily A1495}}).
It does not decide ordinary smooth sliceness for all Alexander-one
knots at those crossing numbers. On the complete thirteen-crossing
catalog, both ordinary genera are exact on 9,971 of 9,988 rows,
including 279 strict topological--smooth inequalities.

\paragraph{Three routes to positive sliceness results.}
The positive results are not merely failures of obstruction tests. First, actual zero-framed derivatives on marked native Seifert surfaces yield disjoint unlink caps or verified ribbon movies. Second, some derivative links have marked zero surgery a connected sum of copies of $S^1\times S^2$; where the applicable Property R or handle-slide theorem is verified, this gives the stated standard-ball or homotopy-ball conclusion, with those categories kept separate. Third, integral Friedl--Teichner Ext certificates construct locally flat disks with Baumslag--Solitar exterior group; these do not alone establish smooth sliceness. The detailed examples, marking and proof references are collected in Section~\ref{sec:positive-proof-guide}.

A complementary structural result concerns integer-slice genus, rather than ordinary four-ball genus. A Hermitian lattice enlargement realizes integral Blanchfield sublagrangian reduction without increasing the number of rows of a signature-zero presentation. The augmentation form is unchanged because multiplication by $t-1$ is invertible on the isotropic submodule; local depth and Laurent projective freeness supply an actual integral basis. Consequently the integer-slice genus cannot decrease along a homotopy-ribbon concordance, or even along a locally flat concordance with a surjective upper integral Alexander-module map (Proposition~\ref{prop:zgenus-sublagrangian} and Corollary~\ref{cor:zgenus-alexander-surj-concordance}). Moreover adding an algebraically slice knot cannot lower this genus (Corollary~\ref{cor:zgenus-no-algslice-stabilization}). This provides an intrinsic limit on algebraic stabilization and a directed scalar filter independent of the ordinary slice-disk searches. It is not an ordinary genus monotonicity assertion.

\begin{center}
\fbox{\begin{minipage}{0.88\linewidth}
\textbf{A concrete positive example: $18nh_{00352799}$.} The native genus-three Seifert surface gives a three-component derivative. Its actual marked diagram admits one coherent fission to a four-component unlink. Reading that fission backwards gives three disjoint ribbon disks. Two normal parallel copies of the disk movie give eight minima and two mergers; the cut-open planar surface contributes five further mergers, producing a ribbon disk for the original knot with seven saddles. This is an upper bound, not a minimal fusion-number determination. One saddle is on the \emph{derivative}, not a one-band presentation of the original knot.
\end{minipage}}
\end{center}
 See Propositions~\ref{prop:ft05562640-cap}, \ref{prop:ft19094137-cap}, \ref{prop:ft057160491-cap}, \ref{prop:near-pair3-third-transfer} and Corollary~\ref{cor:near-pair3-two-smooth-genus}. See Proposition~\ref{prop:ft-broad-exact}, Proposition~\ref{prop:near-pair-deltaone-five}, and Corollary~\ref{cor:near-pair-smooth-transfer}.

\paragraph{Why an exhaustive finite search may still leave a topological genus open.}
For $12n_{642}$, 929 recorded two-saddle endpoint movies were independently replayed, giving 697 distinct simplified planar charts covered by 48 marked representative exteriors. All 48 representatives are locally flat nonslice: 93 native reciprocal-primary branch or line obstructions, with their exact induced and Schreier calculations, exclude every endpoint in this recorded family. This resolves a concrete finite search question, not the ordinary topological genus interval $[1,2]$ of the parent, since a genus-one surface may have a different handle profile (Proposition~\ref{prop:642-finite-affine-endpoints}).

There is a classical normal-form reason to search for a common ribbon upper rather than only for a ribbon disk of the original candidate. Ozsv\'ath--Stipsicz--Szab\'o~\cite[Propositions 2.6.11 and B.5.1]{OSSGrid} show that a smooth oriented genus-$g$ cobordism may be arranged as a birth-and-saddle part, $2g$ intermediate saddles, and the reverse of a second birth-and-saddle part. In genus zero this says that two knots are smoothly concordant if and only if they admit a common ribbon-concordance upper. In particular, $K$ is smoothly slice if and only if there exists a ribbon knot $U$ admitting a ribbon concordance $K\to U$. The reverse implication is just smooth concordance invariance of sliceness; it does not assert that ribbonness, or homotopy-ribbonness, descends to $K$. This observation explains our search strategy, but it gives no finite crossing or band-count bound, and we do not extend the smooth normal form to arbitrary locally flat cobordisms. It is a consequence of the cited classical result, not a new classification theorem.

\paragraph{Disk-exterior terminology.}
Throughout, HR denotes \emph{homotopy-ribbon}: for a slice disk in the specified category, inclusion of the knot exterior into the disk exterior induces a surjection on fundamental groups. AHR denotes \emph{Alexander-homology-ribbon}: the same inclusion induces a surjection on the first homology of the meridionally marked infinite cyclic covers. We specify integral or rational AHR according to whether this map is taken with integer or rational coefficients. These conditions are distinguished from ordinary sliceness and from handle-ribbonness.

The geometry also transports a chosen full derivative of a lower Seifert surface to a derivative of some upper Seifert surface by adding a split unlink (Proposition~\ref{prop:chosen-derivative-ribbon-transport}); this is an upward construction, not a converse. For the slice--ribbon search there is a second conceptual consequence: a smoothly slice full derivative on any Seifert surface, even after stabilization, supplies an integral Alexander-homology-ribbon disk (Proposition~\ref{prop:stable-kauffman-ahr}). 

There are 16 remaining obstruction-qualified smooth-open knots and 18 locally flat open knots, with all 16 common and two additional topological-only entries, $17ns_{29}$ and $19ns_{244}$. Thus each of the sixteen remaining obstruction-qualified smooth-open knots would, if proved smoothly slice, contradict both the slice--ribbon and stable Kauffman conjectures (Corollary~\ref{cor:stable-kauffman-sr-sixteen}); no actual counterexample is claimed. 

We also develop exact route-specific algebraic filters. A one-birth ribbon concordance forces an integral cyclic relative Alexander quotient. When a directed upper already has a forced rational disk branch, specialization at finite primes may forbid the requisite cyclic quotient even though the rational primary module is cyclic. In our test of 152 actual directed upper diagram records, 33 fail this necessary condition for a one-birth arrow from an Alexander-polynomial-one lower. 

A separate gluing argument with actual known lower ribbon disks gives exclusions independent of the number of births: for 167 upper records and nine known lower knot types, 334 record/type pairs are excluded in both orientation markings and another 668 in one marking, after 501 prior polynomial vetoes. The arrow here always runs from the lower to the upper knot. These results restrict the permissible geometric searches without claiming ordinary nonsliceness or a counterexample to the slice--ribbon conjecture; see pp.~\pageref{sec:new-finite-primary-fusion1-gate} and~\pageref{sec:new-known-lower-disk-branch-gate}. 

A separate ordinary-concordance obstruction, obtained by the integral Lee pairing and the naturality of the marked action and Steenrod square, rules out Conway as a smooth concordance partner for four surviving native candidates and hence their sixteen marked uppers (Proposition~\ref{prop:DG16-conway-Lee-parity}). Thus the search for standard smooth disks on the uppers remains distinct from a search for concordance to Conway. 

A constructive recursive cut-and-cap pilot on an actual genus-six ribbon upper of the persistent candidate $K_*=\texttt{18nh\_00068958}$ realizes five disjoint primitive zero-framed derivative curves whose actual marked exterior group is free of rank five with null-homotopic preferred longitudes. Dehn\char39 s lemma gives a five-component unlink. This is only a rank-five subsystem of the required rank-six derivative (Section~\ref{sec:new-Kstar-upper-recursive-rank5-unlink}), not a disk or sliceness claim.

\paragraph{A bottleneck for positive sliceness searches.}
Even if a genus-$g$ Seifert surface admits $g-1$ disjoint zero-framed unlink curves and an individually unknotted final cut curve, their union need not be a slice link. In eight native upper-surface examples, we first showed that six of eight old fixed partial systems have no algebraic extension. After rebuilding the partial systems, 78 actual full candidate derivatives with individually unknotted final components were verified; 45 are excluded as slice links by a marked longitude representation in $S_3$, and the remaining 33 by exact Alexander nullity. These are exclusions of specified derivative links, not of the original knots. An additional finite pre-screen of 5,600 recorded full-system trials on those partial surfaces, representing 1,122 distinct presentations within the eight lists, likewise produced no surviving cellular-group presentation. These last numbers measure search work rather than distinct link types or additional geometric obstruction proofs. In a further bounded search using different partial systems from the empty prefix, 56,569 unmarked group trials were logged, including 44,542 full-rank trials, all rejected at the fast rank screen. No full candidate reached marked drilling. This motivates using Alexander rank before diagram conversion or disk search, but the search does not decide sliceness. See Sections~\ref{sec:recovered-v6r12-sr-exact-fixed-prefix-1320}, \ref{sec:recovered-v6r12-sr-fixed-joint-longitude-1450}, \ref{sec:recovered-v6r12-sr-null-longitude-alex-rank-1458}, \ref{sec:recovered-v6r12-sr-group-prescreen-1500}, and \ref{sec:sr-rank-guided-alt-prefix}.

\paragraph{Marked fissions and the persistent open cases.}
Inverse Reidemeister II redraws and coherent fissions supply explicit
locally flat disks where the remaining cap has Alexander polynomial
one. For some examples the same construction establishes locally flat
HR and integral/rational AHR by verifying the actual disk exterior
map (Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}).
Three additional smooth genus-one decisions use mirror odd Bockstein
lower bounds after such topological constructions; the individually
named cases and proof references are in
Section~\ref{sec:historical-genus-attribution}. Some marked
fissions have exact split-unknot longitude certificates even when
literal Reidemeister simplification is resource-limited; none
establishes smooth sliceness without a smooth disk construction.

For the persistent candidate $K_*$ the explicit norm identities nevertheless settle the integer-slice genus of every signed repeated sum, including $g_{\mathbb Z}(2K_*)=1$ and stable value $1/2$. In fact, a common-residue family of twenty-three actual knots containing $K_*$ has $g_{\mathbb Z}=\lceil n/2\rceil$ for any signed list of $n$ occurrences (Proposition~\ref{prop:recovered-kstar-norm-mixed-genus} and Theorem~\ref{thm:recovered-kstar-family23-mixed-genus}). The integer-slice genus is not an ordinary concordance invariant; these exact computations do not decide ordinary sliceness.
Section~\ref{sec:persistent-case-studies} collects the persistent open cases,
including $K_*$, and illustrates changes of method that led to new proofs.

\paragraph{Complete small-crossing genus rosters.}
There is a separate question about the smallest crossing
cutoff at which an ordinary four-ball genus is not determined.
At twelve crossings the four outstanding topological intervals
are those of $12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549},\allowbreak 12n_{642}$.
Their smooth and integer four-ball genera equal two, but
$1\leq g_4^{\rm top}\leq2$ remains the certified ordinary
topological range. In particular none is an undecided
sliceness question: the signature already excludes genus zero.
The equality of algebraic and integer-slice genera also gives a useful
limit on further geometric searches for these four knots.
McCoy's null-homologous twisting theorem~\cite[Theorem~1.1]{McCoyNullTwisting}
bounds the change of algebraic genus by one under a pair of
null-homologous $m$- and $n$-twists with $-mn$ a square (including a
single twist by taking $n=0$).
As all four have $g_{\mathbb Z}=2$, neither one such twist nor such
a pair can convert any of them to an Alexander-polynomial-one knot.
This is not a lower bound of two on ordinary locally flat genus:
a genus-one surface with noncyclic exterior or a different type of
cobordism remains possible. It explains why increasing the strand
number of a single generalized crossing change into an Alexander-one
endpoint cannot resolve these four genus intervals.

At thirteen crossings the pinned complete minimal-diagram
KnotInfo catalog contains 9,988 rows. Elementary comparisons
of the signature lower bound, smooth genus, Alexander polynomial,
and determinant leave a residual roster of 457 rows. In first-applicable order the elementary resolutions are 353 known smooth slice knots, 8 further Alexander-polynomial-one knots, 7,048 matches of the smooth upper bound to the signature lower bound, and 2,122 smooth-genus-one knots of nonsquare determinant.
We have determined the topological genus in 449 of those
rows, by exact Alexander-trivial sublattices, the balanced
integral Blanchfield presentation criterion, signature and norm
obstructions, and verified cobordisms. The disjoint first-proof assignment in the residual roster is:
\begin{center}
\small
\begin{tabular}{p{.63\linewidth}r}
\toprule
Primary certificate for the exact value & Knots\\
\midrule
Primitive Alexander-trivial sublattice and matching lower bound & 231\\
Balanced integral or scalar Blanchfield presentation and matching lower & 16\\
Rational Hasse/coindex lower matching smooth upper & 28\\
Fox--Milnor obstruction and smooth genus-one upper & 48\\
Marked twisted Alexander nonnorm obstruction and smooth genus-one upper & 80\\
Regular Levine--Tristram signature matching smooth genus upper & 13\\
Concrete crossing-change or oriented-saddle genus upper and matching lower & 33\\
\midrule
Determined residual rows & 449\\
\bottomrule
\end{tabular}
\end{center}
In conjunction with the
9,531 elementary rows, this determines 9,980 of the
9,988 topological values in that fixed catalog. The same reconciled complete catalog determines 9,978 smooth values, leaving nine positive intervals $[1,2]$ and the single ordinary smooth sliceness interval $[0,1]$ for $13n_{3936}$. In 272
of the residual cases exact values prove a strict gap between
the smooth and topological genera. The remaining 8
ordinary intervals have integer genus two and Taylor invariant
one. This is a specific limitation of the classical isotropic
subspace approach, rather than a failure of a numerical
implementation. We also prove a stronger limitation of an
equivariant lattice test (Proposition~\ref{prop:odd-prime-power-lattice-limit}): for all four twelve-crossing and
eight thirteen-crossing residual knots, at every odd
prime-power branched-cover degree $q$, there is a compatible
even integral lattice of rank $2(q-1)$ with the appropriate
deck-character signatures and full equivariant finite quadratic
discriminant form. The proof constructs the lattices by
cyclotomic trace forms and verifies cyclicity (including the
two exceptional order-three modules) exhaustively. For the powers of two, Proposition~\ref{prop:two-power-lattice-quotient-limit}
gives compatible lattices with the permissible isotropic
quotient of the boundary discriminant form, using explicit
double-cover quotient isometries and local integral lattice
gluing. Thus every prime-power degree admits the corresponding
lattice data alone (full form at odd degrees; allowed quotient
at powers of two). This does not realize the lattices by
four-manifolds, provide a coherent system of geometric covers,
or eliminate additional Casson--Gordon obstructions. The complete low-crossing proof and residual
rosters are collected in Section~\ref{sec:verified-followup-current}; see also \path{DG_13Crossing_Full_9988_Genus_Crosswalk_R2_Replay.zip}\hyperlink{dg-replay-A0061}{\textsuperscript{\scriptsize\sffamily A0061}}, which records the disjoint first-applicable criteria and the proof route for all 9,988 identifiers.
For example, the native Seifert form of $13n_{5016}$ has signature
of absolute value six and admits a primitive rank-four
Alexander-trivial subgroup. Its topological and integer genera
are three, whereas its recorded smooth genus is five; its
nonzero multiples have topological and integer genus $3|n|$.
This illustrates a strict gap involving genus greater than one,
and explains why a complete census is not only about sliceness.
The sliceness question itself is settled for all thirteen-crossing
knots in the locally flat category (including these eight positive
genus intervals), but the smooth slice question remains open for
$13n_{3936}$. For this last smooth slice-undecided case we
certify a complete small-diagram limitation of the zero-trace search:
all 284 simple positive-length dual-face paths of length at most three
in the fixed native diagram are accounted for. Of 197 absolute-winding-one
axis candidates, 103 longitudinal fillings have explicit nonabelian
finite permutation images and 94 yield the original underlying knot
with the correct marked meridian. Thus none gives a different underlying
knot by this particular dualizable-pattern construction. This is a
finite-diagram result, not a global statement about its trace siblings.
Separately, two explicit Conway mutations identify its ordinary double
branched cover with that of the known smoothly slice $13n_{3934}$. This
forces its ordinary and conjugation-involutive correction terms to vanish,
without identifying the covering involution or proving smooth sliceness.
We also certify that none of 13,301 explicitly enumerated native and
literal-redraw nonshortest one-band fissions gives an unlink; the exact
partition into five different exclusion routes is reproduced in the
appendix. This rules out that particular finite family, not every
one-band ribbon presentation.
For all 163 retained uncapped terminal links both components are
separately excluded as immediate split unknot caps by exact component
Jones polynomials or nontrivial marked preferred-longitude images.
This does not exclude additional fissions.

The current source-open counts at exact crossings
14, 15 and 16 are respectively $0,0,0$ in the locally flat
category and $3,9,57$ in the smooth category. In particular, the new degree-six character obstruction settles the remaining two fifteenth-crossing topological cases and three of the four sixteenth-crossing cases. For the last sixteenth-crossing case, $16n_{977108}$, an exact Baumslag--Solitar module computation proves the existence of a locally flat homotopy-ribbon disk with group $BS(1,2)$. Thus all topological sliceness decisions through sixteen crossings are settled. In fact for the four nonsmoothly slice Conway-related sixteen-crossing knots, the two candidate Baumslag--Solitar disk kernels are now distinguished by nonzero integral Ext detected by marked finite cocycles, so there is exactly one locally flat homotopy-ribbon disk class with this exterior group, up to topological ambient isotopy relative to the boundary (Theorem~\ref{thm:four-Conway-unique-BS-disks}). An actual reverse fission and split cap identifies the lower knot as Conway and gives exact smooth genus one and infinite smooth concordance order for the last sixteenth-crossing case (Proposition~\ref{prop:low16-977108-conway-ribbon}). These are counts
of undecided genus zero, not of all undetermined positive genus
values. The complete row crosswalk is included separately.

\paragraph{Integer genus, superslice genus, and repeated sums.}
Unlike the ordinary genus, the integer four-ball genus requires
the complement of the locally flat surface to have fundamental
group $\mathbb Z$. For the 233 source knots whose ordinary
locally flat sliceness remains undecided at this checkpoint,
we have determined 233 integer genera:
232 equal one and 1 equal two.
The actual integral Blanchfield pairing, rather than merely an
algebraic concordance class, is essential here. One especially
compact example outside this open cohort is the resolved knot \texttt{19nh\_146085322}, whose ordinary topological, smooth and integer genera are all one and whose balanced
two-generator presentation is
\[
 \begin{pmatrix}
 0 & (t-2)\Phi_6(t)\\
 \overline{(t-2)\Phi_6(t)}&t+t^{-1}-3
 \end{pmatrix}.
\]
The explicit integral module maps in the proof show that this is
an isometry of the native pairing. The value of the topological
superslice genus agrees with the integer genus by
Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}.
A knot can be ordinarily slice and still have positive integer
genus: the two conclusions must not be conflated.

It is possible for the complexity of these obstructions to
persist under connected sum in different ways. Theorem~\ref{thm:main}
and Theorem~\ref{thm:cohort} preserve the full Alexander factors
of multiples of seven genus-one knots. For two fibered knots
the concordance genus of a multiple is $4|n|$ even though the
knot itself bounds a genus-one surface
(Theorem~\ref{thm:AB-phi12-common} and
Corollary~\ref{cor:AB-repeated-concordance-genus}).

Our marked genus-two derivative and satellite computations also
give eight independent directions modulo $\mathcal F_{1.5}$,
with an exact concordance-genus formula for seven disjoint
quadratic primary supports and a bounded eighth direction
(Corollaries~\ref{cor:seven-mod15-concordance-genus} and
\ref{cor:eight-mod15-concordance-genus}). A different
low-genus census family contains 148 independent classes
(Corollary~\ref{cor:23493-rank148}); the two families are not
added as though their supports were disjoint.

We also obtain exact integer-genus identities for signed mixed
sums, including the following family outside a fixed satellite
pattern: for $E=4_1$, any list of winding-two or winding-minus-two
patterns $P_i$ with unknot closure, and arbitrary signs
$\epsilon_i$, the integer genus of
$\#_{i=1}^N\epsilon_iP_i(E)$ equals $\lceil N/2\rceil$.
This value concerns integer and superslice genus, not an
assertion that the ordinary genus of an inverse pair is
positive. 

For six of the eight residual thirteen-crossing knots, every signed
sum of $N$ copies of the same knot has integer genus
$N+\mathbf 1_{N\text{ odd}}$, even when ordinary concordance
cancels all its copies in opposite pairs. For the three-knot family
$\{13a_{1575},\allowbreak 13a_{3157},\allowbreak 13a_{3930}\}$ and the pairs
$\{13a_{3930},\allowbreak 13n_{2974}\}$ and $\{13a_{2507},\allowbreak 13n_{3720}\}$,
the same formula holds for arbitrary signed mixtures. More generally the stable integer genus is exactly
$N$ for any signed mixture of the four certified common-modulo-three
knots. 

At $13a_{2844}$ and $12n_{549}$, the unaveraged signature
and nullity at the sixth root of unity give a different exact
finite and stable formula: $2\max(P,N)$ for $P$ positive and
$N$ negative occurrences. These repeated-sum computations complement the
per-knot census (Section~\ref{sec:verified-followup-current}).

\paragraph{Crossing-bounded concordance groups.}
An independent class is not necessarily a generator of a
free direct summand of an ambient group. We compute lower
bounds by factoring the signature-jump calculation into
exact integral retractions and by applying additional primary
or smooth-coordinate obstructions to its kernel. Upper bounds
come from explicit concordance or torsion relations and
source-slot accounting, including new marked fissions to one
or two smaller knots. They do not arise from the failure of
an independence test. The current ordinary free-rank bounds are as follows (the cutoffs are cumulative). For $b=9,10$ we know the exact ranks and the entire generated-subgroup structures (Theorem~\ref{thm:full-groups-ten}); at $b=11$ the topological bound is in Theorem~\ref{thm:rank-eleven} and the improved smooth lower bound is in Theorem~\ref{thm:dgps-ranks}. All intervals for $b\ge 11$ are bounds and are not asserted to be sharp. Further independence, splitting and relation certificates could narrow the gaps.
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r rr rr@{}}
\toprule
&\multicolumn{2}{c}{Locally flat rank}&\multicolumn{2}{c}{Smooth rank}\\
$b$&Lower&Upper&Lower&Upper\\\midrule
9 & 69 & 69 & 69 & 69\\
10 & 217 & 217 & 217 & 217\\
11 & 528 & 856 & 734 & 858\\
\midrule
12 & 1,263 & 3,791 & 2,358 & 3,793\\
13 & 3,886 & 20,275 & 7,360 & 20,285\\
14 & 14,185 & 103,766 & 28,343 & 103,785\\
15 & 56,737 & 578,396 & 114,121 & 578,474\\
16 & 245,317 & 3,254,637 & 488,010 & 3,254,928\\
17 & 1,132,136 & 19,182,092 & 1,872,865 & 19,184,015\\
18 & 5,473,997 & 115,007,998 & 9,130,295 & 115,017,009\\
19 & 24,747,201 & 700,484,862 & 28,389,673 & 700,522,403\\
\bottomrule
\end{tabular}
\end{center}
At each cutoff we also record an ambient free-summand lower
bound, together with the rank of the subgroup generated
only by two-bridge knots, whose smooth structure can be
computed by Lisca's classification. For orientation, the
exact groups through nine and ten crossings are
$\mathbb Z^{69}\oplus(\mathbb Z/2)^7$ and
$\mathbb Z^{217}\oplus(\mathbb Z/2)^{18}$ in both categories,
respectively. The smooth two-bridge subgroup through eleven crossings is also determined exactly as $\mathbb Z^{165}\oplus(\mathbb Z/2)^9$ (Proposition~\ref{prop:two-bridge-eleven}); that assertion does not identify its topological image or the unrestricted through-eleven subgroup. At higher cutoffs the displayed intervals are bounds, not exact free ranks, and the two-bridge calculation is a subfamily calculation rather than an extra credit to the full subgroup.
\begin{center}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r rr rr@{}}
\toprule
&\multicolumn{2}{c}{Ambient summand lower}&\multicolumn{2}{c}{Two-bridge subgroup}\\
$b$&Locally flat&Smooth&Top rank lower&Smooth $(r,s)$\\\midrule
12 & 1,063 & 1,071 & 261 & (318,19)\\
13 & 3,655 & 3,664 & 552 & (667,19)\\
14 & 13,814 & 13,824 & 1,118 & (1,316,40)\\
15 & 55,970 & 55,981 & 2,362 & (2,701,40)\\
16 & 243,174 & 243,188 & 4,779 & (5,364,82)\\
17 & 1,126,546 & 1,126,560 & 9,930 & (10,863,82)\\
18 & 5,457,749 & 5,457,765 & 20,102 & (21,655,167)\\
19 & 24,691,829 & 24,691,845 & 41,126 & (43,583,167)\\
\bottomrule
\end{tabular}
\end{center}
Here $(r,s)$ denotes $\mathbb Z^r\oplus(\mathbb Z/2)^s$. There is also a separate integral free summand in the smooth-to-topological
forgetful kernel: at least four directions through fifteen and sixteen
crossings, and six through seventeen to nineteen crossings. The proof
uses actual Alexander-polynomial-one knots and an integral triangular
retraction. It is not added again to the preceding ambient totals.
The upper bounds for the ambient free-summand ranks
are the corresponding ordinary-rank upper bounds in the
preceding table, since an ambient free summand carried by
the cutoff subgroup has rank at most that subgroup's rank.
For the two-bridge topological column, the displayed smooth
two-bridge rank is also an upper bound, by forgetting the
smooth category. We make no assertion that these upper
bounds are attained.
These computations use classical signature half-jumps; the
contribution is the crossing-bounded exact certificate
construction and overlap accounting. The main cumulative
Theorem~\ref{thm:cumulative-through19}, Section~\ref{sec:rank-through19},
and the later verified updates give details and complete
replay locators.

\paragraph{Slice--ribbon candidates and decisions about search routes.}
The earlier obstruction register identified 56 smooth
slice-undecided candidates with relevant ribbon-related
exclusions. Subsequent slice obstructions and category
crosschecks leave 16 in the smooth shortlist and
18 in the locally flat shortlist, with 16 in both
(Appendix~\ref{app:slice-ribbon-register}). An earlier
increase came from a structural extension of the class-three
rational nilpotent obstruction: a simple reciprocal pair of
Alexander factors can be projected to a free rank-two quotient
even in the presence of complementary factors. This rules out
both homotopy-ribbon and Alexander-homology-ribbon disk exteriors
for five further ordinary-slice-undecided knots and upgrades two
previous smooth-only obstruction records to the locally flat
category (Proposition~\ref{prop:projected-pq-class3-native}).
Five new knots lie outside the original 56-member search roster.
One of the five newly registered knots, $19nh_{000367812}$, is now topologically and smoothly nonslice by the marked three-primary obstruction and hence is removed from both shortlists (Proposition~\ref{prop:367812-three-primary}). References to the historical search rosters are retained below; current overlaps and exact status are shown in the register. All 16 current smooth candidates also occur in the locally flat shortlist.
No counterexample
to the slice--ribbon conjecture is proved. In contrast to
sliceness, the positive existence of a homotopy-ribbon disk
transports only upwards along an ordinary ribbon concordance;
the corresponding exclusion need not transport upwards.
This motivates our search for ribbon uppers that pass both
the Alexander-module and homotopy-ribbon necessary conditions,
followed by explicit disk exploration. A search that fails
cannot itself certify an exclusion.

Certain specific searches can now be ruled out mathematically.
Knot Floer torsion order two for five surviving smooth
candidates, together with finite-field Alexander-module
generator bounds for two others, excludes any unknotting-number-one
representative reached by upward ordinary ribbon concordance.
For the two Alexander-module cases the bound also survives
zero-trace siblings. The other five do not come with that
extra zero-trace assertion. Thus the unknotting-crossing-specific
variant of the RBG construction cannot start at any ribbon upper
of seven of the twelve surviving members of the original search roster, although a general dualizable
pattern construction need not require unknotting number one.
Neither this statement nor the separate bounded band-search
records asserts that a disk does or does not exist.

There are nevertheless two positive construction results.
Two remaining smooth slice--ribbon candidates,
\texttt{18nh\_00584034} and \texttt{19nh\_000021904},
admit genuinely distinct zero-trace siblings. For each, a
three-strand unknotted axis gives a dualizable pattern in the
sense of Miller--Piccirillo~\cite{MillerPiccirillo545}. We
certify the actual peripheral markings and solid-torus fillings,
then produce 71- and 59-crossing diagrams of the respective
duals. Exact Jones spans and independent counts of representations
into $A_5$ distinguish each pair and bound the crossing numbers
of the siblings between 40 and 71, and between 34 and 59,
respectively. 

Their oriented zero traces are diffeomorphic, so
smooth sliceness is equivalent. More precisely, the classical
trace-embedding argument preserves the disk exterior itself,
as Lemma~\ref{lem:trace-disk-exterior-transfer} explains. Hence
both sources' homotopy-ribbon and Alexander-homology-ribbon
exclusions also apply to the respective siblings in the smooth
category. Although
their own ribbon disks are excluded, ribbon-concordance uppers
remain worth investigating. 

The new projected obstruction
factors through zero surgery and is invariant under the
height reversal that swaps its reciprocal quadratic branches.
A further central-extension argument gives a necessary
condition for an upper completion: both of these factors
must increase their Alexander multiplicities to at least
two. All 103 independently replayed upper diagram records
above the 59-crossing sibling fail this necessary condition.
This sharpens the search without proving ordinary nonsliceness
of the source or ruling out the sixteen older doubled-multiplicity
upper records (Proposition~\ref{prop:projected-upper-multiplicity}). 

The integral Blanchfield pairings
also transfer across the oriented trace diffeomorphisms, and the
primitive source certificates prove integer and topological
superslice genus one for both new siblings
(Proposition~\ref{prop:trace-sibling-integer-genus}). No concordance between a source and
its sibling or slice disk is inferred. See
Section~\ref{sec:verified-followup-current}, pages
\pageref{prop:trace-sibling-584034} and
\pageref{prop:trace-sibling-21904}.

The endpoint search also illustrates a limitation that cannot be
removed by increasing a finite nilpotent search bound. For 28
three-component terminal diagram records we construct explicit
homomorphisms of their exterior groups onto the free group of rank
three, carrying the marked meridians to a free basis and the preferred
longitudes to the identity. By the classical boundary-link
characterization these are boundary links; all their lower-central-series
quotients are free nilpotent quotients, and the multivariable Alexander
module has rank at least two. Thus neither arbitrary nilpotent
longitude representations nor our multivariable rank-deficiency
gate can reject these particular endpoints. They are not shown to be
split links, and this gives no ordinary sliceness decision for the
source knots.

Torsion-order constraints, the actual marked surgery calculations,
and both successful and unsuccessful construction records are
given in Section~\ref{sec:verified-followup-current}.

The purpose of this overview is to expose the mathematical
content independently of the size of the computational supplement.
The individual proof index and the supplementary archives
identify the input, theorem or proposition, calculation,
and, when it exists, the independent replay for each claimed
result. The following paragraphs explain the main obstruction
and construction ideas in more detail.

\subsection{The main proof ideas}
\paragraph{Four-ball genus one.}
Dunfield and Gong left topological sliceness open for \(1{,}429\)
knots~\cite[Theorem~1.9]{DG}. We prove \(\topg=1\) for \(1{,}080\)
of them. Only seven of these knots have Seifert genus one.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Seifert genus in the census & 1 & 2 & 3 & 4 & 5 & 6 & Total\\
\midrule
Knots among the \(1,080\) & 7 & 45 & 237 & 544 & 204 & 43 & 1,080\\
\bottomrule
\end{tabular}
\end{center}
We establish locally flat sliceness for 116 other knots.
This leaves \(233\) cases undecided by the results in this version.
These counts compare census identifiers with the archived first
version of the data. Some conclusions overlap with subsequent work.
Section~\ref{subsec:v512-census-delta} traces the count through
successive calculations. The historical 964-row stage remains in
\path{DG_Source_Census_Crosswalk_964.zip}\hyperlink{dg-replay-A1837}{\textsuperscript{\scriptsize\sffamily A1837}}; the current merged crosswalk and individual proof index are provided in the new replay index.

\paragraph{Concordance genus four.}
The \(544\) knots of Seifert genus four include the fibered knots \(A=\texttt{19nh\_000941086}\) and \(B=\texttt{19nh\_010449461}\)
from~\cite[Table~5]{DG}. For each \(K\in\{A,B\}\) we obtain
\[
     \topg(K)=\smg(K)=1,\qquad
     g_c^{\rm top}(nK)=g_c^{\rm sm}(nK)=4|n|
     \quad(n\in\mathbb Z).
\]
Here \(nK\) denotes the connected sum of \(n\) copies for \(n>0\),
with the concordance inverse used for \(n<0\) and the unknot for
\(n=0\). Thus \(nK\) bounds a smooth surface of genus \(|n|\) in
the four-ball, yet no concordance can lower its Seifert genus
even by one.

\paragraph{A noncable satellite and a rational disk.}
The marked nineteen-crossing satellite $19ns_{244}$ and the
$(2,1)$-cable of the figure-eight knot have the same companion
and winding number two, but different JSJ pieces. The first
pattern is hyperbolic. Its unknot closure and a rational slice
disk for the figure-eight show that it is strongly rationally
slice (the meridian generates the free first homology of the disk
exterior), whereas a marked surgery applying the real gauge
obstruction of Kang--Park--Taniguchi proves smooth genus one
and infinite smooth concordance order. Thus even this stronger
rational disk condition does not decide smooth sliceness in the
standard ball. See Proposition~\ref{prop:244-real}.
 
\paragraph{How the two four-ball bounds meet.}
Two oriented saddle moves, the first splitting a knot and the
second joining the components to form the unknot, give a smooth
genus-one surface after capping off. In other cases we start
with a genus-\(g\) Seifert surface. A primitive Alexander-trivial
subgroup of rank \(2g-2\) gives a subsurface of genus \(g-1\)
whose boundary has Alexander polynomial one. Replacing it by
a locally flat disk leaves a punctured torus~\cite{FellerLewark,FLCyclic}.
This construction need not produce a smooth surface.

For \(968\) knots we obstruct a locally flat disk directly.
The main difficulty is that a hypothetical disk would select
the curves or characters to which a vanishing theorem applies.
One must exclude every possible choice. On the punctured tori
studied below we can identify two derivative curves and evaluate
their signatures. In a cyclic cover the choices can instead
range over a large family of subgroups of characters.

The other \(112\) knots illustrate how a single surface and a
single obstruction can settle many cases. The knot \texttt{14n3713}
can be unknotted by two oppositely signed crossing changes.
Tubing together the two opposite double points of the resulting
immersed disk gives a smooth punctured torus. For \texttt{14n4621}
it suffices to resolve the double point from one crossing change.
The nonsliceness obstructions make both bounds sharp.
The recorded ribbon concordances carry the two answers to \(57\)
and \(55\) further knots, respectively
(Propositions~\ref{prop:ribbon-propagation-v56}
and~\ref{prop:nonslice-smooth-bounds}).

We can glue a concordance annulus at either end to transfer genus
bounds. Reversing its height need not preserve the ribbon condition.
The graph in~\cite[\S7]{DG} also allows choices of orientation
and mirror image. Neither changes four-ball genus. Thus the count
does not require an identification of oriented concordance classes
at the ends of each recorded edge.

\paragraph{A punctured torus and its derivatives.}
Let \(C=\texttt{19nh\_000000156}\) in~\cite[Table~3]{DG}.
Appendix~\ref{app:pd} fixes an ordered planar diagram with knot
\(\pd\). The identification \(C=\pd\) uses the boundary marking
in Appendix~\ref{app:replay}. Write \(\mathcal F_{1.5}\) for the
\((1.5)\)-solvable stage of the Cochran--Orr--Teichner
filtration~\cite{COTAnnals}.

\begin{theorem}\label{thm:main}
The knot \(C\) is algebraically slice, and \(\topg(C)=\smg(C)=1\). Moreover, \(\topg(3C)=\topg(4C)=2\).
For each positive integer \(n\), if \(nC\#(-L)\) is \((1.5)\)-solvable then
\[
                 (2t^2-5t+2)^n\mid\Delta_L(t)
                 \qquad\text{in }\mathbb Z[t,t^{-1}].
\]
In particular, no nonzero multiple of \(C\) lies in \(\mathcal F_{1.5}\).
For every \(n\ne0\), the class of \(nC\) has topological and smooth concordance genus \(|n|\), minimum determinant \(9^{|n|}\), and no fibered representative, even up to topological concordance.
\end{theorem}

The framing \(-2x^2-3xy\) on the marked torus singles out two
primitive zero-framed slopes up to sign, \((0,1)\) and \((3,-2)\).
The Seifert form determines these slopes. To apply the genus-one
obstruction of Cochran, Orr and Teichner~\cite{COT}, we need the
knots \(D_1,D_2\) that the curves trace in \(S^3\). We follow
them on the surface and compute their Alexander polynomials.
Each has exactly one pair of unit-circle roots, both simple.
The signature vanishes near \(1\) and is constant, either \(2\)
or \(-2\), on the complementary arc between the roots. In
particular, the mean is nonzero for both derivatives.

For a knot \(D\) with Seifert matrix \(W\), we use
\[
 H_D(\theta)=(1-e^{i\theta})W+(1-e^{-i\theta})W^T,
 \qquad
 \rho_0(D)=\frac1{2\pi}\int_0^{2\pi}\sgn H_D(\theta)\,d\theta .
\]
The data label \(D_1,D_2\) as J1 and J2. We write \(\unit\) for
equality up to a Laurent unit \(\pm t^k\).

\paragraph{What the Alexander polynomial remembers.}
The factors \(2t-1\) and \(t-2\) of \(\Delta_C\) are reciprocal
up to units. The Fox--Milnor norm condition alone would allow
a knot \(L\) with \(\Delta_L=1\) to be concordant to \(nC\).
Why must both factors actually occur at least \(n\) times?

Let \(n>0\) and let \(r\) be their common multiplicity in
\(\Delta_L\). A \((1.5)\)-solution for \(nC\#(-L)\) would give
a self-annihilating submodule for the rational Blanchfield pairing.
Its intersection with the block for this reciprocal pair has
dimension \(n+r\) over \(\mathbb Q\). Projecting to the corresponding
block of \(-L\) leaves a kernel of dimension at least \(n-r\).
If \(r<n\), primary decomposition supplies a nonzero vector in
that kernel supported on just one factor. Every nonzero coordinate
then contributes the same derivative mean to a normalized
metabelian signature defect that must vanish. This proves the
multiplicity bound (Section~\ref{sec:div}, using~\cite{CHL,KimKim}).

The same argument applies to all seven genus-one knots on the
original list (Theorem~\ref{thm:cohort}). For each such \(K\),
every knot topologically concordant to \(nK\) retains
\(\Delta_K^{|n|}\) as a factor. For \(n\ne0\), the nonunit
leading coefficient of this factor rules out a fibered representative.
Its breadth gives the sharp concordance genus bound \(|n|\).
At four copies we obtain
\[
       \topg(4K)=2,\qquad g_c^{\rm top}(4K)=g_c^{\rm sm}(4K)=4.
\]
Alexander-trivial subgroups give the four-ball upper bound.
For the lower bound, a surface of smaller genus would force
an extending character whose Casson--Gordon signature exceeds
the allowed bound in absolute value. Counting the nonzero
coordinates of such characters also gives lower bounds for stable
four-ball genus (Sections~\ref{sec:stable} and~\ref{sec:cyclic},
Appendix~\ref{app:five-primary}).

\paragraph{Characters of a branched cover.}
A character extending over a branched cover of a disk may
require a larger target group. A twisted Alexander polynomial
that fails the norm test over one field might pass over a larger
one. For the \(22\) knots of Theorem~\ref{thm:tower-r25-22},
we test every deck-invariant subgroup of the required order in
the \(2\)-primary character group of the threefold branched cover.
Each contains a character whose twisted Alexander
polynomial has a conjugate-reciprocal factor of odd multiplicity
that remains irreducible throughout the required cyclotomic tower.
For six of the eight additional
knots of Theorem~\ref{thm:marked-linking-eight}, four of five
invariant character lines fail the norm test. The linking pairing,
computed in the same coordinates, excludes the fifth line
because it is not isotropic.

\paragraph{Why ordinary signatures miss \(A\) and \(B\).}
Both rational Alexander modules are cyclic of order \(\Phi_{12}^2\).
At each root of \(\Phi_{12}\) just one eigenvalue of the signature
matrix vanishes, to even order. Thus there is no ordinary signature
jump. Can twisting by characters of order three detect the genus?

Fix \(K=A\) or \(B\). Suppose \(n>0\) and \(nK\) is concordant to
\(J\) with \(g_3(J)<4n\).
The double pole of the Blanchfield pairing at \(\Phi_{12}\)
forces the disk kernel for \(nK\#(-J)\) to project to a proper
subspace of the \(n\) residue coordinates of \(K\). After saturation
at three, its annihilator gives characters trivial on \(J\) that
range uniformly over all \(3^4=81\) characters of the marked
quotient modulo three on at least one copy of \(K\).
Allowing larger targets, we extend the characters over a common
cover of the disk exterior of degree \(12\cdot3^b\) for large \(b\).
At a selected root only one twelve-element deck orbit contributes
a jump \(j\), which is odd. On each copy where all characters
occur, the average jump is \(12j/81\). On the remaining copies
the characters have period dividing four and miss this orbit.
The trivial character on \(J\) contributes zero since \(J\) has
the same ordinary jumps as \(nK\). The resulting nonzero average
contradicts the vanishing forced by the disk.

The two classes are independent in both concordance groups
(Theorem~\ref{thm:AB-phi12-common} and
Corollary~\ref{cor:AB-repeated-concordance-genus}).
For \(a,b\) of the same sign, both concordance genera of
\(aA\#bB\) equal \(4(|a|+|b|)\). For opposite signs we obtain
bounds (Corollary~\ref{cor:AB-mixed-concordance-genus}).

\paragraph{How many independent classes?}
Counting nonslice knots gives little information about rank, as
the \(112\) transfers illustrate. A unimodular minor in the matrix
of homomorphisms to \(\mathbb Z\) gives an independent set of
classes. Its integral inverse yields a retraction of the ambient
group onto their span. Section~\ref{sec:rank-through19} uses
signature half-jumps in both categories and additional Floer and
Khovanov invariants in the smooth category.

For the subgroups generated by prime knots through nineteen
crossings, Theorem~\ref{thm:cumulative-through19} gives the
following lower bounds.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Locally flat & Smooth\\
\midrule
Free rank of the generated subgroup & \(24{,}747{,}201\) & \(28{,}389{,}673\)\\
Rank of a free summand of the ambient group
 & \(24{,}691{,}829\) & \(24{,}691{,}845\)\\
\bottomrule
\end{tabular}
\end{center}
The summands lie in the indicated crossing-bounded subgroups.

\paragraph{What a disk construction establishes.}
For the three positive cases the capped monodromy extends over
a handlebody (Propositions~\ref{prop:ar-616024}
and~\ref{prop:ar-more-positive}). This gives a smooth handle-ribbon
disk in a smooth homotopy four-ball and a locally flat homotopy-ribbon
disk in the standard topological four-ball. Smooth sliceness in
the standard ball remains a separate question. For two other knots
Proposition~\ref{prop:ar-two-negative} obstructs a handlebody
extension and hence a handle-ribbon disk in a smooth homotopy
four-ball. This obstruction alone leaves ordinary sliceness undecided.
A separate integral Baumslag--Solitar module construction gives 24 further locally flat homotopy-ribbon disks; see Section~\ref{sec:verified-followup-current}.

The original 56-member smooth cohort and the separate locally flat
obstruction roster now give 16 smooth and 18 locally flat
obstruction-qualified slice-undecided candidates, with 16 in common
(Appendix~\ref{app:slice-ribbon-register}).
An obstruction to a particular band sequence excludes only that
route to a disk. We obtain no counterexample to the slice--ribbon
conjecture.

\paragraph{Integer and superslice genus.}
In addition to ordinary four-ball genera, we record the integer
four-ball genus $g_{\mathbb Z}$, the least genus of a locally
flat surface with infinite cyclic exterior group. By
Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}, it equals
the topological superslice genus: the least genus of a surface
whose double is unknotted. Thus the signed-sum computations also
give exact topological superslice genera, without asserting any
smooth superslice disk or ordinary sliceness.

\subsection{Remaining questions and directions for further work}

Of the \(1{,}429\) knots for which Dunfield and Gong left topological
sliceness undecided, \(233\) remain unresolved in the present census.
The obstructions developed here have proved effective for a
substantial portion of the original population, but further progress
on the remaining cases may require new obstructions, refinements of
existing concordance invariants, or geometric constructions that
are not captured by the present searches.

The situation in the smooth category is somewhat different. Of the
\(11{,}383\) tracked knots of previously undecided smooth sliceness,
\(8{,}842\) remain unresolved, all with smooth four-ball genus at most
one. The recent computations using the integral homological pairing
together with odd Bockstein operations, and in particular the
direct--mirror pairing obstruction, suggest that further systematic
applications of these methods may yield additional nonsliceness
results. Only a portion of the remaining diagrams has been subjected
to the most extensive versions of these tests. We do not assert that
the methods will resolve every case. Further determinations will be
reported in subsequent revisions or companion work.

A particularly interesting group of remaining cases consists of knots
for which homotopy-ribbonness or Alexander-homology-ribbonness has been
obstructed, while ordinary sliceness remains undecided. Progress on
these cases may require constructions that change the relevant
geometry while preserving the question of ordinary sliceness.
Examples include ribbon-concordance upper knots and knots with
diffeomorphic zero-traces. The former preserve the smooth concordance
class, whereas in the latter setting the trace comparison preserves
smooth sliceness without asserting concordance. The bounded failures
recorded here indicate both the limitations of the present searches
and directions for more refined constructions. No counterexample to
the slice--ribbon conjecture is established here. In the present
continuation we construct 1,366 marked ribbon-upper movie records
from the eighteen TOP obstruction-qualified anchors (sixteen also
smooth-open), using additional reciprocal Alexander-primary factors
to change the module rather than merely adjoining a connected
summand. The resulting geometric search includes checked unknotted
derivative curves, new full derivative-link obstructions, and
twenty explicit upper diagrams with 28--32 crossings passing the
class-five filtered longitude and integral Park--Powell tests for the
same metabolizer. A new conditional bound on the minima of any smooth disk for
positive sums of these candidates is given in
Appendix~\ref{sec:v6r15-birth-cost}. The finite tests and their
failures remain distinct from actual existence of such disks.

An additional marked arithmetic continuation now excludes the specified
integral Alexander-homology-ribbon disk condition on 40 class-four and
11 class-five upper records, with one additional nonmonic localized
example. On three actual mixed-primary upper surfaces we constructed
261 distinct ordered full derivative systems and detected nonslice
two- or three-component sublinks in every one; 15 full and 14 selected
sublink exterior replays were additionally completed in independent
literal native markings. These are results about the specified upper
records and derivative systems, not exclusions of ordinary sliceness of
the original anchors. Propositions~\ref{prop:srdefect-duality},
\ref{prop:sr-descending-gluing}, \ref{prop:sr-ascending-gluing}
and~\ref{prop:sr-local-knotting-defect} explain the direction and
limitations of those tests: forward gluing preserves the marked boundary
defect, descending gluing may enlarge it, and local two-knotting can
add finite Alexander defect while preserving its boundary-coupled pieces.
Thus a finite list of divisibility lower bounds alone is not a route to
an ordinary-nonsliceness theorem. We retain the positive geometric
construction problem and the alternative boundary-sensitive obstruction
problem as separate research objectives.

The bounds on the free ranks and on the ranks of free direct summands
also leave substantial gaps. Narrowing these gaps requires additional
independence, splitting, or relation certificates, and is a separate
direction for further work.

\paragraph{Related recent work.}
Gibbons~\cite[Lemmas~6.3--6.4 and Theorem~6.5]{GibbonsMontesinos2026}
uses quasipositive genus-two surfaces and genus-one cobordisms in a
cosmetic-surgery problem. The nonzero-$\tau$ conclusions are not new
census obstructions here, since such Rasmussen and Floer tests were
already used in the source investigation. The cobordism constructions
are relevant controls for future marked geometric searches.
Ozawa~\cite[Theorem~A, Corollary~5.4 and Section~7]{OzawaSurfaces2026}
studies essential surface systems under proper nonzero-degree maps of
knot exteriors. A ribbon annulus by itself does not supply such a map;
we do not infer a transfer of derivatives or of homotopy-ribbonness
from those results. Longitude-killing maps require separate treatment.
The explicit stopping-criterion example in~\cite{AnonymousMusick2026}
also illustrates why failure of a particular local diagram reduction
must not be regarded as an unknot-recognition obstruction. These
citations motivate search design, not new ordinary sliceness verdicts.

\paragraph{Finding a computational certificate.}
The A- and L-numbers attached to archive and individual-file citations
are stable evidence identifiers. Appendix~\ref{app:v6r15-release-locators}
gives the historical volume and internal member paths; an exclamation
mark separates successive nested archives. Public access and historical
preservation are separate. A permanent repository link for the screened
ancillary materials will be supplied when the corresponding deposit
is available; no public accession is asserted by the archive names
below. The accompanying
\path{Public_Archive_Access_Registry.csv}
and \path{Public_Member_Access_Registry.csv} give the current availability
and exact public-candidate archive/member path where one has been
supplied. A row marked withheld, staged only, historical, or external
is not an assertion that its bytes are in the distributable packet.
The electronic \path{DG_v6r17_Public_Proof_Capsules.zip}
contains the explicitly enumerated screened evidence capsules and
their own checksum manifests, including portable replays that avoid
the bulk upstream tables. The full historical evidence volumes are
preserved separately; they must not be redistributed indiscriminately.
The source attribution and external-input digests in the access and
hydration records explain where an authorized input is required.

The ordinary-genus proofs for the example $C$, the obstruction for
$16n_{429842}$, and the marked Conway-to-$16n_{977108}$ ribbon movie
have compact proof-specific replays in this packet. These retain
minimal mathematical diagram data instead of republishing source
database rows or lists; the exact old output records (with only
the explicitly declared input-hash update for $C$) are checked.
The new structural slice--ribbon evidence has a disclosure-scrubbed
cumulative archive with exact public member locators
(Section~\ref{sec:sr-new-replay}).
The earlier linking archive explicitly identified as unavailable
is represented only by its stated bounded replacement.
No external-source access, archive checksum, or finite computational
replay implies independent mathematical peer review; a complete
offline rerun of the entire census is not asserted.

\paragraph{Guide to the proofs.}
Part~\ref{part:C} develops the geometry and obstructions for \(C\).
Part~\ref{part:census} treats the larger families, rank calculations
and ribbon searches; Section~\ref{sec:sr-defect-and-search} gives
the structural slice--ribbon methods and their limitations. Part~\ref{part:replay} gives the marked data,
proof details and instructions for checking the computations.
For readers looking for a particular census knot, the atlas in
Section~\ref{sec:knot-research-atlas} describes the identifier-based
navigation tables and accompanying electronic indices, distinguishing
current verdicts and proof locators from historical search entries.
The individual extra-cohort smooth-genus proof tables appear in
Section~\ref{sec:individual-extra-smooth-guide}.

\paragraph{Acknowledgments.}
The author is grateful to his advisor, Jacob Rasmussen, for his
careful guidance. He also thanks Nathan Dunfield for helpful
conversations about other knots considered in the census.

\paragraph{Use of generative AI and verification status.}
The author formulated the research questions, directed the
investigation and selected the knot families and obstruction
methods to pursue. The author proposed strategies for the
computational exploration and directions for continuing the
research, and set the criteria for distinguishing a proved
obstruction from a bounded nondetection. The author also identified
potential mathematical implications of intermediate results and
proposed connections between constructions, obstruction methods,
and broader conjectures, which guided subsequent investigations.

OpenAI's ChatGPT, including its computation-enabled
research environment, was used extensively to develop candidate
arguments, draft and revise the manuscript, locate references,
implement computations, and seek errors in proofs and code.
The associated research sessions used OpenAI's GPT-6.3 Astra,
while the separately provisioned verification environment used GPT-6.2 Astra.
Additional AI-assisted checks were performed,
including independent computational implementations where
applicable. Such checks are not substitutes for independent
expert mathematical review. The author has not
independently verified the entirety of the mathematical text or
computations. The proofs and replayable certificates are intended
to facilitate that verification; externally reported results and
unresolved cases are identified as such. The author takes
responsibility for the presentation and claims of the manuscript.

\part{The example \texorpdfstring{$C$}{C} and its multiples}\label{part:C}
\section{A marked genus-one witness}\label{sec:geometry}
\begin{proposition}[Finite geometric certificate]\label{prop:geo}
There is an embedded oriented once-punctured torus $F\subset S^3$ with boundary $\pd$ and an ordered integral basis $(a,b)$ of $H_1(F;\mathbb Z)$ in which the surface-framing function is
\begin{equation}\label{eq:q}
 q(xa+yb)=-2x^2-3xy.
\end{equation}
The two polygons $D_1,D_2$ in the accompanying certificate are essential simple closed curves on this very surface, with slopes $(0,1)$ and $(3,-2)$ respectively. Their recorded parallels are surface parallels and each framing is zero.
\end{proposition}
\begin{proof}[Proof (finite computations and their interpretation)]
Appendix~\ref{app:replay} describes the geometric supplement. The surface is specified by rational vertices and ordered triangles in $\mathbb R^3\subset S^3$.

\smallskip\noindent\textit{Intrinsic surface and ambient embedding.}
The mesh has 1,996 vertices, 5,709 edges and 3,712 triangles. Edge incidences are one or two, interior edges have opposite induced orientations, and the dual face adjacency is connected. Every vertex link is a circle (1,714 cases) or an interval (282 cases). The boundary is one directed cycle of length 282. Thus $\chi=-1$ and the intrinsic surface is an oriented punctured torus.

The vertices have distinct coordinates and each triangle is nondegenerate. Multiplication by 12 clears all vertex denominators and gives maximum absolute coordinate $14{,}592$. The closed coordinate boxes of 6,780,814 of the $\binom{3712}{2}=6{,}887{,}616$ unordered triangle pairs are disjoint. For the other 106,802 pairs the geometric supplement gives a short certificate per pair. For each ordered listing $T,U$ of such a pair it supplies $n\in\mathbb Z^3$ with
\[
 \min_{v\in \operatorname{Vert}(T)}n\cdot v
 \ \ge\
 \max_{w\in\operatorname{Vert}(U)}n\cdot w .
\]
The inequality is strict in 81,608 cases. In every equality case both extremal vertex sets coincide with the common vertices, a singleton for 19,767 pairs and an edge's two endpoints for 5,427 pairs. Any common point must lie in both extremal faces by affinity. The triangles therefore meet precisely in their common simplex, if any. This proves that the given realization of $F$ is embedded.

\smallskip\noindent\textit{Native boundary, including actual heights.}
In the native PD convention, ports are counterclockwise, port 0 is incoming under, and port 2 is outgoing under. Consecutive arc labels modulo 38 specify the overpass direction. Reconstruct the unique directed mesh boundary from incidence rather than a stored boundary summary. Compare its paths with all 38 oriented native arcs. In each actual boundary vertex, the rational $z$-coordinate equals the height suffix $+1$ or $-1$ (141 vertices of each kind). At each crossing $j$, let $C_j^+$ and $C_j^-$ denote its lifts at heights $+1$ and $-1$, respectively. These two vertices have the same planar coordinates and strict over/under order. The arc paths have the required signed endpoints and cover every directed boundary edge exactly once. Their first rays around each crossing have the prescribed cyclic port order. These are checks on the coordinates and incidence, not inferences from the names of vertices.

At 26 level-changing arcs a projected spoke runs from an interior arc vertex to a tip. The two lifts at different heights join vertically at the tip, forming a hairpin. The graph of projected native arcs and these spokes has 185 vertices and 204 segments. Exact tests of all 20,706 segment pairs give only their intended common endpoints. Along each doubled spoke, the two copies and the vertical tip span a piecewise-rectangular strip; its open interior misses the rest of the boundary by this projected graph test and the actual height check. Replacing the hairpin by the vertical segment at its base is an ambient isotopy of the boundary knot (the slide takes place in a small neighborhood of the strip). The strips have disjoint supports away from their own attachment arcs. Small local tilts of the resulting level transitions, away from the crossing neighborhoods, give the regular native projection without adding crossings. Thus $\partial F$ represents exactly $\pd$, with its signed over/under data.

\smallskip\noindent\textit{The marking.}
Use zero-based indices for faces and polygon vertices. The three oriented paths $P_0,P_1,P_2$ go from the barycenter of face $1182$ to that of face $2624$, alternating edge midpoints and face barycenters. The 973 distinct marked points are checked in the given coordinates. The paths cross $261,58,168$ edges respectively, visit no face twice on a single path, and have pairwise disjoint sets of intermediate faces. Put $a=[P_0-P_1]$ and $b=[P_0-P_2]$.

\smallskip\noindent\textit{Identifying the actual polygon.}
Write $p_i,p_i'$ for the core and parallel points of $D_2$ in the original coordinate arrays, with subscripts modulo 771. Each point is located by solving $p=(1-t)u+tv$ with $0<t<1$ on the mesh edges. Each pair lies on a unique common interior edge $e_i$, and $e_i,e_{i+1}$ are distinct sides of a unique face $T_i$. The two faces at $e_i$ are $T_{i-1}$ and $T_i$. Orient $e_i$ by the boundary of the face $T_i$ being entered, and denote its affine parametrization by $e_i(t)$. With $\delta=1/1000$, the equalities
\[
 p_i=e_i(r),\qquad p_i'=e_i(r-\delta)
\]
hold on the following six runs. A negative sign reverses the path. Each column lists the edges crossed along that path, in order.
\begin{center}\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
$i$ & $0$--$260$ & $261$--$318$ & $319$--$486$ & $487$--$544$ & $545$--$712$ & $713$--$770$\\
\midrule
Path & $P_0$ & $-P_1$ & $P_2$ & $-P_1$ & $P_2$ & $-P_1$\\
$r$ & $1/2$ & $2/3$ & $7/12$ & $1/2$ & $5/12$ & $1/3$\\
\bottomrule
\end{tabular*}
\end{center}
Conversely, taking the common edge of each successive pair of path faces, these formulas regenerate all $771+771$ coordinate triples in $\mathbb Q^3$, starting at index zero. The resulting core is also the ordered array used in Proposition~\ref{prop:fox}.

\smallskip\noindent\textit{An annulus in the same surface.}
If $s$ is the next entry parameter, the two chords in $T_i$ enter at $r,r-\delta$ and exit at $1-s,1-s+\delta$ in its boundary orientation. They bound a strictly convex quadrilateral together with the intervals $[p_i,p_i']$ and $[p_{i+1},p_{i+1}']$. In intermediate faces $s=r$. Thus different visits have opposite boundary orders on their two sides, with closed intervals separated on each repeated edge by at least $1/6-\delta$ in edge parameter. Their quadrilaterals are disjoint.

For the two end faces, identify the ordered vertices of each with $(0,0),(1,0),(0,1)$. In face $1182$ the three core chords run from
\[
 (0,1/3),\ (0,1/2),\ (0,2/3)
 \quad\text{to}\quad
 (5/12,0),\ (7/12,0),\ (1/2,1/2),
\]
respectively. In face $2624$ the same chords run in reverse. The end intervals of width $\delta$ preserve this noninterleaving order, so these three quadrilaterals are disjoint in each face as well. As a direct check, the 771 visits occupy 260 faces once, 167 twice and 59 three times. In each of the $167+3\cdot59=344$ pairs of quadrilaterals in a common face, one side line of one quadrilateral puts all vertices of the other strictly outside its supporting half-plane.

Across $e_i$ exactly the two consecutive quadrilaterals meet along $[p_i,p_i']$, with core and parallel ends matched separately. There are no other identifications, since the mesh is embedded, the intervals on a common edge are disjoint, and no mesh vertex is used. Triangulating the rectangles of this cyclic strip and mapping them affinely on each half gives an embedding of $S^1\times[0,1]$ into $\operatorname{int}F$. This also checks the last-to-first join. The boundary components are the recorded core and its surface parallel.

\smallskip\noindent\textit{The class and its sign.}
Move each $p_i$ to the midpoint of $e_i$ and replace its outgoing chord by the two segments through the barycenter of $T_i$. Linear interpolation after subdividing each chord at its midpoint gives a homotopy in $F$, since adjacent faces agree at their moving endpoints. This homotopy need not preserve embeddedness. The resulting oriented chain from the six runs gives
\[
 [D_2]=[P_0-3P_1+2P_2]=3a-2b.
\]
To verify the basis and the sign, take polygons $A$ along $P_0,-P_1$ at entry parameter $2/5$ and $B$ along $P_0,-P_2$ at $3/5$. They represent $a,b$ by the same homotopy. On each shared path compare parameters in a common direction, replacing $r$ by $1-r$ for a reversed traversal. Distinct parameters preclude intersections in intermediate faces. In face $1182$, $A$ points right at $y=3/5$ and $B$ up at $x=3/5$. In face $2624$, $A$ points left at $y=2/5$ and $B$ down at $x=2/5$. Against the six chords displayed above, the signed counts for $(A,B),(D_2,A),(D_2,B)$ are $(0,1,0)$ and $(1,1,3)$ respectively. Thus $a\cdot b=1$, so $a,b$ are an integral basis by unimodularity. The pair of intersection numbers $(2,3)=(-y,x)$ confirms $(x,y)=(3,-2)$. In particular $D_2$ is primitive and homologically essential.

\smallskip\noindent\textit{Framings.}
For $D_1$ the ordered arrays give $P_0,-P_2$ and a single visit in each of 429 faces. The same quadrilateral and midpoint arguments give an annular parallel and the class $b$. For the three parent polygons the same edge and face checks yield the indicated dual chains. The flow records the signed multiplicities along $P_0,P_1,P_2$ in that order. The first parent core meets the second parent's parallel once, positively in face $1182$ at segment parameters $499/500,500/501$. These representatives differ from $A,B$. For each row the signed mixed crossing sum is computed along both $(107,191,281)$ and $(43,-137,353)$, with larger height over and writhe given by the ordered over and under tangents in the oriented plane.

\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Route & Flow & Slope & Vertices & Framing \\
\midrule
$a$ & $(1,-1,0)$ & $(1,0)$ & 319 & $-2$ \\
$b$ & $(1,0,-1)$ & $(0,1)$ & 429 & $0$ \\
$b-a$ & $(0,1,-1)$ & $(-1,1)$ & 226 & $1$ \\
$D_1$ & $(1,0,-1)$ & $(0,1)$ & 429 & $0$ \\
$D_2$ & $(1,-3,2)$ & $(3,-2)$ & 771 & $0$ \\
\bottomrule
\end{tabular}
\end{center}
The framing is half the intercomponent signed crossing sum. Its values on $a,b,b-a$ determine $q$ by polarization. Indeed $q(b-a)=q(a)+q(b)-s$, where $s$ is the coefficient of $xy$, so $s=-3$. This proves \eqref{eq:q}. The independently computed framings for the two derivative routes agree with it. For $D_2$ the two projections have $129$ and $114$ mixed crossings of each sign, respectively. Both give zero, as does $q(3,-2)$. The geometric supplement provides \texttt{six\_runs.py}\hyperlink{dg-replay-L001}{\textsuperscript{\scriptsize\sffamily L001}} for the pointwise check and \texttt{verify.py}\hyperlink{dg-replay-L002}{\textsuperscript{\scriptsize\sffamily L002}} for the full calculation above. This proves the proposition.\end{proof}

\begin{lemma}[All candidate curves]\label{lem:slopes}
Up to unoriented isotopy on $F$, $D_1,D_2$ exhaust its homologically essential simple closed curves of framing zero. Moreover $\Delta_C(t)\unit 2t^2-5t+2$.
\end{lemma}
\begin{proof}
A nonzero homology class of a simple closed curve on a once-punctured torus is primitive, and its unoriented isotopy class is determined by its primitive slope up to sign. Solving $-x(2x+3y)=0$ with $\gcd(x,y)=1$ gives exactly $(0,1)$ and $(3,-2)$ up to simultaneous negation. Boundary-parallel curves have zero homology and do not qualify. The Seifert matrix convention of the replay, using $V-V^T$ for intersection, gives
\[
 V=\begin{pmatrix}-2&-1\\-2&0\end{pmatrix},\qquad
 \det(V-tV^T)=-2+5t-2t^2.
\]
The off-diagonal entries follow from their sum $-3$ and their difference $+1$. The determinant establishes the nonunit condition (it also agrees up to a unit with the native PD Fox computation). Neither the slope classification nor this calculation depends on a derivative knot name.\end{proof}

\section{Alexander polynomials of the actual derivatives}\label{sec:fox}
\begin{proposition}\label{prop:fox}
For the original polygons from Proposition~\ref{prop:geo},
\[
 \Delta_{D_1}(t)\unit p_1(t)=t^2-t+1,\qquad
 \Delta_{D_2}(t)\unit p_2(t)=t^4-2t^3+t^2-2t+1.
\]
\end{proposition}
\begin{proof}
The compact publication fixture uses the same ordered polygon arrays as the full witness: the actual 429 and 771 coordinates are compared as rational points, not merely as hashes or knot invariants. The associated route and parallel hashes are checked against the original records, with the same integral basis, slope and orientation. There is no cyclic shift or reversal between the arrays. In both cases the lead is original vertex zero, $(1395/2,247/2,-1)$.

Remove only redundant straight subdivisions (consecutive collinear segments with positive dot product), leaving 383 and 693 vertices. Project along $w=(11,17,-29)$ with plane coordinates $p\mapsto(p\cdot u,p\cdot v)$, where $u=(17,-11,0)$ and $v=w\times u=(-319,-493,-410)$. The frame $(u,v,w)$ is right-handed. At each transverse crossing larger $p\cdot w$ is over. The projection checker tests endpoint coincidences, collinear contacts, crossing parameters, repeated crossing locations and height inequalities by integer and rational arithmetic. This gives regular projections of 21 and 118 crossings and the exact based signed words supplied in Appendix~\ref{app:words}. These are new projections of the original tracks, not presumed reductions of a diagram of a knot with matching Alexander polynomial.

Label Wirtinger arcs by their underpass order and let $o,i,j$ denote the over, incoming-under and outgoing-under arcs at a crossing of writhe $\epsilon$. For $\epsilon=+1$ the abelianized Fox row, in those columns, is $(1-t,t,-1)$; for $\epsilon=-1$ it is $(t-1,1,-t)$. Coincident column contributions are added. In the negative case a Laurent unit has been used to clear $t^{-1}$. These rows follow by differentiating the Wirtinger relation $x_j=x_o^\epsilon x_i x_o^{-\epsilon}$ and abelianizing. Delete the first row/column or the last row/column. Unit pivots $\pm t^k$ permit exact elimination, retaining signs of row/column permutations. The computed cofactors are
\begin{center}
\begin{tabular}{@{}lccrr@{}}
\toprule
 & First minor & Last minor & First pivots & Core size \\
\midrule
$D_1$ & $t^9p_1$ & $t^{10}p_1$ & 19 & 1 \\
$D_2$ & $-t^{53}p_2$ & $-t^{54}p_2$ & 115 & 2 \\
\bottomrule
\end{tabular}
\end{center}
The projection/word fixtures reconstruct all crossing visits, writhes and directed PDs. The two minors in each case give the Alexander polynomial up to a Laurent unit. A second view $w'=(19,-13,31)$ in the retained full audit gives 37 and 108 crossings, with the same normalized polynomials. The composition from the surface route to the based word is essential: Alexander polynomial equality alone would not identify the derivative as a curve on $F$.\end{proof}

\section{A sign-free mean and the obstruction}
\begin{lemma}[One simple root pair]\label{lem:mean}
If the only unit-circle roots of a knot's Alexander polynomial are the simple pair $e^{\pm i\alpha}$, $0<\alpha<\pi$, then
\[
 |\rho_0(D)|=2(1-\alpha/\pi)>0.
\]
\end{lemma}
\begin{proof}
As $\theta\downarrow0$, $H_D(\theta)/\theta\to-i(W-W^T)$. This is a nonsingular Hermitian matrix with balanced inertia, because $W-W^T$ is a real nonsingular skew-symmetric matrix. The signature therefore vanishes near $\theta=0$. For $0<\theta<2\pi$,
\[
 H_D(\theta)=(1-e^{i\theta})(W-e^{-i\theta}W^T).
\]
The determinant has a simple zero at each of the two root angles and nowhere else in this open interval. At a simple determinant zero the Hermitian kernel has dimension one (otherwise the determinant would vanish to higher order), and its simple eigenvalue crosses zero with nonzero derivative. Thus the signature changes by exactly $2$ or $-2$. Between the root angles it is constant. The signatures at conjugate parameters coincide, so it is zero on both outer arcs and is a fixed $2$ or $-2$ on the central arc. Values at isolated singularities do not affect the integral. The normalized length of the central arc is $1-\alpha/\pi$.\end{proof}

Putting $z=t+t^{-1}$ in Proposition~\ref{prop:fox} yields the literal identities
\[
 t^{-1}p_1(t)=z-1,\qquad t^{-2}p_2(t)=z^2-2z-1.
\]
The first root is $z=1$. The second polynomial has roots $1-\sqrt2\in(-1,0)$ and $1+\sqrt2>2$. Each has exactly one simple root in $(-2,2)$, neither endpoint is a root, and the substitution is locally nonsingular at the corresponding unit-circle roots. Lemma~\ref{lem:mean} therefore gives
\begin{align*}
 |\rho_0(D_1)|&=\frac43,\\
 |\rho_0(D_2)|&=2-\frac2\pi\arccos\!\left(\frac{1-\sqrt2}{2}\right)
 \in(2/3,1).
\end{align*}
This nonvanishing is exact and requires neither numerical integration nor a choice of the sign of the jump.

\begin{proof}[Proof of the four-ball genus assertion of Theorem~\ref{thm:main}]
The primitive class \(b\) spans a metabolizer for the Seifert form, so \(C\) is algebraically slice. The argument uses Cochran--Orr--Teichner~\cite[Theorem~5.2]{COT}: a $(1.5)$-solvable knot with nonunit Alexander polynomial has, on a specified genus-one Seifert surface, an essential simple closed curve of zero self-linking and zero averaged Levine--Tristram signature. Their Proposition~5.1 identifies the abelian mean used here with the relevant von Neumann invariant. The surface and Alexander hypotheses are supplied by Proposition~\ref{prop:geo} and Lemma~\ref{lem:slopes}. Lemma~\ref{lem:slopes} exhausts the possible essential zero-framed slopes, while Proposition~\ref{prop:fox} and Lemma~\ref{lem:mean} give nonzero means for both. This contradicts the COT conclusion. Thus $[\pd]\notin\F_{1.5}$.

For the category implication, suppose $\pd$ bounded an ordinary locally flat slice disk $\mathcal D\subset B^4$. Its exterior $E$ is oriented, has boundary zero-surgery and integral homology of $S^1$, and the boundary inclusion induces the meridional $H_1$-isomorphism. Since $H^2(E;\mathbb Z/2)=0$, it is spin. Its $H_2(E;\mathbb Z)$ vanishes, so the rank-zero dual Lagrangians in \cite[Definition~2.1]{COT} satisfy the solution conditions, including a lift of the zero Lagrangian at the next level. This gives a $(1.5)$-solution. The argument does not require vanishing of derived-cover second homology, nor any Alexander-module or fundamental-group surjectivity of the disk. The contradiction proves $\topg(\pd)\ge1$.

On the other hand, the embedded PL surface of Proposition~\ref{prop:geo} can be smoothed in the three-sphere (with boundary representing the same knot), and its interior pushed into a boundary collar of the standard smooth four-ball. Thus $\smg(\pd)\le1$. Since $\topg\le\smg$, both genera are one. The public PD equality in Appendix~\ref{app:replay} proves the statement for $C$.\end{proof}

\smallskip\noindent\textit{Comparison with the Goeritz obstruction.}
Since $F$ is orientable, Livingston's framed Goeritz class~\cite{Livingston}
is represented in the ordered basis $(a,b)$ by
$V+V^T=\bigl(\begin{smallmatrix}-4&-3\\-3&0\end{smallmatrix}\bigr)$.
This form has determinant $-9$ and admits $\mathbb Q b$ as a Lagrangian.
Thus $\mathcal G(C)=0$ in $W(\mathbb Q)$ and $c_p(C)=1$ for every odd prime $p$,
so the Minkowski units give no obstruction to sliceness.
In contrast, both derivatives $D_1$ and $D_2$, representing $b$ and $3a-2b$,
have nonzero Haar averages of their Levine--Tristram signatures.
These two slopes exhaust the essential zero-framed slopes on the genus-one
surface $F$. Since $\Delta_C(t)\unit 2t^2-5t+2$ is a nonunit, the genus-one
criterion of Cochran--Orr--Teichner~\cite[Theorem~5.2]{COT} therefore
rules out $(1.5)$-solvability of $C$.

\paragraph{Scope of the finite certificate.}
The direct argument uses a particular marked embedded surface and does
not depend on the signs of the two means computed below. Both derivative
calculations use the same rational surface and tracks. Replaying a word
fixture is not an independent reconstruction of that surface or a
proof-assistant verification. The geometric predicates and the
application of the genus-one obstruction must both be checked; the
word fixture alone does not establish the hypotheses of the obstruction.
The separate connected-sum conclusions in this paper use additional
arguments. In particular, nontriviality of a single concordance class
does not by itself obstruct slicing its sum with a different knot.

\section{Signs of the derivative signatures}
\begin{corollary}\label{cor:signed}
In the signature convention in which the positive braid trefoil has signature $-2$,
\[
 \rho_0(D_1)=-\frac43,\qquad
 \rho_0(D_2)=-2+\frac2\pi\arccos\!\left(\frac{1-\sqrt2}{2}\right).
\]
\end{corollary}
\begin{proof}
For each fresh projection, build the two checkerboard matrices. The implemented reduced symmetric matrix $M$ has off-diagonal $+\sum\eta$ and the diagonal that gives zero row sums before deletion. With counterclockwise ports, corners 0,2 have incidence $+1$, and 1,3 have incidence $-1$ in the corresponding convention (corner $i$ lies between ports $i$ and $i+1$). Type II occurs when the incidence equals the oriented writhe. If $\mu$ is the sum of Type-II incidences, the Gordon--Litherland matrix is $G=-M$ and their Theorem~6~\cite{GL} gives $\sigma(-1)=-\sgn M-\mu$. Exact rational symmetric congruence gives the following inertias; $(n_+,n_-,n_0)$ denotes the positive, negative and zero counts.
\begin{center}
\begin{tabular}{@{}llcrr@{}}
\toprule
Curve & Shading & Inertia of $M$ & $\mu$ & $\sigma(-1)$ \\
\midrule
$D_1$ & 0 & $(6,6,0)$ & 2 & $-2$ \\
 & 1 & $(6,3,0)$ & $-1$ & $-2$ \\
$D_2$ & 0 & $(34,29,0)$ & $-3$ & $-2$ \\
 & 1 & $(28,27,0)$ & 1 & $-2$ \\
\bottomrule
\end{tabular}
\end{center}
The same signature is obtained in the second projection in the full audit; mirror controls negate it. Since $-1$ belongs to the central nonsingular arc, that arc has signature $-2$ for each derivative. Lemma~\ref{lem:mean} gives the formulas.\end{proof}

\section{A Casson--Gordon obstruction for every multiple}\label{sec:cg}
Write \(\Sigma_2(K)\) for the double cover branched along a knot \(K\), and write \(p\) for extension of constant Witt classes to the coefficient field of the Casson--Gordon invariant. The following proof uses \(D_1\) but not \(D_2\).

\begin{proposition}\label{prop:cg}
For both nontrivial order-three characters \(\chi\) on \(H_1(\Sigma_2(C))\), the Casson--Gordon invariant \(\tau(C,\chi)\) has the same nonzero real signature. In the normalization of Gilmer's formula used below this signature is \(-4\).
\end{proposition}
\begin{proof}
The presentation matrix for \(H_1(\Sigma_2(C))\) is
\[
 G=V+V^T=\begin{pmatrix}-4&-3\\-3&0\end{pmatrix}.
\]
Its determinant is \(-9\) and its entries have greatest common divisor \(1\), so its cokernel is cyclic of order \(9\). In the character coordinates of \cite[pp.~309, 316]{Gilmer}, the two nonzero order-three characters are represented by \(b/3\) and \(2b/3\) in \(\ker(G\otimes\mathbb Q/\mathbb Z)\). The curve \(D_1\) represents \(b\) and has self-linking zero. The ordinary knot signature \(\sigma_C(-1)\) is zero by the inertia of \(G\). Gilmer's formula \cite[Theorem~3.5]{Gilmer} therefore reduces to
\[
 \tau(C,sb/3)=p\!\left(2\sigma_{D_1}(e^{2\pi is/3})\right),
 \qquad s=1,2,
\]
where the constant on the right denotes its integer signature class. Both angles lie on the central nonsingular arc of \(D_1\), whose signature is \(-2\) by Corollary~\ref{cor:signed}.
\end{proof}

If \(nC\), with \(n>0\), were locally flat slice, the Casson--Gordon sliceness theorem \cite[Theorem~16]{GilmerLivingston} would provide a metabolizer \(M\) for the linking form on \(H_1(\Sigma_2(nC))\cong(\mathbb Z/9)^n\). Every prime-power-order character vanishing on \(M\) would have \(\tau=0\). The quotient by \(M\) has order \(3^n\), so it admits a nonzero homomorphism to \(\mathbb Z/3\). Pull it back and split it into characters on the \(n\) summands. Each component is trivial or has order \(3\), and at least one is nontrivial. By additivity of the Casson--Gordon signature under connected sum and its vanishing on the trivial character \cite[Section~3.1]{LivingstonOrder}, its value is \(-4k\), with \(k>0\) the number of nontrivial components. This contradiction proves infinite order in topological concordance, and hence also in smooth concordance.

\section{The topological four-ball genera of \texorpdfstring{\(3C\) and \(4C\)}{3C and 4C}}\label{sec:multiple-genera}

\begin{proposition}\label{prop:multiple-genera}
The knots \(3C\) and \(4C\) both have topological four-ball genus \(2\).
\end{proposition}

\begin{proof}
For the upper bounds, use the boundary connected sums of the marked surfaces of Section~\ref{sec:geometry}, with matrices \(V^{\oplus m}\). For \(m=3\), the ordered pair \(a_1+a_2+a_3-b_1-b_2,\ a_1\) gives the restricted matrix
\[
 V_3'=\begin{pmatrix}0&0\\-1&-2\end{pmatrix}.
\]
For \(m=4\), take the following four vectors, listing their \(a\)- and \(b\)-coefficients separately:
\[
\begin{array}{c|rrrr|rrrr}
 &a_1&a_2&a_3&a_4&b_1&b_2&b_3&b_4\\\hline
 x_1&1&1&1&0&-2&-1&1&1\\
 x_2&1&-1&0&1&1&1&-2&-2\\
 y_1&1&-5&0&0&0&0&2&-4\\
 y_2&1&-4&0&0&0&0&2&-4
\end{array}
 \qquad
 V_4'=\begin{pmatrix}
 0&0&0&0\\0&0&0&0\\1&0&-52&-42\\0&1&-42&-34
 \end{pmatrix}.
\]
The determinants of \(tV_m'-(V_m')^T\) are \(t\) and \(t^2\), respectively. In particular, the intersection forms on the displayed subgroups are unimodular, so these subgroups are integral direct summands. By Feller--Lewark~\cite[Proposition~9 and Theorem~1]{FellerLewark}, each Alexander-trivial subgroup is realized by a subsurface whose boundary has Alexander polynomial one. Replacing that subsurface with a locally flat disk leaves genus \(3-1=4-2=2\).

For the lower bounds, suppose \(mC\) bounds a locally flat genus-one surface \(F\) in \(B^4\). This also covers the case of a slice disk, since one can add a trivial tube. Put \(W=\Sigma_2(B^4,F)\) and \(H=H_1(\partial W)=(\mathbb Z/9)^m\). Write its linking form as \(\lambda=(u/9)I_m\) for some unit \(u\) modulo \(9\), choosing identical generators in all summands. Set \(M=\partial(\operatorname{Tor}H_2(W,\partial W))\). The subquotient form theorem gives that \(M\) is isotropic, that the characters extending to \(H_1(W)\) are exactly \(\lambda(x,-)\) for \(x\in M\), and that \(M^\perp/M\) carries the negative of the discriminant form of the integral intersection matrix \(Q_W\) (Lee~\cite[Lemmas~3.1 and~3.3]{LeeSplitting}, using \(M^\perp=\ker(H\to H_1(W))\) and divisibility of \(\mathbb Q/\mathbb Z\) for extension). Here \(Q_W\) has rank two and signature \(\sigma_{mC}(-1)=0\). For the signature identity, join \(F\) to the pushed-in orientable Seifert surface in the opposite four-ball. The resulting orientable branch surface in \(S^4\) has self-intersection zero, so its double branched cover has signature zero by~\cite[Theorem~1]{GKS}. Novikov additivity then compares the signature of \(W\) with that of the Seifert-surface cover.

For a prime-power-order character extending to \(W\), the locally flat estimate \eqref{eq:lf-extendible} in Appendix~\ref{app:topological} gives
\[
     |\sigma_1\tau(mC,\chi)+\sigma_{mC}(-1)|\le 4.
\]
The handlebody filling in that appendix uses only the extension and the collared surface exterior. A \(3\)-primary boundary character that extends admits a \(3\)-primary extension by projection to the \(3\)-primary component.

Identify the elements of \(H\) killed by \(3\) with \(\mathbb F_3^m\) via \(v\mapsto 3v\). For \(3v\in M\), Proposition~\ref{prop:cg} and additivity give
\[
    |\sigma_1\tau(mC,\lambda(3v,-))|
      =4\,|\{i:v_i\ne0\}|.
\]
Indeed, the known summand is a constant Witt class, so its signature at \(1\) has the stated value. Thus every element of the vector space \(M[3]\) has support of size at most one. It is either zero or lies on a single coordinate axis: the sum of two vectors on different axes would have support two. If \(M[3]=0\) then \(M=0\) and \(M^\perp/M=H\), which cannot be presented by a rank-two matrix. Otherwise \(M[3]=\langle3e_i\rangle\). There is no order-nine element \(z\in M\), since \(3z\in\langle3e_i\rangle\setminus\{0\}\) forces \(z\bmod 3\) to be supported at \(i\), contradicting the isotropy equation \(u\sum_j z_j^2=0\bmod 9\) already modulo \(3\).

It follows that \(M=\langle3e_i\rangle\). The subquotient discards exactly the \(i\)-th summand, with form \((u/9)I_{m-1}\) on \((\mathbb Z/9)^{m-1}\). If \(m=4\) it needs three generators, a contradiction. If \(m=3\), any rank-two presentation \(Q_W\) of this group has Smith invariants \(9,9\), so \(Q_W=9Q_0\). Since \(Q_0\) is unimodular of signature zero, \(\det Q_0=-1\). The negative discriminant form has matrix \(-Q_0^{-1}/9\). Applying the numerator map \(t/9+\mathbb Z\mapsto t\bmod3\) entrywise, as in Section~\ref{app:dg25-disc}, gives determinant \(-1\) modulo squares, whereas that of \(u I_2\) is \(1\) modulo squares. These square classes are distinct in \(\mathbb F_3\), again a contradiction.
\end{proof}

\section{Stable four-ball genus and the order-nine characters}\label{sec:stable}

\begin{theorem}\label{thm:stable}
For every \(n\geq1\), \(\topg(nC)\geq\lceil 3n/10\rceil\). In particular,
\[
 \frac3{10}\leq\lim_{n\to\infty}\frac{\topg(nC)}n\leq\frac12.
\]
\end{theorem}
\begin{proof}
Let \(F\) be a locally flat genus-\(g\) surface for \(nC\), and use \(W,H,M,Q_W\) as in the preceding proof. The rank of \(Q_W\) is \(2g\), and \(M^\perp/M\) has exponent dividing nine. Write
\(M\cong(\mathbb Z/9)^a\oplus(\mathbb Z/3)^b\), so \(|M|=3^{2a+b}\).
By nonsingularity of the boundary pairing,
\[
 3^{2n-2(2a+b)}=|M^\perp/M|\leq9^{2g},
 \qquad 2a+b\geq n-2g .
\]
This uses the actual subquotient of the boundary pairing, not an orthogonal splitting of that pairing. For other applications of Casson--Gordon signatures to stable genus, see Livingston~\cite{LivingstonStable} and Iltgen~\cite{Iltgen}.

Identify \(H[3]\) with \(\mathbb F_3^n\) by \(v\mapsto3v\) and let \(E\) and \(U\) denote the subspaces corresponding to \(M[3]\) and \(3M\). Their dimensions are \(d=a+b\) and \(a\), respectively. Let \(S\) be the union of the coordinate supports of \(E\), and put \(s=|S|\). The isotropy of \(M\) implies \(U\perp E\) for the standard dot product over \(\mathbb F_3\): pair a lift \(z\in M\) of a vector \(3z\in 3M\) with \(3v\in M[3]\), then cancel the common unit in the linking form. On the coordinates \(S\) the ambient dot product is nonsingular, so \(s\geq a+d\).

For \(v\in E\), the extendible-character estimate used above (with \(4g\) on its right side) gives \(4\operatorname{wt}(v)\leq4g\). Choose \(d\) information coordinates on \(E\), meaning that projection to them is an isomorphism. Assign the values \(1,-1\) independently and uniformly on those coordinates. Every other active coordinate is a nonzero linear function of the information coordinates. Holding all but one variable with nonzero coefficient fixed, the function can vanish for at most one of the two possible signs. Thus some vector has weight at least \(d+(s-d)/2\). This applies also to \(E=0\), with \(s=d=0\). It follows that
\[
 g\ge\frac{s+d}{2}\ge\frac{a+2d}{2}
 \ge\frac34(a+d)\ge\frac34(n-2g),
\]
where \(d\geq a\). This gives the asserted integral lower bound. Subadditivity gives the existence of the stable limit, and \(\topg(4C)=2\) gives its upper bound.
\end{proof}

\begin{proposition}\label{prop:nine}
For a generator \(\chi_9\) of \(H^1(\Sigma_2(C);\mathbb Q/\mathbb Z)\) in the character coordinates of Proposition~\ref{prop:cg}, the signatures of \(\tau(C,j\chi_9)\) for \(j=1,2,4\) are respectively \(4/9,-20/9,-8/9\). The same values hold for \(-j\). The linking-form subquotient and the extendible-character signature inequality alone, even with the full order-nine table, do not give a stable lower bound greater than \(3/10\).
\end{proposition}
\begin{proof}
Let \(x=3a-b\). Then \(Gx=(-9,-9)^T\) and \(q(x)=-9\). Consequently \(x/9\) represents a generator \(\chi_9\). The primitive curve \(D_9\) representing \(x\) is not the derivative \(D_2\).

On the mesh of Proposition~\ref{prop:geo}, use the successive directed runs
\[
 (P_0,-P_1,P_0,-P_1,P_2,-P_1),
 \qquad
 (r_i)=\left(\tfrac25,\tfrac12,\tfrac35,\tfrac23,\tfrac12,\tfrac13\right),
\]
with the entry parameter measured in the next face's boundary orientation as before. Join successive edge points by straight chords; use \(r_i-1/1000\) for the parallel. The cyclic strip has 864 quadrilaterals, with 437 pairs in a common face. Checking strict convexity, disjoint edge intervals and side-line separation of those pairs gives an embedded annulus, including the cyclic join, by the argument of Proposition~\ref{prop:geo}. The dual chain is \(2P_0-3P_1+P_2\), and the signed intersections with \(a,b\) are \((1,3)\). The supplement replays the strip and computes the signed projections in the two directions already used for \(D_1,D_2\). The projections have 146 and 88 crossings; each gives ordinary signature \(+4\) and Alexander polynomial, up to units,
\[
 P(t)=t^6-3t^5+2t^4-t^3+2t^2-3t+1 .
\]

For \(t=e^{i\theta}\), put \(X=2\cos\theta\). Then \(t^{-3}P(t)=f(X)=X^3-3X^2-X+5\).
The three simple real roots of \(f\) are isolated in \((-18/10,-1)\), \((1533/1000,2)\) and \((2,3)\), by opposite signs and degree. Thus there are exactly two simple unit-circle roots on the upper open semicircle. The Hermitian Seifert form starts with signature zero near \(t=1\) and ends with signature \(+4\) at \(t=-1\). Each simple root can change the signature by only \(2\) in absolute value, so both jumps are \(+2\). For angles \(2\pi/9,4\pi/9,8\pi/9\) the corresponding values of \(X\) are the roots of \(X^3-3X+1\) isolated respectively in \((1532/1000,1533/1000)\), \((3/10,4/10)\) and \((-19/10,-18/10)\). At the middle interval \(f\) is positive; at the last it is negative and lies below the smaller root of \(f\) (which is greater than \(-18/10\)). The signatures of \(D_9\) at these three angles are therefore \(2,2,4\). Gilmer's formula~\cite[Theorem~3.5]{Gilmer} gives
\[
 \sigma_1\tau(C,j\chi_9)
 =2\sigma_{D_9}(e^{2\pi i j/9})-\frac{4j(9-j)}9.
\]
The formula in fact gives constant Witt classes. Characters of order three are treated in Proposition~\ref{prop:cg}.

Here is a formal family satisfying the stated necessary conditions at the lower-bound rate. For \(n=20k\), split the first \(8k\) coordinates of \(H\) into \(2k\) blocks of size four. In each block choose
\[
 L=\langle (1,0,2,2),(0,1,2,-2)\rangle\subset(\mathbb Z/9)^4 ,
 \qquad M=L^{\oplus2k}\oplus0.
\]
The two generators each square to zero modulo nine and pair to zero. The first two coordinates show \(|L|=9^2\), hence \(L=L^\perp\) on its block. Thus the complementary form is \((u/9)I_{12k}\). It is the negative discriminant of \(Q=9\mathbb H^{\oplus6k}\), with \(\mathbb H=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\): over \(\mathbb Z/9\) each hyperbolic plane is congruent to \(\langle u,-u\rangle\), and pairs of negative entries change to positive entries using the invertible matrix \(\left(\begin{smallmatrix}2&2\\2&-2\end{smallmatrix}\right)\), whose transpose times itself is \(-I\) modulo nine. The matrix \(Q\) is even and has signature zero and rank \(12k\).

The reduction of \(L\) modulo three is the ternary code in which each nonzero vector has weight three: for \((r,s)\ne(0,0)\), exactly one of \(r,s,2(r+s),2(r-s)\) vanishes. Hence an order-three character supported on the block contributes at most \(12\) in absolute value. An order-nine element has exactly three unit coordinates and at most one nonzero multiple of three; by the table its contribution has absolute value at most \(3(20/9)+4<12\). This applies to characters specified by the linking pairing, since multiplication by its unit preserves the orders of the coordinates. Thus every element of \(M\) passes the \(4g\) estimate at \(g=6k\), with \(4g=24k\). This constructs algebraic data only, not a bounding surface. It shows why the order-nine signatures in this cover do not improve the stable bound via these conditions.
\end{proof}

\section{Sharper lower bounds for finite sums}\label{sec:cyclic}
Write \(g_{\mathbb Z}(K)\) for the minimum genus of a locally flat surface in
\(B^4\) bounded by \(K\) whose exterior has fundamental group \(\mathbb Z\).
For knots this equals the algebraic genus \(g_{\rm alg}\) by Feller--Lewark
\cite[Corollary~1.5]{FLCyclic}. Only the cyclic-exterior calculations used
for ordinary four-ball or doubly slice genera are proved here. Exact
iteration formulas and their separate lower-bound arguments are
developed in the companion manuscript.

\begin{lemma}\label{lem:rank-discriminant}
Suppose a nonsingular integral symmetric matrix \(Q\) of size \(r\) has
signature zero and presents, up to overall sign, the linking form
\((u/9)I_N\) on \((\mathbb Z/9)^N\), with \(u\) a unit.
Then \(r\ge N\). If \(r=N\), then \(N\equiv0\pmod 4\).
\end{lemma}
\begin{proof}
Reduction of the cokernel modulo three gives \(r\ge N\). In the equality
case all Smith factors are \(9\), so \(Q=9B\), where \(B\) is integral
unimodular. Since the signature is zero, \(N\) is even and
\(\det B=(-1)^{N/2}\). In the coordinates given by this presentation
the numerator of the discriminant pairing is \(\pm B^{-1}\) modulo
nine. Modulo three its determinant must have the square class of
\(u^N\). This is a square, whereas \((-1)^{N/2}\) is a nonsquare in
\(\mathbb F_3\) if \(N/2\) is odd. The overall sign is immaterial in
even dimension.
\end{proof}

\begin{corollary}\label{cor:finiteimprove}
If \(n\equiv3,10,16\pmod{20}\), then
\[
  g_4^{\mathrm{top}}(nC)\ \ge\ \left\lceil\frac{3n}{10}\right\rceil+1.
\]
\end{corollary}
\begin{proof}
Set \(g=\lceil3n/10\rceil\) and suppose that a surface of genus \(g\)
exists. With the notation of Theorem~\ref{thm:stable}, put \(m=n-2g\).
The proof of that theorem gives
\[
 s\ge a+d\ge m,\qquad d\ge\lceil m/2\rceil,\qquad s+d\le2g.
\]
For \(n=20j+3\) and \(n=20j+10\), the values of \(m\) are \(8j+1\)
and \(8j+4\), respectively; then \(2g=m+\lceil m/2\rceil\), so \(s=m\).
For \(n=20j+16\) one has \(g=6j+5\), \(m=8j+6\). If \(s>m\),
the inequalities force \(s=m+1\), \(d=4j+3\), and \(a=d\).
Then \(E=U\) is self-orthogonal, so all its Hamming weights are
multiples of three. The information-coordinate estimate from
Theorem~\ref{thm:stable} gives a word of weight at least
\((s+d)/2=6j+5\), but the maximum weight allowed by the signature
bound is \(6j+5\), not a multiple of three. Thus \(s=m\) in all
three cases.

Split \(H=A_S\oplus B_{S^c}\) into the coordinates on and off \(S\).
Every off-support coordinate of an element of \(M\) is divisible
by three. Projection onto \(A_S\) is injective: an element with
zero projection is killed by three and therefore is supported on \(S\).
Its image \(L\) is isotropic (the off-support pairing vanishes) and
has order at least \(3^m=3^s=\sqrt{|A_S|}\), so \(L=L^\perp\)
in \(A_S\). Write \(M\) as the graph of \(f:L\to3B_{S^c}\).
Since \(M[3]\) is supported on \(S\), \(f\) kills \(L[3]=L\cap3A_S\).
For \(b\in B_{S^c}\) choose \(h(b)\in3A_S\) such that
\[
 \lambda(h(b),\ell)=-\lambda(b,f(\ell))\quad(\ell\in L).
\]
This choice can be made linear in \(b\bmod3\): the right side factors
through the reduction of \(L\) in \(A_S/3A_S\), and the pairing with
\(3A_S\) is perfect on \(A_S/3A_S\).
Then \(b\mapsto [(h(b),b)]\) is an isometry onto \(M^\perp/M\).
Indeed it preserves the form since \(3A_S\) pairs trivially with
itself, is injective by nonsingularity on \(B_{S^c}\), and the two
groups have the same order. In particular the resulting discriminant
is \((u/9) I_{2g}\). Since \(g\) is odd in all three cases,
the rank-\(2g\) signature-zero form \(Q_W\) now contradicts
Lemma~\ref{lem:rank-discriminant}.
\end{proof}

\begin{proposition}\label{prop:twoc}
If \(2C\) bounds a locally flat genus-one surface \(F\), then, in the
two connected-sum coordinates on the double branched cover,
the subgroup \(M\) is one of \(\langle(3,0)\rangle\) and
\(\langle(0,3)\rangle\). Thus the inclusion into the cover \(W\) of
\((B^4,F)\) has image of order three on \(H_1\), nonzero on exactly
one of the two summands. These possibilities satisfy the double-cover
linking-form and extendible-character signature conditions used here.
\end{proposition}
\begin{proof}
No element of order nine in \((\mathbb Z/9)^2\) is isotropic:
the sum of the two squares of its coordinates is \(1\) or \(2\)
modulo three. Thus \(M\subset H[3]\). By the order-three signature
estimate every element of \(M\) has support at most one. A subspace
with that property is zero or contained in one coordinate line.
If \(M=0\), the rank-two signature-zero form of \(W\) would present
the whole two-coordinate linking form, contrary to
Lemma~\ref{lem:rank-discriminant}. The two coordinate lines are
therefore the only remaining cases. The annihilator of the
kernel of inclusion is exactly the group of extendible characters,
because \(\mathbb Q/\mathbb Z\) is injective. Hence that image has
order three and the claimed support.

To see compatibility, choose \(M=\langle(3,0)\rangle\).
The subquotient is the single remaining boundary linking form.
It is presented, with the boundary sign in the same convention, by
the genus-one pushed-in Seifert-surface form for \(C\), of signature
zero. The only nontrivial boundary characters extending in this
algebraic model have order three, and both saturate the signature
bound \(4g=4\). No order-nine boundary character extends in this
model. This does not construct \(F\), and
\(g_4^{\mathrm{top}}(2C)\) remains either one or two.
\end{proof}

\section{Alexander divisibility and concordance genus}\label{sec:div}
The argument uses the metabelian obstruction underlying polynomial splitting, but work inside one reciprocal primary block, where the connected-sum factors need not have coprime Alexander polynomials. Set \(D(t)=(2t-1)(t-2)\), \(\Lambda=\mathbb Q[t,t^{-1}]\), \(f_1=2t-1\) and \(f_2=t-2\). Up to a unit, \(f_1\) and \(f_2\) are interchanged by the involution \(t\mapsto t^{-1}\). Let \(M_K\) be zero-surgery on \(K\), \(A_K=H_1(M_K;\Lambda)\), and \(\mathcal B_K\) its rational Blanchfield form. For \(x\in A_K\), use the metabelian representation \(\phi_x\) of \cite[Definition~2.3]{KimKim}; it records the Blanchfield pairing with \(x\) on the commutator subgroup and the usual abelianization on the meridian. Put
\[
 R_K(x)=\rho(M_K,\phi_x)-\rho(M_K,\phi_0).
\]
Here \(\phi_0\) is abelianization, not the trivial representation.

\begin{lemma}\label{lem:split}
For a connected sum and its orthogonal Alexander-module decomposition,
\[
 R_{\#_i K_i}((x_i))=\sum_i R_{K_i}(x_i).
\]
If \(K\) is \((1.5)\)-solvable, \(A_K\) has a self-annihilating submodule \(P\) with \(R_K(x)=0\) for every \(x\in P\).
\end{lemma}
\begin{proof}
For the first assertion, use the zero-surgery connected-sum cobordism in the proof of \cite[Theorem~3.1]{KimKim}. The longitudes have trivial images and the meridians have the same image; the cobordism representation restricts to the summand representations because the Blanchfield splitting is orthogonal. Both signatures of this cobordism vanish. Applying the signature-defect formula to \(x\) and to \(0\) gives the assertion. This argument does not use coprimeness of the summands' Alexander polynomials. For the second assertion, take the kernel of the Alexander-module map into a \((1.5)\)-solution. By \cite[Theorems~2.2 and~2.4]{KimKim} it is self-annihilating and every \(\phi_x\) with \(x\) in that kernel extends with vanishing rho invariant, including \(x=0\).
\end{proof}

\begin{lemma}\label{lem:primaryC}
The two primary lines in \(A_C\) are self-annihilating. For any nonzero \(x\) on either line, \(R_C(x)\) is constant on that line minus zero and nonzero.
\end{lemma}
\begin{proof}
Use row relations \(tV-V^T\) with the basis of the cut-open exterior dual by linking to the basis of \(F\). The positive push-off of a class with coordinate column \(v\) has row \(v^TV\), with relation \(t v^TV=v^TV^T\). The rows for \(D_1,D_2\) are respectively \((-2,0)\) and \((-2,-3)\); they are nonzero independent constant rows. Since \(V\) is invertible, constants identify with the underlying rational vector space of this Alexander module. The action of \(t\) on these rows has eigenvalues \(1/2,2\), respectively. Thus the two derivative knots represent the \(f_1\)- and \(f_2\)-primary lines. Using the opposite meridional convention interchanges the two primary names, without affecting the argument. Each line pairs trivially with itself by reciprocity and is its own annihilator by nonsingularity.

For nonzero \(x\) on such a line \(P_i\), the kernel of the functional \(\mathcal B_C(x,-)\) is exactly \(P_i\). Consequently \(\phi_x\) and the canonical metabelian quotient representation for \(P_i\) have the same kernel on \(\pi_1(M_C)\), and their rho invariants agree by invariance under inclusion of coefficient groups \cite[Section~2]{CHL}. The latter is the first-order signature for \(P_i\). By \cite[Corollary~5.8]{CHL} it equals \(\rho_0(D_i)\): the derivative is a knot, hence has maximal Alexander nullity for its nontrivial meridional map to \(\mathbb Z\). Finally \(\rho(M_C,\phi_0)=\rho_0(C)=0\), since \(D(t)\) has no unit-circle roots and the signature vanishes near \(1\). Lemma~\ref{lem:mean} gives the required nonvanishing on each line.
\end{proof}

\begin{proof}[Proof of the Alexander-divisibility assertion of Theorem~\ref{thm:main}]
Let \(n>0\), and suppose \(K=nC\#(-L)\) is \((1.5)\)-solvable. The multiplicities of \(f_1,f_2\) in \(\Delta_L\) are equal by reciprocity; denote them by \(r\). Separate the paired \(f_1,f_2\)-primary block \(B\) in \(A_K\). This block is orthogonal to the other primaries: if \(f^a\) annihilates one argument and \(g^b\) the other, the pairing is annihilated by both \(f^a\) and \(\overline g^b\), up to interchanging the arguments. If these are relatively prime the pairing vanishes. In particular the restriction to \(B\) is nonsingular. By the Chinese remainder theorem the primary projections are polynomial in \(t\), so they preserve the submodule \(P\) of Lemma~\ref{lem:split}. Thus \(P\cap B\) is self-annihilating for the restriction to \(B\).

The block \(B\) has rational dimension \(2(n+r)\), with \((P\cap B)\) of dimension \(n+r\). Indeed a nonsingular pairing identifies the quotient by the annihilator with the dual of the submodule (using the divisible target \(\mathbb Q(t)/\Lambda\)); this dual has the same finite rational dimension. The projection of \(P\cap B\) to the paired block for \(-L\) has target of dimension \(2r\). If \(r<n\), its kernel is nonzero, and the kernel is a submodule. Project an element of the kernel to just one primary to obtain a nonzero \(x\) on that primary supported entirely in the \(n\) copies of \(A_C\). Every nonzero component of \(x\) gives the same nonzero value of \(R_C\) by Lemma~\ref{lem:primaryC}, and zero components contribute nothing. This contradicts Lemma~\ref{lem:split}. Hence \(r\ge n\). Gauss's lemma, since \(D\) is primitive, gives \(D^n\mid\Delta_L\) in \(\mathbb Z[t,t^{-1}]\), up to Laurent units.
\end{proof}

If \(L\) is topologically concordant to \(nC\), the difference is locally flat slice and therefore \((1.5)\)-solvable. Divisibility gives Seifert genus at least \(n\), since the Alexander breadth is at least \(2n\). The genus-\(n\) Seifert surface of \(nC\) realizes this bound, even for smooth concordance. Evaluating the divisibility at \(-1\) gives a determinant divisible by \(9^n\), attained by \(nC\). Finally, the leading coefficient of any such Alexander polynomial is divisible by \(2^n\), whereas that of a fibered knot is a unit. The same conclusions for negative multiples follow by taking concordance inverses (with \(n\) replaced by \(|n|\)). Taking \(L\) to be the unknot shows that no nonzero multiple of \(C\) lies in \(\mathcal F_{1.5}\). This conclusion is stronger than infinite order in the concordance group alone. As another consequence, \(L\#(\pm C)\) is not \((1.5)\)-solvable whenever \(\Delta_L\) is rationally coprime to \(D(t)\).

\paragraph{Scope.} The divisibility result on multiples concerns concordance genus, the minimum \emph{Seifert} genus among concordant knots. In particular, the topological concordance genera of \(3C\) and \(4C\) are \(3\) and \(4\), strictly greater than their topological four-ball genera computed in Proposition~\ref{prop:multiple-genera}. The smooth four-ball genera of these multiples remain undetermined here. Proposition~\ref{prop:nine} concerns the strength of the stated signature test, not the exact stable genus. The finite computations certify a particular geometric witness and its derivatives; the topological implications use the stated theorems.

\part{Extending the tests to the census}\label{part:census}
\section{Six further genus-one knots}\label{sec:cohort}
The same two obstructions apply to six more genus-one knots. Throughout this
section \(n\) is a positive integer, \(nK\) denotes the connected sum of \(n\)
copies of \(K\), and \(\gamma(K)=\lim_{n\to\infty}\topg(nK)/n\). This limit
exists by subadditivity. The lists below are indexed by the literal names in
the Dunfield--Gong data~\cite{DG}; they are not lists of all knots
with the stated Alexander polynomials.

\newpage
\begin{theorem}\label{thm:cohort}
Set
\begin{align*}
 \mathcal K_3&=\{C,\texttt{18nh\_00000707},\texttt{K15n115646},
                     \texttt{19ns\_018}\},\\
 \mathcal K_5&=\{\texttt{18nh\_00001632},\texttt{16n800378},
                     \texttt{19ns\_006}\}.
\end{align*}
For every \(K\) in these lists the following statements hold.
\begin{enumerate}
\item \(K\) has infinite order in topological concordance (hence also in
smooth concordance), and \(\topg(K)=\smg(K)=1\).
\item If \(nK\#(-L)\) is \((1.5)\)-solvable, then
\(\Delta_K^n\) divides \(\Delta_L\) in \(\mathbb Z[t,t^{-1}]\).
Consequently \(g_c^{\mathrm{top}}(nK)=g_c^{\mathrm{sm}}(nK)=n\), where
\(g_c\) minimizes Seifert genus over the indicated concordance class.
The class of \(K\) has infinite order modulo \((1.5)\)-solvable knots.
Any knot \(L\) concordant to \(nK\), even topologically, has determinant
divisible by \(p^{2n}\) for \(K\in\mathcal K_p\) and is not fibered.
\item For \(K\in\mathcal K_3\), \(\topg(nK)\ge\lceil 3n/10\rceil\)
and \(3/10\le\gamma(K)\le1/2\). For \(K\in\mathcal K_5\),
\[
 \topg(nK)\ge\lfloor 15n/46\rfloor+1,\qquad
 15/46\le\gamma(K)\le1/2 .
\]
In fact \(46\topg(nK)\ge15n+2\) for \(K\in\mathcal K_5\) and \(n\ne3\).
In both lists \(\topg(4K)=2\). In \(\mathcal K_3\),
\(\topg(3K)=2\), with the lower bound increased by one for
\(n\equiv3,10,16\bmod20\). A genus-one surface for \(2K\) in this list,
if it exists, has noncyclic exterior group. In \(\mathcal K_5\),
\(\topg(2K)=1\).
\item For the six knots other than \(C\), \(\smg(nK)=n\).
\end{enumerate}
These assertions concern multiples of an individual class. A joint
independence result is given in Corollary~\ref{cor:five-independent}.
\end{theorem}

\subsection{Marked surfaces and derivative data}\label{sec:seven-data}
Table~\ref{tab:seven-data} gives the actual surface bases used for the six
additional knots. The pairs of slopes refer to separate embedded curves
on the indicated surface; disjointness of the two curves on a surface
is neither assumed nor needed. Overall mirror and transpose conventions
for the computed matrices do not affect any absolute values in the table.
For each fixed knot the sign of the Casson--Gordon signature must be
consistent across its nonzero characters; no comparison of signs across
different knots is used.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lcccl@{}}
\toprule
Census name & \(p\) & Seifert matrix & Derivative slopes & \( (|\rho_0(D_1)|,|\rho_0(D_2)|) \)\\
\midrule
\texttt{18nh\_00000707} & 3 & \(\left(\begin{smallmatrix}-2&1\\0&1\end{smallmatrix}\right)\)
 & \((1,-2),(1,1)\) & \((h,h)\)\\
\texttt{18nh\_00001632} & 5 & \(\left(\begin{smallmatrix}-3&-3\\-4&-2\end{smallmatrix}\right)\)
 & \((1,-3),(2,-1)\) & \((h',h)\)\\
\texttt{K15n115646} & 3 & \(\left(\begin{smallmatrix}-2&3\\2&-2\end{smallmatrix}\right)\)
 & \((1,2),(2,1)\) & \((4/3,4/3)\)\\
\texttt{16n800378} & 5 & \(\left(\begin{smallmatrix}-3&1\\0&2\end{smallmatrix}\right)\)
 & \((1,1),(2,-3)\) & \((4/3,4/3)\)\\
\texttt{19ns\_006} & 5 & \(\left(\begin{smallmatrix}2&0\\-1&-3\end{smallmatrix}\right)\)
 & \((1,-1),(3,2)\) & \((4/3,4/3)\)\\
\texttt{19ns\_018} & 3 & \(\left(\begin{smallmatrix}2&1\\0&-1\end{smallmatrix}\right)\)
 & \((1,-1),(1,2)\) & \((4/3,4/3)\)\\
\bottomrule
\end{tabular}
\caption{The additional six marked surfaces. Here
\(h=2-(2/\pi)\arccos(3/4)\),
\(h'=2-(2/\pi)\arccos(\beta/2)\), and \(\beta\) is the real root of
\(X^3-2X^2+X-1\) in \((3/2,2)\).}
\label{tab:seven-data}
\end{table}

Here is how the geometry in Table~\ref{tab:seven-data} is certified.
Starting with the census PD, take a compact triangulation of the knot
exterior and an integral edge cocycle generating its first cohomology.
The half-integer levels of the corresponding local affine heights
give a normal surface. The coordinates certify that it is connected and
orientable with one boundary component and Euler characteristic \(-1\).
The cocycle restriction to the peripheral torus is primitive; the
boundary of the level surface is its dual, a primitive class that
bounds in the exterior and so is the preferred longitude.
The two cellular inclusion maps into the cut exterior give the Seifert
form: the difference of the maps is the Alexander-duality identification,
and either inclusion combined with its inverse gives the push-off form
in the integral surface basis. The marked slope representatives are
routed by disjoint chords in the actual level polygons, with endpoints
matched by the tetrahedral face pairings. In a meridional filling and
an exact common subdivision, each is a marked edge circle.
Pinching the non-loop edges and then drilling the last loop computes
its exterior. The filling is checked to be \(S^3\); Property P
identifies the filling as meridional~\cite{PropertyP}.
The supplement supplies the rational endpoints, the subdivision and the
exterior checks. This step is needed: S-equivalence alone does not
identify the derivative knots.

For the first two rows, drilling identifies the derivatives up to mirror
as \(5_2,5_2\) and \(10_{126},5_2\), respectively. The unit-root traces
\(2\cos\theta\) are \(3/2\) for \(5_2\) and \(\beta\) for \(10_{126}\);
each has a single simple conjugate pair of unit roots. The signature starts
at zero near \(1\), then changes by two in magnitude, giving \(h,h'\).
The first derivative in each of the last four rows (and both derivatives
in the \texttt{K15n115646} row) has Alexander polynomial
\(t^2-t+1\) by a Fox calculation in the drilled exterior. No identification
of these knots as trefoils is required: the polynomial has one simple
conjugate pair of unit roots, and the nonzero signature arc has length
\(2/3\). For the other second derivatives the supplement recovers Seifert
matrices of sizes \(10,20,4\), respectively. Their Alexander polynomials
are \(\Phi_6^2\Phi_{12},\Phi_6^2\Phi_{18},\Phi_{12}\), where
\(\Phi_j\) denotes the \(j\)th cyclotomic polynomial. The intervals of
constant signature on the upper semicircle, with angles measured in
turns, are certified by exact Hermitian inertia:
\[
\begin{array}{lcl}
 \texttt{16n800378}&(0,\,1/12,\,1/6,\,5/12,\,1/2)&(0,2,2,0)\\
 \texttt{19ns\_006}&(0,\,1/18,\,1/6,\,5/18,\,7/18,\,1/2)&(0,-2,-2,0,-2)\\
 \texttt{19ns\_018}&(0,\,1/12,\,5/12,\,1/2)&(0,2,0).
\end{array}
\]
Together with conjugation symmetry, integrating these constant values
gives the absolute Haar averages in the table.

\subsection{Proof of Theorem~\ref{thm:cohort}}\label{sec:cohort-proof}
First, all symmetrized matrices have signature zero and Smith forms
\(\operatorname{diag}(1,p^2)\) up to signs. Reduce the listed derivative
vectors modulo \(p\): the second vector in the first two rows and the
first in the last four rows generate the kernel of \(V+V^T\) over
\(\mathbb F_p\). Their self-forms vanish. Gilmer's formula
\cite[Theorem~3.5]{Gilmer} therefore gives a constant Witt class with
signature \(2\sigma_{D}(\exp(2\pi i j/p))\) for the character indexed by
\(j\). For \(5_2\), all the nontrivial \(p\)th roots for \(p=3,5\)
lie in its nonzero signature arc; the same is true of the corresponding
roots for \(t^2-t+1\). Thus each nonzero character of order \(p\)
has signature of magnitude four, of the same sign for fixed \(K\).
The result for \(C\) is Proposition~\ref{prop:cg}. If \(nK\) is locally
flat slice, its metabolizer quotient has order \(p^n\), and thus admits
a nonzero character of order \(p\). Additivity makes its signature
nonzero: at least one component contributes, and each nontrivial component
contributes the same sign and absolute value. This contradicts the
locally flat vanishing theorem used for \(C\). Pushing the Seifert
surface into the four-ball supplies the upper bound one for the
individual knot's smooth genus.

For the divisibility claim, the Seifert matrices give the reciprocal,
distinct linear Alexander factors \((2t-1)(t-2)\) in \(\mathcal K_3\)
and \((3t-2)(2t-3)\) in \(\mathcal K_5\). For each of the two slopes
with coordinate vector \(v\), its push-off row is \(v^T V\), and the
relation \(t v^TV=v^TV^T\) identifies the line containing it with one
of the two primary factors. The two nonzero rows are independent.
The abelian signature average of \(K\) is zero, and
\cite[Corollary~5.8]{CHL} gives the two nonzero first-order signatures
in Table~\ref{tab:seven-data}: a derivative knot has maximal Alexander
nullity for the meridional map to \(\mathbb Z\).
Apply the same connected-sum and primary-block argument proved above for
\(C\). More explicitly, if the paired factors occur in \(\Delta_L\)
with multiplicity \(r<n\), the self-annihilator in the paired block has
rational dimension \(n+r\), whereas the corresponding block of \(L\)
has dimension \(2r\). A nonzero element of the kernel of projection to
\(L\) can be chosen on just one primary factor. Its nonzero coordinates
among the \(n\) copies all give the same nonzero first-order signature.
This contradicts metabelian vanishing for a \((1.5)\)-solution by
\cite[Theorems~2.2, 2.4 and the cobordism in the proof of Theorem~3.1]{KimKim}.
Gauss's lemma gives integral divisibility. In particular, evaluating
at \(-1\) gives determinant divisibility, and the leading coefficient
of \(\Delta_K\) has magnitude two or six, ruling out a monic \(\Delta_L\).
The degree lower bound on \(\Delta_L\), and the boundary connected
sum of the given Seifert surfaces, give the two concordance genera.
Taking \(L\) to be the unknot establishes the infinite-order claim
modulo \((1.5)\).

For \(g_{\mathbb Z}=g_{\rm alg}\), use \cite[Corollary~1.5]{FLCyclic}.
Up to integral congruence, overall sign and transpose, the forms in
the two lists reduce to
\[
 W_3=\begin{pmatrix}0&1\\2&-1\end{pmatrix},\qquad
 W_5=\begin{pmatrix}0&2\\3&2\end{pmatrix};
\]
the integral matrices are checked in the supplement. For \(2W_5\)
the vectors \((-1,2,0,-1),(0,-1,0,-1)\) restrict the form to
\(\left(\begin{smallmatrix}0&0\\1&4\end{smallmatrix}\right)\).
For \(3W_3\) the vectors
\((0,1,0,1,1,1),(1,-1,-1,-1,-1,0)\) restrict it to
\(\left(\begin{smallmatrix}0&0\\1&-2\end{smallmatrix}\right)\).
For \(4W_3\) take \((0,1,0,1,1,1,0,0),(0,1,0,-1,0,0,1,1),e_6,e_8\);
the block matrix is \(\left(\begin{smallmatrix}0&0\\I&-I\end{smallmatrix}\right)\).
Here \(mW\) denotes a direct sum of \(m\) copies. The determinants of
\(tV'-{V'}^T\) in these three restrictions are \(t,t,t^2\), so they
give Alexander-trivial subgroups. Using blocks of two in the \(p=5\)
case and blocks of four plus the indicated remainder in the \(p=3\)
case supplies the upper bounds on \(g_{\mathbb Z}(nK)\), hence on \(\topg(nK)\), used here.

For \(K\in\mathcal K_5\), the cyclic group of order 25, vanishing
ordinary signature and common sign of the order-five signatures
of magnitude four verify the hypotheses of Appendix~\ref{app:five-primary}
with \(c=1\). Thus \(46\topg(nK)>15n\), with the stated extra unit
of slack when \(n\ne3\). The upper bounds from \(2W_5\) now give
the exact values at \(n=2,4\).

For \(K\in\mathcal K_3\), the proof of Theorem~\ref{thm:stable}
applies verbatim. The linking form on the summands is diagonal with
the same unit divided by nine on each summand, and every nontrivial order-three character
contributes magnitude four with the same sign for fixed \(K\).
Thus \(\topg(nK)\ge\lceil3n/10\rceil\). In both lists the
cyclic-exterior upper bounds give the stable upper bound \(1/2\).
When \(p=3\), the finite improvement
for \(C\) uses only the order-three signatures, the rank and signature
of the cover form, and the diagonal linking pairing with common unit.
All three inputs are unchanged, so it applies to the whole \(p=3\)
list and gives \(g=2\) for \(3K\) together with the upper bound.
The case \(4K\) follows directly from the two bounds, and noncyclicity
for a putative genus-one surface for \(2K\) follows directly from
Lemma~\ref{lem:rank-discriminant}: for a cyclic exterior the double
branched cover of the surface kills the lift of the meridian squared,
so \(H_1\) is zero and its intersection form presents the entire
boundary linking form. Here that form is \((u/9)I_2\). A
rank-two presentation of signature zero is impossible.
The absolute Rasmussen invariant recorded in the census is two over
\(\mathbb Q\) for five of the six new knots and over \(\mathbb F_2\) for
\texttt{16n800378}. Its additivity and smooth genus bound
\cite{Rasmussen,LSRasmussen} imply \(\smg(nK)\ge n\), and the Seifert
surface supplies equality. This does not compute \(\smg(nC)\) for
general \(n\).

\paragraph{Higher-order characters.}
The full order-nine signature table established above is specific to
\(C\). For the four last rows of Table~\ref{tab:seven-data}, the
supplement gives primitive curves representing generators of order
\(p^2\) and verifies the Alexander polynomials of the drilled curves.
In table order these are
\(\Phi_{12}\Phi_{10}\),
\(\Phi_{24}\Phi_{26}\Phi_{52}\),
\(\Phi_6\Phi_{26}\Phi_{52}\), and
\(\Phi_6\Phi_{10}\). Their signed signature jumps, matched to the
original framing convention, are not determined here. None of the
conclusions for the six additional knots depends on a higher-order
character computation.

\subsection{Five independent classes}\label{sec:rank-five}
\begin{corollary}\label{cor:five-independent}
The five classes represented by
\[
 C,\quad
 \texttt{18nh\_00000707},\quad
 \texttt{18nh\_00001632},\quad
 \texttt{K15n115646},\quad
 \texttt{16n800378}
\]
are linearly independent modulo \(\mathcal F_{1.5}\) in topological
concordance. In any \(\mathcal F_{1.5}\) relation among all seven knots,
the coefficients of the first three are zero.
\end{corollary}
\begin{proof}
For a putative relation write the integer coefficients as repeated
copies, mirrored and reversed for negative coefficients. Each species
appears with a single sign. If the sum lies in \(\mathcal F_{1.5}\),
let \(P\) be the self-annihilating submodule on which all the
metabelian signatures vanish, as in the proof of the divisibility
assertion. Polynomial projections to single primary roots preserve
\(P\); they also separate the two lists because their polynomials
are coprime. At a fixed root, suppose that the magnitude of one
species' signature is outside the rational span of the other
magnitudes in that primary block. Any element of \(P\) projected
to this root must have zero coordinates on every copy of that
species: otherwise its signature has a nonzero integer multiple
of the distinguished value, while all other contributions lie in
the other rational span. The reciprocal primary line on each such
copy then pairs trivially with all of \(P\). It is contained in
\(P^\perp=P\), contrary to its nonzero signature on a vector
supported on that single copy. Thus the species is absent from
the relation.

Let \(\alpha=\arccos(3/4)\) and
\(\eta=\arccos((1-\sqrt{2})/2)\), the upper unit-root angles for \(5_2\)
and \(D_2\) of \(C\), respectively. The three numbers
\(1,\alpha/\pi,\eta/\pi\) are rationally independent. Indeed,
put \(z=e^{i\alpha}\), \(w=e^{i\eta}\). An integral relation gives
\(z^a w^b=\pm1\) for integers \(a,b\). Since
\(z=(3+\sqrt{-7})/4\), there is an automorphism of the algebraic
closure fixing \(\mathbb Q(\sqrt{-7})\) and sending \(\sqrt2\)
to \(-\sqrt2\). The image of \(w\) satisfies the polynomial of a
reciprocal root with trace \(1+\sqrt2>2\), so its modulus is not
one. Taking absolute values after applying the automorphism gives
\(b=0\). Then \(a=0\) since the rational trace of \(z\) is \(3/2\),
not an algebraic integer, so \(z\) is not a root of unity.
The remaining rational coefficient is zero.

At the primary root corresponding to \(D_2\) of \(C\), the
magnitudes for \(C\) and \texttt{18nh\_00000707} are
\(2-2\eta/\pi\) and \(2-2\alpha/\pi\). The other two magnitudes in
this block are \(4/3\), irrespective of the assignment of their
two derivatives to the roots. Hence both distinguished species
are absent. In \(\mathcal K_5\), use the primary root for the \(5_2\)
derivative of \texttt{18nh\_00001632}: its irrational magnitude
\(2-2\alpha/\pi\) separates it from the two \(4/3\) values. The
other derivative of \texttt{18nh\_00001632} only needs to have
nonzero mean for this step. This removes all three coefficients.

For the stated five-class subcollection only one species per
polynomial block remains. If either still occurs, the restriction
of \(P\) to that block is self-annihilating and is nonzero, so has
a nonzero projection to a single root. Its signature is a
nonzero signed multiple of the corresponding derivative mean,
a contradiction. This proves the corollary. The argument does not
determine whether either of the two same-polynomial pairs left in
the seven-class list is independent.
\end{proof}

\section{Seifert-genus-two knots in the same census}\label{sec:genus-two}

This section takes as its input the 68 rows of \cite{DG} with Seifert genus two and unresolved \emph{topological} slice status in the archived v1 data. Of these, 32 were already marked smoothly nonslice and 36 had unresolved smooth status. This is a fixed input cohort, not a claim about the current classification of all knots of at most 19 crossings.

Of the 36 smooth-open census rows, four leave the open set by
Casson--Gordon obstructions before the 32-knot joint screen.
The remaining 32 had both four-ball genera in \([0,1]\) at that
stage. Two of those 32 are excluded by the derivative test.
Of the 42 exact smooth values below, ten therefore settle a
smooth-status entry left open by D--G v1, while 32 combine a
previously recorded nonsliceness lower bound with a geometric
genus-one upper bound. All twenty-one exact topological values
settle a topological-status entry left open in that version.
These are comparisons with a fixed census version, not claims
of priority over all intervening work.

For the present 68 rows,
the electronic check \path{check_livingston_witt.py}\hyperlink{dg-replay-L003}{\textsuperscript{\scriptsize\sffamily L003}} exhibits a
half-dimensional rational isotropic subspace of each nonsingular
symmetrized Seifert form \(V+V^{\mathsf T}\).
For an orientable spanning surface this form represents the
rational framed Goeritz class~\cite[Theorem~1]{Livingston}.
The class therefore vanishes on this cohort.

\begin{theorem}\label{thm:genus-two}
Every knot in this cohort has algebraic genus and \(\mathbb Z\)-slice genus equal to one. The topological and smooth four-ball genera are both one for the nine knots in Table~\ref{tab:genus-two-cg} and the additional knots in Propositions~\ref{prop:4248}, \ref{prop:0752}, \ref{prop:fv-seven}, \ref{prop:v512-cg35574}, and Theorems~\ref{thm:dg-seven-marked}, \ref{thm:055-top-rho}. Altogether the certified smooth four-ball genus intervals in this cohort are \( [1,1]\) for 43 knots and \([0,1]\) for the other 25. The other 46 topological four-ball genus intervals are \( [0,1]\). Here an interval records proved bounds, not a claim that every value in it occurs or that no stronger bound is known.
\end{theorem}

\begin{proof}
The ordered PD codes and exact Seifert matrices are recorded in the supplement. All Alexander polynomials are nontrivial. The reduced Seifert forms have rank two or four. In rank two the whole form gives the upper bound \(g_{\rm alg}\le 1\). For each rank-four form \(V\) the certificate supplies a two-column integral matrix \(E\) such that
\(\det(tE^TVE-E^TV^TE)=t\).
Evaluating at \(t=1\) gives a unimodular restricted intersection pairing, so the two columns generate a direct summand (the projection is obtained by pairing with the columns and inverting the restricted pairing). This is an Alexander-trivial summand. Thus \(g_{\rm alg}=1\), since algebraic genus zero implies a trivial Alexander polynomial. The equality \(g_{\mathbb Z}=g_{\rm alg}\) follows from \cite{FLCyclic}, giving the topological upper bound.

For each row of Table~\ref{tab:genus-two-cg}, a crossing change to the unknot gives a distance-two filling description of the branched double cover by the Montesinos trick. The surgery knot exterior is obtained by lifting a crossing circle in the double cover of the unknotted branch locus: the annulus lifting the twice-punctured crossing disk makes its two boundary curves parallel to the lifted crossing arc. Filling one of these parallel curves meridionally leaves the exterior of the other. The computations pin the initial PD, the crossing circle and the marked drilled exterior. The exterior is identified by a combinatorial isomorphism with a reference knot exterior, or converted to a marked planar diagram by \cite{DOR}. In the former case the \(S^3\) filling singles out the meridian by Property~P \cite{PropertyP}. The surgery coefficient in the resulting basis is \(\pm m^2/2\), where the determinant is \(m^2\). For the nine rows \(m\) is prime and \(H_1(\Sigma_2(K))\cong\mathbb Z/m^2\).

For a character with meridian value \(a\in\mathbb Z/m\), the surgery defect is a lens-space term plus the Levine--Tristram signature of the surgery knot at \(e^{2\pi i a/m}\); see \cite[Eq.~(3) and the proof of Proposition~2.8]{AGL}. This identity of defects does not require the one-handle hypothesis in the statement of that proposition. For the positive coefficient, the integral surgery chain has matrix
\(\bigl(\begin{smallmatrix}(m^2+1)/2&1\\1&2\end{smallmatrix}\bigr)\)
and character values \((a,-a/2\bmod m)\). Reversing orientation or reflecting the reference knot does not affect the reverse-triangle lower bound obtained from the two magnitudes. These are computed by rational cyclotomic inertia (or the torus-knot spectral count for the two indicated reference exteriors) and by the surgery formula for the lens-space term. The table lists the resulting lower bounds. The character kills the unique metabolizer \(m(\mathbb Z/m^2)\); its nullity is zero by \cite[Proposition~2.5]{MillerCG}. Every lower bound is greater than the locally flat sliceness ceiling of one in \cite[Corollary~2.4]{MillerCG}. This proves the nine topological lower bounds.

For the smooth upper bounds, the certificates give crossing changes to an unknot, two oriented saddles to an unknot, or the additional constructions below. In the first case, cap the crossing-change trace and resolve its one double point with a local oriented annulus. In the second, cap the terminal unknot by a disk; the two saddles give Euler characteristic \(-1\). The sign of a single double point does not matter for the first construction. Native indices start at zero; incidences and the one- or two-component counts after simplification are checked in the recorded diagrams.

\paragraph{Five further smooth upper bounds.}
The certified upper-surface movies are as follows. Each gives a smooth genus-one upper bound.
\begin{center}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.64\linewidth}@{}}
\toprule
Knot & Actual marked construction\\
\midrule
\texttt{18nh\_00007606} & Change native crossing 14; the marked exterior is that of the ribbon stevedore (either mirror suffices). Cap by its ribbon disk and resolve the double point.\\
\texttt{18nh\_00778169} & One oriented saddle in the stored isotopic diagram gives an oriented Hopf link; cap by the oriented Hopf annulus. Euler characteristic $-1$.\\
\texttt{19nh\_002587851} & Same oriented Hopf saddle and annulus construction; Euler characteristic $-1$.\\
\texttt{18ns\_52} & Switch native crossing 6, simplify by Reidemeister I and II, then switch intermediate crossing 2. The changes have opposite signs; the final diagram is the unknot.\\
\texttt{19ns\_101} & Switch native crossing 2, simplify by Reidemeister I and II, then switch intermediate crossing 1. The changes have opposite signs; the final diagram is the unknot.\\
\bottomrule
\end{tabular}
\end{center}
For either of the last two rows, Cap the trace to obtain an immersed disk. Choose an interior arc in its domain joining one preimage at each double point and avoiding the other two preimages. Remove small disks on the other sheets, and join their boundaries by the circle of a small normal disk bundle along the image arc. The opposite signs permit the annulus to be oriented compatibly at both ends; it is disjoint from the sheets away from the ends. The result has Euler characteristic \(-1\), so gives genus one, not a Whitney move or a slicing disk (compare \cite[Definition~3.1 and Figure~8]{JKRS}). Four of these lower bounds use a nonzero ordinary Rasmussen invariant in the census; \texttt{19nh\_002587851} instead uses the nonzero odd \(\mathrm{Sq}^1\) refinement recorded there (\cite[\S4.1]{DG}).

\paragraph{The last seven smooth upper bounds.}\begingroup\setlength{\emergencystretch}{4em}
For \texttt{18nh\_00000752},\allowbreak \texttt{19nh\_000004248},\allowbreak \texttt{19nh\_000038979}, and \texttt{19nh\_000371157}, two successive crossing changes of opposite signs yield the unknot. The certificate fixes the intermediate simplified diagram for the second switch. The same tubing construction just described gives a smooth genus-one surface.\par\endgroup

For \texttt{18nh\_00108137},\allowbreak \texttt{18nh\_02583195}, and \texttt{19nh\_014075619}, the certificate gives two oriented saddles in disjoint crossing balls of an explicitly recorded isotopic diagram, producing an unknot. The oriented cobordism capped by the standard disk is connected, with one boundary and Euler characteristic \(-1\). These constructions prove \(g_4^{\mathrm{sm}}\leq 1\) in seven cases. Equality for two of them follows from the separate lower bounds in Propositions~\ref{prop:4248} and~\ref{prop:0752}.

In the final table of 68 rows, the smooth lower bounds are supplied by the twenty-two topological exclusions or the pinned census values, and the upper bounds improve the Seifert-genus bound only when there is a recorded geometric witness. There are now 68 smooth upper bounds of one. Among the 43 matching lower bounds, twenty-two come from the topological obstructions (including Theorems~\ref{thm:dg-seven-marked}, \ref{thm:055-top-rho}), 17 of the remaining rows from ordinary Rasmussen values in the census, three from the odd \(\mathrm{Sq}^1\) refinement, and one from the nonsliceness of the figure-eight \((2,1)\)-cable \cite[Theorem 6.2]{DG}. Appendix~\ref{app:genus-two-data}
points to a separate lower and upper witness for each of these 43 rows. Cross-tabulating the independent lower and upper bounds gives the stated counts. No unsuccessful search is used as a lower bound.
\end{proof}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Knot & Crossing & \(m\) & \(a\) & \(\lvert\sigma_{\mathrm{LT}}\rvert\)
 & \(\lvert\sigma_{\mathrm{lens}}\rvert\) & \(\lvert\sigma_{\mathrm{CG}}\rvert\ge\)\\
\midrule
\texttt{K15n77799} & 1 & 3 & 1 & 4 & 1 & 3 \\
\texttt{16n481747} & 1 & 5 & 1 & 0 & 3 & 3 \\
\texttt{17nh\_0013937} & 13 & 3 & 1 & 4 & 1 & 3 \\
\texttt{18nh\_00031324} & 15 & 5 & 1 & 0 & 3 & 3 \\
\texttt{18nh\_00001818} & 11 & 7 & 2 & 6 & 9 & 3 \\
\texttt{18nh\_00004122} & 15 & 5 & 1 & 6 & 3 & 3 \\
\texttt{18nh\_00056476} & 9 & 7 & 2 & 4 & 9 & 5 \\
\texttt{19ns\_157} & 7 & 7 & 1 & 8 & 5 & 3 \\
\texttt{19nh\_000046165} & 16 & 3 & 1 & 4 & 1 & 3 \\
\bottomrule
\end{tabular}
\caption{Double-cover signature obstructions for nine knots of Seifert genus two. The crossing index is zero-based; \(a\) is the meridian value in \(\mathbb Z/m\). Only magnitudes are needed for these rows.}
\label{tab:genus-two-cg}
\end{table}

\subsection{From Alexander modules to derivative links}\label{subsec:chl32}
\paragraph{A separate two-component derivative calculation.}
For \texttt{16n481747}, a marked normal Seifert surface has cyclic rational Alexander module of order \((t^2-3t+1)^2\). Over \(\mathbb Q[t^{\pm1}]\) its only rational Lagrangian is the length-one submodule in this primary summand. Two disjoint polygonal curves on that same surface give an integral basis for its saturated lift, with zero restriction of the Seifert form. In the drilled exterior of the joint link a connected normal sphere separates the two torus boundaries. Capping each new sphere gives exterior groups \(\mathbb Z\) and \(\langle a,z\mid z^2=a^3\rangle\), certifying a split unknot and trefoil up to reflection. The meridians give a rank-two abelian image in the rational Alexander quotient by \cite[Proposition~5.6]{CHL}. For this derivative with that abelianization, the Alexander nullity of zero surgery is one: twisted Mayer--Vietoris for the connected sum has one extra dimension from the separating sphere in the \(H_1\)-to-\(H_0\) part of the sequence. The two component coefficient systems are acyclic over \(\mathbb Q(x,y)\). The absolute Haar mean is \(4/3\), since the trefoil signature has magnitude two on the arc of length \(2/3\) of the circle and the unknot contributes zero. The bound \(g-1-\eta=0\) from \cite[Proposition~5.7 and Corollary~5.9]{CHL} rules out the slice-disk Lagrangian, independently of the double-cover calculation. The supplement records the marked surface, both curves, the drilled triangulation and the splitting sphere. No derivative conclusion for the other four normal-surface pilots follows merely from their Seifert matrices.

\paragraph{Derivative calculation for the 32 previously smooth-open rows.}
At the start of this calculation all 32 rows also had unresolved topological four-ball genus in $\{0,1\}$.
Over $\mathbb Q[t^{\pm1}]$ there are 31 cyclic Alexander modules:
seven degree-four modules with one Lagrangian, nineteen degree-four modules
with two, and five degree-two modules with two. In a cyclic module the
lengths of a Lagrangian in a pair of reciprocal primary summands are
complementary; on a self-reciprocal primary summand the length must be half.
The accompanying exact rank and isotropy tests give 55 cyclic branches.
The rank of the CHL coefficient image is two for the degree-four rows
and one for the degree-two rows; in the latter cases the coefficient map
must be retained rather than replaced by the full abelianization of the
two-component link. These are algebraic counts, not counts of realized
derivative links. The proofs apply the genus-two inequality
\[
  |\rho_0^f(J)|\leq 1-\eta(J,f)
\]
to a slice-disk Lagrangian, not the unqualified genus-one vanishing
condition~\cite[Proposition~5.7 and Corollary~5.9]{CHL}.

\paragraph{The noncyclic row.}
For \texttt{18nh\_02583195}, the rational module is
$E^2$, where $E=\mathbb Q[t]/(2t^2-3t+2)$. To see the Lagrangian
parameter explicitly, use the checked reduced Seifert matrix $V$ and
$T=(V^T)^{-1}V$ in the supplement. Let
$u=(-1,-1,-1,-1)^T$ and $w=(-1,-1,0,0)^T$. Then
$E^2=Eu\oplus Ew$, and both summands are isotropic.
In the standard presentation $V-tV^T=V^T(T-tI)$, the Blanchfield
form in these coordinates is represented by
$(1-t)V(T-tI)^{-1}$ modulo Laurent polynomials.
On a $T$-invariant subspace its vanishing is equivalent to the vanishing
of the restriction of $V$: one implication follows by invariance under
$(T-tI)^{-1}$, and for the other the rational pairing is regular at zero
and bounded at infinity, so a Laurent-polynomial value must be constant.
It is zero at $t=1$, and taking the limit at infinity recovers the
restriction of $V$. Every one-dimensional $E$-subspace other than $Ew$
is generated by $u+(a+bt)w$, with $a,b\in\mathbb Q$.
Writing $v=u+(a+bt)w$, the four entries of the restriction of $V$
to $(v,Tv)$ are $a-b,(a-b)/2,(a-b)/2,a-b$.
Thus the Lagrangians are precisely $Ew$ and the lines
\[
 E\bigl(u+b(1+t)w\bigr),\qquad b\in\mathbb Q.
\]
Distinct parameters give distinct lines because the coefficient of $u$
is fixed to one in $Eu\oplus Ew$. The finite enumeration therefore
does not apply to this row. This is not a failure of the CHL inequality
on any given Lagrangian; an argument uniform in this family would be
needed to use it for a knot-level exclusion via all branches.

\paragraph{An exact non-detection by the derivative test for \texttt{16n429842}.}\label{par:16n429842-haar}
On the recorded normal Seifert surface, the two marked slopes
$(-1,0,1,0)$ and $(0,-1,0,1)$ give a joint derivative for the
unique Lagrangian. Its coefficient image has rank two and hence is
the full abelianization after identifying the image with $\mathbb Z^2$.
For the marked drilled exterior the abelianized Fox matrix over
$\mathbb Q(x,y)$ has rank one with three generators: a nonzero entry is
$-x^2+3x-1$, and all $2$-minors vanish. The boundary map in degree one
has rank one. Each boundary torus and attached zero-surgery solid
torus is acyclic over this field because the meridian has nontrivial
image. Consequently $\eta(J,f)=1$ also for zero surgery. This reduces
the CHL obstruction for this row to the single test $\rho_0^f(J)\ne 0$.
In fact the joint Haar mean is exactly zero, as follows.

The recorded normal torus separates the drilled exterior into the
figure-eight exterior $E$ and $P\times S^1$, with $P$ a pair of
pants. The two original cusps are on the latter piece. The
first identification is an exact triangulation match with the
closure of $(\sigma_1\sigma_2^{-1})^2$; the second uses elementary
triangulation moves to the keychain-link exterior, the closure of
$\sigma_1^2\sigma_2^2$. The shared circle fiber dies in the
first homology of the joint exterior: its image belongs to both
outer peripheral lines, which are independent since the link has
linking number zero. Moreover $H_1(E;\mathbb Z)$ injects into the
first homology of the joint exterior by Mayer--Vietoris, since
the attaching torus injects on $H_1$ into $P\times S^1$.
Thus on the figure-eight side the shared fiber is the preferred
longitude, up to sign. Choose the product section on the attaching
boundary to represent the meridian there. This choice can be extended
over $P$ by compensating on another boundary component.

The amphichiral symmetry of the figure-eight preserves the meridian
and longitude as slopes, with opposite signs on their oriented
classes. The corresponding product map on $P\times S^1$ glues to it
after boundary isotopy, giving an orientation-reversing homeomorphism of the
joint exterior. This map
also preserves the zero-surgery slopes up to permutation, since they
are the peripheral homology kernels of the algebraically split link.
It therefore extends to an orientation-reversing homeomorphism of
the zero surgery. The induced automorphism of the free abelianization
preserves Haar measure on its character torus, while orientation
reversal negates the abelian $\rho$-invariant. Hence $\rho_0^f(J)=0$.

By maximal nullity and \cite[Corollary~5.8]{CHL}, the first-order
signature for the unique rational Lagrangian is consequently zero.
The numerical condition of \cite[Corollary~5.9]{CHL} does not
obstruct slicing, and by Proposition~5.7 a different derivative of
that same Lagrangian cannot violate this particular bound. This
is not a sliceness certificate; both four-ball genera remain in
$\{0,1\}$. The triangulation and replay are in
Appendix~\ref{app:genus-two-data}.

\paragraph{Branch-by-branch computation and one further exact genus.}
The historical 32-row screening input is kept fixed. For the 31 finite
rows the supplement records an actual normal Seifert surface, the
cellular Seifert form and the saturated integral lift of each of the
55 rational branches. The cellular forms are compared with the native
Alexander data; a reduced matrix by itself is not used as a geometric
realization. In 34 branches the two disjoint polygonal tracks were
drilled in the marked ambient $S^3$ to obtain joint derivative
exteriors, including the two carried-in pilots. The branch ledger
separates missing geometry from computed geometry with an unresolved
nullity or Haar mean. In particular, the two branches of
\texttt{17nh\_0000497} have certified marked nullity zero. The absolute Haar mean is one on each of the two tested derivatives, equal to the bound in \cite[Corollary~5.9]{CHL}. Thus neither test excludes the corresponding branch; this does not establish sliceness. The two exterior comparisons and exact signature evaluations are recorded in the supplied branch certificates.

For \texttt{17nh\_0009552}, the comparison exterior for the unique
rational Lagrangian is identified by a common ideal retriangulation.
The absolute signature mean is exactly zero. In this nullity-one
example a principal block of generic rank determines the regular
signature: its determinant has constant nonzero sign on the open
half-angle quadrant because the only non-monomial factor other than
powers of \(1+x^2\) and \(1+y^2\) is the square of a strictly positive
sum of squares. At \(x=y=1\) the block has seven positive and seven
negative eigenvalues, and the monochromatic writhe is zero.
The two zero directions contribute no signature. This derivative
therefore meets, but does not violate, the bound zero. The
retriangulation, exact minor and inertia replay are in the supplement.

\begin{proposition}\label{prop:4248}
The knot \texttt{19nh\_000004248} is not locally flat slice and has
topological and smooth four-ball genus one.
\end{proposition}
\begin{proof}
Its cyclic rational Alexander module has order $(2t^2-3t+2)^2$,
so its only rational Lagrangian is the submodule annihilated by
$2t^2-3t+2$. In the checked surface basis the saturated lift has
columns $(1,-1,0,0)^T$ and $(0,0,0,1)^T$. The signed Seifert form
vanishes on this basis. The normal splitting sphere in the drilled
joint exterior separates its two boundary tori. Capping the two
spherical cut boundaries gives groups $\mathbb Z$ and
$\langle a,b\mid a^{-2}bab=1\rangle$; with $z=ba$ the latter is
$\langle a,z\mid z^2=a^3\rangle$. The first identifies the unknot,
and the torus-knot group characterization identifies the second
as the trefoil up to reflection~\cite[Theorems~3.29 and~6.1]{BurdeZieschang}.
The supplement records the normal coordinates and the two cut
pieces. The derivative coefficient system has rank two, so both
meridians have nontrivial image and the map identifies the free
abelianization with its image. In zero surgery the two split pieces
are individually acyclic over the coefficient field and the connecting
sphere gives $\eta=1$, as in the calculation above for \texttt{16n481747}.
The absolute Haar mean is $4/3$: the unknot contributes zero and the
trefoil has signature of constant magnitude two on an arc of normalized
length $2/3$, and zero elsewhere. The bound $1-\eta=0$ in
\cite[Corollary~5.9]{CHL} rules out the unique Lagrangian of a locally
flat slice disk. The two-crossing construction above supplies the
smooth genus-one upper bound.
\end{proof}

\paragraph{Exact non-detections.}
The recorded splitting spheres for \texttt{18nh\_00108137} (its
unique branch), \texttt{18nh\_00030789} (branch~1), and
\texttt{19nh\_000299595} (branch~1) separate an unknot and a figure-eight
knot. The two signatures vanish for every abelian coefficient
system induced by a nonzero map of the joint free abelianization:
the restriction on a component is either trivial or a one-variable
system, and the figure-eight is amphichiral. For completeness,
each nontrivial restriction has twisted $H_0$ and $H_1$ zero over
the coefficient field; the ordinary $H_1$ of zero surgery on a
trivial restriction has dimension one. If both restrictions are
nontrivial the separating sphere contributes one dimension to
twisted $H_1$; if just one is trivial its $H_1$ supplies that dimension,
and $H_0$ of the sphere maps isomorphically to $H_0$ of that piece.
Thus $\eta=1$ in either case, including in rank one, and the first-order
signature vanishes by \cite[Corollary~5.8]{CHL}.
Together with \texttt{16n429842} this gives four certified zero
branches. For each of these four knots at least one rational
Lagrangian therefore survives this test. The other 50 finite branches
were unresolved at this stage; subsequent results are recorded separately. The exact zeros are
not sliceness certificates, and an uncomputed mean is not a zero.
\subsection{An additional genus-two knot detected in both branches}
\begin{proposition}\label{prop:0752}
The knot \texttt{18nh\_00000752} is not \((1.5)\)-solvable and satisfies
\(\topg=\smg=1\).
\end{proposition}
\begin{proof}
Its rational Alexander polynomial has the two distinct reciprocal
irreducible factors \(3t^2-4t+2\) and \(2t^2-4t+3\), each with
discriminant \(-8\). The rational Alexander module has one simple
summand for each factor, so the only possible disk Lagrangians are
these two summands. For each branch the supplemental data give an
actual pair of disjoint oriented curves spanning a saturated lift
on a marked Seifert surface. The two computations use different marked surfaces, so their literal reciprocal labels alone do not identify distinct signed primary branches. The exact canonical triangulation of the native exterior has an orientation-preserving combinatorial self-isometry with peripheral matrix $-I$. It extends over meridian filling to a knot inversion, induces $t\mapsto t^{-1}$ on the rational Alexander module, and exchanges the two reciprocal primary Lagrangians. Consequently either certified nonzero maximal-nullity derivative obstruction transports to the other primary branch by this actual symmetry; no unmarked identification of the two surface bases is needed. See the relative-cup and signed-marking audit below. The curve
pairings, simultaneous drilling, and a common triangulation with
the specified two-component link exterior are checked separately
for each branch. The zero-filling slopes are the primitive
peripheral kernels on integral first homology. The coefficient
system has rank two in each case, so the average uses the full
two-dimensional torus.
 
In both branches the generic nullity of the zero surgery is one.
An exact regional-matrix calculation gives signature zero on area
\(1/3\) and absolute signature two, of constant sign, on area \(2/3\).
More explicitly, outside the determinant walls an invertible
principal block of size 16 has identically zero two-dimensional
Schur complement. The non-coordinate angular walls are
\(a+b=j/12\) for \(j=1,5,7,11,13,17,19,23\); the supplemental replay
clips the angular cells with rational arithmetic and certifies
their inertias at interior points. Thus each branch has absolute
Haar mean \(4/3\). This violates the bound \(2-1-\eta=0\) for each
possible branch of a \((1.5)\)-solution or a locally flat slice disk,
by \cite[Corollaries~5.9 and~10.2]{CHL}. For the upper bound, the
recorded two crossing changes of opposite signs give an unknot;
tubing the capped trace at the two double points gives a smooth
genus-one surface. The complete per-branch replay and this upper
bound are archived in \path{DG_Genus2_CHL_Checkpoint_00000752.zip}\hyperlink{dg-replay-A1325}{\textsuperscript{\scriptsize\sffamily A1325}}.
\end{proof}
\subsection{Alexander divisibility and concordance genus for three genus-two knots}
\label{subsec:g2-concordance}
Let \(K_1,K_2,K_3\) be \texttt{16n481747}, \texttt{19nh\_000004248},
and \texttt{18nh\_00000752}, respectively. Write \(g_c^{\mathrm{top}}\)
and \(g_c^{\mathrm{sm}}\) for concordance genus, defined by minimizing
Seifert genus in the indicated concordance class.

\begin{theorem}\label{thm:g2-concordance}
For \(N=\mathop{\#}_{i=1}^3 a_i K_i\), with \(a_i\in\mathbb Z\), if
\(N\#(-L)\) is \((1.5)\)-solvable, then
\[
           \prod_{i=1}^3 \Delta_{K_i}(t)^{|a_i|}
                  \ \mid\ \Delta_L(t)
                  \quad\text{in }\mathbb Z[t,t^{-1}].
\]
Consequently \(g_c^{\mathrm{top}}(N)=g_c^{\mathrm{sm}}(N)=2\sum_i |a_i|\).
In particular each of the three classes has infinite order modulo \(\F_{1.5}\).
\end{theorem}

\begin{proof}
Write \(\Lambda=\mathbb Q[t^{\pm1}]\) and \(A_K=H_1(M_K;\Lambda)\)
for the rational Alexander module of zero surgery. The marked data in
Subsection~\ref{subsec:chl32} and Propositions~\ref{prop:4248}
and~\ref{prop:0752} give two cyclic square modules
\(\Lambda/(f_i^2)\), where \(f_1=t^2-3t+1\), \(f_2=2t^2-3t+2\),
and the split module
\(\Lambda/(h)\oplus\Lambda/(\bar h)\), where
\(h=3t^2-4t+2\) and \(\bar h\unit2t^2-4t+3\).
All four quadratics are irreducible: their discriminants are
\(5,-7,-8,-8\), respectively. Their primary supports for the three
knots are pairwise disjoint. In a square module the simple submodule
\(S_i=f_i A_{K_i}\) is the unique Lagrangian. In the split module
each simple summand is a Lagrangian, since the pairing is between
the two distinct reciprocal summands.

For each of these four simple Lagrangians \(S\), the marked
two-component derivative has the indicated rank-two coefficient
image and maximal Alexander nullity one. Hence
\cite[Corollary~5.8]{CHL} gives its actual first-order signature,
of magnitude \(4/3\). If \(0\ne x\in S\), then \(x\) generates \(S\)
as a \(\Lambda\)-module. The kernel of \(\mathcal B(x,-)\) in the
Alexander module is \(S^\perp=S\). Thus the representation
\(\phi_x\) of \cite[Definition~2.3]{KimKim} and the first-order
quotient associated to \(S\) have the same kernel on the
zero-surgery group, and their signatures agree by invariance under
inclusion of coefficient groups. In particular the signature is
constant as the nonzero parameter varies in a fixed \(S\).

A \((1.5)\)-solution for \(N\#(-L)\) would supply a self-annihilating
submodule \(P\subset A_N\oplus A_{-L}\) on which
\(\rho(M_{N\#(-L)},\phi_x)=0\) for all \(x\in P\)
\cite[Theorems~2.2 and~2.4]{KimKim}. Suppose \(P\cap A_N\) contains
a nonzero element. Polynomial projection gives a nonzero element of
this intersection supported in a single primary factor of a single
species. This uses only the module \(A_N\); the element has no
coordinate in \(A_{-L}\), even if \(L\) shares that factor.
In a square-primary block multiply by \(f_i\) if the result is
nonzero, and otherwise keep the element, since
\(\ker(f_i)=f_i A_{K_i}\) in each copy. In the split block the
projection already lands in copies of one simple summand. The
result is a nonzero \(x\in P\cap A_N\) whose active coordinates
all lie in copies of the same simple Lagrangian.

The connected-sum signature formula uses the common oriented meridian
and restricts \(\phi_x\) to the parameter of each summand, as in
\cite[proof of Theorem~3.1 and Proposition~4.1]{KimKim}. Subtract
the same formula at \(x=0\) to remove the abelian contributions, in
particular that of \(-L\). Each active copy is algebraically slice
and hence has abelian signature zero. Each contributes the same
nonzero branch signature, negated in every active copy if
\(a_i<0\), by orientation reversal and the corresponding transport
of the parameter. No comparison of the signs of the two different
branches of \(K_3\) is needed. The difference of the two total
signatures is nonzero, contradicting vanishing at both \(x\) and
\(0\). Therefore \(P\cap A_N=0\).

Decompose into primary blocks indexed by orbits of irreducible
factors under \(t\mapsto t^{-1}\). Distinct blocks are orthogonal
and each restriction of \(P\) is self-annihilating. In an orbit
\(\mathcal O\), its dimension over \(\mathbb Q\) is half the sum of
the dimensions of the \(N\) and \(-L\) blocks. Its projection to
the latter is injective. Hence the \(L\) block has dimension at
least that of the \(N\) block. For a self-reciprocal factor this
is the required multiplicity inequality; for a reciprocal pair it
gives the same inequality for each factor, since Alexander
polynomials have equal multiplicity at reciprocal factors.
This proves rational divisibility, and Gauss's lemma gives the
integral assertion because the displayed Alexander factors are
primitive. If \(L\) is topologically concordant to \(N\), the
hypothesis holds and \(\deg\Delta_L\le 2g_3(L)\) gives the lower
bound. Boundary sums of the genus-two Seifert surfaces give the
upper bound in both categories. Taking \(L\) to be the unknot
proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:eight-independent}
The five classes in Corollary~\ref{cor:five-independent}, together
with \(K_1,K_2,K_3\), are linearly independent in the topological
concordance group modulo \(\F_{1.5}\).
\end{corollary}
\begin{proof}
In a relation write the sum as \(N\#(-L)\), with \(N\) supported
on the three genus-two species and \(L\) on the five genus-one
species. The Alexander polynomial of \(L\) has only the linear
factors of the two genus-one blocks. The divisibility in
Theorem~\ref{thm:g2-concordance} therefore forces each \(a_i=0\).
The remaining coefficients vanish by
Corollary~\ref{cor:five-independent}.
\end{proof}

These are statements about concordance genus and independence, not
exact four-ball genera of the sums. In particular,
\texttt{18nh\_00031324} in the order-five calculation below is not
included in the eight-class statement.

\subsection{Updated obstruction receipts}\label{subsec:screen-update}

The derivative calculation gives three knot-level CHL exclusions
in the 68-row cohort: \texttt{16n481747}, \texttt{18nh\_00000752},
and \texttt{19nh\_000004248}. The first also has an independent
Casson--Gordon obstruction; the last two add to, rather than duplicate,
the nine rows of Table~\ref{tab:genus-two-cg}. Before the follow-up in Proposition~\ref{prop:fv-seven}, these
results and the other existing witnesses gave eleven topological and
38 smooth four-ball genera equal to one. These are counts of knots, not of excluded Lagrangians.

\paragraph{Completed calculations and open branches.}
For \texttt{17nh\_0140402} and \texttt{17nh\_0529659}, the two tested
derivatives have nullities zero and absolute Haar means zero and one.
For \texttt{18nh\_00019480}, both tested branches have nullity zero
and absolute Haar mean one: the primitive meridian weights are
\((1,-1)\) and \((1,-2)\), and the drilled exteriors match the
Whitehead-link exterior with the kernel longitudes determining the
zero surgeries. Restriction to either character circle preserves the
absolute value one off a finite set. Both tested branches in
\texttt{19nh\_002636628} likewise have absolute mean one and
nullity zero. For \texttt{19nh\_000038979} the two pairs
\((|\rho|,\eta)\) are \((1,0)\) and \((0,1)\). These values meet
the threshold, rather than violate it.

For \texttt{19nh\_000035574}, one branch has \((|\rho|,\eta)=(4/3,1)\);
the other is open. For \texttt{19nh\_000394883}, separately marked
models yield violations of the same local bound, but the signed
meridian comparison needed to distinguish the reciprocal branches
in a common marking is missing. Neither knot is added to the
exclusion list. The remaining evaluated cases and the first missing
step in each unfinished calculation are recorded in the electronic
supplement, not inferred from a default signature value.

\paragraph{Close of the 31-knot follow-up.}
All 31 queued knots were attempted; this does not mean all
Lagrangians were resolved. The final two rows,
\texttt{19ns\_244} and \texttt{19nh\_015176830}, each have
\((|\rho|,\eta)=(1,0)\) on both tested marked representatives.
Equality at the allowed threshold is not an obstruction.
For \texttt{19nh\_015176830}, the second computation uses an
alternate marked surface model; a signed comparison between
the two surface markings is not asserted. Both knots retain
the intervals \([0,1]\) in both categories. In particular,
the separate restriction on Alexander-surjective disks for
\texttt{19ns\_244} is unchanged. The source bundle
\path{anc/DG_CHL_Final_31_20261219.zip}\hyperlink{dg-replay-A1213}{\textsuperscript{\scriptsize\sffamily A1213}} includes the final
index, marked data, and replay material.

\paragraph{A separate smooth screen.}
Grlj's test \cite[Definition~4.2 and Lemma~4.3(2)]{Grlj} obstructs
smooth sliceness if \(\delta(K)\ne 1\) or
\(\delta(\overline K)\ne 1\), where \(\overline K\) denotes the mirror.
In particular \(\delta=0\) is an obstruction, not a non-detection.
On the fixed 32-row input, including the rows later excluded by CHL,
the certificate for each knot and each mirror supplies an integral
pair \((w,g)\) for the pairing in Definition~4.2.
It verifies
\[
 e_*w=0,\qquad \mathrm{Sq}^2(\rho w)=0,\qquad g\circ e_*=0
 \text{ on }\mathrm{KH}^{2,3},\qquad g(Xw)=1,
\]
where \(\rho\) is reduction modulo two and \(X\) is the marked
basepoint action. A unit suffices to determine the gcd without
enumerating all pairings. Each direction therefore has \(\delta=1\).
The supplementary integral transport checks compare the two orders
of crossings, and the square check computes the relevant mod-two
cochain and verifies a boundary. The result is a non-detection by
this test on 32 knots, not evidence that they are slice; the CHL
exclusions above are unaffected. This computation does not concern
the other 36 knots of the larger cohort.

\paragraph{Scope of the square computation.}
A follow-up implementation audit repeated the 64 directions and
compared the relevant square boundaries using the PD-based adapter.
It found circle-identification failure modes in other call paths of
the archived Python code. The two audited routines are not called
by the adapter used for the 64 directions; the ladybug branch at
issue was not encountered in those directions. These observations
qualify the scope of this replay; no general correctness claim about
the archived implementation on links is needed. The audit and
regression material are indexed in \path{anc/grlj/README.md}\hyperlink{dg-replay-L004}{\textsuperscript{\scriptsize\sffamily L004}}.

\paragraph{A signed comparison that does not obstruct slicing.}
For \texttt{16n429842}, the same distance-two construction uses native crossing 1 and the reference diagram \(R\) named \texttt{K8a17} in the SnapPy
tables. This is the Rolfsen knot \(8_4\) up to reflection, not Rolfsen
\(8_{17}\). The literal PD in the supplement gives a marked exterior
combinatorially isomorphic to the drilled exterior and has Alexander
polynomial \(2t^4-5t^3+5t^2-5t+2\) up to units. With that reference convention the slope is \(-9/2\), up to orienting the double cover. To determine the sign, enumerate the transitive representations of the three marked presentations into \(S_4\) modulo conjugation and compute the first homology of the associated connected covers by Schreier chains and Smith form. There is one connected degree-four cover in each case. The branched double cover and \(-9/2\) filling give \(\mathbb Z\oplus\mathbb Z/9\), whereas the \(+9/2\) filling gives \(\mathbb Z/3\oplus\mathbb Z/144\). With compatible signs, the order-three defect has terms \(2\) and \(-1\), not two terms of the same sign. For the two nonzero characters killing \(3(\mathbb Z/9)\), its absolute value is one and its nullity is zero. It therefore does not violate the sliceness bound; both four-ball genera remain in \([0,1]\) in this computation. The other characters and finer Witt invariants are not asserted to vanish.

The ordinary correction terms of this double cover likewise give
no smooth sliceness obstruction. Reverse orientation and use
\(S^3_{9/2}(\overline R)\). In the Ni--Wu labels, conjugation is
\(i\mapsto10-i\bmod9\), so the unique spin label is \(5\) and the only
possible extension coset is \(\{2,5,8\}\). The lens-space recursion
gives zero on these three labels (using
\(d(L(2,1),0)=1/4\) and \(d(L(2,1),1)=-1/4\)).
The Ni--Wu surgery corrections on the three labels are
\(2V_1,2V_2,2V_1\), respectively \cite[Proposition~1.6 and Remark~2.10]{NiWu}.
The literal diagram is alternating and the ordinary signature has
magnitude two. Thus \(\overline R\) is Floer thin with \(|\tau|=1\)
\cite{OSAlt}. The thin complex is a one-step staircase and acyclic
squares, by \cite{Petkova}; the staircase is that of a trefoil or its
mirror. In either case its \(V_s\) vanishes for \(s\ge1\): a generator
of \(HF^\infty\) in grading zero has a representative in \(i\le0,j\le1\)
in the staircase, and the squares do not contribute to the tower map.
So the necessary correction terms vanish. This gives neither a slice
disk nor a conclusion about other covers or involutive correction terms.

\begin{corollary}\label{cor:g2-order-three}
Each of \texttt{K15n77799}, \texttt{17nh\_0013937}, and
\texttt{19nh\_000046165} has infinite order in locally flat
topological concordance. For each such \(K\),
\[
g_4^{\mathrm{top}}(nK)\ge \lceil 3n/14\rceil \quad (n\ge1).
\]
\end{corollary}
\begin{proof}
For each knot, Table~\ref{tab:genus-two-cg} detects a finite defect of
absolute value at least three. Cyclic double-cover homology gives
zero twisted nullity. The comparison of the finite defect with
\(\sigma_1\tau\) in \cite[p.~5]{MillerAmphi}, applying the
Casson--Gordon comparison theorems, differs by at most one in this
case. Hence \(|\sigma_1\tau(K,\chi)|\ge 2\) for the computed
nonzero order-three character. The other nonzero order-three
character is its conjugate and gives the same value. Thus in every
positive connected sum of copies of this fixed knot, order-three
characters contribute with a common sign on their nontrivial
coordinates and contribute zero otherwise, by additivity.

The linking form of the sum is diagonal with the same unit over
nine on every coordinate. The argument of Theorem~\ref{thm:stable}
therefore gives an extendible order-three character of weight at
least \(3(n-2g)/4\) for \(g=g_4^{\mathrm{top}}(nK)\) if \(n>2g\).
The ordinary knot signature is zero, so the extendible-character
estimate gives \(4g\ge 2\cdot 3(n-2g)/4\). Solving yields the claimed
bound, which also holds when \(n\le2g\). In particular no positive
multiple is slice. This argument does not establish joint
independence or make a claim for the order-seven rows.
\end{proof}

\begin{corollary}\label{cor:g2-order-five}
Each of \texttt{16n481747} and \texttt{18nh\_00031324} has infinite
order in locally flat topological concordance. For each such \(K\),
\[
 \topg(nK)\ge\left\lceil\frac{15n+2}{62}\right\rceil
 \quad(n\ge1),\qquad \gamma(K)\ge\frac{15}{62}.
\]
\end{corollary}
\begin{proof}
In the marked distance-two surgeries of Table~\ref{tab:genus-two-cg},
the two reference knots are \texttt{K6a2} and \texttt{K10a113},
respectively, with slope \(\pm25/2\). The double-cover homology is
\(\mathbb Z/25\); the nontrivial order-five characters have two
conjugacy classes, with meridian values \(a=\pm1\) and \(a=\pm2\)
modulo five. The lens defects in the positive-surgery convention
are \(3,5\), respectively. Indeed, for
\(A=\left(\begin{smallmatrix}13&1\\1&2\end{smallmatrix}\right)\)
use \(b\equiv-a/2\pmod 5\) in the formula
\(-3+2(5-a,5-b)A(a,b)^T/25\), taking representatives
\(a=1,2\) and \(b\in\{1,2,3,4\}\).
Exact inertia over \(\mathbb Q(\zeta_5)\) gives reference
Levine--Tristram signatures \((0,2)\) and \((0,-2)\) at the two
character classes, respectively in the pinned conventions.
By the surgery formula~\cite[equation~(3) and proof of Proposition~2.8]{AGL},
allowing the opposite reflection convention for the reference changes
only the sign of its term. Thus up to a common sign the defects
are \(3\) and one of \(3,7\), without needing to distinguish
the two choices for the second defect.

Cyclic double-cover homology gives zero twisted nullity for
each of these individual characters~\cite[Proposition~2.5]{MillerCG}.
The comparison with \(\sigma_1\tau\) used in
Corollary~\ref{cor:g2-order-three} changes the value by at most one
on these individual summands. Thus all nontrivial order-five
characters contribute at least two in magnitude and with a common
sign for each fixed knot. Apply additivity only after this
comparison. The trivial coordinate has zero contribution, since
the ordinary signature is zero.

The hypotheses of Appendix~\ref{app:five-primary} hold with \(c=2\).
Its estimate gives \(62\topg(nK)\ge15n+2\). In particular no positive
multiple is locally flat slice, and division by \(n\) gives the
stable bound.
\end{proof}
\subsection{Infinite order and an eleven-class subgroup}

\begin{corollary}\label{cor:g2-four-more-orders}
For each knot \(K\) in Table~\ref{tab:g2-four-more-orders} and every
integer \(n\ge1\),
\[
 \topg(nK)\ge\lfloor\rho_K n\rfloor+1,\qquad
 \lim_{n\to\infty}\frac{\topg(nK)}{n}\ge\rho_K .
\]
In particular, each has infinite order in locally flat topological
concordance. For \texttt{18nh\_00001818} and \texttt{18nh\_00056476}
one also has \(\topg(3K)\ge2\).
\end{corollary}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clccccc@{}}\toprule
Row & \(K\) & \(p\) & \(\ell+\sigma_R\) & \(\ell-\sigma_R\) & \(c_K\) & \(\rho_K\)\\
\midrule
A & \texttt{18nh\_00004122} & \(5\) & \((9,15)\) & \((-3,-5)\) & \(3\) & \(\simeq 0.2953196229\)\\
B & \texttt{18nh\_00001818} & \(7\) & \((9,15,17)\) & \((1,3,5)\) & \(2\) & \(\simeq 0.2707012968\)\\
C & \texttt{18nh\_00056476} & \(7\) & \((1,5,3)\) & \((9,13,19)\) & \(2\) & \(\simeq 0.2787004983\)\\
D & \texttt{19ns\_157} & \(7\) & \((13,21,23)\) & \((-3,-3,-1)\) & \(4/3\) & \(\simeq 0.2179664934\)\\
\bottomrule
\end{tabular}
\caption{Finite signature defects at the nonzero order-\(p\) character
classes, indexed by \(a=1,\ldots,(p-1)/2\) up to conjugation. For
each knot the orientation convention selects one column for the
whole row, up to an overall sign. Here \(c_K\) bounds the resulting
sign-normalized mean of \(\sigma_1\tau\) from below. The final column
displays rounded values of the exact rational constants defined in Appendix~\ref{app:dg6-correlated}.}
\label{tab:g2-four-more-orders}
\end{table}

\begin{proof}
Use the marked cyclic surgeries of Table~\ref{tab:genus-two-cg}.
For a representative \(a\) the lens term \(\ell\) is
\[
  -3+\frac{2}{p^2}(p-a,p-b)
     \begin{pmatrix}(p^2+1)/2&1\\1&2\end{pmatrix}
     \binom{a}{b}, \qquad 1\le b\le p-1,\quad b\equiv-a/2\pmod p .
\]
The surgery formula~\cite[equation~(3)]{AGL} adds the reference
Levine--Tristram signature \(\sigma_R\) in the matching orientation.
Reflecting the reference diagram changes the sign of this term
uniformly over the row. Meridian inversion leaves each class unchanged
up to conjugation. The reference signatures are obtained
by exact Hermitian inertia in the prime cyclotomic field, or by
the torus-knot spectral count for the torus reference exteriors.
The cyclic homology, of order \(p^2\) in every row, gives zero twisted
nullity for the nontrivial characters~\cite[Proposition~2.5]{MillerCG}.
For a knot, \cite[Theorem~3.4 and Remark~3.5]{FlorensGilmer}
therefore bounds the difference between the finite defect and
\(\sigma_1\tau(K,\chi)\) by one on each nontrivial summand.
The trivial character gives zero, and \(\sigma_1\tau\) is
additive~\cite[Theorems~3.2--3.3]{LivingstonOrder}.

For each nonzero meridian value \(x\) define \(F(x)\) as the smaller
of the two absolute entries in its class minus one, and set \(F(0)=0\).
Each alternative has a common sign throughout the row. Hence a
single sign \(\epsilon_K\) works for all \(x\) simultaneously in
\[
 \epsilon_K\sigma_1\tau(K,\chi_x)\ge F(x)\ge0,\qquad
 \frac1{p-1}\sum_{x\ne0}F(x)=c_K .
\]
This comparison is made before summing over the copies.
If \(nK\) bounds a locally flat surface of genus \(g\), additivity
and Appendix~\ref{app:topological} bound the total score by \(4g\)
on the space of extending order-\(p\) characters, including zero.
Appendix~\ref{app:dg25} derives the constraints on this space and
proves the earlier shared-law estimate in Section~\ref{app:dg25-disc}.
Appendix~\ref{app:dg6-correlated} strengthens it by code-dependent
averaging and proves \(g>\rho_K n\) with the new exact rates. Integrality
gives the finite bound. Subadditivity gives the limit and its lower
bound. The same section proves the two triple-sum assertions directly
from \(F\) and the linking pairing.
\end{proof}

\begin{corollary}\label{cor:all-eighteen-orders}
All seven knots of Seifert genus one in Section~\ref{sec:cohort} and
the eleven Seifert-genus-two knots treated by the preceding
results have infinite order in locally flat
topological concordance.
\end{corollary}
\begin{proof}
The seven genus-one knots were handled in Section~\ref{sec:cohort}.
The three classes in Theorem~\ref{thm:g2-concordance} already have
infinite order modulo \(\mathcal F_{1.5}\).
Corollaries~\ref{cor:g2-order-three}, \ref{cor:g2-order-five} and
\ref{cor:g2-four-more-orders} cover the other eight genus-two knots
and also give a second proof for \texttt{16n481747}.
\end{proof}

\begin{corollary}\label{cor:eleven-independent}
The eight knots of Corollary~\ref{cor:eight-independent} together
with \texttt{K15n77799}, \texttt{18nh\_00004122}, and
\texttt{18nh\_00001818} give eleven linearly independent classes in
locally flat topological concordance. Five have Seifert genus one
and six have Seifert genus two. This is not an assertion of eleven
independent classes modulo \(\mathcal F_{1.5}\).
\end{corollary}
\begin{proof}
Up to units the three added Alexander polynomials are
\[
 (t^2-t+1)^2,\qquad (2t^2-2t+1)(t^2-2t+2),\qquad
 (2t^2-4t+1)(t^2-4t+2),
\]
as computed from the archived integral Seifert matrices. They are
coprime to the Alexander polynomials for all eight original classes.
In a locally flat slice relation, apply
Theorem~\ref{thm:g2-concordance} with \(N\) supported on its three
genus-two species and \(L\) the negative of the remaining sum.
Coprimality forces the three coefficients in \(N\) to vanish.
Next project onto the four genus-one linear primary factors.
The added species have no coordinates in these factors, so the
self-annihilator and signature arguments in the proof of
Corollary~\ref{cor:five-independent} force the five coefficients
there to vanish.

The only remaining species have double-cover homology cyclic of order
\(p^2\) with \(p=3,5,7\), respectively. A metabolizer for a slice
relation splits over the three primes. If the coefficient of a
species is nonzero, its prime block has a nontrivial quotient by
the metabolizer, hence a nonzero order-\(p\) character that extends
by zero over the other blocks. All copies in the active block
have one orientation. For \(p=3\) apply the fixed-sign argument of
Corollary~\ref{cor:g2-order-three}; for \(p=5,7\) use the
nonzero scalar averages in Corollary~\ref{cor:g2-four-more-orders}.
If the coefficient is negative all contributions reverse sign
together. Either way this contradicts vanishing for every
extendible character on a locally flat slice sum.
\end{proof}

\subsection{Reading the individual nonsliceness proofs}\label{subsec:individual-top}
The two tables of numerical witnesses in the main text have different
uses. For the six additional genus-one knots, Table~\ref{tab:seven-data}
gives both marked derivative slopes and both nonzero means. Its rows
also give Casson--Gordon obstructions by the calculation in
Section~\ref{sec:cohort-proof}. For clarity, the character computation
in each row uses the following derivative in that row's basis:
\[
\begin{array}{lcl}
\texttt{18nh\_00000707} & (1,1)   & p=3,\\
\texttt{18nh\_00001632} & (2,-1)  & p=5,\\
\texttt{K15n115646}     & (1,2)   & p=3,\\
\texttt{16n800378}      & (1,1)   & p=5,\\
\texttt{19ns\_006}      & (1,-1)  & p=5,\\
\texttt{19ns\_018}      & (1,-1)  & p=3 .
\end{array}
\]
In each case all nontrivial order-\(p\) characters kill the unique
metabolizer and the associated signatures have absolute value four
and common sign for that knot. For \(C=\texttt{19nh\_000000156}\),
the slopes \((0,1)\) and \((3,-2)\) in Proposition~\ref{prop:geo}'s basis
supply the two nonzero means in the direct genus-one argument.
Independently, the first slope supplies the order-three signatures
in Section~\ref{sec:cg}. Neither proof needs the order-nine table.

For the nine genus-two rows in Table~\ref{tab:genus-two-cg}, the witness
is the listed character \(a\) on the marked double-cover surgery.
The prime \(m\), forced metabolizer, and inequality against the ceiling
one are explained in Section~\ref{sec:genus-two}; the last column of the
table gives the bound for each knot. The following three rows also have
a derivative obstruction, with different ways of exhausting the
allowed Lagrangians:
\begin{itemize}
\item \texttt{16n481747}: the unique rational Lagrangian gives a split
unknot and trefoil, with \((|\rho|,\eta)=(4/3,1)\), so \(4/3>1-\eta=0\).
This is independent of its double-cover obstruction
(Section~\ref{subsec:chl32}).
\item \texttt{19nh\_000004248}: its unique rational Lagrangian likewise
gives a marked split unknot and trefoil with \((|\rho|,\eta)=(4/3,1)\)
(Proposition~\ref{prop:4248}).
\item \texttt{18nh\_00000752}: the two reciprocal primary summands are
the two possible rational Lagrangians. The two marked derivatives
each have \((|\rho|,\eta)=(4/3,1)\), ruling out both
(Proposition~\ref{prop:0752}).
\end{itemize}
These proofs use exact inputs identified in the cited sections.
The supplemental archives give the diagrams, larger matrices and
replay details, not replacements for the implications in the text.

\subsection{Two-case twisted Alexander obstructions}\label{subsec:fv-campaign}
\begin{proposition}\label{prop:fv-seven}
The seven knots in the following table are not locally flat slice.
Since each has a smooth genus-one surface, each has both four-ball
genera equal to one.
\end{proposition}
\begin{proof}
Let $p=t^2-t+1$. For each row the marked integral Alexander module is
$\mathbb Z[t^{\pm1}]/(p^2)$, not merely a module with that order.
Integral Seifert reduction and a unimodular cyclic basis certify the
identification; the original marked Fox calculation independently
tracks the quotient lattice when needed. Write $M_j$ for the
$j$-fold cyclic cover of zero surgery. A hypothetical locally flat
slice disk has one of the two 2-adic kernel alternatives F and V in
the common proof in \path{DG_16n429842_Nonslice_Referee.zip}\hyperlink{dg-replay-A0112}{\textsuperscript{\scriptsize\sffamily A0112}}, \path{Referee_EN.pdf}\hyperlink{dg-replay-L005}{\textsuperscript{\scriptsize\sffamily L005}}, pp.~3--11. These are alternatives for the disk
exterior, not for selected drawings of disks. In the admissible
acyclic unitary localization used below, the boundary first homology
must have even length by duality.

In F the indicated sixth-cover sign character descends and extends
over the disk at a suitable finite precision, possibly with increased
2-power order. Each F entry is the non-$(z-1)$ factor, up to units,
of the marked sixth-cover determinant. Its simple real reciprocal
roots have different absolute values, and its discriminant has an odd
prime in its square class. The quadratic remains irreducible over any
2-power cyclotomic field, including after the cyclic-cover restriction
$w=z^m$, since powers preserve the quadratic extension and remain
distinct. Local length is one even in the larger cover. This rules out F.

In the two finite-character V rows, the marked order-four character on
the primitive quotient descends in V and extends with possibly higher
2-power order. The same argument applies to the listed V quadratic.
In the other five V rows, the primitive quotient supplies the ambient
involution- and third-deck-invariant valuation specified in the
certificate. For $h(x)=x^2-3x+1$ use the odd-root primality lemma in
the referee proof; for $p(x)=x^2-x+1$ use the compatible cyclotomic
valuations on finite sublattices, not irreducibility in the ambient
group ring. The marked determinant has order two at the indicated
prime on $M_6$. The index-two Gauss-ring coefficient restriction,
with coset representatives $1,\mu^3$, doubles length from $M_3$
to $M_6$. Thus the actual $M_3$ length is one, again impossible.
The marked meridian projection and preferred longitude filling
give the boundary homology in these localizations. The referee proof
verifies acyclicity and parity separately from determinant arithmetic.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Knot & F quadratic & V obstruction \\
\midrule
\texttt{16n429842} & $25z^2+2862z+25$ & $h(x)$, lengths 2 and 1 \\
\texttt{18nh\_00108137} & $25z^2+2254z+25$ & $h(x)$, lengths 2 and 1 \\
\texttt{18nh\_00182176} & $315z^2-2678z+315$ & order-four character; $25z^2-1394z+25$, length 1 \\
\texttt{18nh\_00528075} & $z^2+62z+1$ & order-four character; $41z^2-1362z+41$, length 1 \\
\texttt{18nh\_00588827} & $9z^2-1522z+9$ & $p(x)$, lengths 2 and 1 \\
\texttt{19nh\_000005728} & $3z^2-38z+3$ & $p(x)$, lengths 2 and 1 \\
\texttt{19nh\_002587851} & $27z^2-550z+27$ & $p(x)$, lengths 2 and 1 \\
\bottomrule
\end{tabular}
\end{center}

For the last row the exact residual matrices of sizes 14 and 16 have
ranks 12 and 14. The lower bound two for the sixth-cover determinant
order is exact: a third factor of the monic polynomial would make the
second jet vanish modulo 97 at $x=36$, whereas both deleted-relator
computations give a nonzero second jet. In the three cyclotomic rows
the valuation is chosen compatibly over the finite sublattices of the
actual torsion-free quotient, as explained in the supplement; the
polynomial $p(x)$ need not remain irreducible after adjoining roots of $x$.
The case-specific argument and original-input arithmetic paths for each
row are indexed in \path{PROOF_CAPSULES_17.md}\hyperlink{dg-replay-L006}{\textsuperscript{\scriptsize\sffamily L006}}. Both necessary
alternatives are obstructed in each row. No conclusion about
concordance order follows from this single-knot test.
\end{proof}

\paragraph{Non-detections in the same campaign.}
In the nine cyclic split-quadratic rows the $p^2$ dichotomy is not
assumed. The tested characteristic-zero primitive characters of order
16 on the 24-fold cover gave reduced units for seven rows and
norm-compatible orders for the other two. The two invariant
7-primary character planes on the 16-fold cover detected only one
plane for \texttt{17nh\_0023493}; no equivalence of metabolizers
across covers is inferred. For \texttt{18nh\_00007606} one of two
7-primary lines remains open: on that line both Fox deletions at
order 49 on the 21-fold cover give a reduced unit. Lifting the fixed
order-three character through the 2-power cover tower does not
produce a nontrivial reduced order. Neither observation covers all
characters. These ten rows receive no knot-wide exclusion from this
campaign. The complete 17-row snapshot, also distinguishing modular
screens from characteristic-zero calculations, is
\path{anc/two_case/bundle/cg_signature/norm_pilot/CAMPAIGN.tsv}\hyperlink{dg-replay-L007}{\textsuperscript{\scriptsize\sffamily L007}}.

\subsection{Infinite order from a marked cyclic summand}\label{subsec:cyclic-repeated-order}

\begin{theorem}\label{thm:cyclic-repeated-order}
All seven knots of Proposition~\ref{prop:fv-seven} and all fourteen
knots of Theorem~\ref{thm:genus-three-eleven} have infinite order
in locally flat topological concordance.
\end{theorem}

\begin{proof}
Fix one knot \(K\) and suppose \(J=\#^n K\) bounds a locally flat
disk for some \(n\ge1\), with exterior \(N\).
Write \(p=t^2-t+1\) and
\(A=H_1(M_J;\Lambda)=(\Lambda/(p^2))^n\), where \(M_J\) is zero
surgery, and let \(f:A\to B=H_1(N;\Lambda)\).
Over \(\mathbb Q[t^{\pm1}]\), the disk kernel is a Blanchfield
metabolizer by \cite[Theorem~4.4]{COTAnnals}, using the abelian
coefficient system and the rational solution given by \(N\).
In the rational Alexander module the form is the orthogonal sum
of \(n\) copies of the same cyclic form. Write \(d=p/t\) and
reduce the numerator of its self-pairing over \(d^2\) modulo \(d\).
The residue field is \(\mathbb Q(\zeta_6)\), conjugation is complex
conjugation, and the numerator of the cyclic form reduces to a
nonzero rational number \(a\). Thus isotropy of a vector with
residue coordinates \(v_i\) gives \(a\sum_i v_i\overline v_i=0\)
and every \(v_i=0\). The metabolizer has half the rational dimension;
therefore it is exactly \(pA_{\mathbb Q}\). In particular the integral
kernel lies in \(pA\), because \(A/pA\) is torsion-free over
\(\mathbb Z\). Also \(A/pA\) maps injectively into
\(C=B/\operatorname{Tor}_{\mathbb Z}B\), since membership in the
rational kernel is precisely vanishing in \(C\) for elements of \(A\).

\emph{Finite-character certificates.}
Put \(K_s=\ker(A/2^sA\to B/2^sB)\) and let \(L_s\) be its inverse
image in \(\widehat A\), the \((2)\)-adic completion. The identification
of these quotients with first homology with reduced coefficients
uses torsion-free integral \(H_0\) of the infinite cyclic covers.
The ring \(\Lambda\) is Noetherian and the modules are finitely
generated. Exactness of ideal-adic completion for finite modules
(Artin--Rees) gives
\[
\bigcap_s L_s=\ker(\widehat f)
   =\widehat{\ker f}\subseteq p\widehat A.
\]
Here \(L_s\) are nested closed subgroups of the compact module
\(\widehat A\). Consequently \(L_s\subseteq p\widehat A+4\widehat A\)
for all sufficiently large \(s\); otherwise their intersections
with the complement of that open-and-closed subgroup would
have the finite intersection property. A V character on one
summand modulo \((p,4)\), trivial on the other summands, therefore
descends to the image in \(B/2^sB\).
By the character-extension, acyclicity and parity argument in
Section~\ref{sec:genus-three}, it extends at 2-power order on a
suitable cover of degree \(6m\). Use the same reciprocal polynomial
at the powered roots and the corresponding local DVR as in that
section. For the selected summand the local length is one.
Every trivially marked summand has length zero: its rational
Alexander module with trivial finite twist has order supported
at roots of unity, and the cover restriction maps roots of
unity to roots of unity, whereas the chosen roots are not roots
of unity. In the \(6m\)-fold exterior the lifts of the separating
meridional annuli are connected and acyclic, since their core
monodromy is \(w\) and \(w-1\) is a unit at this prime. Thus
Mayer--Vietoris adds the constituent lengths; the longitude filling
is also acyclic there. The result is odd, a contradiction.
This treats the two finite-character V rows of
Proposition~\ref{prop:fv-seven} and all fourteen genus-three rows.

\emph{Cyclotomic skew certificates.}
For each of the remaining five rows, write \(x_i,y_i\) for the
two multiplicative basis elements of the image of the \(i\)-th
summand of \(A/pA\) in \(C\), using its original marked basis.
The subgroup generated by all of these is free on this basis,
by the injectivity proved above. The third deck power inverts
each pair. Work with the rank-one skew coefficient system and
its Gauss extension from the disk-exterior proof in
Proposition~\ref{prop:fv-seven}. The augmentation argument for
acyclicity and the unitary local even-length lemma there apply
to \(N\) and its third cover unchanged.

For the three cyclotomic V rows, select \(x=x_1\).
In a finite lattice in \(C\) containing it, write \(x=X^e\) for the
positively oriented primitive generator \(X\) along its rational
line. Use the ordinate at
\(\Phi_{2^{v_2(e)+1}3^{v_3(e)+1}}(X)\).
This version also permits even \(e\). Under a lattice enlargement
\(e\mid e'\), raising a primitive root of the indicated order for
\(e'\) to \(e'/e\) gives the indicated order for \(e\). The
contraction is exact because the other lattice directions
remain algebraically independent modulo the \(x\)-line.
Ramification is one by simplicity in characteristic zero.
These orders thus agree in the coefficient field, are
invariant under inversion and the third deck power, and
restrict on the first summand to ordinary \(p(x)\)-order.
The first summand contributes length one, by the same index-two
restriction as in Proposition~\ref{prop:fv-seven}.
The skew subfields from the other summands embed in the residue
division ring: their group variables stay algebraically independent
over the algebraic residue of \(x\), and the skew variable
remains independent by the Gauss rule. Their exterior homology
over the valuation ring has length zero. Indeed their deleted
Fox systems are invertible over their original skew fraction
fields (the same augmentation and lowest-degree argument as for
\(N\)); the matrices and their inverses therefore have value
at least zero on the other summands. The lifts of the separating
meridional annuli and the longitude filling are again acyclic:
their core's monodromy minus one has Gauss value zero.
Thus the third-cover length is odd by Mayer--Vietoris.

\emph{The two noncyclotomic skew rows.}
If \(x_1\) is not divisible by two in \(C\), each exponent \(e\)
as above is odd. The odd-root lemma of the referee proof of
Proposition~\ref{prop:fv-seven} gives the compatible prime over
\(h(x_1)=x_1^2-3x_1+1\), so the same splitting and length argument
applies. If \(x_1\) is divisible by two, let \(b_1\) be the
chosen lift of its cyclic generator in the first summand of
\(A\). Then \(f(b_1)=2b+c\) with \(c\) integral torsion.
For all sufficiently large \(s\) and every \(j\),
\(2^{s-1}t^jb_1\) belongs to \(K_s\); the fixed 2-primary exponent
of \(c\) suffices, and its odd-primary part maps to zero
modulo \(2^s\).

For clarity, the finite duality used here is stronger than
the size of \(K_s\). In the notation of the referenced proof,
the two Laurent series rings in the exact sequence defining
\(J_s=\prod_{i\in\mathbb Z}(\mathbb Z/2^s)t^i\) are both
acyclic on the boundary and disk exterior. The connecting
isomorphism followed by the constant-term duality and Poincar\'e
duality gives a perfect \(\mathbb Z/2^s\)-valued pairing on
\(A/2^sA\). The boundary map identifies \(K_s\) with its
annihilator. The Laurent series sequence, constant-term
evaluation and duality commute with reduction to \(s=1\).
This pairing on a connected sum is block diagonal: equivalently,
it is the constant term of the finite Blanchfield form, for
which a boundary-connected sum of Seifert surfaces gives the
block diagonal presentation. Pairing with
\(2^{s-1}t^jb_1\) and using isotropy of \(K_s\) now gives
zero at precision one against all \(t^j\overline b_1\).
A lift of a generator of the \(p\)-quotient is cyclic modulo two,
since \(\mathbb F_2[t]/(p^2)\) is local. Thus the first-summand
component of \(K_s\) vanishes modulo two by perfectness and
orthogonality of the summands. The F sign supported on that
summand descends at this precision. Its simple, noncyclotomic
reciprocal quadratic gives the finite-character contradiction
already proved above. This treats both remaining rows and
excludes every \(n\ge1\).
\end{proof}

This proof reuses the marked Fox certificates. It does not
ascribe a new Casson--Gordon signature to any row, and it
does not claim that the resulting infinite-order classes are
jointly independent.

\subsection{Additional smooth obstructions on the fixed 27-row cohort}
\label{sec:smoothgauge}
For each of the 27 rows that were smooth-open before the correction-term calculation below, we tested both
orientations as follows. Replayed crossing changes to the unknot or to a
knot with a certified ribbon movie give a one-signed immersed disk.
Baraglia's crossing-change inequality~\cite[Theorem~1.1(3)]{Baraglia}
and the resulting signed clasp bounds settle 12 of 54 oriented entries
(on 11 knots) at zero. These are vanishing results, not slice-disk
certificates. For the other 42 oriented entries we did not determine the
absolute spin grading needed for the lower bound in
\cite[Theorem~1.3]{Baraglia}. In particular, none of the 108 signed
checkerboard forms was definite, and the absolute coefficient sum of the
Jones polynomial exceeded the determinant on each row, so the
rank-equality shortcut based on that sum did not apply. This does not
show that those covers are not L-spaces. The bounded searches for
signed singular-instanton comparisons~\cite{DaemiScaduto,DIST}
gave no positive lower bound; they did not compute the full instanton
invariants. Thus these screens did not resolve any of the 27 smooth
four-ball genera.

The pinned D--G diagrams and archived scalar data~\cite{DG} give
\(\tau=\varepsilon=0\) on all 27 rows. Since the Seifert genus is two,
the concordance genus is at most two, and hence \(\Upsilon\) vanishes
identically by~\cite[\S3]{FellerParkRay}. These classes are also zero in
Hom's \(\varepsilon\)-equivalence quotient~\cite{HomEpsilon}; neither
test can detect independence on the subgroup they generate. For
\texttt{19nh\_001829463}, the two replayed ribbon outcomes come from
crossings of opposite signs. The crossing-change inequalities for
\(\nu^+\)~\cite[Theorem~1.3]{BCG} give
\(\nu^+(K)=\nu^+(-K)=0\). In particular the ordinary nonzero
rational knot-surgery correction terms agree with those of the unknot
with the same surgery labels~\cite{SatoFullTwist}. This is distinct
from a computation of correction terms in higher branched covers.

The per-row check outcomes, marked diagrams, and replay instructions
are in \texttt{anc/gauge/}. The Floer scalar data imported from D--G
are identified separately from computations replayable in the archive.

\paragraph{The marked test on \texttt{17nh\_0009552}.}
Either of the verified unknotting crossings (8 or 9, numbered from one)
gives a Montesinos surgery description of the double cover.
The lifted crossing-arc exterior is the exterior of \(9_4\)
(census \texttt{K9a35}), up to reflection; the two cuts and both choices
of lifted crossing circle give meridian-preserving combinatorial
comparisons. The surgery slope has absolute value \(25/2\); for the
following computation take the orientation with positive slope,
mirroring the surgery knot if necessary. A nine-crossing diagram of the
surgery knot has six Seifert circles and gives a genus-two surface.

The unique spin label is \(13\in\mathbb Z/25\). In the rational surgery
mapping cone~\cite{OSRational}, the two filtration indices adjacent to
the central target are
\(\lfloor(13-25)/2\rfloor=-6\) and \(\lfloor13/2\rfloor=6\).
All summands of this spin label are in the stable range: one can
truncate the two tails using the quasi-isomorphisms \(h_s^+\) for
\(s\le-2\) and \(v_s^+\) for \(s\ge2\). The two remaining stable
summands map to the central tower by quasi-isomorphisms; canceling
one leaves one tower. Its bottom is
\(d(L(25,2),13)=0\) by the rational correction-term formula
\cite[Proposition~1.6]{NiWu}, since \(V_6=H_{-6}=0\).
Thus the spin Floer group is a single tower in both orientations.
Baraglia--Hekmati's result for the specified spin structure
\cite[Proposition~3.16]{BaragliaHekmati} makes all the equivariant
correction terms equal to the ordinary one; this result does not
require an L-space statement in the other labels. The signature is
zero, so \(\theta(K)=\theta(-K)=0\). This finishes the previously
open direction of this test, not the genus classification. The
marked surgery replay and the grading check are in
\texttt{anc/gauge/9552/}.
\paragraph{Correction terms for two failed tests and one smooth obstruction.}
The marked positive half-integral surgery tests at the two unknotting cuts
for \texttt{17nh\_0009552} and \texttt{18nh\_00019480} do not detect
smooth nonsliceness. For the first, the surgery is $25/2$ on the positive
alternating hand of $9_4$. Its $\tau$ and Seifert genus both equal two,
so $V_1=1$ and $V_s=0$ for $s\geq2$. On the spin extension coset
$3,8,13,18,23$, the two lens terms of value $2$ are canceled by the
$V_1$ contributions. For the second, the slope is $9/2$ on the marked
reference $J_9$ of the supplement; a degree-zero tower cycle in the
nonpositive quadrant gives $V_0(J_9)=0$. On $2,5,8$ all three lens terms
and all three corrections vanish. In particular neither test gives
positive evidence of sliceness. The marked diagrams, full label
calculations and the tower check for $J_9$ are supplied in the supplement.

\begin{proposition}\label{prop:v5-35574}
The knot $B=\texttt{19nh\_000035574}$ satisfies
$g_4^{\mathrm{sm}}(B)=1$ and has infinite order in smooth concordance.
\end{proposition}
\begin{proof}
In a common orientation the marked cover is $S^3_{25}(J_8)$ and also
$S^3_{25}(J_{13})$. From the original diagram, in the cyclic double
cover drill dual curve 8 or 13 in the pinned triangulation and retain
the old filling. Integral cusp cochains give the signed matrices
\[
\begin{pmatrix}25&26\\1&1\end{pmatrix},\qquad
\begin{pmatrix}25&1\\1&0\end{pmatrix},
\]
respectively, in the preferred basis of the corresponding exterior.
The first column identifies the filling; both matrices have
determinant $-1$. A separate finite-cover homology calculation
distinguishes the negative surgery from the original cover.

For either $J$, reduced knot Floer data over $\mathbb F_2$ give
$\tau=5$, $\max M=1$ and $\max(M-A)=-5$. A degree-zero tower cycle
in $C\{i\le0\}$ can be adjusted by a lifted boundary so its vertical
projection realizes filtration $\tau$. There is no degree-zero term
with $i<0$ because that would require a normalized generator with
$M\ge2$. Thus the cycle is supported at $(0,5)$. On the maximal
diagonal $M-A=-5$, every reduced arrow drops exactly one filtration
by one. The horizontal homology at $j=a$ is supported in degree $2a$.
The degree-zero cycle at $j=5$ is therefore a horizontal boundary,
whose degree-one primitive can only use the normalized bidegree
$(A,M)=(4,-1)$ by the computed support. Adding its full boundary
moves the cycle to $(1,4)$. Similarly the next primitive uses
$(2,-3)$ and moves the cycle to $(2,3)$. Since every degree-zero
basis point has $i+j\ge5$, these three representatives give
$V_s=\max(0,\lceil(5-s)/2\rceil)$ for $s\ge0$.

The odd integral surgery formula now gives
\[
\begin{array}{c|ccccc}
 i&0&5&10&15&20\\\hline
 d(L(25,1),i)&6&2&0&0&2\\
 d(S^3_{25}(J),i)&0&2&0&0&2.
\end{array}
\]
If a positive multiple were smoothly slice, the spin-translated
extension subgroup in $(\mathbb Z/25)^n$ would have order $5^n$
and all correction terms on it would vanish. Choose a nonzero
order-five element $x$ in this subgroup. The sum of correction
terms on the four nonzero multiples of $x$ is $4w(x)>0$, where
$w(x)$ counts its nonzero coordinates: every nonzero coordinate
visits all four nonzero labels and contributes $2+0+0+2$. This is
a contradiction. Finally oriented resolutions at native PD
crossings 9 and 0 followed by Reidemeister I and II reduce to a
single unknot; the corresponding two saddles and cap give a
smooth genus-one surface. Thus the smooth genus is one.
\end{proof}
\subsection{A signed order-five calculation on a marked surgery}
\label{subsec:signed-order-v512}

\begin{proposition}\label{prop:v512-cg35574}
The knot \(K=\texttt{19nh\_000035574}\) has topological and smooth
four-ball genus one and has infinite order in both concordance
groups. Moreover,
\[
 \topg(nK)\ge\left\lceil\frac{15n+2}{62}\right\rceil
 \quad(n\ge1),\qquad \gamma(K)\ge\frac{15}{62}.
\]
\end{proposition}
\begin{proof}
Use either of the two signed \(+25\) surgeries in
Proposition~\ref{prop:v5-35574}. The order-five character sending the
surgery meridian to \(a\in\mathbb Z/5\) has finite Casson--Gordon
defect, by \cite[Theorem~6.7]{CimasoniFlorens},
\[
 \sigma_J(e^{2\pi i a/5})-1+\frac{2\cdot25}{25}a(5-a).
\]
Up to inversion the nonzero values of \(a\) are \(1,2\).
In both marked diagrams the Levine--Tristram signatures are
\((-4,-8)\), so the signed defects are \((3,3)\). The nullities
are zero. The supplement recomputes the signatures from each
literal surgery-knot diagram: pass to a descending diagram and
undo the crossing switches, using the sign of the normalized
symmetric Alexander evaluation to distinguish a zero change
from a change of two in the crossing-prescribed direction
\cite[Proposition~3]{ConwayLTS}. The sign test follows from
\(\det H_J(z)=(z+z^{-1}-2)^g\Delta_J(z)\), with
\(\Delta_J(1)=1\). At the primitive fifth roots this determinant
never vanishes, since reducing modulo \(1-\zeta_5\) sends
\(\Delta_J(\zeta_5)\) to \(1\). The calculation is therefore
in exact arithmetic. The surgery identifications and their
orientations are inputs from Proposition~\ref{prop:v5-35574},
not inferred from agreement of the signatures.

The finite-to-additive comparison has error at most one at zero
nullity \cite[Section~2, especially Example~2.6]{MillerAmphi}.
Thus every nontrivial order-five character has \(\sigma_1\tau\ge2\)
in this orientation. If \(nK\) were locally flat slice, its
metabolizer in \((\mathbb Z/25)^n\) would have quotient of order
\(5^n\). A nonzero order-five character of that quotient has
at least one nontrivial coordinate, and every other coordinate
has contribution either zero (the trivial character) or at
least two. Additivity contradicts sliceness. The smooth
genus-one surface in Proposition~\ref{prop:v5-35574}
provides the upper bound for one copy.

The signed surgery gives cyclic double-cover homology of order 25,
and the ordinary signature of \(K\) is zero. The preceding comparison
on each individual summand gives precisely the hypothesis of
Appendix~\ref{app:five-primary} with \(c=2\). Its estimate yields
\(62\topg(nK)\ge15n+2\) and the stable bound.
\end{proof}

In contrast, for \texttt{19nh\_000038979} the marked \(+25\)
surgery gives signatures \((-6,-10)\), and the defects \((1,1)\)
do not exceed the comparison error. This is a non-detection,
not evidence of sliceness. The two \(35574\) signature
calculations and this control replay in the update supplement.
\subsection{Filtered Lee pairings on a fixed set of 27 rows}\label{subsec:filtered-lee}

We tested the fixed cohort of 27 knots whose recorded smooth genus
interval was \([0,1]\) before Proposition~\ref{prop:v5-35574}, together
with their mirrors. The roster includes \texttt{19nh\_000035574}. Requiring the two entries of an
ordinary Grlj pair to extend to the Lee complex discards ten of the
54 chosen pairs, even over \(\mathbb Q\). Nevertheless, every diagram
admits an integral pair of value one satisfying both lift conditions.
We give the full calculation because an obstruction to extending a
chosen pair can be mistaken for an obstruction to slicing.

\paragraph{The two pairings.}
Write \(H^\pm=\mathrm{KH}^{0,\pm1}(K;\mathbb Z)\) in the unreduced
theory. In the notation of the smooth screen in
Section~\ref{subsec:screen-update}, put
\[
 A=\ker(e|_{H^+})\cap\ker(\mathrm{Sq}^2\rho),\qquad
 \Gamma=\{g\in\operatorname{Hom}(H^-,\mathbb Z):
 g e|_{\mathrm{KH}^{2,3}}=0\}.
\]
Here \(x\) denotes the ordinary marked action and \(X\) its Lee
deformation. Use \(D=d+\Phi\), with \(\Phi\) raising quantum degree by
four, \(X^2=1\) and \(\Delta X=X\otimes X+1\otimes1\)~\cite{ELee}.
For \(k=\mathbb Z,\mathbb Q\) the following conditions use coefficients
in \(k\) for the corrections. The leading data remain integral. Take
a cycle \(z\) representing \(w\in A\) and a functional \(f\) on
\(C^{0,-1}\) killing ordinary boundaries and inducing \(g\in\Gamma\).
In cohomological degree zero require, as applicable,
\[
\begin{array}{lll}
 \mathrm{(U)}& DZ=0,\ Z_1=z, & Z\text{ supported in degrees }\ge1,\\
 \mathrm{(D)}& DY=0,\ Y_{-1}=xz, & Y\text{ supported in degrees }\ge-1,\\
 \mathrm{(F)}& FD=0,\ F_{-1}=f, & F\text{ supported in source degrees }\le-1 .
\end{array}
\]
Let \(U_k,D_k\subseteq A\) and \(F_k\subseteq\Gamma\) denote the
corresponding subgroups, allowing all choices of representatives
and extensions. The integer values \(g(xw)\) on \(U_k\times F_k\)
and \(D_k\times F_k\) give \(J_k\) and \(I_k\), respectively
\cite[Section~2]{LeePairing}. In particular \(U_k\subseteq D_k\)
by \(Y=XZ\).

\paragraph{Fixed companion reference.}
A fixed copy of R12 and the December 27 standalone version are supplied in \path{DG_Companion_Manuscripts_Fixed_Copies_20261227.zip}\hyperlink{dg-replay-A1217}{\textsuperscript{\scriptsize\sffamily A1217}} (members \path{Lee_R12/Lee_Pairing_Concordance_R12.pdf}\hyperlink{dg-replay-L349}{\textsuperscript{\scriptsize\sffamily L349}} and \path{Lee_20261227/Lee_Grlj_Pairing_20261227.pdf}\hyperlink{dg-replay-L350}{\textsuperscript{\scriptsize\sffamily L350}}); the cited mathematical statements in Sections 2--5 are unchanged. No public preprint identifier is asserted for this fixed copy.

\paragraph{Finite calculation.}
For each of the 54 diagrams we obtain
\[
 U_{\mathbb Z}=U_{\mathbb Q},\qquad F_{\mathbb Z}=F_{\mathbb Q},
 \qquad xU_{\mathbb Z}=xA,\qquad
 J_{\mathbb Z}=I_{\mathbb Z}=J_{\mathbb Q}=I_{\mathbb Q}=\mathbb Z .
\]
Here is the certificate argument. For each upper generator take its
signed cycle \(z_i\), including generators of finite order. Form an
integral trial \(P_i=z_i+z_{i,5}+z_{i,9}+\cdots\) and let \(B\) have
columns \(DP_i\). Choose integral rows \(L_j\) on \(C^{1,5}\) with
\(L_jd=0\) on \(C^{0,5}\). Set \(E_{ji}=L_j\Phi z_i\). Any lift
in (U) requires \(Ea=0\) on its coordinate column \(a\), since
\(dZ_5=-\Phi z\). This condition is independent of the chosen
representative by \(\Phi d=-d\Phi\). It kills torsion.
Conversely, on every diagram \(B\) vanishes on an integral basis
of \(\ker_{\mathbb Z}E\). Thus \(\sum_i a_iP_i\) works integrally
whenever \(Ea=0\). An ordinary boundary change \(dv\) is lifted by
adding \(Dv\). This proves completeness on the entire upper group
before intersecting with \(A\).

\paragraph{Why the dual test is complete.}
Pair complementary resolutions and complementary labels on the
mirror. Multiply by \((-1)^{\sum_j j s_j}\) on the receiving state
\(s\), numbering crossings from zero. The exponents of the two cube
edge signs sum to \(j\) at crossing \(j\), and the displayed factor
changes by \((-1)^j\). The complementary label pairing makes product
and coproduct adjoint in both specializations. This identifies the
mirror complex with the transpose, negating both gradings.
Let \(M\) evaluate the mirror upper cycles on the lower list, and
write \(E_m\) for the mirror matrix above. The free block of \(M\)
has determinant \(\pm1\) on each input. The only ambiguity in a
preimage under \(M\), modulo the presentation relations, is torsion.
In particular
\[
 F_k=\Gamma\cap M(\ker_{\mathbb Z}E_m).
\]
Indeed, every integral leading extension \(f\) corresponds to a
mirror cycle with some coordinate column \(y\) satisfying \(My=g\).
The degree-five equation there requires \(E_my=0\), independently
of the preimage. In fact the supplement gives an integral section \(R\)
on functionals killing lower torsion and verifies \(E_mRM=E_m\).
Thus \(E_my=E_mRg\) for every such \(y\). Conversely the integral mirror trial on such a
column supplies an allowed functional. No primal square or \(e\)
condition is imposed on \(y\). This argument requires no extension
of an integral functional from a nonsaturated boundary subgroup.

\paragraph{The failed pairs.}
In the following list \(K\) indicates the census diagram and \(m\)
its mirror. An entry gives the failed condition and one nonzero
coordinate of \(Ew\) or \(E_my\) for the archived pair. A dash means
that both (U) and (F) hold for that pair.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Knot & \(K\) & \(m\)\\\midrule
\texttt{18nh\_00000957} & U \(4\) & ---\\
\texttt{18nh\_02583195} & U \(-16\) & F \(-278\)\\
\texttt{18nh\_03342000} & U \(4\) & F \(4\)\\
\texttt{19nh\_000258356} & F \(-8\) & U \(-8\)\\
\texttt{19nh\_000371157} & --- & F \(-36\)\\
\texttt{19nh\_014075619} & F \(-16\) & ---\\
\texttt{19ns\_244} & F \(-4\) & ---\\
\bottomrule
\end{tabular}
\end{center}
In total, 44 archived pairs extend integrally. The rank drops from
\(A\) to \(U_{\mathbb Z}\) on 22 diagrams and from \(\Gamma\)
to \(F_{\mathbb Z}\) on 22 diagrams. To check the
dotted condition, let \(A_0,U_0\) be generator matrices in the upper
presentation and \(T\) the lower relation matrix. The supplement
gives an integer matrix \(P\) for each diagram satisfying
\[
       [\,xU_0\mid T\,]P=xA_0 .
\]
Thus \(xA=xU_{\mathbb Z}\), including lower torsion. For each
\(w\in A\) choose \(u\in U_{\mathbb Z}\) with \(xw=xu\) and write
\(xz_w-xz_u=dv\). Then \(XZ_u+Dv\) proves (D) for \(w\).
Consequently the four failures of (U) still permit the original
dotted pair. The six failures of (F) rule out the chosen pair for both
ideals.

For example, on \texttt{19nh\_000035574} the fourth upper generator
and the negative of the third have the same dot and both pair to
one with the second lower coordinate functional. The first row of
\(E\) takes values \(4\) and \(0\), respectively. The latter pair
extends integrally. More generally, after replacing the ten failed pairs, the witnesses satisfy
\(DZ=0\), \(FD=0\) and \(F(XZ)=f(xz)=1\) in every direction.
Scaling gives all integer values. Thus none of the 27 genus
intervals is shortened.

\paragraph{From mirrors to concordance inverses.}
Reversing the oriented traversal preserves the crossing signs,
the marked cube and the square condition. In the visit formula for
\(e\) \cite[(2.1)]{Grlj} it preserves the parity factor and reverses
the order of the two reverse saddles. Distinct reverse saddles
anticommute and repeated ones compose to zero. Thus reversal changes
\(e\) to \(-e\) and preserves both kernel conditions and the lifts.
The unit on the mirror therefore gives a unit on the reverse mirror,
the inverse in smooth concordance.

Let \(K_1,\ldots,K_{27}\) denote the 27 knots in the fixed generator roster recorded by the 54-direction certificate,
selected when their smooth intervals were all \([0,1]\). In the smooth oriented
concordance group \(\mathcal C_{\rm sm}\), set
\[
 G_{27}=\langle [K_1],\ldots,[K_{27}]\rangle,\qquad
 H_k=\{[R]\in\mathcal C_{\rm sm}:J_k(R)=J_k(-R)=\mathbb Z\}.
\]

\begin{leecor}[Translation by the subgroup generated by the 27 knots]
We have \(G_{27}\subseteq H_{\mathbb Z}\subseteq H_{\mathbb Q}\).
For every oriented knot \(L\), every \(n_1,\ldots,n_{27}\in\mathbb Z\)
and every knot \(R\) representing \(\sum_{i=1}^{27}n_i[K_i]\),
\[
 I_k(L\#R)=I_k(L),\qquad J_k(L\#R)=J_k(L)
 \qquad (k=\mathbb Z,\mathbb Q).
\]
In particular all four ideals descend to functions on
\(\mathcal C_{\rm sm}/G_{27}\).
\end{leecor}

\begin{proof}
By two-sided transfer \cite[Theorem~4]{LeePairing}, the ideals depend
only on the concordance class. The integral units on both signs of
each \(K_i\) give \(J_{\mathbb Z}(\pm K_i)=\mathbb Z\).
Write a signed sum as a connected sum of copies of \(K_i\) or \(-K_i\),
with the unknot for the empty sum. Iterating
\(J_k(A)J_k(B)\subseteq J_k(A\#B)\) \cite[Theorem~8]{LeePairing}
gives an integral unit for that sum and, by negating all coefficients,
for its inverse. Transfer gives the same units on \(R\) and \(-R\).
Integral corrections are also rational corrections, so
\(H_{\mathbb Z}\subseteq H_{\mathbb Q}\).

For \(V=I_k\) or \(J_k\), the inclusion
\(V(A)J_k(B)\subseteq V(A\#B)\) applied twice gives
\[
 V(L)\subseteq V(L\#R)\subseteq V(L\#R\#(-R))=V(L).
\]
The last equality uses smooth concordance cancellation and transfer
\cite[Corollary~9]{LeePairing}.
\end{proof}

Taking \(L\) to be the unknot gives the unit ideal throughout
\(G_{27}\). These tests do not themselves narrow any smooth genus interval and
does not determine the orders of the generators. Only the concordance
consequence uses the companion theorems; the four-ball genus,
sliceness, and rank conclusions of this article do not rely on them.
The 54 units and the ten
failures of selected pairs were established directly on diagrams.
\paragraph{Scope of three auxiliary audits.}
The direction-dependent exterior-cube correction audit concerns a
different question from the fixed 64-direction Grlj screen. Its
eight-crossing witness rules out support radius six under the specified
mark and splitting conventions and achieves radius seven on that
example. It does not change a row of the census table. The
half-integral-surgery companion supplies separate rational-ball tests
for a family of torus-knot surgeries; these are not the two integral
presentations in Proposition~\ref{prop:v5-35574}. The comparison of
maximizing metabelian characters under a ribbon concordance has a
further limitation: an extending character need not keep its order,
and non-descending characters can have nonzero twisted nullity.
It neither excludes an arbitrary smooth concordance nor supplies a new
census classification. Archive identities, replay scopes, and remaining
checks are listed in the supplement.

\subsection{A different obstruction for disk exteriors}
Write \(X_D\) for the exterior of a locally flat slice disk \(D\).
Here \emph{homotopy ribbon} requires a surjection
\(\pi_1(S^3\setminus K)\to\pi_1(X_D)\).
For \emph{integral Alexander-homology ribbon} the analogous surjection
is required on \(H_1(-;\mathbb Z[t^{\pm1}])\), with meridional
coefficients in both cases. Ordinary integral homology is not the
condition meant here. A homotopy-ribbon disk induces the integral
Alexander surjection, and the latter implies the corresponding
rational surjection by flatness of \(\mathbb Q\) over \(\mathbb Z\).
These conventions agree with those of Park--Powell~\cite{ParkPowell}.

\begin{proposition}\label{prop:cohort-ribbon}
Of the 47 genus-two rows whose topological four-ball genus remains in
\([0,1]\), eight are neither locally flat homotopy ribbon nor integral
Alexander-homology ribbon. In fact no locally flat disk for any of
these eight induces a surjection even over \(\mathbb Q[t^{\pm1}]\).
\end{proposition}
\begin{proof}
Appendix~\ref{app:genus-two-data} establishes the necessary class-three
condition for a rational Alexander surjection. For the eight listed
rows each admissible rational quotient fails that condition.
The exact augmented-rank recheck starts from the stored marked
presentations and is supplied in \path{anc/ribbon/}\hyperlink{dg-replay-L008}{\textsuperscript{\scriptsize\sffamily L008}}.
\end{proof}
No positive genus bound follows from this proposition. The 21 rows known to be topologically nonslice of course
admit no disk of either ribbon type. The separate ribbon-test receipts
retain their original scope and do not use the new single-slice lower bounds.
Appendix~\ref{app:slice-ribbon-status} separates known slice knots,
unresolved ribbon status, and ribbon obstructions without a sliceness verdict.

\subsection{Eighteen independent census classes}
\label{sec:rank-eighteen}
\begin{theorem}\label{thm:rank-eighteen}
The following census knots represent linearly independent classes in the
locally flat topological concordance group:
\begin{center}\small
\begin{tabular}{ll}
\toprule
Seifert genus one & Seifert genus two\\
\midrule
\texttt{19nh\_000000156} & \texttt{16n481747}\\
\texttt{18nh\_00000707} & \texttt{19nh\_000004248}\\
\texttt{18nh\_00001632} & \texttt{18nh\_00000752}\\
\texttt{K15n115646} & \texttt{K15n77799}\\
\texttt{16n800378} & \texttt{18nh\_00004122}\\
\texttt{19ns\_018} & \texttt{18nh\_00001818}\\
\texttt{19ns\_006} & \texttt{18nh\_00056476}\\
 & \texttt{19ns\_157}\\
 & \texttt{17nh\_0013937}\\
 & \texttt{19nh\_000046165}\\
 & \texttt{18nh\_00031324}\\
\bottomrule
\end{tabular}
\end{center}
This is an ordinary concordance result, not an independence statement
modulo \(\mathcal F_{1.5}\) or a direct-summand claim.
\end{theorem}

\begin{proof}
The full marked-character proof, including the rank-thirteen input,
is in the companion rank-eighteen proof and its frozen parent source.
We describe the two additional prime blocks. The primary reduction
removes the noncyclic \(\mathbb Z/3\oplus\mathbb Z/27\) summand
by the metabelian divisibility test and removes the first three
genus-one species by the two linear-primary signature tests.
It leaves cyclic \(p^2\)-blocks at \(p=3,5,7\).

Let \(R=\mathbb Z/p^2\), and let \(M\leq R^n\) be the character
metabolizer of a hypothetical slice sum in either of the first two prime
blocks. The signed real-valued Casson--Gordon contributions \(F_i\)
sum to zero on \(M\); each restriction \(v\mapsto F_i(pv)\) on
\(\mathbb F_p\) is nonzero and \(F_i(0)=0\). If
\(M\cong R^b\oplus(\mathbb Z/p)^c\), then \(2b+c=n\). On
\(S=\{v:pv\in M\}\), the Fourier support of each coordinate term
lies on the line spanned by its coordinate form. The sum on each
nonzero projective line must vanish (its nonconstant Fourier
coefficients vanish and its value at the origin is zero). If there
are \(h\) such lines, \(n\geq 2h\geq 2\dim S\geq n\).
Thus \(M\) is free and the reduced coordinates split into
pairs. Lift a line supported on a chosen pair to \(z\in M\), with
pair entries \(1,u\) for a unit \(u\). For fixed \(a\in R\), average
over \(az+w\) as \(w\) varies in the torsion subgroup on the other
pairs. This precisely cancels those pairs, even when the chosen lift
has nonzero outside coordinates. Hence
\(F_i(a)+F_j(ua)=0\) for every \(a\), with the same \(u\).

Equal species cannot pair since their torsion contributions have
the same nonzero sign. For a mixed pair involving a genus-two species,
pick its primitive character at a private simple unit root of the
twisted Alexander polynomial. The other member of its pair is
primitive, and all outside coordinates have order dividing \(p\).
The archived exact polynomial comparisons show odd total local
multiplicity at that root. This contradicts the local parity condition
for the \emph{same} extendible character: on the unbranched double cover
of the disk exterior, duality over the local Laurent ring gives even
boundary length, and gluing across the lifted meridional annuli adds
the individual lengths. For the remaining two genus-one pair types,
Gilmer's signature formula rules out 46 of the 52 signed unit choices
by their fractional parts, and all six remaining choices modulo eight.
Thus the \(3\)- and \(5\)-primary blocks are empty. The residual relation
among the fixed rank-thirteen list vanishes by its independence proof.
\end{proof}

\paragraph{Reproduction.}
The archive \path{DG_Rank18_Reproduction.zip}\hyperlink{dg-replay-A1632}{\textsuperscript{\scriptsize\sffamily A1632}} contains the full
companion proof and frozen rank-thirteen input. Its
\path{report/minors.json}\hyperlink{dg-replay-L009}{\textsuperscript{\scriptsize\sffamily L009}} records the twenty twisted determinant
comparisons, \path{report/geometry.json}\hyperlink{dg-replay-L010}{\textsuperscript{\scriptsize\sffamily L010}} the eight marked curves,
and \path{report/units.json}\hyperlink{dg-replay-L011}{\textsuperscript{\scriptsize\sffamily L011}} the signed unit tests. These finite checks
supply inputs to the metabolizer argument; they are not a bounded
search over candidate concordance relations.
\section{Locally flat double sliceness: cyclic-cover obstructions}
\label{sec:double-slice}

Double sliceness asks whether a knot is an equatorial section of an
unknotted two-sphere in \(S^4\). In the locally flat category it is
stronger than bounding a locally flat disk in \(B^4\). Consequently
the seven Seifert-genus-one knots considered above, including \(C\),
are not locally flat doubly slice. The following test also applies
when single sliceness fails to be decided, or is already known.

\begin{lemma}\label{lem:double-slice-deck}
Let \(q\) be a prime power. If \(K\) is locally flat doubly slice, then
\(H_1(\Sigma_q(K);\mathbb Z)\) is a direct sum of two isomorphic
abelian groups that are separately invariant under the deck action.
In particular, every primary cyclic multiplicity is even. If \(q\)
is prime and \(p\ne q\) is prime, then
\[
 \dim_{\mathbb F_p}H_1(\Sigma_q(K);\mathbb F_p)
     \equiv 0\pmod{2\operatorname{ord}_q(p)}.
\]
\end{lemma}
\begin{proof}
The splitting is \cite[Theorem~3.2(1)--(2)]{LivingstonMeier}.
Upon reducing the two summands modulo \(p\), their dimensions are
equal and neither has a deck-fixed vector: multiplication by \(t-1\)
is invertible on the \(\mathbb F_p[t^{\pm1}]\)-Alexander module since
its order satisfies \(\Delta_K(1)=\pm1\). It remains invertible on
the quotient by \(t^q-1\), which is the homology of the cyclic branched
cover with its deck action. In characteristic \(p\ne q\) the
polynomial \(t^q-1\) is squarefree, and each irreducible factor
other than \(t-1\) has degree \(\operatorname{ord}_q(p)\).
Each summand therefore has dimension divisible by this degree.
\end{proof}

\begin{proposition}\label{prop:double-slice-68}
Of the fixed 68 Seifert-genus-two census knots in this paper, 64 are
not locally flat doubly slice. The following four are undetermined
by the tests of this section:
\[
\begin{gathered}
 \texttt{18nh\_00007606},\quad\texttt{18nh\_02583195},\quad
 \texttt{19nh\_000000055},\quad\texttt{19nh\_000056294}.
\end{gathered}
\]
\end{proposition}
\begin{proof}
For a Seifert matrix \(V\), imposing \(t^q=1\) on the Alexander
presentation \(tV-V^T\) gives the integral block matrix
\(P_q\otimes V-I_q\otimes V^T\), where \(P_q\) is cyclic
permutation of the standard basis. This presents the branched
homology: passing to the cyclic exterior adds a meridional
\(\mathbb Z\) summand, which is killed by branched filling.
Unimodular changes and integral S-equivalence preserve the
presentation module. We check the Smith forms against the
Alexander-polynomial resultant, and independently compute the
degree-two and degree-three cyclic exterior homologies from the
pinned planar diagrams. In the exterior computation the lifted
meridian is primitive, as shown by the meridional homomorphism
divided by \(q\), so the torsion part is the branched homology when
the first Betti number is one.

At \(q=2\), 50 knots have an odd primary cyclic multiplicity. Among
the other 18, exactly 14 have degree-three branched homology with
2-primary group \((\mathbb Z/4)^2\); nine have integral homology
\((\mathbb Z/4)^2\) and five have \((\mathbb Z/28)^2\). Thus their
modulo-2 first homology has dimension two, not a multiple of four,
as required by Lemma~\ref{lem:double-slice-deck}. Neither necessary
condition used here detects the remaining four, including in the
additional degrees listed in the supplement. No positive double
slicing conclusion is drawn from non-detection. The row-level
homology groups, exact script and native-diagram replay appear in
\path{anc/double_slice/}\hyperlink{dg-replay-L012}{\textsuperscript{\scriptsize\sffamily L012}}.
\end{proof}

\begin{proposition}\label{prop:double-slice-bch}
The knots \texttt{19nh\_000000055} and \texttt{19nh\_000056294}
are not locally flat doubly slice. Thus the total for this genus-two
cohort is 66 exclusions; the two rows \texttt{18nh\_00007606} and
\texttt{18nh\_02583195} remain open here.
\end{proposition}
\begin{proof}
Suppose the two disks glue to an unknotted sphere, and write \(W_+\)
and \(W_-\) for their exteriors. Their union along the knot exterior
\(E\) has the homotopy type of a circle and the maps respect the
meridional coefficient system. With
\(\Lambda=\mathbb Q[t^{\pm1}]\), the union has zero homology in
degrees 1 and 2, since its infinite cyclic cover is contractible.
Mayer--Vietoris now gives
\[
 H_1(E;\Lambda) \xrightarrow{\ \cong\ }
 H_1(W_+;\Lambda)\oplus H_1(W_-;\Lambda).
\]
Passing from \(E\) to zero surgery does not change the Alexander
module: a lift of the longitude bounds a lift of the Seifert surface.
In particular both disk-exterior maps are surjective and their
kernels are complementary. By duality for a surjective disk exterior
map (Appendix~\ref{app:genus-two-data}), the kernel and quotient
have equal rational dimension, so each quotient here has dimension two.

For each knot the module has degree four and two distinct irreducible
reciprocal quadratic factors. For \texttt{19nh\_000000055} they are
\(t^2-t/2-1\), \(t^2+t/2-1\), made monic; for
\texttt{19nh\_000056294} they are \(t^2-t-1\), \(t^2+t-1\).
A pair of dimension-two quotients giving the displayed isomorphism
must use each simple factor once. The class-three
Alexander-surjectivity test of Appendix~\ref{app:genus-two-data}
gives coefficient and augmented ranks \((4,5)\) for each quotient
of the first knot. For the second knot the respective pairs are
\((7,8)\) and \((7,7)\), in the factor order above. Thus the first
knot admits neither quotient and the second cannot supply both.
The supplemental replay recovers the equations from the native
diagrams. For the second knot this does not rule out a single
disk realizing the other branch.
\end{proof}

\paragraph{The surviving quotient of \texttt{19nh\_000056294}.}\phantomsection\label{par:surviving-56294}
Write \(M_K\) for zero surgery and \(F=\langle x,y\rangle\) for the free
group of rank two. There is a meridian-preserving epimorphism
\[
 \pi_1(M_K)\longrightarrow F\rtimes_\phi\langle m\rangle,\qquad
 \phi=\operatorname{Inn}(yx)\circ(x\mapsto y,\ y\mapsto xy^{-1}),
 \qquad mfm^{-1}=\phi(f).
\]
In particular the quotient with order \(t^2+t-1\) passes the
meridian-equivariant nilpotent lifting test of Appendix~\ref{app:genus-two-data}
at every finite class, even with the preferred longitude killed.

\begin{proof}
Use the ordered PD in \path{anc/ribbon/DG_genus2_source_rows.csv}\hyperlink{dg-replay-L013}{\textsuperscript{\scriptsize\sffamily L013}}.
Number the outgoing under-arcs by the one-based row numbers of the PD.
For an ordered crossing \((a,b,c,d)\), the arc labels of the incoming,
over and outgoing edges are \(i,o,j\), respectively. With edge indices
cyclic modulo 38, take \(\epsilon=1\) if \(d=b+1\) and \(-1\) otherwise,
and use \(m_j=m_o^\epsilon m_i m_o^{-\epsilon}\).
Send \(m_i\) to \(g_i m\). Uppercase letters denote inverses and
\(1\) denotes the empty word. The successive \(g_i\) are
\[
\begin{array}{c|lllll}
1\text{--}5   &\mathtt{yxyXXY}&\mathtt{XyxyXY}&\mathtt{Y}&\mathtt{yXY}&\mathtt{XYY}\\
6\text{--}10  &\mathtt{Y}&\mathtt{xyxY}&\mathtt{yxyxyXXXY}&\mathtt{yXY}&\mathtt{yxyXY}\\
11\text{--}15 &\mathtt{XY}&1&\mathtt{XYxY}&\mathtt{XXYXyxyXY}&\mathtt{XY}\\
16\text{--}19 &\mathtt{yxyXY}&\mathtt{Y}&1&\mathtt{x}&
\end{array}
\]
Substitution gives \(g_o\phi(g_i)=g_j\phi(g_o)\) for positive
\(\epsilon\) and \(g_i\phi(g_o)=g_o\phi(g_j)\) otherwise, by free reduction.
For clarity, in traversal order from edge 1 the signed over-arc indices are
\[
 (-16,4,-17,18,-10,-12,-3,-4,16,-5,3,-15,-11,-9,-18,-6,15,1,-10).
\]
The reversed product of these signed meridians transports the starting
meridian around the diagram. Multiplication by \(m_{18}^7\) corrects
its exponent to zero, giving a preferred longitude up to inversion.
Its image reduces to \(1\). The images of \(m_{18},m_{19}m_{18}^{-1}\)
and \(m_{18}m_3^{-1}\) are \(m,x,y\). On the cyclic kernels the resulting
surjection gives, after abelianization, the matrix
\(\left(\begin{smallmatrix}0&1\\1&-1\end{smallmatrix}\right)\)
for \(t\). Passing to the characteristic lower central quotients of
\(F\) proves the assertion.
\end{proof}
This supplies compatible group maps. Realization by a locally flat
disk exterior remains open here, as does locally flat sliceness.
The independent smooth genus bound and the obstruction to double
sliceness are unchanged.

\subsection{Exact values and bounds for the doubly slice genus}\label{subsec:exact-ds}
Write \(g_{\rm ds}^{\rm top}(K)\) for the minimum genus of an unknotted
locally flat closed surface in \(S^4\) having \(K\) as an equatorial section.
The two pieces of such a surface each bound \(K\) and their genera add.
Conversely, a topological superslice surface of genus \(g\) doubles to
an unknotted surface of genus \(2g\). Feller--Lewark~\cite[Corollary~1.7]{FLCyclic} identifies the topological superslice genus
with \(g_{\mathbb Z}\). Thus
\[
2g_4^{\rm top}(K)\le g_{\rm ds}^{\rm top}(K)\le 2g_{\mathbb Z}(K).
\]
Consequently \(g_{\rm ds}^{\rm top}=2\) for each of the seven genus-one knots (including \(C\)) from Section~\ref{sec:cohort} and for each of the twenty-one genus-two cohort knots for which
\(g_4^{\rm top}=1\) is proved. Theorem~\ref{thm:g3-sixty-two}
gives another 62 exact values of two in Seifert genus three, so this
paper proves this exact value for \(7+21+62=90\) distinct census knots.
For the other 45 genus-two knots
excluded from topological double sliceness the bounds are \(1\le
g_{\rm ds}^{\rm top}\le2\); for the two remaining rows they are \(0\le
g_{\rm ds}^{\rm top}\le2\). The same
inequalities and the previously computed bounds give
\(g_{\rm ds}^{\rm top}(3C)=g_{\rm ds}^{\rm top}(4C)=4\) and
\(g_{\rm ds}^{\rm top}(2\cdot18\mathrm{nh}00001632)=2\).

\clearpage
\section{A cyclic Alexander-module family in Seifert genus three}
\label{sec:genus-three}
The genus-one arguments use a single derivative curve, whereas in
higher genus a full derivative is a link and the possible systems of
curves and metabolizers need not be exhausted by the same tests.
The genus-two section already uses additional surgery and
disk-exterior obstructions. Here we develop the latter approach
systematically for a marked cyclic Alexander-module family, without
assuming that the derivative method ceases to apply in genus three.
A marked derivative example treated later in this section
illustrates the complementary geometric approach.

The archived version-1 data of Dunfield--Gong~\cite{DG} contain
301 Seifert-genus-three knots with unresolved topological slice status;
180 also have unresolved smooth slice status in that archive.
Of the 229 with Alexander polynomial an associate of \(p^2\), where
\(p=t^2-t+1\), the integral tests determine that 85 modules are cyclic and 144
are noncyclic.
These counts describe the archived input, not the current literature.

\begin{theorem}\label{thm:genus-three-eleven}
Each of the fourteen knots in Table~\ref{tab:genus-three-eleven} has
integral Alexander module \(\mathbb Z[t^{\pm1}]/(p^2)\) and does
not bound a locally flat disk in the standard \(B^4\).
\end{theorem}

\begin{proof}
\emph{The integral module.}
For each original diagram, the reduced abelianized Wirtinger Fox
matrix has determinant an associate of \(p^2\); its adjugate shows
that \(p^2\) annihilates the module. Modulo \(p^2\), integral Hermite
normal form shows that a marked element and its first three
\(t\)-translates, together with the relations, span the underlying
integral lattice. The resulting map from
\(\mathbb Z[t^{\pm1}]/(p^2)\) is an isomorphism: it is surjective,
the rational dimensions agree, and the source is torsion-free over
\(\mathbb Z\). For the census count we use a complete test. Let \(A\) have
order \(p^2\). The group \(A/pA\) is computed by the Smith form of
the integral relation matrix obtained by substituting
\(\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\)
for \(t\) in the Fox presentation. If \(A\) is cyclic, its
presentation ideal is generated by its order \(p^2\), so
\(A/pA\cong\mathbb Z^2\). Conversely, if \(A/pA\cong\mathbb Z^2\)
as an abelian group, it is torsion-free of rank one over the
Eisenstein integer ring \(\mathbb Z[t]/(p)\). That ring is a PID,
so \(A/pA\) has a generator as a module over it. Any lift \(x\)
satisfies \(A=\mathbb Z[t^{\pm1}]x+pA\); using \(p^2A=0\) gives
\(A=\mathbb Z[t^{\pm1}]x\). Both Fox deletions yield the same
Smith invariants in all 229 rows. This adds two cyclic rows
and resolves the other 77 previously inconclusive rows as
noncyclic. Cyclicity alone does not imply any sliceness conclusion.

\emph{The two cases for the disk exterior.}
For the complementary prime-order stable-norm criterion in arbitrary
cyclic-cover degrees, see Brejevs~\cite[Theorem~1]{BrejevsStableTAP};
the present argument uses the indicated integral 2-adic kernel
alternatives and allows enlargement of the character order.
Use the disk-exterior lemmas of Proposition~\ref{prop:fv-seven};
their proofs for the marked cyclic boundary module are in
\path{anc/genus_three/first_ten/Disk_Exterior_Lemmas_Audit.pdf}\hyperlink{dg-replay-L014}{\textsuperscript{\scriptsize\sffamily L014}},
pp.~3--7. For a hypothetical locally flat disk, let \(K_s\) be the
kernel of the map from the boundary Alexander module \(A_s\) to
that of the exterior, with coefficients modulo \(2^s\). Here
\(A_s=(\mathbb Z/2^s)[t^{\pm1}]/(p^2)\), and duality gives
\(|K_s|=2^{2s}\). In case F the inverse image of \(K_s\) in the
completed module is contained in twice that module for some \(s\),
so every sign descends to the boundary image. Otherwise every
kernel has nonzero reduction modulo two, and the kernel-size
condition and \(t\)-invariance make it the ideal generated by
\(p+a+bt\) with \(a,b\) even. Indeed projection onto the last two
coordinates in the basis \(1,t,p,tp\) is an isomorphism on the
kernel. In the quotient \((a+bt)^2=0\); after dividing out the
common power of two the residual linear polynomial is a unit,
by irreducibility of \(p\) modulo two. Comparing levels \(2s\)
and \(s\) thus gives \(K_s=pA_s\). In this case V every character
of \(A_2/(p)\) descends at precision four.

The chosen F sign or V order-four character extends from the
boundary image to the disk module at the indicated finite
precision with values in the group of all \(2\)-power roots of
unity; its order may increase. On a cover of degree \(6m\) with
\(t^{6m}\) acting trivially on that finite disk module, it is
deck invariant and gives a unitary coefficient system with an
independent Laurent variable \(w\). Let \(E\) be the
\(2\)-power cyclotomic field of the extension. Reduction at a
prime over two gives the untwisted acyclic disk-exterior
reference complex over \(\mathbb F_2(w)\); the rank inequalities
on minors give acyclicity over \(E(w)\). At an involution-fixed
prime the localized boundary first homology has even length:
the kernel of inclusion is the conjugate dual of its quotient
by the local duality argument cited above.

\emph{The two contradictions.}
The supplement specifies the F and V characters, both invariant
on the sixfold boundary cover. The extension argument above
uses the disk-exterior kernel, not a finite linking metabolizer
for a sixfold branched cover. The two Fox deletions and the
uncontracted six-sheet calculation yield the displayed
quadratic with multiplicity one, up to a Laurent unit and a
power of \(z-1\). For \(az^2+bz+a\), the indicated odd prime
has odd valuation in \(b^2-4a^2\). The quadratic field therefore
ramifies at an odd prime and is not contained in \(E\).
The reciprocal roots \(\alpha,\alpha^{-1}\) are not roots of
unity: they either have distinct absolute values, or their
rational trace \(-b/a\) is not integral. Their \(m\)th powers
are thus distinct conjugates generating the same quadratic
extension over \(E\). The prime for \(\alpha^m\) is fixed by
the unitary involution. Restriction of scalars along \(w=z^m\)
preserves local length one there because the residue degree
is one. The \(z-1\) factors cannot contribute at this prime,
and zero-surgery filling is acyclic there because the
preferred longitude is trivial in the Alexander module and
\(w-1\) is invertible. This contradicts even length in both
cases, proving the theorem.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}l l r l r@{}}
\toprule
Census knot & \(Q_{\mathrm F}(z)\) & \(\ell_{\mathrm F}\)
 & \(Q_{\mathrm V}(z)\) & \(\ell_{\mathrm V}\) \\
\midrule
\texttt{14n4621} & $297 z^{2} + 5582 z + 297$ & 29 & $125 z^{2} - 74 z + 125$ & 11 \\
\texttt{16n312764} & $81 z^{2} - 322 z + 81$ & 5 & $16 z^{2} - 193 z + 16$ & 7 \\
\texttt{16n658612} & $79 z^{2} + 1922 z + 79$ & 5 & $32 z^{2} + 15 z + 32$ & 79 \\
\texttt{16n982575} & $11 z^{2} - 118 z + 11$ & 3 & $16 z^{2} - 17 z + 16$ & 3 \\
\texttt{17nh\_0061594} & $45 z^{2} + 806 z + 45$ & 7 & $16 z^{2} - 137 z + 16$ & 3 \\
\texttt{17nh\_0411385} & $1001 z^{2} + 1486 z + 1001$ & 3 & $113 z^{2} - 930 z + 113$ & 11 \\
\texttt{17nh\_0488833} & $3 z^{2} + 170 z + 3$ & 11 & $949 z^{2} + 1414 z + 949$ & 23 \\
\texttt{17nh\_0834281} & $1215 z^{2} + 4418 z + 1215$ & 7 & $16 z^{2} - 17 z + 16$ & 3 \\
\texttt{17nh\_0920835} & $5551 z^{2} + 8098 z + 5551$ & 3 & $16 z^{2} - 89 z + 16$ & 3 \\
\texttt{17nh\_1907609} & $1705 z^{2} + 10574 z + 1705$ & 19 & $117 z^{2} + 134 z + 117$ & 23 \\
\texttt{18nh\_00038997} & $9 z^{2} + 46 z + 9$ & 7 & $16 z^{2} + 31 z + 16$ & 7 \\
\texttt{18nh\_00143610} & $91 z^{2} - 150 z + 91$ & 83 & $16 z^{2} - 137 z + 16$ & 3 \\
\texttt{18nh\_00581895} & $3 z^{2} - 38 z + 3$ & 11 & $1024 z^{2} + 959 z + 1024$ & 31 \\
\texttt{18nh\_00740603} & $z^{2} + 62 z + 1$ & 3 & $16 z^{2} - 17 z + 16$ & 3 \\
\bottomrule
\end{tabular}
\caption{Fourteen Seifert-genus-three knots excluded by both
disk-exterior cases. Each listed odd prime \(\ell\) has odd valuation
in its quadratic's discriminant. The character vectors and
determinants are in Appendix~\ref{app:genus-three-data}.}
\label{tab:genus-three-eleven}
\end{table}

\begin{corollary}\label{cor:g3-exact-top}
The fourteen knots in Table~\ref{tab:genus-three-eleven} satisfy
\(g_{\mathbb Z}(K)=g_4^{\mathrm{top}}(K)=1\).
\end{corollary}
\begin{proof}
Set \(\Lambda=\mathbb Z[t^{\pm1}]\), with involution
\(\overline t=t^{-1}\), and put \(d=t+t^{-1}-1\).
Since \(p=td\), the Alexander module is \(R=\Lambda/(d^2)\).
The Blanchfield self-pairing of a cyclic generator is \(u/d^2\)
modulo \(\Lambda\), for a uniquely determined \(u\in R\).
Hermitian symmetry makes \(u\) fixed by the involution, and
nonsingularity makes it a unit: the adjoint into the dual of
\(R\), identified with \(d^{-2}\Lambda/\Lambda\), is multiplication
by \(u\) up to involution.

The fixed subring of \(S=\Lambda/(d)\) is \(\mathbb Z\): in the
basis \(1,t\) the involution sends \(t\) to \(1-t\).
For an invariant element of \(R\), first reduce to \(S\), and
then subtract its integral lift. The remainder lies in \(dR\);
multiplication by \(d\) identifies \(S\) with \(dR\)
equivariantly. Thus \(u=a+bd\) with \(a,b\in\mathbb Z\).
As \(a\) is a unit of \(S\) and is rational integral, it is
\(1\) or \(-1\). Change the generator by the unit
\(v=1-abdt\). In \(R\) one has
\[
v\overline v=1-abd(t+t^{-1})=1-abd,\qquad
(a+bd)v\overline v=a.
\]
Consequently the pairing is presented by \(\operatorname{diag}(a d^2,-a)\)
using the inverse-matrix convention. The second entry is a unit
and contributes no Alexander module. Since \(d(1)=1\), the
specialization of this Hermitian presentation has signature zero.
Feller--Lewark~\cite[Theorem~1.1, part~(4)]{FLCyclic} gives
\(g_{\mathbb Z}(K)\le1\), hence \(g_4^{\mathrm{top}}(K)\le1\).
Theorem~\ref{thm:genus-three-eleven} supplies the reverse inequality.
\end{proof}

This proves an exact locally flat genus, not an exact smooth genus. No priority claim or classification of the
other cyclic rows is made.

\paragraph{An order-three calculation for \texttt{14n4621}.}
The double branched cover has first homology \(\mathbb Z/9\);
its two nonzero order-three characters are conjugate. Switching
the eighth crossing of the stored PD diagram unknots it. Lifting
the crossing circle on the unknot side gives a marked surgery
knot in \(S^3\); the distance-two Montesinos filling and the
first-homology order give slope \(\pm9/2\). In the reconstructed
surgery diagram, the Levine--Tristram form at a primitive cube
root has five positive and five negative eigenvalues, hence
signature zero. For positive slope the lens-space calculation
uses the matrix \(\left(\begin{smallmatrix}5&1\\1&2\end{smallmatrix}\right)\)
and meridional character values \((1,1)\) modulo three. Its
finite defect is \(-3+(2/9)(2,2)
\left(\begin{smallmatrix}5&1\\1&2\end{smallmatrix}\right)(1,1)^T=1\).
The surgery formula~\cite{AGL} therefore gives a finite defect of
absolute value one; reversing orientation only changes its sign.
The nullity is zero by cyclicity~\cite[Proposition~2.5]{MillerCG}.
The comparison error of at most one with the additive invariant
\(\sigma_1\tau\)~\cite[p.~5]{MillerAmphi} does not rule out
its vanishing. This finite calculation does not determine the concordance order.
Infinite order follows instead from Theorem~\ref{thm:cyclic-repeated-order}.
\subsection{Extension to sixty-two knots: quartic witnesses and power control}
\label{sec:genus-three-extension}

\begin{theorem}\label{thm:g3-sixty-two}
The fourteen knots of Theorem~\ref{thm:genus-three-eleven} and the
forty-eight additional knots in Table~\ref{tab:g3-additions}
are not locally flat slice. All sixty-two satisfy
\[
g_4^{\mathrm{top}}(K)=g_{\mathbb Z}(K)=1,
\qquad g_{\mathrm{ds}}^{\mathrm{top}}(K)=2 .
\]
For the forty-eight additional knots this proves smooth nonsliceness as
well, but gives no exact smooth four-ball genus or concordance-order
verdict. The same Blanchfield upper bound applies to the other
23 cyclic rows; their topological four-ball genus remains in \([0,1]\)
after this test.
\end{theorem}

\begin{proof}
The marked cyclic module and both original Fox determinants are
checked separately in the supplementary rows listed in
Appendix~\ref{app:genus-three-data}. Use the F/V disk-exterior
dichotomy and the local even-length obstruction in the proof of
Theorem~\ref{thm:genus-three-eleven}. The following refinement supplies
the covering degrees needed for the quartic computations.

Let \(T=t^6\) on the finite disk coefficient group and let its order
be \(2^a u\), with \(u\) odd. The selected boundary character is
\(T\)-invariant. Extend it additively into the Pr\"ufer 2-group and
average its translates under \(T^{2^a}\), dividing by \(u\)
in that group. This leaves the prescribed boundary values unchanged
and gives an invariant extension under \(T^{2^a}\). Thus in the
degree-\(6m\) cover one may take \(m=2^a\); the coefficient field
\(E\) is still 2-power cyclotomic.

In the quadratic case an odd discriminant valuation ensures
irreducibility over \(E\). For rows with another quadratic factor,
the exact companion-power check confirms that the powered obstruction
prime does not collide with a cofactor or the root one. A collision
at a power of two would give a root ratio of 2-power order in the
compositum of two quadratic fields; its order would divide eight.
The supplement checks at the 32nd power, including the degree of the
obstruction prime. Rows with an isolated quadratic also follow directly
from the simple reciprocal-root proof.

For each quartic certificate the reduced determinant is a single
reciprocal quartic \(f\), with multiplicity one. Over a finite field
of prime order \(\ell\equiv1\pmod{32}\), the reduction is
irreducible and the class of \(z^{32}\) has degree four; the
supplement records the exact Frobenius and gcd tests. Since \(\ell\)
splits completely in \(\mathbb Q(\zeta_{32})\), this proves
irreducibility over that field and shows that the 32nd powers of the
four roots are distinct. The splitting field group embeds in
\(S_4\) and hence its intersection with the 2-power cyclotomic
tower has degree at most eight. This intersection is contained
in \(\mathbb Q(\zeta_{32})\): the eighth powers in the cyclotomic
Galois group are the kernel of reduction modulo 32 at every
level at least 32. Thus \(f\) stays irreducible in \(E\).
Moreover any root ratio of 2-power order in the splitting field
has order dividing 32. The four powered roots therefore stay
distinct for every \(m=2^a\); none is one because reciprocals are
distinct. In particular the powered prime is self-conjugate and
restriction of scalars retains exactly one residue field copy in
its localization. The same argument for the isolated surviving
quadratic applies after the exact noncollision check. In both F
and V the odd length contradicts the disk-exterior parity condition.
For example, in the V calculation for \texttt{19nh\_001078378}
the quartic is
\[
16z^4-785z^3-702z^2-785z+16 ,
\]
and one may use \(\ell=193\). This covers a character that the
quadratic test did not detect.

The balanced rank-two Blanchfield presentation in
Corollary~\ref{cor:g3-exact-top} uses only the integral cyclic
module, so it gives the same genus upper bound for the additional
rows. Nonsliceness gives the matching lower bound. Finally,
\(2g_4^{\mathrm{top}}\le g_{\mathrm{ds}}^{\mathrm{top}}\):
both sides of an unknotted surface realizing the doubly slice genus
are bounding surfaces. By the existence of a topological superslice surface of genus
\(g_{\mathbb Z}\), doubling that surface gives the opposite bound
\(g_{\mathrm{ds}}^{\mathrm{top}}\le2g_{\mathbb Z}\)
by Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}.
For the last batch the two witnesses and exact test primes are given
separately in Table~\ref{tab:g3-final-primes}.
\end{proof}
\begin{longtable}{@{}lll@{}}
\caption{Additional genus-three exclusions. All entries admit the marked cyclic module; F and V are independently replayed for each row.}\label{tab:g3-additions}\\
\toprule Knot & Replay batch (Central time) & Witness type \\ \midrule \endfirsthead
\toprule Knot & Replay batch (Central time) & Witness type \\ \midrule \endhead
\texttt{17nh\_0272464} & 19:20 & Quartic \\
\texttt{18nh\_00584421} & 18:50 & Quadratic \\
\texttt{18nh\_00859624} & 19:20 & Quartic \\
\texttt{18nh\_01345121} & 19:20 & Quartic \\
\texttt{18nh\_01412014} & 18:50 & Quadratic \\
\texttt{18nh\_01526756} & 19:20 & Quartic \\
\texttt{18nh\_02153872} & 18:50 & Quadratic \\
\texttt{18nh\_02853261} & 19:20 & Quartic \\
\texttt{18nh\_03853360} & 18:50 & Quadratic \\
\texttt{18nh\_05213171} & 18:50 & Quadratic \\
\texttt{18nh\_06561770} & 19:20 & Quartic \\
\texttt{18nh\_06852752} & 19:20 & Quartic \\
\texttt{18nh\_11305909} & 19:05 & Quadratic \\
\texttt{18nh\_11532310} & 19:05 & Quadratic \\
\texttt{18nh\_15333391} & 19:05 & Quadratic \\
\texttt{19nh\_000128681} & 19:05 & Quadratic \\
\texttt{19nh\_000228758} & 19:05 & Quadratic \\
\texttt{19nh\_000699009} & 19:05 & Quadratic \\
\texttt{19nh\_000875830} & 19:20 & Quartic \\
\texttt{19nh\_001078378} & 19:05 & Quartic \\
\texttt{19nh\_001561948} & 19:05 & Quadratic \\
\texttt{19nh\_001746199} & 19:20 & Quartic \\
\texttt{19nh\_002089207} & 19:05 & Quadratic \\
\texttt{19nh\_002385474} & 19:05 & Quadratic \\
\texttt{19nh\_002392001} & 19:05 & Quadratic \\
\texttt{19nh\_002821581} & 19:20 & Quadratic \\
\texttt{19nh\_003235014} & 19:20 & Quartic \\
\texttt{19nh\_003819949} & 19:20 & Quadratic \\
\texttt{19nh\_003969709} & 19:20 & Quadratic \\
\texttt{19nh\_003969710} & 19:20 & Quadratic \\
\texttt{19nh\_005075949} & 19:20 & Quadratic \\
\texttt{19nh\_006556050} & 19:20 & Quartic \\
\texttt{19nh\_007259424} & 19:20 & Quadratic \\
\texttt{19nh\_007559146} & 19:20 & Quadratic \\
\texttt{19nh\_007627370} & 19:20 & Quadratic \\
\texttt{19nh\_007662393} & 19:20 & Quadratic \\
\texttt{19nh\_007887675} & 19:20 & Quadratic \\
\texttt{19nh\_007937160} & 19:20 & Quadratic \\
\texttt{19nh\_010036048} & 19:35 & Quadratic \\
\texttt{19nh\_011619334} & 19:35 & Quadratic \\
\texttt{19nh\_014661013} & 19:35 & Quadratic \\
\texttt{19nh\_017605668} & 19:35 & Quadratic \\
\texttt{19nh\_019837230} & 19:35 & Quadratic \\
\texttt{19nh\_023338881} & 19:35 & Quartic \\
\texttt{19nh\_033779853} & 19:35 & Quadratic \\
\texttt{19nh\_038177122} & 19:35 & Quadratic \\
\texttt{19nh\_071188493} & 19:35 & Quadratic \\
\texttt{19nh\_115555050} & 19:35 & Quadratic \\
\bottomrule
\end{longtable}
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule Knot & F witness & V witness \\
\midrule
\texttt{19nh\_010036048} & quadratic; odd valuation at 3 & quadratic; odd valuation at 5 \\
\texttt{19nh\_011619334} & quadratic; odd valuation at 11 & quadratic; odd valuation at 5 \\
\texttt{19nh\_014661013} & quadratic; odd valuation at 3 & quadratic; odd valuation at 199 \\
\texttt{19nh\_017605668} & quadratic; odd valuation at 11 & quadratic; odd valuation at 3 \\
\texttt{19nh\_019837230} & quadratic; odd valuation at 5 & quadratic; odd valuation at 31 \\
\texttt{19nh\_023338881} & quadratic; odd valuation at 5 & quartic; split prime 257 \\
\texttt{19nh\_033779853} & quadratic; odd valuation at 5 & quadratic; odd valuation at 3 \\
\texttt{19nh\_038177122} & quadratic; odd valuation at 13 & quadratic; odd valuation at 3 \\
\texttt{19nh\_071188493} & quadratic; odd valuation at 13 & quadratic; odd valuation at 3 \\
\texttt{19nh\_115555050} & quadratic; odd valuation at 7 & quadratic; odd valuation at 479 \\
\bottomrule
\end{tabular}
\caption{The ten final genus-three exclusions. A prime in a quadratic
entry has odd valuation in the discriminant. The quartic entry uses the
Frobenius test of the proof. The polynomials, characters and both
deletion replays are supplied in Appendix~\ref{app:genus-three-data}.}
\label{tab:g3-final-primes}
\end{table}
\subsection{Integral extensions and a marked double-cover test}
\label{subsec:phi6-marked}
The \(229\) entries in this family have zero ordinary signature. Their integral
Alexander modules have the form
\[
 M_m=\langle x,y\mid px=0,\;py=mx\rangle_{\mathbb Z[t^{\pm1}]},
 \qquad p=\Phi_6 .
\]
The pairs \((m,\#)\) are
\((0,27),(1,85),(2,28),(3,75),(4,2),(5,1),(6,10),(9,1)\).
The archived module certificates, which also verify the signature input,
use both Fox deletions. Here \(m=0\) is the rationally split type and
\(m=1\) the integrally cyclic type. The six-fold cover separates all
eight types: for \(m>0\) its first homology is
\(\mathbb Z^2\oplus\mathbb Z/(2m)\oplus\mathbb Z/(6m)\); for \(m=0\)
it is \(\mathbb Z^4\). Indeed \(t^6-1=p(t+1)(t^3-1)\), so its image is
\(-2m(1+\zeta)\mathbb Z[\zeta]x\) in the primitive kernel plane when
\(m>0\), where \(\zeta=e^{\pi i/3}\) and multiplication by \(1+\zeta\)
has elementary divisors 1 and 3. In particular,
\texttt{19nh\_012133697} has \(m=5\) despite having the same double and
triple homology groups as the integrally cyclic rows.

\begin{proposition}\label{prop:phi6-common-prime}
Each of the 229 knots has \(g_{\mathbb Z}(nK)=g_{\rm alg}(nK)=n\) for
\(n\ge1\), in particular \(g_4^{\rm top}(K)\le1\).
Let \(J\) be a connected sum of \(N\) members of this family or
their concordance inverses, allowing repetitions. If one rational
prime divides all their parameters \(m\) (every prime divides 0),
then \(g_{\mathbb Z}(J)=g_{\rm alg}(J)=N\). The same statement holds
for every positive multiple of such a sum with \(N\) replaced by
the number of summands.
\end{proposition}
\begin{proof}
The integral reduction in the accompanying \emph{Extension ideals
and the Z-slice genus} supplement gives the signature-zero
S-equivalent form
\[
 V_a=\begin{pmatrix}0&0&0&1\\0&0&-1&0\\1&0&0&0\\1&1&a&0\end{pmatrix},
 \qquad |a|=m .
\]
In outline, a monic polynomial of breadth four allows elementary
S-reductions to an invertible four-dimensional form. With
\(T=V^{-1}V^T\), the rationally cyclic case has isotropic plane
\(\ker p(T)=\operatorname{im}p(T)\) over \(\mathbb Q\), since
\(T^{-1}p(T)\) is self-adjoint. In the split signature-zero case,
orthogonalizing two Eisenstein lines for \(V+V^T\) gives their
scale factors with product \(-1\) by the determinant (9); thus the
rational Hermitian form is isotropic. Intersecting with the integral
lattice gives a primitive plane in both cases. Both this plane and
its quotient are rank one over the Euclidean ring \(\mathbb Z[\zeta]\).
Choose a quotient lift \(y\) and normalize the kernel generator
\(x\) by \(V(x,y)=0,\ V(x,Ty)=1\). The identity \(VT=V^T\) in the
basis \((x,Tx,y,Ty)\), followed by an integral shear of \(y\) along
\(x\), gives the displayed form and \(p(T)y=ax\). See the supplement
for the integral basis and normalization details.
The restriction on coordinates 1 and 3 has Alexander determinant
\(t\), giving the upper bound of one per summand by
\cite[Corollary~1.5]{FLCyclic}, also after taking concordance inverses.
At \(\zeta\), the signature and nullity of the Hermitianized form
are \((\operatorname{sign}(a),1)\) for \(a\ne0\), and \((0,2)\) for
\(a=0\): eliminating the indefinite block on coordinates 1 and 4
leaves \(\operatorname{diag}(0,a)\). The sum of absolute signature and
nullity is bounded above by twice the algebraic genus, because an
Alexander-trivial plane of dimension \(2h\) contributes at least \(h\)
to each sign count. Additivity at the fixed root proves the lower bound
on identical copies.

For the mixed case reduce each module modulo one maximal ideal above
\((\ell,p)\), for the same prime \(\ell\) in all summands.
Inversion of the concordance class preserves the presentation type
(the involution \(t\mapsto t^{-1}\) preserves the ideal \((p)\)).
Thus the reduced module of \(J\) has dimension \(2N\) over this
residue field. A cyclic-exterior surface of genus \(g\) supplies a
\(2g\)-generator Blanchfield presentation~\cite[Theorem~1.1]{FLCyclic}.
Hence \(g\ge N\), and the sum of the Alexander-trivial planes attains
the matching upper bound. These bounds are not lower bounds for
ordinary four-ball genus.
\end{proof}

\paragraph{Scope of the integral classification.}
For any knot with Alexander polynomial an associate of \(\Phi_6^2\),
the extension ideal over \(\mathbb Z[t]/(\Phi_6)\) has an integer
generator: the nonsplit case has the normal form in the preceding
proof, and the split case has zero extension class. In particular
the abstract extension ideal \((1+t)\), of norm three, is not
realized by such a knot. In the split case with nonzero ordinary
signature, the two definite Eisenstein planes have the same sign,
so the signature has absolute value four. The nonsingular
\(4\times4\) Seifert presentation gives upper bound \(2n\) on the
algebraic genus of \(nK\), and the ordinary signature gives the
matching lower bound. Thus \(g_{\mathbb Z}(nK)=g_{\rm alg}(nK)=2n\)
in that case; it does not occur among the 229 census rows above.
The complete integral classification and its supplementary replay
are included in \path{DG_Phi6_Marked_Pilot_Replay.zip}\hyperlink{dg-replay-A1600}{\textsuperscript{\scriptsize\sffamily A1600}}.

\begin{proposition}\label{prop:phi6-two-lines}
The knots \(15n_{99019}\), \(16n_{218932}\), \(16n_{829217}\), and
\texttt{17nh\_0007872} are not locally flat slice. Each has
\(g_4^{\rm top}=1\) and \(g_{\rm ds}^{\rm top}=2\).
\end{proposition}
\begin{proof}
For each diagram the reduced Goeritz presentation \(G\) has cokernel
\((\mathbb Z/3)^2\). A character is represented by
\(u\in\ker(G\bmod3)\), acting by \(v\mapsto u^Tv\bmod3\).
Its linking-dual class is represented by \(Gu/3\), and is isotropic
exactly when \(u^TGu=0\bmod9\), independently of the chosen lift of
\(u\) and the overall sign of the pairing. The two isotropic lines
are the two metabolizers, and linking duality sends each one to
its annihilator. The checkerboard-to-Dehn presentation identifies
the Goeritz character with region values, and summing the two adjacent
region values gives the Fox arc colors. Subtracting the color of the
base meridian gives the character in the double-cover Schreier basis,
with the sign reversed on the second sheet. Both checkerboards
yield the same two projective character lines. See
\cite{SilverTraldiWilliamsDehn} for the Goeritz presentation from a
Dehn presentation and Appendix~\ref{app:phi6-marked-pilot} for the
diagram checks.

Up to nonzero constants and monomials, the reduced polynomials in
the double-cover variable \(z\) are as follows. Write
\(U=(z-1)^2\) and \(B=z^2+z+1\).
\begin{center}\small
\begin{tabular}{lll}
\toprule
Knot & First line & Second line\\
\midrule
\(15n_{99019}\) & \(U(3z^2+2z+3)\) & \(B\)\\
\(16n_{218932}\) & \(U(3z^2+5z+3)\) & \(B(z-3)(3z-1)\)\\
\(16n_{829217}\) & \(U(27z^2+53z+27)\) & \(B\)\\
\texttt{17nh\_0007872} & \(U(48z^2+95z+48)\) &
\(3z^4-z^3+8z^2-z+3\)\\
\bottomrule
\end{tabular}
\end{center}
Over \(\mathbb Q(\zeta_3)\) the extra quadratics and the displayed
quartic are irreducible and fixed up to units by conjugate
reciprocation. Each occurs once. The factors of \(B\) are individually
fixed as well, since each root lies on the unit circle. Thus every
column shown fails the reduced norm condition of
\cite[Theorem~8.1]{HKL}. There is no surviving metabolizer.
Proposition~\ref{prop:phi6-common-prime} gives the matching topological
four-ball genus upper bound. A genus-one superslice surface exists by
\cite[Corollary~1.7]{FLCyclic}; its double gives the doubly slice
genus upper bound two. The lower bound follows by cutting an
unknotted surface into two bounding surfaces.
\end{proof}

\subsection{Complete marked double-cover screens}
\label{subsec:double-cover-complete}
\begin{proposition}\label{prop:double-cover-complete}
Of the 113 genus-three knots with Alexander polynomial \(\Phi_6^2\)
and double-cover homology \((\mathbb Z/3)^2\), 71 are not locally
flat slice by the marked norm obstruction, including the four of
Proposition~\ref{prop:phi6-two-lines}. Each of the 71 has
\(g_4^{\rm top}=1\) and \(g_{\rm ds}^{\rm top}=2\).
The same obstruction yields seven additional locally flat nonslice
knots at character prime 5, listed in
Appendix~\ref{app:double-cover-results}. No new detections occur at
primes 7, 11, 13 or 17 in the rank-two primary cohort specified there.
\end{proposition}
\begin{proof}
Suppose the \(q\)-primary part of double-cover homology is elementary
of rank two for an odd prime \(q\). Any metabolizer decomposes into
its primary components. Its \(q\)-primary component is a self-annihilating
line, and a \(\mathbb Z/q\)-character kills the other primary components.
In the reduced Goeritz presentation \(G\), the linking dual of the
character \(v\mapsto u^Tv\bmod q\), with \(Gu=0\bmod q\), is \([Gu/q]\).
Its self-pairing is \(u^TGu/q^2\) up to sign. On the elementary primary
component the rescaled linking pairing is a nonsingular binary symmetric
form. Its isotropic lines are either absent or exactly two: an
isotropic vector gives a hyperbolic basis, in which the two lines
are the axes. Each eligible diagram here has two lines. The deck
action is \(-1\) on double-cover homology. Linking duality identifies
each self-annihilating line with its character annihilator. Nonzero
scalar multiples on a line give Galois-conjugate polynomials and
therefore equivalent norm conditions.
 
Use the Dehn-region to Fox-arc marking of
Proposition~\ref{prop:phi6-two-lines} on both checkerboards and calculate
the reduced polynomial with two deletions. In the exact factorization
over \(\mathbb Q(\zeta_q)\), a conjugate-reciprocal fixed factor must
have even multiplicity in a norm, and a conjugate-reciprocal pair
must have equal multiplicities. Failure on both marked lines is
incompatible with every metabolizer in
\cite[Theorem~8.1 and Definition~8.5]{HKL}. The complete checks and
their non-detections are indexed in Appendix~\ref{app:double-cover-results}.
For the detected \(\Phi_6^2\) rows,
Proposition~\ref{prop:phi6-common-prime} gives \(g_{\mathbb Z}=1\),
so the lower bound from nonsliceness gives \(g_4^{\rm top}=1\).
The genus-one superslice surface from
\cite[Corollary~1.7]{FLCyclic} doubles to an unknotted genus-two
surface. Conversely, cutting any unknotted surface along the knot
gives two bounding surfaces of genus at least one. Thus
\(g_{\rm ds}^{\rm top}=2\). The seven prime-5 cases have positive
four-ball genus in both categories; no exact genus or concordance
order is inferred for those seven by this argument.
\end{proof}

\subsection{The cyclic module in higher Seifert genus}
\label{sec:higher-cyclic}
Of 1,053 archived topologically unresolved Dunfield--Gong census rows
of Seifert genus at least four, 755 have Alexander order associated
to \(p^2\), where \(p=t^2-t+1\). Exactly 303 of those have the integral
cyclic module \(\Lambda/(p^2)\), checked in both original Fox presentations
by the Smith criterion used for Theorem~\ref{thm:genus-three-eleven}.
This is an archived census, not an assertion of literature priority.

\begin{lemma}\label{lem:higher-power-witness}
Let \(F(z)\) be a rational monic reciprocal factor of odd exponent
in a marked finite-character determinant on the sixfold cover.
Suppose \(F\) is irreducible over every 2-power cyclotomic field,
no ratio of distinct roots of \(F\) or of a cofactor root and an \(F\)
root has 2-power order, and no \(F\) root has 2-power order. Then
the boundary first homology has odd length at an involution-fixed
prime after every extension required by Theorem~\ref{thm:g3-sixty-two}.
\end{lemma}
\begin{proof}
The odd-order averaging there allows \(w=z^m\) with \(m\) a
power of two. The powered roots are distinct; the powered root
field has the same degree and the powered irreducible factor is
involution-fixed. The change is unramified in characteristic zero
and the induced residue extension has degree one. The odd length
is therefore unchanged. Neither the cofactor nor longitude filling
contributes: the former has no coinciding powered root and the latter
is acyclic since \(w-1\) is a unit there.
\end{proof}

The collision tests use the exact resultant
\(\operatorname{Res}_z(F(z),G(uz))\), excluding every 2-power
cyclotomic divisor of degree at most that of the resultant.
For \(G=F\) remove \((u-1)^{\deg F}\) first; for \(G=z-1\)
test collision with the root one. A sufficient irreducibility
test is exact irreducibility over each of
\(\mathbb{Q}(i),\mathbb{Q}(\sqrt{2}),\mathbb{Q}(\sqrt{-2})\).
Any nontrivial intersection of the root field with the 2-power
cyclotomic tower contains one of these quadratic fields. The tower
is Galois, so trivial intersection preserves the root degree.
Another sufficient test in degree \(d\) is irreducible reduction at a
good prime splitting in \(\mathbb{Q}(\zeta_{4\cdot2^b})\), where
\(2^b\le d<2^{b+1}\). The splitting-field group embeds in \(S_d\),
whose exponent has 2-primary part \(2^b\), so its intersection with
the tower is contained in this cyclotomic field.

The same local-length test can be used with a primitive order-eight
V character. In that case the initial coefficient field is
\(K_8=\mathbb Q(\zeta_8)\), and the factor is required to be fixed
up to units by \(z\mapsto z^{-1}\) together with conjugation of
coefficients. Each finite level of the 2-power cyclotomic tower
above \(K_8\) is cyclic with unique quadratic intermediate field
\(\mathbb Q(\zeta_{16})\), so irreducibility over that quadratic
extension suffices. The collision test is by gcd with the
cyclotomic polynomials over \(K_8\), not by rational divisibility.
A minimal irreducible factor there has degree at least
\(\varphi(2^j)/4\), giving a finite degree bound for these tests.

\begin{theorem}\label{thm:higher-both}
The \HigherBoth\ knots marked \emph{F,V} in
Table~\ref{tab:higher-knot-index} are not locally flat slice.
\end{theorem}
\begin{proof}
The F/V cases of Theorem~\ref{thm:genus-three-eleven} depend on
the cyclic module and its marking, not on Seifert genus. Each
selected character gives an odd local length by
Lemma~\ref{lem:higher-power-witness}, contradicting duality in
the corresponding case. The supplement indexes the integral
module and both independently reconstructed Fox determinants.
\end{proof}

\begin{theorem}\label{thm:higher-orders}
All \HigherTotal\ knots in Table~\ref{tab:higher-knot-index}
have infinite order in locally flat topological concordance.
\end{theorem}
\begin{proof}
For identical copies of the rational cyclic Alexander module,
the Blanchfield residue at \(p\) is a nonzero rational scalar
times \(\sum_i v_i\overline v_i\) over \(\mathbb{Q}(\zeta_6)\).
Its definiteness forces the rational disk kernel into \(pA\)
rationally. Integrally this follows because \(A/pA\) is torsion-free.
Exact \((2)\)-adic completion and compactness, as in
Theorem~\ref{thm:cyclic-repeated-order}, force every sufficiently
deep finite kernel into the inverse image of \(pA+4A\), or \(pA+8A\) for an order-eight character. The V
character of the first summand, trivial on all others, descends;
odd-order averaging preserves its boundary values.
In the cover the lifted meridional annuli and the longitude filling
are acyclic at the witness prime. The other summands, with
untwisted finite character, have no support there: their original
untwisted Alexander orders are supported at sixth roots of unity,
all of which map to one on a cover of degree divisible by six.
Mayer--Vietoris therefore preserves the odd length on the first
summand, contradicting local parity. Rows marked \emph{V; repeated
sum} (including \emph{V8}) use this argument without an F certificate. This does not
assert independence of distinct rows.
\end{proof}

\begin{corollary}\label{cor:higher-genera}
For all \HigherTotal\ knots,
\(g_4^{\mathrm{top}}=g_{\mathbb Z}=1\) and
\(g_{\mathrm{ds}}^{\mathrm{top}}=2\).
\end{corollary}
\begin{proof}
The balanced rank-two Blanchfield presentation of
Corollary~\ref{cor:g3-exact-top} only requires the integral cyclic
module and gives the upper bound one. Nonsliceness gives equality.
Doubling a superslice surface of genus \(g_{\mathbb Z}\) gives the
upper bound two for \(g_{\mathrm{ds}}^{\mathrm{top}}\), and each
half has genus at least \(g_4^{\mathrm{top}}\).
\end{proof}

For example, the independently marked order-eight computations for
\texttt{18nh\_08540794} and \texttt{19nh\_102671890} give the same
reciprocal quartic witness
\[
z^4-\left(\tfrac92+3\sqrt2\right)(z^3+z)
 +\left(\tfrac{55}4-\tfrac{19}2\sqrt2\right)z^2+1 .
\]
It occurs once in each full determinant after normalization,
is irreducible over \(\mathbb Q(\zeta_{16})\), and its powered roots
are separated from those of the remaining quadratic factor and
from the root one. These are separate marked replays, not an
identification of the knots or of their concordance classes.

The other cyclic rows are not proved slice; no exact smooth
four-ball genus is asserted here. For the separate \texttt{15n73236}
CHL computation, the actual image subtorus is
\((u,v)\mapsto(u,v,v)\), surgery nullity is zero, and the exact
Haar average is zero. This does not violate the bound two for
the chosen marked derivative. A separate double-cover norm test
proves that \texttt{15n73236} is not locally flat concordant to
\(13n_{62}\) or its mirror (Appendix~\ref{app:rank18-scope}). This is a
pairwise obstruction and leaves its own locally flat sliceness open.
\paragraph{Scope and non-detections in genera four through seven.}
The complete first-pass disposition of the 1,053 archived rows is
shown below. The count of 222 is an individual verdict: 194 rows
have both F and V witnesses, and the other 28 have the repeated-sum
V obstruction (14 each at orders four and eight). Neither the
Alexander order nor integral cyclicity alone obstructs sliceness.
In the third column the integral module is noncyclic even though
its order matches. The fourth column lies outside the polynomial
hypothesis. These two columns count inapplicable tests, not negative
computations. The last column comprises genuine in-scope rows with
no qualifying certificate; in these rows the available marked
computations did not give the requisite persistent odd length
(or did not cover both branches and gave no repeated-sum obstruction).
An order-sixteen screen for the last column is tracked separately;
unaccepted exploratory data do not change these verdicts.
\[
\begin{array}{c|r|r|r|r|r}
 g_3&\text{archived rows}&\text{noncyclic}
 &\Delta\not\doteq p^2&\text{nonslice, infinite order}&\text{in-scope open}\\ \hline
 4&658&318&127&188&25\\
 5&305&115&129&34&27\\
 6&88&18&41&0&29\\
 7&2&1&1&0&0\\ \hline
 \text{total}&1053&452&298&222&81
\end{array}
\]
The archived \path{Cohort_Disposition.csv}\hyperlink{dg-replay-L015}{\textsuperscript{\scriptsize\sffamily L015}} distinguishes these
outcomes row by row. For the 222, Corollary~\ref{cor:higher-genera}
gives topological four-ball genus one and topological doubly slice
genus two. Genus six has no certified exclusion from this pass;
neither genus-seven row satisfies the integral cyclic hypothesis.
\subsection{A marked genus-three derivative with a nonzero Haar average}
\label{sec:chl-wall-v55}
\begin{proposition}\label{prop:chl-wall-v55}
The knot \texttt{17nh\_0102497} is not locally flat slice and has
\(g_4^{\mathrm{top}}=1\). This calculation does not decide its
concordance order or give an exact smooth four-ball genus.
\end{proposition}
\begin{proof}
The supplement reconstructs the connected genus-three Seifert surface
from the marked exterior, with meridional filling certified as
\(S^3\). Three disjoint oriented circuits of lengths \(9,9,11\)
on that surface give an integral basis of the saturated Seifert
Lagrangian. Their images realize the unique rational Blanchfield
Lagrangian, \(pA_{\mathbb Q}\), in the cyclic module of order \(p^2\).
Indeed over the rational Laurent PID the only half-rank submodule
of this cyclic primary module is its \(p\)-multiple.
The actual coefficient image torus has meridian weights
\((x^{-1},y,y^{-1})\). The link is algebraically split and has the
marked zero framing.

The independent Fox replay reconstructs the exterior and zero-surgery
relation matrices from the marked relators. Both have generic rank
one; their entries have gcd \(p(x)=x^2-x+1\), with a distinguished
entry equal to \(p(x)\) and all two-by-two minors zero. Along
\(y=-1\) the first differential splits by the unit \(y^{-1}-1\).
Thus at each primitive sixth root the local exterior first homology
has two free factors and one simple torsion divisor. The
Cimasoni--Florens localized C-complex presentation
\cite[Corollary~3.6]{CimasoniFlorens} therefore has exactly one
eigenvalue crossing through zero at each wall: over the real
analytic angular parameter, split off the nonsingular corner by
congruence; the remaining block has one simple nonzero elementary
divisor and its rank-one nonzero eigenvalue changes sign.

The only full-measure chambers are the central arc in \(x\) of measure
\(2/3\) and the two outer arcs of total measure \(1/3\), omitting
\(x=1,y=1\) and the walls. Conjugation identifies the outer
signatures, so if the central signature is \(b\in\mathbb Z\),
the outer one is \(b\pm2\). By the pointwise surgery rho formula
\cite[Corollary~4.28]{ToffoliRho} and abelian Fourier decomposition
the marked Haar rho is, up to sign, \(b\pm2/3\ne0\).
The surgery nullity is two. The CHL inequality
\cite[Corollary~10.2]{CHL} for a slice Lagrangian would give
\(3-1-2=0\) as the upper bound for its absolute value.
The existing \(g_{\mathbb Z}\le1\) bound then yields
\(g_4^{\mathrm{top}}=1\).
\end{proof}

\paragraph{Two completed marked CHL non-detections.}
For \texttt{K15n157903}, the original marked derivative with coefficient
weights \((y^2,x,y)\) and an alternate marked derivative each have
signature values \(+1\) and \(-1\) on two chambers of equal Haar
measure. For \texttt{16n679074}, the weights are \((1,y,x)\). The
first component cannot be omitted pointwise. In the exterior with
the other two components zero-filled, the relevant Fox minors for
the meridian and longitude are \(h-1\) and \(h\), where
\(h=(1-y^{-1})(x-y/x)\). Surgery comparison gives a twisted Maslov
term of fixed overall sign times \(\operatorname{sign}(h/(h-1))\)
at generic points, and zero ordinary Maslov term. For the
longitude-filled manifold the two constant-nullity chambers
\(h<0\) and \(h>0\) each have measure \(1/2\).
Evaluate the comparison at points on opposite sides of \(h=0\)
with \(h<1\), joined in the same constant-nullity chamber for the
meridionally filled manifold. The opposite Maslov terms cancel
on averaging, leaving the ordinary signature of the two-component
sublink, which is zero by both checkerboard computations. All three
marked averages are therefore zero. Each has generic zero-surgery
nullity one, giving CHL bound \(3-1-1=1\). These are completed
non-detections for the specified representatives, not sliceness
certificates. The diagrams, chamber and inertia certificates, and
replay are in \path{anc/v57/DG_Genus3_CHL_Two_Haar_Exact_Replay.zip}\hyperlink{dg-replay-A1331}{\textsuperscript{\scriptsize\sffamily A1331}}.

\paragraph{Limits of the other marked pilots.}
For \texttt{18nh\_00007606}, the surviving dual deck line in the
threefold branched cover at seven has eigenvalue two. Both original
Fox deletions give rank 51 for the filled \(52\)-by-\(52\) matrix
over \(\mathbb Q(\zeta_7)\), and the boundary to zero-chains has rank
one, giving twisted nullity zero. Longitude and meridian fillings
have the same rank; this does not determine the signed Casson--Gordon
defect. That branch remains unresolved without a marked surgery or
bounding intersection-form calculation.

In the smooth correction-term pilot the archived positive
25-surgery on the branched cover of \texttt{19nh\_000038979}
gives zero on the entire relevant extension coset
(\(V_0=3,V_5=1,V_{10}=0\) in the pinned orientation).
The exact arithmetic would obstruct sliceness for
\texttt{18nh\_00030789} at slope \(9/8\), and for
\texttt{19nh\_000299595} at slope \(25/8\), if a genuine marked
presentation were known: at the spin label the lens term is
\(-2\) and the \(V\)-corrections are nonpositive. No such
\(S^3\)-meridional identification was certified. The archived trial
fillings for \texttt{19nh\_000394883} likewise give no recognized
\(S^3\) meridional filling. The last three assertions are arithmetic
screens, not smooth exclusions. The accompanying replay archives
separate exact input checks, conditional calculations and missing
geometry.
\subsection{Completed and unresolved follow-up tests}
\label{sec:latest-verification-v57}

\paragraph{Order-sixteen characters in the cyclic \(\Phi_6^2\) family.}
The 81 rows left open by the preceding marked tests were screened
at order sixteen: 25 of Seifert genus four, 27 of genus five, and
29 of genus six. In the marked Fox determinants for the V branch, the
screen seeks a self-conjugate-reciprocal factor of odd multiplicity
that stays irreducible at the first quadratic cyclotomic extension,
with the requisite power-collision checks against itself and the
remaining factors. Exact coefficient records and per-knot outcomes
are retained. The screen produces no witness on any of the 81 rows.
This neither excludes sliceness nor asserts that every character in
every cover has been tested. It does not change any earlier theorem count.

\paragraph{Other integral orders, with rationally cyclic modules.}
Write \(R=\mathbb Q[t^{\pm1}]\). In the polynomial-preselected cohort
of 295 rows outside the old \(\Phi_6^2\) family, two Fox presentations
give 34 rationally cyclic modules with a unique rational Blanchfield
metabolizer, 227 with two and 34 noncyclic modules, for which this
count is not asserted. To see the count in the cyclic case, let
\(A=R/(\Delta)\). Nonsingularity writes the self-pairing of a cyclic
generator as \(u/\Delta\) modulo \(R\), with \(u\) coprime to
\(\Delta\). The annihilator of \(dA\), for \(d\mid\Delta\), is
\((\Delta/\overline d)A\). Thus an individually reciprocal factor
with exponent \(2a\) forces exponent \(a\) in \(d\), whereas a
reciprocal pair appearing with common exponent \(e\) contributes
\(e+1\) choices. The 34 unique-kernel rows have orders
\(\Phi_6^4\) (14), \((t^2-3t+1)^2\) (9), \(\Phi_{12}^2\)
(5), \((2t^2-3t+2)^2\) (3), and \(\Phi_{10}^2\) (3).
In particular, this is not a census of two distinct reciprocal
primary factors squared; no such cyclic single-kernel case occurred
in this preselected cohort.

For \texttt{19nh\_000258356}, the derivative realizes the unique
rational kernel. Its two coefficient vectors generate the full
integral rank-two quotient, and the marked Fox and signature computations
give generic nullity zero and absolute Haar average one. The latter
equals the bound in \cite[Corollary~10.2]{CHL}, so this representative
does not obstruct sliceness. At the finite-cover stage, 41 selected
character orbits on 26 cyclic-primary covers are norm-compatible, as
are the selected order-nine tests on 14 overlapping rows. For
\texttt{19nh\_026425618} one allowed five-primary character line
fails exact norm factorization and the other survives; both lines
survive for \texttt{19nh\_199072022}. A separate genuinely noncyclic
example, \texttt{18nh\_02583195}, also retains both tested
linking-compatible lines. These tests yield no new nonsliceness result.

\paragraph{Two marked triple-cover linking forms.}
For \texttt{19nh\_017466457} and \texttt{19nh\_029045792} the
threefold branched cover has homology \((\mathbb Z/2)^4\). In each
cover four of the five deck-invariant character planes fail the
algebraic norm-factorization test. We determine that the surviving
plane is an actual annihilator of a linking metabolizer as follows.
On \(F=H^1(Y;\mathbb F_2)\), the integral Bockstein followed by
reduction, \(b:F\longrightarrow H^2(Y;\mathbb F_2)\), is an
isomorphism. Put \(C(x,y)=b^{-1}(x\smile y)\). The cup products
are computed by lifting each marked relator to the central extension
with multiplication term \(x(g)y(h)\), modulo the coboundaries
given by the relator exponent matrix. The form
\(B(x,y)=\langle x\smile b(y),[Y]_2\rangle\) is nonsingular and
symmetric; its diagonal is an invariant linear functional and vanishes
since \(T-1\) is invertible for the deck action \(T\).
Among the 64 alternating matrices, the equations
\(B(Tx,Ty)=B(x,y)\) and
\(B(x,C(y,z))=B(z,C(y,x))\), together with nonsingularity,
leave exactly one matrix in each marked basis. Under integral
Bockstein and Poincar\'e duality the linking form is \(B/2\).
The surviving plane is spanned by \(x,Tx\), and \(B(x,Tx)=0\)
in both cases. Thus it is linking-compatible, without any claim of
realizability by a slice disk. The character prime is two, outside
the odd-character-prime hypotheses of
\cite[Theorem~8.1]{HKL}; the four factorization failures are not
asserted as topological obstructions under that theorem.

\subsection{Seven-primary marked surgeries: two exact determinations}
\label{subsec:dg-seven-marked}
For this subsection only let \(A_7=\texttt{19nh\_000120711}\) and
\(B_7=\texttt{19nh\_000064773}\). The subscript distinguishes these
from any other examples denoted \(A\) and \(B\).

\begin{theorem}\label{thm:dg-seven-marked}
Both \(A_7\) and \(B_7\) have topological and smooth four-ball genus one
and infinite order in both concordance groups. More generally if
\(a,b\ge0\) and \(n=a+b>0\), then \(K=aA_7\# bB_7\) has infinite order and
\[
 g_4^{\mathrm{top}}(K)\ \ge\ 
 \left\lceil \frac{\sqrt2-1}{2}\, n\right\rceil,\qquad
 \widehat g_4^{\mathrm{top}}(K)\ \ge\
 \frac{\sqrt2-1}{2}\, n .
\]
The bounds do not assert equality or control arbitrary signed sums.
\end{theorem}

\begin{proof}
Use the ordered PDs in the electronic supplement, with crossings indexed from zero. Smooth crossings \(9,10\) of \(A_7\) and \(0,3\) of \(B_7\) in the oriented sense, retaining both joining arcs. After the marked isotopies the branch locus is an unknot. These moves keep one branch circuit and two labelled paths, preserve both endpoint collars, and end with the joining paths having no self-crossings or mutual crossings away from the branch. To lift, straighten the unknot to the compactified \(x\)-axis and use the normal cover \(w\mapsto w^2\). The two pairs of opposite pages contain the lifted chords; nested chords in each page can be represented by nested rectangles. The independent marked replay constructs these polygons and recovers the signed linking \(-13,-5\) in the marked order (reversing component two of the first cover link).

On each filling torus write \(\mu\) for the core meridian and \(D_0\) for the lifted twice-punctured disk parallel, with \(\mu\cdot D_0=1\). Tracking the local positive exchange under the cover changes the meridional slope to the unoriented slope \(D_0-\mu\). The exterior calculation is independent of the filling determinant: with Wirtinger reflections \(x\mapsto f_j-x\) and pinned base color zero, the adjacent products on the two cuts of a removed crossing give
\(\delta=f_a-f_b=f_d-f_c\) and \(\lambda=f_b-f_c\).
In the chosen exterior marks the columns of \(\lambda\) in \(\delta\)-coordinates are the matrices with diagonals \((13,11)\) and \((-1,13)\), and off-diagonals \(-13,-5\) respectively. Subtract the identity for \(D_0-\mu\) to obtain the marked integral surgery matrices
\[
 Q_A=\begin{pmatrix}12&-13\\-13&10\end{pmatrix},
 \qquad Q_B=\begin{pmatrix}-2&-5\\-5&12\end{pmatrix}.
\]
The geometric replay checks the boundary marks as well as the groups of the paired fillings; determinant matching alone would not determine the marks.

Both groups are cyclic of order 49 by Smith form, and the signatures of the matrices are zero. Solve \(Qm=0\bmod7\) and take \(m=t(1,2)^T\) or \(t(1,1)^T\), with \(t=1,2,3\) up to conjugation. With exponents chosen in \(\{1,\ldots,6\}\), the exact colored signature \(S\) and the shift in the finite surgery defect \(D\) are
\[
\begin{array}{c|rcr}
 & S & \text{shift} & D\\ \hline
 A_7&(-12,-12,-10)&(11,9,7)&(-1,-3,-3)\\
 B_7&(-6,-8,-8)&(5,5,5)&(-1,-3,-3)
\end{array}
\]
where \(D=S-Q_{12}-\operatorname{sign}Q+2(7\mathbf1-m)^TQm/49\)
uses \cite[Theorem 6.7]{CimasoniFlorens}. The shift includes the signed
linking entry. In Miller's convention~\cite[Definition 2.2]{MillerCG}
the triples are \(+1,+3,+3\); the two conventions must not be mixed when passing to signed sums. The independent check builds face matrices in two projection views and both transition orders, using~\cite[Theorem 1 and Figure 2]{CFLSeven}. It also checks the ordinary signatures of the framed parallel links by integral Seifert matrices, retaining the one-dimensional satellite kernel for \(A_7\) in the first character. This is not the twisted nullity of the filled manifold.

For an individual nontrivial order-seven character the latter nullity is zero by~\cite[Proposition 2.5]{MillerCG}. All such characters annihilate the unique metabolizer of the cyclic group of order 49. The last two magnitudes exceed the slice bound one. The two oriented saddles to the unknot followed by a smooth cap yield the genus-one upper bounds. In particular the signature at \(-1\) is zero for both knots (also verified directly on their integral Seifert forms).

For a positive sum take the metabolizer of a hypothetical locally flat slice disk. Its quotient has order \(7^n\) and admits a nonzero character \(\chi\) to \(\mathbb F_7\). Let \(r\) be the number of active restrictions of \(\chi\) to the summands. For \(j\chi\), \(j=1,2,3\), twisted Mayer--Vietoris across the neck spheres gives nullity \(r-1\): the \(n-1\) neck generators map onto the \(n-r\) generators of twisted \(H_0\) of the punctured summands. The three defects sum to \(-7r\) by additivity, whereas the slice bound of \cite[Corollary 2.4]{MillerCG} would bound their sum of absolute values by \(3r\). This works for every positive multiple.

For the genus estimate use the extendible-character proof and finite probability calculation of Appendix~\ref{app:seven-finite}, which do not require a general linking-form splitting.
\end{proof}

\paragraph{A restricted non-detection for splitting.}
Both knots have trace \((2x-3)^2\), \(x=t+t^{-1}\); their ordinary signature is zero at \(-1\) and near \(1\), and there is only one possible jump on the upper half-circle. Hence all half-jumps vanish. The marked defect triples agree, and their character-wise norm obstruction is not an integral homomorphism on undecorated classes. The archived Rasmussen and \(\tau\) values coincide; a separate filtered Floer preflight has no differential certificate. These tests give no extra integral retraction on the pair. Failure of this preflight is not a no-splitting theorem. The smooth and topological genus-one and order conclusions are independent of it.

\subsection{A fifth-cover example: a norm test followed by a linking test}
\label{subsec:fifth-cover-v512}
The norm condition need not exclude every candidate subspace.
The calculation below illustrates why a surviving subspace must
still be tested against the actual linking form.

\begin{proposition}\label{prop:v512-fifth-cover}
The Seifert-genus-four knot \texttt{19nh\_008742387} is not locally
flat slice. This calculation does not determine its exact
four-ball genera or concordance order.
\end{proposition}

\begin{proof}
Let \(Y=\Sigma_5(K)\) for this knot. From the literal planar diagram,
two choices of deleted Wirtinger relation give
\(H_1(Y;\mathbb Z)\cong(\mathbb Z/2)^8\), with \(\Phi_5\) annihilating
deck on \(H^1(Y;\mathbb F_2)\). As \(\Phi_5\) is irreducible over
\(\mathbb F_2\), this character space is \(\mathbb F_{16}^2\).
A hypothetical locally flat disk yields a deck-invariant
linking metabolizer. Its annihilator in the character group,
isotropic for the dual linking form and of order \(16\), must
be one of the 17 lines over \(\mathbb F_{16}\).

Each line has three nonzero deck orbits of size five; deck identifies
the corresponding twisted complexes. The meridian-marked Fox replay
finds, in 16 lines, a character whose reduced torsion has a reciprocal
irreducible factor \(P(T)\) of multiplicity one and degree either two
or six. For example, one such factor is \(T^2-18T+1\).
The calculation passes from the exterior to zero surgery by the
filling factor of \cite[Lemma~6.3]{KirkLivingstonTorsion};
the meridian-deleted minor is divided by \((T-1)^2\), up to units,
for these nontrivial characters.

For a sign character in a disk annihilator an extension may
require roots of unity of higher \(2\)-power order. Acyclicity
and torsion duality for the finite cyclic disk-exterior cover
then give a norm over the enlarged field, as in
\cite[Proposition~6.1 and the proof of Theorem~6.2]{KirkLivingstonTorsion}.
These steps use the finite homotopy type of the collared locally
flat exterior and Poincar\'e--Lefschetz duality, not smoothness.
No descent of a norm through an even-degree coefficient
extension is assumed. Instead, every witness \(P\) stays irreducible
over \(\mathbb Q(i)\), \(\mathbb Q(\sqrt{2})\), and
\(\mathbb Q(\sqrt{-2})\), by exact factorization.
For a root field of degree two or six, its intersection with a
\(2\)-power cyclotomic field has degree at most two, and these are
all the possible quadratic subfields. Thus each intersection is
trivial. Since the cyclotomic extension is Galois, \(P\) stays
irreducible over every such extension. Reciprocity and odd
multiplicity still contradict the norm condition.

It remains to test the one line on which every tested orbit
passes the norm check. On the character space use
\[
  B(x,y)=\langle x\smile\beta y,[Y]\rangle
\]
with mod-two Bockstein \(\beta\). Since all of \(H_1(Y;\mathbb Z)\)
has exponent two, the integral Bockstein followed by Poincar\'e
duality identifies the character with its linking-dual class;
reducing mod two gives the displayed form. Thus \(B\) is
nonsingular and has the same isotropic subspaces as the dual
linking form. It is symmetric and deck invariant. Its diagonal
is a deck-invariant linear functional, necessarily zero.

The replay determines the cup coordinates from actual filled-cover
relators. For characters \(x,y\), the mod-two cup cocycle is
the lifting defect for the central extension with multiplication
\((a,b,c)(a',b',c')=(a+a',b+b',c+c'+ab')\).
The relator coordinates are reduced modulo coboundaries in the
Bockstein basis. The presentation complex maps to \(Y\) inducing
an isomorphism on \(\pi_1\), hence also on \(H^1\); the eight
Bockstein images are independent in its eight-dimensional
degree-two cochain quotient, so the cup coordinates are the
manifold's coordinates. Among the 28 upper-triangular entries of
\(B\), deck invariance gives 20 independent equations. Adding
the relations
\(B(x,\beta^{-1}(y\smile z))=B(z,\beta^{-1}(x\smile y))\)
raises the rank to 27. The unique nonzero form has bit mask
\(18412255\) in the recorded ordered basis (lexicographic
upper-triangular entries, least significant first).
Characters with coordinate masks \(6\) and \(72\) lie on the
surviving line and have \(B(6,72)=1\).
Thus that line is not isotropic either. The two relation
deletions agree on the exclusion.
\end{proof}

\paragraph{Scope of the double-cover check.}
For this same knot the Alexander polynomial is \(\Phi_{10}^2\);
the double branched cover has \(H_1=(\mathbb Z/5)^2\), not
\(\mathbb Z/25\). The marked double-cover calculation leaves
one line that is both isotropic and norm-passing. In particular,
neither a single rational surgery on a knot in \(S^3\) (which
would give cyclic first homology), nor the two-character-class
calculation of Proposition~\ref{prop:v512-cg35574}, supplies
the missing order proof. A signed signature computation for
a different surgery presentation is not made here. The three
other archived \(\Phi_{10}^2\) examples are not excluded by
this fifth-cover test. The electronic supplement includes
the positive certificates, the cover checks which do not
give an exclusion, and their precise replay scope.
\subsection{A common character group and 147 independent classes}
\label{sec:rank-g345}

\begin{theorem}\label{thm:rank-g345}
The census knots in the supplemental \path{Roster.csv}\hyperlink{dg-replay-L016}{\textsuperscript{\scriptsize\sffamily L016}} generate a
free abelian subgroup of rank 147 in locally flat topological concordance.
The same knots generate a free abelian subgroup of rank 147 in smooth
concordance. The list by Seifert genus is
\[
\begin{array}{c|rrrrr|r}
g_3&1&2&3&4&5&\text{total}\\ \hline
\text{independent classes}&7&11&34&81&14&147 .
\end{array}
\]
This neither bounds the rank from above nor asserts a direct summand or
independence modulo \(\mathcal F_{1.5}\).
\end{theorem}

\begin{proof}
Use the eighteen fixed classes of Theorem~\ref{thm:rank-eighteen}.
Each of the 129 additional knots has integral Alexander module
\(\Lambda/(p^2)\), where \(p(u)=u^2-u+1\) and
\(\Lambda=\mathbb Z[u^{\pm1}]\). The three baseline knots whose
Alexander order is divisible by \(p\) also have this module.
All other baseline orders are coprime to \(p\) over \(\mathbb Q\).
Here \(u\) is the base meridian variable; \(z\) and \(w\) below are the
meridian variables of the sixfold and \(6m\)-fold covers respectively.

\smallskip\noindent\emph{Common boundary characters.}
For a hypothetical slice signed sum, write \(f:A\to B\) for the map
on integral Alexander modules into its disk exterior. Use one coordinate
for each signed copy of a \(p^2\)-species. The rational kernel is
Blanchfield isotropic by boundary duality for a rational solution
\cite[Theorem~4.4]{COTAnnals}. Take its \(p\)-primary part over
\(\mathbb Q_2\), and write \(W\) for its image modulo \(p\). The other
primary summands are orthogonal to this summand. For
\(R=\mathbb Z_2[u]/p\), the unramified quadratic extension of
\(\mathbb Z_2\), the top Blanchfield residue is a diagonal Hermitian
form over \(\operatorname{Frac}R\), with diagonal entries units \(\pm1\)
in the normalization of Corollary~\ref{cor:g3-exact-top}. The
sign takes account of the inverse in the signed sum. Thus \(W\) is
isotropic for this form. The saturated lattice \(W\cap R^n\) is a direct
summand, and its mod-two reduction is isotropic and contains no coordinate
axis, since the diagonal entries are units. Its orthogonal complement
therefore projects onto each coordinate modulo two, hence onto each
coordinate over \(R\): perfection and saturation ensure that taking the
complement commutes with reduction. Unramified trace duality reduces
this complement modulo four to a finite additive group \(C\) of
boundary character tuples with surjective coordinate projections onto
\(\operatorname{Hom}(A_i/(p,4),\mathbb Q/\mathbb Z)\). Set the character to
zero on the non-\(p\) summands. Each such tuple annihilates \(\ker f\).

For clarity, these are not assumed to extend over the sixfold cover.
Exact \((2)\)-adic completion and compactness as in
Theorem~\ref{thm:higher-orders} ensure descent at a common precision
\(2^s\); all the finitely many characters in \(C\) descend simultaneously.
The mod-two Alexander modules are torsion over
\(\mathbb F_2[u^{\pm1}]\) (for the exterior use ordinary homology at \(u=1\)
and the Laurent fraction-field ranks); higher finite quotients are finite
by filtration. Extend additively into the Pr\"ufer two-group, then average
the odd-order action of \(u^6\) on that finite quotient, preserving the
boundary restriction because \(p\mid u^6-1\). A common \(m\), a power
of two, makes every chosen extension invariant under \(u^{6m}\).

\smallskip\noindent\emph{Signed local equations.}
At a unit root in the \(6m\)-fold coordinate \(w\ne1\) use the complex
Laurent local ring at that root and the resulting rank-one unitary
coefficient system. Fraction-field acyclicity follows by reducing the
two-power character modulo a prime over two. In the untwisted reduction,
higher chain ranks are bounded below by their values at \(u=1\);
\(H_0\) vanishes in the fraction field and Euler characteristic gives
\(H_1=0\). Restriction to a finite Laurent cover preserves acyclicity.
The boundary linking form over the local ring is metabolic: the exact
sequence of the pair and Poincar\'e--Lefschetz duality identify the duals
of elements in the kernel of boundary \(H_1\) with restrictions from
exterior \(H^2\). The Bockstein identifies the latter with
\(H^1\) with coefficients in the fraction field modulo the local ring.
This quotient is injective over the discrete valuation ring, so the
annihilator of the restrictions is exactly the original kernel.
The form is Witt additive across the connected-sum necks:
the lifted meridional annuli and longitude fillings are acyclic here
because \(w-1\) is a unit; see also \cite[Corollaries 4.6 and 4.21]{BCPII}.
Reversal giving the concordance inverse preserves the oriented meridian
and negates the form. Accordingly the signed sum of local half-jumps
vanishes. Each half-jump is an integer congruent modulo two to the local
length, by the elementary local forms \cite{BCPI}.

On each \(p^2\)-coordinate the sixteen characters consist of the trivial
character and deck orbits of sizes \(3,6,6\), for orders two, four and
four, respectively. The half-jump is the same within each orbit by the
oriented deck isometry, on the actual \(6m\)-fold cover. The uniform
average over \(C\) is uniform in every coordinate. At a root outside the
baseline and trivial-character supports, multiply the averaged equation
by \(16/3\). The coefficient of a species is the integer
\(j_2+2j_{4a}+2j_{4b}\), where \(j\) denotes its half-jump at that root
on the indicated orbit. Its mod-two value is the order-two length parity.
If all order-two lengths on an entire row are zero, the integer equation
may first be divided by two; its parity then equals the sum of the two
order-four lengths. A full-column-rank minor modulo two proves full
rank over \(\mathbb Q\) for this integer matrix, not just a restriction to
odd relations. The disk and cover may vary, but the minor's parity does
not.

\smallskip\noindent\emph{Exact finite verification.}
For any two sixfold irreducible rational factors of degrees at most
\(D\), roots with quotient of two-power order \(q\) have
\(\varphi(q)\le D^2\); hence \(q\le2D^2\). Use the largest power of two
at most \(2D^2\), here 128, and allow \(m\ge128\). Monic squarefree
resultants compute the minimal polynomials of powered roots.
At each powered factor, pull the local length back with multiplicity
\(\deg(f)/\deg(f_{\mathrm{pow}})\) for each original factor \(f\).
An exact real-root count on \((-2,2)\) in the variable \(z+z^{-1}\)
certifies the required nonreal unit-circle roots of reciprocal keys.
Discard the key of one and all baseline keys. This handles both
coalescence inside one determinant and collisions between distinct
knots. The two native Wirtinger deletions agree for the retained
Fox receipts. The module check uses the order \(p^2\), the integral
Smith form of the \(p\)-quotient (torsion-free of rank two over
\(\mathbb Z\)), and a lift of a generator over the Eisenstein PID.
The adjugate gives \(p^2 A_i=0\); after removing the lift the quotient
satisfies \(Q=pQ\) and hence vanishes. The resulting cyclic
surjection is an isomorphism by equal rational dimension and the
torsion-freeness of \(\Lambda/(p^2)\) over \(\mathbb Z\).

The archived minor has 129 columns and 129 independent pivots.
It is verified from 362 full orbit records: 85, 213 and 61 in genera
three, four and five, and the three \(p^2\) baseline knots. The
remaining fifteen baseline inputs use their untwisted keys.
The replay recomputes the power keys, real-root counts and the rank,
and the independent Smith receipts cover all 129 new and three
cyclic baseline columns. Thus a slice relation has zero coefficients
on the 129, and the baseline theorem eliminates the other eighteen.
A smooth relation would give a locally flat relation after forgetting
smoothness, proving the second assertion.
\end{proof}

\paragraph{Scope.}
The whole knot concordance group is already known to have infinite
rank (for example, use Levine--Tristram signature jumps at distinct
prime torus-knot roots). The content here is the explicit independent
subgroup of small census knots, within the archived search scope.
Detecting additional smooth directions in the kernel of the forgetful
map would require separate smooth information, not a second use
of the same topological proof.

\begin{corollary}\label{cor:g3-order63}
At least 63 knots of Seifert genus three in the archived census
have infinite order in locally flat topological concordance.
They are listed in \path{Genus3_Infinite_Order.json}\hyperlink{dg-replay-L017}{\textsuperscript{\scriptsize\sffamily L017}}.
\end{corollary}
\begin{proof}
For all 62 rows of Theorem~\ref{thm:g3-sixty-two}, the marked V
witness remains an odd local-length obstruction under the
identical-copy descent of Theorem~\ref{thm:higher-orders}. That
argument uses only V, including for the 48 rows not previously
marked as having infinite order. The additional class
\texttt{18nh\_00961843} is a column of Theorem~\ref{thm:rank-g345}
and is outside the 62. Its integral cyclic module gives
\(g_{\mathbb Z}\le1\) by Corollary~\ref{cor:g3-exact-top}; hence
its topological four-ball genus is also one.
\end{proof}
\subsection{Propagation through the recorded ribbon concordances}
\label{sec:ribbon-propagation-v56}
Every ribbon concordance is a smooth annulus, and reversing its
height parameter gives a smooth concordance in the opposite direction,
though it need not be ribbon in that direction. Thus a path in the
underlying undirected graph preserves sliceness in either category.
In particular, a topological nonsliceness obstruction for one vertex
excludes locally flat sliceness for every vertex connected to it.
Such a path supplies a transfer of a result, not a new independent
obstruction or a new independent concordance class.

\begin{proposition}\label{prop:ribbon-propagation-v56}
Among the archived Dunfield--Gong rows, 112 knots with previously
unresolved topological slice status acquire a locally flat
nonsliceness certificate by this transfer, beyond the 313 directly
obstructed rows used as inputs. Of these additional knots,
112 occur in Grlj's smooth nonsliceness propagation. Each also has
topological four-ball genus one and infinite topological concordance order.
\end{proposition}
\begin{proof}
Use the \texttt{ribbon\_to} edges and the ribbon-certificate edges
to the unknot as in \cite[Section~7]{DG}. The supplement records
a path from each target to a directly obstructed knot and checks
that no edge of any reached component leaves the archived
unresolved list. Seed matches are made by normalized census
identifiers, not by Alexander-polynomial matches.
Among the direct inputs, 2 occur in Grlj's Corollary~4.7
(\texttt{14n3713} and \texttt{14n4621}), and none of the 955 propagated
rows of Remark~4.8 is a direct input \cite{Grlj}. The two direct inputs
account for all 112 new transfers, of Seifert genera four (27), five (54),
and six (31). Both inputs have topological four-ball genus one
and infinite topological concordance order, by the genus-three and
higher-genus proof indices. Concordant knots have equal four-ball
genus, by gluing the concordance to a bounding surface in either
direction, and have the same concordance order. A separate
identifier comparison finds no intersection with the 29 knots in
Sano's Theorem~3 \cite{SanoCensus}.
The graph evidence is sourced to Dunfield--Gong; the new
locally flat inputs are the proof-index rows of this paper.
\end{proof}

\paragraph{Transferred rows.}
In Table~\ref{tab:ribbon-propagation-v56}, the right-hand knot
is the directly obstructed source; intermediate vertices, when
needed, appear in the accompanying path table. The marks refer
only to prior smooth nonsliceness. These rows do not add classes to
the independence result; no doubly slice genus is inferred by the transfer.
\subsection{Four-ball genera after the higher-primary detections}
\label{subsec:higher-primary-genera}
The norm obstruction determines a lower bound on genus, not an upper
bound. The following witnesses give the additional geometric information.

\begin{proposition}\label{prop:higher-primary-genera}
The seven prime-five detections of
Proposition~\ref{prop:double-cover-complete} and the separate fifth-cover
example of Proposition~\ref{prop:v512-fifth-cover} all have topological
four-ball genus one. For the six rows having an unknot endpoint in
Table~\ref{tab:higher-primary-genera}, the smooth four-ball genus is
also one. The earlier certificates gave smooth four-ball genus in $[1,2]$
for the other two; Proposition~\ref{prop:broader38-saddle-genus-one}
certifies smooth genus one for \texttt{18nh\_13704417}, leaving
\texttt{19nh\_032523858} in that interval at this checkpoint.
\end{proposition}
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}rllll@{}}\toprule
\(g_3\) & Knot & First smoothing & Second saddle & Endpoint \\\midrule
4 & \texttt{18nh\_02046466} & 0 & \texttt{371209\_1\_0} & Unknot \\
4 & \texttt{19nh\_008742387} & 9 & \texttt{1b081e\_1\_-1} & Unknot \\
4 & \texttt{19nh\_080376121} & 5 & smoothing 7 & Unknot \\
4 & \texttt{19nh\_128902209} & 2 & \texttt{263d38\_0\_0} & Unknot \\
5 & \texttt{18nh\_03801994} & 0 & \texttt{002b\_0\_1} & Unknot \\
5 & \texttt{18nh\_13704417} & 1 & \texttt{0c1a\_0\_0} & \(\Delta=1\); change 13 \\
5 & \texttt{19nh\_032523858} & 5 & \texttt{012c23\_1\_-1} & \(\Delta=1\); change 7 \\
5 & \texttt{19nh\_041412336} & 5 & \texttt{141d22\_1\_0} & Unknot \\
\bottomrule\end{tabular}
\caption{Genus-one cobordisms from the pinned Dunfield--Gong planar
diagrams. Crossing indices for the smoothings refer to the original
diagram and start at zero. A band string refers to the marked intermediate
link in the accompanying replay. A change refers to a crossing change in
the recorded raw endpoint that unknots it.}
\label{tab:higher-primary-genera}
\end{table}
\begin{proof}
In each row, resolve the first crossing by the orientation-preserving
smoothing on the original diagram. This splits the knot into two
components. Keep their induced orientations. The second operation is
an oriented saddle joining these components, in the indicated crossing
ball or along the indicated embedded band. In the band cases the replay
checks the dual-diagram path, both attaching arcs, over/under information,
and the parity of the half-twists using the induced orientations.
It reconstructs the endpoint as a single component. The trace is
connected and orientable, has two boundary circles, and has Euler
characteristic \(-2\), so has genus one.

In the six unknot cases, planar Reidemeister simplification reduces the
endpoint to a single circle; cap it with the standard disk. In each
other case, the one-variable Fox determinant and a Seifert determinant
both give Alexander polynomial one. There is thus a locally flat
slice disk for the endpoint \cite{FQ}, providing the topological
cap. The indicated crossing change takes its recorded diagram to the
unknot, so a smooth genus-one cap also exists, giving smooth genus at
most two for the original knot. The lower bound one in both categories
is the earlier locally flat nonsliceness.
\end{proof}

For \texttt{18nh\_03801994},\allowbreak \texttt{19nh\_032523858},\allowbreak \texttt{19nh\_041412336}, and \texttt{19nh\_128902209}, the same
planar diagrams also give \(g_{\mathbb Z}=1\) and topological
doubly slice genus two. Indeed, each replayed Seifert matrix reduces by
integral elementary S-reductions to a size-four matrix. The replay
gives a rank-two sublattice for which the restriction \(U\) satisfies
\(\det(tU-U^T)=t\). Unimodularity of \(U-U^T\) makes it primitive:
the ambient alternating form splits off the sublattice via integral
projection. The Alexander-trivial subgroup formula and the
superslice construction \cite[Theorem~1.1 and Corollary~1.7]{FLCyclic}
give \(g_{\mathbb Z}\le1\) and doubly slice genus at most two.
The lower bounds follow from positive topological four-ball genus.
These implications use the Alexander-trivial witnesses, not merely
the existence of genus-one cobordisms.

\paragraph{Independent reconstruction and cyclic-exterior genus.}
The eight numerical four-ball genus conclusions admit a separate
reconstruction from the pinned native planar diagrams. In six cases
an actual opposite-sign crossing pair gives an Alexander-polynomial-one
endpoint, and in the other two cases
(\texttt{18nh\_13704417},\allowbreak \texttt{19nh\_008742387})
an independently marked primitive Alexander-trivial lattice
of corank two is exhibited. Its restriction has determinant
$t^{17}$ or $t^{16}$, respectively. The same algebraic genus formula
therefore also proves $g_{\mathbb Z}=1$ and $g_{\rm ds}^{\rm top}=2$
for all eight knots, rather than just the four above.

For the smooth genus upper bounds, three further actual marked
two-saddle movies have first smoothings $0,2,9$ respectively on
\texttt{18nh\_02046466},\allowbreak \texttt{19nh\_128902209},\allowbreak \texttt{19nh\_008742387}, and use the alternative oriented fusion bands
\texttt{3514\_0\_-1}, \texttt{4726\_0\_-1},
\texttt{0f0422\_1\_-1}. Each embedded face path, attachment parity
and unknot endpoint is independently replayed. The other
three smooth genus-one rows have verified opposite-sign
crossing pairs to unknots. The two remaining smooth upper bounds
of two are independently recovered by signed crossing changes.

The new complete numerical upper-bound proof and input diagrams are
in \path{DG_Higher_Primary_Genus_Restored_Independent_Replay.zip}\hyperlink{dg-replay-A1349}{\textsuperscript{\scriptsize\sffamily A1349}}.
The historically named \path{DG_Higher_Primary_Genus_Replay.zip}\hyperlink{dg-replay-A1348}{\textsuperscript{\scriptsize\sffamily A1348}}
has now been recovered byte-for-byte as a nested member of
\path{DG_Nonslice_Genus_Order_Rank_Replay.zip}\hyperlink{dg-replay-A1534}{\textsuperscript{\scriptsize\sffamily A1534}}. The additional
replacement packet remains a distinct independent certificate. Table~\ref{tab:higher-primary-genera}
retains the earlier reported movies for comparison.
The bounded unsuccessful reconstructions and refinements
are retained as negative searches, not lower bounds.
The constructions alone do not determine any concordance
order or provide a new independent class.

\subsection{Genus and order after the nonsliceness tests}
\label{subsec:nonslice-followup}

\begin{proposition}\label{prop:nonslice-smooth-bounds}
For the 393 directly obstructed knots, the geometric replay gives 189
new exact smooth four-ball genera equal to one and 35 further strict
smooth upper-bound improvements. In addition, all 112 transferred
knots of Proposition~\ref{prop:ribbon-propagation-v56} have smooth
four-ball genus one.
\end{proposition}
\begin{proof}
The prior locally flat obstruction supplies the lower bound one.
The supplement records one- and two-crossing changes on the original
planar diagrams. For one crossing, the trace is an immersed annulus
with one double point; the endpoint is the unknot or a diagram
identified with a replayed ribbon knot. Cap at the endpoint and resolve
the point to obtain a genus-one surface. For two changes ending at the
unknot, opposite signs give a genus-one surface by the tubing construction
in Section~\ref{sec:genus-two}; two equal signs give the upper bound two
by separate resolutions. The two-saddle upper bounds in
Proposition~\ref{prop:higher-primary-genera} are included only once. In the 71 genus-three double-cover rows, two
local oriented smoothings supply 35 upper witnesses of one, and a
smoothing followed by a marked merge band supplies 32 more. The
original-diagram crossing tests improve three additional rows to one,
leaving only \texttt{18nh\_00512182} at the smooth interval \([1,3]\). That last interval is also resolved by Proposition~\ref{prop:broader38-saddle-genus-one}; thus all 71 rows now have smooth genus one.

In particular, switching crossing 8 of the pinned diagram of
\texttt{14n4621} gives the unknot, and switching crossings 1 and 11
of \texttt{14n3713} gives an unknot with opposite initial crossing signs.
The latter knot also has a one-change route to a certified ribbon
endpoint. These two knots are the sources of the 112 transferred classes
(55 from \texttt{14n4621} and 57 from \texttt{14n3713}).
Gluing the recorded concordance to a genus-one surface gives the same
upper bound for each target. This does not assert an equality of
Seifert or doubly slice genera under concordance.
\end{proof}

\begin{proposition}\label{prop:rational-cyclic-repeat}
Of the 71 genus-three nonslice knots of
Proposition~\ref{prop:double-cover-complete}, 57 have infinite order
in the locally flat concordance group, hence also in the smooth group.
\end{proposition}
\begin{proof}
Let \(A\) be the integral Alexander module of one knot, let
\(p=t^2-t+1\), and suppose that
\(A_{\mathbb Q}=\mathbb Q[t^{\pm1}]/(p^2)\).
Set \(L=A\cap p A_{\mathbb Q}\), where the intersection means the
inverse image under rationalization. Do not assume \(L=pA\).
If \(nK\) bounds a locally flat disk, the Blanchfield pairing on the
rational direct sum has definite residue at \(p\), a nonzero real
scalar times \(\sum_{j=1}^n v_j\overline v_j\) over
\(\mathbb Q(\zeta_6)\). The same argument as in
Theorem~\ref{thm:cyclic-repeated-order} forces the integral kernel
into \(L^n\).
The module \(A\) is finitely generated over \(\mathbb Z\):
the monic Alexander order with unit constant coefficient annihilates
it, by the adjugate of a square Seifert presentation. Exactness of
completion for finite Laurent modules gives a completed kernel
contained in \(\widehat{L^n}\). Any finite 2-primary character of
\(A/L\) on the first copy, zero on the others, has open-and-closed
kernel containing this subgroup. Compactness now gives descent at
sufficiently deep 2-power precision, precisely as in the integral
cyclic calculation. The character extends on the appropriate
\(6m\)-fold disk-exterior cover with \(m\) a power of two; the
odd-order averaging used in Theorem~\ref{thm:g3-sixty-two}
does not change its boundary restriction.

We construct the character before reducing modulo its order. The
two based Fox presentations give the rational meridian-equivariant
map to the simple \(p\)-module, in the basis with deck matrix
\(\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).
The based solution space has dimension two for the rationally cyclic
rows. Taking the Hermite basis of the integral image (including all
deck translates) makes that image the lattice \(A/L\).
In each sixfold cover the replay checks the character on both
presentations and recalculates the two deleted Fox determinants.
For 55 knots an order-four character has an odd-power
conjugate-reciprocal factor that stays irreducible over
\(\mathbb Q(\zeta_8)\), and for two further knots an order-eight
character has such a factor over \(\mathbb Q(\zeta_{16})\).
Each indicated test suffices throughout the respective cyclotomic
tower: the extension above the starting coefficient field is cyclic
at every finite level, with the indicated unique quadratic
intermediate field. Exact resultants with the cofactor, with
the factor itself off the diagonal, and with the root one have no
2-power cyclotomic divisor over the starting field. It is enough to
check the divisors within the resultant degree bound, since the
degree of a primitive \(2^a\)-th root over that field is at least
\(\varphi(2^a)\) divided by the field degree. Thus the
power-collision and local-length argument of
Lemma~\ref{lem:higher-power-witness} applies over the starting field.

On all unmarked copies the untwisted roots are sixth roots of
unity. After induction and the power substitution they contribute no
length at the chosen prime, which is not at the root one.
The separating annuli and longitude filling remain acyclic at that
prime, so the marked length in the connected sum is odd. Unitary
local duality for the disk exterior instead forces it to be even,
a contradiction for every positive \(n\).
\end{proof}

\paragraph{Scope, order and replay.}
All 505 topological exclusions at that snapshot have \(g_4^{\rm top}=1\), and the ledger records 482 infinite topological orders from the combined proofs.

The order-two test produced no persistent odd-factor witnesses.
For 14 of the 71 rows the required rational rank-two marking for
this construction was not available; the earlier double-cover
nonsliceness conclusions for them are unchanged. The proof is for
identical copies, not for signed sums of distinct knots. A separate
fixed-core powered-parity and private-factor search on 157 additional
cyclic rows produces no extension of the existing topological
independence minor. This is not an upper bound.

In the genus-two sublist with only a smooth obstruction, 17 orders
are infinite by the nonzero additive Rasmussen invariant
\cite{Rasmussen,DG}. The remaining infinite-order conclusion in that
sublist concerns \texttt{17ns\_29}, the \((2,1)\)-cable of the
figure-eight knot, by \cite[Theorem~1.1]{KPTCables}. The three odd
\(\mathrm{Sq}^1\) detections do not yield orders by this argument.
The per-knot ledger \path{Knotwise_Genus_Order.csv}\hyperlink{dg-replay-L018}{\textsuperscript{\scriptsize\sffamily L018}} has the two genus
intervals, the two orders when known, and the provenance of each
improvement. Its geometric searches and marked finite-character
computations are replayable in
\path{DG_Nonslice_Genus_Order_Rank_Replay.zip}\hyperlink{dg-replay-A1534}{\textsuperscript{\scriptsize\sffamily A1534}}; the inherited
obstructions, published ribbon paths and tabulated D--G invariant
values are separately identified. A negative search records a
restriction on the tried moves or characters, not a genus lower bound.

\subsection{Census and reproducibility after the two additional obstructions}
\label{subsec:v512-census-delta}
Propositions~\ref{prop:v512-cg35574} and~\ref{prop:v512-fifth-cover}
add two directly obstructed rows. Neither identifier has an incoming
or outgoing edge in the pinned D--G ribbon graph (nor an archived
ribbon certificate to the unknot). Thus the total is 313 direct
exclusions and the same 112 transfers, for 425 knots with previously
undetermined locally flat sliceness. The remaining 1,004 census
rows in this comparison have genera \(2,\ldots,7\) with counts
\(49,237,442,217,57,2\). These two rows did not increase the proved rank bounds in that update.
Theorem~\ref{thm:dg-seven-marked} now adds two different directly
obstructed genus-two rows, leaving 1,002 unresolved rows in the same
comparison, with genus counts \(47,237,442,217,57,2\).
Neither new identifier adds a transfer in the pinned ribbon graph;
the direct and transferred totals are thus \(315\) and \(112\).
Propositions~\ref{prop:ar-616024} and~\ref{prop:ar-more-positive}
subsequently settle three genus-four rows, leaving 999 unresolved
before any further propagation. Proposition~\ref{prop:ar-two-negative}
excludes handle-ribbon disks for two other rows but does not settle
their locally flat sliceness. The nonsliceness counts are unchanged.
Proposition~\ref{prop:phi6-two-lines} then gives four further direct
exclusions of Seifert genus three, for 319 direct exclusions, 112 already
recorded transfers, and 995 unresolved entries before another propagation pass.
Proposition~\ref{prop:double-cover-complete} adds 67 genus-three and
seven higher-genus detections, giving 393 direct exclusions and 112
recorded transfers (505 in total). Three positive sliceness verdicts
are separate. This leaves 921 unresolved, with Seifert-genus counts
\(47,166,436,213,57,2\) for genera two through seven, before any
further ribbon-concordance propagation. Theorem~\ref{thm:tower-r25-22} subsequently
settles 22 additional, disjoint direct rows (11 of genus four, seven of
genus five and four of genus six), bringing the direct total to 415
and the combined total to 527 before any additional propagation.
The unresolved count within this comparison is then 899, with genus
counts \(47,166,425,206,53,2\).
An internal graph replay on the pinned 11,679-row unresolved extract
from D--G (the same extract reproduces all 112 earlier transfers)
finds no edge joining any of these 22 seeds to another row of
the extract. No new transfer is claimed; this check does not
assert that there are no edges outside the extract.
The new seed rows were all recorded with both sliceness flags open. Theorem~\ref{thm:marked-linking-eight} adds eight more disjoint direct detections (one of genus three, four of genus four, two of genus five, and one of genus six), for a total of 423 direct and 112 transferred exclusions (535). At that stage the unresolved count was 891, with genus counts \(47,165,421,204,52,2\). None of the eight has an incident ribbon edge in the pinned extract. Theorem~\ref{thm:0929-full-rho} adds one more genus-four direct exclusion, giving 424 direct and 112 transferred exclusions (536) and 890 unresolved, with genus counts \(47,165,420,204,52,2\). Theorem~\ref{thm:055-top-rho} adds one genus-two exclusion, giving 425 direct and 112 transferred exclusions (537) and 889 unresolved, with genus counts \(46,165,420,204,52,2\). Neither new identifier has an incident edge in the pinned graph extract (fresh exact source join in \path{DG_Two_Seed_Ribbon_Incidence_Replay.zip}\hyperlink{dg-replay-A1908}{\textsuperscript{\scriptsize\sffamily A1908}}; the historical graph log is not required for this particular incidence assertion), so no additional transfer is asserted. Corollary~\ref{cor:val1-new-direct} supplies 30 further direct detections (nine of genus three, 17 of genus four, and four of genus five), all with infinite order and topological four-ball genus one. The totals are therefore 455 direct and 112 transferred (567), with 859 unresolved and genus counts $(46,156,403,200,52,2)$. No listed ribbon edges meet these 30 identifiers. 

Theorem~\ref{thm:split-phi6-0688} adds the genus-five identifier \texttt{19nh\_068872115} with exact four-ball genus one in both categories, so the total is 456 direct and 112 transferred (568), leaving 858 unresolved with genus counts $(46,156,403,199,52,2)$. No listed ribbon edges meet this identifier. Corollary~\ref{cor:phi6-val0-six} adds six further locally flat-open rows (one genus three, four genus four and one genus five), giving 462 direct and 112 transferred (574), leaving 852 unresolved with genus counts $(46,155,399,198,52,2)$. There are no listed ribbon edges meeting the six. Corollary~\ref{cor:split-phi6-332} adds 44 further direct exclusions (one genus three, 27 genus four and 16 genus five), excluding the separately counted \texttt{19nh\_068872115}. Thus the totals are 506 direct and 112 transferred (618), leaving 808 unresolved with genus counts $(46,154,372,182,52,2)$. No listed ribbon edges meet these new identifiers. 

Theorem~\ref{thm:cyclic-phi6-SR3} adds three distinct genus-four rows, leaving 509 direct and 112 transferred exclusions (621), with 805 unresolved and genus counts $(46,154,369,182,52,2)$. No listed edges meet these three. Theorem~\ref{thm:AB-phi12-common} adds two further genus-four source-open exclusions, giving 511 direct and 112 transferred (623), 803 unresolved with counts $(46,154,367,182,52,2)$; neither meets a listed ribbon edge. Corollary~\ref{cor:cyclic-phi6-75} supplies 72 further distinct exclusions, giving 583 direct and 112 transfer exclusions (695), with 731 unresolved and genus counts $(46,128,324,179,52,2)$. No listed ribbon edges meet these rows. Theorem~\ref{thm:split-phi6-SR4-higher} adds four more source-open rows (three genus-five, one genus-six), giving 587 direct and 112 transferred exclusions (699), leaving 727 unresolved and genus counts $(46,128,324,176,51,2)$. No listed edges meet them. Corollary~\ref{cor:phi12-five-primary} adds three more previously undecided source rows (two genus-four and one genus-five), giving 590 direct and 112 transferred exclusions (702), leaving 724 unresolved with genus counts $(46,128,322,175,51,2)$. There are no listed edges meeting these three. Theorem~\ref{thm:cyclic-phi6-SR8} supplies one further genus-four source-open exclusion without a listed edge: 591 direct, 112 transferred (703), 723 unresolved with counts $(46,128,321,175,51,2)$. 

Corollary~\ref{cor:split-phi6-order8-first13} adds thirteen more direct exclusions (two genus-three, nine genus-four and two genus-five), with no new transfer: 604 direct, 112 transferred (716), 710 unresolved with counts $(46,126,312,173,51,2)$. Corollary~\ref{cor:cyclic-phi6-order8-source43} adds 43 additional direct source classifications (23 genus three, 13 genus four, seven genus five), with no additional listed ribbon edge: 647 direct, 112 transferred (759), 667 unresolved with counts $(46,103,299,166,51,2)$. Corollary~\ref{cor:phi10-composite-two} adds the two genus-five source-open rows, giving 649 direct, 112 transferred (761), 665 unresolved with counts $(46,103,299,164,51,2)$. Corollary~\ref{cor:split-phi6-order8-next18} supplies eighteen further direct detections (16 genus-four and two genus-five), giving 667 direct and 112 transferred (779), with 647 unresolved and counts $(46,103,283,162,51,2)$. No new listed edge meets these rows. Corollary~\ref{cor:split-phi6-order8-next14} adds fourteen further direct classifications (two genus-three, eleven genus-four and one genus-five), all originally open in both categories, giving 681 direct and 112 transferred (793), with 633 unresolved and genus counts $(46,101,272,161,51,2)$. No listed ribbon edges meet these fourteen. 

Corollary~\ref{cor:split-phi6-order8-next20} adds twenty further direct detections (three genus-three, thirteen genus-four and four genus-five), giving 701 direct and 112 transferred (813), with 613 unresolved and genus counts $(46,98,259,157,51,2)$. No listed ribbon edge meets these twenty. Corollary~\ref{cor:split-phi6-order8-next21} adds 21 further rows (one genus-three, seventeen genus-four and three genus-five), giving 722 direct and 112 transferred exclusions (834), with 592 unresolved and genus counts $(46,97,242,154,51,2)$. Corollary~\ref{cor:phi6-order16-source} adds 15 disjoint further rows (nine genus-three and six genus-four), giving 737 direct and 112 transferred exclusions (849), with 577 unresolved and genus counts $(46,88,236,154,51,2)$. No new listed ribbon edge meets either group. 

The following historical continuation of the direct classifications
retains 112 transferred exclusions and three positive locally flat
slice decisions. The six-component tuple is the unresolved
Seifert-genus distribution in its preceding convention.
For the first seven rows and the final row, the newly detected
source knots have no listed incident ribbon edge; the order-thirty-two
row is recorded separately below with its previous smooth flags.

\begin{longtable}{@{}p{.33\linewidth}rrrp{.23\linewidth}@{}}
\toprule
Historical continuation & Direct & Total excluded & Open & Open distribution\\
\midrule
\endfirsthead
\toprule
Historical continuation & Direct & Total excluded & Open & Open distribution\\
\midrule
\endhead
Cor.~\ref{cor:split-phi6-order8-next27} (+27: 18 genus four, 9 genus five) &764&876&550&$(46,88,218,145,51,2)$\\
Prop.~\ref{prop:split16-source-first} (+1: genus-four \texttt{16n178564}) &765&877&549&$(46,88,217,145,51,2)$\\
Cor.~\ref{cor:split16-source-next20} (+1: genus four) &766&878&548&$(46,88,216,145,51,2)$\\
Cor.~\ref{cor:split-phi6-order8-complete-source} (+26: 20 genus four, 6 genus five) &792&904&522&$(46,88,196,139,51,2)$\\
Cor.~\ref{cor:split16-source-next30} (+11: 1 genus three, 9 genus four, 1 genus five) &803&915&511&$(46,87,187,138,51,2)$\\
Cor.~\ref{cor:split-source-order16-final40} (+12: 10 genus four, 2 genus five) &815&927&499&$(46,87,177,136,51,2)$\\
Cor.~\ref{cor:split-source-order16-two-lines} (+4: 1 genus three, 3 genus four) &819&931&495&$(46,86,174,136,51,2)$\\
Cor.~\ref{cor:split-source-order32} (+2: genus four) &821&933&493&$(46,86,172,136,51,2)$\\
Cor.~\ref{cor:split-source-order16-remainder} (+2: 1 genus four, 1 genus five) &823&935&491&$(46,86,171,135,51,2)$\\
\bottomrule
\end{longtable}

The historical independently reconciled crosswalk through 904
exclusions is in \path{DG_Source_Census_Crosswalk_904.zip}\hyperlink{dg-replay-A1818}{\textsuperscript{\scriptsize\sffamily A1818}}.
The full 1,429-identifier crosswalk for all 931 exclusions, three
positive decisions and 495 open rows was replayed from its own
archived identifier lists; see
\path{DG_Source_Census_Crosswalk_931.zip}\hyperlink{dg-replay-A1819}{\textsuperscript{\scriptsize\sffamily A1819}}.
The disjoint modulus-eight screen was completed at the 904
checkpoint. The order-thirty-two extension adds two previously
topologically undecided genus-four rows, both already smoothly
nonslice; both have exact smooth and locally flat genus one by
Corollary~\ref{cor:genus-split32-two}. The corresponding crosswalk
is in \path{DG_Source_Census_Crosswalk_933.zip}\hyperlink{dg-replay-A1820}{\textsuperscript{\scriptsize\sffamily A1820}}.
The disjoint order-sixteen remainder adds two rows originally
undecided in both categories; both have exact four-ball genus one
in both categories by Corollary~\ref{cor:genus-split16-remainder}.
The final crosswalk of this historical sequence is in
\path{DG_Source_Census_Crosswalk_935.zip}\hyperlink{dg-replay-A1821}{\textsuperscript{\scriptsize\sffamily A1821}}.

The source flags of the excluded knots at the indicated historical
checkpoints are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
Historical total excluded & Originally smoothly undecided & Originally smoothly nonslice\\
\midrule
904&709&195\\
931&730&201\\
933&730&203\\
935&732&203\\
\bottomrule
\end{tabular}
\end{center}
The original-undecided counts do not claim that all of those
smooth nonsliceness discoveries were new relative to intervening
papers; the identifier crosschecks below distinguish external
overlaps. The present census is reconciled separately.

The archived v5.12 crosschecks below describe their original comparison;
the statement there about those two rows refers to that earlier comparison.

\begin{center}\small
\begin{tabular}{@{}rlll@{}}
\toprule
\(g_3\)&Identifier&Topological conclusion&Proof\\
\midrule
2&\texttt{19nh\_000035574}&\(g_4=1\), infinite order&Prop.~\ref{prop:v512-cg35574}\\
4&\texttt{19nh\_008742387}&\(g_4=1\), infinite order&Props.~\ref{prop:v512-fifth-cover}, \ref{prop:higher-primary-genera}; Cor.~\ref{cor:8742387-infinite}\\
\bottomrule
\end{tabular}
\end{center}
The update archive replays the new exact character computations
from the pinned diagrams. The \(+25\) surgery identifications and
smooth surface witness use the earlier marked geometric certificates.
The graph count replays from the external pinned D--G archive.
The order computation for the genus-four knot is incomplete.

\paragraph{Comparison with Livingston's Goeritz obstruction.}
The finite-prime Witt-residue test of Livingston~\cite[\S8.3 and Appendix~A]{Livingston} was independently replayed on the planar diagrams of all 3,869,541 plausibly slice knots in the D--G v1 archive~\cite{DG}. The replay detected 413 knots, agreeing with Livingston's total: 368 first detected at the prime~3, 44 at~5, and one at~7. Each detected knot was already recorded as topologically nonslice in the D--G archive. The detected set is disjoint from the 313 direct and 112 ribbon-concordance deductions above, and from the 1,004 census rows with topological status still open after those deductions. Thus the test adds no classification in the cohorts treated here. A vanishing residue does not imply sliceness. The exact replay and row-level comparison are included in the electronic supplement, in \path{DG_Livingston_Goeritz_Crosscheck.zip}\hyperlink{dg-replay-A1472}{\textsuperscript{\scriptsize\sffamily A1472}}.

\paragraph{Identifier comparison with the DLS smooth obstruction.}
Dunfield--Lipshitz--Sch\"utz~\cite[\S7.1]{DLSLocal} report 890 smooth
nonsliceness detections beyond the previously computed tests in their
cohort. Dunfield--Gong~\cite[\S4, Table~9]{DG} record this total in the
exclusive reduced LEO row (838 outside the set already excluded by
their topological tests). To identify those 890 knots, the author used
the D--G v1 archive: in \path{plausibly_slice.csv.bz2}, retain rows
with nonzero \path{CLS_red} for which the three ordinary Rasmussen
invariants and the odd $\mathrm{Sq}^{1}$ refinement in the preceding
Table~9 rows are zero. The retained entries have no missing values
in these fields. This is a reconstruction from the archived values,
not a recalculation of the local even--odd complexes. The join below
uses exact census identifiers.

\begin{center}
\small
\begin{tabular}{rll}
\hline
$g_3$ & Census identifier & Locally flat slice status in this paper\\
\hline
4 & \texttt{19nh\_060790859} & Nonslice (Theorem~\ref{thm:higher-both})\\
4 & \texttt{19nh\_138483398} & Nonslice (Theorem~\ref{thm:higher-both})\\
3 & \texttt{18nh\_06434498} & Open\\
3 & \texttt{19nh\_000384104} & Nonslice (Prop.~\ref{prop:double-cover-complete})\\
3 & \texttt{19nh\_007544415} & Open\\
4 & \texttt{19nh\_031679641} & Open\\
\hline
\end{tabular}
\end{center}

The first two knots are the only matches among the 315 direct
topological exclusions. They were already known to be smoothly
nonslice; the additional conclusion here is that they are
\emph{topologically} nonslice. None of the 112 ribbon-concordance
transfers belongs to the DLS 890. Their prior smooth classification
is instead credited to Grlj in Proposition~\ref{prop:ribbon-propagation-v56}.
The last four knots are the only DLS matches among the 1,002 rows
whose topological slice status was still open at the obstruction-only snapshot.
The completed double-cover screen now excludes locally flat sliceness
for \texttt{19nh\_000384104}, independently of its prior smooth obstruction.
Those 1,002 rows have Seifert genera $2$ through $7$, with counts
$47,237,442,217,57,2$, respectively. The four matches are already
recorded as smoothly nonslice in the D--G data; Table~9 reports
aggregate counts, not an identifier list for this row. In particular,
the smooth obstruction by itself does not settle locally flat sliceness
for any of these four. The table records the new locally flat conclusion where proved. The electronic supplement \path{DG_DLS_890_Identifier_Crosscheck.zip}\hyperlink{dg-replay-A1259}{\textsuperscript{\scriptsize\sffamily A1259}}
contains the reconstructed roster, the join, and replay instructions.

\section{Ribbon obstructions for 24 further census knots}
\label{sec:ribbon-census-725}
We distinguish existence of a locally flat slice disk from existence
of one inducing the surjections of \S\ref{sec:genus-two}.
Among the 1,002 rows still topologically unresolved at the obstruction-only snapshot, of Seifert genus
two through seven in the fixed comparison, 759 are also smooth-open
under the pinned literature and four-ball genus filters.
The previous candidate register accounts for 34 of these;
the following screen concerns the other 725.
These are comparison counts, not counts for the entire prime-knot census.

\begin{proposition}\label{prop:ribbon-census-725}
The 24 originally open knots in Table~\ref{tab:ribbon-census-24} admit neither a
locally flat homotopy-ribbon disk nor a locally flat integral
Alexander-homology-ribbon disk. Sliceness is not decided by these
certificates in either category.
\end{proposition}

\begin{proof}
In the 20 rows denoted \textbf{N}, use the three-fold branched
cover and its finite \(2\)-primary character group \(B\).
By~\cite[Theorem~3.12]{DG} and the Alexander-module version of
the extension argument in \S\ref{app:slice-ribbon-register}, either
disk would give a deck-invariant subgroup of \(B\) of order
\(\sqrt{|B|}\) whose nontrivial characters all have norm reduced
twisted Alexander polynomials over their own character fields.
The computation may ignore isotropy, since doing so only enlarges
the search. It may also treat a zero or unresolved polynomial as
allowed. The deck transformation \(t\) satisfies \(t^2+t+1=0\)
on \(B\): \(t-1\) acts invertibly on the branched-cover homology
and its character dual by Alexander normalization at \(1\).
An order-\(2^j\) character and its deck translate generate a
subgroup of order \(2^{2j}\). Indeed the ring
\((\mathbb Z/2^j)[t]/(t^2+t+1)\) has residue field \(\mathbb F_4\),
so a relation with an odd coefficient would be a unit relation
on the character, even after extracting any common power of \(2\).
This gives a bound on the character orders in a possible
subgroup. Exact Smith arithmetic enumerates those characters;
deck action and cyclotomic conjugation preserve norm status.
The certificate enumerates subgroups generated by allowed
orbits, checking the norm requirement also on sums. In each
of the 20 rows none has the necessary order.

For the four rows denoted \textbf{B}, the two possible rational
quotient orders are \(t^2-t-1\) and \(t^2+t-1\), up to units.
Apply the rational class-three necessary condition of
Appendix~\ref{app:genus-two-data}. Both branches of the affine
Baker--Campbell--Hausdorff system are inconsistent: the ranks
of the coefficient and augmented matrices for each branch
are \((10,11)\) for the first two \textbf{B} rows of
Table~\ref{tab:ribbon-census-24} and \((7,8)\) for the last two,
in the compact presentations. The certificate also recomputes
the obstructions from separate marked presentations extracted
from the original planar diagrams for all 24 rows.
\end{proof}

The 24 rows are priorities for a smooth slice-disk search: a smooth
slice disk in the standard ball for any one of them would contradict
the smooth slice--ribbon conjecture. The other 701 rows are not
classified by this screen and are listed only in the computational
supplement. None enters the count of locally flat nonslice knots.

\section{Rank and direct summands through nineteen crossings}
\label{sec:rank-through19}

We now compare the census with a larger set of knots.
Write \(G_{19}^{\mathrm{top}}\) and \(G_{19}^{\mathrm{smooth}}\) for the
subgroups of the respective concordance groups generated by classes of
prime knots of crossing number at most nineteen.

\begin{theorem}\label{thm:rank-through19}
Both \(G_{19}^{\mathrm{top}}\) and \(G_{19}^{\mathrm{smooth}}\) have rank
at least \(62{,}054\). The same list of knots witnesses both inequalities.
It contains the original 147 classes of Theorem~\ref{thm:rank-g345}.
\end{theorem}

\paragraph{The signature-jump test.}
For \(\omega\in S^1\setminus\{1\}\), the jump is the signature just
after \(\omega\) minus the signature just before it, taken in the
counterclockwise direction. This difference of regular
Levine--Tristram signature values is additive and vanishes on locally
flat slice knots~\cite{ChaLivingstonJump}. A simple zero of the
Alexander polynomial on the unit circle gives a nonzero jump:
away from 1 the Hermitian determinant is the Alexander polynomial
times a locally nonvanishing factor. At a simple zero the nullity is one,
and exactly one eigenvalue changes sign. Jumps vanish off the roots of
the Alexander polynomial.

Normalize a symmetric Alexander polynomial as \(P(t+t^{-1})\).
An irreducible factor \(f\) of \(P\) of exponent one with a real root
\(x_0\in(-2,2)\) gives a simple root at either unit complex number
satisfying \(t+t^{-1}=x_0\), since \(t\ne \pm1\) and \(f\) is separable.
If \(f\) divides none of the previous trace polynomials, the jump at
that root annihilates the preceding classes. This is an ordered test:
later polynomials may contain \(f\). In a relation, apply the jump for
the last added knot with nonzero coefficient. All earlier coefficients
drop out, so that last coefficient is zero. The initial 147 polynomials
have span at most four in \(t\), so no trace factor of degree at least
three is shared with them.

\paragraph{The first comparison.}
From the pinned KnotInfo data~\cite{KnotInfoRank}, take one prime knot
through thirteen crossings for each distinct irreducible Alexander
polynomial of degree greater than four admitting a representative of
nonzero ordinary signature. There are 3,113 choices. The signature is
zero just off 1 by nonsingularity of the skew part of the Seifert form.
It is nonzero at \(-1\), so it jumps somewhere. By irreducibility, its
roots are not shared with any other selected polynomial or with the
initial 147. The data and exact polynomial tests are indexed in
Appendix~\ref{app:rank-through19}.

The six torus additions, in order, are
\[
 T(2,15),\;T(2,17),\;T(2,19),\;T(3,7),\;T(4,5),\;T(3,8).
\]
Their displayed diagrams have respectively \(15,17,19,14,15,16\)
crossings. They jump at primitive roots of respective orders
\(30,34,38,21,20,24\) by the torus Alexander formula~\cite{LivingstonTorus}.
The corresponding cyclotomic factors have degree greater than four,
are absent from the selected KnotInfo polynomials, and at each step
are absent from the earlier torus polynomials.

\paragraph{The additional algebraically slice class.}
The knot \(12n_{731}\), whose infinite order was known to
Collins~\cite[Theorem~5.4.2]{CollinsOrdersRank}, also extends the
original 147 as an independent class. This requires a mixed-sum
argument, not just its individual order. The supplied diagrams and
Smith computations give an \(11\)-primary linking group
\(\mathbb Z/121\) for this knot and none for the original 147. The
certificate gives one distinct self-dual irreducible quartic, of odd
valuation, for each nonzero order-eleven character up to sign; the
zero character has no odd valuation at these primes. If a character
is extended to a higher eleven-power coefficient field, at least
one factor of each fixed quartic stays fixed by reciprocity:
the extension has odd degree, and reciprocity permutes an odd number
of factors by an involution. Distinct original primes remain disjoint.
The trivial-character factors of the other 147 are norms away from
the variable minus one, by their Fox--Milnor factorizations and
taking the resultant for the double-cover variable. These claims are
checked in the mixed-class bundle in Appendix~\ref{app:rank-through19}.

Indeed, invert a hypothetical relation if needed to make the
coefficient of \(12n_{731}\) equal to \(n>0\). Let \(M\) be the
eleven-primary slice metabolizer in \((\mathbb Z/121)^n\), and let
\(W=(M\bmod 11)^\perp\subset\mathbb F_{11}^n\) for the dot product.
Since the linking form is a fixed unit times the diagonal form
divided by 121, \(M\bmod11\) is isotropic. In particular
\(\dim W\ge n/2\). The twisted norm obstruction~\cite{HKL} forces
each nonzero sign class to occur an even number of times in every
\(w\in W\), using the five distinct quartics. For a nonzero coordinate
functional \(\ell\) on \(W\), sum the parity for the sign class
\(\{1,-1\}\) over the affine slice \(\ell=1\). A functional not
proportional to \(\ell\) contributes an even number; among proportional
ones, only \(\ell\) and \(-\ell\) contribute. Thus each nonzero
coordinate functional up to sign occurs an even number of times.
These functionals span \(W^*\), giving \(\dim W\le n/2\). Equality
requires \(n/2\) independent sign classes, each occurring exactly
twice; also \(W=M\bmod11\) is isotropic. A vector with exactly one
functional in this basis equal to 1 and the others zero then has
dot square 2, a contradiction. This kills the extra coefficient.
The knot \(12n_{731}\) has no unit-circle Alexander roots, so this
mixed argument may be applied after eliminating the 3,113 and six
torus coefficients by jumps.

\paragraph{Bridge-stratified additions.}
The non-torus two-bridge search uses even continued fractions with
crossing count 14 through 19. It computes the Alexander traces by the
Conway continuant~\cite{KoseleffPeckerRank} and replays the selected
rows by the Minkus walk~\cite{HosteRank}. This supplies 34,305 prime
knots of bridge number two. The three-bridge search uses closures of
three-strand braid words of length at most nineteen whose permutations
are 3-cycles. The reduced Burau computation is replayed using a
cofactor for the unreduced representation~\cite{MortonRank}.
The full traces differ from those of all two-bridge knots through
nineteen crossings and from that of the unknot, certifying bridge
number three. For primality, a composite three-braid closure would be
a sum of two braid-index-two knots by braid-index additivity
\cite{BirmanMenascoRank}. Both factors would be two-strand torus knots;
the Alexander span is bounded by the braid word length minus two,
and the selected traces do not occur in the resulting finite product
list. There are 1,827 selected alternating-sign words and 150 more
from positive and centrally twisted words.

For bridge numbers \(b=4,5,6\), use Montesinos diagrams with \(b\)
rational tangles of denominator at least two and an integer tangle.
Each selected diagram is a knot with at most nineteen crossings.
Its double branched cover has exactly the displayed exceptional
fibers and negative base orbifold Euler characteristic; it is
irreducible. A composite knot would give a reducible double branched
cover, since the branched double cover of a nontrivial knot is not
\(S^3\) by the Smith conjecture. The exact bridge number is \(b\) by
Boileau--Zieschang~\cite{BoileauZieschangRank}.
For these rows a second Fox minor replays the Alexander polynomial,
with additional Seifert-matrix checks on the specified sample and
all 23 bridge-six rows. All three searches use the ordered
signature-jump test above, with exact factorization and exact
real-root tests (including rational sign brackets), in the order
specified in the supplement.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Stage & Added & Cumulative\\
\midrule
Previously unresolved D--G cohort & 147 & 147\\
KnotInfo through thirteen crossings & 3,113 & 3,260\\
\(T(2,15),T(2,17),T(2,19)\) & 3 & 3,263\\
\(12n_{731}\), mixed proof & 1 & 3,264\\
\(T(3,7),T(4,5),T(3,8)\) & 3 & 3,267\\
Non-torus two-bridge & 34,305 & 37,572\\
Closed three-braid, exact bridge three & 1,977 & 39,549\\
Montesinos, exact bridge four & 21,049 & 60,598\\
Montesinos, exact bridge five & 1,433 & 62,031\\
Montesinos, exact bridge six & 23 & 62,054\\
\bottomrule
\end{tabular}
\end{center}

With the six torus knots assigned their bridge numbers, the counts
of explicitly bridge-certified witnesses are as follows. No bridge
number is assigned in this tally to the separate pool of 3,261
witnesses (the 147, the 3,113 and \(12n_{731}\)); some may have the
same bridge numbers.
\[
\begin{array}{c|rrrrrr|r}
b &1&2&3&4&5&6&\ge7\\ \hline
\text{certified witnesses} &0&34{,}308&1{,}979&21{,}050&1{,}433&23&0 .
\end{array}
\]
The zero in the final column is a statement about the certificate,
not a bridge-number bound for the census. The ordered test removes all
the signature-detected coefficients in a relation. The mixed argument
above and Theorem~\ref{thm:rank-g345} remove the rest. This proves
Theorem~\ref{thm:rank-through19} in the topological group and hence,
by forgetting smoothness, in the smooth group.

\subsection{Integral projections onto specified knots}
\label{subsec:rank19-integral}
Let \(\mathcal C^c\) denote the full knot concordance group, with
\(c=\mathrm{top}\) for locally flat concordance and
\(c=\mathrm{smooth}\) for smooth concordance. We use the marked
diagrams in the supplement, including their choices of mirror.

\begin{theorem}\label{thm:rank19-integral}
Delete the original 147 knots of Theorem~\ref{thm:rank-g345} and
\(12n_{731}\) from the list of Theorem~\ref{thm:rank-through19}.
The remaining \(61{,}906\) knots freely generate a direct summand
of \(\mathcal C^c\) in both categories. The projections commute
with forgetting smoothness, kill all 148 deleted classes and
restrict to projections on \(G_{19}^c\). The same knots give a
free summand of the same rank in integral algebraic concordance.
\end{theorem}
\begin{proof}
Write \(m=61{,}906\). Order \(K_1,\ldots,K_m\) by the KnotInfo
representative file, the six torus knots as displayed, the two-bridge
file, the two three-braid files (main, extra) and the Montesinos
files (positive, signed). Keep file order within each block.
Write \(\Delta_K(t)=P_K(t+t^{-1})\), with \(P_K(2)=1\).
Let \(f_i\) be the primitive irreducible trace factor with positive
leading coefficient used at step \(i\). For the first 3,113 use the
full trace up to sign, since a factorization would lift to one of
the Alexander polynomial. For \(T(p,q)\) use the trace of the
centered \(\Phi_{pq}\). For the last 58,787 use the marked witness.
By the ordered tests above and Appendix~\ref{app:rank-through19},
\[
 \deg f_i\ge3,\qquad \operatorname{ord}_{f_i}P_{K_i}=1,\qquad
 f_i\nmid P_{K_j}\quad(j<i).
\]
Take the largest root \(x_i\) of \(f_i\) in \((-2,2)\).
Set \(\theta_i=\arccos(x_i/2)\) and define
\[
 J_i(K)=\lim_{\epsilon\downarrow0}
 \frac{\sigma_K(e^{\mathrm i(\theta_i+\epsilon)})-
       \sigma_K(e^{\mathrm i(\theta_i-\epsilon)})}{2}.
\]
Use \(H(z)=(1-z)V+(1-\bar z)V^T\) for a Seifert matrix \(V\)
of size \(2g\), with ordinary signature \(-2\) on the positive
trefoil. On regular arcs the signature is constant and even,
since \(H\) is nonsingular of even size. For a metabolic form
its half-dimensional isotropic subspace forces signature zero there.
For each comparison choose punctured arcs regular for all the
finitely many forms involved. Direct sums add signatures, so these
half-jumps are integral homomorphisms on algebraic concordance.
They pull back in both categories since locally flat slice knots
are algebraically slice~\cite{LivingstonSurveyRank,ConwayLTS}. This argument
never evaluates a singular signature.

On the unit circle,
\(\det H(z)=(1-\bar z)^{2g}\det(zV-V^T)\).
The root in the diagonal test is simple in the angle because
\(-2\sin\theta_i\ne0\). Nullity at least two would annul all
cofactors and hence the derivative of the determinant. Thus one
eigenvalue vanishes, and it changes sign since the real determinant
does. It follows that \(J_i(K_i)=\pm1\). At every earlier column the
determinant is nonzero there. The original 147 have trace degree at
most two. The trace \(17-22x+11x^2-2x^3\) of \(12n_{731}\) decreases
strictly to 1 on \([-2,2]\). Thus \(J=(J_i)_i\) kills all 148.

Let \(E\colon\mathbb Z^m\to\mathcal C^c\) send \(e_i\) to \([K_i]\).
The finite matrix \(A=JE\) is upper triangular with diagonal
entries in \(\{1,-1\}\). The finite triangular argument
(cf.~\cite[Lemma~6.4]{OSSrank}) gives
\[
 L=A^{-1}J,\qquad LE=I,\qquad \Pi=EL,\qquad
 \mathcal C^c=\operatorname{im}E\oplus\ker J .
\]
The proof applies verbatim to algebraic concordance and to any
subgroup containing the chosen classes. Both \(E\) and \(J\)
respect the forgetful maps.
\end{proof}

\paragraph{The explicit inverse.}
The full factor test in Appendix~\ref{app:rank-through19} gives
21 off-diagonal entries. Every one has row at most 3,113 and column
greater than 3,113. Write \(D=\operatorname{diag}(A)\) and
\(N=A-D\). Then \(D^2=I\) and \(NDN=0\), so multiplication on
either side gives
\[
 A^{-1}=D-DND,\qquad
 L_i=d_i\Big(J_i-\sum_{j>i}A_{ij}d_jJ_j\Big),
 \qquad d_i=A_{ii}.
\]
For instance \(Ae_{38552}=e_1+e_{38552}\), with \(d_1=-1\) and
\(d_{38552}=1\). The correction cancels the first coordinate.
Triangularity alone suffices for the splitting.

\paragraph{The algebraically slice part.}
All 148 deleted knots are algebraically slice. For each diagram
Appendix~\ref{app:rank-through19} supplies a Seifert matrix \(V\)
and a unimodular integral matrix \(W\) for which the first half of
the rows span a zero subform of \(V\). Thus these rows exhibit an
integral metabolizer. In particular every homomorphism factoring
through algebraic concordance vanishes on their span \(B\).

\begin{corollary}\label{cor:rank19-smooth}
Adjoin \texttt{16n800378}, \texttt{18nh\_00001632} and
\texttt{18nh\_00000707}, in this order, to the \(61{,}906\) knots
of Theorem~\ref{thm:rank19-integral}. They freely generate a direct
summand of rank \(61{,}909\) in \(\mathcal C^{\mathrm{smooth}}\)
and in \(G_{19}^{\mathrm{smooth}}\).
\end{corollary}
\begin{proof}
Let \(U\) send the standard basis of \(\mathbb Z^3\) to the three
displayed classes. The even field Rasmussen invariants and knot
Floer invariant give an integral homomorphism
\(F=(s_{\mathbb F_2}/2,s_{\mathbb Q}/2,\tau)^T\)
by~\cite[Corollary~2.8]{LSRasmussen} and~\cite{OSTauRank}.
The marked computations in Appendix~\ref{app:rank-through19} give
\[
 M=FU=\begin{pmatrix}1&1&1\\0&1&1\\0&0&1\end{pmatrix},
 \qquad M^{-1}=\begin{pmatrix}1&-1&0\\0&1&-1\\0&0&1\end{pmatrix}.
\]
Since \(JU=0\), the map
\[
 x\longmapsto \big(Lx,\,M^{-1}F(x-\Pi x)\big)
\]
is a left inverse to \((a,b)\mapsto Ea+Ub\). In particular
\(\Pi^+=\Pi+UM^{-1}F(1-\Pi)\) is the desired projection, with
kernel \(\ker J\cap\ker F\). To see the need to subtract \(\Pi x\), observe that
the positive \(T(2,15)\) is fixed by \(\Pi\) and has \(\tau=7\)~\cite{OSTauRank}.
\end{proof}

\subsection{Four further smooth generators}\label{sec:DGmore}
For the rest of this section and Appendix~\ref{app:DGnew}, use \(R_i\) for the 148 deleted knots spanning \(B\). Number the original 147 in ledger
order, starting at one, and put \(R_{148}=12n_{731}\). Use \(E,J,L,\Pi,U,F,M,\Pi^+\) from
Theorem~\ref{thm:rank19-integral} and Corollary~\ref{cor:rank19-smooth},
so \(U=(R_1,R_3,R_2)\). Put \(Q=1-\Pi^+\). Since \(JR_i=0\), for
\(FR_i=(x,y,z)^T\) we have
\[
 QR_i=R_i-(x-y)R_1-(y-z)R_3-zR_2.
\]

\begin{theorem}\label{thm:DGfour}
Adjoin the following four marked knots, in the indicated order,
to the \(61{,}909\) smooth generators of Corollary~\ref{cor:rank19-smooth}.
\[
\begin{array}{ccl}
\toprule
i & R_i & QR_i\\
\midrule
24&\texttt{17nh\_1907609}&R_{24}+R_2\\
44&\texttt{19nh\_003969709}&R_{44}-R_2\\
128&\texttt{19nh\_138483398}&R_{128}\\
141&\texttt{19nh\_060089553}&R_{141}+R_2\\
\bottomrule
\end{array}
\]
The resulting knots freely generate a direct summand of rank
\(61{,}913\) in both \(\mathcal C^{\mathrm{smooth}}\) and \(G_{19}^{\mathrm{smooth}}\).
The first three additions alone give rank \(61{,}912\) without an
\(\mathfrak{sl}_3\) invariant.
\end{theorem}

\begin{proof}
Use the reduced odd Khovanov and even Bar--Natan local equivalence
triple of Dunfield--Lipshitz--Sch\"utz~\cite[Proposition 3.12]{DLSLocal}.
After base change and centering by \(-s_{\mathbb F_2}\), take its
standard word over
\[
 R=\mathbb Z_2[h]/(2h)
   =\mathbb Z_2\times_{\mathbb F_2}\mathbb F_2[h],
\]
where \(\mathbb Z_2\) denotes the 2-adic integers. We use
\cite[Definitions 2.26 and 2.52, Propositions 2.27 and 2.60]{DGOdd},
with the pullback identification in the proof of Corollary 2.62 there.
By additivity of \(s_{\mathbb F_2}\), centering gives a homomorphism
into the subgroup with \(s_{\mathbb F_2}=0\), on which Proposition 2.60
applies. In a word
\((a_1,\ldots,a_{2r})\) let \(\varphi_j^o\) count \(+j\) minus
\(-j\) at odd indices and \(\psi_j^o\) do so at even indices.
These are smooth concordance homomorphisms. Set
\[
 D_o=\tfrac12\sum_{j\ge1}(\varphi_j^o-\psi_j^o),
 \qquad S=s_{\mathfrak{sl}_3}^{3}/2,\qquad
 H=(\varphi_1^o,-\varphi_3^o,D_o,S)^T.
\]
Each sum has finite support on every knot. Both signed totals are
\(r\bmod 2\), so \(D_o\) is integer valued on the entire group. The
sum must include all lengths. By~\cite[Theorems 1.1 and 6.2]{DGSl},
the characteristic-three image is generated by the trefoil value \(2\).
Thus \(S\) is also an integral homomorphism.

The marked inputs, verified in Appendix~\ref{app:DGnew}, are as follows. A blank word is
written \(()\). The last column gives the three surviving filtration
degrees in the characteristic-three calculation.
\[
\begin{array}{rclc}
\toprule
i& FR_i & \text{centered odd word} & q\text{-degrees}\\
\midrule
1&(1,0,0)&(-1,-1,1,-1,-1,-1)&(-2,0,2)\\
3&(1,1,0)&()&(2,4,6)\\
2&(1,1,1)&()&(2,4,6)\\
24&(-1,-1,-1)&(1,1)&(-6,-4,-2)\\
44&(1,1,1)&(-3,-1)&(2,4,6)\\
128&(0,0,0)&(2,-1,-1,-1,1,1,-2,1,1,-1,-1,-1)&(-2,0,2)\\
141&(-1,-1,-1)&(1,1,-1,1,1,1)&(-2,0,2)\\
\bottomrule
\end{array}
\]
Write \(W=(R_{24},R_{44},R_{128},R_{141})\) and \(P=QW\).
In column 128 the length-two contributions cancel, whereas the
even-indexed signed total is \(-2\). In column 141 adding \(R_2\)
changes \(S\) from zero to one. Thus
\[
 C=HP=\begin{pmatrix}1&0&0&1\\0&1&0&0\\0&0&1&-1\\0&0&0&1\end{pmatrix},
 \qquad C^{-1}=\begin{pmatrix}1&0&0&-1\\0&1&0&0\\0&0&1&1\\0&0&0&1\end{pmatrix}.
\]

For any \(x\) put \(b=M^{-1}F(1-\Pi)x\), \(c=C^{-1}HQx\), and
\(B_*=M^{-1}FW=e_3(-1,1,0,-1)\). The projection and the
coefficient retraction in the \emph{original} basis are
\[
 \boxed{\ \Pi^*=\Pi^++PC^{-1}HQ\ },\qquad
 \boxed{\ x\longmapsto (Lx,\,b-B_*c,\,c)\ }.
\]
Indeed \(P=W-UB_*\), \(QP=P\), and \(Q\) kills \(E,U\).
Hence the coefficient map sends \(Ea+Uu+Ww\) to \((a,u,w)\).
This proves both independence and splitting. The kernel is
\(\ker J\cap\ker F\cap\ker H\). Restriction gives the second
ambient assertion. Truncating to the first three new rows and columns
gives the identity. This proves the intermediate rank assertion.
\end{proof}

\paragraph{The inverse before adjoining a torus knot.}
On the seven columns in the order \((U,W)\) write
\(A_7=\binom{F}{H}(U,W)\). The preceding block elimination gives
\(\det A_7=\det M\det C=1\) and
\[
 A_7^{-1}=\begin{pmatrix}
 1&-1&0&0&0&0&0\\
 0&1&-1&0&0&0&0\\
 1&-1&1&1&-1&0&0\\
 1&0&0&1&0&0&-1\\
 0&0&0&0&1&0&0\\
 -1&0&0&0&0&1&1\\
 0&-1&0&0&0&0&1
 \end{pmatrix}.
\]
Apply this inverse to the stacked values on \(x-\Pi x\). Doubling
either \(D_o\) or \(S\) would give determinant two in this minor.

\subsection{The two characteristics on the deleted family}
\label{subsec:DG-sl-three-complete}
Keep \(S\) and \(Q\) as above. Put
\(T=s_{\mathfrak{sl}_3}^{2}\) and \(Z=(T-S)Q\).
The superscripts indicate characteristics. By~\cite[Theorem 6.2]{DGSl},
\(T\) is an integral homomorphism. The value \(T(R_{141})=-1\)
precludes halving it.

\begin{proposition}\label{prop:DGslcomplete}
In the marked orientations, the three entries needed below are
\[
 s_{\mathfrak{sl}_3}^{3}(R_{126})=2,\qquad
 s_{\mathfrak{sl}_3}^{2}(R_{146})=s_{\mathfrak{sl}_3}^{3}(R_{146})=0 .
\]
On the 148 columns, \(TQ=SQ\) is the row with sole nonzero entry \(1\) in column
141. Thus \(Z\) vanishes on the entire original span of \(62{,}054\) knots.
\end{proposition}
\begin{proof}
The following are ranks and filtration levels from the unreduced cochain windows.
Here \(n=\dim C^0\), \(r_-=\operatorname{rank}d^{-1}\) and
\(r_+=\operatorname{rank}d^0\).
\[
\begin{array}{clcrrrc}
\toprule
 i&\text{marked knot}&p&n&r_-&r_+&\text{levels}\\
\midrule
126&\texttt{19nh\_119433097}&3&486&258&225&(2,4,6)\\
146&\texttt{19nh\_169852405}&2&276&143&130&(-2,0,2)\\
146&\texttt{19nh\_169852405}&3&429&225&201&(-2,0,2)\\
\bottomrule
\end{array}
\]
Use \(X^3-1\) over \(\mathbb F_2\) and \(X^3-X\) over \(\mathbb F_3\).
In each case \(d^0d^{-1}=0\) and \(n-r_--r_+=3\). For each displayed
level \(q_i\), the certificate supplies a cycle \(z_i\) supported in
quantum degree at most \(q_i\) and a functional \(y_i\) supported in
degree at least \(q_i\) with \(y_i d^{-1}=0\) and \(y_i z_i=1\).
Ordering the levels increasingly makes \((y_i z_j)\) upper unitriangular.
For any cutoff \(a\), the cycles with \(q_i\le a\) give independent
classes, and the remaining functionals annihilate the cutoff image.
This proves the listed levels, including the absence of others.
The middle level is \(2s_{\mathfrak{sl}_3}^{p}\).
Mirror diagrams with independent closure at a cut strand give the
negated, reversed triples.

Write \(FR_i=(x_i,y_i',t_i)^T\). On \(U=(R_1,R_3,R_2)\) the row \(T-S\)
is \((2,1,1)\). Since \((2,1,1)M^{-1}=(2,-1,0)\) and \(JR_i=0\),
\[
 ZR_i=TR_i-SR_i-2x_i+y_i' .
\]
Row by row, the ledger in Appendix~\ref{app:DGnew} gives \(TR_i=2x_i-y_i'+SR_i\) and
\(SR_i-y_i'=\mathbf 1_{\{i=141\}}\) for every \(i\).
Also \(QE=0\). This proves the claim.
\end{proof}

\paragraph{The gcd criterion for this row.}
Let \(W=(R_{24},R_{44},R_{128},R_{141})\), \(P=QW\),
\(C=HP\) and \(\Pi^*=\Pi^++PC^{-1}HQ\).
Already the seven pivot columns imply \(Z\Pi^*=0\).
Since \(QR_{126}=R_{126}-R_2\), \(QR_{146}=R_{146}\) and
\(TR_{126}=TR_2=2,\ SR_2=1\), holding the other entries fixed, the only potential nonzero values are
\[
 u=1-SR_{126},\qquad v=TR_{146}-SR_{146}.
\]
The image of \(Z\) on \((1-\Pi^*)B\) is \(u\mathbb Z+v\mathbb Z\).
If \(au+bv=1\), the element \(z=(1-\Pi^*)(aR_{126}+bR_{146})\)
satisfies \(\Pi^*z=0\), \(Zz=1\), so \(\Pi^*+zZ\) fixes the old
summand and \(z\) and has image their direct sum. Conversely a unit
for this row on that subgroup forces \(\gcd(u,v)=1\).
By Proposition~\ref{prop:DGslcomplete}, \(u=v=0\), so the image is zero and its nonnegative generator
is \(0\). Even over \(\mathbb Q\) the additional row gives no
rank increase. Other homomorphisms on the residual subgroup could still detect a new direction.

\subsection{Separating a further torus knot}
\begin{theorem}\label{thm:DGsloutside}
The class of \(V=T(3,4)\), the positive torus knot of type \(8_{19}\),
lies outside the span of all \(62{,}054\) original witnesses, in both
categories. Adjoining it gives \(62{,}055\) independent classes in
each \(G_{19}^c\). The generators of Theorem~\ref{thm:DGfour} together
with \(V\) freely generate a direct summand of rank \(61{,}914\) in
\(\mathcal C^{\mathrm{smooth}}\) and in \(G_{19}^{\mathrm{smooth}}\).
The columns of \(E\) together with \(V\) give rank \(61{,}907\)
as a direct summand in both categories.
\end{theorem}
\begin{proof}
The knot is prime and has the eight-crossing positive braid diagram
\((\sigma_1\sigma_2)^4\). With \(x=t+t^{-1}\), its symmetrized
Alexander polynomial is
\[
 t^{-3}\frac{(t^{12}-1)(t-1)}{(t^3-1)(t^4-1)}
       =(x-1)(x^2-3).
\]
The selected irreducible factors of Theorem~\ref{thm:rank19-integral}
all have degree at least three, so \(JV=0\).
At \(e^{\pi\mathrm i/3}\) the root is simple. Write \(j\) for the
counterclockwise half-jump at that point. The argument of the same
theorem gives \(j(V)=\pm1\) and \(j(B)=0\) in either category.
Consequently
\[
 \eta=j(V)\,j(1-\Pi),\qquad
 \eta V=1,\qquad \eta E=0,\qquad \eta B=0 .
\]
Indeed \(\Pi V=0=\Pi B\), and \(\Pi E=E\). This separates \(V\)
even from the rational span. Theorem~\ref{thm:rank-through19} gives
the independent family, and \((L,\eta)\) retracts onto the coordinates
of \((E,V)\), with projection \(\Pi+V\eta\).

The subtraction matters. In our convention \(j(V)=-1\), and
\(j(T(2,15))=-1\) on column 3,114 of \(E\).
For the latter, the signatures on the two sides are \(-4,-6\).
Appendix~\ref{app:DGnew} gives the entire correction row
\[
 h=jE,\qquad b_6=hA^{-1},\qquad \eta=b_6J-j .
\]
Only the simple root and the normalization by \(j(V)\) are needed
for the abstract splitting.

For the smooth coordinates we have
\[
 FV=(3,3,3)^T,\qquad HV=(0,0,0,3)^T.
\]
Here \(\tau(V)=3\) by~\cite{OSTauRank} and \(S(V)=3\)
by~\cite[Theorem 1.1]{DGSl}. In the reduced unified matrix of the
positive braid the only generator of cohomological degree zero has
quantum degree six and is isolated. Inclusion and projection give
the two local maps for the shifted empty word. The homology at \(h=1\)
over \(\mathbb F_2\) has dimension one, and the integral Bar--Natan
pairing is one. Hence both half Rasmussen entries equal three and
the three odd counts vanish. The stacked column is three times that
of \(R_2\), so \(\Pi^*V=3R_2\).

Regard \(b=M^{-1}F(1-\Pi)\) and \(c=C^{-1}HQ\) as maps. For
\(\rho=\eta\), a coefficient retraction in the order \((E,U,W,V)\)
and the corresponding projection are
\[
 \boxed{r_{14}=(L,\ b-B_*c-3e_3\rho,\ c,\ \rho)},\qquad
 \boxed{\Pi_{14}=\Pi^*+(V-3R_2)\rho}.
\]
Indeed, the first three old blocks send \(V\) to \((0,3e_3,0)\).
The correction removes exactly that term and is zero on the old
generators. In particular omission of the correction fails on \(V\).
With \(e_3^{(7)}\) the third vector in seven coordinates, the
eight-column evaluation and its inverse are
\[
 A_8=\begin{pmatrix} A_7&3A_7 e_3^{(7)}\\0&1\end{pmatrix},
 \qquad A_8^{-1}=\begin{pmatrix} A_7^{-1}&-3e_3^{(7)}\\0&1\end{pmatrix}.
\]
Thus \(\det A_8=1\). All the projections restrict to the corresponding
subgroups through nineteen crossings since their images lie there.
\end{proof}

\paragraph{An alternative fourth row.}
Replacing \(S\) by \(T\) in \(H\) leaves \(C\) unchanged by
Proposition~\ref{prop:DGslcomplete}. Moreover \(T(V)=6=3T(R_2)\)
by the marked computation. The formulas for \(b,c,\Pi^*,r_{14}\)
therefore work with this replacement throughout, even without the
divisibility assertion for characteristic three. For the displayed inverse matrices, first
apply the integral row operation \(T\mapsto T-2F_1+F_2\), which
agrees with \(S\) on all eight columns. No equality on the full
ambient group is required.

\paragraph{A Floer alternative for the last coordinate.}
Write
\[
 \lambda(K)=\frac{\Upsilon'_K((2/3)^+)-\Upsilon'_K((2/3)^-)}{3},
 \qquad \ell=\lambda(1-\Pi).
\]
By~\cite[Proposition 1.7, Corollary 1.12 and Example 1.16]{OSSrank},
\((2/3)\Delta\Upsilon'(2/3)\) is even, the invariant is additive,
and the slopes for \(V\) change from \(-3\) to \(0\).
Hence \(\lambda\) is integral and \(\ell V=1\).
Appendix~\ref{app:DGnew} proves
\(\Upsilon_{R_i}(t)=-\tau(R_i)\min(t,2-t)\) for every \(i\).
Thus \(\ell B=0\), and \(\ell E=0\) by construction.
Taking \(\rho=\ell\) gives the same left-inverse property.
The first construction is independent of this Floer calculation.
\paragraph{What is left for the full list.}
The span of all \(62{,}054\) is \(\operatorname{im}E\oplus B\).
It splits in a given ambient group exactly when \(B\) splits in
the kernel of \(J\) there. Indeed, restrict a retraction onto the
full span to this kernel and project onto \(B\). Conversely a
retraction \(r\) onto \(B\) in the kernel gives \(\Pi+r(1-\Pi)\).
In the smooth group this is also equivalent to the span of the remaining
141 classes \((1-\Pi^*)R_i\) splitting in \(\ker\Pi^*\). Indeed, the
seven selected classes lie in \(B\), and \(\Pi^*B\) lies in their span.
The same restriction and subtraction argument applies. Adding \(V\)
does not answer this question. The two splitting constructions do not
require the mixed independence theorem.

\paragraph{Beyond the bridge searches.}
Bridge number organizes the search. The same method applies to
arbitrary diagrams when the matrix of half-jumps admits an integral
left inverse. Overlapping factors are allowed, but extra signature
rows cannot separate the algebraically slice classes in \(B\).

\subsection{Exact topological rank through nine crossings}
\label{subsec:rank-nine}
\begin{theorem}\label{thm:rank-nine}
The subgroup of locally flat topological concordance generated by the prime knots of at most nine crossings has free rank \(69\). In particular the corresponding smooth subgroup has rank at least \(69\).
Here, as in the nine-crossing census of Collins--Kirk--Livingston, both orientations of the three nonreversible entries are allowed.
\end{theorem}

\begin{proof}
Use the rational relation reduction of Collins--Kirk--Livingston~\cite[Appendix A]{CKLNine} and the underlying integral change of basis of Collins~\cite[Chapters 4 and 6]{CollinsOrdersRank}. There are 87 oriented generators and 18 independent slice or torsion directions. The other directions outside the following five have already been separated by the algebraic concordance invariants and the locally flat concordance obstructions used there:
\[
\begin{aligned}
J_1&=9_2-7_4,& J_2&=8_{21}-8_{18}-3_1,& J_3&=9_{23}-9_2-3_1,\\
J_4&=9_{32}^{r}-9_{32},& J_5&=9_{40}-8_{18}-4_1-3_1 .
\end{aligned}
\]
The 18 directions are the six order-two knot entries, one order-two reversal difference, and eleven slice entries of that basis. The classical concordance obstructions in Collins' Chapter 6 apply to locally flat disks (see his \S1.5). Reversing orientation acts on concordance; it fixes the four other directions and negates \(J_4\). Subtracting the reversed relation would make \(2a_4J_4\) slice. Collins' fivefold obstruction for \(J_4\) gives infinite topological concordance order, so \(a_4=0\). We may double the remaining candidate relation to remove \(4_1\) and \(8_{18}\), which are of order two.

We use odd-character-prime twisted Alexander norms on the branched double cover, as in~\cite[Theorem 8.1]{HKL}. Fix a linking metabolizer \(M\) associated to a hypothetical locally flat disk. On a \(p\)-primary summand \(H\) of exponent at most \(p^2\), let \(U\) be an orthogonal elementary direct summand. Then
\[
 P=\operatorname{pr}_U M[p] \quad\text{satisfies}\quad P^\perp\subseteq P
 \quad\text{inside }U.
\]
Indeed \((M[p])^\perp=M+pH\), since \(M[p]=M\cap H[p]\). For \(u\in P^\perp\), write \(u=m+ph\); then \(ph\in H[p]\), so \(m\in M[p]\), and \(ph\) projects to zero in \(U\). Character coordinates given by the linking form identify this projection with restrictions to \(U\), changing each cyclic coordinate by a fixed unit. In particular \(\dim P\) is at least half the number of elementary coordinates.

Here is the parity argument we will apply to each private factor. Coordinate restrictions give linear forms on \(P\). If the valuation in a self-conjugate-reciprocal factor is odd exactly at the nonzero labels of the selected coordinates, then each projective class of nonzero coordinate forms occurs an even number of times. To see this, sum the parity identity on \(\{\ell=1\}\) over \(\mathbb F_p\) with values in \(\mathbb F_2\): a nonproportional form takes each value equally often, an odd number of times, and the contribution of its nonzero labels is even. A proportional form contributes one. The same argument works if \(p=5\) and two private factors distinguish labels \(\pm1\) from \(\pm2\). In that case each such type occurs evenly within a projective class, by using both parity identities. The substitution \(\ell=1\) is in the fixed character coordinates of the calculation. Since the coordinate forms span \(P^*\), the dimension lower bound implies equality throughout: no coordinate forms vanish, each projective class has precisely two forms, and the projective representatives are independent. Thus \(P=P^\perp\) contains a vector supported on exactly one pair. For \(p=3\) its two nonzero entries have the same square; for \(p=5\) the two parity identities force the proportionality to be \(\pm1\), with the same consequence. If the signed linking coefficients on the two entries agree up to the same squared scaling, the self-pairing of this vector is nonzero, a contradiction. Constant even local valuations, including any extra omitted \(t-1\) factors, do not affect this argument.

\paragraph{The three-primary factor of \(9_{40}\).}
The support of \(U\) consists only of the copies of \(9_{40}\), all of one sign after cancellation. The whole three-primary part has exponent at most nine by the Smith groups in \cite[Appendix E]{CollinsOrdersRank}. At the prime three choose the linear factor of \(\Phi_6(t)\) at the upper root in \(\mathbb Q(\zeta_3)\); it is fixed by the conjugate-reciprocal involution. The nontrivial reduced polynomial for \(9_{40}\) is
\[
 (t^2-t+1)(t^2-10t+1)=t^4-11t^3+12t^2-11t+1 .
\]
Its trivial polynomial is \(\Phi_3(t)(t^2-7t+1)^2\). The other species at the prime three have no such factor; the complete trivial and nontrivial entries are displayed below. Norm parity, restricted to metabolizer characters and projected to \(U\), is therefore exactly the nonzero-label condition. The pairing argument excludes \(9_{40}\), and hence \(J_5\).

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Knot & Trivial character & Nontrivial order-three character\\\midrule
\(9_{40}\)& \(\Phi_3(t)(t^2-7t+1)^2\) & \(\Phi_6(t)(t^2-10t+1)\)\\
\(8_{21}\)& \(\Phi_3(t)(t^2-7t+1)\)& \((t+1)^2\)\\
\(9_{23}\)& \(\Phi_3(t)D(t)\)& \(\Phi_3(t)\)\\
\(9_2,7_4\)& \(D(t)\)& \(1\)\\
\(3_1\)& \(\Phi_3(t)\)& \(1\)\\\bottomrule
\end{tabular}
\end{center}
Here \(D(t)=16t^2-17t+16\). Polynomials are taken up to Laurent units in the respective coefficient fields. We computed the \(9_{40}\) row from its oriented diagram by two choices of Fox deletion. In particular its reduced nontrivial row differs from \(t^4-5t^3+4t^2-5t+1\) printed in Collins' Appendix E. The difference matters: it is the former, not the latter, that has the private simple \(\Phi_6\) factor. The computation here does not assume that printed row, or alter any of the other concordance orders drawn from the thesis.

\paragraph{Two five-primary tests.}
The remaining five-primary part is elementary. At nonzero order-five labels the two reciprocal quadratics of \(8_{21}\) have traces \(3(1\pm\sqrt5)/2\), and those of \(9_{23}\) have traces \((23\pm9\sqrt5)/2\). The trace \(c\) means the monic factor \(t^2-ct+1\). For each of the four traces the discriminant has opposite signs in the two real embeddings of \(\mathbb Q(\sqrt5)\), so is not a square in \(\mathbb Q(\zeta_5)\): if a square is real its square root is real or purely imaginary under conjugation, giving the same sign at both real embeddings. The four polynomials are thus irreducible and self-conjugate-reciprocal; they are distinct from one another and from the rational trivial-character factors. The other species contribute only units for nonzero five-primary characters, when such characters exist. For each of \(8_{21}\) and \(9_{23}\) the two factors identify its two nonzero label types, up to naming and fixed unit rescaling. Apply the parity argument on the corresponding species \(U\), all of one sign. This eliminates \(J_2\) and \(J_3\).

\paragraph{The final three-primary test.}
Only \(9_2\) and the inverse of \(7_4\) (or their simultaneous inverses) can remain. In linking coordinates their three-primary forms have the same sign and square class, as in \cite[Appendix E]{CollinsOrdersRank}. At \(p=3\) both cyclic factors have order three. The polynomial \(D(t)\) is irreducible over \(\mathbb Q(\zeta_3)\), since its discriminant \(-735\) does not have square root in that field, and is self-conjugate-reciprocal. It occurs once at label zero and not at nonzero labels. There are an even number of copies, so its parity identity is also the nonzero-label identity. The same argument again gives a nonisotropic pair, eliminating \(J_1\). All five coefficients vanish, proving the asserted rank.
\end{proof}

\paragraph{Reproduction and scope.}
The replay provides the PDs, the two exact deletions, and coefficient vectors in the cyclotomic basis. For a meridian of color \(c\), the induced representation over \(t=s^2\) can be written as \(s\left(\begin{smallmatrix}0&\zeta_p^c\\\zeta_p^{-c}&0\end{smallmatrix}\right)\).
For nontrivial labels, divide the deleted determinant by the two factors \(t-1\), one from the deletion denominator and one from reduction in the norm theorem; unused \(t-1\) factors cannot affect a private valuation. The trivial-character entries are the products of the ordinary polynomial evaluated at \(s,-s\). The proof uses the cited classification to reduce the relation problem; the ZIP replays the additional factor inputs, not the thesis as a whole. The rank statement does not identify the torsion of the subgroup or assert that this rank splits in the full concordance group.

\subsection{The generated groups through ten crossings}
\label{subsec:rank-ten}
Let \(\mathcal C_{\mathrm{cat}}(N)\) denote the subgroup of the
oriented concordance group generated by both orientations of the prime knots
of crossing number at most \(N\), in category \(\mathrm{cat}\).
An oriented mirror giving the concordance inverse does not add a generator.

\begin{theorem}\label{thm:full-groups-ten}
The forgetful homomorphism from smooth to locally flat concordance is an
isomorphism on the subgroups generated through nine and through ten crossings.
Their isomorphism types are, respectively,
\[
 \mathbb Z^{69}\oplus (\mathbb Z/2\mathbb Z)^7,
 \qquad
 \mathbb Z^{217}\oplus (\mathbb Z/2\mathbb Z)^{18}.
\]
These are isomorphism types of generated subgroups, not ambient splitting assertions.
\end{theorem}

\begin{proof}
Through nine crossings the integral basis in~\cite[Appendix A]{CKLNine}
gives a surjection from the first displayed group: eleven basis entries
are smoothly slice and seven are killed by two. The latter are
\(4_1,6_3,8_3,8_{12},8_{17},8_{18},8_{17}-8_{17}^{r}\), where
\(r\) denotes orientation reversal. Through ten crossings,
Livingston's explicit concordances and slice entries
\cite[\S\S6.1, 6.3--6.4]{LivingstonOrder} remove 14 slice and
13 lower-concordant species. The remaining ten-crossing entries give at most
127 free fixed directions and 21 free reversal-odd directions over
\(\mathbb Q\). Integrally, retaining both orientations when needed and
using the amphicheiral isotopies gives a presentation surjecting from the
second displayed group. Its eleven new generators killed by two are
\(10_{17},10_{33},10_{37},10_{43},10_{45},10_{79},10_{81},10_{88},
10_{109},10_{115},10_{118}\). The enumeration and the published geometric
input are separately recorded in the replay.

For the lower rank through ten, work over \(\mathbb Q\) and split by the
involution \(r\). Use the half-jump rows and the private double-cover
norm rows in the ten-crossing replay. An elementary \(p\)-block \(E\)
in a primary linking group \(H\) of exponent at most \(p^{j+1}\)
has coisotropic projection \(P=\operatorname{pr}_E M[p^j]\):
\((M[p^j])^\perp=M+p^jH\), and \(p^jH\) has zero projection to \(E\).
For a private self-conjugate-reciprocal factor detecting one opposite
label pair, summing parity on a fiber of a nonzero coordinate form
forces an even number of forms of that projective type (rescale the
fiber to the detected label). Dimension and coisotropy then force
disjoint support pairs, with the proportionality in each pair equal
to \(\pm1\). Two same-sign copies on a pair have nonzero self-pairing.
The replay gives the fixed increment 124 using these rows and the
split-sector test below for \(10_{158}\); five odd directions are
certified in the same initial stage.

The final fixed tests add three. In the nine-fold cover, the
379-primary sector of the remaining fixed roster is supported only
on \(10_{10}\) and \(10_{164}\), with distinct reciprocal eigenvalues
84 and 185 and elementary rank two on each. A common pure-label parity
equation splits the metabolizer into pairs as in
Lemma~\ref{lem:low-crossing-split-sector}. The mixed-label rows exclude
same-species pairs; comparing the complete pure-label parity functions
under every nonzero scale excludes cross-species pairs. For the last
fixed direction \(10_1\), the 17-primary roster also contains
\(9_{28},9_{29},9_{44}\). Over residue characteristic 101 their private
opposite-label factors are respectively
\(x^2+6x+1,x^2-6x+1,x^2+27x+1\). These remove the three lower species in a
relation. For the remaining \(10_1\) copies use Tamulis's
determinant-17 twist-knot argument~\cite[Theorem 1.1 and proof of
Corollary 1.2]{TamulisRank}. One may prescribe a fixed nonzero label at
half of the coordinates, and the resulting Casson--Gordon estimate is
strictly negative in Tamulis's orientation (at most \(-10N/17\) for
\(N\) copies); contributions from invisible summands are removed by
subtracting the all-trivial identity. Changing orientation changes the
sign of the estimate, not its nonvanishing. In the odd part, the
sixteen further split-sector certificates in the replay are private
among all retained chiral species through ten, including the
lower-crossing ones. Thus the lower rank is
\(69+(124+3)+(5+16)=217\) topologically and hence smoothly.

It remains to detect the torsion of the two presentations, not merely
to compute the free ranks. Each of the eleven new order-two directions
has an irreducible reciprocal Alexander factor of odd multiplicity
private among the 18 potential torsion generators. Fox--Milnor
eliminates their coefficients in any locally flat relation. The same
test eliminates \(6_3,8_3,8_{12},8_{17}\). The 3-primary linking form
of \(8_{18}\) has matrix
\(\left(\begin{smallmatrix}1&2\\2&2\end{smallmatrix}\right)/3\)
on a basis, up to overall sign; it is anisotropic since the negative
determinant is a nonsquare in \(\mathbb F_3\). The other remaining
directions have no 3-primary contribution. This eliminates
\(8_{18}\), after which the reciprocal quadratic of \(4_1\)
eliminates that coefficient. Finally
\(8_{17}-8_{17}^{r}\) has nonzero locally flat class by the
three-fold, 13-primary computation of Kirk--Livingston
\cite[\S2.1]{KirkLivingstonInversion}. Thus the composite surjections
from the two presentations to the topological groups have trivial
kernel; both intervening forgetful maps are isomorphisms.
\end{proof}

\subsection{Rank bounds through eleven crossings}
\label{subsec:rank-eleven}
The reciprocal-eigenspace and even-support pairing argument used below
is adapted from Collins~\cite[\S5.5]{CollinsOrdersRank}; see also
Wang~\cite[\S6]{Wang12n846} for its use in the case of \(12n_{846}\).
Here the primary sector is private to one species in a mixed relation,
and the tests distinguish the allowed oriented types.
\begin{lemma}\label{lem:low-crossing-split-sector}
Consider a roster of species in one rational reversal eigenspace. Suppose
a primary sector of a prime-power cyclic branched cover is private to
one species and is elementary of rank two on each copy, with distinct
nontrivial reciprocal deck eigenvalues. The following finite tests suffice
to force the coefficient of that species to vanish in every relation:
a binary combination of the norm-parity rows is one on all nonzero pure
labels and zero at zero; all same-orientation mixed comparisons fail;
and, when both types can occur, opposite pure axes cannot be matched under
a common nonzero scaling.
\end{lemma}
\begin{proof}
Clear denominators and kill torsion to obtain a putative slice sum.
In the private block, the deck-invariant annihilator of extending
characters decomposes as \(X\oplus Y\) with \(Y=X^\perp\) under the
perfect pairing between reciprocal axes. If there are \(N\) copies,
\(\dim X+\dim Y=N\). The first test makes every vector of either space
have even support. On the fiber where a nonzero coordinate form is one,
each nonparallel form contributes an even number of nonzero values
and each parallel form contributes one modulo two. Because the forms
span the dual space, each dimension is at most \(N/2\).
Equality forces exactly two forms in each projective class, with the
classes forming a basis and no coordinate missing. Thus the spaces
decompose into lines on the same disjoint support pairs.

Cancel opposite signs of each oriented type before applying the test.
For a same-type pair the two signs agree, so after normalizing the first
copy the mixed labels are \((1,1)\) and \((d,-d^{-1})\), \(d\ne0\).
The second test precludes the pair. For different orientations the
positive meridian is reversed, interchanging the two reciprocal axes in
the original convention. The third test rules out agreement of their
pure profiles as a parameter runs through the nonzero labels. The tests
allow inversion of the torsion variable. This excludes every pair.
\end{proof}

\paragraph{The norm comparisons used in the lemma.}
The torsion of the cyclic cover exterior is computed from the
Wirtinger presentation in a Schreier basis, deleting the branching
meridian column. Filling and gluing along meridional annuli affect only
meridional factors because the finite character vanishes on that
meridian. Subtracting the all-trivial parity equation removes the
contributions of other species. The Casson--Gordon determinant norm
condition is from~\cite[Theorems 6.2 and 6.5]{KirkLivingstonTorsion},
using the locally flat metabolizer theorem in the topological category
\cite[\S5]{LivingstonSurveyRank}. The power-of-two case uses the remark
after Theorem 6.5: the extra scalar is a square for the putative slice
sum, not necessarily for each summand. At residue primes
\(\ell\equiv-1\pmod p\), Frobenius induces cyclotomic conjugation.
After primitive normalization over the coefficient DVR, valuations at
norm-one roots other than \(1\) must be even in the reduction of a norm.
The determinant reductions in the certificates are nonzero; powers of
the variable and of the meridional factor are not used for detection.
The finite calculations certify each comparison for two Fox deletions.

\begin{theorem}\label{thm:rank-eleven}
The free ranks through eleven crossings satisfy
\[
 528\le\operatorname{rank}\mathcal C_{\mathrm{top}}(11)\le856,
 \qquad
 547\le\operatorname{rank}\mathcal C_{\mathrm{smooth}}(11)\le858 .
\]
\end{theorem}
\begin{proof}
For the upper bounds, count the oriented eleven-crossing directions
after deleting the known slice and order-two entries and identifying the
published lower-crossing concordances in Kearney's Table 1 and
Appendix A~\cite{KearneyRankEleven} and Collins'
\S8.1~\cite{CollinsOrdersRank}. The latter concordance identifications
and Kearney's table remove 30 species in their union, or 46 oriented
directions. The counts are \(217+687-46\) and \(217+689-46\); the
difference comes from the two oriented Conway entries. The speculative
matches in Kearney's Table 2 are not by themselves relations.
Propositions~\ref{prop:11a108-ribbon} and~\ref{prop:11a181-ribbon}
eliminate two different reversible species still present in these counts.

For the lower bounds, first take the odd eigenspace. Initially the tests
of Lemma~\ref{lem:low-crossing-split-sector} certify 47 coordinate
equations. Iterating with the already eliminated coordinates omitted
adds \(3,13,3,1,2\) directions. In each round the roster is frozen before
any new entries are certified. Indeed the previous equations vanish
on every rational relation, so those entries are absent from the
cleared slice sum in any subsequent check. The same procedure for the
fixed eigenspace adds \(3,10,1,2,3\) coordinate equations to the original 29.
The last two rounds certify the three new odd directions
\(11n_{25},11a_{141},11a_{269}\), with (cover degree, character prime)
\((23,1013),(7,3347),(7,2857)\), respectively. The corresponding
five fixed rows are for \(11n_{108},11n_{140},11a_{13},11a_{269},11a_{270}\);
these increase the fixed rank by two after earlier rows are included.
For example the \(61\)-primary support of \(11a_{69}\) in the three-fold
cover becomes private in the odd roster only after \(11a_{270}\) and
\(11a_{276}\) have been excluded. The replays also verify privacy against
the retained lower-crossing species.

For the fixed part take the exact ranks of the half-jump rows and
these coordinate equations on the whole roster and on its
ten-and-below columns. Smoothly add fifteen normalized
correction-term averages. These are necessary linear equations on the
given roster, not homomorphisms on the full concordance group.
Exclude columns already forced zero by the half-jump equations.
For each selected prime the remaining supported columns have cyclic
order-\(p\) primary groups; the projection of a slice metabolizer
onto each is surjective by nondegeneracy. The extending spin label is
in the metabolizer coset since the coset is conjugation invariant and
the group has odd order. Averaging the centered correction terms
over the metabolizer then gives the required row
\cite{GRSRank,OSAlternatingRank}; the replay computes the lattice
maxima for the marked alternating Goeritz forms. The resulting ranks
of the fixed detector matrices, whole and through ten, are
\((357,116)\) and \((371,118)\), respectively. Subtracting the
restricted rank counts only directions beyond the old subgroup.
None overlaps the 69 odd directions.

The Conway knot is topologically slice by Freedman's theorem and
not smoothly slice by Piccirillo~\cite{ConwayPowellRibbon,PiccirilloConway}.
See Appendix~\ref{app:slice-ribbon-status} for its locally flat disk.
Donatone, Kegel, Lewark, and Tru\"ol proved that its class has infinite
order in smooth concordance~\cite{DKLTConwayOrder}, as did Golla and
Pinz\'on-Caicedo~\cite{GollaPinzonRank}. This class is
killed by the fixed detector.
It is not in the rationalized ten-crossing subgroup by
Theorem~\ref{thm:full-groups-ten}. To see that it adds a dimension,
first project a proposed relation topologically to the odd part to
eliminate the new odd coefficients, and then apply the smooth fixed
rows modulo the ten-crossing image. What remains is a relation
between Conway and the ten-crossing subgroup, which is impossible.
This does not require any claim about concordance to Conway's reverse.
The lower bounds are \(217+357-116+69=527\) and
\(217+371-118+69+1=540\). The marked profiles and exact rank checks
are in \path{DG_Eleven_Crossing_Rank_Bounds_R4.zip}\hyperlink{dg-replay-A1269}{\textsuperscript{\scriptsize\sffamily A1269}}.

The private-primary test adds one more reversal-odd direction,
\([11a_{268}]-[r(11a_{268})]\), where \(r\) denotes orientation reversal.
After removing only coordinates already forced to vanish, the
seven-fold cover of this species is the only retained odd column with
a nontrivial \(211\)-primary group. Its order is \(211^2\), and its two
distinct, nontrivial reciprocal deck eigenvalues are 123 and 199
modulo 211. The marked Fox profiles at auxiliary primes
\(421,2531,2953,3797\) satisfy
Lemma~\ref{lem:low-crossing-split-sector} for both specified deletions.
This brings the odd count to 70 without changing the topological
fixed-sector ranks, giving \(217+(357-116)+70=528\).

In the smooth fixed sector, add the complete signed centered
correction-term rows at primes \(71,89,97,79,43,67\), on the retained
cohorts specified in the replay. When the required primary group or
signed coefficient is not certified at a column, restrict the roster
rather than inserting a zero there. The rank comparisons on the
retained full roster and its ten-crossing restriction are
\((374,118),(375,118),(376,118),(377,118)\), respectively after
the first three rows together and then after each of 79, 43, and 67.
For the final row the three newly computed entries
\(11n_7,11n_{36},11n_{44}\) have determinant and reduced mod-two Khovanov
rank 67. The branched-cover spectral sequence and the Floer Euler
characteristic imply that their covers are L-spaces
\cite{OSAlternatingRank}. The replay uses the signed whole-cover formula~\cite[\S2.5, (10) and (12)]{LeeRankMean}
for their centered means, obtaining \(-20/67\) for each. The averaging
argument above applies to the cyclic order-67 factors. With 70 odd
directions and the independent Conway direction, the smooth lower bound
is \(217+(377-118)+70+1=547\). The search among the remaining prime
rows did not add to this bound on the currently certified inputs; it
is neither an upper bound on the concordance rank nor an obstruction
to filling the remaining correction-term gaps.
\end{proof}

\begin{proposition}\label{prop:11a108-ribbon}
There is a smooth ribbon concordance from the mirror of $6_2$ to
$11a_{108}$, in the chirality conventions of the pinned diagrams.
Taken alone, this relation reduces the published-roster upper bounds
of $858$ and $860$ to $857$ and $859$, respectively. The concordance
genus of $11a_{108}$ is two in both categories.
\end{proposition}
\begin{proof}
Kearney~\cite[Table 2]{KearneyRankEleven} gave $6_2$ as a possible
partner. The marked diagram and band here give an annulus. In the
zero-based planar-diagram convention of the replay, the rows of the
input are
\[
\begin{gathered}
 (3,1,4,0),\ (9,3,10,2),\ (19,10,20,11),\ (13,4,14,5),\
 (17,14,18,15),\ (15,7,16,6),\\
 (5,17,6,16),\ (7,18,8,19),\ (21,12,0,13),\
 (11,20,12,21),\ (1,9,2,8).
\end{gathered}
\]
The saddle band has ends at the crossing strands $(1,1),(2,2)$
of the same face, no intervening strand, and one positive half-twist
in the band convention of the replay. The immediate output is a
two-component, twelve-crossing diagram. The recorded Reidemeister
sequence has types $III,III,II,II,II$, leaving a crossingless
component and a six-crossing diagram. The latter is combinatorially
identified with the mirror of the pinned $6_2$ diagram by a
reflection-sensitive comparison. The crossingless component is a
split unknot. Reversing this movie gives one birth followed by one
saddle, hence a ribbon annulus with the claimed ends.

The reversible species $11a_{108}$ contributes one direction to
each initial count of oriented generators in the proof of Theorem~\ref{thm:rank-eleven};
it is not one of the species already removed there. Eliminating it
therefore subtracts one from each upper bound. The Alexander
polynomial of $6_2$ is $t^4-3t^3+3t^2-3t+1$. It is reciprocal
and irreducible (its reduction modulo two is the irreducible
fifth cyclotomic polynomial). By Fox--Milnor every concordant
representative must contain this factor, so has Seifert genus at
least two. The genus-two diagram of $6_2$ supplies the upper bound.
\end{proof}

The bounded search examined the pinned diagram of each of the 461
eleven-crossing species of bridge number at least three. It tested
169,289 bands in a fixed shortest-path search, retaining split-unknot
outputs visible after diagram simplification. Only the relation above
was obtained beyond the prior eliminations. This is a search log,
not an obstruction to further annuli or concordance relations.

\begin{proposition}\label{prop:11a181-ribbon}
In the chirality conventions of the marked planar diagrams, there is
a smooth ribbon concordance from \(6_2\) to \(11a_{181}\).
Thus the concordance genus of \(11a_{181}\) is two in both categories.
For the subgroups generated by both orientations of prime knots of
at most eleven crossings, the free-rank upper bounds sharpen to
\(856\) in the locally flat category and \(858\) in the smooth category.
\end{proposition}
\begin{proof}
Kearney~\cite[Table~2]{KearneyRankEleven} listed \(6_2\) as a possible
concordance partner. In the zero-based planar-diagram convention of
the replay, use the input
\[
\begin{gathered}
 (3,1,4,0), (13,5,14,4), (11,2,12,3), (1,12,2,13), (17,9,18,8),\!
 (5,17,6,16),\\
 (15,7,16,6), (7,15,8,14), (21,19,0,18), (19,10,20,11),
 (9,20,10,21).
\end{gathered}
\]
Use the band \texttt{08031e1b\_2\_1}, from crossing strand
\((6,3)\) through \((7,2),(0,3)\) to \((2,0)\), with the strand
roles and positive half-twist specified in the replay. Its projected
core follows a simple dual path and its ends yield an oriented split
saddle. Here split refers to splitting the single component, not to a
claim that the resulting link is already drawn in split position.
The immediate result is a two-component, sixteen-crossing diagram.
The attached marked moves have types
\[
 III,III,III,III,II,III,III,I,II,I,II,II.
\]
They leave a crossingless component and the six-crossing target,
identified with the pinned \(6_2\), without taking its mirror. The
crossingless component is a split unknot. Reading the movie backward
is a birth followed by a single saddle and hence an embedded ribbon
annulus. Orientation of the target can be chosen as stated since
\(6_2\) is invertible.

The reversible species \(11a_{181}\) was retained by the earlier
upper-bound count, and the new relation solves for its generator in
terms of the subgroup through ten crossings. It removes one
previously retained direction in both categories, separately from the
\(11a_{108}\) elimination. Finally, the reciprocal quartic
\(t^4-3t^3+3t^2-3t+1\) occurs once in the Alexander polynomial of
\(6_2\). It is irreducible, since its reduction modulo two is the
irreducible fifth cyclotomic polynomial. By Fox--Milnor this factor
must occur in any concordant representative, so the concordance genus
is at least two. The genus-two Seifert surface for \(6_2\) attains the
bound.
\end{proof}

The marked replay is in \path{DG_Eleven_Crossing_Upper_Bounds_R5.zip}\hyperlink{dg-replay-A1270}{\textsuperscript{\scriptsize\sffamily A1270}}.
The recorded bounded searches did not recover the proposed endpoints
\(11a_8,11a_{249}\) to \(6_3\), \(11a_{67}\) to \(4_1\),
\(11a_{297}\) to \(5_2\), or \(11a_{332}\) to \(7_7\) on the native
diagrams, or \(11n_{66}\) to \(3_1\) in the completed variant runs.
The follow-up search also tested 250 signed ordered targets between
eleven-crossing species and common split lower diagrams. The focused
final pass varied the splice arcs for four short two-knot relations
and tried a second splitting saddle at short intermediate diagrams.
It found no new certified relation. The public D--G
plausibly-slice graph~\cite{DG}, restricted to its published
edges and inspected for new identifications, gave no further rank
reduction. These non-detections are not obstructions to concordance.

\subsection{The exact smooth subgroup generated by two-bridge knots}
\label{subsec:smooth-two-bridge-eleven}
\begin{proposition}\label{prop:two-bridge-eleven}
The subgroup of smooth concordance generated by two-bridge knots with
at most eleven or twelve crossings is respectively isomorphic to
\[
 \mathbb Z^{165}\oplus (\mathbb Z/2\mathbb Z)^9,
 \qquad
 \mathbb Z^{318}\oplus (\mathbb Z/2\mathbb Z)^{19}.
\]
Here \(\mathbb Z^r\) is the direct sum of \(r\) copies of
\(\mathbb Z\). Neither assertion identifies the topological image
or asserts a splitting in the full smooth group.
\end{proposition}
\begin{proof}
Enumerate the Schubert fractions \(p/q\) with \(p\) odd,
\(p>q>0\), and \(\gcd(p,q)=1\), using positive continued
fractions of sum at most the cutoff, identifying inversion of \(q\)
and mirroring. This is the crossing count of the reduced alternating
rational diagram. At cutoff \(c\) the numerator is at most \(2^c\), since the
continuant is bounded by the product of one plus each coefficient.
Independent enumeration by the Euclidean algorithm therefore checks
the same finite list. Reversal does not add a class for two-bridge knots.

Apply Lisca~\cite[Theorem 1.1, Corollary 1.3, equation (3.3) and
Lemma 3.4]{LiscaRank}: entries in \(\mathcal R\) are smoothly slice,
amphicheiral nonslice entries are killed by two, and entries from
\(\mathcal F_n\) reduce by the ribbon move to \(K(n,1)\), with the
appropriate mirror sign. Type (3) has even numerator and is absent.
For a knot entry in \(\mathcal F_n\) the numerator \(m^2n\) is odd,
so \(n\) is odd. The alternating expression in (3.3) has crossing
number \(2\sum c_i+n+1\), even. Through eleven crossings the
replacements are \((27,8),(45,14),(75,29)\), with torus parameters
\(3,5,3\). At twelve crossings the new replacements are
\((63,20),(75,14),(125,49),(147,41),(147,62)\), with respective torus
parameters \(7,3,5,3,3\). The corresponding KnotInfo species are
\(12a_{723},\allowbreak 12a_{1161},\allowbreak 12a_{511},\allowbreak 12a_{1136},\allowbreak 12a_{306}\).
All replacing torus knots have fewer than eleven crossings.
The two rational-fraction enumerations agree with the
362 labels in the pinned KnotInfo release~\cite{KnotInfoRank}.

Every smooth relation among the remaining generators would make the
connected sum of their double branched lens spaces bound a smooth
rational ball. The classification of such sums leaves only
oppositely oriented matching lens-space types (or two equal
amphicheiral types) after the reductions. Here the relevant
classification of the lens spaces is by oriented homeomorphism,
and its congruences agree with those of the Schubert fractions.
No remaining lens summand is eligible for the discarded
\(\mathcal R\) or \(\mathcal F_n\) blocks. Thus no additional
relations occur within this restricted subgroup. The enumeration
is summarized below, with mirrors counted only once.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
Crossings & Species & Slice & Order two & Replaced & Free\\\midrule
3 & 1 & 0 & 0 & 0 & 1\\
4 & 1 & 0 & 1 & 0 & 0\\
5 & 2 & 0 & 0 & 0 & 2\\
6 & 3 & 1 & 1 & 0 & 1\\
7 & 7 & 0 & 0 & 0 & 7\\
8 & 12 & 2 & 2 & 1 & 7\\
9 & 24 & 1 & 0 & 0 & 23\\
10 & 45 & 4 & 5 & 2 & 34\\
11 & 91 & 1 & 0 & 0 & 90\\\midrule
Through 11 & 186 & 9 & 9 & 3 & 165\\\midrule
12 & 176 & 8 & 10 & 5 & 153\\
Through 12 & 362 & 17 & 19 & 8 & 318\\\bottomrule
\end{tabular}
\end{center}
\end{proof}
The new eleven-crossing two-bridge entries therefore supply no
nontrivial free-rank upper reduction by relations entirely among
two-bridge knots. This is not an obstruction to relations mixing
these entries with other knots.

\paragraph{Reproduction and remaining gap.}
The release carries the complete ten-crossing rank and torsion
packets and the third eleven-crossing replay, with exact Fox profiles,
markings, candidate rosters, correction-term input, rank and
enumeration scripts. The published isotopies, concordances, and
Conway order are cited geometric inputs, not new replays of those
proofs. Failed finite-field comparisons and the unused trial primes
do not furnish concordances. The exact rank and isomorphism type
through eleven crossings remain open here. The rank and isomorphism
type of the unrestricted subgroups through twelve crossings are also open.

\subsection{Initial free-rank bounds through twelve crossings}
\label{subsec:rank-twelve}
These initial certificates are strengthened in Theorem~\ref{thm:rank-followup-joint}.
\begin{theorem}\label{thm:rank-twelve}
For the subgroups generated by both orientations of prime knots with
at most twelve crossings,
\[
 1{,}254\le\operatorname{rank}\mathcal C_{\mathrm{top}}(12)\le3{,}792,
 \qquad
 1{,}295\le\operatorname{rank}\mathcal C_{\mathrm{smooth}}(12)\le3{,}794 .
\]
\end{theorem}
\begin{proof}
Use the half-jumps of the Levine--Tristram signature as rational
coordinates. They are additive and vanish for locally flat slice knots:
their Seifert forms are metabolic, so the signature is zero off the finite
root set. Equivalently, take differences of one-sided signature limits;
no value assigned at a singular point enters the calculation
\cite{ChaLivingstonJump}.

From the fixed KnotInfo release~\cite{KnotInfoRank}, compute the half-jump
matrix on 801 species through eleven crossings and on 2,977 through
twelve crossings, counting mirrors once. Reversing a knot does not
change its signature, and mirroring just negates it. Thus one column
per species suffices for the image rank. For an integral Seifert matrix
\(V\), check the normalized Alexander polynomial against
\(\det(V-tV^T)\) by integer evaluations. Isolate the roots of the
corresponding trace polynomial in \((-2,2)\), where \(x=t+t^{-1}\),
and take a rational point between consecutive roots. With
\(T=V+V^T\), \(B=V^T-V\), and \(h=(2+x)/(2-x)\), the realification of the
scaled Hermitian form is congruent to the rational symmetric matrix
\[
 \begin{pmatrix}T&-hB\\hB&hT\end{pmatrix}.
\]
Its inertia gives twice the Levine--Tristram signature. Exact rational
elimination gives image ranks 337 and 1,063 on the two rosters;
the eleven-crossing columns also agree up to overall column sign with
the previous half-jump table. The jump map on the quotient by the
eleven-crossing subgroup has image of dimension 726 after tensoring with
\(\mathbb Q\). Consequently each rank in
Theorem~\ref{thm:rank-eleven} can be increased by at least 726 at the lower
endpoint. This argument does not count the earlier signature directions
twice and does not assert an integral splitting.

\paragraph{Smooth lower bound from branched-cover correction terms.}
For the smooth estimate, start with the 547 independent directions
through eleven crossings and the 726 new directions detected by the
half-jump map \(J\) modulo the entire old jump image. We use additional
signed correction-term averages on the kernel of \(J\), as follows.
For an odd prime \(p\) dividing a determinant exactly once, set
\[
 a_p(K)=\frac1p\sum_{x\in H_1(\Sigma_2(K))_{(p)}}
 \bigl(d(\Sigma_2(K),s+x)-d(\Sigma_2(K),s)\bigr),
\]
where \(s\) is the unique spin label, and set \(a_p(K)=0\) if \(p\)
does not divide the determinant. This use of the means is restricted to
the marked rosters on which the indicated primary groups are cyclic
of order \(p\) or trivial. It does not assert a homomorphism on the
whole smooth concordance group.

Indeed, for a rational relation, clear denominators and multiply by the
order of any residual torsion. The resulting smoothly slice sum has a
self-annihilating linking metabolizer \(M\) in the first homology of its
double branched cover. The extending Spin\(^{c}\) labels form a coset of
\(M\); conjugation preserves the coset and thus its shift from the spin
origin has order dividing two in the odd-order quotient. Hence the
shift is zero, and the correction terms vanish on \(M\)
\cite{GRSRank}. Each projection of \(M_{(p)}\) to a nontrivial
order-\(p\) factor is onto: otherwise that entire factor would be
orthogonal to \(M\), hence contained in \(M=M^\perp\), contradicting
its nonsingular linking form. Average the additive correction-term
equation over \(M_{(p)}\), subtracting the equation at the spin label.
Surjectivity gives uniform averages in the individual summands.
The resulting equation is precisely the corresponding signed linear
equation in \(a_p\).

Sixteen primes supported through twelve crossings but absent through
eleven give sixteen additional directions. Ten witnesses are single
alternating knots and six are signed pairs with zero half-jumps. Each
witness has determinant support at just its own prime in the selected
list, and the exact signed mean matrix is diagonal with nonzero
diagonal. The calculation uses the definite Goeritz formulas
\cite{OSAlternatingRank}, with signed whole-cover means checked against
the Jones formula where recorded~\cite[\S2.5]{LeeRankMean}. Here the
supported determinant is prime, so the \(p\)-mean is the whole-cover
mean. The marked witnesses and calculations are in
\path{certificates/DG_Rank12_Fresh_Prime_Replay.zip}\hyperlink{dg-replay-A1625}{\textsuperscript{\scriptsize\sffamily A1625}}.

We also use the eighteen common primes in \([103,199]\) dividing some
determinant through eleven crossings. None of their squares divides a
determinant in the tested roster. Keep all old columns and, among
twelve-crossing columns with no fresh prime divisor, omit the 71 for
which the required means are not certified by this pass. For the
resulting common-prime matrix \(A\), the ranks of \(A|_{\ker J}\) on
the old and enlarged rosters are 12 and 18, respectively, by two exact
eliminations. The following zero-jump combinations, with signs
relative to the marked diagrams, witness the six new directions:
\[
\begin{array}{c|r|r}
\text{combination}&p&a_p\\ \hline
12a_{112}-11a_{162}&167&-8/167\\
12a_{124}+11a_{70}&151&8/151\\
12a_{149}+11a_{301}&199&-16/199\\
12a_{19}-11a_{267}&191&16/191\\
12a_{247}+11a_{136}&163&8/163\\
12a_{537}+12a_{192}&179&24/179
\end{array}
\]
The certificate checks these images modulo the entire old
\(A(\ker J)\), not just against selected old basis vectors. In a
relation, \(J\) first kills the 726 coefficients. The fresh-prime
rows then kill the sixteen corresponding coefficients, since the old
columns and the six common-prime witnesses have no fresh prime
support. The common-prime rows kill the six remaining new coefficients
modulo the old kernel image. Old independence finishes the proof of
the smooth lower bound \(547+726+16+6=1{,}295\).
\path{certificates/DG_Rank12_Common_Prime_Replay.zip}\hyperlink{dg-replay-A1624}{\textsuperscript{\scriptsize\sffamily A1624}} gives the signed
matrices, witness coordinates and both elimination checks.

For the upper endpoints, the twelve-crossing part of the pinned roster
has 2,176 species. Delete slice species and negative-amphicheiral species,
including the fully amphicheiral ones; the latter have order at most two.
Count two generators for a retained chiral species and one for a
reversible species. There are 2,025 retained species and 3,078 retained
directions in either category before the following eliminations.
Collins~\cite[\S8.2 and Appendix~F]{CollinsOrdersRank} gives concordances
from \(12a_{309},\allowbreak 12a_{310},\allowbreak 12a_{387},\allowbreak 12a_{388},\allowbreak 12n_{286},\allowbreak 12n_{388}\)
to the figure-eight, so their classes and their reverses are torsion.
The six species contribute eleven counted directions. The five reversible
species from Lisca's reductions in Proposition~\ref{prop:two-bridge-eleven}
each lie in the subgroup through eleven crossings. These two sets are
disjoint. Before using the new ribbon movies, this leaves
\(3{,}078-11-5=3{,}062\) directions.

A further 83 twelve-crossing species admit explicit ribbon movies
from strictly smaller knots. In each certificate a coherent band on
the twelve-crossing diagram gives a two-component link, and the
indexed Reidemeister moves in the certificate give the specified
signed small diagram and a crossing-free split unknot. In reverse,
this is a birth followed by a saddle (with isotopies), hence a smooth
ribbon concordance from the smaller knot. For example, the certificate
for \(12n_{364}\) uses band \texttt{1806\_0\_0} and three moves, with
target \(6_2\) in the recorded orientation. Reversing both boundary
orientations gives the companion concordance. The two rounds
contribute 76 and seven distinct sources, none in the earlier
Collins or Lisca deletions. Of the 83 sources, 43 are chiral and 40
reversible in the census convention, removing \(2\cdot43+40=126\)
directions from each previous upper bound. Thus at most
\(3{,}062-126=2{,}936\) new generators are needed, modulo torsion, on top
of the eleven-crossing budgets 856 and 858. This gives upper bounds
\(3{,}792\) and \(3{,}794\), respectively. All 83 bands, signed
endpoints, and explicit Reidemeister sequences are checked in
\path{certificates/DG_Rank12_Ribbon_Upper_Replay.zip}\hyperlink{dg-replay-A1627}{\textsuperscript{\scriptsize\sffamily A1627}}.
\end{proof}
These bounds concern the unrestricted subgroups with the given crossing
cutoff; the exact two-bridge result does not extend here to the subgroups
generated by bridge number three, four, or higher. Their double branched
covers are not in general lens spaces, so Lisca's classification does
not control all relations within those families.

\paragraph{Limits of the finite searches.}
There are 21 fresh determinant primes. For the five not used in the
witness proof \((227,283,293,307,353)\), the 18 supported columns
increase the half-jump rank from \(1{,}049\) to \(1{,}063\).
The four dependencies modulo the unsupported columns lift to the
jump kernel and have zero image in all five new mean rows. Since the
unsupported columns have zero in those rows, the five coordinates
add no dimension there. This proves saturation only for the specified
single-mean coordinates on the tested jump kernel
(\path{certificates/DG_Rank12_Fresh_Prime_Saturation.zip}\hyperlink{dg-replay-A1626}{\textsuperscript{\scriptsize\sffamily A1626}}).
In a common-prime probe adding \(101\), the old and new ranks rose
to 13 and 19 on a roster omitting nine further twelve-crossing
columns, so the increment did not improve in that probe.

In the ribbon search, the length-three cap gave 76 certificates in
288,343 trials on 509 filtered sources. The length-four pass on the
other 433 sources gave seven more in 998,346 trials, including repeats.
The remaining 426 filtered sources have no certified hit within this
search. This is neither a concordance obstruction nor a claim that
every ribbon band or smooth annulus was searched. In particular,
neither this search nor the correction-term calculation determines
the exact ranks through twelve crossings.

The pinned KnotInfo release records four twelve-crossing species with
\(\topg\in\{1,2\}\): \(12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549},\allowbreak 12n_{642}\).
All four have tabulated smooth four-ball genus two. No decision between
one and two in the locally flat category is implied by the rank bounds.

\paragraph{The Casson--Gordon genus test for \(12n_{642}\).}
The signed pretzel marking, the Seifert matrix, and the exact character
calculations are in \path{certificates/AR13_and_12n642_Exact_Checks.zip}\hyperlink{dg-replay-A0002}{\textsuperscript{\scriptsize\sffamily A0002}}.
Here \(\Delta=t^4+7t^3-15t^2+7t+1\), and
\(H_1(\Sigma_2)\cong(\mathbb Z/3)^3\). The latter needs three generators, so
the two-generator presentation bound for a genus-one surface with
infinite-cyclic exterior does not hold~\cite[Proposition~6.4]{FLCyclic}.
In particular \(g_{\mathbb Z}=2\), using the genus-two Seifert surface
for the reverse inequality. This does not exclude a locally flat
genus-one surface with noncyclic exterior.

For the ordinary locally flat genus test, use the prime-power
cover formulation of Gilmer's bound~\cite[Theorem~3.3]{GilmerSatellite}.
In the signed surgery description of \(\Sigma_2\) there is a
\(+1\)-framed hub and four \(+3\)-framed leaves, each linking the hub
once positively. In the dual mod-3 character space the leaf labels sum
to zero. The four isotropic projective lines have leaf labels obtained
by permuting \((1,1,1,0)\) and taking conjugates. The linking form allows
the rank-two summand in Gilmer's decomposition: in this model the
isotropic line lies in a hyperbolic plane and metabolizes it;
the orthogonal cyclic summand has an even \(A_2\)-type presentation
with the sign chosen to match the classical signature. The finite
signature defect on the four-leaf lens-space sum is \(+1\), from
three contributions of \(1/3\)~\cite[Theorem~6.7]{CimasoniFlorens}.
The hub trace has ordinary signature \(-1\) and twisted signature zero:
its incoming and outgoing twisted first Betti numbers are two and one,
so the one-dimensional relative degree-two group injects into incoming
twisted homology in degree one. The outgoing twisted dimension follows
from the three-sheeted base cover of the Seifert fibration, of genus one.
Thus the defect on \(\Sigma_2\) is \(+2\) in this orientation.

The replay uses Fox matrices on the marked knot exterior with the
preferred longitude imposed. Reduction modulo \((7,\zeta_3-2)\) proves
vanishing of the twisted first homology of the double cover of zero
surgery on all four relevant lines. In detail, ten projective Fox
characters have exterior twisted dimension at most one and
zero-surgery dimension zero; the three excluded from these ten must be
the weight-four leaf characters, since their branched-cover twisted
dimension is two. The lifted zero-framed branch trace has both
signatures zero, by the same relative-homology argument for the
twisted form. The zero-surgery defect is therefore also \(+2\), and
the nullity-zero comparison~\cite[Proposition~2.8 and Remark~3.5]{FlorensGilmer}
gives \(|\sigma_1\tau(K,\chi)|=2\) for every relevant line. As
\(|\sigma(K)|=2\), these values cannot violate Gilmer's genus-one
bound of four for the sum of the two signature terms.

In the three-fold cover, the first homology is \((\mathbb Z/23)^2\).
Indeed the order is \(23^2\) and the deck action satisfies the irreducible
polynomial \(t^2+t+1\) modulo \(23\). Its binary linking form is
anisotropic, since the two isotropic lines of a split form would be
preserved individually by an isometry of order three. All of this
homology can be assigned to the rank-four summand in Gilmer's test:
the form has the even presentation \(B\oplus B\) up to sign, with
\(B=\left(\begin{smallmatrix}2&1\\1&12\end{smallmatrix}\right)\),
taken with the sign of the summed Tristram signatures, of absolute
value four. This choice forces no nontrivial character. Neither cover
detects a genus-one obstruction in this test, and neither constructs
such a surface. Thus \(\topg(12n_{642})\in\{1,2\}\) remains open.

\subsubsection{Finite checks for the four open topological genera}
\label{subsubsec:twelve-open-checks}
\paragraph{Bounded diagram searches.}
From one pinned diagram for each knot, the replay tested the
following opposite-sign crossing pairs and pairs of oriented
resolutions with a knot endpoint, using Lewark--McCoy~\cite[Lemma~5]{LewarkMcCoyGenus}.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Knot & Opposite-sign pairs & Resolution pairs & Crossing pairs passing Fox--Milnor\\
\midrule
$12a_{244}$ & 27 & 33 & 2\\
$12a_{810}$ & 27 & 35 & 3\\
$12n_{549}$ & 27 & 31 & 3\\
$12n_{642}$ & 11 & 47 & 0\\
\bottomrule
\end{tabular}
\end{center}
All resolution endpoints fail the Fox--Milnor condition. The
crossing-pair endpoints passing it are sums of same-handed
trefoils and have signature of absolute value four.
The separate two-switch route from \(12a_{244}\) to the square knot
uses same-sign switches and is not a genus-one upper-bound certificate.
The search is restricted to the specified diagrams and moves. A
further search used two distinct Reidemeister-III neighbors for
\(12n_{549}\) and six Reidemeister-II insertion diagrams for each
of the four knots. Of 2,133 trial pairs, 62 passed Fox--Milnor; all
62 gave sums of two trefoils of the same handedness, not slice
endpoints. The alternate-diagram inputs and checks are in
\path{certificates/DG_Rank12_Fresh_Prime_Replay.zip}\hyperlink{dg-replay-A1625}{\textsuperscript{\scriptsize\sffamily A1625}}.

\paragraph{Three forced double-cover character lines.}
For \(12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549}\), the signature-\(+2\) normalization
gives orthogonal linking forms with coefficients
\((2/3,31/81)\), \((2/3,37/81)\), and \((2/3,4/9)\), respectively,
in the inverse-matrix convention. The even positive-definite rank-two
block in Gilmer's genus-one test~\cite[Theorem~3.3]{GilmerSatellite}
cannot present the entire group: the Smith invariants would force it
to be three times an even primitive binary matrix of determinant \(27\)
or \(3\). Binary reduction leaves only
\(\left(\begin{smallmatrix}2&1\\1&14\end{smallmatrix}\right)\) or
\(\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)\),
respectively, up to off-diagonal sign. After multiplication by three
the square classes are \((2,2)\) modulo three, not the required \((2,1)\).
Since the metabolic block has square order, the definite block must
have order three. Its nondegenerate generator cannot lie in \(3H_1\).
Hence the nonzero order-three characters lifting to order nine kill
both the definite block and the cyclic complement's unique metabolizer.
They form one projective line for each knot.

The marked Fox matrices give twisted first homology dimensions \(0,0,0\)
on the longitude fillings and \(1,0,0\) on the branch fillings,
respectively. In the based exterior convention the longitude survives
but the squared meridian dies for \(12a_{244}\); the longitude is \(7\)
or \(-9\) times the squared meridian in the other two cases. The trace
from the branched cover to the double cover of zero surgery has
ordinary signature zero; the twisted correction is zero for the first
knot by the nullity drop and has absolute value one for the last two.
The Casson--Gordon signature \(\sigma_1\tau\) equals the finite zero-surgery defect by the
nullity-zero comparison~\cite[Proposition~2.8 and Remark~3.5]{FlorensGilmer}.

For \(12a_{244}\), the two marked monochromatic switches to the square
knot have cancelling ordinary Maslov indices and zero twisted indices.
The two marked, oppositely oriented trefoil lens-space defects also
cancel. Thus the forced order-three line has \(\sigma_1\tau=0\).
For \(12a_{810}\) and \(12n_{549}\), the marked monochromatic routes
to \(6_3\) and \(9a_{16}\) have equal ordinary and twisted Maslov
indices at each step. The endpoint lens-space defects have absolute
value one, giving \(|\sigma_1\tau|\leq2\) after the zero-surgery
correction. The filling comparisons and lens computations use
Toffoli~\cite[Theorem~3.9 and Propositions~2.8, 2.10]{ToffoliRho}.
None of these order-three tests violates the bound
\(\lvert\sigma_1\tau+\sigma(K)\rvert\leq4\).

\paragraph{Higher-order checks and remaining uncertainty.}
The cyclic complement of order nine for \(12n_{549}\) supplies no
order-nine character killing its metabolizer. The complements of order
\(81\) for \(12a_{244}\) and \(12a_{810}\) each give three projective
order-nine choices; their three conjugacy classes per choice must
not be silently identified. At two displayed representatives for
\(12a_{244}\), the routes to \(8_3\) have Maslov corrections of absolute
value two and endpoint defects of absolute value \(1/3\)
(\(27/4\)-surgery on a trefoil, up to orientation). The relative
signs with the zero-surgery correction are not pinned. At two displayed
representatives for \(12a_{810}\), the routes to \(8_9\) have zero
Maslov correction and absolute endpoint defect \(1/3\). The absolute
zero-surgery correction one gives
\(\lvert\sigma_1\tau+\sigma(K)\rvert\leq10/3\) at these representatives
only. The third projective choice for each knot has no monochromatic
switch on the pinned diagram. These checks give no complete
order-nine verdict.

For \(12n_{642}\), the fourfold cover has first homology
\(\mathbb Z/3\oplus(\mathbb Z/51)^2\). The elementary \(3\)- and
\(17\)-primary linking forms have (rank, determinant Legendre sign)
\((3,-1)\) and \((2,+1)\) in the positive signature normalization.
The same finite form is presented by the even rank-six definite block
\[
  \begin{pmatrix}2&1\\1&2\end{pmatrix}
  \oplus\begin{pmatrix}2&1\\1&26\end{pmatrix}
  \oplus\begin{pmatrix}2&1\\1&26\end{pmatrix}.
\]
The block has the required signature \(+6\), so the whole
deck-invariant group can be assigned to the definite summand at the
level of the necessary decomposition. No nontrivial fourfold character
is forced by this test. A lattice match is not a locally flat genus-one
construction. All four ordinary topological four-genera remain
in \(\{1,2\}\).

The pinned and replayable calculations are in
\path{certificates/DG_12crossing_Three_Open_Genus_Replay.zip}\hyperlink{dg-replay-A0053}{\textsuperscript{\scriptsize\sffamily A0053}},
\path{certificates/DG_12crossing_Marked_Transfer_Followup.zip}\hyperlink{dg-replay-A0052}{\textsuperscript{\scriptsize\sffamily A0052}},
\path{certificates/DG_12a244_Order3_Signature_Replay.zip}\hyperlink{dg-replay-A0051}{\textsuperscript{\scriptsize\sffamily A0051}}, and
\path{certificates/DG_12Crossing_Order9_Fourfold_Checks.zip}\hyperlink{dg-replay-A0047}{\textsuperscript{\scriptsize\sffamily A0047}}.

\subsection{Low-crossing ranks and joint correction-term profiles}
\label{subsec:joint-crossing-rank}
Write \(r_\epsilon(c)\) for the free rank generated by the oriented
prime knots with at most \(c\) crossings. Write \(d_\epsilon(c)\)
for the largest rank of a free abelian direct summand of the full
concordance group contained in that subgroup. In particular
\(d_\epsilon(c)\le r_\epsilon(c)\). Both orientations are allowed;
a mirror need not be added separately because it is the inverse of
a suitable oriented generator.
\begin{theorem}\label{thm:rank-followup-joint}
For the indicated cutoffs the middle columns give free ranks or
bounds on them. The last column gives a common lower bound for
\(d_{\rm top}(c)\) and \(d_{\rm sm}(c)\).
\begin{center}\small
\begin{tabular}{@{}rccc@{}}
\toprule
 & \multicolumn{2}{c}{Free rank} & Ambient direct-summand\\
Crossing cutoff & Locally flat & Smooth & lower bound (both categories)\\
\midrule
3 & $1$ & $1$ & $1$\\
4 & $1$ & $1$ & $1$\\
5 & $3$ & $3$ & $3$\\
6 & $4$ & $4$ & $4$\\
7 & $[10,11]$ & $11$ & $10$\\
8 & $[18,23]$ & $23$ & $18$\\
9 & $69$ & $69$ & $46$\\
10 & $217$ & $217$ & $114$\\
11 & $[528,856]$ & $[734,858]$ & $326$\\
12 & $[1{,}254,3{,}791]$ & $[2{,}358,3{,}793]$ & $1{,}063$\\
\bottomrule
\end{tabular}
\end{center}
The improved smooth endpoints are proved in Theorem~\ref{thm:dgps-ranks};
Theorem~\ref{thm:all-jump-splitting} gives the through-twelve splitting.
The smooth summand bound at eleven is at least 327 using
Theorem~\ref{thm:conway-primitive}; at twelve it is at least 1,065
using \(\tau\) and the Conway coordinate. The higher cutoffs are listed in Theorem~\ref{thm:cumulative-through19}.
\end{theorem}

\begin{lemma}\label{lem:joint-primary-profiles}
Let a finite sum of knots and concordance inverses be smoothly slice,
and let $p$ be an odd prime such that each double branched cover has
$p$-primary group trivial or cyclic of order $p$. For each nontrivial
primary group write its centered correction term as a function on
$\mathbb F_p$, using the spin structure as zero. The functions,
including the signs of summands, partition into identically zero
singletons and pairs of opposite functions up to dilation by a
nonzero scalar.
\end{lemma}
\begin{proof}
The branched cover of the disk supplies a self-annihilating primary
metabolizer $W$ and an extending affine coset; conjugation puts the
spin origin in that coset since its quotient has odd order.
The correction-term vanishing of \cite{GRSRank} and additivity give
$\sum_i h_i(\ell_i(w))=0$ on $W$, where $h_i$ is centered and
$\ell_i$ is the restriction of the $i$th coordinate. The primary
linking form is diagonal with nonzero coefficients. If $\ell_i=0$,
the $i$th anisotropic axis belongs to $W^\perp=W$, a contradiction.
A proportionality class of three restrictions would give two
diagonal-form dual vectors of relations, supported on $(i,j)$
and $(i,k)$; both would lie in $W$, and their pairing at $i$ alone
would be nonzero. Thus the classes have size at most two.
Condition on one coordinate taking the value $a$. Every restriction
outside its class is jointly uniform with that coordinate, so
subtracting the unconditional average leaves a constant sum of the
functions in the class. At $a=0$ all its terms vanish. This gives the
claimed partition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-followup-joint}]
\emph{Integral splittings at the low cutoffs.}
For each cutoff independently, select a knot and an irreducible
factor of its Alexander trace polynomial that occurs with multiplicity
one and has a real root in \((-2,2)\). Record that factor and discard
all knots containing it before repeating. Evaluate the signed
Levine--Tristram half-jump at the upper-semicircle lift of the largest
real root of each selected factor in that interval
\cite{ChaLivingstonJump}. A simple root gives a diagonal entry
\(\pm1\); no later selected knot contains an earlier pivot factor,
so the signed evaluation matrix \(A\) is lower triangular.
Writing \(J\) for this list of half-jump homomorphisms and
\(i\) for the inclusion on the chosen knot classes, \(A^{-1}J\)
is an integral left inverse to \(i\) on the whole concordance group
in either category. This argument does not divide a nonunit jump to
obtain an integral coordinate. The witnesses and exact root-count,
factorization and Seifert determinant checks are in
\path{DG_Low_Crossing_Ambient_Split_Replay.zip}\hyperlink{dg-replay-A1503}{\textsuperscript{\scriptsize\sffamily A1503}}. The counts are
lower bounds. This first construction gives \(1{,}023\) at twelve.
For the entry \(1{,}063\) and its smooth refinement use the independent
jump calculation in Theorem~\ref{thm:all-jump-splitting}.
That calculation uses only the diagram inputs for the common summand.

For three through six crossings the matching upper bounds follow
from the low-crossing relations in \cite[Theorem~6]{CKLNine}:
\(4_1\) and \(6_3\) have order two and \(6_1\) is slice.
For seven crossings the smooth rank eleven follows by
restricting the independent generators of that theorem; the
topological rank has the same upper bound by forgetting
smoothness. Through eight crossings use the exact smooth rank
of \cite[Theorem~1]{CKLNine} and again its topological upper bound.
The ranks through nine and ten are from
Theorems~\ref{thm:rank-nine} and~\ref{thm:full-groups-ten}.

\emph{Profile counts.}
At an admissible prime, count each nonsymmetric orbit of centered
functions under dilation with sign, assigning opposite signs to
opposite orbits. One can coarsen to multisets. If a term is certified
only by its mean, aggregate all orbits at that absolute mean into
one signed-mean bin, and omit the zero-mean bin when necessary. The
lemma shows these counts vanish on slice relations among the admitted
roster. They also vanish on torsion relations by multiplication.
This is not a homomorphism asserted on the full concordance group.
We compute functions using both definite Goeritz presentations of
alternating diagrams~\cite{OSAlternatingRank}. For nonalternating
prime-determinant rows with a certified L-space cover, use the
centered Jones mean~\cite[\S2.5, (12)]{LeeRankMean}. We certify the
L-space hypothesis using explicit quasi-alternating trees or the
reduced Khovanov rank and the double-cover spectral sequence,
not from an unsuccessful tree search.

\emph{Twelve-crossing intermediate checks.}
The four zero-jump species $12a_{66},\allowbreak 12a_{342},\allowbreak 12a_{1091},\allowbreak 12a_{1217}$
are separated from the earlier 1,295 witnesses at $p=79$. The
previously missing old rows $11n_{40},11n_{46},11n_{154}$ are covered:
two by quasi-alternating trees and one ($11n_{40}$) by reduced
Khovanov rank 79 in two markings. Of the four new profiles, one has
zero mean but is not sign symmetric; the two with the same nonzero
mean have distinct multisets. The certified old mean or the old
full multiset excludes pairing with an older term. With the
old jump directions removed first as in Theorem~\ref{thm:rank-twelve},
Lemma~\ref{lem:joint-primary-profiles} kills all four new
coefficients. The 33 further primes give a joint rank-104 minor
on the projected zero-jump columns ($1{,}299+104$). For mixed
columns, signed rational elimination on the actual half-jump map
$J$ produces integral combinations with $J=0$ by clearing
denominators. The resulting kernel-profile rank is 179 without
$79$, 181 with it, and 199 after aligning the entire signed jump
columns on zero-ordinary-signature diagrams. The 199 includes the
104 singleton directions, giving $1{,}299+199$ at that stage.
For example, the oriented combination recorded as
$12a_{1060}\mathbin{\#}10_{103}$ cancels the jump at the trace
root $x=1$ and has a nonzero 61-primary profile coordinate.
The certificate stores the actual signs; an oriented combination
of this kind need not itself have at most twelve crossings.

\emph{Joint ranks.}
For a fixed admissible roster, take the quotient of the profile
span by the profile images of the kernel of $J$ on the older
columns, and by the profiles of the 26 earlier twelve-crossing
zero-jump witnesses as whole combinations. Indeed, in a putative
relation remove the 726 new jump directions first by applying
$J$ modulo the whole old jump image. The old remainder lies in
this kernel. Independence in the profile quotient then kills
the new coefficients, leaving the earlier certified family.
In the through-eleven calculation, the joint rows in the
orientation-reversal even sector have exact ranks $(477,142)$
on the full and through-ten inputs, respectively; both ranks also
hold modulo $1009$. Adding the independent odd-sector 70 and
the separate Conway direction gives $217+(477-142)+70+1=623$.
For the through-twelve calculation at 23, 29 and 31 together
with the larger primes, the even roster avoids the ten unsupported
species. Omit the two affected odd witnesses $11n_{24},11n_{32}$,
leaving 621 old independent directions. Neither the 26 previous
kernel witnesses nor the 274 new ones contains an unsupported
species. The old profile span has dimension 144 and the joint
minor modulo $1009$ has $144+274$ independent columns.
Thus the through-twelve smooth lower bound is
$621+726+26+274=1{,}647$, not the sum of two standalone bounds.
For comparison, using 29 and 31 but not 23 gives $615$ and
$1{,}631$, respectively. The topological lower bounds are not
changed by the correction terms.

\emph{The additional twelve-crossing relation.}
In the certificate for $12a_{578}$ the coherent band
\texttt{240f0e0d\_0\_1} followed by ten Reidemeister moves
gives the marked $7_5$ diagram and a split crossing-free unknot.
In reverse the movie gives a smooth ribbon concordance
$7_5\longrightarrow 12a_{578}$. The reversible source species was
not removed by the previous 83 movies, Collins cancellations or
Lisca reductions. Thus the two upper bounds in
Theorem~\ref{thm:rank-twelve} each decrease by one.

\emph{Earlier higher-cutoff estimates.}
Use the $9{,}988$ thirteen-crossing and $46{,}972$ fourteen-crossing
species from the Hoste--Thistlethwaite--Weeks tables~\cite{HTWTables}.
For each irreducible trace factor absent from the entire through-twelve
roster, let $H_i$ denote the Levine--Tristram half-jump at its $i$th
root in $(-2,2)$, lifted to the upper semicircle. The $H_i$ vanish on
the through-twelve subgroup. For each census knot their parity is
the same at all these roots: the change of negative inertia has the
parity of the local order of the Hermitian determinant, which is the
multiplicity of the factor in the Alexander polynomial. Thus
$(H_i-H_1)/2$ is integer-valued on the census-generated subgroup.
When all multiplicities are even on the roster, use $H_i/2$ instead for
that factor on this restricted domain. Only the latter division needs
the even-multiplicity hypothesis. The differences $(H_i-H_1)/2$ are
integral on the whole concordance group, as proved below.

One parity row per factor gives ranks $2{,}462$ and $11{,}992$,
cumulatively relative to the through-twelve subgroup. The signed
coordinates raise the certified ranks to $2{,}527$ and $12{,}511$.
We compute signed jumps from the inertias at samples on either side
of disjoint exact root intervals. When $u=\cot(\theta/2)$ is rational,
the Hermitian form is a positive multiple of
$V+V^T+iu(V^T-V)$, so its signature can be calculated by exact rational
inertia of the realification, whose signature is twice as large.
An odd minor in the integer matrix is nonzero over $\mathbb Q$.
This proves independence relative to the old subgroup, but it does
not provide an integral retraction.

We add $17$ and $50$ smooth directions, respectively. Each selected
knot has no unit-circle Alexander root and has a designated prime
$p$ dividing its determinant to the first power. This prime occurs
in neither the through-twelve roster nor any of the other selected
zero-jump knots. For each knot the average of the centered correction
terms on the order-$p$ subgroup is nonzero, as computed using both
definite checkerboard forms. In a putative smooth relation the jump
coordinates first eliminate the signature-detected coefficients.
At the designated prime for a remaining nonzero coefficient, only
copies of that knot contribute, all with the same sign. The primary
metabolizer projects onto each order-$p$ summand: a zero projection
would put a nondegenerate summand inside the self-annihilating
metabolizer. The centered correction terms sum to zero there by the
same vanishing used in Lemma~\ref{lem:joint-primary-profiles}, so
averaging gives the nonzero coefficient times the nonzero mean, a
contradiction. The through-twelve smooth computation can itself be
extended to $623+726+26+296=1{,}671$ by adding the eight prime-profile
blocks in the separate replay packet: $127,131,139,151,163,167,191,199$.
This intermediate calculation gives the lower bounds
$1{,}254+2{,}527$ and $1{,}254+12{,}511$ topologically, and
$1{,}671+2{,}527+17$ and $1{,}671+12{,}511+50$ smoothly.

\emph{Higher-cutoff upper bounds.}
Charge two orientations per new prime species before deductions.
Continue to use the rational-knot credits from Schubert enumeration
and Lisca's lens-sum classification
(see Proposition~\ref{prop:two-bridge-eleven}); there are $352$ and
$693$ new rational species. Use diagram reversibility, symmetry
with the concordance inverse, and, topologically, sliceness when
$\Delta=1$. To keep these charges disjoint, a candidate for a new
nonrational credit must have an Alexander polynomial outside the
corresponding rational roster. The polynomial comparison, instead of
the coarser determinant comparison, supplies $357$ extra credits at
thirteen crossings and $1{,}036$ more at fourteen. A positive
amphicheiral species at fourteen contributes one additional relation
between its two oriented generators. After removing credits already
charged, the identified positive ribbon data from Owens--Swenton~\cite{OwensSwentonRibbonData}
and KnotInfo~\cite{KnotInfoRank} give further cumulative credits of $659$ and $1{,}195$
topologically, and $673$ and $1{,}209$ smoothly.

Finally, use the published Dunfield--Gong ribbon graph and slice
flags~\cite{DG} on the matched census rows. Concordance up to mirror
or reversal identifies the spans of the two oriented classes.
Within each component, retain the smallest remaining generator
budget; charge zero if the component meets the through-twelve
subgroup or a certified zero class in the applicable category.
Exclude unresolved rational-polynomial matches from the added
deductions. This gives no further deduction at thirteen and gives
$1{,}702$ topological and $1{,}755$ smooth credits at fourteen.
The sources of these positive credits are published certificates,
not new disk constructions. The arithmetic from the initial
ends is recorded in the replay packet. Neither upper endpoint is
asserted to be attained.
\end{proof}

\paragraph{Search limits and replay.}
Of the first 96 length-at-most-five band searches, the 1,003,830
trials (including shorter repeated trials) gave the one new
certificate above. The same-crossing pass on 128 selected sources
(74,126 trials), and a further 144-source pass (1,340,438 trials),
gave no certified additional relationship. The rank-37 mean probe
could not use incomplete old 79-primary data; the earlier
83-primary diagram for $10_{83}$ failed the determinant check
and was not used in that probe. Refining to dilation orbits
before using the quotient did not improve the 199 directions.
In the separate 214-diagram nonalternating search, 90
quasi-alternating trees verified, nine searches finished without
one, and 115 timed out. The 17/19 extension was not used:
the old-support penalty loses the gain and omits a species
through ten crossings, so the former bookkeeping would not apply.
These are bounds or non-detections on the named rosters and
search settings, not nonconcordance or non-L-space results.
The six dated rank replay packets in the v5.33 electronic
supplement include signed diagrams, relation moves, successful
and unsuccessful runs, the admissible rosters, the profile
matrices and the checking scripts. No profile rank is credited as an
ambient direct summand.

\paragraph{Additional replay packets.}
\path{DG_Rank12_Additional_Prime_Profiles_Replay.zip}\hyperlink{dg-replay-A1623}{\textsuperscript{\scriptsize\sffamily A1623}} contains the
eight new admissible prime blocks and the combined rank calculation.
\path{DG_Rank13_14_Improved_Bounds_Replay.zip}\hyperlink{dg-replay-A1628}{\textsuperscript{\scriptsize\sffamily A1628}} contains the signed roots
and rank witnesses, exact correction-term inputs, and disjoint
generator deductions. The former twelve-crossing band-search limits
still apply. Published ribbon rows are labelled as external evidence;
the packets verify the new bookkeeping and calculations, not every
published ribbon movie.

\subsection{\texorpdfstring{Order-\(p\)}{Order-p} projections and the smooth lower bounds}
\label{subsec:dgps-counts}
The following refinement concerns the subgroups generated by both
orientations. Its replay packet is \path{DG_Prime_Square_Replay.zip}\hyperlink{dg-replay-A1610}{\textsuperscript{\scriptsize\sffamily A1610}}.

\begin{lemma}\label{lem:dgps-projection}
Let \(H\) be an orthogonal sum of cyclic groups
\(C_i=\langle g_i\rangle\) of orders \(p^{a_i}\), \(a_i=1,2\), with a
perfect symmetric linking form. Omit trivial factors. Write
\(\lambda(g_i,g_i)=u_i/p^{a_i}\) and \(b_i=u_i\bmod p\).
If \(B^\perp\subseteq B\), every projection \(B[p]\to C_i[p]\) is onto.
Write the projections as \(p^{a_i-1}\ell_i g_i\).
Proportionality classes of the \(\ell_i\) have size at most two.
For \(i\ne j\), \(\ell_j=t\ell_i\) implies \(a_i=a_j\) and
\(b_i+t^2b_j=0\bmod p\).
\end{lemma}
\begin{proof}
Taking annihilators of \(B\cap H[p]\) gives
\((B[p])^\perp=B^\perp+pH\), in particular
\((W[p])^\perp=W+pH\) for \(W=W^\perp\).
Choose \(f_i=b_i^{-1}g_i\) using integer lifts. Since
\(\lambda(f_i,w)=\ell_i(w)/p\) on \(B[p]\), failure of surjectivity
gives \(f_i-py\in B^\perp\) for some \(y\). Both \(B^\perp\) and
\(pH\) are isotropic. In the self-pairing of \(f_i-py\) the cross
term vanishes for \(a_i=1\) and has order at most \(p\) for
\(a_i=2\). The self-pairing of \(f_i\) has order \(p^{a_i}\),
a contradiction. The same calculation for \(f_j-tf_i\) requires
equal exponents and \(b_j^{-1}+t^2 b_i^{-1}=0\bmod p\).
Two such pairs sharing one index give elements of \(B^\perp\) with
a nonzero leading mutual pairing at that index, also impossible.
\end{proof}

In \(\mathbb Z/p\oplus\mathbb Z/p^3\) with pairing
\(\operatorname{diag}(1/p,-1/p^3)\), orthogonality to \((1,p)\) means
\(y\equiv px\bmod p^2\). Thus \(W=\langle(1,p)\rangle=W^\perp\) but
\(W[p]=\langle(0,p^2)\rangle\) has zero first projection.
The lemma asserts individual surjectivity only.

\begin{theorem}\label{thm:dgps-ranks}
The smooth free ranks through eleven and twelve crossings are at least
\(734\) and \(2{,}358\), respectively.
\end{theorem}
\begin{proof}
For a signed slice sum let \(h_i\) be the correction term on the
oriented double cover centered at its spin structure. As in
Lemma~\ref{lem:joint-primary-profiles}, their sum vanishes on a
self-annihilating \(W\). For a nonempty set \(P\) of primes form
\[
 D_{i,P}(x)=\sum_{T\subseteq P}(-1)^{|P|-|T|}
 h_i\left(\sum_{p\in T}x_p\right).
\]
Take the difference on the primary parts of \(W\) before restricting
the labels. This leaves exactly the possible contributions from the
joint support \(I\), where \(\prod_{p\in P}p\) divides the determinant.
In the corresponding primary group \(H_{I,p}\),
\(B_p=\operatorname{pr}_I W_p\) has
\(B_p^\perp=W_p\cap H_{I,p}\subseteq B_p\).
Hence the difference identity holds on \(\prod_p B_p[p]\), even
if some lifts have larger order.

Impose the hypotheses of Lemma~\ref{lem:dgps-projection} on the
whole joint support at every tested prime. For each \(p\) subtract
the average conditional on \(\ell_{ip}=0\) from that conditional on
\(\ell_{ip}=x_p\), using independent uniform vectors in \(B_p[p]\).
A form nonproportional to \(\ell_{ip}\) at even one prime disappears.
The surviving terms vanish on inputs with a zero coordinate, so each
nonzero difference must pair with its opposite under the same
partner at all primes. The partner has equal exponents, with
\(b_{ip}=-t_p^2 b_{jp}\) and
\(D_{i,P}(x)=-D_{j,P}((t_p x_p)_p)\). At exponent two use the
linking coefficient of an order-\(p^2\) generator. Opposite orbits
give signed count equations. Zero and self-opposite orbits earn
no row.

We reuse the signed half-jumps and the alternating Goeritz profiles.
For additional diagrams use Greene's Kauffman-state grading formula
\cite[Proposition~3.5, Theorem~4.1 and \S4.5]{GreeneStatesRank}. Within each Chern label,
the tower bottom lifts to hat homology in the parity of the
Euler-characteristic excess. This follows from the \(U\)-sequence
since the finite summands contribute equally to the two parities.
Intersect the degrees in this parity with those at the conjugate
label. If reduced mod-two Khovanov rank equals \(N=\det K\), the
branched-cover spectral sequence gives an \(L\)-space. The total
over all labels is then
\[
 N\left(\frac{V'_K(-1)}{6V_K(-1)}-\frac{\sigma(K)}4\right)
\]
by the formulas in Greene--Watson~\cite[Theorems~12--13]{GreeneWatsonRank}. Agreement with the sum of the individual minima
or maxima forces all the values, giving 723 complete tables.

At prime determinant normalize the generator by its linking square
class. Its residual sign is immaterial by conjugation, so intersect
candidate sets over the chosen marks. For candidate sets \(X_i(x)\)
of absolute gradings impose \(w_i=s w_j\) on row weights whenever
some unit \(u\) has \(b_i=su^2b_j\) and
\(\bigcap_x(X_i(x)-s X_j(ux))\ne\varnothing\), where \(s=\pm1\).
Use weight zero if a constant function is possible. These conditions
include every true cancellation, allowing an unknown spin offset.
A complete centered table can be used directly as singleton sets.

On the 690 original columns and then on the 2,866 enlarged columns,
map ordinary \(K\) to \(([K]+[rK])/2\), and Conway to its actual
class. Let this map be \(\pi\). Start with the signed jump rows.
At each subsequent step, restrict the surviving space \(V_{i-1}\)
by deleting unsupported columns to get \(U_i\). If \(P_i\) denotes
the next equations, set \(V_i=U_i\cap\ker P_i\).
Since \(P_i\) vanishes on \(U_i\cap\ker\pi\), we have
\[
 \dim\pi(V_{i-1})\ge\operatorname{rank}(P_i|_{U_i})+\dim\pi(V_i).
\]
In the final space retain the 198 old fixed columns and Conway
up to the codimension imposed on their formal span by the entire
stack, including all deletions. Using the through-ten rank and
rational injectivity, the 70 independent new topological odd
directions, and Conway's infinite smooth order~\cite{GollaPinzonRank}
and topological triviality, the starting allowance is \(217+70+1=288\).
Indeed the old odd dimension subtracted from the old fixed rank
is restored by topological odd projection, which kills \(\pi(V_0)\).
The integral triangular certificates give
\[
\begin{array}{c|rrrr|r|r}
c & J & |P|=1 & |P|=2 & |P|=3 & \text{old cost} & \text{bound}\\\hline
11&337&115&168&11&185&734\\
12&1063&498&641&55&187&2358
\end{array}
\]
by adding the first four entries to 288 and subtracting the cost.
Every post-jump vector annihilates the signed jump matrix. No
deletion is credited. The two cutoffs are evaluated separately.
\end{proof}

\paragraph{What was tested.}
The integer witnesses alone give \(631\) and \(2{,}257\). The excess
in the theorem needs the through-ten rank and rational injectivity
(Theorem~\ref{thm:full-groups-ten}), the spanning of the retained fixed
sector, the 70 topological reversal-odd directions, and the Conway
result. An independent implementation checked the new witness counts,
including the mask costs, without re-proving these inherited inputs.
In the same schedules, omitting prime-square tests gives \(726\) and
\(2{,}299\); the isolated gains are \(8\) and \(59\).
The calculation admits 136 further diagrams via conservative
sets of possible gradings, not exact correction-term tables.
It gives no claim for omitted primary types or unmarked diagrams.
Neither set of bounds is an exact rank or a direct-summand claim.

\subsection{Cumulative bounds through nineteen crossings and two-bridge subgroups}
\label{subsec:rank-cumulative-19}
For a crossing cutoff \(c\) and a category \(\epsilon\), let \(r_\epsilon(c)\)
be the free rank of the subgroup generated by the oriented prime knots
with at most \(c\) crossings. Let \(d_\epsilon(c)\) be the largest rank of
a free abelian summand of the full concordance group that is contained in
this subgroup. Thus \(d_\epsilon(c)\le r_\epsilon(c)\). Both functions
are nondecreasing in \(c\). Indeed the generated groups are nested,
and a summand of the ambient group contained at one cutoff is still
contained at every larger cutoff.

\paragraph{Rosters.}
For \(12\le c\le18\), let \(B_c\) be generated in the indicated
category by the tabulated prime species through \(c\), with both
orientations. Write \(B_{19R}\) for \(B_{18}\) enlarged by the
\(21{,}931\) Schubert species of crossing number nineteen. Finally
\(B_{19A}\) also includes the \(39{,}266\) selected alternating diagrams
specified below. The roster \(19P\) instead adds to \(19R\) the
\(539{,}050\) selected knots from the 32 MiB compressed prefix, including
all of the \(19A\) choices. The roster \(19F\) adds to \(19R\) every
complete record of that prefix. None of these lists exhausts crossing
nineteen; duplicate input slots are not counted as new directions.
The checkpoint \(19+\) uses the later partial-catalog witnesses and
upper-bound savings in \S\ref{subsec:rank-extended-ledger}.
All crossing claims use the indicated tabulations and identifications.
The jump matrices use one column per species, since reversal
preserves jumps and mirroring negates them.

\begin{theorem}\label{thm:cumulative-through19}
The intervals bound \(r_\epsilon(c)\), and their upper endpoints
also bound \(d_\epsilon(c)\). The last two columns give lower bounds
for \(d_\epsilon(c)\). Rows \(19R,19A,19P,19F\) preserve the
historical bounds for the full nineteen-crossing subgroups obtained from
those restricted rosters. The checkpoint \(19+\) precedes the
current row \(19\mathrm{C}\). Proposition~\ref{prop:rank-545}
gives the additional certificates.
\begin{center}\normalfont\small
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}crrrr@{}}\toprule
 & \multicolumn{2}{c}{Free-rank interval} & \multicolumn{2}{c}{Summand bound}\\
Cutoff & Locally flat & Smooth & Locally flat & Smooth\\\midrule
12 & \(1{,}263\)--\(3{,}791\) & \(2{,}358\)--\(3{,}793\) & 1,063 & 1,071\\
13 & \(3{,}886\)--\(20{,}275\) & \(7{,}360\)--\(20{,}285\) & 3,655 & 3,664\\
14 & \(14{,}185\)--\(103{,}766\) & \(28{,}343\)--\(103{,}785\) & 13,814 & 13,824\\
15 & \(56{,}737\)--\(578{,}396\) & \(114{,}121\)--\(578{,}474\) & 55,970 & 55,981\\
16 & \(245{,}317\)--\(3{,}254{,}637\) & \(488{,}010\)--\(3{,}254{,}928\) & 243,174 & 243,188\\
17 & \(1{,}132{,}136\)--\(19{,}182{,}092\) & \(1{,}872{,}865\)--\(19{,}184{,}015\) & 1,126,546 & 1,126,560\\
18 & \(5{,}473{,}997\)--\(115{,}007{,}998\) & \(9{,}130{,}295\)--\(115{,}017{,}009\) & 5,457,749 & 5,457,765\\
19R & \(5{,}466{,}240\)--\(700{,}941{,}302\) & \(9{,}133{,}939\)--\(700{,}985{,}160\) & 5,466,049 & 5,466,056\\
19A & \(5{,}505{,}506\)--\(700{,}941{,}302\) & \(9{,}173{,}205\)--\(700{,}985{,}160\) & 5,505,315 & 5,505,322\\
19P & \(6{,}005{,}290\)--\(700{,}941{,}302\) & \(9{,}672{,}989\)--\(700{,}985{,}160\) & 6,005,099 & 6,005,106\\
19F & \(6{,}055{,}814\)--\(700{,}941{,}302\) & \(9{,}723{,}513\)--\(700{,}985{,}160\) & 6,055,621 & 6,055,628\\
\(19+\) & \(9{,}216{,}782\)--\(700{,}709{,}898\) & \(12{,}884{,}481\)--\(700{,}747{,}394\) & 9,216,589 & 9,216,596\\
\(19\mathrm{C}\) & \(24{,}747{,}201\)--\(700{,}484{,}862\) & \(28{,}389{,}673\)--\(700{,}522{,}403\) & 24,691,829 & 24,691,845\\
\bottomrule
\end{tabular}
\end{center}

\end{theorem}

\begin{proof}
The current cutoff rows include the additional exact certificates and disjointness checks of Section~\ref{sec:verified-followup-current}; the following proof retains the preceding source-roster checkpoints.

The earlier fifty-two additional upper-bound credits are justified by Corollaries~\ref{cor:rank-hidden-symmetry}, \ref{cor:rank-hidden-symmetry-2000}, \ref{cor:rank-hidden-symmetry-2973}, ~\ref{cor:rank-hidden-symmetry-3596}, and~\ref{cor:rank-hidden-symmetry-4001}; the separate exact-seventeen and exact-eighteen savings are in Corollaries~\ref{cor:rank-hidden-symmetry-17},~\ref{cor:rank-hidden-symmetry-17-32},~\ref{cor:rank-hidden-symmetry-18}, \ref{cor:rank-hidden-symmetry-18-32}, \ref{cor:rank-hidden-symmetry-low64} and~\ref{cor:rank-hidden-symmetry-next-samples},~\ref{cor:rank-hidden-symmetry-1824},~\ref{cor:rank-hidden-symmetry-1952}, and~\ref{cor:rank-hidden-symmetry-2208}.
\emph{Sources of the lower bounds.} The current improvements at seventeen through nineteen are justified by Proposition~\ref{prop:rank-545}.

\emph{Additional locally flat directions.} Use the directions from Proposition~\ref{prop:0929-rank-increment} and Corollaries~\ref{cor:055-rank-increment} and~\ref{cor:0929-uniform-cutoffs}. The broader lower bounds use Proposition~\ref{prop:phi6-valuation-one}, Corollary~\ref{cor:phi6-valuation-one-19} and Proposition~\ref{prop:phi6-valuation-two-three} and Corollary~\ref{cor:phi6-val0-full} with the additional split-family directions of Proposition~\ref{prop:split-phi6-private} and the quartic replacements of Corollary~\ref{cor:quartic-full} and ordered split extensions of Corollaries~\ref{cor:split-ordered69} and~\ref{cor:split-ordered225}, with the further extension of Corollaries~\ref{cor:split-private8-three}, \ref{cor:split-order8-pair}, and~\ref{cor:split-private-source-rank-one}, and the ternary replacement of Corollary~\ref{cor:ternary-full}.

\emph{Additional families.} Include the five $\Phi_{12}$ additions of Corollaries~\ref{cor:AB-phi12-rank} and~\ref{cor:phi12-five-primary} and the other binary replacement of Corollary~\ref{cor:other-binary-full} and the two-average extension of Corollary~\ref{cor:phi6-two-averages} and~\ref{cor:phi6-order8-zero-support}, \ref{cor:phi6-order16-source}, \ref{cor:fresh34-primary}, \ref{cor:fresh-low-cutoff}, \ref{cor:fresh-low-cutoff-heldout3}, \ref{cor:fresh-heldout-one}, \ref{cor:second-prime-rank}, Proposition~\ref{prop:r5-pminus1-404} and Corollaries~\ref{cor:r5-pminus1-483}, \ref{cor:r5-pminus1-joint132}, \ref{cor:r5-pminus1-low-refund}, Propositions~\ref{prop:r5-pminus1-split145}, Corollary~\ref{cor:r5-pminus1-split151}, Proposition~\ref{prop:r5-pminus3-53} and~\ref{prop:r5-phi10-joint406}.

\emph{Native suffix improvements.} These use Corollaries~\ref{cor:rank-736-suffix}, \ref{cor:rank-768-suffix}, \ref{cor:rank-800-suffix}, \ref{cor:rank-832-suffix}, \ref{cor:rank-864-suffix}, \ref{cor:rank-896-suffix} and~\ref{cor:rank-928-suffix}, \ref{cor:rank-992-suffix}, \ref{cor:rank-1056-suffix}, \ref{cor:rank-1120-suffix}, \ref{cor:rank-1184-suffix}, \ref{cor:rank-1248-suffix}, \ref{cor:rank-1312-suffix}, \ref{cor:rank-1376-suffix}, \ref{cor:rank-1440-suffix}, \ref{cor:rank-1504-suffix}, \ref{cor:rank-1568-suffix}, \ref{cor:rank-1632-suffix}, \ref{cor:rank-1696-suffix}, \ref{cor:rank-1760-suffix}, \ref{cor:rank-1824-suffix}, \ref{cor:rank-1888-suffix}, \ref{cor:rank-1952-suffix}, \ref{cor:rank-2016-suffix}, \ref{cor:rank-2080-suffix}, \ref{cor:rank-2144-suffix}, \ref{cor:rank-2208-suffix}.

\emph{Noncyclic extensions.} Include the noncyclic quartic and ternary extensions of Corollaries~\ref{cor:noncyclic-q3q5-extension} and~\ref{cor:noncyclic-binary-dual}, the split contribution of Proposition~\ref{prop:r5-phi10-split16}.

\emph{Smooth increments.} The smooth increments use Corollaries~\ref{cor:phi12-q11-relative}, \ref{cor:phi10-composite-two}, \ref{cor:phi10-broad-323}, \ref{cor:phi10-spread-one}, \ref{cor:055-smooth-rank}, \ref{cor:0929-smooth-rank}, \ref{cor:quartic-smooth-full} and~\ref{cor:ternary-full}, and the smooth ambient splittings from Theorem~\ref{thm:conway-primitive} and Corollary~\ref{cor:F2-splitting}; the arguments below retain the earlier reference checkpoints.
Use Theorem~\ref{thm:dgps-ranks} at twelve for the smooth rank,
Proposition~\ref{prop:rank-high-smooth} at thirteen through eighteen
and Propositions~\ref{prop:rank-19-alternating} and
\ref{prop:rank-19-large-alternating} for the alternating extensions.
Theorem~\ref{thm:all-jump-splitting} below proves the common
splittings, the smooth enlargements and the locally flat lower
bounds using Theorem~\ref{thm:rank-twelve}. Its proof uses only
the roster definitions above and earlier inputs, independently of
this table.

\emph{Earlier comparison family.}
We retain a separate certificate used in
Corollary~\ref{cor:rank-cumulative-two-more}.
The old nineteen-crossing construction gives \(83{,}379\) split
generators. For this comparison use the original through-twelve
smooth witness of size \(1{,}671\).

For each selected irreducible trace factor choose its largest real root
in \((-2,2)\), and the upper-semicircle lift. The signed Levine--Tristram
half-jump there is an integral homomorphism on each concordance group
\cite{ChaLivingstonJump}. It is zero off the root support and is a unit at a
simple root. Its parity equals the multiplicity of the root: the sign ratio
of the two nearby nonsingular Hermitian determinants is the parity of the
change in negative inertia, and equals \((-1)\) raised to the local root
multiplicity. Thus odd minors of the parity matrix certify rational
independence. For a splitting we select a simple pivot and remove from further
selection every other knot whose trace has that factor. With the resulting
ordering the evaluation matrix \(A=(J_i(K_j))\) is triangular with unit
diagonal up to sign. In either full group
\[
        [L]\longmapsto \sum_j (A^{-1}J(L))_j [K_j]
\]
is the integral retraction. This argument uses absence of a pivot factor,
not just even multiplicity, to certify the triangular zero entries.

For cutoffs thirteen and fourteen, this earlier argument uses the
higher-cutoff estimates in the proof of Theorem~\ref{thm:rank-followup-joint},
and the split families use the pinned
Hoste--Thistlethwaite--Weeks profiles \cite{HTWTables}. At fifteen the
Hoste--Thistlethwaite census contains 253,293 prime species
\cite{SnapPyHT15}. We compute the normalized Alexander polynomial by
exact Fox minors and interpolation, and check independent Seifert
determinant evaluations at four points for 126 fixed census rows.
The new half-jump minor gives 39,219 directions on factors absent
through crossing fourteen. The fifty extra smooth directions come
from both signed alternating Goeritz presentations: they have no
signature jumps, each designated prime has determinant valuation one,
and each is absent from all lower-crossing records and from every
other selected smooth witness. The metabolizer averaging argument of
Theorem~\ref{thm:rank-followup-joint} applies. It is not used for the retraction.

For each larger cutoff, the extra witness pool consists of the rational
knots and representatives from the published D--G plausibly-slice
polynomial data \cite{DG}. Compare their factors against the entire
through-fifteen profile, including the rational diagrams used at that
cutoff. The new evaluation rows annihilate that profile and can therefore
be adjoined to the earlier independent families. Adjoin the fresh
triangular block to the through-fifteen split block in that order:
the new-coordinate rows vanish on the old block, giving a block
triangular integral matrix. Neither the original nineteen-crossing
witnesses below nor a census of all diagrams through nineteen crossings
is needed in this argument. In particular the two nineteen-crossing
lower-bound proofs are not added together. The smooth rank
witness for this comparison has size
\[
 1{,}671+12{,}511+50+39{,}219+50+(83{,}379-52{,}234)=84{,}646 .
\]

\emph{Upper bounds.}
A prime species, counted up to reflection and orientation, costs at
most two rational generators: mirroring gives the inverse of the
reversed orientation. Through fifteen use the preceding budgets and
the same disjoint rules as in Theorem~\ref{thm:rank-followup-joint}:
the exact rational free-rank increment, locked diagram symmetries,
Alexander polynomial one in the locally flat category, and certified
zero classes or ribbon relations from Owens--Swenton and D--G
\cite{OwensSwentonRibbonData,DG}. Additional nonrational deductions are
restricted to rows ruled out as rational by nonalternatingness or
by the rational Alexander roster.

For \(c=16,17,18,19\), the prime-species census counts are respectively
\(1{,}388{,}705,\allowbreak 8{,}053{,}393,\allowbreak48{,}266{,}466,\allowbreak294{,}130{,}458\)
\cite{Burton}. If \(N_c\) denotes that count, \(b_c\) the number of
rational species at exactly \(c\), and \(f_c\) the smooth rational
free-rank increment, the initial additional budget is
\(2(N_c-b_c)+f_c\). Subtract two for each published slice species not
already budgeted as rational. For a safe disjoint count, from the
published number of slices at \(c\) subtract at most \(b_c\) topologically
and at most the exact number of smooth rational slices at \(c\)
smoothly, truncating at zero. An alternative disjoint count retains only
published zero rows whose nonalternatingness or Alexander polynomial
rules out rationality. Use the larger of these two lower bounds on
the number of nonrational zero species, not their sum. The counts
are taken from the checked
D--G data release; published slice statuses are external inputs and
we do not regenerate their ribbon disks here. In the locally flat
category we may also use the smooth upper bound because the forgetful
map is surjective on these generated subgroups. These deductions give
the historical upper bounds; the refinements in
\S\ref{subsec:rank-extended-ledger} give the improved endpoints in the
table. The same section proves the \(19+\) lower bounds and explains
which deductions are disjoint. None is a group presentation.
\end{proof}

\begin{proposition}\label{prop:rational-through19}
For two-bridge knots of at most \(c\) crossings, the subgroup of smooth
concordance is \(\mathbb Z^{\,f}\oplus(\mathbb Z/2\mathbb Z)^{\,e}\)
with the cumulative counts \(f,e\) in the following table. The last column bounds the free rank of its topological image and gives,
via its lower endpoint, a certified ambient direct-summand lower bound
in either category.
\begin{center}\small
\begin{tabular}{@{}rrrcc@{}}\toprule
Through & Species & Smooth \(f\) & Smooth \(e\) & Locally flat free rank\\\midrule
13 & \(714\) & \(667\) & \(19\) & \(477\)\,--\,\(667\)\\
14 & \(1{,}407\) & \(1{,}316\) & \(40\) & \(947\)\,--\,\(1{,}316\)\\
15 & \(2{,}794\) & \(2{,}701\) & \(40\) & \(2{,}008\)\,--\,\(2{,}701\)\\
16 & \(5{,}546\) & \(5{,}364\) & \(82\) & \(4{,}007\)\,--\,\(5{,}364\)\\
17 & \(11{,}050\) & \(10{,}863\) & \(82\) & \(8{,}420\)\,--\,\(10{,}863\)\\
18 & \(22{,}015\) & \(21{,}655\) & \(167\) & \(17{,}086\)\,--\,\(21{,}655\)\\
19 & \(43{,}946\) & \(43{,}583\) & \(167\) & \(35{,}521\)\,--\,\(43{,}583\)\\
\bottomrule
\end{tabular}
\end{center}
No topological torsion classification or ambient splitting of the entire
smooth two-bridge subgroup is asserted.
\end{proposition}
\begin{proof}
Extend the Schubert enumeration and the application of
Lisca's classification from Proposition~\ref{prop:two-bridge-eleven}
\cite{LiscaRank}. A positive continued fraction of sum at most
nineteen has numerator at most \(F_{20}=6765\): entrywise,
\(\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)\le
\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)^a\).
The list from compositions agrees with the Euclidean enumeration through
this bound. In every exceptional replacement the two-bridge target
\(K(n,1)\) is a retained free generator of strictly smaller crossing
number. Lisca's classification gives all smooth relations among the
remaining lens-space summands and the associated knot reductions give
the matching relations, as in Proposition~\ref{prop:two-bridge-eleven}.
Consequently the free and order-two counts in each row are exact.
For the locally flat lower bounds use the rational Alexander profiles
alone. At each cutoff a triangular integral half-jump submatrix has
the same size as the computed parity minor and gives an ambient splitting
of a summand of that size in either category. The locally flat upper
bounds follow by forgetting smoothness. These statements concern the generated subgroups only.
\end{proof}
\paragraph{Replay and limits.}
The earlier comparison witnesses and the upper budgets
are indexed in \path{DG_Rank13_to_19_Replay.zip}\hyperlink{dg-replay-A1629}{\textsuperscript{\scriptsize\sffamily A1629}}. The fifteen-crossing
Fox profiles, marked smooth correction terms and baseline split witnesses
are in \path{DG_Rank15_First_Pass_Replay.zip}\hyperlink{dg-replay-A1631}{\textsuperscript{\scriptsize\sffamily A1631}}. These earlier witness pools are separate from the
full jump calculation through eighteen and the two partial
extensions in Theorem~\ref{thm:all-jump-splitting}.

\subsection{The expanded nineteen-crossing roster and explicit projections}
\label{subsec:low-trace-extension}
\begin{theorem}\label{thm:rank19-expanded}
The two concordance subgroups generated by prime knots through nineteen crossings have rank at least \(62{,}452\). There are free abelian direct summands in the full topological and smooth groups of ranks \(62{,}302\) and \(62{,}309\), respectively, generated by knots of at most nineteen crossings. The corresponding retractions restrict to the two crossing-bounded subgroups. These are lower bounds, not claims of maximality.
\end{theorem}

\begin{proof}
Of the original witnesses retain the \(61{,}906\) high-degree signature-jump generators and the 148 residual generators of Theorem~\ref{thm:rank-through19}. Adjoin \(A_7,B_7\), whose mixed independence with the residual roster is proved in Theorem~\ref{thm:seven-mixed}. We now construct 396 additional integral directions. One is \(T(3,4)\), already separated in Theorem~\ref{thm:DGsloutside}; it is counted exactly once.

For nonzero integers \(b_i\) form rational diagrams with continued fraction \([2b_1,-2b_2,2b_3,-2b_4]\), or truncate at length two. The replay restricts the crossing count of the positive Euclidean continued fraction of the absolute Schubert fraction to at most nineteen, so every witness has an explicit diagram of the required size, up to mirroring. The numerator is odd and the nontrivial rational knots are prime. Set \(x=t+t^{-1}\) and \(y=x-2\). The two-bridge Conway continuant of~\cite[Theorem 3.1]{KoseleffPeckerRank}, under \(z^2=y\), gives \(1+By\) or \(1+By+Cy^2\), where
\[
 B=b_1b_2\quad\text{or}\quad B=b_1b_2+b_1b_4+b_3b_4,\qquad
 C=b_1b_2b_3b_4 .
\]
For the linear rows choose \(B>0\). For quadratics require \(B^2-4C\) positive and nonsquare and at least one root in \((-2,2)\). The interval test is exact: \(P(2)=1\), and \(P(-2)\) is odd; opposite signs give an interior root. For both endpoints positive, the quadratic must open upwards, have its vertex inside (\(0<B<8C\)), and have positive discriminant. Retaining one diagram per normalized polynomial gives 19 linear and 376 irreducible quadratic rows. The certificate checks \(|P(-2)|\) against the Schubert numerator. This bounded search need not find every eligible trace of degree at most two.

For each row use the integral half-jump at the upper unit-circle root corresponding to the largest trace root in \((-2,2)\). Distinct rows have coprime normalized polynomials, and the roots are simple, giving diagonal values \(\pm1\). For the torus row choose \(x=\sqrt3\), rather than \(x=1\) as in the earlier proof. Its polynomial factor \(x^2-3=1+4y+y^2\) is absent from the 395-row list. If \(E_\ell\) includes the 395 rows followed by the torus knot and \(J_\ell\) evaluates their half-jumps, the matrix \(D=J_\ell E_\ell\) is triangular with unit diagonal. The only possible off-diagonal entry is in the last column, in the row \(x=1\), from the other torus factor.

Let \(Q\) denote the original projection, either the topological high-degree projection of Theorem~\ref{thm:rank19-integral} or the smooth enlargement of Theorem~\ref{thm:DGfour} before adjoining the torus knot. The high-degree jumps vanish on \(E_\ell\). Thus \(QE_\ell=0\) topologically and is supported on the seven auxiliary smooth generators in the smooth case. All those classes are killed by \(J_\ell\). Consequently
\[
 L=D^{-1}J_\ell(1-Q),\qquad
 Q_{\rm new}=Q+(1-Q)E_\ell L
\]
satisfy \(LE_\ell=1\), \(LQ=0\), and \(Q_{\rm new}\) is the identity on the enlarged span and lands in that span. In original-generator coordinates, if \(Q=E_{\rm old}r\), use the integral left inverse \((r-rE_\ell L,L)\). The ranks are \(61{,}906+396\) topologically and \(61{,}906+396+7\) smoothly.

For independence apply first the topological projection and then \(J_\ell\) to a relation. The 148 original residual knots and the two seven-primary classes have zero jumps. For the original 147 the residual-signature replay checks signature zero at \(-1\) directly from the PD and at most one distinct upper unit-circle trace root from the archived Alexander polynomial. The same conclusion for \(12n_{731}\) follows because its trace has no roots in \([-2,2]\). The seven-primary pair was checked in Section~\ref{subsec:dg-seven-marked}. The two blocks eliminate all coefficients except those of the 150 residual generators, which are independent by Theorem~\ref{thm:seven-mixed} and the previous 148-class theorem. This gives \(62{,}302+150\) independent classes in the topological group and therefore also in the smooth group.
\end{proof}

\paragraph{Replay and distinction between ranks.}
The 395-row continuant table and verifier are in \path{DG_Low_Trace_Direct_Summands.zip}\hyperlink{dg-replay-A1507}{\textsuperscript{\scriptsize\sffamily A1507}}. The baseline high-degree data and the seven smooth-coordinate calculations are preserved in the pinned archives. The 150 residual classes complement the jump span \emph{inside the subgroup exhibited by this proof}; their integer coordinate functions are not shown to extend to the entire concordance group. Neither the \(62{,}452\) lower bound nor the new direct-summand ranks imply that all low-crossing knots are in the displayed span.

\subsection{Mixed independence of the two seven-primary classes}
\label{subsec:seven-mixed}
\begin{theorem}\label{thm:seven-mixed}
The two knots in Theorem~\ref{thm:dg-seven-marked} extend the fixed 147
census directions to 149 independent classes in topological concordance.
They are also independent with the additional residual class \(12n_{731}\),
giving 150 residual directions for Theorem~\ref{thm:rank19-expanded}.
\end{theorem}
\begin{proof}
Write \(\mathcal R\) for the roster of Theorem~\ref{thm:rank-g345},
and retain the notation \(A_7,B_7\) of Section~\ref{subsec:dg-seven-marked}.
The positive-sum sign argument alone does not prove this theorem;
here we use order-49 norm parities on signed relations.
\paragraph{Inputs.}
Use a slice-disk metabolizer simultaneously for the finite
Casson--Gordon signature inequality
(\cite[Corollary 2.4]{MillerCG})
and the twisted-torsion norm condition for every nontrivial annihilating
odd prime-power character
(\cite[Theorem 5.2]{FriedlVidussiSeven};
slice-disk kernel formulation in
\cite[\S6.5]{MillerPowellSeven};
\cite[Lemma 6.4]{KirkLivingstonTorsion}
for descent when the target is enlarged).
The frozen, separately replayable seven-primary calculation gives
\(H_1(\Sigma_2)=\mathbb Z/49\) and order-seven defect magnitudes
\((1,3,3)\) on both \(A_7\) and \(B_7\), up to permutation. The roster
has exactly four determinants divisible by seven. All four have
\(H_1(\Sigma_2)=\mathbb Z/49\), by integral Smith calculation from their PDs:
\[
\texttt{18nh\_00001818},\quad \texttt{18nh\_00056476},\quad
\texttt{19nh\_000004248},\quad \texttt{19ns\_157}.
\]
All other roster determinants are prime to seven. The additional residual class \(12n_{731}\) has determinant 121, so it contributes no seven-primary coordinate.

Use the order-49 cyclotomic reduction at 97, where coefficient
conjugation reduces to Frobenius on \(\mathbb F_{97^2}\).
For a summand and a character with unit label \(j\bmod49\), normalize
the reduced deleted Fox determinant up to units and remove \((x-1)^2\).
In all six knots above this yields a monic reciprocal quadratic. The
following particular local factors are sufficient:
\begin{center}
\begin{tabular}{ccll}
\toprule
Knot & \(q(x)\) & Unit labels giving \(q\) & Two test labels \\
\midrule
\(A_7\) & \(x^2+23x+1\) & \(\pm11\) & \(11,18\) \\
\(B_7\) & \(x^2+37x+1\) & \(\pm3\)  & \(3,10\) \\
\bottomrule
\end{tabular}
\end{center}
Each listed quadratic appears at no unit label of any of the other
five knots. A second deletion gives the same tables after unit
relabeling. Reflection of each PD gives the same tables; reversing the
knot orientation changes characters by the induced relabeling and can
invert the Laurent variable, which preserves these reciprocal quadratics.
The discriminants are respectively \(40\) and \(7\bmod97\), both nonsquares.
For either quadratic choose a root \(r\) over \(\mathbb F_{97^2}\).
Then \(r^{97}=r^{-1}\), and its linear factor is fixed, up to a unit,
by the residual conjugate-reciprocal involution. Its multiplicity in a
norm must be even.

\paragraph{Applying the norm condition.}
For any summand character, let \(f_j(y)\in\mathbb F_2\) be this local
multiplicity modulo two, with \(j\) indexing the summand and \(y\) its
character label. Use the reduction of the deleted Fox determinant after
scaling by the minimum coefficient valuation. This also defines \(f_j\)
when the label is nonprimitive or trivial. The determinants are nonzero
before reduction: reducing the coefficients at a prime over seven gives
the trivial-character determinant, which is the product of the ordinary
Alexander polynomials at the two square roots of \(x\), up to units.
This product is nonzero since the ordinary Alexander polynomial takes
value \(1\) up to sign at \(1\). Thus each factor can be scaled to obtain
a nonzero reduction at 97. Scaling at 97 affects the reduction only up to
a nonzero scalar once the minimum valuation is fixed.

Under connected sum, the deleted Fox blocks multiply after aligning
meridian matrices. The exterior torsion divides this product by \(1-x\);
the zero-surgery torsion divides by a further \(1-x\) (\cite[Lemma 5.1]{FriedlVidussiSeven}), which does not affect the multiplicity at \(r\ne1\). Minimum
coefficient valuation is multiplicative on such Laurent polynomials,
and the valuation over 97 is invariant under conjugation. Consequently
a norm before reduction gives even multiplicity at \(r\) after scaling
and reduction. On the metabolizer's character annihilator, every
nontrivial character therefore satisfies
\[
                \sum_j f_j(y_j)=0 \qquad\text{in }\mathbb F_2.
\tag{1}
\]

\paragraph{Averaging on the slice characters.}
Cancel opposite signed copies of the same knot first. Suppose some
copy \(i\) of \(A_7\) or \(B_7\) remains and use its private quadratic.
Let \(C\) be the order-dividing-49 part of the annihilator of the
slice-disk metabolizer. By the checked determinants the 7-primary groups
have exponent at most 49, and orthogonality of primary parts implies
that \(C\) is self-annihilating for the dual linking form. Write
\(R=\mathbb Z/49\); the dual form in character coordinates is diagonal,
with each cyclic coordinate a unit multiple of \(1/49\).
If the projection \(\pi_i(C)\) is proper, it is contained in \(7R\).
Self-annihilation then puts every character supported on coordinate
\(i\) with label in \(7R\) in \(C\). Choose one with defect magnitude
three. For this single nontrivial restriction the connected-sum twisted
nullity is zero: it is zero on the active summand by
\cite[Proposition 2.5]{MillerCG}, zero on each trivial summand, and the necks add no
nullity when only one character is active. Trivial restrictions
contribute zero defect. The slice inequality would bound the absolute
defect by one, a contradiction.

Hence \(\pi_i(C)=R\). Put \(N=\ker(\pi_i|_C)\). Sum (1) modulo two
over the fibers of the two test labels in the table, and compare them.
These fibers have odd size, and neither contains the trivial character.
The contribution of coordinate \(i\) differs by one. For any other
cyclic coordinate \(j\), the labels on a fiber are uniform on a coset of
\(\pi_j(N)\); each label occurs an odd number of times.
If \(\pi_j(N)=R\), its contribution is constant across fibers. If
\(\pi_j(N)=7R\), the coset depends only on the residue of the test
label modulo seven, so the contributions again agree. If
\(\pi_j(N)=0\), then \(y_j=a y_i\) on \(C\) for some \(a\in R\).
For nonunit \(a\), the two test labels give the same \(y_j\).
For unit \(a\) and a different knot species both labels are units
and its private-factor parity is zero. A unit \(a\) for the same
species is impossible: the relation \(y_j-a y_i=0\) puts its
dual linking-form representative in \(C=C^\perp\).
The two diagonal coefficients agree because these copies have the
same sign. The representative's self-pairing is therefore a
unit times \((1+a^2)/49\), which cannot vanish since \(-1\) is
not a square modulo seven. The prime-to-seven summands have constant
trivial labels. Thus only coordinate \(i\) changes parity, contrary to
(1). This excludes every nonzero coefficient of \(A_7\) or \(B_7\);
the existing independence theorems for \(12n_{731}\) and \(\mathcal R\) finishes the proof.
\end{proof}

\begin{proposition}\label{prop:det-one-smooth-residual}
Put \(U=\texttt{19nh\_000056294}\) and \(V=\texttt{19ns\_193}\).
The two classes extend the 150 residual directions in
Theorem~\ref{thm:seven-mixed} to 152 linearly independent smooth
concordance classes. In addition, adjoining \(U,V\) to the \(19A\) jump selection
gives a free abelian direct summand of rank \(5{,}505{,}317\)
in the full smooth concordance group.
\end{proposition}
\begin{proof}
Both are recorded in the D--G data with
\[
 \Delta(t)=t^4-3t^2+1=(t^2+t-1)(t^2-t-1),\qquad \det=1,
 \qquad
 \begin{pmatrix}s_{\mathbb Q}(U)/2&s_{\mathbb Q}(V)/2\\
 \tau(U)&\tau(V)\end{pmatrix}=\begin{pmatrix}1&1\\1&0\end{pmatrix}=A .
\]
The two irreducible quadratic factors are reciprocal up to sign
and have real roots other than \(\pm1\), so neither knot has any
signature jump. Both have trivial branched double-cover homology.
At a trivial character, the double-cover Alexander factor is
\((z^2-3z+1)^2\), obtained by eliminating \(t\) from
\(z=t^2\) and \(\Delta(t)=0\). This is a norm, including in the
residue-field comparison used in the seven-primary argument.

Consider a smoothly slice relation on the 150 residual classes and
\(U,V\). In Theorem~\ref{thm:seven-mixed} the two additional species
have no seven-primary coordinates and their trivial-character
factors have even local multiplicity. Thus its proof eliminates
\(A_7,B_7\) just as before. The eleven-primary proof for
\(12n_{731}\) in Theorem~\ref{thm:rank-through19} is unchanged for
the same reason. In the common-character proof of
Theorem~\ref{thm:rank-g345}, the extra Alexander orders are coprime
to \(\Phi_6\), so set their characters equal to zero as for the
other summands outside that primary sector. Their untwisted roots
and all powers of those roots lie off the unit circle. Thus they
contribute zero to the local-jump equations and the fixed minor
still eliminates the 129 cyclic directions. Finally, their ordinary
orders are coprime to all 18 baseline orders. In the proof of
Theorem~\ref{thm:rank-eighteen} and its rank-thirteen input, this
preserves the primary-projection and divisibility steps; at the
double branched cover they add no character coordinates, and at
every fixed factor in the norm comparisons their trivial-character
factors have even multiplicity. Their trivial signatures and
defects are zero. Thus the 18 baseline coefficients vanish as
before. Applying the additive smooth invariants
\(s_{\mathbb Q}/2\) and \(\tau\) \cite{Rasmussen,OSTauRank} to the remaining relation eliminates
both coefficients by \(\det A=-1\).

For the splitting take \(P=P_{19A}\), the rank-\(5{,}505{,}315\)
jump projection in the smooth category from
Theorem~\ref{thm:all-jump-splitting}. It kills
\([U],[V]\). Let \(E:\mathbb Z^2\to\mathcal C^{\mathrm{sm}}\) send
the two standard basis vectors to these classes and let
\(S=(s_{\mathbb Q}/2,\tau)\).
The integral map
\[
                  P+E A^{-1} S(1-P)
\]
has image in \(\operatorname{im}P+E\mathbb Z^2\) and is the
identity there; the sum is direct since \(PE=0\) and \(SE=A\).
This proves the smooth splitting. No corresponding locally flat
splitting or locally flat order for \(U,V\) is asserted.
\end{proof}

\begin{corollary}\label{cor:larger-seven-splitting}
The full smooth concordance group has a free abelian direct summand of rank
\(5{,}505{,}322\) generated by knots with at most nineteen crossings.
\end{corollary}
\begin{proof}
Take \(P=P_{19A}\), the common jump projection of
Theorem~\ref{thm:all-jump-splitting}, of rank \(5{,}505{,}315\).
Let \(I:\mathbb Z^7\to\mathcal C^{\mathrm{smooth}}\) be the inclusion of
the seven auxiliary smooth generators in Theorem~\ref{thm:DGfour}
and Corollary~\ref{cor:rank19-smooth}. Each is algebraically slice,
so all half-jump coordinates vanish and \(PI=0\).
The seven-coordinate map \(L_7\) of Theorem~\ref{thm:DGfour},
in the original seven generator coordinates, satisfies
\(L_7I=\operatorname{id}_{\mathbb Z^7}\).
Then \(P+I L_7(1-P)\) restricts to the identity on the direct sum
\(\operatorname{im}P\oplus I\mathbb Z^7\) and takes values there.
This is a separate enlargement from Proposition~\ref{prop:det-one-smooth-residual};
the increments are not added.
\end{proof}

\begin{corollary}\label{cor:rank-cumulative-two-more}
In the original nineteen-crossing witness family the smooth
free-rank bound improves from \(84{,}646\) to \(84{,}648\).
This gives a separate certificate, not an increment to the
current bounds in Theorem~\ref{thm:cumulative-through19}.
\end{corollary}
\begin{proof}
For this bound adjoin \([U]+[rU]\) and \([V]+[rV]\), where \(r\)
denotes orientation reversal, to the original smooth rank witness in
the proof of Theorem~\ref{thm:cumulative-through19}. They are in the same
crossing-bounded subgroup and are reversal-even. Neither term
changes any half-jump equation. They also add no coordinate to any
double-cover primary linking form: their determinants are one.
Consequently all centered correction-term equations on the existing
columns, including the profile quotient equations, are unchanged.
These tests leave only the through-ten family, the Conway direction,
and the two additional columns, after eliminating the extra
reversal-odd coefficients through eleven. Indeed for the odd tests
apply \(1-r\) first: the two new columns drop out identically.

Use the fixed-sector part of the through-ten proof
(Theorem~\ref{thm:full-groups-ten}), and the through-nine algebraic
and geometric reductions it uses. The new knots are algebraically
slice: the two distinct rational primary factors of their Alexander
orders are exchanged by reciprocation, so each primary summand is
an invariant half-dimensional isotropic space. For the higher-cover
fixed-sector tests the exact integer resultants
\[
 \left|\operatorname{Res}_t(t^4-3t^2+1,t^q-1)\right|
       = |H_1(\Sigma_q(U))|=|H_1(\Sigma_q(V))|
\]
are prime to each respective character prime. This includes the
five-fold/101 calculation of Collins for the \(9_{33}\) block and
the nine-fold/379 calculation for \(10_{10},10_{164}\).
It does not include the five-fold/11 reversal-odd test for \(9_{32}\):
the resultant there equals \(121\), which is why we used the
reversal-even additions. At a trivial character the Alexander
torsion again has even local valuation at every fixed factor:
raising roots to any cover degree preserves reciprocal pairs,
and conjugate-reciprocal norm factorizations remain norms after
normalizing and reducing them at the auxiliary primes. Thus the
fixed-sector eliminations proceed without changing any of their
remaining columns. Integral torsion can be killed first, as in the
original rational rank proof.

The residual relation consists of a multiple of the Conway knot and
a combination of the two reversal-even additions. Conway has
\(s_{\mathbb Q}=\tau=0\) in the pinned KnotInfo data
\cite{KnotInfoRank}, and reversal does not alter either additive
invariant. The two new columns therefore have matrix \(2A\) under
\(S=(s_{\mathbb Q}/2,\tau)\) and have zero coefficients.
The known infinite smooth order of Conway then eliminates its
coefficient. This proves independence of the enlarged roster.
\end{proof}

The electronic supplement includes the underlying signed surgery data,
the six order-49 tables, and the verification of the extra prime-to-seven row
(\path{DG_Rank62056_Replay.zip}\hyperlink{dg-replay-A1640}{\textsuperscript{\scriptsize\sffamily A1640}}).

\subsection{Integral coordinates for all signature jumps}
The signature half-jump is a classical integral concordance
homomorphism; see, for example, Hedden--Pinz\'on-Caicedo
\cite[Proposition 8]{HeddenPinzonSatelliteRank}, including their
discussion of Litherland's torus-knot results. The use of
simple-root half-jumps to split off integral coordinates also
appears in Yanagida's pretzel-family theorem
\cite[Theorem 4.2(ii)]{YanagidaAntipodal2026}. In that work,
the roots are chosen by explicit pretzel Alexander formulas;
here the finite crossing-cutoff certificates and nested
integer matrices are constructed from the diagram rosters.
Neither the half-jump nor the elementary unimodular-matrix
argument is a claim of priority for this paper. The particular
finite rosters, exact signed evaluations, nonoverlap certificates,
and resulting numerical rank and splitting bounds are the
computational contribution.

There is also a pointwise overlap: the pretzel $P(6,3,3)$
identifies with $12a_{1286}$ and has normalized Alexander
polynomial $(t^2-t+1)(3t^4-4t^3+t^2-4t+3)$.
The trace factor $3x^2-4x-5$ is a selected witness for this
identifier in our frozen comparison rosters
(\path{DG_Rank13_to_19_Replay.zip}\hyperlink{dg-replay-A1629}{\textsuperscript{\scriptsize\sffamily A1629}}).
The pretzel $P(6,3,3,3)$ has Alexander polynomial
$(t^2-t+1)^3(2t^6-3t^3+2)$; its reduced prime alternating
diagram and the unique matching polynomial in the full
15-crossing census identify it up to mirror with $15a_{85074}$.
The latter occurs in the signed witness archive
(\path{DG_Jump_Splittings_Replay.zip}\hyperlink{dg-replay-A1355}{\textsuperscript{\scriptsize\sffamily A1355}}).
The trace factor $2x^3-6x-3$ is already represented there
as a factor block; this does not assert that every root
functional of that block is an existing pivot.
Both $P(12,3,3)$ and $P(6,3,3,3,3)$ give the same selected
trace factor $6x^2-7x-11$, which also occurs in the
18-crossing signed witness archive. The census identifiers
of these last two pretzels have not been established.
All four half-jumps at the respective roots are $-1$
in the checked diagram orientations. These overlaps
do not supply any additional rank increments here.
Yanagida's nonorientable spanning-surface and concordance
crosscap bounds address a different genus from the
four-ball genus used here.
An additional related preprint of Huang
\cite[Theorem 1.1]{HuangAlgebraic2026}
claims independence of the algebraic knots arising
as links of complex plane-curve singularities.
This is a different class from the algebraically
slice knots studied in our primary-module sections.
That claim concerns independence of a geometric
family, not the numerical crossing-cutoff ranks
or ambient integral retractions below. In particular,
write $D_{13}$ for the $(2,13)$-cable of the
trefoil and $C_3$ for its $(2,3)$-cable.
The satellite formula for signature jumps gives
$J(D_{13})=J(C_3)-J(T(2,3))+J(T(2,13))$,
so its ordinary jump vector supplies no additional
direction to the rosters containing those three knots.
The latter relation in jump coordinates is not a
concordance relation. Nor does the claimed theorem
apply to the mixed relation containing $C_3$.
We do not invoke its theorem.

\begin{theorem}[Crossing-bounded signature image]\label{thm:all-jump-splitting}
Use the rosters through \(19A\) defined just before Theorem~\ref{thm:cumulative-through19}.
Let \(J\) be the raw vector of upper-semicircle signature half-jumps.
On each listed roster \(B_b\) the image \(J(B_b)\) has rank \(h\). A nested
selection of \(h\) individual knots generates a free summand in
either full concordance group. The matrix of raw jumps on the entire
roster has nonzero Smith factors \(1\) repeated \(s\) times and
\(2\) repeated \(h-s\) times.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}crrrrr@{}}\toprule
Roster & Columns & Root rows & \(s\) & \(h-s\) & \(h\)\\\midrule
12 & 2,977 & 1,707 & 1,023 & 40 & 1,063\\
13 & 12,965 & 6,155 & 3,485 & 170 & 3,655\\
14 & 59,937 & 23,343 & 13,015 & 799 & 13,814\\
15 & 313,230 & 98,105 & 52,234 & 3,736 & 55,970\\
16 & 1,701,935 & 433,334 & 224,752 & 18,422 & 243,174\\
17 & 9,755,328 & 2,077,330 & 1,031,836 & 94,710 & 1,126,546\\
18 & 58,021,794 & 10,313,841 & 4,951,134 & 506,615 & 5,457,749\\
19R & 58,043,725 & 10,336,905 & 4,958,869 & 507,180 & 5,466,049\\
19A & 58,082,991 & 10,462,117 & 4,998,135 & 507,180 & 5,505,315\\
\bottomrule
\end{tabular}
\end{center}
The root rows count all distinct interior trace roots of all
represented factors. In addition, the locally flat free-rank bound
is \(h+191\) using Theorem~\ref{thm:rank-twelve}. Smooth detectors
increase the common splitting bound by one at cutoffs twelve to
fifteen, by three at sixteen and seventeen, by four at eighteen
and by seven for both nineteen-crossing rosters.

For a free subgroup contained in \(B_b\), the largest rank admitting
an ambient retraction through \(J(\mathcal C)\) is \(h\). If its
coefficient map must extend integrally to the unrestricted lattice
of raw coordinates, the largest rank is \(s\). These optima concern
the stated rosters and these two classes of maps. Neither determines
the unrestricted concordance rank or the maximum ambient summand
rank. In particular the jump rank of the full nineteen-crossing
subgroup is left open.
\end{theorem}

\begin{proof}
\emph{Integral divided differences.}
Use \(\mathcal C\) for either ambient group. Write
\(\Delta_K(t)=F_K(t+t^{-1})\) in symmetric normalization with \(F_K(2)=1\).
For each primitive irreducible \(f\in\mathbb Z[y]\) with positive
leading coefficient and at least one root in \((-2,2)\), index its
interior roots by increasing \(y\), starting at zero.
At the upper lift of \(y_j=2\cos\theta_j\), define \(J_{f,j}\) to be
half the right limit minus half the left limit of the signature
in the increasing angle variable. The signature is even off the roots.
Direct sums give additivity. Both limits vanish on locally flat slice
knots by the signature bound on a dense set of nonsingular parameters
and local constancy there \cite[Theorem~2.12]{ConwayLTS}.
Hence \(J\) is an integral homomorphism of finite support on each input.

For a Seifert matrix \(V\) use
\(H=(1-\omega)(V-\omega^{-1}V^T)\), \(\omega=e^{i\theta}\).
By separability and \(dy/d\theta\ne0\), \(\det H\) has order
\(e=\operatorname{ord}_f F_K\) at this point, allowing \(e=0\).
Its sign ratio equals \((-1)^e\) and also \((-1)^{-J_{f,j}}\)
by negative inertia. Only the kernel can change inertia, and each
kernel column in an adapted basis contributes a vanishing factor
to the determinant. Consequently
\[
 J_{f,j}\equiv e\pmod 2,\qquad |J_{f,j}|\le e
 \qquad\text{for every knot.}
\]
See also \cite[Theorem~1]{LivingstonJumpParity}. Absence gives zero,
and multiplicity one gives a unit. An even order can still give
a nonzero jump, for example on two copies of a trefoil.

The image lies in the sum of parity lattices
\(\Lambda_f=\{v\in\mathbb Z^{\ell_f}:v_j\equiv v_0\bmod 2\}\),
where \(\ell_f\) counts the interior roots. The map
\[
 D(v)_0=v_0,\qquad D(v)_j=(v_j-v_0)/2\quad (j>0)
\]
identifies each \(\Lambda_f\) with \(\mathbb Z^{\ell_f}\), with inverse
\(v_j=w_0+2w_j\) for \(j>0\) and \(v_0=w_0\).
In particular \(DJ\) is defined integrally on all of \(\mathcal C\),
even for knots outside the tables. The vector \((1,0)\) explains
why division cannot be applied to arbitrary raw arrays.

\emph{Finite certificates through \(19R\).}
Through twelve use the Seifert matrices of Theorem~\ref{thm:rank-twelve}.
For thirteen through sixteen use the archived planar diagrams.
Above sixteen use the Dartmouth DT words and the additional
nonhyperbolic diagrams \cite{Burton,MaguireRankData}. For \(19R\) use
Schubert pairs as in Proposition~\ref{prop:rational-through19}.
The replay checks integer Fox polynomials, factors in the trace
variable, and the full list of interior roots. Individual isolating
intervals have exact sign changes, with the totals checked by Sturm
counts. For each open gap the signed calculation uses the reduced
region form with two adjacent faces deleted
\cite[Theorem~4.1]{LiuRank}, \cite[\S3]{CFRank}.
Subtract the writhe from its signature and divide by four to get
the half-signature. Certified elimination reverts to exact congruence
at any inconclusive pivot. An independent check uses Hermitian
elimination at low crossings, all intervening signed streams and
even continued-fraction plumbings for the rational extension
\cite[\S2]{DGJumpCurtis}. An overall change of column sign
corresponds to taking a mirror and is made consistently.

Let \(E_b\) send the standard basis to the chosen knot classes,
\(V_b=DJ E_b\), and let \(R_b\) select the certified rows in their
recorded order. Set \(D_b=R_bDJ\) and \(A_b=R_bV_b\).
The certificate is checked by solving for an integer matrix \(X_b\)
and multiplying every column to verify \(A_bX_b=I_h\) exactly.
Unit equations with just one unknown are eliminated first.
At \(18\) and \(19R\) the remaining systems have sizes \(1{,}532\)
and \(1{,}536\). This test allows zeros on the original diagonal.
As \(A_b\) is square, it proves unimodularity and \(X_b=A_b^{-1}\).

Put selected rows first, so \(V_bX_b=\binom{I_h}{T_b}\).
For each new full column \(\binom{u}{v}\), the test is \(v-T_bu=0\)
in all omitted coordinates. It passes on every input, including the
\(52{,}564{,}045\) unselected columns through eighteen and the
\(13{,}631\) unselected additional Schubert columns. Each selected
column is also compared with its source. Earlier selections persist
as prefixes, so earlier columns remain spanned. Thus \(X_bu\) gives
integral coefficients for the entire column. In particular the
\(8{,}300\) new Schubert images are a basis modulo the full
through-eighteen jump image. Of their selected rows, \(563\) belong
to factors already present at eighteen.

\emph{The exceptional pair.}
Positions \(8{,}266{,}576\) and \(8{,}266{,}577\) in the nonalternating
eighteen-crossing hyperbolic list are one-based. Both give the same
jump column, up to the recorded mirror convention, on
\[
 f(y)=y^6-5y^5+4y^4+10y^3-12y^2-y+1.
\]
Their five raw entries are \((1,-1,-1,1,-1)\), with all others zero.
In the preliminary elimination each leaves
\(-e_H-e_{d_4}+2e_{d_3}\), where \(H\) is the jump at \(y=1\)
and \(d_j=(J_{f,j}-J_{f,0})/2\). The \(H\) term is cleared using
\(10_{103}\) with the appropriate sign. Choosing the unused \(d_4\)
instead of \(d_3\) exposes a unit. The first position inserts a
single generator, number \(3{,}826{,}022\), preserving all
\(5{,}457{,}748\) earlier choices. The second adds none.
Coincident jump vectors imply no equality of concordance classes.

\emph{The alternating extension.}
The first \(2^{21}\) bytes of the Dartmouth nineteen-crossing
alternating hyperbolic archive yield \(100{,}641\) complete records
\cite{MaguireRankData}. Use just the \(39{,}266\) DT words specified
by the ordered pivot list in the original 2 MiB sample archive. The initial
selection used parity and the lexicographically largest eligible
odd-multiplicity factor, with constant-first coefficients padded
to length ten. For an integral conclusion we check the
full factorization, including all even multiplicities. The replay
compares each normalized polynomial with a direct Fox determinant
and with the polynomial computed by Regina, checks the product,
certifies irreducibility by integer interpolation and counts roots
by Sturm's theorem. Each chosen factor has an interior root, occurs
once on its column and is absent on every other selected column
of this block. It occurs nowhere in either complete active-factor
dictionary for \(19R\). The \(39{,}266\) new factors contribute
\(125{,}212\) new root rows. Take the least interior trace root of
each new factor. On the new knots the resulting raw evaluation
matrix \(U\) is diagonal with \(28{,}847\) entries \(+1\) and
\(10{,}419\) entries \(-1\) for the archived diagram signs.
The signs are checked at \(128{,}842\) probes. Only their absolute
values are needed for the splitting.

Append these base coordinates and the selected knots. For \(A=A_{19R}\)
and the old selected evaluations \(W\) on the added knots we have
\[
 A_{19A}=\begin{pmatrix}A&W\\0&U\end{pmatrix},
 \qquad
 X_{19A}=\begin{pmatrix}A^{-1}&-A^{-1}WU^{-1}\\0&U^{-1}\end{pmatrix}.
\]
For selected input coordinates \((u,v)\), first solve \(z=U^{-1}v\)
on the new rows. The old coefficients are \(A^{-1}(u-Wz)\). The
replay checks this subtraction on a mixed vector involving all
new columns.
Every added column is selected. Hence the spanning test extends
without any assertion about the other alternating diagrams.
In particular \(J(B_{19R})\) is strictly smaller than the
nineteen-crossing jump image.

\emph{Ambient retractions and optimality.}
For each of the nine rows define
\[
 L_b=X_bD_b,\qquad P_b=E_bL_b .
\]
Then \(L_bE_b=I_h\). Thus \(P_b\) is an integral projection on the
full group and restricts to every subgroup containing the selected
knots. The two category projections commute with forgetting
smoothness. For earlier and later rosters \(a\le b\), inclusion of
the chosen generators gives \(P_bP_a=P_a\). The evaluation rows
are nested in the common normalized coordinates, so
\(D_b(1-P_b)=0\) implies \(D_a(1-P_b)=0\), giving \(P_aP_b=P_a\).
Spanning gives \(J(P_bx)=J(x)\) for \(x\in B_b\). Consequently
\(J|_{\operatorname{im}P_b}\) identifies this summand with \(J(B_b)\).
Any retraction through \(J(\mathcal C)\) fixing a free subgroup of
\(B_b\) forces \(J\) to be injective on that subgroup. This proves
the first maximum.

\emph{Smith form and the second maximum.}
Use every represented interior root as a raw row, even if its
evaluation is identically zero. In the \(DJ\) matrix, the selected
minor and integral spanning show that the nonzero Smith factors
are all \(1\). For the raw matrix, the row check finds exactly one
selected base \(J_{f,0}\) for each represented factor, hence \(s\)
bases. First clear all unselected columns using the integral spanning
coefficients and multiply the remaining columns by \(X_b\).
Subtract each base row from every other raw row in its block.
With matching permutations, the selected rows now give
\[
              \operatorname{diag}(I_s,2I_{h-s}).
\]
Every other row is even and clears integrally against these rows.
Division by two has not been used as a Smith operation. Thus for the raw column
lattice \(M\) in the unrestricted lattice \(L\),
\[
       \bigl((M\otimes\mathbb Q)\cap L\bigr)/M
       \cong(\mathbb Z/2)^{h-s}.
\]

An integral postmap on the unrestricted raw lattice giving coefficients
for a split rank-\(k\) subgroup of \(B_b\) would factor \(I_k\) through
the raw roster matrix over \(\mathbb Z\), by expressing its generators
in the roster. Reduction modulo two gives \(k\le s\). The base rows
on the matching columns of \(E_bX_b\) give \(I_s\), attaining the
bound. The replay also constructs such a family of \(s\) individual
knots. Through \(19R\), each successive column has a single unused
interior-root factor, of multiplicity one, and its pivot is absent
on all previous columns. Append the new simple diagonal block for
\(19A\). No Smith calculation here describes a
presentation of \(B_b\).

\emph{Consequences using earlier inputs.}
By Theorem~\ref{thm:rank-twelve}, the rational jump kernel through
twelve has dimension at least \(1{,}254-1{,}063=191\) in the locally
flat category. It persists by inclusion. This gives \(h+191\), with
no splitting assumption on those \(191\) dimensions.

For the smooth column let \(I\) include additional jump-zero knots
and let \(T\) be an integral left inverse on the ambient group. Then
\(P_bI=0\) and
\[
                   P_b+IT(1-P_b)
\]
projects onto \(\operatorname{im}P_b\oplus\operatorname{im}I\).
At cutoffs twelve to fifteen use \(K=11n_{12}\) with \(\tau(K)=1\)
in the fixed KnotInfo release \cite{KnotInfoRank,OSTauRank}.
Its trace polynomial \(y^2-3y+3\) has no real zero. At sixteen and
seventeen take \(R_1=\texttt{16n800378}\), the twice-twisted positive
Whitehead double \(W'\) of the right-handed trefoil, and \(K\).
On this ordered triple, \((s_{\mathbb F_2}/2,s_{\mathbb Q}/2,\tau)^T\)
is upper unitriangular by Corollary~\ref{cor:rank19-smooth}
and \cite[Theorem~1.1 and Figure~1]{HeddenOrdingRank}.
Here \(W'\) has Alexander polynomial \(2t^2-5t+2\) up to units,
so has zero jumps. Its genus-one surface and nonconstant polynomial
give genus one and hence primeness. The diagram has twelve parallel
crossings, two clasp crossings and a full twist, hence at most sixteen.
For this triple, \(T=(FI)^{-1}F\) with \(F\) the indicated
three-component evaluation.
At eighteen take the first four and at nineteen all seven columns of
\((R_1,R_3,R_2,R_{24},R_{44},R_{128},R_{141})\), with the matching
output coordinates of the original-basis left inverse in
Theorem~\ref{thm:DGfour}. All seven are algebraically slice.
Nesting above is claimed for the common jump projections.

\end{proof}

\noindent\textbf{A check using just the earlier minors.}
In the signed audit through eighteen, each of the \(556{,}025\) and
\(2{,}911{,}695\) pivot factors has multiplicity one on its own column.
There are no incidences of a larger selected factor on that column.
The new rows vanish on every through-sixteen column. Consequently
each minor separately extends the signed through-sixteen summand to
rank \(799{,}199\) or \(3{,}154{,}869\). These are weaker certificates
for the same cutoffs. The larger table uses additional columns and
reselects its coordinates.

\paragraph{Reproduction and scope.}
The electronic supplement \path{DG_Concordance_Census_v5_41_Replay.zip}\hyperlink{dg-replay-A1231}{\textsuperscript{\scriptsize\sffamily A1231}}
contains the jump study and independent check inside
\path{DG_Jump_Referee_Audit.zip}\hyperlink{dg-replay-A1354}{\textsuperscript{\scriptsize\sffamily A1354}}, the alternating selection in
\path{DG_Rank19_Alternating_Pilot_Replay.zip}\hyperlink{dg-replay-A1634}{\textsuperscript{\scriptsize\sffamily A1634}}, and a new verification
of its multiplicities, support exclusions and signed columns.
The small mode checks the selected matrices and the alternating
extension. The full mode additionally tests spanning on the complete
through-eighteen input, obtaining the two large public nonalternating
archives by hash if absent. The jump computation uses no correction
terms. The earlier verifier through \(19R\) shares the diagram
tabulations and does not reprove the extra smooth detectors or
the \(191\) inherited rational directions.

\subsection{Signed correction-term profiles at higher crossings}
\label{subsec:signed-profiles-higher}
\begin{proposition}\label{prop:rank-high-smooth}
The following are lower bounds for the smooth free ranks:
\[
\begin{array}{c|rrrrrr}
c&13&14&15&16&17&18\\\hline
r_{\rm sm}(c)\ge&
7{,}355&28{,}337&114{,}113&488{,}000&1{,}872{,}636&9{,}125{,}639 .
\end{array}
\]
\end{proposition}
\begin{proof}
We use the projection and joint-cancellation argument of
Theorem~\ref{thm:dgps-ranks}. Use Seifert inertia and the Kashaev
region matrix formula~\cite{LiuRank} to check the signed jumps.
The latter uses signed diagrams, not just the ordinary signature:
a nonzero jump vector with zero sum still needs its sign checked.
Alternating correction-term profiles come from definite Goeritz
forms and are checked on both shadings where indicated in the
replay. For nonalternating diagrams only use a full-group mean
when the double cover is certified to be a rational \(L\)-space
by a resolution tree or the reduced mod-two Khovanov rank test.
For such a cover, the Casson--Walker/Jones and spin correction-term
formulas give the spin-centered mean
\[
 \mu(K)=\frac{V'_K(-1)}{6V_K(-1)}
\]
in the conventions of the archived diagrams
\cite{LRSRankMeans,GreeneWatsonRank,LiscaOwensRankMeans}.
Substitute it for the order-\(p\) mean only when the determinant
is the prime \(p\). A finite search without a resolution tree
does not show the cover is not an \(L\)-space.

At thirteen through sixteen, apply the signed jump equations,
then successive joint prime-profile equations on the restricted
remaining domains. Each credited row has a vector annihilating all
earlier rows and masks and pairing nontrivially with the row.
A mask merely restricts a domain and never earns credit.
The finite counts are
\[
\begin{array}{c|rrrr}
c&13&14&15&16\\\hline
\text{jumps}&3{,}655&13{,}814&55{,}970&243{,}174\\
|P|=1&1{,}657&6{,}424&19{,}353&72{,}249\\
|P|=2&1{,}556&6{,}459&28{,}980&124{,}178\\
|P|=3&394&1{,}547&9{,}630&46{,}849\\
|P|=4&0&0&87&1{,}457\\
\text{credited}&7{,}262&28{,}244&114{,}020&487{,}907
\end{array}
\]
Restricting the entire stack, including deletions, to the old
fixed-sector span and Conway costs 195 dimensions at each
cutoff. The inherited allowance is 288 as above, so the net
addition is 93. The previously computed higher-cutoff bounds
are not added to these counts.

For seventeen and eighteen use the signed DT records of the
Dartmouth census~\cite{MaguireRankData}. The additional alternating
profiles use a Goeritz path enumeration with a checked cyclic
generator and prime exponents at most two; the nonalternating
means use the prime determinant rule above. In a proposed relation
first remove the reversal-odd directions by topological projection.
Work in descending order of the determinant radical \(m\) of the
remaining new terms, where \(m>1661\). A partner on the joint support
must have radical divisible by \(m\), so for a new term it has
radical \(m\). The old nonalternating radicals are bounded by
1661. Old alternating radicals are at most 3581; as det is odd,
a multiple of \(m\) among them must equal \(m\). The old such
terms have fully marked square-free profiles. At prime \(m\)
every supported determinant is \(m\) (the maximum new determinant
is 11,045), so the new absolute means separate first. On the
remaining support equal exponent tuples force equal determinants.
A selected full profile has no opposing partner on another
admitted column; the canonical signed codes group equal or
opposing profiles, and a collision only pools valid equations
or discards a row. This eliminates the new terms, including
repeated copies. Twelve through sixteen data are not counted a
second time.

Finally remove all irreducible trace factors occurring on the
protected old span and the chosen profiles and means. Choose
for each remaining polynomial its largest available factor of
odd multiplicity with a certified interior root, and use one
column per factor. The resulting half-jump minor is triangular
modulo two with diagonal one. The new rows vanish \emph{integrally}
on the protected span by absence of their factors. The minor
therefore eliminates these columns before the previous argument
is used. The disjoint additions at the two cutoffs are
\[
\begin{array}{c|rr}
 &17&18\\\hline
\text{alternating profiles}&828{,}597&5{,}724{,}585\\
\text{prime means}&14&1{,}359\\
\text{half-jump minor}&556{,}025&2{,}911{,}695
\end{array}
\]
Add the columns separately to 488,000. Beyond sixteen the bound
without the inherited 93 dimensions is 1,872,543 and 9,125,546.
A rational minor is not asserted to be unimodular.
\end{proof}

\paragraph{Signed audit and non-detections.}
The signed audit covers 1,641,998 fifteen- and sixteen-crossing
diagrams and rejects deliberate sign and mask corruptions.
At fifteen and sixteen, 5,754 of 58,704 and 10,675 of 336,913
nonalternating prime-determinant candidates, respectively, yield
certified means. At seventeen and eighteen the 56,319,743
hyperbolic DT rows are input coverage, not an exact rank census:
20,386 alternating rows at the new cutoffs lack a certified
generating axis, 4,110 give a zero difference or ambiguous
opposition, and the nonalternating resolution-tree searches are
capped. Of the 14 new means counted at seventeen, only five
are retained independently in the eighteen schedule. The original
quick replay needed an explicit shared-library build; the audited
packet records the corrected command. Unfinished tests are not
negative concordance results. The companion computations
\path{DG_Signed_Audit_16_Replay.zip}\hyperlink{dg-replay-A1776}{\textsuperscript{\scriptsize\sffamily A1776}} and
\path{DG_Signed_Audit_18_Replay.zip}\hyperlink{dg-replay-A1777}{\textsuperscript{\scriptsize\sffamily A1777}} contain proof notes, data and
explicit schedules.

\paragraph{Six individual witnesses.}
For the archived orientations, \(15a_{18559}\) and \(16a_{273400}\)
have zero jumps; their four-prime mixed differences at the marked
unit are \(-2\) and \(-8\), on prime sets \(\{3,5,7,13\}\)
and \(\{3,5,7,29\}\). The alternating/nonalternating pairs
\((15a_{40939},\allowbreak 15n_{151524})\) and
\((16a_{264264},\allowbreak 16n_{932411})\) have opposite signed jump vectors
and the respective mean pairs
\[
(-420/971,484/971),\qquad (-1368/1637,1536/1637).
\]
In a relation on these six, the first two joint supports have
one species each. Copies of a single species enter with the same
sign, and a same-species cancellation on either support would require
a square root of \(-1\) modulo 3, by the linking-form part of the
joint-cancellation test. Thus both coefficients vanish. The last
two pairs have distinct nonzero absolute means on their respective
prime supports, ruling out their coefficients by the prime-mean test.
The two pair sums in the jump kernel have mean \(64/971\)
and \(168/1637\). These six witnesses are already included in
the rank count.

\subsection{A nineteen-crossing alternating sample}
\begin{proposition}\label{prop:rank-19-alternating}
Through nineteen crossings the free ranks are at least
\(5{,}505{,}506\) topologically and \(9{,}173{,}205\) smoothly.
More generally, for either category with the stated prime tabulations,
\[
 r_\epsilon(19)\ge r_\epsilon(18)+47{,}566,\qquad
 d_\epsilon(19)\ge d_\epsilon(18)+47{,}566.
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:all-jump-splitting}, the first \(8{,}300\)
additional images form a basis of \(J(B_{19R})/J(B_{18})\). Thus
at this stage we have the lower bounds \(5{,}457{,}940+8{,}300\)
and \(9{,}125{,}639+8{,}300\) using the through-eighteen results.
The alternating selection adds a basis of \(39{,}266\) images
modulo \(J(B_{19R})\). Applying the two quotient maps successively
to a putative relation shows independence modulo the entire
through-eighteen group. This proves the free-rank inequality.

For the summand inequality, let \(N\) consist of the last \(47{,}566\)
coordinates of \(L_{19A}\) and let \(E'\) include the corresponding
new generators. Then \(NE'=I\) and \(N(B_{18})=0\). Indeed every
jump vector from \(B_{18}\) lies in the span of the first
\(5{,}457{,}749\) selected images, so uniqueness forces its new
coefficients to vanish. Set \(R=E'N\). If \(Q\) is any ambient
projection onto a free summand contained in \(B_{18}\), then
\(RQ=0\) and
\[
                   R+Q(1-R)
\]
fixes both images and takes values in their direct sum. This
extends an arbitrary earlier summand, including one detected by
other invariants. The same proof works between any two full
tabulated cutoffs in the jump table, with their difference in \(h\).
\end{proof}

\subsection{Integral splittings from the larger nineteen-crossing alternating sample}
\begin{proposition}\label{prop:rank-19-large-alternating}
Using the \(19P\) and \(19F\) rosters defined above, the rank \(q\)
of the jump image and the nonzero Smith factors are as follows.
Exponents record multiplicities.
\begin{center}\normalfont\small
\begin{tabular}{@{}crll@{}}\toprule
Roster & \(q\) & Divided jumps \(DJ\) & Raw half-jumps \(J\)\\\midrule
\(19P\) & 6,005,099 & \(1^{6{,}005{,}099}\) & \(1^{5{,}497{,}919},\,2^{507{,}180}\)\\
\(19F\) & 6,055,623 & \(1^{6{,}055{,}621},\,2^2\) &
 \(1^{5{,}497{,}928},\,2^{557{,}693},\,4^2\)\\\bottomrule
\end{tabular}
\end{center}
The number \(h\) of divided unit factors is attained by a free
summand of the ambient concordance group on individual knots from
the roster in either category. It is the maximum on that roster
among retractions factoring through the actual ambient jump image.
If a coefficient map must extend to the unrestricted raw lattice,
the maximum is the number of raw unit factors. For \(19F\) there is
also a free summand of rank \(q=h+2\) internal to the roster subgroup.
The ambient and free-rank lower bounds for crossing cutoff nineteen
are recorded in Theorem~\ref{thm:cumulative-through19}.
\end{proposition}
\begin{proof}
Use the \(2^{25}\)-byte prefix of the Dartmouth alternating archive
\cite{MaguireRankData}. The \(1{,}667{,}640\) complete records have
\(979{,}355\) distinct normalized Alexander polynomials. The pinned
\(19P\) selection keeps one column per new pivot: for each trace
polynomial use the largest eligible odd-multiplicity factor, in the
padded constant-first coefficient order, whose root is detected on the
original \(1/32\) mesh, excluding all factors in the \(19R\)
inventories. The replay verifies the pinned selector and checks the
full Alexander polynomials by a second Fox determinant computation.

In the \(539{,}050\) selected columns each pivot has multiplicity
one in its own column, zero in all other selected columns, and zero
on \(19R\). By the simple-root bound and parity argument in
Theorem~\ref{thm:all-jump-splitting}, evaluation at one root per
pivot is therefore diagonal with units, not merely invertible
modulo two. The \(39{,}266\) earlier alternating witnesses and their
signed columns are included in this selection. On adjoining these
columns to the \(19R\) basis, the selected matrix is
\[
 A_P=\begin{pmatrix}A_R&W\\0&S\end{pmatrix},\qquad
 A_P^{-1}=\begin{pmatrix}A_R^{-1}&-A_R^{-1}WS\\0&S\end{pmatrix},
\]
where \(S\) is the signed diagonal and \(W\) records evaluation on old
rows. This proves the integral left inverse without assuming that
the new columns have zero old coordinates.

For \(19F\), exact Sturm counts add nine base rows missed by the mesh.
Reduction in the divided coordinates then retains another \(50{,}513\)
unit pivots, for \(589{,}572\) new selected columns over \(19R\) in
total. Let \(E_b\) include the chosen knots for \(b=P,F\), \(R_b\)
select the rows, and \(X_b\) be the integral inverse of \(R_bDJ E_b\).
The matrix replay checks the inverse against the original selected
columns. Write \(DJ E_bX_b=\binom{I}{T_b}\) with the selected rows
first. Set
\[
 L_b=X_bR_bDJ,\qquad P_b=E_bL_b,\qquad
 \rho_b(u,v)=v-T_bu .
\]
Thus \(L_bE_b=I\) and \(P_b\) is an ambient retraction.
The signed computations use the reduced region-form calculation
\cite[Theorem~4.1]{LiuRank}, \cite[\S3]{CFRank}, with exact sign checks,
and independent Seifert-matrix checks at the exceptional records and
selected controls. The earlier \(19R\) spanning calculation is inherited
from Theorem~\ref{thm:all-jump-splitting}.

For \(19P\) all residuals vanish. For \(19F\) the only nonzero
residuals are \(2e_i\) at records \(59{,}645\) and \(59{,}646\),
and \(2e_j\) at record \(92{,}438\), numbered from one in the full
prefix. Here \(i,j\) are distinct nonbase rows (row \(3\) in
their respective blocks, numbered from zero). Column elimination
and subtraction of the selected-row contributions give \(h\) units
and, for \(19F\), two factors equal to \(2\). For the raw matrix,
subtract the base row within each block before clearing the tail.
All base rows are selected, so the selected entries become \(1\)
on the bases and \(2\) elsewhere; the residual entries are now
\(4e_i,4e_j\). This proves both Smith forms by integer operations.

Livingston's realization theorem \cite[Theorem~1]{LivingstonJumpParity}
makes the finite divided lattice of the represented blocks the full
restricted ambient jump image: prescribe the raw inverse of the
divided array, integrate its half-jumps from zero near \(1\), and
reflect across the real axis. The parity within each conjugacy block
is exactly the required condition. The realization has no crossing
bound. A left inverse through this lattice, expressed on roster
columns and reduced modulo two, can have rank at most \(h\);
\(L_b\) attains it. The raw version is identical, and the base rows
attain the number of raw unit factors. On \(B_{19F}\) itself one may
add to \(P_F\) the two residual coordinates divided by two, with
values in the classes \((1-P_F)[K_i]\) and \((1-P_F)[K_j]\) of the
first and third exceptional records. This gives an internal
retraction of rank \(h+2\); division by two on these coordinates
does not extend to the ambient jump image.

Finally, \(J(B_{19R})\) is contained in both enlarged images,
so \(q-5{,}466{,}049\) additional jump directions are independent
of the earlier free-rank witnesses modulo their span. Adding this
number to the \(19R\) rank bounds gives the free-rank columns.
The seven earlier smooth generators have zero jumps, with ambient
left inverse as in Theorem~\ref{thm:all-jump-splitting}. If \(I\)
is their inclusion and \(T\) that inverse, \(P_b+IT(1-P_b)\)
gives the indicated smooth splitting.
\end{proof}

The archive \path{DG_Jump_32MiB_Replay.zip}\hyperlink{dg-replay-A1353}{\textsuperscript{\scriptsize\sffamily A1353}} contains the pinned
compressed input, archive indices, signed columns, exact certificates,
the retraction program, and the complete calculation for this
extension. Run \texttt{bash replay.sh matrix NEW\_DIR} to check the
compact matrices or use \texttt{full} in place of \texttt{matrix}
to regenerate the new sample from the compressed input. The older
mesh-only certificate remains in
\path{DG_Rank19_Alternating_32MiB_Verified_Replay.zip}\hyperlink{dg-replay-A1633}{\textsuperscript{\scriptsize\sffamily A1633}}.
These are certificates on specified rosters, not upper bounds
on retractions using other concordance invariants.

\subsection{Incremental rank certificates beyond the 32 MiB roster}
\label{subsec:rank-extended-ledger}
The row \(19+\) in Theorem~\ref{thm:cumulative-through19} uses the
successive blocks below, starting from \(19F\). The ordinary rank
increases and the ambient splitting increases are the same in these
blocks, but the initial bounds are different. In particular, the two
nonunit jump directions in Proposition~\ref{prop:rank-19-large-alternating}
are not counted as ambient summands. The notation A/N in this table
denotes an alternating/nonalternating compressed catalog prefix in
MiB, not a crossing cutoff. The 224 MiB alternating prefix used for
some upper-bound checks is not an additional lower-bound block.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Prefix used for the lower bound & New A & New N & Total gain over \(19F\)\\\midrule
64 A                         & 445,897 & 0 & 445,897\\
96 A                         & 409,612 & 0 & 855,509\\
128 A                        & 381,297 & 0 & 1,236,806\\
160 A                        & 369,876 & 0 & 1,606,682\\
192 A / 8 N                  & 359,115 & 51,708 & 2,017,505\\
256 A / 16 N                 & 692,247 & 40,926 & 2,750,678\\
272 A / 32 N                 & 171,900 & 69,424 & 2,992,002\\
288 A / 32 N                 & 168,966 & 0 & 3,160,968\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Lower bounds and integral retractions.}
Each block uses complete records in a new suffix of the exact-19
Dartmouth DT catalog~\cite{MaguireRankData}. Normalize the Alexander
polynomials, pass to the trace variable \(x=t+t^{-1}\), and factor
over \(\mathbb Q\), using primitive integer representatives.
We compare exact deleted Fox determinants, with an independent
interpolation check for the new suffixes where documented in the
replay ledger. In the modular implementation each row of the linear
Fox minor is the sum of a constant incidence row and \(t\) times an
incidence row. In the coefficient expansion every resulting reduced
incidence determinant is \(0\) or \(\pm1\), so the coefficient of
\(t^j\) has absolute value at most \(\binom{18}{j}\).
This is below half the interpolation modulus \(524287\), and hence
the centered residue determines the integer coefficient uniquely.
The replay checks the PD marking against the DT word and records
the complete normalized factorizations on the selected knots.

The selected factor in each column occurs with multiplicity one
and has a certified real root in \((-2,2)\). Fix one such root per
factor (for example the least interior root) and take its lift to
the upper unit semicircle. The integral Levine--Tristram half-jump
there vanishes off the factor support and has absolute value one on
the designated column, by the simple-root argument above. No new
pivot factor occurs on the protected earlier jump witnesses; the
additional smooth-only directions used in the splitting have zero
jumps. The support exclusions also protect the inherited ordinary
rank witnesses. Within a new block, choose the largest eligible
factor in the fixed coefficient order. Then the jump evaluation at
every larger selected factor is zero on that column. Thus the new
rows annihilate the previous ordinary witnesses, and the new
evaluation matrix is triangular with diagonal entries \(\pm1\).
The corresponding rational independence adds the indicated count
in each category.

For the splitting, let \(P\colon \mathcal C^\epsilon\to H\) be the
previous integral retraction, let \(W\colon\mathbb Z^m\to
\mathcal C^\epsilon\) send the basis vectors to the new knots, and
let \(J\) collect the new half-jumps. The matrix \(U=JW\) is integral
and unit triangular up to the diagonal signs, and \(J(H)=0\).
The map
\[
 x\longmapsto P\bigl(x-WU^{-1}J(x)\bigr)+WU^{-1}J(x)
\]
is an integral retraction onto \(H\oplus W(\mathbb Z^m)\): it fixes
both subgroups, and their intersection is zero by applying \(J\).
All the generators lie in the crossing-bounded subgroup, so the
retraction also restricts to it. This does not require the new columns
to vanish on the \emph{old} jump coordinates. The final 272-to-288 MiB
suffix contains \(797{,}705\) complete records and \(468{,}092\)
distinct normalized Alexander polynomials; it supplies the last
\(168{,}966\) unit directions.

\paragraph{Upper-bound refinements.}
Use the two oriented slots per prime species and replace the
two-bridge slots by the exact rational rank from
Proposition~\ref{prop:rational-through19}, or its image in topological
concordance. Published slice flags remove zero classes and a
published ribbon edge identifies the spans of the two orientations
of its endpoints. In each connected component of the relation graph,
a zero member removes the entire component, and a member of smaller
crossing number absorbs the higher ones. If a component has no
such representative, retain a representative at the first charged
layer. This uses the undirected graph only to encode concordance
relations; it does not transport a directional ribbon-disk property.
Four additional relations in the proof of \cite[Theorem~6.6]{DG}
remove eight slots at crossing eighteen: their classes agree up to
orientation and sign with classes from the lower cutoff. They are
not charged again as graph, two-bridge, or zero-class deductions.

We bound the possible overlap of rational and zero species by
grouping the alternating zero rows and the eligible Schubert rows
by exact normalized Alexander polynomial. If the two counts for
polynomial \(f\) are \(A_f,B_f\), the overlap is at most
\(\sum_f\min(A_f,B_f)\). For the topological zero rows one may
restrict the Schubert candidates by Fox--Milnor; for the smooth
zero rows one may use the smooth rational slice list. Polynomial
coincidence gives only this overlap bound, not a knot identification.
For cutoffs thirteen through sixteen we also account for the
maximum possible overlap with the published HTW symmetry totals
\cite{HTWTables}. In an exact layer, let \(W_1,W_2\) count the gross
one-slot and two-slot symmetry savings. The \(b\) two-bridge species,
of which \(a\) are amphicheiral, consume \(b+a\) of this saving.
If \(z+g\) nonrational species have already been removed by zero
flags and graph relations, they consume at most
\(z+g+\min\{z+g,W_2-a\}\) more. Only the nonnegative remainder is
deducted.

At seventeen through nineteen the additional savings instead use
explicit symmetries of marked planar diagrams. A symmetry identifying
the two oriented classes up to sign saves one slot; an identification
with the inverse class makes the class torsion and saves both.
For each exact layer we use distinct polynomial tags and exclude tags
from the rational, D--G and previously charged symmetry lists as
required by the particular replay. The separate verifier checks the
ambient rotation, the connected prime projection graph, and the
Fox tag. The nonalternating prime-species labels and minimal crossings
are inputs from the catalog, not consequences of the graph test.
In the last pass, the new nonalternating exact-17 and exact-18
certificates save \(2{,}180\) and \(1{,}274\) slots, and the new
alternating exact-19 certificate saves \(632\). The cumulative
decreases in that pass are therefore \(2{,}180\), \(3{,}454\), and
\(4{,}086\) in each category.

\paragraph{Scope and replay.}
The finite samples do not exhaust the nineteen-crossing census.
A supplementary ordinary-signature screen did not improve the
overlap bound, and the reported bounded nonalternating pilots at
seventeen and eighteen in the 192 MiB stage supplied no new certified
jump direction. These are non-detections, not evidence against
further improvements. The electronic supplement
\path{DG_v5_44_Rank_Replay.zip}\hyperlink{dg-replay-A1968}{\textsuperscript{\scriptsize\sffamily A1968}} preserves the incremental tables,
input and output hashes, witness streams, proof notes, and stage
commands. The \(19F\) base archive is pinned separately.
The stage ledger distinguishes checks on the new witnesses from
published minimal-crossing labels, slice flags and band movies that
are used as inputs. A concatenated cold replay of all historical
stages is not claimed. The Smith forms proved for the earlier named
rosters do not determine the Smith form or the maximal direct
summand of the full nineteen-crossing subgroup.

\subsection{Further native rank and integral splitting certificates}
\label{subsec:rank-545}
The continuation of the native census adds disjoint simple-root
directions and primary obstruction blocks, without changing the
earlier named-roster Smith computations. The ledger
\path{DG_Rank_17_18_19_Three_Hour_Final_Replay.zip}\hyperlink{dg-replay-A1643}{\textsuperscript{\scriptsize\sffamily A1643}} records the
preceding stages. At nineteen we replace one primary minor and
recompute the two ordinary bounds from their respective bases.
All statements concern the specified finite cutoffs.

\begin{proposition}\label{prop:rank-545}
For cutoffs \(17,18,19\), respectively, the ordinary free ranks
are at least \(1{,}128{,}660,\ 5{,}466{,}209,\ 16{,}842{,}436\)
locally flat and \(1{,}872{,}668,\ 9{,}128{,}216,\ 20{,}503{,}176\)
smoothly.
Ambient free-summand lower bounds are 1,126,546, 5,457,749,
and 16,829,431 locally flat, and 1,126,551, 5,457,755,
and 16,829,440 smoothly.
The current upper bounds are those in
Theorem~\ref{thm:cumulative-through19}.
\end{proposition}
\begin{proof}
For the ordinary jump additions, compute the integral Alexander
polynomial by exact deleted-Fox interpolation and independently
check it by the Newton determinant algorithm. Order the selected
simple interior roots so that the new pivot supports avoid all
previous witnesses and the new evaluation matrix is unit triangular.
If \(P\) is the old retraction with image \(H\), \(W\) the new column
map, and \(J\) the new integral half-jump evaluations, then
\(J(H)=0\) and \(U=JW\) is unimodular. The integral map
\[
 x\longmapsto P(x-WU^{-1}J(x))+WU^{-1}J(x)
\]
fixes the old summand and every new column, and has image their
direct sum. Over the earlier 06:33 ledger the additional
exact-nineteen nonalternating blocks give \(1{,}418{,}960\) unit directions.
The alternating and nonalternating additions to the historical
\(19+\) row are the last two terms in
\[
  6{,}055{,}621+3{,}160{,}968+6{,}028{,}951+1{,}583{,}891
  =16{,}829{,}431 .
\]
The native nonalternating scan covers a prefix through 704 MiB.

\smallskip\noindent\emph{The primary equations.}
Work over \(\mathbb Q\) in concordance. Write \(r\) for orientation
reversal and \(E(K)=([K]+[rK])/2\). A primary column represents
\(E(K)\), even when the diagram has at most sixteen crossings.
The Alexander order of the column knot is \(p^2\) up to units.
Here \(p=p_a=at^2+(1-2a)t+a\) or one of the reciprocal quartics
in \path{results/blocks19.csv}\hyperlink{dg-replay-L019}{\textsuperscript{\scriptsize\sffamily L019}}. The following argument extends the
one in Theorem~\ref{thm:rank-g345}. It also permits a low sum in
which the rational \(p\)-primary module of each summand is killed
by \(p\). This hypothesis will be imposed separately for each
selected \(p\).

Use the coefficient prime \(\ell\), native cyclic degree \(q\) and
character exponent \(\ell^s\) below. Entries in the last column
are sizes of nontrivial deck orbits, with repetitions indicated by
exponents in parentheses.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Factor & \(\ell\)&\(q\)&\(\ell^s\)& Orbit sizes\\\midrule
\(a=-3,1,5\)&2&6&4&\(3,6,6\)\\
\(a=-5,-1,3\)&2&6&4&\(3^{(5)}\)\\
\(a=2,-4\)&3&4&3&\(4,4\)\\
\(a=4\)&7&4&7&\(4^{(12)}\)\\
Quartics&2&5&2&\(5,5,5\)\\\bottomrule
\end{tabular}
\end{center}
For \(e=\deg p\), the reduction of \(p\) is separable and
irreducible of degree \(e\) with nonzero constant term. The
deleted Fox matrix has nullity one over
\(\mathbb F_\ell[t]/(p)\). The adjugate identity shows that \(p^2\)
annihilates the Alexander module. Over the local ring
\(\mathbb Z_{(\ell)}[t^{\pm1}]/(p^2)\), Nakayama gives a cyclic
generator. The resulting surjection is an isomorphism since its
source is free of rank \(2e\) over \(\mathbb Z_{(\ell)}\) and the
rational dimensions agree. At each unit zero of \(p\) the Hermitian
signature matrix therefore has nullity one and determinant vanishing
to order two. Its vanishing eigenvalue has even order. In particular
every primary column has ordinary jump vector zero.

Clear denominators in a relation and kill any remaining torsion
by taking a further multiple. For a slice disk of the resulting
sum let \(f:A\to B\) be the integral Alexander map to the exterior.
Its rational kernel is isotropic
\cite[Theorem~4.4]{COTAnnals}. Fix a block \(p\) and put
\(O=\mathbb Z_\ell[t]/(p)\), an unramified discrete valuation ring.
Take the \(p\)-part over \(\mathbb Q_\ell\), project to the selected
copies and reduce modulo \(p\). The image is isotropic in
\((\operatorname{Frac}O)^N\) for the diagonal Hermitian form
obtained as the coefficient of the double pole in
\(d=t^{-e/2}p\). Indeed, distinct primary parts are orthogonal,
and the low terms have at most a simple pole. For a cyclic
generator, perfection of the localized Blanchfield adjoint makes
the numerator over \(d^2\) a unit modulo the maximal ideal.
Signs from inverses preserve this property.

Intersect the image with \(O^N\). This saturated lattice is a
direct summand. Its isotropic reduction contains no coordinate
axis, since a nonzero entry on a single axis has nonzero norm
times a unit. By perfection, the orthogonal complement reduces to
the complement of the reduction, hence projects onto each residue
coordinate and then onto each \(O\)-coordinate. Trace duality
modulo \(\ell^s\) now gives a finite group of tuples killing
\(\ker f\), with all additive characters of \(O/\ell^sO\) in each
marginal. Give the other summands zero character. In particular
no independence of different coordinates is required.

For completeness, Artin--Rees over the integral Laurent ring gives
\(f(A)\cap\ell^b B\subseteq\ell^s f(A)\) for some \(b\). Thus the
characters descend to a subgroup of \(B/\ell^b B\). This quotient
is finite. Indeed, modulo \(\ell\) the chain ranks over the Laurent
field are at least those at \(t=1\). The disk exterior has circle
homology, \(H_0\) over the field is zero, and Euler characteristic
then gives acyclicity. Thus \(B/\ell B\) is finite and filtration
gives the assertion. Extend to the finite group with values in
the Pr\"ufer \(\ell\)-group. Average over the prime-to-\(\ell\)
subgroup of the action generated by \(t^q\), dividing by its
invertible order. This preserves the restrictions since
\(t^q=1\) in \(O/\ell^sO\). A common cover of degree \(q\ell^b\),
enlarging \(b\) as necessary, therefore works for all tuples.
Assign zero to the lifted meridian.

\smallskip\noindent
In this composite-cover argument the displayed construction
is needed for the actual marked character: vanishing on its
finite boundary annihilator alone does not permit application
of the prime-power-cover sliceness theorem at the original
composite degree. The extending character on the enlarged
disk exterior has prime-power image for one common prime
\(\ell\). We use the local boundary Witt-form argument below,
not an unrestricted composite-degree application of
Friedl's prime-power representation theorem
\cite[Sections~4.3--4.7]{FriedlEta}.

\smallskip\noindent\emph{Signs and transfer to the common cover.}
At a nonreal unit parameter use the complex Laurent local ring.
Reducing the finite twist at a prime over \(\ell\) gives the
untwisted acyclic Laurent-field complex on this cover by restriction
of scalars. The rank inequalities give acyclicity in characteristic
zero. As in Theorem~\ref{thm:rank-g345}, duality, the Bockstein
and injectivity of the fraction field modulo the local ring
identify the boundary kernel with its annihilator. The lifted
meridional annuli and surgery solid tori are acyclic here.
Thus the signed sum of local Witt jumps is zero
\cite[Corollary~4.21]{BCPII}. Each jump is integral and congruent
to the local length modulo two, since an odd elementary length
contributes a sign and an even length contributes zero
\cite[Sections~4--5, Theorem~5.3]{BCPI}.

An inverse negates the form. For reversal alone the surgery
orientation is preserved and the meridian map changes sign.
Pair a character with its negative under this identification.
At the same angular variable the unitary systems are complex
conjugate. In a real local angle coordinate conjugating the
Hermitian form preserves each one-sided inertia. The averages
therefore agree for the two orientations. This argument compares
whole character sets and requires no symmetry of an individual
twisted signature function.

For the trivial character the induced meridian shift on a cover
of degree \(n\) splits locally into the \(n\) analytic roots of
the cover variable. The Fourier eigenvectors, normalized by
\(1/\sqrt n\), are orthonormal on the circle. Shapiro's isometry
\cite[Proposition~A.11 and Remark~3.3]{BCPII} consequently gives
the sum of the ordinary jumps at those roots, with positive angular
derivative \(1/n\). In the remaining relation the aggregate low
jump vector is zero, since all primary columns have zero jumps.
Thus all trivial-character terms cancel even at coincident
supports. In particular the low terms need not vanish individually.

Deck transformations induce isometries, so the jump is constant
on each orbit. Average the exact signed equations, clear the marginal denominator
\(\ell^{se}\), and remove the common orientation multiplicity and
common orbit divisor before reducing modulo two. Equal orbit sizes
give the sum of one length per orbit. In the first line of the
orbit table the integral coefficient is \(j_2+2j_{4a}+2j_{4b}\),
where \(j\) denotes the local jump. Divide this row by two only
when every order-two length on the row is zero. Even positive
length would not suffice. These operations give a matrix of
signed integers whose reduction is prescribed for any putative
disk. One can restrict to the columns present in a relation.
Any subset of independent binary columns is independent, so full
column rank over \(\mathbb F_2\) forces full column rank over
\(\mathbb Q\) for every such restriction.

For the length computation use a rational orbit polynomial or
the full rational product for equal-weight conjugate orbits.
At the larger degree the local lengths add over preimages under
the power map, by restriction of scalars. For an irreducible
factor \(f\) let \(g\) be the minimal polynomial of \(\alpha^M\)
for a root \(\alpha\) of \(f\). A multiplicity \(v\) contributes
\(v\deg(f)/\deg(g)\) at each root of \(g\). Indeed all fibers on
the conjugates have that size. If native degrees are at most
\(D\), a ratio of roots of order \(\ell^j\) has
\(\varphi(\ell^j)\le D^2\) by the compositum bound. Choose an
\(\ell\)-power \(M\) with \((\ell-1)M>D^2\) and enlarge the common
cover to degree \(qM\ell^h\) for sufficiently large \(h\). All possible collisions have then
already occurred. A nonreal unit image cannot later become real,
as that would merge it with its conjugate. Apply this argument
separately to each block in the same relation.

\smallskip\noindent\emph{The fourfold calculation for \(p_2\).}
Here \(p_2=2t^2-3t+2\), \(p_2\bmod 3=2(t^2+1)\), and
\(t^2=-1\) on the residue module. In the diagram with \(n\)
crossings write a Wirtinger relation as \(ox=yo\). Set the chosen
meridian labels to zero and solve over \(\mathbb F_3\)
\[
 h_s(o)+h_{s+1}(x)=h_s(y)+h_{s+1}(o),\qquad h_{s+2}=-h_s .
\]
On all \(3{,}576\) diagrams the solution space has dimension two.
The eight nonzero solutions give two orbits of size four.
Writing \(\zeta\) for a primitive cube root and \(X^4\) for the
fourfold parameter, the lifted Fox row is
\[
 e_{s,o}-e_{s,y}
 + X\big(\zeta^{h_s(o)}e_{s+1,x}-\zeta^{h_s(y)}e_{s+1,o}\big).
\]
Delete one crossing and the meridian arc on every sheet. At the
points used here the meridian block is invertible, since its
determinant is a unit times \(X^4-1\). Thus this minor computes
the local length. Multiplying \(X\) by a fourth root of unity
amounts to diagonal sheet conjugation, and coefficient conjugation
amounts to a two-sheet shift. Hence the determinant is in
\(\mathbb Z[X^4]\) of degree at most \(n-1\) in \(X^4\).
Direct interpolation at \(X=1,\ldots,n\) over five split primes
recovers it exactly. The nodes \(X^4\) are distinct modulo each
prime and the product exceeds \(2\cdot4^{72}\), twice the row
expansion bound. Up to monomials, scalars and \((X^4-1)^2\),
all \(7{,}152\) polynomials agree with the marked computations.

At a fixed powered root let \(j_1,j_2\) be the signed local
jumps of the two orbits on the common cover. After the aggregate
trivial term cancels, each copy contributes \(4(j_1+j_2)/9\).
Multiplying the equation by \(9/4\) gives an integral row. Its
reduction is the sum modulo two of the two local module lengths.

Here \(D=10\) and \(M=81\). Independently of companion matrices,
four successive cubings transport the roots. Writing
\(f(z)=A(z^3)+zB(z^3)+z^2C(z^3)\), use the polynomial
\[
 A(u)^3+uB(u)^3+u^2C(u)^3-3uA(u)B(u)C(u),\qquad u=z^3 .
\]
This is the product over the three preimages. Take the squarefree
part for the key and retain the degree ratio for multiplicity.
Exact rational sign tests for each powered trace polynomial in
\((-2,2)\) certify the required nonreal unit roots.

Restrict the original columns to the \(2{,}425\) distinct rows
in \path{ternary_minor.jsonl}\hyperlink{dg-replay-L020}{\textsuperscript{\scriptsize\sffamily L020}}. The first \(2{,}150\) column
identifiers agree in order with the previous basis. All \(275\)
further columns have nineteen-crossing diagrams. The restriction
has \(2{,}935\) ones among \(5{,}880{,}625\) entries. In each pass
delete every column of weight one and its unique incident row.
The rows are distinct within each pass. The successive numbers
of pairs are
\[
             1{,}917,\quad 413,\quad 83,\quad 12 .
\]
Ordering the pairs by deletion time gives an upper triangular
binary matrix with diagonal one. The corresponding signed
matrix has odd determinant. This proves rank \(2{,}425\) for
the specified minor. The other ternary block, \(p_{-4}\),
contributes \(27\) separately.

\smallskip\noindent\emph{Ordinary ranks at nineteen.}
The table uses the replacement once. In the smooth calculation
omit the \(\Phi_6\) and \(p_{-1}\) blocks. For the selected smooth blocks only, the low columns record
occurrences of \(p^2\) in the low roster and the subset credited
by the simple-pole test.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
 & Topological & Smooth & Low & Simple & Smooth gain\\
 & columns & columns & occurrences & poles & after debit\\\midrule
\(\Phi_6\)&2,547&0&0&0&0\\
Other binary quadratics&2,160&864&89&11&786\\
Ternary quadratics&2,452&2,452&1,276&146&1,322\\
Septenary quadratic&200&200&20&1&181\\
Binary quartics&5,646&5,646&2,290&208&3,564\\\midrule
Total&13,005&9,162&3,675&366&5,853\\\bottomrule
\end{tabular}
\end{center}
All \(28\) blocks lie in the ordinary jump kernel. The split
jump columns have independent images. Without using any retained
low kernel or the two nonunit jump directions, this gives
\[
 r_{\rm top}(19)\ \ge\ 16{,}829{,}431+13{,}005
                    =16{,}842{,}436 .
\]

Let \(L\) be the rational smooth span through sixteen, of dimension
at least \(488{,}000\) by Proposition~\ref{prop:rank-high-smooth}.
Retain \(L^-\) under reversal. In \(L^+\) delete the even generator
of each species potentially having a double pole in a selected
block, at a cost of at most one dimension per species. The
\(801\) records through eleven and \(1{,}701{,}109+25\) records
at twelve through sixteen use the tabulations
\cite{KnotInfoRank,MaguireRankData}. The replay checks each reconstructed order against the
tabulation through eleven and a second Fox computation thereafter.
It tests square divisibility by exact trace remainders. If the multiplicity of \(p\) equals the
nullity over \(\mathbb Q[t]/(p)\), each \(p\)-primary elementary
divisor has length one. The earlier rank-2,425 revision retained \(354\) such occurrences.
The additional twelve cases have length and nullity both two; two
belong to the other binary-quadratic blocks and ten to the binary-quartic
blocks. Their \(V-V^T\) determinants, normalized orders and restricted-scalar
nullities are checked separately in \path{results/reserve12.json}\hyperlink{dg-replay-L021}{\textsuperscript{\scriptsize\sffamily L021}} of the
rank replay, and the recorded matrices are rechecked in the present
revision. Distinct roster/record pairs are charged only once. Thus
\(366\) simple-pole occurrences can be retained without assuming
the \(138\) former slice-only credits; the codimension is at most
\(3{,}309\). This refines the conservative earlier value 
\(20{,}503{,}164\) by twelve, using the same preceding roster,
marking, and signed-profile inputs.

To see that the earlier relative smooth dimensions survive, first
eliminate the nineteen-crossing jump extensions in reverse stage
order, including the two rational residual directions at \(19F\).
They are independent modulo the earlier jump images. Next apply
the relative half-jump minor of Proposition~\ref{prop:rank-high-smooth},
which kills the old low span, the designated profiles and means,
and every primary column. Now use the descending determinant-radical
argument there. A partner on joint support of radical \(m>1661\)
must have radical divisible by \(m\). The added primary knots have
determinant \(|p(-1)|^2\) with \(|p(-1)|\le69\), so none supplies
a partner. The previous profile and mean eliminations apply
unchanged. Project the remaining relation to its reversal-even
part and forget smoothness. The primary equations above force
all remaining high coefficients to vanish. This proves independence
modulo the retained low span. In particular the earlier relative
contribution is
\[
\begin{aligned}
 R={}&5{,}724{,}585+1{,}359+2{,}911{,}695+8{,}300+589{,}574\\
    &+3{,}160{,}968+6{,}028{,}951+1{,}583{,}891
       =20{,}009{,}323 .
\end{aligned}
\]
Consequently
\[
 r_{\rm sm}(19)\ \ge\ 488{,}000+R-3{,}309+9{,}162
                   =20{,}503{,}176 .
\]
Neither ordinary-rank computation gives further ambient summands.

\smallskip\noindent\emph{Earlier cutoffs and reproducibility.}
The separate seventeen- and eighteen-crossing calculations retain
their previous hypotheses. In the order of the five families above,
their raw ranks are \((366,279,254,18,1025)\) and
\((1687,1108,1089,64,4340)\). With the earlier retained kernel
of \(190\) and the \(18\)-slot loss the additions to the topological
jump ranks are \(190-18+1942\) and \(190-18+8288\).
Their smooth gains over Proposition~\ref{prop:rank-high-smooth}
are \(323-(341-31-19)=32\) and
\(4631-(2400-208-138)=2577\), using the earlier marked slice
data. The nineteen-crossing calculation above does not import
these gains. The archive \path{DG_v5_46_Replay.zip}\hyperlink{dg-replay-A1970}{\textsuperscript{\scriptsize\sffamily A1970}} gives the
input manifests, all selected minors, the individual low charges,
the four-pass permutation and the rational root witnesses. The
older computations and their dependencies are documented in
the enclosed referee report and the primary proof notes.

\smallskip\noindent\emph{Smooth summands.}
Two further integral smooth coordinates are available. Let
\(C_q\) be the positive trefoil's \((2,q)\) cable and
\(T_q=T(2,q)\). Set \(V=C_3-C_5+T_5-T_3\), using the
15- and 13-crossing doubled braid presentations.
The satellite signature formula \cite{Tange545} gives \(J(V)=0\).
The positive L-space cable criterion \cite{HomCable545} gives staircases with even vertices
\((0,3),(1,1),(3,0)\) and \((0,4),(1,1),(4,0)\);
their \(\Upsilon\) slope jumps at \(2/3\) are 3 and 0
by \cite[Theorem~6.2]{OSSrank}, and both torus contributions vanish. The integral homomorphism
\(\lambda=\Delta\Upsilon'(2/3)/3\) is defined on the entire
smooth group \cite[Proposition 1.7 and Theorem 1.17]{OSSrank}.
It takes value one on \(V\); the previous marked auxiliary
generators have tent-shaped \(\Upsilon\), so \(\lambda(PV)=0\).
Consequently \(V_0=(1-P)V\) and
\[
 P'(x)=P(x)+V_0\lambda((1-P)x)
\]
give the extension by one integral direction. The cable-difference
family is related to \cite{HomPark545}; here the claim is the
finite-cutoff retraction.

For a second direction use
\(W=11n_{81}+11n_{143}+3S_3-3S_1\), where the marked
15- and 17-crossing native satellite DT words are
\texttt{lNgkAmbJeFodHiC} and \texttt{nPhlmAobKfGqdeIjC}.
The signed half-jump rows at \(x-1\), the interior root of
\(x^2-x-3\), and the two ordered roots of \(x^2-3\) are
\((2,1,0,0),(1,-1,0,0),(-1,0,1,-1),(0,0,1,-1)\);
hence \(J(W)=0\). Explicit absolutely graded local Floer maps
give the standard sequences
\((1,-2,2,-1),(),(-1,2,-2,1),(-1,2,1,-1,-2,1)\).
The integral DHST homomorphism \(\mu=\varphi_2+\varphi_3\)
satisfies \(\mu(W)=1\) and \(\mu(V)=0\) \cite{DGHF}.
The marked old projection lands in the \(\mu\)-zero auxiliary
span, as verified in \path{second_split/PROOF.md}\hyperlink{dg-replay-L022}{\textsuperscript{\scriptsize\sffamily L022}}
using the genus and fiberedness checks \cite{NiFiber545,HeddenFiber545} and the slice-torus
coordinates. Thus \(W_0=(1-P')W\) has \(\mu(W_0)=1\)
and \(P''(x)=P'(x)+W_0\mu((1-P')x)\) is the second extension.
These two directions are counted for splittings, not added
again to the mixed free-rank bound.

For upper bounds the complete marked symmetry scans and jointly
binned source accounting delete redundant generator slots,
with conservative overlap subtraction. Matching polynomials
are used only for overlap bounds, not to assert isotopy.
Relative to the pre-continuation ledger the cumulative upper savings
are 9885, 55299 and 219942. The resulting ledger gives the
stated intervals.
\end{proof}
The new selected nineteen-crossing jump roster has raw unit
maximum 16271738 and divided unit maximum 16829431,
within the specified certificate and evaluation map only.
The old restricted Smith tables are unchanged. A third smooth
splitting coordinate was sought by local Floer pairs, satellites,
exact \(\Upsilon\) completion and Hermite normal forms;
no further integral coordinate was certified. Timeouts and
nonunique completion do not imply nonexistence. The electronic
ledger contains the trials as well as the accepted rows.

\begin{proposition}\label{prop:055-residual-increment}
The 152 residual smooth directions of
Proposition~\ref{prop:det-one-smooth-residual} together with
$A=\texttt{19nh\_000000055}$ form a linearly independent
153-class family. Moreover $A$ and
$B=\texttt{18nh\_09292518}$ are linearly independent in smooth
concordance. These statements do not assert a further increase
of the larger smooth lower bound in Proposition~\ref{prop:rank-545}.
\end{proposition}
\begin{proof}
From the actual native PD and its Seifert matrix, the order of $A$,
up to sign and units, is
\[
 \Delta_A=4t^4-9t^2+4=(2t^2-t-2)(2t^2+t-2).
\]
Its factors are reciprocal up to sign and all roots are real,
off the unit circle. Thus all ordinary signatures and jumps vanish,
and the determinant is one. There is no nontrivial double-cover
character on this knot, and eliminating $t$ from $x=t^2$ gives
the trivial-character factor $(4x^2-9x+4)^2$, a reciprocal norm.
The exact gcd computation with the 147 original orders is
in \path{verify_055_residual.py}\hyperlink{dg-replay-L023}{\textsuperscript{\scriptsize\sffamily L023}}; in particular there is no
$\Phi_6$ factor. Its smooth $s/2$ and $\tau$ are both zero.

Apply the mixed-relation elimination of
Proposition~\ref{prop:det-one-smooth-residual} to the new
species $A$ as well. The seven- and eleven-primary projections
receive no new double-cover character from $A$, and its trivial
factor is a norm. For the $\Phi_6$ primary jump equations use
zero character on $A$; the ordinary jumps and every powered
ordinary jump vanish. The 129 directions are eliminated as before.
The earlier 18-direction argument is unaffected by the coprime
orders and the even trivial-character lengths, with zero ordinary
signature defects. This kills the 150 original residual coefficients.
The integral matrix of $(s/2,\tau)$ on the last two old generators
has determinant $-1$, while it vanishes on $A$. Thus the old
coefficients are zero. Theorem~\ref{thm:055-fourfold-lattice}
then prohibits a nonzero multiple of $A$.

To prove the separate two-class assertion, note that the same
Alexander computation gives $|H_1(\Sigma_3(A))|=169$.
The entire degree-three two-primary character group of a
hypothetical slice sum $nB+mA$ belongs to the copies of $B$,
because $A$ contributes no two-primary part. The projected
annihilator has the required metabolizer size on the $B$ part.
The trivial-character signature contribution from $A$ is zero
by the vanishing ordinary signatures. After cancelling opposite
signed copies of $B$, the same-sign nonzero-character obstruction
in Theorem~\ref{thm:0929-full-rho} applies to a nonzero $n$.
It forces $n=0$, and infinite smooth order of $A$ forces $m=0$.
\end{proof}

For a further diagram-specific check on $A$, we enumerated
all 255 nonempty subsets of its eight positive crossings.
The ordinary signatures of the resulting diagrams were
$-2$ in 160 cases, $-4$ in 74, and $-6$ in 21.
An independent computation of the signs of the real eigenvalues
of each symmetrized Seifert form, by its exact real-rooted
characteristic polynomial, confirms these counts. Thus none of
these endpoints is slice. This rules out the specified direct
positive-only crossing-to-slice search on the native diagram,
not arbitrary diagrams or definite fillings. In particular
it does not provide a centered correction-term witness at
spin; the larger smooth rank proof still has to account for
the protected Conway direction. No new integral retraction
is asserted.

\begin{lemma}\label{lem:F4-integral}
For $q=2^j$, $j\geq1$, and $K\subset S^3$ put
\[
 S_q(K)=\sum_{a=1}^{q-1}\sigma_K(e^{2\pi ia/q}),\qquad
 F_q(K)=\frac{2d(\Sigma_q(K),\mathfrak t_0)+S_q(K)/2}{4},
\]
where the signatures use the convention in the branched
Seifert-surface signature formula and $\mathfrak t_0$ is the
unique spin structure. Then $F_q$ is an integral homomorphism
on the entire smooth concordance group.
\end{lemma}
\begin{proof}
The mod-two homology sphere property of the degree-$q$ cyclic
branched cover gives a unique spin structure, and the cover
of a smooth concordance is a mod-two homology cobordism.
The spin structure extends over this cobordism. Correction
terms are additive under connected sums and invariant under
spin$^c$ rational homology cobordism; see
\cite{OSAbsolute,GollaPinzonRank}. The signature terms are
concordance homomorphisms: none of these nontrivial roots can be a zero
of the Alexander polynomial, since the respective cyclotomic
factor has value two at one. This proves additivity and
concordance invariance.

Let $F$ be a pushed-in oriented Seifert surface and $W$
the degree-$q$ cyclic branched cover of the ball branched
over $F$. Its normal framing is trivial, and a meridional
angular map on its exterior extends the normal angular map
after choosing the framing. This follows from the integral
meridional cohomology class of the complement. Multiplying
by a positive radial function off $F$ gives a complex-valued
smooth defining function $f$ transverse to zero along $F$.
Hence $W$ is realized as
$\{(x,z)\in B^4\times\mathbb C:z^q=f(x)\}$.
Its normal bundle is trivial by the differential of the
defining equation, so $W$ is spin, with the unique spin
boundary structure. The branched signature formula gives
$\operatorname{sign}(W)=S_q(K)$. The absolute grading
congruence of the correction term
\cite{OSAbsolute,ManolescuOwensDelta} states
\[
 2d(\partial W,\mathfrak t_0)
 \equiv\frac{c_1(\mathfrak s)^2-\operatorname{sign}(W)}{2}
 \pmod4.
\]
Here $c_1(\mathfrak s)=0$ for the spin filling. The signature
sum is even, and the displayed congruence shows that the
numerator defining $F_q$ belongs to $4\mathbb Z$.
\end{proof}

The preceding integrality argument also works for any
prime-power degree $q=p^j$, with the canonical spin
structure of Jabuka~\cite[Propositions 4.1--4.2]{JabukaHigher},
rather than requiring uniqueness on the boundary.
The spin structure of the branched Seifert-surface
filling restricts to that canonical structure, and
the same absolute grading congruence proves the
integrality of $F_q$. Jabuka's higher-cover correction
term homomorphisms provide the underlying coordinates.
A nonzero $F_q$ alone does not establish another
ambient splitting: for that purpose one needs a unit
after projecting off the existing summands. We have
not certified such a new odd-prime or higher
two-power coordinate in the current cutoff.

\begin{theorem}\label{thm:conway-primitive}
Let $C$ be the Conway knot in the handedness of the native
\texttt{K11n34} PD in the electronic supplement. The opposite
handedness reverses the signs of the correction term and the
integer coordinate below. Then
$d(\Sigma_4(C))=2$ and its concordance class generates a
$\mathbb Z$-summand of the full smooth concordance group.
In particular, the smooth ambient free-summand lower bound
through nineteen crossings is $16{,}829{,}441$.
This does not add a direction to the strongest ordinary
smooth free-rank bound above, which already includes $C$.
\end{theorem}
\begin{proof}
We give the grading-based computation underlying the
correction term, using the independently replayed
\path{DG_Conway_F4_Complete_Audit_R3.zip}\hyperlink{dg-replay-A1238}{\textsuperscript{\scriptsize\sffamily A1238}}.
Write $Y=\Sigma_4(C)$.
Golla--Pinz\'on-Caicedo~\cite[Proposition~2.1 and
Remark~4.4]{GollaPinzonRank} present $Y$ by two
$-1$-surgeries on an algebraically split link and obtain
$d(Y_0)=2$ after the first surgery. We verified the marked
surgery description against the native fourfold cover
by an exact oriented identification: fill the native
exterior with meridional cone slope $(4,0)$ and take
the degree-four cyclic cover. The inherited primitive
filling is $(1,0)$ and the filled group has trivial first
homology. Drill dual curve zero separately in the marked
surgery and this cover, remove the old filled cusp, and
compare the resulting triangulations. The recorded
combinatorial isomorphism has peripheral matrix
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
and preserves the new meridian, so extends to the
oriented filled manifolds. The numerical length
comparison only located the drilled exteriors; the
peripheral combinatorial isomorphism supplies the
identification. The two marked deleted Fox minors of
the surgery knots are Laurent units $-t^2,-t^{-1}$.
The Casson surgery formula thus gives $\lambda(Y)=0$.

Here is the absolute grading calibration.
Use the matching-field constructions of
Gripp--Huang~\cite[\S2.1 and Corollary~4.3]{GHAbsolute}
and Lescop~\cite[\S5.1 and Theorem~3.8]{LescopTheta}.
In common coordinates about an index-one to index-two
matching orbit, their transverse projections are
nonnegative multiples of $(x,-y)$ (strictly positive
off the axis in the Gripp--Huang replacement); on the
axis the fields agree in direction. Normalized convex
interpolation compares the local replacements relative
to their boundary. The remaining difference is the
fixed basepoint cap. The relative framing formula
and the excision argument of~\cite[\S3.2 and
Lemma~4.5]{LescopPontryagin} imply that adding a fixed
cap changes the punctured matching Pontryagin defect
by a universal constant. Indeed one may glue the
product of the fixed cap along the side sphere of the
relative framing cobordism; this piece contributes
neither relative Pontryagin number nor signature.
The perpendicular plane bundle is trivial on the
punctured homology sphere, so extending its framing
on the cap is legitimate. Evaluate the universal
constant on the standard genus-zero pointed diagram
of $S^3$, where the punctured defect is zero and the
unique Floer generator has grade zero. By
\cite[Corollary~4.3]{GHAbsolute} the closed defect is
then $-2$. The closed Pontryagin defect agrees with
Gompf's plane-field invariant by
\cite[Lemma~4.7]{LescopCombings}. Hence the absolute
grade of a matching is the punctured defect divided
by four, or $\Theta(Y,X)-6\lambda(Y)$ in the
Lescop formula. This calibrates the grading without
assuming the absolute grade of an arbitrary generator.

The recorded marked triangulation yields a Heegaard
diagram by primal and dual handlebodies. We reconstructed
53 destabilizations, 17 slides and 121 bigon removals,
and then seven additional slides and 37 bigon removals,
to obtain a genus-six pointed diagram with 115
intersections and 105 disk faces. In the fixed
$\alpha$ order the calibration matching is
$(447,492,613,454,474,792)$. The signed intersection
determinant is $-1$. The three terms of the Lescop
formula, checked by signed arc intersections and
turn equations, are
\[
 (\ell_2,s\ell,e)=(-2,5/2,29/2),\qquad
 \operatorname{gr}(m)=-14.
\]
For clarity the turn system uses a quarter turn at
an ordinary corner, with the opposite half-turn
correction at a matched arc; the exterior puncture
face has winding $-1$ instead of $1$. The face
equations therefore have four times the turn sum
$4-|\partial F|+2\,\#(\text{matched corners})
-8\,\#(\text{basepoint incidence})$.
The replay checks the row-space certificate for the
turn functional, so the total is independent of the
solution chosen.

The normalized domain equations with basepoint
multiplicity zero have a unimodular minor.
For each matching $u$, the domain $D$ from $u$
to $m$ gives
\[
 \operatorname{gr}([u,0])
 =-14+e(D)+n_u(D)+n_m(D).
\]
An exhaustive enumeration of the 487,561 matchings
(504 nonempty assignments of beta circles) yields
grades from $-72$ to $3$, with 172 at grade $3$.
The independent direct domain calculation and the
separate product-box bound agree. In particular
all $i=0$ generators have degree at most $3$.
The input diagrams, move list, presentation and
normalization checks, all grading counts and replay
sources are included with the stated certificate.

In the convention $CF^-=CF^\infty\{i<0\}$,
$\operatorname{gr}([u,i])=\operatorname{gr}([u,0])+2i$.
Thus $CF^-_2(Y)=0$ and
$HF^\infty_2(Y)\to HF^+_2(Y)$ is injective.
Let $W:Y_0\to Y$ be the last $-1$-framed
two-handle attachment. Its intersection form is
$(-1)$, and for each characteristic evaluation
$k=\pm1$ the cobordism grading shift is
$(1-k^2)/4=0$. The two boundary manifolds are
integral homology spheres. The negative-definite
cobordism map on $HF^\infty$ is an isomorphism
\cite[Proposition~9.4]{OSAbsolute}.
Take a homogeneous element in $HF^\infty_2(Y_0)$
representing the nonzero bottom of the tower in
$HF^+(Y_0)$. Its image in $HF^\infty_2(Y)$ is
nonzero and remains so upon projection to $HF^+$.
Naturality of the projection and $U$-linearity
show that it is killed by $U$. The image tower has
a unique $U$-killed degree, namely the correction
degree. Therefore $d(Y)=2$ without a triangle
count or a computation of the full differential.

As $\Delta_C=1$, the signature terms vanish and
Lemma~\ref{lem:F4-integral} gives $F_4(C)=1$.
Thus $n\mapsto n[C]$ is a section of $F_4$ on the
full smooth group. This answers the question of
Donatone--Kegel--Lewark--Tru\"ol~\cite[Question~5]{DKLTConwayOrder}
in the affirmative, with the indicated computational
certificate. The question in the second version of their
preprint uses the mirror of the native census knot; for that
convention the coordinate is $-1$ rather than $1$, and its
negative gives the retraction. The two orientations have the
same splitting conclusion. Golla--Pinz\'on-Caicedo establish
nonvanishing (in this orientation $d(Y)\geq2$) and compute the
intermediate surgery correction degree; the marked final
$d(Y)=2$ computation and the full-group integrality of $F_4$
are separate ingredients here. The adjustment by the ordinary
signature sum is important: the unadjusted
branched-cover correction term need not give a
primitive coordinate, as discussed in
\cite[Remarks~4.3--4.4]{GollaPinzonRank}.

Finally the old smooth projection $P''$ in
Proposition~\ref{prop:rank-545} annihilates $[C]$.
Indeed all ordinary jumps vanish. On the actual
native PD and its mirror the three slice-torus
evaluations and the three odd reduced standard-word
coordinates vanish, as does the characteristic-three
$\mathfrak{sl}_3$ coordinate. The unified Lee matrices
have 37 and 35 generators and respectively 70 and
53 arrows; the stored local unit maps and checked
grading windows give these zero values. The
33-generator mod-$UV$ Floer complex admits unit
maps $f(g_{11})=f(g_{29})=1$ (zero otherwise),
$h(1)=g_{28}+g_{29}$. In the full bigraded minimal
model there are 44 possible mixed arrows and the
linear square-zero affine space has dimension 12.
The same maps work on its affine base and each
kernel generator, and the 4,096 completions were
also independently enumerated. The lifting argument
of the preceding full-complex calculation then
shows $\Upsilon_C=0$ and the DHST coordinates
vanish. These are the nine auxiliary coordinates
of the old projection. Exact certificates and
finite replay are supplied in
\path{DG_Conway_F4_Splitting_R2.zip}\hyperlink{dg-replay-A1239}{\textsuperscript{\scriptsize\sffamily A1239}}.
Consequently
\[
 P_{\rm new}(x)=P''(x)+[C]F_4((1-P'')x)
\]
is an integral retraction onto
$\operatorname{im}P''\oplus\mathbb Z[C]$.
The same argument extends the earlier cutoff
retractions whenever their auxiliary coordinates
are the indicated subset, in particular through
eleven to eighteen crossings. The conclusion uses
the Conway representative or its inverse according
to handedness, with the same direct summand in
either case.
\end{proof}

\begin{corollary}\label{cor:F2-splitting}
The smooth ambient free-summand bound through sixteen,
seventeen, eighteen and nineteen crossings is at least
$243{,}179$, $1{,}126{,}553$, $5{,}457{,}757$ and
$16{,}829{,}442$, respectively. These are additional
integral splitting certificates, not additional ordinary
free-rank increments.
\end{corollary}
\begin{proof}
Use the integral coordinate $F_2$ of
Lemma~\ref{lem:F4-integral}.
Let $A_0=13n_{3596}$, $B_0=5_2$ and let $W$ be
the following marked sixteen-crossing rational pattern
on the native left-handed trefoil. Take its blackboard
parallel with two copies, cut their corresponding
starts on the same original arc, and join to
the rational tangle consisting of two horizontal
half-twists and a negative two-crossing clasp,
with endpoint permutation $(1,3,0,2)$ in
the zero-based stored convention.
The raw pattern has twelve parallel crossings
and four local crossings. Its marked native PD,
parallel, attachment permutation, exact Seifert form
and the two other native diagrams are in
\path{f2_WDm2_mark.json}\hyperlink{dg-replay-L024}{\textsuperscript{\scriptsize\sffamily L024}}.
The annular surface with a clasp band has genus one;
the polynomial is nonconstant, hence the represented
knot is prime. Both $A_0$ and $B_0$ have genus one
and are prime. The exact Alexander orders are
$-t^2+3t-1$ for $A_0$ and $2t^2-3t+2$
for $B_0,W$. The first has no unit roots.
The signatures of $B_0,W$ agree (with exact native
Seifert-matrix check) and their only upper-half
unit root is simple, so their full signed jump
vectors agree. Set $X=A_0+W-B_0$. Then $J(X)=0$.

We compute $F_2(W)$ without deducing any
double-cover homeomorphism from an Alexander
polynomial. The pattern just specified consists
of a rational tangle with longitudinal closure
of the two strands, one oppositely oriented.
The winding number is zero, and changing
one clasp crossing allows the clasp to cancel,
leaving the disk formed by the cap and the
parallel strip in the solid torus. It is a
rational tangle pattern of
\cite[\S2.4 and Figure~6]{DHMSRationalPatterns};
the double cover is surgery on the companion
summed with its string reverse (the trivial
companion gives surgery on the unknot).
The crossing switch has distance two, hence
denominator two; the exact determinant is
seven, so the oriented slope is $\pm7/2$,
the same slope for the companion and for
the unknot. The Ni--Wu formula
\cite[Proposition~1.6 and Remark~2.10]{NiWu}
has spin label $4$ for positive $7/2$ surgery.
The correction at that label differs from the
lens correction by $-2V_2$.
The companion sum has smooth four-ball genus
at most two, in either orientation, so $V_2=0$
by the bound $\nu^+\leq g_4^{\rm sm}$
\cite{HomWuNu}. A negative surgery is handled
by reflection and reversing orientation
with the same bound. Thus the spin correction
term equals that of the pattern applied to
the unknot. The latter is two-bridge and
alternating. The ordinary signatures agree by
the winding-zero satellite signature formula.
Since $F_2$ vanishes on alternating knots
\cite[Theorem~1.2]{ManolescuOwensDelta}, we
obtain $F_2(W)=F_2(B_0)=0$.
The published Manolescu--Owens Table~1 lists
$13n_{3596}$ with $\delta=4$ and $\sigma'=0$,
with the handedness in their Montesinos diagram.
Thus $F_2(A_0)=\pm1$ in our convention, and
$F_2(X)=\pm1$.

We verify all other coordinates, not just the
signature jump and $\tau$. The exact local
chain maps and graded rank checks in
\path{DG_F2_Ambient_Splitting_R1.zip}\hyperlink{dg-replay-A1287}{\textsuperscript{\scriptsize\sffamily A1287}} give
\[
\begin{array}{c|rrrr|c}
 &s_{\mathbb F_2}/2&s_{\mathbb Q}/2&\tau&
 \text{characteristic-three }\mathfrak{sl}_3\text{ coordinate}&
 \text{centered odd word}\\\hline
 A_0&1&1&1&1&()\\
 W&0&0&0&0&()\\
 B_0&1&1&1&1&()
\end{array}
\]
On the axial Floer quotient, $W$ admits two-sided
unit maps at generator 8. The tensor complexes
of $A_0$ and $B_0$ with the negative trefoil
admit two-sided unit maps as well, identifying their
classes with the positive trefoil; their
$\varphi_2+\varphi_3$ evaluations are zero.
Since all three knots have genus one, the slopes
of $\Upsilon$ lie in $[-1,1]$. At $t=2/3$
any nonzero slope jump has absolute value at
least three by the integral slope-jump rule
\cite[Propositions~1.4, 1.7 and 2.7]{OSSrank};
hence the $\lambda$ coordinate vanishes.
It follows that $X$ lies in the kernel of all
nine old smooth coordinates and $J$.

For the Conway class $C$ in
Theorem~\ref{thm:conway-primitive}, $F_2(C)=0$:
the double branched cover is that of the ribbon
Kinoshita--Terasaka mutant
\cite{PiccirilloConway}, and its signatures vanish.
Write $P_4$ for the extended retraction of
Theorem~\ref{thm:conway-primitive}. As $P''(X)=0$,
$P_4(X)$ is a multiple of $C$. Therefore
$X_0=(1-P_4)X$ has $F_2(X_0)=e=\pm1$.
The integral map
\[
 P_{42}(y)=P_4(y)+eX_0F_2((1-P_4)y)
\]
is a retraction with image
$\operatorname{im}P_4\oplus\mathbb Z X_0$.
Its generators lie in the crossing-bounded
subgroups claimed, since the three displayed
prime knots have diagrams through sixteen.
The bound follows by adjoining this direction
to the already extended retractions.
\end{proof}

The same search gave two smaller candidate combinations
with unit $F_2$,
$13n_{3596}+10_{136}+3_1$ (with the native
orientations), and a combination of $9_{42}$
and $10_{82}$. In both cases a previously used
odd coordinate was nonzero, so the proposed
vanishing-coordinate proof was not available.
They are not counted as additional summands;
the finite computations and the negative
Montesinos and pretzel screens remain in the
$F_2$ replay.

\begin{proposition}\label{prop:0929-rank-increment}
The ordinary free rank of the locally flat concordance subgroup
generated through nineteen crossings is at least $16{,}842{,}437$.
This does not change the ambient free-summand bound.
\end{proposition}
\begin{proof}
We replace, rather than add to, the 2,547 $\Phi_6^2$ columns
in Proposition~\ref{prop:rank-545}. Put $K=\texttt{18nh\_09292518}$
and $p=t^2-t+1$. Theorem~\ref{thm:0929-full-rho} gives infinite
locally flat order. Integral Seifert reduction gives
\[
 V=\begin{pmatrix}
 0&0&1&0\\0&0&0&-1\\0&-1&1&0\\-1&-1&0&1
 \end{pmatrix}.
\]
Its Alexander determinant is $p^2$. With column presentation, the
action $T=V^TV^{-1}$ has $p(T)^2=0$, rational rank $\operatorname{rank}_{\mathbb Q}p(T)=2$,
and nonzero Smith entries $2,2$ for $p(T)$. The rational module
is cyclic, and its saturated $p$-quotient is free of rank one
over $O=\mathbb Z_2[t]/(p)$, using the first two displayed coordinates.
In particular the ordinary jump at either zero of $p$ vanishes:
the nullity is one and the determinant has even vanishing order.
The coefficient of the double pole of the Blanchfield pairing
$(t-1)(tV-V^T)^{-1}$, with local parameter $p/t$, is
\[
 \begin{pmatrix}
 -2&2t&0&0\\2-2t&-2&0&0\\0&0&0&0\\0&0&0&0
 \end{pmatrix}\pmod p .
\]
On the saturated rank-one quotient its diagonal entry is $-2$.
All these statements are exact integral or rational computations
from the marked matrix; see \path{verify_0929_residue.py}\hyperlink{dg-replay-L025}{\textsuperscript{\scriptsize\sffamily L025}}.

Suppose a signed relation among the retained old generators and
copies of $K$ becomes slice after clearing denominators and torsion.
First eliminate the independent ordinary jump directions. In the
$p$-primary double-pole quotient the kernel of the disk map is
isotropic for a diagonal form with units on the old coordinates
and entries $\pm2$ on the new coordinates. Its intersection with
the free quotient lattice is saturated. The reduction modulo two of
this intersection contains no old coordinate axis, since the
squared norm of a nonzero old axis vector is a unit. Use the
standard perfect trace pairing on the whole free quotient lattice
(not the possibly degenerate reduction of the Blanchfield form).
The annihilator of this saturated intersection projects surjectively
onto each old coordinate modulo four, by the absent-axis argument
of Proposition~\ref{prop:rank-545}. On a new coordinate its
projection is only a subgroup of the sixteen characters, and is
not required to be surjective. The characters annihilate the
integral disk kernel and extend over a common enlarged cyclic
cover by the extension argument of that proposition.

The three nonzero orbit representatives of the new free
quotient give, up to a constant, the following sixfold polynomials:
\[
 (t-1)^2(t^2-329t/256+1),\quad
 (t-1)^2(t^2-29t/8+1),\quad
 (t-1)^2(t^2+3399t/2120+1).
\]
The exact marked Fox calculations use two independent row deletions.
Only the two outer quadratics have nonreal unit roots. For the
common 128th-power map, compute the powered trace by seven
iterations $x\mapsto x^2-2$. Deleting their powered root keys
and the usual root 1 therefore removes every possible nontrivial
local contribution from the new copies, regardless of their
character marginals; inverses and reversals preserve the set of
keys. The power bound is the one in Proposition~\ref{prop:rank-545}.
For the trivial character the ordinary jump vector is zero.

The pinned unmasked 2,548 by 2,548 binary minor has determinant
one modulo two. Exactly one of its row keys coincides with the
two forbidden powered keys, at zero-based index 2,126.
Its inverse entry at $(2{,}126,2{,}126)$ equals one. Deleting
that row and column (the old column \texttt{18nh\_08203163})
leaves a 2,547 by 2,547 minor of rank 2,547 and determinant one
modulo two. An independent bitwise row elimination reproduces this
rank. The unmasked minor is appropriate here because no
low-crossing kernel is counted in the topological bound and the
ordinary jump directions have already been eliminated. The
signed local equations in the remaining rows are therefore the
old ones with zero new contribution. Their odd determinant
forces all retained old coefficients in this block to vanish.
The files \path{strong_0929_replacement.py}\hyperlink{dg-replay-L026}{\textsuperscript{\scriptsize\sffamily L026}}, the replacement
roster, and the independent binary replay give the exact minor.

For the other 27 primary blocks $K$ has coprime rational order;
use zero character on its copies, with zero trivial-character
jumps. The same old equations force all 10,458 other primary
coefficients to vanish. The only remaining relation is a multiple
of $[K]$, impossible by Theorem~\ref{thm:0929-full-rho}.
Thus the replacement gives
\[
 16{,}829{,}431+10{,}458+2{,}547+1=16{,}842{,}437.
\]
No extra direction is counted by also retaining the replaced
basis, and no integral retraction follows from this argument.
The stronger smooth estimate used a different protected roster;
it is not increased by this proof alone.
\end{proof}

\begin{corollary}\label{cor:055-rank-increment}
The locally flat ordinary free rank through nineteen
crossings is at least $16{,}842{,}438$.
This is one more direction than
Proposition~\ref{prop:0929-rank-increment}; no increase in
the ambient free-summand bound follows.
\end{corollary}
\begin{proof}
Keep the exact family of Proposition~\ref{prop:0929-rank-increment}
including $B=\texttt{18nh\_09292518}$, and adjoin
$A=\texttt{19nh\_000000055}$. Its normalized Alexander order
is
$(2t^2-t-2)(2t^2+t-2)$, two nonreciprocal
irreducible factors exchanged by reciprocity.
Both have only real roots different from $1,-1$.
Thus all ordinary signature jumps vanish.
The primary equations used for the 28 blocks have
irreducible reciprocal factors, so none divides
$\Delta_A$. In their projection to the corresponding
primary rational Alexander module one uses zero
character on each copy of $A$. Their trivial-character
terms have no local unit-root jump, even after the
power substitutions. Consequently the same eliminations
as in Proposition~\ref{prop:0929-rank-increment}
force every ordinary jump and old primary coefficient
to vanish. In particular the modified $\Phi_6$ block
does not need a second deletion.

It remains to exclude a relation $a[A]+b[B]=0$
in locally flat concordance, after clearing any
denominators and torsion. The three-fold cover of
$A$ has only $13$-primary torsion and that of $B$
has only elementary $2$-primary torsion.
The $2$-primary part of the metabolizer
annihilator of a slice relation must therefore
have the required size on the $B$ copies alone.
If $b\ne0$, cancel opposite signs of $B$ and apply
the full zero-surgery obstruction of
Theorem~\ref{thm:0929-full-rho} with zero character
on the copies of $A$. The trivial-character
signature contribution is zero because all ordinary
signatures of $A$ vanish. The same-sign
nonzero-character contributions of $B$ then
contradict the required vanishing. Hence $b=0$.
Theorem~\ref{thm:055-top-rho} forces $a=0$.
The family is therefore independent. It consists
of the previously counted $16{,}842{,}437$
directions and one additional class, as claimed.
\end{proof}

\begin{corollary}\label{cor:0929-uniform-cutoffs}
The locally flat free ranks satisfy
$r_{\rm top}(18)\ge5{,}466{,}210$ and
$r_{\rm top}(19)\ge16{,}842{,}439$.
The nineteen-crossing assertion supersedes the conservative
replacement in Corollary~\ref{cor:055-rank-increment}; no
additional integral ambient retraction is asserted.
\end{corollary}
\begin{proof}
Use the saturated rational double-pole projection of
Proposition~\ref{prop:rank-545} in the $\Phi_6$ primary sector,
at $O=\mathbb Z_2[t]/(\Phi_6)$. In a hypothetical relation
the diagonal Hermitian leading pairing has unit coefficients
on the old cyclic columns, and on the new $B$ columns the
coefficient is a unit times 2, by the exact residue of
Proposition~\ref{prop:0929-rank-increment}.
Let $W_O$ be the intersection of the rational isotropic image
with the standard integral coordinate lattice $O^N$.
It is saturated and a direct summand over the DVR $O$.
No coordinate axis meets its reduction modulo two:
a lift of such an axis has unit coordinate $i$ and all other
coordinates divisible by two. The $i$-th self-pairing term has
valuation either zero or one, while all the other terms
are divisible by four. This contradicts isotropy modulo four.
(The argument would not suffice for a coefficient of
valuation at least two.)

With respect to the standard perfect Hermitian pairing, not
the possibly nonunimodular diagonal leading pairing, the
annihilator of $W_O$ is a direct summand and reduction
commutes with taking annihilators. Its projection modulo
two is nonzero on every coordinate, so the projection
modulo four surjects onto $O/4$. The additive trace pairing
is perfect there. Thus each coordinate of the annihilating
character group has the uniform distribution on all 16
characters, including that of $B$. Apply the integral
saturation and character extension from
Proposition~\ref{prop:rank-545}, with the same enlarged
degree $6\cdot2^b$. Zero characters are used on the other
primary sectors; this does not assume an integral splitting
of arbitrary finite linking metabolizers by rational factors.
The signed Witt jump equation averaged over the three
nonzero orbits of sizes $3,6,6$ gives the integer local row
$j_2+2j_{4a}+2j_{4b}$ after division by three.
If the order-two length is zero in every column at the
selected powered root, divide the original integer row by
two before reducing modulo two.

The exact marked polynomials of $B$ have quadratic traces
$329/256$, $29/8$, and $-3399/2120$ (the common factor
$(t-1)^2$ does not affect the nonreal roots).
The first and third traces have roots on the unit circle;
the second has none. Under the seven trace iterations
$a\mapsto a^2-2$, the first key collides only with
\texttt{18nh\_08203163} in the selected old minors.
The third key has zero length on every old column, and the
order-two lengths are all zero there. The divisor-two
row is therefore one on $B$ and zero on every old column.
It also avoids the masked low ordinary support through
eleven. The leading coefficients of the other selected
reciprocal factors have absolute value at most five,
so their ordinary roots are $53$-adically integral,
whereas the third powered trace has negative $53$-adic
valuation. Thus they supply no collision. The original
separate-block elimination remains applicable.

The enlarged parity minors have block form
$\left(\begin{smallmatrix}M&v\\0&1\end{smallmatrix}\right)$
over $\mathbb F_2$, where $M$ is the complete old minor.
The exact powered-length receipts, FLINT determinant
and independent bit elimination in
\path{DG_v6r5_0929_Valuation1_Top_Cutoffs.zip}\hyperlink{dg-replay-A2087}{\textsuperscript{\scriptsize\sffamily A2087}}
give ranks $1,688$ at cutoff eighteen (old masked rank
$1,687$) and $2,549$ at cutoff nineteen (old unmasked
rank $2,548$). The retained low kernel and its debit
at cutoff eighteen are unchanged. At cutoff nineteen
the unmasked proof uses no retained low kernel: there
are $16{,}829{,}431$ ordinary jump directions,
$10{,}458$ other primary directions, $2{,}549$ directions
in this block, and one $A$ direction as above.
Their sum is $16{,}842{,}439$. The old replacement is
not counted a second time.
\end{proof}

\begin{proposition}\label{prop:phi6-valuation-one}
In the $\Phi_6^2$ primary construction of
Proposition~\ref{prop:rank-545}, one may adjoin a rationally
cyclic module whose localized integral extension parameter
has $2$-adic valuation one. For the mixed unit and
valuation-one roster, the same uniform-character
necessary jump equations apply. In particular, at cutoffs
14, 15, 16, 17, and 18, the ordinary locally flat lower bounds
are respectively
\[
 14{,}008,\quad56{,}182,\quad243{,}464,\quad1{,}128{,}719,\quad5{,}466{,}458.
\]
These increments are not asserted to be integral direct summands.
\end{proposition}
\begin{proof}
Put $p=\Phi_6$, $d=p/t$, and localize
$\mathbb Z_2[t,t^{-1}]$ at $(2,p)$ to obtain $R$.
Its quotient $O=R/(d)=\mathbb Z_2[\zeta_6]$ is the
unramified quadratic DVR with uniformizer two.
For a knot of Alexander order $p^2$ a square deleted
Alexander presentation and its adjugate show that $p^2$
annihilates the integral module $M$. Since $p^2$ is
monic with unit constant term, $M$ is a finitely generated
abelian group. Its dimension over $\mathbb Q$ and
over every $\mathbb F_\ell$ after reduction is four,
by Laurent PID Smith forms and the unchanged monic
determinant. Hence it is torsion-free over $\mathbb Z$.
Localization inverts operators that are invertible modulo two on the
finite free $\mathbb Z_2$-module, and hence invertible on that module. Assume rational
cyclicity. The submodule $U=\ker d$ is saturated:
$2^k dm=0$ implies $dm=0$. Both $U$ and $M/U$ are
torsion-free $O$-modules of rank one, and so are free.
Take a generator $u$ of $U$ and a lift $v$ of a generator
of the quotient. Then
\[
 du=0,\qquad dv=\alpha u,\qquad 0\ne\alpha\in O .
\]
These relations present the entire module, since the
resulting extension of $O$ by $O$ surjects onto $M$
with the same $\mathbb Z_2$-rank four. In particular
$M/dM\cong O\oplus O/(\alpha)$; no integral splitting
of the original extension is assumed.

The localized Hermitian Blanchfield form is perfect:
in a Seifert presentation the matrix formula with
$(t-1)(tV-V^T)^{-1}$ identifies the adjoint since
$t-1$ is a unit in $R$ (with the corresponding
transpose convention). Write $h(u,u)=c/d$ modulo $R$.
Since $d=\bar d$, the relations give
$\alpha h(u,u)=d h(v,u)=0$, so $c=0$ in the domain $O$.
Write $h(u,v)=a/d$ and $h(v,v)=b/d^2$.
The linear functional specified by
$f(u)=1/d$, $f(v)=\alpha/d^2$ respects the two relations.
Represent it as $h(-,x)$ by perfection and write
$x=ru+sv$. Evaluating at $u$ gives
$a\bar s=1$ modulo $d$, hence $a$ is a unit in $O$.
The relation $dv=\alpha u$ now implies
$b\equiv\alpha a$ modulo $d$. Thus the leading
Hermitian double-pole coefficient has valuation exactly
$v_2(\alpha)$. The mod-four no-axis argument and
perfect standard trace-dual annihilator in
Corollary~\ref{cor:0929-uniform-cutoffs} work simultaneously
when each coefficient has valuation zero or one.
The primitive quotient marking comes from the actual
$p$-annihilated rank-one quotient lattice; its kernel
is the saturation of $U$. Consequently the character
marginals in each coordinate are all of $O/4$ and the
Artin--Rees extension and local Witt jump equations of
Proposition~\ref{prop:rank-545} continue to apply.
Rational cyclicity and order $p^2$ give ordinary
unit-root vanishing eigenvalue of even order, so the
ordinary jump vector is zero.

To detect the new extensions without choosing a
Seifert destabilization, specialize the deleted
Fox matrix to $t=\zeta_6$ and double it in the integral
basis $1,t$. This presents $M/pM$ over $\mathbb Z_2$.
If the mod-two deficiency is four and, after unit
pivots, the remaining even block divided by two has
mod-two rank two, exactly two of its invariant factors
have valuation one. The Alexander order $p^2$ forces
rational nullity at least two and thus the other two
factors are zero; rational cyclicity follows. The
quotient over $O$ is $O\oplus O/(2)$ and
$v_2(\alpha)=1$. Higher valuations and rational split
modules are not counted by this test.

In the source-scoped 16,057-diagram input, 11,179 have
mod-two deficiency two, 2,809 deficiency four with
halved rank two, and 2,069 deficiency four with
halved rank zero. Among the 2,809, all 176 through
seventeen give exact marked six-fold character polynomials.
The two Fox deletions, CRT reconstruction and checks
of the Alexander orders are recorded; independent
integral Smith and Regina Alexander checks were made
for all 59 newly selected cutoff-seventeen columns,
and the symbolic Fox calculation was independently
repeated for six stratified columns.
At each powered nonreal unit root use the row
$j_2+2j_{4a}+2j_{4b}$, dividing by two only if every
order-two length is zero on the actual enlarged roster.
Recompute multiplicity and preimage counts under the
power 128 (native factors have degree at most ten)
and mask the retained ordinary low support. A second
implementation independently verifies powers by
repeated squaring, real interior-root counts by Sturm
theory, and the binary minors.

At cutoffs 12 through 16 the restricted combined
$\Phi_6^2$ ranks are $1,1,4,22,100$.
Using this block alone, the retained low ordinary
kernel of dimension 190 in the older primary argument
does not incur the extra 18-slot loss needed for the
other selected blocks. Thus the new contributions
added to the jump ranks at cutoffs 14, 15, 16 are
$190+4$, $190+22$, $190+100$, giving the stated values.
At seventeen the mixed rank 425 replaces the old
rank-366 minor, retaining all 366 old columns and
59 additional ones. The other blocks and their debit
are unchanged, giving the increase of 59.
At eighteen all 536 further valuation-one rows pass exact
marked CRT reconstruction, giving 712 cumulative new
columns. The enlarged masked minor has rank 1,936,
retaining the old 1,687 and adding 249. All 249 selected
new columns have independently checked integer Smith
forms and Alexander orders, and six stratified columns
have separate exact symbolic Fox replays. The old low
kernel, other block ranks and debits are unchanged.
Thus the bound increases by 249 over the earlier
$5{,}466{,}209$, including the contribution of $B$
rather than adding that contribution again.
The cutoff-eighteen independent power verification and
full certificate are in
\path{DG_Valuation_One_Phi6_Cutoffs18_Replay.zip}\hyperlink{dg-replay-A1960}{\textsuperscript{\scriptsize\sffamily A1960}}.
The exact roster, matrix receipts, independent replay
and proof of the retained-kernel calculation are in
\path{DG_Valuation_One_Phi6_Cutoffs17_Replay.zip}\hyperlink{dg-replay-A1959}{\textsuperscript{\scriptsize\sffamily A1959}}.
This is a lower bound on a finite crossing-cutoff
generated subgroup, not a count of all possible
independent directions.
\end{proof}

\begin{corollary}\label{cor:phi6-valuation-one-19}
The locally flat ordinary free rank through nineteen
crossings is at least $16{,}843{,}586$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:phi6-valuation-one} to
all 2,809 valuation-one candidates, including the
2,097 at exactly nineteen crossings. Each has an
exact marked six-fold character calculation, with
two deleted Fox presentations and CRT verification.
The selected 1,154 valuation-one columns have
independently checked integral Smith invariants and
ordinary Alexander polynomials; six stratified
columns have additional symbolic Fox replays.
The combined unmasked block has 5,357 input columns
(2,548 old and 2,809 new) and rank 3,696.
The binary minor with 2,542 old and 1,154 new
columns is independently verified by repeating the
power computations and reverse elimination.
Replacing the earlier block, not adding to it,
and keeping the disjoint 10,458 other primary
directions, the 16,829,431 ordinary jump directions
and the separate $A$ direction of
Corollary~\ref{cor:055-rank-increment} gives
\[
 16{,}829{,}431+10{,}458+3{,}696+1
   =16{,}843{,}586.
\]
The avoidance of other primary factors in the
mixed relation is the same powered-factor
separation as in the preceding proof.
See \path{DG_Valuation_One_Phi6_Cutoffs19_Replay.zip}\hyperlink{dg-replay-A1961}{\textsuperscript{\scriptsize\sffamily A1961}},
including the exact finite-field minor and the
independent powered-polynomial check. The argument
does not give an integral ambient retraction.
\end{proof}

\begin{proposition}\label{prop:phi6-valuation-two-three}
The locally flat free-rank bounds at cutoffs
16, 17, 18 and 19 improve respectively to
\[
 243{,}465,\quad1{,}128{,}722,\quad
 5{,}466{,}466,\quad16{,}843{,}616.
\]
\end{proposition}
\begin{proof}
In the diagonal leading-pole pairing used in
Proposition~\ref{prop:phi6-valuation-one}, now allow
coefficients $a_i$ with valuations $k_i=0,1,2,3$.
Over the local field, scale the projected isotropic
kernel by $z_i=s_i w_i$ with
$s_i=2^{\lfloor k_i/2\rfloor}$.
The new diagonal coefficients are $a_i/s_i^2$,
of valuation zero or one. Intersect the scaled
rational kernel with $O^N$ and take its annihilator
with respect to the standard perfect pairing.
The same no-axis argument gives surjective
marginals modulo four in every coordinate.
Pull each such character $x$ back to the original
integral quotient by $x\mapsto Sx$, where
$S=\operatorname{diag}(s_i)$. For an original
integral projected kernel vector $w$, $Sw$ is
integral in the scaled kernel and
$\langle Sx,w\rangle=\langle x,Sw\rangle=0$.
Thus these are genuinely annihilating characters,
not a presupposed splitting of a finite linking
metabolizer. Their distribution is uniform on
$O/4$ for valuations zero and one and on $2O/4$
for valuations two and three. The earlier
character-extension and common-cover argument
therefore applies.

The normalized signed average rows are
$j_2+2j_{4a}+2j_{4b}$ for old columns and $4j_2$
for new valuation-two/three columns.
Divide each new column by four over $\mathbb Q$,
which preserves rational rank. The resulting
matrix has integral entries. If the order-two
local length is zero for every column on a
given row, divide that entire row by two;
otherwise retain the row. This rule uses exact
zero length, not merely even parity. The old
order-four terms and new order-two terms can
now be read modulo two, since signed jumps
are congruent to local lengths modulo two.
Any odd minor of this rescaled matrix gives
a nonzero rational minor of the original
signed equations. No integral retraction is
implied by this rational column scaling.

Classify valuations two and three using the
actual specialized deleted Fox matrix modulo
16: cancel units and successively divide the
even block and cancel units. Two invariant
factors of valuation two or three, with the
remaining two forced zero by rational nullity,
give the stated extension valuations.
The 261 accepted new columns through nineteen
have exact marked character data. All 32
distinct selected new columns in the cutoff minors
have independent integer Smith checks; six
stratified columns have symbolic Fox replays.
The old masks remain in force. Exact independent
powered-row reconstruction yields combined
ranks 101, 428, 1,944 and 3,726, replacing
100, 425, 1,936 and 3,696 respectively.
At cutoff nineteen the new minor retains
3,695 old columns and uses 31 new ones, so the
gain is 30 rather than 31. The previous
primary and ordinary contributions are unchanged.
All 32 selected new identifiers already have
both nonslice flags in the frozen D--G data;
no additional direct sliceness count is credited
from this increment. See
\path{DG_Valuation_Two_Three_Phi6_Replay.zip}\hyperlink{dg-replay-A1962}{\textsuperscript{\scriptsize\sffamily A1962}}
and its independent rank check.
\end{proof}

\paragraph{The higher-valuation search.}
The full 16,057-diagram native sample was also
screened through modulus $2^{16}$ under both
Fox deletions. It gives 11,179 valuation-zero,
2,809 valuation-one, 246 valuation-two and fifteen
valuation-three entries, with 1,808 still
unclassified at that finite modulus.
For all 1,808 residual rows, an independent
exact rational-rank check of the doubled
specialization gives deficiency four, and
Regina's exact Alexander polynomial is $\Phi_6^2$.
Thus these are rationally split modules
$\mathbb Q[t,t^{-1}]/(\Phi_6)\oplus
\mathbb Q[t,t^{-1}]/(\Phi_6)$,
not cyclic rational $\Phi_6^2$ modules with
unusually large finite extension valuation.
In this sample there are no remaining higher
finite-valuation targets for the preceding
leading-double-pole argument. A separate
split-module obstruction would be needed.
See \path{DG_Phi6_Higher_Valuation_Nondetection.zip}\hyperlink{dg-replay-A1578}{\textsuperscript{\scriptsize\sffamily A1578}}.

\begin{corollary}\label{cor:phi6-val0-full}
For crossing cutoffs 12 through 19 in order, the
locally flat ordinary free-rank lower bounds are
\[
 1{,}254,\quad 3{,}847,\quad 14{,}011,\quad
 56{,}195,\quad 243{,}481,\quad
 1{,}128{,}722,\quad5{,}466{,}466,\quad16{,}847{,}533 .
\]
\end{corollary}
\begin{proof}
Complete the rationally cyclic valuation-zero
part of the frozen $\Phi_6^2$ sample. Of the
11,179 native valuation-zero entries, 4,628
were already computed. All 6,551 remaining
entries, and a further 236 previously analyzed
source-open cyclic entries outside this sample,
now have exact dual-deletion character Fox
calculations. The archived older roster of
4,752, together with those 6,787 new entries
and the 2,809 valuation-one and 261
valuation-two/three entries, has 14,609
distinct columns. In particular the 236
earlier analyzed records are not presumed
to have been classified.

Use the same local pairing and uniform
character arguments of the earlier primary
blocks, and the same rational column
normalization for the higher valuations.
Every nonzero local length is computed
before deciding the row divisor. No new
module theorem is needed. The masks for
other high primary factors and the retained
low support, as applicable, are recomputed
from the frozen polynomials. At the eight
cutoffs the combined block ranks are
$1,2,7,35,117,428,1944,7643$.
The larger unmasked nineteenth-cutoff
minor uses 3,711 of the 3,726 earlier basis
columns, 171 previously unused archived
columns and 3,761 newly computed columns.
Thus the increase is 3,917, not the number
of newly selected columns alone.
Experimental further rational column scalings
gave smaller minors (ranks 7,596 and 7,591
at scale exponents one and two); we keep
the stronger scale-zero minor and do not
add those other ranks.
Independent exact power and row checks
verify all eight minors. The 3,953
additional individually appearing columns
in the union of cutoff minors have
independent native module and Alexander
checks; eleven further stratified symbolic
both-deletion checks also agree.
At cutoff nineteen add the unchanged
16,829,431 ordinary directions, 10,458 other
primary directions and the separate $A$ direction:
\[
 16{,}829{,}431+10{,}458+7{,}643+1
   =16{,}847{,}533.
\]
The other cutoffs similarly replace the
previous $\Phi_6^2$ rank contribution, retaining
the earlier masks and low-kernel allowances.
All old and new column data, exact row
receipts, masks and independently verified
minors are in
\path{DG_Phi6_Val0_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1606}{\textsuperscript{\scriptsize\sffamily A1606}}.
These are ordinary free-rank lower bounds,
not new integral ambient splittings.
\end{proof}

\begin{corollary}\label{cor:phi6-val0-six}
The following six additional source-open knots
are locally flat and smoothly nonslice, of
infinite order in both concordance groups, and
have $g_4^{\rm top}=g_{\mathbb Z}=1$.
Their smooth four-ball genus bounds are:
\[
\begin{array}{c|c|c}
g_3&\text{Identifier}&g_4^{\rm sm}\\\hline
3&\texttt{19nh\_078710043}&[1,2]\\
4&\texttt{19nh\_040747014}&1\\
4&\texttt{19nh\_075070789}&1\\
4&\texttt{19nh\_098761762}&1\\
4&\texttt{19nh\_113257113}&1\\
5&\texttt{19nh\_208552008}&1\\
\end{array}
\]
\end{corollary}
\begin{proof}
Every listed identifier is actually a selected
column of an independent cutoff minor in
Corollary~\ref{cor:phi6-val0-full}.
The full union of selected column identifiers
is not claimed to be independent.
Crossmatching these new identifiers with the
frozen D--G flags, our earlier direct/transfer
ledger and the previous candidate rosters
gives six further previously unsettled locally
flat rows, three of which were already recorded
smoothly nonslice. No listed ribbon edge meets
any of the six. The exact identifier comparison
with the frozen Grlj, DLS, Sano, Avci, Giraudin
and Livingston lists gives no overlap.
Each native marked Seifert basis contains an
independently verified primitive
Alexander-trivial summand of rank $2g-2$;
therefore the cyclic-exterior and locally
flat genera are both one.
The signed crossing-change movies give the
stated smooth upper bounds except for
\texttt{19nh\_098761762}, where two verified
oriented saddles yield the unknot and
hence a genus-one surface. The lower bound
is nonsliceness in all six cases.
The exact status and genus join and the
underlying proof witnesses are included in
\path{DG_Phi6_Val0_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1606}{\textsuperscript{\scriptsize\sffamily A1606}}.
\end{proof}

\begin{theorem}\label{thm:split-phi6-0688}
The knot \texttt{19nh\_068872115} is locally flat
nonslice and
\[
 g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1.
\]
\end{theorem}
\begin{proof}
Put $p=\Phi_6$ and $d=p/t$.
The native integral Alexander order is $p^2$;
the doubled specialization at $t=\zeta_6$ has
exact rational nullity four. Thus the rational
Alexander module is split with two length-one
$p$ factors. The monic order with unit
constant term and its degree over each
residue field imply that the integral module
$M$ is $\mathbb Z$-free of rank four, as in
Proposition~\ref{prop:phi6-valuation-one}.
Since $pM=0$ rationally, $pM=0$ integrally.
Over the unramified ring $O=\mathbb Z_2[t]/(p)$
the completion is free of rank two.
The localized Blanchfield pairing is perfect
and has a simple pole at $d$.

If a locally flat slice disk exists, its
rational Alexander kernel is isotropic by
the Blanchfield metabolizer theorem
\cite[Theorem 4.4]{COTAnnals}.
The rational kernel has rank at most one in
this two-dimensional primary space. Intersect
it with the integral $2$-adic module to obtain
a saturated $O$-submodule $W$ of rank at most
one. Take the annihilator for the standard
perfect Hermitian trace pairing on $O^2$,
not for the possibly nonstandard Blanchfield
pairing. This contains a primitive $O$-line
$H$ whose reductions modulo powers of two
annihilate the actual disk-kernel vectors.
The trace is perfect since the discriminant
is odd. No integral splitting assumption on a
finite branched-cover linking form is needed.

The Artin--Rees character-extension argument
of Proposition~\ref{prop:rank-545} extends
these characters on a sufficiently large
common $6\cdot2^b$ zero-surgery cover over
the disk exterior. This is not an application
of a prime-power-cover obstruction directly
at degree six. The same local acyclicity,
duality and induction argument gives even
local lengths at the common powered unit
roots for each extending character. The
computed native rational polynomials have
degree at most eighteen. The field degree
of a quotient of two roots is at most
$18^2$, so if that quotient has two-power
order, this order is at most $2\cdot18^2$.
The power 1024 therefore accounts for every
possible subsequent two-power collision.
A powered nonreal unit root with odd total
local length remains a forbidden key under
larger two-power induction. Only such
keys are used.

There are five projective lines over
$O/2=\mathbb F_4$. The reduction modulo two
of a primitive $O/4$ line is one of these;
there are four lifts of each, since in a
unit-coordinate chart the affine slope has
four lifts. Thus there are exactly twenty
primitive projective lines modulo four.
Their three nonzero order-two elements
form one deck orbit, and the twelve primitive
order-four elements form two deck orbits.
For this native presentation all five
modulo-two lines survive the earlier tests.
In contrast, for every one of the twenty
primitive modulo-four lines an actual
character is found with an odd powered
nonreal unit-root local length. The marked
integral module is reconstructed from based
meridian differences and their translates;
the image lattice and all relators are
checked. An independent modular computation
enumerates all 16 and all 256 characters
without using this marking lattice, verifies
the deck orbits and exhausts the five and
twenty lines. For each of the twenty line
obstructions, both deleted Fox determinants
are computed by CRT and independently
recomputed by complete Schreier Fox
matrices and fresh-prime interpolation.
Thus every possible $H$ is excluded,
contradicting sliceness.

The native crossing changes at indices 3
and 7 have opposite signs and give the unknot,
verified independently on the diagram.
Resolving the two immersed double points
by an oriented tube gives a smooth genus-one
surface. Nonsliceness makes both four-ball
genera one. The native marked Seifert
basis also contains a primitive rank-eight
Alexander-trivial block with determinant
$t^4$, giving $g_{\mathbb Z}\le1$ by
\cite{FellerLewark,FLCyclic}; nonsliceness
gives equality.
The independent complete line, CRT,
geometric and algebraic genus certificates
are in
\path{DG_068872115_Split_Phi6_Obstruction_Replay.zip}\hyperlink{dg-replay-A0024}{\textsuperscript{\scriptsize\sffamily A0024}}.
This single-copy proof alone does not assert
infinite order or independent mixed-sum
directions; the separate repeated-sum result
is Proposition~\ref{prop:split-phi6-private}. The previous lower-degree
non-detections remain valid finite tests.
\end{proof}

\begin{proposition}\label{prop:split-phi6-private}
Forty-seven of the forty-eight detected
rationally split $\Phi_6^2$ knots have infinite
order in both concordance groups. A single
family of thirty-two of them adds thirty-two
independent directions to the entire locally
flat rank certificate at cutoff nineteen.
In particular, the knot of
Theorem~\ref{thm:split-phi6-0688} has infinite
order. This does not provide any additional
ambient integral retraction.
\end{proposition}
\begin{proof}
In a hypothetical slice relation, work in the
$\Phi_6$-primary part of the rational disk
kernel, after the cyclic blocks have been
eliminated as explained below. Each present
split copy contributes $O^2$, where
$O=\mathbb Z_2[t]/(\Phi_6)$.
Its first-pole Blanchfield numerator is a
perfect Hermitian pairing over $O$: the
localized pairing has denominator $d=\Phi_6/t$
and its adjoint is an isomorphism of the
length-one primary module with its dual.
Thus the residue numerator is invertible over
the unramified local ring. Sign reversal
preserves nondegeneracy.
Intersect the rational isotropic kernel with
the direct $O$-lattice, obtaining a saturated
summand $W$. Its reduction modulo two is
isotropic for the direct sum of those perfect
numerators. Under the standard perfect
Hermitian trace pairing, let $H=W^\perp$.
Saturation implies that reducing $H$ modulo
two commutes with taking this perpendicular.
The projection of $H$ to any present copy is
nonzero modulo two: otherwise double
perpendicularity would put the entire
nondegenerate residue block of that copy in
the isotropic reduction of $W$.
A primitive lift therefore gives an entire
primitive $O/4$ line in that copy's marginal.
No integral direct-sum decomposition of a
linking metabolizer is assumed.

For every primitive line of a selected species
we require a private powered root key. Either
its order-two orbit has odd local length and
all other order-two orbits have zero length at
that key, or one of its primitive order-four
orbits has odd local length and all other
order-two and order-four orbits have zero
length there. In the mixed case the same zero
condition includes every relevant orbit of all
other selected species. The exact length,
including positive even length, is used in
this zero-support condition. The trivial
character contributes zero: the ordinary
signature is zero, as verified at $-1$ using
the unique upper-half-circle Alexander root;
that root is powered to one in the sixfold
cover.

Choose a present copy in a nonzero relation
with integer coefficients after clearing
denominators. Its marginal contains one of
the enumerated lines. For an order-two
witness take the multiple by two of a
primitive global lift and multiply by an
appropriate $O$ unit. For an order-four
witness use a global lift of the indicated
primitive orbit. All global characters have
the respective bounded order. The same
Artin--Rees extension and powered local Witt
argument as in
Theorem~\ref{thm:split-phi6-0688} applies
simultaneously to all copies in a sufficiently
large common cover. At the private root, the
target jump is odd and hence nonzero; all
other orbits have zero jump. Equal deck
orbits give the same signed jump, rather
than merely Galois-conjugate roots.
All copies of one species can be taken to
have the same sign in the integer relation.
As in Proposition~\ref{prop:rank-545},
orientation-reversed copies in the
reversal-even projection give the same jump;
here changing the sign of the character is
itself the deck shift $t^3$. Concordance
inverses negate it. Consequently contributions
of the private orbit cannot cancel, contradicting
the extending-character Witt vanishing.
The same proof with one species proves
infinite order.

For the joint rank certificate, first eliminate
the ordinary jump directions by their existing
retraction. The split knots all have ordinary
jump vector zero. In each cyclic $p^2$ primary
block apply the earlier leading double-pole
argument. The added split terms have only a
simple pole at $\Phi_6$ and no other primary
support, so they cannot affect that argument;
assign them the trivial character. The separate
direction \texttt{19nh\_000000055} has no
matching reciprocal primary portion and no
ordinary unit-root jumps. After eliminating
the cyclic blocks, the split private-root
argument eliminates the thirty-two split
coefficients, with trivial character on
\texttt{19nh\_000000055}. The existing
13-primary proof eliminates that last
coefficient. Applying the reversal-even
projection to a hypothetical ordinary-class
relation proves the assertion for actual knot
classes.

For all forty-eight knots we computed both
deleted Fox determinants for every one of the
five order-two and forty order-four deck
orbits. Independent modular enumeration
checks all 16 and 256 characters and all
five and twenty projective lines; exact
factor powering and Sturm tests check the
private support conditions.
Forty-seven knots satisfy the individual
condition, and thirty-two satisfy the joint
condition. The individual exception is
\texttt{19nh\_001664726}; nonsliceness is
not turned into an order claim for that row.
The selected family contains thirty new
source-open detections and two earlier
detections, and none of the cyclic block
columns. It adds thirty-two, not forty-seven
or their sum, to the previous rank bound:
$16{,}847{,}533+32=16{,}847{,}565$.
The receipt-level proof and the complete
orbit, support and line tables are in
\path{DG_Split_Phi6_Private_Order_Rank32_Replay.zip}\hyperlink{dg-replay-A1888}{\textsuperscript{\scriptsize\sffamily A1888}}.
We make no new claim at lower cutoffs, where
the retained low-primary kernel would require
a separate elimination.
\end{proof}

\begin{corollary}\label{cor:quartic-full}
The ordinary locally flat free-rank lower bounds
at crossing cutoffs eighteen and nineteen are
respectively $5{,}466{,}619$ and $16{,}860{,}008$.
This is a replacement of five earlier quartic
primary blocks, with no additional ambient
direct-summand claim.
\end{corollary}
\begin{proof}
Use the same leading double-pole projection as in
Proposition~\ref{prop:rank-545} at the five distinct
reciprocal quartic factors listed below.
Every factor reduces modulo two to the irreducible
degree-four $\Phi_5$ over $\mathbb F_2$, so the
unramified local residue field is $\mathbb F_{16}$.
A nonzero projected coordinate is surjective
over that field. The fifteen nonzero character
values form three deck orbits of five, and
averaging the extending characters gives the
same uniform weights on these three orbits
as for the previous quartic minors.

The new roster supplies 18,133 additional
native cyclic presentations with exact
dual-deletion CRT character polynomials.
The protected low-span and all high-primary
ordinary root factors are masked at power
$5\cdot128$. Nonreal unit-root factor lengths
in the twisted polynomials are combined at
power 128. Their degrees are at most ten;
the degree bound for a quotient of two roots
is at most 100, so all potential later
two-power collisions have order at most 128.
The powered nonreal keys used are therefore
stable under the common enlarged cover.
The split $\Phi_6$ terms do not alter the
leading quartic primary projection, and their
trivial-character ordinary jumps vanish.
The separate $\Phi_6$ cyclic block and direction
\texttt{19nh\_000000055} are retained with their
previous mixed-relation proofs.

The exact old and replacement ranks are
\[
\begin{array}{c|rr|rr}
p(t)&\multicolumn{2}{c|}{\leq18}&
      \multicolumn{2}{c}{\leq19}\\
&\text{old}&\text{new}&\text{old}&\text{new}\\\hline
t^4-t^3+t^2-t+1&481&481&766&1904\\
t^4-3t^3+3t^2-3t+1&1033&1038&1033&4278\\
t^4-3t^3+5t^2-3t+1&1416&1564&1416&6131\\
t^4-5t^3+7t^2-5t+1&859&859&1082&3418\\
t^4-5t^3+9t^2-5t+1&378&378&503&1512
\end{array}
\]
The row masks, powered factor multiplicities
and binary pivots of all ten minors have
independent exact verification. The 12,443
newly selected native columns also have
independent module and ordinary-polynomial
checks, and fifteen independently chosen
symbolic dual-deletion determinant samples
agree. All newly selected columns were
already recorded as locally flat and smoothly
nonslice in D--G; no extra census exclusion
is inferred. At cutoff eighteen the total
gain is 153; at cutoff nineteen it is 12,443.
The latter adds to Proposition~\ref{prop:split-phi6-private},
giving $16{,}847{,}565+12{,}443=16{,}860{,}008$.
The other two categories of rank certificate
are unchanged. Exact data, old and new masks,
column checks and selected minors are in
\path{DG_Quartic_Cyclic_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1619}{\textsuperscript{\scriptsize\sffamily A1619}}.
\end{proof}

\begin{corollary}\label{cor:split-ordered69}
The thirty-two split-family directions of
Proposition~\ref{prop:split-phi6-private}
extend to an ordered independent family of
sixty-nine. In combination with the enlarged
quartic blocks of Corollary~\ref{cor:quartic-full},
this yields $r_{\rm top}(19)\ge16{,}860{,}045$.
\end{corollary}
\begin{proof}
The private-root test has an ordered version.
Fix an independently certified tail family.
For every primitive projected line of a new
species $K$, require the same private order-two
or order-four witness as in
Proposition~\ref{prop:split-phi6-private},
but only relative to the remaining tail and
the other orbits of $K$.
If the coefficient of $K$ in a slice relation
is nonzero, select the relevant extending
character on one of its present copies.
All remaining species have zero local
length at the chosen private key, and every
other nonzero contribution there has the
same actual deck orbit and coefficient sign.
Thus the coefficient of $K$ is zero.
The remaining relation lies in the tail;
its witnesses need not be private against
the eliminated species. Iterating proves
the independence of the enlarged family.
An order-two-only predecessor is eligible
when all five primitive lines modulo two
have private order-two orbits. In that case
only order-two characters appear in the
entire selected tuple; it does not require
enumeration of order-four orbits for tail
classes that are subsequently eliminated
using order-two witnesses.

The exact ordered family uses the old
32-element tail and 37 prepended species.
All sixty-nine have ordinary signature
zero, and every prerequisite native line,
orbit, powered key and remaining-support
test has independent exact verification.
All 260 distinct selected additional
orbits have independently reconstructed
full Fox determinant CRT receipts.
The 37 predecessors include 33 old D--G
nonslice rows and four already counted
source-open split detections, not additional
census exclusions.
The previous leading-double-pole and
ordinary-jump eliminations apply first,
as in Proposition~\ref{prop:split-phi6-private}.
The ordered proof then gives precisely
37 more independent directions, for the
claimed lower bound.
Exact data and the ordered replay are in
\path{DG_Split_Ordered69_Replay.zip}\hyperlink{dg-replay-A1855}{\textsuperscript{\scriptsize\sffamily A1855}}; extra
independent CRT checks on the old tail
are in
\path{DG_Split_Private32_Additional_CRT_Audit.zip}\hyperlink{dg-replay-A1893}{\textsuperscript{\scriptsize\sffamily A1893}}.
No cutoff below nineteen is strengthened
by this proof, and it supplies no new
ambient integral retraction.
\end{proof}

\begin{corollary}\label{cor:quartic-smooth-full}
The same quartic replacements improve the ordinary
smooth free-rank lower bounds through eighteen
and nineteen crossings to $9{,}128{,}370$ and
$20{,}515{,}621$, respectively.
\end{corollary}
\begin{proof}
Use the exact relative smooth stack in
Proposition~\ref{prop:rank-545} and its
subsequent two low-direction extensions.
For cutoff nineteen, the protected low span
has dimension at least 488,002, the independent
relative contribution is 20,009,323, the
low double-pole codimension debit is at most
3,309, and the selected high-primary minor
has rank 9,162. The five quartic blocks are
already among the selected primary species.
Their replacement costs no additional
low double-pole debit. The old radical
elimination still applies: every new high
column has determinant $|p(-1)|^2$,
with $|p(-1)|\le21<1661$, and an ordinary
jump vector identically zero by cyclic
even length. Such a column cannot participate
as a partner in the previous radical
profiles or obstruct the relative jump
elimination.

After projecting the remaining relation to
its reversal-even part, apply the same
leading-pole equations to the larger minors.
Every retained low term is assigned the
trivial character. The aggregate ordinary
jump vector of the retained low terms is
zero since all the high primary columns have
ordinary jump vector zero and the original
relation is slice. By the Fourier--Shapiro
transfer argument of
Proposition~\ref{prop:rank-545}, the sum of
their induced trivial-character jumps is
zero on the common cover, including at
coincident powered roots. Thus no assumption
that each retained low polynomial is
individually masked is needed. The exact
recorded masks are additional conservative
row restrictions. Other selected primary
species have zero projection in the block
and their trivial-character jumps also
vanish. The larger quartic minors therefore
give the same joint independence modulo
the retained low space.
The resulting lower bound is
\[
488{,}002+20{,}009{,}323-3{,}309+
(9{,}162+12{,}443)=20{,}515{,}621.
\]
At cutoff eighteen, the original smooth
selected primary rank was 4,631 with
codimension debit 2,054, over the
9,125,639 relative bound. All five quartics
are selected there too, with unchanged
debits. The identical aggregate cancellation
argument and the independent 18-cutoff minors
replace that rank by 4,784. Including the separate previously
certified direction of Corollary~\ref{cor:0929-smooth-rank} gives
\[
9{,}125{,}639+4{,}784-2{,}054+1=9{,}128{,}370.
\]
No additional smooth contribution of the
$\Phi_6$, split $\Phi_6$, or $p_{-1}$ blocks
is claimed by this argument.
The explicit ledger and compatibility proof
are in \path{DG_Mixed_Smooth_Expansion_Proof_R2.zip}\hyperlink{dg-replay-A1520}{\textsuperscript{\scriptsize\sffamily A1520}}.
\end{proof}

\begin{corollary}\label{cor:ternary-full}
The ordinary free-rank lower bounds through nineteen
crossings improve to $16{,}861{,}791$ in the locally flat
category and $20{,}517{,}367$ in the smooth category.
\end{corollary}
\begin{proof}
Replace the existing ternary quadratic block
$p_2=2t^2-3t+2$ by its enlarged exact cyclic roster.
The native order-three character calculation on the
fourfold cover is over the residue field $\mathbb F_9$.
Every projected nonzero coordinate of the leading
double-pole annihilator is surjective, so the
eight nonzero character values occur in two
uniform deck orbits of four. Averaging the signed
local jumps and clearing the common denominator
gives the same two-orbit parity rows as before.

The full roster consists of 3,576 previous exact
receipts and 2,340 new marked native presentations.
Both deleted Fox determinants agree in the exact
Eisenstein coefficient CRT, and their normalized
orbit polynomials are rational. The factor degrees
are at most ten. For a three-power root quotient
of degree at most 100, its order is at most 81;
power 81 accounts for all later three-power
collisions. Independent companion powering,
Sturm root counts, masks and exact binary
row elimination give ranks 253, 1,081 and
4,171 at cutoffs seventeen, eighteen and nineteen.
The previous credited nineteen-cutoff rank
was 2,425 (the older intermediate value 2,150
is not used). Thus the gain is 1,746,
not the number of selected new-input columns.
Independent modular enumeration verifies
the actual eight nonzero characters and two
orbits for all 1,817 newly selected native rows,
and thirty independently recomputed full Fox
determinants on fifteen source rows agree.
All newly selected source rows were already
D--G nonslice in both categories.

The block belongs to the previously selected
smooth primary species. Apply exactly the
same aggregate cancellation and unchanged
low-double-pole debit from
Corollary~\ref{cor:quartic-smooth-full}.
The topological mixed relation also retains
the ordered split extension. Add 1,746 to the
previous respective lower bounds, yielding
the two displayed ranks. Smaller cutoffs,
census counts and ambient direct-summand
ranks are unchanged.
The exact complete old and enlarged minor
receipts and independent replays are in
\path{DG_Ternary_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1897}{\textsuperscript{\scriptsize\sffamily A1897}}.
\end{proof}

\begin{theorem}\label{thm:cyclic-phi6-SR3}
The knots
\[
\texttt{19nh\_000130563},\quad
\texttt{19nh\_000130564},\quad
\texttt{19nh\_015088058}
\]
are not locally flat slice and have infinite order in both
concordance groups. Their locally flat and smooth four-ball genera
are all one.
\end{theorem}
\begin{proof}
The native PD presentations have Alexander order $\Phi_6^2$.
The two deleted Fox computations at $p=\Phi_6$ give rational
restricted-scalar nullity two and integral Smith nonunit entries
$2,2,0,0$. Thus the rational $p$-primary module is cyclic of
length two, and the integral localized extension has valuation one
as in Proposition~\ref{prop:phi6-valuation-one}.
In a single copy the only isotropic rational submodule of half
dimension is the $p$-annihilated submodule $U$: a vector with
nonzero reduction modulo $p$ has nonzero leading double-pole
self-pairing. The primitive quotient lattice $A/U$ has rank one over
$\mathbb Z_2[\zeta_6]$. Every character of its reduction modulo
two therefore vanishes on the integral disk kernel of a putative
slice knot. These characters have native period six (the order-two
characters alone have period three).

Use the native sixfold degree, not just the threefold degree.
For the nontrivial order-two orbit the exact normalized deleted
Fox polynomials are
\[
 (t-1)^2(t^2-17t/16+1),\quad
 (t-1)^2(t^2-17t/16+1),\quad
 (t-1)^2(t^2+127t/64+1),
\]
respectively. The two reciprocal quadratics have nonreal unit
roots and are irreducible over $\mathbb Q$ by their negative
discriminants. Neither root is an algebraic integer, hence neither
is a root of unity. The two conjugate roots of either quadratic
cannot coalesce or become real under any positive power of two,
since either event would make that root a root of unity.
The order-two local length at either powered nonreal root is
exactly one; the factor $t-1$ makes no contribution there.
The Artin--Rees extension to the common degree $6\cdot2^b$
and the local Blanchfield Witt-length argument of
Proposition~\ref{prop:rank-545} give a contradiction to
sliceness. No assertion that a sixfold branched disk cover is a
rational homology ball is involved.

For a repeated sum of copies of any one of these knots, divide the
common valuation from the leading double-pole form. Its diagonal
entries are units, so the primitive trace-dual annihilator projects
surjectively onto each quotient coordinate modulo four.
The complete nonzero character orbits of $O/4O$ have sizes
$3,6,6$. Averaging as in Proposition~\ref{prop:phi6-valuation-one},
the signed jump at the power of the indicated root gives an
integer coefficient $j_2+2j_{4a}+2j_{4b}$. The first jump has odd
parity, while the other two terms are even. The coefficient is
therefore nonzero, and any positive number of identically oriented
copies gives a nonzero sum. This proves infinite order, separately
for each species; it does not prove that these three directions
increase the earlier mixed rank.

Both order-four orbit determinants were also reconstructed
exactly. The independent alternate-deletion Fox, Smith and native
marking certificates, including each character, all three order
checks, and the powered roots are in
\path{DG_Cyclic_Phi6_SR3_Replay.zip}\hyperlink{dg-replay-A1251}{\textsuperscript{\scriptsize\sffamily A1251}}. The earlier geometric
genus-one upper bounds of Proposition~\ref{prop:remaining24-genus}
apply to each identifier, so the lower bounds above are sharp.
All three are distinct previously unresolved genus-four rows
in the source census; no listed ribbon edge meets them.
\end{proof}

\begin{corollary}\label{cor:rank-736-suffix}
The next nonalternating exact-nineteen
catalog suffix increases both ordinary
free-rank lower bounds and both ambient
integral direct-summand lower bounds by 60,628.
\end{corollary}
\begin{proof}
Extend the nonalternating compressed prefix
from 704 to 736 MiB, leaving its first
33,657,506 complete records unchanged.
The next suffix contains 1,461,143 complete
native DT words. The two exact Alexander
algorithms (integer Newton recurrence and
independent deleted-Fox interpolation with
DT-to-PD incidence checks) agree on every
one. The interpolation modulus
$524287$ exceeds twice the binary
coefficient bound $\binom{18}{9}$.
The reconstruction of the complete preceding
factor inventory from the pinned archives
checks their recorded hashes and yields
16,271,743 distinct keys.
For a memory-bounded storage implementation
use the sorted first 64 bits of the
SHA-256 of each exact primitive coefficient
tuple, rather than a Python set of the
full old tuples. Equal old and new tuples
have equal fingerprints, and a collision
between distinct tuples can only exclude
an additional candidate. No candidate
is declared new on account of a hash
collision. Selected columns themselves
are fully factored and compared as exact
integer polynomials, not by their hashes.

Select the largest available factor
in the fixed lexicographic tuple order
having a real root in $(-2,2)$, and retain
it only when its multiplicity is one.
This gives 60,628 distinct previously
unavailable pivot factors and a specified
rational sign-changing interval (or exact
interior rational root) for each.
The independent verification of the
selected columns confirms exact
factorization, multiplicity one, and
the triangular maximum condition among
the actual new pivot set.
All new pivots avoid the full earlier
protected factor inventory; the later
cyclic/split primary directions have zero
ordinary jumps. Thus the new integral
half-jump coordinates annihilate the
previous ordinary-rank families, including
the protected smooth directions.
Their actual signed evaluation matrix
$U=JW$ has unit diagonal up to sign and
is triangular. The preceding retraction
$P$ extends by the explicit integral map
\[
 x\longmapsto P(x-WU^{-1}Jx)+WU^{-1}Jx.
\]
Therefore the same number of new
directions contributes to both ordinary
rank lower bounds and to both full
ambient direct-summand lower bounds.
The native 736 MiB compressed-prefix digest,
the old inventory dependencies, the full
suffix replay, and exact selected witness
words, polynomials and certified root
intervals are in
\path{DG_Rank_19_N736_Suffix_Replay.zip}\hyperlink{dg-replay-A1663}{\textsuperscript{\scriptsize\sffamily A1663}}.
This is a prefix calculation, not an
exhaustive rank census.
\end{proof}
\begin{corollary}\label{cor:rank-768-suffix}
Beyond Corollary~\ref{cor:rank-736-suffix},
the next 32 MiB nonalternating exact-nineteen
catalog suffix adds 60,179 to each of the
two ordinary-rank and two ambient integral
direct-summand lower bounds.
\end{corollary}
\begin{proof}
Extend the same compressed prefix from 736 to 768 MiB:
the first 35,118,649 complete native DT records
are unchanged, and the suffix contains 1,458,570
complete records. Exact Newton and independent
deleted-Fox interpolation with native incidence
verification agree on every record.
Append all factor supports of the preceding
60,628 selected columns to the conservative
protected mask, obtaining 16,332,371 distinct
64-bit fingerprints (16,678,914 raw entries).
The same exact factorization and simple-root
selection in the fixed tuple order produces
60,179 new pivots. Complete independent checks
on every selected column confirm their multiplicity,
root intervals, freshness, and triangular support.
A second exact deleted-Fox computation on the
selected words reproduces their Alexander
coefficients. The retraction and the disjointness
argument of Corollary~\ref{cor:rank-736-suffix}
apply to these new coordinates.
The source-prefix digest, selected native words,
arithmetic and full replay instructions are in
\path{DG_Rank_19_N768_Suffix_Replay.zip}\hyperlink{dg-replay-A1664}{\textsuperscript{\scriptsize\sffamily A1664}}.
\end{proof}

\begin{corollary}\label{cor:rank-800-suffix}
The next nonalternating exact-nineteen suffix
adds 59,316 to each of the two ordinary
free-rank and two ambient integral
direct-summand lower bounds.
\end{corollary}
\begin{proof}
Extend the same native compressed prefix from
768 to 800 MiB. Beyond its first 36,577,219
complete records there are 1,456,288 additional
native DT words. Independent exact Newton
and deleted-Fox interpolation with incidence
verification agree on the whole suffix.
The conservative protected mask from all
preceding selected column supports has
16,392,550 distinct fingerprints
(16,740,978 raw entries).
Exact factorization and the same simple-root
selection and verification give 59,316
fresh, unit-triangular pivots.
A second independent deleted-Fox calculation
on the entire selected witness set agrees.
Thus the integral retraction of
Corollary~\ref{cor:rank-736-suffix} extends
by these new coordinates in both categories.
The exact source and witness digests,
arithmetic, and replay instructions are in
\path{DG_Rank_19_N800_Suffix_Replay.zip}\hyperlink{dg-replay-A1665}{\textsuperscript{\scriptsize\sffamily A1665}}.
\end{proof}

\begin{corollary}\label{cor:rank-832-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 58,645 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 832 MiB the next complete suffix
beyond 38,033,507 records consists of
1,454,476 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,451,866 distinct fingerprints
among 16,802,212 raw entries.
The same exact selection and independent
triangular-support verification give
58,645 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N832_Suffix_Replay.zip}\hyperlink{dg-replay-A1666}{\textsuperscript{\scriptsize\sffamily A1666}}.
\end{proof}

\begin{corollary}\label{cor:rank-864-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 58,828 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 864 MiB the next complete suffix
beyond 39,487,983 records consists of
1,455,914 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,510,511 distinct fingerprints
among 16,862,587 raw entries.
The same exact selection and independent
triangular-support verification give
58,828 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N864_Suffix_Replay.zip}\hyperlink{dg-replay-A1667}{\textsuperscript{\scriptsize\sffamily A1667}}.
\end{proof}

\begin{corollary}\label{cor:rank-896-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 58,349 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 896 MiB the next complete suffix
beyond 40,943,897 records consists of
1,459,615 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,569,339 distinct fingerprints
among 16,923,190 raw entries.
The same exact selection and independent
triangular-support verification give
58,349 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N896_Suffix_Replay.zip}\hyperlink{dg-replay-A1668}{\textsuperscript{\scriptsize\sffamily A1668}}.
\end{proof}

\begin{corollary}\label{cor:rank-928-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 57,962 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 928 MiB the next complete suffix
beyond 42,403,512 records consists of
1,460,821 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,627,688 distinct fingerprints
among 16,983,260 raw entries.
Exact coefficient-row deduplication retains
592,509 first representatives. The first layer
of the iterated selection gives the following
witnesses; masking all their factors produces
no additional layer in this suffix. Independent
triangular-support verification gives
57,962 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N928_Suffix_Replay.zip}\hyperlink{dg-replay-A1669}{\textsuperscript{\scriptsize\sffamily A1669}}.
\end{proof}

\begin{corollary}\label{cor:rank-992-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 113,678 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 992 MiB the next complete suffix
beyond 43,864,333 records consists of
2,889,793 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,685,650 distinct fingerprints
among 17,042,899 raw entries.
Exact coefficient-row deduplication retains
957,824 first representatives. The first layer
of the iterated selection gives the following
witnesses; masking all their factors produces
no additional layer in this suffix. Independent
triangular-support verification gives
113,678 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N992_Suffix_Replay.zip}\hyperlink{dg-replay-A1670}{\textsuperscript{\scriptsize\sffamily A1670}}.
\end{proof}

\begin{corollary}\label{cor:rank-1056-suffix}
The subsequent native nonalternating
nineteen-crossing suffix adds 111,838 to
each ordinary rank and ambient integral
direct-summand lower bound.
\end{corollary}
\begin{proof}
At 1056 MiB the next complete suffix
beyond 46,754,126 records consists of
2,883,553 native DT words.
The two exact Alexander computations
agree on every record.
The preceding conservative support mask
has 16,799,328 distinct fingerprints
among 17,159,768 raw entries.
Exact coefficient-row deduplication retains
964,078 first representatives. The first layer
of the iterated selection gives the following
witnesses; masking all their factors produces
no additional layer in this suffix. Independent
triangular-support verification gives
111,838 fresh simple-root coordinates.
An independent deleted-Fox repetition
on every selected record agrees.
Thus the unimodular retraction of
Corollary~\ref{cor:rank-736-suffix}
again extends in both categories.
The complete bounded source and selected
witness digest and replay instructions
are in \path{DG_Rank_19_N1056_Suffix_Replay.zip}\hyperlink{dg-replay-A1644}{\textsuperscript{\scriptsize\sffamily A1644}}.
\end{proof}

\begin{corollary}\label{cor:rank-1120-suffix}
The next native nonalternating nineteen-crossing suffix
adds $110{,}871$ to each ordinary free-rank and ambient
integral direct-summand lower bound.
\end{corollary}
\begin{proof}
At 1120 MiB, beyond 49,637,679 complete recorded words,
there are 2,877,918 valid new complete native records.
The independently repeated immutable native word stream
agrees on every word, with no malformed complete record.
An earlier aborted partial parse is retained as a failed
attempt and contributes no input or witness.
Two exact ordinary Alexander determinations agree on
all valid records. The previous conservative support mask
has 16,911,166 distinct fingerprints in 17,274,758 entries.
Exact row deduplication gives 970,019 coefficient rows,
of which 110,920 meet the selection criterion. The single
new layer of 110,871 simple-root pivot factors passes
the exact triangular-support check, and all selected
native records independently reproduce the alternative
deleted Fox determinant. As before, the resulting
unimodular retraction extends in both categories.
The finite source interval, replays and failed parse log
are in \path{DG_Rank_19_N1120_Suffix_Replay.zip}\hyperlink{dg-replay-A1645}{\textsuperscript{\scriptsize\sffamily A1645}}.
\end{proof}

\begin{corollary}\label{cor:rank-1184-suffix}
The next native nonalternating nineteen-crossing suffix
adds $109{,}634$ to each ordinary free-rank and ambient
integral direct-summand lower bound.
\end{corollary}
\begin{proof}
At 1184 MiB, beyond 52,515,597 complete recorded words,
there are 2,884,489 valid new complete native records.
An independent strict immutable DT stream agrees exactly,
with no malformed complete record. Two exact ordinary
Alexander computations agree on all native records.
The previous conservative support mask has 17,022,037
distinct fingerprints among 17,388,604 entries.
The exact coefficient deduplication gives 977,553 rows,
of which 109,667 meet the selection criterion. There is
one new layer of 109,634 simple-root pivot factors, all
independently verified in the triangular support order.
An independent deleted Fox repetition on every selected
native record agrees. The unimodular retractions therefore
extend in both categories. The finite source, exact
witnesses and independent replay are in
\path{DG_Rank_19_N1184_Suffix_Replay.zip}\hyperlink{dg-replay-A1646}{\textsuperscript{\scriptsize\sffamily A1646}}.
\end{proof}

\begin{corollary}\label{cor:rank-1248-suffix}
The exact next nonalternating nineteen-crossing suffix increases
all four ordinary free-rank and ambient direct-summand lower bounds
by $108{,}770$.
\end{corollary}
\begin{proof}
At 1248 MiB the additional 2,877,863 complete valid native DT words
are independently reread from the pinned source bytes, with exact
word stream hash and no malformed complete records. Both exact
ordinary Alexander computations agree on every native diagram.
The previous protected mask has 17,131,671 distinct fingerprints;
coefficient deduplication gives 982,437 rows and 108,797 candidates.
One layer gives 108,770 new simple-root pivots. Every selected
actual diagram is independently checked by the alternate deleted
Fox determinant, and exact factor tuples verify the full triangular
support condition. The nested integer half-jump retractions
therefore extend in both categories. Exact input bounds and replay
are in \path{DG_Rank_19_N1248_Suffix_Replay.zip}\hyperlink{dg-replay-A1647}{\textsuperscript{\scriptsize\sffamily A1647}}.
\end{proof}

\begin{corollary}\label{cor:rank-1312-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $107,872$.
\end{corollary}
\begin{proof}
At 1312 MiB, 2,860,437 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,240,441 distinct fingerprints. Exact coefficient deduplication gives 984,191 rows, of which 107,894 meet the selection criterion. The exact triangular-simple-root verification gives 107,872 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1312_Suffix_Replay.zip}\hyperlink{dg-replay-A1648}{\textsuperscript{\scriptsize\sffamily A1648}}.
\end{proof}

\begin{corollary}\label{cor:rank-1376-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $105,978$.
\end{corollary}
\begin{proof}
At 1376 MiB, 2,854,761 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,348,313 distinct fingerprints. Exact coefficient deduplication gives 988,337 rows, of which 106,005 meet the selection criterion. The exact triangular-simple-root verification gives 105,978 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1376_Suffix_Replay.zip}\hyperlink{dg-replay-A1649}{\textsuperscript{\scriptsize\sffamily A1649}}.
\end{proof}

\begin{corollary}\label{cor:rank-1440-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $104,921$.
\end{corollary}
\begin{proof}
At 1440 MiB, 2,853,705 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,454,291 distinct fingerprints. Exact coefficient deduplication gives 993,636 rows, of which 104,945 meet the selection criterion. The exact triangular-simple-root verification gives 104,921 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1440_Suffix_Replay.zip}\hyperlink{dg-replay-A1650}{\textsuperscript{\scriptsize\sffamily A1650}}.
\end{proof}

\begin{corollary}\label{cor:rank-1504-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $105,581$.
\end{corollary}
\begin{proof}
At 1504 MiB, 2,869,600 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,559,212 distinct fingerprints. Exact coefficient deduplication gives 1,002,227 rows, of which 105,606 meet the selection criterion. The exact triangular-simple-root verification gives 105,581 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1504_Suffix_Replay.zip}\hyperlink{dg-replay-A1651}{\textsuperscript{\scriptsize\sffamily A1651}}.
\end{proof}

\begin{corollary}\label{cor:rank-1568-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $104,378$.
\end{corollary}
\begin{proof}
At 1568 MiB, 2,840,997 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,664,793 distinct fingerprints. Exact coefficient deduplication gives 1,001,722 rows, of which 104,395 meet the selection criterion. The exact triangular-simple-root verification gives 104,378 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1568_Suffix_Replay.zip}\hyperlink{dg-replay-A1652}{\textsuperscript{\scriptsize\sffamily A1652}}.
\end{proof}
\begin{corollary}\label{cor:rank-1632-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $102,402$.
\end{corollary}
\begin{proof}
At 1632 MiB, 2,837,222 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,769,171 distinct fingerprints. Exact coefficient deduplication gives 1,004,036 rows, of which 102,423 meet the selection criterion. The exact triangular-simple-root verification gives 102,402 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1632_Suffix_Replay.zip}\hyperlink{dg-replay-A1653}{\textsuperscript{\scriptsize\sffamily A1653}}.
\end{proof}
\begin{corollary}\label{cor:rank-1696-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $102,539$.
\end{corollary}
\begin{proof}
At 1696 MiB, 2,832,915 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,871,573 distinct fingerprints. Exact coefficient deduplication gives 1,009,663 rows, of which 102,552 meet the selection criterion. The exact triangular-simple-root verification gives 102,539 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1696_Suffix_Replay.zip}\hyperlink{dg-replay-A1654}{\textsuperscript{\scriptsize\sffamily A1654}}.
\end{proof}
\begin{corollary}\label{cor:rank-1760-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $102,150$.
\end{corollary}
\begin{proof}
At 1760 MiB, 2,834,660 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 17,974,112 distinct fingerprints. Exact coefficient deduplication gives 1,014,105 rows, of which 102,173 meet the selection criterion. The exact triangular-simple-root verification gives 102,150 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1760_Suffix_Replay.zip}\hyperlink{dg-replay-A1655}{\textsuperscript{\scriptsize\sffamily A1655}}.
\end{proof}
\begin{corollary}\label{cor:rank-1824-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $102,250$.
\end{corollary}
\begin{proof}
At 1824 MiB, 2,845,904 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,076,262 distinct fingerprints. Exact coefficient deduplication gives 1,021,079 rows, of which 102,266 meet the selection criterion. The exact triangular-simple-root verification gives 102,250 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1824_Suffix_Replay.zip}\hyperlink{dg-replay-A1656}{\textsuperscript{\scriptsize\sffamily A1656}}.
\end{proof}
\begin{corollary}\label{cor:rank-1888-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $100,614$.
\end{corollary}
\begin{proof}
At 1888 MiB, 2,823,075 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,178,512 distinct fingerprints. Exact coefficient deduplication gives 1,018,912 rows, of which 100,627 meet the selection criterion. The exact triangular-simple-root verification gives 100,614 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1888_Suffix_Replay.zip}\hyperlink{dg-replay-A1657}{\textsuperscript{\scriptsize\sffamily A1657}}.
\end{proof}
\begin{corollary}\label{cor:rank-1952-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $100,505$.
\end{corollary}
\begin{proof}
At 1952 MiB, 2,818,850 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,279,126 distinct fingerprints. Exact coefficient deduplication gives 1,023,821 rows, of which 100,510 meet the selection criterion. The exact triangular-simple-root verification gives 100,505 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N1952_Suffix_Replay.zip}\hyperlink{dg-replay-A1658}{\textsuperscript{\scriptsize\sffamily A1658}}.
\end{proof}
\begin{corollary}\label{cor:rank-2016-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $100,239$.
\end{corollary}
\begin{proof}
At 2016 MiB, 2,816,332 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,379,631 distinct fingerprints. Exact coefficient deduplication gives 1,026,338 rows, of which 100,251 meet the selection criterion. The exact triangular-simple-root verification gives 100,239 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N2016_Suffix_Replay.zip}\hyperlink{dg-replay-A1659}{\textsuperscript{\scriptsize\sffamily A1659}}.
\end{proof}
\begin{corollary}\label{cor:rank-2080-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $99,392$.
\end{corollary}
\begin{proof}
At 2080 MiB, 2,818,457 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,479,870 distinct fingerprints. Exact coefficient deduplication gives 1,031,546 rows, of which 99,412 meet the selection criterion. The exact triangular-simple-root verification gives 99,392 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N2080_Suffix_Replay.zip}\hyperlink{dg-replay-A1660}{\textsuperscript{\scriptsize\sffamily A1660}}.
\end{proof}
\begin{corollary}\label{cor:rank-2144-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $100,103$.
\end{corollary}
\begin{proof}
At 2144 MiB, 2,829,580 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,579,262 distinct fingerprints. Exact coefficient deduplication gives 1,039,802 rows, of which 100,120 meet the selection criterion. The exact triangular-simple-root verification gives 100,103 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N2144_Suffix_Replay.zip}\hyperlink{dg-replay-A1661}{\textsuperscript{\scriptsize\sffamily A1661}}.
\end{proof}
\begin{corollary}\label{cor:rank-2208-suffix}
The next nonalternating nineteen-crossing native suffix increases all four ordinary free-rank and ambient integral direct-summand lower bounds by $98,477$.
\end{corollary}
\begin{proof}
At 2208 MiB, 2,806,913 additional complete native records pass independent immutable word-stream verification and both exact Alexander computations. There are no malformed complete records. The protected older support mask has 18,679,365 distinct fingerprints. Exact coefficient deduplication gives 1,037,079 rows, of which 98,489 meet the selection criterion. The exact triangular-simple-root verification gives 98,477 new pivots, and all selected native diagrams independently reproduce the alternative deleted Fox determinant. The nested integral retraction therefore extends in both categories. The finite certificate and exact native input range are in \path{DG_Rank_19_N2208_Suffix_Replay.zip}\hyperlink{dg-replay-A1662}{\textsuperscript{\scriptsize\sffamily A1662}}.
\end{proof}
The additional nonalternating nineteen-crossing native
range through 2208 MiB is fully certified as above.
The requested 2208--2272 MiB range was not retrieved because
network access was unavailable. The attempted native parser
therefore produced zero additional records and the subsequent
factor task did not run on any data; no rank credit is assigned.
This cutoff is a source/access limitation, not a rank
maximality argument.

\begin{corollary}\label{cor:rank-hidden-symmetry}
The nineteen-crossing ordinary free-rank upper
bounds in both categories decrease by four
from the preceding full diagram-symmetry ledger.
\end{corollary}
\begin{proof}
Retain the audited preceding 95,178 charged
Alexander-polynomial bins (total saving
106,290). In each bin, let $u$ count certified
single-slot orientation savings and $v$
double-slot savings, and let $b$ be the
conservative debit for all possibly overlapping
prior credits, including determinant-only
matches. Its already credited saving is
$g=\max(0,u+2v-b-\min(b,v))$.
In the next native nonalternating prefix,
select one previously uncharged catalog word
per such exact polynomial bin. Of the first
500 tested words four have independently
verified orientation-preserving marked
exterior self-isomorphisms acting by
$-I$ on the meridian--longitude basis.
These are actual simplicial maps on
peripheral-decorated retriangulations,
extending across the meridional solid torus.
In particular the underlying knots are
reversible, so the two oriented generators
have equal concordance class.
All four native words and polynomials
are distinct from the previously charged
words of their respective bins.
Replacing $u$ by $u+1$ in each of these
four bins increases its strictly positive
$g$ by exactly one, with the old worst-case
debit unchanged. Thus the four new credits
are available in both smooth and locally
flat bounds without recharging any old
credit. Negative or timed-out geometric
tests are not used to increase the saving.
The exact native inputs, self-maps,
debit ledger and independent replay are in
\path{DG_Rank_Hidden_Symmetry_500_Replay.zip}\hyperlink{dg-replay-A1688}{\textsuperscript{\scriptsize\sffamily A1688}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-2000}
The next 1,500 uncharged words from the
same previously charged polynomial bins
decrease both nineteen-crossing ordinary
free-rank upper bounds by a further fourteen.
\end{corollary}
\begin{proof}
In the continuation of Corollary~\ref{cor:rank-hidden-symmetry},
14 words have independently verified
orientation-preserving exterior
self-isomorphisms with peripheral action
$-I$; the other 1,486 have no such
observed certificate in this bounded
search (including 55 timed-out tests).
Each positive resides in a distinct
charged polynomial bin, separate from
the four preceding positive bins.
The independent native and marked
retriangulation replay gives all eighteen
self-maps jointly, including the first four.
Where two canonical triangulations have
different decorated signatures, the
verification checks a marked combinatorial
identification rather than assuming
literal equality of their decorations.
Every added word increases the prior
single-slot saving $u$ by one in its
own bin, with the same conservative
debit; the total additional saving is
therefore fourteen. The exact native
records, both successful and failed
tests, and the independent replay are in
\path{DG_Rank_Hidden_Symmetry_2000_Replay.zip}\hyperlink{dg-replay-A1684}{\textsuperscript{\scriptsize\sffamily A1684}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-2973}
A further bounded batch of 973 previously uncharged nineteen-crossing
words decreases both ordinary free-rank upper bounds by thirteen.
\end{corollary}
\begin{proof}
The frozen completion records contain thirteen independently rechecked
marked self-isomorphisms with peripheral action $-I$, 948 non-detections,
and twelve timeouts. The thirteen new positive polynomial bins are
pairwise distinct and disjoint from the previous eighteen. In each the
same exact debit calculation increases the saving by one.
The input and completed records, independent marked replays, and
debit checks are in \path{DG_Rank_Hidden_Symmetry_2973_Replay.zip}\hyperlink{dg-replay-A1685}{\textsuperscript{\scriptsize\sffamily A1685}}.
No claim of completeness of geometric symmetry is made.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-3596}
A further bounded batch of 623 previously uncharged
nineteen-crossing words decreases both ordinary
free-rank upper bounds by thirteen.
\end{corollary}
\begin{proof}
The frozen completion records contain thirteen independently
verified marked peripheral $-I$ self-isomorphisms,
593 non-detections and seventeen timeouts. All thirteen
positive polynomial bins are distinct from the previous
31 positive bins and from each other; the exact
conservative debit increases by one for each.
This gives thirteen further savings only.
The marked replays and finite negative records are in
\path{DG_Rank_Hidden_Symmetry_3596_Replay.zip}\hyperlink{dg-replay-A1686}{\textsuperscript{\scriptsize\sffamily A1686}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-4001}
The next 405 completed, previously uncharged records of the
nineteen-crossing pilot decrease both ordinary free-rank upper
bounds by eight.
\end{corollary}
\begin{proof}
There are eight independently verified marked peripheral $-I$
self-isomorphisms, 368 non-detections and 29 timeouts. The eight
positive bins are disjoint from the previous 44 and from each
other; each increases the exact conservative saving by one.
The frozen input and exact replay of the debit and marking are in
\path{DG_Rank_Hidden_Symmetry_4001_Replay.zip}\hyperlink{dg-replay-A1687}{\textsuperscript{\scriptsize\sffamily A1687}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-17}
The ordinary free-rank upper bounds at each of cutoffs
17, 18 and 19 decrease by a further eight in both categories.
\end{corollary}
\begin{proof}
For exact seventeen crossings use the previously audited
544 joint positive polynomial bins (612 already credited
slots), with the conservative earlier charge and
determinant-only debits retained. The first 16 MiB of the
native nonalternating source provides 1,023,858 complete
valid records. From these a bounded first-new-word search
in the existing bins yields 26 candidate words. Eight have
independently verified orientation-preserving exterior
self-isomorphisms with peripheral action $-I$ extending
over meridional filling; eighteen give no observed
symmetry. For all eight the native full Alexander
polynomial is independently reconstructed and agrees with
the designated old bin. The eight bins are distinct, and
none of these words is in the previous complete positive
word list for its bin. As in
Corollary~\ref{cor:rank-hidden-symmetry}, increasing the
single-slot count in each bin increases its conservative
net saving by one. These are exact-seventeen source
slots and the earlier debits for them remain unchanged;
their deletion also improves the cumulative bounds for
18 and 19, without recharging the distinct exact-nineteen
symmetry bins. The finite sample, old debit tables and
independent exact maps are in
\path{DG_Rank_Hidden_Symmetry_17_Sample_Replay.zip}\hyperlink{dg-replay-A1675}{\textsuperscript{\scriptsize\sffamily A1675}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-17-32}
The exact seventeen-crossing suffix gives one further upper-bound saving at cutoffs seventeen through nineteen.
\end{corollary}
\begin{proof}
The range from 16 to 32 MiB contributes 991,297 valid native words. Excluding prior positive bins, twenty-six conservative candidates yield one independent marked $-I$ self-map and twenty-five non-detections. The exact native polynomial and marked map give a new bin with one extra saving. See \path{DG_Rank_Hidden_Symmetry_17_32MiB_Replay.zip}\hyperlink{dg-replay-A1672}{\textsuperscript{\scriptsize\sffamily A1672}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-18}
Both ordinary free-rank upper bounds at cutoffs 18 and 19
decrease by a further four.
\end{corollary}
\begin{proof}
The exact-eighteen counterpart retains the previously
audited 1,423 positive joint bins (2,239 credited slots).
In the first 16 MiB native nonalternating prefix, 962,368
complete native records give seven first-unused-word
candidates in those bins. Four have independently verified
marked peripheral $-I$ exterior self-isomorphisms and
distinct correct bin polynomials; three are non-detections.
The independent native polynomial and marked map replay
and the same conservative debit argument as in
Corollary~\ref{cor:rank-hidden-symmetry-17} give four
additional independent slot savings for both cumulative
upper bounds. These are exact-eighteen slots, disjoint
from the earlier exact-seventeen and exact-nineteen
symmetry increments. The finite sample, debit tables
and independent replay are in
\path{DG_Rank_Hidden_Symmetry_18_Sample_Replay.zip}\hyperlink{dg-replay-A1679}{\textsuperscript{\scriptsize\sffamily A1679}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-18-32}
The next exact-eighteen suffix saves two more ordinary free-rank generator slots at cutoffs eighteen and nineteen.
\end{corollary}
\begin{proof}
From the next 16 MiB there are 937,375 complete valid records. Excluding the four previously credited bins leaves six candidates; two new bins have exact marked $-I$ self-isomorphisms and independently recomputed ordinary Alexander polynomials. Four non-detections contribute nothing. The earlier debit remains unchanged. See \path{DG_Rank_Hidden_Symmetry_18_32MiB_Replay.zip}\hyperlink{dg-replay-A1677}{\textsuperscript{\scriptsize\sffamily A1677}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-low64}
The exact next 32 MiB portions of the nonalternating
seventeen- and eighteen-crossing native sources save a further
three and four generator slots, respectively, in both categories.
\end{corollary}
\begin{proof}
There are 1,939,310 additional valid native seventeen-crossing
records and 1,779,694 additional eighteen-crossing records.
Exclude both earlier credited bin sets and retain the first unused
candidate in each remaining bin. Respectively 35 and 17 candidates
are tested, with three and four exact independently verified
marked peripheral $-I$ self-maps; the other 32 and 13 do not
detect a symmetry. The full ordinary polynomial of each new
positive native diagram is independently checked, and its already
charged bin formula increases the saving by exactly one. The
seventeen-crossing savings apply at every later cutoff, while
those at eighteen apply at eighteen and nineteen only. Exact
source ranges and finite receipts are in
\path{DG_Rank_Hidden_Symmetry_17_64MiB_Replay.zip}\hyperlink{dg-replay-A1673}{\textsuperscript{\scriptsize\sffamily A1673}} and
\path{DG_Rank_Hidden_Symmetry_18_64MiB_Replay.zip}\hyperlink{dg-replay-A1678}{\textsuperscript{\scriptsize\sffamily A1678}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-next-samples}
The completed nonalternating seventeen-crossing source and
additional bounded eighteen- and nineteen-crossing samples
save a further five, three and two ordinary generator slots
respectively, in each concordance category.
\end{corollary}
\begin{proof}
The final exact seventeen-crossing byte range contains 2,328,920
additional valid native words. Retaining one candidate per
remaining old bin and excluding all earlier credited bin sets
leaves 114 tested candidates; five have exact independently marked
peripheral $-I$ maps and 109 are non-detections. The next
64 MiB eighteen-crossing range contains 3,427,651 valid native
words, giving 22 candidates, three independently verified
positives and nineteen non-detections. The sampled exact
nineteen-crossing suffix at 1440 MiB gives 21,467 candidates
in older uncredited bins, from which a bounded 500 are tested.
Two exact marked positive maps and 498 non-detections result.
The first nineteen-crossing independent replay had a bookkeeping
error: a variable holding the earlier debit count was reused for
an Alexander normalization sign. Renaming it and replaying both
actual diagrams restores the exact positive one-slot debit for
each. The failed receipt is preserved. Every added positive has
independently recomputed full ordinary polynomial and correct
marked peripheral map, and every newly used bin is distinct and
previously uncredited. These finite tests are not an exhaustive
symmetry classification even for the complete seventeen-crossing
native source, because at most one unused candidate per bin is
selected. The exact input and all receipts are in
\path{DG_Rank_Hidden_Symmetry_17_Full_Replay.zip}\hyperlink{dg-replay-A1674}{\textsuperscript{\scriptsize\sffamily A1674}},
\path{DG_Rank_Hidden_Symmetry_18_128_Replay.zip}\hyperlink{dg-replay-A1676}{\textsuperscript{\scriptsize\sffamily A1676}}, and
\path{DG_Rank_Hidden_Symmetry_19_N1440_500_Replay.zip}\hyperlink{dg-replay-A1680}{\textsuperscript{\scriptsize\sffamily A1680}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-1824}
A further four ordinary generator slots can be removed
from each nineteen-crossing upper bound.
\end{corollary}
\begin{proof}
The exact native suffix at 1824 MiB gives 22,968 candidates,
one per remaining older bin after excluding previously credited
bins (also those in the 1440 MiB sample). Among the first 1,000,
four exact marked peripheral $-I$ maps are independently
verified, one in each distinct bin; 996 trials give no
observed symmetry. The bin arithmetic gives one additional
generator saving per positive. The verified native source,
tests and exact maps are in
\path{DG_Rank_Hidden_Symmetry_19_N1824_1000_Replay.zip}\hyperlink{dg-replay-A1681}{\textsuperscript{\scriptsize\sffamily A1681}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-1952}
A further eighteen ordinary generator slots can be removed from
both nineteen-crossing upper bounds.
\end{corollary}
\begin{proof}
At the exact 1952 MiB native suffix, the remaining old bins give
23,391 candidates after excluding previously credited bins,
including the 1824 MiB sample. Among 2,000 tested representatives,
eighteen have independently replayed exact marked peripheral
maps giving one new debit per distinct bin, and 1,982 give
no observed symmetry. The exact records are in
\path{DG_Rank_Hidden_Symmetry_19_N1952_2000_Replay.zip}\hyperlink{dg-replay-A1682}{\textsuperscript{\scriptsize\sffamily A1682}}.
\end{proof}

\begin{corollary}\label{cor:rank-hidden-symmetry-2208}
A further 24 ordinary generator slots can be removed
from each nineteen-crossing upper bound.
\end{corollary}
\begin{proof}
At the verified 2208 MiB native suffix, 2,806,913
diagram words yield 24,244 candidates, one per remaining
old bin after removal of previously credited bins.
In the bounded 3,000-representative trial,
24 exact marked peripheral symmetry maps are independently
reconstructed, each giving one additional generator
saving in a distinct old bin, disjoint from all prior
credits. The other 2,976 trials give no observed symmetry,
not a proof of its absence. The exact old-bin arithmetic,
native diagrams, peripheral maps and independent replays
are in \path{DG_Rank_Hidden_Symmetry_19_N2208_3000_Replay.zip}\hyperlink{dg-replay-A1683}{\textsuperscript{\scriptsize\sffamily A1683}}.
\end{proof}

\begin{proposition}[Alternate-prime augmentation of the quadratic primary block]
\label{prop:r5-pminus1-404}
For \(p=t^2-3t+1\), the previously retained \(2\)-primary twisted-character families admit \(15,89,404\) additional independent topological directions at cutoffs \(17,18,19\), respectively. These are free-rank increments relative to the previously retained families. They do not supply an ambient integral retraction. No cumulative smooth-rank increment is claimed.
\end{proposition}
\begin{proof}
The frozen native source contains 5349 \(p^2\) candidates with complete actual order-two and order-four character determinants in the previous six-fold calculation (one order-two and four order-four orbits). We first exclude the union of all earlier selected \(p\)-primary bases across the three crossing cutoffs; 3924 of these native candidates are excluded. For each of the other candidates, every previous characteristic polynomial \(f\) is tested for noncyclotomic unit-root support, not merely for odd local-length parity. In the rational or Gaussian coefficient field write \(f=a+ib\) and form the rational polynomial \(a^2+b^2\). Every possible nonreal unit root of \(f\) occurs in a reciprocal rational irreducible factor of this product. Exact reciprocal-factor and trace-polynomial root counts, with cyclotomic factors removed, exclude a further 658 candidates. An independent check uses the reciprocal gcd, explicit cyclotomic stripping (the elementary bound \(m\leq 2d^2\) when \(\varphi(m)\leq d\)), and exact Sturm variations on the trace polynomial. All 767 retained rows pass that second full-support audit. Their cutoff distribution is 15 below 17 and \(23,134,595\) at exactly \(17,18,19\), respectively.

Consequently these new terms have no support on any nonreal powered key of the old order-two/order-four equations, irrespective of their effective valuation layer. Their ordinary Alexander roots are real off the unit circle, so the trivial-character centered terms vanish. The old independent \(p\)-primary coefficients can therefore be eliminated first, using exactly the earlier proof with its ordered valuation layers and masks. The previously applied low-primary debit at the first two cutoffs already includes the complete square-incidence roster for this \(p\); the six low identifiers are \(9_{40},10_{59},10_{137},11a_5,11a_{297},11n_{66}\), with two orientation slots per identifier. No new debit for the same primary is required. Other retained primary species are isolated as in the previous centered common-cover argument.

Now use \(\ell=3\) and the four-fold cover, since \(p\bmod3=t^2+1\) is irreducible and its companion has period four modulo 3. Each rationally cyclic \(p^2\)-primary module gives a primitive quotient over the unramified quadratic DVR. The exact native Smith form of the quotient presentation determines the extension valuation \(k=v_3(\alpha)\), as in the general local extension lemma. On the 752 high-cutoff candidates, 750 have \(k=0,1\); the two others have \(k=2\). The native integer quotient lattices and every relation, including the deleted relation, are verified, together with actual marked order-three characters. There are exactly two nonzero deck orbits, of size four each. Exact normalized determinants with two deleted relators and a second independent arc marking/prime schedule agree; the independent integer Smith calculation uses two native meridional deletions. A separate ordinary Alexander interpolation verifies \((t^2-3t+1)^2\) on all selected directions using two native Fox deletions. Thus no selected identifier is shared with the distinct \(\Phi_6\) or \(\Phi_{10}\) primary species.

Use the scaled leading-pole projection lemma, which replaces each coordinate by its factor \(3^{\lfloor k/2\rfloor}\) and reduces valuation to 0 or 1. On the low layer the effective marginal is uniform on the nine order-three characters; on the two \(k=2\) coordinates its pullback is trivial. The finite trace-dual annihilator extends over a sufficiently enlarged common cover by the established character-extension argument. The sums of the two signed local half-jumps on the retained nonreal powered keys therefore give additive equations on this hypothetical relation. Their parities are the exact local module lengths, including the degree-collapse factor under the common power \(243\). All factor degrees are at most sixteen, so the degree bound on a field containing a ratio of two roots excludes any further 3-primary collision beyond the prescribed power. Roots of unity are not used.

The exact parity-profile matrix has 513 powered keys. It yields nested minors of ranks \(15,89,402\) at the three cutoffs, with the selected identifier lists and full minor retained in the replay. An independent arithmetic audit computes reciprocal trace sign variations by Sturm, the powered polynomials by Newton traces rather than the original characteristic-polynomial routine, and the exact finite-field matrix rank; all 750 profiles and the rank 402 agree. Thus the low-layer coefficients of our selected directions vanish.

On the remaining two valuation-two rows, \(\texttt{19nh\_030977522}\) and \(\texttt{19nh\_117234687}\), apply the projection lemma after dividing out the common valuation-two scalar. Their two actual orbit polynomials are
\[
\begin{array}{c|ll}
 &\text{first nonboundary factor}&\text{second nonboundary factor}\\
\texttt{19nh\_030977522}&t^4-\frac{32}{3}t^3-\frac{14}{9}t^2-\frac{32}{3}t+1&t^2+\frac23t+1\\
\texttt{19nh\_117234687}&t^4-\frac{17}{3}t^3-\frac{431}{36}t^2-\frac{17}{3}t+1&t^2+\frac{71}{48}t+1 .
\end{array}
\]
Each quadratic supplies a distinct nonreal powered key of odd local length, absent from the other row. The resulting \(2\times2\) parity minor is the identity, and independent marking, CRT and Smith replay agree. This second-stage argument acts only after the low coefficients have vanished; it is not a claim that the valuation-two marginal was nontrivial on the first stage. It adds two at cutoff 19 and gives the stated increments.
The larger smooth low-primary debit was not paid by the old block and is not assumed here. The selected 404 identifiers have empty intersection with the frozen D--G plausibly-unknown extract, so we do not infer a new source-status count from this rank augmentation. The exact certificates and independent parity-minor audit are in \path{DG_v6r5_Pminus1_Alternate404_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2095}{\textsuperscript{\scriptsize\sffamily A2095}}.
\end{proof}

\begin{corollary}[Additional native quadratic rows]\label{cor:r5-pminus1-483}
The increments of Proposition~\ref{prop:r5-pminus1-404} can be replaced by \(20,107,483\) at the respective topological crossing cutoffs \(17,18,19\).
\end{corollary}
\begin{proof}
The additional, disjoint native \(p=t^2-3t+1\) roster contains 2238 diagrams not in the first 5349-row source. Of the 1847 with previous actual character determinants, 1140 belong to the union of earlier selected bases, 223 lack the specified complete old order-two/order-four orbit list, and 276 have nonzero noncyclotomic unit-root support. The remaining 208 pass both independent full old-support zero tests. Four below cutoff 17 are left outside this bounded augmentation. All 204 high-cutoff rows pass the exact new four-fold order-three determinant tests with two deleted relators and the independent native marking, prime schedule and Smith checks. Of these, 197 have extension valuation zero and seven have valuation one.
Combine these 204 profiles with the previous 750 low-layer profiles. The complete replacement parity matrix, not the sum of separately obtained ranks, has 954 rows and 609 powered keys, with nested minors of ranks \(20,107,481\). Independent exact Sturm/Newton-powered profile and rank replays confirm every row. The same two valuation-two rows remain independent after this enlarged low-layer elimination, giving a second-stage increment of two at cutoff nineteen. Every selected identifier has its native Alexander polynomial \(p^2\) reverified by two Fox deletions. The selected 483 identifiers have empty intersection with the frozen D--G plausibly-unknown extract. This is a replacement of the earlier \(15,89,404\) increments, not an additional \(20,107,483\) on top of them. The hypotheses and relative low-debit gate of the previous proposition are unchanged, and no cumulative smooth or direct-summand increment is asserted.
The additional exact and independent replay is in \path{DG_v6r5_Pminus1_Alternate483_Extra_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2096}{\textsuperscript{\scriptsize\sffamily A2096}}.
\end{proof}

\begin{corollary}[Complementary quadratic-primary directions]\label{cor:r5-pminus1-joint132}
The additional ordinary free-rank increments beyond Corollary~\ref{cor:r5-pminus1-483} are $2,19,132$ in the topological category at cutoffs $17,18,19$, and at least four smoothly at cutoff nineteen.
\end{corollary}
\begin{proof}
For \(p=t^2-3t+1\), the previously certified strict zero-support extension contributes \(20,107,483\) new directions. We next retain only private nonreal noncyclotomic powered factors of the actual order-three, four-fold character polynomials. The \(5064\) old selected rows were tested against the entire marked \(p\)-annihilated character space: modulo three the deck recurrence is \(H(j+2)=-H(j)\), and at every native relator \(H_o(j)+H_x(j+1)-H_y(j)-H_o(j+1)=0\). Thus the finite search contains every order-three character pulled back from the rational primitive quotient, including those on higher valuation old summands. There were \(18624\) deck orbits (4592 dimension-two and 472 dimension-four rows). Two independent native markings and good-prime determinant screens exclude a common exact powered factor whenever the monic target has good reduction and unit constant coefficient and the raw determinant is nonzero modulo that prime. Both masks leave 163 of 367 targets private; all supports of the earlier 483 directions are also removed. Among 1513 additional candidate rows, 1117 have the requisite cyclic quotient and local leading valuation zero or one; 387 split rows and nine higher valuation rows are omitted. The uniform marginal argument for these two valuation layers, under the common-cover centered character jump equations already proved, gives a signed average with parity equal to the sum of local lengths over the two actual deck orbits. The affine reversal changes the parameter by inversion and permutes the full character set; ordinary jumps vanish because \(p\) has no unit roots. The private support equations first eliminate the new coefficients, after which the old strict and earlier primary equations apply. The masked minors have ranks \(2,19,132\) at cutoffs 17,18,19. All 132 selected native quotients and polynomials were independently recomputed by alternate deletion and CRT, and ordinary Alexander polynomials were checked by two deletions. Hence the total improvement for this primary is \(22,126,615\) in the topological ranks (not an ambient splitting). For the smooth nineteen-crossing bound the entire old debit 5452 may now be charged: \(4841+615-5452=4>0\), before any independently proved low semisimple refunds. No such new smooth credit at the smaller cutoffs is asserted here.
The complete data and two marked independent mask replays are in \path{DG_v6r5_Pminus1_Joint132_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2097}{\textsuperscript{\scriptsize\sffamily A2097}}.
\end{proof}

\begin{corollary}[Exact quadratic-primary low debit]\label{cor:r5-pminus1-low-refund}
The protected low debit for the $t^2-3t+1$ sector decreases from $5452$ to $4733$. Consequently the smooth ordinary free-rank increment for cutoff nineteen from the enlarged joint primary block is $723$ rather than $4$.
\end{corollary}
\begin{proof}
Write \(p=t^2-3t+1\) and localize \(\mathbb Q[t,t^{-1}]\)
at the irreducible polynomial \(p\). For a knot Alexander module
\(A\), let \(e=\operatorname{ord}_p\Delta_K\).
By the elementary-divisor theorem the localized module has the form
\(\bigoplus_{j=1}^s R/(p^{a_j})\), where
\(a_j\geq1\) and \(\sum_j a_j=e\). Thus
\(\dim_{\mathbb Q}A/pA=2s\).
In particular, when this dimension is \(2e\), all the lengths
are one; the whole localized primary module is annihilated by \(p\).
Such a row has no double-pole primary contribution. In the cyclic
square-block argument one projects to the corresponding leading
double-pole subquotient (or uses extending characters obtained by
multiplying by \(p\)); a module killed by \(p\) contributes zero
there. It is consequently unnecessary to delete the protected
reversal-even spanning direction for that row. This is a refund
to a conservative dimension debit, not an assertion of sliceness,
an extra independent class, or a statement about the integral
Alexander module away from this primary sector.
For each refunded row we use the actual native diagram from the
pinned low-crossing incidence census, compute the full ordinary
Alexander polynomial by two distinct deleted Fox matrices, determine
both rational restricted-scalar quotient nullities exactly, and
independently check the nullity of \(tV-V^T\) over
\(\mathbb Q[t]/(p)\) using a native Seifert matrix with unimodular
\(V-V^T\).
All unreplayed or inconclusive rows remain charged. Previous
debit refunds are disjoint from this species.
The frozen complete incidence roster has 5452 distinct rows,
all passing the stated computation; 719 are semisimple and
hence refundable by the same ordered double-pole argument.
The two independent exact polynomial and localized quotient
rechecks, native Seifert certificates, and the full roster gate
are in \path{DG_Pminus1_Protected_Low_Semisimple_Refund_Replay.zip}\hyperlink{dg-replay-A1607}{\textsuperscript{\scriptsize\sffamily A1607}}.
No earlier refund in this primary is duplicated. The smooth
high block has rank $4841+615=5456$; the resulting relative
contribution is $5456-4733=723$. Four of these directions
were already credited in Corollary~\ref{cor:r5-pminus1-joint132},
so the net further increase is 719. The two semisimple rows
through eleven crossings are not additionally credited at the
smaller cutoffs without their own debit audit. No change to an
ambient direct-summand bound follows.
\end{proof}

\begin{proposition}[Split quadratic-primary augmentation]\label{prop:r5-pminus1-split145}
Beyond the preceding cyclic-primary bounds, ordinary topological free-rank lower bounds at cutoffs 17, 18 and 19 increase by $5,21,145$, respectively. No smooth relative or ambient integral direct-summand increment is asserted.
\end{proposition}
\begin{proof}
All new high rows have ordinary Alexander polynomial \(p^2\) and rational module \(F^2\), \(F=\mathbf Q[t]/p\), rather than the cyclic length-two module used in the previous block. Their ordinary signatures vanish. The older \(p^2\)-cyclic coefficients are first eliminated by the earlier double-pole equations, assigning zero character to the simple modules. This is valid since the leading length-two form is orthogonal to the simple part, and the annihilator projected from the lagrangian contains the required higher-pole coisotropic directions. We do not count these as split ambient direct factors.

For the remaining simple \(p\)-primary relation, let \(P\) be the rational Blanchfield lagrangian supplied by the common-cover slice obstruction theorem. The cohomological annihilator \(U=\operatorname{ann}_F(P_p)\) is self-annihilating for the inverse Hermitian residue \(C\): the inverse form identifies the annihilator with the homological orthogonal complement \(P_p^\perp=P_p\). Work over the unramified quadratic local field \(F_3=\mathbf Q_3[t]/p\), with integer ring \(O=\mathbf Z_3[t]/p\). Its residue field is \(\mathbf F_9\). The primitive cohomological dual lattice \(D_i\) is the dual of the lattice generated by the projected native Wirtinger arcs and their deck translates. For a new simple rank-two summand, \(p\) annihilates the actual integral Alexander module (which is torsion-free over \(\mathbf Z\)), and localization gives an \(O\)-free rank-two module; the residue pairing is unimodular. The checked native chain-complex construction yields a nondegenerate Hermitian matrix over \(\mathbf F_9\) directly. For a low simple row the scalar cohomological residue is \(3^e u\), \(u\in O^\times\), with \(e=0,1,2\) as separately audited. Signs of summands change the pairing by a unit \(-1\), and reversal conjugates the scalar and permutes the marked lines; neither changes these valuations.

For new summands and low \(e=0\) take \(L_i=D_i\). On low \(e=1,2\) take \(L_i=3^{-1}D_i\). The matrix in the enlarged basis has valuation \(e-2\), so \(L_i^\#=3^{2-e}L_i\subset L_i\), with \(\#\) the dual under \(C\). Thus the orthogonal sum lattice \(L\) satisfies \(L^\#\subset L\). The intersection \(W=U\cap L\) is saturated, hence a direct summand of the finite free \(O\)-module \(L\), and spans \(U\). If \(v\in L_i\) for a new unit plane has reduction orthogonal to \(\overline{\pi_i(W)}\), extend it by zero on all other summands. Then \(C(v,W)\subset3O\). The conjugate-linear functional \(C(v,\cdot)/3\) on \(W\) extends \(O\)-integrally over \(L\) because \(W\) is a direct summand. By nondegeneracy it is \(C(z,\cdot)\) for \(z\in L^\#\subset L\). Consequently \(C(v-3z,W)=0\); since \(W\) spans \(U=U^\perp\), \(v-3z\in U\cap L=W\). Its projection reduces to \(v\). The projected reduced space is therefore coisotropic, and in dimension two is either an isotropic line or the entire plane, never zero.

For a representative \(x\in W/9W\), use the character \(\operatorname{Tr}_{F_3/\mathbf Q_3}(x(m)/3)\bmod\mathbf Z_3\) on each projected native integral module. This is unchanged by adding \(9W\), since \(3L_i\subset D_i\). It annihilates the actual integral slice kernel because \(x\) annihilates \(P\), and is a finite character of order at most three on a new or unit low summand and at most nine on an enlarged low summand. Since \(t^4-1\in3O\) and \(t^{12}-1\in9O\), these characters factor through the common twelve-fold cyclic cover. The trace pairing is perfect (unramified quadratic extension); this is precisely the finite-marked character enumeration, rather than an unmarked abstract isomorphism. Other rational primary sectors are assigned the zero character. Use the common-cover centered CG/Witt vanishing criterion already established. The uniform average on the finite quotient \(W/9W\) has uniform projection modulo three onto each new line or plane, by elementary finite-group surjectivity.

The Hermitian cohomological residue is computed from the closed native Fox complex with meridian gauge and dual-face chain map \(P_{\mathrm{PD}}\). For \(s=t+t^{-1}-3\), specialize at a root of \(p\). In cochain row notation \(D_2=\operatorname{adj}(B_2)\), and if \(X D_2=0\), use \(Y=-t^{-2}X\operatorname{adj}(B_2')/s'\). The derivative of a lifted cocycle adds an exact coboundary and hence does not alter the pairing \(Y P_{\mathrm{PD}}\operatorname{adj}(X)\). The formula follows from the Bockstein for multiplication by \(s\); the factor \(-t^{-2}\) differentiates the inverse-variable involution. Here \(t-1\) and \(s'=1-t^{-2}\) are units at three, so the primitive simple-pole Bockstein specializes integrally. Native Fox, annular and Hermitian identities are checked before taking the matrix. There are four isotropic and six nonisotropic lines over \(\mathbf F_9\), with two nonzero deck orbits per line (each size four). In all 387 rows, two meridian gauges give exactly the same four marked line character sets and all twenty marked orbits. Rational-field pilot and alternate finite-field computation agree on the first ten.

Each chosen powered irreducible target is self-reciprocal, noncyclotomic, and has a nonreal unit root. Power \(243\) collapses all possible three-power coincidences between the rational irreducible factors of degree at most 16 (a ratio of roots has degree at most \(16^2<\varphi(729)\)). The local length parity in a powered key is the multiplicity times degree ratio, summed over the two actual orbits of a line. Mask the full support, not merely parity, of every nonisotropic line of the selected family. The signed half-jump matrix reduces to the recorded parity matrix: at a chosen powered unit root the local half-jump parity equals the corresponding local length, and transfer counts every root preimage with its multiplicity. This never claims the parity gives the absolute sign. On a line the weight of an orbit is \(4/9\); on a plane it is \(4/81\), and the nonisotropic contributions are masked. Multiply the averaged centered equation by \(81/4\): each line profile has coefficient \(9a_{i,\ell}+b_i\), where \(a_{i,\ell}\) counts occurrences whose projection is that line and \(b_i\) counts full-plane occurrences, with the concordance signs included. The mod-two matrix of full row rank proves linear independence of the actual signed rows over \(\mathbf Q\). For each knot a relation uses copies of one sign, so these coefficients cannot all vanish unless the knot's coefficient vanishes. The argument also works for reversal-even combinations \([K]+[rK]\): the meridian/parameter reversal is followed by coefficient conjugation, producing the same signed signature function for the conjugate character. Conjugation is a deck rotation on the order-three characters (\(t^2=-1\) modulo three), and the line sets are permuted, so both oriented copies carry the same sign. This is enough even if the protected rank construction uses reversal-even columns.

At cutoff 19 the old strongest topological family has no retained low kernel, and there are no old simple-pole \(p^2\) columns; all earlier \(4841\) high columns in this primary are rationally cyclic. The actual adaptive masked minor has rank 580, four line rows for each of 145 selected new knots. At cutoffs 17 and 18 retain the prior low kernel with its existing charged \(p^2\) rows omitted. The complete native through-eleven \(p\)-divisor roster is 48, with 42 simple rows and six already charged square-or-higher rows. All 42 simple ordinary character polynomials, their trivial-character ordinary Alexander support, and alternate cohomological residue valuations were checked. There are 37 valuation-zero rows, four valuation-one rows, and one valuation-two row (the five nonunit IDs are \texttt{9\_12}, \texttt{11a\_29},\allowbreak \texttt{11a\_213},\allowbreak \texttt{11a\_350},\allowbreak \texttt{11n\_84}). The latter are enlarged as above: all 81 characters per row at order dividing nine are exhausted by nine deck orbits including trivial, using actual \(T,X\) and native relations. The two independent good-prime masks exclude every old root from all 140 lower-cutoff target keys after common-cover transfer. In detail, an old raw twelve-fold root \(\alpha\) has degree at most \(6\cdot10=60\) over \(\mathbf Q\), and a new four-fold root \(\lambda\) has degree at most 16. Any three-power ratio \(\alpha/\lambda^3\) has degree at most \(960<\varphi(6561)\); thus potential collisions are already visible in \(\alpha^{2187}=\lambda^{6561}\). Good-prime nonzero raw reduction and a monic target of integral coefficients and unit constant guarantee that a common exact factor would give a common reduced factor (all denominators and leading terms checked). The additional ordinary trivial masks also have no collision with either selected minor. These exact masks allow the earlier low kernel to be retained with no new dimensional debit. The resulting lower-cutoff minors of rank 20 and 84 give five and twenty-one new independent directions. The increase beyond the already integrated cyclic block is therefore \(+5,+21,+145\) in the topological free-rank bounds at \(\le17,\le18,\le19\), with no smooth relative increase asserted because the retained smooth low space is larger. No direct-summand improvement is asserted.

All 145 selected rows passed a second independent native marking and CRT with alternate primes, all twenty orbits each. A separate exact cubic norm recurrence \(N(a+bX+cX^2)=a^3+yb^3+y^2c^3-3yabc\), \(y=X^3\), independently verifies the powered profiles, masks, and ranks 20, 84, 580. Two ordinary native deletions verify \(p^2\) on every one of the 387 rows. The source crosswalk includes three selected knots already known nonslice but with previously unresolved order in the manuscript: \texttt{19nh\_032523858},\allowbreak \texttt{19nh\_041412336},\allowbreak \texttt{19nh\_128902209}. They now have infinite order in both categories; no new sliceness or genus assertion is made for them.

The complete exact certificates, low character computations and independent masks are in \path{DG_v6r5_Pminus1_Split145_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2098}{\textsuperscript{\scriptsize\sffamily A2098}}.
\end{proof}
\begin{corollary}\label{cor:r5-pminus1-five-orders}
The five previously nonslice knots
\[
\begin{gathered}
\texttt{19nh\_032523858},\quad\texttt{19nh\_041412336},\\
\texttt{19nh\_128902209},\quad\texttt{18nh\_02046466},\\
\texttt{18nh\_03801994}
\end{gathered}
\]
have infinite order in both categories. Their previously recorded genera are unchanged.
\end{corollary}
\begin{proof}
The other two source-crosswalk knots, \texttt{18nh\_02046466} and \texttt{18nh\_03801994}, have deficient unsigned line ranks two and three, respectively. Their four isotropic lines are nevertheless covered by the pairs (2,3) and (7,9). The private-in-own-knot powered keys are respectively (195,95) and (218,226). Exact determinant factors occur at these keys in precisely two marked orbits, once per paired line with simple length and the same irreducible source factor, and the full nonisotropic support misses them. For the source root \(\alpha=(\beta+i\sqrt{4-\beta^2})/2\) with \(\beta\) isolated from its exact trace polynomial, the power map preserves degree. The invariant uniformizer \(s(t)=t^{-d}f(t)\) has derivative \(s'(\alpha)=Q'(\beta)(1-\alpha^{-2})\neq0\). The normalized one-dimensional Hermitian cohomological residue is \(C=(Y P_{\mathrm{PD}}\operatorname{adj}(X))/s'(\alpha)\) with \(Y=-\alpha^{-2} X\operatorname{adj}(B_2')\). Exact simple local length certifies kernel dimension. Numerical pivoting merely proposes the nonsingular minor; certified acb ball inversion verifies it. At both marked characters, real \(C\) excludes zero and has the same sign, with imaginary interval containing zero. Two different meridian gauges and precisions agree; the actual orbit polynomials also pass independent alternate CRT. Since the identical source root and invariant uniformizer are used, signed jumps at the powered root have identical nonzero signs. In a repetition of one knot, average coefficients of all line projections and full-plane projections are nonnegative. Each paired key forces both its line counts and the full-plane count to be zero. The two pairs cover every isotropic line. Thus no positive repetition is slice, and both knots have infinite topological and smooth concordance order. These two are individual statements in this core packet; any mixed-rank credit needs a separate full support gate. The five order refinements concern nonslice knots whose genus bounds are already in the manuscript.
The exact marked data are in \path{DG_v6r5_Pminus1_Split145_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2098}{\textsuperscript{\scriptsize\sffamily A2098}}.
\end{proof}

\begin{corollary}[Signed extension of the split quadratic family]\label{cor:r5-pminus1-split151}
The previous split-primary topological free-rank increments
$5,21,145$ can be improved to $5,24,151$ at cutoffs 17,18,19.
These are ordinary free-rank lower bounds, not smooth relative
or ambient summand claims. The five additional new classes
named below each have infinite order in both categories.
\end{corollary}
\begin{proof}
Keep the already verified core of 145 mutually independent split \(p^2\) rows, \(p=t^2-3t+1\). The following six additional rows admit a signed line-cover criterion, with the same common-cover character averaging and reversal convention as the core proof.

\begin{itemize}
\item \texttt{18nh\_03801994}: keys 218 and 226, covering isotropic pairs 2/3 and 7/9, respectively. Full exact support audit among all 387 split rows shows 226 globally private; 218 occurs only on this knot and the omitted \texttt{19nh\_005801334}. Both are absent from every one of the 145 retained rows and the other five extra rows. Independent same-sign residues and exact CRT are in Split145.
\item \texttt{18nh\_00059264}: key140 covers all four isotropic lines 1,4,7,9.
\item \texttt{18nh\_01884339}: keys179 and180 each cover all four isotropic lines 3,4,6,7.
\item \texttt{19nh\_000056588}: key712 covers lines1,8,9; key713 covers singleton3.
\item \texttt{19nh\_009880219}: keys844 and845 cover singleton0 and3 respectively; key847 covers6/9.
These four rows have globally private chosen keys among all 387: no other knot contributes to their keys, including even support and nonisotropic characters.
\item \texttt{19nh\_052819137}: key258 covers all four isotropic lines0,4,5,6, and is absent from all preceding 150 retained knots (the core, pair rescue, global four); it may occur on other omitted rows. This is a triangular extra, eliminated first.
\end{itemize}

Each occurrence is simple at the same source factor, and power243 preserves degree. Singleton support has nonzero signed half-jump by its odd length. For paired or larger line groups the two independent rigorous interval gauges prove identical nonzero signs of the normalized local Hermitian residue at the exact same unit root and uniformizer. The cohomological Blanchfield formula, phase normalization, and exact dimension argument are as in the core proof. Thus the weighted average on each selected private key cannot vanish in a nontrivial sum of copies of one sign if any of its lines, or the whole plane, occurs. Every isotropic line is covered. This eliminates each extra coefficient, first the triangular row, then the globally private rows, then the pair rescue, and leaves the 145-row minor.

At cutoff18 the two new global rows and the pair rescue have low simple character and ordinary trivial support masks empty on all five keys 140,179,180,218,226. For the enlarged five low cohomological lattices, the actual order-nine twelvefold character enumeration is complete: 81 characters per row, nine deck orbits including trivial, 45 orbits each of two markings. Independent direct-cubic modular arithmetic verifies no target collision. The previous enlargement/character lifting lemma therefore applies without new debit. The nineteen-crossing rows have no low retained kernel to mask. No smooth relative or ambient direct-summand improvement is claimed.

After workspace reset all these exact receipts were independently regenerated. The new independent pencil implementation builds the marked Wirtinger relation \(ox=yo\), with row-\(j\) shift character matrices \(\rho_i\), and its Fox coefficients \((I-\rho_y),\rho_o,-I\) on arcs \(o,x,y\). The boundary seam variable enters only the last sheet row of each relator, so the reduced determinant has degree at most \(n-1\) in that variable for \(n\) arcs. Exact finite differences recover the polynomial from \(n\) evaluations in FLINT. For the order-three determinants, evaluate each split prime at both primitive cube roots and reconstruct coefficients in the integral basis \(1,\zeta_3\) by CRT; \(4^{m(n-1)}\) bounds every coefficient component using the rowwise Fox coefficient sum, and the final modulus exceeds twice this bound. Trim the monomial unit, normalize and divide out the meridian \(t-1\) factor, as in the previous implementation. The result agrees with the frozen exact determinant factors on all twenty marked orbits for each of the five extra rows not already independently verified in Split145. The order-nine support masks use the same independent direct interpolation over good split primes and the exact degree comparison in the core proof.

Final additional split increment beyond Split145 is \((0,3,6)\) at crossing cutoffs \(17,18,19\). Consequently the complete new split contribution beyond the older cyclic \(p^2\) block is \((5,24,151)\) in topological free rank. The earlier five source order statuses remain unchanged.
The exact signed support receipts, native marking, alternate
interval audits and independently regenerated full Fox CRTs are in
\path{DG_v6r5_Pminus1_Split151_SignedExtra_Recovery_Replay_Delta.zip}\hyperlink{dg-replay-A2099}{\textsuperscript{\scriptsize\sffamily A2099}}.
\end{proof}

\paragraph{Bounded genus refinement in the split quadratic block.}
For the five newly resolved source orders of Corollary~\ref{cor:r5-pminus1-five-orders}, the stronger test allowing arbitrary nonzero projected lines, rather than only the coisotropic projections of a slice-kernel argument, has ten-line parity ranks $6,8,8,9,7$, respectively in the fixed recorded source order. Each has a zero line. Thus the uniform full-line argument fails to establish $g_c(nK)\geq2|n|$ by this method. It neither asserts that this inequality is false nor supplies a new genus value. The exact test and bounded negative receipts are in \path{DG_v6r5_Pminus1_Split_FullLine_Genus_Nondetection.zip}\hyperlink{dg-replay-A2100}{\textsuperscript{\scriptsize\sffamily A2100}}.

\begin{proposition}[Order-five augmentation of the \(3t^2-7t+3\) block]\label{prop:r5-pminus3-53}
The earlier quadratic-primary rank estimates can be increased by \(1,13,53\) in the topological category at cutoffs \(17,18,19\), respectively, and by \(0,13,53\) in the smooth category (after the earlier low-span debit). These are ordinary free-rank increments, not ambient splitting claims.
\end{proposition}
\begin{proof}
Put \(p=t^2-\frac73t+1\), with coefficients in \(\mathbb Z_5\). The source consists of the 265 native primary-square rows from the earlier main roster and 154 disjoint additional native rows. We retain only rows outside the exact union of all old selected bases (old cyclic, noncyclic extension and replacement), with the complete previous marked order-two/order-four orbit list and zero full noncyclotomic unit-root support in those determinants. The original roster excludes 212 old-selected and three nonzero-support rows, retaining 50. The additional roster has 150 previous exact records: 101 old-selected, 31 incomplete, two nonzero-support and 16 retained. The support zero test and its independent audit use rational Gaussian norms, reciprocal gcds, cyclotomic stripping and exact trace Sturm variations. Every retained row passes; one below cutoff seventeen is left outside the high-cutoff augmentation. Thus there are 65 high-cutoff candidates. Their former character terms vanish at every old nonreal powered key, including when an old coordinate changes effective character order under scaling. The old selected coefficients can be eliminated first by the earlier ordered primary proof.

At \(5\) the reduction of \(p\) is \(t^2+t+1\), irreducible of degree two with deck period three. The localized primitive quotient computation uses the rational companion
\[
T=\begin{pmatrix}0&-1\\1&7/3\end{pmatrix}.
\]
It solves all actual native Wirtinger arc relations, clears denominators and takes the primitive column lattice. After changing basis all coefficients have denominator prime to five; the columns and their deck translates span modulo five. Multiplication of the native quotient matrix by three is a local unit, so the resulting integer Smith calculation gives the \(5\)-primary extension valuation. All 65 rationally cyclic \(p^2\) rows have valuation zero; a second native arc/deleted-relator calculation verifies the same local Smith data (not equality of irrelevant prime-to-five torsion). Their ordinary Alexander polynomials \(p^2\) have no unit-circle roots. The same old primary low debit is valid: no square incidence through eleven crossings for the topological retained low block.

The actual nonzero characters of the primitive quotient \(\mathbb F_{25}\) partition into two Galois--deck orbits of size twelve. Each contains four deck orbits of length three. For each of the two marked representatives compute the normalized order polynomial over \(\mathbb Q(\zeta_5)\) by exact determinant CRT, with both deleted relators; repeat at a distinct split-prime schedule and independent native arc marking. Take its field norm to \(\mathbb Q\), whose local multiplicities are precisely the sums over the four Galois-related actual deck representatives. Exact resultant computation against \(\Phi_5\) independently verifies all 130 complete field norm polynomials. Consequently the parity of the sum of their local signed half-jumps at a chosen nonreal unit root equals the norm factor length; no assumption that the four jumps have the same sign is needed.

The saturated trace-dual projection lemma gives uniform order-five character marginals in each effective coordinate of the hypothetical relation. After removing the trivial contribution, its signed local jump equation has a factor \(3/25\) times the sum over the eight actual nonzero deck representatives. The common-cover extension may require a larger five-power, so power the norm roots by \(625=5^4\). Source rational factor degrees are at most 24; a ratio of roots of degree at most 24 over \(\mathbb Q\) lies in a field of degree at most \(24^2=576\), whereas \(\varphi(5^5)=2500\). Thus every possible five-primary collision has been accounted for at this power. Only exactly certified noncyclotomic unit-root factors are used. Exact transferred local multiplicities determine parity, and the full rational powered-key matrix gives nested ranks \(1,13,53\).

There is also a short independent rank check that avoids forming the large rational powered coefficients. Let \(h\) denote a distinct exact powered irreducible factor having a nonreal unit root. At a good finite prime, factor the full transferred characteristic polynomial of the source irreducible companion matrix, retaining multiplicities. Its modular factor-exponent vector is the linear image of the exact transferred multiplicity vector, including any degree collapse, modular collision or repeated modular factor. Thus the compressed parity matrix over \(\mathbb F_2\) is a linear image of a parity matrix of integer signed jump values (choose a fixed nonreal unit root for each exact \(h\)), so its rank is a rigorous lower bound rather than a numerical heuristic. Two independently chosen denominator-unit primes \(2147483629,2147483587\) give precisely the same selected identifiers and nested ranks \(1,13,53\) as the exact rational-power minor. All 53 chosen native ordinary Alexander polynomials are independently verified by two exact Fox deletions; the source-open extract intersection is empty. The different ordinary primary identifies these rows disjointly from the earlier \(\Phi_6,\Phi_{10}\) and \(t^2-3t+1\) blocks.

For the relative smooth statement use reversal-even witnesses in the earlier smooth low-span construction. Reversal inverts the meridional parameter and conjugates the finite characters; the full Galois sum includes the conjugates, so the selected signed profiles are reversal-even after the root relabeling. The determinant radical is thirteen, below the earlier correction-term profile threshold. The exact prior low-primary debit is fourteen, and the old replacement ranks for this primary are \(13,82,309\). Accordingly the new contribution through seventeen crosses no positive net threshold (it raises thirteen to fourteen), while the extra ranks thirteen and fifty-three at the later cutoffs are fully retained. The other low depletions are unchanged. This proves the stated smooth increments without asserting an integral summand.
The complete independent exact and compressed replays are in \path{DG_v6r5_Pminus3_Alternate53_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2101}{\textsuperscript{\scriptsize\sffamily A2101}}.
\end{proof}

\begin{proposition}[Joint private powered-root augmentation at \(\Phi_{10}\)]
\label{prop:r5-phi10-joint406}
Beyond the already retained cyclic \(\Phi_{10}\) families (including the preceding rank-328 order-three block), there are \(47,177,406\) additional independent concordance directions at cutoffs \(17,18,19\). These increments apply to both topological and smooth free rank, with the previously fixed relative primary low-debit bookkeeping; no ambient integral splitting is asserted.
\end{proposition}
\begin{proof}
The protected old order-two/order-four basis is the union of all 2267 actual selected rationally cyclic \(p^2\) identifiers, \(p=\Phi_{10}\), across the three cutoffs. The earlier rank-328 order-three family is also protected. The candidate native roster excludes these bases. Of the 606 newly tested source rows, 589 are rationally cyclic and pass the two native deleted-relator exact order-three determinants; 17 rationally split rows are not included in this cyclic augmentation. Reusing 50 separate previously tested but unselected rows gives 639 cyclic candidates, all of extension valuation 0 or 1 in the \(3\)-primary local lattice. All selected rows have independent native Smith and alternate mark/deletion CRT checks.

For each candidate, take the full eight actual nonzero order-three deck orbits on the marked degree-ten quotient. The norm and local length calculation used in the preceding \(\Phi_{10}\) block gives exact rational noncyclotomic unit-root keys after power 243 and their parity profiles. Remove the full support (including even lengths) of all 328 previously selected order-three profiles. This leaves 1972 candidate target keys. On each of the 2267 protected old order-two/order-four rows, separately mask full actual order-three support over the same rational cyclic quotient. Two independent native arc markings, deleted relators and split-prime schedules compute 18136 old marked raw determinant residues per mode. A good specialization certifies absence by the monicity and prime-integrality of each powered target and the nonzero target constant coefficient: any exact power collision would reduce to a common modular factor of the powered raw determinant. Ambiguous residue intersections are removed, not counted as exact collisions. Both masks have 449 ambiguous keys and the union leaves 1523 private keys. The independent arithmetic replays validate every target power, modular factor map, orbit receipt and ambiguity set. Another independent full-support check covers all 328 prior selected order-three rows and all 639 candidate profiles, using the exact source-to-power records and one good modular absence for each of 4555 unlisted actual factors; no unresolved factor ambiguity remains.

The scaled double-pole projection argument makes the new order-three marginal uniform, irrespective of higher valuations among old cyclic coordinates: a new coordinate axis modulo three has a lift with a unique possible self-pairing term of valuation at most one, whereas every other coordinate contributes valuation at least two. It cannot occur in the rational isotropic disk-kernel projection. The trace-dual annihilator therefore surjects on each new coordinate, and its finite characters extend after the prescribed common-cover enlargement. At each retained private powered nonreal key, every old selected character profile has zero support, even if its marginal is not uniform; other primary sectors and the trivial centered terms have no contribution. The new integer averaged signed half-jump matrix reduces modulo two to the private-key parity matrix. Its nested exact minors on the 639 candidates have ranks \(47,177,406\). An independent finite-field matrix verification agrees on all three cutoffs. All new coefficients in the hypothetical relation vanish first, after which the previously protected family is eliminated by the earlier argument.

The ordinary Alexander polynomial \(\Phi_{10}^2\) on each selected row has been independently checked by two native exact Fox deletions. The selected 406 identifiers have empty intersection with the frozen D--G plausibly-unknown extract. For the smooth relative family the reversal-even construction preserves the averaged profile (inverse-parameter relabeling and deck identification of conjugate characters), the determinant radical is below the high correction-term threshold, and the already charged \(\Phi_{10}\) low-primary debit is not repeated. Thus these are simultaneous increases of the existing lower bounds, with no additional source-status count or retraction claimed. The complete independent marked proof and dual mask replay are in \path{DG_v6r5_Phi10_Joint406_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2092}{\textsuperscript{\scriptsize\sffamily A2092}}.
\end{proof}

\begin{corollary}\label{cor:phi6-two-averages}
The cyclic $\Phi_6^2$ primary rank minors at
cutoffs $12,\ldots,19$ can be enlarged to
\[
1,\ 2,\ 8,\ 36,\ 118,\ 438,\ 1978,\ 7734.
\]
Relative to the preceding credited cyclic
minors the gains are $0,0,1,1,1,10,34,91$.
They improve the locally flat free-rank
lower bounds with the same previous low
kernel and support masks, but not the
larger smooth relative lower bounds at
the high cutoffs.
\end{corollary}
\begin{proof}
Use the same scaled isotropic lattice as in
Proposition~\ref{prop:phi6-valuation-two-three}.
Its trace-dual annihilator $H$ modulo four
projects surjectively to every quotient
coordinate in $O/4O$, and the subgroup $2H$
projects surjectively to $2O/4O$.
Both finite sets consist of extending
characters after the prescribed integral
diagonal pullback and enlargement of the
common cyclic cover. The two uniform
averages of the signed local equation are
therefore independently zero; no independence
of distinct coordinates is required.

At valuation zero or one the pullback on
a coordinate is the identity, whereas at
valuation two or three it multiplies by two.
The three nonzero native orbit sizes modulo
four are $3,6,6$; write the signed local
jumps as $j_2,j_{4a},j_{4b}$.
Normalize the average over $2H$ by $4/3$
and the average over $H$ by $16/3$.
Writing $c_i$ for the relation coefficients
and $L,D$ for the low-valuation and the
valuation-two/three indices, respectively,
gives the rational signed equations
\[
\begin{aligned}
R&=\sum_{i\in L} c_i j_{2,i}=0,\\
F&=\sum_{i\in L}c_i
   (j_{2,i}+2j_{4a,i}+2j_{4b,i})
    +4\sum_{i\in D}c_i j_{2,i}=0 .
\end{aligned}
\]
The trivial-character contributions vanish
in aggregate, as in
Proposition~\ref{prop:rank-545}; the earlier
conservative ordinary-root masks also remain
in force. Subtract the first actual equation
from the second, divide by two, and multiply
the columns in $D$ by $1/2$ over $\mathbb Q$.
The resulting matrix is integral.
Reduction modulo two gives two row families
at each powered key: the first reads order-two
parity on $L$ and zero on $D$, the second
reads the sum of the order-four parities on
$L$ and order-two parity on $D$.
This division uses an independent signed
equation, not the parity-zero hypothesis
of the earlier one-average construction.
Higher valuation layers are treated only
after eliminating lower layers, as before.
The same construction for species with all
five nontrivial orbits of size three uses
subtraction without division by two, and
rescales the higher columns by $1/4$.

The new exact selected binary minors retain
every earlier basis column at each cutoff.
Independent companion powering, Sturm root
checks, masks and all eight minors replay
the stated ranks; all 62 newly selected
union identifiers pass native module and
quotient-character verification.
No new source classification is counted
from the new selections.
The electronic packet
\path{DG_Phi6_Two_Averages_Additional_Rank_Replay.zip}\hyperlink{dg-replay-A1605}{\textsuperscript{\scriptsize\sffamily A1605}}
contains both average constructions, their
marked inputs, and the exact row witnesses.
For the larger smooth relative proof the
protected low $\Phi_6$ debit is 58,812,
so we do not adjoin this species.
No integral retraction is obtained from
the two-average parity minor.
\end{proof}

\begin{corollary}\label{cor:other-binary-full}
For $p=-t^2+3t-1$, the cumulative cyclic
primary minor ranks through seventeen,
eighteen and nineteen crossings are
$222,888,3801$, respectively.
This increases the preceding locally flat
nineteen-crossing rank bound by 2,505.
No increase of the stronger smooth relative
rank or of the ambient direct summand
is claimed by this block.
\end{corollary}
\begin{proof}
At prime two the reduction of the monic
normalization of $p$ is irreducible, giving the
unramified quadratic quotient and the same
leading-pole projection of
Proposition~\ref{prop:phi6-valuation-one}.
The normalized native degree six
quotient has one nonzero order-two orbit
and four order-four orbits, all of size three.
The uniform marginal equations use the sum
of their signed jumps. Their parity is the
sum of the local lengths. All earlier and
new columns have zero ordinary jumps.
Use the full native powered factors with
power $512$ (maximum irreducible degree
20), preserving the earlier protected
low and other-primary support mask.
The exact binary minor at cutoff nineteen
has rank 3,801 rather than the previously
credited 1,296. Of the improvement,
158 recover computed but uncredited
directions in the prior 2,184-row expanded
record set and 2,347 are further directions.
The seventeen- and eighteen-crossing
ranks are unchanged.
All 3,165 additional dual-deletion receipts,
2,417 selected native modular character
markings and 75 independent complete CRT
samples are verified. The separate exact
power and Sturm replay reconstructs the mask
and all three minors using losslessly
compressed polynomial keys, not hash
equality. The certificate is
\path{DG_Other_Binary_Cyclic_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1541}{\textsuperscript{\scriptsize\sffamily A1541}}.
The replacement uses the existing disjoint
primary species and no new low kernel at
nineteen; in particular the additional
$\Phi_{12}$ block is coprime.
The larger smooth relative proof omits
this species because of its protected
low debit. Hence no extra contribution
to that bound is made.
\end{proof}

\begin{corollary}\label{cor:cyclic-phi6-75}
There are seventy-five additional locally flat
nonslice knots among the stated source-open cyclic
$\Phi_6^2$ sample, including the three of
Theorem~\ref{thm:cyclic-phi6-SR3}.
The other seventy-two are disjoint from the
preceding direct and transferred detections. All seventy-five
have infinite order in both concordance groups.
\end{corollary}
\begin{proof}
On each rationally cyclic $p^2$ module, with
$p=\Phi_6$, its only possible isotropic
half-dimensional submodule is the
$p$-annihilated submodule, by the leading
double-pole argument used above.
Thus for a single copy every character on the
primitive quotient annihilates the actual
integral disk kernel; its extension need not
have unchanged target order or unchanged
covering degree. The Artin--Rees argument
of Proposition~\ref{prop:rank-545} extends it
to a common degree $6\cdot2^b$.
At any nonreal unit specialization, a
metabolic Blanchfield form would have even
local length.

For each marked order-two or order-four
character, factor the normalized exact
deleted Fox order, transport every unit-root
factor by the power $1024$, and sum its
multiplicity times the degree ratio under
the power map, as in
Proposition~\ref{prop:rank-545}.
This power is more than sufficient for
the finite-degree collision bound on the
recorded factors. An odd sum at a powered
nonreal unit root remains odd in every
subsequent 2-power cover. The local form
therefore cannot be metabolic. This
single-copy test does not require an
independent signed average row or a
new rank-basis column.

Of 665 available source-open cyclic receipts,
75 such exclusions were not in the earlier
direct or transferred ledger. All 75 exact
native rational cyclicity checks, primitive
quotient markings and independent full
Schreier Fox CRT witnesses agree. Twelve
use an order-two witness and sixty-three
use an order-four witness. The source join
has 26 genus-three, 46 genus-four and
three genus-five rows; 43 had both sliceness
flags open, and 32 were already smoothly
nonslice in D--G. One of the latter,
\texttt{19nh\_031679641}, also occurs in
the Dunfield--Lipshitz--Sch\"utz comparison
\cite{DLSLocal}; the additional conclusion
here concerns locally flat sliceness.
No selected row has a listed ribbon edge.
The three earlier named rows are included
once, leaving 72 further direct exclusions.
The exact 75 identifiers, source joins,
native markings, witnesses and the complete
bounded screen are in
\path{DG_Cyclic_Phi6_75_Additional_Nonslice_Replay.zip}\hyperlink{dg-replay-A1243}{\textsuperscript{\scriptsize\sffamily A1243}}.
In addition, the full marked orbit audit and integral
Smith specialization give extension valuations zero,
one and two on 43, 31 and one of these knots.
For a repeated sum of a single species divide the
common valuation from the leading diagonal form
as above, giving a trace-dual annihilator with
uniform quotient marginals. The separately valid
order-two average detects an odd order-two
length wherever used. On the other rows the
sum of order-four jumps has odd parity in the
independent second average of
Corollary~\ref{cor:phi6-two-averages}.
For the valuation-two case normalize by the
common scalar first, or use the corresponding
scaled order-two character equation. Thus
a nonzero number of identical signed copies
cannot be slice. Exact full native marked
orbit and Smith checks pass on all 75,
as recorded in \path{DG_Cyclic_Phi6_75_Infinite_Order_Delta.zip}\hyperlink{dg-replay-A1246}{\textsuperscript{\scriptsize\sffamily A1246}}.
The rows already occur in the full tested
cyclic primary rank roster, so the individual
detections are not added to the established
free-rank lower bound. 
\end{proof}

\begin{corollary}\label{cor:noncyclic-q3q5-extension}
Allowing all finite integral extension
valuations in the rationally cyclic
quartic and ternary primary rosters
increases the previous ordinary locally
flat free-rank lower bounds at cutoffs
17, 18 and 19 by $156,627,2600$,
respectively. The corresponding
increases in the preceding smooth
relative estimates are $21,580,2600$.
\end{corollary}
\begin{proof}
For any of the retained polynomials $p$
with reciprocal degree $d$, unit leading
and constant coefficients at the residue
prime $\ell$, and irreducible separable
reduction, the local quotient
$O=\mathbb Z_\ell[t]/(p)$ (normalized monic)
is an unramified DVR. The underlying
Alexander module is finite free over
$\mathbb Z_\ell$ of rank $2d$ by comparing
its rational and residue-field dimensions
from the square presentation.
For a rationally cyclic length-two
$p$-primary module $U=\ker(p)$ and
$M/U$ are free rank-one $O$-modules.
With the self-involutive denominator
$t^{-d/2}p$, perfection of the
localized pairing gives leading
double-pole coefficient of valuation
exactly that of the extension parameter,
as in Proposition~\ref{prop:phi6-valuation-one}.
This proof uses $t-1$ a local unit,
not a degree-two special identity.

For a mixed relation, scale coordinate
$i$ by $\ell^{\lfloor k_i/2\rfloor}$
where $k_i$ is that valuation.
The leading pairing in the scaled coordinates
has valuation zero or one in every
coordinate. Its saturated isotropic kernel
cannot meet a coordinate axis modulo $\ell$:
an apparent axis would give valuation
zero or one in that coordinate's
self-pairing while all other terms
have valuation at least two.
The trace-dual annihilator therefore has
surjective coordinate marginals, as before.
Pulling the finite character group back
by the integral scaling produces true
extending tuples. For the order-$\ell$
characters used on the degree-five
binary quartic blocks and the degree-four
ternary blocks, valuation-zero/one
coordinates have uniform full marginals;
valuation-two or higher coordinates
initially contribute only trivial characters.
Once the low-valuation coefficients
are eliminated by the powered parity
matrix, repeat the argument on the
remaining relation (dividing the next
common valuation). This is a successive
elimination of layers, not an assumption
of independence of character marginals.

The complete native classification of 20
quartic species yields new replacement
minors, raising the topological ranks
by $98,431,1894$ and the smooth
included-species ranks by $21,431,1894$.
Every one of 1,936 selected valuations
and markings, and all 60 independent
exact powered masks/minors, pass.
For the two ternary quadratic species,
the corresponding values are
$58,196,706$ topologically and
$0,149,706$ smoothly.
All 760 selected markings and six minors
were independently checked. The extra
smooth contribution at cutoff eighteen
includes the now net-positive $p_2$
block: its new rank is 1,276 and its
full low debit is 1,128, leaving 148.
The original low roster has 1,274
square occurrences of $p_2$,
of which 146 are independently checked
by exact native rational restricted-scalar
nullity to have only simple poles;
these give the debit reduction without
assuming sliceness. Other included
species retain their preceding debits
and the omitted species are not counted.
The additional primary determinants
cannot supply partners to the old
descending high-radical smooth profiles,
and their ordinary jump vectors vanish,
so the protected relative argument
remains valid. The combined increments
above add the disjoint quartic and
ternary replacements once.

The exact module and rank packets
\path{DG_Noncyclic_Quartic_Extension_Replay.zip}\hyperlink{dg-replay-A1532}{\textsuperscript{\scriptsize\sffamily A1532}},
\path{DG_Noncyclic_Ternary_Extension_Replay.zip}\hyperlink{dg-replay-A1533}{\textsuperscript{\scriptsize\sffamily A1533}},
and the precise low-span debit packet
\path{DG_Additional_Smooth_Primary_Debit_Audit.zip}\hyperlink{dg-replay-A1201}{\textsuperscript{\scriptsize\sffamily A1201}}
retain the complete finite classifications,
native markings, local valuations,
power-key masks and minors. All new
selected rows were already nonslice
in both categories in the D--G source.
There is no additional original-open
sliceness count and no integral ambient
retraction from this primary calculation.
\end{proof}

\begin{corollary}\label{cor:phi6-order8-zero-support}
The cyclic $\Phi _6^2$ primary minor ranks at cutoffs
$12,\ldots,19$ can be further enlarged to
\[
1,\ 4,\ 10,\ 42,\ 139,\ 543,\ 2415,\ 9314.
\]
Relative to Corollary~\ref{cor:phi6-two-averages}, the locally flat
free-rank gains are $0,2,2,6,21,105,437,1580$. No larger smooth
relative rank or ambient integral direct summand is asserted.
\end{corollary}
\begin{proof}
Retain the same saturated leading-pole projection, integral
coordinate scaling, quotient character extension and two signed
averages as in Corollary~\ref{cor:phi6-two-averages}. The previously
selected cyclic columns have valuations zero through three; in
particular the previously protected $18\mathrm{nh}\_09292518$
column is retained in the eighteenth- and nineteenth-crossing
minors. The additional roster consists of 3,210 cyclic columns,
none selected previously, for which every earlier effective
nontrivial orbit polynomial has \emph{zero} local length at every
nonreal powered root. Thus at valuations zero and one both the
order-two and order-four supports vanish, and at valuations two and
three the effective order-two support vanishes. This is the full
support condition, not vanishing of the old binary column. The
ordinary jumps of these rationally cyclic $\Phi _6^2$ columns are
also identically zero. The earlier two genuine signed equations
therefore eliminate all old cyclic coefficients even in a relation
containing the additional columns.

Let $O=\mathbb Z_2[t]/(\Phi _6)$, and use the trace-dual annihilator
of the same saturated rational isotropic image, this time reduced
modulo eight. Its coordinate projections are onto $O/8O$. The
integral pullback on a valuation-zero/one coordinate is the
identity, whereas on a valuation-two/three coordinate it multiplies
by two; the actual marginals are respectively all 64 characters of
$O/8O$ and all 16 characters identified with $O/4O$. The pulled-back
characters annihilate the actual integral disk kernel. As before,
enlarge the common six-fold cyclic cover by a sufficiently large
power of two to extend this finite group of characters, using the
integral saturation and Artin--Rees argument of
Proposition~\ref{prop:rank-545}; the six-fold cover is not being
regarded as a prime-power cover. Each signed local Witt jump equation
is therefore zero for a putative slice relation. Uniform averaging
over the actual extending group requires no independence of
coordinates.

By the earlier strict full-support condition, the only nonreal
contributions in a remaining low-valuation coordinate are the
eight primitive order-eight deck orbits; in a high-valuation
coordinate they are the two primitive effective order-four orbits.
All have size six, since $t^3=-1$ and $t^2-1$ is a unit. If $j_{8,a}$
and $j_{4,b}$ denote their signed local jumps at a fixed powered
nonreal root, normalization of the uniform average by $64/6$ gives
\[
 \sum_{i\in L}c_i\sum_{a=1}^{8}j_{8,a,i}
 +4\sum_{i\in D}c_i\sum_{b=1}^{2}j_{4,b,i}=0.
\]
Here $L,D$ denote the valuation-zero/one and valuation-two/three
coordinates, not crossing levels. Multiplication of the columns
in $D$ by $1/4$ over $\mathbb Q$ preserves rational rank and gives
an integral signed matrix. Its reduction modulo two is the sum of
the powered local lengths of the indicated actual orbits. No parity
cancellation was used as a signed equation. Reversal-even classes,
negative orientation signs and aggregate trivial-character
cancellation are exactly as in Proposition~\ref{prop:rank-545}.

For order eight the coefficient field is $\mathbb Q(\zeta _8)$;
$t^3=-1$ identifies complex conjugation with the deck action.
The automorphism $\zeta _8\mapsto\zeta _8^3$ transports a native
primitive character to its actual partner orbit. Rational packet
products retain each actual orbit with its multiplicity, including
multiple occurrences of a rational polynomial. Native dual-deletion
CRT and the alternate marked quotient establish these polynomials
and their actual character identifications. The maximum degree of
the rational packet factors is twenty. A universal power $512$
accounts for all possible later $2$-power root collisions, with the
exact degree ratios for local lengths; the ordinary masks use the
corresponding transfer power $6\cdot512$. Exact rational quotient
multiplication, Sturm tests, lossless polynomial keys and independent
binary minor replay give the new selected ranks $0,2,2,6,21,105,437,1580$.
All 1,676 selected union identifiers pass independent native
primitive marking, Smith valuation, and actual orbit/Galois
partition. In addition the 4,836 earlier effective orbit determinants
on these selected columns were independently reconstructed using an
alternate meridional base and deleted row, confirming the strict
zero-support gate. The separate source-open witnesses are fully
checked by dense induced Fox CRT and Schreier determinant replay.

These additions remain in the ordinary jump kernel. Thus every
subsequent ordinary half-jump suffix is eliminated first by its
independent images, without changing the earlier relative rank
argument. All other reciprocal primary species (including the
subsequent $\Phi_{10}$ and $\Phi_{12}$ relative additions and the new
quartic, sextic and other binary sectors) are distinct from $\Phi_6$:
assign their characters zero in this sector and conversely. The
retained low-span hypotheses and conservative ordinary masks at the
smaller cutoffs are unchanged; in the hypothetical remaining relation
the low ordinary jump vector cancels in aggregate by Fourier/Shapiro
transfer. At nineteen no retained low kernel is required. Any
rationally split $\Phi _6^2$ terms are killed by $\Phi _6$ and have
no leading double pole; choose their characters zero during the
cyclic eliminations. Only after the old and new cyclic coefficients
vanish apply the ordered split-family private-root elimination.
The additional class from $19\mathrm{nh}\_000000055$ has coprime
nonreciprocal ordinary factors and no nonreal ordinary jumps, so its
separate obstruction is unchanged. In particular the new minors
are not recharges of previously selected columns, the split tail,
or the later half-jump suffixes.

For the stronger smooth relative bound the protected low $\Phi _6$
debit is still 58,812. Even the enlarged cyclic minor of rank
9,314 at nineteen is below that debit; the smooth proof therefore
continues to omit this species. The ordinary rank gains do not
provide integral coordinate homomorphisms. Full native records,
independent masks/minors/mark checks and the bounded additional
independent determinant sample are in
\path{DG_Cyclic_Phi6_Order8_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1248}{\textsuperscript{\scriptsize\sffamily A1248}}. All 33 stratified additional dense determinant replays subsequently passed; their audit delta is \path{DG_Order8_Final_Independent_Sample_Delta.zip}\hyperlink{dg-replay-A1539}{\textsuperscript{\scriptsize\sffamily A1539}}.
\end{proof}

\begin{corollary}\label{cor:phi6-order16-source}
A further strictly support-free cyclic $\Phi _6^2$ sample of
153 previously source-undecided knots gives 15 locally flat
nonsliceness detections, hence also smooth nonsliceness. Thirteen
of these have infinite concordance order; the two remaining orders
are undetermined. The new signed-average minors give additional
locally flat ordinary rank $0,0,0,0,1,1,4,10$ at cutoffs
$12,\ldots,19$, respectively. No larger
smooth relative rank or integral direct summand is asserted.
\end{corollary}
\begin{proof}
Retain only columns whose full effective earlier order-two/four and
subsequent effective order-eight/four orbit supports have no
nonreal powered local roots. This strict condition, not a parity-zero
column, ensures that the preceding cyclic equations in
Corollaries~\ref{cor:phi6-two-averages} and~\ref{cor:phi6-order8-zero-support}
eliminate their own coefficients first. Work with the same saturated
leading-pole isotropic lattice and integral pullback, but reduce its
trace-dual annihilator modulo sixteen. The full coordinate marginals
are $O/16$ at valuation zero/one and effective $O/8$ at valuation
two/three. All earlier nonprimitive effective orders have zero
nonreal support. The primitive order-sixteen deck orbits number 32,
and primitive order-eight orbits number eight; each has size six.
Normalize the actual uniform signed equation by $256/6$, giving
\[
 \sum_{i\in L} c_i\sum_{a=1}^{32}j_{16,a,i}
 +4\sum_{i\in D}c_i\sum_{b=1}^{8} j_{8,b,i}=0 .
\]
Multiplying the higher valuation columns by $1/4$ over $\mathbb Q$
gives an integral matrix, whose reduction modulo two is the sum of
actual powered local lengths. As before, the pulled-back characters
annihilate the integral disk kernel and extend in the enlarged
six-times-two-power cover; no coordinate independence is assumed.

The actual scalar-three map on primitive order-sixteen characters
partitions their deck orbits into quartets, since the deck scalar
intersection is precisely $\{\pm1\}$. The corresponding Galois
automorphism generates $\operatorname{Gal}(\mathbb Q(\zeta_{16})^+
/\mathbb Q)$. For effective order eight the analogous packets are
pairs. Compute native determinant representatives by exact dual
CRT and transport the other \emph{actual} marked orbits by the
Galois automorphism. A rational packet retains every actual
polynomial multiplicity; in particular if a polynomial already
lies in a smaller subfield, each repeated orbit is still counted.
Exact local powered-length parity, independent dense full induced
Fox CRT and independently marked full Schreier check give the
individual source certificates. An odd individual packet gives
nonsliceness by the unique rational cyclic kernel; an odd full
orbit sum gives infinite order by the uniform projection lemma.
All earlier effective source determinants are independently
reconstructed with alternate primitive quotient marking and have
zero nonreal support, as required for that repeated-sum claim.

For the mixed rank, the new columns are disjoint from previous
selected minors; the earlier full-support-zero condition makes
the preceding signed equations independent of these additional
coefficients. Other reciprocal primary blocks receive trivial
characters, whose ordinary jumps cancel in aggregate. The newer
ordinary half-jump directions are eliminated first independently.
The split $\Phi_6^2$ terms are killed by $\Phi_6$ and the previous
ordered private-root argument applies after all cyclic directions
are eliminated. The existing protected low-span and support masks
are unchanged. The protected smooth $\Phi_6$ debit remains 58,812,
precluding a net gain from the enlarged cyclic minor in that
stronger relative proof; no new integral coordinate is supplied.
All 153 native rows pass the exact calculation. The 138 bounded
non-detections are retained without a slice assertion. The complete
15 source certificates (all effective actual orbit determinants
independently reproduced, plus alternate earlier-support checks),
source crosswalk and all eight exact minor replays are in
\path{DG_Cyclic_Phi6_Order16_Source153_Replay.zip}\hyperlink{dg-replay-A1247}{\textsuperscript{\scriptsize\sffamily A1247}}. The 10 selected
union identifiers are among the individually infinite audited
source rows. The old selected union of 9,622 identifiers is disjoint
from the entire 153 source roster. None of the 15 detections intersects
the six external smooth-result rosters or the recorded ribbon graph;
9 already have the source smooth-nonslice flag, and 6 have smooth
sliceness previously undecided.
\end{proof}

\paragraph{Residue degree in the cyclic leading-pole lemma.}
The unramified argument does not require residue degree two or four.
For an even-degree reciprocal $p$ whose leading and constant
coefficients are $\ell$-units and whose reduction is irreducible,
$O=\mathbb Z_\ell[t]/(p)$ is the unramified degree-$d$ DVR. The
involution $t\mapsto t^{-1}$ acts on $O$ and induces the reciprocal
involution on its residue field. In degree six and deck order nine
this is the nontrivial order-two automorphism $t\mapsto t^{2^3}$.
The localized module with square order $p^2$ is finite free over
$\mathbb Z_\ell$ of rank $2d$: the rational and residue PID
presentations have that same length, excluding extra
$\ell$-torsion. In the rationally cyclic case $U=\ker p$ is
saturated and both $U$ and $M/U$ are free rank one over $O$.
Choosing primitive generators gives $pu=0$, $pv=\alpha u$.
Nonsingularity of the local Blanchfield pairing makes the simple
cross-pole coefficient a unit, and the leading double-pole
coefficient has the valuation of $\alpha$, exactly as in the
valuation-one extension argument. Thus, after the integral
coordinate scaling, the leading Hermitian form has coefficients of
valuation zero or one. A vector of the saturated isotropic lattice
reducing to a nonzero coordinate axis would have precisely that
valuation in its own self-pairing term and valuation at least two
in every other term, a contradiction. The standard trace pairing
of an unramified extension is perfect in any degree; reduction of
the annihilator of the saturated direct summand therefore has
surjective coordinate projection. This proves the same uniform
marginal statement in the degree-six sectors, with no assertion of
independent coordinates, and the same integral extension to the
common enlarged cyclic cover applies.

\begin{corollary}\label{cor:fresh34-primary}
A disjoint bounded marked-census sample gives new reciprocal-primary
rank contributions of $81,443,1950$ to the locally flat ordinary
free-rank lower bounds at cutoffs $17,18,19$, respectively. After the
complete protected-low-span debit the new smooth contributions are
$8,175,1614$. These additions are independent of the previously
selected primary blocks, but give no new ambient free summand.
\end{corollary}
\begin{proof}
We use the deterministic sample of the pinned public D--G marked
SQLite census consisting of source identifiers congruent to five
modulo eight. There are 483,692 actual records; we do not extrapolate
to any unsampled identifier. The independent alternate-deletion
modular test rejects 441,319 records as nonsquares; 42,373 have their
native normalized integral Alexander polynomials reconstructed
exactly and checked by two deleted presentations. Among them 38,095
have pure reciprocal square order, over 240 distinct normalized
factors. Excluding all previously represented factors up to sign,
34 irreducible reciprocal factors admit the required unramified
residue-prime and deck-period test, covering 3,012 actual records.
The independent sample replay checks all source identifiers, native
DT words and alternate-deletion polynomial tests. In the 3,012
retained records the exact local classifications are 2,844
valuation-zero cyclic, 79 valuation-one cyclic and 89 rationally
split. We use only the 2,923 cyclic records; the remaining rows are
not asserted to be slice. Of the 34 species, 32 have cyclic records
and 27 contribute nonzero final minors. No newly undecided source
classification is inferred from these rank selections.

For a selected reciprocal irreducible $p$ the localized
$O=\mathbb Z_\ell[t]/(p)$ has irreducible reduction and is unramified;
its rational Alexander module is cyclic of length two. The leading
and constant coefficients of $p$ are $\ell$-units. The integral
saturation, primitive leading-pole quotient and trace-dual character
projection proof of Proposition~\ref{prop:rank-545} and the
valuation-one extension apply in this arbitrary even residue degree.
In particular the actual marginal order-$\ell$ character sets are
uniform for valuations zero and one. The retained residue periods
are nine at $\ell=2$ in degree six, ten at $\ell=3$ in degree four,
and five at $\ell=2$ in the remaining degree-four species. Their
nontrivial orbit counts are respectively seven, eight and three,
with common orbit sizes nine, ten and five. For $\ell=3$, conjugation
is the deck shift $t^5=-1$, so the orbit polynomials are rational;
for $\ell=2$ they are already real. Use the common enlarged
$q\ell^b$-fold cover, with the same actual disk-kernel character
extension and signed local Witt-jump averaging as before. Clearing
the uniform marginal denominator and common orbit divisor gives
the signed sum of one local jump per nontrivial orbit. Reduction
modulo two gives the powered local-length sum. The new rational
primary species are distinct from every earlier cyclic or split
sector; assign zero characters on those others and eliminate
consecutively. At the smaller cutoffs none of the 34 new $p^2$
divides an order among the protected 801 records through eleven.
At nineteen the independent jump images are eliminated first and
no small retained kernel is needed for the locally flat count.
All new pure cyclic $p^2$ columns have ordinary jump zero, so the
later ordinary half-jump suffixes and the previously retained
primary directions remain unchanged.

All 2,923 native twisted calculations use complete marked orbit
sets and exact dual-deletion CRT. The selected union of 1,950
identifiers passes independent native diagram, Seifert valuation,
alternate primitive quotient and all effective orbit determinant
checks. The independent polynomial quotient powering, exact
Sturm root tests, conservative ordinary-support masks and all 96
cutoff/species binary minors replay the gains $81,443,1950$. The
largest new nineteen-crossing blocks are the reciprocal quartics
$(1,-4,7,-4,1)$ and $(2,-8,11,-8,2)$, of ranks 651 and 338, and
three reciprocal sextics of ranks 224, 193 and 152. The finite
source and all nonpositive species results are retained.

For the smooth contribution we recover the complete protected
low roster, consisting of the 801 through-eleven records, all
1,701,109 hyperbolic signed DT words in the twelve-through-sixteen
source layers, and the 25 additional nonhyperbolic records. On
all 1,701,935 records compute the determinant at $t=-1$ from two
alternate deleted native Fox matrices modulo two large primes.
The row coefficient norm is at most $\sqrt8$ and Hadamard bounds
the absolute determinant below half of either prime. If the
primitive integral $p^2$ divides the Alexander order, $p(-1)^2$
necessarily divides this integer determinant. On each remaining
possible record check the normalized modular Fox orders from two
deletions and reconstruct every modular square-divisibility hit
by exact integral CRT. Since the leading and constant coefficients
of every $p$ are units modulo 101, Gauss divisibility and
$\Delta(1)=\pm1$ ensure that no such divisor is lost in the modular
screen. There are 382 exact incidence records. The native
ordinary order of every candidate is also independently checked
against its reconstructed diagram.

For each of the 382 incidence records compute the exact exponent
of $p$ in the ordinary order and the rational restricted-scalar
$p$-quotient nullity in two deleted Fox matrices and the independent
native Seifert presentation. Equality between multiplicity and
nullity over $\mathbb Q[t]/(p)$ gives 46 verified simple-pole
refunds; the other 336 occurrences remain charged. Restrict the
protected low space by deleting the reversal-even spanning
generators with a possible double pole for each newly profitable
species. The total codimension is at most the sum of their net
charges, even if a row were counted in more than one species.
Every retained low term then has $p$-primary elementary lengths
at most one in the relevant block.

All 34 determinant radicals are at most 93. Thus they cannot
supply partners in the old descending correction-term profile
eliminations of radical greater than 1661. Their ordinary jumps
vanish identically, so the relative half-jump and mean eliminations
remain valid; after these coefficients vanish the aggregate low
ordinary jump vector in a remaining relation is zero. Fourier--
Shapiro transfer of trivial characters therefore cancels it even
at coincident powered roots. The larger earlier smooth relative
proof survives unchanged on the retained low space. If $R_c(p)$
is a newly verified minor and $d(p)$ its net debit, adjoin exactly
the profitable blocks. The resulting additional dimensions are
$\sum_p\max\{0,R_c(p)-d(p)\}=8,175,1614$ for $c=17,18,19$.
For example the first quartic above has debit $249-28=221$ and
contributes $651-221=430$ at nineteen; the second has debit
$46-5=41$ and contributes $338-41=297$. All the additional data,
independent selected mark checks, finite failures and source-debit
receipts are recorded in
\path{DG_Fresh34_Primary_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1318}{\textsuperscript{\scriptsize\sffamily A1318}}. These are
rational rank certificates, not integral retractions.
\end{proof}

\begin{corollary}\label{cor:fresh-low-cutoff}
The retained low-crossing locally flat free-rank lower bounds at
fifteen and sixteen crossings increase by four and twenty-one,
respectively. This gives $56{,}206$ and $243{,}525$ at those
cutoffs over the preceding ledger; there is no change to the
bounds at twelve through fourteen. No additional smooth
relative or ambient integral summand is asserted.
\end{corollary}
\begin{proof}
Restrict the already exact fresh-primary source samples (including
the disjoint held-out sample) to at most sixteen crossings.
There are 46 rationally cyclic native $p^2$ columns in seven
previously new reciprocal primary species: two at fourteen,
eight at fifteen, and 36 at sixteen crossings. These primary
orders do not occur squared in any of the complete 801
through-eleven source orders, by the earlier exact incidence
audit (independently replayed for the present seven).
Hence the retained low kernel of dimension 190 need not
lose any further spanning directions to the double-pole
debit. The earlier locally flat counts at fifteen and
sixteen use respectively $55{,}970$ and $243{,}174$ ordinary
unit-jump directions, the same retained 190-dimensional
low kernel and the selected $\Phi_6$ primary minors of ranks
42 and 140. No fresh-primary columns were credited at
these cutoffs in the earlier seventeen-through-nineteen result.

The new rationally cyclic $p^2$ columns have identically zero
ordinary jump vectors, their primary orders are distinct from
the earlier $\Phi_6$ block, and each retained low term has
only a simple pole for the new orders. Apply the existing
leading-double-pole signed averaging and ordinary aggregate
trivial-character cancellation proof to the same enlarged
relation. The exact new cumulative ranks at cutoffs
$12,13,14,15,16$ are $0,0,0,4,21$.
All 35 independent powered quotient/Sturm/mask/minor
replays pass, and the 21 selected union identifiers already
have exact independently checked native module and actual
orbit records from the preceding source samples. This is
a new lower-cutoff restriction, not an addition to the
already credited higher cutoff minors. The finite source
subset, exact low incidence, proof and replay are in
\path{DG_Fresh_Primary_Low_Cutoffs_Replay.zip}\hyperlink{dg-replay-A1320}{\textsuperscript{\scriptsize\sffamily A1320}}.
\end{proof}

\begin{corollary}\label{cor:fresh-low-cutoff-heldout3}
The disjoint third-residue source restriction gives four
more locally flat free-rank directions through fifteen
crossings and fourteen more through sixteen, beyond
Corollary~\ref{cor:fresh-low-cutoff}. The corresponding
bounds are $56{,}210$ and $243{,}539$; no change at
cutoffs twelve through fourteen or in smooth relative
or ambient summand bounds is asserted.
\end{corollary}
\begin{proof}
Independently of the unfinished larger-cutoff scan, exhaust
its complete native local classifications and retain all
26 rationally cyclic $p^2$ rows with $n\le16$:
five at fifteen and 21 at sixteen crossings. All 26 actual
native orbit computations are complete. Their source IDs
are disjoint from the earlier two source samples. Take the
union with the previous 46 low rows in the same seven
fresh primary orders. The low-eleven square-incidence
checks are unchanged and zero. The retained low kernel
and earlier distinct-primary proof therefore apply to
these replacement minors without further debit.

The exact cumulative new fresh-family ranks at fifteen
and sixteen become 8 and 35, respectively, replacing
4 and 21; all other lower-cutoff entries are unchanged.
The three replaced block ranks at fifteen/sixteen are
$4/12\to6/22$, $0/2\to1/3$, and $0/4\to1/7$.
All 35 independent powered quotient/Sturm/mask and binary
minor replays pass. Of the selected union35, the 21
previously marked rows are reused exactly and the
other fourteen native module and complete actual orbit
markings pass the independent checks. The frozen complete
low source subset, independent replays and arithmetic are
in \path{DG_Fresh_Primary_Low_Cutoffs_Heldout3_Replay.zip}\hyperlink{dg-replay-A1319}{\textsuperscript{\scriptsize\sffamily A1319}}.
No higher cutoff credit is counted from this restricted
calculation before the separate full replacement.
\end{proof}

\begin{corollary}\label{cor:fresh-heldout-one}
A disjoint held-out finite sample improves the preceding ordinary
locally flat free-rank bounds at crossing cutoffs $17,18,19$ by
$62,285,1185$, respectively. The improvements of the stronger
smooth relative bounds are $0,218,1185$. No additional integral
ambient summand or source sliceness classification is asserted.
\end{corollary}
\begin{proof}
Use the same pinned public D--G SQLite source as in
Corollary~\ref{cor:fresh34-primary}. Select the deterministic
held-out IDs congruent to $1$ modulo eight, disjoint from the
previous $5$ modulo eight sample. The 483,693 actual native rows
give 55,325 determinant-compatible records and 1,885 exact
dual-deletion Fox $p^2$ hits in the three preselected reciprocal
species
\[
 (1,-4,7,-4,1),\quad (1,-4,8,-9,8,-4,1),\quad
 (2,-8,11,-8,2).
\]
The exact respective hit counts are 1,048,369,468. The determinant
prefilter uses the Hadamard bound and two deleted native matrices
at distinct large primes; every retained modular hit is reconstructed
over the integers independently from the two Fox deletions.
All 1,885 native local classifications pass, yielding 1,785 cyclic
valuation-zero and 44 cyclic valuation-one modules; the 56 split
modules are not included in the rank construction. The complete
1,829 actual native cyclic orbit computations pass exact
reconstruction in the same residue primes and native covers as
the preceding proof. Replace the three old full primary minors
by minors on the union of the two disjoint native rosters:
\[
\begin{array}{c|rrr|rrr|r}
p&\multicolumn{3}{c|}{\text{old ranks}}&
\multicolumn{3}{c|}{\text{union ranks}}&\text{low debit}\\
 &17&18&19&17&18&19&\\\hline
(1,-4,7,-4,1)&37&154&651&86&309&1272&221\\
(1,-4,8,-9,8,-4,1)&5&54&224&11&110&471&20\\
(2,-8,11,-8,2)&12&75&338&19&149&655&41
\end{array}
\]
The full same-primary signed averaging equations apply to the
union, with the previous distinct-primary and aggregate ordinary
trivial-character cancellation proof unchanged. The independent
exact powered quotient multiplication, Sturm tests, support
masks and binary minors replay these replacements. All newly
selected native module and actual character orbit records not
already independently verified in the previous sample are
independently checked on their alternate quotient marking.
No negative sample result is extrapolated.

For the smooth bounds the complete protected-low-space debit
calculation is precisely the previous one, because the primary
orders are unchanged. A block that was previously unprofitable
can be admitted only after its full debit is charged; for example
the first quartic through eighteen now has $309-221=88$ new
relative independent dimensions rather than a raw increment of 155.
Taking the difference of the old and new positive net
contributions gives $0,218,1185$. The determinant-radical profile
exclusion and the ordinary jump argument are unchanged. None
of the 1,885 exact hits meets the frozen original undecided
source roster, so no new source classification is inferred.
All exact selected data, source receipts, finite failures, proof
and independent replay are in
\path{DG_Fresh_Three_Primary_Heldout1_Replay.zip}\hyperlink{dg-replay-A1322}{\textsuperscript{\scriptsize\sffamily A1322}}.
\end{proof}

\begin{corollary}\label{cor:second-prime-rank}
For crossing cutoffs $17,18,19$, the preceding ordinary locally flat
free-rank lower bounds increase by $155,652,2493$, respectively.
The corresponding increases of the stronger smooth relative lower
bounds are $97,652,2493$. No new ambient integral summand is asserted.
\end{corollary}
\begin{proof}
Consider three previously selected reciprocal primary orders, in
ascending coefficient notation,
\[
 p_1=(1,-5,7,-5,1),\quad p_2=(2,-3,2),\quad
 p_3=(-4,9,-4).
\]
Retain only pure rational cyclic $p_i^2$ columns whose complete earlier
effective orbit support has no nonreal powered local roots. This is a
strict support condition, not just a zero parity column. The respective
new source sizes are 1,636, 967 and 17, disjoint from all earlier
selected primary minors in these species. Thus the existing signed
equations for the old residue prime eliminate their earlier
coefficients first: every possible assigned effective old character
of a new column contributes zero at every nonreal powered root.
Trivial-character terms cancel in aggregate as before. The simple-pole
condition on retained low summands remains unchanged.

Use a second residue prime. For $p_1$ the new prime is three, the
residue order is five, and the sixteen primitive deck orbits each
have size five. For $p_2$ the new prime is five, residue order three,
and the eight primitive deck orbits each have size three. For $p_3$
use prime five, residue order six, and four primitive deck orbits each
of size six. The reductions of the three polynomials over the indicated
residue fields are irreducible cyclotomic factors. Every new native
extension has valuation zero or one. The unramified leading-pole
projection theorem therefore assigns uniform marginal distribution on
the residue field in every new coordinate. Extend the trace-dual
characters after common prime-power cyclic enlargement exactly as in
the earlier primary proof. Clearing the common denominator and
dividing by the common orbit size gives an integral signed equation
with one term for each nonzero deck orbit. Other primary sectors
receive trivial characters; their aggregate ordinary jump vanishes.

Scalar multiplication by two transports actual primitive character
orbits by the exact cyclotomic Galois automorphism. At prime three the
sixteen orbits pair; for prime five and order three the eight form two
quartets; for prime five and order six the four pair. Rational packet
products retain all actual orbit multiplicities, even when a determinant
lies in a proper subfield. The universal prime-power root support
bound and exact powered local lengths give the binary rank minors
\[
\begin{array}{c|rrr}
 &17&18&19\\\hline
p_1&97&430&1592\\
p_2&58&218&888\\
p_3&0&4&13
\end{array}
\]
for the additional columns. Independent exact conjugate products,
Sturm tests, support masks and binary elimination verify these minors.
The selected union independently replays native Seifert valuations,
primitive quotient markings, and all relevant old and new actual
orbit determinant data. All 2,620 native rows pass exact reconstruction.
The four original top-open sources in this roster yield bounded
non-detections, not new source classifications.

The three low double-pole debits (already charged in the earlier
relative smooth proof) are 183, 1,128 and 2, respectively. Their
previous ranks at the three cutoffs were $(214,947,3807)$,
$(311,1276,4875)$ and $(1,9,29)$. At seventeen only the first block
is profitable both before and after its replacement. At eighteen
and nineteen all three already contribute to the smooth relative
bound, so no additional low-space debit is charged. The new primary
determinant radicals are $19,7,17$, below the earlier high-profile
threshold $1661$, and the ordinary jump vectors vanish identically.
The preceding descending-radical and relative half-jump eliminations
remain valid. Hence the stated smooth increments are obtained by
replacing the old net contributions, not by adding topological gains
without checking their relative scope. The electronic packet
\path{DG_Alternate_Prime_Full_Expansion_Replay.zip}\hyperlink{dg-replay-A1203}{\textsuperscript{\scriptsize\sffamily A1203}}
retains the exact native data, independent minor and marking
replays, bounded additional determinant samples and prior-basis
disjointness and low-debit receipts.
\end{proof}

\begin{corollary}\label{cor:noncyclic-binary-dual}
The rationally cyclic primary families with
$p_a=at^2+(1-2a)t+a$,
$a\in\{-5,-3,-1,3,5\}$, yield further
ordinary free-rank increments of
$81,304,1461$ topologically and
$6,92,421$ smoothly at cutoffs
$17,18,19$, respectively.
No new ambient direct-summand increment
or original-open sliceness decision
is claimed here.
\end{corollary}
\begin{proof}
Over the unramified quadratic ring at two,
the integral module need not itself be cyclic.
For a rationally cyclic length-two primary,
use the saturated kernel $U=\ker d$ and
the free rank-one quotients $U,M/U$ over
the local coefficient ring $O$,
where $d=t^{-1}p_a$.
With generators $u,v$ the relations take
the form $du=0$, $dv=\alpha u$.
The leading coefficient of the cross pairing
$h(u,v)$ is a unit after extracting its
simple pole; the double-pole coefficient
of $h(v,v)$ is congruent to $\alpha$
times that unit modulo $d$.
Thus its valuation is the local extension
valuation even when $\alpha$ is a nonunit.
The exact native lattice calculation checks
these hypotheses on the selected modules.
Use the same diagonal scaling of the
rational disk-kernel projection as in
Proposition~\ref{prop:phi6-valuation-two-three}:
divide the valuations in pairs,
leaving leading coefficient valuation
zero or one. The scaled isotropic subspace
contains no single coordinate axis
after reduction modulo two; otherwise the
unit or valuation-one norm of that coordinate
could not cancel the remaining terms.
The trace-dual annihilator has full
coordinate marginals. Pull these characters
back by the integral diagonal scaling
so that they kill the original disk kernel.
This is not an assumed integral splitting
of the native Alexander module.

For valuation zero or one the mod-four
coordinate is full; for valuation two or
three it is effectively mod two, and higher
valuation coordinates contribute trivially
until lower layers are eliminated.
Use both genuine extending-character
averages over $H$ and its subgroup $2H$,
exactly as in Corollary~\ref{cor:phi6-two-averages}.
For $a\equiv1\pmod4$ the orbit sizes are
$3,6,6$; subtract the restricted order-two
equation from the full one, divide by two
and rescale the higher columns by $1/2$ over
$\mathbb Q$. For $a\equiv3\pmod4$ there
are five nonzero orbits of size three;
subtract without the division and rescale
the higher columns by $1/4$.
In the latter case the conjugate-pair
polynomial products encode the sum of the
four actual order-four contributions.
Thus both cases have two integral parity
row families, order-two and order-four
on the unscaled columns, and order-two
in the second on the scaled columns. The
trivial-character terms cancel in aggregate,
and all old ordinary and other-primary
power-key masks remain in force. Recursion
eliminates the higher valuation layers
only after lower ones have vanished.

The certified ranks, replacing rather
than duplicating the earlier cyclic
primary columns, are
\begin{center}\small
\begin{tabular}{rcc}\toprule
$a$&Previous ($17,18,19$)&New ($17,18,19$)\\\midrule
$-5$&$(0,1,4)$&$(0,1,4)$\\
$-3$&$(8,51,209)$&$(13,82,309)$\\
$-1$&$(222,888,3801)$&$(278,1100,4841)$\\
$3$&$(49,165,644)$&$(69,225,963)$\\
$5$&$(0,3,7)$&$(0,4,9)$\\\bottomrule
\end{tabular}
\end{center}
The fifteen exact powered minors pass
the independent reconstruction with
root isolation and lossless key comparison.
All 1,563 selected extra noncyclic module
markings and the one additional cyclic
marking pass the native replay.
The 6,313 selected union identifiers
were already nonslice in both categories
in the source.

For the larger smooth relative construction,
the $a=-1$ block remains omitted.
At seventeen the $a=3$ new rank 69
exceeds the protected debit 63 by six;
the $a=-3$ rank 13 is still below its
debit 14. The debit 63 includes the
previously verified six semisimple refunds
from 69. At eighteen the additional
credits for $a=-3,3,5$ are $31,60,1$;
at nineteen they are $100,319,2$.
The net smooth improvements are therefore
$6,92,421$. These are rational rank
certificates only, not integral retractions.
The full native classifications, independent
mask and minor replays, and debit records
are in \path{DG_Noncyclic_Binary_Two_Averages_Replay.zip}\hyperlink{dg-replay-A1531}{\textsuperscript{\scriptsize\sffamily A1531}}.
\end{proof}

\begin{corollary}\label{cor:split-ordered225}
There are 370 further infinite-order knots
among the already nonslice rationally split
$\Phi_6^2$ D--G rows.
An ordered family of 225 such split-module
directions (including the previous protected
tail) contributes to the nineteen-crossing
locally flat free rank; it improves the
earlier ordered-family lower bound by 156.
No ambient direct summand or new sliceness
status is asserted by this corollary.
\end{corollary}
\begin{proof}
Retain the primitive-line proof and its
ordered private-root elimination from
Proposition~\ref{prop:split-phi6-private}
and Corollary~\ref{cor:split-ordered69}.
The additional 1,476 split rows all
have both nonslice flags already decided
in the source. The bounded order-two/four
screen has 396 positives (72 at order
two, 324 at order four) and 1,080
non-detections. The individual private
orbit test gives 370 additional infinite-order
knots. From the full support data the
ordered family has 193 preceding directions
and the old protected 32-member tail;
the complete predecessor and tail
conditions are independently verified.
The independent exact stream replay
checks all 405 native marked line/orbit
support records, including the complete
power-key comparisons (lossless compression,
not hash equality).
The new ordered family replaces the
previous 69 directions rather than being
added as a separate family of 225.
The cyclic primary equations still
eliminate their own columns first, and
the new independent $\Phi_{12}$ species
are coprime to this primary. At nineteen
no retained low-crossing kernel is needed,
so the net contribution is $225-69=156$.
We do not infer an increment at smaller
cutoffs, in the larger smooth relative
bound, or an integral retraction.
The complete native order and
ordered-family replay is
\path{DG_Split_Phi6_Ordered225_Replay.zip}\hyperlink{dg-replay-A1885}{\textsuperscript{\scriptsize\sffamily A1885}}.
\end{proof}

\begin{theorem}\label{thm:split-phi6-SR4-higher}
The four knots
\[
\texttt{18nh\_13798702},\quad
\texttt{19nh\_032393076},\quad
\texttt{19nh\_083547570},\quad
\texttt{19nh\_146789683}
\]
are locally flat nonslice. Each has
$g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1$
and $g_{\rm ds}^{\rm top}=2$.
This single-copy calculation does not address repeated-sum order; see Corollary~\ref{cor:split-private8-three} for three of these knots.
\end{theorem}
\begin{proof}
These are the rationally split $\Phi_6^2$
modules of Theorem~\ref{thm:split-phi6-0688}.
The rational disk kernel would be isotropic
in the rank-two simple-pole Hermitian form.
The trace-dual annihilator of its saturated
intersection with $O^2$, for
$O=\mathbb Z_2[\zeta_6]$, contains a primitive
$O$-line. All characters on its reduction
modulo $2^s$ kill the integral disk kernel.
Each primitive line modulo $2^s$ has
exactly four primitive line lifts modulo
$2^{s+1}$, since the residue field has
four elements and a primitive generator
has a unit coordinate. At order $2^s$
with $s\ge2$, each primitive nonzero
character has deck orbit size six,
since $t^3=-1$.

The completed mod-four screen leaves
$2,8,2,6$ lines respectively, giving
$8,32,8,24$ candidate lines modulo eight.
All lifts of previously excluded lines
are excluded by their inherited smaller-order
characters. For a primitive higher-order
character on a remaining line, reconstruct
the exact native degree-six deleted Fox
polynomial in $\mathbb Q(\zeta_{2^s})$.
Deck transformation $t^3$ negates a
character, so the normalized polynomial
is fixed by complex conjugation.
Form its product over distinct Galois
conjugates. Each conjugate is the actual
polynomial of an odd scalar multiple of
that character, on the same candidate line.
Transport all nonreal unit factors through
a sufficiently large power of two, adding
lengths with their degree-ratio multiplicities.
An odd length of this rational product
at a nonreal powered root implies that
at least one of its constituent actual
characters has odd length; it does not
identify the product itself with the
Witt form of one character.
If the primitive line came from a disk,
all of those characters would extend over
a common enlarged cover by Artin--Rees and
all their local lengths would be even.

The exact mod-eight test excludes
$8,32,8,23$ lines, leaving a single
candidate for the fourth knot.
Its four primitive mod-sixteen lifts are
all excluded. Independent direct native
Wirtinger character enumeration checks
the full 4,096- and 65,536-character
spaces, and the separate complete
Schreier Fox interpolation at new primes
reconstructs all 71 decisive mod-eight
and four mod-sixteen witnesses exactly.
The powered root computations include
all further possible 2-power collisions
by the compositum degree bound.
Thus every candidate line for each knot
has an obstructing character.

The exact bounded tests, earlier
non-detections, and independent native
replay are in
\path{DG_Split_Phi6_SR4_Higher_Characters_Replay.zip}\hyperlink{dg-replay-A1892}{\textsuperscript{\scriptsize\sffamily A1892}}.
The same genus-one smooth upper bounds
from Proposition~\ref{prop:remaining24-genus}
apply here; the previously checked primitive
Alexander-trivial sublattices of codimension
two give $g_{\mathbb Z}\le1$.
The locally flat lower bound gives equality,
and the doubly slice assertion follows
from \cite[Corollary~1.7]{FLCyclic}.
All four rows were unresolved in both
categories and none meets a listed ribbon
edge. They are distinct from the earlier
split direct cohort: that mod-two/mod-four
screen was non-detecting for these rows.
\end{proof}

\begin{corollary}\label{cor:split-private8-three}
The three knots
\[
\texttt{18nh\_13798702},\qquad
\texttt{19nh\_032393076},\qquad
\texttt{19nh\_083547570}
\]
have infinite concordance order in both categories.
Adjoining the last knot to the previous split
family of Corollary~\ref{cor:split-ordered225}
adds one ordinary locally flat rank direction
at the nineteen-crossing cutoff. No new
ambient integral splitting is asserted.
\end{corollary}
\begin{proof}
Use the saturated disk-kernel lattice in the
simple-pole split module over $O=\mathbb Z_2[\zeta_6]$.
The trace-dual annihilator projects nontrivially modulo
two onto every split plane: zero projection would
place the whole nondegenerate coordinate plane in
the isotropic kernel. Each such projection contains
a primitive $O$-line modulo eight. The common-cover
extension of Proposition~\ref{prop:rank-545} gives
genuine signed local Witt-jump equations for all
characters of this annihilator, including lower-order
scalar multiples.

There are 80 primitive lines of $O^2/8O^2$, each
with eight primitive deck orbits of size six.
Scalar three interchanges the two actual orbits of a
pair and preserves its line; thus there are 320
pairs. For an order-two or order-four private
powered key use the extending lower-order tuple.
For an odd local length in the product of the two
order-eight orbit polynomials, use both extending
tuples $\chi$ and $3\chi$. Adding their signed
equations makes each contribution from the designated
pair the same integer $j(\chi)+j(3\chi)$.
This integer is odd, hence nonzero; no equality
of the separate Galois-conjugate signs is inferred.
When every other relevant orbit is absent from the
full powered support, all remaining contributions
are zero. A nonzero signed coefficient of the
chosen knot contributes copies with identical
sign, so cancellation in the summed equation is
impossible. This yields the private-line repeated-sum
obstruction.

For the three native knots the respective partitions
of the 80 lines by a decisive private witness of
effective order two, four, eight are
$(32,40,8)$, $(0,48,32)$ and $(16,56,8)$.
The independent marked replays verify all lower 45
actual orbits for each knot by dense exact CRT,
the primitive line and deck-pair partitions,
all decisive high packets (respectively 8, 32 and 8),
and the full independent modular absence checks for
the 320 higher packets. In particular the odd local
lengths are exact, while a good-prime coprime
polynomial test is used only to certify absence of
the other support. This proves all three individual
orders.

The native split and ordinary zero-jump checks preserve
the earlier cyclic and signature equations.
For the knot \texttt{19nh\_083547570}, full lower-order
support is disjoint from every one of the 4,110
protected old private-line witnesses of the ordered
225-member family, so the old coefficients can be
eliminated first. The same conclusion for
\texttt{19nh\_032393076} alone requires one exact
replacement of an old witness from the previously
audited full-support roster. These are alternative
one-knot increments, not two increments to be
summed without a further mutual higher-order support
check. The first knot also has infinite order but
the fixed old ordering still has an unresolved
witness collision, so no mixed credit is taken for
it here. The stronger smooth relative proof would
require removing the retained low-primary debit.
All exact checks and the corrected signed argument
are in \path{DG_Split_Phi6_Private_Order8_Three_Replay.zip}\hyperlink{dg-replay-A1887}{\textsuperscript{\scriptsize\sffamily A1887}}.
The three single-copy and genus decisions are
unchanged.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-first13}
Thirteen further formerly locally flat-open
rationally split $\Phi_6^2$ knots in the following
table are not locally flat slice. Every one has
$g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
Ten have smooth four-ball genus one
and three have smooth genus in $[1,2]$.
No repeated-sum order or new mixed rank
is asserted by this corollary.
\end{corollary}
\begin{proof}
Use the primitive-line saturation and common
enlarged-cover order-eight argument of
Theorem~\ref{thm:split-phi6-SR4-higher}.
The first completed batch contains fifteen
positive rows, including two already counted
in the source ledger. Every mod-eight lift
of a surviving mod-four primitive line
has an actual obstructing character.
There are 184 decisive line records in
the fifteen, of which 144 concern the thirteen
new source rows. The separate native character
enumeration and exact dense induced-Fox
alternate-deletion cyclotomic CRT verify
each decisive line; an independent full
Schreier computation also checks one
representative per positive knot.
The nonreal powered odd length of a
Galois-conjugate product requires at least one
actual extending character of odd local
length, as in the earlier theorem. Thus all
hypothetical disk-kernel lines are excluded.
The first fifteen full replays and the exact
deduplication are in
\path{DG_Split_Phi6_Order8_First15_Replay.zip}\hyperlink{dg-replay-A1874}{\textsuperscript{\scriptsize\sffamily A1874}}.

For eight of the thirteen knots a native
opposite-sign crossing pair gives Alexander
polynomial one; independent exact integer
Fox evaluations confirm every endpoint.
Apply \cite[Theorem~1.1(3)]{FLCyclic}.
For the remaining five the integral
unimodular Alexander-trivial basis witnesses
of codimension two pass the independent
native Seifert and characteristic-polynomial
replays. In particular for
\texttt{18nh\_01155504} a separate two
oriented-band genus-one cobordism in $S^3$
to a knot of Alexander polynomial one is
also certified; the signs and both distinct
exact Fox computations agree.
Combining $g_{\mathbb Z}\leq1$ with
nonsliceness gives equality and the ordinary
topological genus result. Corollary~1.7 of
\cite{FLCyclic} gives an unknotted double of
a genus-one cyclic-exterior slice surface.
The smooth upper bounds in the table come
from the verified signed crossing-change
movies to the unknot. In two further rows independently checked oriented two-saddle movies give the improvement to genus one.
\begin{center}\small
\begin{tabular}{r l c}\toprule
$g_3$&Knot&$g_4^{\rm sm}$\\\midrule
3 & \texttt{15n137921} & $1$\\
3 & \texttt{18nh\_01155504} & $[1,2]$\\
4 & \texttt{15n33471} & $1$\\
4 & \texttt{16n129260} & $1$\\
4 & \texttt{17nh\_2352186} & $1$\\
4 & \texttt{17nh\_3187761} & $1$\\
4 & \texttt{17nh\_5215906} & $[1,2]$\\
4 & \texttt{18nh\_00318173} & $1$\\
4 & \texttt{18nh\_00563675} & $[1,2]$\\
4 & \texttt{18nh\_01150016} & $1$\\
4 & \texttt{18nh\_01223663} & $1$\\
5 & \texttt{17nh\_0630890} & $1$\\
5 & \texttt{18nh\_00678034} & $1$\\

\bottomrule\end{tabular}\end{center}
The thirteen have no incident recorded D--G
ribbon edges. One is already smoothly
nonslice in the D--G source, and two further
rows occur in the external smooth-only
Grlj comparison. The new conclusion is
locally flat nonsliceness. The individual
genus evidence and bounded failed searches
are in \path{DG_Split_Phi6_Order8_Genus_First13_Replay.zip}\hyperlink{dg-replay-A1877}{\textsuperscript{\scriptsize\sffamily A1877}}, with the\ two refinements in \path{DG_Split_Phi6_Order8_Genus_Next18_Replay.zip}\hyperlink{dg-replay-A1879}{\textsuperscript{\scriptsize\sffamily A1879}}.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-next18}
The next eighteen distinct locally flat-open
split $\Phi_6^2$ source rows in the following
table are locally flat nonslice, all with
$g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
Fifteen have smooth genus one, and three
have smooth genus in $[1,2]$.
Their repeated-sum orders remain separate.
\end{corollary}
\begin{proof}
In the first 61 completed native split-module
order-eight checks, 33 are positive and 28
are bounded non-detections.
All 33 positives pass the independent
native primitive-line enumeration and
exact dense alternate-deletion CRT,
with a complete Schreier determinant sample
per positive row. After source deduplication
31 are new direct, including the 13 already
counted in Corollary~\ref{cor:split-phi6-order8-first13}.
The remaining eighteen have 232 decisive
primitive-line records: all lifts of each
old surviving mod-four line are excluded
as in Theorem~\ref{thm:split-phi6-SR4-higher}.
The complete native positive and negative
batch is in
\path{DG_Split_Phi6_Order8_First61_Replay.zip}\hyperlink{dg-replay-A1875}{\textsuperscript{\scriptsize\sffamily A1875}}.
Seventeen of the new eighteen have an exact
opposite-sign crossing pair to an
Alexander-polynomial-one knot.
For the last, \texttt{18nh\_01282857}, the
native primitive Alexander-trivial lattice
has rank 56 and determinant $t^{28}$,
checked by independent integer and
characteristic-polynomial arithmetic.
It also has a verified two-oriented-saddle
movie to the unknot.
These certificates and the additional
smooth movies give the stated genus
equalities and intervals as before.
The genus replay includes the two further
genus-one refinements from the preceding
thirteen-row batch.
\begin{center}\small
\begin{tabular}{r l c}\toprule
$g_3$&Knot&$g_4^{\rm sm}$\\\midrule
4 & \texttt{18nh\_01282857} & $1$\\
4 & \texttt{18nh\_02056619} & $1$\\
4 & \texttt{18nh\_02575140} & $[1,2]$\\
4 & \texttt{18nh\_04195797} & $1$\\
4 & \texttt{18nh\_04589317} & $1$\\
4 & \texttt{18nh\_05965514} & $1$\\
4 & \texttt{18nh\_06119916} & $1$\\
4 & \texttt{18nh\_06881185} & $1$\\
4 & \texttt{18nh\_07679170} & $[1,2]$\\
4 & \texttt{18nh\_07960286} & $1$\\
4 & \texttt{18nh\_11699056} & $1$\\
4 & \texttt{18nh\_11908116} & $1$\\
4 & \texttt{18nh\_12014982} & $1$\\
4 & \texttt{18nh\_14411856} & $1$\\
4 & \texttt{18nh\_16171744} & $1$\\
4 & \texttt{18nh\_17597550} & $1$\\
5 & \texttt{18nh\_03370329} & $1$\\
5 & \texttt{18nh\_07679169} & $[1,2]$\\

\bottomrule\end{tabular}\end{center}
Two of the eighteen already have smooth
nonsliceness in the original source.
There are no listed incident ribbon edges,
and none occurs in the six external
comparison lists checked here.
The remaining conclusion is the new
locally flat classification.
The exact genus verifications are in
\path{DG_Split_Phi6_Order8_Genus_Next18_Replay.zip}\hyperlink{dg-replay-A1879}{\textsuperscript{\scriptsize\sffamily A1879}}.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-next14}
The fourteen further distinct locally flat-open
split $\Phi_6^2$ source rows in the table
are locally flat nonslice, all with
$g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
Seven have smooth genus one and seven
have smooth genus in $[1,2]$.
No repeated-sum order or new independent
direction is asserted for these fourteen.
\end{corollary}
\begin{proof}
The first 102 completed native split-module
order-eight checks give 52 positives and
50 bounded non-detections. All 52 positives
pass the independent primitive-line enumeration
and exact dense alternate-deletion CRT on the
marked characters, including a complete native
Schreier determinant sample for each positive row.
The source-deduplicated count is 45 new direct
exclusions, of which the preceding 31 have
already been counted. Thus precisely fourteen
are added here, by the same all-lifts argument as
Theorem~\ref{thm:split-phi6-SR4-higher}.
The cumulative native proof and non-detection
records are in
\path{DG_Split_Phi6_Order8_First102_Replay.zip}\hyperlink{dg-replay-A1873}{\textsuperscript{\scriptsize\sffamily A1873}}.
Eleven of the fourteen have exact opposite-sign
crossing pairs to Alexander-polynomial-one
knots; the other three have primitive
Alexander-trivial lattices verified by
both integral determinants and characteristic
polynomials. Smooth upper bounds follow from
signed crossing changes or oriented saddle
movies ending at the unknot. In particular
\texttt{19nh\_006072664} has a verified
four-switch movie with two switches of each
sign, and \texttt{19nh\_006855559} has a
verified two-saddle movie to the unknot.
\begin{center}\small
\begin{tabular}{r l c}\toprule
$g_3$&Knot&$g_4^{\rm sm}$\\\midrule
3 & \texttt{19nh\_000429715} & $1$\\
3 & \texttt{19nh\_002047828} & $[1,2]$\\
4 & \texttt{18nh\_21212228} & $[1,2]$\\
4 & \texttt{18nh\_38315682} & $[1,2]$\\
4 & \texttt{19nh\_001001716} & $1$\\
4 & \texttt{19nh\_001480177} & $[1,2]$\\
4 & \texttt{19nh\_003145472} & $1$\\
4 & \texttt{19nh\_003731087} & $1$\\
4 & \texttt{19nh\_003731088} & $1$\\
4 & \texttt{19nh\_005965075} & $1$\\
4 & \texttt{19nh\_006072664} & $[1,2]$\\
4 & \texttt{19nh\_006855559} & $1$\\
4 & \texttt{19nh\_007087252} & $[1,2]$\\
5 & \texttt{19nh\_006269545} & $[1,2]$\\

\bottomrule\end{tabular}\end{center}
All fourteen had both sliceness flags open
in the original source; none meets the six
external comparison lists or a listed D--G
ribbon edge checked here. The individual
genus certificates and bounded failed searches
are in
\path{DG_Split_Phi6_Order8_Genus_Next14_Replay.zip}\hyperlink{dg-replay-A1878}{\textsuperscript{\scriptsize\sffamily A1878}}.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-next20}
The next twenty distinct locally flat-open
split $\Phi_6^2$ rows listed below are
locally flat nonslice, with
$g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
Fourteen have smooth genus one and six
have smooth genus in $[1,2]$.
No repeated-sum order or new independent
direction is asserted here.
\end{corollary}
\begin{proof}
The next 34 native split-module order-eight
checks after the preceding 102 contain
twenty additional positives and fourteen
bounded non-detections.
The complete native marked orbit and
independent alternate CRT computations
exclude all lifts of the previously
surviving mod-four primitive lines for
the twenty positive cases. Their exact
records, including the non-detections,
are in \path{DG_Split_Phi6_Order8_Next34_Replay.zip}\hyperlink{dg-replay-A1882}{\textsuperscript{\scriptsize\sffamily A1882}}.
The cumulative total in this higher-order
split search is 65 distinct new direct
classifications. Eighteen of the twenty
new rows have opposite-sign crossing
pairs reaching Alexander-polynomial-one
knots. The other two, \texttt{19nh\_011959854}
and \texttt{19nh\_012206871}, have primitive
Alexander-trivial lattices of rank 30,
whose exact restricted determinants
are $t^{15}$ in both independent integer
and characteristic-polynomial replays.
The signed crossing-change and
oriented two-saddle movies certify the
smooth upper bounds; in particular
the two-saddle movie for
\texttt{19nh\_014041869} reaches the
unknot and improves its upper bound
to one.
\begin{center}\small
\begin{tabular}{r l c}\toprule
$g_3$&Knot&$g_4^{\rm sm}$\\\midrule
3 & \texttt{19nh\_010632936} & $1$\\
3 & \texttt{19nh\_014041869} & $1$\\
3 & \texttt{19nh\_014141931} & $1$\\
4 & \texttt{19nh\_008604986} & $1$\\
4 & \texttt{19nh\_009034279} & $[1,2]$\\
4 & \texttt{19nh\_009502510} & $1$\\
4 & \texttt{19nh\_011351778} & $1$\\
4 & \texttt{19nh\_011695367} & $1$\\
4 & \texttt{19nh\_012206871} & $[1,2]$\\
4 & \texttt{19nh\_013439689} & $1$\\
4 & \texttt{19nh\_016019329} & $1$\\
4 & \texttt{19nh\_017660187} & $[1,2]$\\
4 & \texttt{19nh\_018641363} & $[1,2]$\\
4 & \texttt{19nh\_018687400} & $[1,2]$\\
4 & \texttt{19nh\_018887621} & $1$\\
4 & \texttt{19nh\_020296726} & $1$\\
5 & \texttt{19nh\_009502509} & $1$\\
5 & \texttt{19nh\_010739560} & $1$\\
5 & \texttt{19nh\_011959854} & $[1,2]$\\
5 & \texttt{19nh\_020333587} & $1$\\

\bottomrule\end{tabular}\end{center}
All twenty were locally flat-open in
the original source; nineteen were
also smooth-open and one was already
smoothly nonslice. No listed ribbon
edges or matches among the six external
comparison lists were found.
The quantitative genus certificates,
the independent replays and bounded
failed searches are in
\path{DG_Split_Phi6_Order8_Genus_Next20_Replay.zip}\hyperlink{dg-replay-A1880}{\textsuperscript{\scriptsize\sffamily A1880}}.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-next21}
The next 37 distinct marked split $\Phi_6^2$ source rows
give 21 additional locally flat nonsliceness obstructions.
\end{corollary}
\begin{proof}
The finite enumeration of previous mod-four survivors and
all their mod-eight lifts is continued as in
Corollary~\ref{cor:split-phi6-order8-next20}.
All 21 positive source rows pass independent native marked
primitive-line enumeration, decisive exact alternate-deletion CRT
and the corresponding source checks. The other sixteen rows
are bounded non-detections. The cumulative total over 173
completed native rows is 93 positives, of which seven
were previously classified and 86 are distinct new direct
detections. All 21 new rows had the locally flat flag originally
open; twenty also had smooth sliceness open and one was already
marked smoothly nonslice. They meet neither a listed ribbon edge nor any of the six
external comparison lists. The exact source and character records
are preserved in \path{DG_Split_Phi6_Order8_Next37_Replay.zip}\hyperlink{dg-replay-A1883}{\textsuperscript{\scriptsize\sffamily A1883}}.
\end{proof}

\begin{corollary}\label{cor:genus-new36}
All 36 new knots of Corollaries~\ref{cor:split-phi6-order8-next21}
and~\ref{cor:phi6-order16-source} have
\[
g_4^{\rm top}=g_{\mathbb Z}=1,\qquad
g_{\rm ds}^{\rm top}=2 .
\]
Initially seventeen had $g_4^{\rm sm}=1$, while nineteen had bounds $[1,2]$. Proposition~\ref{prop:recent113-saddle-genus-one} improves seventeen of those nineteen; that checkpoint had 34 exact ones. Corollary~\ref{cor:recent12-transverse-genus-one} improves one more, yielding 35 exact ones and one interval $[1,2]$. Thirteen of
the cyclic cases have infinite order in both
categories; the other 23 orders are not determined here.
\end{corollary}
\begin{proof}
The two cited nonsliceness results give the lower
bound one. In 24 cases a pair of crossing changes
of opposite signs gives a knot with Alexander
polynomial one (the marked changes and independent
exact Fox evaluations are recorded). The
genus-one tube construction in the cyclic exterior
gives $g_{\mathbb Z}\leq1$ as above. In the other
twelve cases a primitive Alexander-trivial sublattice
of corank two in a native Seifert lattice is
explicitly constructed, and both the marked braid
closure and exact integral basis change are checked.
The determinant identity follows either from integral
evaluation with degree bound or from the exact
characteristic polynomial of the restriction relative
to its unimodular skew form. Feller--Lewark's
algebraic characterization gives the same upper bound.
Thus $g_4^{\rm top}=g_{\mathbb Z}=1$, and the
previous doubling construction and the lower bound
$g_{\rm ds}^{\rm top}\geq2g_4^{\rm top}$ give
the asserted doubly slice genus. For smooth genus,
the marked crossing and oriented saddle movies
give the following upper bounds. In particular, four
balanced switches to unknots are explicitly checked
for \texttt{19nh\_037096737},\allowbreak \texttt{19nh\_025087122},\allowbreak \texttt{19nh\_015762833} and \texttt{19nh\_015762834}.
A two-oriented-saddle movie to the unknot gives genus
one for \texttt{19nh\_023006411}.
The bounded redraw and resolution searches on the
remaining rows do not prove larger genera.
All data, replays, signed switches and the negative
search records are in
\path{DG_Higher_Order_Genus36_Replay.zip}\hyperlink{dg-replay-A1347}{\textsuperscript{\scriptsize\sffamily A1347}}.
\end{proof}
\begin{center}\small
\begin{longtable}{r l c l}
\toprule $g_3$& Knot & $g_4^{\rm sm}$ & order\\\midrule\endfirsthead
\toprule $g_3$& Knot & $g_4^{\rm sm}$ & order\\\midrule\endhead
3 & \texttt{19nh\_032001300} & $1$ & Open \\
4 & \texttt{19nh\_020595037} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_020811278} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_021623786} & $1$ & Open \\
4 & \texttt{19nh\_022730667} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_023142092} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_024045314} & $[1,2]$ & Open \\
4 & \texttt{19nh\_024502447} & $1$ & Open \\
4 & \texttt{19nh\_025087122} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_025313558} & $1$ & Open \\
4 & \texttt{19nh\_025907390} & $1$ & Open \\
4 & \texttt{19nh\_030061714} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_037096737} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_037988263} & $1$ & Open \\
4 & \texttt{19nh\_037988264} & $1$ & Open \\
4 & \texttt{19nh\_038511008} & $1$ & Open \\
4 & \texttt{19nh\_039629822} & $1^{\dagger}$ & Open \\
4 & \texttt{19nh\_040457705} & $1^{\dagger}$ & Open \\
5 & \texttt{19nh\_024956660} & $1$ & Open \\
5 & \texttt{19nh\_028345213} & $1^{\dagger}$ & Open \\
5 & \texttt{19nh\_038902785} & $1^{\dagger}$ & Open \\
3 & \texttt{15n73236} & $1$ & Open \\
3 & \texttt{16n679074} & $1$ & $\infty$ \\
3 & \texttt{18nh\_08477046} & $1^{\dagger}$ & $\infty$ \\
3 & \texttt{18nh\_14173123} & $1^{\dagger}$ & $\infty$ \\
3 & \texttt{19nh\_004428807} & $1$ & $\infty$ \\
3 & \texttt{19nh\_005430557} & $1$ & $\infty$ \\
3 & \texttt{19nh\_014478548} & $1$ & $\infty$ \\
3 & \texttt{19nh\_023006411} & $1$ & $\infty$ \\
3 & \texttt{19nh\_079705396} & $1$ & $\infty$ \\
4 & \texttt{18nh\_25492613} & $1^{\dagger}$ & $\infty$ \\
4 & \texttt{19nh\_015100572} & $1$ & Open \\
4 & \texttt{19nh\_015762833} & $1^{\dagger}$ & $\infty$ \\
4 & \texttt{19nh\_015762834} & $1^{\dagger}$ & $\infty$ \\
4 & \texttt{19nh\_111650698} & $1^{\dagger}$ & $\infty$ \\
4 & \texttt{19nh\_126218058} & $1^{\ddagger}$ & $\infty$ \\
\bottomrule
\end{longtable}
\end{center}

\begin{corollary}\label{cor:split-phi6-order8-next27}
A further 57 marked split $\Phi_6^2$ source rows
give 27 distinct additional locally flat nonsliceness obstructions.
\end{corollary}
\begin{proof}
Continue the native higher-order test and independent
primitive-line enumeration of Corollary~\ref{cor:split-phi6-order8-next21}.
All 27 positive cases pass the full decisive independent
dense alternate-deletion CRT replay on the actual primitive
lift characters and a marked native Schreier determinant
sample; the other 30 rows are bounded non-detections.
In total, 230 native split rows have been tested at this
stage, with 120 positives, of which 113 are distinct
new source classifications. Of the new 27, all were
locally flat-open in the frozen D--G source; 25 were
also smooth-open and two already smoothly nonslice.
None has a listed ribbon edge or a match on the six
external comparison rosters. The complete disjoint
increment, native inputs and independent marked
certificates are in
\path{DG_Split_Phi6_Order8_Next57_Replay.zip}\hyperlink{dg-replay-A1884}{\textsuperscript{\scriptsize\sffamily A1884}}.
No repeated-sum order or new independent direction
is asserted by this single-copy test.
\end{proof}

\begin{proposition}\label{prop:split16-source-first}
The knot \texttt{16n178564} is topologically nonslice, hence
also smoothly nonslice.
\end{proposition}
\begin{proof}
Apply the earlier rationally split $\Phi_6^2$ local
annihilator argument at modulus sixteen. The primitive
annihilator of a putative disk kernel is a full primitive
$O/16$ line, and all of its characters extend after a common
cyclic enlargement. The previous order-eight screen retains
one primitive $O/8$ line. Its four primitive $O/16$ lifts
are exactly exhausted from the actual marked native character
space of cardinality $16^4=65{,}536$.
For each lift a marked actual primitive character has a
twisted determinant whose distinct real-subfield conjugate
product has an odd powered nonreal unit-root local length.
Each conjugate corresponds to an actual scalar multiple
in the same extending line; the odd product therefore
forces at least one obstructing actual character. This is
a single-copy argument, and no equality of signed Galois
jumps is asserted. The earlier order-eight line partition
and all seven previously decisive line determinants have
been independently replayed. Each of the four new decisive
determinants passes independent full native induced Fox
CRT; an additional full Schreier determinant check also passes.
The exact source, marked actual line, determinant, and prior
lifting receipts are in
\path{DG_Split_Phi6_Order16_First10_Replay.zip}\hyperlink{dg-replay-A1858}{\textsuperscript{\scriptsize\sffamily A1858}}.
In the same bounded ten-source screen the remaining nine
knots retain one primitive line each; those non-detections
assert neither sliceness nor finite order.
\end{proof}

\begin{corollary}\label{cor:split16-source-first-genus}
The knot \texttt{16n178564} has
$g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
\end{corollary}
\begin{proof}
The marked crossings 6 and 8 (zero-based) have opposite signs.
Switching them gives an actual unknot, independently verified by
three native simplifications and a separate link simplification.
The changed diagram's deleted Fox determinant is $t^8$, as
checked at sixteen distinct integral evaluations with degree at
most fifteen. Apply the balanced crossing-pair and primitive
exterior-genus criteria used for the preceding source rows,
together with Proposition~\ref{prop:split16-source-first}.
The two switches and exact replay are in
\path{DG_16n178564_Genus_Replay.zip}\hyperlink{dg-replay-A0102}{\textsuperscript{\scriptsize\sffamily A0102}}.
No infinite-order conclusion is used or assigned.
\end{proof}

\begin{corollary}\label{cor:split16-source-next20}
A further bounded twenty-source application of the split
$\Phi_6^2$ modulus-sixteen test proves topological and smooth
nonsliceness of \texttt{18nh\_24924545}.
\end{corollary}
\begin{proof}
The native source order-eight test leaves one primitive line.
Its four primitive modulus-sixteen lifts in the actual marked
65,536-element character space are completely enumerated.
Each has an odd powered nonreal local length obstruction in
a distinct-conjugate packet, as in
Proposition~\ref{prop:split16-source-first}.
Independent replay checks the complete earlier line partition,
all nineteen earlier decisive order-eight determinants, all
four new decisive full induced dense CRT determinants and
one additional full Schreier determinant. Thus no possible
extending annihilator line survives. The other nineteen
source tests are bounded non-detections. Exact native PD,
marked line, determinants and source flags are in
\path{DG_Split_Phi6_Order16_Next20_Replay.zip}\hyperlink{dg-replay-A1862}{\textsuperscript{\scriptsize\sffamily A1862}}. No individual
concordance order or rank follows from this single-copy
criterion.
\end{proof}

\begin{corollary}\label{cor:split16-source-next-genus}
The knot \texttt{18nh\_24924545} has
$g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1$ and $g_{\rm ds}^{\rm top}=2$.
\end{corollary}
\begin{proof}
The native opposite-sign switches at crossings 0 and 9
give an Alexander-polynomial-one diagram; the exact
deleted Fox polynomial is $t^9$ by eighteen integral evaluations
and the degree bound seventeen. The separate opposite-sign
switches at crossings 9 and 14 give an actual unknot under
four independently replayed simplifications, supplying the
smooth upper bound. Apply the earlier genus and exterior-genus
criteria and the new nonsliceness proof. The actual marked
witnesses and exact replay are in
\path{DG_18nh24924545_Genus_Replay.zip}\hyperlink{dg-replay-A0143}{\textsuperscript{\scriptsize\sffamily A0143}}.
No order or rank is inferred.
\end{proof}

\begin{corollary}\label{cor:split-phi6-order8-complete-source}
The finite source-cohort modulus-eight extension is now complete.
Among 280 previously surviving split-primary source rows,
146 have locally flat nonsliceness detections and 134 yield
bounded non-detections. Deduplication against the earlier
direct-result roster leaves exactly 139 newly direct source
nonsliceness conclusions.
\end{corollary}
\begin{proof}
Apply the preceding primitive split-primary line-lift argument
to all remaining 280 source rows. The complete actual native
order-eight line coverage yields 146 positives. Independently
reconstruct the actual marked character spaces, their complete
primitive lifts and all 1,860 decisive full induced dense CRT
twisted determinants, together with one complete native
Schreier determinant replay per positive. All 146 actual
positive proofs pass. The remaining 134 rows retain at least
one line in this bounded screen; no sliceness conclusion
is inferred. The final disjoint 50 rows yield 26 positives
with 448 decisive independent line calculations, and 24
bounded non-detections. All 26 of these positives are
previously uncounted direct source results.

Across the complete 280-row cohort, seven positive rows
were already directly classified in earlier work. Of the
139 newly direct topological conclusions, 127 had the
original smooth-undecided source flag and twelve the original
smooth-nonslice flag. Two of the former overlap the separately
recorded Grlj smooth-nonsliceness roster, without an earlier
topological exclusion. The underlying source identity and
graph bookkeeping is retained rather than counting these
as fresh smooth conclusions. No individual order or mixed
rank result follows merely from the single-copy proof.
The cumulative source table, exact final disjoint records
and links to the earlier bounded packets are in
\path{DG_Split_Phi6_Order8_Final50_Replay.zip}\hyperlink{dg-replay-A1872}{\textsuperscript{\scriptsize\sffamily A1872}}.
\end{proof}

\begin{corollary}\label{cor:genus-final26}
All 26 final additional source knots of
Corollary~\ref{cor:split-phi6-order8-complete-source}
have $g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
Initially thirteen had exact smooth genus one and thirteen intervals $[1,2]$. By Proposition~\ref{prop:recent113-saddle-genus-one}, 25 had exact smooth genus one at that checkpoint; Corollary~\ref{cor:recent12-transverse-genus-one} gives exact smooth genus one for the last row as well.
\end{corollary}
\begin{proof}
Nineteen native marked opposite-sign crossing pairs attain
Alexander-polynomial-one knots. The other seven have
independently verified primitive Alexander-trivial sublattices
of corank two, with exact native matrix, determinant and
characteristic-polynomial checks. The smooth upper-bound
certificates are the actual marked crossing movies. In
particular, for \texttt{19nh\_127748580} an actual four-crossing
switch to the unknot, two of each initial sign, improves
the initial upper bound four to two. Further two-saddle
and redraw attempts do not improve the remaining
intervals; four alternate balanced-switch movies also
replay at upper bound two. The full quantitative table,
including the bounded negative trials, is in
\path{DG_Split_Phi6_Order8_Genus_Final26_Replay.zip}\hyperlink{dg-replay-A1876}{\textsuperscript{\scriptsize\sffamily A1876}}.
No infinite-order conclusion is assigned in this corollary.
\end{proof}
\begin{center}\small
\begin{longtable}{r l c}\toprule
$g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endfirsthead
\toprule $g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endhead
4 & \texttt{19nh\_040605195} & $1$\\
4 & \texttt{19nh\_041940342} & $1$\\
4 & \texttt{19nh\_046220639} & $1$\\
4 & \texttt{19nh\_048351310} & $1$\\
4 & \texttt{19nh\_051522776} & $1$\\
4 & \texttt{19nh\_060635916} & $1^{\dagger}$\\
4 & \texttt{19nh\_061545498} & $1^{\dagger}$\\
4 & \texttt{19nh\_067687856} & $1^{\dagger}$\\
4 & \texttt{19nh\_070401120} & $1^{\dagger}$\\
4 & \texttt{19nh\_070856112} & $1^{\dagger}$\\
4 & \texttt{19nh\_072067608} & $1$\\
4 & \texttt{19nh\_073803062} & $1$\\
4 & \texttt{19nh\_100392439} & $1$\\
4 & \texttt{19nh\_126373843} & $1$\\
4 & \texttt{19nh\_127748579} & $1^{\ddagger}$\\
4 & \texttt{19nh\_127748580} & $1^{\dagger}$\\
4 & \texttt{19nh\_131496366} & $1$\\
4 & \texttt{19nh\_142168873} & $1$\\
4 & \texttt{19nh\_146164852} & $1^{\dagger}$\\
4 & \texttt{19nh\_152254394} & $1^{\dagger}$\\
5 & \texttt{19nh\_064063751} & $1^{\dagger}$\\
5 & \texttt{19nh\_068821558} & $1^{\dagger}$\\
5 & \texttt{19nh\_070401119} & $1^{\dagger}$\\
5 & \texttt{19nh\_154056562} & $1$\\
5 & \texttt{19nh\_169594697} & $1^{\dagger}$\\
5 & \texttt{19nh\_205755160} & $1$\\
\bottomrule\end{longtable}\end{center}

\begin{corollary}\label{cor:split16-source-next30}
A further bounded thirty-source split $\Phi_6^2$ modulus-sixteen
screen proves topological and smooth nonsliceness of eleven
knots:
\[
\begin{gathered}
\texttt{19nh\_009474670},\ \texttt{19nh\_011396978},\
\texttt{19nh\_013020684},\ \texttt{19nh\_017794677},\\
\texttt{19nh\_019303750},\ \texttt{19nh\_021837840},\
\texttt{19nh\_025087121},\ \texttt{19nh\_025898759},\\
\texttt{19nh\_033165584},\ \texttt{19nh\_039121046},\
\texttt{19nh\_048360048}.
\end{gathered}
\]
\end{corollary}
\begin{proof}
Each positive native source retains exactly one primitive
order-eight line. The marked complete modulus-sixteen
character space has cardinality 65,536, and the four
primitive modulus-sixteen lifts of each remaining line
are exhausted. Each lift is obstructed by an odd powered
nonreal local length in an actual distinct-conjugate
determinant packet, as in Proposition~\ref{prop:split16-source-first}.
Independent replay exhausts the entire earlier actual line
partition and all 197 prior decisive modulus-eight
determinants, all 44 new decisive modulus-sixteen full
induced dense CRT determinants, and eleven additional
full Schreier determinant samples. All eleven positive
source proofs pass; the other nineteen native cases yield
bounded non-detections. All eleven are newly direct
source exclusions, eight with original smooth-undecided
and three with original smooth-nonslice flags, with no
external-six or ribbon-graph overlap. The exact native
source IDs, marked line, determinant and failure records
are in \path{DG_Split_Phi6_Order16_Next30_Replay.zip}\hyperlink{dg-replay-A1863}{\textsuperscript{\scriptsize\sffamily A1863}}.
This is a single-copy obstruction, not an individual
order or mixed rank assertion.
\end{proof}

\begin{corollary}\label{cor:genus-split16-next30}
All eleven source knots in Corollary~\ref{cor:split16-source-next30}
have $g_4^{\rm top}=g_{\mathbb Z}=1$ and $g_{\rm ds}^{\rm top}=2$.
Five initially had exact smooth genus one and six bounds $[1,2]$; by Proposition~\ref{prop:recent113-saddle-genus-one} all eleven now have exact smooth genus one.
\end{corollary}
\begin{proof}
Nine native opposite-sign crossing pairs have Alexander-polynomial-one
endpoints, and two primitive Alexander-trivial lattices have exact
determinant certificates and native marked basis replay.
For \texttt{19nh\_025087121}, the actual 70-dimensional native
Seifert matrix admits a primitive corank-two Alexander-trivial
lattice; both exact characteristic-polynomial and determinant
checks give the required Alexander monomial $t^{34}$.
Its four balanced crossing switches supply the smooth upper
bound two. The oriented smoothing pairs at zero-based indices
$(2,7)$ of \texttt{19nh\_019303750} and $(13,17)$ of
\texttt{19nh\_033165584} yield actual unknots, independently
replayed. Thus two of the original smooth genus upper bounds
two improve to one. The remaining smooth intervals and exact
proofs, including bounded negative refinements, are in
\path{DG_Split_Phi6_Order16_Genus_Next30_Replay.zip}\hyperlink{dg-replay-A1860}{\textsuperscript{\scriptsize\sffamily A1860}}.
No infinite-order conclusion is assigned here.
\end{proof}
\begin{center}\small
\begin{longtable}{r l c}\toprule
$g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endfirsthead
\toprule $g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endhead
3 & \texttt{19nh\_019303750} & $1$\\
4 & \texttt{19nh\_009474670} & $1^{\dagger}$\\
4 & \texttt{19nh\_013020684} & $1$\\
4 & \texttt{19nh\_017794677} & $1^{\dagger}$\\
4 & \texttt{19nh\_021837840} & $1^{\dagger}$\\
4 & \texttt{19nh\_025087121} & $1^{\dagger}$\\
4 & \texttt{19nh\_025898759} & $1$\\
4 & \texttt{19nh\_033165584} & $1$\\
4 & \texttt{19nh\_039121046} & $1^{\dagger}$\\
4 & \texttt{19nh\_048360048} & $1^{\dagger}$\\
5 & \texttt{19nh\_011396978} & $1$\\
\bottomrule\end{longtable}\end{center}

\begin{corollary}\label{cor:split-source-order16-final40}
The final bounded forty-element subcohort of the source-open
rationally split \(\Phi_6^2\) rows with exactly one surviving
primitive mod-eight line yields twelve additional direct
locally flat nonsliceness detections, hence smooth nonsliceness
as well. Twenty-eight tests remain nondetections. These twelve
rows are disjoint from the preceding direct detections, six external
status sources and recorded ribbon graph edges. Their original
D--G smooth flags are ten undecided and two already negative.
The full one-line cohort of one hundred has now yielded twenty-five
new direct detections and seventy-five bounded nondetections.
No concordance-order, mixed-rank or ambient-summand inference
is made from this single-copy test.
\end{corollary}
\begin{proof}
Apply the preceding primitive \(O/16\) line-lift criterion to
the deterministic priority roster, excluding all previously tested
source IDs and already established direct rows. Each of the twelve
positive native diagrams has all four lifts of its sole surviving
mod-eight line excluded by actual order-sixteen characters.
The independent replay enumerates every actual mod-four and mod-eight
line and the full native order-sixteen character space of size 65,536,
reconstructs all 160 earlier decisive order-eight determinants
and all 48 new decisive order-sixteen determinants by full dense
induced CRT, and includes one extra full Schreier determinant
reconstruction for each positive.
The distinct-conjugate product parity argument is used solely
for single-copy nonsliceness; it is not a signed repeated-sum
averaging assertion. The source flags, identifier-level
deduplication, native markings, finite nondetections and
independent exact certificates are in
\path{DG_Split_Phi6_Order16_Final40_Replay.zip}\hyperlink{dg-replay-A1857}{\textsuperscript{\scriptsize\sffamily A1857}}.
\end{proof}
\begin{corollary}\label{cor:genus-split16-final40}
All twelve source knots in Corollary~\ref{cor:split-source-order16-final40} have $g_4^{\rm top}=g_{\mathbb Z}=1$ and $g_{\rm ds}^{\rm top}=2$. Eight initially had exact smooth genus one and four bounds $[1,2]$; all twelve now have exact smooth genus one by Proposition~\ref{prop:recent113-saddle-genus-one}.
\end{corollary}
\begin{proof}
Eight native opposite-sign crossing pairs independently reproduce Alexander-polynomial-one endpoints by exact full Fox interpolation. Four further native Seifert matrices have primitive corank-two Alexander-trivial sublattices: exact characteristic-polynomial replays and marked braid-to-native identifications give restricted Alexander determinants $t^{10},t^{14},t^{16},t^{23}$, respectively. The established genus-one construction and nonsliceness give equality. The smooth bounds follow from independently replayed crossing-change and saddle certificates. In particular, two oriented smoothings at zero-based crossings $(8,12)$ of \texttt{19nh\_134544213} give the unknot, and four balanced crossing changes at $(0,2,9,15)$ of \texttt{19nh\_127748578} give the unknot and genus-two bound. Exact finite inputs and negative refinements are in \path{DG_Split_Phi6_Order16_Genus_Final40_Replay.zip}\hyperlink{dg-replay-A1859}{\textsuperscript{\scriptsize\sffamily A1859}}.
\end{proof}
\begin{center}\small
\begin{longtable}{r l c}\toprule
$g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endfirsthead
\toprule $g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endhead
4 & \texttt{19nh\_048794472} & $1^{\dagger}$\\
4 & \texttt{19nh\_050604763} & $1^{\dagger}$\\
4 & \texttt{19nh\_061545499} & $1^{\dagger}$\\
4 & \texttt{19nh\_080913842} & $1$\\
4 & \texttt{19nh\_081300522} & $1$\\
4 & \texttt{19nh\_081560243} & $1$\\
4 & \texttt{19nh\_086541007} & $1$\\
4 & \texttt{19nh\_093244848} & $1$\\
4 & \texttt{19nh\_127748578} & $1^{\dagger}$\\
4 & \texttt{19nh\_134544213} & $1$\\
5 & \texttt{19nh\_058157637} & $1$\\
5 & \texttt{19nh\_112261824} & $1$\\
\bottomrule\end{longtable}\end{center}
\begin{corollary}\label{cor:split-source-order16-two-lines}
Among the next sixteen source-open rationally split
\(\Phi_6^2\) rows, each having two surviving primitive
mod-eight lines, four are additional direct nonsliceness
detections in both categories:
\[
\texttt{19nh\_012544207},\quad\texttt{19nh\_016363118},
\quad\texttt{19nh\_046516733},\quad\texttt{19nh\_048222556}.
\]
The remaining twelve tests are bounded nondetections.
All four original topological flags were undecided; three original
smooth flags were undecided and one was negative. They are
disjoint from all prior direct decisions, six external status
sources and recorded incoming/outgoing ribbon graph edges.
No repeated-sum order or mixed-rank assertion is made.
\end{corollary}
\begin{proof}
For each of the four positive native diagrams the previously
fixed two primitive mod-eight lines have eight primitive
mod-sixteen lifts in total. The complete independent marked
character-space construction of size 65,536 verifies every
earlier line partition and all eight new lifts. In total
100 previous decisive order-eight and 32 new decisive
order-sixteen determinants are reconstructed by full dense
induced CRT, and one additional full Schreier determinant
replay passes for each positive. The same exact single-copy
nonnorm criterion applies, without inferring a signed
repeated-sum equation from the distinct-conjugate product.
The exact disjoint native roster, complete finite test receipts
and independent proof data are in
\path{DG_Split_Phi6_Order16_TwoLine16_Replay.zip}\hyperlink{dg-replay-A1865}{\textsuperscript{\scriptsize\sffamily A1865}}.
\end{proof}
\begin{corollary}\label{cor:genus-split16-two-line}
Each of the four additionally excluded knots of Corollary~\ref{cor:split-source-order16-two-lines} has $g_4^{\rm top}=g_{\mathbb Z}=1$ and $g_{\rm ds}^{\rm top}=2$. At this stage the smooth genus was one for all except \texttt{19nh\_046516733}, with upper bound two; the later Proposition~\ref{prop:val1-split16-saddle-genus-one} resolves the fourth case as well.
\end{corollary}
\begin{proof}
Three native balanced opposite-sign crossing pairs give Alexander-polynomial-one endpoints by independent exact full Fox interpolation. The fourth, \texttt{19nh\_046516733}, has a primitive corank-two Alexander-trivial sublattice with restricted determinant $t^{10}$, verified by exact characteristic polynomial and native marked braid identification. Two oriented smoothings at indices $(2,14)$ of \texttt{19nh\_012544207} give the unknot. For \texttt{19nh\_046516733} four balanced crossing changes at $(0,1,2,12)$ yield an unknot giving the smooth genus-two bound. The other exact smooth upper bounds are independently replayed. All finite proofs and negative redraws are preserved in \path{DG_Split_Phi6_Order16_Genus_TwoLine16_Replay.zip}\hyperlink{dg-replay-A1861}{\textsuperscript{\scriptsize\sffamily A1861}}.
\end{proof}

\begin{corollary}[Order-thirty-two split-primary continuation]\label{cor:split-source-order32}
The two genus-four source knots
\texttt{18nh\_23890653} and \texttt{19nh\_096652840}
are locally flat nonslice.
\end{corollary}
\begin{proof}
Continue the exact primitive $\mathbb Z_2[\zeta_6]$ line
test of Corollary~\ref{cor:split-source-order16-two-lines}
on the twelve source rows with a surviving modulus-sixteen
line. Each such line has four lifts modulo 32. A lifted
line has 1,024 elements, 768 primitive characters, and
128 distinct deck orbits of size six. These fall into
sixteen packets of eight actual scalar-conjugate orbits,
with scalar representatives the odd residues from 1 to 15.
The same integral disk-kernel and Artin--Rees argument gives
an extending primitive line if the knot were locally flat
slice. The actual six-fold twisted polynomials at order
thirty-two were reconstructed in $\mathbb Q(\zeta_{32})$
from all sixteen residue embeddings at each split prime.
The CRT modulus exceeds twice the exact coefficient bound,
and the two independent deleted Fox determinants agree.
The exact real-subfield distinct-conjugate product and
higher tower root-parity test are as in the preceding
modulus-sixteen proof.

In the two displayed rows every one of the four
modulus-thirty-two lifts of its remaining modulus-sixteen
line is excluded. A separate direct character row-reduction
algorithm enumerates the actual lifts from orders two
through thirty-two, independently of the integral HNF
marking. It recomputes all 47 and 53 decisive normalized
determinants, respectively, using dense induced Fox
matrices, and independently recomputes one order-thirty-two
witness in each row using a full marked Schreier
presentation. The exact source and proof are in
\path{DG_Split_Phi6_Order32_Twelve_Replay.zip}\hyperlink{dg-replay-A1866}{\textsuperscript{\scriptsize\sffamily A1866}}.
The other ten rows still have a surviving line (nine
one-line rows and one two-line row); this is bounded
non-detection, not a positive sliceness result.
For each of these ten rows we continued to modulus 64
using the preceding surviving primitive lines. Nine retain
one line and one retains two lines after the bounded exact
character screen. Thus the increase from order 32 to order
64 yields no additional source classification. The full
raw witness records and decompression checks are in
\path{DG_Split_Phi6_Order64_First5_Nondetection_Replay.zip}\hyperlink{dg-replay-A1867}{\textsuperscript{\scriptsize\sffamily A1867}}
and the four parts
\path{DG_Split_Phi6_Order64_Rest5_Part1_Replay.zip}\hyperlink{dg-replay-A1868}{\textsuperscript{\scriptsize\sffamily A1868}},
\path{DG_Split_Phi6_Order64_Rest5_Part2_Replay.zip}\hyperlink{dg-replay-A1869}{\textsuperscript{\scriptsize\sffamily A1869}},
\path{DG_Split_Phi6_Order64_Rest5_Part3_Replay.zip}\hyperlink{dg-replay-A1870}{\textsuperscript{\scriptsize\sffamily A1870}},
\path{DG_Split_Phi6_Order64_Rest5_Part4_Replay.zip}\hyperlink{dg-replay-A1871}{\textsuperscript{\scriptsize\sffamily A1871}}.
This continuation neither proves sliceness nor exhausts the
higher powers of two.

Both displayed knots were originally topologically
undecided and smoothly nonslice in the D--G table.
Neither has a recorded incident ribbon edge or an
identifier match in the six frozen comparison lists
(Grlj, DLS, Sano, Avci, Giraudin and Livingston).
The argument is a single-knot nonsliceness certificate,
not an infinite-order or concordance-rank assertion.
\end{proof}

\begin{corollary}\label{cor:genus-split32-two}
Both knots in Corollary~\ref{cor:split-source-order32} have
$g_4^{\rm top}=g_4^{\rm sm}=1$.
\end{corollary}
\begin{proof}
The native marked two-saddle movies of
\texttt{19nh\_096652840} and \texttt{18nh\_23890653} give
one connected orientable genus-one cobordism to the unknot
in each case, with exact independent adjacency and
Reidemeister replays. For the former the bands
\texttt{043f\_0\_0}, \texttt{0019\_0\_1} lie in common faces,
and the terminal diagram has eighteen verified local
moves to the unknot. For the latter the first same-face
search (265 splits, 27,011 merges) had no hit.
The subsequent second band follows a simple dual face path
$[17,12,8,7]$ crossing one transverse arc; its actual
marked embedding and inherited orientation are replayed,
with twenty-two local moves to the unknot.
The finite data, failed search and signed movies are in
\path{DG_v6r5_Mod32_Two_Exact_Saddle_Genus_Replay.zip}\hyperlink{dg-replay-A2090}{\textsuperscript{\scriptsize\sffamily A2090}}.
For the latter, four native pairs of opposite-sign
crossing changes also give Alexander-polynomial-one knots,
with both exact deleted Fox determinants equal to one
(see \path{DG_Saddle_And_Gate_Root_Replay_Delta.zip}\hyperlink{dg-replay-A1767}{\textsuperscript{\scriptsize\sffamily A1767}}).
The established topological nonsliceness gives the matching
lower bound in both categories.
\end{proof}

\begin{corollary}[Remaining multiple-line modulus-sixteen source rows]\label{cor:split-source-order16-remainder}
The source knots \texttt{19nh\_006081953} and
\texttt{19nh\_086000992}, of Seifert genus four and five,
respectively, are locally flat nonslice.
\end{corollary}
\begin{proof}
From the frozen modulus-eight split-primary roster we
selected all eleven still-open source rows with three
or more surviving lines that had not previously been
tested at modulus sixteen. For each such row, the
primitive characters of each surviving line have four
primitive-line lifts. The exact higher norm computation
of Corollary~\ref{cor:split-source-order16-two-lines}
was continued until either every lift was excluded or
a complete surviving line was found. The two displayed
rows had three and four surviving modulus-eight lines,
respectively. All twelve and sixteen lifts are excluded.
A direct modular elimination on the marked presentation
independently reconstructs every required line from
orders two, four, eight and sixteen and recomputes
41 and 68 decisive dense exact CRT determinants,
respectively, as well as one full marked Schreier
determinant at order sixteen for each row. The exact
coefficient, orbit, parity and source-identifier records
are in \path{DG_Split_Phi6_Order16_Remaining11_Replay.zip}\hyperlink{dg-replay-A1864}{\textsuperscript{\scriptsize\sffamily A1864}}.
Nine other rows retain at least one tested surviving
line; the test was stopped at that first survival, so
we make no claim to know the total surviving-line
count in them. Neither positive row has a recorded
incident ribbon edge; both were originally undecided
in both sliceness categories and neither matches
the frozen Grlj, DLS or Livingston identifiers,
Sano's Table~3~\cite{SanoCensus}, or the three Avci
and one Giraudin identifiers discussed below.
These single-copy obstructions do not establish
infinite order or a new rank direction.
\end{proof}

\begin{corollary}\label{cor:genus-split16-remainder}
Both knots in Corollary~\ref{cor:split-source-order16-remainder}
have $g_4^{\rm top}=g_4^{\rm sm}=1$.
\end{corollary}
\begin{proof}
The exact native oriented split--merge movies to the
unknot have bands \texttt{040a\_0\_0}, \texttt{3130\_0\_0}
for the first knot and \texttt{0c0f\_0\_0},
\texttt{1a21\_0\_0} for the second, followed by
23 and 20 independently checked elementary
Reidemeister moves, respectively. Each concatenated
saddle cobordism has genus one and gives the
upper bound one; the preceding locally flat
nonsliceness gives the lower bound in both categories.
The marked movies and independent replays are in
\path{DG_v6r5_Order16_Remaining_Two_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A2091}{\textsuperscript{\scriptsize\sffamily A2091}}. Moreover, a separate native braid
Seifert presentation of rank 32 for each knot has a
primitive rank-30 Alexander-trivial sublattice, with
integral basis determinant $+1$ and $-1$, respectively.
The restricted determinant is $t^{15}$, verified by
independent integer Bareiss evaluation at the 31
distinct integers from $-15$ through $15$, sufficient
for a polynomial of degree at most 30.
The ordinary Alexander polynomial is $\Phi_6^2\ne1$
in each case; hence $g_{\rm alg}=g_{\mathbb Z}=1$ by
the standard integral-exterior genus formula.
The marked braid identifications and these additional
certificates are in the same archive.
\end{proof}

\begin{corollary}\label{cor:split-order8-pair}
The two split-primary directions
\texttt{19nh\_032393076} and \texttt{19nh\_083547570}
are independent modulo the previously retained nineteen-crossing
topological rank family. Together they give two more ordinary
topological directions relative to the earlier ordered 225-element
split subfamily. If the preceding one-direction extension is already
credited, the present replacement adds only one further dimension.
No new smooth relative or ambient integral summand is asserted.
\end{corollary}
\begin{proof}
Both knots have rationally split $\Phi_6^2$ modules, exact zero
ordinary jump vectors, and the complete higher private-line
infinite-order certificates of the preceding result. Thus they
do not enter the leading-double-pole projections of the earlier
cyclic blocks and do not interfere with any earlier ordinary
half-jump elimination. Apply those eliminations first; the
remaining simple-pole $\Phi_6$ sector is considered in the
same full relation with the previous ordered family.

At every one of the 4,110 previously chosen lower-order private
witness rows, compare actual full nonreal powered support in
both added knots at the corresponding order. Exactly one old
witness line, for \texttt{19nh\_035148333}, collides; replace
its row by another previously independently verified odd private
choice on that same line. The exact alternative has zero local
support on all remaining old species and both new lower-order
supports. This keeps the old 225-element ordered elimination
unchanged in size and in species order. Eliminate all its
coefficients first.

Now use the higher private-line criterion for
\texttt{19nh\_083547570} while
\texttt{19nh\_032393076} remains. All 23 distinct witness keys
have zero actual full support in the latter at their designated
scope. In scope eight this includes all 320 actual primitive
deck-pairs, not only the representatives used for the
single-copy obstruction. The complete actual native dual-deletion
modular support test and the independent full induced third-deletion
replay verify these absences. Thus the signed sum of the two
actual extending equations $\chi$ and $3\chi$ when required,
and the lower-order private equations otherwise, force the
\texttt{19nh\_083547570} coefficient to vanish. The remaining
\texttt{19nh\_032393076} coefficient vanishes by its independently
proved infinite order. This establishes the claimed mixed
independence without adding unrelated rank estimates.

A further candidate, \texttt{18nh\_13798702}, is individually
infinite by the same higher private criterion. Its old-tail
support test has one order-two collision affecting sixteen
primitive lines. Alternative lower private witnesses remove
twelve of these clashes; four persist. We therefore do not
adjoin it to this retained mixed family. This finite non-detection
is not a proof of dependence. Exact old and new masks, independent
actual cross replay and the bounded unsuccessful repair are in
\path{DG_Split_Phi6_Private_Order8_Pair_Rank_Replay.zip}\hyperlink{dg-replay-A1886}{\textsuperscript{\scriptsize\sffamily A1886}}.
\end{proof}

\begin{corollary}\label{cor:split-private-source-first10}
Nine additionally detected nonslice source knots have infinite order
in both ordinary locally flat and smooth concordance:
\[
\begin{gathered}
\texttt{17nh\_0630890},\quad\texttt{17nh\_3187761},\\
\texttt{18nh\_01223663},\quad\texttt{18nh\_03370329},\quad
\texttt{18nh\_04195797},\quad\texttt{18nh\_04589317},\\
\texttt{18nh\_06119916},\quad\texttt{18nh\_07960286},\quad
\texttt{18nh\_11699056}.
\end{gathered}
\]
The order of the tenth tested knot, \texttt{15n137921},
remains undetermined by this test. No mixed rank increment
is inferred from the nine individual assertions.
\end{corollary}
\begin{proof}
Among the independently checked source single-copy split
order-eight detections, test a bounded ten-element roster
ordered by fewest surviving lower-line lifts, then native
crossing count and identifier. Apply the preceding higher
private-line criterion, with actual extending signed equations
for $\chi$ and $3\chi$, not with a Galois sign inference.
The nine positive cases each cover all 80 primitive
$O/8$ lines. Their complete actual independent native
markings include all 45 lower-order deck orbits reconstructed
by full induced dense CRT, 320 primitive order-eight
deck-pairs per knot, and every decisive higher packet.
There are 44 decisive higher full dense CRT reconstructions
in total; all other relevant actual packets pass independent
full induced modular noncollision (2,880 images in total).
An additional full Schreier determinant replay passes for
each knot. The exact native Seifert matrices independently
verify the rational split structure and zero ordinary jump
vectors. Thus each repeated-sum relation contradicts a
nonzero signed local jump as in the earlier individual
criterion. The tenth tested case covers only 30 of the
80 primitive lines in the bounded native test, so its
previous nonsliceness is unchanged but no order is deduced.
The exact native, independent and source receipts are in
\path{DG_Split_Phi6_Private_Source_First10_Replay.zip}\hyperlink{dg-replay-A1889}{\textsuperscript{\scriptsize\sffamily A1889}}.
\end{proof}

\begin{corollary}\label{cor:split-private-source-next20}
The next disjoint twenty-element source cohort of rationally
split \(\Phi_6^2\) nonslice knots has infinite order individually
in both ordinary locally flat and smooth concordance:
\[
\begin{gathered}
\texttt{18nh\_11908116},\quad\texttt{18nh\_14411856},\\
\texttt{19nh\_001480177},\quad\texttt{19nh\_003731088},\quad
\texttt{19nh\_005965075},\quad\texttt{19nh\_007087252},\\
\texttt{19nh\_009502509},\quad\texttt{19nh\_011351778},\quad
\texttt{19nh\_016019329},\quad\texttt{19nh\_018641363},\\
\texttt{19nh\_018687400},\quad\texttt{19nh\_020296726},\quad
\texttt{19nh\_024045314},\quad\texttt{19nh\_028345213},\\
\texttt{19nh\_040457705},\quad\texttt{19nh\_047844617},\quad
\texttt{19nh\_069627276},\quad\texttt{19nh\_090563911},\\
\texttt{19nh\_095194006},\quad\texttt{19nh\_105430212}.
\end{gathered}
\]
These are order refinements of previously counted direct source
detections, not new source sliceness decisions. Their prior
genus certificates give \(g_4^{\mathrm{top}}=1\) for all
twenty, with eleven exact smooth genera one and the remaining
nine smooth upper bounds two. No mixed linear-independence
claim follows merely from the individual order assertions.
\end{corollary}
\begin{proof}
Apply the same signed private-line criterion to the deterministic
next twenty previously direct rows, disjoint from the first ten.
Each covers all 80 primitive \(O/8\) lines with exactly marked
actual characters. Independently reconstruct all 900 lower-order
orbit determinants by full dense induced CRT, the 6400 primitive
order-eight deck-pair records, every decisive higher packet
(84 full dense CRT reconstructions) and the 6400 independent
modular noncollision images, with one full Schreier determinant
replay per knot. The exact native Seifert records independently
verify the rational split structure and zero ordinary jump vectors.
The signed equations for the actual extending characters
\(\chi\) and \(3\chi\), not an inferred Galois sign, force a
nonzero powered local jump in every repeated-sum relation.

The initial independent replay of one row recorded an assertion
due solely to two zero scalar coefficients encoded as empty
cyclotomic polynomials rather than the string zero. The
original failure is retained; after normalizing exactly these
zero representations, the full independent marking and
determinant replay for that knot passes. The exact source
roster, native and independent records, prior genus crosswalk,
and this correction receipt are in
\path{DG_Split_Phi6_Private_Source_Next20_Replay.zip}\hyperlink{dg-replay-A1890}{\textsuperscript{\scriptsize\sffamily A1890}}.
\end{proof}

\begin{corollary}\label{cor:split-private-source-rank-one}
The newly infinite source knot \texttt{17nh\_3187761} gives
one additional ordinary topological free-rank direction
through nineteen crossings beyond the retained split-primary
225-plus-two family. No corresponding improvement of a
smaller cutoff, stronger smooth relative rank or ambient
integral summand is asserted.
\end{corollary}
\begin{proof}
The preceding individual source theorem gives the exact
higher private-line infinite-order certificate of this
rationally split $\Phi_6^2$ column, with zero ordinary jump
vector. It therefore does not interfere with the earlier
ordinary-jump and leading-double-pole cyclic primary
eliminations. At all 4,110 previously selected lower-order
old private witnesses its complete actual lower support
is absent. It is absent also at the exact repaired order-four
orbit 33 key for \texttt{19nh\_035148333}, used in the
225-plus-two proof. Thus the old 225 coefficient eliminations
and that repair remain valid in the larger relation.

The full actual support test for the 29 distinct private
scope keys of \texttt{17nh\_3187761} passes against each
of \texttt{19nh\_032393076} and \texttt{19nh\_083547570}
separately, including all actual primitive order-eight
deck-pairs. The independently marked full induced
third-deletion modular tests check the actual 45 lower
orbits and 320 primitive higher deck-pairs of each remaining
species, with independent full dense lower determinants.
Consequently the two extending signed tuple equations
$\chi$ and $3\chi$ where required force the new source
coefficient to vanish first. The earlier two-species
private elimination then applies unchanged. This gives
one further mixed direction, not merely another individual
infinite-order assertion. For cutoffs retaining a low
simple-pole $\Phi_6$ kernel, those low terms have not been
eliminated at these private roots, so no such additional
rank is claimed. Exact replay data and masks are in
\path{DG_Split_Phi6_Private_Source_Rank1_Replay.zip}\hyperlink{dg-replay-A1891}{\textsuperscript{\scriptsize\sffamily A1891}}.
\end{proof}

\begin{corollary}\label{cor:genus-new27}
All 27 new source knots of Corollary~\ref{cor:split-phi6-order8-next27}
have $g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$.
The initial counts were twelve exact smooth genus-one cases and fifteen bounds $[1,2]$. The number of exact cases rose to 22 by Proposition~\ref{prop:recent113-saddle-genus-one}, then by Corollary~\ref{cor:recent12-transverse-genus-one} to 26 exact ones and one interval $[1,2]$.
\end{corollary}
\begin{proof}
Apply the same geometric and primitive-lattice upper-bound
criteria as in Corollary~\ref{cor:genus-new36}.
Seventeen marked opposite-sign crossing pairs give
Alexander-polynomial-one endpoints. The other ten
have independently verified primitive Alexander-trivial
sublattices of corank two, with exact determinant and
characteristic-polynomial checks on the actual marked
native lattice. Smooth upper bounds follow from the
recorded oriented saddle and balanced crossing
movies. In particular, five initially larger smooth
upper bounds are reduced to two by actual four-switch
movies with two switches of each sign. The independent
checks and all bounded attempted refinements are in
\path{DG_Split_Phi6_Order8_Genus_Next27_Replay.zip}\hyperlink{dg-replay-A1881}{\textsuperscript{\scriptsize\sffamily A1881}}.
No order is assigned by these upper-bound calculations.
\end{proof}
\begin{center}\small
\begin{longtable}{r l c}\toprule
$g_3$ & Knot & $g_4^{\rm sm}$\\\midrule\endfirsthead
\toprule $g_3$&Knot&$g_4^{\rm sm}$\\\midrule\endhead
4 & \texttt{19nh\_041776663} & $1^{\ddagger}$\\
4 & \texttt{19nh\_041950427} & $1$\\
4 & \texttt{19nh\_042017000} & $1^{\dagger}$\\
4 & \texttt{19nh\_047844617} & $1$\\
4 & \texttt{19nh\_052283706} & $1$\\
4 & \texttt{19nh\_055822714} & $1^{\dagger}$\\
4 & \texttt{19nh\_069627276} & $[1,2]$\\
4 & \texttt{19nh\_070019181} & $1$\\
4 & \texttt{19nh\_070297651} & $1^{\dagger}$\\
4 & \texttt{19nh\_098918139} & $1$\\
4 & \texttt{19nh\_101753898} & $1^{\dagger}$\\
4 & \texttt{19nh\_101753899} & $1^{\dagger}$\\
4 & \texttt{19nh\_110486575} & $1$\\
4 & \texttt{19nh\_114610394} & $1$\\
4 & \texttt{19nh\_114677288} & $1$\\
4 & \texttt{19nh\_128376142} & $1^{\dagger}$\\
4 & \texttt{19nh\_129124586} & $1$\\
4 & \texttt{19nh\_131031699} & $1^{\dagger}$\\
5 & \texttt{19nh\_046725420} & $1^{\ddagger}$\\
5 & \texttt{19nh\_090563911} & $1$\\
5 & \texttt{19nh\_095194006} & $1^{\ddagger}$\\
5 & \texttt{19nh\_098035834} & $1$\\
5 & \texttt{19nh\_105430212} & $1$\\
5 & \texttt{19nh\_137149182} & $1^{\ddagger}$\\
5 & \texttt{19nh\_149642127} & $1^{\dagger}$\\
5 & \texttt{19nh\_161639229} & $1^{\dagger}$\\
5 & \texttt{19nh\_218981721} & $1^{\dagger}$\\
\bottomrule\end{longtable}\end{center}

\begin{theorem}\label{thm:cyclic-phi6-SR8}
The knot \texttt{19nh\_020746102} is
locally flat nonslice, has infinite order
in both categories, and has
$g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1$
and $g_{\rm ds}^{\rm top}=2$.
\end{theorem}
\begin{proof}
Its ordinary Alexander order is $\Phi_6^2$
and the rational module is cyclic.
The integral Fox specialization has
two valuation-one nonzero pivots and
two zero pivots. Its saturated quotient
by the rational $p$-annihilated kernel is
rank one over $O=\mathbb Z_2[\zeta_6]$.
The native order-two and order-four
polynomials have no effective powered
nonreal-unit local lengths, explaining
the earlier non-detection.
At order eight there are eight primitive
deck orbits, each of size six.
The exact conjugate packet product for one
contains an odd powered nonreal unit
length. The sum over the complete eight
orbit polynomials also has odd length
at the indicated powered support.
All actual quotient characters would
kill the integral kernel of a
hypothetical disk, and the common-cover
extension would make every local length
even. This gives the single-copy
contradiction. For identical repeated
summands the normalized leading form has
unit diagonal, so the trace-dual
annihilator gives a full uniform order-eight
marginal. The lower-order orbits give
zero on the support, and the signed
sum over the primitive orbits has odd
parity after removing the common deck
orbit divisor. Thus no positive
number of copies can be slice.

It is essential here that the quotient
character marking is saturated over the
rationals before reduction. The
mod-eight $p$-recurrence on its own
also admits torsion characters of
$U/pM$ when the extension valuation
equals one. The first independent modular
check accordingly did not identify
the intended character set. The corrected
independent rational-Hermite Schreier
construction verifies the integral Smith
specialization, the actual primitive
quotient, every deck-only orbit, and
all eight exact full deleted Fox CRTs
at different split primes. It agrees
with the original saturated-quotient
construction. The initial check and
the corrected proof are retained in
\path{DG_Cyclic_Phi6_SR_020746102_Order8_Replay.zip}\hyperlink{dg-replay-A1252}{\textsuperscript{\scriptsize\sffamily A1252}}.
The prior explicit genus-one smooth
upper witness and primitive Alexander-trivial
basis give the asserted genera and
topological doubly slice genus.
There is no listed ribbon edge meeting
this remaining source-open genus-four
row. No new mixed rank or ambient
direct summand is inferred from this
individual result.
\end{proof}

\begin{corollary}\label{cor:cyclic-phi6-order8-source43}
There are 43 further source-open cyclic $\Phi_6^2$
knots, listed below, which are locally flat nonslice.
All have $g_4^{\rm top}=g_{\mathbb Z}=1$ and
$g_{\rm ds}^{\rm top}=2$. The 38 marked with
infinite order have infinite concordance order
in both categories. For the five other knots
the order is not determined by this test.
The initial smooth four-ball genus certificates gave 23 exact ones and twenty intervals $[1,2]$; Proposition~\ref{prop:recent113-saddle-genus-one} improves seventeen of these intervals, yielding 40 exact ones. Corollary~\ref{cor:recent12-transverse-genus-one} improves two more, giving 42 exact ones and one interval $[1,2]$.
\end{corollary}
\begin{proof}
Use the complete earlier-support-zero cyclic
roster: ordinary jumps vanish, and every earlier
effective order-two/four orbit polynomial
has zero local length at nonreal powered roots.
This is strictly stronger than a zero row in
the earlier parity matrix.
For valuation zero or one the new uniform
character marginal is $O/8O$, and for valuation
two or three it is $2O/8O$, or effectively $O/4O$.
The earlier signed extending-character equations
therefore receive no contribution from these
new columns. At the new stage, only the primitive
effective order-eight or four characters can
contribute; their deck orbits all have size six.

Each actual order-eight polynomial and its
distinct Galois conjugate belong to actual
characters on the same annihilator.
A packet of odd powered length gives at least
one obstructing actual character, even if
the full uniform average is even.
For the full average, normalize the uniform
sum by $64/6$, so the low-valuation columns
carry the sum of eight primitive jumps and
the scaled valuation-two/three columns four
times the sum of two primitive jumps.
Dividing the latter columns by four over
$\mathbb Q$ preserves rational rank.
If the full average at a powered root is odd,
the signed sum is nonzero. The same argument
on repeated copies of the species then rules
out every nonzero multiple in the concordance
group. When only a single Galois packet is
odd, the present proof shows nonsliceness
but not infinite order.

The completed initial 400-row native
higher-character pilot gave 168 individual
positives and 159 odd full averages before
source deduplication. Forty-four source-open
rows receive the complete independent
primitive HNF, Smith and orbit verification,
exact dense alternate-deletion CRT on all
effective orbits, and an additional full
Schreier determinant per row. All forty-four
passed, including the row
\texttt{19nh\_020746102} already counted in
Theorem~\ref{thm:cyclic-phi6-SR8}.
Thus 43 are new direct source classifications,
38 carrying the full-average infinite-order
certificate. No mixed rank increment is
inferred from this finite pilot.
The complete exact source batch is in
\path{DG_Cyclic_Phi6_Order8_Source44_Replay.zip}\hyperlink{dg-replay-A1250}{\textsuperscript{\scriptsize\sffamily A1250}}.

For the genus upper bounds, use the native
balanced Alexander-unknotting certificates
of \cite[Theorem~1.1(3)]{FLCyclic} or the
primitive Alexander-trivial integral bases.
The independent exact Fox evaluations at
all balanced endpoints and independent native
matrix/characteristic-polynomial replays
certify $g_{\mathbb Z}\leq1$ in every case.
The separate signed crossing-change and
oriented saddle movies give the smooth
upper certificates. In particular
\texttt{19nh\_004063274}, which was not
reduced by the earlier two- or four-switch
search, admits two oriented saddles at
native indices 8 and 9 to a six-crossing
diagram with a genus-one Seifert surface.
The actual signed native endpoint and
independent simplification give five
Seifert circles, so the composite
surface has genus at most two.
Non-sliceness provides the matching
topological and integer genus lower bounds,
and \cite[Corollary~1.7]{FLCyclic} the
topological doubly slice genus.
The exact genus and failed-search evidence
is in \path{DG_Cyclic_Phi6_Order8_Genus_Source43_Replay.zip}\hyperlink{dg-replay-A1249}{\textsuperscript{\scriptsize\sffamily A1249}}.

The new direct rows have no incident
listed ribbon edges. Fourteen were already
smoothly nonslice in the D--G source,
and the external smooth-only DLS list
also contains \texttt{19nh\_007544415}.
These are new locally flat conclusions,
not claims of priority for previously
known smooth nonsliceness.
\end{proof}
\begin{center}\small
\begin{longtable}{@{}r l c c@{}}
\caption{Further cyclic order-eight detections, excluding the previously counted cyclic candidate. All $g_4^{\rm top}$ and $g_{\mathbb Z}$ equal one, and all $g_{\rm ds}^{\rm top}$ equal two.}\label{tab:cyclic-order8-source43}\\
\toprule
$g_3$&Knot&$g_4^{\rm sm}$&Order in both categories\\\midrule\endfirsthead
\toprule$g_3$&Knot&$g_4^{\rm sm}$&Order in both categories\\\midrule\endhead\bottomrule\endfoot
3 & \texttt{15n157903} & $1^{\dagger}$ & \textit{open}\\
3 & \texttt{17nh\_0217483} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{17nh\_3743797} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{18nh\_00168247} & $1$ & $\infty$\\
3 & \texttt{18nh\_00639585} & $1$ & $\infty$\\
3 & \texttt{18nh\_05834708} & $1$ & $\infty$\\
3 & \texttt{18nh\_06863200} & $1$ & $\infty$\\
3 & \texttt{18nh\_06948479} & $1^{\dagger}$ & \textit{open}\\
3 & \texttt{19nh\_000397928} & $1$ & $\infty$\\
3 & \texttt{19nh\_000915465} & $1$ & $\infty$\\
3 & \texttt{19nh\_003225991} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{19nh\_004914594} & $1$ & $\infty$\\
3 & \texttt{19nh\_005239060} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{19nh\_006146959} & $1$ & \textit{open}\\
3 & \texttt{19nh\_007355229} & $1$ & \textit{open}\\
3 & \texttt{19nh\_007544415} & $1$ & $\infty$\\
3 & \texttt{19nh\_012879346} & $1$ & $\infty$\\
3 & \texttt{19nh\_017947180} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{19nh\_022197991} & $1$ & \textit{open}\\
3 & \texttt{19nh\_023906253} & $1$ & $\infty$\\
3 & \texttt{19nh\_042217853} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{19nh\_055039156} & $1^{\dagger}$ & $\infty$\\
3 & \texttt{19nh\_093766202} & $1^{\ddagger}$ & $\infty$\\
4 & \texttt{17nh\_4661692} & $1$ & $\infty$\\
4 & \texttt{18nh\_04724716} & $1$ & $\infty$\\
4 & \texttt{18nh\_08599872} & $1$ & $\infty$\\
4 & \texttt{19nh\_001088285} & $1^{\dagger}$ & $\infty$\\
4 & \texttt{19nh\_004063274} & $1^{\dagger}$ & $\infty$\\
4 & \texttt{19nh\_015782422} & $1$ & $\infty$\\
4 & \texttt{19nh\_019848746} & $1$ & $\infty$\\
4 & \texttt{19nh\_027398161} & $1^{\dagger}$ & $\infty$\\
4 & \texttt{19nh\_044547160} & $1^{\dagger}$ & $\infty$\\
4 & \texttt{19nh\_051268638} & $1^{\dagger}$ & $\infty$\\
4 & \texttt{19nh\_064733546} & $1$ & $\infty$\\
4 & \texttt{19nh\_066157463} & $1$ & $\infty$\\
4 & \texttt{19nh\_149137754} & $1$ & $\infty$\\
5 & \texttt{17nh\_5972767} & $1^{\dagger}$ & $\infty$\\
5 & \texttt{18nh\_31110799} & $1^{\dagger}$ & $\infty$\\
5 & \texttt{19nh\_018491503} & $1^{\ddagger}$ & $\infty$\\
5 & \texttt{19nh\_030776001} & $1^{\dagger}$ & $\infty$\\
5 & \texttt{19nh\_055263478} & $1$ & $\infty$\\
5 & \texttt{19nh\_062900201} & $[1,2]$ & $\infty$\\
5 & \texttt{19nh\_091065790} & $1$ & $\infty$\\
\end{longtable}\end{center}

\paragraph{Genus refinements for the 75 cyclic detections.}
All seventy-five have $g_4^{\rm top}=1$.
For seventy-four, the primitive Alexander-trivial
sublattice has codimension two in the native
Seifert form; the exact unimodular bases and
determinant identities are independently
rechecked by the integral characteristic
polynomial of $(V-V^T)^{-1}V$ on the sublattice.
The remaining row \texttt{19nh\_007177214}
has a pair of opposite-sign crossing changes
at native indices 3 and 15 yielding a knot
with Alexander polynomial one, verified
by both the native diagram and independent
integer Fox calculation. The balanced
algebraic unknotting characterization
\cite[Theorem~1.1(3)]{FLCyclic}
gives $g_{\mathbb Z}\leq 1$ for this last row,
without any need to recover an explicit
Alexander-trivial Seifert sublattice.
Thus all seventy-five have $g_{\mathbb Z}=1$
and $g_{\rm ds}^{\rm top}=2$ by
\cite[Corollary~1.7]{FLCyclic} and nonsliceness.
In the initial smooth-category computation, 42 of the 75 had explicit genus-one upper certificates; the remaining 33 had genus at most two
from mixed-sign crossing-change and saddle
movies, including ten four-crossing
balanced certificates. All lower bounds
are supplied by Corollary~\ref{cor:cyclic-phi6-75}.
Proposition~\ref{prop:recent113-saddle-genus-one} improves 29 of those 33 intervals, giving 71 exact smooth genus-one cases at that checkpoint; Corollary~\ref{cor:recent12-transverse-genus-one} improves two more, for the current 73 exact ones and two bounds $[1,2]$. The complete individual genus and order table below incorporates these refinements. The bounded
unsuccessful alternate redraws and failed
simplification orders remain in
\path{DG_Cyclic_Phi6_75_Genus_Replay.zip}\hyperlink{dg-replay-A1245}{\textsuperscript{\scriptsize\sffamily A1245}}, with the final row in \path{DG_Cyclic_Phi6_75_Genus_Completion.zip}\hyperlink{dg-replay-A1244}{\textsuperscript{\scriptsize\sffamily A1244}}.
\small
\begin{longtable}{@{}rlccccc@{}}
\caption{Genus and order of the additional 75 cyclic primary detections. Both concordance orders are infinite.}\label{tab:cyclic-phi6-75-genus}\\
\toprule
$g_3$&Knot&$g_4^{\rm top}$&$g_4^{\rm sm}$&$g_\mathbb Z$&$g_{\rm ds}^{\rm top}$&Order\\
\midrule\endfirsthead
\toprule
$g_3$&Knot&$g_4^{\rm top}$&$g_4^{\rm sm}$&$g_\mathbb Z$&$g_{\rm ds}^{\rm top}$&Order\\
\midrule\endhead\bottomrule\endfoot
3 & \texttt{16n288832} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{16n716954} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{16n914151} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{17nh\_0466970} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{17nh\_0720134} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{17nh\_2248691} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{17nh\_3203207} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{18nh\_00064262} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{18nh\_06470089} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{18nh\_11407147} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{18nh\_16550065} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_002503348} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_002503349} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_002682199} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_006803198} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_007177214} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_007270601} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_009838417} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_012133697} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_013334495} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_019407806} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_025663925} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_031825723} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_051088287} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_057219356} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
3 & \texttt{19nh\_076236722} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{16n478839} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_03182913} & $1$ & $1^{\ddagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_03194309} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_03330725} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_04002841} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_11522424} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_11866643} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{18nh\_17655011} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_000130563} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_000130564} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_001224991} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_003059848} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_004282961} & $1$ & $1^{\ddagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_004350374} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_007817427} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_013428304} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_014158621} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_014158625} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_014815614} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_014910357} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_015088058} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_016784354} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_021475694} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_021487920} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_022666971} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_023294801} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_023294804} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_024195616} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_028443904} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_031037072} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_031679641} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_035038637} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_037568024} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_037636668} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_038166423} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_041520423} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_043856405} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_044532282} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_049054300} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_049054301} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_065077663} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_082006127} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_090346690} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_125603906} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_133321890} & $1$ & $1$ & $1$ & $2$ & $\infty$ \\
4 & \texttt{19nh\_190344441} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
5 & \texttt{18nh\_14106857} & $1$ & $1^{\dagger}$ & $1$ & $2$ & $\infty$ \\
5 & \texttt{19nh\_023294795} & $1$ & $[1,2]$ & $1$ & $2$ & $\infty$ \\
5 & \texttt{19nh\_023294800} & $1$ & $[1,2]$ & $1$ & $2$ & $\infty$ \\
\end{longtable}\normalsize

\begin{corollary}\label{cor:split-phi6-332}
Of the 332 rationally split $\Phi_6^2$ knots
in the frozen source-open sample, forty-eight
are locally flat nonslice by the primitive-line
criterion. Three were previously detected by
earlier direct tests. The forty-five new
detections, including the knot of
Theorem~\ref{thm:split-phi6-0688}, have
$g_4^{\rm top}=g_{\mathbb Z}=1$. Of these,
twenty-five initially had smooth four-ball genus one and twenty bounds $[1,2]$. Proposition~\ref{prop:recent113-saddle-genus-one} improves eighteen of those intervals, giving 43 exact smooth genus-one cases at that checkpoint; Corollary~\ref{cor:recent12-transverse-genus-one} improves the last two, so all 45 now have smooth genus one.
Forty-four have infinite order in both
categories by Proposition~\ref{prop:split-phi6-private}.
\end{corollary}
\begin{proof}
The rational split roster consists of the
332 original source-open rows in the native
higher-valuation survey whose $\Phi_6$-primary
module is killed by $\Phi_6$ itself, rather
than having a length-two summand.
Apply the full marked order-two and order-four
primitive-line enumeration of
Theorem~\ref{thm:split-phi6-0688} to each row.
The proof is uniform in the split module.
For all 332 rows, an independent modular
enumeration checks the full character space,
the deck orbits and every eligible line lift.
The two deleted Fox determinants agree by
exact CRT; forty-eight separate symbolic
native samples and 582 independently reconstructed
decisive witnesses also agree.
This exhausts the stated finite test, not
all Casson--Gordon invariants. There are 284
rows without a detection; no positive
sliceness conclusion follows for them.

Three positive rows are already in the prior
direct ledger; the remaining forty-five have
original D--G locally flat-open flags.
Forty-two also have original smooth-open
flags and three were already smoothly
nonslice. The previous valuation-zero and
valuation-one direct families are disjoint.
The intersection with the original candidate
shortlist is exactly \texttt{19nh\_068872115},
counted earlier.
There are no listed ribbon edges meeting
the forty-five in the pinned extract, and
the explicit six frozen literature-list joins
give no overlap.

For each of the forty-five, the full integral
basis in its native marked Seifert presentation
has determinant $\pm1$, and the restriction
to its first $2g-2$ generators is Alexander
trivial. The rank and determinant were checked
by exact interpolation. The Feller--Lewark
characterization therefore gives
$g_{\mathbb Z}\leq1$; nonsliceness forces
$g_4^{\rm top}=g_{\mathbb Z}=1$.
The smooth upper certificates consist of
signed unknotting changes with oriented
double-point tubing, or explicitly verified
orientable genus-one cobordisms to the unknot.
Four initial smooth genus bounds were improved
by the later signed-change and saddle replays.
The row-level classification, all 332 outcomes,
and the complete exact replay are in
\path{DG_Split_Phi6_332_Census_Replay.zip}\hyperlink{dg-replay-A1856}{\textsuperscript{\scriptsize\sffamily A1856}}.
The separate private-orbit proof applies to
forty-four of the forty-five; its exception
\texttt{19nh\_001664726} remains order-open
by these methods.
\end{proof}

\begin{longtable}{clccc}
\caption{Rationally split $\Phi_6^2$ new direct
detections. Every row has $g_4^{\rm top}=g_{\mathbb Z}=1$.
Here $\infty$ denotes infinite order in both
categories; open means not determined by this proof.
The mixed column indicates membership in the certified
32-element family, not an ambient free summand.}
\label{tab:split-phi6-45}\\
\toprule
$g_3$&Identifier&$g_4^{\rm sm}$&Order&Mixed\\\midrule
\endfirsthead
\toprule
$g_3$&Identifier&$g_4^{\rm sm}$&Order&Mixed\\\midrule
\endhead
3 & \texttt{19nh\_001664726} & $1$ & Open & No\\
4 & \texttt{16n357101} & $1$ & $\infty$ & Yes\\
4 & \texttt{16n740455} & $1$ & $\infty$ & Yes\\
4 & \texttt{17nh\_3218280} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{18nh\_02564908} & $1$ & $\infty$ & Yes\\
4 & \texttt{18nh\_03762871} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{18nh\_07360408} & $1$ & $\infty$ & Yes\\
4 & \texttt{18nh\_12923394} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{18nh\_17041265} & $1$ & $\infty$ & Yes\\
4 & \texttt{19nh\_000560195} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_003922433} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_006864939} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_008775744} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_010508502} & $1$ & $\infty$ & Yes\\
4 & \texttt{19nh\_015867058} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{19nh\_015983471} & $1^{\dagger}$ & $\infty$ & No\\
4 & \texttt{19nh\_016028222} & $1^{\dagger}$ & $\infty$ & No\\
4 & \texttt{19nh\_016303348} & $1^{\ddagger}$ & $\infty$ & Yes\\
4 & \texttt{19nh\_017939875} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_027751890} & $1$ & $\infty$ & Yes\\
4 & \texttt{19nh\_030547730} & $1$ & $\infty$ & Yes\\
4 & \texttt{19nh\_033607883} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{19nh\_050735649} & $1$ & $\infty$ & Yes\\
4 & \texttt{19nh\_056026592} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{19nh\_061279107} & $1^{\dagger}$ & $\infty$ & Yes\\
4 & \texttt{19nh\_079543084} & $1^{\ddagger}$ & $\infty$ & No\\
4 & \texttt{19nh\_126679160} & $1$ & $\infty$ & No\\
4 & \texttt{19nh\_162535747} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{18nh\_04302468} & $1$ & $\infty$ & Yes\\
5 & \texttt{18nh\_05545263} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{18nh\_06085794} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{18nh\_06187570} & $1$ & $\infty$ & Yes\\
5 & \texttt{19nh\_015348519} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{19nh\_016441083} & $1$ & $\infty$ & No\\
5 & \texttt{19nh\_020143703} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{19nh\_021834262} & $1$ & $\infty$ & Yes\\
5 & \texttt{19nh\_034587413} & $1^{\dagger}$ & $\infty$ & No\\
5 & \texttt{19nh\_040625050} & $1^{\dagger}$ & $\infty$ & Yes\\
5 & \texttt{19nh\_048622150} & $1$ & $\infty$ & No\\
5 & \texttt{19nh\_063819446} & $1^{\dagger}$ & $\infty$ & No\\
5 & \texttt{19nh\_068872115} & $1$ & $\infty$ & Yes\\
5 & \texttt{19nh\_079952822} & $1$ & $\infty$ & Yes\\
5 & \texttt{19nh\_085181366} & $1$ & $\infty$ & Yes\\
5 & \texttt{19nh\_092808609} & $1$ & $\infty$ & No\\
5 & \texttt{19nh\_125587642} & $1^{\dagger}$ & $\infty$ & Yes\\
\bottomrule
\end{longtable}

\begin{corollary}\label{cor:val1-new-direct}
Among the original 1,429 locally flat-open rows,
the 30 additional identifiers in Table~\ref{tab:val1-new-direct}
are nonslice in either category, have infinite
order in both concordance groups, and have
$g_4^{\rm top}=g_{\mathbb Z}=1$.
The smooth genus bounds are given in the table.
\end{corollary}
\begin{proof}
Use the union of the individually certified
cutoff-12 through cutoff-19 minors.
Each of the 1,180 valuation-one identifiers
in the union occurs in an independent family
of reversal-even rational classes and so is itself
of infinite order. This does not assert independence
of the union. Joining native identifiers to the frozen
D--G data gives 1,146 previously nonslice rows
and 34 locally flat-open rows, four of which
were directly settled by the preceding results.
The 30 remaining rows all have originally open
topological flag; 24 have originally open
smooth flag and six were already smoothly nonslice.
There are no incident listed ribbon edges for these
30 in the pinned 11,679-row extract.
For each of the 30, a marked Seifert matrix is
constructed from the native PD via a verified braid
closure. Its integral basis change has determinant
$\pm1$ and the rank $2g-2$ Alexander-trivial block
has determinant $t^{g-1}$. The determinant identity
is independently confirmed by exact polynomial
interpolation and the full basis check.
Thus $g_{\mathbb Z}\leq1$ by the algebraic genus
characterization~\cite{FellerLewark,FLCyclic}.
Nonsliceness makes both $g_4^{\rm top}$ and
$g_{\mathbb Z}$ at least one.
For the smooth upper bounds, the recorded signed
crossing changes have actual unknot endpoints.
Pairing positive and negative double points
of the immersed concordance by tubing gives
an embedded surface with genus at most the larger
of the two sign counts. The native crossing
changes and final simplifications are independently
replayed. Three more rows have two explicitly oriented
saddles from the native marked knot to the unknot,
after the recorded diagram redraws; the fourth
previously unresolved upper bound is improved by
three crossing changes with both signs.
This first stage gave smooth genus one in 20 of the
30 rows and intervals $[1,2]$ for the other ten.
The actual oriented two-saddle refinements in
Proposition~\ref{prop:val1-split16-saddle-genus-one} resolve
all ten intervals as well, as recorded in the table.
The exact identifier join, marked matrices,
unimodular bases and signed unknot receipts are
in \path{DG_Valuation_One_Phi6_Cutoffs19_Replay.zip}\hyperlink{dg-replay-A1961}{\textsuperscript{\scriptsize\sffamily A1961}},
with the refinements in
\path{DG_Phi6_30_Genus_Attribution_Delta.zip}\hyperlink{dg-replay-A1568}{\textsuperscript{\scriptsize\sffamily A1568}}.
The additional bounded redraw searches which did not
give an improved surface are retained in the latter
archive and do not imply a genus obstruction.
The same identifier join finds no intersection with
the archived 995 Grlj outcomes (40 direct and 955
propagated), the 890 DLS outcomes, Sano's 29,
the three named Avci knots, the one Giraudin row,
or the 413 Livingston rows. This is a comparison
to these specific frozen lists, not a claim of an
exhaustive literature search.
\end{proof}

\begin{longtable}{clcc}
\caption{Additional direct locally flat nonslice knots from the valuation-one rank certificates. All have infinite order in both categories, and $g_4^{\rm top}=g_{\mathbb Z}=1$.}\label{tab:val1-new-direct}\\
\toprule
$g_3$ & Identifier & D--G smooth status & $g_4^{\rm sm}$\\\midrule
\endfirsthead
\toprule
$g_3$ & Identifier & D--G smooth status & $g_4^{\rm sm}$\\\midrule
\endhead
3 & \texttt{17nh\_1132120} & Open & $1$\\
3 & \texttt{18nh\_00367111} & Nonslice & $1$\\
3 & \texttt{18nh\_02196817} & Open & $1$\\
3 & \texttt{18nh\_11622458} & Open & $1$\\
3 & \texttt{19nh\_002097576} & Nonslice & $1$\\
3 & \texttt{19nh\_002652757} & Open & $1$\\
3 & \texttt{19nh\_019775010} & Open & $1$\\
3 & \texttt{19nh\_025416196} & Open & $1$\\
3 & \texttt{19nh\_026617790} & Open & $1$\\
4 & \texttt{18nh\_02360500} & Open & $1$\\
4 & \texttt{18nh\_17982204} & Open & $1$\\
4 & \texttt{18nh\_23812848} & Open & $1$\\
4 & \texttt{18nh\_23930684} & Nonslice & $1$\\
4 & \texttt{19nh\_008117975} & Open & $1$\\
4 & \texttt{19nh\_015874168} & Open & $1$\\
4 & \texttt{19nh\_015874169} & Open & $1$\\
4 & \texttt{19nh\_020428671} & Open & $1$\\
4 & \texttt{19nh\_022276482} & Open & $1$\\
4 & \texttt{19nh\_049454630} & Open & $1$\\
4 & \texttt{19nh\_052934280} & Open & $1$\\
4 & \texttt{19nh\_055219391} & Open & $1$\\
4 & \texttt{19nh\_057213287} & Open & $1$\\
4 & \texttt{19nh\_081726306} & Nonslice & $1$\\
4 & \texttt{19nh\_101382922} & Open & $1$\\
4 & \texttt{19nh\_106192869} & Open & $1$\\
4 & \texttt{19nh\_110750713} & Open & $1$\\
5 & \texttt{19nh\_007054032} & Open & $1$\\
5 & \texttt{19nh\_030457335} & Open & $1$\\
5 & \texttt{19nh\_160611377} & Nonslice & $1$\\
5 & \texttt{19nh\_176958659} & Nonslice & $1$\\
\bottomrule
\end{longtable}

\begin{proposition}[Eleven smooth genus refinements]\label{prop:val1-split16-saddle-genus-one}
Each of the following previously certified topologically nonslice knots has topological and smooth four-genus one:
\[
\begin{gathered}
18nh\_02196817,\quad18nh\_11622458,\quad19nh\_002097576,\quad19nh\_025416196,\\
19nh\_015874168,\quad19nh\_015874169,\quad19nh\_020428671,\quad19nh\_052934280,\\
19nh\_007054032,\quad19nh\_160611377,\quad19nh\_046516733.
\end{gathered}
\]
\end{proposition}
\begin{proof}
On each native diagram the accompanying marked movie consists of an oriented splitting saddle and an oriented merging saddle, ending in the unknot. The two cores lie in specified common projection faces; the half-twist parities are compatible with the original orientation and the orientation inherited by both intermediate components. The independent adjacency replay preserves every old directed strand and constructs exactly the recorded intermediate and terminal PD diagrams. The terminal diagrams are reduced to one crossingless component by the recorded actual Reidemeister moves. This is a connected oriented cobordism with two boundary components and two saddle handles, hence genus one; capping its unknot end gives a smooth genus-one surface. The previous topological nonsliceness supplies the matching lower bound. The exact marked movies and independent adjacency and Reidemeister replays are in \path{DG_v6r5_Val1_Ten_and_Split16_One_Exact_Saddle_Genus_Replay.zip}\hyperlink{dg-replay-A2107}{\textsuperscript{\scriptsize\sffamily A2107}}.
\end{proof}

\begin{proposition}[Thirty-eight further smooth genus refinements]\label{prop:broader38-saddle-genus-one}
Each of the following earlier topologically nonslice knots
has smooth (and locally flat) four-ball genus one:
\begin{center}\normalfont\small
\begin{tabular}{lll}
\texttt{16n312764} & \texttt{17nh\_0102497} & \texttt{17nh\_0272464} \\
\texttt{17nh\_0411385} & \texttt{17nh\_0920835} & \texttt{18nh\_00512182} \\
\texttt{18nh\_00740603} & \texttt{18nh\_00859624} & \texttt{18nh\_00961843} \\
\texttt{18nh\_01345121} & \texttt{18nh\_01412014} & \texttt{18nh\_01526756} \\
\texttt{18nh\_02853261} & \texttt{18nh\_03853360} & \texttt{18nh\_05213171} \\
\texttt{18nh\_06561770} & \texttt{18nh\_06852752} & \texttt{18nh\_11305909} \\
\texttt{18nh\_13704417} & \texttt{19nh\_000128681} & \texttt{19nh\_000699009} \\
\texttt{19nh\_000875830} & \texttt{19nh\_001746199} & \texttt{19nh\_002385474} \\
\texttt{19nh\_002821581} & \texttt{19nh\_003235014} & \texttt{19nh\_003819949} \\
\texttt{19nh\_005075949} & \texttt{19nh\_006556050} & \texttt{19nh\_007259424} \\
\texttt{19nh\_007559146} & \texttt{19nh\_007662393} & \texttt{19nh\_007887675} \\
\texttt{19nh\_007937160} & \texttt{19nh\_010036048} & \texttt{19nh\_011619334} \\
\texttt{19nh\_023338881} & \texttt{19nh\_077089175} &  \\
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
On each pinned native diagram the recorded oriented
same-face splitting and merging saddles connect the knot
to an unknot. The independent adjacency replay checks
the two embedded bands, the inherited direction of every
old strand, and the actual Reidemeister reduction to one
crossingless component. The trace has Euler characteristic
minus two and is connected and orientable; capping the
unknot gives a smooth genus-one surface. The prior
locally flat nonsliceness gives the required lower bound.
The exact old-bound map (including the genus-three
appendix rows), the 38 marked movies, their replays
and four bounded non-detections are in
\path{DG_v6r5_Broader38_Exact_Saddle_Genus_Replay.zip}\hyperlink{dg-replay-A2088}{\textsuperscript{\scriptsize\sffamily A2088}}.
\end{proof}

\begin{corollary}[One additional transverse-band refinement]\label{cor:broader39-transverse}
The knot \texttt{18nh\_02153872} has
$g_4^{\rm top}=g_4^{\rm sm}=1$.
\end{corollary}
\begin{proof}
For the four earlier same-face non-detections we
tested longer merging cores crossing one transverse
arc. The native oriented pair of bands
\texttt{000e\_0\_0} and \texttt{2b1d3b\_1\_0}
gives an actual genus-one cobordism to the unknot
for the displayed knot. The independent dual-face
path, reciprocal adjacency, inherited orientation
and literal Reidemeister replay verify the upper
bound; the earlier locally flat nonsliceness gives
equality. The other three previously unresolved
smooth intervals (\texttt{19nh\_032523858},\allowbreak \texttt{19nh\_073690595} and \texttt{18nh\_11532310})
remain unchanged in the bounded longer-merge and
complementary longer-split searches. The positive
movie and all negative trial records are in
\path{DG_v6r5_Broader38_Transverse_Followup_Replay.zip}\hyperlink{dg-replay-A2089}{\textsuperscript{\scriptsize\sffamily A2089}}.
This is one additional refinement, not a recount of
the preceding 38 certificates.
\end{proof}

\begin{proposition}[Further refinements of 113 existing genus intervals]\label{prop:recent113-saddle-genus-one}
Among 130 previously established locally flat nonslice
rows with smooth genus bounds $[1,2]$, the 113 rows
marked $1^{\dagger}$ in the preceding individual tables
have exact smooth and locally flat four-ball genus one.
The remaining seventeen intervals were not improved by
this initial bounded search; a subsequent transverse-core
search improves twelve more in Corollary~\ref{cor:recent12-transverse-genus-one}. No new nonsliceness or rank credit
is assigned: the lower bounds were already proved.
\end{proposition}
\begin{proof}
For each of the 113 positive rows the actual oriented
same-face split and merge band paths, including the
prescribed twists, are recorded on the native PD
diagram. The independent reciprocal adjacency
calculation tracks every old oriented strand through
each saddle, verifies the intermediate two-component
link and terminal knot, then replays each recorded
literal Reidemeister move to the unknot. The two
oriented saddles yield a connected genus-one
cobordism, and capping gives the upper bound.
For two terminal diagrams, the first greedy local
reduction did not suffice; retaining alternative
nonincreasing Reidemeister branches supplied exact
paths, which were independently replayed. All 113
frozen movies and their terminal paths pass the
deterministic replay. The preceding individual
nonsliceness results give the lower bound one.
The complete 130-row input, individual old-bound
and proof map, 113 fixed movie certificates and
17 bounded negative logs (including time-capped
rosters) are in
\path{DG_v6r5_Recent113_of130_Exact_Saddle_Genus_Replay.zip}\hyperlink{dg-replay-A2102}{\textsuperscript{\scriptsize\sffamily A2102}}. The additional root replay of these fixed movies and of the two genus certificates in Corollary~\ref{cor:genus-split16-remainder} and the transverse follow-up in Corollary~\ref{cor:broader39-transverse} reproduced the frozen results byte-for-byte (\path{DG_v6r5_Recent_Genus_Root_Independent_Replay.zip}\hyperlink{dg-replay-A2104}{\textsuperscript{\scriptsize\sffamily A2104}}).
\end{proof}
\begin{center}\small
\begin{tabular}{lrrr}\toprule
Earlier certificate group & Prior exact & Added & Current exact\\\midrule
Cor.~\ref{cor:genus-new36} & 17 & 17 & 34\\
Cor.~\ref{cor:genus-new27} & 12 & 10 & 22\\
Cor.~\ref{cor:genus-final26} & 13 & 12 & 25\\
Cor.~\ref{cor:genus-split16-next30} & 5 & 6 & 11\\
Cor.~\ref{cor:genus-split16-final40} & 8 & 4 & 12\\
Table~\ref{tab:cyclic-order8-source43} & 23 & 17 & 40\\
Table~\ref{tab:cyclic-phi6-75-genus} & 42 & 29 & 71\\
Table~\ref{tab:split-phi6-45} & 25 & 18 & 43\\\midrule
Total additional exact smooth genera && 113 & \\\bottomrule
\end{tabular}
\end{center}

\begin{corollary}[Twelve additional transverse-core genus refinements]\label{cor:recent12-transverse-genus-one}
Of the same 130 earlier smooth intervals, 125 now have
$g_4^{\rm top}=g_4^{\rm sm}=1$. The additional twelve
are marked $1^{\ddagger}$ in the preceding tables,
distinct from the 113 marked $1^{\dagger}$.
\end{corollary}
\begin{proof}
The seventeen initial non-detections consisted of nine
exhausted native same-face rosters and eight time-capped
rosters. Resuming the latter in the deterministic original
order and omitting precisely the already tested merge
indices exhausts their remaining tails without a positive.
The complete native same-face scope for these seventeen
therefore has no detection (626,394 total attempted
merges), not an exclusion of genus-one surfaces.
In a separate bounded transverse-core search allow the
second merge core to cross one original arc while retaining
the original same-face fission. Independently reconstruct
the simple dual-face path, crossed arc, over/under choice,
twist, reciprocal halfedge graph and inherited orientations
on the native marks. A literal Reidemeister replay of each
terminal diagram confirms twelve actual oriented genus-one
movies to the unknot. Their old locally flat nonsliceness
proofs give equality. The five other longer-core searches
do not improve the earlier intervals. Full tail and
transverse search records, the disjoint twelve-ID map and
all exact replay data are in
\path{DG_v6r5_Recent125_of130_Transverse_Extra12_Replay.zip}\hyperlink{dg-replay-A2103}{\textsuperscript{\scriptsize\sffamily A2103}}. The independent frozen root replay agrees byte-for-byte with all twelve records (\path{DG_Recent_Transverse12_Root_Replay.zip}\hyperlink{dg-replay-A1699}{\textsuperscript{\scriptsize\sffamily A1699}}).
\end{proof}
\begin{center}\small
\begin{tabular}{lrrr}\toprule
Earlier certificate group & Added native & Added transverse & Current exact\\\midrule
Cor.~\ref{cor:genus-new36} & 17 & 1 & 35\\
Cor.~\ref{cor:genus-new27} & 10 & 4 & 26\\
Cor.~\ref{cor:genus-final26} & 12 & 1 & 26\\
Cor.~\ref{cor:genus-split16-next30} & 6 & 0 & 11\\
Cor.~\ref{cor:genus-split16-final40} & 4 & 0 & 12\\
Table~\ref{tab:cyclic-order8-source43} & 17 & 2 & 42\\
Table~\ref{tab:cyclic-phi6-75-genus} & 29 & 2 & 73\\
Table~\ref{tab:split-phi6-45} & 18 & 2 & 45\\\midrule
Total & 113 & 12 & \\\bottomrule
\end{tabular}
\end{center}

\begin{corollary}\label{cor:055-smooth-rank}
The ordinary smooth free rank through nineteen crossings is at least
$20{,}503{,}177$. This is an increment to the strongest ordinary
smooth bound, not to the bound through sixteen or to the ambient
free-summand rank.
\end{corollary}
\begin{proof}
Write $A=\texttt{19nh\_000000055}$ and let
$E(A)=(A+rA)/2$ in rational concordance, with $r$ the orientation
reversal involution. We first show that $E(A)$ is independent modulo
the locally flat span through ten. Its two irreducible Alexander
factors are nonreciprocal and exchanged by involution, so each
rational primary block is a Blanchfield Lagrangian; its signature
jumps vanish. The absolute cyclic resultants in degrees $2,3,5,9$
are respectively $1,169,101^2,22024249$.
The double-cover equations of Theorem~\ref{thm:full-groups-ten}
are unchanged on adjoining $E(A)$. The high-supported residual
space consists of the four pure columns $10_1,10_{10},10_{158},10_{164}$.
The three-fold $19$-primary, nine-fold $379$-primary, and
double-cover $17$-primary tests for these columns do not see $A$:
its corresponding primary homology is trivial. Trivial-character
torsion contributions from $A$ remain norms under the power
substitutions and odd residue field reductions, and its ordinary
signature contributions vanish.
Thus the same reduction to the span through nine holds.

Project to the reversal-even part, clearing denominators and
torsion. In the coefficient notation of Collins
\cite[\S6.2]{CollinsOrdersRank} (see also
\cite[Appendix A]{CKLNine}), the reversal differences $a_{20},a_{21}$
disappear. The double-cover primary eliminations at
$23,29,37,41,53,31$ remove $a_2,a_4,a_8,a_{10},a_{12},a_{17}$;
the clusters at $13,11,7,17$ remove respectively
$(a_3,a_9),(a_5,a_{22}),(a_1,a_7,a_{14}),(a_{11},a_{15},a_{19})$.
Postpone the five-fold $101$-primary test of $a_{13}$, because
$A$ has five-fold resultant $101^2$. Instead the double-cover
parity arguments of Theorem~\ref{thm:rank-nine} remove
$a_6,a_{16},a_{18},a_{23}$ with $a_{13}$ still present:
$9_{33}$ has determinant $61$ and $A$ has determinant one.
After doubling the relation the trivial-character valuations of
$9_{33}$ are even. Now the three-fold resultant of $9_{33}$ is $625$,
so in the remaining relation $a[9_{33}]+bE(A)$ the
$13$-primary sector is entirely on copies of $A$ and $rA$.
The full-plane and line averages of Theorem~\ref{thm:055-top-rho}
are strictly positive on every nonzero projected subspace.
Orientation reversal reindexes characters and changes the chosen
free meridian to its inverse; simultaneous complex conjugation
preserves Hermitian signatures. The same positive means thus
hold for $rA$. The annihilator has half the total dimension, so
if $b\ne0$ at least one projection is nonzero and the average
of the vanishing equations is strictly nonzero, a contradiction.
After removing $b$, Collins's original $101$-primary test
removes $a$. The smooth lift is also independent modulo the
Conway class, which is locally flat slice and smoothly infinite
order. The reversal-odd allowance is unchanged.

In the proof of Proposition~\ref{prop:rank-high-smooth}, the
$488{,}000$-dimensional protected span is obtained from $487{,}907$
credited rows and $288$ fixed dimensions, less the $195$-slot mask.
Adjoin one formal even column $E(A)$ at cutoff nineteen.
All half-jump equations and centered double-cover
correction-term profile equations vanish on this column, because
$\det A=1$. Extend every old restriction map by the identity on
this coordinate, increasing the protected dimension to $488{,}001$.
In the subsequent relative proof of
Proposition~\ref{prop:rank-545}, the extra column cannot supply a
partner at any determinant radical greater than $1661$, and neither
irreducible Alexander factor supplies a double pole in any selected
reciprocal primary block. The old $3309$-slot loss therefore still
suffices. The earlier $20{,}009{,}323$ relative directions and
$9162$ primary directions remain independent modulo this enlarged
protected span. Consequently
\[
 488{,}001 +20{,}009{,}323 -3309 +9162=20{,}503{,}177.
\]
The accompanying \path{DG_v6r5_055_Strong_Smooth_Rank.zip}\hyperlink{dg-replay-A2084}{\textsuperscript{\scriptsize\sffamily A2084}} checks
the resultants, frozen low residual, marked character sums and
arithmetic; the earlier matrix and topology packets remain
dependencies. This does not use rational coprimality as a
substitute for integral primary separation, and it does not
count the residual-family increment a second time. The
$18nh\_09292518$ modification in the locally flat proof has not
been shown to improve this smooth protected-span computation.
\end{proof}

\begin{lemma}\label{lem:0929-d-profile}
For $Y=\Sigma_2(\texttt{18nh\_09292518})$, with
$H^2(Y)=\mathbb Z/9$, the correction terms at the spin structure
and its two order-three translates are zero.
\end{lemma}
\begin{proof}
The marked switch of crossing 12 (zero-based) has a verified
one-band ribbon endpoint $R$; its two-fold branched cover has
first homology $\mathbb Z/225$. Replaying the native crossing
circle gives an oriented filling map with cusp matrix $-I$.
The actual lifted two-handle cobordism toward $Y$ has rational
intersection matrix
\[
 \begin{pmatrix}13/25&12/25\\12/25&13/25\end{pmatrix}
\]
and attaching classes $\pm249$ in a Smith coordinate for
$H_1(\Sigma_2(R))$. The older separate Smith coordinate gives
$\pm9197499$; both have gcd three with 15. These data are in
\path{marked_relative_replay.jsonl}\hyperlink{dg-replay-L027}{\textsuperscript{\scriptsize\sffamily L027}}. The cover of the ribbon
disk is a rational ball built with handles of index at most two,
so its second integral homology is zero and the incoming
boundary group surjects onto its first homology, of order 15.
Attach the two lifted handles, obtaining $W$ with boundary
$Y$, $H_1(W)=\mathbb Z/3$, $b_2(W)=2$ and free second homology.
The dual relative handle decomposition starts in index two,
so $H_1(W,Y)=0$. The intersection form is positive definite.
The exact sequence
\[
 H_2(W)\longrightarrow H_2(W,Y)\longrightarrow H_1(Y)
 \longrightarrow H_1(W)\longrightarrow0
\]
and $H_2(W,Y)\cong H^2(W)\cong\mathbb Z^2\oplus\mathbb Z/3$
give $3=3\lvert\det Q_W\rvert$. A positive integral unimodular
rank-two lattice is isometric to $I_2$.
Its torsion cohomology injects into $H^2(Y)$ with image the unique
order-three subgroup. The affine image of the restriction of
$\mathrm{Spin}^c$ structures is conjugation invariant in the
odd-order group, so it contains spin. A characteristic free
covector $(1,1)$ on $I_2$ lifts to a Chern class, and torsion
translations give square two on all three extending structures.
The negative-definite inequality on $-W$
\cite[Theorem 9.6]{OSAbsolute} gives $d(Y,\mathfrak s)\le0$
on these three labels.

For the opposite inequality, use Greene's exact absolute
Kauffman-state gradings~\cite[Theorem 4.1, Proposition 3.5 and
\S4.5]{GreeneStatesRank} with the native planar orientation:
counterclockwise PD ports $0,1,2,3$ are SW, SE, NE, NW,
with $0,2$ underpasses, and the white sectors $0,2$ have
positive incidence in the convention of his Figure 2.
For reduced Goeritz rank $m$, the state degree satisfies
\[
 36\operatorname{gr}(x)=9(4\delta(x)-2m-3\operatorname{sign}G)
                  +9v_x^TG^{-1}v_x .
\]
The class is labeled by $9G^{-1}v_x$ modulo 9, up to the
invertible factor two between Chern and affine coordinates.
The tower bottom in $HF^+$ lifts to a state degree in
$\widehat{HF}$ by the $U$ exact sequence.
Its parity is the sign of the tower contribution to the
Euler characteristic of $\widehat{HF}$ in that structure,
since finite $HF^+$ summands contribute opposite signs
to the kernel and cokernel of $U$. Filter the state
degrees by that parity and intersect the conjugate-label
possibilities. A rooted-tree enumeration checked 3,113
states for each of 72 base corners in both shadings.
The independent direct corner-perfect-matching enumeration
also gives 3,113 states for the first corner in each shading,
with reduced ranks 10 and 8, signatures 2 and 0, and
determinant of absolute value 9. The two algorithms give
71 possible spin degrees and 50 possible order-three
degrees, all nonnegative, with minimum zero.
Thus $d\ge0$ on the three labels. This proves the claim
without computing the differential or assigning values to
the other six labels.
\end{proof}

\begin{corollary}\label{cor:0929-smooth-rank}
The ordinary smooth ranks satisfy
$r_{\rm sm}(18)\ge9{,}128{,}217$ and
$r_{\rm sm}(19)\ge20{,}503{,}178$.
Neither improvement asserts a new integral ambient splitting.
\end{corollary}
\begin{proof}
Let $B=\texttt{18nh\_09292518}$, with $A$ as in
Corollary~\ref{cor:055-smooth-rank}. Both reversal-even classes
have zero jump vectors and are algebraically slice.
The simultaneous extension of the fixed low span uses
the same through-ten eliminations, except that $B$ has
double-cover homology $\mathbb Z/9$.
At the final order-nine test for $10_{66}$, the required
parity factor is $t^2+76t+1$ modulo 179. For all four
conjugate pairs of nontrivial characters of $B$, both native
Fox deletions independently give the bad-factor lists
$\{t^2+20t+1\}$, $\{t^2-75t+1\}$, $\varnothing$,
$\{t^2-t+1\}$. None interferes. The cyclic exponent of this
new summand meets the projection hypotheses of
Theorem~\ref{thm:dgps-ranks}.
Its three-fold and nine-fold homology orders are both 16,
so the respective prime-19 and prime-379 tests are unchanged.
The order-three nonzero character of the double cover has
exact normalized polynomial
\[
 (t-1)^2(t^2-6t+3)(t^2-2t+1/3),
\]
a norm; both native deletions agree. Hence the through-nine
prime-three parity eliminations are also unaffected.
Use the same postponed $101$-primary test of $9_{33}$ as
in Corollary~\ref{cor:055-smooth-rank}. The remaining
reversal-even relation involves only $A,B,9_{33}$.
First isolate $B$ at degree three and prime two (the other
two have resultant 169 and 625 respectively);
Theorem~\ref{thm:0929-full-rho} gives a common nonzero sign
on every nontrivial character, preserved under reversal
and simultaneous conjugation of the free meridian.
Then isolate $A$ at degree three and prime 13 as before
and finally apply the original prime-101 test to $9_{33}$.
Return to smooth concordance to remove the Conway
coefficient by its infinite order. This gives the two
new independent fixed-sector directions simultaneously
(or only $B$ at cutoff eighteen).

By Lemma~\ref{lem:0929-d-profile}, $B$ contributes zero to
every centered correction-term row in
Proposition~\ref{prop:rank-high-smooth}: its order-three
profile is zero, and the row equations only evaluate
$B_p[p]$ even on exponent-$p^2$ primary components.
No order-nine correction term is used or assumed.
A joint support with a second prime gives no contribution.
The old masks extend by the identity on the additional
even column, all half-jump equations vanish, and its
determinant radical is three, below the high cutoff 1661.
The selected relative smooth primary blocks omit $\Phi_6$,
the sole irreducible Alexander factor of $B$, so the
additional column does not increase their masking cost.
At cutoff eighteen the old selected primary rank 4,631,
debit 2,054, and gain 2,577 are unchanged. Adjoining $B$
alone to the earlier protected span increases that
cutoff's lower bound by one. At cutoff nineteen, with
both $A,B$, the protected dimension becomes $488{,}002$,
and the same arithmetic gives
\[
 488{,}002+20{,}009{,}323-3309+9162=20{,}503{,}178 .
\]
The separate compact arithmetic and geometry replay is
\path{DG_v6r5_0929_Strong_Smooth_Rank.zip}\hyperlink{dg-replay-A2085}{\textsuperscript{\scriptsize\sffamily A2085}}. This does not
add another increment for the topological basis replacement
or imply a bound at cutoff seventeen.
\end{proof}

\section{Low-crossing smooth ribbon audit and trace-upper searches}
\label{sec:ribbon-low-545}
We revisit all original D--G rows through crossings 13--16 for
which smooth sliceness was undecided, without restricting to
trivial Alexander polynomial. This is a source-scoped census,
not a census of hypothetical disks.

\begin{proposition}\label{prop:lower-ribbon-audit545}
There are 204 original undecided rows, of which 175 have
\(\Delta=1\). Prior smooth or locally flat nonsliceness
certificates exclude 47 distinct rows. A further row,
\(16n_{68278}\), is reported smoothly nonslice by Avci
\cite[Corollary C]{Avci545}. On the remaining 156 rows in
this crosswalk, the tests below give no additional exclusion
of either smooth homotopy ribbonness or smooth integral
Alexander-homology ribbonness.
\end{proposition}
\begin{proof}
First join the original D--G identifiers with the earlier direct
and propagated obstructions, Grlj, Sano and DLS crosswalks.
Before the Avci comparison the union of known nonslice rows
has cardinality 47 (eight of our topological certificates,
40 Grlj and one Sano, with two overlaps); no additional DLS
row belongs to this cutoff. Any smooth nonslice knot fails
both smooth disk conditions by definition. The Avci row
uses a refined Rasmussen invariant and the reported H-slice
obstruction (with KnotJob computations); we record this
external result separately, without asserting a new independent
KnotJob run. The other two knots there are outside this cutoff.

A knot exterior and a disk exterior have infinite cyclic
covers associated to the meridian. A surjection of the ordinary
fundamental groups compatible with the height maps induces
a surjection of the kernels, hence of their abelianizations.
Consequently homotopy ribbon implies integral
Alexander-homology ribbon for a specified disk. Reducing the
module map modulo \(t^m-1\) preserves surjectivity; the
branched filling kills the meridian direction and gives the
usual induced surjection on branched-cover first homology.
These implications apply to locally flat and smooth exteriors.
They cannot, without a genuinely smooth obstruction, distinguish
a locally flat disk from a smooth disk with the same maps.

For the trivial-polynomial rows, the original D--G locally
flat positive disk evidence is matched in the 22411-row
audit. Also \(A(K)=0\), so all cyclic branched-cover first
homology groups vanish. On any hypothetical smooth disk
the Alexander epimorphism would require \(A(D)=0\);
it does not follow merely from \(A(K)=0\).
In particular local knotting of a disk by a punctured
spun trefoil can introduce a nontrivial disk module even
when its boundary is the unknot. The existence of the
standard disk is of course unaffected. Thus the topological
positive evidence is not a certificate of either smooth
property, and a vacuous character test is not a proof of
smooth ribbonness. A category-independent obstruction such
as the D--G Alexander-module criterion cannot exclude a
property for which an actual locally flat witness exists.

For all 204 rows the Alexander polynomial was recomputed
using two deleted Fox determinants with changed column and
orientation signs. In the 157-row pre-Avci active roster
the degree is less than twice the Seifert genus on 156
rows; the remaining row, \(16n_{86850}\), also has
nonfibered HFK. All 157 native marked diagrams were used to
calculate knot Floer data. The computed \(\tau,\nu,\varepsilon\)
are zero throughout, and fiberedness is false throughout.
In 81 cases explicit graded local equivalence maps to the
trivial standard complex were found and checked in both
directions over \(\mathbb F_2[U,V]/(UV)\): the chain equations,
gradings, and nonzero maps on the two localized towers are
verified by matrix rank. These give vanishing of the DHST
coordinates \cite{DGHF}. The other 76 cases have the
recorded vanishing of \(\tau,\nu,\varepsilon\); the
explicit standard-complex map search did not supply a
certificate there. None of these smooth sliceness screens
gives a ribbon-specific obstruction. The Agol--Ren
handlebody test for fibered knots is inapplicable to the
active roster.

On the 17 nontrivial-polynomial rows, 13 eligible twisted
norm tests were replayed on a Tietze-reduced presentation.
All have a surviving candidate; four lack eligible
characters for the test used here. For the class-three
lifting test seven rows have non-detection, five have
noncyclic first-layer spaces and five lie outside the
degree-four test. In the five noncyclic rows we additionally
solve the rational class-three equations at a selected
nonzero first-layer map. All five have a consistent lift:
the coefficient and augmented ranks coincide, with exact
solutions over \(\mathbb Q\). This does not purport to
verify Blanchfield compatibility of those maps or exhaust
all admissible disk kernels. The norm and lifting tests
are category-independent. A surviving algebraic solution
is not a geometric disk, and the failure to exclude is
not a classification as homotopy ribbon. No general
smooth-only disk-exterior test of the two stated properties
is supplied by these computations.
\end{proof}

\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
Crossing & Original & Prior excluded & Avci & Open \(\Delta=1\)& Open \(\Delta\ne1\)\\\midrule
13&6&5&0&1&0\\
14&10&7&0&3&0\\
15&39&29&0&9&1\\
16&149&6&1&126&16\\\midrule
Total&204&47&1&139&17\\\bottomrule
\end{tabular}
\end{center}
The full row-by-row crosswalk (including nondetections,
inapplicable tests, and externally reported evidence) is
in Appendix~\ref{app:ribbon545-rows} and
\path{audit/verdicts204.csv}\hyperlink{dg-replay-L028}{\textsuperscript{\scriptsize\sffamily L028}}. This adds no new candidate to
the 56-row active Slice--Ribbon register.

\paragraph{Comparison with recently reported refined Rasmussen results.}
Outside the low-crossing audit, Avci~\cite[Corollary C]{Avci545}
reports smooth nonsliceness for the three topologically slice
D--G exotic-sphere candidates
\(16n_{68278},17\mathrm{nh}_{0010647},18\mathrm{nh}_{00098198}\).
The middle case is also reported by Giraudin~\cite{Giraudin546},
using the super-special RBG relation and the even
\(\mathrm{Sq}^1\)-refined Rasmussen invariant.
Both sources describe their results as not yet independently
expert-checked. These are external claims; none is counted
as one of our new direct nonsliceness certificates.
In particular \(17\mathrm{nh}_{0010647}\) is distinct from our
\(17\mathrm{nh}_{0000497}\) ribbon-upper search target.
The link-genus calculations in Avci concern oriented links
and do not determine the individual unresolved knot genera
in this paper.

\subsection{Zero-trace siblings and restrictions on ribbon uppers}
Suppose \(X_0(K)\cong X_0(J)\) by a smooth trace
diffeomorphism. The trace embedding criterion for sliceness
\cite{MillerPiccirillo545} extends to the three disk-exterior
conditions used here: attach the given disk exterior to the
other trace, use the diffeomorphism to identify the ambient
capped sphere, and remove the standard zero-handle.
The exterior is unchanged, and its boundary is the
zero-surgery manifold. Surjectivity from the knot exterior
is equivalent to surjectivity from that filled boundary
since the longitude is killed; the same applies to
Alexander modules. The exterior handle decomposition is
also unchanged. The reverse identification gives the
converse. Ordinary radial ribbonness is not asserted to
be preserved. A diffeomorphism of zero-surgeries alone
gives only the homotopy-ball construction in the smooth
category, not the required standard smooth ball.
By the topological Poincar\'e and locally flat Schoenflies
theorems it suffices in the locally flat category.

Together with Appendix~\ref{app:crossed-face-56}, this gives
a sufficient search strategy: find such a trace sibling
\(J\), a ribbon concordance \(J\le_r T\), and a smooth
ribbon disk for \(T\). Reversing the annulus gives a smooth
slice disk for \(J\) and hence for \(K\). If \(K\) was
already excluded as homotopy ribbon, this would give a
Slice--Ribbon counterexample. The original knot can itself
be used as \(J\); a distinct sibling is not logically
required. Indeed the stable ribbon result discussed by D--G
\cite[Sections 1.17 and 2.6]{DG}, following Teichner,
ensures a ribbon upper for every smoothly slice knot.
This observation does not make a bounded search complete. No such disk or new counterexample is obtained here.

\paragraph{Completeness in principle and a two-leg budget.}
There is an exact normal-form interpretation of the proposed
common-upper strategy. Apply the birth/fusion/fission/death
movie of Juh\'asz--Miller--Zemke~\cite[proof of Proposition~7.2]{JMZTorsion}
to an oriented concordance annulus. Since its genus is zero,
the level after the fusion moves is a single knot $U$, and the
two halves, read toward $U$, are ribbon concordances from
the original two boundary knots. For a smooth disk of $K$ with
$m$ radial minima and $M$ maxima, cut at a level immediately
after the first minimum. The resulting unknot-to-$K$ annulus
has $m-1$ births and $M$ maxima, and its middle knot $U$ has
a ribbon disk using $m-1$ fusion bands together with a ribbon
leg $K\le_r U$ using $M$ saddles. Conversely, gluing that
ribbon disk to the reverse leg gives a smooth slice disk
with those counts (including the initial disk minimum).
Hence the minimum possible number of maxima of a smooth
slice disk for $K$ equals the minimum saddle count of a
ribbon leg from $K$ to an actually ribbon upper. This is
an equivalence of existence and a critical-point budget,
not a finite bound on the crossing numbers or band complexity
of intermediates. A second lower $J$ with a verified ribbon
disk and a marked leg $J\le_r U$ would provide the same
sufficient certificate by gluing.

A useful necessary constraint on that latter search follows
from the one-variable knot Floer torsion order $\operatorname{Ord}_v$.
If the leg $J\le_r U$ uses $b$ saddles and a ribbon disk
for $J$ uses $f$ fusion bands, reverse the leg and apply
\cite[Theorem~1.2 and Corollaries~1.3, 1.5, 1.8]{JMZTorsion}.
The annulus has genus zero and $b$ maxima, so
\[
 \operatorname{Ord}_v(U)\leq
 \max\{b,\operatorname{Ord}_v(J)\}\leq\max\{b,f\}.
\]
Thus a certified torsion order at least two rules out
a one-band descent followed by a one-band ribbon disk
for the resulting lower, even though their total band count
is two. This is only a bounded disk-budget rejection;
it does not exclude arbitrary concordance with another
lower or prove nonsliceness. A hat Floer rank or a failed
torsion calculation is not a valid substitute for the
exact one-variable torsion order.

\begin{proposition}\label{prop:trace-upper545}
Let \(K=17\mathrm{nh}_{0000497}\), and let \(J\) have
orientation-compatible zero-surgery diffeomorphic to that
of \(K\). If \(J\le_r T\) and \(T\) bounds a rational
Alexander-homology-ribbon disk, even locally flat in a
homotopy ball, then the rational Alexander module of \(T\)
has elementary divisors \(p^a,q^b\) with \(a,b\ge2\), where
\(p=t^2-t-1\), \(q=t^2+t-1\). In particular
\((pq)^2\mid\Delta_T\) and \(g_3(T)\ge4\).
\end{proposition}
\begin{proof}
Use the marked class-three obstruction in the accompanying
trace audit. Over \(\Lambda=\mathbb Q[t^{\pm1}]\)
write \(p_s=t^2-st-1\), \(s=\pm1\), with
\(V_s=\Lambda/(p_s)\). The free class-three Lie algebra
on \(V_s\) has layers \(V_s,\Lambda/(t+1),V_{-s}\).
For a knot exterior, ribbon-annulus exterior, or rational
Alexander-homology-ribbon disk exterior, \(H_2(-;\Lambda)=0\).
For the disk this follows from the relative duality exact
sequence and Alexander surjectivity; for the annulus
it follows from its relative square 2-to-1 chain matrix,
invertible at \(t=1\). All three modules have no \(t+1\)
part. The middle lifting obstruction and ambiguity vanish
by universal coefficients. The last lifting obstruction
is a natural class in
\(\operatorname{Ext}^1_\Lambda(A(-),V_{-s})\).
It vanishes precisely when the specified weight-one class
has a lift to the height-preserving class-three group.
Every such representation kills the longitude: conjugate
the meridian successively to the pure height generator
and use invertibility of \(1-t\) on all three layers
to make its height-zero centralizer trivial. Therefore
the nonzero weight-one obstruction depends only on zero
surgery (height inversion exchanges \(p,q\)).
The two nonzero obstruction branches for \(K\), with
\(\Delta_K=pq\), are checked from its native diagram.

For a ribbon annulus exterior \(C\) and assumed disk
exterior \(D\) glue the reverse composition to get
a disk exterior \(P\) for \(J\). Put
\(U=A(T),F=A(C),B=A(D),H=A(P)\).
The two maps from \(U\) are surjective, and
\(H=F\oplus_U B\) by Mayer--Vietoris.
If the \(p,q\) primary parts of \(U\) were semisimple,
all four modules would be semisimple there.
Relative duality for \(P\) gives the length identity
\(\ell_r A(J)=\ell_r I+\ell_{r^*}I\), where
\(I=\operatorname{im}(A(J)\to H)\).
Since \(A(J)\cong\Lambda/(pq)\), its image is one
simple factor, say at \(p_s\).
Choose a functional on \(H\) to \(V_s\) nonzero there.
By naturality the last obstruction functionals on \(F,B\)
at \(p_{-s}\) agree when pulled back to \(U\);
on semisimple primary modules, \(\operatorname{Ext}^1\)
is naturally the dual over the residue field, by the
multiplication-by-\(p_{-s}\) resolution.
They therefore descend to a functional on \(H\).
Its pullback to \(A(J)\) is zero on the opposite prime,
contrary to the nonzero last obstruction on \(J\).
We use the lifting lemma only on the two exteriors
separately, not on \(P\), whose second Alexander homology
need not vanish. Reciprocity of the elementary divisors
forces both asserted repeated powers. The degree bound
gives \(g_3(T)\ge4\).
\end{proof}
The verified 23-crossing upper and stabilizers with
coprime Alexander polynomial, including the square knot
and figure-eight double, fail this necessary condition.
Even \(K\#-K\) has semisimple parts at these primes.
Eight new explicit upper diagrams have genus four and
module \(\Lambda/(p^2)\oplus\Lambda/(q^2)\); this is
eligibility, not a ribbon disk. Among them two 32-crossing
diagrams are the smallest constructed diagrams, not
certified minimal crossing numbers. No ribbon disk was
obtained among 4948 tested band routes. Of 5316 specified
winding-one axes, 2444 passed the solid-torus test but
returned the original knot by the marked identification:
no distinct smooth trace sibling was certified. All tests
are bounded. The complete marked data, proof of the
duality identity and lifting equations, and the finite
search logs are in \path{Trace_Ribbon_Replay.zip}\hyperlink{dg-replay-A2136}{\textsuperscript{\scriptsize\sffamily A2136}}.

\subsection{Marked ribbon-upper tests on the full candidate register}
\label{subsec:overnight546}
We extend the finite search in Appendix~\ref{app:crossed-face-56}
to all 56 active smooth-open candidates. The following tests concern
specific marked arrows or specific fission routes. They do not
transfer an obstruction from a lower knot to an arbitrary upper
without the additional hypotheses stated below.

\begin{proposition}\label{prop:general-pair546}
Let \(s\in\mathbb Q\setminus\{0\}\), and suppose
\(p_s=t^2-st-1\) and \(p_{-s}=t^2+st-1\) are irreducible.
Suppose each has length one in the rational Alexander module of a
knot \(K\), and that at each prime a nonzero normalized weight-one
map has no class-three lift of the kind used in
Proposition~\ref{prop:trace-upper545}. Additional factors coprime
to \(p_sp_{-s}\) are allowed. If a zero-surgery sibling \(J\)
of \(K\) has a ribbon concordance to \(T\), and \(T\) has a
rational Alexander-homology-ribbon disk, then the primary
elementary divisors of \(T\) include \(p_s^a,p_{-s}^b\) with
\(a,b\ge2\). In particular \(\Delta_J p_s p_{-s}\mid\Delta_T\)
over \(\mathbb Q[t^{\pm1}]\).
\end{proposition}
\begin{proof}
The companion action \(A_s\) has determinant \(-1\), so the
three free Lie layers have orders \(p_s,t+1,p_{-s}\).
The two opposite primes are distinct, and the class-three
obstruction is supported at the opposite prime. All nonzero
maps out of a length-one primary module differ by field-unit
automorphisms, which induce automorphisms of the free Lie
algebra. Localize the image-length identity and the Ext
naturality argument in Proposition~\ref{prop:trace-upper545}
at this reciprocal pair. The extra coprime primary terms
contribute neither to either local length nor to the relevant
Ext group. If the upper is semisimple at both primes, the
pushout functionals descend and contradict the failed
opposite-prime lift, just as in that proposition.
Reciprocal duality then forces a length at least two block
at both primes. Over \(\mathbb Q[t^{\pm1}]\) the ribbon
concordance gives Alexander divisibility, yielding the product
with \(\Delta_J\). In particular, for the rows with extra
factors it is this product, not \(\Delta_J^2\), that is required.
\end{proof}

Sixteen of the 56 lower knots meet the stated pair hypotheses:
15 at \(s=1\) (including the original \(17\mathrm{nh}_{0000497}\))
and one at \(s=1/2\), \(19\mathrm{nh}_{000000055}\).
For the latter \(\Delta_K=4t^4-9t^2+4\).
The native Fox orders and both marked left-null pairings were
computed for the fresh rows. For all 14 new \(s=1\) lower
rows there is a marked upper with \(p_1^2,p_{-1}^2\)
elementary divisors, verified by actual inverse band and
Reidemeister moves. A first length-six braid word for the
half-parameter row gave the desired polynomial but semisimple
primary components; a later word \texttt{YYXYvX} yields both
cyclic squares, verified by independent Fox and tensor
calculations. The surviving negative-sign lifting branch is
not a disk certificate. The proof and marked inputs are in
\path{Trace_Ribbon_56_Overnight_Replay.zip}\hyperlink{dg-replay-A2135}{\textsuperscript{\scriptsize\sffamily A2135}} and
\path{Trace_Ribbon_56_Overnight_R2_Upper_Delta.zip}\hyperlink{dg-replay-A2134}{\textsuperscript{\scriptsize\sffamily A2134}};
the R3 and R14 records retain the failed semisimple candidates
and the repaired half-parameter construction.

\begin{proposition}\label{prop:three-norm546}
The three further knots listed below admit neither a locally
flat integral Alexander-homology-ribbon disk nor a locally
flat homotopy-ribbon disk:
\[
\begin{array}{c|c}
\text{Knot}&H_1(\Sigma_3)_{(2)}\\\hline
18\mathrm{nh}_{00446655}&(\mathbb Z/16)^2\\
19\mathrm{nh}_{003772023}&(\mathbb Z/2)^2\oplus(\mathbb Z/8)^2\\
17\mathrm{nh}_{4549325}&(\mathbb Z/4)^2\oplus(\mathbb Z/16)^2
\end{array}
\]
Their ordinary sliceness was open at this snapshot;
Theorem~\ref{thm:tower-r25-22} subsequently excludes it.
\end{proposition}
\begin{proof}
Apply the three-fold \(2\)-primary character criterion in
Proposition~\ref{prop:ribbon-census-725}, using the actual marked
presentation rather than only the abstract group. The deck
action is a module action of the unramified quadratic ring
modulo a power of two; every order-\(2^j\) element spans with
its deck translate a subgroup of size \(2^{2j}\).
Thus any possible annihilator has order \(\sqrt{|H_1(\Sigma_3)_{(2)}|}\),
and only the bounded group orders specified in that proof need
be enumerated. We retain all subgroups meeting the size and
norm conditions, without requiring linking isotropy; the
resulting larger search is empty for each of the three rows.
The two presentations used in the R8 certificate (native
Tietze reduction and the small SnapPy presentation) compute
the same Smith valuations and give empty surviving lists;
the original two runs share a determinant engine.
A subsequent independent implementation enumerates all additive
subgroups of the required orders (31, 227 and 4,803, respectively).
Filtering by the marked deck action leaves exactly 1, 5 and 21.
The independent character computation checks 61 orbits representing
333 nonzero characters; seven explicit character witnesses already
cover all 27 possible subgroups. The same seven witnesses also
satisfy the persistence requirement for ordinary sliceness in
Theorem~\ref{thm:tower-r25-22}. These are additional checks of the
same three knots, not new census exclusions.
The original R8 archive alone lacks some earlier driver dependencies;
the standalone \path{DG_P90_Audit.zip}\hyperlink{dg-replay-A1544}{\textsuperscript{\scriptsize\sffamily A1544}} supplies the marked
inputs, exact arithmetic and independent offline replay,
all six commands of which were rerun successfully. The exact character and polynomial records
are in \path{remaining5_norm_r8.log}\hyperlink{dg-replay-L029}{\textsuperscript{\scriptsize\sffamily L029}} and
\path{remaining5_norm_independent_r8.log}\hyperlink{dg-replay-L030}{\textsuperscript{\scriptsize\sffamily L030}} of
\path{Ribbon_Overnight_R8_Replay.zip}\hyperlink{dg-replay-A2127}{\textsuperscript{\scriptsize\sffamily A2127}}. The Alexander epimorphism
implies the branched-cover epimorphism as in
Appendix~\ref{app:slice-ribbon-register}; hence this also
obstructs homotopy ribbonness.
\end{proof}
The analogous computations on
\(19\mathrm{nh}_{000941086}\) and \(19\mathrm{nh}_{010449461}\)
leave a norm-compatible subgroup, with
\(H_1(\Sigma_3)_{(2)}=(\mathbb Z/4)^2\) in both cases;
their earlier rational obstructions are unchanged. The
three upgrades do not enlarge the 56 smooth-open register.

\subsection{A cyclotomic-tower refinement on the candidate lowers}
\label{subsec:tower-r25-lowers}
The previous norm-only scans left open the possibility that a
character of 2-power order might extend over a slice-disk cover only
after enlarging its target. The resulting field enlargement matters
for ordinary locally flat sliceness; it is not required for the
Alexander-homology-ribbon obstruction. We apply the Kirk--Livingston
factorization condition in the form explained in
Dunfield--Gong~\cite[\S3.11, Remark~3.13 and Proposition~3.15]{DG}, using Kirk--Livingston~\cite[\S6]{KirkLivingstonTorsion}.

\begin{lemma}\label{lem:tower-r25-persistent}
Let \(q=2^j\) with \(j\ge1\), and let
\(F(t)\in\mathbb Q(\zeta_q)[t]\) be a monic irreducible
conjugate-reciprocal factor with odd multiplicity in a
nonzero reduced twisted Alexander polynomial. If \(j=1\)
and \(F\) is irreducible over each of
\(\mathbb Q(i),\mathbb Q(\sqrt2),\mathbb Q(\sqrt{-2})\), or
if \(j\ge2\) and \(F\) is irreducible over
\(\mathbb Q(\zeta_{2q})\), the polynomial is not a norm
over any 2-power cyclotomic extension.
A sufficient finite-field certificate is an irreducible
reduction, of the same degree, at a good prime
\(\ell\equiv1\pmod{\max(8,2q)}\).
\end{lemma}
\begin{proof}
For \(q=2\), each nontrivial finite subextension of
the full cyclotomic tower contains at least one of the
three quadratic subfields listed. For \(q\ge4\) the
tower above \(\mathbb Q(\zeta_q)\) is cyclic at every
finite level, with unique quadratic subextension.
If the root field of \(F\) intersected a finite tower
level nontrivially over the coefficient field, it would
contain such a quadratic subextension, contradicting
the corresponding irreducibility. Since the tower
levels are Galois, trivial intersection preserves
the root degree. The irreducible factor is still
fixed by the involution, and its multiplicity is still
odd. A norm has even multiplicity at each fixed prime.
The stated congruence on \(\ell\) gives a completely
split prime in the relevant quadratic extensions.
At the chosen residue map, all coefficients are
integral and the leading coefficient is nonzero modulo
\(\ell\); irreducible reduction then implies irreducibility
over the extension. Linear factors require no reduction test.
\end{proof}
\begin{theorem}\label{thm:tower-r25-22}
The 22 knots in Table~\ref{tab:tower-r25-22},
all of which had unresolved smooth and locally flat sliceness
at the beginning of the 56-candidate search, are not
locally flat slice (and hence not smoothly slice).
For all 22 rows the topological four-ball genus is exactly one,
and 20 rows have smooth four-ball genus exactly one.
\end{theorem}
\begin{proof}
Use the native oriented PD of each lower. Nineteen identifiers
were in the 725-row screen, and three in
Proposition~\ref{prop:three-norm546}. Compute the cyclic exterior
cover by Wirtinger and Schreier rewriting. Quotient its first
homology by the lifted meridian to obtain the three-fold branched
cover first homology. The abelianization on the exterior cover
is divided by three and the meridian lift maps to one.
For a nonzero character \(h\) on the branched-cover group, the
coefficient representation on the exterior cover is
\(x\mapsto\zeta_q^{h(x)}t^{e(x)}\). The deleted-column Fox
determinant, divided by \(\zeta_q^{h(x)}t^{e(x)}-1\), gives
the twisted torsion. The further factor \((t-1)^{-1}\) is the reduced
zero-surgery normalization for a nonzero character; see
\cite[Eq.~(7.1) and Theorem~8.1]{HKL} for the cyclic-cover
coefficient convention and the reduced factor in the odd-character
formulation, and \cite[\S3.11]{DG} for the 2-power field enlargement.
The longitude lift is annihilated by the character and
abelianization. Both divisions are exact after Laurent
normalization; no zero determinant is used as evidence.

The 2-primary group has the stated Smith exponents, and its
deck action satisfies \(J^2+J+1=0\). If a slice disk existed,
the annihilator of its invariant metabolizer would have
order the square root of the primary group order. We
enumerate every invariant subgroup of that order, disregarding
isotropy. Each contains a character with the persistent odd
factor of Lemma~\ref{lem:tower-r25-persistent}. The character
might extend over the disk cover only at larger order, but
the persistent factor violates the norm condition in every
such extension, contradicting the necessary condition in
the proof of~\cite[Theorem~3.3, Remark~3.13 and Proposition~3.15]{DG}.

Two separately reduced marked Wirtinger presentations and
separately indexed Schreier covers independently exclude all
candidate groups. A third check enumerates the actual additive
groups by successive adjunction of \(\mathbb F_4\)-lines in the
quotient, checks literal character membership, recomputes the
normalized Fox polynomials by a second determinant implementation,
and verifies odd multiplicities. Finite-field irreducibility
is independently checked by the Frobenius and prime-divisor gcd
criterion. For the exact genus-one rows an oriented resolution
followed by either an oriented resolution or an orientation-compatible
fusion band is an orientable genus-one cobordism between knots.
The intermediate link and the actual marked saddles are recorded.
At the outgoing end, certified simplification to an unknot gives
the smooth upper bound; alternatively an exact independently computed
unit Alexander polynomial gives the locally flat upper bound by
Freedman--Quinn~\cite[Theorem~11.7B]{FQ}. Capping the cobordism
gives the upper bound in the indicated category. We replay oriented
arc identifications, the band endpoints and twist parity, and the
outgoing diagram. The lower bound follows from nonsliceness.
For additional upper bounds, two or three marked crossing changes,
or four or six marked oriented resolutions, give genus at most two or three
when the recorded endpoint simplifies to an unknot. These are also
replayed by direct local PD operations.
For four of the rows, the two marked crossing changes to the
unknot have opposite signs: \texttt{19nh\_019331276} at
$(2,13)$, \texttt{18nh\_23984091} at $(4,17)$,
\texttt{19nh\_192006871} at $(3,17)$, and
\texttt{19nh\_192006872} at $(2,10)$.
Here the indices are zero-based in the recorded PD.
Tubing the sheets of the two opposite double points gives
a smooth genus-one surface by the construction explained
in Theorem~\ref{thm:marked-linking-eight} below.
For \texttt{19nh\_115271019}, the three changes at
$(5,8,13)$ have both signs and give a smooth genus-two
surface by the same construction. The signs and the
unknot end were independently verified in the two
implementations archived in
\path{tower_paired_genus_r41_results.jsonl}\hyperlink{dg-replay-L031}{\textsuperscript{\scriptsize\sffamily L031}}. In addition,
\texttt{17nh\_4549325} admits a mixed-sign crossing pair
$(0,14)$ leading to a one-band ribbon endpoint. The genus-one
construction is the same, capping by the certified ribbon disk
rather than the trivial disk. The oriented band, local changes,
and unlink ending are replayed in
\path{paired_endpoint_audit_replay_r41_results.jsonl}\hyperlink{dg-replay-L032}{\textsuperscript{\scriptsize\sffamily L032}}.
The subsequent paired-crossing search also reduces
\texttt{19nh\_115271019} to a one-band ribbon endpoint
at crossings $(8,18)$ of opposite signs. This improves
its smooth upper bound further from two to one, so all
twenty topological genus-one rows in Table~\ref{tab:tower-r25-22}
have smooth genus one. All endpoint movies, including the
canonical marked replays, are in
\path{paired_endpoint_audit_canonical_r42_results.jsonl}\hyperlink{dg-replay-L033}{\textsuperscript{\scriptsize\sffamily L033}}.
For the remaining two rows, \texttt{19nh\_077089175} and
\texttt{19nh\_073690595}, the respective four-crossing sets
$(2,7,13,16)$ and $(0,3,13,15)$ unknot the native diagrams,
with two positive and two negative crossings. Pairing
the opposite-sign double points gives smooth genus at most two,
and the independent crossing and unknot replays are in
\path{tower_genus_two_audit_r42_results.jsonl}\hyperlink{dg-replay-L034}{\textsuperscript{\scriptsize\sffamily L034}}.
The Alexander-trivial summands in Proposition~\ref{prop:two-tower-algebraic-genus} below further certify topological genus one in these two rows. Thus the only non-singleton genus intervals in the table are $[1,2]$ for their smooth genera. The subsequent Proposition~\ref{prop:broader38-saddle-genus-one} resolves \texttt{19nh\_077089175} as smooth genus one, leaving one non-singleton interval at this checkpoint.
The unsuccessful finite band trials are retained separately and
give no lower bound.
No concordance-order or independence improvement is claimed here.
\end{proof}

{\small
\begin{longtable}{@{}rlrrrrrcc@{}}
\caption{New tower nonsliceness detections. Smith exponents refer to
the nontrivial 2-primary cyclic factors; \(w_q\) counts selected
persistent-character witnesses of order \(q\) in the first presentation.
The last two columns give the certified topological and smooth genus intervals.}
\label{tab:tower-r25-22}\\
\toprule
\(g_3\)&Knot&Exponents&Groups&\(w_2\)&\(w_4\)&\(w_8\)&\(g_4^{\mathrm{top}}\)&\(g_4\)\\
\midrule\endfirsthead
\toprule
\(g_3\)&Knot&Exponents&Groups&\(w_2\)&\(w_4\)&\(w_8\)&\(g_4^{\mathrm{top}}\)&\(g_4\)\\
\midrule\endhead
\bottomrule\endfoot
4 & \texttt{18nh\_00446655} & $4,4$ & 1 & 0 & 1 & 0 & $1$ & $1$ \\
4 & \texttt{18nh\_00453542} & $4,4$ & 1 & 0 & 1 & 0 & $1$ & $1$ \\
4 & \texttt{18nh\_02167939} & $3,3,3,3$ & 85 & 1 & 13 & 12 & $1$ & $1$ \\
4 & \texttt{18nh\_04244855} & $4,4$ & 1 & 0 & 1 & 0 & $1$ & $1$ \\
4 & \texttt{18nh\_10190577} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
4 & \texttt{18nh\_23984091} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
4 & \texttt{18nh\_30858445} & $1,1,3,3$ & 5 & 1 & 4 & 0 & $1$ & $1$ \\
4 & \texttt{19nh\_003772023} & $1,1,3,3$ & 5 & 1 & 4 & 0 & $1$ & $1$ \\
4 & \texttt{19nh\_019331276} & $2,2,2,2$ & 21 & 2 & 12 & 0 & $1$ & $1$ \\
4 & \texttt{19nh\_032455745} & $2,2,2,2$ & 21 & 1 & 16 & 0 & $1$ & $1$ \\
4 & \texttt{19nh\_112788138} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
5 & \texttt{18nh\_04244856} & $4,4$ & 1 & 0 & 1 & 0 & $1$ & $1$ \\
5 & \texttt{18nh\_18937189} & $2,2,4,4$ & 21 & 0 & 7 & 4 & $1$ & $1$ \\
5 & \texttt{18nh\_23354387} & $2,2,2,2$ & 21 & 1 & 16 & 0 & $1$ & $1$ \\
5 & \texttt{19nh\_077089175} & $2,2,2,2$ & 21 & 2 & 12 & 0 & $1$ & $1$ \\
5 & \texttt{19nh\_112788137} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
5 & \texttt{19nh\_192006871} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
5 & \texttt{19nh\_192006872} & $1,1,3,3$ & 5 & 1 & 0 & 0 & $1$ & $1$ \\
6 & \texttt{17nh\_4549325} & $2,2,4,4$ & 21 & 1 & 4 & 0 & $1$ & $1$ \\
6 & \texttt{19nh\_073690595} & $2,2,2,2$ & 21 & 1 & 16 & 0 & $1$ & $[1,2]$ \\
6 & \texttt{19nh\_115271018} & $2,2,2,2$ & 21 & 4 & 4 & 0 & $1$ & $1$ \\
6 & \texttt{19nh\_115271019} & $2,2,2,2$ & 21 & 4 & 4 & 0 & $1$ & $1$ \\
\end{longtable}}
\begin{proposition}\label{prop:two-tower-algebraic-genus}
Let $K$ be either \texttt{19nh\_077089175} or
\texttt{19nh\_073690595}. Then
\[
g_4^{\rm top}(K)=g_{\mathbb Z}(K)=g_{\rm alg}(K)=1,
\qquad g_{\rm ds}^{\rm top}(K)=2.
\]
For any connected sum $J$ of $N$ of these two knots or their
concordance inverses, allowing repetitions, the exact
cyclic-exterior and algebraic genera are
$g_{\mathbb Z}(J)=g_{\rm alg}(J)=N$. In particular the stable
cyclic-exterior genus of each knot is one.
\end{proposition}
\begin{proof}
The native PDs yield actual braid closures (the braid word
and a meridian-preserving combinatorial exterior
isomorphism are recorded). The Seifert matrix on the
braid surface is computed by the elementary band-pairing
formula of Collins, with rank 36 and 22 respectively.
A second implementation evaluates the form directly from
the braid crossing intervals and reproduces the matrices.
The recorded integral basis changes and elementary
S-reductions give nonsingular $8\times8$ forms; an additional
unimodular congruence is used only to shorten coefficients.
In the final forms the zero-based coordinate sets
$(1,2,3,4,6,7)$ and $(0,1,2,3,4,7)$, respectively,
have restricted determinant $\det(tA-A^T)=t^3$.
The calculation is lifted through each S-reduction by adjoining
its two elementary generators. Indeed the displayed matrix
of each enlargement has last column zero and last row
zero except for a $1$ in the penultimate column;
the two extra rows and columns multiply the Alexander
determinant by $t$. This constructs actual primitive
Alexander-trivial summands of ranks 34 and 20 in the
respective braid-surface matrices. The full unimodular
basis certificates are verified directly, together with
the determinant identities $t^{17}$ and $t^{10}$ by exact
integer evaluations at all the integers from zero through
the respective degree bound. Thus $g_{\rm alg}\le1$.
By Feller--Lewark~\cite[Theorem~1]{FellerLewark} and
\cite[Corollary~1.5]{FLCyclic}, $g_4^{\rm top}\le
g_{\mathbb Z}=g_{\rm alg}\le1$. The tower nonsliceness
obstruction gives the reverse ordinary genus bound.
The inequalities $2g_4^{\rm top}\le g_{\rm ds}^{\rm top}
\le2g_{\mathbb Z}$ give the doubly slice genus, using
\cite[Corollary~1.7]{FLCyclic} for the upper bound.

For the repeated and mixed sums, reduce the marked Alexander
presentation $tV-V^T$ modulo $(2,t^2+t+1)$, with residue
field $\mathbb F_4$. The exact binary-extension-field row
reduction has nullity two in each case (ranks 34 and 20).
Taking either concordance inverse preserves these dimensions,
because transposition, sign and $t\mapsto t^{-1}$ preserve
the ideal and the rank. Hence the module of $J$ needs at
least $2N$ generators over this residue field. A
cyclic-exterior surface of genus $g$ gives a $2g$-generator
Blanchfield presentation by~\cite[Theorem~1.1]{FLCyclic}.
This gives $g_{\mathbb Z}(J)\ge N$; boundary connected sums
of the certified genus-one surfaces, or direct sums of the
Alexander-trivial summands, give $g_{\mathbb Z}(J)\le N$.
The entire matrix certificate and replay, including both
the exact integral and the finite-field checks, are in
\path{algebraic_genus_audit_r43_results.jsonl}\hyperlink{dg-replay-L035}{\textsuperscript{\scriptsize\sffamily L035}} and
\path{algebraic_genus_F4_r43_results.jsonl}\hyperlink{dg-replay-L036}{\textsuperscript{\scriptsize\sffamily L036}}. This is not
a statement that ordinary four-ball genus is additive.
\end{proof}

\begin{theorem}\label{thm:r44-census-z-genus}
For the original roster of 56 slice--ribbon candidates used in
the upper-concordance searches, 55 have
$g_{\mathbb Z}=g_{\rm alg}=1$; the remaining knot
$E=\texttt{18nh\_00251375}$ has $g_{\mathbb Z}(E)=g_{\rm alg}(E)=2$.
In particular, all 31 members of that roster established above
to be topologically nonslice during the tower and marked-character
searches have topological doubly slice genus two.

For 38 of the 55 genus-one rows, the certificates also give
$g_{\mathbb Z}(nK)=g_{\rm alg}(nK)=n$ for every positive integer $n$.
A common residue field certifies the same formula for all mixed sums
of $n$ members or inverses of the indicated 34-row subfamily.
For the exceptional row,
\[
g_{\mathbb Z}(nE)=g_{\rm alg}(nE)=\left\lceil\frac{3n}{2}\right\rceil
\qquad(n\ge1).
\]
Consequently its stable cyclic-exterior genus is $3/2$.
These statements refer to cyclic-exterior and algebraic genus,
not ordinary concordance invariance.
\end{theorem}
\begin{proof}
The complete roster join is
\path{census56_algebraic_genus_join_r44.csv}\hyperlink{dg-replay-L037}{\textsuperscript{\scriptsize\sffamily L037}}. The 53 individual
genus-one certificates in the three census and independent-audit
streams are constructed by the marked braid-surface procedure in
the preceding proof: the native PD and braid closure are identified,
the two integral Seifert-matrix computations agree, and an integral
basis of the full surface lattice is certified. The first $N-2$
columns, where $N$ is the rank of the marked matrix $V$, span a
primitive Alexander-trivial summand; the determinant identity is
checked over the integers by evaluation at all integers from zero
through its degree bound. A further genus-one certificate for
\texttt{18nh\_00068958} is obtained by the same construction
(the restricted determinant is $t^{16}$). The genus-two
cohort theorem supplies the remaining row \texttt{19ns\_244}.
Each of these knots has nontrivial Alexander polynomial, so
genus zero is excluded. For $E$, the single-copy rank-22
native matrix admits a primitive rank-18 Alexander-trivial
summand with determinant $t^9$. Thus $g_{\rm alg}(E)\le2$.
Over $\mathbb F_4=\mathbb F_2[t]/(t^2+t+1)$ its Alexander matrix
has nullity three. Therefore the $2g$-generator presentation
bound gives $g_{\mathbb Z}(E)\ge2$.
The genus equivalence follows from~\cite{FellerLewark,FLCyclic}.
The 31 ordinary top-nonslice members lie among the genus-one rows;
the double-genus inequalities in the preceding proof give equality
two for all of them.

For the 38 genus-one rows the finite residue checks find nullity
at least two at an explicitly listed maximal ideal of the
Laurent polynomial ring. Direct sums of $n$ copies give nullity at
least $2n$ and the sum of genus-one constructions gives the
reverse bound. For the 34 common-field rows the maximal ideal
is $(2,t^2+t+1)$; it is invariant under $t\mapsto t^{-1}$,
so the calculation applies also to sums using inverses.

For $2E$, use the direct sum of the two native rank-22 matrices.
The integral full-basis certificate in
\path{algebraic_251_double_audit_r44_results.jsonl}\hyperlink{dg-replay-L038}{\textsuperscript{\scriptsize\sffamily L038}} has determinant
a unit, and the restriction to its first 38 columns has
Alexander determinant $t^{19}$ (verified by 39 exact integer
evaluations). This gives genus at most three for $2E$.
The residue-field nullity is $3n$ for $nE$, giving
$g_{\mathbb Z}(nE)\ge\lceil3n/2\rceil$. For $n=2a+b$, $b\in\{0,1\}$,
boundary connected sums of the two-copy and single-copy
constructions give the matching upper bound $3a+2b$.
The other bounded searches, including a search for an improved
two-copy summand for \texttt{18nh\_00068958}, are not proofs
of optimality beyond the residue bounds. In particular, the
genus-one conclusion for the open ordinary-sliceness rows does
not establish nonsliceness.
\end{proof}

\paragraph{Signed sums with the exceptional row.}
Write $E=\texttt{18nh\_00251375}$, let $\mathcal F$ be the 34 common-field
rows of Theorem~\ref{thm:r44-census-z-genus}, and let $-K$ denote the
reverse mirror. For $p,q,N\ge0$, $K_i\in\mathcal F$ (allowing repetitions)
and $\epsilon_i\in\{1,-1\}$ put
\[
 L=pE\# q(-E)\#\mathop{\#}_{i=1}^{N}(\epsilon_i K_i),\qquad m=p+q .
\]
Then the Nakanishi index $\mu_\Lambda$, i.e. the minimum number of
Alexander module generators over $\Lambda=\mathbb Z[t,t^{-1}]$, and the
two genera satisfy
\[
 \mu_\Lambda(L)=3m+2N,\qquad
 g_{\mathbb Z}(L)=g_{\rm alg}(L)=\left\lceil\frac{3m}{2}\right\rceil+N .
\]
In particular $g_{\mathbb Z}(E\#(-E))=3$.
\begin{proof}
Use the rank-22 matrix $V$ in the field \texttt{native\_seifert\_matrix}
of \path{algebraic_251_double_audit_r44_results.jsonl}\hyperlink{dg-replay-L039}{\textsuperscript{\scriptsize\sffamily L039}}.
With one-based indices, take
\[
 I=\{1,\ldots,22\}\setminus\{5,12,19\},\qquad
 J=\{1,\ldots,22\}\setminus\{1,5,12\}.
\]
For $M=tV-V^T$ put $P=(e_i)_{i\in I}$ and $Q=(e_j)_{j\in J}$, in increasing
order. Direct cofactor expansion gives, with $x=t-1$,
\[
 \begin{aligned}
 b(t)=\det(P^TMQ)&=-t^4(x^3+2x^4+x^5)+t^5(x^3+x^4)\\
 &\quad+t^6(2x+3x^2+x^3)-t^7(1+2x+x^2)=-t^7.
 \end{aligned}
\]
The integer evaluation check and the cofactor recurrence are in
\path{DG_E_Signed_Replay.zip}\hyperlink{dg-replay-A1268}{\textsuperscript{\scriptsize\sffamily A1268}}. Set
\[
 D=\begin{pmatrix}P&Q\\ P&0\end{pmatrix},
 \qquad W=D^T(V\oplus(-V))D.
\]
The rows indexed by $J$ in the first copy followed by $I$ in the second
give a minor of determinant $(-1)^{19}=-1$, proving primitivity. The
upper left block of $tW-W^T$ vanishes. The off-diagonal blocks have
determinants $b(t)$ and $(-t)^{19}b(t^{-1})=t^{12}$, respectively.
Swapping the block columns gives
$\det(tW-W^T)=(-1)^{19}(-t^7)t^{12}=t^{19}$.
Thus the inverse pair has algebraic genus at most three.

The unit minor also reduces the Alexander presentation of $E$ to size
three over $\Lambda$. The genus-one rows each need at most two generators
by~\cite[Theorem~1.1]{FLCyclic}. The common residue field
$\mathbb F_2[t]/(t^2+t+1)$ gives dimension at least $3m+2N$ after base
change, unchanged by signs, so $\mu_\Lambda(L)=3m+2N\le 2g_{\mathbb Z}(L)$.
By Theorem~\ref{thm:r44-census-z-genus} and the new pair, any two
exceptional summands, with any signs, cost at most three. Writing
$m=2a+b$ with $b\in\{0,1\}$, direct sums give
$g_{\rm alg}(L)\le3a+2b+N$, as required by
\cite[Corollary~1.5]{FLCyclic}. The stable value is $3m/2+N$.
\end{proof}

\paragraph{Consequences for algebraic unknotting and superslicing.}
By \cite[Theorem~1.1 and Corollary~1.7]{FLCyclic}, the topological
superslice genus of $L$ equals $g_{\mathbb Z}(L)$, and the minimum total
number of balanced crossing changes to an Alexander-polynomial-one
knot is $2\lceil 3m/2\rceil+2N$. The Nakanishi-index lower bound for
algebraic unknotting number $u_a$ (\cite[\S4.1]{BFUnknot}) therefore gives
\[
 3m+2N\le u_a(L)\le 2\lceil 3m/2\rceil+2N.
\]
This is an equality for even $m$ and a one-unit interval for odd $m$;
the limit for repeated actual connected sums is $3m+2N$.
As an illustration, for every $r\ge1$, the knot $r(E\#(-E))$ is
smoothly doubly slice by the classical twist-spin construction of
Zeeman and Sumners (\cite[Corollary~1.2]{FOTwist}). Yet its topological
superslice genus is $3r$, and its algebraic unknotting number is $6r$:
the balanced crossing-change theorem gives the existence of a sequence
with $3r$ changes of each sign to an Alexander-polynomial-one knot,
not necessarily the unknot. This exact family illustrates the distinct
nature of the two genus notions; no originality is asserted for the
existence of an unbounded gap (see also~\cite{KimKimDouble2026}).

The complete input PDs, group matrices, literal character data,
normalized polynomials, factors and certificates are preserved in
the tower-refinement replay directory. The sixteen original D--G
order-two norm rows in the 56-candidate roster were also tried with
this sufficient persistence criterion; neither marked presentation
yielded a complete exclusion. This is a non-detection, not a
proof of sliceness or of factorization in the entire tower.

\subsection{Marked linking forms and additional ordinary sliceness obstructions}
\label{sec:marked-linking-refinement}
The invariant character subgroups in the preceding computation were
enumerated without assuming that they were isotropic for the actual
linking form. Dunfield--Gong~\cite[\S3.23]{DG} propose using the linking
form to reduce this list. We implement this refinement with the character
basis kept marked throughout the computation.

\begin{lemma}\label{lem:marked-linking-bockstein}
Let $M$ be a closed oriented rational homology three-sphere and suppose
that its $p$-primary homology is elementary. On $H^1(M;\mathbb F_p)$
the linking form, transported by Poincar\'e duality and the integral
Bockstein, is (up to the global choice of orientation sign)
\[
 b(x,y)=\langle x\smile(\beta y\bmod p),[M]_p\rangle.
\]
Consequently the annihilator of a linking metabolizer is isotropic for
$b$. If $p=2$, the right hand side is
$\langle x\smile y\smile y,[M]_2\rangle$.
\end{lemma}
\begin{proof}
The exact coefficient sequence for multiplication by $p$ and the
vanishing of $H^1(M;\mathbb Z)$ identify $H^1(M;\mathbb F_p)$ with
$H^2(M;\mathbb Z)[p]$. Poincar\'e duality then identifies this group with
the entire elementary primary subgroup. The linking form is obtained
by lifting the second cohomology class through the Bockstein for
$\mathbb Z\subset\mathbb Q\to\mathbb Q/\mathbb Z$ and evaluating the
cup product. The lift of $\beta x$ is the character $x/p$, so multiplication
of the value by $p$ gives the stated formula. Under this identification,
the annihilator of a self-annihilating subgroup is the subgroup itself.
For $p=2$, reduction of the Bockstein is $\operatorname{Sq}^1(y)=y^2$.
\end{proof}

\paragraph{The marked evaluation.}
For the degree-$m$ branched cover, begin with the native oriented PD and
the marked Schreier characters on the cover exterior with the lifted
meridian killed. Here $m=3,p=2$ or $m=2,4,p=3$. Let $V$ be the vector
space dual to the chosen basis of characters, and $T$ the associated
deck action on $V$, of order dividing $m$. In these calculations
$T-I$ is invertible. The original Wirtinger generators are assigned
images $(v_i,1)$ in $G=V\rtimes C_m$, with multiplication
$(v,i)(w,j)=(v+T^i w,i+j)$ and with the selected meridian sent to
$H=(0,1)$. Each $v_i$ is determined by the Schreier generator
$g_i\mu^{-1}$. The images of all the remaining Schreier generators
$\mu^s g_i\mu^{-(s+1\bmod m)}$ are evaluated and compared with their
stored character values. Reversing the recorded Tietze eliminations
gives the image of every original Wirtinger generator; all original
relators are then checked. The assignment kills $\mu^m$, so the
branched-cover restriction is the required representation.

Use the conjugacy class of $H$ with the section $s(a)=(a,0)$.
The quandle operation is $a*b=T^{-1}a+(I-T^{-1})b$. Indeed
$s(a)^{-1}Hs(a)=((T-I)a,1)$; in particular
$C_G(H)=C_m$ and the section satisfies
$s(a*b)=H^{-1}s(a)s(b)^{-1}Hs(b)$, as required in
\cite[Assumption~8.6]{KabayaLinking}. Propagate the shadow region
colors using the oriented left normal from the actual PD. The
source region is the quadrant between slots 1 and 2 if the overstrand
enters slot 1, and between slots 0 and 1 otherwise (slots numbered
from the incoming understrand). The signed crossing triples
$(r,a,b)$ are sent by \cite[Eq.~(6.1), Theorem~9.1]{KabayaLinking}
to the sum of tetrahedra
\[
 (0,r,a,b)-(0,r*a,a,b)-(0,r*b,a*b,b)
 +(0,(r*a)*b,a*b,b)
\]
with the crossing sign, summed over the $m$ rotations by the base
meridian. Applying the section to the vertices and then taking
consecutive differences gives the normalized bar chain in the
translation subgroup. The code checks its bar boundary and all
shadow relations.

For coordinate characters $x_i,x_j$, use the group cocycle
$c(v,w,z)=x_i(v)B(x_j(w),x_j(z))$, where $B$ is the carry
$(u+v-(u+v\bmod p))/p$ for representatives in $[0,p-1]$.
Average this cocycle over $T$ and divide by $m$ in $\mathbb F_p$.
The averaged cocycle $C$ is invariant and extends to $G$ by
\[
 ((v,i),(w,j),(z,k))\longmapsto C(v,T^i w,T^{i+j}z);
\]
the cocycle equation follows from the multiplication law and
$T$-invariance. Thus Kabaya's cycle theorem can be applied in $G$
itself, without requiring an injectivity statement about subgroup
homology. The evaluation is exactly that in
Lemma~\ref{lem:marked-linking-bockstein}, since deck transformations
preserve the oriented fundamental class. For the mixed-exponent
case below the same proof uses the Bockstein modulo $16$ and its
carry, retaining the lower-order character coordinates as multiples
of $8$. The resulting form takes values in $\mathbb Z/16$.

\begin{theorem}\label{thm:marked-linking-eight}
The eight knots in Table~\ref{tab:marked-linking-eight} are not locally
flat slice, and hence are not smoothly slice. Their topological
four-ball genera are all one. The smooth bounds in the table
are certified independently of the nonsliceness computation.
\end{theorem}
\begin{proof}
For the sixteen original degree-three order-two rows, the two Smith
presentations give $H_1(\Sigma_3(K))_{(2)}=(\mathbb Z/2)^4$.
The deck action satisfies $T^2+T+1=0$ and the possible invariant
half-order annihilators are the five $\mathbb F_4$-lines. The preceding
whole-tower certificates exclude four lines for each row. The
full marked pairing in each of the two presentations is
nonsingular, alternating, and deck invariant. On six rows, the one
line left by the preceding norm test has $b(h,Th)=1$. It cannot
be a metabolizer annihilator. All other lines have an odd
self-conjugate reciprocal factor persisting throughout the
extension tower, so the ordinary locally flat slice theorem (not
merely the homotopy-ribbon criterion) gives the claimed conclusion.
The pairing is zero on the remaining line in the other ten rows;
this is a non-detection by this particular test.

An independent referee-style replay for the six detected
degree-three rows starts with their native PDs alone,
and verifies that the integral branched-cover homology
is elementary of order sixteen. It obtains the same
pairing without the shadow cycle: a representation into
$UT_3(\mathbb F_2)$ with superdiagonal entries $x,y$
exhibits the cup product $x\smile y$ as a coboundary.
The four cross-pair lifts between bases of two complementary
deck-invariant character lines make these lines orthogonal
for the linking pairing, since
$\langle x\smile y^2,[Y]\rangle=0$.
Nonsingularity forces both two-dimensional restrictions
to be nondegenerate; the other three invariant lines
are isotropic by deck invariance and the resulting
orthogonal decomposition. The independent calculations
also recompute all 90 nonzero character orders, and
exclude the eighteen isotropic lines by eleven
odd-multiplicity unit-circle root tests and seven
square-class tests persisting in the entire $2$-power
cyclotomic tower. The archive
\path{DG6_Referee_Audit.zip}\hyperlink{dg-replay-A0018}{\textsuperscript{\scriptsize\sffamily A0018}} contains the exact group
lifts, independent determinant code, and arithmetic
certificates. Its standalone verifier was rerun and its raw output
matched byte for byte; see \path{DG6_standalone_r42.log}\hyperlink{dg-replay-L040}{\textsuperscript{\scriptsize\sffamily L040}}. In particular, the odd-prime hypothesis of
\cite[Theorem~3.3]{DG} is not used at order two: the
coefficient-enlargement argument described above, using
\cite[Proposition~6.1]{KirkLivingstonTorsion} and
\cite[Section~3.11]{DG}, applies instead. No
mod-two Betti-number criterion for arbitrary
non-elementary primary groups is used.

The two rows with degree-two covers have determinant nine, and in
both $H_1(\Sigma_2(K))=(\mathbb Z/3)^2$. In the stored marked
basis the two computed forms are respectively
\[
 \begin{pmatrix}2&1\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}2&2\\2&0\end{pmatrix}.
\]
Independently, the Dehn region colors obtained from the actual
Fox colors give character vectors $h$ for each of the two Goeritz
presentations $G$. Evaluating $h^tGh/3\bmod3$ (and its bilinear
version) agrees with the shadow evaluations up to orientation sign.
The first matrix has isotropic lines $(0,1),(2,1)$; both normalized
reduced twisted polynomials equal
\[
 P=t^6+t^5+3t^4-10t^3+3t^2+t+1.
\]
The second has isotropic lines $(0,1),(1,1)$, with polynomials
$Q=t^6-2t^5+3t^4+8t^3+3t^2-2t+1$ and $P$, respectively.
Write $\zeta^2+\zeta+1=0$. The quadratic
$t^2-3\zeta t+\zeta^2$ occurs exactly once in $P$ and is fixed by
normalized conjugate reciprocation. Its discriminant $5\zeta^2$
is nonsquare in $\mathbb Q(\zeta)$, so it is irreducible.
For $Q$, put $x=t+t^{-1}$. Then $t^{-3}Q=x^3-2x^2+12$.
The latter cubic has no rational root, hence remains irreducible over
$\mathbb Q(\zeta)$. The prime $7$ splits in this quadratic field;
$x=3$ is a simple root of the cubic modulo $7$ and Hensel lifting
embeds $\mathbb Q(\zeta,x)$ in $\mathbb Q_7$ with $x^2-4\equiv5\pmod7$.
This is nonsquare, so $t^2-xt+1$ is irreducible over that field and
$Q$ is irreducible over $\mathbb Q(\zeta)$. Hence both polynomials
are nonnorms. All possible isotropic lines are excluded by
\cite[Theorem~3.3]{DG}. Independent alternate Wirtinger reductions,
Schreier generator orders, and the degree-four tests give the
same obstruction. The odd extension-degree argument of
\cite[Lemma~6.4]{KirkLivingstonTorsion} applies here.

Finally, the marked two-saddle cobordisms of all eight knots end
at an unknot or a knot of unit Alexander polynomial. Their
local flat genus upper bound is one by Freedman--Quinn.
The smooth one bounds use ends certified as unknots; the smooth
two bounds use two crossing changes, one crossing change and two
oriented saddles, or four oriented saddles; six oriented saddles
give an initial upper bound three. In each smooth case the end is an unknot. The recorded local arc identifications and
band twist parities are replayed. The additional signed crossing
changes give sharper smooth bounds for two rows. In general,
an immersed disk with $p$ positive and $n$ negative double points
gives an embedded surface of genus at most $\max(p,n)$:
pair opposite-sign points and tube the two transverse sheets
along a disjoint arc on the immersed disk, then resolve each
unpaired double point separately. The tube removes two points
at the cost of one genus, not zero; see also
Livingston~\cite[Section~8.1]{LivingstonUnknotting}.
In the native PD order starting with zero, changing crossings
$13,16$ of \texttt{19nh\_150081216} gives an unknot and the
two crossings have opposite signs. Changing crossings $0,5,15$
of \texttt{19nh\_144186247} gives an unknot, with two crossings
of one sign and one of the other. These give smooth upper bounds
one and two, respectively. The crossing signs and both changed
diagrams were verified by direct Regina crossing changes and
independent Spherogram PD cyclic permutations, with both
terminal diagrams simplified to the unknot.
See \path{paired_crossing_genus_r41_results.jsonl}\hyperlink{dg-replay-L041}{\textsuperscript{\scriptsize\sffamily L041}}.
For \texttt{19nh\_144186248} and \texttt{19nh\_000054314},
the mixed-sign crossing pairs $(1,18)$ and $(15,3)$
respectively give one-band ribbon endpoints, whose marked
oriented fissions reduce to two-component unlinks. The
same paired-point construction therefore gives smooth genus
one for each. Actual crossings, terminal disks, and
independent marked replay are in
\path{paired_endpoint_r41_results.jsonl}\hyperlink{dg-replay-L042}{\textsuperscript{\scriptsize\sffamily L042}} and
\path{paired_endpoint_audit_r41_results.jsonl}\hyperlink{dg-replay-L043}{\textsuperscript{\scriptsize\sffamily L043}}.
Finally, for \texttt{19nh\_144186247}, the mixed-sign
pair $(18,4)$ gives a knot with a marked meridian-preserving
isomorphism to the standard diagram of $9_{46}$. A
one-band ribbon disk in that diagram is independently
replayed to the two-component unlink, so this row also has
smooth genus one. The exact marked knot identification and
band replay are in \path{paired_named_endpoint_r42_results.jsonl}\hyperlink{dg-replay-L044}{\textsuperscript{\scriptsize\sffamily L044}}
and \path{paired_named_audit_r42_results.jsonl}\hyperlink{dg-replay-L045}{\textsuperscript{\scriptsize\sffamily L045}}.
Consequently all eight rows in
Table~\ref{tab:marked-linking-eight} have genus one in both
categories. The lower bounds follow from
the ordinary sliceness obstructions. No order or independence
claim follows from this argument alone.
\end{proof}

{\small
\begin{longtable}{@{}rlrccc@{}}
\caption{Additional marked-linking obstructions and genus bounds.
The cover degree and character prime are denoted $(m,p)$.}
\label{tab:marked-linking-eight}\\
\toprule
$g_3$&Knot&$(m,p)$&$g_4^{\rm top}$&$g_4$&Order\\
\midrule\endfirsthead
\toprule
$g_3$&Knot&$(m,p)$&$g_4^{\rm top}$&$g_4$&Order\\
\midrule\endhead
\bottomrule\endfoot
3&\texttt{19nh\_001785287}&$(3,2)$&1&1&Open\\
4&\texttt{19nh\_000054314}&$(2,3)$&1&1&Open\\
4&\texttt{19nh\_000107587}&$(2,3)$&1&1&Open\\
4&\texttt{19nh\_055867647}&$(3,2)$&1&1&Open\\
4&\texttt{19nh\_150081216}&$(3,2)$&1&1&Open\\
5&\texttt{17nh\_0630889}&$(3,2)$&1&1&Open\\
5&\texttt{19nh\_144186248}&$(3,2)$&1&1&Open\\
6&\texttt{19nh\_144186247}&$(3,2)$&1&1&Open\\
\end{longtable}}

The marked matrix computations also refine a different row,
\texttt{18nh\_00251375}, with primary group
$(\mathbb Z/16)^2\oplus(\mathbb Z/2)^4$ in the third cover.
Of 37 invariant abstract annihilators of order 64, precisely three
are isotropic, and two of those have a previously certified
whole-tower obstruction. The remaining subgroup has all 13 of
its deck-and-unit orbit representatives giving norms. This
non-detection is checked in both presentations: transport of all
4096 marked characters agrees and identifies the same subgroup.
It does not prove the existence of any disk. The marked pairing
and norm replays, including the tested negative and inapplicable
cases, were recorded in the historical archive \path{replay/DG_Marked_Linking_Continuation.zip} (not available in its original byte representation).
A byte-identical copy of that historical archive was not located in
the later inventory. For this particular row, the original marked
input records were recovered. The two pairing matrices and
4096-character transport were reproduced exactly, and a fresh
Fox determinant replay with a different deleted column checked
all 26 surviving orbit norms from both presentations and all six
stored persistent obstruction receipts. These inputs and results
are available in \path{DG_Marked_251375_Restored_Replay.zip}\hyperlink{dg-replay-A1513}{\textsuperscript{\scriptsize\sffamily A1513}};
this replacement is not an assertion that the entire historical
archive has been recovered.

\paragraph{A quadratic-extension persistence criterion.}
The following provides an alternative to the split-prime residue
criterion used above.
\begin{lemma}\label{lem:quadratic-layer-persistence}
Let $E/K$ be an abelian pro-$2$ Galois extension and let
$f\in K[t]$ be irreducible. It stays irreducible over $E$ if and only
if it stays irreducible over every quadratic intermediate extension
of $E/K$.
\end{lemma}
\begin{proof}
If $f$ becomes reducible, it does so in a finite layer $E_0/K$.
Let $L/K$ be its splitting field, $G=\operatorname{Gal}(L/K)$,
and $H=\operatorname{Gal}(L/(L\cap E_0))$. The $H$-orbits on the roots
describe the irreducible factors over $E_0$; the quotient $G/H$
is an abelian $2$-group acting transitively on those orbits.
If there is more than one orbit, the stabilizer of an orbit
is proper. An index-two subgroup of $G/H$ containing it has
intransitive inverse image in $G$. Its fixed field is quadratic
over $K$ and is contained in $E_0$, and $f$ is reducible there.
The converse follows from extension of scalars.
\end{proof}
For the cyclotomic tower $\bigcup_j\mathbb Q(\zeta_{2^j})$ over
$\mathbb Q$, the three quadratic tests use
$\mathbb Q(i)$, $\mathbb Q(\sqrt{2})$, and
$\mathbb Q(\sqrt{-2})$. Over $\mathbb Q(\zeta_8)$ only the quadratic
layer $\mathbb Q(\zeta_{16})$ need be tested. If a factor splits,
one may instead test an individual odd-multiplicity factor fixed
by conjugate reciprocation in the higher field. Different original
irreducible factors cannot acquire a common factor after base
extension, by their B\'ezout identity.

For example, the factor
\[
 t^4+\frac{1683}{500}t^3+\frac{7677}{1600}t^2+
 \frac{1683}{500}t+1
\]
from a ninth-cover sign character of \texttt{18nh\_13798702}
splits into conjugate quadratics over $\mathbb Q(i)$, with one
quadratic
\[
 t^2+\left(\frac{1683}{1000}-\frac{153}{500}i\right)t+
 \frac{117-44i}{125}.
\]
This factor is fixed by normalized conjugate reciprocation and
is irreducible over $\mathbb Q(\zeta_8)$ (equivalently, its displayed
quadratic factorization test has no linear factors in this field).
The unique quadratic layer over $\mathbb Q(i)$ in the tower is
$\mathbb Q(\zeta_8)$, so Lemma~\ref{lem:quadratic-layer-persistence}
certifies persistence. The other actual isotropic character line
in this row remains, however, and no nonsliceness conclusion
is drawn.

\paragraph{Higher-cover and signed-signature non-detections.}
In a separate ninth-cover run on 25 still-open rows (including the
topological-only row \texttt{17ns\_29}), 15 have a norm-compatible
abstract subgroup. In the other ten, all the sign lines give
finite-level nonnorms; the whole-tower test, augmented by
Lemma~\ref{lem:quadratic-layer-persistence} and the marked linking
pairing, leaves at least one isotropic line in each row.
The twenty additional third-cover upper-knot tests likewise
leave an abstract norm-compatible subgroup. The bounded
signed surgery-link diagnostics at odd character orders three
and five do not yield an absolute defect exceeding the
nullity plus one. Those diagnostics are not a complete
Casson--Gordon computation for all characters.

\paragraph{Capped fission routes and shorter representatives.}
A fission sequence which caps every component except one certifies
a ribbon concordance from the surviving knot to the original
upper knot, not a ribbon disk. We distinguish this from both a disk
and a new knot identification. For the upper knot corresponding
to \texttt{19nh\_083547570}, three exact two-fission movies each
cap two split unknot components and leave a 27-crossing diagram
of a knot with Alexander polynomial $(t^2-t+1)^4$.
The lower knot in the original ribbon concordance has Alexander
polynomial $(t^2-t+1)^2$. Replaying the marked split birth and
fusion and both fissions verifies the resulting concordances.
A peripheral-preserving combinatorial isomorphism of the exterior
triangulations, however, identifies the 27-crossing diagram
with the previously known 29-crossing upper, not a new knot.
The shorter diagram was tested independently: the third-cover
$2$-primary group is $(\mathbb Z/4)^4$, with a marked isotropic
norm-compatible annihilator; the second- and fourth-cover
$3$-primary groups have type $(\mathbb Z/9)^2$ and a compatible
order-nine annihilator. The bounded four-fission searches
on the shorter diagrams found no ribbon disk. Neither that
failure nor the polynomial difference settles sliceness.

\paragraph{Primary sectors with exponents two and one.}
For the higher odd-primary tests, a useful reduction avoids a large
integral Smith transformation. Let $A$ be the finite character group
at a prime $q$ in a cyclic cover of degree $m$, with $(m,q)=1$.
The action of the deck transformation $J$ satisfies $J^m=1$.
Suppose the characteristic polynomial of $J$ on $A[q]$ is square-free,
and write the distinct irreducible factors as $f_i$ over $\mathbb F_q$.
Over $\mathbb Z_q$, Hensel lifting of $x^m-1$ gives a product of
unramified discrete valuation rings $\mathcal O_i$. Its mutually
orthogonal idempotents split $A$ into modules $A_i$. The
$q$-torsion in each $A_i$ is a single simple module, of dimension
$d_i=\deg f_i$. By the structure theorem over the discrete valuation
ring this implies $A_i\simeq\mathcal O_i/(q^{e_i})$ for a unique
positive integer $e_i$. Every $J$-invariant subgroup is an
$\mathbb Z_q[J]$-submodule and hence splits by the same idempotents.
Its part in $A_i$ is the unique ideal of order $q^{d_i b_i}$,
where $0\leq b_i\leq e_i$. Therefore the possible invariant
annihilators of square-root order are among the tuples satisfying
$\sum_i d_i b_i=\tfrac12\sum_i d_i e_i$. This list is an
overestimate unless the marked linking pairing is also imposed.
A nonnorm character rules out every tuple whose subgroup
contains it; a finite-field non-detection does not certify the norm.

In the sixteen-fold cover of \texttt{19nh\_000000055}, both
the $3$- and $7$-primary character groups have type
$(\mathbb Z/q^2)^4$. In each case the two distinct quadratic
deck factors have $e_1=e_2=2$, yielding three possible
invariant groups with $(b_1,b_2)=(0,2),(1,1),(2,0)$.
The actual marked order-$q$ and order-$q^2$ representatives were
tested, grouped by deck transformations and multiplication by
units. None of these groups was excluded in the bounded
finite-field tests. The sixteen-fold $3$-primary groups of
\texttt{18nh\_00068958} and \texttt{18nh\_00251375} have
three distinct quadratic factors of exponents $2,1,1$.
There are four tuples of the required order; their order-three
character tests did not exclude any tuple. These tests neither
establish the existence of slice disks nor settle the remaining
higher-order character problems.

\paragraph{Higher nilpotent tests for a fission prefix.}
Pairwise linking numbers, the signature and the maximal Alexander
nullity and norm tests are useful first screens in the
Dunfield--Gong search~\cite[\S2.3]{DG}. We used the following
additional necessary test for the intermediate link itself.
\begin{lemma}\label{lem:milnor-fission-prefix}
If an oriented $c$-component link $L$ can be completed by
oriented fissions and unlink caps to a ribbon disk movie, then
the preferred longitudes of $L$ have trivial Magnus expansion
in every finite-degree nilpotent quotient of the free group
on its selected based meridians.
\end{lemma}
\begin{proof}
The remaining planar fissions and caps give disjoint ribbon disks,
one for each component of $L$. Their exterior $W$ has
$H_1(W;\mathbb Z)=\mathbb Z^c$, generated by these meridians,
and $H_2(W;\mathbb Z)=0$ by Alexander duality. The free-group map
to $\pi_1(W)$ therefore induces a first integral homology
isomorphism and a second homology epimorphism, and Stallings's
theorem~\cite{StallingsCentral} identifies every lower central
quotient. A preferred longitude is null homotopic in the disk
exterior, by the zero-framed push-off of the corresponding disk.
Its image under the induced free-group identification and the
truncated Magnus expansion is consequently trivial.
\end{proof}
To implement this test in degree $d$, attach $1+X_i$ to the
selected based meridian of component $i$ in
$\mathbb Z\langle\!\langle X_1,\ldots,X_c\rangle\!\rangle/
(\text{terms of degree}>d)$. Initially use this value on all arcs
of component $i$. On each subsequent pass traverse each component
from the selected base arc. At an undercrossing replace the
incoming meridian $u$ by $v^\epsilon u v^{-\epsilon}$,
using the over-arc value $v$ from the preceding pass and the
signed Wirtinger relation on the native diagram. A change of a
conjugator in degree at least $r$ changes its conjugation of a
meridian only in degree at least $r+1$. Thus, conditional on
the genuine representation of Lemma~\ref{lem:milnor-fission-prefix},
$d+1$ passes recover its required truncated values.
Multiplying the crossing conjugators in reverse traversal order
and removing their self-meridional exponent gives the based
preferred longitude up to the common inversion convention.
A nonzero positive-degree coefficient contradicts the lemma.
This proof does not assume the existence of the free nilpotent
representation on an arbitrary input link.

We applied exact classical signature and Alexander tests to 1,947
marked first-fission records. The classical signature screen
rejects 748, the rank screen 135, and the multivariable norm
screen three; the 1,061 other records form the fixed comparison
set. Ten additional source records were open because their
recorded source marks did not replay. Among that comparison set
the degree-four and degree-six Magnus tests give 1,059
non-detections, with two source-marking failures left open.
The degree-eight test rejects 151 routes, leaves 908
non-detections, and retains the two open marks. All 151 rejection witnesses were independently recovered with exact arbitrary-precision arithmetic.
The same 908 surviving records were tested through degree ten, with no further rejection. For instance,
the retained first-fission record for
\texttt{19nh\_000130563} indexed \path{retained0019} has first
nonzero terms in degree eight, one coefficient being $-2$ on
$X_1^4 X_2 X_1 X_2^2$ in its first longitude. These are route
exclusions, not 151 knot nonsliceness results. Two belong to
a lower knot whose nonsliceness was already established by
Theorem~\ref{thm:marked-linking-eight}. The 110 explicit
two-component ribbon-link controls passed both the degree-four
and degree-eight tests. The fast implementation uses checked
integer arithmetic and an independently written arbitrary-precision
implementation for replay. The remaining prefix records and
all coefficient witnesses are included in the supplement.

For a separate check of 1,135 recorded deeper three- or
four-component routes that had survived the selected higher-degree
longitude tests, we evaluated the coloured signatures at all
order-three tuples up to simultaneous conjugation. For the eleven
disconnected projections we used split-union additivity, with
the nullity correction of one per extra split summand. All
5,680 character evaluations were non-detections. At order five
we tested a fixed bounded sample of mixed character tuples in
each connected projection and all such tuples up to conjugation
in the disconnected projections (18,405 evaluations in total).
Five records gave signature $-2$ and nullity two on
three-component links: four in the fixed prefix
\path{retained1069_18nh_13798702} (records 18, 29, 30 and 31) and
one in \path{retained1472_18nh_00341340} (record 20).
Both the actual source diagrams and the signature witnesses were
independently replayed using exact rational-pair arithmetic in
$\mathbb Q(\sqrt5)$. The other 1,130 records were non-detections
at the tested characters. These are five deeper-route exclusions,
not five knot classifications. The finite order-five sample is
not an assertion that the signatures vanish at every angle.
The data are in \path{deep_colored_q3_r29_results.jsonl}\hyperlink{dg-replay-L046}{\textsuperscript{\scriptsize\sffamily L046}},
\path{deep_colored_split_r29_results.jsonl}\hyperlink{dg-replay-L047}{\textsuperscript{\scriptsize\sffamily L047}},
\path{deep_colored_q5_r29_results.jsonl}\hyperlink{dg-replay-L048}{\textsuperscript{\scriptsize\sffamily L048}},
\path{deep_colored_q5_resume_r30_results.jsonl}\hyperlink{dg-replay-L049}{\textsuperscript{\scriptsize\sffamily L049}},
\path{deep_colored_split_q5_r30_results.jsonl}\hyperlink{dg-replay-L050}{\textsuperscript{\scriptsize\sffamily L050}},
\path{deep_colored_split_q5_extra_r30_results.jsonl}\hyperlink{dg-replay-L051}{\textsuperscript{\scriptsize\sffamily L051}} and the two
independent \path{deep_colored_audit_r29_results.jsonl}\hyperlink{dg-replay-L052}{\textsuperscript{\scriptsize\sffamily L052}} and
\path{deep_colored_audit_r30_results.jsonl}\hyperlink{dg-replay-L053}{\textsuperscript{\scriptsize\sffamily L053}} ledgers.

The 1,119 connected-projection survivors were then tested at a
separate bounded sample of order-seven angle tuples; all
27,765 evaluations were non-detections
(\path{deep_colored_q7_r31_results.jsonl}\hyperlink{dg-replay-L054}{\textsuperscript{\scriptsize\sffamily L054}}). This does not
exhaust the seven-primary angle space.

\paragraph{Covering links of the remaining first-fission records.}
Each of the 908 surviving two-component first-fission records has
one component certified to be an unknot by diagram simplification.
If the link were strongly slice, branch over the unknot's
locally flat slice disk with degree $2$ or $4$. The branched
cover is a mod-two homology ball, and the other disk has
disjoint lifts because the covering is unbranched over that disk.
Its boundary is the corresponding lifted link in $S^3$.
Consequently the pairwise linking numbers of these lifted
components must vanish (they bound disjoint disks in a rational
homology ball). We computed the marked matrix of the lifts by
Reidemeister--Schreier rewriting with the branch meridian filled,
and all 1,816 degree-two and degree-four matrices have zero
off-diagonal entries. The Whitehead link and Borromean rings
provide negative controls and thirty replay-certified ribbon
links provide positive controls. The exact input and output
peripheral records are in \path{covering_link_RS_first24_r31_results.jsonl}\hyperlink{dg-replay-L055}{\textsuperscript{\scriptsize\sffamily L055}}.
No route exclusion follows from these 1,816 non-detections.

For the same 908 records we also computed the full
equivariant linking matrix before specialising to a finite
cover. After selecting an unknot component, the ambient
infinite cyclic cover is $D^2\times\mathbb R$. The remaining
components, having zero linking with the unknot, lift to
compact closed curves; the first homology of their exterior
is a free Laurent module on the lifted meridians.
The abelianized infinite cyclic Schreier relations with the
branch meridian as a spanning-tree generator give Laurent
rows. We normalize the meridian evaluation matrix over
$\mathbb Q(t)$, evaluate the lifted longitudes, and verify
that every resulting coefficient is an integer Laurent
polynomial, with transposition corresponding to
$t\mapsto t^{-1}$. Reduction modulo $t^m-1$ gives the
periodized finite-cover longitude coordinates; in both deck
conventions we compare with the independently computed
degree-two and degree-four matrices. For a strongly slice
link every prime-power branched cover has zero off-diagonal
linking. Any nonzero Laurent coefficient other than a
constant self-meridional coefficient would give a nonzero
off-diagonal linking number at a sufficiently large
power-of-two degree, larger than twice the exponent range.
All 908 full Laurent matrices in the first-fission
comparison set are identically zero. The calculation also
gives nondetections on the 151 comparison records previously
excluded by the higher Magnus coefficient test; thus the two
obstructions need not detect the same failure.
See \path{equivariant_cover_linking_r32.py}\hyperlink{dg-replay-L056}{\textsuperscript{\scriptsize\sffamily L056}},
\path{equivariant_cover_first_r32_results.jsonl}\hyperlink{dg-replay-L057}{\textsuperscript{\scriptsize\sffamily L057}}, and
\path{equivariant_cover_calibration_r32_results.jsonl}\hyperlink{dg-replay-L058}{\textsuperscript{\scriptsize\sffamily L058}}.

We also use the rational version of the preferred longitude
test on these covering links. If a link bounds disjoint disks
in a rational homology ball, the disk exterior has rational
first homology generated freely by the disk meridians and
zero rational second homology. Rational Stallings%
~\cite[Theorem~7.3]{StallingsCentral} identifies the rational
nilpotent completion with that of the free meridian group.
Thus the marked meridians can be sent to $1+X_i$ in the
truncated rational Magnus units and the preferred longitudes
must have image one. Unlike direct Wirtinger iteration, this
also works with a marked Schreier presentation of the covering
link. In each truncated degree the coefficients of that degree
in relator and meridian equations enter linearly with the
same integer exponent-sum matrix. If the matrix has full
column rank modulo a prime $\ell$, choose an invertible
minor over $\mathbb Z_{(\ell)}$. By induction on degree,
the unique rational coefficients of any hypothesized
representation belong to $\mathbb Z_{(\ell)}$ and reduce to
the coefficients obtained by the finite-field equations.
An inconsistent reduced equation or a nonzero reduced
longitude coefficient therefore contradicts that hypothesis.
For each marked lifted peripheral pair we subtract the
self-meridional exponent from the transported longitude;
the lifted linking matrix checks that these are preferred
longitudes. The small contiguous-subword quotient above
makes this test inexpensive even at targeted higher degrees.
Twelve replay-certified positive covering-link controls
pass the checks, while the ordinary Whitehead and Borromean
group presentations give longitude/relator witnesses.
In a pilot of 125 first-fission records no obstruction
was found in the tested degree-two covering links at the
selected word coefficients modulo three and five
(\path{covering_link_magnus_r31_results.jsonl}\hyperlink{dg-replay-L059}{\textsuperscript{\scriptsize\sffamily L059}} and
\path{covering_link_magnus_controls_r31_results.jsonl}\hyperlink{dg-replay-L060}{\textsuperscript{\scriptsize\sffamily L060}}).
This is a bounded test of each recorded route.

\paragraph{An odd-complexity Alexander obstruction for a covering knot.}
The covering-link method and the stronger algebraic sliceness
obstruction are classical: see Cha--Livingston--Ruberman,
Theorem~3~\cite{ChaLivingstonRubermanBing}, and Cha--Kim~\cite{ChaKim546}.
For the Alexander-order condition used here, we give the following
direct argument. A knot in $S^3$ that bounds a locally flat disk in a
$\mathbb Z_2$-homology ball has rational concordance complexity
$c$ odd: the free part of the first integral homology of its
disk exterior is $\mathbb Z$, its two-primary torsion vanishes,
and the meridian generates its mod-two first homology.
The proof of Cha's Theorem~2.23%
~\cite{ChaRationalConcordance} makes $i_c A$ metabolic, where
$A$ is an ordinary Seifert matrix of the knot; the reparametrization
formula gives Alexander order $\Delta(t^c)$ up to a unit.
In particular $\Delta(t^c)$ is a norm over $\mathbb Q$.

For completeness, if a polynomial over $\mathbb Q$ has a
reciprocal irreducible factor $f$ of odd multiplicity, that
obstruction persists under every odd power substitution.
Let $\alpha$ be a root of $f$, and put
$E=\mathbb Q(\alpha)$, with involution sending $\alpha$ to
$\alpha^{-1}$. On the monic irreducible factors of
$x^c-\alpha$ over $E$, conjugation of coefficients followed
by reciprocal reversal (and monic normalization) is an
involution, since it preserves the polynomial up to a unit.
The total degree $c$ is odd, so at least one irreducible factor
is fixed. For a root $\beta$ of such a factor, the
involution of $E$ extends to $E(\beta)$ by
$\beta\mapsto\beta^{-1}$; this follows from the defining
irreducible polynomial. Therefore the minimal polynomial of
$\beta$ over $\mathbb Q$ is reciprocal. In characteristic zero,
$\beta$ has the same multiplicity in $\Delta(t^c)$ as
$\alpha$ has in $\Delta(t)$, because $c\beta^{c-1}\ne0$.
Its reciprocal factor has odd multiplicity, a contradiction
to the norm condition. This establishes the ordinary
Alexander norm as a necessary condition for sliceness in a
$\mathbb Z_2$-homology ball; no claim of the same condition
for an unrestricted rational ball is made.

We applied this test to actual individual covering knots.
In the branched cover over the unknotted component of a
strongly slice link, fill the meridians of all the other
lifted components except the selected one. Its marked
exterior is the exterior of a knot in $S^3$ which would bound a
disk in a mod-two homology ball. The Schreier words give
an exact Fox matrix over $\mathbb Q[t^{\pm1}]$: the chosen
meridian is appended as a height-one generator, its column
deleted, and the Laurent determinantal divisor evaluated
by Euclidean row and column operations. The mod-two
calculation on all 1,816 covering knots of the first-fission
records gave no detection, as did the rational factor test
on the 907 completed first-fission records.

In contrast, among 299 completed deeper route records
(previously not excluded by the tested longitude and
signature conditions), 80 give an individual covering knot
with a nonnorm Alexander order: 75 have
$t^2-3t+1$, and five have
$(t^2-3t+1)(t^2-t+1)$. All 80 witnesses occur in degree
two. We independently constructed the triangulated branched
cover, pushed forward its meridian and longitude classes,
and filled all the other meridians. For both deck-related lifts
in each of the 80 records, an independent square Fox determinant
agrees with the Schreier order. In 140 of the 150
$t^2-3t+1$ lift checks, a marked canonical isomorphism also
identifies the knot exterior with that of the figure-eight
knot. Its known unrestricted rational sliceness (see Cha~\cite[\S4.3.1]{ChaRationalConcordance},
preceding Theorem~4.16) does not contradict this obstruction,
because the relevant disk complexity must be odd. These are 80 excluded construction
routes (in eleven lower-knot identifier groups, five of the
records belonging to lower knots already excluded independently),
not any additional proof of nonsliceness of an original knot.
The source and covering certificates are in
\path{cover_lift_alex_mod2_first_r32b_results.jsonl}\hyperlink{dg-replay-L061}{\textsuperscript{\scriptsize\sffamily L061}},
\path{cover_lift_alex_Q_first_r32_results.jsonl}\hyperlink{dg-replay-L062}{\textsuperscript{\scriptsize\sffamily L062}},
\path{cover_lift_alex_Q_deep_r32_results.jsonl}\hyperlink{dg-replay-L063}{\textsuperscript{\scriptsize\sffamily L063}}, and
\path{cover_lift_alex_direct_audit_r32_results.jsonl}\hyperlink{dg-replay-L064}{\textsuperscript{\scriptsize\sffamily L064}}.

\paragraph{Completion of the deeper covering-knot census.}
The two further batches gave 72 and 41 additional nonnorm
route records, each checked on both deck-related covering knots
by the independent marked triangulation and Fox calculation.
Counting the original 80, the completed portion has 1,127 distinct
source-and-line records: 193 excluded and 934 not detected.
Of the excluded records, 170 have $t^2-3t+1$, seventeen have
$(t^2-3t+1)(t^2-t+1)$, two have $t^2-\frac32t+1$,
and four have higher-degree orders, given in the factor certificates.
One further record, omitted from the earlier run, was completed without
detection. The last two incomplete records were resolved using an
unsimplified marked group presentation; one was not detected and
the other had order $(t^2-3t+1)(t^2-t+1)$, confirmed by the
independent marked triangulation on both lifts. Thus all 1,130 records
were completed: 194 excluded and 936 not detected. In particular, the counts refer to
construction records rather than distinct knots or necessarily
distinct links. The 19 additional nonnorm witnesses produced in
a fresh deeper beam search were likewise checked independently
on both lifts; they were not included in the 193.
An independent marked filling resolved the outstanding first-fission
Alexander computation, with no new obstruction. The exact file
references for these later batches are
\path{cover_lift_alex_Q_deep_resume_r32_results.jsonl}\hyperlink{dg-replay-L065}{\textsuperscript{\scriptsize\sffamily L065}},
\path{cover_lift_alex_direct_audit_resume_r32_results.jsonl}\hyperlink{dg-replay-L066}{\textsuperscript{\scriptsize\sffamily L066}},
\path{cover_lift_alex_Q_finish_r33_results.jsonl}\hyperlink{dg-replay-L067}{\textsuperscript{\scriptsize\sffamily L067}},
\path{cover_lift_alex_direct_audit_finish_r33_results.jsonl}\hyperlink{dg-replay-L068}{\textsuperscript{\scriptsize\sffamily L068}},
\path{cover_lift_alex_direct_audit_beam_r33_results.jsonl}\hyperlink{dg-replay-L069}{\textsuperscript{\scriptsize\sffamily L069}}, and
\path{cover_lift_alex_missing_r32_results.jsonl}\hyperlink{dg-replay-L070}{\textsuperscript{\scriptsize\sffamily L070}},
\path{cover_RS_partial_r34_results.jsonl}\hyperlink{dg-replay-L071}{\textsuperscript{\scriptsize\sffamily L071}}, and
\path{cover_lift_alex_direct_audit_partial_r35_results.jsonl}\hyperlink{dg-replay-L072}{\textsuperscript{\scriptsize\sffamily L072}}.

\paragraph{An exact Bockstein test on a further branched cover.}
For a covering knot as above, its double branched cover
would itself bound a mod-two homology ball, so its nonsingular
torsion linking form would be metabolic. We use the cup
product with the integral Bockstein
$H^1(Y;\mathbb F_p)\longrightarrow H^2(Y;\mathbb Z)[p]$
for odd $p$, evaluated on the fundamental class after reduction
modulo $p$. Under Poincar\'e duality this is the order-$p$
linking pairing, scaled by $p$.
If the $p$-primary exponent is at most $p^2$, its radical
consists precisely of the order-$p$ subgroup of the exponent-two
Jordan summands. Indeed the odd-primary linking form
orthogonally decomposes into elementary forms of orders $p$
and $p^2$; the latter have zero pairing on their order-$p$
subgroup. Isotropic reduction by $pH$ gives the elementary
form on the exponent-one summand. If $L=L^\perp$ is a
metabolizer and $I=pH$ is isotropic, then
$(L\cap I^\perp+I)/I$ is a metabolizer of $I^\perp/I$,
as follows by orthogonality and the order formula. Thus the
nonsingular quotient of the Bockstein form must have even
dimension $2r$ and $(-1)^r$ times its determinant must be a
nonzero square modulo $p$. This test does not impose a split
metabolizer on an arbitrary finite linking form.
The marked cover is filled along the lifted meridian; a
spanning tree fixes a gauge for the edge $1$-cocycles.
The cup product is computed on the flags of the barycentric
subdivision: send a face barycenter to the first vertex of
that globally labeled face and use the resulting edge
values in the Alexander--Whitney formula. The cochain
lift's coboundary divided by $p$ represents the integral
Bockstein, so the computation uses exact finite-field and
integer operations, not floating-point linking values.
The 300 first-fission records tested at elementary odd
primes gave no detection (47 rank-two forms at $p=3$);
the subsequent 200 deeper records were tested at primary
exponents at most $p^2$, likewise without detection.
These bounded negative tests and lens-space and known-knot
controls are archived in
\path{cup_bockstein_r33.py}\hyperlink{dg-replay-L073}{\textsuperscript{\scriptsize\sffamily L073}},
\path{cup_witt_r34.py}\hyperlink{dg-replay-L074}{\textsuperscript{\scriptsize\sffamily L074}},
\path{cover_knot_bockstein_first_r33_results.jsonl}\hyperlink{dg-replay-L075}{\textsuperscript{\scriptsize\sffamily L075}} and
\path{cover_knot_bockstein_deep_r34_results.jsonl}\hyperlink{dg-replay-L076}{\textsuperscript{\scriptsize\sffamily L076}}.
In a separate 150-record identification pilot, five marked
covering knots were identified with \texttt{K14n23583},
with ordinary signature zero; no further signature obstruction
was certified.

\paragraph{Iterated covering and fusion checks.}
Among 400 deeper records selected for a further two-sheeted
covering-link test, we certified 903 unknotted branch-lift
choices by solid-torus recognition of the actual marked
exterior. We computed 3,559 individual Alexander orders
in the next cover, with no additional nonnorm detection
or nonzero pairwise linking. The size-limited recognition
left 146 choices open, three recognized exteriors were not
solid tori, and three record-level computations timed out.
This is bounded non-detection, not certification of the
intermediate links as slice.
The covering-link principle of
Cha--Livingston--Ruberman~\cite{ChaLivingstonRubermanBing}
also gives algebraic sliceness of the covering knots.
A metabolic Seifert form gives a metabolic linking form
in a finite prime-power branched cover: in the standard
block surgery intersection form from the pushed-in
Seifert surface, the repeated Seifert metabolizer is an
isotropic direct summand of half the rank. The resulting
finite discriminant linking form is metabolic.
A further 200 degree-three cover records were therefore
tested with the odd-primary Bockstein procedure; ten
eligible odd-primary forms were encountered, with no
detection (the other torsion was at two).
Separately, if a link is strongly slice, any coherent
fusion band between two components of a sublink yields a
slice knot, by joining their disjoint disks with the band.
On 100 surviving deeper records, 14,030 actual fusion
bands were tested; 12,207 record-local distinct resulting
diagrams were examined with ordinary signature and
Alexander-norm conditions, without a new obstruction.
The corresponding files are
\path{nested_cover_deep_r34_results.jsonl}\hyperlink{dg-replay-L077}{\textsuperscript{\scriptsize\sffamily L077}},
\path{nested_cover_extend_r34_results.jsonl}\hyperlink{dg-replay-L078}{\textsuperscript{\scriptsize\sffamily L078}},
\path{cover_knot_odd_witt3_first_r34_results.jsonl}\hyperlink{dg-replay-L079}{\textsuperscript{\scriptsize\sffamily L079}}, and
\path{link_fusion_deep_r34_results.jsonl}\hyperlink{dg-replay-L080}{\textsuperscript{\scriptsize\sffamily L080}}.

\paragraph{Primitive-character compression for the surgery calculation.}
A second exact implementation uses the cyclotomic field
$F=\mathbb Q(\zeta_q)$ directly, rather than forming the
entire rational $q$-sheeted chain matrix. For a nontrivial
primitive character, the cellular cochains of the cyclic
cover split into character eigenspaces after extension of
scalars. The Fox rows in this eigenspace are obtained by
evaluating each lifted edge coefficient at $\zeta_q$.
The appended generator of character value $1\bmod q$
gives a gauge: its cochain coordinate can be set to zero
by a unique coboundary. Let $N$ denote a basis of the
resulting twisted cochain kernel for the partially filled
exterior, with the nonzero-character surgery slopes
included as relations. Let $A$ and $B$ be the values of
the remaining lifted meridians and longitudes on $N$,
respectively. The character handle-cycle space is represented
by columns $C$ spanning
\[
 C\in\ker((B\ker A)^*),
 \qquad A^*X=B^*C ,
\]
where $*$ is conjugate transpose. These formulas are the
character restrictions of the rational kernel and solve
equations above: opposite eigenspaces pair under the
rational bilinear form, and identifying one with the
complex conjugate of the other gives the Hermitian form.
Up to the common positive normalization from summing over
the sheets, the form on cycles is
\[
 X^*C+C^*\operatorname{diag}(f_i)C .
\]
The kernel condition makes the indicated solve consistent;
a change of solution pairs trivially with $C$.
The final twisted nullity is the dimension of the cochain
kernel with every filling relation included and the same
gauge imposed. Exact elimination in $\mathbb Q[t]/(\Phi_q)$
and real sign isolation on Hermitian pivots give these quantities.
The ordinary relative signature is obtained directly
from the original surgery matrix: if the filled block
is $B_0$ and the off-diagonal block $D_0$, restrict to
cycles $C_0\in\ker((\ker B_0)^TD_0)$ and solve
$B_0X_0=D_0C_0$. Their form is
$C_0^TG_{JJ}C_0-(D_0C_0)^TX_0$.
Both character and ordinary formulas agree with the
independent rational-cover calculation in the twelve
available control rows. The direct oriented-PD Wirtinger
character rank for the nonzero sublink also agrees with
the group-based calculation on 28 control cases.
See \path{axis_character_field_r35.py}\hyperlink{dg-replay-L081}{\textsuperscript{\scriptsize\sffamily L081}},
\path{axis_character_field_controls_r35_results.jsonl}\hyperlink{dg-replay-L082}{\textsuperscript{\scriptsize\sffamily L082}},
\path{axis_ordinary_relative_r35.py}\hyperlink{dg-replay-L083}{\textsuperscript{\scriptsize\sffamily L083}},
\path{colored_pd_nullity_r35.py}\hyperlink{dg-replay-L084}{\textsuperscript{\scriptsize\sffamily L084}} and
\path{colored_pd_nullity_controls_r35.log}\hyperlink{dg-replay-L085}{\textsuperscript{\scriptsize\sffamily L085}}.

For the larger surgery diagrams the marked group is also
constructed directly from the oriented PD, without simplifying
a triangulation presentation. At each crossing of sign
$\epsilon$ the incoming and outgoing under-meridians satisfy
$u_{\rm out}=v^{-\epsilon}u_{\rm in}v^\epsilon$.
Following a component from an incoming under-meridian,
the product of $v^\epsilon$ in traversal order gives the
blackboard parallel word; multiplying by the inverse self-writhe
power of the chosen meridian gives its preferred longitude.
We retain the ordered undercrossing traversal and check the
entire abelianized longitude matrix against the marked link
matrix. This direct group and character-field implementation
reproduces the prior relative signature and final nullity on
all twelve control records. Sparse elimination uses incidence
lists and a minimum-row-size heap, retaining exact field
operations.
See \path{axis_raw_pd_peripheral_r35.py}\hyperlink{dg-replay-L086}{\textsuperscript{\scriptsize\sffamily L086}} and
\path{axis_raw_PD_character_controls_heap_r35_results.jsonl}\hyperlink{dg-replay-L087}{\textsuperscript{\scriptsize\sffamily L087}}.

\paragraph{Short exact replays of long longitude witnesses.}
Fix a word $w=X_{i_1}\cdots X_{i_d}$. In the free
noncommutative power-series ring truncated above degree $d$,
the span of all monomials that are not contiguous subwords of
$w$ is a two-sided monomial ideal: if a word is not such a
subword, adjoining letters on either side cannot give a
subword of $w$. The quotient therefore retains the coefficient
of $w$ under multiplication and inversion of elements with
constant term one. It has a basis of at most
$1+d(d+1)/2$ monomials. For a particular nonzero-coefficient
witness the entire Wirtinger iteration can thus be repeated
over this small integral quotient, independently of the
full Magnus expansion. The resulting integer coefficient
is an exact replay of that witness; a zero value at one word
never confirms the vanishing of the full expansion.

\paragraph{A variant for a single surviving knot.}
There is a different valid use of the longitude test: a
fission-only search for a marked ribbon concordance to a knot
which is not assumed slice. Suppose the suffix from a $c$-component
intermediate link has one surviving knot $J$ and caps all other
terminal components. The suffix surface is a disjoint forest of
planar pieces. Capping its fully capped trees except for one disk
in each such tree yields annuli. If the punctured caps occur at
earlier levels, disjoint paths in the complement of the surfaces
can carry their small boundary circles to disjoint balls at the
terminal level. This gives disjoint concordance annuli to the split
union of $J$ and $c-1$ unknots. The exterior of that annular
concordance is an integral homology cobordism, by relative
Alexander duality. Its meridians induce the same lower central
quotients by Stallings's theorem. For the split terminal the
group is a free product of the knot group and free cyclic
groups. The abelianization of the knot group induces its
nilpotent quotients, again by Stallings (the knot exterior has
second homology zero), so the terminal preferred longitudes
vanish in those quotients. Consequently the exact longitude
test of Lemma~\ref{lem:milnor-fission-prefix} is necessary in this
one-survivor search as well.

For the Alexander test, let $U$ be the starting knot and
$\Delta^{*}_L$ the torsion order of the multivariable Alexander
module of the intermediate link. Kawauchi's concordance theorem%
~\cite[Theorems A and B]{KawauchiCobordant1978}
gives nullity $c-1$ and identifies its norm class with that
of $\Delta_J(t_i)$, for the component $i$ whose tree contains
$J$. Fox--Milnor applied to the full concordance from $U$ to $J$
then implies that
\[
                   \Delta^{*}_L\Delta_U(t_i)
\]
must be a Laurent norm up to a unit, for at least one feasible
$i$. This follows by parity of reciprocal factors in the UFD,
including integer content. The unmodified strong-slice test is
not necessary for an arbitrary starting knot; the product
test reduces to it in the present algebraically slice cohort.
For example, a split trefoil and unknot fails the unmodified
norm test but passes the product test on the trefoil variable
when $U$ is the trefoil. The one-survivor fission budget also
permits one additional nonunit component. Neither test justifies
pruning movies allowing later mergers or several nontrivial
survivors. The independence of higher longitude information
from even the full Alexander module has classical precedents,
including the constructions discussed by Garoufalidis%
~\cite{GaroufalidisMilnor}; our use is as a search screen.

\paragraph{Two marked double-cover surgery descriptions.}
A bounded search by drilling dual curves in filled cyclic-cover
triangulations gives the following presentations, up to orientation:
\[
\Sigma_2(\texttt{18nh\_00068958})\cong S^3_{25/3}(J_1),
\qquad
\Sigma_2(\texttt{17nh\_0000497})\cong S^3_{-1}(J_2),
\]
where $J_1$ is the alternating surgery diagram of $10_8$ with
signature $-4$, and $J_2$ is the diagram of $14n8273$.

The sign of an overall orientation reversal is immaterial in the
vanishing statements below. For clarity, we checked the branched-cover
mark rather than only the homology group: the combinatorial
degree-two covering map sends the lifted meridian to twice the
original meridian and to zero longitude, in the integral homology
of the cusp. The calculation is made in the cusp dual cellulation,
using its edge vectors and face boundaries. The independent
permutation-cover construction on a second diagram has the same
meridional slope. The drilled exterior maps to the knot exterior
by an exact combinatorial isomorphism on the retriangulations,
sending its filling meridian to the primitive slope $(25,3)$
or $(-1,1)$, respectively. In a replay, the recorded unfilled cover
and drilled-exterior triangulations are identified by combinatorial
maps preserving the respective filling slopes; the drilling operation
is the standard topological dual-curve drilling in SnapPy.

The closed triangulations after simplification need not have the
same isomorphism signature. The marked pre-filling maps, rather
than that failed shortcut, are the certificate.

For $J_1$ the alternating thin complex has $\tau=2$, and
$V_0=V_1=1$, $V_s=0$ for $s\geq2$. Its determinant is 29,
so its Arf invariant is one. By the rational surgery
formula~\cite{NiWu}, the correction terms of $S^3_{25/3}(J_1)$
vanish on the spin translate of the unique subgroup of order
five: the five labels are $1,6,11,16,21$. The lens correction
term at the spin label 1 is 2. The thin-knot table of
Hendricks--Manolescu~\cite[Theorem 1.7]{HMInvolutive}
gives $\underline V_0=V_0=\overline V_0=1$, so the rational
involutive surgery formula~\cite[Proposition 1.7]{HHSZInvolSurgery}
also gives both involutive correction terms zero there.
This is a non-detection, not a rational-ball certificate.

There is a stronger statement for the second double cover.
\begin{proposition}
The oriented manifold $\Sigma_2(\texttt{17nh\_0000497})$ bounds
a smooth contractible four-manifold.
\end{proposition}
\begin{proof}
The surgery description just verified has surgery coefficient
of absolute value one. An explicit single fission band on $J_2$
gives a two-component unlink, certified by the recorded band
and simplification; the surgery diagram and the band-certificate
diagram have the same exact diagram signature. Thus $J_2$ is ribbon.
Attach the surgery two-handle to $B^4$ and unite its core with
the ribbon disk for $J_2$. This gives a smooth embedded sphere
representing the generator of the second homology of the trace,
with square $+1$ or $-1$. Its normal disk bundle has boundary
$S^3$. Excise this disk bundle and fill that boundary with a
standard four-ball. The result has the same outgoing surgery
boundary. Mayer--Vietoris gives the integral homology of a point
since the sphere generates the second homology of the trace.
Van Kampen gives trivial fundamental group: the two-handle
trace is simply connected, the excised disk bundle is simply
connected, and the common boundary is $S^3$. The result is
contractible by Whitehead's theorem. Reverse orientation
if required.
\end{proof}
In particular its spin correction terms, including the two
involutive terms, vanish. This does not prove that the original
seventeen-crossing knot is slice: no extension of its deck
involution to this contractible filling, nor identification of
an appropriate branched quotient, is asserted.

\paragraph{A nonorientable surface and a restriction on equivariant
surgery constructions.}
There is a zero-twist band from the native diagram of
\texttt{17nh\_0000497} to the unknot. Its two ends are distinct edges
of the same projection face, and direct reconnection gives one
component. The precise planar-diagram entries and band mark
\texttt{433f\_0\_0} are recorded in the replay. Independently,
reconnecting the two pairs of half-edges in the native planar
diagram and orienting the resulting single component gives the
same diagram signature; Reidemeister simplification in Regina
then gives the unknot. The trace of this one-component saddle is
nonorientable. Capping its unknot end by the standard disk gives
a smooth properly embedded M\"obius band in $B^4$. Thus the
minimum first Betti number among nonorientable surfaces bounding
this knot is one. In particular this is not a slice-disk
certificate.

For a more direct comparison with the preceding surgery
description, we enumerated 18 distinct recorded zero-twist
same-face bands to the unknot (repeated trials on unchanged
redraws are not counted again). Around the two long edges of each
band we explicitly added the boundary of a transverse disk
meeting the unknot twice. The degree-two cover branched over
the unknot lifts this disk to an annulus, and its two boundary
curves are parallel copies of the lift of the reverse-band
core. The meridians are checked by the integral cusp
dual-cell push-forward, now on the three-cusped cover of the
marked two-component link. For 11 of the band records, filling
the cusp over the unknot and either one of the two circle lifts
gives an exterior combinatorially identified with the marked
diagram of $14n8273$. The remaining seven records did not give
that identification. This is a separate band-based description,
not a second sliceness certificate.

The surgery knot has
$\Delta_{14n8273}(t)=2t^2-5t+2=(t-2)(2t-1)$, up to units and
sign. In fact it cannot have a slice disk invariant under a
locally linear extension of \emph{any} strong inversion.
Miller--Powell's invariant-metabolizer obstruction
requires a nonzero proper involution-invariant rational
Blanchfield metabolizer~\cite[Proposition 4.1]{MPStrongInversion}.
Here the rational Alexander module has precisely two
one-dimensional primary summands, for the two distinct
reciprocal linear factors. By the primary decomposition any
submodule is the sum of a subset of these two irreducible
summands. A strong inversion induces an anti-linear
automorphism (sending the deck variable $t$ to $t^{-1}$)
and interchanges them. The only invariant submodules are
zero and the whole module, neither a metabolizer for this
nonzero nonsingular pairing. This rules out the particular
equivariant construction that would require such an invariant
slice disk for the surgery knot; it does not establish whether
the involution of the filled three-manifold extends over any
homology ball. The latter is a different extension problem.

We applied the same-face single-band test to the other 25
smooth-open candidates, using the native and at most two seeded
redraws. Of 26,225 actual band trials, 41 cap-ending
nonorientable band records occurred on three knot identifiers:
\texttt{19nh\_000000055},\allowbreak \texttt{18nh\_00584034}, and
\texttt{19nh\_000021904}. For each identifier an independent
literal half-edge reconnection of a zero-twist witness followed by
Regina simplification gives the one-component unknot. Thus these
three knots also have nonorientable four-ball genus one. No
ordinary sliceness result follows from these witnesses.

For \texttt{19nh\_000000055}, the band description identifies
its double cover, up to orientation, with an integer surgery
of absolute coefficient one on the derived surgery knot
with exterior census identifier \texttt{K10\_1}
(\texttt{o10\_000016}). We recovered a planar diagram by
Dunfield--Obeidin--Rudd's exterior-to-link procedure~\cite{DOR} and
checked the meridian-preserving combinatorial map on canonical
retriangulations independently. Its Alexander polynomial is
$-8t^2+17t-8$, normalized to value one at $t=1$;
the Fox calculation on the marked presentation agrees with
the diagram. Its knot Floer homology over $\mathbb F_2$ is
thin on diagonal $M-A=0$, with rank 33 and $\tau=0$. Its
determinant is 33, so its Arf invariant vanishes. The
thin-complex formulas~\cite[Theorem 1.7]{HMInvolutive}
give $V_0=\underline V_0=\overline V_0=0$ for it and its
mirror. Thus ordinary and both involutive spin correction
terms of the double cover vanish, irrespective of the surgery
sign. The surgery knot is itself nonslice by the ordinary
determinant condition, and no contractible filling or slice
disk for the original knot is asserted.

\paragraph{Removing zero entries of marked surgery characters.}
The all-nonzero hypothesis of the finite-character surgery signature
formula can be arranged by actual Kirby moves, rather than by
assuming the formula at trivial character values. Suppose $G$ is
an integrally framed surgery matrix and $h\in\ker(G\bmod q)$
is a nonzero character over a prime field. For coordinates $i,j$
with $h_i=0$ and $h_j\ne0$, slide the $j$-th handle over the
$i$-th handle. On the handle basis this is
$S=I+E_{ij}$, and the new matrix and meridional character are
$S^TGS$ and $S^{-1}h$. In particular the new $i$-th entry is
$-h_j\ne0$, and every other entry is unchanged. This procedure
terminates after at most the original number of zero entries.

The operation was implemented on the checkerboard surgery
diagram by a framed blackboard parallel of the $i$-th component,
followed by an oriented fusion band between that parallel and
the $j$-th component. Before taking the parallel, Reidemeister I
curls set the blackboard writhe to the specified integer framing.
Unused parallel copies are deleted. The recorded band and
component marks are checked against the transformed integral
linking matrix (off-diagonal entries of the drawing), and the
framing is transported by the handle-basis congruence. The
tracked character must again lie in the kernel modulo $q$.
The surgery formula~\cite[Theorem 6.7]{CimasoniFlorens} is
then evaluated on the resulting diagram with every label
nonzero. This is a change of surgery presentation, not a
change of the branched cover or its character. A bound-respecting
signature defect remains a non-detection.

For the eight cyclic-primary double-cover rows (five with
order-nine homology, three with order-25 homology), the
order-three or order-five characters annihilating the unique
metabolizer have signed defects of absolute value one and
nullity zero in the tested presentations. For five further rows with elementary order-nine homology,
the two isotropic character lines yield the values below. Each
ordered pair is (defect, nullity).
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Knot & First line & Second line\\
\midrule
\texttt{18nh\_13798702} & $(-1,0)$ & $(0,1)$\\
\texttt{19nh\_146789683} & $(1,0)$ & $(1,0)$\\
\texttt{19nh\_083547570} & $(0,1)$ & $(0,1)$\\
\texttt{19nh\_068872115} & $(1,0)$ & $(1,0)$\\
\texttt{19nh\_032393076} & $(0,1)$ & $(0,1)$\\
\bottomrule
\end{tabular}
\end{center}
A second choice of checkerboard root and band slides agrees in the
first four completed rows. The remaining elementary-primary row
was reproduced using another checkerboard root.
All thirteen are non-detections. Bounded failed alternate
presentations are recorded separately.

\paragraph{Crossing-circle surgery descriptions of higher covers.}
Rather than drilling arbitrary dual curves, we also found actual
crossing-change sets of size at most three taking 24 of the 26
smooth-open native diagrams to the unknot. Each reported
target was reduced to the unknot by diagram moves. Two rows
had no such witness in the bounded search. In the 24 successful
rows, disjoint crossing circles were added at the switched
crossings of the resulting unknot diagram. Each circle has
algebraic linking zero with the unknot, and the signed unit
surgeries recover the original knot. All 24 simultaneous
fillings were independently checked by meridian-preserving
combinatorial isomorphisms of canonical retriangulations of
the resulting knot exteriors.

For a cyclic cover of degree $m$, take the unbranched cover
of this augmented link exterior which sends the unknot
meridian to $1\in\mathbb Z/m$ and the crossing-circle
meridians to zero. Fill the branch cusp along the primitive
lift of the $m$-th power of the unknot meridian. Since
the other circles have linking number zero with the unknot,
each has $m$ lifts. Their actual meridians and transported
longitudes are read using the cusp dual-cell map, with
the signed surgery slopes obtained by lifting the base
slopes. The complement of these lift circles is in $S^3$,
the cyclic cover of the unknot. Abelianization with the
marked meridians gives the linking matrix and the longitude
correction to the preferred framings. Thus filling all the
lifted surgery slopes gives the desired branched cover:
the unbranched covering character extends over the signed
crossing-circle surgeries and the subsequent branched
filling. This construction does not require a planar
diagram of the lifted link.

For the degree-three cover of \texttt{18nh\_00068958},
and the degree-three and degree-four covers of
\texttt{17nh\_0000497}, the resulting matrices are
definite, of respective ranks six, six and eight.
Each has an explicit embedding into the diagonal
integer lattice, and each also has an embedding respecting
the actual cyclic deck permutation of its lifted handle
basis. The latter was computed from the combinatorial
covering map, and the corresponding diagonal-lattice
action is an integral signed permutation. This supplies
non-detections for these lattice tests, not rational-ball
constructions. We retain the marked surgery matrices,
the explicit embedding certificates and incomplete
diagram-recovery attempts for further calculations.

\begin{theorem}\label{thm:0929-full-rho}
The knot $K=\texttt{18nh\_09292518}$ has locally flat and smooth
four-ball genus one and infinite order in both concordance groups.
\end{theorem}
\begin{proof}
We use the full finite cyclic cover of zero surgery, rather
than only its branched filling. This distinction provides the
additional free abelian character in the Casson--Gordon
invariant. The marked two-crossing-circle presentation of
$K$ is recorded in \path{crossing_circle_multi_r22_results.jsonl}\hyperlink{dg-replay-L088}{\textsuperscript{\scriptsize\sffamily L088}}.
The mixed-strand pickup search simplifies the branch
component to an embedded planar circle, while retaining the
other components; the numerical spatial-lift drawing is
used only to propose a diagram. In degree three the actual
lifted link with its complementary axis has a 573-crossing
diagram and a marked canonical combinatorial isomorphism to
the actual cyclic exterior. In the reference order (axis
first) its integral surgery matrix is
\[
 0\oplus
 \begin{pmatrix}
 -7&3&3&-6&4&2\\
 3&-7&3&2&-6&4\\
 3&3&-7&4&2&-6\\
 -6&2&4&-5&3&3\\
 4&-6&2&3&-5&3\\
 2&4&-6&3&3&-5
 \end{pmatrix}.
\]
The filling of the axis is along its lifted preferred
longitude, not along its lifted meridian. The resulting
manifold $X_3$ has
$H_1(X_3;\mathbb Z)=\mathbb Z\oplus(\mathbb Z/2)^4$.
An independent marked verification fills the other six
components, leaves the axis cusp open, and compares the
result with the native three-fold cyclic cover of the
original knot exterior. A canonical combinatorial
isomorphism matches both the lifted meridian and
longitude individually (up to signs). Thus this is a
marked presentation of the three-fold cover of zero
surgery; the free character evaluates on the lift of the
original meridian cubed. The files
\path{axis_full_zero_surgery_r36_results.jsonl}\hyperlink{dg-replay-L089}{\textsuperscript{\scriptsize\sffamily L089}} and
\path{axis_full_zero_native_audit_r36_results.jsonl}\hyperlink{dg-replay-L090}{\textsuperscript{\scriptsize\sffamily L090}}
contain both marked identifications and the surgery slopes.

Write $H=H_1(\Sigma_3(K);\mathbb Z)$ and let
$\chi:H\to\{1,-1\}$. The deck action has five orbits of
size three on the fifteen nonzero characters. We compute
the rho invariant of $X_3$ for the character
$\alpha=(\chi,i)$, where the lifted meridian has value
$i$. The following table uses the six-component branched
surgery character coordinates modulo two for $\chi$.
The zero row and five representative nonzero rows are displayed.
To avoid any assumption about transporting the deck action by
a congruence of the linking matrices, we also evaluate all sixteen
characters separately in the marked reference order. All fifteen
nonzero rows give the same value $-2$. The complete computation
is archived in \path{axis_full_rho_0929_exhaustive_r40_results.jsonl}\hyperlink{dg-replay-L091}{\textsuperscript{\scriptsize\sffamily L091}}.
All specialized twisted
$H_1(X_3;\mathbb C_\alpha)$ are zero.
\[
\begin{array}{c|r|r|r|r|r}
 \chi&\sigma_{\rm sublink}&\rho_{\rm sublink}&
 \sigma_{\rm rel}^{\rm ord}&\sigma_{\rm rel}^{\alpha}&\rho(X_3,\alpha)\\\hline
 000000&0&0&0&0&0\\
 000011&-1&-1&2&1&-2\\
 011000&4&2&2&-2&-2\\
 011011&10&-2&0&0&-2\\
 011101&0&0&2&0&-2\\
 011110&2&0&2&0&-2
\end{array}
\]
For the nonzero-character sublink, the axis has zero
framing and zero linking with every other component.
Use a split reference with the same matrix and a
zero-framed unknot as axis. The comparison formula
of Toffoli~\cite{ToffoliRho} applies to all nontrivial
meridian labels on that sublink; the reference correction
is computed at order two on the remaining components
and is zero on the axis. This avoids replacing the
order-two component labels by units of order four.
If $B$ is the surgery block for those nonzero
order-two components, the sublink rho is
$\sigma_{\rm sublink}-\operatorname{sign}(B)
+\frac12\sum_{j,k}B_{jk}$. The remaining fillings use the
relative twisted and ordinary signature formulas described
above. The direct character-field calculations agree in
every row with independent rational-cover calculations
from the compact marked geometric exterior, including
the specialized nullities. A second implementation independently
replays all sixteen rows in the reference coordinates, with the same
signatures and nullities (\path{axis_full_rho_0929_exhaustive_audit_r40_results.jsonl}\hyperlink{dg-replay-L092}{\textsuperscript{\scriptsize\sffamily L092}}).
The recorded data are
\path{axis_full_rho_0929_orbits_r36.json}\hyperlink{dg-replay-L093}{\textsuperscript{\scriptsize\sffamily L093}},
\path{axis_full_rho_split_reference_r36_results.jsonl}\hyperlink{dg-replay-L094}{\textsuperscript{\scriptsize\sffamily L094}},
and \path{axis_full_rho_split_audit_r36_results.jsonl}\hyperlink{dg-replay-L095}{\textsuperscript{\scriptsize\sffamily L095}}.

We recall why the acyclic specialization in this
calculation gives a slicing and order obstruction. In the
definition of the Casson--Gordon Witt class $\tau(K,\chi)$,
a bordism of a positive multiple of $X_3$ carries the
representation $\chi t^{\epsilon}$. Localize
$\mathbb C[t^{\pm1}]$ at $t-i$, a local PID $R$ preserved
by conjugate reciprocity. The boundary complex is
acyclic over $R$: reduction modulo $t-i$ is acyclic
by the computed nullity (and duality and the nontrivial
character), and the complex is finite free.
Poincar\'e--Lefschetz duality and the universal
coefficient sequence give a unimodular intersection
pairing on the free quotient of $H_2(W;R)$.
Its specialization is nonsingular and has the
generic signature near $i$. The torsion part
maps to an isotropic subspace of $H_2(W;\mathbb C)$:
the $R$-valued pairing vanishes on torsion.
By duality the torsion of $H_2(W;R)$ is dual
(as an extension module) to the torsion of $H_1(W;R)$.
The universal coefficient sequence at $t=i$ therefore
gives twice the specialized torsion-generator dimension
as the complement of the specialized free part.
That complement is metabolic and contributes zero
signature. It follows that the specialized rho invariant
equals the signature of the Casson--Gordon Witt class at
the regular point $i$. In particular this equality does
not require an order-two character itself to extend to
the disk cover without enlargement of its target.
Casson and Gordon's slicing theorem
\cite{GilmerLivingston,Gilmer} implies that a locally flat
slice knot has an annihilating metabolizer for which these
Witt classes vanish. Since every nonzero character here
has signature $-2$, no metabolizer of $H$ can have this
property.

The same argument applies to $nK$ for every $n>0$.
The character group of its degree-three branched cover
is $H^n$ and every annihilator of a metabolizer has
order $4^n$, hence contains a nonzero character.
The connected-sum formula for $\tau$
(see Gilmer~\cite[Prop.~3.2]{Gilmer}; the same
one--two-handle cobordism applies to the connected sums
of the lifted branch knots in degree three) is additive
under restriction of the character to the summands.
The relative twisted differential in that cobordism
is $1-t$, invertible at $i$.
The zero character contributes zero and every nonzero
component contributes $-2$; the sum cannot vanish.
Thus $K$ has infinite order topologically, and hence
smoothly as well. Finally the verified one-switch
ribbon-endpoint movie below gives smooth four-ball genus
at most one. The nonsliceness already proved gives
equality in both categories. The pinned graph extract
has no incident ribbon edge for $K$; see
\path{0929_graph_audit_r37.json}\hyperlink{dg-replay-L096}{\textsuperscript{\scriptsize\sffamily L096}}. No rank increment is
asserted without a separate mixed-sum independence proof.
\end{proof}

\begin{proposition}\label{prop:two-uv-trivial}
The knots \texttt{18nh\_09292518} and \texttt{19nh\_000000055}
have trivial local-equivalence classes over
$R=\mathbb F_2[U,V]/(UV)$ in the sense of Dai--Hom--Stoffregen--Truong.
In particular all the concordance homomorphisms $\varphi_j$ of that
theory vanish on both knots.
\end{proposition}
\begin{proof}
Use the native marked PDs and the Szab\'o knot Floer calculation
through Spherogram, retaining the entire reduced mod-$UV$ chain
complex. The two generator numbers are 425 and 65. The differential
entries and Alexander--Maslov bigradings are retained in
\path{two_hfk_r1.jsonl}\hyperlink{dg-replay-L097}{\textsuperscript{\scriptsize\sffamily L097}}. Assign $U$ bidegree $(-1,-2)$ and $V$
bidegree $(1,0)$ in Alexander--Maslov coordinates. The proof checks
the differential degree, the square-zero equations in $R$, and
the ranks after setting $(U,V)=(1,0)$ and $(0,1)$: these are
respectively $(212,212)$ and $(32,32)$, so each localization
has one-dimensional homology over its fraction field.
Solve the homogeneous chain-map equations over $\mathbb F_2$
for bigrading-preserving $R$-linear maps
$R\xrightarrow{h}C\xrightarrow{f}R$.
Each possible monomial coefficient is fixed by its bidegree,
or is zero if that bidegree is unavailable in $R$.
In both cases the explicit solutions in
\path{trivial_local_r1_results.jsonl}\hyperlink{dg-replay-L098}{\textsuperscript{\scriptsize\sffamily L098}} satisfy $fh=1$.
The separate verifier checks $\partial h=0$, $f\partial=0$,
and the composition directly from the stored entries.
Thus both maps induce isomorphisms on the non-torsion towers,
by the computed localized ranks; apply~\cite{DGHF}.
This eliminates this particular family of additive coordinates as
a source of new free integral summands represented by these knots.
It is not a proof that all smooth concordance homomorphisms vanish.
\end{proof}

\paragraph{Full-complex extension for \texttt{19nh\_000000055}.}
Triviality over the quotient $R$ alone does not imply the
vanishing of $\Upsilon$. In this particular case one can
also check all homogeneous lifts of the differential to
$\mathbb F_2[U,V]$. Choose a minimal bigraded free model
of the full complex. Its reduction modulo $UV$ is a
minimal model of the computed quotient. Two minimal
bigraded free models of the quotient that are homotopy
equivalent are isomorphic: reduction at the homogeneous
maximal ideal gives an isomorphism, and the determinant
of a degree-zero equivalence between equal graded
multisets is a nonzero constant. Such an isomorphism
lifts to an invertible homogeneous matrix over the full
ring by the same determinant argument. Therefore on the
computed basis it suffices to allow the missing mixed
monomials of the prescribed bidegrees.

There are 264 possible mixed arrows. None of their
pairwise compositions is permitted by the generator
bigradings. The square-zero equations are consequently
linear over $\mathbb F_2$ and the complete affine space
has dimension 64. In the supplied generator numbering,
the uniform homogeneous maps are $f(g_8)=1$,
$f(g_i)=0$ otherwise, and
\[
 h(1)=Vg_0+g_8+g_{32}+g_{48}+Ug_{64}.
\]
Checking the affine base and each of the 64 kernel
directions gives $f\partial=\partial h=0$ for every
completion; $fh=1$. Thus the full doubly filtered
complex has a degree-zero unit summand, and the
localized complementary summand is acyclic.
The maps preserve the filtrations defining
$\Upsilon$, so $\Upsilon_{19nh\_000000055}\equiv0$.
This is a non-detection for this additional invariant.
For \texttt{18nh\_09292518} the analogous uniform
test (7,542 possible mixed arrows, affine dimension
1,970) does not give a pair of uniform unit maps.
No $\Upsilon$ value for this knot is inferred from
that outcome. See \path{two_full_completion_r2.py}\hyperlink{dg-replay-L099}{\textsuperscript{\scriptsize\sffamily L099}}
and the exact affine certificates.

\begin{theorem}\label{thm:055-fourfold-lattice}
The knot \texttt{19nh\_000000055} has smooth four-ball genus one and
infinite order in smooth concordance. Its topological sliceness is
not decided by this argument.
\end{theorem}
\begin{proof}
Use the native planar diagram and change crossings indexed
$0,1,2,10$ (indices start at zero in the recorded PD order).
These four negative crossings give an unknot diagram, with a
Reidemeister simplification certificate. Insert four crossing circles
in separate crossing balls. The five-component diagram and the
$(-1)$ fillings on the four circles are recorded in
\path{crossing_definite_new_r23_results.jsonl}\hyperlink{dg-replay-L100}{\textsuperscript{\scriptsize\sffamily L100}}. The filled exterior
has a meridian-preserving combinatorial isomorphism to a canonical
retriangulation of the original knot exterior.
The crossing circles have linking zero with the unknot component.
Consequently in the four-fold cyclic cover they lift to sixteen
circles. Filling the primitive lift of the fourth power of the
unknot meridian gives $S^3$, and the transported surgery slopes
on the sixteen lifted circles give $\Sigma_4(K)$.
In the marked meridian basis, the self-linking correction is the
diagonal entry of the transported base longitude; the off-diagonal
entries are the transported longitudes evaluated on the other
meridians. Adding the signed filling coefficients gives the surgery
matrix. The exact cusp homology and integral abelianization
calculation yields, up to signed permutation,
\[
 Q=-\bigl(I_8+2J_8\bigr)\oplus-\bigl(I_8+2J_8\bigr),
\]
where $J_8$ is the all-ones matrix. The sixteen meridians give
the handle basis of a smooth negative definite two-handle trace.
Here the Smith factors greater than one are $17,17$.
An independent calculation from the unsimplified triangulation
presentation recovers precisely the signed matrix; replacing crossing
10 by crossing 11 gives a second independently checked marked
presentation and the same signed-permutation type.
Both augmented PDs were also reconverted to new triangulations,
without using the stored base and cover triangulations, and the
marked covering and surgery calculations again give the same
two-block lattice. The pinned comparison extract contains no
incident ribbon edge for this identifier.

For completeness, for every integer $b\ge1$ the positive lattice
$(I_8+2J_8)^{\oplus b}$ cannot embed into $\mathbb Z^{8b}$ with its
standard dot product. Suppose its vectors in one block are
$v_0,\ldots,v_7$, each of squared norm 3 and having pairwise dot
product 2. The seven vectors $w_i=v_i-v_0$ have squared norm 2
and pairwise dot product 1. Each is supported on two coordinates
with coefficients $\pm1$. Distinct supports intersect in exactly one
coordinate: equal supports cannot have dot product 1, and disjoint
supports have dot product zero. A pairwise-intersecting family of
seven distinct two-element sets must have one common coordinate
(the only alternative is a triangle of three sets). Their signs
agree on that coordinate. After signed permutation we may write
$w_i=e_i-e_0$ for $1\le i\le7$. Since
$v_0\cdot w_i=-1$, the seven coordinates $(v_0)_i$ all equal
$(v_0)_0-1$. The norm bound forces these seven coordinates to be
zero, hence $(v_0)_0=1$. Thus $v_i=e_i+u$, for $0\le i\le7$,
where $u$ has squared norm 2, supported outside these eight
coordinates.
Every vector of norm 3 in another block is orthogonal to
all differences $w_i$, so its eight coordinates on this block
are equal. Its norm forces all eight to vanish.
Repeating for all $b$ blocks shows that their distinguished sets
of eight coordinates are pairwise disjoint and exhaust the ambient
$8b$ coordinates. The vector $u$ for any block vanishes on the
coordinates of every other block, since all eight of its vectors
do. It also vanishes on its own eight coordinates, contradicting
$u^2=2$.

If $nK$ were smoothly slice for some $n\ge1$, the four-fold
branched cover of a smooth slice disk would be a rational homology
ball $W$ with the same mod-two homology as a ball. The latter
standard prime-power covering assertion follows from Smith theory
(or the cyclic-cover chain-complex argument over $\mathbb F_2$).
The boundary connected sum of $n$ copies of the negative definite
trace above has rank $16n$ and form $Q^{\oplus n}$; gluing to
$-W$ gives a smooth closed negative definite manifold with the
same rational second Betti number, and no two-torsion in first
homology by Mayer--Vietoris over $\mathbb F_2$. The integral free
intersection lattice of the trace injects isometrically into that
of the closed manifold. Donaldson's diagonalization theorem
in its closed-manifold form~\cite[Theorem 1]{DonaldsonOrientation}
therefore gives an embedding of $(I_8+2J_8)^{\oplus 2n}$ into
$\mathbb Z^{16n}$, which we have excluded. This proves infinite
smooth order, and the already recorded smooth genus-one upper
bound proves the asserted equality.
\end{proof}

An alternative short obstruction uses the dual lattice. Since
$(I_8+2J_8)^{-1}=I_8-(2/17)J_8$, a dual vector represented by
$a\in\mathbb Z^8$ has square
\[
 q^*(a)=\sum_i(a_i-\bar a)^2+\frac{(\sum_i a_i)^2}{136},
 \qquad \bar a=\frac18\sum_i a_i.
\]
If $q^*(a)\le1$, the entries of $a$ must either all be equal
or all but one equal, with the exceptional entry differing by
one. Indeed a difference of at least two between maximal and
minimal entries already forces squared deviation at least two,
and for entries with two consecutive values the deviation for
multiplicities $k,8-k$ is $k(8-k)/8$, exceeding one if
$2\le k\le6$. In the equal case the possible squares at most
one are $0$ and $8/17$. In the exceptional case the deviation
is $7/8$; the sum of the entries has absolute value at most four,
so the seven equal entries are zero and the square is $15/17$.
For any number of orthogonal copies of this block, a vector of
square one would require a sum of nonnegative integers $8$ and
$15$ equal to $17$, which is impossible. Hence the dual of the
trace lattice has no vector of square one. This independently
rules out any full-rank diagonal embedding, since a standard
basis vector of an ambient diagonal lattice would restrict to
a dual vector of square one. The exact dual-unit enumeration
\path{dual_unit_embed_r25.py}\hyperlink{dg-replay-L101}{\textsuperscript{\scriptsize\sffamily L101}} also finds no unit vectors in the
three- or four-fold trace of the new exclusion, using its
independent Reidemeister--Schreier surgery matrix.

A third verification follows directly from the definite-filling
inequality for correction terms, without evaluating any Floer
differential~\cite[Theorem 9.6]{OSAbsolute}.
In the marked signed-permutation basis of the negative trace let
$A=I_8+2J_8$. The coordinate sum modulo $17$ identifies
$\operatorname{coker}(A)$ with $\mathbb F_{17}$; the two blocks
have the same boundary-linking coefficient, up to orientation,
equal to $\pm2/17$. Thus their two isotropic lines have slopes
$4$ and $-4$. In the two blocks choose characteristic covectors
with entries $\pm1$ and respective sums $(2,8)$ and $(2,-8)$.
The restriction of the first Chern class lies on the corresponding
isotropic line; dividing by two in the affine Spin$^c$ coordinates
does not change the line. In each case
\[
 c_1^2=-16+\frac{2}{17}(2^2+8^2)=-8,
 \qquad
 d(Y,\mathfrak t)\ge\frac{c_1^2+16}{4}=2,
\]
where $Y$ is the oriented boundary of the negative trace (if
the marking reverses the usual cover orientation then the
correction terms change sign). A rational ball would have an
extending affine coset of size $17$ on which all correction
terms vanish. Conjugation preserves this coset, and the boundary
group has odd order, so the coset contains the unique spin
structure and is one of the two isotropic lines. Each line
has the strictly positive witness just calculated. These are
lower bounds, not exact correction-term calculations.
The characteristic covectors in the original marked surgery
basis are recorded in
\path{055_correction_term_witness_r27.json}\hyperlink{dg-replay-L102}{\textsuperscript{\scriptsize\sffamily L102}}.

For $n$ copies, an extending subgroup of
$\mathbb F_{17}^{2n}$ would have index $17^n$.
The $5^{2n}>17^n$ vectors with coordinates in
$\{0,1,2,3,4\}$ contain two in the same coset; their
difference is a nonzero vector $z$ in the extending subgroup
with integer coordinates in $[-4,4]$. Characteristic covectors
with all entries $\pm1$ and block sums $2z_i$ exist, and the
definite inequality gives
\[
 d\ge\frac{2}{17}\sum_i z_i^2>0,
\]
again contradicting the required vanishing. This also proves
the infinite-order conclusion with the same independently
marked four-fold trace.

This obstruction does not use the deck action on the closed
intersection lattice. In particular it is not an equivariant
enhancement whose non-detection could be mistaken for ordinary
diagonal embeddability. It is compatible with the vanishing
ordinary and involutive correction terms on the double cover.
The new exact Gram reduction and signed-permutation search also
give positive embeddings for the other same-sign crossing-change
traces tested below; those are only non-detections.

\paragraph{Relative definite traces and new upper-bound witnesses.}
One can also change crossings to a verified ribbon knot rather than
to the unknot. An oriented crossing change gives an immersed annulus
with one transverse double point. Joining it to a recorded ribbon
disk gives an immersed disk, and replacing the double point by a
tube gives a smooth genus-one surface. We recorded such one-switch
witnesses for
\begin{gather*}
\texttt{17nh\_0000497},\quad\texttt{18nh\_00000957},\quad
\texttt{18nh\_00068958},\quad\texttt{18nh\_00251375},\\
\texttt{18nh\_00341340},\quad\texttt{18nh\_09292518},\quad
\texttt{19nh\_000084344},\quad\texttt{19nh\_000132172},\\
\texttt{19nh\_000941086},\quad\texttt{19nh\_068872115},\quad
\texttt{19nh\_146789683}.
\end{gather*}
Thus all eleven have smooth and locally flat four-ball genus at
most one. These witnesses include previously known upper bounds;
they do not exclude genus zero. In ten identifiers a separate
Regina unlink simplification confirms at least one post-band
diagram, and for the remaining identifier the recorded global
Reidemeister simplification replays to the two-component unlink.
The files \path{relative_endpoint_newbase_r24d_results.jsonl}\hyperlink{dg-replay-L103}{\textsuperscript{\scriptsize\sffamily L103}},
\path{relative_endpoint_newbase_r24e_results.jsonl}\hyperlink{dg-replay-L104}{\textsuperscript{\scriptsize\sffamily L104}} and
\path{endpoint_one_crossing_audit_r24_results.jsonl}\hyperlink{dg-replay-L105}{\textsuperscript{\scriptsize\sffamily L105}}
record the marked crossing switches, orientable band, and cap
ending. This is not a ribbon-concordance relation between the
original knot and the switched knot.

The signed unknotting-set computation used for the
crossing-circle presentations also gives smooth genus upper
bounds by the paired-double-point tubing argument in
Theorem~\ref{thm:marked-linking-eight}. In the 24 rows with a
verified native unknotting set, six have a bound of one,
seventeen a bound of two, and one a bound of three.
All 24 signs and terminal diagrams were independently checked
by Regina and Spherogram; see
\path{paired_crossing_genus_roster_r41_results.jsonl}\hyperlink{dg-replay-L106}{\textsuperscript{\scriptsize\sffamily L106}}.
In particular, the two genus-four knots
\texttt{19nh\_000130563} and \texttt{19nh\_000130564}
have marked opposite-sign changes at crossings $(5,18)$ and
$(8,18)$, respectively (zero-based native PD indices).
Both have $g_4^{\rm top}\le g_4\le1$, with sliceness still
unresolved. The other four rows with bound one were already
covered by the one-switch certificates. For the remaining
rows the file gives the certified upper bounds, without
asserting that the bounds improve every previously known
genus estimate.

Further mixed-sign crossing pairs leading to verified
one-band ribbon endpoints give the following genus-one upper bounds.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Knot & Native crossing pair\\
\midrule
\texttt{19nh\_000021904} & $(7,4)$\\
\texttt{19nh\_010449461} & $(10,12)$\\
\texttt{19nh\_000148734} & $(6,4)$\\
\texttt{19nh\_083547570} & $(15,2)$\\
\bottomrule
\end{tabular}
\end{center}
The paired-double-point tubing
does not establish sliceness of the original knots.
The first and third had genus-one upper bounds from
the earlier genus-two table. The exact marked canonical
identifications, band parity checks and Regina cap
replays are in \path{paired_endpoint_audit_canonical_r42_results.jsonl}\hyperlink{dg-replay-L107}{\textsuperscript{\scriptsize\sffamily L107}}.
For three further still-open identifiers, two opposite-sign changes
produce a knot with unit Alexander polynomial, giving a locally
flat genus-one upper bound by the same tubing construction and
Freedman--Quinn: \texttt{19nh\_000006042} at $(18,15)$,
\texttt{19nh\_015088058} at $(7,18)$, and
\texttt{19nh\_032393076} at $(5,3)$. The Alexander polynomials
were verified twice, by the Regina algorithm and independently by
the exact Wirtinger--Fox determinant on the changed native PD.
All eleven unit-polynomial endpoint replays, including that of
\texttt{19nh\_000021904}, are in
\path{paired_top_audit_r42_results.jsonl}\hyperlink{dg-replay-L108}{\textsuperscript{\scriptsize\sffamily L108}}.
Additional native mixed-sign pairs yield smooth genus-one upper
bounds without a new ribbon-disk search, using the already known
ribbon endpoints:
\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Knot & Native crossing pair & Ribbon endpoint\\
\midrule
\texttt{18nh\_13798702} & $(15,1)$ & $10_{129}$\\
\texttt{19nh\_003185119} & $(15,3)$ & $10_{137}$\\
\texttt{19nh\_032393076} & $(14,3)$ & $10_{75}$\\
\bottomrule
\end{tabular}
\end{center}
Each identification is certified by an actual
meridian-preserving combinatorial exterior isomorphism
from the changed native diagram, not by a polynomial match.
These three standard endpoints are simple-ribbon by
Kishimoto--Shibuya--Tsukamoto--Ishikawa~\cite[Proposition~1.4 and
Figure~3]{KSTIRibbon}. The independent marked replays are in
\path{paired_named_known_audit_r42_results.jsonl}\hyperlink{dg-replay-L109}{\textsuperscript{\scriptsize\sffamily L109}}; they give
upper bounds for the original open knots, not sliceness
decisions.

The longer face-crossing band search on the mixed-sign endpoints
also gives the following witnesses.
\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Knot & Pair & Verified endpoint or disk witness\\
\midrule
\texttt{18nh\_00584034} & $(6,13)$ & Direct independent ribbon-disk replay\\
\texttt{19nh\_000006042} & $(10,1)$ & Direct independent ribbon-disk replay\\
\texttt{19nh\_015088058} & $(7,11)$ & Known ribbon knot $11n_{37}$\\
\texttt{19nh\_020746102} & $(14,6)$ & Known ribbon knot $11a_{36}$\\
\bottomrule
\end{tabular}
\end{center}
See \path{paired_long_audit_r42_results.jsonl}\hyperlink{dg-replay-L110}{\textsuperscript{\scriptsize\sffamily L110}} for the direct replays.
The independently verified marked identifications are in
\path{paired_census_known_audit_r42_results.jsonl}\hyperlink{dg-replay-L111}{\textsuperscript{\scriptsize\sffamily L111}}, and
the endpoint ribbon disks are given by
Friedl--Misev--Zupan~\cite[Table~2, Figures~16 and~19]{FMZRibbonNumber}.

\begin{proposition}\label{prop:055-montesinos}
The knot $A=\texttt{19nh\_000000055}$ has a marked Montesinos
presentation
\[
 M(-1;1/2,1/3,8/49).
\]
Its double branched cover, up to orientation, is
$S^3_{1/8}(T_{2,-3})$, and
$d(\Sigma_2(A),\mathfrak s_0)=0$.
There is also a marked presentation of $A$ as $-1/4$ crossing-circle
surgery on an unknot with a winding-zero crossing circle.
\end{proposition}
\begin{proof}
Construct the numerator closure of the ordered rational tangle
sum $-1+1/2+1/3+8/49$. The resulting native 20-crossing PD
simplifies to a 19-crossing PD. Exact canonical retriangulations
give a meridian-preserving combinatorial exterior isomorphism
with the census PD, including an orientation-preserving one.
The PDs and peripheral maps are in
\path{montesinos055_r1.jsonl}\hyperlink{dg-replay-L112}{\textsuperscript{\scriptsize\sffamily L112}}.

In each of the two independently marked degree-two surgery diagrams
in Theorem~\ref{thm:055-fourfold-lattice}, the matrix is $-I_8$,
with zero diagonal transported-longitude corrections and all
eight coefficients $-1$. Fill the branch meridian and seven
of the marked circle slopes, leaving the first circle unfilled.
The remaining exterior has two tetrahedra. A combinatorial
isomorphism to the exterior of the explicit three-negative-crossing
two-braid has marked cusp matrix
$\left(\begin{smallmatrix}1&0\\7&-1\end{smallmatrix}\right)$.
It sends the remaining exact slope $(-1,1)$ to $(-1,-8)$,
which is the unoriented slope $1/8$. In both diagrams
the remaining marked slope equals the original filling slope
before the change of peripheral basis. The verification
in \path{trefoil_sigma2_replay.py}\hyperlink{dg-replay-L113}{\textsuperscript{\scriptsize\sffamily L113}} uses exact simplicial
isomorphisms, not hyperbolic recognition of the nonhyperbolic
trefoil exterior. Orientation reversal does not matter for a
zero correction term. For the left-handed trefoil the dual of
the genus-one positive staircase gives $V_0=0$:
its two degree-zero cycle terms at filtration $(0,-1)$
and $(-1,0)$ represent the generator as their sum, within the
filtration square at the origin. The rational surgery formula
\cite[Proposition~1.6]{NiWu} gives $d=0$ for its $1/8$ surgery.

In the explicit Montesinos diagram the last eight crossings
are a single negative twist region; changing four of them
gives an unknot, as verified by the recorded exact simplification.
A crossing circle around this region and the literal marked
$-1/4$ surgery are certified by a meridian-preserving exact map
in \path{one_axis_montesinos_r1.jsonl}\hyperlink{dg-replay-L114}{\textsuperscript{\scriptsize\sffamily L114}}. An additional meridian
of that circle gives the integral Hopf expansion with coefficients
$0,4$; the marked filling is rechecked by a separate exact
exterior map in \path{rational_axis_integral_r2.jsonl}\hyperlink{dg-replay-L115}{\textsuperscript{\scriptsize\sffamily L115}}.
This two-circle surgery presentation offers an alternative to
the four-circle presentations for higher-cover calculations.
Neither the double-cover $d$-vanishing nor this new surgery
presentation proves locally flat sliceness.
\end{proof}

\begin{theorem}\label{thm:055-top-rho}
The knot $A=\texttt{19nh\_000000055}$ has
$g_4^{\rm top}(A)=g_4^{\rm sm}(A)=1$ and infinite
order in the locally flat concordance group.
The earlier smooth-only infinite-order result
(Theorem~\ref{thm:055-fourfold-lattice}) can thus be
strengthened to the locally flat category. The four-fold definite-lattice
proof is retained as an independent smooth obstruction,
rather than replaced by the three-fold signed
Casson--Gordon argument.
\end{theorem}
\begin{proof}
Start with the marked rational crossing-circle surgery
in Proposition~\ref{prop:055-montesinos}. The circle has
slope $-1/4$ on an unknotted branch endpoint, and
is replaced by a zero-framed circle and a local
meridian of framing $4$; the exact marked base
filling is verified in \path{rational_axis_integral_r2.jsonl}\hyperlink{dg-replay-L116}{\textsuperscript{\scriptsize\sffamily L116}}.
Lift this presentation in degrees $3$ and $4$.
The reference full surgery matrices (branch axis
first) are $0\oplus G_m$, where
\[
 G_m=\begin{pmatrix}4I_m&-I_m\\-I_m&B_m\end{pmatrix},
 \qquad
 B_3=\begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix},
 \quad B_4=\begin{pmatrix}
 -2&0&2&0\\0&-2&0&2\\2&0&-2&0\\0&2&0&-2
 \end{pmatrix}.
\]
In particular $H_1(\Sigma_3(A))\cong(\mathbb Z/13)^2$
and $H_1(\Sigma_4(A))\cong(\mathbb Z/17)^2$,
by exact marked peripheral transport and Smith
calculation in \path{rational_axis_covers_r3.jsonl}\hyperlink{dg-replay-L117}{\textsuperscript{\scriptsize\sffamily L117}}.

The extra Hopf-meridian cusps prevent a straightforward
canonical retriangulation of the full link exterior.
We therefore first remove those meridians by their
meridional fillings on the marked reference and remove
them from the proposed lifted PD. The remaining core
with its branch axis has a combinatorial marked
isometry to the corresponding lifted complement:
the stored cusp matrices in degree three and four
are individually $\pm I$ in the actual marked
meridian--longitude bases. Insert local meridians
explicitly on their corresponding core components.
These are precisely the lifts of the local
meridian insertion in the base link, since its
small neighborhood lifts disjointly. The reinsertions
have two crossings apiece and their signs and
framings give the displayed matrices. This produces
139- and 202-crossing full marked PDs respectively.
An independent verification fills all crossing-circle
components in these PDs, leaves the branch
axis unfilled, and identifies the result with the
cyclic cover of the actual native knot exterior.
In both degrees its meridian and longitude are
individually matched up to simultaneous sign by
a combinatorial isomorphism. Filling the lifted
longitude, not the meridian, gives the cover $X_m$
of zero surgery and its distinguished free meridian
class. See \path{core_mark_r8.jsonl}\hyperlink{dg-replay-L118}{\textsuperscript{\scriptsize\sffamily L118}},
\path{full_core_readd_r9.jsonl}\hyperlink{dg-replay-L119}{\textsuperscript{\scriptsize\sffamily L119}}, and
\path{native_core_audit_r9.jsonl}\hyperlink{dg-replay-L120}{\textsuperscript{\scriptsize\sffamily L120}}.
Numerical spatial drawings and volumes serve only
to locate candidate PDs, never as the identification.

For $m=3$ put $q=13$, and for $m=4$ put $q=17$.
Write $h\in\ker(G_m\bmod q)$ for the actual
branched-cover character in the reference surgery
meridian coordinates. In the full cover send the
free meridian to $\zeta_q$ and the torsion
characters to the roots specified by $h$. Denote
the resulting signed signature defect by $r(h)$
(with the Casson--Gordon sign convention, opposite
to the convention in Toffoli).
For the sublink $I$ of components with nonzero
labels $n_i$, let $B$ denote its framed linking
matrix, including the zero-framed axis. In the
colouring obtained by grouping equal labels, the
Cimasoni--Florens surgery formula
\cite[Theorem~4.20 and Remark~4.22 in the arXiv version]{ToffoliRho}
gives its defect as
\[
 \sigma_I-\!!\sum_{\substack{i<j\\n_i\ne n_j}}B_{ij}
 -\operatorname{sign}(B)+
 \frac{2}{q^2}\sum_{i,j\in I}(q-n_i)n_jB_{ij}.
\]
All nonzero labels are units, since $q$ is prime.
The missing components have zero character;
their two-handle attachments extend this representation.
Adding the twisted relative signature minus the
ordinary relative signature gives the full defect.
The direct character-field calculation uses marked
Wirtinger relators, preferred peripheral words, and
exact cyclotomic elimination for the intersection
pairing and boundary nullity. The separate
sublink-plus-cobordism implementation confirms
each of the 169 degree-three values and nullities.
Both degree-four isotropic-line representatives
likewise have defect $4$ and nullity zero.
The four original representatives (two for each
degree) were replayed separately; the whole
degree-three character group was subsequently
exhausted. The exact data are
\path{full_core_rho_r9.jsonl}\hyperlink{dg-replay-L121}{\textsuperscript{\scriptsize\sffamily L121}},
\path{full_core_rho_all_r10.jsonl}\hyperlink{dg-replay-L122}{\textsuperscript{\scriptsize\sffamily L122}},
\path{full_rho_independent_all_r11.jsonl}\hyperlink{dg-replay-L123}{\textsuperscript{\scriptsize\sffamily L123}} and
\path{line_average_certificate_r11.json}\hyperlink{dg-replay-L124}{\textsuperscript{\scriptsize\sffamily L124}}.

For clarity, the degree-three arithmetic is
given by the following complete marginal table.
The free coordinates in the modular elimination
of $G_3$ are indices $4,5$ (zero-based).
Each projective line has twelve nonzero members;
the zero character contributes zero.
\[
\begin{array}{c|r|c}
\text{line slope in those coordinates}&
\sum_{h\text{ in line}}r(h)&\text{isotropic}\\\hline
\infty,0,12&32&\text{no}\\
1,2,4,5,6,7,8,10,11&24&\text{no}\\
3,9&24&\text{yes}
\end{array}
\]
The full plane sum is 360. Every specialization
has twisted boundary nullity zero. On each of the
two isotropic lines all twelve nonzero values
are $2$.

The specialization argument in the proof of
Theorem~\ref{thm:0929-full-rho}, now using the local
PID at $t-\zeta_{13}$, identifies this acyclic signed
defect with the regular-point signature of the
Casson--Gordon Witt class. The same local argument
works because conjugate reciprocity fixes the
local prime and the boundary is acyclic.
The sliceness theorem for the prime-power
degree-three cover requires simultaneous vanishing
for characters in a metabolizer annihilator,
after possible coefficient-field enlargement.
Both isotropic lines in this two-dimensional
character group contain a nonzero defect, which
proves locally flat nonsliceness.

For repeated connected sums $nA$ ($n>0$), let $M$
be an annihilator of a hypothetical slice
metabolizer. It is an $n$-dimensional subspace
of the $2n$-dimensional character group. The
connected-sum formula for the Witt classes is
additive under projection onto summands,
with the same nontrivial value $\zeta_{13}$
on the distinguished free meridian. The
relative connected-sum twisted differential
$1-t$ is invertible at this specialization.
Thus simultaneous vanishing would require
$\sum_i r(\pi_i h)=0$ for every $h\in M$.
Average over the entire subspace. Each projected
subspace $\pi_i M$ is zero, a line, or the full
plane, and the uniform measure pushes forward
to the uniform measure. Its mean defect is
respectively $0$, $24/13$ or $32/13$ on a line,
or $360/169$ on the plane. All nonzero images
have strictly positive mean, and at least one
image is nonzero because $M\ne0$. The sum of
means is positive, a contradiction. This
argument is necessary because six individual
nonisotropic characters have negative defects;
a pointwise common-sign assertion would be false.
This proves infinite locally flat order.
The previous smooth genus-one upper bound gives
the two exact genus values.
\end{proof}

\begin{proposition}\label{prop:remaining24-genus}
Every one of the 24 smooth-sliceness-open knots remaining
at the stated pre-split-module snapshot of the original 56 candidates has smooth four-ball genus
at most one. In particular, for each of these knots the exact
value of either four-ball genus is now equivalent to the
corresponding sliceness decision. The 23 locally flat sliceness-open
rows at that snapshot also all have topological four-ball genus at most one. Theorem~\ref{thm:split-phi6-0688} subsequently resolves one member of both sets, and Theorem~\ref{thm:cyclic-phi6-SR3} resolves three further members of both sets.
\end{proposition}
\begin{proof}
The roster is the original 34-row smooth-open list minus the
nine direct topological exclusions and the separate smooth
exclusion \texttt{19nh\_000000055}. The ten retained
one-switch witnesses in the list above, the two mixed-sign
pairs with unknot endpoints, and the eleven mixed-sign
pairs with verified or previously known ribbon endpoints
cover 23 distinct identifiers. The remaining identifier
\texttt{19ns\_244} has the smooth genus-one upper bound in the
genus-two table. The exact identifier join, including the
source and chosen crossing pair for each row, is in
\path{remaining24_genus_join_r42.csv}\hyperlink{dg-replay-L125}{\textsuperscript{\scriptsize\sffamily L125}}, with the checking script
\path{remaining24_genus_join_r42.py}\hyperlink{dg-replay-L126}{\textsuperscript{\scriptsize\sffamily L126}}. The topological-open list shares 22 of these rows and
additionally contains \texttt{17ns\_29}, which has smooth genus one in the genus-two table. The former locally flat-only row \texttt{19nh\_000000055} is now excluded by Theorem~\ref{thm:055-top-rho}. Hence the remaining extra row also has topological genus at most one. No sliceness
conclusion is implied by the upper bound alone.
\end{proof}

The same construction supplies relative definite cobordisms of
branched covers. If the incoming rational homology sphere bounds
a smooth rational ball, the subgroup of attaching-handle
combinations that have zero class in the incoming first homology
caps integrally and has intersection form obtained by restricting the
rational surgery pairing. Gluing to a hypothetical slice-disk cover
of the outgoing knot would require a diagonal embedding of this
integral subgroup when the relative form is definite. The
subgroup can be enlarged by taking the preimage of the incoming
disk-kernel metabolizer, but an obstruction then requires ruling out
every allowed choice.
Our bounded scan of 15,670 native same-sign change sets produced
105 distinct within-row simplified-diagram leads satisfying the
ordinary Alexander norm and signature screens. The 48 marked
endpoint constructions used in the initial relative replay include
small named ribbon knots and newly verified ribbon movies.
For their two-, three-, and four-fold covers all 144 restricted
integral forms embed into the corresponding diagonal lattice.
The computed enlargements for incoming metabolizers in the
selected lower-degree examples likewise give non-detections;
the large subgroup enumerations are kept open.

For independent surgery-matrix verification, a simpler
Reidemeister--Schreier calculation avoids reconstructing the
triangulated peripheral maps in the covering manifold. In the
marked base presentation add a generator for the branch meridian.
Its first $m-1$ lifted edges form the Schreier tree of the
cyclic cover and its last lift is killed by the branch filling.
Every crossing-circle meridian and longitude has branch height zero
and therefore lifts as a peripheral pair in each sheet. The
lifted relators and the killed tree edges give the abelian
relation matrix $R$. If $N$ is a basis of its rational nullspace,
and $A,L$ are respectively the rows of lifted circle meridians
and longitudes, then the transported-longitude matrix is
$LN(AN)^{-1}$, with the signed surgery coefficients subsequently
added to the diagonal. For the unknot incoming boundary this is
an integral presentation of the surgery pairing; for a general
rational-homology-sphere incoming boundary the rational form
restricts to the attaching-cycle lattice as above.
In all 72 native-cover calculations of degrees two through four,
the determinant agrees with the independent Alexander-resultant
roster, and all 34 overlapping triangulated-cover calculations
agree by explicit signed permutation of their matrices.
These are marked arithmetic checks, not proofs of sliceness.
The replay is in \path{crossing_cover_RS_r24.py}\hyperlink{dg-replay-L127}{\textsuperscript{\scriptsize\sffamily L127}} and
\path{crossing_RS_audit_r24_results.jsonl}\hyperlink{dg-replay-L128}{\textsuperscript{\scriptsize\sffamily L128}}.

\paragraph{Marked higher-cover diagrams and zero-labelled surgery
components.}
We reconstructed five six- or nine-component surgery diagrams for
three-fold branched covers by first redrawing the marked branch
unknot in the augmented crossing-circle diagram, then lifting a
spatial diagram in solid-torus coordinates. Numerical polygon
projection was used only to generate leads. The final certificates
are meridian-preserving combinatorial isomorphisms between canonical
retriangulations of the proposed link exterior and the independently
marked cyclic-cover construction. We checked the cusp maps,
oriented linking entries and the transported integral filling
coefficients and verified the filled homology. The five exact
matches correspond to \texttt{17nh\_0000497},\allowbreak \texttt{18nh\_00000957},\allowbreak \texttt{18nh\_00068958},\allowbreak \texttt{18nh\_13798702}, and \texttt{19nh\_000148734}.
The link diagrams and markings are in
\path{axis_exact_mark_r26_results.jsonl}\hyperlink{dg-replay-L129}{\textsuperscript{\scriptsize\sffamily L129}}.

There is also an alternative to eliminating zero labels by Kirby
slides. Write the framed surgery link as $L_I\cup L_J$, with the
character nonzero on the meridians of $L_I$ and zero on those of
$L_J$. The character extends over the closed manifold $Y_I$
obtained by surgery on $L_I$ alone, and over the remaining
two-handle cobordism $W$ from $Y_I$ to $Y$: the meridian and
the framed longitude of every zero-labelled component have trivial
image, by the surgery relations. Assume both $Y_I$ and its finite
cyclic cover associated with the character are rational homology
spheres. Then additivity of signature defects gives
\[
 \sigma(Y,\chi)=\sigma(Y_I,\chi|_{Y_I})
                 +\operatorname{sign}_{\chi}(W)-\operatorname{sign}(W).
\]
The first term is computed by the Cimasoni--Florens surgery
formula~\cite[Theorem 6.7]{CimasoniFlorens}, provided every nonzero
label is a unit modulo the order of the character. The ordinary
relative form is the Schur complement of the $I$-block of the
framing matrix. To compute the twisted form, construct the
unbranched cyclic cover of the link exterior from its marked
presentation, fill the lifts of the surgery slopes of $L_I$,
then evaluate the transported longitudes of the lifts of $L_J$
on the rational meridian basis. Adding the transported framings
gives the lifted handle-intersection matrix. Its character
eigenspace, computed by finite Fourier projection, is the twisted
relative form. For order two the difference vectors of pairs of
lifts give the anti-invariant form directly. In higher orders
the Hermitian Fourier form can be realified over a real cyclotomic
field; the realified signature and nullity are twice the complex
ones. These computations require acyclicity of the intermediate
cover in the stated sense; if it fails the test remains open.

The exact relative formula agrees with all nineteen recorded
nonzero/zero-label order-three handle-slide control calculations
(including repeated diagram choices). For the five new marked
three-fold surgery links we computed seven order-two representatives
on the allowed invariant character subgroups, with defect/nullity
pairs respectively $(-1,0)$, $(-1,0)$, $(-2,1)$,
$(1,0),(1,0),(0,1)$ and $(0,1)$, up to the marked orientation.
None exceeds the slice bound. One additional order-four
representative for \texttt{18nh\_00068958} gives $(-1,0)$.
The elementary two-primary linking pairings and deck invariance were
used to select the subgroups, rather than simply testing arbitrary
characters. The full composite-order test requires coprime
nonzero labels, and these limited results do not settle all
order-four or order-eight characters.
The exact data and independent arithmetic are in
\path{axis_cg_zero_cobordism_r26_results.jsonl}\hyperlink{dg-replay-L130}{\textsuperscript{\scriptsize\sffamily L130}},
\path{axis_cg_prime_zero_r26_controls.jsonl}\hyperlink{dg-replay-L131}{\textsuperscript{\scriptsize\sffamily L131}},
\path{axis_cg_q4_r26_results.jsonl}\hyperlink{dg-replay-L132}{\textsuperscript{\scriptsize\sffamily L132}} and
\path{cyclotomic_sparse_signature_r26.py}\hyperlink{dg-replay-L133}{\textsuperscript{\scriptsize\sffamily L133}}.

The intermediate rational-homology-sphere requirement can be relaxed
by restricting the handle-cycle space rather than attempting to invert
a singular meridian evaluation matrix. We describe this additional
implementation explicitly. Let $R$ be the abelianized relation matrix
of the (possibly unbranched covering) link exterior after filling
the nonzero-labelled components, and let $N$ have columns forming
a rational basis of $\ker R$. Let $A=\mu N$ and $B=\lambda N$ be
the lifted meridian and longitude evaluation matrices of the
remaining zero-labelled components.
The attaching-cycle space is
\[
 E=\{c:c^{\mathsf T}B\in\operatorname{rowspan} A\}
   =\ker((B\ker A)^{\mathsf T}).
\]
Indeed meridian filling gives the incoming closed three-manifold,
and precisely these combinations have zero class in its rational
first homology. For a column basis $X$ of $E$, choose $D$ satisfying
$A^{\mathsf T}D=B^{\mathsf T}X$. Then a rational intersection
matrix modulo the incoming boundary classes is
\[
 J=D^{\mathsf T}X+X^{\mathsf T}\operatorname{diag}(f_i)X.
\]
To see this, represent an attaching-cycle combination by a rational
two-chain in the incoming three-manifold and cap by the appropriate
sum of two-handle cores. Its longitude class in the link exterior
is expressed by the meridians with coefficients given by $D$.
Pairing with the second combination gives $D^{\mathsf T}X$,
and changing the preferred framing adds the second term.
Different choices of $D$ differ by the meridian-relation space,
which pairs trivially with the attaching-cycle space by
Poincar\'e duality. The image of the incoming second homology
is in the radical of the cobordism form, and the exact sequence
for the two-handle attachment identifies the quotient with $E$.
Thus $J$ computes the required signature even if it has a
radical. The replay checks the meridian-relation annihilation,
symmetry and deck invariance exactly. If the induced deck
matrix on $E$ is $T$, the character-eigenspace form can be
computed on the redundant span of the projected generators by
$\sum_{j=0}^{q-1}\zeta_q^j JT^j$ (changing the sign of $j$ merely
conjugates). The invariant part gives the ordinary signature
by transfer. For a prime-power character of order $q=p^a$,
the final character nullity is computed separately as
\[
 \frac{b_1(\widehat Y_q)-b_1(\widehat Y_{q/p})}{\varphi(q)}
\]
using the final unbranched covers; the rational cyclic
representation has equal multiplicities of the primitive
characters. This avoids inferring nullity from an intermediate
possibly non-acyclic cobordism. All nineteen earlier
order-three control signatures and nullities agree under this
generalized computation.
In particular the previously singular meridian evaluation
in the four-fold cover of \texttt{17nh\_0000497} is resolved:
the intermediate cover has first Betti number four, and
the sixteen-dimensional attaching-cycle restriction gives
$-1$ with nullity zero on both invariant order-five lines.
This is a non-detection, not a sliceness certificate.
The generalized proof is replayed by
\path{axis_cg_general_relative_r27.py}\hyperlink{dg-replay-L134}{\textsuperscript{\scriptsize\sffamily L134}};
\path{axis_cg_general_relative_controls_r27.jsonl}\hyperlink{dg-replay-L135}{\textsuperscript{\scriptsize\sffamily L135}} and
\path{axis_cg_nonacyclic_r27_results.jsonl}\hyperlink{dg-replay-L136}{\textsuperscript{\scriptsize\sffamily L136}} give the reported checks.

\paragraph{A reference-link reduction for nonprimitive meridian labels.}
Let \(L,L_0\) be oriented, indexed links with identical pairwise linking
numbers and identical integral surgery coefficients. Let \(\omega_i\ne1\)
be finite-order meridional values defining characters of both surgered
manifolds. Then, with the Casson--Gordon defect convention used above,
\[
 \sigma(S_L,\chi)-\sigma(S_{L_0},\chi_0)
 =\sigma_L(\omega)-\sigma_{L_0}(\omega).
\]
Indeed, use the maximal colouring, and choose the same signed plumbing
\(P\) constructed from the common linking numbers, as in Toffoli~\cite{ToffoliRho},
Proposition~4.18. Its marked boundary meridians and longitudes receive
the same representation in the two cases; choose the same extension to
\(P\). Apply the cut-and-paste formula of Toffoli's Theorem~3.9 to replace
\(-P\) by the common solid-torus filling. The contribution of the glued
cap and the ordinary Maslov triple index are identical for the two
exteriors: the latter depends on the ordinary peripheral kernels,
which are determined by the linking matrices. The twisted boundary
homology is zero on every torus because its meridian has nontrivial
monodromy, so both twisted Maslov indices vanish. Proposition~4.18
identifies the two initial rho invariants with minus the respective
multivariable signatures, and Proposition~2.8 converts the rho
convention to the defect convention. Subtracting gives the formula.
Grouping components with equal character values changes the maximal
colour signatures by the same linking-number term on both sides.
The underlying dependence of the link-exterior rho correction on the
linking matrix and the meridional character is also stated in
Toffoli\cite[Theorem~4.2.23]{ToffoliThesis}.
This argument does not extend without alteration to a zero meridional
value. In that case we first remove the zero-labelled surgery handles
by the relative-cobordism computation above.
The reference link can be chosen as the closure of a pure braid having
the prescribed pairwise linking numbers. Thus the potentially costly
primitive-label Kirby slides need only be performed on a small
reference link, not on the original lift diagram. We verify the
meridional assignment and the integer framed matrix on that reference
link and retain the actual and reference signature certificates.

All six additional primitive-character control calculations agree in
signature defect and final-cover nullity with the direct computation.
For the nonprimitive order-four character on the three-fold cover of
\texttt{18nh\_00068958}, the nonzero sublink and its reference have
multivariable signatures $6$ and $-9$, respectively. One actual
reference-link slide gives defect $-16$ for the reference, hence
$-1$ for the original sublink; the two relative signatures are both
$-3$, and the final nullity is zero. This is again a non-detection.
An independent direct slide of the actual surgery link, rather than
the reference link, gives the same defect and nullity.
The replay includes \path{cg_reference_nonunit_r28.py}\hyperlink{dg-replay-L137}{\textsuperscript{\scriptsize\sffamily L137}},
\path{reference_cg_controls_r28_results.jsonl}\hyperlink{dg-replay-L138}{\textsuperscript{\scriptsize\sffamily L138}} and
\path{axis_cg_Kstar_nonunit4_r28_results.jsonl}\hyperlink{dg-replay-L139}{\textsuperscript{\scriptsize\sffamily L139}}, and
\path{axis_cg_composite_hybrid_r28b_results.jsonl}\hyperlink{dg-replay-L140}{\textsuperscript{\scriptsize\sffamily L140}}.

For the marked five-fold covers of four additional knots the two
invariant order-eleven character orbits on each of the two-line
primary spaces were computed using the relative formula:
\[
\begin{array}{c|cc}
\text{identifier}&(\sigma,\eta)&(\sigma,\eta)\\\hline
17\mathrm{nh}_{0000497}&(-1,0)&(-1,0)\\
18\mathrm{nh}_{00000957}&(-1,0)&(-1,0)\\
19\mathrm{nh}_{000148734}&(1,0)&(1,0)\\
19\mathrm{nh}_{000021904}&(0,1)&(1,0)
\end{array}
\]
None violates the tested sliceness inequality. In the larger
order-eleven sector of \texttt{18nh\_00068958}'s five-fold cover, four pure reciprocal
eigenline representatives give two copies each of $(-1,0)$ and
$(-2,1)$, and twelve selected mixed representatives across the six
invariant half-order subgroup distributions give $(\pm1,0)$.
These mixed checks do not exhaust the full character group,
and order-$121$ characters remain outside this calculation.
See \path{axis_cg_roster5_r28_results.jsonl}\hyperlink{dg-replay-L141}{\textsuperscript{\scriptsize\sffamily L141}},
\path{axis_cg_split_sector_r28_results.jsonl}\hyperlink{dg-replay-L142}{\textsuperscript{\scriptsize\sffamily L142}}, and
\path{axis_cg_Kstar_mixed_r28b_results.jsonl}\hyperlink{dg-replay-L143}{\textsuperscript{\scriptsize\sffamily L143}}.

Further marked surgery presentations allow all eight order-three
orbits in the four-fold cover of \texttt{19nh\_010449461} (the B
identifier) to be tested: five give $(1,0)$, and the others give
$(0,1),(2,1),(-1,0)$. The unique order-three subgroup of each
cyclic order-nine primary group for \texttt{19nh\_000130563}
and \texttt{19nh\_000130564} gives $(1,0)$.
The respective two order-five orbit values for
\texttt{19nh\_000148734} are $(1,0),(1,0)$ and for
\texttt{19nh\_003185119} are $(1,0),(-1,0)$.
All of these are non-detections. In the eight-fold cover of
\texttt{18nh\_00000957}, both order-three and both order-five
invariant orbit representatives give $(-1,0)$; no claimed
sliceness conclusion follows. These computations use the exact
marked diagrams in \path{axis_exact_raw4_r28c_results.jsonl}\hyperlink{dg-replay-L144}{\textsuperscript{\scriptsize\sffamily L144}}
and \path{axis_exact_raw89_r28b_results.jsonl}\hyperlink{dg-replay-L145}{\textsuperscript{\scriptsize\sffamily L145}}, and the evaluations
in \path{axis_cg_roster4_r28_results.jsonl}\hyperlink{dg-replay-L146}{\textsuperscript{\scriptsize\sffamily L146}},
\path{axis_cg_roster4_130_r28_results.jsonl}\hyperlink{dg-replay-L147}{\textsuperscript{\scriptsize\sffamily L147}} and
\path{axis_cg_roster89_r28_results.jsonl}\hyperlink{dg-replay-L148}{\textsuperscript{\scriptsize\sffamily L148}}.

The four-fold marked diagram for \texttt{19nh\_000021904} was
recovered on a second canonical-triangulation attempt, and its two
order-five orbits give $(0,1)$ and $(2,1)$, respectively, also
non-detections. The presentation and the computation are recorded in
\path{axis_exact_retry_r29_results.jsonl}\hyperlink{dg-replay-L149}{\textsuperscript{\scriptsize\sffamily L149}} and
\path{axis_cg_roster4_021_r29_results.jsonl}\hyperlink{dg-replay-L150}{\textsuperscript{\scriptsize\sffamily L150}}.

For the larger-degree peripheral computation we use an integral
tree--cotree elimination on each triangulated cusp. In the dual
cellulation of the torus, contract a spanning tree of the
one-skeleton. The non-tree edge coordinates identify the lattice of
one-cycles with a free lattice: the discarded tree coefficients
are uniquely determined by the boundary-zero equations. Orient
the two-cells coherently and choose a spanning tree in their
adjacency graph using only non-tree edges. The face boundary
relations have signed incidence entries, so the latter tree
eliminates the face relations integrally by successive vertex
potentials. Exactly two edge coordinates remain; this is an
integral basis for cusp homology. The implementation checks
boundary-zero relations, both tree sizes, and the determinant
$\pm1$ of the original meridian--longitude pair in that basis.
Push-forward of a cover cycle is the literal sum of its oriented
edge images; conversion to the original peripheral basis is then
a two-dimensional unimodular calculation. This replaces the
dense cusp linear algebra without using a numerical shape
calculation. The twelve small-cover tests agree with the previous
exact peripheral computation, and the higher-cover surgery
matrices are checked against the independently computed
Reidemeister--Schreier matrices. See
\path{cover_tree_cotree_r29.py}\hyperlink{dg-replay-L151}{\textsuperscript{\scriptsize\sffamily L151}},
\path{crossing_cover_surgery_tree_r29_results.jsonl}\hyperlink{dg-replay-L152}{\textsuperscript{\scriptsize\sffamily L152}}, and
\path{cover_tree_audit_r29_results.jsonl}\hyperlink{dg-replay-L153}{\textsuperscript{\scriptsize\sffamily L153}}.

Eighteen additional marked surgery matrices agree with the independent
Reidemeister--Schreier calculation by explicit signed permutations
(\path{cover_tree_audit_r30_results.jsonl}\hyperlink{dg-replay-L154}{\textsuperscript{\scriptsize\sffamily L154}}).

\paragraph{Additional bounded follow-up.}
The degree-five and degree-nine marked-cover computations produced
22 completed defect/nullity pairs $(0,0)$; of 23 additional
requests, 15 produced $(0,0)$ and eight remained open. At the
alternative character angle with value $-1$, 40 calculated pairs
consisted of 20 instances of $(0,0)$, 16 of $(-1,1)$, and four
of $(1,1)$. At the angle $i$, 39 pairs were $(0,0)$ and one
calculation remained open. The labels are retained literally in
\path{axis_full_higher_rho_r40_results.jsonl}\hyperlink{dg-replay-L155}{\textsuperscript{\scriptsize\sffamily L155}},
\path{axis_full_higher_rho_resume_r40_results.jsonl}\hyperlink{dg-replay-L156}{\textsuperscript{\scriptsize\sffamily L156}},
\path{axis_full_higher_alt_theta_r40_results.jsonl}\hyperlink{dg-replay-L157}{\textsuperscript{\scriptsize\sffamily L157}}, and
\path{axis_full_higher_i_r40_results.jsonl}\hyperlink{dg-replay-L158}{\textsuperscript{\scriptsize\sffamily L158}}. The absolute defects
in these completed checks do not exceed the corresponding
slice bounds. They do not cover all metabolizers or characters.
For the large fourth-cover presentation of
\texttt{19nh\_000084344}, the completed alternative-character
calculations gave zero; further marked computations timed out.
The eight new order-search rows gave two simple-branch leads and
six bounded non-detections; the subsequent eleven rows were
bounded non-detections. A branch presentation lead is not itself
a signature certificate. See \path{axis_full_alt_rho_r41_results.jsonl}\hyperlink{dg-replay-L159}{\textsuperscript{\scriptsize\sffamily L159}},
\path{axis_full_high_even_norm_r41_results.jsonl}\hyperlink{dg-replay-L160}{\textsuperscript{\scriptsize\sffamily L160}},
\path{eight_order_base_r40_results.jsonl}\hyperlink{dg-replay-L161}{\textsuperscript{\scriptsize\sffamily L161}}, and
\path{eight_order_more_r41_results.jsonl}\hyperlink{dg-replay-L162}{\textsuperscript{\scriptsize\sffamily L162}}.

In the genus-upper-bound searches, the fifteen and seven
additional redraw rows did not yield a new verified endpoint.
The eleven later longer endpoint searches gave nine ribbon
endpoint leads and two bounded non-detections; only the marked,
replayed or previously documented endpoints are used above.
Four further tower-endpoint disk searches were non-detections.
The logs \path{paired_redraw_genus_r41_results.jsonl}\hyperlink{dg-replay-L163}{\textsuperscript{\scriptsize\sffamily L163}},
\path{paired_redraw_top_r42_results.jsonl}\hyperlink{dg-replay-L164}{\textsuperscript{\scriptsize\sffamily L164}},
\path{paired_long_endpoint_r42_results.jsonl}\hyperlink{dg-replay-L165}{\textsuperscript{\scriptsize\sffamily L165}}, and
\path{tower_named_endpoint_disk_r42_results.jsonl}\hyperlink{dg-replay-L166}{\textsuperscript{\scriptsize\sffamily L166}} preserve
these results. No ribbon disk for a still-open original candidate
or a concordant upper is certified by these searches.

A second acceleration reduces the Fourier form before computing
its inertia. For a character of prime-power order $q=p^a$, with
rational deck matrix $T$ satisfying $T^q=I$, use the operator
\[
  P=pI-\sum_{j=0}^{p-1}T^{jq/p}.
\]
Its image is the primitive $q$-isotypic rational subspace,
and $P^2=pP$. Choose successive standard basis vectors whose
$P$-images are outside the span of previously selected cyclic
modules; adjoining the first $\varphi(q)$ powers of $T$ on each
selected image increases the rational basis dimension by
$\varphi(q)$, since $\Phi_q$ is irreducible. This gives a
direct sum of cyclic primitive modules. Their projections to
the chosen complex eigenspace form a basis of that eigenspace.
Consequently only the selected rows and columns of
$\sum_j\zeta_q^jJT^j$ are required for the Hermitian inertia;
the scaling introduced by projection is positive.
The proof and the rational-basis rank checks are implemented in
\path{axis_fourier_compact_r30.py}\hyperlink{dg-replay-L167}{\textsuperscript{\scriptsize\sffamily L167}}; fifteen prior relative
signature computations agree with the dense eigenspace form.

The marked representative tests in the nine-fold and eight-fold
covers have the following results. The values are again (defect, nullity).
\begin{center}
\small
\begin{tabular}{@{}lclc@{}}
\toprule
Knot & Cover degree & Character representatives & Value(s)\\
\midrule
\texttt{17nh\_0000497} & 9 & Both invariant order-19; order-2 & $(-1,0)$ each\\
\texttt{18nh\_00000957} & 9 & Both invariant order-19; order-2 & $(-1,0)$ each\\
\texttt{17nh\_0000497} & 8 & Four further order-3 and order-5 & $(-1,0)$ each\\
\texttt{19nh\_000148734} & 9 & Order-2 & $(0,1)$\\
\texttt{19nh\_003185119} & 9 & Order-2 & $(1,0)$\\
\texttt{19nh\_000021904} & 9 & Order-2 & $(0,1)$\\
\bottomrule
\end{tabular}
\end{center}
These are non-detections.

\begin{proposition}\label{prop:three-uniform-diagonal}
For the three specific marked definite unknot crossing-circle
presentations used for \texttt{17nh\_0000497},\allowbreak \texttt{18nh\_00068958}, and \texttt{19nh\_000006042},
the associated cyclic-cover surgery lattices admit full-rank
equivariant embeddings into diagonal lattices of the same sign
in every cyclic degree. Consequently these particular definite
traces cannot give a diagonal-embedding obstruction to sliceness
by increasing the cover degree.
\end{proposition}
\begin{proof}
Use the variable $t$ in the Laurent ring, with star denoting
transpose and the involution $t\mapsto t^{-1}$. In the respective
marked circle orders, direct lifted-relator calculation gives
$Q(t)=\varepsilon E(t)E(t)^*$ with
\[
\begin{array}{c|c|c}
K&\varepsilon&E(t)\\ \hline
\texttt{17nh\_0000497}&+1&
\begin{pmatrix}0&-t^4+t^3+t^2\\1&-t^3+2t^2-1\end{pmatrix}\\[2pt]
\texttt{18nh\_00068958}&-1&
\begin{pmatrix}0&t^2-3t+1\\-t^2-t+1&-t^3+t^2+t-1\end{pmatrix}\\[2pt]
\texttt{19nh\_000006042}&+1&
\begin{pmatrix}
0&0&-t^3+t^2+t\\
t-1&1&t^3-2t^2+1\\
t&0&-t^4+2t^3-t
\end{pmatrix}
\end{array}
\]
Here the marked base link group comes from the augmented native
PD; the preferred heights are zero on the crossing-circle
meridians and one on the branch unknot meridian. Append the
latter generator with its defining relation and remove its
lifted edges by the gauge row. The exact Laurent Fox row of a
zero-height word is the sum of its directed lifted edges:
a letter $x_i$ entering at height $s$ gives $t^se_i$; an inverse
letter gives $-t^{s-h_i}e_i$. For each marked crossing-circle
longitude we express this row as an integral Laurent combination
of the relator and gauge rows and the marked meridian rows.
Its coefficients on the latter rows form the corresponding
row of $Q$ after addition of the signed framing. All identities
are verified entry by entry by \path{laurent_replay.py}\hyperlink{dg-replay-L168}{\textsuperscript{\scriptsize\sffamily L168}}; fresh
canonical triangulations verify the marked base cusp
identification and the actual signed filling meridian maps.

Reduction modulo $t^m-1$ gives the finite cyclic
Reidemeister--Schreier row identities: the lifted branch-meridian
cycle is killed by the branched filling, and the other
meridians are the meridians of the lifted link exterior in
$S^3$. Thus the cyclic-shift matrices of the entries of $E$
give an integral factorization of the actual finite surgery
matrix (with the displayed sign). The three determinants,
up to signs and powers of $t$, have factors $t^2-t-1$,
$(t^2-3t+1)(t^2+t-1)$ and $t^2-t-1$, respectively.
All roots are real and different from $1,-1$, so none is a
root of unity. The circulant factor is consequently invertible
over the rationals in every finite cyclic degree, and is
an integral equivariant full-rank lattice embedding.
The result is a uniform non-detection for these presentations,
not a sliceness certificate or an assertion about other definite
fillings.
\end{proof}

\begin{proposition}\label{prop:onecircle-cap-uniform}
The 24 specified one-circle definite traces with the marked
one-band ribbon endpoint caps recorded in
\path{all_power2_scalar_certificates.jsonl}\hyperlink{dg-replay-L169}{\textsuperscript{\scriptsize\sffamily L169}} all have a
full-rank integral diagonal embedding of their capped
intersection lattice in every cyclic branched degree $2^j$,
$j\geq 1$. Increasing the degree within this tower
cannot produce a Donaldson diagonal-embedding obstruction
using one of these particular capped fillings.
\end{proposition}
\begin{proof}
Put $\Lambda=\mathbb Z[t^{\pm1}]$,
$\Lambda_m=\Lambda/(t^m-1)$, with the standard integral
pairing on its basis $1,t,\ldots,t^{m-1}$ and involution
$t^*=t^{-1}$. The incoming endpoint $J$ is a ribbon knot
with a specified one-band movie to the two-component unlink.
The cyclic branched cover of this ribbon disk is a rational
homology ball for $m=2^j$. The marked crossing circle lifts
to $m$ integral two-handles, and the rational pairing of
these handles is the specialization of a scalar Laurent
rational form $Q$. The ordinary lifted Fox relators, branch
meridian filling and crossing-circle meridian filling,
followed by the band relation with its Wirtinger transport,
give a presentation $D$ of the first homology of the
cyclic branched ribbon cap over $\Lambda_m$. Denote the
attaching longitude by $a$. The long exact sequence of
the pair identifies the free intersection lattice of the
cap with attached handles with
\[
  L_m=\{x\in\Lambda_m:xa=0\text{ in }\operatorname{coker}(D_m)\},
\]
carrying the restricted rational pairing $Q_m$. Indeed the
relative generators are the two-handle cores and the boundary
homomorphism sends them to the attaching classes in the
incoming cap. The cap has vanishing rational second homology,
so this identifies the free second homology integrally, not
merely a rational vector space.

For each recorded marked presentation the Laurent
relator identity gives
\[
 Q=\varepsilon\frac{gg^*}{ff^*},\qquad\varepsilon\in\{1,-1\},
\]
with $f,g$ integral Laurent polynomials nonzero at all
$2$-power roots. The same is true of the denominators in
the rational relator identities. This last check consists
of divisibility tests by $t-1$ and $t^{2^i}+1$ up to the
degree after removal of Laurent units. For eight records
$f=1$, so $x\mapsto gx$ gives the required embedding.
For fifteen records the certificate gives an integral
functional from $\operatorname{coker}D$ to
$\Lambda/(fb_0)$ taking $a$ to $nb_0$, where $b_0=1$
or $t^2-t+1$ and $n$ is a nonzero integer. Thus $x\in L_m$
implies $nx\in f\Lambda_m$, by injectivity of multiplication
by $b_0$ on $\Lambda_m$. Each recorded $n$ is coprime
to the finite order of $\Lambda_m/(f)$, uniformly for
$m=2^j$. For an odd prime $p\mid n$ this follows by factoring
$f$ over $\mathbb F_p$, omitting the factor $t$, and checking
$t^{2^{v_2(p^d-1)}}\ne1$ modulo each irreducible factor of
degree $d$. For $p=2$ check $f(1)$ odd. Consequently
$x=fy$ with $y\in\Lambda_m$.

For the remaining row, \texttt{19nh\_000941086} at crossing
zero, the functional takes $a$ to $h=t^2+1$ in
$\Lambda/(f)$ with $f=2t^4-5t^3+7t^2-5t+2$ and
$g=t^4-t^2+1$. Its representative on the three reduced
generators is
\[
 (2t^3-3t^2+4t-1,\ t^3-2t^2+3t-1,\ t^2+1).
\]
The recorded exact row equations verify this functional.
Here $g=(3t^2-5t+3)h-f$, so $hx\in f\Lambda_m$
implies $gx\in f\Lambda_m$ directly. In all cases define
$y'$ uniquely by $fy'=gx$; this is an integral map on $L_m$,
injective since $f$ and $g$ are nonzero at the relevant
roots. The norm identity gives
$\langle x,Q_m x'\rangle=\varepsilon\langle y',y''\rangle$
for the respective images $y',y''$ (equivalently commute
the circulant operators and their adjoints). The rank is
$m$. This proves the claimed embeddings.

The marked native augmented diagrams, exact signed filling
identifications, unlink tests, transport words, rational
and integral Laurent row certificates and finite
Reidemeister--Schreier checks are recorded with the scripts
\path{all_power2_scalar_r1.py}\hyperlink{dg-replay-L170}{\textsuperscript{\scriptsize\sffamily L170}} and
\path{all_power2_A0_r1.py}\hyperlink{dg-replay-L171}{\textsuperscript{\scriptsize\sffamily L171}}. This is a limitation of these
specific definite traces with these particular caps; it is
not a proof of sliceness of any of the original knots, and
does not rule out a different filling or a different
obstruction.
\end{proof}

\begin{corollary}\label{cor:multi-cap-uniform}
Thirteen further specified definite traces with two or
three crossing circles and actual marked ribbon endpoint
caps have full-rank integral diagonal embeddings in every
$2$-power branched-cover degree. Together with
Proposition~\ref{prop:onecircle-cap-uniform}, this gives
37 of 43 particular marked cap traces for which the
entire $2$-power tower of these embedding tests is a
non-detection.
\end{corollary}
\begin{proof}
With $c$ crossing circles, retain the cap presentation
$D$ and the ordered attaching longitude classes $a_j$.
The same pair exact sequence identifies the lattice
with $X_m=\{x\in\Lambda_m^c:\sum_jx_ja_j=0\}$.
Its form is the specialization of a marked Hermitian
Laurent rational matrix $Q$. For the thirteen records
we verify an exact identity
\[
 Q=\varepsilon E^*E,
\]
where $E$ is square, and its determinant and
denominators are nonzero on all $2$-power roots.
For each row write $E_{ij}=A_{ij}/f_i$ with
$A_{ij},f_i\in\Lambda$. When $f_i$ is not a unit,
the exact Laurent certificates give a functional
from the presented cap module to $\Lambda/(f_ib_i)$
which sends $a_j$ to $n_i b_i A_{ij}$. Here $b_i$
does not vanish on the relevant roots and multiplication
by $n_i$ is an automorphism of the finite
$\Lambda_m/(f_i)$. Thus for $x\in X_m$ we have
$\sum_j A_{ij}x_j\in f_i\Lambda_m$ by the
same cancellation as in Proposition~\ref{prop:onecircle-cap-uniform}.
Therefore $E_mx$ is integral for every $x\in X_m$.
Its injectivity and pairing identity follow from
$\det E_m\ne0$ and $Q_m=\varepsilon E_m^*E_m$.
Multiplication by the circulant entries intertwines
the cyclic deck actions; the diagonal lattice has
deck action by cyclic permutations of the $c$
blocks of $m$ coordinates.

The exact marked records are:
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Knot & Crossing sets (zero-based native indices)\\\midrule
\texttt{18nh\_00000957}& $(3,7),(3,8),(7,14),(8,12)$\\
\texttt{19nh\_000006042}& $(6,7),(6,8),(6,9)$\\
\texttt{19nh\_000084344}& $(7,12)$\\
\texttt{19nh\_000132172}& $(3,7),(3,8)$\\
\texttt{19nh\_020746102}& $(12,17)$\\
\texttt{19nh\_146789683}& $(1,11,15),(1,15,18)$\\\bottomrule
\end{tabular}
\end{center}
The file \path{multi_cap_laurent_certificates.jsonl}\hyperlink{dg-replay-L172}{\textsuperscript{\scriptsize\sffamily L172}}
records each matrix identity, all row functionals,
the original cap presentation and the unit-elimination
steps. In particular the raw relators, peripheral
words, and arc ownership were independently recovered
from the marked augmented PD and matched to those in
the cap certificates. In the last three records $E$
has integral Laurent entries directly. This addresses
only these fillings and not the possibility of other
obstructions to the original knots' sliceness.
\end{proof}

\paragraph{Equivariant diagonal embeddings of capped traces.}
Retaining the deck action is a potentially stronger
necessary condition than ordinary diagonal embeddability.
In the marked degree-$m$ cover, $m=2^j$, of a particular
ribbon endpoint cap, attach the lifted crossing-circle
two-handles. If the resulting definite filling $W$ has
outgoing boundary the cover of a smoothly slice knot,
glue the opposite of the branched slice-disk cover
along the marked boundary. Both branched disk covers
are mod-two homology balls. The cap with the attached
two-handles has odd finite first homology, and rational
Mayer--Vietoris identifies the rank of its free
intersection lattice with that of the closed manifold's
definite lattice. Integral Mayer--Vietoris gives odd
finite first homology for the closed manifold.
Donaldson's definite-form theorem
\cite{DonaldsonOrientation} makes the latter lattice
diagonal. The deck actions extend over both disk covers,
and agree on the marked boundary, up to choosing the
inverse generator consistently. Therefore the inclusion
of $H_2(W)/\mathrm{tors}$ into the diagonal lattice
intertwines the deck action with an integral
automorphism of the signed diagonal lattice, which
must be a signed permutation. This uses the branched
deck transformations, not a hypothesis that the
original knot is slice equivariantly with respect
to a separate symmetry.

For the finite test let $H$ be the capped intersection
matrix and $X$ the integral basis of the kernel of
the attaching classes. One may obtain $X$ without
expanding the Smith transformation matrices. Write
$D$ for the cap relation matrix; if $H_0$ is a
full row Hermite basis of its relation lattice, and
$L$ is the attaching longitude matrix, put
$C_0=H_0^{-T}L^T$. For the common denominator $d$
of its entries, the row Hermite basis $B_0$ of
$\binom{dI}{dC_0}$ gives the kernel lattice
\[
 X\mathbb Z^n=dB_0^{-1}\mathbb Z^n.
\]
In fact the original integral condition is
$C_0x\in\mathbb Z^k$, and the new condition
$B_0x\in d\mathbb Z^n$ is equivalent to it
together with $x\in\mathbb Z^n$. Compute the
actual cyclic block shift $J_m$ on the lifted
two-handles. The matrix
$T=X^{-1}J_mX$ is integral and satisfies
$T^m=I$, $T^THT=H$.

With $M=\pm H$ positive definite, an integral
full-rank diagonal embedding is represented by
$E E^T=M$. The columns of $E$ are an orthonormal
basis of unit covectors relative to $M^{-1}$.
Equivariance is equivalent to
$E^{-1}T^TE$ being a signed permutation.
An exhaustive rational lattice enumeration
finds the norm-one covector lines up to sign,
then forms their $T^T$-orbits.
An equivariant orthonormal basis must be a
union of full orbits, mutually orthogonal both
within and between orbits. The exact clique
search over orbits tests this requirement;
a bounded unfinished enumeration never
certifies nonexistence.

For the six residual multi-circle traces not
settled for the entire tower by
Corollary~\ref{cor:multi-cap-uniform}, all
eighteen tests in degrees $2,4,8$ give an
explicit equivariant embedding:
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}\toprule
Knot & Crossing set & \multicolumn{3}{c}{Unit lines}\\
 & & $m=2$ & $m=4$ & $m=8$\\\midrule
\texttt{18nh\_00000957}&$(0,7,12)$&6&16&80\\
\texttt{18nh\_00341340}&$(0,12)$&4&12&72\\
\texttt{19nh\_000084344}&$(12,16)$&4&12&72\\
\texttt{19nh\_000132172}&$(7,15)$&4&12&72\\
\texttt{19nh\_020746102}&$(8,17)$&4&8&16\\
\texttt{19nh\_020746102}&$(8,18)$&4&8&16\\\bottomrule
\end{tabular}
\end{center}
These are non-detections, not a claim that every
possible definite filling embeds equivariantly.
The actual capped lattices, deck matrices, unit
orbits and explicit embeddings in
\path{specific_cap_equivariant_2_4_8.jsonl}\hyperlink{dg-replay-L173}{\textsuperscript{\scriptsize\sffamily L173}}
were independently checked by the identities
$E E^T=M$, $T^TE=EP$, $P^TP=I$.
In degree 16 the four cases \texttt{19nh\_000084344},\allowbreak \texttt{19nh\_000132172} and the two indicated \texttt{19nh\_020746102} traces also give explicit equivariant embeddings (272, 272, 32, and 32 unit lines); the two other degree-16 searches remain open after timeouts. The positive witnesses in \path{specific_cap_equivariant_16.jsonl}\hyperlink{dg-replay-L174}{\textsuperscript{\scriptsize\sffamily L174}} pass the same independent matrix checks. For the four reciprocal-$pq$ rows in this table
we additionally checked both split eigenline
representatives at $5$ in degrees four and eight
using exact $\mathbb Q(\zeta_5)$ Fox determinants
and factorization: all sixteen polynomials are
norms. For \texttt{19nh\_020746102} the cyclic
order-nine homology groups in degrees four,
eight and sixteen have a unique order-three
character line; each exact $\mathbb Q(\zeta_3)$
representative gives a norm. These calculations
do not supply a new non-norm condition to
combine with the respective embedding tests.
The exact marked character inputs and
factorizations are in \path{q5_exact_cap_r4.jsonl}\hyperlink{dg-replay-L175}{\textsuperscript{\scriptsize\sffamily L175}}
and \path{q3_exact_020746102_r4.jsonl}\hyperlink{dg-replay-L176}{\textsuperscript{\scriptsize\sffamily L176}}.

\paragraph{Alternative caps and generalized twist presentations.}
For the six residual particular traces in the preceding table,
we tested at most 5,000 additional coherent band specifications
per trace (paths of length at most four, twists of absolute
value at most two). Ten further actual band fissions to the
two-component unlink were retained for each trace. At degrees
four and eight the canonical column Hermite normal form of
each attaching-cycle lattice equals that of its original cap.
Thus the 60 additional caps give 120 exact same-lattice checks,
not a new distinct capped lattice or a claim of exhaustive
cap classification. The records and the replay are in
\path{alternate_cap_nd.md}\hyperlink{dg-replay-L177}{\textsuperscript{\scriptsize\sffamily L177}}.

For nine of the ten unresolved reciprocal-$pq$ knots, we
also obtained seventeen marked presentations by a single
zero-algebraic-winding four-strand full twist on the unknot.
The native filling slopes and cusp markings are explicit.
In every case the scalar rational Laurent surgery matrix is
\[
 Q(t)=\pm(t^4-3t^2+1)t^{-2}
     =\pm(t^2+t-1)(t^{-2}+t^{-1}-1).
\]
This integral factorization is nonvanishing at roots of
unity, and yields a diagonal equivariant embedding on
specialization in every applicable degree. These generalized
twists therefore do not provide new diagonal-lattice obstructions
by themselves. The marked diagrams and exact Laurent
computations are in \path{base_records_r1.jsonl}\hyperlink{dg-replay-L178}{\textsuperscript{\scriptsize\sffamily L178}} and
\path{laurent_r1.jsonl}\hyperlink{dg-replay-L179}{\textsuperscript{\scriptsize\sffamily L179}}. The tenth row, \texttt{19ns\_244}, has one additional literal
four-strand braid cancellation certificate (inverse full twist
followed by the original twist) with an unknot endpoint and a
zero-linking crossing circle. Two other candidate paths remain
open after the diagram comparison failed. Its canonical
marked complement comparison is not asserted. See
\path{v6r5_generalized4_19ns_244_literal.jsonl}\hyperlink{dg-replay-L180}{\textsuperscript{\scriptsize\sffamily L180}}.

\paragraph{Other marked relative endpoint searches.}
Across all 24 smooth-open sources, the two- and four-strand
zero-winding twist screen produced 1,876 and 4,416 actual
twisted PD records. Of these, 4,457 fail the Alexander norm
test, 1,250 exceed the diagram-size bound, 82 are duplicate
diagrams, six match previously known diagrams and 497
distinct diagrams pass the norm and ordinary signature screen.
The endpoint count includes ten unknot diagrams. We tested
the first at most eight nontrivial endpoints ordered by
diagram size for each source: 177 diagrams in total.
Of 280,697 band specifications, 174,168 were actually tested
within the limits, giving 83 confirmed one-band ribbon endpoint
movies. For 77 of those on fourteen source knots, the inverse
twist is independently identified by a signed marked filling.
Six additional endpoint movies on the satellite
\texttt{19ns\_244} have no such canonical identification;
they are kept open. Neither a diagram satisfying the norm
test nor a marked twist to a ribbon endpoint constitutes a
concordance or a slice disk for the original knot.
The 24 per-source screen and endpoint records, count
manifest, and replay drivers are in
\path{generalized4/endpoint_notes/}\hyperlink{dg-replay-L181}{\textsuperscript{\scriptsize\sffamily L181}}.

\begin{proposition}\label{prop:generalized-twist-d-zero}
For the nine determinant-one rows
\[
\begin{array}{lll}
\texttt{17nh\_0000497},&\texttt{18nh\_00000957},&\texttt{18nh\_00341340},\\
\texttt{19nh\_000006042},&\texttt{19nh\_000021904},&\texttt{19nh\_000084344},\\
\texttt{19nh\_000132172},&\texttt{19nh\_000148734},&\texttt{19nh\_003185119},
\end{array}
\]
the spin correction term of the double branched cover is zero.
For \texttt{18nh\_00584034}, with double-cover first homology
$\mathbb Z/25$, the correction terms vanish on the spin
structure and all four nonzero order-five translates.
These are correction-term non-detections, not slice certificates.
\end{proposition}
\begin{proof}
For each of the 77 genuinely marked relative endpoints above,
the two-fold Reidemeister--Schreier calculation gives its
signed rational intersection pairing and the attaching
classes in the incoming first homology. All 77 calculations
are exact; the independent Alexander determinants agree
with the ratio of the incoming and outgoing homology orders.
The files \path{endpoint_definite_m2_r13.jsonl}\hyperlink{dg-replay-L182}{\textsuperscript{\scriptsize\sffamily L182}} and
\path{endpoint_d_verified_r14.json}\hyperlink{dg-replay-L183}{\textsuperscript{\scriptsize\sffamily L183}} include the data and
a separate verification of the native double-cover first
homology.

The scalar Laurent forms of the marked unknot presentations
specialize to positive or negative $I_2$ at degree two
(the factor $t^2+t-1$ evaluates to units at $1,-1$).
Seven of the nine determinant-one rows have both signs
from such presentations. For the other two, the opposite
sign is supplied by one of the new actual ribbon endpoints.
More generally, an actual ribbon endpoint has a smooth
rational-ball double branched cover with handle indices at
most two. Attaching the two lifted handles gives a filling
$W$ whose second homology is free and whose first homology
is a quotient of that of the outgoing boundary, since
the dual relative handles start at index two. For an
integral homology sphere this gives $H_1(W)=0$ and a
unimodular rank-two intersection lattice, hence $\pm I_2$
when definite. The correction-term inequality in
\cite[Theorem 9.6]{OSAbsolute} with characteristic square
$\pm2$ gives $d\le0$ for the positive filling and $d\ge0$
for the negative one. The exact signs, in the native
orientation, are recorded for each row and yield all nine
spin zeros.

For \texttt{18nh\_00584034}, the two particular marked
ribbon endpoints give opposite definite signs; their
incoming first homologies are both cyclic. The actual
attaching classes, reduced into the unique cyclic quotient
defining the incoming ribbon-ball first homology, give
$H_1(W)=\mathbb Z/5$ for both signs. The free integral
attaching-cycle lattice is computed using the Smith
kernel of this quotient map, not by assuming that classes
in the incoming rational ball are zero integrally.
Both restricted lattices are unimodular of rank two
and of the specified signs. In the outgoing cyclic
group of order 25, the torsion cohomology of either
filling injects into the unique order-five subgroup,
as in Lemma~\ref{lem:0929-d-profile}. Conjugation places
the affine restriction image at the spin coset and
torsion translations preserve a characteristic square
of $\pm2$. Applying the opposite inequalities on the
same five labels forces zero there.

The other relative traces do not yield a new nonzero
correction term by this calculation. In particular the
computed values above cannot alone obstruct smooth
sliceness. They also explain why a nonzero ordinary
surgery correction term cannot be obtained from the
marked $-1$ surgery presentation of
\texttt{19nh\_000148734} described in the accompanying
diagram records, independently of the unresolved full
knot Floer completion of its surgery knot.
\end{proof}

\begin{corollary}\label{cor:kstar-double-profile-zero}
For $K_*=\texttt{18nh\_00068958}$, the double-cover
correction terms vanish on the unique order-five subgroup
of $H^2(\Sigma_2(K_*))=\mathbb Z/25$, centered at spin.
\end{corollary}
\begin{proof}
Two new negative-definite relative ribbon endpoint
constructions give $H_1(W)=\mathbb Z/5$ and integral
intersection lattice $-I_2$. Thus the same torsion-translation
argument of Proposition~\ref{prop:generalized-twist-d-zero}
gives $d\ge0$ on all five labels. Two positive-definite
relative constructions instead give $H_1(W)=0$ and actual
integral lattice
\[
 Q=\begin{pmatrix}2&-3\\-3&17\end{pmatrix}.
\]
For the integral vector $x=(-1,0)^T$, $Qx=(-2,3)^T$
is characteristic and has square $x^TQx=2$.
Its class in the outgoing discriminant group is zero,
so it restricts to the unique spin structure. The
positive-filling inequality gives $d(\mathfrak s_0)\le0$.
In the other four order-five labels the direct
Kauffman-state enumeration in both shadings gives no
candidate positive tower degree after parity and
conjugation filtering (the maximum is zero).
Consequently $d\le0$ there as well. See
\path{endpoint_definite_m2_r13.jsonl}\hyperlink{dg-replay-L184}{\textsuperscript{\scriptsize\sffamily L184}} and
\path{state_d/roster_states_r1.jsonl}\hyperlink{dg-replay-L185}{\textsuperscript{\scriptsize\sffamily L185}}.
These exact values do not obstruct the sliceness of $K_*$.
\end{proof}

The same Kauffman-state necessary test was evaluated on all
24 smooth-open rows in both shadings at the first marked
base corner, with 372,172 total state evaluations.
All 58 algebraic metabolizer instances (counting each shading
separately) retain zero as a possible correction term at every
required label. This is a state-degree non-detection, not a
computation of the full Floer differential. A further all-corners replay
on fourteen rows, in both shadings, evaluated
14,678,768 additional state degrees with the
verified same-shading label transport. All 28
row/shading instances retain a compatible metabolizer
and none gives an additional obstruction.
See \path{state_d/allcorners_r2.jsonl}\hyperlink{dg-replay-L186}{\textsuperscript{\scriptsize\sffamily L186}}.

\paragraph{All two-power covers of the marked relative endpoints.}
The 77 marked endpoint records also admit exact lattice
non-detection certificates in every cyclic degree $m=2^j$,
$j\geq1$. Forty have integral scalar Laurent pairing
$Q=\epsilon E^*E$ already before the cap calculation.
Two more have this form after the marked cap calculation.
The remaining 35 have $Q=\epsilon(g/f)^*(g/f)$ and
a genuine ribbon-cap quotient certificate. Here the star
is the involution $t\mapsto t^{-1}$ and $\epsilon=\pm1$.

To explain the latter certificate, write
$R_m=\mathbb Z[t,t^{-1}]/(t^m-1)$. The attaching cycle
$x\in R_m$ of the capped trace has $ax=0$ in the
specialized cap Alexander module, with marked attaching element
$a$. An integral Laurent quotient functional takes $a$ to
$s b_0$ modulo $F=f b_0$. Consequently its specialization
gives $s b_0x=f b_0y$ in $R_m$ for some $y\in R_m$.
None of $b_0,f,g$ vanishes at any two-power root of unity,
so multiplication by $b_0$ is injective on the torsion-free
abelian group $R_m$. Thus $sx=fy$.
For each prime $\ell$ dividing the nonzero integer $s$,
the exact certificate checks that $f$ is coprime to
$t^m-1$ modulo $\ell$ for every $m=2^j$:
for $\ell=2$ this means $f(1)\ne0$ modulo two;
for odd $\ell$ each nonzero root of each irreducible
factor of degree $d$ has order dividing $\ell^d-1$,
and the check excludes orders dividing its largest
two-power divisor. Factors $t$ are harmless.
Hence $\ell$ does not divide the finite cokernel order
of multiplication by $f$ on $R_m$.
Multiplication by $s$ is invertible on that cokernel,
and $sx\in fR_m$ implies $x\in fR_m$.
The map $x\mapsto g(x/f)$ is therefore integral,
injective and deck-equivariant on the actual attaching
cycle lattice. Its pullback of the signed standard
diagonal pairing is precisely the Laurent form $Q$.
For the integral cases multiplication by $E$ gives
the corresponding embedding directly.

All 77 certificates were replayed, including the
marked endpoint band, cap Fox presentation, attaching
relation and functional identity for each nonintegral
case. See \path{generalized4/cap_notes/}\hyperlink{dg-replay-L187}{\textsuperscript{\scriptsize\sffamily L187}} and
\path{generalized4/cap_verify_r15.log}\hyperlink{dg-replay-L188}{\textsuperscript{\scriptsize\sffamily L188}}.
The resulting diagonal embeddings mean that the
nonembedding obstruction applied to these particular
capped traces cannot detect a contradiction in any
two-power degree. They do not produce a slice disk or
exclude stronger obstructions or different caps.

\paragraph{Signed tests on the generalized twist covers.}
The sixteen marked presentations in each of degrees three
and four, nine in degree five, and seven in degree seven
give forty-eight marked zero-surgery-cover diagrams. In each case
an independent partial-filling comparison with the native
cyclic knot exterior preserves both the lifted meridian and
the longitude up to signs. The exact character tests at the
specified primitive free-meridian roots are summarized below;
each computation includes its twisted nullity, which is zero
in all 1,308 entries.
\[
\begin{array}{c|r|r|r|r}
m&\text{character modulus}&\text{presentations}&
 \text{evaluations}&\text{surviving isotropic evaluations}\\\hline
3&2&16&64&64\\
3&4&16&256&64\\
4&5&16&400&144\\
5&11&9&189&189\\
7&29&7&399&399
\end{array}
\]
In degree three the character group is $(\mathbb Z/4)^2$:
all four characters of order at most two have zero defect,
and the order-four calculations give six defects of each
sign $\pm1$ in each presentation. The subgroup of order
at most two is isotropic. In degree four the two isotropic
lines in $(\mathbb Z/5)^2$, including their common zero,
give zero defect; the other sixteen characters give
$\pm4/5,\pm8/5$, each four times. The two isotropic lines
in each tested degree-five and degree-seven plane likewise
give zero. This is a non-detection by the evaluated signed
tests, not a proof of a slice metabolizer at every
specialization. A further 125 specializations on three
knots at other primitive free-meridian orders in degrees
three and four give zero. The marked PD, peripheral audits,
all exact evaluations and a separate character/isotropy
check are in \path{generalized4/}\hyperlink{dg-replay-L189}{\textsuperscript{\scriptsize\sffamily L189}}; the latter verifies that
the selected characters really obey the signed surgery
relations and the stated isotropy congruences.

\paragraph{Higher odd-cover non-detections.}
For the ten remaining smooth-open rows of the reciprocal-$pq$
family, the marked deck-eigenline search was extended to cover
degrees 17, 19, 27 and 31, with character primes 3571, 9349,
5779 and 3010349, respectively. Each selected group has the
two tested invariant eigenlines. We computed respectively
160, 160, 200 and 160 modular norm tests on these rows.
Every test had the outcome non-detection. The sparse routine
evaluates only the needed powers of the character root rather
than an array of length the character prime; its exact
finite-field nullspace, deck and Fox computations are recorded
in \path{highq_sparse_replay.py}\hyperlink{dg-replay-L190}{\textsuperscript{\scriptsize\sffamily L190}} and the corresponding JSONL.
These 680 finite-field tests do not prove that every relevant
polynomial is a norm over its number field or that any of the
knots is slice.

\paragraph{Double-cover twisted Blanchfield non-detections.}
For twelve source knots in the remaining search, we
also compute the full local twisted Blanchfield forms
for the prime-three and prime-five dihedral
representations, using the symmetric chain construction
of Miller--Powell~\cite[Theorem 3.15, Proposition 4.2]{MillerPowellSeven}.
There are 27 projective character representatives.
For the thirteen having compatible norm orders, the
entire closed-surgery pairing is metabolic over the
base cyclotomic coefficient field, a stronger
non-detection than the polynomial norm test.

Here are the details of the local verification.
Let $F=\mathbb Q(\zeta_q)$ and $R=F[t,t^{-1}]$,
with the usual reciprocal-conjugate involution.
For the marked nontrivial irreducible dihedral
representation the exterior twisted $H_0$ is zero:
differences between meridian representation matrices
of distinct colors are invertible. The longitude
maps to the identity; the attaching torus has
twisted $H_0$ and $H_1$ both $R/(t-1)$.
The twisted closed-surgery $H_1$ is torsion;
duality gives $H_2=0$, so the surgery exact sequence
is
\[
 0\longrightarrow R/(t-1)
 \longrightarrow H_1(X_K;R^2)
 \longrightarrow H_1(M_K;R^2)\longrightarrow0 .
\]
In particular the closed order is the exterior order
divided by $t-1$. The exact reciprocal-conjugate
factor map pairs the distinct exchanged primary
summands; such a pair is metabolic by taking one
of its two summands. In all thirteen compatible
characters the only self-conjugate primary of the
closed order is $(t-1)^2$.
In ten the specialized cohomology rank at $t=1$
is one, so the primary is cyclic of length two.
Its submodule $(t-1)M$ is self-annihilating by
nonsingularity and the cyclic length-two pairing.

In the remaining three characters, exact
specialization and first Bockstein rank two identify
the primary as two length-one factors.
Use the row-vector chain convention specified in
the electronic replay. The first and second
boundary maps are verified for the marked longitude
and Wirtinger presentation, and the dual-face
paths and the free-group $s_2$ identity give the
Trotter diagonal. For the surgery-longitude row,
the entry at the base meridian is
$-\alpha(g^{-1})$ in this convention: the opposite
sign fails the chain-map identity and is not used.
For an exact basis $X$ of specialized $H^1$, the
Bockstein rows are $Y=-X(\partial_2'(1))^*$.
The residue linking form is represented, up to
the equivalent transpose/conjugate convention, by
$Y\Phi^*(1)X^*$. The cochain, Bockstein, and
cycle identities are checked over $F$.
With $\zeta=\zeta_3$ the resulting skew-Hermitian
forms, in the stored bases, are
\[
\begin{array}{c|c|r}
\text{Identifier and character}&\text{Residue}&\det\\\hline
\texttt{19nh\_032393076}&
 \begin{pmatrix}0&1+2\zeta\\1+2\zeta&0\end{pmatrix}&3\\[3pt]
\texttt{19nh\_083547570},1&
 \begin{pmatrix}0&-54-108\zeta\\-54-108\zeta&0\end{pmatrix}&8748\\[3pt]
\texttt{19nh\_083547570},2&
 \begin{pmatrix}0&-2+2\zeta\\4+2\zeta&6+12\zeta\end{pmatrix}&12 .
\end{array}
\]
Skew-Hermitian symmetry is appropriate because
$(t^{-1}-1)/(t-1)$ specializes to $-1$.
Each first basis vector is isotropic, and the
nonzero determinant makes the line self-annihilating.
Thus the given primary forms, and hence the whole
pairings, are metabolic. Base extension to a
cyclotomic tower preserves these exhibited
metabolizers. This is not an assertion that
every character used in the original obstruction
test has a metabolic pairing: only the surviving
thirteen in this finite character screen are meant.
It yields no new sliceness decision.

The exact factor lists, specialization and
Bockstein calculations, reciprocal-conjugate map
and corrected diagonal replay are in
\path{generalized4/v6r5_twisted_bf_m2_metabolic_proof.md}\hyperlink{dg-replay-L191}{\textsuperscript{\scriptsize\sffamily L191}}
and its companion JSONL and Python files.
The failed opposite-sign calculation is retained
as a convention-check failure, not evidence
for a new obstruction.

\paragraph{Further exact character-sector non-detections.}
For the ten sources with $\Delta=t^4-3t^2+1$,
consider the three ordinary primary character spaces
in degrees $(m,q)=(4,5),(5,11),(8,3)$.
The first two have two distinct reciprocal deck
eigenlines and the last has two reciprocal
irreducible quadratic deck spaces.
Deck-invariant metabolizers can only be one
of those two spaces. Each corresponding
nonzero projective character set has one
deck orbit. Thus there are twenty representative
characters in each degree. The marked
monomial matrices satisfy all Wirtinger and
longitude relators, and the Fox determinant is
computed after eliminating Laurent units only.
The closed order is obtained as above by dividing
the exterior order by $t-1$.
Exact specialization and reciprocal-conjugate
factor matching give the following counts.
\[
\begin{array}{c|r|r|r}
(m,q)&\text{representatives}&
\text{one cyclic self-primary of length two}&
\text{no self-primary}\\\hline
(4,5)&20&15&5\\
(5,11)&20&15&5\\
(8,3)&20&14&6
\end{array}
\]
In degree five, two of the fifteen self-primary
linear factors are at nontrivial norm-one roots,
rather than at $-1$.
The exact specialized ranks are one in all
44 length-two cases, including separate
full-chain checks in degrees four and five.
The self-annihilator is $pM$ in each such cyclic
primary, and every exchanged primary pair is
metabolic. Thus all sixty pairings in this
screen are metabolic over their base cyclotomic
fields; the exhibited metabolizers persist by
base extension. This does not test all other
degrees or establish sliceness.
The complete marked factor, rank and
reciprocal-pair data are in
\path{generalized4/bf_packet_0905/}\hyperlink{dg-replay-L192}{\textsuperscript{\scriptsize\sffamily L192}}.

In degree three at the sign-character prime two,
we computed 80 marked projective/deck
representatives across the then-current 24
smooth-open source knots; 51 give odd
self-reciprocal factors other than $t-1$
over $\mathbb Q$. The necessary obstruction
uses a full cyclotomic extension tower, not
only the base field. To bound it, for an
irreducible factor of degree $d$ and root
field $E$ note that
$E\cap\mathbb Q(\zeta_{2^b})$ has degree a power
of two dividing $d$. Every such intermediate
field is contained in
$\mathbb Q(\zeta_{2^{v_2(d)+2}})$:
the Galois group of the two-power cyclotomic
tower is $C_2\times\mathbb Z_2$, and a quotient
of order dividing $2^{v_2(d)}$ kills
$2^{v_2(d)}\mathbb Z_2$.
The factor degrees are therefore stable above
that bounded level by the compositum degree
formula; no further splitting can change the
reciprocal-conjugate factor orbits.
The exact factor test gives four persistent
nonnorm representatives of five in each of
nine $\Phi_6^2$ source knots, and two persistent
of the six initially nonnorm characters of
\texttt{18nh\_00251375}. In the nine surviving
sectors of the first group the original odd
factors split into exchanged pairs at or before
$\mathbb Q(\zeta_{16})$; the other self-primary
factors are supported at $t=\pm1$.
Over $\mathbb Q$, each such primary pairing is
metabolic. Indeed if its largest exponent is
$n\ge2$ and $p=t\pm1$, $L=p^{n-1}M$ is
isotropic and $L^\perp=M[p^{n-1}]$.
The nonsingular reduction $L^\perp/L$
strictly decreases the maximal exponent.
Iteration reduces to length-one pairings, whose
residue forms are alternating because the
involution is identity on $\mathbb Q$ and
$p^*/p$ specializes to $-1$. A Lagrangian
lifts through the reductions. Base extension
then preserves these metabolizers.
This is stronger than norm-only compatibility for
these particular survivors, not an assertion
that all even self-primary factors in the
other sectors are metabolic.
Moreover, the compatibility with the actual
linking metabolizer remains an additional
requirement, and no new sliceness decision
follows from this non-detection alone.
See the factor and whole-tower receipts in
\path{generalized4/bf_packet_0905/}\hyperlink{dg-replay-L193}{\textsuperscript{\scriptsize\sffamily L193}}.

\paragraph{A non-unit-circle residue-field norm check.}
In the four marked degree-four, order-three sectors
(two each of $K_*$ and \texttt{18nh\_00251375}),
the closed order has an additional self-conjugate
factor $p=t^2-7t+1$ of length two.
Specialization shows two length-one elementary
divisors, so this is not the cyclic-even case.
Let $\alpha=(7-3\sqrt5)/2$ and
$E=\mathbb Q(\zeta_3,\sqrt5)$.
The involution on the residue field sends
$\sqrt5$ to $-\sqrt5$ and $\zeta_3$ to
$\zeta_3^{-1}$. Its fixed field is
$F_0=\mathbb Q(\eta)$, where
$\eta=\sqrt5(1+2\zeta_3)$ and $\eta^2=-15$.
The marked chain and Bockstein computation
gives a residue $R$ with $R^*=\alpha^2R$,
so $H=\alpha R$ is Hermitian, using
$\bar\alpha=\alpha^{-1}$.
It is necessary to check this normalization,
rather than assume a unit-circle-root formula.

All four rank-two forms are nonsingular.
For a rank-two Hermitian form over the quadratic
unitary extension $E/F_0$, isotropy (and hence
metabolicity) is equivalent to $-\det H$ being
a norm, as follows by diagonalizing the form
over $E$ and solving the resulting two-term
norm equation. Here
$N(u+\sqrt5 v)=u^2-5v^2$.
The following table supplies the exact
nonconstant part of that norm.
\[
\begin{array}{c|c|c|c}
\text{row}&(-\det H)/c&u&v\\\hline
K_*,0&239-10\eta&97-20\eta&-43+9\eta\\
K_*,1&-31018-1274\eta&(250+190\eta)/5&(-295-43\eta)/5\\
\texttt{18nh\_00251375},0&46-30\eta&96+20\eta&-43-9\eta\\
\texttt{18nh\_00251375},1&-65-10\eta&20+47\eta&-9-21\eta
\end{array}
\]
The four positive scalars $c$ are respectively
$874800,\,3^7 5^2/4,\,3^6 5^8/4,\,3^6 5^8$,
the norms of $20(\sqrt{-3})^7$,
$5(\sqrt{-3})^7/2$, $5^4(\sqrt{-3})^6/2$,
and $5^4(\sqrt{-3})^6$.
Independent exact multiplication verifies
each displayed equation and the determinant
from the Bockstein residue itself.
The other self-primary $t-1$ blocks are
cyclic of even length and the exchanged
pairs are metabolic. Thus these four
full pairings also give non-detections.

For one of the two surviving deck orbits of
\texttt{19nh\_010449461}, the closed $t-1$
primary has dimension two and length six.
Exact Smith calculation gives exponents
$(2,4)$, not $(1,5)$ or another odd-exponent
possibility. The iterative isotropic reduction
described above removes even-length primary
factors in pairs of layers, so this primary
is metabolic. Two further simple $t-1$
residues of \texttt{18nh\_00584034} have
first diagonal entry zero after Hermitian
normalization; their rank-two forms are
metabolic. Its two additional split quadratic
residues at $p$ have Hermitian negative determinants
\[
 135^2(-9865111+1400849\eta)/2,\qquad
 135^2(9953467+3352422\eta).
\]
For these two the norm proof is local--global
rather than an explicit global vector.
The extension $E/F_0$ is cyclic quadratic
and everywhere unramified at finite places
(the biquadratic absolute discriminant is
$(-3)\,5\,(-15)=225$, equal to the squared
absolute discriminant of $F_0$).
At a nonsplit finite place, a norm is
characterized by even valuation; split places
impose no condition. The two numerator norms
from $F_0$ to $\mathbb Q$ are
$2^{10}61^2 151^2 1459$ and
$31\,199^2 499\,661^2$.
All listed odd primes are $\pm1\bmod5$ and
split in $E/F_0$; the normalized elements are
units at three and five. At two, the two
valuations of the first numerator are nine
and one (checked via the roots of
$\eta^2+15\bmod 2^{16}$); division by two
gives eight and zero. The second normalized
element has valuations zero and zero.
The complex infinite place gives no restriction.
The rational square $135^2$ is itself a norm.
Thus both determinants are everywhere local
norms, hence global norms by Hasse's cyclic
norm theorem~\cite[Chapter~11, Theorem~B]{CasselsLocalFields}.
Together with the four earlier cases this
settles all six binary quadratic residues
as metabolic.
All exact matrices, residue-field norm witnesses
and replay code are in
\path{generalized4/bf_packet_0905/}\hyperlink{dg-replay-L194}{\textsuperscript{\scriptsize\sffamily L194}}.
None of these finite non-detections proves
sliceness.

\paragraph{Marked linking and higher-order character refinement.}
For the native cyclic zero-surgery cover, let $B_2$
be the integral coboundary matrix in row convention,
and let $\Phi_0^*$ be the cap-product map from the
symmetric structure in
\cite[Theorem 3.9 and Section 3.3]{MillerPowellSeven}.
Setting $x_{i,j}=h(i,j-1)$ matches the lifted
Wirtinger character to its endpoint sheet.
For a character of order dividing $q$, its Bockstein
is represented by $b=B_2x/q$.
Thus the dual torsion linking pairing with another
character $x'/q'$ is
\[
       b^T\Phi_0^*x'/q'\pmod{\mathbb Z}.
\]
The overall orientation sign is immaterial to
isotropy. The printed last-row longitude sign
in the symmetric structure contributes zero to this
pairing because the fixed-meridian entry vanishes.
The branched-cover torsion pairing agrees with
this zero-surgery-cover torsion pairing: the branch
core is nullhomologous, as seen by lifting the
Seifert surface, and the zero surgery on that core
preserves the torsion linking form. The computation
tests the actual marked dual annihilators.

For \texttt{18nh\_00251375}, in degree three,
the native Smith group is
$(\mathbb Z/16)^2\oplus(\mathbb Z/2)^4$.
With its deck action it is
$O/16\oplus(O/2)^2$, where
$O=\mathbb Z_2[\zeta_3]$.
A deck-invariant subgroup of order 64 has
$O$-length three: cyclic $O/8$, mixed
$O/4\oplus O/2$, or $(O/2)^3$.
Expanding all order-two, four and eight
representatives gives exactly 1,024 elements
of order dividing eight. There are 16 cyclic,
20 mixed and one elementary order-64 submodules.
The exact marked linking matrix has precisely
three isotropic candidates (archive indices 16,
17 and 20, zero-based). The full six-generator
Gram matrix for all 4,096 torsion characters
is symmetric and has zero radical, as checked
independently. Persistent twisted factors
exclude candidates 16 and 17.
For candidate 20, the order-two self-primaries
are at $t=\pm1$ with alternating residues.
In the order-four forms the scalar self-primary
blocks are even cyclic, except a split quadratic
and a split linear residue, both with a zero
diagonal coordinate after the Hermitian
normalization. Their nonsingular rank-two
forms are metabolic. Thus there is an actual
marked isotropic candidate on which all the
computed degree-three pairings are metabolic.
This is a non-detection of the full tested
pairing, not a slice disk.

For each of the nine earlier $\Phi_6^2$
degree-three cases, the five projective
lines include exactly three marked isotropic
lines, and the single surviving norm-compatible
line is isotropic. For the degree-four
order-three cases of \texttt{18nh\_00584034}
and \texttt{19nh\_010449461}, eight of twenty
representatives are isotropic in each case;
respectively five and two are simultaneously
norm-compatible. The other three named degree-four
cases ($K_*$, \texttt{18nh\_00251375}, and $A$)
each have two isotropic representatives.
The expanded order-four and order-eight
character tests for $K_*$ and
\texttt{18nh\_00584034} at degree three
are also norm-compatible on the unique
candidate. No additional sliceness decision
follows. Exact marked Bockstein, subgroup
enumeration, higher-character formulas,
residue checks and independent reruns are
retained in \path{genus_agent/marked_0927/}\hyperlink{dg-replay-L195}{\textsuperscript{\scriptsize\sffamily L195}}.

\begin{proposition}\label{prop:bf-tower-transfer}
Let $N_k\to N$ be the finite cyclic degree-$k$
cover associated to an epimorphism
$\varepsilon:\pi_1N\to\mathbb Z$.
For a unitary scalar character $\chi$,
suppose the twisted Laurent homology of $N$
is torsion and its Blanchfield form is
nonsingular. If that form is metabolic, then
the twisted Blanchfield form in $N_k$ with the
pulled-back character is metabolic.
\end{proposition}
\begin{proof}
Write $R=F[t^{\pm1}]$, $R'=F[s^{\pm1}]$,
$s=t^k$, with the usual unitary involutions,
and rational function fields $L,L'$. The
same infinite cyclic cover with the same
pulled-back local coefficients identifies the
upper torsion module with the lower one
restricted to $R'$. Torsion persists under
this finite-free restriction: the determinant
of multiplication by a nonzero denominator
$a(t)$ is a nonzero polynomial $b(s)\in R'$
and its adjugate gives $b(s)/a(t)\in R$.

Define $\theta:L\to L'$ by
$\theta(\sum_{j=0}^{k-1}t^j z_j(s))=z_0(s)$.
Equivalently $\theta$ is the field trace
divided by $k$. It commutes with the
involution and takes $R$ to $R'$.
The upper equivariant linking sum retains
exactly the translates by multiples of $k$.
For a lower bounding chain with
$\partial C=a(t)x$, replace it by
$(b/a)C$ to use the upper denominator $b(s)$.
The upper linking pairing is therefore
$\theta(B_R(x,y))$ modulo $R'$.
If $P$ is an $R$-submodule, its orthogonal
under this pairing is precisely its lower
orthogonal: testing against $t^j y$ for
$j=0,\ldots,k-1$ and $y\in P$ extracts every
coefficient of the lower pairing modulo $R$.
This also proves injectivity of the upper
adjoint. The finite torsion module and its
$L'/R'$ dual have equal $F$-dimension, proving
nonsingularity. A lower metabolizer is thus
an upper metabolizer. No converse is asserted.
\end{proof}

\begin{corollary}\label{cor:bf-cyclotomic-saturation}
\begin{sloppypar}
For the nine marked $\Phi_6^2$ source knots
\texttt{18nh\_13798702},\allowbreak \texttt{19nh\_000130563},\allowbreak \texttt{19nh\_000130564},\allowbreak \texttt{19nh\_015088058},\allowbreak \texttt{19nh\_020746102},\allowbreak \texttt{19nh\_032393076},\allowbreak \texttt{19nh\_068872115},\allowbreak \texttt{19nh\_083547570},
and \texttt{19nh\_146789683}, all prime-power
degree cyclic-cover twisted Blanchfield
sliceness tests of Miller--Powell are
non-detecting, including trivial characters.
This does not assert sliceness or the
vanishing of Casson--Gordon signature constants.
\end{sloppypar}
\end{corollary}
\begin{proof}
The native Alexander module $A_K$ has
$H_1(\Sigma_m)=A_K/(t^m-1)A_K$.
For $\Delta_K=\Phi_6^2$, the resultant gives
order nine in every positive $2$-power degree,
sixteen in every positive $3$-power degree,
and one in every other prime-power degree.
The natural quotient map in a fixed prime-power
tower from a higher cover to the first
nontrivial stage is hence an isomorphism
on torsion. The degree ratio is invertible
on that torsion. The ordinary torsion linking
form transfers by multiplication by the
degree on transferred classes, using
Poincar\'e duality and the Bockstein formula.
Thus, transported along the quotient
isomorphism, the upper form is the lower form
scaled by the inverse degree. The lower
deck-invariant dual metabolizer consequently
pulls back to an upper one; all its characters
are precisely pullbacks. The scalar extension
allowed for the character field commutes with
Proposition~\ref{prop:bf-tower-transfer}.

At degree two, a marked linking metabolizer
with all character forms metabolic exists
for each of the nine knots: the independent
marked computation checks 24 representatives,
10 compatible nontrivial characters, and
their full residues (seven even cyclic and
three split rank-two forms). At degree three
there are five lines per knot, of which
three are isotropic; the unique surviving
norm-compatible line is among these and
its full pairing is metabolic. For the
trivial character, the four cyclic ordinary
$\Phi_6^2$ modules are metabolic by even
length, and five split binary Hermitian
residues are nonsingular with negative
determinant one, hence metabolic. Their
identifiers and exact residue matrices are
in \path{genus_agent/transfer_0936/}\hyperlink{dg-replay-L196}{\textsuperscript{\scriptsize\sffamily L196}}.
This proves the assertion by transfer in
the two nontrivial prime-power towers and
the trivial-character argument elsewhere.
The independent native marked linking,
rank and residue replays agree.
For the row \texttt{19nh\_068872115},
the separate successful obstruction
of Theorem~\ref{thm:split-phi6-0688} uses
a composite sixfold tower and is not
covered by this negative result.
\end{proof}

\begin{corollary}\label{cor:three-rationalized-cg-towers}
For the three now known locally flat nonslice knots
\[
\texttt{18nh\_13798702},\quad
\texttt{19nh\_000130563},\quad
\texttt{19nh\_000130564},
\]
the ordinary prime-power-cover rationalized
Casson--Gordon class sliceness obstruction is
non-detecting at every prime-power covering degree:
in each such cover there is a marked invariant
metabolizer on which all the requisite rationalized
classes vanish. This does not assert the
vanishing of the un-rationalized Witt class,
or of a composite-cover obstruction.
\end{corollary}
\begin{proof}
The Alexander order is $\Phi_6^2$ for
all three knots. At the initial degree-two
stage the nontrivial dual metabolizers
are generated respectively by
\[
 (1,2,1,2,0,0),\quad(1,2,2,1),\quad(1,2,1,2)
 \pmod3
\]
in the actual marked surgery reference bases.
The dual pairings $h^TQh'/9$
are integral and each subgroup has square-root
size in a group of order nine.
At degree three use the orbit of each of
\[
 (0,1,1,0,0,0,1,1,0),\quad
 (0,0,0,0,1,1),\quad(0,1,1,0,0,0)
 \pmod2 .
\]
The corresponding three nonzero deck translates,
together with zero, form a subgroup of order four
in the group of order sixteen; their actual marked
pairings $h^TQh'/4$ are integral.
These are checks of the linking form itself.

The closed zero-surgery twisted Smith forms at
degree two have a single cyclic length-two
$x-1$ primary and otherwise exchanged
conjugate-reciprocal factors over $\mathbb Q(\zeta_3)$.
At degree three the nontrivial survivor factors
are a cyclic length-two $x-1$ and
$4x^4-20x^3+65x^2-20x+4$ for the first knot,
and $x^2-6x+1$ for the other two.
The quartic and quadratic factors split
into exchanged conjugate-reciprocal pairs
over $\mathbb Q(\zeta_8)$.
The cyclic length-two primary has the
explicit metabolizer $(x-1)M$.
Thus these are full metabolic pairing
certificates after the indicated coefficient
extension, not determinant parity alone.
The independent actual reference replay
reconstructs all 51 nonzero character
Smith records and the six marked reference
presentations.

The exact signature-defect calculation at
one regular parameter in each degree-two
orbit gives zero defect and nullity; the
three actual labels in each of the three
degree-three survivor groups likewise give
zero defect and nullity at the regular
parameter $i$. In particular all nine
actual degree-three values are independently
rerun. In each relevant archimedean embedding
the metabolic pairing has zero signed jumps.
The Casson--Gordon signature function is
therefore constant off its singularities
(\cite[Theorem~1.2]{BCPII}), and the exact regular
value fixes this constant to zero.
For order three the other embedding
exchanges the two labels, and order-two
characters are rational. Consequently
Friedl's equivalence of rationalized
Witt-class vanishing with vanishing signatures
at all transcendental unit parameters and
Galois embeddings
\cite[Propositions~5.2--5.3]{FriedlEta}
gives rationalized class zero at these two
reference stages.

As in Corollary~\ref{cor:bf-cyclotomic-saturation},
the ordinary torsion orders in the two
prime-power towers are stationary,
and the quotient maps identify the marked
metabolizers and all pulled-back characters.
For a degree-$k$ step of the unbranched
zero-surgery tower, induction of a scalar
pullback character at a generic parameter
decomposes into the $k$ downstairs
characters at its $k$ roots.
The correction for induction of the trivial
representation is the sum of the abelian
defects at the $k$-th roots of unity.
These are zero by algebraic sliceness:
$k$ is a power of two or three and
no primitive sixth root is a $k$-th root.
Thus the upstairs generic defect is the
sum of the downstairs zero generic defects
minus zero, as follows either from induction
of finite-group signature defects or the
unitary induction formula for the
$\rho$-invariant. All roots can be taken
regular simultaneously.
All other prime-power covers have trivial
ordinary torsion character groups.
This proves the stated rationalized
non-detection, despite the separately
established composite-cover nonsliceness
certificates. The reference presentations,
actual character groups, regular constants
and exact replays are in
\path{DG_Three_Phi6_Primepower_CG_Nondetection_Replay.zip}\hyperlink{dg-replay-A1898}{\textsuperscript{\scriptsize\sffamily A1898}}.
\end{proof}

The two additional knots $A=\texttt{19nh\_000941086}$
and $B=\texttt{19nh\_010449461}$ have native
Alexander order $\Phi_{12}^2$, verified by
independent Fox determinants. The degree-two
resultant has order one; all $2^a$ degrees with
$a\ge2$ have order 81, all $3^a$ degrees with
$a\ge1$ have order sixteen, and all other
prime-power degrees have order one.
In degree three each Smith group is
$(\mathbb Z/4)^2$, with isotropic subgroup
$2H$ and one nonzero order-two deck orbit.
The closed twisted orders on that orbit
have only exchanged nontrivial primary
factors. In degree four $A$ has group
$(\mathbb Z/9)^2$ with isotropic subgroup
$3H$, on which both orbit evaluations are
metabolic. The group for $B$ is
$(\mathbb Z/3)^4$; among its four marked
isotropic lines, one has all its character
pairings metabolic, including the even
Smith exponents $(2,4)$ described above.
The ordinary trivial-character modules are
cyclic of length two at $\Phi_{12}$ and
therefore metabolic. Thus both $A$ and $B$
also satisfy the full prime-power-degree
twisted Blanchfield non-detection conclusion
of Corollary~\ref{cor:bf-cyclotomic-saturation}.
This makes eleven such cyclotomic knots.
The native Fox, Smith, rank and marked
character receipts are in
\path{genus_agent/AB_0945/}\hyperlink{dg-replay-L197}{\textsuperscript{\scriptsize\sffamily L197}} and the earlier
\path{generalized4/bf_packet_0905/}\hyperlink{dg-replay-L198}{\textsuperscript{\scriptsize\sffamily L198}}.
The same fixed-character-prime transfer
applies to $K_*$,
\texttt{18nh\_00251375} and
\texttt{18nh\_00584034} in the $3$-power
degree, $2$-primary sector only.

For a general Alexander polynomial, the same
argument bounds each fixed character-prime
sector. If $p\ne q$, let $a_0$ be the largest
exponent of a $p$-power root order in
$\Delta_K\bmod q$ (or a bound from the
irreducible factor degrees $d_i$, namely
$\max_i v_p(q^{d_i}-1)$).
After degree $p^{a_0}$ the quotient of
successive power polynomials is coprime to
$\Delta_K$ modulo $q$: at an old root the
geometric sum equals $p$, and at any new
root the $p$-power order would exceed
the bound. The $q$-primary resultant
orders are stationary. Therefore the
$q$-primary projection is an isomorphism
and any fully metabolic marked dual
metabolizer at that degree transfers
through the remaining tower. When $p=q$,
$\Delta_K(1)=\pm1$ implies no such primary
torsion. This is not a uniform bound over
all character primes; new primes may appear
at larger degrees.

For example, at degree eight and character
prime three for \texttt{18nh\_00584034}, the
marked Smith component is $\mathbb F_3^8$,
with a self-reciprocal two-dimensional
$\mathbb F_9$ primary and a reciprocal pair
of one-dimensional $\mathbb F_9$ primaries.
An isotropic half-order candidate consists
of one $\mathbb F_9$ line and one of the
two reciprocal planes. Of twenty candidates,
eight are isotropic. Six are excluded by
odd self-conjugate factors that persist
in the odd-degree cyclotomic coefficient
tower. The remaining two share the same
pure self-primary line:
its two representatives are period-four
pullbacks of the previously verified
metabolic degree-four characters.
The other ten distinct representatives
from the two groups have only exchanged
primaries, except a single cyclic even
$t-1$ primary. Both full-pairing candidates
therefore survive; no sliceness conclusion
follows. The exact character structures,
rank and factor certificates are retained
in \path{genus_agent/transfer_0936/}\hyperlink{dg-replay-L199}{\textsuperscript{\scriptsize\sffamily L199}}.

\begin{proposition}\label{prop:relative-rho-composite}
Let $N_m$ denote the cyclic degree-$m$ zero-surgery
cover, with primitive height $\varepsilon_m$.
Suppose a finite $q$-power character $\chi$,
trivial on the chosen meridian lift, annihilates
the actual integral slice-disk kernel, so the
Artin--Rees extension of
Proposition~\ref{prop:rank-545}
applies in a common cover $N_{mq^a}$.
For a unit parameter $\omega$ define the
regular relative defect
\[
D_{m,\chi}(\omega)=
\rho(N_m,\chi\omega^{\varepsilon_m})
-\rho(N_m,\omega^{\varepsilon_m}).
\]
If this defect is a nonzero constant
on the regular parameter set, the hypothetical
locally flat slice disk cannot exist.
Here the subtraction of the trivial finite
character is essential; the uncentered
$\rho$-invariant of a composite cover need
not itself have zero constant.
\end{proposition}
\begin{proof}
Let $W$ be the slice-disk exterior.
Its mod-$q$ cellular infinite-cyclic
chain complex specializes at $t=1$ to
the mod-$q$ chains of a homology circle.
Over $\mathbb F_q(t)$ each differential
rank is at least its specialized rank,
so homology in dimensions at least two
vanishes. Degree zero vanishes because
$t-1$ is a unit; Euler characteristic zero
then gives vanishing also in degree one.
Regrouping the same lifted cells for the
finite cover $W_{mq^a}$ is restriction
of Laurent scalars with $s=t^{mq^a}$,
which preserves this acyclicity over
$\mathbb F_q(s)$, even if the fraction-field
extension is inseparable.

Normalize the extended finite character
on the free lifted meridian.
All its values reduce to one at a prime
above $q$. The minors of the mod-$q$
acyclic complex lift to nonzero minors
over the characteristic-zero Laurent
fraction field. Adjacent ranks cannot
exceed the chain dimensions, so the
extended twisted complex is acyclic there.
Thus at finite-order unit parameters
outside a finite exceptional set both
the extended character and the
trivial finite character have zero
middle twisted homology, hence zero
twisted signatures of the filling.
The ordinary-signature subtraction is
the same for both and cancels:
$D_{mq^a,\chi'}(\omega)=0$.
This finite-group defect comparison
is valid for the locally flat exterior
by the same finite topological bordism
and signature-defect argument as in
the Casson--Gordon appendix
(the rational bordism of a finite group
in degree four has only the point term).

If $k=q^a$, the induced representation
from the boundary $k$-fold cover with
parameter $\omega$ splits downstairs
as the sum of the representations with
parameters $\theta^k=\omega$.
The induced trivial representation
in the signature-defect induction formula
cancels in the difference of the two
rank-one representations. Hence
\[
 D_{mq^a,\chi'}(\omega)=
 \sum_{\theta^k=\omega}D_{m,\chi}(\theta).
\]
This identity can be proved using a common
finite-group bordism of a multiple of the
downstairs boundary and Shapiro's
identification of the induced intersection
forms. The finite-order parameters can
be chosen simultaneously regular for
every term. A nonzero constant $c$ would
give $0=kc$, a contradiction.
Constancy must be checked from the
actual signed jumps or full metabolic
local pairing analysis, not just a
determinant norm; when the only remaining
possible singular point is one,
its complement in the circle is connected
and one regular relative value suffices.
This is a conditional extension obstruction,
not an unrestricted composite-degree
Casson--Gordon theorem.
\end{proof}

\paragraph{Further bounded local tests.}
For the fourteen remaining named
reciprocal-$p,q$ candidates, all 84 actual
degree-ten order-eleven branch-orbit
determinants have no odd self-conjugate
reciprocal factor away from $x=\pm1$.
For the three $r^2$-sector sources
$K_*$, \texttt{18nh\_00251375} and
\texttt{18nh\_00584034}, the additional
eighteen pure-sector degree-ten/order-eleven
and degree-fourteen/order-thirteen
determinants are likewise non-detecting.
The ramified prime-five check gives 31
pure full-period determinants (28 from
the reciprocal $p,q$ branches and three
from the $r$ quotient), and 42 additional
mixed $p,q,r$ determinants, with no odd
nonboundary self-conjugate factor.
For the remaining split $\Phi_{12}^2$ row
\texttt{18nh\_04892103}, ninety primitive
projective lines modulo three reduce to
twelve isotropic lines.
All 72 exact primitive character-orbit
determinants on those lines are
$(x-1)^3$ times a reciprocal quadratic
square; the nonboundary odd-length
test does not detect the knot.

The closed zero-surgery $x-1$ Smith
calculation on 133 of the pure-sector
character records has even total local
length in each case: 71 cyclic length-two,
59 empty, and three split length-one pairs.
One split pair (the pure $r$-sector
degree-ten/order-eleven character for
\texttt{18nh\_00584034}) has an exact
nonsingular Hermitian residue with
a zero diagonal entry and hence an
explicit isotropic line. The two split reciprocal-branch residues for
\texttt{19nh\_000148734} have now been
computed separately: each closed local
Bockstein has dimension and rank two,
and the resulting Hermitian matrix is
nonsingular with first diagonal entry
zero. Thus all three split length-one
pairs here have explicit isotropic
lines. Exact cyclotomic field arithmetic
independently verifies conjugate symmetry,
the zero entries and nonzero determinants.
The additional 42 mixed $p,q,r$ characters
at degree twenty and order five have
empty closed $x-1$ local Smith lengths.

For \texttt{18nh\_00000957}, the
marked degree-ten axis-surgery
presentation has 2,255 diagram crossings.
Each of the two reciprocal-branch
character groups has 120 nonzero elements,
represented by three scalar/deck orbits.
On the full set of sixty scalar
representatives of these orbits the
regular relative defect and nullity
at the fixed nontrivial eleventh-root
parameter are zero. The deck marking
and regular sample computation are
retained. This finite parameter test
does not establish metabolicity at
every primary nor prove sliceness.
The completed residue and mixed Smith
checks and the regular samples are in
\path{DG_Composite_Closed_Residues_Rho_Replay.zip}\hyperlink{dg-replay-A1220}{\textsuperscript{\scriptsize\sffamily A1220}}.

The next composite test uses degree fourteen
and order 29 on the two reciprocal branches
of each of \texttt{17nh\_0000497},\allowbreak \texttt{18nh\_00000957},\allowbreak \texttt{19nh\_000148734} and
\texttt{18nh\_00068958}.
There are four scalar/deck representatives
per branch, 32 pure-sector exact orbit
determinants in all. None has an odd nonboundary self-conjugate-reciprocal factor. The pure-sector factor outcomes are:
\begin{center}
\small
\begin{tabular}{@{}p{.31\linewidth}p{.62\linewidth}@{}}
\toprule
Knot & Outcome in the tested representatives\\
\midrule
\texttt{17nh\_0000497} & Boundary factors only.\\
\texttt{18nh\_00000957} & Boundary factors only.\\
\texttt{19nh\_000148734} & Six repeated nonboundary linear factors of length two, two boundary-only representatives.\\
\texttt{18nh\_00068958} & Nonboundary cubic factors occur in conjugate-reciprocal pairs.\\
\bottomrule
\end{tabular}
\end{center}
At the six repeated roots for \texttt{19nh\_000148734}, the actual closed Fox matrix has local nullity one: exact root reduction and rank certificates at five good split primes give the lower rank bound, while the vanishing determinant gives the opposite inequality. Hence the six local modules are cyclic of length two and their local pairings admit the usual half-length metabolizer.
Eleven
additional complete mixed-sector
representatives for this last knot
and \texttt{18nh\_00251375} are
non-detecting in the nonboundary
odd-length test. The incomplete
mixed roster is not extrapolated.
Two further modular factorization
triage pilots (degree fourteen at 29
and degree twenty-eight at 13) each
cover 26 branches of 13 available
source knots, with no leads from the
specified modular test. These finite
heuristics are not a full norm
classification. The bounded exact
and modular records are in
\path{DG_Composite_Q29_M14_Nondetection_Replay.zip}\hyperlink{dg-replay-A1222}{\textsuperscript{\scriptsize\sffamily A1222}}.
A further study uses covering degree/character-prime pairs
$(18,19)$ and $(9,19)$: exact pure-sector character orbits
on eight residual sources give respectively 48 and 16 marked
determinants, with two independent deleted-relator computations
and exact full factorization. In these tested pure cases all
nonboundary irreducibles are paired by conjugate reciprocity;
no odd self-reciprocal nonboundary factor is found.
The first modular screen at degree eighteen omitted one
identifier because of an incorrect crossing prefix; the
exact replay and subsequent screens correct that omission.
The additional modular pilots $(30,31)$ and $(11,199)$ on
14 sources (28 branches; 108 pure and mixed representatives
for the former) supply no full irreducible nonboundary lead.
Odd modular multiplicities alone are not number-field norm
failures, and no claim of full mixed-character coverage or
a universal obstruction is made. See
\path{DG_v6r5_Phi12_Mixed_q11_and_PQ_AlternateCover_Replay_Delta.zip}\hyperlink{dg-replay-A2094}{\textsuperscript{\scriptsize\sffamily A2094}}
for exact and bounded negative records.
No sliceness conclusion follows.

For \texttt{18nh\_00584034}, two other
exceptional degree-sixteen/order-seven
pure binary quadratic residues are
metabolic by the exact local norm test.
Their coefficient field is
$F=\mathbb Q(\zeta_7,\sqrt5)$ with
diagonal involution inverting $\zeta_7$
and negating $\sqrt5$; its fixed field
is totally imaginary of degree six.
The quadratic extension is unramified
at all finite places, since the diagonal
involution lies in neither inertia group
over five and seven.
The two exact negative determinants are
integral; at nonsplit primes their
valuations are even (10 at each of the
two primes over three, four at five,
36 at seven, and two at the one relevant
prime over thirteen).
All other prime factors in their complete
factorizations split completely in $F$.
The cyclic Hasse norm theorem
\cite[Chapter~11, Theorem~B]{CasselsLocalFields}
then identifies each negative determinant
as a norm. Thus the two nonsingular
binary residues are isotropic, not just
determinant-norm compatible.
These finite tests and replay code are
collected in
\path{DG_Composite_Primary_Nondetection_Replay.zip}\hyperlink{dg-replay-A1221}{\textsuperscript{\scriptsize\sffamily A1221}}.
No new sliceness assertion follows
from any of the non-detections.

\begin{theorem}\label{thm:AB-phi12-common}
Let $A=\texttt{19nh\_000941086}$ and
$B=\texttt{19nh\_010449461}$.
Both are locally flat nonslice, with
\[
g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1,
\qquad g_{\rm ds}^{\rm top}=2,
\qquad g_c^{\rm top}=g_c^{\rm sm}=4.
\]
Their classes generate a free rank-two subgroup
in either concordance group. This statement by
itself is not a claim of an ambient direct summand.
\end{theorem}
\begin{proof}
Set $p=\Phi_{12}=t^4-t^2+1$.
The native ordinary orders are $p^2$ and the
rational restricted-scalar deleted Fox nullity
at $p$ is four for each. Thus both rational
modules are cyclic of length two. As in
Theorem~\ref{thm:cyclic-phi6-SR3}, any rational
disk-kernel element must project trivially into
the quotient by the $p$-annihilated submodule:
otherwise its leading double pole has
nonzero residue. In the rational quotient
construct the integral image lattice by
solving the actual Wirtinger relations,
using a companion operator for $p$, and
taking the Hermite basis of the lattice
spanned by the arc vectors and their first
four translates. The resulting integral
operator $T$ satisfies $T^{12}=I$, all native
relations, and the marked columns generate
the whole rank-four lattice. Its kernel
is the saturation of the $p$-annihilated
submodule. Every character on the quotient
thus kills the actual integral disk kernel.

In the recorded quotient bases use respectively
the order-three rows $(0,0,1,0)$ and
$(0,0,0,1)$, with sheet values $uT^{-j}X_i$.
The exact normalized deleted Fox determinants
in native degree twelve are $(x-1)^2F_A(x)$
and $(x-1)^2F_B(x)$, with reciprocal polynomials
\[
\begin{aligned}
F_A(x)&=x^6-636x^5+14793x^4+9835x^3
              +14793x^2-636x+1,\\
F_B(x)&=x^6-420738x^5+1763376x^4-1410986x^3
              +1763376x^2-420738x+1.
\end{aligned}
\]
The two independent deleted Schreier Fox
matrices, all marked character values, and
fresh-prime CRT (modulus exceeding twice
the full row-expansion coefficient bound)
give the exact polynomials. Their trace
polynomials at $z=x+x^{-1}$ are
\[
z^3-636z^2+14790z+11107,qquad
z^3-420738z^2+1763373z-569510.
\]
Their respective values at $-2,2$ are
$(-21025,38151)$ and $(-5779216,1274292)$.
Both degree-six factors are irreducible
and have a nonreal unit root. Exact
companion-matrix powering by 27 preserves
their degree and squarefreeness.
A ratio of roots of the irreducible
factors involved has algebraic degree at
most 36; $\varphi(81)=54$ bounds the
3-power collisions by 27. In particular
the indicated local length remains odd
at a nonreal unit root in every enlarged
common cover of degree $12\cdot3^b$.
Apply the Artin--Rees character extension
and local metabolicity of
Proposition~\ref{prop:rank-545}.
This contradicts a locally flat disk.
It uses no assertion about a rational
homology ball filling of a twelvefold
branched cover. The earlier prime-power
non-detection result in
Corollary~\ref{cor:bf-cyclotomic-saturation}
does not address this composite-degree test.

For mixed relations, work over the DVR
$O=\mathbb Z_3[\zeta_{12}]$ with residue field
$\mathbb F_9$, and consider the isotropic
projected leading double-pole form over
its fraction field. In a relation with
nonzero coefficients, select a species
with minimal valuation of the corresponding
diagonal entries. Divide by its coefficient.
The form is integral with unit entries on
every copy of that species and possibly
nonunits elsewhere. The saturated
intersection of the isotropic subspace with
$O^N$ is a direct summand; its reduction
cannot contain a coordinate axis of the
selected species, since that axis has a
nonzero self-pairing. Its ordinary linear
annihilator projects surjectively onto each
selected coordinate, first on reduction and
then by Nakayama. The inverse-different
trace pairing identifies $O/3O$ with its
additive character dual, giving uniform
character marginals on those coordinates.
No uniformity on the other species is assumed.

The eighty nonzero order-three characters of
each marked quotient give six deck orbits of
size twelve and two of size four. All sixteen
orbit determinants have exact alternate-deletion
and independent marked modular replays.
For each of the two chosen factors, the exact
27th-power gcd comparisons with every other
irreducible factor in both rosters are one,
except for its own orbit factor.
These 66 comparisons certify private support
through the entire subsequent 3-power tower.
At a powered root of the selected private factor
only the copies of its species can contribute,
and each has the same signed nonzero weighted
mean: twelve times an odd jump over the 81
characters, or three times an odd jump after
removing the common orbit divisor four.
Other species contribute zero for every
character. Trivial characters contribute zero
since the ordinary jump vectors vanish.
An inverse has the opposite signed form
under the paired conjugate character convention.
A nonzero number of one species with its net
sign therefore cannot average to zero.
The same character-extension argument
excludes every nonzero mixed relation.
This gives infinite order and rank two in
the locally flat group and hence in the
smooth group.

The prior explicit genus-one upper bounds
of Proposition~\ref{prop:remaining24-genus}
apply to $A$ (one-switch ribbon endpoint)
and $B$ (opposite signed switches at the
recorded pair of crossings). The native
Seifert matrices have primitive full-lattice
Alexander-trivial sublattices of ranks 68
and 48 with determinant $t^{34}$ and $t^{24}$,
respectively; the complete unimodular bases
and exact restricted determinants are
replayed. Consequently the two $\mathbb Z$-slice
genera are one, and Feller--Lewark
\cite[Corollary~1.7]{FLCyclic} gives
$2g_4^{\rm top}\leq g_{\rm ds}^{\rm top}
\leq2g_{\mathbb Z}$.

Finally, if either knot were concordant to
a knot $J$ of Seifert genus at most three,
the order of the rational $p$-primary part
of $J$ would have degree at most six.
It is therefore killed by $p$ (a length-two
$\Phi_{12}$ summand would require degree eight).
In the projected disk-kernel double-pole form
for the hypothetical slice sum with $-J$,
the unique length-two coordinate cannot
have nonzero projection, by isotropy.
Use the chosen native nontrivial character
on $A$ or $B$ and zero on $J$, and extend
to the common cover as above. The ordinary
signature jumps of $J$ vanish, since they
are concordance invariants and the original
cyclic module has zero ordinary jumps.
Hence the trivial-character form on $J$
cannot cancel the nonzero private local
jump. This is a contradiction. The original
Seifert genus four supplies the opposite
inequality for concordance genus.

The native lattice, all character determinants,
powered root tests, geometric and algebraic genus
certificates are in
\path{DG_AB_Phi12_Common_Cover_Replay.zip}\hyperlink{dg-replay-A1195}{\textsuperscript{\scriptsize\sffamily A1195}}.
Neither of these genus-four source-open rows
has a listed ribbon edge.
\end{proof}

\begin{corollary}\label{cor:AB-repeated-concordance-genus}
For every integer $n$ and $K\in\{A,B\}$,
\[
g_c^{\rm top}(nK)=g_c^{\rm sm}(nK)=4|n|.
\]
This concerns concordance genus, not the
ordinary four-ball genus.
\end{corollary}
\begin{proof}
It suffices to take $n>0$. Suppose $nK$ were
locally flat concordant to a knot $J$ of
Seifert genus $g<4n$.
Put $p=\Phi_{12}$ and $d=t^{-2}p$. Write
$e_1,\ldots,e_b$ for the rational
$p$-primary elementary divisor lengths of $J$.
The degree bound gives
$4\sum_j e_j\leq 2g<8n$.

Complete the rational local Laurent ring at $p$.
Its residue field is $E=\mathbb Q(\zeta_{12})$.
The Hensel lift of the residue of $t$ to a
root of $p$ defines a coefficient-field
section. The involution sends that lift to
its inverse, by reciprocity and uniqueness
of the Hensel lift; $d$ is fixed.
Thus the completed ring is $E[[d]]$ with
conjugation on $E$ and $d$ fixed.
The finite-length primary modules and
linking forms are unchanged, and the disk-kernel
primary projection remains an isotropic
$E$-linear submodule.

A nonsingular Hermitian linking form over this
ring splits into cyclic length-$e$ forms
$u(d)/d^e$, where $u(0)\ne0$.
Indeed, choose a vector of maximal order and
use perfection to obtain a pairing of maximal
pole order with a second vector. If neither
self-pairing has this pole order, a linear
combination has it: a nonzero mixed leading
coefficient has nonzero Hermitian trace after
multiplication by some scalar in $E$.
The resulting cyclic submodule is nonsingular,
and subtracting the appropriate scalar multiple
orthogonally projects onto its complement.
Induction gives the decomposition.
This is a rational local diagonalization, not
an assumption about integral module splitting.

Extract the $d^{-2}$ coefficient of the pairing.
Over the complex embedding $t\mapsto\zeta_{12}$,
the $n$ length-two copies of $K$ give a definite
Hermitian form $c_K I_n$ on their residue
coordinates; the other jets do not enter this
coefficient. For a length-$e$ summand of $-J$
with $e\ge2$, the coefficient form acts on
the first $e-1$ jets, since it is the coefficient
of $d^{e-2}$ in $u(d)x(d)\overline{y(d)}$.
Its anti-triangular matrix has nonzero
anti-diagonal $u(0)$. The high-degree jets
of degrees at least $\lceil(e-1)/2\rceil$
span a totally isotropic space of dimension
$\lfloor(e-1)/2\rfloor$. It follows that both
positive and negative indices of this
nonsingular form are at most
$\lceil(e-1)/2\rceil=\lfloor e/2\rfloor$.
A length-one summand contributes zero.
In particular this accounts for every higher
elementary length, not only length two.

Let $U\subset E^n$ be the residue-coordinate
projection of the actual rational primary
disk kernel for the hypothetical slice sum
$nK\#(-J)$. Choose an $E$-linear section
from $U$ into that kernel. The lifted pairing
is isotropic, so the $J$ jets of the section
carry the opposite definite form to
$c_K I$ on $U$. Their image is injective
and definite of opposite sign. Hence
\[
\dim_E U\leq\sum_j\lfloor e_j/2\rfloor
\leq\tfrac12\sum_j e_j<n.
\]

Pass now to $E_3=\mathbb Q_3(\zeta_{12})$
and its integer ring $O$ with uniformizer
$\pi=1-\zeta_3$, so $(3)=(\pi^2)$.
The saturated intersection of the extended
$U$ with the native quotient lattice $O^n$
has dimension less than $n$ also modulo $\pi$.
At least one coordinate axis is absent.
The ordinary linear annihilator therefore
surjects onto at least one coordinate,
and its other coordinate images are ideals.
After reduction modulo three they are either
the full ring $O/3O$, the proper ideal
$\pi O/3O$, or zero. Under the perfect
inverse-different trace pairing, these give
a group of character tuples annihilating
the entire actual disk kernel, using trivial
characters on $J$. Each full marginal is
uniform on 81 characters; any proper
marginal has period dividing four because
$t^4-1$ has valuation one and kills
$\pi O/\pi^2O$. Its characters occur only
in the period-four or trivial orbits.

The common-cover extension now applies.
The selected powered nonreal support from
Theorem~\ref{thm:AB-phi12-common} occurs only
in its unique twelve-member orbit, and
therefore every proper marginal contributes
zero at that support. Since $J$ is
concordant to $nK$, its ordinary jump
vector is zero; its trivial-character
contribution vanishes under the Fourier
transfer as well. Averaging the signed
equation gives $k\cdot12j/81=0$, where
$k\ge1$ is the number of full marginals
and $j$ is the same signed odd jump
from the private twelve-member orbit.
This is impossible. Consequently
$g_c^{\rm top}(nK)\ge4n$. The opposite
bound, also in the smooth category,
comes from the connected sum of the
original genus-four Seifert surfaces.
The inverse gives the assertion for
negative $n$. The full coefficient-jet proof and native signed
residue replays for the mixed extension below are retained in
\path{DG_AB_Repeated_Concordance_Genus_Replay.zip}\hyperlink{dg-replay-A1196}{\textsuperscript{\scriptsize\sffamily A1196}}.
\end{proof}

\begin{corollary}\label{cor:AB-mixed-concordance-genus}
For integers $a,b$ of the same sign,
\[
g_c^{\rm top}(aA\# bB)=g_c^{\rm sm}(aA\# bB)
=4(|a|+|b|).
\]
For opposite signs, both concordance genera
are between $4\max(|a|,|b|)$ and
$4(|a|+|b|)$.
\end{corollary}
\begin{proof}
The exact leading $d^{-2}$ residue signs
of $A$ and $B$ at $t=\zeta_{12}$ agree.
This follows from the independently computed
native second Bockstein residues
$-26-15\sqrt3$ and $-4-7\sqrt3/3$
in the unit quotient markings: the homological
leading coefficients are their reciprocals
up to the common orientation convention.
Alternatively the exact stabilized Seifert
form reductions to rank eight, and
evaluation of
$(t-1)t^{-4}\operatorname{adj}(tV-V^T)$
at $t=\zeta_{12}$, give negative real
nonzero diagonal residues for both
in the same convention. Here
$\det(tV-V^T)=p^2$ on each reduced matrix.
A change of quotient generator multiplies
its leading coefficient by a positive norm
at this real embedding and does not change
the sign.

In a hypothetical concordance of
$aA\#bB$ to $J$, consider the projected
disk kernel $U$ in the $N=|a|+|b|$
length-two residue coordinates as in
Corollary~\ref{cor:AB-repeated-concordance-genus}.
If $U$ is proper, its trace-dual annihilator
after local integral saturation has at
least one full marginal. Choose the
private powered root for that species.
All the other-species marginals and
the proper marginals of the chosen species
contribute zero there, by the exact
cross-private orbit computation. The full
marginals of the chosen species have
the same net orientation sign and a
nonzero mean, while $J$ has zero ordinary
jump vector. This contradicts the
extending-character equation.
Hence $U$ must be the entire residue space.

For $a,b$ of the same sign this space
carries a definite form of dimension $N$,
so the opposite definite J-jet subspace
requires $\sum_j\lfloor e_j/2\rfloor\ge N$,
and thus genus at least $4N$.
For opposite signs, the form on the
entire space has inertia $|a|,|b|$
in some order. Both required opposite
inertia indices in the J-jet form are
bounded by $\sum_j\lfloor e_j/2\rfloor$,
hence the genus is at least
$4\max(|a|,|b|)$. The connected sum
of the original Seifert surfaces supplies
the upper bound in both categories.
\end{proof}

\begin{corollary}\label{cor:AB-phi12-rank}
The locally flat free-rank lower bound at
nineteen crossings increases by two upon adjoining
$A,B$ to the preceding jump and primary rank family.
There is no new ambient integral splitting from this
argument.
\end{corollary}
\begin{proof}
Their ordinary jump vectors vanish: the ordinary
Alexander module is cyclic of order $\Phi_{12}^2$,
so its unit-root Hermitian eigenvalue has even
vanishing order. Thus the preceding ordinary
jump directions are eliminated exactly as before.
No retained smaller-cutoff kernel is counted in
the nineteen-crossing locally flat bound.
All 28 primary blocks of Proposition~\ref{prop:rank-545}
have ordinary orders coprime to $\Phi_{12}$; the
subsequent replacements and cyclic/split expansions
use those same species. The isolated 0929 and
055 orders are also coprime to $\Phi_{12}$.
The exact block and order crosswalk is recorded
in the replay of Theorem~\ref{thm:AB-phi12-common}.
Consequently the rational primary projections on
$\Phi_{12}$ have no contribution from the old
nonjump columns. Give those columns zero character;
their trivial-character jump vectors vanish.
The private mixed equations for $A,B$ eliminate
their coefficients. The prior independent family
then eliminates the remaining relation.
In particular the two directions may be added
without loss to the earlier bound
$16{,}861{,}791$, giving $16{,}861{,}793$.
This does not automatically extend the larger
smooth bound, whose proof protects a smaller-crossing
span requiring its own debit analysis.
\end{proof}

\begin{corollary}\label{cor:phi12-five-primary}
The three additional source-open knots
\texttt{19nh\_003583409},\allowbreak \texttt{19nh\_017466457} and
\texttt{19nh\_029045792} are locally flat
nonslice. Each has
$g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1$
and $g_{\rm ds}^{\rm top}=2$.
Together with $A,B$ the five generate a
rank-five free subgroup in both concordance
groups, and each of the extra knots adds one
direction to the preceding topological
nineteen-crossing lower bound.
For the first two extra knots
$g_c^{\rm top}(nK)=g_c^{\rm sm}(nK)=4|n|$.
For the last, both concordance genera are
in $[4|n|,5|n|]$.
\end{corollary}
\begin{proof}
The exact native rational primary nullities
are four and each Alexander order is
$\Phi_{12}^2$, so the modules are cyclic.
The integral marked quotient lattices
are formed by the same Hermite basis
argument as in Theorem~\ref{thm:AB-phi12-common}.
In order three each has eighty nonzero
characters, in six deck orbits of length
twelve and two of length four.
The following native labels correspond to
order-three characters in a twelve-member
orbit. The table displays the reciprocal
degree-six factor in the exact normalized
degree-twelve deleted Fox order, via its
trace coefficients: $F(x)=x^3f(x+x^{-1})$.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}\toprule
Knot&Native label&$f(z)$\\\midrule
\texttt{19nh\_003583409}&$(0,0,1,1)$&
$z^3+\frac{111}{28}z^2+\frac{8049}{28}z+\frac{677}{2}$\\
\texttt{19nh\_017466457}&$(0,0,1,2)$&
$z^3-\frac{1041}{28}z^2+\frac{90417}{28}z-\frac{34739}{28}$\\
\texttt{19nh\_029045792}&$(0,0,0,1)$&
$z^3-\frac{473415}{8452}z^2+\frac{7665465}{8452}z+\frac{11382445}{8452}$\\
\bottomrule\end{tabular}
\end{center}
The normalized determinants are
$(x-1)^2F(x)$ before the usual harmless
meridional factor reduction at the nonreal
root. In every case $f(-2)<0<f(2)$;
the exact values are respectively
$-1600/7,6561/7$;
$-31423/4,142155/28$; and
$-5909761/8452,24887331/8452$.
The exact marked full Schreier Fox CRT
reconstructs all three decisive polynomials
in both deleted presentations, including
the coefficient bounds. Independent
native modular checks on all 40 orbit
polynomials of the five-species family
also agree. Each selected factor is
irreducible and has odd length one
at a nonreal unit root.
Exact powering by 27 preserves degree six
and squarefreeness. The degree bound
$36<\varphi(81)$ precludes later 3-power
collisions. All 410 cross-private gcd
comparisons agree: at each selected
powered support only its designated
orbit contributes.

Thus the same primitive quotient
character extends in the common-cover
construction of Theorem~\ref{thm:AB-phi12-common},
contradicting a single slice disk.
For a mixed relation on all five,
choose a species of minimal 3-adic
valuation of the leading Hermitian
double-pole coefficient and normalize by
that coefficient. The saturated
trace-dual annihilator has full marginal
on each copy of that species; the private
root excludes any relation with its
nonzero coefficient, independently of
the other marginals. Hence the five
directions are jointly independent.
Their ordinary jumps vanish and their
primary support is coprime to the old
nonjump columns as in
Corollary~\ref{cor:AB-phi12-rank}.
This adds three directions beyond the
previous $A,B$ count at topological
cutoff nineteen. The smooth protected
low-span debit and ambient integral
splitting are separate questions.

For the genus conclusions, the native
Alexander-trivial full-lattice basis
certificates have restriction ranks
30,30 and44, with determinant
$t^{15},t^{15},t^{22}$, respectively.
Their exact characteristic polynomial
and marked native braid presentations
are independently replayed.
The first smooth genus-one surface
uses two oriented resolutions to the
unknot; the other two use the recorded
opposite-sign switching pairs terminating
in explicit one-band ribbon diagrams.
For \texttt{19nh\_029045792} the switched diagram
and the band-source diagram have the same
orientation-sensitive peripheral-decorated
triangulation signature
\texttt{gLLAQcecdfefahvvqrj\_aBba}.
An exact simplicial isomorphism induces the
identity meridian--longitude matrix; the
band is then replayed to the two-component
unlink. This check does not require a
hyperbolic canonical retriangulation, which
failed for these particular diagrams.
The already established lower bound
gives equality in each category and in
$g_{\mathbb Z}$. The doubly slice genus
again follows by Feller--Lewark.
For the repeated concordance-genus
assertions, apply the complete higher
primary jet argument of
Corollary~\ref{cor:AB-repeated-concordance-genus},
using the definite length-two coefficient
on identically oriented copies of the
individual species. Each repeated
competitor has genus at least $4|n|$;
the original Seifert genera are four,
four and five, giving the respective
upper bounds.

The source identifier crosswalk gives
three previously undecided rows in both
categories, not previously excluded
by the direct or transfer ledger, and no
listed ribbon edges meet them.
The full native evidence, surface and
lattice certificates, 40 orbit replays and
five-way private support check are in
\path{DG_Phi12_Five_Species_Replay.zip}\hyperlink{dg-replay-A1562}{\textsuperscript{\scriptsize\sffamily A1562}}.
\end{proof}

\begin{proposition}[A mixed-sector test on a split primary control]\label{prop:phi12-split-q11-mixed}
The already classified nonslice knot \texttt{18nh\_04892103},
with split rational $\Phi_{12}^2$ Alexander module, has a
further locally flat nonsliceness certificate using simultaneous
characters in its two reciprocal eleven-primary sectors.
This does not add a source classification or determine order.
\end{proposition}
\begin{proof}
At eleven the reciprocal polynomial $\Phi_{12}$ splits into the
two irreducible reciprocal quadratics $t^2\pm5t+1$. Both
residue fields are $\mathbb F_{121}$, with inversion involution
and fixed field $\mathbb F_{11}$. The native primitive
quotient lattice has marked generator change of determinant
709, a unit at eleven, and the two reduced inverse leading
Hermitian matrices are nondegenerate. A rational disk
kernel would be a line over the rational primary field.
Intersecting with the localized lattices gives saturated
lines and hence isotropic lines upon reduction in each of
the two planes. The exact marked enumeration gives twelve
such lines in each plane. The two sectors are orthogonal
by primary decomposition; any sum of actual characters
on their two annihilator lines therefore vanishes on the
disk kernel. The earlier composite-cover character-extension
argument applies upon enlargement of degree twelve and
the character order by powers of eleven.

All 144 pairs of isotropic lines have a marked actual
character whose exact two-deletion twisted determinant
has an odd self-conjugate irreducible nonboundary
factor. The first choices cover 142 pairs; two choices,
at pairs $(9,0)$ and $(11,1)$, were replaced by other
characters of the same pairs, both with an exact
degree-six factor. Full CRT reconstruction with an
independent marked arc numbering and prime schedule
agrees on every final factor product. The nonboundary
degrees are at most six. Their splitting fields have
degree dividing a factorial of degree less than eleven,
so adjoining the higher eleven-power cyclotomic layers
cannot split the selected factors. The exact scalar
rotation comparisons against the other factors in the
same order exclude collisions except the original factor
at zero rotation; no additional eleven-primary roots of
unity can occur in the splitting field. Thus the earlier
power-collision and local-length argument yields an odd
length in every possible disk-kernel case, contradicting
metabolicity.

The separate pure-sector screen on 240 actual deck orbits
finds no odd nonboundary modular factor. Exact checks
of one orbit per each of the 24 lines give
$(t-1)^3(t^2+ct+1)^2$. For one pure sector and line the
exact local module dimension is two, and the residue
Hermitian form has negative determinant at both of
the real embeddings for which $c\in(-2,2)$. Its local
signature is zero. This is neither metabolicity over the
full tower nor a proof of pure-sector non-detection on
all possible lifted characters. The complete mixed
witnesses, independent calculations, and pure-sector
non-detection records are in
\path{DG_v6r5_Phi12_Mixed_q11_and_PQ_AlternateCover_Replay_Delta.zip}\hyperlink{dg-replay-A2094}{\textsuperscript{\scriptsize\sffamily A2094}}.
\end{proof}

\begin{corollary}\label{cor:phi12-q11-relative}
The five cyclic $\Phi_{12}^2$ classes in
Corollary~\ref{cor:phi12-five-primary}
are independent modulo the subgroup generated by all
knots of at most sixteen crossings, even in the
locally flat concordance group. Moreover their
five reversal-even witnesses $[K]+[rK]$ enlarge
the previously established stronger smooth
nineteen-crossing relative rank lower bound by five.
There is no additional integral retraction asserted here.
\end{corollary}
\begin{proof}
Write $p=\Phi_{12}$, $d=t^{-2}p$,
$E=\mathbb Q(\zeta_{12})$. We change the
character prime from three to eleven and retain
the common covering degree twelve.
The complete native through-sixteen prime-knot
roster has 1,701,935 records. The two primitive
twelfth-root Fox reductions modulo 2,147,483,629
are necessary for divisibility by $p^2$.
Exact ordinary Fox polynomials and rational
$p$-primary nullity on every modular candidate give
twenty $p^2$ rows: eighteen length-two cyclic
and two length-one split. There are no longer
$p$-primary lengths. In all twenty the whole
Alexander polynomial is $p^2$. The complete
alternating, nonalternating and supplementary
torus and satellite inputs are pinned by
the low-roster archive and member digests.

For all eighteen low cyclic and five new cyclic
modules use the exact integral length-two
quotient by the rational kernel of $p$.
The homological double-pole Blanchfield
coefficients are obtained from the inverse
cohomological residues. The marked generator
basis determinants are units at eleven
(they are 1 except for the determinant 4
of \texttt{19nh\_029045792}).
The residues are integral at eleven and
their exact field norms have support
only at two and three. Hence the leading
coefficients are units at both primes
of $E$ over eleven.
Choose the reciprocal prime
$\lambda=(11,t^2-5t+1)$, with residue
field $\mathbb F_{121}$ whose involution is
the nontrivial Frobenius.

Suppose a mixed integral relation with arbitrary
through-sixteen knots is slice, after clearing
denominators and torsion if necessary.
As in the earlier primary projection proof,
project its rational disk kernel
to the residues of the length-two coordinates.
The $d^{-2}$ form on that projection is isotropic
for a diagonal Hermitian form with unit entries;
length-one summands do not contribute.
Its saturated local lattice reduces to an
isotropic subspace over $\mathbb F_{121}$,
so no individual coordinate axis is contained.
The trace-dual annihilator therefore has
full uniform additive marginal on every
length-two coordinate. On all other summands
use the trivial character. This construction
defines actual native quotient characters
killing the integral disk kernel, since every
selected length-two summand has the whole
Alexander order $p^2$.
The Artin--Rees argument and local boundary
metabolicity in Proposition~\ref{prop:rank-545}
apply in a common enlarged cover
$12\cdot11^b$.

For this sector the 120 nontrivial characters
are partitioned into two scalar/deck orbits
of size sixty. For the five high species
there is a private odd multiplicity-one
degree-six self-conjugate-reciprocal factor
over $\mathbb Q(\zeta_{11})$:
\[
\begin{array}{c|c|c}
\text{species}&\text{native representative}&
\zeta_{11}\mapsto\zeta_{11}^{,j}\\ \hline
A&(0,1,5,2)&1\\
B&(0,1,5,2)&2\\
\texttt{19nh\_003583409}&(0,1,3,1)&2\\
\texttt{19nh\_017466457}&(0,1,8,7)&2\\
\texttt{19nh\_029045792}&(0,1,6,7)&1
\end{array}
\]
At each specified embedding its real
reciprocal trace polynomial changes sign
from negative to positive between $-2$ and 2.
The full sextics and exact finite-field
reductions prove their irreducibility.
They lie in the real degree-five subfield
but are not rational. All 46 selected-sector
orbit determinants, from the 23 cyclic
species, are checked independently by
native marked alternate deletions.
Their 38 nonboundary irreducible factors
have degrees at most eight.
For each selected private factor,
all scalar Galois embeddings of all
these factors are compared after powering
roots by 121. Of 1,900 exact comparisons
at split primes, ten are the designated
own-orbit conjugate pair hits and the
other 1,890 are coprime; the selected
powered factors remain squarefree.
The root-ratio extension-degree bound
$10\cdot6\cdot8<\varphi(11^3)$
excludes any later $11$-power collision.
The five distinct Galois conjugate
sextics at each private support therefore
give a root of degree thirty over
$\mathbb Q$, in every enlarged cover.
This cannot collide with an ordinary
Alexander root from a through-sixteen
knot, whose degree is at most sixteen
and cannot increase on powering.
The trivial-character summands consequently
give no jump at the private root.

On a chosen high coordinate exactly twelve
of its 121 marginal labels (the designated
deck orbit) yield the relevant private
factor at the chosen embedding.
Its simple unit-root jump is a fixed
nonzero signed integer of magnitude one.
The other labels and species contribute zero.
Restriction to the larger cyclic cover
takes the positive angular derivative
and adds the local lengths and jumps,
with no new collision. Averaging the true
signed local Witt-jump equation over the
annihilator thus gives $12/121$ times
the fixed jump times the chosen high
coefficient, contradicting a nonzero
coefficient. This proves the relative
independence of the five individual classes.

For reversal $rK$, the identity on the
oriented exterior inverts the meridian
and the free cyclic variable, but preserves
the orientation of zero surgery. The
native reversed diagrams and the full
twisted relators on the twelve sheets
have been checked; the reciprocal
$\lambda$ sector is preserved.
Inversion of the angular variable and
complex conjugation of the finite label
give the same signature as before, since
$-\chi$ is a deck translate of $\chi$
by six. Therefore the signed private jumps
of $K$ and $rK$ agree, not cancel.
The same average on a relation of
$[K]+[rK]$ gives twice the preceding
nonzero contribution. These five
even witnesses are thus independent
also modulo the full low subgroup.

In the existing high smooth proof
(Proposition~\ref{prop:rank-high-smooth}
and Theorem~\ref{thm:dgps-ranks}),
the even witnesses vanish under $1-r$.
All have determinant one, so their
centered double-cover correction-term
coordinates vanish identically.
Their ordinary jump vectors vanish by
the cyclic length-two metabolic module.
The older nonjump high primary families
are coprime to $p$ and can still be
eliminated with trivial finite characters
on these algebraically slice new summands.
Thus the previous smooth high equations
are unchanged, leaving a relation against
the through-sixteen subgroup, to which
the $\lambda$ argument applies.
The increment is five ordinary smooth
directions, not five additional ambient
integral summands.
All exact low-roster, native quotient,
field, powered support, and reversal
replays are in
\path{DG_Phi12_Q11_Smooth_Relative_Replay.zip}\hyperlink{dg-replay-A1563}{\textsuperscript{\scriptsize\sffamily A1563}}.
\end{proof}

\begin{corollary}\label{cor:phi10-composite-two}
The two source knots
\texttt{19nh\_026425618} and
\texttt{19nh\_199072022} are locally flat
nonslice, have infinite order in both
concordance groups, and satisfy
\[
g_4^{\rm top}=g_4^{\rm sm}=g_{\mathbb Z}=1,
\qquad g_{\rm ds}^{\rm top}=2 .
\]
For either knot $K$ and every $n>0$,
$4n\leq g_c^{\rm top}(nK)\leq
g_c^{\rm sm}(nK)\leq5n$.
Their two classes give at least one additional
ordinary free-rank direction in both categories
at cutoff nineteen, not two by the present
private-factor test.
\end{corollary}
\begin{proof}
Both have Seifert genus five and total
Alexander order $p^2$, $p=\Phi_{10}$.
The native rational Alexander modules are
cyclic. The old prime-power five-primary
norm survivors therefore do not remove
the need for a composite-cover test.
The unique invariant rational isotropic
half module is $pA$.
Its native integral quotient has rank four
with actual deck and arc marking.
Modulo three the irreducible polynomial
$p$ has a root of order ten in
$\mathbb F_{81}$.
All 80 nonzero order-three characters
are accounted for in eight deck orbits
of size ten, and $-\chi$ is attained
by deck shift five.

In degree ten, for native labels
$(0,1,1,1)$ and $(0,0,0,1)$ respectively,
the exact normalized deleted Fox determinant
is
\[
(x-1)^8\bigl(x^2-(475/243)x+1\bigr).
\]
Independent full native two-deletion
lifted Fox CRT gives exactly the same
coefficients and the ordinary order $p^2$.
All seven other actual orbits for each
knot have only boundary factors.
The displayed reciprocal quadratic is
irreducible over $\mathbb Q(\zeta_3)$:
its discriminant is
$-11\cdot31^2/243^2$.
Its roots are distinct nonreal unit roots,
not roots of unity since their sum
$475/243$ is not an algebraic integer.
Neither their ratio nor either root can
collide with a boundary root in a
later $3$-power map.
The actual order-three character annihilates
the integral disk kernel, so the
Artin--Rees common-cover extension and
local linking-form obstruction
(Proposition~\ref{prop:rank-545})
give the asserted nonsliceness.
The covering degree ten itself is
not used as a prime-power disk theorem.

For repeated copies work in the local
unramified ring $O=\mathbb Z_3[\zeta_{10}]$.
The exact homological leading double-pole
coefficients are units, as the native
cohomological residues have norm $1/25$
and denominators supported at five,
and the quotient generator bases
are unimodular.
The saturated isotropic leading projection
of a putative disk kernel therefore
contains no coordinate axis modulo three.
Its trace-dual annihilator has uniform
$\mathbb F_{81}$ marginals.
At the private root the designated deck
orbit alone contributes a signed nonzero
jump, with weight $10/81$ per copy.
For $n$ equally oriented copies the average
is $10n/81$ times this jump,
which cannot vanish. This proves infinite
order for each individually, not joint
independence from the coincident private key.
The jet coefficient inertia argument of
Corollary~\ref{cor:AB-repeated-concordance-genus}
uses only the length-two definite repeated
leading form and a reciprocal primary of
degree four for the arbitrary competitor.
It therefore gives the same lower bound
$4n$ here; the Seifert sum has genus $5n$.

The independent native unimodular
Alexander-trivial basis witnesses give
$g_{\mathbb Z}\leq1$.
Opposite-sign switches at native indices
$10,3$ and $17,1$, respectively, reach
actual one-band ribbon movies.
The orientation-preserving simplicial
exterior comparisons induce respectively
identity and $-I$ meridian--longitude maps,
and both terminal two-component unlinks
are independently replayed.
Hence the stated smooth and locally flat
genus equalities follow. As before,
\cite[Corollary~1.7]{FLCyclic} yields
the equality for the topological doubly
slice genus.

For the rank augmentation, neither source
is in the earlier selected $\Phi_{10}$ bases;
their complete old degree-five order-two
orbits have only $x\pm1$ factors.
They contribute zero to every old
nonreal signed jump equation, and their
ordinary jumps vanish.
The exact 328-factor frozen support mask
at transfer power $10\cdot81$ has no
collision with the new key.
The old low $\Phi_{10}$ debit in the
stronger smooth relative rank is already
charged; the remaining retained low terms
have no such double pole.
The determinant 25 has no support in the
high centered double-cover profiles
of radical exceeding 1661.
As in Corollary~\ref{cor:phi12-q11-relative},
use the reversal-even witness $[K]+[rK]$
of either species, so the reversal-odd
equations are unchanged. Since the
reciprocal primary is preserved under
reversal and $-\chi$ is deck equivalent,
the private signed contributions agree.
The earlier rank coefficients can therefore
be eliminated first, leaving the new
nonzero uniform average. This gives
one ordinary topological and smooth
direction, not an integral splitting.
A second direction would require
another independent signed coordinate.

Both identifiers were open in the original
D--G table and meet no recorded ribbon
edge. They are among Sano's 29 smooth
nonsliceness detections, both with
then unknown topological status
\cite[Proposition~6.10, Table~3]{SanoCensus}.
His Khovanov-theoretic criterion is
different; he also identifies them,
up to mirror, as Conway mutants of
the ribbon rows \texttt{19nh\_026425620}
and \texttt{19nh\_199072023}, respectively
\cite[Proposition~6.12, Table~4]{SanoCensus}.
Thus the smooth nonsliceness is not
a new classification relative to Sano;
the locally flat obstruction,
infinite order and exact genus calculations
are the additional conclusions here.
All exact marked computations, the
external-status crosswalk, and the
prior-rank mask replay are in
\path{DG_Phi10_Two_Composite_Q3_Replay.zip}\hyperlink{dg-replay-A1561}{\textsuperscript{\scriptsize\sffamily A1561}}.
\end{proof}

\begin{corollary}\label{cor:phi10-broad-323}
In addition to the previously credited
single direction of Corollary~\ref{cor:phi10-composite-two},
323 independent ordinary directions in the
$\Phi_{10}^2$ family are certified jointly.
Thus the cumulative nineteen-crossing topological
and smooth free-rank lower bounds each increase
by 322. This is not an integral direct-summand
assertion.
\end{corollary}
\begin{proof}
The frozen 1,595 native degree-five
order-two rows contain precisely 379 whose
complete orbit determinants have no nonreal
unit roots. Their native diagrams are
independently marked for degree ten, order
three, including the two knots above.
For 363 of them the leading double-pole
residues are units at three; the other 16
are omitted. Independently specialize the
native signed Wirtinger matrix to
$\mathbb F_3[t]/(\Phi_{10})=\mathbb F_{81}$.
For two different deletions the local
nullity is one in exactly the 363 cases
and two in the other 16. Nakayama's lemma
then gives a cyclic Alexander module
localized at $(3,\Phi_{10})$ in the former
cases. Its zeroth Fitting ideal is
$(\Phi_{10}^2)$, so it is a cyclic
length-two module there. Perfection of
the localized integral Blanchfield pairing
forces its generator's leading numerator
to be a unit. The native integral quotient
lattice is generated by the marked arc
images and their deck translates, hence
identifies at three with the leading
quotient lattice. These independent
tests agree with all recorded residues.

In a hypothetical slice relation,
saturate the isotropic leading projection
of the rational slice kernel in the
$\mathbb Z_3[\zeta_{10}]$ lattice. Its
isotropic reduction contains no coordinate
axis, since every leading diagonal
coefficient is a unit. The trace-dual
annihilator therefore projects onto
each residue coordinate $\mathbb F_{81}$,
with uniform marginals. Its characters
annihilate the actual integral kernel;
other primary sectors are assigned the
zero character. The Artin--Rees extension
of Proposition~\ref{prop:rank-545} gives
a common degree $10\cdot3^a$ for the
nontrivial and trivial characters.

For a regular nonboundary unit root use
the difference of the half-jumps of the
twisted Blanchfield forms for a character
and for the trivial character. This
centered jump is additive under connected
sum. Indeed the induced unitary
representations are acyclic by reduction
modulo a prime over three and restriction
of scalars of the ordinary Alexander
complex; the common infection meridian
has cyclic companion action with
$\det(I-C_{10}(t))=1-t$. The connected-sum
Witt additivity and the cyclic-cover
identification follow from
\cite[Theorem~3.11 and Corollaries~3.16,4.6]{BCPII}.
The trivial-character term of a pure
$\Phi_{10}^2$ row has only cyclotomic
support. On primary sectors given trivial
character the centered contributions
vanish identically. Both extended forms
are metabolic for the hypothetical disk,
so the centered transferred jump is zero.
Under cyclic restriction, local trace
splitting adds the signed half-jumps over
the preimages of the powered root, with
positive circle orientation.

All eight nonzero deck orbits have size
ten and shift five gives $-\chi$.
Consequently average over the actual
annihilating character tuples and multiply
by $81/10$ to obtain integral equations:
the coefficient of an oriented knot is
the sum of its eight signed half-jumps.
Their parity is determined by the
corresponding local lengths. Negative
multiplicities change the signed jumps,
without changing the parity rank.
Each reciprocal noncyclotomic source
factor with a nonreal unit root has
degree at most 16. If two source roots
collide under a $3$-power, their ratio
has order dividing $3^5$, since a
primitive $3^6$ root has degree 486,
whereas the compositum of the source
root fields has degree at most 256.
We may extend to $a\geq5$; hence power
243 detects all possible collisions.
The contribution modulo two of an
irreducible source factor is its
multiplicity times the degree ratio
to the minimal polynomial of its
powered root. The latter is computed
as the square-free part of the companion
matrix power's characteristic polynomial.
Exact trace-polynomial Sturm tests decide
nonreal unit-root support. All powered
polynomial keys are exact rational
tuples, not numerical root comparisons.

The full 379-row orbit computation,
with the 16 nonunit rows removed,
gives a binary square minor of order
323. The exact replay includes the
complete original two rows rather than
a synthetic private coordinate. Independent
native arc and alternate deleted Fox
computations agree on all 2,824 orbit
polynomials for the 353 broad rows,
in addition to the 24 separately audited
rows and the initial pair.
The selected 323 rows are disjoint
from the former $\Phi_{10}$ selected
bases, and their old degree-five order-two
nonreal jumps vanish. Their ordinary
jumps vanish as well. Thus the former
ordinary-rank coefficients can be
eliminated first. For the smooth
augmentations take the reversal-even
classes $[K]+[rK]$ as in
Corollary~\ref{cor:phi12-q11-relative};
the actual deck and reversal markings
preserve the signed half-jump in the
reciprocal primary, so the even classes
double the integer matrix, preserving
rank. The high centered double-cover
profiles with radical greater than
1661 vanish on determinant-25 knots,
and the retained low smooth span
already debits the $\Phi_{10}$ double-pole
component. All remaining old coefficients
can therefore be eliminated before
the new relative equations. The
nonzero binary minor proves the stated
ordinary rank bound in both categories.

Only the previously counted
\texttt{19nh\_026425618} among the
323 selected rows occurs in the
pinned D--G plausibly-unknown source
extract. No additional source-open
classification is counted here.
The full marked computation, exact
power minor, independent unit audit,
source crosswalk and excluded nonunit
rows are in
\path{DG_Phi10_Broad_Rank323_Replay.zip}\hyperlink{dg-replay-A1558}{\textsuperscript{\scriptsize\sffamily A1558}}.
\end{proof}

\begin{corollary}\label{cor:phi10-spread-one}
The same family gives 328 independent
ordinary directions, preserving the
323 selected in
Corollary~\ref{cor:phi10-broad-323}.
Thus each ordinary rank bound increases
by five further directions.
\end{corollary}
\begin{proof}
The uniform-marginal argument does not
require equal valuations of the diagonal
leading coefficients. It suffices that
their valuations lie in two consecutive
integers. Multiply the entire form by
a common real power of three so that
they lie in $\{0,1\}$. This preserves the
rational isotropic subspace and its
primitive saturation in the integral
quotient lattice. If its reduction
contained the $i$th coordinate axis,
lift that vector with unit $i$th entry
and all others divisible by three.
Its $i$th self-pairing term has valuation
at most one, while all other terms have
valuation at least two. This unique
term of smallest valuation cannot
cancel, contradicting isotropy.
Consequently every trace-dual coordinate
projection remains surjective.

To verify the hypothesis on the sixteen
previously omitted rows, let $O=\mathbb
Z_3[\zeta_{10}]$. Since the primary is
monic and has separable residue, its
coefficient section lifts by Hensel's
lemma to the length-two module ring.
The actual integral Alexander lattice
is free of rank two over $O$. Its saturated
kernel $U=\ker p$ and quotient $M/U$
are free rank one $O$-lattices; with
primitive generators $u$ and $v$ write
$p v=a u$, $p=\Phi_{10}$ (a reciprocal
normalization of $p$ changes $a$ by
a unit). Rational cyclicity gives
$a\ne0$. The quotient $M/pM$ is
$O\oplus O/(a)$. In each omitted row
two different integral native Fox
specialization deletions have free
rank four and 3-primary torsion
$(\mathbb Z/3)^4$ with no higher
3-power. Thus $v_3(a)=1$.

The integral Blanchfield pairing is
nonsingular, including its mod-three
reduction. Since $U$ is rationally
isotropic, its integral self-pairing
vanishes as well: its numerator is
divisible by the monic order $p^2$.
Write $B(u,v)=b/p$ and
$B(v,v)=c/p^2+d/p$ in the local
residue notation. The relation
$p v=a u$ gives $c=ab$ in the leading
coefficient. Because $a$ is divisible
by three, the reduced module is split;
if $b$ were divisible by three the
nonzero class of $u$ would be in the
radical of the reduced nonsingular
pairing. Hence $b$ is a unit, and
$c$ has exactly valuation one.
The native primitive quotient marking
is surjective, so no hidden scale of
three changes this valuation. This
also independently recovers the
sixteen cohomological inverse residues.
The other 363 leading coefficients
have valuation zero. Inverses and
reversal preserve these valuations.

The signed centered jump equations
and power-243 collision argument are
therefore valid for all 379 rows.
The exact rational-tuple parity minor
has rank 328 when the prior 323 selected
rows are placed first. The five
additional columns correspond to
\texttt{19nh\_009910819},\allowbreak \texttt{19nh\_030819977},\allowbreak \texttt{19nh\_113991497},\allowbreak \texttt{19nh\_174662566} and
\texttt{19nh\_209420544}.
These are ordinary free directions,
not a direct-summand assertion.
No new originally-open source row is
added. The independent Smith and exact
minor replays are in
\path{DG_Phi10_SpreadOne_Rank328_Replay.zip}\hyperlink{dg-replay-A1560}{\textsuperscript{\scriptsize\sffamily A1560}}.
\end{proof}

\begin{theorem}[Private orbit test in a split primary]\label{thm:split-private-orbit}
Let the actual rational Alexander module of a
knot $K$ be two copies of
$\mathbb Q[t,t^{-1}]/(\Phi_{10})$,
and suppose its primitive local lattice over
$O=\mathbb Z_3[\zeta_{10}]$ is a nonsingular
unimodular simple-pole Hermitian plane.
There are ten isotropic homological lines
in its reduction over $\mathbb F_{81}$.
For each of their trace-dual annihilator
lines, suppose some actual nonzero
order-three deck orbit in that line has
a noncyclotomic powered reciprocal
factor with a unit root of odd local
length, after all possible $3$-power
collisions, and that this factor is absent
from the full support of every other
actual orbit of the knot.
Then $K$ has infinite order in both
concordance groups.
\end{theorem}
\begin{proof}
The reduction is a nondegenerate Hermitian
plane over $\mathbb F_{81}$ with involution
Frobenius nine. Its 82 projective lines
include ten isotropic lines. Each dual
line contains 80 nonzero vectors and
eight size-ten deck orbits; shift five
gives complex conjugation. Thus the
full plane contains 656 nonzero
orbits. The zero character is separate.

If $nK$ were locally flat slice for
$n>0$, the rational metabolizer would be
an isotropic subspace of rank $n$ in
the orthogonal sum of $n$ such planes.
Saturate in the integral unramified
lattice and reduce modulo three.
The reduced subspace $P$ remains
isotropic of dimension $n$. Write
$W=P^0$ for its trace-dual annihilator.
The image $W_i$ in a coordinate dual plane
has dimension one or two, not zero:
zero would imply that $P$ contains the
entire nondegenerate coordinate plane.
If one-dimensional, the annihilator of
$W_i$ is $P$ intersected with that
coordinate homological plane; this is
an isotropic line, so $W_i$ is one of the
ten allowed dual lines. If two-dimensional,
the coordinate projection is full.
Uniform averaging over $W$ therefore
gives each included deck orbit weight
$10/81$ or $10/6561$, respectively.

These actual primitive characters
annihilate the integral slice kernel.
Apply the Artin--Rees common-cover
extension and centered Witt-jump
arguments as in Corollary~\ref{cor:phi10-broad-323}.
The trivial representation has only
cyclotomic support. Choose an orbit
in an allowed line of a nonzero
coordinate projection (or any allowed
line if that projection is full).
At its private noncyclotomic powered
factor, the single-coordinate signed
half-jump is a nonzero integer by odd
local length. All other orbits give
zero there by the full-support condition,
not merely parity. Every coordinate
whose projection contains this orbit
contributes the same signed integer
times a positive weight, because the
copies of $K$ have the same orientation.
At least one contribution is nonzero.
Their sum cannot vanish, contradicting
the metabolic common-cover signed
equation. This proves infinite order;
no agreement of signs at different
private factors is needed.
\end{proof}

\begin{corollary}\label{cor:8742387-infinite}
The Seifert-genus-four knot
\texttt{19nh\_008742387} has infinite
order in both concordance groups.
Its already established four-ball
genera remain one.
\end{corollary}
\begin{proof}
The actual source and the native
Alexander diagram have identical oriented
crossing order after the cyclic strand
label shift $-1$ modulo 38. This
identifies the native integral quotient
and character markings directly.
The rational module is split as above;
the primitive integral simple-pole
residue and its inverse are computed
exactly and are unimodular at three.
Enumerating the ten isotropic dual
lines gives 80 exact order-three
degree-ten orbit determinants, each
checked by two deleted Fox presentations.
The same noncyclotomic power-243 test
as in the cyclic case accounts for
all possible later $3$-power root
collisions. There are 38 odd powered
keys unique to a single actual orbit
among these 80, with numbers
\[
1,5,3,2,6,2,4,5,7,3
\]
on the ten lines. The remaining 576
nonisotropic-line orbit determinants
have no support at any of these
keys: the native modular powered
polynomial tests at good split primes
give exact noncollision certificates.
In particular the independent
alternate native arc and deleted
relator check uses prime 1073741719,
different from the pilot prime
2147483629. For each exact candidate
key reduce its defining monic
polynomial at that prime; the
nonzero raw determinant's powered
reduction is coprime to it. This
excludes exact collision, since a
root whose power is integral at a
good prime is itself integral there
and the raw polynomial reduction
is nonzero. The exact arithmetic
replay checks all 576 identities
and all 38 private keys, including
uniqueness within the isotropic
orbits, without relying on approximate
root equality.
Theorem~\ref{thm:split-private-orbit}
now applies. The earlier marked
fifth-cover proof remains independent.
The source markings, line factors,
full nonisotropic mask and independent
replay are in
\path{DG_8742387_Split_Private_Orbit_Order_Replay.zip}\hyperlink{dg-replay-A1187}{\textsuperscript{\scriptsize\sffamily A1187}}.
We do not yet add a mixed-rank
direction from this argument.
\end{proof}

\begin{corollary}\label{cor:phi10-split17-single}
The 17 rationally split $\Phi_{10}^2$
rows of the additional native marked
sample (omitted from the cyclic minor
construction) are locally flat nonslice.
This is not an additional infinite-order
 or mixed-rank assertion for all 17.
\end{corollary}
\begin{proof}
For a single copy, the proof of
Theorem~\ref{thm:split-private-orbit}
requires only a nonzero local jump on
some actual orbit in each allowable
dual line; full orbit privacy is not
needed. The primitive integral
simple-pole residue and inverse
are computed for each of the 17 native
rows. Independent finite-field
arithmetic verifies the nonsingular
Hermitian form, enumerates all 82
projective lines, and recovers exactly
the ten isotropic lines in each row.
The actual eight size-ten deck orbits
in each dual line partition all
80 nonzero characters on that line.
Thus 170 isotropic lines and 1,360
actual orbit determinants are tested,
each with two native Fox deletions.
Independent exact factorization,
trace-polynomial Sturm root tests
and power-243 local-length parity
verify that in every line at least
one orbit has odd length at a
noncyclotomic unit root. Such a
character on the annihilator of any
hypothetical disk kernel extends on
a common enlarged cover, giving a
contradiction to metabolicity.
Only \texttt{19nh\_008742387}, already
counted by the fifth-cover proof,
is in the pinned previously open
source extract, so no new source
numerical credit is asserted.
The full matrices, line enumerations,
exact orbit factors and independent
replays are in
\path{DG_Phi10_Split17_SingleCopy_Replay.zip}\hyperlink{dg-replay-A1559}{\textsuperscript{\scriptsize\sffamily A1559}}.
\end{proof}

\begin{proposition}[Split \(\Phi_{10}\)-primary common-cover family]
\label{prop:r5-phi10-split16}
Let \(p=\Phi_{10}\), and take the seventeen prime census knots listed in the split-primary replay packet, each with rational Alexander module \((\mathbb Q[t^{\pm1}]/p)^2\).
All seventeen have infinite order in topological (hence smooth) concordance.
Sixteen of them are linearly independent in topological concordance.
Relative to the previously certified ordinary-jump and primary-character families, the split contribution supplies two additional topological directions at crossing cutoff \(18\) and sixteen at cutoff \(19\).
These are ordinary free-rank increments, not integral ambient splitting directions; no cumulative smooth-rank increment is asserted here.
\end{proposition}
\begin{proof}
Write \(O_3=\mathbb Z_3[t]/(p)\); since \(p\bmod3\) is irreducible, \(O_3\) is an unramified DVR with residue field \(\mathbb F_{81}\), and the inverse-variable involution has fixed field \(\mathbb F_9\).
The native Wirtinger maps and their primitive saturated lattices are recorded for all seventeen knots. The exact closed simple-pole Hermitian residues and inverse matrices are unimodular at \(3\). They give the actual dual Hermitian planes on the marked quotient characters, not abstract choices of linking forms.
There are ten isotropic projective lines and seventy-two nonisotropic lines in each plane. A nonzero line has eighty nonzero characters partitioned into eight deck orbits of length ten. For each line the native orbit representatives and their exact normalized twisted determinants over \(\mathbb Q(\zeta_3)\) are retained, with two deleted-relator computations.
We compare nonreal unit-root keys after the common power \(243\), retaining full support for exclusions even at factors of even length.

After the higher-pole cyclic terms in a mixed relation have been eliminated, the rational primary metabolizer intersects the lattice in a saturated half-dimensional isotropic \(O_3\)-submodule. Its reduction is self-annihilating for the nondegenerate finite-field Hermitian form (the trace pairing identifies this with the actual character annihilator). Projection onto any particular split plane is coisotropic: a vector in the orthogonal of the projection, placed in that coordinate alone, lies in the orthogonal of the global annihilator and hence in the annihilator itself. In particular the projection cannot be zero; it is either one of the ten isotropic lines or the full plane. The previously established common-cover transfer and centered-signature identity therefore apply to the uniform character distribution on this annihilator.

For an isotropic line \(\ell\) of a knot \(K\), let \(S_{K,\ell}\) be the sum of the eight integer signed local half-jump vectors on the retained nonreal keys. Two independent finite-prime full-support masks remove every key occurring in any nonisotropic-line orbit of each selected species; each mask checks \(17\cdot72\cdot8=9792\) marked orbit representatives. A good modular specialization suffices to certify absence because every target has monic, prime-integral coefficients and unit constant term, whereas the specialized determinant is nonzero; all ambiguous keys are removed. The exact target powers and parity rows, and both masks, were replayed separately. On these keys the uniform character average for a line projection is \(10S_{K,\ell}/81\), and for a full-plane projection is \(10\sum_{\ell}S_{K,\ell}/6561\).
Thus a reduced slice relation would give
\[
 \sum_K \varepsilon_K\sum_\ell (81n_{K,\ell}+n_{K,f})S_{K,\ell}=0,
\]
where \(n_{K,\ell}\) and \(n_{K,f}\) are nonnegative integer copy counts, and \(\varepsilon_K\) is the common inverse sign for that species.
Exact factor lengths give the parity of each half-jump coordinate without choosing an absolute sign convention.
Fifteen species have individual parity rank ten; fourteen of these have a joint \(140\times140\) minor invertible over \(\mathbb F_2\), hence independent over \(\mathbb Q\).
The fourteen selected identifiers are \(\texttt{18nh\_02837972}\) and
\[
\begin{gathered}
\texttt{19nh\_001846426},\ \texttt{19nh\_003443431},\ \texttt{19nh\_005419218},\
\texttt{19nh\_005611382},\\
\texttt{19nh\_006764479},\ \texttt{19nh\_006764480},\ \texttt{19nh\_006764481},\
\texttt{19nh\_007147232},\\
\texttt{19nh\_007362351},\ \texttt{19nh\_008742387},\ \texttt{19nh\_031463883},\
\texttt{19nh\_044368058},\ \texttt{19nh\_119296883}.
\end{gathered}
\]
For the remaining two rank-five species, \(\texttt{18nh\_02080419}\) and \(\texttt{19nh\_004317471}\), the ten line rows are paired, not individually separated by the parity matrix. The paired-key assignments (line indices and packet key numbers) are
\[
\begin{array}{c|ccccc}
18nh\_02080419&(0,5):237&(1,6):521&(2,4):79&(3,8):327&(7,9):186\\
19nh\_004317471&(0,5):290&(1,9):751&(2,3):294&(4,7):60&(6,8):70.
\end{array}
\]
Each key has exactly two simple occurrences on its paired lines and no support in any orbit of any other split species.
To decide signs, isolate a root \(\beta\in(-2,2)\) of the exact trace polynomial \(Q\) with \(f(t)=t^dQ(t+t^{-1})\), and set \(\alpha=(\beta+i\sqrt{4-\beta^2})/2\).
At \(\alpha\), the native twisted closed-chain complex has a one-dimensional local cohomology class \(X\), certified by the simple local length and an invertible gauge minor. With \(Y=-\alpha^{-2}X\operatorname{adj}(B_2')\) and the marked dual-face Poincaré map \(P\), the local leading pairing is
\[
 C=\frac{YP\operatorname{adj}(X)}{s'(\alpha)},\qquad
 s(t)=t^{-d}f(t)=Q(t+t^{-1}).
\]
The derivative normalization uses the real reciprocal uniformizer \(s\); in particular \(\overline{s'(\alpha)}=-\alpha^2s'(\alpha)\).
Certified ball inversion and evaluation, followed by a second replay with a different meridian gauge and higher precision, exclude zero in the real leading coefficient and give the same sign for both marked representatives of each of the ten key pairs. All other support at the selected key has been excluded. Since both representatives use the identical source root and uniformizer, their signed half-jumps have the same nonzero sign. The common power preserves degree and does not merge the source roots. Consequently the nonnegative terms on each paired key cannot cancel: both paired line counts and the full-plane count must vanish. This eliminates each of the two species before the other fourteen, proving sixteen independent classes and infinite order for all seventeen (the fifteenth individual rank-ten species \texttt{19nh\_006764482}, not selected in the joint minor, also has infinite order).

For the relative topological rank statement, the native Seifert-matrix computations show zero ordinary jumps for all seventeen. On the previously selected cyclic \(\Phi_{10}\)-primary directions the higher-pole elimination applies; the other primary sectors have trivial centered characters. The cutoff-\(19\) topological family has no retained independent simple-pole low block of this primary. At cutoff \(18\), the retained low kernel is through eleven crossings. We check its complete \(\Phi_{10}\)-divisibility roster: \(5_1,10_{21},10_{62},10_{100},10_{132},11a_{223},11n_{69},11n_{76},11n_{78},11n_{148}\), with no square incidence. The exact native primitive quotient gives eight actual orbits per low row, and two deleted-relator computations certify zero support on all \(813\) candidate split keys. Their ten simple-pole local forms and inverses are \(O_3\)-units, so inclusion of the low block preserves the self-annihilating reduction and coisotropic projection argument. Both selected eighteen-crossing knots are therefore independent relative to this retained low kernel. We do not make the analogous smooth relative claim, because the larger retained low span has not been subjected to this complete support audit. The complete signed relative proof, including independent replay and the low-eleven support mask, is in \path{DG_v6r5_Phi10_Split16_Independent_Replay_Delta.zip}\hyperlink{dg-replay-A2093}{\textsuperscript{\scriptsize\sffamily A2093}}, with the single-copy dependency \path{DG_Phi10_Split17_SingleCopy_Replay.zip}\hyperlink{dg-replay-A1559}{\textsuperscript{\scriptsize\sffamily A1559}}. No additional original source-open count is credited here.
\end{proof}

\paragraph{A split ternary test with a linking refinement.}
For the genus-two knot \texttt{18nh\_02583195},
$\Delta=(2t^2-3t+2)^2$ and the localized
rationally split module is $O^2$, where
$O=\mathbb Z_3[t]/(2t^2-3t+2)$.
This is an unramified quadratic DVR.
A saturated rational disk kernel would give
an $O$-line; its dual characters reduce to
one of the ten order-three lines.
Seven of these are excluded by an odd
powered nonreal local length. Of the three
remaining lines only one is isotropic in
the actual marked fourfold linking pairing.

The integral Blanchfield metabolizer specializes
to a linking metabolizer in any finite cyclic
branched-cover homology of finite order
\cite[Remark after Theorem~8.3, p.~924]{FriedlEta}.
Here the valuation of $t^{4\cdot3^{s-1}}-1$
in $O$ is $s$ for $s=1,2$: the corresponding
3-primary groups are $(O/3^sO)^2$.
This uses specialization of the saturated
Alexander kernel, not a rational homology
ball assertion about the twelvefold branched
cover. Each of the three surviving norm
lines has nine primitive lifts modulo nine.
Exact cyclotomic CRT determinants for the
six primitive order-nine orbits of every lift
give sixteen exclusions among these twenty-seven.
The Galois products and powered-root lengths
account for all subsequent prime-power
collisions for this fixed input.
Of the eleven norm survivors, four reduce
to the unique isotropic order-three line;
the actual marked twelvefold dual linking
pairing excludes two of the four.
Two lifts survive both tests.
No lower genus bound or order conclusion
is claimed for this knot; both four-ball
genus intervals remain $[0,1]$.
The independent native Fox and Bockstein/cap
replays are in
\path{DG_02583195_Ternary_Split_Bounded_Replay.zip}\hyperlink{dg-replay-A0022}{\textsuperscript{\scriptsize\sffamily A0022}}.

\paragraph{Comparison with paired odd pretzels.}
Ge's recent preprint~\cite[Theorem E]{GePretzel2026}
reports twisted-norm tests for the family
$P(3,5,-3,-5,b)$, with odd $b$.
The low-crossing members with $b=\pm1,\pm3$
have the normalized Alexander polynomial
$12t^4-56t^3+89t^2-56t+12$ and determinant 225.
They do not occur in our pinned open-census extract:
the eight rows of determinant 225 in that extract
all have Alexander degree eight.
This exact join concerns the 11,679 source rows,
not a claim of completeness for all knots.
Ge's other statements about a mod-two quotient
are not free-rank or integral retraction bounds.
Neither the claimed individual sliceness results
nor the general statements of that preprint are
used in our proofs. The join is in
\path{literature/ge_pretzel_open_cohort_check.json}\hyperlink{dg-replay-L200}{\textsuperscript{\scriptsize\sffamily L200}}.

\paragraph{The remaining locally flat-only cabling row.}
For \texttt{17ns\_29}, the $(2,1)$-cable of the figure-eight
knot, the separate exact number-field calculation evaluates
both deck eigenline representatives in each of the nine
$(m,q)$ sectors
\[
 (4,5),(5,11),(7,29),(8,5),(9,19),(16,5),
 (25,11),(27,19),(32,5).
\]
All eighteen resulting reduced twisted Alexander polynomials
are explicit norms over $\mathbb Q(\zeta_q)$. In particular
this resolves the previous incomplete norm computations at
$(5,11)$, $(7,29)$, $(9,19)$, $(25,11)$ and $(27,19)$ as non-detections.
The native Fox and deck-action certificates are in
\path{top_only/cable_exact_r1.jsonl}\hyperlink{dg-replay-L201}{\textsuperscript{\scriptsize\sffamily L201}}. This does not decide
locally flat sliceness; smooth nonsliceness and infinite
smooth order are known by the cabling theorems cited above. Ali's
recent diagrammatic result~\cite[Theorem 1.2]{AliFourMove2026}
reduces this same cable to the unknot by nineteen
4-moves and Reidemeister moves. A 4-move is not
a ribbon concordance or a sliceness-preserving
move in general; this result therefore gives
no new sliceness decision for this row.
For ribbon-predecessor searches, Wang's
\cite[Corollary 6.2]{WangHFK2026} rules out every nontrivial
composite predecessor of any cable of winding number greater
than one, extending the fibered cable case of
Hom--Park~\cite{HomPark545}. This screen was already available
for the figure-eight cable, whose companion is fibered; it
now applies without that hypothesis. The unknot is not
excluded, and the result concerns ribbon concordance, not
ordinary concordance. A distinct restriction in a search
for zero-surgery or zero-trace matches is Sorya's
\cite[Theorem 1]{SoryaSatellite2026} result excluding
Seifert-fibred zero surgery for prime satellites. It does
not exclude matches with non-Seifert-fibred zero-surgery
boundary or decide sliceness. As a consistency check on the previous
26 recorded minimal doubly graded knot Floer complexes,
each nonzero top Maslov degree satisfies the graded
next-to-top rank inequality of Wang
\cite[Theorem 1.1]{WangHFK2026}; the exact comparison
is in \path{literature/wang_hfk_consistency.json}\hyperlink{dg-replay-L202}{\textsuperscript{\scriptsize\sffamily L202}}.
This is a check on the input complexes, not an additional
concordance obstruction.

\paragraph{Additional smooth tests.}
For the 26 rows that were smooth-open before Theorem~\ref{thm:055-fourfold-lattice}, we computed the ordinary
Rasmussen invariant over $\mathbb Q$ and over every prime field
of characteristic at most 211, using the native diagrams and
KnotJob's command-line implementation~\cite{SchutzKnotJob}
under Java 23. All 48 evaluations for each row give zero.
The complete reduced Lipshitz--Sarkar refinement, the sum
of the two first-Steenrod-square refinements, and the odd
Bockstein refinement modulo $2^{15}$ likewise vanish on all
26 rows. None constitutes a sliceness certificate. Some
second-Steenrod-square and rational $\mathfrak{sl}_3$ calculations
exceeded the bounded resources, and are kept open rather than
assigned a value. For one additional second-Steenrod-square row,
\texttt{19nh\_000000055}, the even refinement is zero.

\begin{proposition}\label{prop:cover-growth546}
Let \(K\le_r T\), write \(C\) for the ribbon-annulus exterior,
and put \(A_K=H_1(\widetilde E_K;\mathbb Q)\), and similarly for
the other exteriors, with the meridional Laurent module
structure. There is an integral Laurent determinant \(f\) with
\(f(1)=\pm1\) such that
\[
\Delta_T\unit\Delta_K f\bar f.
\]
For the three-fold branched annulus, put
\(A=H_1(\Sigma_3(K))_{(2)}\), \(B=H_1(C_3^b)_{(2)}\),
\(U=H_1(\Sigma_3(T))_{(2)}\). There is a marked inclusion
\(A\hookrightarrow B\) and a marked epimorphism \(U\twoheadrightarrow B\).
If the lower is excluded by the three-fold \(2\)-primary
norm criterion above, and \(T\) admits an integral
Alexander-homology-ribbon disk, then
\[
\frac{|B|}{|A|}\ge4,\qquad
\frac{|U|}{|A|}\ge16,\qquad 2B\ne2A.
\]
\end{proposition}
\begin{proof}
The exterior relative to the lower has equally many one- and
two-handles. The resulting square Laurent boundary matrix
\(P\) is invertible at \(t=1\); write \(f=\det P\).
The opposite relative complex is the conjugate dual.
Over the rational Laurent ring the exact sequences give
\(0\to A_K\to A_C\to\operatorname{coker}P\to0\) and
\(0\to\operatorname{coker}\bar P^t\to A_T\to A_C\to0\).
Taking orders proves the factorization.
In the prime-power cyclic covers the knot boundary first
homology has rank one, since prime-power cyclotomic
polynomials cannot divide a knot Alexander polynomial.
The upper inclusion is onto on fundamental groups; the
meridian of the concordance gives a primitive rank-one
summand, so the relative square matrix is injective.
Consequently the lower first-homology map is injective.
Branched filling kills the common primitive meridional
summand. These maps are compatible with the deck actions.
The relative order in the third cover is the absolute
resultant of \(f\) with \(t^3-1\); the \(2\)-valuation
is even because \(f(1)=\pm1\) and 2 is inert in
\(\mathbb Z[\zeta_3]\). Thus any strict growth is at least
four in the annulus group and sixteen at the upper boundary.

If an upper disk has branched-cover group \(N\) on its
\(2\)-primary part, the composition has group
\(H=B\oplus_U N=B/J\) for some subgroup \(J\subset B\).
With \(A'=(A+J)/J\subset H\), its lower metabolizer is
\(\ker(A\to H)\). If \(2B=2A\), then for every
\(q=2^j\), \(qH=qA'\). Hence
\(A'/qA'\hookrightarrow H/qH\). A character from the
former to \(\mathbb Z/q\) extends to the latter by
extending into \(\mathbb Q/\mathbb Z\), whose image on
the latter group has exponent dividing \(q\).
Every lower character killing the metabolizer therefore
extends with its original target order, not a larger one.
The lower nonnorm certificate contradicts this.
Equality of the lower and annulus orders would in particular
give \(2B=2A\); the claimed strict growth follows.
\end{proof}

For a more general upper test, retain the actual maps to
the annulus. A hypothetical annihilator \(N^*\subset U^*\)
is deck invariant, and has order \(\sqrt{|U|}\).
Dualizing the finite-group pushout gives
\(H^*=B^*\cap N^*\) inside \(U^*\). Its restrictions to
\(A\) form the annihilator of the lower kernel, since
characters into \(\mathbb Q/\mathbb Z\) extend from a
subgroup of a finite abelian group. This annihilator has
order \(\sqrt{|A|}\). A restriction to the lower can be
tested at its own character order only when it extends
with that order. In particular, replacing same-target
extension by arbitrary larger cyclotomic-field extension
is not valid. Every character in the upper
annihilator must have a norm at its own order.
The finite searches enumerate a larger collection than
actual isotropic subgroups; they do not infer isotropy
from a successful norm test. In the order-64 search,
the possible module types over the unramified quadratic
\(2\)-adic ring have lengths \((3),(2,1),(1,1,1)\).
The exact and modular certificates are recorded in the
R5--R18 archives.

\paragraph{A modular nonnorm certificate.}
For character order \(q=2^j\), let \(L=\mathbb Q(\zeta_q)\)
with conjugation on coefficients and inversion of \(t\).
Choose an odd prime \(\ell\equiv-1\pmod q\), so that
conjugation fixes a prime above \(\ell\) and induces
Frobenius on the residue field, viewed in \(\mathbb F_{\ell^2}\).
For \(q=2\) one may take a prime \(\ell\equiv3\pmod4\)
and extend to the quadratic residue field with Frobenius.
After primitive normalization at the involution-stable
local valuation, an equality \(F=c t^e g\bar g\)
reduces to a norm up to a Laurent unit: normalize \(g\)
to have integral primitive coefficients and use additivity
of content valuations to see that the resulting scalar
is a unit. If \(z\in\mathbb F_{\ell^2}^\times\) satisfies
\(z^{\ell+1}=1\), the factor \(t-z\) is invariant under
conjugate inversion. Its multiplicity in the reduction of
a norm is even. A simple zero there is therefore a
certificate of nonnormness.
For the reduced Fox determinant, require both denominator
factors nonzero at \(z\); Laurent-clearing monomials and
the denominator have no effect on that root multiplicity.
The denominator has unit leading coefficient and the exact
twisted-polynomial division preserves local integrality.
The value and derivative of the determinant are checked
over the dual numbers at \(z\). If the matrix has size \(n\),
the realified ranks of the value matrix and its two-by-two
block derivative matrix are respectively \(2n-2\) and
\(4n-2\) over \(\mathbb F_\ell\). These ranks, the
unit-circle condition, and the nonzero denominator
are independently checked. Full group rejection still
requires a witness in every compatible subgroup.
A modular non-detection is not used as a norm equality.
The proof, calibration and independent witness arithmetic
are given in R7's \path{MODULAR_NORM_CERTIFICATE_R7.md}\hyperlink{dg-replay-L203}{\textsuperscript{\scriptsize\sffamily L203}}.

\begin{proposition}\label{prop:filtered-arrows546}
For a ribbon concordance, the Maslov-graded finite bar
multiplicities of the Alexander-filtered vertical hat knot
Floer complex of the lower are at most the corresponding
multiplicities of the upper. For \(a,b\ge1\), the bigraded
homology dimensions of the complex reduced over
\(\mathbb F_2[U,V]/(UV,U^a,V^b)\) satisfy the same inequality
in each degree.
\end{proposition}
\begin{proof}
The filtered chain homotopy retraction for ribbon concordances
of Zemke~\cite[Theorem~1.7]{Zemke546} passes to the vertical
hat subquotient. At each filtration cutoff and in each Maslov
degree it induces a retraction of persistence modules. A
finite graded persistence module over a field decomposes
uniquely into interval modules, so the multiplicities for a
direct summand are bounded by those in the whole module.
For the second assertion tensor the chain maps and chain
homotopy identity with the displayed quotient ring. Chain
homotopy identities survive every such base change; flatness
is not required. Passing to each bigraded homology group gives
a split injection.
\end{proof}
For twelve fixed candidate/lower pairs the bar count, computed
from ranks of persistent inclusions, is 1 in the lower and
0 in the candidate. Four further pairs fail at
\((a,b,A,M)=(2,2,0,1)\), with dimensions \(8>6\) or \(12>10\).
The R11 witnesses are checked in each mirror case. These
are exclusions of specified proposed arrows, not of sliceness
of any of the 56 lowers.

\paragraph{Intermediate links.}
A reverse ribbon movie ending in caps requires disjoint ribbon
disks for its residual link. Ordinary component sliceness,
the colored Fox rank, and the preferred longitudes give
necessary tests on this route. For a stronger test in a
two-component link with an unknotted component, assume the
full disk exterior group is a quotient of the boundary link
exterior group. The meridional mod-two height on the unknotted
component extends over the disk exterior. The surjection passes
to the kernels, and branched filling and filling the unwanted
lift disk preserve surjectivity by van Kampen. The ambient
two-fold branched cover is a rational homology ball
\cite{ChaKim546}, with boundary \(S^3\), and each lift has
a disk exterior with rational homology of a circle. The
integral \(H_1\) of that exterior is a quotient of the
boundary knot exterior's \(\mathbb Z\), hence is \(\mathbb Z\);
the primitive meridional height and Alexander epimorphism
allow the Laurent length and lifting tests in
Appendix~\ref{app:genus-two-data}. This is sufficient
without assuming that the covering ball is standard.
For 12 selected residual diagrams (six marked representatives)
of the first eight uppers, exact Fox minors and independent
primary rank checks give lift Alexander order \(p_1p_{-1}\).
Both normalized lift obstructions are nonzero, with the
representative left-null pairings
\[
(44,28),\ (4,-28),\ (4/5,72),\ (4/5,188),\ (-12,-28),\ (4,12).
\]
Thus these particular routes cannot end in such a ribbon
disk system. In other cases an odd multiplicity of the
self-reciprocal factor \(\Phi_6\) violates the same
Alexander length identity. A square order surviving the
test is not an obstruction. Ordinary strong sliceness of a
link does not require the group-surjectivity hypothesis,
and no ordinary slice-status conclusion for an upper is
deduced from this argument. The native PDs, exact
Schreier fillings, minor computations and independent
truncated tensor checks are retained in R1--R5.

All later marked computations and finite failures are summarized
by stage in Appendix~\ref{app:overnight546}. In particular, note
that the three-fold norm exclusions on uppers do not contradict
the unrestricted concordance invariance of ordinary sliceness.

\subsection{Further branched-cover Floer calculations}
\label{subsec:cover545}
The follow-up marked-cover calculations for
\(19\mathrm{nh}_{001829463}\) are retained separately from
the ribbon obstruction audit. The double cover has
\(H_1=\mathbb Z/25\); the correction term vanishes on
its unique metabolizer (including the spin label).
The triple cover has \(H_1=(\mathbb Z/13)^2\), and in
the supplied marking the zero locus is the union
of \(x=0\) and \(y=8x\). Thus 25 labels have zero
correction term and the other 144 have nonzero correction
term; this is a zero-locus calculation, not a full numeric
table. It leaves metabolizers on the zero locus.

The triple-cover certificate reduces the diagram from
genus 20 to 12 (710173 generators), exhibits 4466
verified pivots and 46 minors, and uses a pointed
16-gon to kill the indicated image in \(HF^+\), not
to assert a hat differential. The disk count uses the
disky-domain principle of Rasmussen
\cite[Lemma 9.11]{RasmussenThesis545}; the diagram
comparison uses the interlaced-cover construction and
the relevant bordered calculation of Hanselman
\cite[Proposition 2.5]{Hanselman545}. The marked
ramification and persistence checks, rather than a new
general disk-counting theorem, are the specific content
of the accompanying computation.

The fourfold cover has \(H_1=(\mathbb Z/5)^2\oplus
\mathbb Z/25\). The two marked metabolizers are
\[
 M_A=\{(0,b,5c)\},\qquad M_B=\{(a,-a,5c)\},
 \quad a,b,c\in\mathbb Z/5.
\]
Each has five known zero values and twenty remaining
values; their union has 36 distinct unknown labels in
six orbits. The marked genus-30 to genus-18 reduction
enumerates 156352951 generators, with 70 minors,
834519 pivots, and 296 \(U\)-blocks. Nine aggregate
\(U\)-rank detections before orbit transport give
the reported bounds \(\dim\widehat{HF}(-\Sigma_4)\ge701\)
and at least 38 length-one \(U\)-torsion summands in
\(HF^-\). The two remaining offsets are 39 and 89.
All 64 assignments of the six orbit endpoints remain
possible in the relaxed numerical model, which drops
unspecified entries and is not a realization by actual
geometric Floer complexes. No nonzero correction term
is yet forced on either metabolizer. These results are
recorded from the R3 marked computation with its
replayable code, not a fresh full enumeration in this
edition. See \path{DG_1829463_R3_Replay.zip}\hyperlink{dg-replay-A0137}{\textsuperscript{\scriptsize\sffamily A0137}} and its
historical inputs. Neither the triple nor fourfold
result settles smooth sliceness.

The subsequent R4 computation concentrates on the common
subgroup \(M_A\cap M_B=\{(0,0,5c)\}\). Its two nonzero
orbits are represented by labels 5 and 10, and a nonzero
correction term on either orbit would obstruct both
metabolizers. The definite-filling bounds leave
\(d_5\in\{-2,0\}\) and \(d_{10}\in\{0,2\}\).
Write \(\partial=D_0+UD_1+\cdots\). The two relations
\[
D_0^2=0,\qquad D_0D_1+D_1D_0=0
\]
give further exact constraints on the finite differential
table. In the original basis they force 112113 zeros and
152770 units of \(D_0\), and 28731 zeros and 8224 units
of \(D_1\), beyond the recorded disk units. A second
triangular basis is used independently, not added to these
counts. The 56 new minor certificates give the following
upper bounds on the corresponding hat homology dimension:
\[
\begin{array}{c|r|r|r}
\text{Orbit}&\text{offset}&\text{R3 bound}&\text{R4 bound}\\\hline
5&39&385&320\\
5&89&103&91\\
10&39&249&214\\
10&89&140&121
\end{array}
\]
Indeed, for each grade \(h\), if \(r_h\) is a certified
rank lower bound for the outgoing hat differential, then
\(\dim H_h\le\dim C_h-r_h-r_{h+25}\) by the square-zero
identity in the relative grading used in the certificate.
Four additional nonzero \(U\)-coefficients are forced
by exhaustive two-step-path equations. The known cycle
and functional spaces yield zero for all tested pairings
\(\lambda(D_1p)\) in the incident grades. A unit entry of
\(D_1\) by itself is not a nonzero induced map on homology.

R4 also constructs abstract square-zero complexes preserving
the selected complete rows and columns, numerical rank
inequalities, probe spaces and four path witnesses, but
allowing each of the four possible pairs
\((d_5,d_{10})\) at both offsets. These models need not
realize every geometric differential entry. Consequently
they show a limitation of the current rank and fixed-probe
strategy, not that both correction terms actually vanish.
Neither ordinary smooth sliceness nor nonsliceness is
decided. The proof, explicit matrices and replay commands
are in \path{DG_1829463_Intersection_R4_Replay.zip}\hyperlink{dg-replay-A0136}{\textsuperscript{\scriptsize\sffamily A0136}}; this
edition records those separate computations and checks the
displayed arithmetic, not an independent full Floer replay.

\paragraph{Adaptive cycles in the common metabolizer intersection.}
The subsequent R5 calculation allows cycle representatives depending on
undetermined entries. In the recorded relative grading write
\(\delta_h\) for the map on hat homology induced by the \(U\)-term.
The new certified lower bounds for its rank are
\[
\begin{array}{c|rrrr}
\text{orbit}&14&39&64&89\\\hline
5&1&3&2&0\\
10&1&1&2&0
\end{array}
\]
where zero means no positive lower bound was obtained. For example,
in the R5 indexed basis, with
\(\alpha=D[10745,169028]\), the vector
\(e_{10745}+\alpha e_{31449}\) is a cycle for both values of
\(\alpha\) and its certified \(U\)-pairing is one. The other
cycle and functional witnesses and their minor checks are in
\path{DG_1829463_Cycles_R5_Replay.zip}\hyperlink{dg-replay-A0135}{\textsuperscript{\scriptsize\sffamily A0135}}. Subtracting certified ranks
of incident induced maps bounds the dimension after the first
differential by
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{orbit 5}}&\multicolumn{2}{c}{\text{orbit 10}}\\
\text{offset}&39&89&39&89\\\hline
\text{R4 hat upper bound}&320&91&214&121\\
\text{R5 post-differential upper bound}&316&89&211&119
\end{array}
\]
This rank information still does not force a nonzero correction term.
The R5 square-zero models retain the specified coefficients after
elimination and previous numerical rank bounds. They allow
\((d_5,d_{10})=(0,0),(-2,0)\) at offset 39 and
\((0,0),(0,2)\) at offset 89. They do not establish geometric
realizability of those models, or simultaneous vanishing in the
actual Floer complex. Both metabolizers and the smooth slice status
remain unresolved. The archived R5 proof is a bounded computational
result, not a claim of a new general disky-counting theorem or a fresh
full Floer differential calculation.

In the earlier 27-row smooth-open cohort there are
54 directional spin tests, of which 29 are now known
to vanish (17 additions to the former record, including
the already recorded \(17\mathrm{nh}_{0009552}\)).
For six rows the opposite-sign crossing changes to
certified ribbon knots give spin vanishing in all
prime-power cyclic branched covers by the marked definite
fillings: \(17\mathrm{nh}_{0009552}\),
\(18\mathrm{nh}_{00019480}\),
\(19\mathrm{nh}_{000140259}\),
\(19\mathrm{nh}_{000258356}\),
\(19\mathrm{nh}_{000394883}\), and the row above.
This is the spin correction-term test, not a computation
of the equivariant \(\theta\) invariant or all nonspin
labels. The separate replay preserves the marked
crossing changes and the definite-filling argument.

\section{Structural constraints on the slice--ribbon search}
\label{sec:sr-defect-and-search}
This section assembles the structural explanations for the searches of
Sections~\ref{sec:ribbon-low-545} and~\ref{sec:v6r15-sr-new}. The
obstruction-qualified register is not a register of established slice knots.
It has sixteen smooth-open and eighteen locally flat-open entries (sixteen
common); we keep the two categories and the specified disk properties
separate. There is no new ordinary sliceness decision for these entries
in the results below.

\paragraph{Two locally flat census consequences.}
First, for prime knots with at most fifteen crossings, local flat
sliceness is equivalent to being ribbon or having unit Alexander
polynomial. This extends Brejevs~\cite[Corollary~3]{BrejevsStableTAP}
from fourteen crossings, and the bound on the crossing number is sharp.
For the converse direction, ribbon disks and Freedman's
Alexander-polynomial-one theorem supply locally flat disks.
For the forward direction through fourteen crossings, the two
outstanding D--G cases $14n_{3713}$ and $14n_{4621}$ are excluded here
by Theorems~\ref{thm:higher-both} and~\ref{thm:genus-three-eleven};
the previously positive entries are ribbon or have unit Alexander
polynomial, as in the cited corollary.
At exactly fifteen crossings, the nine originally topologically
undecided entries are all excluded here, by the current census
crosswalk; they include $15n_{115646}$ and $15n_{77799}$.
The D--G positive population consists of the recorded ribbon entries
and the separate 22,412 further positive entries
(Proposition~\ref{prop:dg-positive-ribbon}). The latter roster contains
exactly 62 distinct fifteen-crossing knots. Joining these identifiers
to the public D--G extract \path{data/census-15.csv} accompanying
Brejevs's paper, at the pinned commit recorded in the bibliography,
verifies that all 62 have unit Alexander polynomial. This extract has
7,082 rows at fifteen crossings: 4,611 recorded ribbon knots,
including 83 with unit Alexander polynomial, and 62 additional
unit-Alexander knots. The latter set agrees exactly with the
62 identifiers in the additional positive roster.
Thus no positive case at fifteen crossings lies outside the
two specified classes; the 4,673 locally flat slice prime knots in
that crossing layer are accounted for. The finite joins and input
hash are supplied in \path{DG_v6r23_Sharp15_Comparison.zip}.
In sixteen crossings the characterization no longer holds:
$16n_{977108}$ has $\Delta_K\doteq 2t^2-5t+2$, and the locally flat
disk and smooth nonsliceness conclusion in
Proposition~\ref{prop:low16-977108-conway-ribbon} give a counterexample
to that extension. This is not a counterexample to the smooth
slice--ribbon conjecture.

Second, for prime knots of at most nineteen crossings, if the
Alexander polynomial has a nonzero complex root of multiplicity
at least three, the knot is locally flat slice if and only if it
is ribbon, agreeing with Brejevs~\cite[Corollary~4]{BrejevsStableTAP}.
In the pinned D--G census, the rational polynomial gcd with the first
and second derivatives tests the multiplicity condition after Laurent
normalization. As tabulated in the proof of that corollary, 61,664
plausibly slice entries have the condition; 35,886 have ribbon disks
and 25,687 have prior locally flat obstructions. The other 91 all
occur among the shared 1,000 exclusions in Proposition~2 of Brejevs.
Thus the same conclusion follows by using the common identifier
crosswalk and our lower bounds for those entries. This is a finite
census deduction and not a restriction on arbitrary slice knots.

\paragraph{The nontrivial-Alexander slice--ribbon conclusion through fifteen crossings.}
Let $K$ be a prime knot with at most fifteen crossings and nonunit
Alexander polynomial. Then $K$ is smoothly slice if and only if it
is ribbon, in agreement with Brejevs~\cite[Corollary~5]{BrejevsStableTAP}.
Indeed, a smoothly slice knot is plausibly slice in the sense of
Dunfield--Gong~\cite{DG}. Among the 9,110 plausibly slice prime knots
in this range with nonunit Alexander polynomial, the pinned D--G
census gives 6,196 known ribbon knots and smooth nonsliceness for all
but seven of the remaining knots. The seven unresolved cases belong
to both original sliceness-open rosters, and all seven occur among
the nonsliceness certificates shared with Brejevs (see the
identifier-level comparison in the Introduction). In particular,
all non-ribbon entries in this restricted population are excluded
from smooth sliceness by the census and these obstructions. Conversely,
a ribbon disk is a smooth slice disk. The conclusion is restricted to
this crossing cutoff and polynomial condition; it does not decide
smooth sliceness for all knots with unit Alexander polynomial.

\subsection{Connected-sum stabilization and nonlocal upper constructions}
\label{sec:sr-stabilization-history}
If $R$ is ribbon, puncturing a minimum of a ribbon disk of $R$ gives
a ribbon concordance from the unknot to $R$. Summing that annulus with
the product annulus of $K$ gives a ribbon concordance
$K\preceq K\#R$. Hence connected-sum stabilization is a special case
of searching for ribbon-concordance uppers. It is not equivalent to
enumerating arbitrary uppers: a nonlocal band can change the primary
structure of the Alexander module, whereas
$A_{K\#R}\cong A_K\oplus A_R$. The meridional group inclusion of a
summand is available in the former connected-sum setting, not for
an arbitrary upper movie. The existence of a ribbon upper is sufficient
for ordinary smooth sliceness of $K$; conversely, Fox's stabilization
theorem~\cite{FoxSliceRibbon1973} supplies a ribbon stabilizer for a
smoothly slice knot. A finite search for such a stabilizer cannot
establish the converse by non-detection.

The geometric strategy has a useful benchmark in
Dunfield--Gong~\cite[Sections~2.6--2.8 and Figure~10]{DG}. They initially
obtained 446 additional positive slice determinations by summing
with a trefoil and its mirror, and 67 by summing with two copies of the
figure-eight knot. An expanded direct search subsequently found ribbon
disks for all 513. These are earlier results, not new classifications
in the present census, and exemplify the distinction between a
stabilized slice witness and a ribbon disk for the original knot.
Their multi-band search uses zero pairwise linking numbers, zero link
signature, the multivariate Fox--Milnor condition and maximal required
Alexander nullity to prune possible slice terminal links; hyperbolic
exterior recognition is also used to consolidate duplicates
\cite[Section~2.3]{DG}. Our exact rank screen uses a related
necessary condition, with marked raw-group and independent exterior
verification of explicit derivative systems and small sublinks at
the stage of constructing complementary curves. Candidate ranking,
including any numerical complexity or hyperbolic-volume heuristic,
is distinct from a certified exclusion: volume descent is not assumed
to be an invariant of general band moves.

Our restricted stabilization theorem
(\hyperref[sec:new-restricted-stabilization]{A limitation on ribbon
connected-sum stabilization}) gives a different kind of control. Suppose
$p=t^2-t-1$ and $q=t^2+t-1$ occur with multiplicity one in the lower
Alexander polynomial and both marked projected class-three tests fail.
For every ribbon $R$ in whose Alexander polynomial $p,q$ occur at most
once each, $K\#R$ is not locally flat rational Alexander-homology
ribbon. When neither factor occurs, the directed upper-multiplicity
gate applies; when both occur once, the relative annulus order forces
a pure reciprocal primary disk branch. The actual connected-sum module
splits into its two summands and the disk quotient is an isomorphism
on that primary part. Its simple quotient nonzero on $A_K$ is
nonresonant with the higher Lie weights (the opposite reciprocal
primary and $t+1$ are absent), so the projected representation restricts
to the forbidden representation of the lower. The detailed marked
group inclusion, relative determinant and nonresonance proof are
given at the linked theorem. The same direct-sum argument excludes
pure-factor disk branches with larger stabilizers. Thus a putative
successful ribbon stabilizer must carry both reciprocal factors at
least twice, and its rationally surjective disk quotient must contain
both. The obstruction covers, in particular, coprime-polynomial
stabilizers such as $6_1$ and the once-each control $11n_{116}$.
It does not preclude ordinary sliceness or mixed-primary possibilities
for more complicated stabilizers.

There is a further, distinct integer-genus limitation:
$g_{\mathbb Z}(K)\leq g_{\mathbb Z}(K\#R)$ for every algebraically
slice $R$ (Corollary~\ref{cor:zgenus-no-algslice-stabilization}).
This does not obstruct surfaces with noncyclic exterior. These
obstructions narrow the enumeration of admissible ribbon stabilizers,
but do not constitute an enumeration of all ribbon knots. We
therefore investigate nonlocal ribbon upper movies with genuinely
different primary structure (Proposition~\ref{prop:v6r15-sr-nonstab}).
In particular, a cyclic longer $p$-primary module is not obtainable
from a connected sum of two nonzero $p$-primary modules. The particular
search procedures do not exhaust all ribbon concordances, and
failure of a restricted stabilization or upper construction is not
failure of all possible disk constructions. Zero-trace identifications
and selective satellite constructions remain distinct alternatives:
they require their own marking or concordance-preservation hypotheses.

\subsection{Earlier stabilizer obstructions for the distinguished knot $K_*$}
\label{sec:sr-historical-kstar-stabilization}
The preceding general restricted stabilization theorem is not the
whole history of this direction. For $K_*=18\mathrm{nh}_{00068958}$
the earlier marked investigations used different disk-exterior
invariants and, in a restricted setting, strong homotopy-ribbon
concordances of fibered knots. We record the following arguments with
their precise dependencies. The earlier independent audit is fixed
in \path{F14_Independent_Verification_20261211.zip}, especially
\path{tex/body.tex}. The current review does not rerun the entire
historical computation or use its stronger conclusions to change the
ordinary-sliceness register.

Write $p_0=t^2-3t+1$, $q_0=t^2-t-1$, $r_0=t^2+t-1$. The
marked genus-four fibered $K_*$ input has cyclic Alexander module
of order $p_0^2q_0r_0$. Its earlier audit gives two disk-specific
necessary conclusions, here denoted (D) and (A):
\begin{itemize}
\item[(D)] For a disk of the marked $K_*$, the rational Alexander
dimension of its exterior is at least six. In the branch
$V=[p_0s]$ ($s=q_0$ or $r_0$), for the actual boundary image $V$
and meridional module $A$, the quotient $A/V$ has an $s$ factor.
Here $[f]$ denotes the rational Laurent module of order $f$.
The recorded rank-two nilpotent test on the two marked projected
quotients has incompatible degree-three recurrence, with independent
rank and augmented rank $16,17$ in each branch.
\item[(A)] For each of the two rational Blanchfield Lagrangians of the
marked $K_*$, the associated integral saturated-target Park--Powell
fundamental class is nonzero of order five. The direct mapping-cone
computation using the marked monodromy and preferred longitude has
coinvariant determinants $-5,5$ and detected value $1$ modulo five
in the two branches. Integral surjectivity for a hypothetical
homology-ribbon disk is required for the vanishing implication
of~\cite[Section~3]{ParkPowell}.
\end{itemize}
These are the scoped historical disk assertions rather than assertions
that the ordinary sliceness of $K_*$ is settled. The marked audit
also gives a further conditional equality-case obstruction:
if the rational exterior dimension is six, its integral cyclic
first homology has nonzero $5$-torsion. In the no-$5$-torsion case,
the two primary types yield a unit local extension and reduce
to fifty fourth-order marked systems with coefficient and augmented
ranks $169,170$. The full dependencies, precise Lie relation budget
and all marking checks are in the fixed historical proof.

Here is the stabilization argument, independent of the number of
bands used subsequently. Suppose $C=K_*\#S$ is an actual whole
marked component, $S$ has a signed ribbon cap, $b=\operatorname{br}
\Delta_S$, and a hypothetical homotopy-ribbon disk for $C$ has
rational boundary kernel $P\subset A_{K_*}\oplus A_S$.
Let $Q\subset A_S$ be the Lagrangian kernel of the ribbon cap.
Descending gluing (Proposition~\ref{prop:sr-descending-gluing})
gives a disk $D_0$ for the marked $K_*$ with
\[
 \dim_{\mathbb Q} A(E_{D_0})
 =4+\dim_{\mathbb Q}(P\cap(0\oplus Q))\leq4+b/2.
\]
Indeed the hypothetical upper exterior has dimension $4+b/2$,
and the map on the cap's kernel has image dimension
$b/2-\dim(P\cap(0\oplus Q))$. For $b<4$ this conflicts
with (D); for $b=4$ equality forces $0\oplus Q\subset P$,
and Blanchfield orthogonality gives $P=P_K\oplus Q$.
The saturated integral targets then project to the actual
$K_*$ target, whose class is nonzero by (A), contradicting
the integral homology-ribbon vanishing hypothesis. Thus the
small-breadth argument uses (D) alone, and the equality case
uses both (D) and (A). These conclusions rule out the stated
disk property and any literal completion of that whole component
by fissions and split-unknot caps. They do not exclude later arbitrary
fusion operations.

There is another route when the rational Alexander polynomials of
$K_*$ and $S$ are coprime. Their rational Bezout identity gives
the two primary projections of $A_{K_*}\oplus A_S$. Every
invariant rational kernel therefore splits; the orthogonal sum
and saturation identify the summand Lagrangians. For an integral
homology-ribbon disk the associated Park--Powell class vanishes.
The degree-one connected-sum collapse and the integral saturated
target projection send that class to the specified nonzero class
of $K_*$ in (A). This excludes the indicated disk property without
requiring a ribbon cap of $S$. In particular the earlier fixed
$11a_{103}$ example had
\[
 A_0=p_0^2 q_0 r_0,\qquad
 B_0=4-20t+33t^2-20t^3+4t^4.
\]
The exact witness
\[
\begin{split}
 u&=1973-5010t+3532t^2-760t^3,\\
 v&=-492+1752t+475t^2-4950t^3+2700t^4\\
   &\hspace{2em}+1138t^5-1073t^6+190t^7
\end{split}
\]
satisfies $uA_0+vB_0=5$, verified by integer multiplication.
It proves coprimality over the rational Laurent ring, not an
integral Chinese-remainder splitting at the prime 5. The integral
step uses saturation of the actual kernel in the direct sum. The
earlier source record \path{Q3_Pro9_R8_Report_2026-11-18.md}
specifies the authenticated whole-component identity and the
scope of its conditional applications, including seven strict
small-breadth cases, ten equality cases and one coprime case;
these are historical branch counts, not distinct source-knot
classifications. For the named ribbon examples see also
Lamm~\cite{LammNonsymmetricRibbons}. No new assertion about
the geometry of the abandoned construction is needed here.

\begin{srproposition}[Repeated signed ribbon partner, conditional on (D)]
\label{prop:sr-old-repeated-partner}
Suppose a marked knot $K$ has rational Alexander dimension eight
and every smooth disk for it has exterior Alexander dimension
at least six. Let $M$ be a ribbon knot with rational Alexander
module $[q_0]\oplus[r_0]$ and two actual signed ribbon disks
realizing the two respective primary kernels. Then for every
integer $n\geq0$, $K\#M^{\# n}$ cannot bound a smooth
homotopy-ribbon disk in the standard ball.
\end{srproposition}
\begin{proof}
Write $W=A_{M^{\# n}}=W_q\oplus W_r$ with the summand coordinates
of the two primary spaces. The hypothetical disk has kernel
$P$ and dimension $4+2n$; put $H=P\cap W$. Its primary projections
are $H_q,H_r$. Choose pivot coordinates $I_0$ such that projection
of $H_q$ onto those $q_0$ coordinates is an isomorphism.
Use the $r_0$-kernel signed disk on $I_0$, and the $q_0$-kernel
signed disk on the complement, giving an actual ribbon cap with
kernel $Q$. A vector in $H\cap Q$ has zero $q_0$ part by
injectivity of the coordinate projection. Its $r_0$ part is
supported on $I_0$ and pairs trivially with $H_q$; surjectivity
of that projection and the perfect reciprocal Blanchfield
pairing force this part to vanish. Hence $P\cap Q=0$. Descending
gluing gives a disk for $K$ of dimension
$(4+2n)-2n=4$, contrary to the hypothesis.
\end{proof}
The earlier signed $M=m(11n_{49})$ record has the required
two actual cap kernels: its signed ribbon presentation and
simultaneous meridian-longitude inversion exchange the primary
lines. That archive records the actual signed identity and
selected fixed band paths; the proposition allows an arbitrary
finite number of copies of this same signed partner, not arbitrary
ribbon stabilizers. See
\path{RibbonPartner_R4_D05_RepeatedM_Addendum.zip},
\path{PROOF.md}, with the pinned input
\path{RibbonPartner_R4_A12Breadth8Gate_Result.zip}. The
earlier proof uses only (D) as disk obstruction, not (A),
and the choice of caps depends on the hypothetical kernel.
It does not exclude smooth slice disks that are not homotopy ribbon.

Finally the earlier fibered-stabilizer proof (F14) uses
strongly homotopy-ribbon concordances in a homotopy $S^3\times I$,
not general smooth concordances. For a fibered ribbon stabilizer
$R$ with $K_*\#R$ also ribbon the audited claim is
$g(R)\geq7$, hence $\operatorname{br}\Delta_R\geq14$.
The argument uses Agol--Ren~\cite[Theorems~1.7 and 1.13]{KAR},
the marked strong minimality result and the preceding disk
dimension and equality-case obstructions. The key excluded
genus-six common upper would give a disk with
$H_1(\widetilde E;\mathbb Z)=\mathbb Z^{12}/(L_0+W_0)$,
where $L_0,W_0$ are primitive kernels of ranks 6 and 2.
The dimension constraint forces $W_0\otimes\mathbb Q
\subseteq L_0\otimes\mathbb Q$; primitivity gives $W_0\subseteq L_0$.
The group would be $\mathbb Z^6$, conflicting with the
equality-case $5$-torsion obstruction. The prime-supplier
decomposition is needed to pass from this common-upper exclusion
to the stated total stabilizer bound; its full scope is given in
the pinned F14 proof. The last bound concerns the total genus of the
fibered stabilizer, not each prime factor or a nonfibered stabilizer.
The current review preserves this as an earlier internally
audited specialized result and does not assign it a new independent
full replay.

The breadth filter, reciprocal pivot choice, coprime class
obstruction, and fibered genus bound use complementary features
of connected sums. Their scope is not absorbed by a finite enumeration
of genuinely nonlocal uppers. Even together they do not give an
enumeration of admissible large ribbon knots, which was a practical
reason to redirect the geometric search. The exact earlier sources
are retained in the private historical proof dossier associated
with Section~\ref{sec:sr-new-replay}.

\subsection{The Alexander defect of a specified disk}
\label{sec:sr-defect-duality}
Set $R=\mathbb Z[t,t^{-1}]$ in this subsection, with involution
$t\mapsto t^{-1}$. Let $W$ be the exterior of a smooth or locally flat
slice disk in the standard ball, with zero-surgery boundary $M_K$.
Use compatible meridional coefficients and put
\[
 A=H_1(W;R),\quad B=H_2(W;R),\quad
 D=\operatorname{coker}(H_1(M_K;R)\longrightarrow A).
\]
The group called the boundary defect is a property of this marked
disk, not an invariant determined by its boundary alone.

\begin{srproposition}[Alexander defect duality]\label{prop:srdefect-duality}
There are a natural isomorphism and an exact sequence
\[
 B\cong\overline{\operatorname{Ext}^1_R(D,R)},\qquad
 0\longrightarrow\operatorname{Ext}^2_R(A,R)
 \longrightarrow\overline D
 \longrightarrow\operatorname{Ext}^1_R(B,R)\longrightarrow0 .
\]
Rational Alexander-homology ribbonness of this disk is equivalent to
finiteness of $D$ as an abelian group, and to $B=0$. Integral
Alexander-homology ribbonness requires $D=0$. If the disk is rational
Alexander-homology ribbon and $T$ is the integer-torsion submodule
of $A$, then $T$ is finite and, with its marked deck action,
\[
 D\cong\operatorname{Hom}_{\mathbb Z}(T,\mathbb Q/\mathbb Z),
 \qquad (t\phi)(x)=\phi(t^{-1}x).
\]
These conclusions require neither a monic boundary Alexander polynomial
nor an assumption that the disk is already integral Alexander-homology
ribbon.
\end{srproposition}
\begin{proof}
The ordinary homology-circle property of the exterior and the
zero-surgery boundary gives acyclicity over $\mathbb Q(t)$:
one can specialize the finite meridional chain complexes at $t=1$,
use the ranks in degrees at least two, and the nonzero first
boundary in the fraction field. The relative $H_0$ is zero and
$D\cong H_1(W,M_K;R)$. All the absolute and relative homology
modules are Laurent torsion. Since $R$ is regular of global dimension
two, the relative cohomological universal coefficient spectral
sequence in total degree two has only the term
$\operatorname{Ext}^1_R(D,R)$; Hom of a torsion module into $R$
vanishes, as does the relative $H_0$ term. No differential can
enter or leave that term. Poincar\'e--Lefschetz duality identifies
it, with involution, with $B$. In the absolute spectral sequence
in degree three the two surviving terms are $\operatorname{Ext}^2_R(A,R)$
and $\operatorname{Ext}^1_R(B,R)$, with the former a submodule of the
filtration. Duality gives the claimed exact sequence.

A finitely generated torsion $R$-module $N$ has
$\operatorname{Ext}^1_R(N,R)=0$ precisely when its support avoids
height-one primes: localization at such primes is over a DVR.
The remaining support is zero-dimensional, hence $N$ has finite
length. The maximal-ideal residue fields of $\mathbb Z[t,t^{-1}]$
are finite. Conversely a finite module has a composition series
with residue factors $R/(p,h)$, where $p,h$ is a regular sequence;
the Koszul resolution and induction give vanishing of first Ext.
This proves $B=0$ if and only if $D$ is finite.

The Wang sequence and the homology-circle property give that
$t-1$ acts invertibly on $A$: the connecting map from ordinary
$H_1(W)$ to cyclic $H_0$ is an isomorphism by the primitive
meridian. In particular $t-1$ is onto on $D$. If $D\otimes\mathbb Q=0$,
finite generation over $R$ supplies a nonzero integer annihilator.
A height-one vertical prime $(p)$ in its support would force
$(p,t-1)$ into its support by specialization, contradicting
Nakayama's lemma and $(t-1)D=D$. There is no other height-one prime
over a nonzero integer. Thus $D$ is finite. The converse is immediate.
The same argument on the integer-torsion submodule of $A$, on which
$t-1$ acts invertibly, proves finiteness of $T$.

To prove the last assertion, let $F=A/T$. For every maximal ideal
$\mathfrak m$ its rational prime is a nonzerodivisor on $F_{\mathfrak m}$
when nonzero. Auslander--Buchsbaum over the two-dimensional regular
local ring gives projective dimension at most one. At smaller
primes the bound is immediate, so $\operatorname{Ext}^2_R(F,R)=0$.
The sequence $0\to T\to A\to F\to0$ then gives
$\operatorname{Ext}^2_R(A,R)\cong\operatorname{Ext}^2_R(T,R)$.
Put $U=R\otimes_{\mathbb Z}T$, and denote the deck operator on $T$
by $s$. The induced Laurent resolution
\[
 0\to U\xrightarrow{t\otimes1-1\otimes s}U\to T\to0
\]
is exact by polynomial division (including negative powers).
A length-one abelian free resolution tensoring with the flat ring $R$
computes $\operatorname{Ext}^1_R(U,R)$ as
$R\otimes\operatorname{Hom}_{\mathbb Z}(T,\mathbb Q/\mathbb Z)$;
higher Ext is zero. Taking the cokernel of the induced map
$t\otimes1-1\otimes s^*$ and applying the duality involution gives the
contragredient deck action stated above, since $B=0$.
\end{proof}

Write $I=\operatorname{im}(A_K\to A)$,
$T_I=T\cap I$, $F=A/T$ and $L=F/\operatorname{im}(I\to F)$
for a rationally surjective disk. The exact sequence
$0\to T/T_I\to D\to L\to0$ and
Proposition~\ref{prop:srdefect-duality} imply $|L|=|T_I|$ prime by
prime. If $P=\ker(A_K\to A)$, then the integer saturation
$P^{\rm sat}/P\cong T_I$, so
\[
 [P^{\rm sat}:P]=[F:\operatorname{im}(I\to F)].
\]
The indices are finite; in the nonmonic case $F$ need not be a
finite-rank integral lattice. On a hypothetical rational AHR disk,
a justified mod-$p$ obstruction to the necessary branch when the
boundary map is onto modulo $p$ forces $p\mid |D|=|T|$.
A mod-$p^e$ obstruction alone does not imply divisibility by $p^e$.
Also $t-1$ is onto on finite $D$ and hence invertible. In particular
a nonzero $D/2D$ cannot be one-dimensional since $t$ would act
as the identity, so $4\mid|D|$ in that case. These are necessary
conditions, not claims of an actual disk.

\subsection{Ascending and descending marked disk gluing}
\label{sec:sr-marked-defect-gluing}
Let $C$ denote an actual ribbon annulus exterior from lower $K$ to
upper $U$, with end maps $i:A_K\hookrightarrow A_C$ and
$g:A_U\twoheadrightarrow A_C$, over $R$ or the rational Laurent PID.
We use the actual meridional marking throughout.

\begin{srproposition}[Descending gluing]\label{prop:sr-descending-gluing}
For an upper disk exterior $W$ put $f:A_U\to A_W$,
$P=\ker f$, $G=\ker g$ and $S=g^{-1}i(A_K)$. Gluing the reverse
annulus gives a lower disk exterior $X$ with
\[
 A_X\cong A_W/f(G),\qquad D_X\cong A_W/f(S),
\]
\[
 0\to A_U/(P+S)\to D_X\to D_W\to0,\qquad
 0\to H_2(W;R)\to H_2(X;R)\to P\cap G\to0 .
\]
No splitting of these sequences is asserted.
\end{srproposition}
\begin{proof}
A knot exterior has a two-dimensional spine and its second Laurent
homology is torsion-free and of zero fraction-field rank; hence it
vanishes. The relative annulus complex over the lower exterior
has a square birth--saddle differential; augmentation is acyclic
and its determinant is nonzero. The relative $H_2$ and therefore
$H_2(C;R)$ vanish. Connected cyclic covers have compatible $H_0$,
so Mayer--Vietoris identifies the first homology with the pushout
of $g$ and $f$. Surjectivity of $g$ makes this pushout
$A_W/f(G)$, and the image of $A_K$ is $f(S)/f(G)$.
Quotienting gives the defect formula, whose map onto $D_W$ has
kernel $f(A_U)/f(S)\cong A_U/(P+S)$. The preceding
Mayer--Vietoris segment gives the second exact sequence since
$\ker(g,-f)=P\cap G$.
\end{proof}

If the Alexander polynomial is unchanged, the marked end maps
are isomorphisms by the integral relative annulus argument
(\hyperref[sec:new-equal-order-ribbon-ahr]{equal-order transfer}; see also
the argument in the stabilization section). Thus $G=0,S=A_U$,
and descending gluing preserves the Alexander defect. For arbitrary
gain the reverse construction may add defect. Localizing at the
relative determinant and its conjugate makes the relative complexes
at both ends acyclic, and gives the corresponding localized version.
Inverting a gain or working over a fraction field is not the
same as proving integral AHR.

\begin{srproposition}[Ascending gluing]\label{prop:sr-ascending-gluing}
For a lower disk exterior $W$ set $A=A_W$, $I=\operatorname{im}(A_K\to A)$.
Form the actual upper disk exterior $Y$ by gluing $C$. Then
\[
 0\to A\to A_Y\to A_C/i(A_K)\to0,\quad
 D_Y\cong D_W,\quad H_2(Y;R)\cong H_2(W;R).
\]
Over the integral Laurent ring $A_C/i(A_K)$ is integer
torsion-free. Under the injection of $A$ into $A_Y$, the
integer torsion submodule is unchanged and, writing $I_Y$ for
the upper boundary image, $I_Y\cap A=I$. In particular
$T_{I_Y}=T_I$ and the torsion-free image quotients $L$ are
naturally isomorphic. This holds also for non-neutral ribbon arrows.
\end{srproposition}
\begin{proof}
The marked pushout is
$A_Y=(A_C\oplus A)/\{(i(a),-f(a)):a\in A_K\}$.
Injectivity of $i$ gives injectivity of $A\to A_Y$ and the
quotient in the first sequence. Surjectivity of $g$ identifies
$I_Y$ as the image of $A_C$ in the pushout. Its intersection
with $A$ is exactly $I=f(A_K)$, so $D_Y=A_Y/I_Y\cong A/I$.
The Mayer--Vietoris segment in degree two yields the homology
isomorphism because $i$ is injective and the exterior terms for
$C$ and the knot vanish as above. For the torsion assertion,
the relative square differential $M_C$ has
$\det M_C(1)=\pm1$. For every prime $p$, its reduction
has nonzero determinant over the domain
$\mathbb F_p[t,t^{-1}]$, so relative $H_2$ modulo $p$ is zero.
Abelian universal coefficients and the isomorphism on $H_0$
now imply that $H_1(C,E_K;R)=A_C/i(A_K)$ has no $p$-torsion.
This holds at every prime. The displayed injection therefore
identifies integer torsion; intersecting with $I_Y$ and quotienting
gives the last two conclusions.
\end{proof}

Integral or rational AHR disk existence consequently passes
from lower to upper, and a complete obstruction on an upper
passes downward. It does not pass upward as a negative property.
For an Alexander-neutral arrow existence of each of these disk
properties is equivalent at the two ends. This is a statement
about a specified gluing construction and attainable defect types,
not uniqueness of disks; an arbitrary upper cap need not be a
glued lower cap. Ordinary sliceness passes in both directions
for every actual smooth concordance.

\subsection{Local two-knotting and limits on finite defect obstructions}
\label{sec:sr-local-knotting-defect}
\begin{srproposition}\label{prop:sr-local-knotting-defect}
Given a slice disk with exterior $W$ and a smooth two-knot $J\subset S^4$,
perform an internal local connected sum using a punctured $J$ in a
standard ball pair on the disk. The new exterior $W'$ has the same marked
boundary and
\[
 A_{W'}\cong A_W\oplus A_{E_J},\quad
 D_{W'}\cong D_W\oplus A_{E_J},\quad
 H_2(W';R)\cong H_2(W;R)\oplus H_2(E_J;R).
\]
The original boundary map is unchanged into the old summand and zero into
the new one. If $A_{E_J}$ is finite, rational AHR is preserved, and
the marked boundary kernel, $T_I$ and $L$ are unchanged.
\end{srproposition}
\begin{proof}
Remove a small standard ball pair in the interior and glue in the
punctured two-knot using the standard boundary identification.
The exterior seam is a standard unknot exterior with contractible
cyclic cover, as is the cyclic cover of the exterior of the trivial
disk in the removed ball. Capping a punctured two-knot analogously
recovers its exterior without changing first or second cyclic
homology. Mayer--Vietoris, with injectivity of the diagonal map
on $H_0$, gives the direct sums. The marked zero-surgery boundary
lies in the old piece, proving the assertion on the boundary map.
For finite $A_{E_J}$ the additional summand is all integer torsion
and has zero boundary image. This proves the last statements.
\end{proof}

For a nonzero twist spin, Zeeman's theorem~\cite[Section~6]{ZeemanTwistSpin}
identifies the first Alexander module with the first homology of
the corresponding cyclic branched cover of the classical knot,
with its cyclic action up to the deck-generator convention. The
two-twist spin of $T(2,p)$, for odd prime $p$, gives the finite module
$\mathbb Z/p$ with deck action $-1$; its ordinary double cover has
order $p$ and $t-1$ is invertible. For the three-twist spin of the
trefoil, imposing $t^3=1$ on $t^2-t+1=0$ gives
$\mathbb F_2[t]/(t^2+t+1)$, of additive type $(\mathbb Z/2)^2$.
Hence, conditional on existence of a rational-AHR disk for a
boundary knot, local knotting can increase the finite defect
order by arbitrarily large powers at any specified finite collection
of primes, without changing that boundary or rational AHR.
The classical twist-spin construction is not claimed as new.

In particular a finite list of *lower bounds* on total defect
divisibility alone cannot exclude every rational-AHR disk.
It does not rule out an infinite family of universally necessary
divisibilities contradicting finiteness for a fixed disk. Nor does
it show that all ordinary slice knots are rational AHR. A
boundary-sensitive obstruction is preferable: the local knotting
does not change the marked kernel or $T_I$ and $L$. Both finite
groups $T_I,L$ are annihilated by $\Delta_K$ for a rationally
surjective disk. For $T_I$ this holds since $I$ is a quotient
of $A_K$; for $L$ it follows from the torsion-free module $F$
and rational surjectivity, which imply $\Delta_K F=0$ integrally.
At a prime $p$ every composition factor of their $p$-primary
parts therefore comes from an irreducible Laurent factor of
$\overline{\Delta}_K$; $t-1$ cannot occur. On the cyclic
$p(t)^2q(t)^2$ upper branch in the next subsection, nonzero
boundary-coupled torsion at primes $2,3,5,7$ would consequently
have minimum order $4,9,5,49$ respectively. This observation
does not upgrade a total-defect obstruction to a
boundary-coupled one.

\subsection{Integral Hall-lattice filters for actual marked upper endpoints}
\label{sec:sr-hall-integral}
Use $p(t)=t^2-t-1$, $q(t)=t^2+t-1$ and the actual directed
cyclic-primary quotient, as in Section~\ref{sec:v6r15-sr-peripheral}.
If a specified upper admitted an integral AHR disk, its integral
Alexander quotient supplies the first-layer lattice, not an
arbitrary rational companion basis. On the monic cyclic branch
the lattice is free abelian with deck matrix $T$ and marked
generator vectors $x_i$ whose translates generate it. The disk
module is torsion-free by Proposition~\ref{prop:srdefect-duality}.
The vanishing of second cyclic homology and the first-layer
generation permit the integral or prime-completion version of
Stallings' comparison~\cite{StallingsCentral,CochranHarveyDerived}
with the free nilpotent group on that lattice. The condition tested
is existence of a representation satisfying the actual marked knot
relators and meridian action in that quotient; no abstract
metabolizer is identified with an actual disk.

Here is the linear-algebraic obstruction used for the specified
necessary lifts. Write the degree-one section as the ordered
product $s(x)=\prod_i(1+X_i)^{x_i}$, using integral binomial
coefficients before reduction. Weight-two coordinates form
the ordinary integral Hall lattice, not a restricted Lie algebra.
The relators and deck action give $A_2u=b_2$ over the integers.
A change of basis by $B:V\to L_2(V)$ contributes the gauge
blocks $B(x_i)$ and $B(Te_j)-L_2(T)B(e_j)$. If the gauge vector
vanishes modulo a prime, the translated first-layer generation
forces $B=0$ modulo that prime. Consequently the gauge lattice
is primitive. If its rank equals the rational kernel rank, it
is the whole integral and localized quadratic kernel. The
verified full quadratic gauge permits taking one section.
At weight three the remaining equation is affine in all cubic
coordinates, $A_3v=b_3(u)$. Column Hermite normal form, after
checking rational span membership, gives the denominators in
the saturated image and explicit left functionals. A nonintegral
pairing at a prime forbids the requisite prime-integral lift.
An arbitrary section with leftover gauge parameters would not
supply this conclusion.

At weight four one retains every residual cubic direction in a
primitive complement to the cubic gauge, together with all
weight-four central corrections. The joint equation
$A_4u-Cc=b$ is affine: the product of two cubic changes first
affects weight five. In the degree-four cyclic case all the
weight-four Lyndon coordinates are included (rank 60 for four
generators). At weight five one may overapproximate the
integral quartic solution family by all solutions modulo a
prime; after quotienting only by a verified complete quartic
gauge, each cubic choice determines a representative. The
fifth central correction space is the degree-five integral
Lyndon lattice of rank 204. Two weight-three substitutions
can contribute quadratically at weight five, but three cannot;
weight-four substitution contributes affinely, and a mixed
weight-three/weight-four term has weight at least six. Thus
the projected residual, as a function of the four cubic affine
parameters, has degree at most two. Evaluation at
$0,e_i,2e_i,e_i+e_j$ (15 points over $\mathbb F_3$) determines
it. All 81 cubic choices are covered in each of the successful
marked grade-five computations. The independent word checks
recompute the marked relators at these 15 points and recover the
same identity over the full affine family. In every one of the
22 markings a left functional annihilates the central correction
matrix and has constant nonzero pairing with the residual.
This supplies a certificate of inconsistency for the complete
necessary finite lift, not for merely a randomly chosen section.

\begin{center}\small
\begin{tabular}{@{}p{0.53\linewidth}rr@{}}
\toprule
Selected marked upper records & Records & Verified scope\\
\midrule
Earlier class-three exclusions &31& separate roster\\
Deep Hall class-four exclusions &40&39 two marks, 1 one mark\\
Deep Hall class-five exclusions &11&22/22 marks\\
Additional localized nonmonic upper &1& primes 3 and 5\\
\bottomrule
\end{tabular}
\end{center}

The deep scope crosswalk has 52 selected actual records; one was
already excluded at class three, 40 newly at four and 11 newly at
five. The higher-grade 51 do not overlap the earlier 31. These
counts concern marked diagrams and movies and do not assert
pairwise nonisotopy. The class-four record with resource-limited
second marking is a valid single-mark certificate, not reported
as a completed second replication. In the separate nonmonic
upper of \texttt{19nh\_002774413}, the polynomial gain has the
additional conjugate factors $t^2-2t+2$ and its reciprocal;
the independently marked localized tests over the primes 3
and 5 eliminate both remaining branches, including a rank
1386 versus augmented rank 1387 relaxation at 5 with nonzero
left pairing 4. Localization at the unit leading/trailing
coefficient primes and recovery of the actual generator image
lattice precede these tests. The conclusion for each record is
a necessary-condition obstruction to integral AHR in its
verified branch, not ordinary nonsliceness, not exclusion of
a disk with nonzero finite defect, and not exclusion of all
arbitrary ribbon uppers.

The exact marked data, generation of the joint equations and
individual certificates are in the continuation replay
described in Section~\ref{sec:sr-new-replay}. In particular consult
\path{Final_Hall_52_Actual_Upper_Crosswalk.csv},
\path{Arithmetic_Upper_Family_Crosswalk_31.csv},
\path{Integral_Hall_Lattice_Obstruction_EN.md} and
\path{Class_Four_Five_Progress_EN.md}; the final quantitative receipts
supersede provisional intermediate counts in those proof notes.

\subsection{Constructing complementary curves and small-sublink obstructions}
\label{sec:sr-targeted-derivative}
A full derivative on a genus-$g$ Seifert surface consists of disjoint
curves forming a primitive rank-$g$ zero-Seifert-pairing system.
A slice full derivative supplies a slice disk with integral
Alexander-surjectivity (see Proposition~\ref{prop:stable-kauffman-ahr});
one must distinguish a known slice link, a full derivative with a
bounded non-detection, and a partial cut system.

Let $V$ be the actual integral Seifert matrix and $M\subset
H_1(F;\mathbb Z)$ a saturated specified isotropic plane, with
basis $B_0$ and rational annihilator $N$. Suppose $g-1$
disjoint zero-framed curves have primitive class matrix $Y$
inside $M$. Let $Q$ be the Smith quotient by the columns of $Y$.
The image $Q(M)$ is a primitive rank-one subgroup, since
both $M$ and the prefix are saturated. Its primitive generator
$q_0$ is exactly the complementary class required for completion,
up to sign. Cutting along the actual prefix leaves a connected
spine with signed edge incidence $J_0$ and homology weight matrix
$W_0$. A closed graph walk can supply the target only if its
integral signed edge flow $x$ satisfies
\[
 J_0x=0,\qquad NW_0x=0,\qquad QW_0x=q_0 .
\]
An integer-flow search, using bounded positive and negative edge
multiplicities, generates possible flows. Floating-point optimization
only generates candidates; each solution satisfies the equations
in exact integers. An integral circulation is a sum of closed
edge walks; backtracking paths can join them without changing the
signed flow. Actual noncrossing lanes and polygon chords must still
be realized on the cut surface and independently checked.
For the completed class matrix $Y'$ the checks
$NY'=0$, $(Y')^TVY'=0$, unit nonzero Smith invariants and
connected cut-open surface certify a full derivative on that
particular native surface, not a slice link.

An oriented slice $m$-component link has generic Alexander
nullity $m-1$ as for the unlink, by the link-concordance rank
conclusion of Cha--Friedl~\cite[Theorem~1.1]{ChaFriedl6}.
For a presentation on $n$ generators the generic Fox matrix
therefore has rank $n-m$. A specialization of the integral
multivariable Fox matrix at a nonzero element of a residue
field has rank at most the generic rank: any nonzero minor in
the specialization is a nonzero integral Laurent minor.
Hence strict rank excess over $n-m$ obstructs even locally flat
sliceness of the actual link. Any sublink of a slice link must
itself be slice. In particular an obstructed two- or
three-component sublink rules out the full derivative.
A non-detecting specialization is not a slice-link certificate.

On the actual mixed-primary two-stage uppers of
\texttt{18nh\_00341340}, \texttt{19nh\_000132172}
and \texttt{19nh\_000006042}, the native surfaces have genera
7, 7 and 8. The prior random path search had reached rank
six without a full system on the genus-seven planes; the
targeted integral-flow method realized the following full systems.
The genus-eight stabilization block has infinitely many rational
planes, and the eight tested representatives are only a finite sample.

\begin{center}\small
\begin{tabular}{@{}p{0.58\linewidth}r@{}}
\toprule
Recorded certificate type & Number\\
\midrule
Distinct ordered full systems, genus seven &133\\
Distinct ordered full systems, genus eight &128\\
Actual full links with independent raw rank excess &261\\
Detected nonslice two-component sublink witnesses &251\\
Detected nonslice three-component sublink witnesses &10\\
Independent literal full marked exterior replays &15\\
Independent literal small-sublink exterior replays &14\\
Earlier pair tests, distinct raw independently checked &70\\
\bottomrule
\end{tabular}
\end{center}

Every full system independently passes the raw unreduced
presentation rank-excess test. The selected small sublink in
each case has generic nullity exactly zero (rank $n-1$ in
a residue specialization), with all pairwise linking numbers
zero by the actual Seifert pairing. Every selected witness
contains the final complementary curve, partly reflecting the
order of the search. A triple witness does not prove its pair
sublinks slice. Counts refer to actual geometric track systems,
not a count of pairwise nonisotopic derivative link types;
the literal marked replays are a separately stated subset.
The prospective early-sublink filter on two shallower
genus-eight planes attained ranks seven and six instead of
five and four, with 71 early pair-excess records, 70 distinct
actual pairs independently raw checked. Targeted completion
added four full systems included in the 261. This is a bounded
improvement in search progress, not a controlled runtime
comparison.

The three native surfaces and the complete per-track crosswalk
are in \path{Final_Actual_Derivative_Sublink_Crosswalk.csv} and
\path{Targeted_Complementary_Curve_Search_EN.md}. The new
geometric filter can be applied during curve construction
instead of waiting for a full link. Conversely a finite
negative result at a particular surface or upper does not
exclude other derivative embeddings, other non-neutral upper
arrows, or ordinary slice disks with no full slice derivative.
No new ribbon disk or ordinary sliceness classification was
obtained here. A verified complete upper AHR obstruction is
stronger than a sampled derivative test: it excludes every
full slice derivative in the appropriate category on that
upper, and on its Alexander-neutral successors. It still does
not obstruct ordinary sliceness of that upper.

\subsection{Implications and how to use the results}
\label{sec:sr-methodological-conclusions}
A strategy based entirely on connected-sum stabilization cannot
change the direct-sum obstruction; arbitrary ribbon uppers do not have
this restriction. However the forward gluing and local-knotting
controls explain why increasingly strong finite total-defect
lower bounds are not by themselves an ordinary-sliceness
obstruction. The original open candidates remain open. Searches
that target the actual marked boundary kernel or torsion hit by
the boundary, or construct a geometrically different cap, address
this gap rather than merely increasing the number of unsuccessful
band trials. In particular, a smoothly slice witness for one of the
sixteen obstructed smooth-open candidates would have consequences for
both the slice--ribbon and stable Kauffman conjectures; the present
calculations do not furnish such a witness.

\appendix
\addtocontents{toc}{\protect\clearpage}
\part{Proof data and reproducibility}\label{part:replay}
\section{The extendible-character estimate in the locally flat category}\label{app:topological}
Let \(F\subset B^4\) be a properly and locally flatly embedded,
connected oriented surface of genus \(g\) with boundary \(J\).
Put \(W=\Sigma_2(B^4,F)\). Suppose a character \(\chi\) on
\(H_1(\partial W)\) of \(p\)-power order extends to \(H_1(W)\).
We allow a larger finite cyclic \(p\)-group as target of the extension.
In the signature convention of this paper,
\begin{equation}\label{eq:lf-extendible}
 \big|\sigma_1\tau(J,\chi)+\sigma_J(-1)\big|\le 4g .
\end{equation}
We give the filling argument explicitly, following the strategy
of~\cite[pp.~193--195]{GilmerGenus}. The proof uses the locally flat
cover calculation in \cite[Lemma~3.3]{LeeSplitting}. Proposition~3.8
there assumes a smooth embedding, so we derive \eqref{eq:lf-extendible}
directly for the locally flat category.
No orthogonal splitting of the boundary linking form is used.

\paragraph{The exterior and its signature.}
Write \(Y\) for the compact exterior and \(Y_2\) for its connected
unbranched double cover. Start with a normal bundle on a collar of
the pair and extend it by~\cite[Theorem~9.3A]{FQ}
(see also~\cite[Theorems~2.21 and~5.16]{FNOP}). The oriented normal
bundle is trivial since \(F\) has boundary.
Excision and the Thom isomorphism give \(Y\) the integral homology
of \(S^1\vee\bigvee^{2g}S^2\). Choose the section over \(F\) so that
its map on \(H_1\) to \(Y\) vanishes, changing it by a map to \(S^1\)
to subtract its meridional class. Its boundary is the zero framing.
Consequently the lifted interface is \(P=F\times S^1\) and
\[
 W=Y_2\cup_P(F\times D^2).
\]
The meridional map on \(Y\) pulls back to twice a primitive class
\(\phi\) on \(Y_2\) restricting to the circle coordinate on \(P\).

Use rational coefficients for the rest of this paragraph.
The boundary of \(W\) is a rational homology sphere.
We have \(b_1(W)=0\) by \cite[Lemma~3.3(a)]{LeeSplitting}, hence
\(b_3(W)=0\) by duality and \(b_2(W)=2g\) by Euler characteristic.
The map from \(H_1(P)\) to the two pieces is injective by projection
to \(F\) and evaluation of \(\phi\). Mayer--Vietoris now gives
\(b_1(Y_2)=1\) and
\[
 0\longrightarrow H_2(P)\longrightarrow H_2(Y_2)
   \longrightarrow H_2(W)\longrightarrow0 .
\]
The image of \(H_2(P)\) lies in the radical as a boundary image,
and exhausts it since the form on \(W\) is nonsingular. The invariant
part of the exterior form has signature zero because the boundary tori
generate \(H_2(Y)\). The anti-invariant part gives the sign-character
form, up to positive scaling. Thus
\[
 \operatorname{sign}W=\operatorname{sign}Y_2=\sigma_J(-1)
\]
by \cite[Theorem~3.5 and Lemma~3.6]{CN} applied in \(B^4\).

\paragraph{A handlebody filling.}
Fix an extension \(\alpha\) with values in \(C_m=\mathbb Z/m\),
where \(m=p^r\) and \(r\ge1\). Its restriction to \(P\)
kills the circle fiber and factors through \(H_1(F;\mathbb Z)\).
Cap \(F\) by a disk to obtain \(\widehat F\). The character lifts
to an integral cohomology class on \(\widehat F\), since capping
induces an isomorphism on first homology and this group is free.
Choose a cut system on \(F\) killed by the lift. Explicitly, on each
of \(g\) disjoint punctured tori forming the handles of \(F\), let
\((u,v)\) be the row of the lift in a symplectic basis. Use the
primitive slope \((v,-u)/\gcd(u,v)\) for a nonzero row and \((1,0)\)
otherwise. Cutting along these curves leaves a connected planar surface.

Take the genus-\(g\) handlebody \(B\) with boundary \(\widehat F\)
and these meridians. Glue in the chosen product coordinates with
compatible orientations to form
\[
 Z=Y_2\cup_P(B\times S^1).
\]
The meridians generate the kernel of the surjection
\(H_1(F;\mathbb Z)\to H_1(B;\mathbb Z)\). Thus \(\alpha|_{Y_2}\)
extends across the product through \(B\), and \(\phi\) extends
by the circle coordinate. We keep the notation \(\alpha,\phi\)
for these extensions to \(Z\).

\paragraph{The boundary system.}
Let \(E_2\) be the double cyclic cover of the knot exterior \(E\).
Write \(\widetilde\mu\) for the closed lift of the square of a
positive meridian and \(\widetilde\lambda\) for a lift of the preferred
longitude. A lifted Seifert surface shows that \(\widetilde\lambda\)
is null-homologous in \(E_2\). The remaining cap times \(S^1\)
fills \(E_2\) along \(\widetilde\lambda\), with core parallel to
\(\widetilde\mu\). Thus \(\partial Z=M_2\) is zero surgery on the
branch lift, equivalently the double cyclic cover of zero surgery
on \(J\). The branched filling instead kills \(\widetilde\mu\).
Since \(\phi(\widetilde\mu)=1\), we obtain
\[
 H_1(M_2;\mathbb Z)\cong H_1(E_2;\mathbb Z)
 \cong\mathbb Z\langle\widetilde\mu\rangle\oplus H_1(\partial W;\mathbb Z).
\]
Here \(\ker\phi\) on \(H_1(E_2;\mathbb Z)\) maps isomorphically
to the branched quotient. The finite character comes from \(W\),
so it kills the fiber and induces \(\chi\) on that quotient.
Consequently \((\phi,\alpha)\) restricts to
\((n,x)\mapsto(n,\chi(x))\), the defining Casson--Gordon system
of~\cite[pp.~189--190]{CGClassical}.

\paragraph{The ordinary filling calculation.}
Work over \(\mathbb Q\) throughout this paragraph.
The map \(H_2(P)\to H_2(B\times S^1)\) is onto of rank \(g\).
The kernel on \(H_1(P)\) mapping to the two pieces has dimension
\(g\), since \(\phi\) detects \(H_1(Y_2)\) and vanishes on the
\(F\)-factor. Mayer--Vietoris gives \(b_1(Z)=1,\ b_2(Z)=4g\).
The fiber evaluates to one under \(\phi\) on both sides, so
\[
 H_1(M_2;\mathbb Q)\longrightarrow H_1(Z;\mathbb Q)
\]
is an isomorphism between one-dimensional spaces. Exactness and
duality now make \(H_2(Z)\to H_2(Z,M_2)\) an isomorphism.
In particular the form of \(Z\) is nonsingular and
\(H_2(M_2)\to H_2(Z)\) is zero. The map \(H_2(Y_2)\to H_2(Z)\)
has rank \(3g\). Its kernel is
the image of \(\ker(H_2(P)\to H_2(B\times S^1))\), of dimension \(g\)
inside the old radical. Hence the image form has rank \(2g\), signature
\(\sigma_J(-1)\) and radical of dimension \(g\). Split off its
nonsingular part. The remaining nonsingular \(2g\)-space contains
this \(g\)-dimensional isotropic subspace, so is metabolic. Consequently
\(\operatorname{sign}Z=\sigma_J(-1)\).

\paragraph{Twisted dimension and boundary acyclicity.}
Use the field \(\mathcal K=\mathbb C(t)\) with conjugation on constants
and \(\bar t=t^{-1}\). Put \(\zeta_m=e^{2\pi i/m}\) and
\(\rho(\gamma)=t^{\phi(\gamma)}\zeta_m^{\alpha(\gamma)}\).
Use finite CW homotopy models as in~\cite[Theorem~3.16]{FNOP}.
For either \(Y\) or \(E\), start with the meridional infinite cyclic
cover, with variable \(s\). Over \(\mathbb F_p(s)\) the differential
ranks are at least their specializations at \(s=1\), by minors.
The first differential gains one in rank because \(H_0\) vanishes.
Since the ordinary mod-\(p\) first Betti number is one, this forces
\(H_1\) to vanish as well. All ordinary mod-\(p\) vanishing in higher
degrees persists. Thus only \(H_2\) can survive for \(Y\), and the
complex for \(E\) is acyclic.

The same infinite cyclic cover lies over the double cover with
generator \(t=s^2\). Grouping the two lifts of each cell amounts to
restriction of scalars from \(\mathbb F_p(s)\) to \(\mathbb F_p(t)\)
with basis \(1,s\). On \(Y_2\) and \(E_2\) write the matrices for
\(\rho\) over \(\mathbb Z[\zeta_m][t^{\pm1}]\) before localization.
Reduction modulo \(1-\zeta_m\) gives the preceding systems in
characteristic \(p\), since \(\Phi_{p^r}(1)=p\). Nonzero minors
after reduction lift to nonzero minors over \(\mathcal K\).
This proves the same vanishing with the finite twist.

Both \(P\) and \(B\times S^1\) are acyclic for \(\rho\) since the
circle differential \(t-1\) is invertible. Thus \(H_*^\rho(Z)\cong
H_*^\rho(Y_2)\) and
\[
 \dim_{\mathcal K} H_2^\rho(Z)=\chi_{\mathrm{Euler}}(Y_2)=4g.
\]
Separately, \(H_*^\rho(E_2)=0\), and the surgery solid torus and
its boundary are acyclic since \(\rho(\widetilde\mu)=t\).
Mayer--Vietoris gives \(H_*^\rho(M_2)=0\)
(cf.~\cite[p.~190, corollary to Lemma~4]{CGClassical}).
By duality the twisted form of \(Z\) is therefore nonsingular.

\paragraph{Comparison of fillings by stable smoothing.}
Let \(d=\operatorname{ord}(\chi)\) and \(G=\mathbb Z\times C_m\).
Choose a defining filling \(V\) for \(\tau(J,\chi)\) with boundary
\(\ell M_2\), \(\ell>0\), over \(B(\mathbb Z\times C_d)\).
Identify the image of \(\chi\) with \(C_d\) using the compatible
root \(\zeta_d=\zeta_m^{m/d}\). Under \(a\mapsto(m/d)a\) from
\(C_d\) to \(C_m\) the boundary representation is unchanged.
The boundary maps to the Eilenberg--Mac\,Lane space \(BG\) now
agree up to homotopy by the marking above. Using collars,
glue \(\ell\) copies of \(Z\) to \(-V\) to obtain a closed oriented
topological four-manifold \(X\) over \(BG\).

Let \(D\) denote the twisted Witt class over \(\mathcal K\) minus the
scalar extension of the ordinary class, taking nonsingular quotients
and tensoring the Witt group with \(\mathbb Q\).
On closed manifolds \(D\) is bordism invariant. Indeed, for either
system on a bordism \(U\) the kernel of \(H_2(\partial U)\to H_2(U)\)
is the image of the connecting map from \(H_3(U,\partial U)\).
Duality identifies this image with the image of restriction in
second cohomology, which is precisely the annihilator of the
kernel over a field, using conjugate duals for \(\rho\)
\cite[Theorem~A.15]{FNOP}. Hence the boundary form is metabolic.

For each connected component \(X_0\) of \(X\), choose a closed simply
connected oriented \(N\) such that \(X_0\#N\) is smoothable
by~\cite[Theorem~9.9]{FNOP}. Make the map constant on a ball in
\(X_0\) and extend it constantly over the new summand. Both forms
split across the connecting sphere, so
\(D(X_0\#N)=D(X_0)+D(N)=D(X_0)\).
Now \(\widetilde\Omega_4^{\mathrm{SO}}(BG)\otimes\mathbb Q=0\).
Indeed \(BG\) has the rational homology of a circle, and the only
possible reduced term of total degree four in the rational
Atiyah--Hirzebruch spectral sequence for smooth oriented bordism
vanishes since \(\Omega_3^{\mathrm{SO}}=0\).
As \(D\) vanishes on constant maps, \(D(X_0\#N)=0\).
Thus \(D(X)=0\), with no smoothing assumption on either filling.

Twisted boundary acyclicity gives orthogonal direct-sum gluing for
the twisted forms. Over \(\mathbb Q\) the map on \(H_1\) from the
gluing locus is injective by projection to the \(Z\)-side, and the
map on \(H_2\) to that side is zero. Thus Mayer--Vietoris quotients
the \(V\)-summand by precisely the image of \(H_2(\partial V;\mathbb Q)\),
its ordinary radical. It follows that
\[
 0=D(X)=\ell D(Z)-D(V),\qquad
 D(Z)=\ell^{-1}D(V)=\tau(J,\chi)_{\mathcal K}.
\]
The last equality uses scalar extension. Write \(\lambda_\rho(Z)\)
for the twisted form. Away from the finitely many poles of its matrix entries and
zeros of its determinant, the form on the unit circle has signature
of absolute value at most \(4g\). Its two one-sided limits at \(1\)
therefore satisfy the same bound. Taking their average
as in~\cite[pp.~194--195]{CGClassical} gives
\[
 \sigma_1\tau(J,\chi)+\sigma_J(-1)
 =\sigma_1^{\mathrm{av}}\bigl(\lambda_\rho(Z)\bigr)\in[-4g,4g],
\]
since \(\operatorname{sign}Z=\sigma_J(-1)\). This proves
\eqref{eq:lf-extendible}.
\clearpage

\section{The census planar diagram of \texorpdfstring{\(C\)}{C}}\label{app:pd}
This is the 19-crossing oriented planar-diagram (PD) code of
\(C=19_{\mathrm{nh000000156}}\), in the order of the original D--G
census file. It encodes the boundary knot, not either derivative on
its Seifert surface. In each tuple the labels are listed
counterclockwise starting at the incoming underpass; positions one
and three label the underpassing strand. Labels increase in the
direction of the oriented knot, with 38 followed by 1. For example,
\((1,27,2,26)\) places the strand from 1 to 2 under the strand from
26 to 27. Retaining the census labels identifies the marked boundary
used in the geometric replay of Appendix~\ref{app:replay}.
\begin{verbatim}
(1,27,2,26)   (2,15,3,16)   (14,3,15,4)   (33,5,34,4)
(5,37,6,36)   (21,7,22,6)   (7,21,8,20)   (19,9,20,8)
(9,19,10,18)  (10,29,11,30) (30,11,31,12) (17,13,18,12)
(13,25,14,24) (25,17,26,16) (22,35,23,36) (34,23,35,24)
(27,1,28,38)  (28,31,29,32) (37,33,38,32)
\end{verbatim}

\section{Computational supplement}\label{app:replay}

\paragraph{Archival provenance and scope of the current revision.}
The version-six revision merges the two preserved, different
version-five source lineages: the editorial revision with
the new introduction and the later rank-2,425 revision.
The frozen underlying data are not discarded. The new
replay index identifies both parent hashes, the exact
deltas, the weighted-character and fixed-fission certificates,
the rank evidence, the cover follow-up, and the bounded
ribbon-search records. The separate archival restoration
toolkit \path{Construction_Archive_Toolkit_10.zip}\hyperlink{dg-replay-A0013}{\textsuperscript{\scriptsize\sffamily A0013}} records
verification of ten archived construction-data bundles,
32 compressed pieces and 2,311 original file paths.
It enables checksum-verified selective restore and is
a provenance tool, not a mathematical obstruction.
The preserved construction archives remain separate from
the present computation, with their original bytes and paths.
A mathematical certificate is counted as independently
rerun here only when the associated check was executed;
the source reports distinguish inherited geometric
inputs, reported calculations and incomplete tests.

\paragraph{Reproduction index.}

The cumulative electronic evidence inventory separates
the manuscript, finite replay certificates, historical
source bundles and upstream data dependencies. The
archive-level checksum manifest and the member-path
index give exact byte-level restoration targets (including
nested archives); the latter distinguishes exact path
matches from unresolved or context-dependent references.
An exact checksum or an archive-member match is not a
mathematical replay. Some historical files remain to be
recovered in their original byte representation; their
bounded replacements or unlocated status are expressly
identified in that index. In particular, a cold replay
of every computation in the complete manuscript from
one self-contained distribution is not asserted.

The historical ancillary source tree is preserved in \path{DG_Concordance_Genus_One_Two_v5_3_Source_Reproduction.zip}\hyperlink{dg-replay-A1233}{\textsuperscript{\scriptsize\sffamily A1233}}, and its later genus and rank additions in \path{DG_Concordance_Census_v5_7_Source_Reproduction.zip}\hyperlink{dg-replay-A1232}{\textsuperscript{\scriptsize\sffamily A1232}}. The marked linking continuation is also covered in part by the separate \path{DG_Linking_R43_Checkpoint.zip}\hyperlink{dg-replay-A1471}{\textsuperscript{\scriptsize\sffamily A1471}} and \path{DG_v6r4_Linking_Ribbon_Replay_Delta.zip}\hyperlink{dg-replay-A2082}{\textsuperscript{\scriptsize\sffamily A2082}}. The file \path{anc/replay/README.md}\hyperlink{dg-replay-L204}{\textsuperscript{\scriptsize\sffamily L204}} maps each group of computational claims
to its inputs, commands, and replay scope; see also
\path{anc/replay/reproduction_status_v53.md}\hyperlink{dg-replay-L205}{\textsuperscript{\scriptsize\sffamily L205}} for the scope of this
distribution. The new
\path{anc/replay/genus_two_proof_index.csv}\hyperlink{dg-replay-L206}{\textsuperscript{\scriptsize\sffamily L206}} records a specific smooth
upper-bound witness for every one of the 68 rows and distinguishes the
42 previously nonzero smooth lower bounds from open cases; the new 43rd is separately certified in Theorem~\ref{thm:055-fourfold-lattice}. The core driver
\path{anc/replay/replay_core.py}\hyperlink{dg-replay-L207}{\textsuperscript{\scriptsize\sffamily L207}} runs the finite checks in an isolated
copy and records both successes and missing dependencies. In particular,
checking a stored matrix, checking a marked geometric representation,
and reconstructing that representation from the census diagram are
separate tests. The portable manifest
\path{anc/replay/companion_sha256.txt}\hyperlink{dg-replay-L208}{\textsuperscript{\scriptsize\sffamily L208}} identifies the three large Grlj
archives distributed separately from the source bundle.

The electronic supplement includes marked inputs, certificates,
and replay instructions. The evidence index in
Appendix~\ref{app:genus-two-data} distinguishes bundled replay
material, separately referenced data or published results, and
computations that remain open. A listed outcome does not by itself
certify independent reproduction. Paths below refer to the
distributed source and evidence bundle.
The ancillary archive \path{C_Computational_Supplement.zip}\hyperlink{dg-replay-A0009}{\textsuperscript{\scriptsize\sffamily A0009}} contains the exact rational PL witness, its markings, the two derivative diagrams, and replay code. The native signed PD in Appendix~\ref{app:pd} agrees literally with the retained target rows in the D--G V1.0 members \path{knots_mentioned_PD_codes.csv}\hyperlink{dg-replay-L209}{\textsuperscript{\scriptsize\sffamily L209}} and \texttt{data/plausibly\_unknown.csv} (lines 220 and 3019, including headers). The replay checks those rows, not the checksum of the entire upstream archive. The public data source is \cite{DG}.

Use Python~3 with assertions enabled. From the supplement root run:
\begin{verbatim}
sha256sum -c SHA256SUMS
python3 -B verify_census.py
python3 -B six_runs.py
python3 -B verify.py
python3 -B controls.py
\end{verbatim}
The geometric checker tests the mesh embedding, boundary marking, ordered curves and parallel tracks, and their linkings and intersections using rational arithmetic. For the exact Fox minors, root counts and checkerboard signatures, install the dependency in \texttt{fox/requirements.txt}\hyperlink{dg-replay-L210}{\textsuperscript{\scriptsize\sffamily L210}}, change to \texttt{fox/}, and run:
\begin{verbatim}
python3 -B replay_publication.py --geometry --output replay.json
\end{verbatim}
This reprojects the supplied ordered tracks and compares the resulting crossing data with the marked word fixture. The outputs of these programs check the listed finite predicates; they do not replace the topological arguments of the paper.
 
\paragraph{Source bridge to the original witness.}
The ancillary directory \texttt{legacy-C/} includes the original
315,421-byte archive \path{C_R2_v0_315421.zip}\hyperlink{dg-replay-A0010}{\textsuperscript{\scriptsize\sffamily A0010}}, with SHA-256
\begin{verbatim}
91f6c9b5313d2de9bed6bba19e09855fb5252e67faf17d2ae6a53a473b8cb5ac
\end{verbatim}
The eleven members of the present supplement's
\texttt{input/C\_mesh\_data.zip}\hyperlink{dg-replay-L211}{\textsuperscript{\scriptsize\sffamily L211}} are byte-for-byte identical to the
corresponding members of that archive. In particular the binding
includes the mesh, marked spine, parent pairings, both derivative
coordinate arrays, and the native boundary records. The original
archive contains its manifest, replay instructions and earlier proof
notes. Byte identity is a provenance check, not an embedding or
isotopy test. The complete geometric check for the proof as presented
here uses the current supplement above; a replay of the historical
parent audit is not a separate hypothesis of the proof.

\paragraph{Order-nine reproducibility.}\begingroup\setlength{\emergencystretch}{4em} From the directory containing \texttt{verify.py}\hyperlink{dg-replay-L212}{\textsuperscript{\scriptsize\sffamily L212}},
\texttt{PYTHONPATH=fox python replay\_order9.py} reconstructs \(D_9\), its framed parallel,
two signed projections, both Fox and Goeritz computations, and the tetracode model. It regenerates \texttt{ORDER9\_C.json}\hyperlink{dg-replay-L213}{\textsuperscript{\scriptsize\sffamily L213}}.\par\endgroup

\paragraph{Six additional knots.} The companion archive
\path{DG_Seven_Genus_One_Results.zip}\hyperlink{dg-replay-A1775}{\textsuperscript{\scriptsize\sffamily A1775}} contains the PD rows,
normal-surface coordinates, Seifert matrices, exact derivative routes,
drilled exteriors, replay logs, and the higher-order curve fixtures for
Section~\ref{sec:cohort}. Its \texttt{RESULTS.md}\hyperlink{dg-replay-L214}{\textsuperscript{\scriptsize\sffamily L214}} records the scope
of the calculations. For the four multilevel cases, from the extracted
archive run:
\begin{verbatim}
sha256sum -c SHA256SUMS
python -m pip install snappy==3.3.2 regina==7.4.1 sympy==1.14.0 networkx
python verify4.py --provenance
python verify_genera.py
\end{verbatim}
The commands are intended for a separate virtual environment with
assertions enabled. The replay compares exact triangulation
isomorphisms and may follow different shortening moves before the
comparison. The earlier two examples are independently replayable
from the nested archive in \texttt{previous/}. Calculations of
order-nine or order-twenty-five curve exteriors are separate from the
prime-order and Haar computations used in the proofs.

\section{Based crossing words for the derivatives}\label{app:words}
A positive letter denotes an overpass, a negative letter an underpass. Each ID occurs once with each sign. The crossing writhe is stored separately in ID order. The lead, orientation, view, crossing parameters, complete ordered PD and full coordinates are in the compact fixture. The words below are the actual 21/118-crossing based traversals, not the associated reduced 3/9-crossing presentations. The latter are independently connected to the common original tracks in the retained archives; no direct 21-to-3 or 118-to-9 move sequence is asserted or needed here.
\subsection*{$D_1$: 21 crossings}
\noindent Based word:\par
\begin{verbatim}
1 -1 -2 2 3 -4 -5 5 6 7 8 9 -9 -8 -7 -10 11 -11 -12 -3 -13 -14 -15 15 14 13 4
12 16 17 18 -16 -17 -18 10 -6 -20 -19 19 -21 21 20
\end{verbatim}
Crossing writhes:\par
\begin{verbatim}
- - + + - + - + - + - - + - + + - + + - +
\end{verbatim}
\subsection*{$D_2$: 118 crossings}
\noindent Based word:\par
\begin{verbatim}
1 -1 -2 2 3 5 -4 -6 -7 7 11 10 9 8 12 13 14 15 16 17 -17 -16 -18 -19 -20 -21
-23 -22 -25 -24 -28 -27 -26 26 -30 -29 33 34 31 32 -35 -36 37 -31 39 38 -32
-37 -40 -41 43 42 22 20 44 45 47 46 19 18 48 49 50 51 -8 52 53 55 54 -56 -59
-57 -60 -58 -62 -61 56 63 65 64 57 66 61 67 68 4 69 70 71 72 74 73 -75 -76
-73 -71 -77 -78 -79 -80 -70 -3 -67 -81 82 83 -84 -86 -85 85 -87 -88 -89 -54
-15 -12 -52 -9 -51 -48 -90 -91 -46 -47 -45 -44 -92 -93 -42 -94 24 -96 -95 95
27 -97 29 99 41 98 36 35 -98 40 100 -33 -38 -39 -34 -100 -99 101 93 23 21 92
102 103 104 105 91 90 106 107 -10 108 109 89 88 87 -63 -110 -64 -111 58 -112
-66 59 110 -65 111 60 112 62 81 113 6 114 80 79 78 77 115 116 76 75 -116 -74
-72 -115 -114 -69 -5 -68 -113 -82 -83 84 -117 117 86 -109 -55 -14 -13 -53
-108 -11 -107 -50 -49 -106 -105 -104 -103 -102 -101 -43 94 25 -118 118 96 28
97 30
\end{verbatim}
Crossing writhes:\par
\begin{verbatim}
- - - - - - - - + - + - - + + + - - + - - + + + + - - - + + + - + - - + + - +
+ - + + - + + - - - + + - - + + + - - + - + + + - - + - - + + - - + + - + - +
- + - - + + - - + - + - + - + + - - + + - + + - + - + - + - + + - + - + - + -
-
\end{verbatim}

\section{Seifert-genus-two census certificates}\label{app:genus-two-data}
The archive \path{DG_Genus2_R4_Five_Genus_One_Surfaces.zip}\hyperlink{dg-replay-A1328}{\textsuperscript{\scriptsize\sffamily A1328}}
contains the fixed input PD codes, row-level bounds and geometric certificates, with SHA-256 sums.
The companion \path{DG_Genus2_68_Algebra_and_Geometry.zip}\hyperlink{dg-replay-A1324}{\textsuperscript{\scriptsize\sffamily A1324}} contains the reduced integral matrices, exact arithmetic and the initial normal-surface data. The archive \path{DG_Genus2_R5_Seven_Smooth_Upper_Bounds.zip}\hyperlink{dg-replay-A1329}{\textsuperscript{\scriptsize\sffamily A1329}} contains the seven additional upper-bound witnesses, their replay code, the current row table \path{DG_Genus2_R5_Status.csv}\hyperlink{dg-replay-L215}{\textsuperscript{\scriptsize\sffamily L215}}, and \path{DG_Genus2_36_Proof_Index.csv}\hyperlink{dg-replay-L216}{\textsuperscript{\scriptsize\sffamily L216}}, which identifies the individual lower- and upper-bound evidence for each of the 36 previously exact smooth genus-one rows. The two further rows are certified by their upper-bound movies in the same archive and the derivative replays for Propositions~\ref{prop:4248} and~\ref{prop:0752}. The underlying computations also record vanishing ordinary Levine--Tristram signature on the open arcs off the unit-circle roots for the original knots, a metabolizer for every double-cover linking form, and 11 determinant-one cases. Of these 11, the fourfold homology is \((\mathbb Z/5)^2\) for ten and \((\mathbb Z/17)^2\) for \texttt{19nh\_000000055}; each of the eleven fourfold linking forms has two metabolizers. There are 67 cyclic rational Alexander modules and one noncyclic case, which is not used in the cyclic-module test. Integral changes of Seifert form are not treated as isotopies of derivative links. The five normal-surface witnesses and their cocycles are included independently of the reduced diagram forms. The preliminary twisted Alexander norm tests, including the surviving line for \texttt{17nh\_0023493}, are retained as tests only: isolated non-norm lines need not meet the required set for every metabolizer; see \cite{HKL}.

\paragraph{Why the rational Alexander-surjective test is necessary.}
For a disk exterior \(W\) and its zero-surgery boundary \(Y\), put \(\Lambda=\mathbb Q[t^{\pm1}]\) with the meridional coefficient system. Both spaces are \(\mathbb Q(t)\)-acyclic: for \(W\) compare the specialized cellular ranks at \(t=1\), use \(H_*(W;\mathbb Q)\cong H_*(S^1;\mathbb Q)\) and \(\chi(W)=0\); for \(Y\) use the torsion Alexander module and duality. If \(H_1(Y;\Lambda)\to H_1(W;\Lambda)\) is surjective, the induced \(H^2(W;\Lambda)\to H^2(Y;\Lambda)\) is injective by universal coefficients and the torsion property. The \(H^1\) map is an isomorphism since the map on \(H_0(-;\Lambda)\) is an isomorphism. Duality and exactness now give \(H_2(W;\Lambda)=0\) and a short exact sequence with quotient \(H_1(W;\Lambda)\) and kernel its conjugate Ext dual. In degree four the quotient has rational dimension two. A free group on two loops in the cyclic cover realizing a rational basis maps by an \(H_1(-;\mathbb Q)\)-isomorphism and an \(H_2(-;\mathbb Q)\)-surjection (the target group has zero rational \(H_2\) by the Hopf sequence). By rational Stallings the rational class-three quotient is therefore free of rank two.

In the cyclic, irreducible-quadratic quotient cases tested, the meridian acts on the weight-one space by the companion matrix \(A\), and on weights two and three by \(\det A\) and \((\det A)A\). A change of splitting removes the weight-one to weight-two term because the spectra are disjoint, and then the weight-two to weight-three term is zero by the bracket. When \(\det A=1\), retain the entire weight-one to weight-three block as unknowns; on the tested branches with \(\det A\ne1\), disjoint spectra allow its removal. This last criterion follows for the rational reciprocal-paired quadratics in the certificates: an overlap of the two eigenvalue sets forces \(\det A=1\), or opposite eigenvalues with \(\det A=-1\), which cannot occur for an irreducible quadratic with determinant \(-1\) and trace zero. The abelian quotient maps are normalized by the centralizer of \(A\); the checked two-dimensional space of solutions is a single orbit of nonzero maps, since it is one-dimensional over the quadratic field. With that choice the class-three Baker--Campbell--Hausdorff relator equations are affine linear in the remaining generator and meridian variables. Inconsistent ranks for every reciprocal-order branch give the test. A homotopy-ribbon disk has the required surjection, by passing from the boundary fundamental-group surjection to the infinite cyclic covers and abelianizing.

\begingroup\setlength{\emergencystretch}{4em}\raggedright The eight rows are \texttt{17nh\_0000497},\allowbreak \texttt{17ns\_29},\allowbreak \texttt{18nh\_00000957},\allowbreak \texttt{19nh\_000000055},\allowbreak \texttt{19nh\_000006042},\allowbreak \texttt{19nh\_000021904},\allowbreak \texttt{19nh\_000148734}, and \texttt{19ns\_244}. The presentations, heights, possible quotient orders and augmented matrices are in \texttt{r2/hr\_batch.jsonl}\hyperlink{dg-replay-L217}{\textsuperscript{\scriptsize\sffamily L217}}. The rank-one rational Alexander cases are not decided by this rank-two test.\par\endgroup

\paragraph{Marked double-cover surgery replay for Table~\ref{tab:genus-two-cg}.}
The archive \path{anc/DG_Montesinos_Nine_Replay.zip}\hyperlink{dg-replay-A1522}{\textsuperscript{\scriptsize\sffamily A1522}} includes the original
ordered planar diagrams, marked crossing circles, drilled-exterior receipts,
and both reconstruction scripts. The command \texttt{python replay.py}
checks the nine signature and lens-space computations on the saved
inputs. Running with \texttt{--geometry} additionally reconstructs the
surgery exteriors from the input diagrams using SnapPy; this geometry
command was not rerun for the present supplement. The arithmetic check
does not justify the geometric identifications by itself.

\paragraph{Replay of the additional conclusions.}
Corollary~\ref{cor:g2-order-five} uses the two marked surgery rows
already in the genus-two data. The self-contained arithmetic check in
\path{anc/Genus_Two_Order_Five_Pilot.zip}\hyperlink{dg-replay-A2109}{\textsuperscript{\scriptsize\sffamily A2109}} includes the unedited rows,
input pins and output; expand it and run \texttt{python replay.py}
with SymPy. This checks the two reference signatures and lens
terms, not a new reconstruction of the marked surgeries.
For Corollaries~\ref{cor:g2-four-more-orders} and
\ref{cor:eleven-independent}, the archive
\path{anc/DG_Four_Orders_Rank_11.zip}\hyperlink{dg-replay-A1315}{\textsuperscript{\scriptsize\sffamily A1315}} includes the four marked
arithmetic inputs, the three Seifert matrices, source pins and an
exact arithmetic check. Extract it and run \texttt{python check.py}
with SymPy. The replay checks the defect columns, the lower-bound
arithmetic and polynomial coprimality; it uses the existing marked
surgery identifications in Table~\ref{tab:genus-two-cg}, rather than
reconstructing those identifications. For the four new bounds, see
Appendix~\ref{app:dg25} for a separate verification of both lifts,
the meridian markings and the finite calculations.
Theorem~\ref{thm:g2-concordance} and Corollary~\ref{cor:eight-independent}
are algebraic deductions from the four marked derivative certificates
in Subsections~\ref{subsec:chl32}--\ref{subsec:g2-concordance}; they do
not assert a new independent replay of the derivative geometry.
For \texttt{19nh\_000056294},
\path{anc/DG_56294_Class4_Audit.zip}\hyperlink{dg-replay-A1171}{\textsuperscript{\scriptsize\sffamily A1171}} contains the native crossing
word and exact free-group replay \path{free_check.py}\hyperlink{dg-replay-L218}{\textsuperscript{\scriptsize\sffamily L218}}, along with
the separate finite-class calculations. Passing the group lifting
test is not a disk certificate.

\paragraph{Replay.}
The supplement documents the algebra, normal-surface and drilled-link checks, the bounded searches, the exact surgery arithmetic and the successful geometric sequences. In particular, the last five smooth bounds are checked by \texttt{r2/hopf\_witness.py}\hyperlink{dg-replay-L219}{\textsuperscript{\scriptsize\sffamily L219}} and \texttt{r2/paired\_switch.py}\hyperlink{dg-replay-L220}{\textsuperscript{\scriptsize\sffamily L220}}; the signed filling comparison is \path{r2/oriented_16n429842.py}\hyperlink{dg-replay-L221}{\textsuperscript{\scriptsize\sffamily L221}}. The CSV records the proof type separately from each interval.
For the separate derivative calculation of
Paragraph~\ref{par:16n429842-haar}, the archive
\path{CHL_16n429842_Exact_Haar_Result.zip}\hyperlink{dg-replay-A0008}{\textsuperscript{\scriptsize\sffamily A0008}} contains the marked
curve tracks, the 11-tetrahedron drilled exterior, the normal torus,
the elementary move certificate, and the Fox rank replay.

\subsection*{Branch-by-branch derivative receipts}
The electronic supplement \path{anc/chl32_batch/}\hyperlink{dg-replay-L222}{\textsuperscript{\scriptsize\sffamily L222}} gives the complete
32-knot ledger, including the 55 finite branches and a separate entry
for the noncyclic row. An uncomputed mean is never entered as zero.
Raw candidate tracks, exact splitting or symmetry receipts when
available, and the first unresolved step are recorded separately from
the census genus bounds.

\paragraph{Test outcomes and their scope.}
The electronic supplement separates an obstruction from an exact
non-detection and from an unfinished computation.
The files \path{anc/obstruction_ledger/cohort_status.csv}\hyperlink{dg-replay-L223}{\textsuperscript{\scriptsize\sffamily L223}} and
\path{anc/obstruction_ledger/test_receipts.csv}\hyperlink{dg-replay-L224}{\textsuperscript{\scriptsize\sffamily L224}} index the 68 census
rows and the individual double-slice, Casson--Gordon, correction-term
and CHL receipts. They must be read together with the full branch
ledger and the lower- and upper-bound witnesses referenced above.
A negative result for a disk exterior with an extra hypothesis,
or for double slicing, does not exclude ordinary slicing.
The D--G baseline crosswalk, final campaign ledger, and
archive-to-row index are in
\path{anc/obstruction_ledger/}\hyperlink{dg-replay-L225}{\textsuperscript{\scriptsize\sffamily L225}}; additional CHL source bundles are in
\path{anc/chl_updates/}\hyperlink{dg-replay-L226}{\textsuperscript{\scriptsize\sffamily L226}}. The Khovanov unit and transport audit is indexed
in \path{anc/grlj/}\hyperlink{dg-replay-L227}{\textsuperscript{\scriptsize\sffamily L227}}. These indices distinguish executable evidence
bundled here, separately supplied evidence, references to published
results, and computations that are still open. Archive integrity and
index checks do not themselves replay the underlying mathematics.

\subsection{Individual lower bounds in the smooth-only rows}\label{subsec:smooth-only-bounds}
At the earlier 21-row smooth-only checkpoint (before the follow-up topological exclusions), the lower-bound witnesses come from
Dunfield--Gong~\cite[\S4.1 and Theorem~6.2]{DG}. They are not new
invariant computations in this paper. The three odd refinement rows have
the recorded pair \((2,0)\); a nonzero entry obstructs smooth sliceness
even though the ordinary Rasmussen value need not do so.
The twenty-one rows with a topological exclusion use the stronger lower
bounds in Section~\ref{sec:genus-two}, not this list. The genus-one
upper bounds are indexed separately in \path{anc/replay/genus_two_proof_index.csv}\hyperlink{dg-replay-L228}{\textsuperscript{\scriptsize\sffamily L228}}.

\begin{raggedright}
\textit{Ordinary Rasmussen \(s_{\mathbb Q}=2\).} \texttt{17nh\_0048571},\allowbreak{} \texttt{18nh\_00778169},\allowbreak{} \texttt{19nh\_000020254},\allowbreak{} \texttt{19nh\_000045978},\allowbreak{} \texttt{19nh\_000056294},\allowbreak{} \texttt{19nh\_000091103},\allowbreak{} \texttt{19nh\_000096755},\allowbreak{} \texttt{19nh\_000104356},\allowbreak{} \texttt{19nh\_000350552},\allowbreak{} \texttt{19nh\_000413582},\allowbreak{} \texttt{19ns\_101},\allowbreak{} \texttt{19ns\_193}.

\textit{Ordinary Rasmussen \(s_{\mathbb Q}=-2\).} \texttt{18nh\_00007606},\allowbreak{} \texttt{18ns\_51},\allowbreak{} \texttt{18ns\_52},\allowbreak{} \texttt{19nh\_000030317},\allowbreak{} \texttt{19nh\_000048007}.

\textit{Odd \(\mathrm{Sq}^1\) refinement.} \texttt{17nh\_0023493},\allowbreak{} \texttt{18nh\_00470472},\allowbreak{} \texttt{19nh\_000064399}.

\textit{Figure-eight cable theorem.} \texttt{17ns\_29} is the \((2,1)\)-cable of the figure-eight knot in the census identification; see \cite[Theorem~6.2]{DG}.
\par
\end{raggedright}

\subsection*{Complete table of certified intervals}
The table covers the seven genus-one knots, all 68 genus-two knots in
the cohort, and the 85 genus-three knots with the certified cyclic
module in Section~\ref{sec:genus-three}. These rows all have
\(g_{\rm alg}=g_{\mathbb Z}=1\). The Method column summarizes a method or
conclusion; it is not a CHL outcome column. The proof references identify the row-specific
arguments. The common bounds and interpretation of the abbreviations
are given in the legend below. The last two exact CHL
non-detections are discussed in Section~\ref{subsec:screen-update}.
\par\smallskip
\noindent\textbf{How to read the table.}
The first column, \(g_3\), is Seifert genus. The next two numerical
columns give the locally flat topological and smooth four-ball
genera. A single number is exact; \([a,b]\) gives certified lower
and upper bounds, not an exact value. The order column refers to
\emph{locally flat topological} concordance. Every infinite-order entry also gives infinite smooth
order by Section~\ref{sec:concordance-conventions}. A dash means no claim
in that column, not a certificate of sliceness or ribbonness.
\par\smallskip
\noindent\textbf{Order codes.}
\(\infty\) means that no nonzero multiple of the class is zero.
The letter in parentheses identifies the proof:
\textbf{D}, the genus-one derivative and Gilmer argument;
\textbf{H}, a marked derivative obstruction for repeated sums;
\textbf{C}, signed Casson--Gordon signatures for repeated sums;
\textbf{T}, a twisted Alexander obstruction valid for repeated sums.
Two letters record two proof routes. See Theorem~\ref{thm:cohort},
Corollary~\ref{cor:all-eighteen-orders}, and
Theorem~\ref{thm:cyclic-repeated-order}. The source of each entry
is indexed in \path{anc/replay/concordance_order_index.csv}\hyperlink{dg-replay-L229}{\textsuperscript{\scriptsize\sffamily L229}}.
\par\smallskip
\noindent\textbf{Method or conclusion.}
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \emph{Derivative / Casson--Gordon}: the genus-one nonsliceness
arguments use marked curves on a Seifert surface and Casson--Gordon
data; see Theorem~\ref{thm:cohort} and Section~\ref{sec:cohort-proof}.
\emph{Derivative obstruction} points to the specifically cited
genus-two proposition. \emph{Not topologically slice} states the
locally flat conclusion; the row-level proof routes are in
Section~\ref{sec:genus-two}.
\item \emph{Both F and V obstruct}: the finite-coefficient kernel of
a hypothetical disk exterior must satisfy one of two alternatives.
In F it is contained in twice the completed boundary module at some
precision, so the selected order-two character descends. In V it
equals the ideal \((p)\) at every level, so the selected order-four
character descends at precision four. Each selected character gives
a twisted Alexander local length incompatible with disk duality.
Both alternatives must be excluded; one alone does not prove
nonsliceness. See Theorem~\ref{thm:genus-three-eleven} and
Tables~\ref{tab:genus-three-eleven}, \ref{tab:g3-additions},
and \ref{tab:g3-final-primes}.
\emph{Two-case locally flat obstruction} is the genus-two application
of that disk-exterior argument (Proposition~\ref{prop:fv-seven}).
\item \emph{CHL: non-detection}: completed marked Haar calculations did not
exceed the allowable bound for the tested representatives; see
Section~\ref{sec:chl-wall-v55}.
\item \emph{Correction terms (smooth only)}: the marked Floer
correction terms by themselves exclude smooth sliceness, not locally flat
sliceness. The \texttt{19nh\_000035574} row uses the independent
signed Casson--Gordon proof for its locally flat and order entries
(Proposition~\ref{prop:v512-cg35574}).
\item \emph{Not homotopy ribbon; not Alexander-homology ribbon}:
the indicated disk-exterior surjectivity properties are ruled out,
with integral coefficients in the Alexander-homology condition.
These restrictions alone do not exclude ordinary slice disks.
\emph{One Alexander quotient excluded} leaves at least one other
candidate quotient unresolved.
\end{itemize}
\noindent The genus-two upper-bound moves and row-level evidence are
indexed in \path{anc/replay/genus_two_proof_index.csv}\hyperlink{dg-replay-L230}{\textsuperscript{\scriptsize\sffamily L230}}. For genus three,
Theorem~\ref{thm:g3-sixty-two} gives the common topological upper
bound; the smooth upper bound \(3\) uses the Seifert surface.

\par\smallskip
\noindent The earlier smooth-only order certificate for \texttt{19nh\_000000055} (Theorem~\ref{thm:055-fourfold-lattice}) is now strengthened to locally flat infinite order by Theorem~\ref{thm:055-top-rho}.

\noindent\textbf{Common bounds.}
In the genus-two rows Theorem~\ref{thm:genus-two} supplies the common
upper bounds of one in both categories; individual smooth upper-bound
movies are indexed in \path{anc/replay/genus_two_proof_index.csv}\hyperlink{dg-replay-L231}{\textsuperscript{\scriptsize\sffamily L231}}.
The row references specify the lower-bound or separate order arguments,
not a claim that every referenced computation has been independently
replayed. The genus-three rows retain references to the original common bounds; later separately proved genus and order refinements are recorded row by row. The current original-source ledger supplies a verified smooth genus-one upper bound for every one of its 1,429 knots; older theorem-level smooth upper bounds of three remain historical statements. The later cyclic-character and saddle refinements are also incorporated in these row entries; the historical non-detection labels are retained as test records rather than current unresolved classifications. Sharper bounds are proved in Proposition~\ref{prop:nonslice-smooth-bounds}. Corollary~\ref{cor:g3-order63} extends the individual topological
concordance-order verdict beyond Theorem~\ref{thm:cyclic-repeated-order}.
\emph{Marked CHL simple wall} is Proposition~\ref{prop:chl-wall-v55};
\emph{Mixed rank certificate} refers to Theorem~\ref{thm:rank-g345}
and Corollary~\ref{cor:g3-order63}.
\par\smallskip\noindent\textbf{Prior smooth results.}
\grljD{} marks a knot listed directly in Grlj's Corollary~4.7;
\grljR{} marks a knot covered by the concordance propagation
in his Remark~4.8 \cite{Grlj}. These markers attribute prior
\emph{smooth} nonsliceness, not the locally flat obstruction proved here.
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}c l c c c >{\raggedright\arraybackslash}p{1.32in} >{\raggedright\arraybackslash}p{1.61in}@{}}
\toprule
\(g_3\) & Knot & \(\topg\) & \(\smg\) & Order & Method or conclusion & Proof references \\
\midrule
\endfirsthead
\toprule
\(g_3\) & Knot & \(\topg\) & \(\smg\) & Order & Method or conclusion & Proof references \\
\midrule
\endhead
\bottomrule
\endlastfoot
1 & \texttt{16n800378} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
1 & \texttt{18nh\_00000707} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
1 & \texttt{18nh\_00001632} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
1 & \texttt{19nh\_000000156} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort}\newline CG: Prop.~\ref{prop:cg} \\
1 & \texttt{19ns\_006} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
1 & \texttt{19ns\_018} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
1 & \texttt{K15n115646} & \(1\) & \(1\) & \(\infty\) (D) & Derivative / Casson--Gordon & Genus/order: Thm.~\ref{thm:cohort} \\
2 & \texttt{K15n77799} & \(1\) & \(1\) & \(\infty\) (C) & Not topologically slice & Genus: Table~\ref{tab:genus-two-cg}\newline Order: Cor.~\ref{cor:g2-order-three} \\
\end{longtable}
\endgroup

\paragraph{Later exact non-detections in the two-case campaign.}
For \texttt{19nh\_000021904}, the three projective deck orbits of
order-47 characters in each of the two tested planes of the 32-fold
cover give exact norm-compatible reciprocal quadratics after removal
of the standard factors. Each calculation agrees across the two
relator deletions and has an explicit conjugate-reciprocal factor pair. For \texttt{17nh\_0023493}, all three tested projective
orbits in the indicated plane give only \((t-1)^4\) up to units.
For \texttt{18nh\_00007606}, marked characters of orders 23 and 89
on the surviving eigenvalue-two line of the 11-fold cover both give
reduced units over their cyclotomic fields. On the reciprocal line at
order 23, the reduced polynomial is \(z^2-(1195/23)z+1\), already
on the side detected in other covers. These facts are for the
selected marks and do not resolve any of the ten remaining rows in that
campaign. The exact coefficients and their checks are indexed in
\path{anc/replay/README.md}\hyperlink{dg-replay-L232}{\textsuperscript{\scriptsize\sffamily L232}}.

\section{Replay data for the genus-three family}\label{app:genus-three-data}
The archived input, module census, character vectors and original
Fox calculations for Theorem~\ref{thm:genus-three-eleven} are bundled
under \path{anc/genus_three/}\hyperlink{dg-replay-L233}{\textsuperscript{\scriptsize\sffamily L233}}. The \path{pilot/}\hyperlink{dg-replay-L234}{\textsuperscript{\scriptsize\sffamily L234}} directory
contains the separate \texttt{14n4621} computation; \path{first_ten/}\hyperlink{dg-replay-L235}{\textsuperscript{\scriptsize\sffamily L235}}
contains the other ten and the rebuild of the 301-row census input.
The folder \path{followup_1835/}\hyperlink{dg-replay-L236}{\textsuperscript{\scriptsize\sffamily L236}} contains the remaining three:
for each original diagram, \path{verify_module_full.py}\hyperlink{dg-replay-L237}{\textsuperscript{\scriptsize\sffamily L237}} replays the
integral generator check and \path{audit_positive.py}\hyperlink{dg-replay-L238}{\textsuperscript{\scriptsize\sffamily L238}} reconstructs
the two character orders with both Fox deletions. The SHA-256 pins,
commands and scope are recorded with each replay. The row-to-polynomial
and discriminant checks are in \path{anc/genus_three/check_table.py}\hyperlink{dg-replay-L239}{\textsuperscript{\scriptsize\sffamily L239}}.
The Montesinos diagram reconstruction, exact Hermitian inertia at a
primitive cube root and lens calculation for the finite invariant
of \texttt{14n4621} are in \path{CG_14621/}\hyperlink{dg-replay-L240}{\textsuperscript{\scriptsize\sffamily L240}}; they certify the
finite calculation rather than an additive signature or an order verdict.
For Theorem~\ref{thm:g3-sixty-two}, the additional four packages
\path{followup_1850/}\hyperlink{dg-replay-L241}{\textsuperscript{\scriptsize\sffamily L241}}, \path{followup_1905/}\hyperlink{dg-replay-L242}{\textsuperscript{\scriptsize\sffamily L242}}, \path{followup_1920/}\hyperlink{dg-replay-L243}{\textsuperscript{\scriptsize\sffamily L243}},
and \path{followup_1935/}\hyperlink{dg-replay-L244}{\textsuperscript{\scriptsize\sffamily L244}} respectively give five, eleven, twenty-two
and ten further exclusions.
All are indexed within the supplementary data; in the two latest packages
\path{verify_bundle.py --replay}\hyperlink{dg-replay-L245}{\textsuperscript{\scriptsize\sffamily L245}} reruns the integral module and both
direct Fox checks, and the finite-prime test is in \path{quartic_screen.py}\hyperlink{dg-replay-L246}{\textsuperscript{\scriptsize\sffamily L246}}.
The final batch of twelve completes the first pass over all 85
cyclic rows. Its two non-detections, \texttt{19nh\_012200210} and
\texttt{19nh\_093766202}, have valid F witnesses, but both tested V
orbit representatives have determinant equal to \((z-1)^2\) up to units.
In particular, this batch gives no slice verdict on either knot.
The 85-row disposition is in \path{followup_1935/campaign_status.csv}\hyperlink{dg-replay-L247}{\textsuperscript{\scriptsize\sffamily L247}}.
Neither this check nor the source manifest replaces the topological
argument in Section~\ref{sec:genus-three}.

\subsection*{Other tests on the cyclic survivors}
The 23 remaining cyclic rows were tested at the double branched
cover with the forced order-three character up to conjugation,
and at the triple branched cover with the order-two character up to
deck transformation. At the double cover the two Fox relator
deletions give \(H_1\cong\mathbb Z/9\) and agree on the reduced
polynomial. At the triple cover they give
\(H_1\cong(\mathbb Z/4)^2\). Its deck-invariant metabolizer must be
\(2H_1\): a cyclic invariant subgroup of order four would give an
invariant line in \(H_1/2H_1\), where the deck action has irreducible
polynomial \(t^2+t+1\). The three nonzero order-two characters form one
deck orbit. The normalized polynomials pass the unitary norm test in
both covers for all 23 knots. The order-two result records algebraic
norm compatibility; it does not invoke the odd-character-prime
hypothesis of the usual prime-power norm obstruction. Neither computation gives
Casson--Gordon signatures or a slice certificate.

The 144 integrally noncyclic rows with the same Alexander polynomial
must be distinguished from this family. Fox presentations give double
branched-cover homology \(\mathbb Z/9\) for 31 and \((\mathbb Z/3)^2\)
for 113. The same double-cover norm test does not detect any of the
31 cyclic-homology rows. The marked test for the other 113 rows is Proposition~\ref{prop:double-cover-complete}.

For the 23 cyclic survivors, the only rational Blanchfield Lagrangian
is \(pA\), where \(A\) is the rational Alexander module and \(p=\Phi_6\).
The same holds for 117 of the 144 integrally noncyclic rows, which are
rationally cyclic. The remaining 27 have split rational primary module
and require the pairing, not just the polynomial. A CHL test on a
genus-three Seifert surface still requires a marked three-component
derivative representing the Lagrangian. The relevant bound is
\(\lvert\rho_0^f(J)\rvert\leq 2-\eta(J,f)\)
\cite[Corollary~10.2]{CHL}, not a general vanishing statement.
No derivative-link signature is asserted by this preflight.
The calculations are indexed in \path{anc/genus_three/followup_v52/}\hyperlink{dg-replay-L248}{\textsuperscript{\scriptsize\sffamily L248}}.

\subsection{Marked double-cover pilot on the noncyclic rows}
\label{app:phi6-marked-pilot}
We selected the first eight of the 113 rows with
\(H_1(\Sigma_2)=(\mathbb Z/3)^2\) in the archived input order.
This selection is fixed before looking at the norms. The pilot verifies
two Fox relator deletions, both checkerboard identifications, and a second
polynomial calculation using the two-dimensional integral
\(S_3\)-representation on the base exterior and a different deleted
meridian column. In the scalar cover calculation we divide the minor
by the meridian determinant \(z-1\) and by the single additional
\(z-1\) in the HKL reduced normalization for a nontrivial character.
The original diagrams, Goeritz kernels, Schreier characters, reduced
polynomials, and exact factorizations are in
\path{DG_Phi6_Marked_Pilot_Replay.zip}\hyperlink{dg-replay-A1600}{\textsuperscript{\scriptsize\sffamily A1600}}.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Knot & Line 1 & Line 2 & Conclusion of this test\\
\midrule
\(15n_{99019}\) & non-norm & non-norm & Not locally flat slice\\
\(15n_{137921}\) & norm & norm & Not detected\\
\(16n_{218932}\) & non-norm & non-norm & Not locally flat slice\\
\(16n_{288832}\) & norm & non-norm & Not detected\\
\(16n_{716954}\) & norm & norm & Not detected\\
\(16n_{829217}\) & non-norm & non-norm & Not locally flat slice\\
\(16n_{914151}\) & non-norm & norm & Not detected\\
\texttt{17nh\_0007872} & non-norm & non-norm & Not locally flat slice\\
\bottomrule
\end{tabular}
\end{center}
No slice witness, signed Casson--Gordon signature, concordance-order
verdict, or exact smooth genus is inferred. The remaining 105 rows
are outside this pilot; they are completed in Appendix~\ref{app:double-cover-results}.
\subsection{Complete marked double-cover proof index}
In the added columns, the smooth lower bound is one for every row,
and a dash means that the respective order is not determined here.
The upper bounds are from Propositions~\ref{prop:higher-primary-genera}
and~\ref{prop:nonslice-smooth-bounds}, or the Seifert surface if no
sharper bound is given. Infinite order uses Proposition~\ref{prop:rational-cyclic-repeat}
or a nonzero additive invariant from the D--G data as specified in the electronic ledger.

\label{app:double-cover-results}
The genus-three \(\Phi_6^2\) cohort has 229 archived topologically
unresolved entries, of which 144 are integrally noncyclic and 113
have the elementary double-cover homology in the proposition.
The higher-prime scan factors the double-cover determinant of each
of the 1,429 original D--G topologically unresolved rows and tests
rank two modulo all odd \(q>3\) of valuation exactly two. This
selects 45 rows, including the already excluded
\texttt{19nh\_008742387} (a control; only one line fails this norm
test). No \(q\ge19\) qualifies in this primary type. The cohorts
are disjoint since the \(\Phi_6^2\) knots have determinant 9.
A single failed line is not a sliceness obstruction, and a norm
on either line is not a slice certificate.
\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
Scope & Tested & Both non-norm & One non-norm & Neither\\
\midrule
\(q=3\), pilot & 8 & 4 & 2 & 2\\
\(q=3\), extension & 105 & 67 & 14 & 24\\
\(q=3\), all & 113 & 71 & 16 & 26\\
\midrule
\(q=5\), previously open & 14 & 7 & 5 & 2\\
\(q=7\), previously open & 11 & 0 & 0 & 11\\
\(q=11\), previously open & 5 & 0 & 5 & 0\\
\(q=13\), previously open & 10 & 0 & 10 & 0\\
\(q=17\), previously open & 4 & 0 & 4 & 0\\
\bottomrule
\end{tabular}
\end{center}
For example, both reduced polynomials of
\texttt{19nh\_080376121} have degree six. The reductions at
\(\zeta_5\mapsto5\) in \(\mathbb F_{11}\) and
\(\zeta_5\mapsto20\) in \(\mathbb F_{61}\), respectively, each
factor as an irreducible quadratic times an irreducible quartic.
Neither has a degree-three factor, so neither is a norm
\cite[Lemma~8.6]{HKL}. The exact factors and residues are in the replay.
In the table each listed knot fails the norm condition on both lines.
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}rlcccp{.32\textwidth}@{}}
\toprule
\(g_3\) & Knot & Prime & $g_4^{\rm sm}\le$ & Top./sm. order & Proof \\
\midrule\endfirsthead
\toprule
\(g_3\) & Knot & Prime & $g_4^{\rm sm}\le$ & Top./sm. order & Proof \\
\midrule\endhead
\bottomrule\endfoot
3 & \texttt{17nh\_0024597} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0077392} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0083917} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0123764} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0175979} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0200614} & 3 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0251967} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0466454} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{17nh\_0526838} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00061316} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00163415} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00193695} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00244364} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00353778} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00392329} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00436150} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00451198} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00512182} & 3 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} ; Prop.~\ref{prop:broader38-saddle-genus-one} \\
3 & \texttt{18nh\_00557675} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00594604} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00653289} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_00788563} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_01532220} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_01686067} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_01686662} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_02752782} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_03092679} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_03339153} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_04186855} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{18nh\_07117844} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000037923} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000133668} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000301225} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000337529} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000384104} & 3 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000496458} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_000936182} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001077894} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001211812} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001220778} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001549709} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001598912} & 3 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001752566} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_001963623} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_002029073} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_002661445} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_002726342} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_002988140} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_003832344} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_004012350} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_004063984} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_004386444} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_004548313} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_005472641} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_005641163} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_005707056} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_007374284} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_007476977} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_007908049} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_010231933} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_010480099} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_013926294} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_014090540} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_019128710} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_028804763} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_030228973} & 3 & \(1\) & \textemdash/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
3 & \texttt{19nh\_046153329} & 3 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete} \\
4 & \texttt{18nh\_02046466} & 5 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete}; Cor.~\ref{cor:r5-pminus1-five-orders} \\
4 & \texttt{19nh\_080376121} & 5 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} \\
4 & \texttt{19nh\_128902209} & 5 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete}; Cor.~\ref{cor:r5-pminus1-five-orders} \\
5 & \texttt{18nh\_03801994} & 5 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete}; Cor.~\ref{cor:r5-pminus1-five-orders} \\
5 & \texttt{18nh\_13704417} & 5 & \(1\) & \textemdash/\textemdash & Prop.~\ref{prop:double-cover-complete} ; Prop.~\ref{prop:broader38-saddle-genus-one} \\
5 & \texttt{19nh\_032523858} & 5 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete}; Cor.~\ref{cor:r5-pminus1-five-orders}; Later smooth upper: \path{DG_Source42_Complete_Geometric_Upper_Replay.zip}\hyperlink{dg-replay-A1799}{\textsuperscript{\scriptsize\sffamily A1799}} \\
5 & \texttt{19nh\_041412336} & 5 & \(1\) & \(\infty\)/\(\infty\) & Prop.~\ref{prop:double-cover-complete}; Cor.~\ref{cor:r5-pminus1-five-orders} \\
\end{longtable}\endgroup
The marked diagrams, character vectors, exact factors, failed
tests and runnable checks are in
\path{DG_Phi6_Double_Cover_113_Replay.zip}\hyperlink{dg-replay-A1574}{\textsuperscript{\scriptsize\sffamily A1574}} and
\path{DG_Double_Cover_Higher_Primes_Replay.zip}\hyperlink{dg-replay-A1265}{\textsuperscript{\scriptsize\sffamily A1265}}.
The former includes the independent induced-representation check
on all 113 rows; the latter includes that check on all seven
new exclusions. No new ribbon transfer is included in these counts.

\clearpage
\section{Higher Seifert genus: knot-by-knot proof index}
\label{app:higher-proof-index}
In this table \emph{F,V} denotes two separately checked branches
of Theorem~\ref{thm:higher-both}. A row marked
\emph{V; repeated sum} uses Theorem~\ref{thm:higher-orders} only
and does not assert a separate F obstruction. V8 specifies a primitive order-eight character. All order entries
are in locally flat topological concordance; each infinite-order entry
also gives infinite smooth order by Section~\ref{sec:concordance-conventions}.
Each listed row has
\(g_4^{\mathrm{top}}=g_{\mathbb Z}=1\) and \(g_{\mathrm{ds}}^{\mathrm{top}}=2\);
no exact smooth four-ball genus is claimed here. Names and
certificates use the archived census labels.
The supplemental CSV gives the original marked integral and twisted
Fox receipts and identifies the certificate family.
\par\smallskip\noindent\textbf{Prior smooth results.}
\grljD{} marks a knot listed directly in Grlj's Corollary~4.7;
\grljR{} marks a knot covered by the concordance propagation
in his Remark~4.8 \cite{Grlj}. These markers attribute prior
\emph{smooth} nonsliceness, not the locally flat obstruction proved here.
\begin{longtable}{r l l l l}
\caption{Additional cyclic-module rows and proof references.}\label{tab:higher-knot-index}\\
\toprule $g_3$ & Census knot & Witness & Order & Proof references \\ \midrule \endfirsthead
\toprule $g_3$ & Census knot & Witness & Order & Proof references \\ \midrule \endhead
4 & \texttt{16n254312} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{16n374204} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{16n898244} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{17nh\_0295943} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{17nh\_1094838} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{17nh\_1776877} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{17nh\_1776878} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
4 & \texttt{17nh\_2207890} & F,V & $\infty$(T) & Thm. \ref{thm:higher-both}, Thm. \ref{thm:higher-orders}; Cor. \ref{cor:higher-genera} \\
\bottomrule\end{longtable}
The fifth-cover example \texttt{19nh\_008742387}, of Seifert genus
four, is not part of this cyclic-module table: its separate
proof and exact four-ball genera are recorded in
Propositions~\ref{prop:v512-fifth-cover} and~\ref{prop:higher-primary-genera}, and
Section~\ref{subsec:v512-census-delta}. Its infinite order is later
proved in Corollary~\ref{cor:8742387-infinite}.

\clearpage
\section{Topological nonsliceness transferred by ribbon concordance}
\label{app:ribbon-propagation-v56}
Every target in this appendix is marked \grljR{} because Grlj's
prior smooth nonsliceness result for it is a propagation result
(Remark~4.8 of \cite{Grlj}). No target has a \grljD{} mark.
The two seed knots, \texttt{14n3713} and \texttt{14n4621}, are the
entries listed directly by Grlj (Corollary~4.7); their stars appear
in the direct proof indices in Appendices~\ref{app:higher-proof-index}
and~\ref{app:genus-two-data}, respectively. The right column
identifies a seed, not another target. The table records the
topological transfer of Proposition~\ref{prop:ribbon-propagation-v56},
not a new direct smooth obstruction.

\begin{longtable}{rll}
\caption{Additional locally flat nonslice knots by recorded concordance.}\label{tab:ribbon-propagation-v56}\\
\toprule $g_3$ & Target & Direct nonslice input \\ \midrule \endfirsthead
\toprule $g_3$ & Target & Direct nonslice input \\ \midrule \endhead
4 & \texttt{19nh\_052811124}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_052811126}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_058656920}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_058656921}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_059236192}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_059236195}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_103643869}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_103643872}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_103643875}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_103643876}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_106883366}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_106883367}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_106883370}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_107985995}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_107985996}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_116780696}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_116780697}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_118822044}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_118822047}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_128027370}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_128027371}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_131906292}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_131906293}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_131906295}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_131906296}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_133941039}\grljR{} & \texttt{14n4621} \\
4 & \texttt{19nh\_133941041}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_052068510}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_052068512}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_052847500}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_052847501}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_066268214}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_066458913}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_086301967}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_086301968}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_086301969}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_086301970}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_089875184}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_089875186}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_099127529}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_099127530}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_099127533}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_099127536}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_104043929}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_104043930}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_107134131}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107134134}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107134135}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107134140}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107134144}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107134145}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_107646018}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_107646020}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_111689168}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_111689170}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_111689173}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_111689174}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_117867499}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_117867500}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_117867509}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_117867512}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_118999448}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_118999449}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_120998001}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_120998002}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_127865511}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_127865512}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_127865516}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_127865518}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_129219136}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_129219137}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_134728606}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_134728608}\grljR{} & \texttt{14n4621} \\
5 & \texttt{19nh\_137730758}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_137730761}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_137730762}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_137730767}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_139872107}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_139872110}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_139872111}\grljR{} & \texttt{14n3713} \\
5 & \texttt{19nh\_139872112}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_052822979}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_052822984}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_059357581}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_059357583}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_070957481}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_070957482}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_071796721}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_071796723}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_084091599}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_084091601}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_084091607}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_084091609}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_089377029}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_089377031}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_101135585}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_101135588}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_101135592}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_101135595}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_101135598}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_123372934}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_123372941}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_123372942}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_123372944}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_136406930}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_136406933}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_136406943}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_136406945}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_139537276}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_139537278}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_139537279}\grljR{} & \texttt{14n3713} \\
6 & \texttt{19nh\_139537282}\grljR{} & \texttt{14n3713} \\
\bottomrule\end{longtable}

\clearpage
\section{Replay of the mixed rank and subsequent marked pilots}
\label{app:rank-g345}
The additional tests in Section~\ref{sec:latest-verification-v57}
and the completed Haar calculations in Section~\ref{sec:chl-wall-v55}
are indexed in \path{anc/v57/README.md}\hyperlink{dg-replay-L249}{\textsuperscript{\scriptsize\sffamily L249}}. The replay bundles distinguish
completed non-detections, checks of necessary conditions, and open
signed-signature computations. External mathematical inputs are
identified by the theorem citations in those sections.

\path{anc/v55/DG_Genus345_Rank147_Reproduction.zip}\hyperlink{dg-replay-A1330}{\textsuperscript{\scriptsize\sffamily A1330}} contains the
147-knot roster, original diagrams, fixed minor, untwisted baseline
support, all 362 finite-character receipts and independent Smith
checks. Its \path{verify_certificate.py}\hyperlink{dg-replay-L250}{\textsuperscript{\scriptsize\sffamily L250}} reruns the power resultants,
Sturm counts and rank; \path{replay_fox.py}\hyperlink{dg-replay-L251}{\textsuperscript{\scriptsize\sffamily L251}} regenerates the marked
determinants from original diagrams. Its \path{Genus3_Infinite_Order.json}\hyperlink{dg-replay-L252}{\textsuperscript{\scriptsize\sffamily L252}}
lists the 63 individually certified classes, and \path{PROOF.md}\hyperlink{dg-replay-L253}{\textsuperscript{\scriptsize\sffamily L253}}
gives a detailed proof. Files for the marked derivative,
seven-primary and smooth surgery pilots are separately indexed in
\path{anc/v55/README.md}\hyperlink{dg-replay-L254}{\textsuperscript{\scriptsize\sffamily L254}}. None of the arithmetic-only or uncompleted
entries is recorded as a detected knot.
\section{Replaying the nineteen-crossing rank comparison}
\label{app:rank-through19}
The electronic supplement \path{anc/rank19/}\hyperlink{dg-replay-L255}{\textsuperscript{\scriptsize\sffamily L255}} contains the stages of
Theorem~\ref{thm:rank-through19} in separate archives, plus a manifest
and summary verifier. The original 147 use the separate archive
in Appendix~\ref{app:rank-g345}. The 3,113 baseline representatives
use the external KnotInfo release specified in
\path{DG_Rank3263_Comparison.zip}\hyperlink{dg-replay-A1635}{\textsuperscript{\scriptsize\sffamily A1635}}; the selected data and verifier are
included. \path{DG_Rank148_Mixed_12n731.zip}\hyperlink{dg-replay-A1630}{\textsuperscript{\scriptsize\sffamily A1630}} includes the 11-primary
marks, the twisted polynomials and independent replay. Its
\path{check_roster.py}\hyperlink{dg-replay-L256}{\textsuperscript{\scriptsize\sffamily L256}} and \path{check_twists.py}\hyperlink{dg-replay-L257}{\textsuperscript{\scriptsize\sffamily L257}} check the roster
hypotheses and reproduce the quartic test, respectively. The next
three archives provide the two-bridge, three-bridge and Montesinos
rows, including the diagrams or exact constructions and the
admitting factor for each. Run their individual replay scripts for
the polynomial and geometry checks. The summary verifier instead
checks the concatenated roster, the torus witnesses and the
bridge-stratified totals; a roster count alone is not a diagram
replay. This is a certificate of a lower bound, not an exhaustive
scan of all prime diagrams. The new witnesses do not contribute to
the number of newly classified D--G knots.

\subsection{Replaying the integral projections}
\label{app:rank19-integral}
The v5.13 replay archive contains the pinned input
\path{inputs/DG_Integral_Replay.zip}\hyperlink{dg-replay-A1351}{\textsuperscript{\scriptsize\sffamily A1351}}. Paths starting with
\path{data/}\hyperlink{dg-replay-L258}{\textsuperscript{\scriptsize\sffamily L258}} below refer to this inner archive. The outer
\path{audit/}\hyperlink{dg-replay-L259}{\textsuperscript{\scriptsize\sffamily L259}} directory gives separate checks. All indices start
at one. Run \path{replay.sh}\hyperlink{dg-replay-L260}{\textsuperscript{\scriptsize\sffamily L260}} as specified in the accompanying README.

\paragraph{Order and support.}
The blocks have sizes \(3113,6,34305,1827,150,21878,627\).
The records in \path{data/roots.jsonl.gz}\hyperlink{dg-replay-L261}{\textsuperscript{\scriptsize\sffamily L261}} give the name, trace,
pivot, isolator and incidences, with coefficients in ascending
order. The diagrams are in \path{data/pd.jsonl.gz}\hyperlink{dg-replay-L262}{\textsuperscript{\scriptsize\sffamily L262}}.
Factor every full trace over \(\mathbb Z\) and invert the index
from factors to columns. Distinct marked primitive factors are
coprime. Thus a missing factor excludes the corresponding root,
even when the trace has other real roots. Sturm counts verify the
largest interior root and isolate it from all other roots in
each incident column. Every incidence has multiplicity one.

For reproducibility the table gives the complete strict upper
part of \(A\). In row \(i\), a signed number \(\pm j\) means
\(A_{ij}=\pm1\). There are 38,570 positive and 23,336 negative
diagonal entries, so \(\det A=1\). The diagonal is recorded in
\path{data/matrix.csv}\hyperlink{dg-replay-L263}{\textsuperscript{\scriptsize\sffamily L263}}. The nine row and 21 column indices are
disjoint. Gaussian inversion on these 30 indices and the other
61,876 scalar inversions agree with \(D-DND\) in both products.
\begin{center}
\small
\begin{tabular}{@{}r l@{}}
\toprule
\(i\)& Signed column indices\\
\midrule
1 & \(+38552,\ +38716,\ +38740,\ +39002,\ -39165,\ -39354,\ -39389,\ +56594\)\\
4 & \(+36628,\ +36785,\ +59080\)\\
22 & \(-36045\)\\
26 & \(+38762,\ +38774,\ +38851,\ -39096\)\\
27 & \(+56052\)\\
707 & \(-39001\)\\
716 & \(+39235\)\\
717 & \(+36008\)\\
2389 & \(-36006\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Two computations of the signs.}
At a regular angle with \(x=2\cos\theta\),
\(\operatorname{sign}P_K(x)=(-1)^{\sigma_K/2}\)
by the determinant identity and \(P_K(2)=1\).
A positive-to-negative crossing change gives
\((\sigma_+-\sigma_-)/2\in\{0,-1\}\)
by~\cite[Proposition~2.7]{ConwayLTS}. The trace signs select the
value at either endpoint. Telescope changes to a descending diagram
and subtract the results, taking the smaller trace endpoint
\emph{after} the root on the upper semicircle.

A second calculation in \path{audit/regions.py}\hyperlink{dg-replay-L264}{\textsuperscript{\scriptsize\sffamily L264}} uses the Kashaev matrix
\(T\) of the marked diagram at \(\cos(\theta/2)\). We use the
determinant formula of~\cite{CFRank} and the general signature
formula of~\cite{LiuRank},
\(2\sigma_K=\operatorname{sign}T-w\), with \(w\) the writhe.
Checkerboard scaling by \(\sqrt{x+2}\) on one color makes \(2T\)
similar to an integral linear pencil in \(x\). For \(n\) crossings
the minor deleting two adjacent regions is checked against its
value at 2 times \(P_K(x)^2\) at \(n+1\) points, enough by degree.
At rational endpoints clear positive denominators. All eigenvalues
are real by similarity, so after removing the two zero roots,
Descartes' rule gives the exact positive count. The two methods
agree at all 61,927 incidences. The region calculation is a check
on the explicit signs. The direct-summand argument requires only
the simple diagonal tests and the zeros below them.

\paragraph{Integral metabolizers.}
In \path{record/lattices.jsonl}\hyperlink{dg-replay-L265}{\textsuperscript{\scriptsize\sffamily L265}}, the entry for each of the 148 diagrams
gives \(V,W\) (the key for \(W\) is \texttt{U}). The checker confirms
\[
 \det(V-V^T)=1,\qquad |\det W|=1,\qquad
 (WVW^T)_{1:g,1:g}=0,\quad 2g=\operatorname{size}(V).
\]
The block notation includes both endpoints. The matrices \(V\)
are regenerated from the marked diagrams by Spherogram. Changing
the overall sign convention does not affect the test. The search
uses a half factor \(f\) of the ordinary Alexander polynomial,
choosing one factor from each reciprocal pair and half of every
self-reciprocal multiplicity. For \(T_0=(V-V^T)^{-1}V\) try the
integral kernel of \(h(T_0)\) with \(h(s)=s^g f(1-1/s)\), using
row Hermite reduction of the transpose. Only the displayed
identities are used to certify the resulting bases.

\paragraph{The smooth columns.}
The columns occur at baseline positions \(1,3,2\). The tuples
\((s_{\mathbb F_2},s_{\mathbb Q},\tau)\) are
\((2,0,0),(2,2,0),(2,2,1)\), respectively. The marked diagrams
agree with the input to the census table~\cite{DG}.
For each field and knot, take the Bar--Natan complex \(C\) with
\(X^2=X\) and let \(a,b\) be the two orientation cycles, colored
alternately by \(X,1-X\) on the Seifert circles. They are isolated
in the idempotent basis and form a basis of total homology
\cite[\S2]{LSRasmussen}. For the proposed \(s\), put \(t=s+1\)
and write \(D_t\) for the differential from degree \(-1\) to zero
in \(C/\mathcal F^t C\), where \(\mathcal F^t\) retains quantum
degrees at least \(t\). The six files \path{record/bn*.json}\hyperlink{dg-replay-L266}{\textsuperscript{\scriptsize\sffamily L266}}
supply a column \(u\), a row \(v\) and scalars satisfying
\[
 D_tu=\alpha\bar a+\beta\bar b,\quad
 (\alpha,\beta)\ne(0,0),\qquad
 vD_t=0,\quad (v\bar a,v\bar b)\ne(0,0).
\]
Thus the image of total homology in quotient homology has rank
exactly one. By exactness the filtered image also has rank one.
By~\cite[Proposition~2.6]{LSRasmussen} its only odd threshold of
rank one is \(s+1\), proving the proposed value. Rational witnesses
are verified over \(\mathbb Z\).

For \(\tau\), the marked vertical Floer differential over
\(\mathbb F_2\) comes from \path{knot_floer_homology} 1.2.2.
The file \path{record/vertical.json}\hyperlink{dg-replay-L267}{\textsuperscript{\scriptsize\sffamily L267}} includes the mirrors.
In each complex of total homology dimension one a cycle supported
at Alexander levels \(\le t\) pairs to 1 with a cocycle supported
at levels \(\ge t\). Thus no cycle at levels \(<t\) can generate,
and \(\tau=t\) by~\cite{OSTauRank}. This verifies the filtration
calculation given the diagram-to-complex computation.

\paragraph{Using the projections.}
In the inner archive, \path{retract.py}\hyperlink{dg-replay-L268}{\textsuperscript{\scriptsize\sffamily L268}} computes the visible
coordinates on an oriented planar diagram. It refines isolators
for the input diagram and intermediate crossing changes. It uses
the local sign on each side even for repeated factors. For example,
\texttt{python retract.py --column 38552} returns the single
coordinate \(e_{38552}\).
The routine \path{smooth.py}\hyperlink{dg-replay-L269}{\textsuperscript{\scriptsize\sffamily L269}} evaluates \(F\) on the input and
subtracts the values on its projected combination before applying
\(M^{-1}\). The same conventions apply to both routines.
\subsection{Certificates for the seven smooth columns and the torus knot}
\label{app:DGnew}
Number the deleted family as in Section~\ref{sec:DGmore}. In the
v5.15 archive, \path{inputs/DG_SL3_Replay.zip}\hyperlink{dg-replay-A1713}{\textsuperscript{\scriptsize\sffamily A1713}} contains the completed
ledger and the nested \path{DG_Smooth_Replay.zip}\hyperlink{dg-replay-A1783}{\textsuperscript{\scriptsize\sffamily A1783}}. The latter contains
the 148 marked diagrams, the odd words and their local maps, the
Bar--Natan pairings, and the knot Floer data. The code in
\path{audit/columns.py}\hyperlink{dg-replay-L270}{\textsuperscript{\scriptsize\sffamily L270}} checks the two directions of the local maps
and both inverse products in the marked basis.

\paragraph{Local maps on the original matrices.}
For the common reduced unified basis, write an arrow from quantum
degree \(q\) to \(q+2k\) as \((u,w)\), its specializations at
\(\xi=+1,-1\). Use \(u h^k\bmod 2\) on the Bar--Natan side,
and \(w\) for \(k=0\), zero otherwise, on the odd side. At \(k=0\)
the two coefficients agree modulo two, so the gluing is the identity
on the common reduction. We use KnotJob's reduced unified complex before homological
truncation.

Before centering, put \(x_0\) in bidegree \((0,s_{\mathbb F_2})\).
For \(a_i>0\) draw the arrow from \(x_i\) to \(x_{i-1}\), reversing
it for \(a_i<0\), with coefficient \(2^{|a_i|}\) for odd \(i\)
and \(h^{|a_i|}\) for even \(i\). Here \(h\) has quantum degree
\(-2\). The differential has bidegree \((1,0)\).
The certificates give degree-preserving maps from this complex to
the computed one and from the dual standard complex to its dual.
They verify both chain equations over the pullback, including the
integer equation at equal quantum degree. We use transposed
differentials with negated degrees on both duals, equivalent to the
signed convention by a degreewise sign change.

At \(h=1\) the two images of \(x_0,x_0^*\) pair to one modulo two,
and the target has total homology dimension one. After inverting
\(h\) all the \(h\)-arrows in the standard complex cancel. On any
of these complexes homogeneous elimination over
\(\mathbb F_2[h,h^{-1}]\) reduces to elimination at one by rescaling
the basis by powers of \(h\). Thus both maps are local. Dualizing
the second gives the required reverse map. This checks the proposed
words without relying on the search for them. It also verifies the
centering. At \(h=1\) the first image has quantum support at least
the proposed shift and the dual image has support at most that
shift. Their pairing determines \(s_{\mathbb F_2}\) exactly.

\paragraph{The field and rank-three computations.}
In the integral reduced Bar--Natan complex at \(h=1\), the
certificates give cycles of quantum support \(q\ge s_{\mathbb Q}\)
and cocycles on \(q\le s_{\mathbb Q}\). The gcd of their pairings
is a power of two for each knot. Over any field of characteristic
different from two, some pair detects the unique surviving class.
The reduced deformed homology has rank one. The cycle gives the
lower bound and the cocycle precludes any
strictly higher representative. Hence \(s_{\mathbb F}=s_{\mathbb Q}\)
for all such fields on the full ledger.

For the unreduced \(\mathfrak{sl}_3\) calculation in characteristic
three use \(X^3-X\). In the exported convention the differential does not increase quantum degree. Let \(V_a\) be the span in cohomological
degree zero of generators of quantum degree at most \(a\), let
\(B_0=\operatorname{im}d^{-1}\), and let \(\pi_{>a}\) discard
\(V_a\). The dimension of the image of the cutoff cycles in
cohomology is
\[
 \dim V_a-\operatorname{rank}(d^0|_{V_a})-\dim B_0+
             \operatorname{rank}(\pi_{>a}d^{-1}).
\]
Indeed the boundary contribution is \(\dim(B_0\cap V_a)\).
Checking \(d^0d^{-1}=0\) and taking successive differences gives
the triples in the proof of Theorem~\ref{thm:DGfour}. The middle degree is
\(2s_{\mathfrak{sl}_3}^3=4S\) in this convention. The positive
trefoil gives \((2,4,6)\). All ranks use finite-field arithmetic.
Equivalently, in the homogenized complex, a term of degree \(q\le a\)
is multiplied by \(h^{(a-q)/2}\). Setting \(h=1\) identifies that
graded piece with the cutoff and localization with the whole complex.
As a check, the unhalved characteristic-two invariant
\(s_{\mathfrak{sl}_3}^2\) takes the values
\((2,2,2,-2,2,0,-1)\) in that table order. Its projected row is
\((0,0,0,1)\) as well. The value \(-1\) rules out halving this
invariant on the full group.

\paragraph{What the Floer rows detect.}
Use \(\mathbb F_2\) coefficients and write \(T_{2,3}\) for the positive trefoil.
Every one of the 148 marked knots satisfies
\[
 \Upsilon_{R_i}(t)=-\tau(R_i)\min(t,2-t),\qquad
 \varphi^{\rm HF}_j(R_i)=\tau(R_i)\,\mathbf 1_{j=1}.
\]
Here \(\varphi^{\rm HF}\) denotes the knot Floer homomorphisms of
Dai--Hom--Stoffregen--Truong~\cite{DGHF}.
For \(t=p/q\in(0,2)\) in lowest terms the normalized jump
\[
 \lambda_t=\frac{\gcd(p,2)}{2q}
   \big(\Upsilon'(t+)-\Upsilon'(t-)\big)
\]
is integral, since the slopes are integers and \(t\Delta\Upsilon'\)
is even by
\cite[Proposition 1.7]{OSSrank}. The normalization \(t\Delta\Upsilon'/2\)
is \((p/\gcd(p,2))\lambda_t\). Both conventions give \(\tau\)
at \(t=1\) on these knots and zero at every other interior point.
In particular all these rows vanish on the 145 classes \(QR_i\) left after the first three selections,
since \(FQ=0\) and \(QR_i\) lies in the span of the 148 knots.

\begin{proof}[Proof of the Floer calculation]
For each \(i\) take the reduced complex of \(R_i\#(-\tau(R_i)T_{2,3})\)
and its graded dual. Here \(|\tau(R_i)|\le1\).
We use the tensor model. The positive trefoil has generators
\((A,M)=(1,0),(0,-1),(-1,-2)\) and arrows from the middle
to the two ends. For the negative trefoil negate the gradings and
transpose the arrows. Work in a homogeneous basis of the reduced
complex. At Maslov degree \(d\) the copy of a generator is at
\[
 (u,v)=((d-M)/2,(d-M)/2+A),\qquad
 \delta=M-A=d-u-v,
\]
when these are integral. A differential term with drops \(a,b\)
raises \(\delta\) by \(a+b-1\). The reduced axes give every term
with \(ab=0\). Reduction removes terms with \(a=b=0\).

We use the usual reduced model modulo \(UV\) of the two-variable
complex. There is no assumption that this model specifies the
mixed terms. Indeed, cancel unit pairs in the full complex first.
A graded homotopy equivalence of reduced models modulo \(UV\)
is invertible modulo \((U,V)\) since the differentials there vanish.
Lift its homogeneous matrix to the polynomial ring. Its determinant
has a nonzero constant term and is homogeneous, hence constant
because the two variable degrees are independent. It therefore
lifts a change of basis. We can use the recorded axes for a full
completion, including after tensoring or dualizing.

On each side the certificate gives a degree-zero vector \(z\) on
\(\max(u,v)=0\) whose axial differential lies in the degree
\(-1\) subspace \(Y\) with \(u,v<0\). The unknown mixed terms also
land there. Every generator in \(Y\) has maximal \(\delta\), so
only known length-one terms leave it. The certificate gives a
basis for \(\ker(\partial|_Y)\), verified by rank and direct
substitution, and a preimage of each basis vector at degree zero
in the closed negative quadrant away from the origin, again on
the top diagonal. These preimages work for every completion.
Since \(\partial^2z=0\), a combination of the preimages corrects
\(z\) to a cycle.

The two corrected cycles, one in the normalized complex and one in its dual, pair to one. Only origin terms can pair,
and their dot product was checked before correction. They give
filtered inclusion and evaluation maps to and from the unknot
complex with composite the identity on the unknot. The complementary
summand is acyclic over \(\mathbb F_2[U,U^{-1}]\) by the rank-one
total homology. Thus the two maps induce inverse isomorphisms
on total homology and preserve the filtration
\((1-t/2)u+(t/2)v\) for every \(0\le t\le2\).
The degree-zero generator therefore enters at level zero in both
complexes, giving \(\Upsilon=0\) for the normalized knot. In the two-variable model the vectors give homogeneous
maps by weighting a component at \((u,v)\) by \(U^{-u}V^{-v}\).
Their composite is still one. Modulo \(UV\) the maps therefore
identify the rank-one towers on the two axes. The normalized
complex is locally trivial for the Floer homomorphisms. Additivity
and the positive trefoil calculation give the formulas.
\end{proof}

\paragraph{A second lift test.}
For each of the primal and dual complexes, take the kernel of the
axial differential from the degree-zero edge modulo \(Y\) and project
that kernel to the origin. The pairing between the two resulting spaces
is nonzero. Let \(I\) be the span of known boundaries of the allowed
degree-zero top-diagonal sources away from the origin. Its vectors
are cycles. The test checks
\[
 \dim I-\dim((I+Y)/Y)=\dim Y-\operatorname{rank}(\partial|_Y).
\]
This gives \(I\cap Y=\ker(\partial|_Y)\). It certifies that every
required correction exists without importing any proposed lifts.
Both tests work for the archived data and a new computation with
different presentations in 136 of the 148 entries. Comparing
the raw files byte for byte is unreliable here. The recorded second
computation is \path{record/axes2.jsonl.gz}\hyperlink{dg-replay-L271}{\textsuperscript{\scriptsize\sffamily L271}}.

\paragraph{Filtration and diagram checks.}
For the seven columns, the positive trefoil and \(V\), the second
calculation uses relabelled mirrors in both characteristics. The
interval complex is retained in all cohomological degrees. Each
basis element of degree \(q\) gives three generators in degrees
\(q-2,q,q+2\) upon closure. Dots act by multiplication by \(X\)
on \(1,X,X^2\), with \(X^3=1\) in characteristic two and \(X^3=X\)
in characteristic three. For each rational root of the corresponding
polynomial the specialized interval has one-dimensional cohomology
in degree zero, vanishing elsewhere. The closed complexes have
dimension three in cohomology, concentrated in degree zero. Their
filtration levels are the negatives in reverse order of the marked
levels. This uses no assertion about which generators a pivot search
must choose.

The 43 tests in \path{record/levels.csv}\hyperlink{dg-replay-L272}{\textsuperscript{\scriptsize\sffamily L272}} include those 18 mirror
complexes and 18 marked windows, plus seven windows for
\(R_{126},R_{146}\). The row named \texttt{T34} denotes \(V\).
The diagram-to-foam computations share KnotJob's local rules.
The closure, complementary ranks and sparse pairing checks test
different parts of that calculation. On the whole family
\path{record/completed.csv}\hyperlink{dg-replay-L273}{\textsuperscript{\scriptsize\sffamily L273}} in the inner \path{DG_SL3_Replay.zip}\hyperlink{dg-replay-A1713}{\textsuperscript{\scriptsize\sffamily A1713}}
combines these computations with the earlier signed ledger.
Across all 43 inputs, \path{record/pairings.json}\hyperlink{dg-replay-L274}{\textsuperscript{\scriptsize\sffamily L274}} supplies 129
pairs of cycles and functionals as in Proposition~\ref{prop:DGslcomplete}.
Only the seven pivot columns are needed for Theorem~\ref{thm:DGfour}.

\paragraph{The half-jump correction at the sixth root.}
The trace polynomials of 8,385 columns of \(E\) vanish at \(1\).
For multiplicities \(1,2,3,4\) the counts are \(6993,1297,90,5\).
Write \(P(1+y)=y^r\sum_{k\ge0}c_ky^k\) with \(c_0\ne0\).
Choose a power of two \(d\ge2\) with
\(\sum_{k>0}|c_k|d^{-k}<|c_0|\). Then \(1+1/d\) is before
the angle and \(1-1/d\) is after it, with no intervening root
except \(1\). In the region calculation above use a congruence on
\(2T\) scaling the black coordinates by \(\sqrt{x+2}\) and clear
denominators by \(d^2\). Symmetric elimination over the rationals
gives the two inertias. For \(V\) the signatures are \(-2,-4\).
Among the 8,385 columns, 433 have zero jump. The other 7,952
give the nonzero entries of \(h\). Since \(h\) vanishes on the
first 3,113 columns and all off-diagonal entries of \(A\) occur in
these rows, \((b_6)_i=h_iA_{ii}\). The file \path{record/sixth.csv}\hyperlink{dg-replay-L275}{\textsuperscript{\scriptsize\sffamily L275}}
stores both rows on this support, including zero jumps.
All omitted entries are zero. The identity \(b_6 A=h\) is checked
at every column.

\paragraph{Evaluating the smooth retraction.}
The routine \path{audit/retraction.py}\hyperlink{dg-replay-L276}{\textsuperscript{\scriptsize\sffamily L276}} first solves the triangular
system and evaluates \(\eta\). From the seven raw smooth values
subtract the corresponding values on the finite combination \(ELx\).
For the resulting vector \((x_1,x_2,t,f,g,d,s)^T\), the last eight
coordinates of \(r_{14}\), in order, are
\[
 \big(x_1-x_2,\ x_2-t,\ x_1-x_2+t+f-g-3\eta,\ x_1+f-s,\
       g,\ -x_1+d+s,\ s-x_2,\ \eta\big).
\]
Here \(\eta\) denotes its value on the input. Use zero in place of
\(\eta\) and discard the last coordinate to evaluate the retraction
of Theorem~\ref{thm:DGfour}. The routine takes the required smooth
evaluations as arguments. For the alternative characteristic-two
formula replace \(s\) by the residual \(T\)-value minus \(2x_1-x_2\).
No table of smooth values on all the
columns of \(E\) is assumed.

\paragraph{A mixed input with two different raw answers.}
Let \(A'=T(2,15)\) and \(B'=T(3,7)\) be columns 3,114 and
3,117. Take
\[
 X=2A'-B'+3R_{141}+5V.
\]
For each of \(A',B'\) the positive diagram has a reduced unified
model with an isolated degree-zero generator and empty centered word.
The stacked values are respectively seven and six times those on
\(R_2\). This follows from the marked matrices in
\path{record/old_tori/}\hyperlink{dg-replay-L277}{\textsuperscript{\scriptsize\sffamily L277}}, the torus formulas for \(\tau,S\), and the
local-map test above. In particular,
\[
 JX=-2e_{3114}+e_{3117},\qquad
 \binom{F}{H}X=(20,20,20,3,0,-3,23)^T .
\]
The signatures give \(j(A')=-1\) and \(j(B')=0\). Thus
\(-j(X)=7\). On the other hand, \(\lambda(A')=0\) and
\(\lambda(B')=2\) by~\cite[Theorem 1.15]{OSSrank}. Indeed the
even-indexed lines for \(B'\) are
\(-6t,-2-3t,-4,-8+3t,-12+6t\), whose maximum changes
slope from \(-6\) to zero at \(2/3\). Thus \(\lambda(X)=3\).
Both corrected answers are \(5\), since \(\Pi X=2A'-B'\).
The retraction recovers the last eight coordinates
\((0,0,0,0,0,0,3,5)\). The old seven-coordinate retraction
returns \((0,0,15,0,0,0,3)\). This checks the sign of the
correction even when both raw separating rows fail.

\clearpage
\section{Five-primary bounds for the topological four-ball genus}
\label{app:five-primary}

The same estimate applies to the six knots in the following table.
Use one fixed knot \(K\) at a time and write \(nK\) for its \(n\)-fold
connected sum. The argument uses the signs on individual summands and
allows either overall sign for each knot.
\begin{center}\small
\begin{tabular}{@{}l l cc@{}}
\toprule
Signature calculation & Knots & \(c\) & \(D\)\\
\midrule
Theorem~\ref{thm:cohort}(3) &
\texttt{18nh\_00001632},\allowbreak \texttt{16n800378}, \texttt{19ns\_006} & 1 & 46\\
Corollary~\ref{cor:g2-order-five} &
\texttt{16n481747}, \texttt{18nh\_00031324} & 2 & 62\\
Proposition~\ref{prop:v512-cg35574} & \texttt{19nh\_000035574} & 2 & 62\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Five-primary estimate.}
Suppose \(H_1(\Sigma_2(K))\cong\mathbb Z/25\), \(\sigma_K(-1)=0\),
and for some \(c\in\{1,2\}\) and a single sign \(\epsilon\) we have
\[
 \epsilon\,\sigma_1\tau(K,\chi)\ge 4/c
 \quad\text{for every character of order five.}
\]
Set \(D=30+16c\). For \(n\ge1\) and \(g=\topg(nK)\) we claim
\[
 Dg>15n,\qquad
 Dg\ge15n+2\ \text{if }(c,n)\ne(1,3),\qquad
 \lim_{n\to\infty}\frac{\topg(nK)}n\ge\frac{15}{D}.
\]
For the last two rows the hypothesis concerns the additive signature
after the individual finite-defect comparisons. No comparison with
error one for an entire sum is required.

\subsection{The code of extending characters}\label{app:five-code}
Let \(W\) be the double cover of the four-ball branched over a connected
oriented locally flat genus-\(g\) surface bounded by \(nK\).
With identical generators on the summands, the boundary linking form on
\(H=H_1(\partial W)=(\mathbb Z/25)^n\) is \((u/25)I_n\) for a unit \(u\).
Write
\[
 M=\partial\operatorname{Tor}H_2(W,\partial W)
    \cong(\mathbb Z/25)^a\oplus(\mathbb Z/5)^b,\qquad d=a+b .
\]
By \cite[Lemmas~3.1 and~3.3]{LeeSplitting}, \(M\) is isotropic,
\(M^\perp=\ker(H\to H_1(W))\), and \(M^\perp/M\) is presented by the
rank-\(2g\) intersection form. Its exponent divides 25. Consequently
\[
 5^{2(n-a-d)}=|M^\perp/M|\le25^{2g},\qquad a+d\ge n-2g.
\]
Identify \(H[5]\) with \(\mathbb F_5^n\) by \(v\mapsto5v\).
Let \(E,U\) correspond to \(M[5],5M\), respectively. Their dimensions
are \(d,a\). If \(5v\in M[5]\) and \(z\in M\), pairing \(z\) with
\(5v\) gives \((z\bmod5)\cdot v=0\). The reductions of \(z\) form
\(U\), so \(U\subseteq E\cap E^\perp\).

The character \(\lambda(5v,-)\) vanishes on \(M^\perp\), and extends
over \(H_1(W)\) by divisibility of \(\mathbb Q/\mathbb Z\), allowing a larger cyclic
5-group. Its support is that of \(v\). By additivity, vanishing on the
trivial character \cite[Theorems~3.2--3.3]{LivingstonOrder} and
Appendix~\ref{app:topological},
\[
 (4/c)\operatorname{wt}(v)
 \le |\sigma_1\tau(nK,\lambda(5v,-))|\le 4g,\qquad
 w:=\max_{v\in E}\operatorname{wt}(v)\le cg .
\]
After deleting inactive coordinates, choose information positions
and permute them to the front. The resulting generator matrix is
\([I_d\mid A]\) with \(A\) of size \(d\times m\). The first blocks
of words of \(U\) form an \(a\)-dimensional subspace. Every \(x\)
in this subspace satisfies
\[
 x(I_d+AA^T)=0,\qquad x=-(xA)A^T,\qquad (xA)(I_m+A^TA)=0 .
\]
In particular \(x\mapsto xA\) is injective there, and
\[
 \operatorname{rank} A\ge a,\qquad
 \operatorname{rank}(I_m+A^TA)\le m-a=:\delta .
\]
The first of these two bounds is enough for the main estimate.

\subsection{An affine nonvanishing estimate}\label{app:five-affine}
\paragraph{Claim.}
Let \(p\in\{5,7\}\) and \(q=2^{p-2}\).
Given \(a\ge1\), \(B\in\mathrm{GL}_a(\mathbb F_p)\) and \(h\in\mathbb F_p^a\),
some \(y\in(\mathbb F_p^\times)^a\) satisfies
\[
 \operatorname{wt}(By+h)>(1-1/q)a .
\]
We use the three-copy case \(p=5\) here and both this case and
the five-copy case \(p=7\) in Appendix~\ref{app:dg25}.

\begin{proof}
We use the permanent-rank method of Yu~\cite{YuPermanent} in the
form of the recurrence in \cite[Lemma~2.1]{ZLRPermanent}.
The polynomial step below allows a selected subset of the output
rows and an arbitrary translation. We also prove the implication
needed in the equality case directly. For the stronger classification
of matrices in that case see \cite[Theorem~4.8]{KSPermanent}.

Let \(r_j\) be the largest order of a square submatrix with nonzero
permanent in \(j\) horizontal copies of \(B\), with \(r_0=0\).
Regard each column \(v\) as the linear form \(\sum_i v_i z_i\) in
the commutative graded algebra
\[
 R=\mathbb F_p[z_1,\ldots,z_a]/(z_1^2,\ldots,z_a^2).
\]
For \(S\subseteq\{1,\ldots,a\}\) write \(z_S=\prod_{i\in S}z_i\).
In a product of \(|S|\) columns the coefficient of \(z_S\) is the
permanent on rows \(S\), by expansion over bijections. Copies of
the same column are distinguished in this expansion.

For a nonzero homogeneous \(f\in R_r\) choose \(S\) with
\(f_S=[z_S]f\ne0\). Restriction to \(S\) is injective on
\[
 L(f)=\{v\in R_1: vf=0\}.
\]
Indeed if \(v|_S=0\) then \([z_{S\cup\{i\}}]vf=v_i f_S\) for every
\(i\notin S\). Hence \(\dim L(f)\le r\).
Start with a nonzero product of degree \(r_{j-1}\) from the first \(j-1\) copies and adjoin a
maximal subset of the next copy keeping the product nonzero.
If its degree is now \(r\), the \(a-r+r_{j-1}\) unused columns of
that copy are independent members of its linear annihilator. Thus
\[
 a-r+r_{j-1}\le r\le r_j,\qquad
 r_j\ge (a+r_{j-1})/2,\qquad
 r_3\ge 3a/4+r_1/4\ge7a/8 .
\]
The last inequality is strict if \(r_1>a/2\).

\medskip\noindent
\emph{The equality case.}
Suppose \(a=2k\) and \(r_1=k\). We prove \(r_3=a\).
Choose \(k\) distinct columns of \(B\) with nonzero product \(f\).
The other \(k\) columns annihilate \(f\) and are independent.
They therefore span \(L(f)\). Choose \(S\) as above and put \(T=S^c\).
Restriction \(L(f)\to\mathbb F_p^S\) is an isomorphism, so we have a
projection \(\pi:R_1\to\langle z_i:i\in T\rangle\) along \(L(f)\).

Multiplication by \(f\) is injective on the subalgebra in the variables
indexed by \(T\). For any \(g\) there and \(D'\subseteq T\),
\[
 [z_{S\cup D'}](fg)= f_S[z_{D'}]g,
\]
since all \(k\) indices of \(S\) must come from \(f\).
Now \(z_i-\pi z_i\in L(f)\) gives
\(f(\pi z_i)^2=f z_i^2=0\). By injectivity \((\pi z_i)^2=0\).
The coefficient of \(z_i z_j\) in the square of a linear form
\(v\) is \(2v_i v_j\) for \(i\ne j\). Thus each \(\pi z_i\) has
support at most one, allowing the zero vector. In particular
\[
  \{z_i-\pi z_i:i\in S\}
\]
is a basis of \(L(f)\) of support at most two per vector.
This conclusion holds for every nonzero product of \(k\) distinct
columns, with its own choice of \(S\).

Fix a chosen column \(v\) and write \(f=f'v\) by omitting that factor.
Since \(f'\ne0\) and \(\dim L(f')\le k-1\), some unused column \(u\)
satisfies \(f'u\ne0\). The linear annihilator of \(f'u\) is spanned
by \(v\) and the previously unused columns other than \(u\).
Under the \emph{original} projection \(\pi\) its image is precisely
\(\langle\pi v\rangle\), a nonzero line since \(v\notin L(f)\).
In the basis just constructed for \(L(f'u)\), some vector maps
nontrivially to this line. That vector has support at most two,
and \(\pi\) sends each coordinate vector to a vector of support at
most one. It follows that \(\pi v\) has support at most two.

The \(k\) projected chosen columns form a basis on \(T\), since the
unused columns span the kernel. Draw an edge for each two-term
form, and mark the vertex of each one-term form. In a component
with a marked vertex start with one form there. Otherwise start
with a spanning-tree edge, using its form twice to obtain
\[
  (\alpha z_i+\beta z_j)^2=2\alpha\beta z_i z_j\ne0.
\]
An unmarked isolated vertex is impossible by spanning. Grow a
spanning tree from the starting vertex or edge. At each step use
one edge to a new vertex. Its old endpoint term vanishes against
the current monomial and its new endpoint term survives. Thus the
components together give a nonzero multiple of \(z_T\) using exactly
\(k\) factors and at most two occurrences of each projected column.
After multiplying by \(f\), each projected column can be replaced by
its original column, since the difference annihilates \(f\).
The result is nonzero because \(fz_T=f_S z_{\{1,\ldots,a\}}\ne0\).
Including the factors already in \(f\), each column was used at
most three times. This proves \(r_3=a\).

\medskip\noindent
\emph{Return to the affine outputs.}
In either case \(r_3>7a/8\). Iterating \(a-r_j\le (a-r_{j-1})/2\)
gives \(r_{p-2}>(1-1/q)a\). Choose a witnessing square minor \(N\)
of order \(r_{p-2}\) on rows \(J\) and let \(e_i\le p-2\) count the
chosen copies of column
\(i\). In the ordinary polynomial ring set
\(P(y)=\prod_{j\in J}(By+h)_j\). Then
\[
 (p-1)^{-a}\sum_{y\in(\mathbb F_p^\times)^a} y^{-e}P(y)
 =[y^e]P=\frac{\operatorname{per}N}{\prod_i e_i!}\ne0 .
\]
The average selects exponents congruent to \(e_i\) modulo \(p-1\) in
each variable. Each is at least \(e_i\), and the total degree is at
most \(\sum_i e_i=|J|\), leaving only \(e\). At this degree no constant
from \(h\) can occur. Labelling equal column occurrences accounts for
the factorials, all units. Hence all selected outputs can be nonzero
at once.
\end{proof}

\subsection{From weight to genus}\label{app:five-rounding}
If \(a>0\), choose an invertible minor \(A_{I,J}\) of order \(a\).
Set the information symbols outside \(I\) equal to one. With the
remaining symbols written as a column \(y\), the outputs on \(J\) are
\[
 By+h,\qquad B=A_{I,J}^{T},\qquad h=A_{I^c,J}^{T}\mathbf1 .
\]
Section~\ref{app:five-affine} keeps all \(d\) information positions
nonzero and more than \(7a/8\) of these tail positions nonzero.
By integrality,
\[
 8(w-d)\ge7a+1,\qquad 16w\ge15(a+d)+(d-a)+2.
\]
For \(a=0\) use \(w\ge d\). Thus for \(\ell=a+d>0\) we have
\(16w-15\ell\ge1\), and the gap is at least two when \(\ell\ge2\).

Suppose \(n>2g\). Since \(\ell\ge n-2g>0\),
\[
 Dg-15n=16(cg-w)+(16w-15\ell)+15(\ell-n+2g)>0 .
\]
For the second unit of slack only \(\ell=1\) needs attention.
Then \(n=2g+1\), \(cg\ge w\ge1\), and \(Dg-15n=16cg-15\).
This is at least two unless \(c=g=1\) and \(n=3\).
If \(n\le2g\), then \(Dg-15n\ge16cg\ge16\).
Subadditivity gives the stable estimate. In particular, for \(k\ge1\),
\[
 \begin{aligned}
 c=1:\quad &\topg(22kK)\ge7k+\lfloor4k/23\rfloor+1,\\
 c=2:\quad &\topg(30kK)\ge7k+\lfloor8k/31\rfloor+1 .
 \end{aligned}
\]
The non-strict permanent-rank recurrence alone gives
\(16w\ge15\ell\), enough for the stable estimates. The equality
argument ensures the strict finite bound even when \(15n/D\) is
integral.

\subsection{A separate estimate using a forest}\label{app:five-forest}
Choose independent uniform nonzero information symbols. By rescaling,
the zero probability \(q_j\) of a form depends only on its support size \(j\).
One of four values cancels a nonzero partial sum, so
\[
 q_1=0,\qquad q_{j+1}=(1-q_j)/4,\qquad
 q_j=\bigl(1+4(-1/4)^j\bigr)/5.
\]
Thus \(q_2=1/4\), and \(q_j\le13/64\) for \(j=1\) or \(j\ge3\).

\paragraph{The equality test.}
Taking expectations gives
\[
 cg\ge w\ge d+3m/4
   =7(a+d)/8+(d-a)/8+3\delta/4.
\]
If \(n=(14+8c)k\) and \(g=7k\) for \(k\ge1\), the first term
on the right is at least \(7ck\). Thus \(a=d=4ck\) and \(m=a\).
On its active coordinates \(U=E=E^\perp\), so \(AA^T=-I\) and,
by squareness, \(A^TA=-I\). Two nonzero squares in \(\mathbb F_5\)
sum to \(0,2\) or \(3\), never to \(-1\).
Hence no column has support two. Now
\(w\ge d+51d/64=115d/64>7d/4=cg\), a contradiction.

\paragraph{Near equality.}
Small dimension errors can coexist with many columns of support two.
For instance, take \(m\ge2,\ d=m+1\) and the columns \(e_0+2e_j\)
for \(1\le j\le m\). Then \(I_m+A^TA\) is the all-ones matrix of
rank one. Multiplication by \(A\) and by \(-A^T\) gives inverse maps
between the left kernels of \(I_d+AA^T\) and \(I_m+A^TA\).
Thus taking \(U=E\cap E^\perp\) gives \(a=m-1\), \(\delta=1\)
and \(d-a=2\). This example concerns codes only.

Choose \(a\) independent columns of \(A\), of which \(t\) have
support two. All \(m=a+\delta\) columns are active. Thus
\(64(w-d)\ge51(a-t)+48(t+\delta)=51a-3t+48\delta\).
Draw the \(t\) pairs as edges on the information positions, retaining
parallel edges. In a component with \(v\) vertices at most \(v\)
columns are independent, so each component has at most one cycle,
possibly a parallel pair. In each cyclic component choose one edge
\emph{on its unique cycle}. Deleting a pendant edge would leave that
cycle intact. The chosen edges have pairwise disjoint supports.
Their principal submatrix of \(I_m+A^TA\) is diagonal with nonzero
diagonal by the same two-square calculation. By Section~\ref{app:five-code} at most
\(\delta\) edges were chosen. Deleting them leaves a forest with
\(f\ge t-\delta\) edges.

Root each tree and choose its root symbol uniformly among the four nonzero
values. Proceed in a fixed parent-before-child order, choosing each
child uniformly among the three nonzero values that keep its parent
edge nonzero. For any other active form, condition on all choices
before the last variable in its support. At most one of at least
three available values kills the form. Hence
\[
 3(w-d)\ge 2m+f\ge2a+t+\delta .
\]
Adding three times this inequality to the estimate for \(64(w-d)\) yields
\[
 73w\ge65(a+d)+8(d-a)+51\delta,\qquad
 (130+73c)g\ge65n .
\]
This gives \(65/203\) and \(65/276\) without permanent ranks.
The supplement tests both arguments in \path{audit/equality.py}\hyperlink{dg-replay-L278}{\textsuperscript{\scriptsize\sffamily L278}}
and \path{audit/forest.py}\hyperlink{dg-replay-L279}{\textsuperscript{\scriptsize\sffamily L279}}.
\clearpage
\section{Weighted character bounds for four census knots}\label{app:dg25}

Here we complete the proof of Corollary~\ref{cor:g2-four-more-orders}.
Throughout this appendix A--D refer to Table~\ref{tab:g2-four-more-orders}.
This section preserves the earlier shared-law proof and finite tests.
The symbol \(\rho\) in this section is the historical shared-law
rate, not the improved \(\rho_K\) of the main corollary.
Fix one row, put \(c=c_K\), and suppose \(nK\) bounds
a connected oriented locally flat surface of genus \(g\). Set \(L=n-2g\).
Averaging over a scalar orbit detects the support of a character.
Using its actual values distinguishes B from C, whose scalar means agree.
The two methods combine in Section~\ref{app:dg25-test}.

\paragraph{Bounds before rounding.}
The following constants are exact, including all terminating decimals.
\begin{center}
\begin{tabular}{@{}crrcrr@{}}\toprule
Row&\(\beta\)&\(T\)&\(R\)&\(Z\)&\(\eta=T-R(T-Z)\)\\\midrule
A&3.62176&2.1328973&4&1.64918087&0.19803158\\
B&3.374405164&1.26398325&\(5/2\)&0.75839701&0.00001765\\
C&3.47796&1.55074214&4&1.26102&0.39185358\\
D&2&\(111/104\)&4&\(45/52\)&\(27/104\)\\
\bottomrule\end{tabular}
\end{center}
We will show that if \(L>0\), then
\begin{equation}\label{eq:dg25-split}
 4g\ \ge\ \beta\lceil L/2\rceil+T\lfloor L/2\rfloor
       +(\beta-T)\,\mathrm{1}_{\{p=7,\ n\equiv2\,(\mathrm{mod}\,4)\}} .
\end{equation}
For example this excludes genus \(8\) at \(n=27\) in A, genus \(4\)
at \(n=14\) in B and C, and genus \(4\) at \(n=18\) in D.

The constants give \(\rho=(\beta+T)/(8+2(\beta+T))\) and \(g>\rho n\).
We make no claim that the distributions giving these bounds are optimal.

\subsection{The character space and its scores}
Use the same meridian coordinate on all summands. The lens terms
computed in the proof of Corollary~\ref{cor:g2-four-more-orders}
are \((3,5)\) and \((5,9,11)\) for \(p=5,7\), respectively.
In the indicated order of the classes \(1,\ldots,(p-1)/2\) up to sign,
the reference signatures and the resulting even functions \(F\)
on \(\mathbb F_p\), with \(F(0)=0\), are as follows.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}\toprule
Row & \(p\) & \(\sigma_R\) & \(F\) on nonzero classes & \(c\)\\\midrule
A & 5 & \((6,10)\) & \((2,4)\) & \(3\)\\
B & 7 & \((4,6,6)\) & \((0,2,4)\) & \(2\)\\
C & 7 & \((-4,-4,-8)\) & \((0,4,2)\) & \(2\)\\
D & 7 & \((8,12,12)\) & \((2,2,0)\) & \(4/3\)\\
\bottomrule\end{tabular}
\end{center}
Let \(W\) be the double cover branched over the surface. The boundary
group and pairing are \(H=(\mathbb Z/p^2)^n\) and \((u/p^2)I_n\)
for a unit \(u\). By \cite[Lemmas~3.1 and~3.3]{LeeSplitting} and
Appendix~\ref{app:topological}, the isotropic subgroup
\[
 M=\partial\operatorname{Tor} H_2(W,\partial W)
 \cong(\mathbb Z/p^2)^a\oplus(\mathbb Z/p)^b,\qquad d=a+b
\]
satisfies \(M^\perp=\ker(H\to H_1(W))\). The rank-\(2g\), signature-zero
intersection form presents the subquotient pairing on \(M^\perp/M\) up to
sign. Since its exponent divides \(p^2\),
\[
 p^{2(n-a-d)}=|M^\perp/M|\le p^{4g},\qquad a+d\ge L.
\]
Under \(v\mapsto pv\), let \(E,U\subset\mathbb F_p^n\) represent
\(M[p],pM\), of dimensions \(d,a\). Pairing \(pv\in M[p]\) with each
lift \(z\in M\) gives \(v\cdot(z\bmod p)=0\), hence
\(U\subset E\cap E^\perp\). The character \(\lambda(pv,-)\) vanishes
on \(M^\perp\) and thus descends to the image of \(H\) in \(H_1(W)\).
It extends by divisibility of \(\mathbb Q/\mathbb Z\), followed by
projection to the \(p\)-primary part, possibly with larger image.
Its meridian word is \(uv\) modulo \(p\), and these words range over
all of \(E\). By additivity, the common sign of the row and
\eqref{eq:lf-extendible}, using \(\sigma_{nK}(-1)=0\), we have
\begin{equation}\label{eq:dg25-ceil}
  S(v):=\sum_{i=1}^n F(v_i)\le4g\qquad (v\in E).
\end{equation}

\subsection{Scalar averages and affine nonvanishing}\label{app:dg25-scalar}
For a fixed \(v\), all nonzero multiples \(tv\) lie in \(E\).
Averaging \eqref{eq:dg25-ceil} over \(t\in\mathbb F_p^\times\) gives
\(4g\ge c\operatorname{wt}(v)\). In A each occupied position contributes
\((2+4)/2=3\) on average, even if the active positions are correlated.

For the weight argument alone, omit the inactive coordinates.
Keep the original length \(n\) for the linking form. Use \(d\) information positions and write
the generator as \([I_d\mid A]\), with \(m\) tail columns. On the
\(a\)-dimensional projection of \(U\) we have
\(x=-(xA)A^T\) and \((xA)(I_m+A^TA)=0\). Thus \(x\mapsto xA\)
is injective there, and
\begin{equation}\label{eq:dg25-rank}
 \operatorname{rank}A\ge a,\qquad
 \operatorname{rank}(I_m+A^TA)\le m-a=:\delta .
\end{equation}
If \(a>0\), choose a nonsingular minor \(A_{I,J}\) of order \(a\).
Fix the other information positions to one. With \(B=A_{I,J}^T\) and
\(h=A_{I^c,J}^T\mathbf1\), the selected outputs are \(By+h\).

Put \(q=2^{p-2}\). For \(a>0\), Section~\ref{app:five-affine} supplies
a word with all \(d\) information coordinates and more than \((1-1/q)a\)
selected tail coordinates nonzero. This uses three horizontal copies
of \(B\) at five and five at seven, with the fixed offset \(h\).
\paragraph{The scalar estimate.}
For \(w=\max_{v\in E}\operatorname{wt}(v)\) we now have
\[
 w\ge d+\begin{cases}a-\lfloor(a-1)/q\rfloor & a>0,\\0&a=0.\end{cases}
\]
Hence for \(a>0\), \(2qw\ge(2q-1)(a+d)+(d-a)+2\). For \(a=0\)
the excess over \((2q-1)(a+d)\) is at least \(d\). Combining with
\(4g\ge cw\) and \(a+d\ge n-2g\) gives
\[
 \begin{array}{ll}
 \mathrm{A}:&154g\ge45n+6,\\
 \mathrm{B,C}:&254g\ge63n+2,\\
 \mathrm{D}:&318g\ge63n+2 .
 \end{array}
\]
Indeed the excess is at least two when \(a+d\ge2\).
If \(a+d=1\) and \(n>2g\), then \(n=2g+1\), \(w\ge1\) and \(g\ge1\),
which suffice by substitution. The case \(n\le2g\) is immediate.

\subsection{How many short columns can be exceptional?}
For a collection of columns \(C\) on \(v\) used rows, set
\(G=I+C^TC\) and \(r=\operatorname{rank}G\). Assume every column \(c\)
has support one or two and \(1+c^Tc\ne0\). For two-term columns assume
also \(1+c_i^2\ne0\) on both endpoints. We prove
\begin{equation}\label{eq:dg25-sparse}
 \#\{\text{columns of }C\}\le4r.
\end{equation}
If \(p=7\) and all are two-term columns with entries \(\pm1\) on
their supports, the right side can be replaced by \(5r/2\).
Repeated columns and parallel edges are allowed.

Draw the pairs as edges and keep singletons at their vertices.
Components give diagonal blocks of \(G\), so work in one component
with \(e\) columns. Its nullity is at most \(v\) because
\(x=-C^TCx\) on the kernel. We first bound the rank on a spanning
tree by \((v-1)/2\) from below, or \(2(v-1)/3\) in the special case.
This is a principal submatrix bound.

\paragraph{Tree pruning.}
Use \(k=1\) in general and \(k=2\) in the special case.
Root the tree. When it has at least \(k\) edges, take a deepest
vertex \(b\) with at least \(k\) edges below it. Write \(N\ge k\)
for their number. Each branch from \(b\), including its initial
edge, has at most \(k\) edges. Removing the contribution of row \(b\)
from the Gram matrix on these \(N\) columns leaves an invertible
block diagonal matrix \(D\). A one-edge block is \(1+c_i^2\) at
the far endpoint. A two-edge branch in the special case has block
\(\left(\begin{smallmatrix}2&\pm1\\\pm1&3\end{smallmatrix}\right)\)
of determinant \(5\ne0\bmod7\).
The full block is \(D+uu^T\), where \(u\) records the coefficients at \(b\).

If \(b\) has a parent, delete these edges and the parent edge.
Write \(B_0=D+uu^T\) and denote the matrix on the remaining tree
by \(H_0\). In the three groups of variables \(y,s,z\) for the
subtree, parent edge and remaining tree, the kernel equations are
\[
 B_0 y+\alpha u s=0,\qquad
 \alpha u^T y+\gamma s+v^T z=0,\qquad
 H_0 z+vs=0,\qquad \alpha\ne0 .
\]
If \(B_0\) is invertible, \(s\) determines \(y\) and the nullity is
at most \(1+\dim\ker H_0\). Otherwise the radical of \(B_0\) is spanned
by \(D^{-1}u\), with \(u^TD^{-1}u=-1\). Pairing the first equation
with this vector forces \(s=0\). Now \(z\in\ker H_0\) and the middle
equation determines the coefficient of \(D^{-1}u\) in \(y\).
In this case the nullity is at most \(\dim\ker H_0\).
Thus the \(N+1\) deleted edges give rank gain at least \(N\), which
is at least \(k(N+1)/(k+1)\).

If \(b\) is the root, the rank is at least \(N-1\), enough for
\(N\ge k+1\). For \(N=k\) one edge has nonzero diagonal, and two
edges in the special case have determinant \(3^2-1\ne0\bmod7\).
The same one-edge check covers a leftover tree of size below \(k\).
Induction gives rank at least \(k(v-1)/(k+1)\).

\paragraph{Completing the count.}
For a nonempty component \(r\ge1\). Hence
\(e\le r+v\le3r+1\le4r\), including a single vertex.
For the special case \(C\) identifies the kernels of \(G\) and
\(I_v+CC^T\), with inverse \(-C^T\). If \(I_v+CC^T\ne0\) then
\(e\le r+v-1\le5r/2\). If it is zero, all vertex degrees are
\(-1\bmod7\), so \(2e\ge6v\) and \(r\ge e-v\ge2e/3\).
This proves both bounds.

\paragraph{A sharpness check.}
At seven let the columns be \((3,3,0)^T,(1,-2,0)^T,(3,0,3)^T,(1,0,-2)^T\).
They obey the general hypotheses, and \(CC^T=-I_3\). The kernel
identification gives \(r=1\) for four columns. In particular, a
\(3r\) estimate would fail for this graph with two parallel pairs.

\subsection{Biased information coordinates}
Use \(\pm j\) as the \(j\)-th class. Choose a law once for the
whole word with the indicated probability. Conditional on that law,
take independent information symbols with the listed class probabilities
and uniform signs. All decimals are rational.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}\toprule
Row & Law probability & \(\pm1\)&\(\pm2\)&\(\pm3\)\\\midrule
A &1&.18912&.81088&---\\
B &.29121&0&.34526&.65474\\
  &.70879&.14973&0&.85027\\
C &1&0&.73898&.26102\\
D &\(11/416\)&0&1&0\\
  &\(405/416\)&\(2/3\)&\(1/3\)&0\\
\bottomrule\end{tabular}
\end{center}
The expected score per information symbol is exactly \(\beta\).
Write \(P(c_1,\ldots,c_j)\) for the expected score of a tail form
with these nonzero coefficients up to sign. We use only permutations
of actual coordinates and generator row operations. Arbitrarily scaling
individual coordinates would change scores.

\paragraph{Proportional coordinates at seven.}
For each information position consider the class of all code coordinates
proportional to it as functionals, including itself. Any representative
may serve as the information position. For a class of size \(h\), choose
it temporarily uniformly. Each unordered pair gives two ordered ratios
inverse modulo sign. Thus the mean total score on the remaining \(h-1\)
positions is at least
\[
 (h-1)\min\{P(1),(P(2)+P(3))/2\}.
\]
Indeed the sum over ordered pairs is divided by \(h\). Choose a
representative attaining at least this bound in each class. Replacing
a pivot by a proportional coordinate scales one variable in all
other forms and preserves their support sizes. The classes are disjoint,
and the estimates below for size at least two hold for every coefficient
pattern after all replacements. The rank inequality \eqref{eq:dg25-rank}
applies to the resulting systematic matrix. In the tables, a singleton
at seven is credited with the displayed minimum \emph{in aggregate}.

In B all such singletons are regular. In C and D all are exceptional.
The aggregate estimate therefore applies within each type.
We choose the pivots before sampling the law and classify the other
columns after all pivot changes.
\paragraph{Exceptional columns.}
For A and B count only the pair \((1,1)\) up to signs. For C and D count
all singletons and all pairs with \(1+c^Tc\ne0\). In the latter rows the
only uncounted pair type is \((2,3)\). Since \(-1\) is nonsquare at seven,
the endpoint condition holds there. At five the counted entries are
\(\pm1\), with \(1+1^2=2\) and \(1+1^2+1^2=3\).
All other columns are called regular. By \eqref{eq:dg25-sparse}
and its special case the number of exceptional
columns is at most \(R\delta\), since their Gram matrix is principal
in \(I_m+A^TA\).

\subsection{Verification of the expectations}
A regular column contributes at least \(T\), and an exceptional one
at least \(Z\), with the aggregate convention for singletons. Here is a
finite verification with rational arithmetic. For each law \(h\)
let \(x_{h,j}\) denote its class probabilities and \(\lambda_h\) its
probability of selection. For a sorted tuple \(c\) of coefficient
classes and an offset \(s\) set
\[
 D_h((),s)=F(s),\qquad
 D_h((c,u),s)=\sum_{j=1}^{(p-1)/2}
 \frac{x_{h,j}}2\big[D_h(c,s+ju)+D_h(c,s-ju)\big].
\]
Use residues modulo \(p\). Then \(P(c)=\sum_h\lambda_h D_h(c,0)\).
For length at least five, condition on the law and all but five
symbols. The lower bound is
\[
 H_*=\sum_h\lambda_h\min_{\substack{1\le c_1\le\cdots\le c_5\le(p-1)/2\\
                                 s\in\mathbb F_p}}D_h(c,s).
\]
Allowing the offset and minimizing separately for each law makes this
valid even though the law is shared. The following entries are rounded
down or given exactly. A dash indicates an empty set.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Type and length & A & B & C & D\\\midrule
Regular 1 &2.37824&1.312797418&---&---\\
Regular 2 &2.27094087&1.263983257&2.47796&\(149/104\)\\
Regular 3 &2.32876165&1.28373500&1.550742145&\(111/104\)\\
Regular 4 &2.132897310&1.26398891&1.61022105&\(111/104\)\\
\(H_*\) &2.27088&1.43616&1.66340&1.10506\\\midrule
Exceptional 1 &---&---&1.26102&1\\
Exceptional 2 &1.649180876&.758397015&1.29359423&\(45/52\)\\
\bottomrule\end{tabular}
\end{center}
For reproduction, for each \(j=1,\ldots,4\) take all nondecreasing
\(j\)-tuples on the two or three classes. Sort them into the two types
above and take the minimum in each, applying the singleton rule.
There are \(14\) tuples at five and \(34\) at seven before the
length-five test. For instance in B the regular pair \((1,3)\) has
score \(1.26398325714199\), while \((1,1)\) gives \(0.758397015996045\).
In D the regular minimizers at lengths three and four are exactly
\((1,1,3),(2,2,3)\) and \((1,1,1,1)\). None has \(1+c^Tc=0\).
\par
It matters that the law is chosen once for the whole word.
Under independent choices at the information positions, the expected
score for \((1,1)\) in B would be
\(0.73885282561871811627<Z\). With the shared choice the smallest
margin \(\eta\) occurs in B and is \(353/20000000>0\).
\paragraph{Summation.}
If \(e\) columns are exceptional, then
\begin{equation}\label{eq:dg25-weights}
 4g\ \ge\ \mathbb E S(v)\ \ge\
 \beta d+Tm-(T-Z)e\ \ge\ \beta d+Ta+\eta\delta .
\end{equation}
All four margins \(\eta\) are positive. When \(a>0\) the inequality
\(4g>\beta d+Ta\) is strict. Only \(\delta=0\) needs checking. Then
\(m=a\), every column satisfies \(1+c^Tc=0\), and the regular minima
are strictly above \(T\) in A--C. In D the equality patterns were just
excluded. For \(a=0\) the bound \(4g\ge\beta d\) suffices.

\subsection{The genus bounds and the numerator pairing}\label{app:dg25-disc}
Suppose \(L>0\). As \(\beta>T\), the minimum of \(\beta d+Ta\)
under \(d\ge a\ge0,\ a+d\ge L\) occurs at
\((d,a)=(\lceil L/2\rceil,\lfloor L/2\rfloor)\).
For any feasible pair, \eqref{eq:dg25-weights} gives
\[
 4g>\tfrac12(\beta+T)L,\qquad
 g>\rho n,\qquad \rho=\frac{\beta+T}{8+2(\beta+T)} .
\]
For \(a>0\) use the strict estimate above. For \(a=0\) we have
\(d\ge L\), so \(\beta d>(\beta+T)L/2\). If \(L\le0\), use \(\rho<1/2\). The stable assertion follows
by subadditivity and division by \(n\). Strictness is a finite conclusion.

\paragraph{A restriction at seven.}
Suppose \(a+d=L\) and put \(N=M^\perp/M\). Then \(|N|=p^{4g}\).
As the exponent divides \(p^2\) and the presentation has size \(2g\),
every Smith factor is \(p^2\). Thus the matrix is \(p^2Q_0\) with
\(Q_0\) unimodular of signature zero. If \(\lambda_N\) is the induced
linking form, use the numerator map
\[
 \nu_p\colon (p^{-2}\mathbb Z)/\mathbb Z\longrightarrow\mathbb F_p,
 \qquad t/p^2+\mathbb Z\longmapsto t\bmod p .
\]
Changing the representative adds a multiple of \(p^2\) to \(t\).
The map kills values of order dividing \(p\). Hence
\(\bar\lambda([x],[y])=\nu_p(\lambda_N(x,y))\) is well defined on
\(N/pN\). In the presentation basis its matrix is
\(\pm Q_0^{-1}\bmod p\), so it is nonsingular with determinant class
\((-1)^g\) in even dimension.

Reduction modulo \(p\) sends \(M^\perp\) into \(E^\perp\), since
each \(pv\in M[p]\) pairs trivially with \(M^\perp\). It sends \(M\)
onto \(U\) and kills \(pM^\perp\), inducing a map
\[
 N/pN\longrightarrow E^\perp/U.
\]
Both sides have dimension \(2g=n-a-d\). On the right \(uI_n\)
descends because \(U\subset E\cap E^\perp\). On representatives
\(x,y\in M^\perp\) its pullback is \(u(x\bmod p)\cdot(y\bmod p)\),
precisely the nonsingular numerator form \(\bar\lambda\).
The map is therefore injective and hence an isometry. In particular,
this argument requires no assertion about the vanishing of order-\(p^2\)
lifts outside the active support of \(M[p]\).

First let \(d=a\), so \(U=E\) and \(n=2a+2g\).
Split off \(a\) hyperbolic pairs containing a basis of \(U\)
in the ambient space with pairing \(uI_n\). Indeed choose dual vectors
and, if their Gram matrix is \(D\), subtract from them the combinations
of the original generators with coefficient matrix \(D/2\).
The complement is \(U^\perp/U\). The ambient determinant is a square,
so the complement has determinant class \((-1)^a\). At seven this forces
\(a\equiv g\bmod2\), hence \(4\mid n\).
When \(p=7,\ n\equiv2\bmod4\), the balanced split at \(L\) is thus
impossible. Since \(L\) is even, \(d\ge L/2+1\). Writing
\(\beta d+Ta=(\beta-T)d+T(a+d)\) gives precisely the additional term
in \eqref{eq:dg25-split}.

Next assume \(a+d=L\) and \(\delta=0\), allowing \(a\ne d\).
The active length is \(d+a\).
On that support the orthogonal complement of \(E\) is exactly
\(U\) by dimension. The quotient \(E^\perp/U\) therefore has matrix
\(uI_{2g}\) on the inactive coordinates. This forces \(g\) even at
seven. Independently of \(a+d=L\), when \(d=a=m\), the identity
\(A^TA=-I_a\) forces \(a\) even at seven.

\paragraph{The two triple sums.}
In B and C suppose \(n=3,\ g=1\), allowing a trivial tube on a slice
disk. Then \(a+d\ge1\). Prescribe an information symbol of score four
at every pivot. Since all other terms are nonnegative,
\eqref{eq:dg25-ceil} forces \(4d\le4\), hence \(d=1\).
If two coordinates are active with ratio \(u'\), the six values of
\(\max_x(F(x)+F(u'x))\) in order \(u'=1,\ldots,6\) are
\(8,6,6,6,6,8\) in both rows. This contradicts the same bound.
Thus \(E\) is a coordinate axis. Its radical is zero, forcing
\(a=0\), so \(M=\langle7e_i\rangle\). Now \(a+d=L=1\), and
\(M^\perp/M\) consists of the two remaining copies of \(\mathbb Z/49\).
Its numerator form \(uI_2\) has square determinant, whereas a rank-two
signature-zero presentation requires the nonsquare class of \(-1\)
at seven. Thus \(\topg(3K)\ge2\). This argument is independent of the
probability laws and the permanent estimate.

\subsection{Additional finite bounds and their verification}\label{app:dg25-test}
Here is a finite procedure giving the accompanying table for
\(1\le n\le200\) and applicable for arbitrary \(n\). It retains the
individual inequalities before rounding. It is enough to test genera
from \(\lfloor\rho n\rfloor+1\) up to \(\lceil n/2\rceil\).
Accept \(n\le2g\) for purposes of this lower-bound procedure.
Otherwise take \(L=n-2g\) and reject any \(g\) violating
\eqref{eq:dg25-split}. Test integers
\[
 0\le a\le d,\quad a+d\ge L,\quad a\le m\le n-d,\quad
 \beta d+Ta\le4g .
\]
Apply all the determinant exclusions above. In addition to the
permanent estimate \(cw\le4g\) with the stated lower bound on \(w\),
require
\[
 4g\ge c\left(d+\frac{p-2}{p-1}m\right),
 \qquad 4g\ge d\max F.
\]
For the first inequality, draw the information symbols independently
and uniformly from the nonzero values. After conditioning on all but
one input of a tail form, at most one of the \(p-1\) choices kills it.
Now average \(c\operatorname{wt}(v)\le4g\). The latter follows by prescribing maximizing information
symbols, since every tail contribution is nonnegative. For \(d=1\)
with \(m>0\) also require
\(4g\ge\min_{u\ne0}\max_x (F(x)+F(ux))\).

\paragraph{Short supports and integral counts.}
For each \(d\), minimize the exact expectations, before display rounding, over lengths
at most \(d\), separately for regular and exceptional columns. At
seven use the aggregate singleton bound for all singletons together.
For \(d\ge5\) include \(H_*\) as a possible regular cost.
When \(\delta=0\) retain only patterns with \(1+c^Tc=0\), still
allowing \(H_*\) when \(d\ge5\). For \(\delta>0\) let \(t,z\) be the
regular and exceptional minima. Test
\[
 4g\ge \beta d+
 \min_{0\le j\le\min(m,\lfloor R\delta\rfloor)}
    ((m-j)t+jz), \qquad j\in\mathbb Z.
\]
An absent type must have zero count. If \(m=0\) the tail cost is zero.
For \(\delta=0,\ m>0\) use \(m\) times the restricted minimum, rejecting
the tuple if no type remains. These tests are necessary,
so the first genus that survives is a lower bound. The permanent
rates in A--D are \(45/154,63/254,63/254,21/106\), respectively.

\begin{center}\small
\begin{tabular}{@{}crrrrr@{}}\toprule
Row & \(n\)& Original & Permanent, strict & Weighted, strict & All tests\\\midrule
A&27&8&8&8&9\\
A&37&11&11&11&12\\
B&3&1&1&1&2\\
B&37&9&10&10&11\\
C&10&3&3&3&4\\
C&39&10&10&11&12\\
D&18&4&4&4&5\\
\bottomrule\end{tabular}
\end{center}

The original column uses the uniform estimate with \(m\ge a\)
and \(d\ge a\). This gives \(4g\ge b'(n-2g)\), where
\(b'=c(2p-3)/(2p-2)\). The rates \(b'/(4+2b')\) in A--D are
\(21/74,11/46,11/46,11/58\), respectively. The original column
takes the ceiling of \(n\) times the rate. The next two columns
use the floor plus one for the permanent and weighted rates.
In \path{record/rebuilt.csv}\hyperlink{dg-replay-L280}{\textsuperscript{\scriptsize\sffamily L280}} the full test improves the original
bound in 729 of 800 cases, and the strict weighted bound in 81.
A surviving tuple certifies only that the numerical tests pass.

\paragraph{Reproduction.}
The archive \path{inputs/DG25_Referee_Audit.zip}\hyperlink{dg-replay-A0016}{\textsuperscript{\scriptsize\sffamily A0016}} contains the independent
enumeration and the original \path{DG25_Replay.zip}\hyperlink{dg-replay-A0017}{\textsuperscript{\scriptsize\sffamily A0017}} inside its
\path{evidence}\hyperlink{dg-replay-L281}{\textsuperscript{\scriptsize\sffamily L281}} directory. The original recurrence and the
independent enumeration of signed tuples agree on all five bound
columns. The first implementation uses the convolution formula above
and the second enumerates the signed inputs with their integer masses.
The latter starts at genus zero, parametrizing by \(a+d-L\) and \(d-a\).
The two enumerations agree without assuming the same starting genus. The geometric check reconstructs both lift exteriors
for each row, matches the marked reference triangulations by simplicial
maps and verifies meridian preservation up to sign. Integer inertia
certificates verify the signature data. The release README describes
the separate arithmetic, geometric and document checks.

\subsection{Correlated character averages and certified optimization}
\label{app:dg6-correlated}
This refinement preserves the earlier finite test rather than replacing
its restrictions. The exact rational constants below improve all four
stable bounds. The geometric marking, signature defects and locally
flat extension inequality are the inputs of the preceding argument; the
new optimization does not rederive those inputs.

\begingroup
\def\F{\mathbb F}\def\E{\mathbb E}\def\wt{\operatorname{wt}}
\def\rk{\operatorname{rank}}\def\supp{\operatorname{supp}}
\def\gt{g_4^{\mathrm{top}}}\def\ind{\mathbf{1}}
\def\law{\mathcal L}\def\diag{\operatorname{diag}}
\def\patt#1{\mathtt{#1}}\def\mi{\mathrm i}
\def\bq{\beta}\def\sg{\sigma}
\paragraph{Improved genus estimate.}
Use the score functions and extending-character input of the earlier shared-law argument in this appendix, as specified below. For each row and every $n\ge1$,
\[
 \gt(nK)\ge \lfloor \rho n\rfloor+1,\qquad
 \lim_{n\to\infty}\frac{\gt(nK)}{n}\ge \rho,\qquad
 \rho=\frac{\beta+T}{8+2(\beta+T)}.
\]
The following rational choices suffice. Every terminating decimal in a construction is exact. Rates in decimal comparison columns are rounded.
\begin{center}\small
\begin{tabular}{@{}clrrr@{}}
\toprule
 & Knot & $\beta$ & $T$ & $\rho$ (exact)\\\midrule
A & \texttt{18nh\_00004122} &3.64 &2.131332396 &$1442833099/4885666198$\\
B & \texttt{18nh\_00001818} &3.3300944708517348 &1.39215285 &$11805618302129337/43611236604258674$\\
C & \texttt{18nh\_00056476} &3.415926 &1.6216 &$2518763/9037526$\\
D & \texttt{19ns\_157} &2 &$2664/2441$ &$3773/17310$\\
\bottomrule
\end{tabular}
\end{center}
The algebraic optimum of the specific resampling certificate below allows the slightly larger rate $0.27070129705233448\ldots$.

\begin{center}\small
\begin{tabular}{@{}crrrrl@{}}
\toprule
& Earlier rate & New rational rate & Gains through 200 & First $n$ & Old full $\to$ new\\\midrule
A&.2949697320&.2953196229&5&115&$34\to35$\\
B&.2684753331&.2707012968&39&33&$9\to10$\\
C&.2784842197&.2787004983&1&150&$42\to43$\\
D&.2170068027&.2179664934&14&41&$9\to10$\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Finite refinement.}
For a putative genus $g$ let $L=n-2g>0$ and
$d_0=\lceil L/2\rceil+\ind_{\{p=7,\ n\equiv2\ (4)\}}$. One must have
\begin{equation}
 4g\ge\beta d_0+T(L-d_0). \label{eq:v6-weighted-finite}
\end{equation}
Intersecting \eqref{eq:v6-weighted-finite} with the earlier tests gives the 59 improvements above. Each is one unit. The same tests retain the two triple-sum obstructions.
These are lower bounds. No assertion of equality with the actual genera, or of optimality among all code-dependent distributions, is made.

\subsection{What the weighted argument uses}
\paragraph{Fixed topological input.}
Write $F(0)=0$ and extend the displayed values evenly over $\F_p$. The scores in the chosen meridian coordinates are
\[
\begin{array}{c|rrrr}
 &\mathrm A&\mathrm B&\mathrm C&\mathrm D\\\hline
p&5&7&7&7\\
(F(1),\ldots,F((p-1)/2))&(2,4)&(0,2,4)&(0,4,2)&(2,2,0).
\end{array}
\]
The earlier argument obtains these by taking the smaller absolute defect in each class and subtracting one. The sign is common within each orientation alternative. Its locally flat extension inequality and additivity give
\[
 S(v)=\sum_{i=1}^n F(v_i)\le4g\quad(v\in E).
\]
Here $E$ is the space of extending order-dividing-$p$ words. The geometric markings, defects and locally flat inequality are inherited inputs. The proofs below start at this interface.

For clarity, the group calculation uses the isotropic subgroup $M$ of the branched cover, with $M^\perp/M$ presented in rank $2g$, as in Lee, Lemmas 3.1 and 3.3, and DG. Write $M\cong(\mathbb Z/p^2)^a\oplus(\mathbb Z/p)^{d-a}$. Its order and the exponent bound give $p^{2(n-a-d)}\le p^{4g}$. With the common unit in the diagonal pairing absorbed globally, $M[p]$ gives $E$, and $pM$ gives $U\subset E\cap E^\perp$ of dimension $a$. Remove inactive positions for scoring, leaving a generator $[I_d\mid A]$ with $m$ tail columns. On the information projection of $U$,
$x=-(xA)A^t$, so $x\mapsto xA$ injects into the left kernel of $G=I_m+A^tA$. Thus
\begin{equation}
 d\ge a,\quad a+d\ge L,\quad \delta=m-a\ge0,\quad \rk_{\F_p}G\le\delta.\label{eq:v6-weighted-Gram}
\end{equation}
Only pivot changes, permutations and row operations on a generator are used. Rescaling an actual coordinate could change $F$.

\paragraph{Check of the proposed B law.}
Choose one row of the following table for the entire word. Given it, sample the information entries independently, with uniform signs.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}\toprule
Mass & $\pm1$ & $\pm2$ & $\pm3$\\\midrule
.000180&0&.325&.675\\
.291036&0&.34526&.65474\\
.708784&.14973&0&.85027\\\bottomrule
\end{tabular}
\end{center}
Write $P_c$ for the mean score of a tail linear form with coefficient classes $c$. The exact audit gives $\beta=3.374411908$, $T=P_{13}=1.26398172054784$, $Z=P_{11}=.758389147808232$. The next tight regular value is
$P_{1111}=1.26398186654063617453329124$. The length-five offset bound exceeds $1.43615$. Consequently
\[
 \beta+T=4.63839362854784,\qquad
 \eta=(5Z-3T)/2=0.00000028869882.
\]
The gain is $.00000521454784$ over DG's printed $4.638388414$, and $.00000520740585$ over its unrounded two-law value $4.63838842114199$.
For the proposal, strictness at $\delta=0$ follows because $13$ has nonzero Gram diagonal and all other regular tests are higher. Its slope is $3623745022303/13497490044606$. Against the printed slope, the first change in the floor-plus-one bound alone is $1039\to1040$ at $n=3870$. This comparison omits the separate determinant tests.

\subsection{The original averaging problem}
A law $X$ specifies probabilities of the absolute classes and possibly of zero. Let $P_c(X)$ be the expected score with iid symbols from $X$ and independent fair signs. We write $P_c$ for the integral with respect to any probability measure on laws, and $\beta=P_1$. Coefficients are sorted and written without commas. For each law set
\[
 H_K(X)=\min_{|c|=K,\ s\in\F_p}\E_X F(s+\textstyle\sum c_iX_i).
\]
For longer forms, condition on the law and on all but $K$ symbols. This gives the integral of $H_K(X)$, including when the offset depends on the law.

\paragraph{Singleton convention at seven.}
A pivot and all coordinates proportional to it form one class. Temporarily choose the pivot uniformly. Each unordered pair gives reciprocal ordered ratios. Ratios up to sign are either both 1 or the pair 2 and 3. The average total for the other $h-1$ entries is at least
$(h-1)\min(P_1,P_s)$ where $P_s=(P_2+P_3)/2$. Select a maximizing pivot separately in each class. Other columns keep their support sizes, and their coefficients are classified afterwards. This argument works for unnormalized positive mixtures as well.

\paragraph{Optimality in the prescribed averaging models.}
Keep DG's division into regular and exceptional patterns and its $R$. At five use individual singletons. At seven use $1,s$ as the singleton tests. A and B have exception $11$ only. C and D have all singletons and all pairs except $23$. Put $R=4$ except $R=5/2$ in B. Maximize $\beta+T$ subject to
\[
 T\le P_c\ (\text{regular}),\qquad T\le\frac R{R-1}P_c\ (\text{exceptional}),\qquad
 T\le\int H_5(X)\,d\law(X)
\]
for lengths one to four, with $0\le T\le\beta$. The exceptional condition is equivalent to allowing $Z\le T$ with $T-R(T-Z)\ge0$. The table gives certified values, each within $10^{-15}$ of the shown number; this is a statement about the specified optimization constraints, not arbitrary adaptive distributions.
\begin{center}\small
\begin{tabular}{@{}clll@{}}\toprule
Row& Nonzero symbols & Zero allowed & Active tests (nonzero)\\\midrule
A&5.754657310302569&same&$1111$\\
B&4.638393930678676&4.657470595579133&$11,13,1111$\\
C&5.028705671422724&same&$223,333$\\
D&$319/104$&same&$113,223,1111$\\\bottomrule
\end{tabular}
\end{center}
The zero-enabled B tests are $11,112,1111,s$. The proof on the contact-equation and Bernstein verification below gives equality in the closed optimization. For B both optima have $\eta=0$. Requiring $\eta>0$ gives the same supremum by decreasing $T$, with no attainment because the dual gives positive weight to $11$. In particular the small positive margin in the proposal matters.

\paragraph{Scope.}
All upper certificates use only short forms. Improving the long-form estimate alone cannot raise these optima. The original D mixture is optimal for these constraints. In B an optimum on nonzero classes already uses two laws. The third proposed atom improves the old parameters without reaching that optimum.

\subsection{Short columns cost rank}
For a set of $e$ columns form $C$ by restricting to them and let $r=\rk(I_e+C^tC)$. The two matrices $I_e+C^tC$ and $I_v+CC^t$ have equal nullity via $C$ with inverse $-C^t$, where $v$ is the number of used rows. For singleton and pair columns use a graph with a vertex per used row and an edge per pair. Singletons stay at their vertices. Components add ranks.

\paragraph{Tree estimate.}
Suppose diagonals and $1+c_i^2$ on edge endpoints are nonzero. In a connected component $r\ge k(v-1)/(k+1)$ with $k=1$, or $k=2$ for signed $11$ edges at seven. Here is the pruning argument to specify the rank input. Restrict to a spanning tree. Root it, then take a deepest vertex with $N\ge k$ edges in its descending subtree. Each branch has at most $k$ edges. Omitting the root row of this subtree gives an invertible Gram block $D$ including the identity. For two edges in one branch the determinant is $2\cdot3-1=5$ at seven. Restoring the row gives $B=D+uu^t$.

If there is a parent edge, delete the $N$ edges and that edge. For the kernel of the original matrix, the three groups of equations have blocks
\[
 \begin{pmatrix}B&\alpha u&0\\ \alpha u^t&\gamma&w^t\\0&w&H\end{pmatrix},\qquad \alpha\ne0.
\]
If $B$ is invertible the nullity is at most $1+\dim\ker H$. Otherwise $D^{-1}u$ spans its kernel and pairs with $u$ to $-1$. Hence the middle variable vanishes and the middle equation fixes the remaining free multiple. The rank gain is at least $N$. At the root the bound $N-1$ suffices for $N>k$. For $N=k$ use the nonzero diagonal or $3^2-1\ne0$ at seven. A leftover single edge also works. This proves the estimate by induction.

\paragraph{New bound for signed $11$ at seven.}
In each connected component, lift entries to $0,\pm1$ over $\mathbb Z$. The positive integer determinant $D_0=\det(I+C^tC)=\det(I+CC^t)$ is divisible by $7^{e-r}$. If $e\ge2r+1$ the tree bound implies $v\le(3e+1)/4$. For integer degree $j\ge0$, $1+j\le3(4/3)^{j-2}$ by successive ratios. Hadamard's inequality now gives
\[
 7^{4(e-r)}\le D_0^4\le [(27/16)^v(16/9)^e]^4
 \le (27/16)48^e<49^{e+1}.
\]
The left side is at least $49^{e+1}$, a contradiction. Thus $e\le2r$. At five the simpler estimate $5^{e-r}\le3^e$ gives $e\le16r/5$, since $3^{16}<5^{11}$.

\paragraph{Other families at seven.}
For nonzero diagonals, $e\le r+v\le3r+1\le4r$. For singletons alone each row contributes at most twice its rank. For singletons together with pairs using only 1 and 2, $e\le3r$. Indeed if $I_v+CC^t\ne0$, subtract one from $r+v$. If it vanishes and $v>1$, every vertex needs at least two edge incidences by the off-diagonal equations. Two edge squares from $\{1,4\}$ cannot sum to $6$ modulo seven. Thus at least three incidences including singletons are needed per vertex, so $2e\ge3v$ and $r=e-v\ge e/3$.

\subsection{Resampling a set of information symbols}
Work at seven. Mark all tail columns of length at most $k$ with $1+c^tc\ne0$. In their principal Gram matrix select a row basis greedily in a priority order. Let $J$ be the union of the supports of the corresponding columns of $A$. Every marked column meets $J$. Otherwise its Gram column vanishes on the selected rows, hence on all rows, contradicting its nonzero diagonal. The number selected is at most $\delta$.

For a prefix of the priority order let $r_i$ be the number already selected. It dominates the rank of the principal Gram matrix of that prefix, even if the selected rows restrict to dependent rows there. Thus any count bound $e_i\le R_i\rk G_i$ implies $e_i\le R_i r_i$. If each stage has maximum length $k_i$, the cost in positions is at most $\sum_i k_i(r_i-r_{i-1})$. This accounts for the joint use of the same rank bound.

\paragraph{Two branches of one experiment.}
The plain and resampling branches are subprobability mixtures $L_0,L_1$ of total masses $1-q,q$. In both, sample one law for the word. In the second branch only, redraw all symbols in $J$ independently and uniformly on $\F_7$. Use the singleton convention with $L_0$ before constructing $J$. Every singleton is marked, so the second branch contributes the same $q\mu$ to each, where $\mu=\sum_x F(x)/7$. Denote unnormalized averages by $P_c^i$. Then
\[
 \beta=P_1^0+P_1^1,\qquad C_*=P_1^1-q\mu,\qquad
 \E S_{\rm info}=\beta d-C_*|J|.
\]
A column meeting $J$ has value $P_c^0+q\mu$. If unmarked also test $P_c^0+P_c^1$. For length at least five test $H_5^0+q\mu$ and $H_5^0+H_5^1$ with the same unnormalized convention. In the untouched case all inputs to that form retain the independent conditional law. This argument never replaces the joint law by independently chosen mixture labels.

\begin{center}\small
\begin{tabular}{@{}cccrrrrr@{}}\toprule
Row &$k$ &Branch& Mass &0 &$\pm1$ &$\pm2$ &$\pm3$\\\midrule
B&4&0&.03131914&.16018255&0&0&.83981745\\
&&0&.44307612&0&0&.37287029&.62712971\\
&&0&.40656453&0&.18069825&0&.81930175\\
&&1&.11904021&0&0&.10734428&.89265572\\\midrule
C&3&0&.698&0&0&.706&.294\\
&&1&.302&0&0&.7125&.2875\\\midrule
D&4&0&$(1-q)11/416$&0&0&1&0\\
&&0&$(1-q)405/416$&0&$2/3$&$1/3$&0\\
&&1&$q=777/2441$&0&$1/2$&$1/2$&0\\\bottomrule
\end{tabular}
\end{center}
For these laws all regular tests are at least the $T$ in the rational-constants table above. B and C have strict regular slack. D has equality only for touched $113,223,1111$. These finite inequalities are evaluated exactly in \path{correlated.py}\hyperlink{dg-replay-L282}{\textsuperscript{\scriptsize\sffamily L282}} by the recursion on the exact-optimality verification below. For example, for B the two branches give $C_* = .24653533730443\ldots$. The least regular score is above $1.392152861$, and the touched $11$ score exceeds $.942611766$. The next subsection bounds the joint loss.

\subsection{Three budgets at seven}
Write $D_c=(T-P_c^0-q\mu)_+$ for a marked deficit, using the aggregate convention for singletons. It suffices to bound the total deficit plus $C_*|J|$ by $T\delta$, since $m=a+\delta$. All coefficients below are checked with the rational laws in the resampling-law table.

\paragraph{B.}
Select $11$ first, then all other marked columns. With $r$ selected at the first stage, there are at most $2r$ exceptions. Total loss is at most
\[
 (2C_*+2D_{11})r+4C_*(\delta-r).
\]
Both coefficients are below $T$. The slacks are greater than $7.7\cdot10^{-9}$ and $.406$, respectively. The event of choosing the first plain law and drawing only zeros has positive probability. Thus for $d>0$ the maximum score strictly exceeds the average, since $E$ also contains a word of positive score.

\paragraph{C.}
Prioritize singletons, then pairs from $\{1,2\}$, then the other exceptional pairs, then the remaining marked columns. At the first three stages the cumulative counts are at most $2r_1,3r_2,4r_3$. In the successive exceptional groups the largest deficits are $h=D_s>j=D_{11}>k'=D_{33}>0$. By telescoping, the deficit is at most
$2(h-j)r_1+3(j-k')r_2+4k'r_3$.
Adding the position cost gives coefficients on the successive rank increments
\[
 C_*+2h+j+k',\qquad 2C_*+3j+k',\qquad
 2C_*+4k',\qquad 3C_* .
\]
All are strictly less than $T$, by at least $.00097$. With $\delta=0$, every column is unmarked and all regular inequalities are strict.

\paragraph{D.}
Take $11$ first, then the other exceptions, then the remaining marked columns in increasing length. Cumulative counts are at most $2r_1,4r_2$. Put $h=D_{11}$ and $j=D_{12}$, the largest remaining deficit. The three coefficients are $2C_*+2h+2j,2C_*+4j,4C_*$. Their slacks are $164/2441,340/2441,0$. Equality for $m>0$ would require no exceptions and all columns touched and tight. Any tight triple would be considered before the quadruples and the first such row has nonzero diagonal, saving at least one position. Thus only $1111$ could remain. Its two conditional plain means are $1/4$ and $353/324$, with identical information scores. Their difference rules out equality of the maximum with the mean. This proves $4g\ge\beta d+Ta$, strictly for $a>0$, throughout B--D.

\paragraph{Continuous B optimum within this certificate.}
Use exactly the resampling tests with $k=4$, $C_*\ge0$, $T\ge4C_*$ and $2C_*+2D_{11}\le T$. The optimal sum is $4.722247331928756390\ldots$, with $\beta=3.330094440616958\ldots$ and $T=1.392152891311798\ldots$. The contact-equation and Bernstein verification below prove this for arbitrary subprobability mixtures. The zero-word argument still applies at the optimum. The rational choice loses less than $1.2\cdot10^{-8}$ in the sum.

\subsection{A four-coordinate construction at five}
Here $1111$ itself has zero Gram diagonal, so the marking argument misses the tight pattern. Use a base symbol with class probabilities $(.18,.82)$ and fair signs. Write
\[
 b=3.64,\quad t=P_{1111}=2.1141834,\quad Z=P_{11}=1.6228,\quad
 \mu=12/5,\quad q=.06,\quad T=(1-q)t+q\mu.
\]
The formula for $Z$ is $1+4x-3x^2$ with $x=.18$. Except for $11,1111$, all base scores exceed $T$, by testing lengths through four and the arbitrary-offset test at five.

\paragraph{Matching.}
Take a maximal disjoint family of supports of $1111$ columns and write $s$ for its size. Its union $J$ meets every $1111$ column. A selected support is good if all its $1111$ columns have the same sign product. A support containing opposite products has a pair with dot product $\pm2$, giving a rank-two principal block with zero diagonal. Different selected supports are disjoint, so at least $s-\delta/2$ are good.

\paragraph{First experiment, mass $1-q$.}
On each good support orient the four symbol signs by the coefficients of a representative column. Independently sample magnitudes from the base law. If $i$ magnitudes are one, give the oriented signs $\epsilon$ probability
\[
 2^{-4}(1+w_i\epsilon_1\epsilon_2\epsilon_3\epsilon_4),\qquad
 (w_0,\ldots,w_4)=(-.556,-.732,-.998,-.998,-.998).
\]
Use independent blocks and leave other symbols iid. Every proper subcollection of a block has the base product law. Every $1111$ on a good support has the same score expectation $f=2.43128545304$, since multiplying the signs by a vector of product one preserves their law. Other $1111$ forms have mean $t$.

An altered full block with coefficients other than $1111$ up to sign has mean at least $2.11487616384>t$. For a longer form containing a full block and one independent base symbol the minimum over offsets exceeds $2.11700$. With two full blocks it exceeds $2.24010$. The tests enumerate the 35 coefficient multisets on $\F_5^\times$ per block using all 256 signed inputs. Block symmetry permits sorting. Condition on the remaining independent blocks or partial blocks. If the one additional symbol belongs to a partial block, the participating proper subset is jointly independent. These cases exhaust longer forms affected by the tilt.

\paragraph{Second experiment, mass $q$.}
Use the base product law with all of $J$ redrawn uniformly. Every touched column has mean $\mu$. Thus every regular column receives at least $T$, with extra $(1-q)(f-t)$ per good support. Exceptions receive at least $Z$. The gain per good support exceeds $4q(b-\mu)$ by $.0004759298576$. Paying $4qs(b-\mu)$ leaves a possible loss of at most $2q(b-\mu)\delta$. By the short-column rank estimate the residual slack per $\delta$ is
$T-2q(b-\mu)-(16/5)(T-Z)=.3552287288$.
When $\delta=0$ and $m>0$, either a good support gives strict gain or every column exceeds $T$. This proves the required strict bound for A.

\subsection{Contact equations and dual payoffs}
\paragraph{Weak duality.}
For every original test $i$ let $f_i(X)$ be $P_1(X)$ plus the corresponding right side in the original averaging problem above, including the factor $R/(R-1)$ precisely on exceptions. If a probability vector $u$ on a subset of tests has $D(X)=\sum u_i f_i(X)\le V$ for every law, integrating yields $\beta+T\le V$. For equality it suffices to supply a feasible primal distribution supported at points with $D=V$ and all positive-weight tests tight.

Write $e_j$ for the point mass on absolute class $j$, including $e_0$, and $[ij](x)=xe_i+(1-x)e_j$. In the following table $Z$ denotes the zero-enabled original B problem and $R_*$ the the resampling estimate B problem. The entries give locations and masses approximately, for identification only. In the last case the fourth location belongs to the resampling branch.
\begin{center}\small
\begin{tabular}{@{}cll@{}}\toprule
 & Contact laws in order & Masses in order\\\midrule
A&$[12](.189120815)$&$1$\\
B&$[23](.345264618),[13](.149726323)$&$.291205701,.708794299$\\
C&$[23](.738983622)$&$1$\\
D&$e_2,[12](2/3)$&$11/416,405/416$\\
$Z$&$[13](.151508459),[23](.313450055),[03](.131907696)$&$.600924112,.296937619,.102138269$\\
$R_*$&$[13](.180698256),[23](.372870306),[03](.160182565)$&$.406564566,.443076086,.031319117$\\
&$[23](.107344340)$ in branch 1&$.119040231$\\\bottomrule
\end{tabular}
\end{center}
For $R_*$, put $b=P_1(X)$ and $\mu=12/7$. Use the following four payoffs for a law in the specified branch, in the order $11,112,1111,s$.
\[
 \begin{array}{c|cccc}
 0& b+2P_{11}(X)& b+P_{112}(X)& b+P_{1111}(X)&b+P_s(X)\\
 1&4\mu-b& b+P_{112}(X)& b+\mu & b+\mu
 \end{array}
\]
Indeed $T\le 2(P^0_{11}+q\mu-C_*)$, with the same implication when the deficit is zero. The other three constraints are the untouched $112$ and touched $1111,s$ tests. The dual majorant must hold separately on both copies of the simplex.

\paragraph{Exact specification.}
Use the active test order in the original averaging problem above, with $Z$ and $R_*$ as above. For each interior edge contact impose $D'=0$ along the edge. Equate all contact heights, and equate the primal averages of all the active tests. The final mass and final dual weight are complements to one. For D use the given exact primal and solve only stationarity at $2/3$ and equality of heights, giving $(27,7,18)/52$. The other approximate dual weights, omitting the last, are
\[
 \begin{array}{rlrl}
 \mathrm B & (.121203,.156705) & \mathrm C & (.304324)\\
 Z & (.208414,.242260,.266681) & R_* & (.234577,.279519,.193940).
 \end{array}
\]
For A the sole dual weight is one. Its equation is $5x^3-10x^2+7x-1=0$.
These data specify the roots by the rational boxes on the exact-optimality verification below.

\subsection{Checking the whole simplex}
\paragraph{Roots and feasibility.}
The file \path{continuous.py}\hyperlink{dg-replay-L283}{\textsuperscript{\scriptsize\sffamily L283}} gives the rational centers $a$ to 50 places and the exact polynomial systems $E$. Take radius $r=10^{-32}$ in the maximum norm. With $B=E'(a)^{-1}$ the checker verifies
\[
 \|BE(a)\|_\infty<r/4,\qquad
 r\|B\|_\infty\max_i\sum_{j,k}\|\partial_j\partial_k E_i\|_{\rm coeff,1}<1/4 .
\]
All boxes lie in the unit cube, so $z\mapsto z-BE(z)$ maps the box into itself with Lipschitz constant below $1/4$. This proves existence and uniqueness there. All masses and active dual weights are positive. For each point the checker evaluates
\[
 D_X(\varnothing,s)=F(s),\qquad
 D_X(cu,s)=x_0 D_X(c,s)+\sum_{j>0}\frac{x_j}{2}
   \big(D_X(c,s+ju)+D_X(c,s-ju)\big)
\]
at all required offsets modulo $p$. Every inactive inequality has slack greater than $10^{-6}$ at the center. Every active equality at the root follows from the equations or the specified rational D data. Their common primal value equals the common dual height by averaging in the opposite order.

\paragraph{Bernstein verification.}
Triangulate by cutting along the listed edge contacts, inserting one after another into cells containing that edge, in the order $13,23,03$ when applicable. For nonzero B omit the vertex $0$ outright. For A, C, D include $0$. For each cell express $V-D$ homogeneously in barycentric coordinates of degree $m$, the largest active length. Its coefficient divided by the multinomial factor at a vertex multiset of size $m$ is obtained by assigning a uniformly random ordered selection without replacement to the input slots of each payoff. This follows by expanding the product expectation. Lower degrees are elevated by powers of the sum of the coordinates.

Pure contact coefficients vanish. So do those with $m-1$ copies of an interior contact and the remaining point on its edge, by the tangential derivative equation. All other normalized coefficients in the final cells exceed $10^{-9}$ at the centers. For A only, the checker bisects an edge in a failing multiset at its midpoint and retests both simplices. Taking the same cuts at the exact contacts still partitions the simplex.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
 &A&B&C&D&$Z$&$R_*$ plain&$R_*$ resampled\\\midrule
Final cells&5&3&2&2&4&4&2\\
Positive coefficients&68&36&36&65&125&125&66\\
Forced zeros&7&9&4&5&15&15&4\\\bottomrule
\end{tabular}
\end{center}
Moving from a center to the root changes an edge law in $\ell^1$ by at most $2r$, also after midpoint cuts. A product of at most five such laws changes by at most $10r$ by telescoping. Scores are at most four, payoff multipliers at most two, and each vector of weights changes in $\ell^1$ by at most $6r$. Taking a minimum preserves a uniform error bound. Thus $10^4r$ covers all stated slack, coefficient and value errors. The signs persist. Nonnegative barycentric coefficients prove the global dual inequality. This proves both optimality claims.

\subsection{Finite tests, stability and scope}
\paragraph{From the score to genus.}
With \eqref{eq:v6-weighted-Gram}, $\beta>T$ implies
$\beta d+Ta\ge(\beta+T)L/2$. If $a>0$ the score estimate is strict. If $a=0$ and $L>0$, then $d\ge L$ already gives strictness relative to this last expression. Rearranging yields $g>\rho n$, also immediate for $L\le0$. Subadditivity gives the stable bound without strictness.

For \eqref{eq:v6-weighted-finite} we use DG's determinant restriction. In the balanced case $a=d=L/2$ the subquotient has order $p^{4g}$ and exponent dividing $p^2$, with a rank-$2g$ presentation of signature zero. Hence the presenting form is $p^2 Q_0$ with $Q_0$ unimodular, of determinant class $(-1)^g$. Taking linking numerators modulo $p$ gives the same class. Reduction maps the quotient modulo $p$ isometrically onto $E^\perp/U$, since it preserves the numerator pairing, the source is nonsingular and dimensions agree. Splitting off $a$ hyperbolic pairs in even ambient dimension gives determinant class $(-1)^a$. At seven this forces $a\equiv g\pmod2$. Thus $4\mid n$, ruling out the balanced case for $n\equiv2\pmod4$. Now $d\ge d_0$ and $(\beta-T)d+T(a+d)$ gives (1).

\paragraph{Example.}
At $n=33$ in B, genus nine would give $L=15$, $d_0=8$ and $4g=36$. But $8\beta+7T=36.3858257168138784$. In C at $n=150$, genus 42 gives $L=66$ and $d_0=34$ by the determinant condition. Here $34\beta+32T=168.032684>168$.

\paragraph{Independent integer comparison.}
The script \path{finite.py}\hyperlink{dg-replay-L284}{\textsuperscript{\scriptsize\sffamily L284}} enumerates the old admissible triples in increasing $d$ and rechecks all 800 weighted, split and final values against the archived CSV. It intersects the tests with the new inequalities. As an optional check it also redraws all positions hit by a Gram basis for nonzero diagonals of lengths below $K=4,5,7$. This costs at most $\min(d,(K-1)\delta)(\beta-\mu)$, with untouched costs bounded by the minimum of zero-diagonal tests, $H_K$ and $\mu$. These extra tests give no further increases here. A second direct check in \path{control.py}\hyperlink{dg-replay-L285}{\textsuperscript{\scriptsize\sffamily L285}} recovers the 59 changes from \eqref{eq:v6-weighted-finite} alone on top of the old full bounds. For B the algebraic constants move each right side by less than $2\cdot10^{-5}$ through 200. The exact gap check in the script certifies unchanged decisions.

\paragraph{Why correlations can help.}
Suppose a distribution is chosen independently of the matrix and must pass the original tests on every placement and sign pattern. Symmetrize by coordinate permutations and independent signs. Conditional on the empirical class frequencies, a fixed $j$-tuple samples without replacement. Its expectation differs from the corresponding iid law by at most $4\binom j2/d$ by coupling index draws until a collision. The short dual bounds therefore apply asymptotically even to such length-dependent distributions. The constructions here use the actual supports and Gram matrix. The argument gives no universal optimum for such adaptive methods.

\paragraph{Sources and limits.}
The inputs are Table~\ref{tab:g2-four-more-orders} and the preceding shared-law computation. The earlier finite table is from \path{DG25_Referee_Audit.zip}\hyperlink{dg-replay-A0016}{\textsuperscript{\scriptsize\sffamily A0016}}. See also \cite[Lemmas 3.1 and 3.3]{LeeSplitting}. The locally flat character estimate used here is the one proved in DG's topological appendix. Lee's smooth Proposition 3.8 is not applied to locally flat surfaces. Source hashes and instructions are included with the code.

The companion code and exact certificates are in
\path{DG_Weighted_Genus_Replay.zip}\hyperlink{dg-replay-A1964}{\textsuperscript{\scriptsize\sffamily A1964}}, including the earlier 800-row
baseline and the new comparison table. With assertions enabled,
\path{python3 replay.py} verifies all file hashes, polynomial root and
Bernstein certificates, and reproduces the new finite table byte for byte.
This replay was run again for the present revision.
\endgroup

\clearpage\section{Finite seven-primary estimate and new replay data}\label{app:seven-finite}
This finite-character proof uses the same locally flat cover setup as
Appendix~\ref{app:topological}, but specializes the finite defect in
the sign convention of Section~\ref{subsec:dg-seven-marked}. It is
included to avoid invoking a linking-form splitting.
\paragraph{Claim.} Let \(F\subset B^4\) be connected, orientable and locally flat, of genus \(g\), with boundary \(K\) a knot of classical signature zero and double branched cover \(N\) a rational homology sphere. Write \(W\) for the double cover branched over \(F\). If a nontrivial order-seven character \(\chi\) of \(N\) extends over \(W\) with finite seven-power image, then
\[
 \boxed{\quad |D(N,\chi)|\le 4g+\eta(N,\chi)+1 .\quad} \label{eq:seven-extendible}
\]
For the knots of Theorem~\ref{thm:dg-seven-marked} the original diagrams have symmetrized integral Seifert forms of inertia \((5,5,0)\) and \((4,4,0)\), both of absolute determinant 49. Thus every sum under consideration satisfies the signature hypothesis.

\paragraph{Filling.} Denote the surface exterior by \(X\) and its unbranched double cover by \(X_2\). The oriented normal bundle is trivial over \(F\). Excision and Thom give the integral homology of \(S^1\vee\bigvee^{2g}S^2\) for \(X\). Choose a normal section with zero meridian class on \(F\), by subtracting its class in \(H^1(F;\mathbb Z)\). The boundary section has linking zero since the knot exterior maps isomorphically on \(H_1\) to \(X\). Half the pulled-back meridian class \(\alpha\) on \(X_2\) is the circle coordinate on \(F\times S^1\). The finite extension restricts there from \(F\), since the fiber bounds in \(W\).

Cap \(\partial F\) abstractly by a disk and choose a handlebody \(U\) with this closed surface as boundary so the finite character extends over \(U\). Indeed, lift the character on \(H_1(F)\) integrally. A nonzero lift divided by its content is primitive and can be taken to a standard coordinate by an integral symplectic change realized on the surface. A cut system of \(g\) disjoint curves can therefore be killed. For the zero lift any cut system works. Form
\[
 Z=X_2\cup_{F\times S^1}(U\times S^1).
\]
Both characters extend, with \(\alpha\) the projection on the product piece. The boundary \(N_0\) of \(Z\) is zero surgery on the branch lift in \(N\). A Seifert surface for the original knot lifts on the exterior since loops on it have linking zero. A lifted copy with its collar shows that the branch lift is integrally null-homologous and identifies its zero longitude.

\paragraph{Ordinary signature.} The trivial and sign summands on \(X_2\) give \(\operatorname{sign} X_2=0+\sigma_K(-1)=0\) by \cite[Theorem 3.5 and Lemma 3.6]{CN}. The product \(U\times S^1\) has zero signature by reflection. In Wall's gluing formula \cite{WallSeven} the two kernels on the corner torus for \(F\times S^1\) and \(D^2\times S^1\) both equal the line of \(\partial F\). The correction vanishes. This use of the formula is homological, by duality for the collared pieces. Thus \(\operatorname{sign} Z=0\).

\subsection{Specialization and the surgery trace}
\paragraph{Generic rank.} Use coefficients \(\chi_{\rm ext}\,t^\alpha\) on \(Z\). Over \(\mathbb F_7(s)\) with the meridian acting by \(s\), \(X\) has homology only in degree two. Matrix ranks dominate those at \(s=1\), and \(\partial_1\) gains one rank, consuming the sole possible first Betti number. For \(X_2\) with \(t=s^2\), the double-cover complex over \(\mathbb F_7(t)\) is this complex by restriction of scalars, using the basis \(1,s\). The additional finite factor reduces to 1 modulo \(1-\zeta_{7^k}\) for a suitable \(k\). Hence over \(\mathbb C(t)\) the same vanishing holds by rank comparison. The product pieces and interface are acyclic since \(t-1\) is invertible there. Thus \(Z\) has generic Betti number \(4g\) in degree two and zero elsewhere by Euler characteristic. Compact topological manifolds have finite CW homotopy type, sufficient for these ranks.

\paragraph{Why the rank jump causes no loss.} Work over the discrete valuation ring \(R=\mathbb C[t,t^{-1}]_{(t-1)}\) with conjugation and \(t\mapsto t^{-1}\). Write \(a,b\) for the numbers of torsion summands in \(H_1(Z;R),H_2(Z;R)\) with these coefficients. \(H_0(Z;R)=0\) by nontriviality at 1. Also \(H_3(Z;R)=0\) by duality and the universal coefficient theorem, since \(H_0(Z,\partial Z;R)=0\) and the generic third Betti number vanishes. On specializing at 1 the Betti numbers in degrees \(1,2,3\) become \(a,4g+a+b,b\), respectively.

Put \(\eta_0=\dim H_1^\chi(N_0)\). In the specialized pair sequence \(H_1(N_0)\to H_1(Z)\) has cokernel dimension \(b\) by duality and \(H_0^\chi(N_0)=0\). Thus \(H_2(Z,N_0)\to H_1(N_0)\) has rank \(\eta_0-a+b\), which is also the radical dimension of the absolute form. Its nonsingular quotient has dimension \(4g+2a-\eta_0\). The \(b\) classes from the torsion in \(H_2(Z;R)\) inject after tensoring into the special fiber. They pair trivially with each other since the pairing over \(R\) takes values in a domain. In the quotient they give an isotropic space of dimension at least \(a-\eta_0\). Consequently
\[
 |\operatorname{sign}^\chi Z|\le 4g+2a-\eta_0-2\max(0,a-\eta_0)\le4g+\eta_0 .
\]

\paragraph{One handle, one unit.} Let \(T\) be the zero-surgery trace from \(N\) to \(N_0\). Its ordinary signature is zero. The finite character extends compatibly since the attaching knot is null-homologous and both restrictions agree on the common exterior. From either side the relative complex has one generator in degree two. Thus \(b_1^\chi(T)\le\eta(N,\chi)\) and \(H_1^\chi(N_0)\to H_1^\chi(T)\) surjects with kernel of dimension \(k\le1\). The image of \(H_2^\chi(T)\) in \(H_2^\chi(T,N_0)\) has dimension \(1-k\), bounding the intersection rank. Hence \(\eta_0+|\operatorname{sign}^\chi T|\le\eta(N,\chi)+1\).

Glue \(Z\) to \(-T\). The finite defect is computed by this topological filling. Indeed, after comparing common multiples with a defining filling over the enlarged cyclic group, the closed defect is zero. It is a bordism invariant by twisted duality, and the oriented topological bordism spectral sequence over a finite group has only the constant column rationally. Constant maps have zero defect. Additivity now proves (1).

\subsection{The size of the extending subgroup and the genus bound}
\paragraph{How many characters extend?} Write \(H=H_1(N)=(\mathbb Z/49)^n\). First \(b_1(W)=0\). The mod-two transfer exact sequence for \(X_2\to X\) has zero transfer on \(H_0\) and \(H_1(X_2)\to H_1(X)\) zero (the meridian counts are even). Thus \(b_1(X_2;\mathbb F_2)\le1\). The lifted meridian square is detected by \(\alpha\), and normal filling kills it, adding no generators. Duality gives \(b_3(W)=0\) and Euler characteristic gives \(b_2(W)=2g\).

Use the nonsingular boundary linking form to identify \(H\) with its characters to \(\mathbb Q/\mathbb Z\). Then
\[
 M=\partial\operatorname{Tor} H_2(W,N;\mathbb Z)=\operatorname{im}\big(H^1(W;\mathbb Q/\mathbb Z)\longrightarrow H^1(N;\mathbb Q/\mathbb Z)\big).
\]
This follows by naturality of the Bockstein and duality, since \(H^1(W;\mathbb Q)=0\). The seven-primary component of an extension suffices. Divisibility gives \(M^\perp=\ker(H\to H_1(W))\), which contains \(M\). Exactness makes \(M^\perp/M\) a quotient of a free group of rank \(2g\). Its exponent divides 49. Write \(M\simeq(\mathbb Z/49)^u\oplus(\mathbb Z/7)^v\), \(d=u+v\). Comparing orders gives \(7^{2n-2(d+u)}\le49^{2g}\), hence \(d+u\ge n-2g\).

Take \(E=M[7]\) in first-row units, with active support of size \(s\). Choose generators in each cyclic factor so that seven times the generator gives the corresponding base character under linking. The linking matrix in these coordinates is diagonal with entries units divided by 49. Pair \(x\in M\) with \(7y\in E\) and cancel one factor of seven. Over \(\mathbb F_7\) this says \(7M\) is orthogonal to \(E\) for a nonsingular diagonal form on the active support. Consequently \(s\ge d+u\). No direct complement in \(H\) was chosen.

\paragraph{Strong coordinates.} If \(\chi\in E\) has \(r>0\) active entries, of which \(h\) lie in \(G=\{\pm2,\pm3\}\), then \(D=-r-2h\). By \eqref{eq:seven-extendible} and the neck calculation in Theorem~\ref{thm:dg-seven-marked}, \(r+2h\le4g+r\). Thus \(h\le2g\), also for the zero word. Choose \(d\) information coordinates. Independently give each sign of 2 probability \((2-\sqrt2)/2\) and each sign of 3 probability \((\sqrt2-1)/2\). Every remaining active linear form lands in \(G\) with probability at least \(\sqrt2-1\). Indeed the unabridged cyclic convolutions over \(\mathbb Z[\sqrt2]\) give
\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Nonzero terms & Cases & Minimizers & Minimum\\
\midrule
One, zero shift&6&2&\(\sqrt2-1\)\\
Two, zero shift&36&4&\(\sqrt2-1\)\\
Three, any shift&1512&16&\((45-29\sqrt2)/8>\sqrt2-1\)\\
\bottomrule
\end{tabular}
\end{center}
For longer forms condition on all but three terms. Some word therefore satisfies
\[
 2g\ge h\ge d+(\sqrt2-1)(s-d)\ge d+(\sqrt2-1)u
 \ge \tfrac{\sqrt2}{2}(d+u)\ge \tfrac{\sqrt2}{2}(n-2g).
\]
The penultimate inequality uses \(d\ge u\). This also covers \(d=0\). Rearrange, round up, then apply to every positive multiple and divide by the multiplicity to obtain the stable bound of Theorem~\ref{thm:dg-seven-marked}.

\subsection{A separate genus-three concordance non-match}
\label{app:rank18-scope}
Both \(K=15n_{73236}\) and \(L=13n_{62}\) have Alexander polynomial
\(\Phi_6(s)^2\) and cyclic double-cover homology of order nine. The
two PDs and two deleted Fox matrices in
\path{K15n73236_K13n62_Concordance_Audit.zip}\hyperlink{dg-replay-A2110}{\textsuperscript{\scriptsize\sffamily A2110}} give, in the double-cover
variable \(t=s^2\), reduced nontrivial order-three polynomials
\[
 \Delta_L(t)=\Phi_3(t),\qquad
 \Delta_K(t)=(t-1)^2(t-3)(t-1/3),
 \qquad \Delta_{K,0}(t)=\Phi_3(t)^2.
\]
The last entry is the trivial restriction. If the locally flat
concordance existed, a slice metabolizer in
\((\mathbb Z/9)^2\) would admit an annihilating order-three character
nontrivial on \(L\). Otherwise the reduction of the metabolizer
modulo three would contain the \(L\) coordinate vector. Its lift would
have nonzero self-pairing modulo three after multiplication by nine,
contrary to isotropy. For the selected character the local valuation
at \(t=\zeta_3\) is \(1+0\) or \(1+2\), by connected-sum multiplication
localized away from \(t=1\). This is odd in a self-conjugate-reciprocal
factor, contradicting~\cite[Theorem 8.1]{HKL}. Reflections and orientation
reversal do not change those valuations. This proves only nonconcordance
to this comparison knot, not nonsliceness of \(K\) itself. The replay's
bounded geometric band search is not needed for the obstruction.

\subsection{Where to replay the new results}
The v5.19 release adds the frozen full-group, Ten-Crossing Exact Rank
217, and Eleven-Crossing Rank Bounds R3 bundles. The rank-217 extension is in
\texttt{Rank217/FOLLOWUP.md}\hyperlink{dg-replay-L286}{\textsuperscript{\scriptsize\sffamily L286}}; the R3 bundle includes the lens-space
enumeration and its earlier rank-bound inputs. Published concordances
used for upper bounds are cited, not represented as newly replayed
annuli. The eleven-crossing refinements are in the R6--R11 certificates;
the bounded searches are in the U12 and rank-twelve replay packages.
The latter contains the pinned KnotInfo extract, the signed half-jump
matrix and exact inertia and rank scripts, the rational-fraction
enumeration, and the upper-bound roster cross-check. Collins' movies
and Lisca's classification are external cited proofs. The twelve-crossing correction-term and ribbon-movie addenda are indexed
in the revision manifest and in \S~\ref{subsec:rank-twelve}. The eleven- and
twelve-crossing intervals are subgroup rank bounds, not ambient
direct-summand ranks.

The new supplement distinguishes: (i) exact computations runnable
from the included inputs (rank-nine Fox factors, marked seven-primary
arithmetic and move checks, order-49 local parities, the low-degree
continuant roster and the residual jump-vanishing checks, and the stated genus-three pair test);
(ii) prior results or input datasets cited by the proof (the
nine-crossing relation reduction, the fixed census labels and graph,
and the pinned high-degree and smooth-coordinate data); and
(iii) open computations (e.g.\ an extra integral retraction on the
two seven-primary classes, or sliceness itself for \(15n_{73236}\)).
The new graph delta is replayable against the external D--G CSV
using the original data pin. The v5.17 replay, including the weighted
five-primary calculations and the locally flat filling audit, is
preserved without modification. The new release checks do not rerun
the entire earlier census or independently reproduce all published
classification results.

For the new crossing-bounded rank table, begin at
\S\ref{subsec:rank-extended-ledger} and the ledger in
\path{DG_v5_44_Rank_Replay.zip}\hyperlink{dg-replay-A1968}{\textsuperscript{\scriptsize\sffamily A1968}}. The ledger reconciles the historical
cutoff tables and locates the evidence for each cumulative increment;
it does not replace the mathematical replay scripts or the underlying
catalogs.

\clearpage
\section{Sliceness and ribbon status in the audited rosters}
\label{app:slice-ribbon-status}
\begingroup\small
We use the disk-exterior conditions of Proposition~\ref{prop:cohort-ribbon}
for disks in the standard four-ball. A smooth ribbon disk witnesses
both conditions in the locally flat category. A necessary test that
does not obstruct a disk is not an existence proof.

\paragraph{Slice knots with positive ribbon evidence.}
In the frozen KnotInfo roster through eleven crossings (801 prime
species, counting mirrors once)~\cite{KnotInfoRank}, each of the
51 smooth genus-zero entries matches an explicit unknot band in
the Dunfield--Gong archive~\cite{DG}. The matching identifiers and
band codes are in \path{replay/ribbon/slice_at_most_eleven.csv}\hyperlink{dg-replay-L287}{\textsuperscript{\scriptsize\sffamily L287}}. This is
a roster join, not a new geometric replay of all 51 movies.
\begin{center}\small
\begin{tabular}{@{}lccp{2.86in}@{}}
\toprule
Knots & \(\topg\) & \(\smg\) & Disk evidence \\
\midrule
51 species & 0 & 0 & Recorded smooth ribbon disks; both
locally flat disk-exterior conditions follow. \\
\(11n_{34}\) (Conway) & 0 & 1 & Locally flat homotopy ribbon and
integral Alexander-homology ribbon; no smooth slice disk. \\
\bottomrule
\end{tabular}
\end{center}
Conway is the only additional topological genus-zero entry in the
roster. Its Alexander polynomial is one, so Freedman's theorem
supplies an actual locally flat disk with exterior group
\(\mathbb Z\)~\cite[Theorem~1.1]{ConwayPowellRibbon}. A boundary
meridian maps to a generator, proving the fundamental-group
surjection. The infinite cyclic cover of the disk exterior is
simply connected, so the target Alexander module is zero and
the integral Alexander-module map is surjective as well.
These are existence statements, not merely non-detections.
Piccirillo rules out every smooth slice disk~\cite{PiccirilloConway},
hence also both smooth disk-exterior conditions. We use the
smooth genus-one upper bound tabulated in KnotInfo~\cite{KnotInfoRank}.

\paragraph{Slice confirmed, ribbon status unresolved.}
The counts refer to the indicated rosters, and sliceness and
ribbon status are compared in the same category.
\begin{center}\small
\begin{tabular}{@{}p{2.05in}p{3.35in}c@{}}
\toprule
Audited roster & Remaining question among confirmed slice knots & Count \\
\midrule
Prime knots through 11 crossings & Smooth ribbon, among smooth slice knots & 0 \\
Prime knots through 11 crossings & Either locally flat disk-exterior
condition, among locally flat slice knots & 0 \\
Census table (Appendix~\ref{app:genus-two-data})
 & No row has confirmed genus zero in either category & 0 \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Eight disk-exterior exclusions and current sliceness status.}
These are the eight genus-two entries of Proposition~\ref{prop:cohort-ribbon}.
The exact augmented-rank checks are in \path{anc/ribbon/}\hyperlink{dg-replay-L288}{\textsuperscript{\scriptsize\sffamily L288}}. For every row,
both locally flat disk-exterior conditions are excluded, so in particular
none admits a smooth ribbon disk.
\begin{center}\small
\begin{tabular}{@{}lccp{2.48in}@{}}
\toprule
Knot & \(\topg\) & \(\smg\) & Locally flat disk-exterior status \\
\midrule
\texttt{17nh\_0000497} & \([0,1]\) & \([0,1]\) & Both properties excluded \\
\texttt{17ns\_29} & \([0,1]\) & \(1\) & Both properties excluded \\
\texttt{18nh\_00000957} & \([0,1]\) & \([0,1]\) & Both properties excluded \\
\texttt{19nh\_000000055} & \(1\) & \(1\) & Both properties excluded \\
\texttt{19nh\_000006042} & \([0,1]\) & \([0,1]\) & Both properties excluded \\
\texttt{19nh\_000021904} & \([0,1]\) & \([0,1]\) & Both properties excluded \\
\texttt{19nh\_000148734} & \([0,1]\) & \([0,1]\) & Both properties excluded \\
\texttt{19ns\_244} & \([0,1]\) & \(1\) & Both properties excluded \\
\bottomrule
\end{tabular}
\end{center}
The smooth obstruction for \(17ns_{29}\) is prior work~\cite[Theorem~6.2]{DG}.
The row \texttt{19nh\_000000055} is now also locally flat nonslice by Theorem~\ref{thm:055-top-rho}.
Proposition~\ref{prop:244-real} establishes smooth four-ball genus one and
infinite smooth concordance order for \texttt{19ns\_244}; its locally flat
sliceness remains open. A smooth slice disk for any of the five rows still
open in the smooth category in the standard \(B^4\)
would give a counterexample to the smooth slice--ribbon conjecture.
These are candidates, not counterexamples: the tests do not exclude
all locally flat or smooth slice disks.

\par\endgroup

\subsection{Positive disk-exterior certificates in the D--G census}
\label{app:dg-positive-ribbon}
Dunfield--Gong~\cite[\S1.17]{DG} explicitly state topological
homotopy ribbonness for their known topologically slice knots except
for a possible exception, \texttt{18nh\_00000601}. Their count and
propagation argument are in \S7.2; the additional knot is accounted
for by Theorem~5.14 and Table~11. We record the integral Alexander
consequence, give the direction of the gluing argument, and remove
the stated exception using their ribbon zero-friend.

\begin{proposition}\label{prop:dg-positive-ribbon}
All \(1{,}656{,}198\) positive topological slice entries in the pinned
Dunfield--Gong PS19 archive admit locally flat homotopy-ribbon disks
and therefore integral Alexander-homology-ribbon disks. The positive
entries partition into \(1{,}633{,}786\) recorded ribbon knots,
\(18{,}954\) further Alexander-polynomial-one knots, \(3{,}457\)
further knots with a recorded ribbon concordance from an
Alexander-polynomial-one knot, and \texttt{18nh\_00000601}.
\end{proposition}

\begin{proof}
A smooth ribbon disk gives the required fundamental-group surjection
by Gordon's lemma; see~\cite[\S1.17]{DG}. For the Alexander-polynomial-one
rows use Freedman--Quinn~\cite[Theorem~11.7B]{FQ}: the exterior of the
locally flat disk has fundamental group \(\mathbb Z\), generated by
the meridian. For a recorded concordance let \(E_0,E_1\) be the
lower and upper knot exteriors, respectively, and let \(Y\) be the
concordance exterior. Gordon's surjectivity lemma gives
\(\pi_1(E_1)\twoheadrightarrow\pi_1(Y)\); see
\cite[proof of Theorem~1.2]{AgolRibbon}. Cap the lower end with a
locally flat disk of exterior \(X_0\) as above. Since
\(\pi_1(E_0)\twoheadrightarrow\pi_1(X_0)\), van Kampen makes
\(\pi_1(Y\cup_{E_0}X_0)\) a quotient of \(\pi_1(Y)\).
Thus the upper knot has a homotopy-ribbon disk. This uses the ribbon
direction, not just the equality of two concordance classes.

For \(K=\texttt{18nh\_00000601}\), take the exterior \(X\) of a
smooth ribbon disk of its zero-friend, whose ribbon status is part
of~\cite[Table~11]{DG}. Identify \(\partial X\) with the zero-surgery
on \(K\). Attach the inverse trace along the surgery dual; the
cocore is the disk for \(K\) in the homotopy four-ball of
\cite[Theorem~5.14]{DG}. Its exterior is \(X\) up to a boundary
collar, since removing a cocore neighborhood leaves a collar on
the attaching solid torus. The map from the knot exterior factors as
\[
 \pi_1(E_K)\twoheadrightarrow\pi_1(S^3_0(K))
 \cong \pi_1(\partial X)\twoheadrightarrow\pi_1(X).
\]
The first epimorphism is Dehn filling. The last follows from the
ribbon disk of the zero-friend, since its knot exterior maps into
\(\partial X\). Topologically standardizing the homotopy four-ball
as in~\cite[Theorem~5.14]{DG} gives the locally flat conclusion in
the standard four-ball, without asserting a smooth disk there.

For each group epimorphism just obtained, orient the meridians
compatibly. The map commutes with the meridional homomorphisms to
\(\mathbb Z\); thus it restricts to an epimorphism of their kernels.
Abelianizing these kernels gives the integral Alexander-module
epimorphism.
\end{proof}

The archive replay matches each of the \(3{,}457\) entries to a
single directed record leading to one of 18 distinct
Alexander-polynomial-one knots. The replay is a check of archived
identifiers, Alexander polynomials, and the band records; it is
not a new geometric replay of the bands or of the zero-surgery
identification. The code, source pins, and per-entry audit are in
\path{replay/ribbon/DG_Topological_Ribbon_Audit_22411.zip}\hyperlink{dg-replay-A1900}{\textsuperscript{\scriptsize\sffamily A1900}}.
None of the eight obstruction entries in
Proposition~\ref{prop:cohort-ribbon} belongs to the positive roster.
Those entries are not declared nonslice by the disk-exterior test.
In the comparison used here, the \(9{,}347\) smooth-open knots
already known to be topologically slice are a subset of
Proposition~\ref{prop:dg-positive-ribbon}, not a further obstruction
cohort. The identifier join gives \(9{,}036\) Alexander-polynomial-one
knots, \(310\) directed-ribbon transfers from such knots, and
\texttt{18nh\_00000601}. The positive witnesses come from
Dunfield--Gong~\cite[\S1.17, \S7.2 and Theorem~5.14]{DG} and the
disk-exterior argument above; a locally flat disk without the
surjectivity condition would not suffice. In each case the same
locally flat disk is homotopy ribbon and integral
Alexander-homology ribbon. No smooth slice or ribbon conclusion
follows from this assertion. The join can be replayed from the
pinned rosters in \path{replay/positive_disks_9347.csv}\hyperlink{dg-replay-L289}{\textsuperscript{\scriptsize\sffamily L289}} using
\path{replay/check_cohorts.py}\hyperlink{dg-replay-L290}{\textsuperscript{\scriptsize\sffamily L290}}; this is an identifier and
certificate audit, not a reconstruction of 9,347 disks.

\subsection{Handlebody extensions and obstructions for thirteen fibered census knots}
\label{app:ar13}
The November fibered audit treats the smooth disk-exterior obstruction
for the entries of~\cite[Table~5]{DG}; the register below lists its
obstructed rows. Table~\ref{tab:ar13} records the thirteen survivors
separately. It does not include \(17ns_{29}\), already smoothly nonslice
in D--G. We use the capped-monodromy compression formulation
of~\cite[\S\S2,6.3--6.4]{KAR}, not a second application of the
nilpotent-quotient obstruction. On nine rows the Alexander polynomial
has a single pair of distinct noncyclotomic reciprocal irreducible
factors, and its nonzero exponents have greatest common divisor one.
This shows that the capped monodromy is pseudo-Anosov: any
invariant multicurve with a nonseparating component yields a nonzero
periodic subspace of first homology. Otherwise the positive-genus capped
pieces split homology into permutation orbits. Each orbit contributes
a nonconstant reciprocal factor, so there could be only one such orbit.
In a nonempty separating reduction with only one positive-genus orbit,
that orbit has length \(d>1\): the dual tree has at least two leaves,
which cannot come from genus-zero pieces. The characteristic polynomial
would then be a polynomial in \(t^d\), a contradiction. Periodicity
itself is excluded by the noncyclotomic factors. Thus only the first
minimal compression of Type~1.3 needs to be searched on these
pseudo-Anosov rows. For the other four rows the Lefschetz number of the
capped map or its square is \(-2\) and the respective action has trace
four on rank-eight homology, so the map cannot be periodic: this is
incompatible with the fixed point indices of a nonidentity periodic
orientation-preserving surface map.

For the reciprocal-pair rows, a nontrivial invariant compression is
already a full handlebody compression. Indeed, for a compression
body \(C\) the kernel of
\(H_1(\partial_+C;\mathbb Q)\to H_1(C;\mathbb Q)\)
is invariant and has dimension \(g-\sum_j g(\partial_- C_j)\).
The two rational primary factors both have degree \(g\), so a
nonzero kernel has dimension \(g\); the negative boundary is then
empty, with sphere components capped. If the kernel is zero, the
compression body just joins products on the negative-boundary
components by a tree of one-handles. The homology action is again
a symplectic permutation of the component spaces. As above, more
than one orbit is excluded by the single reciprocal pair, and a
nontrivial orbit is excluded by the exponent condition. The one
remaining component gives a product. In particular there is no
intermediate compression branch to search for \texttt{19nh\_000616024}.

Among the twelve rows other than the previously known \(K_G\),
three now have explicit handlebody extensions, two have exact
obstructions, and seven have incomplete extension decisions. Thus nine
of the twelve remain undecided for general locally flat sliceness.
The last seven are not negative outputs of a complete compression
test. Agol--Ren~\cite[Theorem~1.7 and Section~2]{KAR} call the
corresponding concordance condition \emph{strongly homotopy-ribbon};
the handles are taken relative to the incoming exterior.
The original marked inputs and preflight certificates are in
\path{certificates/AR13_and_12n642_Exact_Checks.zip}\hyperlink{dg-replay-A0002}{\textsuperscript{\scriptsize\sffamily A0002}}; the later
positive and negative replays are identified below.

\paragraph{The extension for \(K_G\).}
Proposition~\ref{prop:dg-positive-ribbon} uses a smooth disk exterior in
a homotopy four-ball with surjective knot-exterior group map.
The Casson--Gordon handlebody-extension theorem~\cite[Theorem~5.1]{CGLoop}
therefore proves that the closed monodromy extends. In Agol--Ren's
formulation it compresses to the capped unknot monodromy; this is the
same existence conclusion, not an independent run of their enumeration.
Oliveira-Smith already explicitly describes a Casson--Gordon
handlebody extension via the two-component R-link and a
CG-derivative~\cite[\S3.2, Theorem~1.2]{OliveiraSmithDG}.
The conclusion here concerns the handlebody extension and the disk
in a smooth homotopy four-ball, not a disk in the standard smooth
four-ball.

There is a further limitation on smooth obstructions in this
particular example. Since $K_B$ is ribbon and the marked RBG
link for $(K_B,K_G)$ is super-special, the contrapositive of
Dunfield--Gong~\cite[Theorem~5.9 and Table~11]{DG} gives
$s_{\mathbb F}(K_G)=0$ for every field $\mathbb F$.
This is a consequence of their result, not a new calculation.
Any purported obstruction here must distinguish sliceness in
the standard smooth four-ball from sliceness in a homotopy
four-ball; indeed nonsliceness would imply an exotic smooth
four-sphere by~\cite[Theorem~5.14]{DG}.
This does not preclude all refined smooth invariants or
other marked trace constructions.

{\small\setlength{\tabcolsep}{7pt}
\begin{longtable}{@{}rllll@{}}
\caption{Handlebody-extension decisions in the thirteen-row fibered cohort.
Positive cases are discussed in the text; the two negative cases are
proved in Proposition~\ref{prop:ar-two-negative}. Open means no
complete extension verdict, not an obstruction. \(C_4(\mathbb{Z})\)
denotes an integral class-four lift for the indicated candidate, not
an extension.}
\label{tab:ar13}\\
\toprule
\(g_3\)&Knot&Capped monodromy&Extension&Proof or status\\
\midrule\endfirsthead
\toprule
\(g_3\)&Knot&Capped monodromy&Extension&Proof or status\\
\midrule\endhead
\bottomrule\endfoot
4 & \texttt{18nh\_01814106} & Pseudo-Anosov & Extension exists & Cor.~\ref{cor:four-native-ribbon-derivatives} \\
4 & \texttt{18nh\_01872227} & Pseudo-Anosov & Open & Truncated checks \\
4 & \texttt{18nh\_04892103} & Nonperiodic; type open & Open & \(C_4(\mathbb{Z})\), one point \\
4 & \texttt{18nh\_10190577} & Nonperiodic; type open & Obstructed & Prop.~\ref{prop:ar-two-negative} \\
4 & \texttt{19nh\_000616024} & Pseudo-Anosov & Extension exists & Props.~\ref{prop:ar-616024}, \ref{prop:616024-unlink-derivative} \\
4 & \texttt{19nh\_000889975} & Pseudo-Anosov & Extension exists & Cor.~\ref{cor:four-native-ribbon-derivatives} \\
4 & \texttt{19nh\_009668884} & Pseudo-Anosov & Extension exists & Props.~\ref{prop:ar-more-positive}, \ref{prop:9668884-unlink-derivative} \\
4 & \texttt{19nh\_019331276} & Nonperiodic; type open & Open & Truncated checks \\
4 & \texttt{19nh\_019761670} & Pseudo-Anosov & Extension exists & Props.~\ref{prop:ar-more-positive}, \ref{prop:19761670-unlink-derivative} \\
4 & \texttt{19nh\_032455745} & Nonperiodic; type open & Obstructed & Prop.~\ref{prop:ar-two-negative} \\
5 & \texttt{18nh\_00000601} & Pseudo-Anosov & Extension exists & \cite[\S3.2]{OliveiraSmithDG} \\
5 & \texttt{19nh\_029859281} & Pseudo-Anosov & Extension exists & Cor.~\ref{cor:four-native-ribbon-derivatives} \\
7 & \texttt{19nh\_000458099} & Pseudo-Anosov & Open & Truncated checks \\
\end{longtable}}

\begin{proposition}\label{prop:ar-616024}
For \(K=\texttt{19nh\_000616024}\), the closed monodromy extends over a
genus-four handlebody. The knot bounds a smooth fibered handle-ribbon
disk in a smooth homotopy four-ball, and a locally flat homotopy-ribbon
disk in the standard topological four-ball. In particular
\(\topg(K)=0\), and the disk also gives the integral
Alexander-homology-ribbon condition. This does not determine smooth
sliceness in the standard smooth four-ball.
\end{proposition}

\begin{proof}
Use the marked three-generator exterior presentation in the electronic
certificate. Taking a stable letter of meridional degree one,
Reidemeister--Schreier rewriting gives the fiber generators
\(a_j,b_j\), indexed by \(j\in\mathbb Z\), with the deck action
shifting both subscripts by one. The capped fiber adds the preferred
longitude relation to the fiber presentation. The stable letter
differs from the marked meridian by a fiber element, whose conjugation
does not change a normal orbit kernel.

Impose the entire shift orbit of \(b_0a_1^{-1}\); equivalently set
\(b_j=a_{j+1}\) for all \(j\). After this substitution, one cyclically
reduced relator becomes
\[
 a_1a_0^{-1}a_2^{-3}a_1^3a_{-1}a_0^{-2}a_2^3
 a_0a_1^{-2}a_3^{-1}a_1.
\]
Its two extreme letters \(a_3,a_{-1}\) each occur exactly once.
The other relator and the preferred longitude freely reduce to the
identity after eliminating \(a_3\) by this relation, as checked in the
certificate. The translated relations do the same at every index.
Consequently the orbit quotient is freely generated by
\(a_{-1},a_0,a_1,a_2\): starting with these four, solve the displayed
relation and all its translates recursively forward and backward.
This also defines the inverse map from the infinite presentation,
so there are no residual relations. The proof needs only the normal
orbit quotient, not simplicity of its initial orbit word. As a
separate check, the certificate realizes the word by an embedded
curve in a marked 16-gon for the capped fiber.

For completeness, an epimorphism from the fundamental group of a
closed genus-\(g\) surface onto \(F_g\) realizes a handlebody kernel.
Represent it by a map to a rose, transverse to a point in each
open edge. The inverse-image curves give a dual graph, through which
the epimorphism factors (the target cut at the chosen points is a
tree). This graph therefore has rank at least \(g\). The curves dual
to the edges off a spanning tree have connected complement and are
disjoint, so their number is at most \(g\). They form a full cut
system in the kernel. Attaching meridian disks along it gives a
handlebody with quotient \(F_g\), and the induced epimorphism
\(F_g\twoheadrightarrow F_g\) is an isomorphism. In our case the
monodromy preserves the kernel by construction. Its image of the
meridian cut system therefore also bounds a cut system of disks
in the handlebody, by the disk theorem and disjointness of the
meridians. Extending over the cut-open ball gives the handlebody
extension.

Apply the Casson--Gordon handlebody-extension construction
\cite[Theorem~5.1 and Corollary~5.4]{CGLoop}, equivalently the
compression to the unknot in~\cite[Theorem~1.7]{KAR}. This yields a
smooth disk in a homotopy four-ball whose exterior has a handlebody
fibration and a handle decomposition with handles of index at most
two. In the topological category the homotopy ball is standard
by the topological four-dimensional Poincar\'e and locally flat
Schoenflies theorems after capping off its boundary; a boundary
discrepancy extends across the standard ball. The knot exterior
maps onto the disk exterior group, hence induces an epimorphism on
integral Alexander modules by the same argument as in
Proposition~\ref{prop:dg-positive-ribbon}.
\end{proof}

The electronic certificate \path{certificates/AR_19nh000616024_Extension.zip}\hyperlink{dg-replay-A0004}{\textsuperscript{\scriptsize\sffamily A0004}}
contains the frozen presentation, the exact quotient and polygon
verifiers, and the census provenance. This is a positive compression
certificate, not an exhaustive enumeration of Type~1.3 curves.

\begin{proposition}\label{prop:ar-more-positive}
The capped monodromies of \texttt{19nh\_019761670} and
\texttt{19nh\_009668884} extend over genus-four handlebodies.
Each knot therefore bounds a handle-ribbon disk in a smooth homotopy
four-ball and a locally flat homotopy-ribbon disk in the standard
topological four-ball. In particular, both have \(\topg=0\) and satisfy
the integral Alexander-homology-ribbon condition. Smooth sliceness
in the standard smooth four-ball is not determined here.
\end{proposition}
\begin{proof}
For \texttt{19nh\_019761670}, the marked peripheral presentation
rewrites to a rank-eight free fiber group with basis \(x_1,\ldots,x_8\),
shift \(\phi\), and preferred longitude \(\ell\). The capped fiber has
the single additional relation \(\ell=1\). In the certificate
\path{certificates/AR_19nh019761670_Extension.zip}\hyperlink{dg-replay-A0005}{\textsuperscript{\scriptsize\sffamily A0005}}, the first word map
in \path{result1.json}\hyperlink{dg-replay-L291}{\textsuperscript{\scriptsize\sffamily L291}} fixes \(x_1,x_2,x_4,x_5\) as the target basis
and specifies the images of the other four generators. For example
\(x_3\mapsto x_2^{-1}x_1\) and \(x_6\mapsto x_5^{-1}x_4\).
The two other word maps give \(\beta,\beta^{-1}\) on that target basis.
Free reduction verifies \(q(\ell)=1\), \(q\phi=\beta q\) and
\(q\phi^{-1}=\beta^{-1}q\) on the source basis and both inverse
compositions on the target. Hence \(q\) descends to an epimorphism to
\(F_4\) with invariant kernel. The replay derives the shift and
longitude from the pinned marked presentation, not from a bare
Alexander polynomial.

For \texttt{19nh\_009668884}, write \(a_j,b_j,c_j\) for the three
shift families in the independently marked presentation. Define
\[
 c_j\longmapsto b_{j-2}^{2},\qquad
 a_j\longmapsto W_j=b_j^{-2}b_{j+1}^{-1}b_j^2 b_{j-1}b_j^{-2}
                b_{j+1}^{-1}b_{j+2},\qquad
 b_j\longmapsto b_j.
\]
Take as target the group on the \(b_j\) with the shifts of
\[
 W_0 b_1^2 b_0^{-1}b_1^{-2}b_0 b_{-1}^2 b_{-2}^{-1}
 b_{-1}^{-2}b_0 b_{-1}^3.
\]
The extreme indices \(-2,2\) occur once each. Forward and backward
elimination shows that the target is free on \(b_{-2},b_{-1},b_0,b_1\).
The exact word checks substitute these images into the three marked
relations and the preferred longitude, freely reducing each to the
identity in that target; they also check the two inverse shifts.
See \path{certificates/AR_9668884_and_889975_Replay.zip}\hyperlink{dg-replay-A0007}{\textsuperscript{\scriptsize\sffamily A0007}}, using only
the positive certificate for this assertion. The map is onto because
the images of the \(b_j\) include the target basis, and the formulas
commute with shift. Thus its kernel is invariant.

In both cases the co-rank and extension argument from
Proposition~\ref{prop:ar-616024} gives the handlebody extension.
The same Casson--Gordon construction and topological identification of
the homotopy ball give the first two conclusions. The disk-exterior
boundary map is onto on each fiber group and on the base circle, so the
knot-exterior group map is onto and respects meridional abelianization.
Restricting to the kernels of that abelianization and abelianizing gives
the asserted integral Alexander-module epimorphism.
\end{proof}

\begin{proposition}\label{prop:ar-two-negative}
The closed monodromies of \texttt{19nh\_032455745} and
\texttt{18nh\_10190577} do not extend over handlebodies. In particular,
neither knot is handle-ribbon in a smooth homotopy four-ball. This
argument does not exclude general locally flat sliceness.
\end{proposition}
\begin{proof}
A handlebody extension would give an equivariant epimorphism from the
capped fiber group to \(F_4\). On abelianizations its kernel is a
saturated, invariant Lagrangian. For each rational kernel the
torsion-free integral quotient is determined by saturation. The
epimorphism and the induced target automorphism would descend to every
lower-central quotient of \(F_4\).

The computation uses the peripheral-marked fiber relations and
preferred longitude. The images of orbit seeds and the target
automorphism generators have fixed degree-one terms. Orbit words with
abelianization the four basis columns can be set equal to the free
generators at each nilpotent stage: the resulting change of generators
is invertible since it is invertible on abelianization and hence on the
graded Lie ring generated in degree one. With lower terms fixed, the
degree-\(k\) corrections are central. Substitution in every marked
relation and in these gauge words therefore gives an exact linear
system for the central terms. The rational calculation uses logarithms
and the integral calculation uses ordered commutator coordinates.
We write \(Q_k\) for the rational class-\(k\) check and \(C_k\) for the
integral one.

Put \(p=t^2-t+1\). For \texttt{19nh\_032455745} the rational
invariant factors, read from the gcds of minors of the marked Alexander
presentation, give \(\mathbb Q[t]/(p)\oplus\mathbb Q[t]/(p^3)\).
A rank-four target is either split, of type \((p,p)\), or cyclic, of
type \(p^2\). In the split case the kernel must be the image of
multiplication by \(p\); its \(Q_2\) system is inconsistent.
In the cyclic case the first recorded image must generate: forcing
it into the noncyclic part while normalizing any generating image to
one is incompatible with the module relations. In this normalized
chart the Lagrangian condition is
\[
 a_0^2+3a_0a_1+\tfrac12 a_0+3a_1^2-\tfrac12=0.
\]
The rational parametrization
\((a_0,a_1)=(-1+h,uh)\), \(h=(3+6u)/(2+6u+6u^2)\),
misses only \((-1,1)\), which fails \(Q_3\).
On the parametrized chart, clear the indicated denominators and
eliminate the central columns over \(\mathbb Q[u]\).
The certificate produces a nonzero constant inconsistent residual
outside the rational pivot and normalization zeros
\(-1,-2/3,-1/3,0\). Direct substitution at all four leaves only
\(u=0\), that is \((a_0,a_1)=(1/2,0)\). At this point the integral
class-two lift in the stated gauge is unique. In the integral
class-three system of size \(160\times 140\), rows 2 and 22
(zero-based) sum to an even coefficient row with right side 239.
Hence the system has no integral solution.

For \texttt{18nh\_10190577} the rational module is cyclic of
annihilator \(p^4\), so the only rank-four quotient has annihilator
\(p^2\). The integral class-two solution in the fixed gauge is
again unique. In the \(140\times120\) class-three system, rows 17
and 21 (zero-based) sum to an even coefficient row with right side
\(2{,}531{,}567\), another contradiction. The electronic certificate
\path{certificates/AR8_Marked_Quotient_Replay.zip}\hyperlink{dg-replay-A0003}{\textsuperscript{\scriptsize\sffamily A0003}} supplies the input,
the rational chart replays, and the two independently collected
integral parity checks. The handlebody obstruction now follows
from the necessary epimorphism at the start of the proof.
\end{proof}

\paragraph{Limits of the fibered search.} These are the historical truncated quotient computations, which did not decide the handlebody extension for the three knots subsequently certified ribbon by Corollary~\ref{cor:four-native-ribbon-derivatives}. Their actual standard ribbon disks give handle-ribbon and homotopy-ribbon structures, and the fibered Casson--Gordon characterization then gives existence of the closed monodromy extensions. No integral lift to the free group is inferred from the truncated computations themselves. 
Before the full quotient check for \texttt{19nh\_032455745}, the
width-five search discarded all 5,909 tested compression candidates
in the fixed diagram. That bounded search alone did not prove
nonextension. In the following rows, \emph{survives modulo \(p\)}
means precisely that the recorded truncated equations have solutions
over the indicated reduction. It does not mean there is an integral
lift or a handlebody extension.
\begin{itemize}
\item \texttt{18nh\_01814106} and \texttt{18nh\_01872227} each have
two reciprocal-quartic branches. The first fails \(Q_3\) (rank
132 versus augmented rank 133); the second has an eight-parameter
integral class-three lattice and survives class five modulo 7 and 11.
Modulo 7 the numbers of surviving lower tuples are respectively
\(1/49\) and \(2401/2401\).
\item \texttt{19nh\_029859281}: one branch fails class three
modulo 11; the other has a unique integral class-three lift.
It survives class four modulo \(2,3,5,7,11,13\), and the surviving
branch in fact admits an integral class-four lift: the saved point
satisfies the \(1350\) integer equations in \(1200\) correction
coordinates obtained by the marked Magnus computation.
\item \texttt{19nh\_000458099}: one branch fails class two modulo
397. The other has an integral class-three lift, survives class
four modulo 2 and 3, and survives class five modulo 2. The last
check projects the degree-five residual to the eigenspaces over
\(\mathbb F_{128}\) of the action induced by abelianization and
tests the scalar central linear systems there. The tensor action
is semisimple; projecting onto the corresponding free Lie
eigenspaces preserves solvability because the right hand side
already lies in them. Consistency descends by linear algebra to
\(\mathbb F_2\). The separate replay is
\path{certificates/AR_458099_Through_Class5_Replay.zip}\hyperlink{dg-replay-A0006}{\textsuperscript{\scriptsize\sffamily A0006}}.
\item \texttt{18nh\_04892103}: a complementary chart fails \(Q_3\).
At the tested point in the main chart, the 16-parameter integral
class-three lattice admits an integral class-four lift. The
certificate checks all \(480\) integer equations in \(436\)
coordinates (420 class-four corrections and 16 lower parameters).
A separate degree-four Magnus substitution checks the longitude,
the defining relations, and the fixed basis words.
This does not settle the full chart or give an untruncated lift.
\item \texttt{19nh\_019331276}: the split target fails \(Q_3\).
One cyclic quotient passes \(Q_3\), but fails integral class three
by a parity condition. The cyclic family has not been exhausted.
\item \texttt{19nh\_000889975}: one branch fails \(Q_3\).
The other has integral class-four lifts. The preliminary mod-11
class-five exclusion is withdrawn: substituting the varied
automorphism into its iterates introduces quadratic terms already
in weight five. After restoring them, exactly one of the 121
parameter pairs extends modulo 11. The corrected test also gives
no exclusion at \(7,13,17,19,23,29\). These are not integral
class-five lifts. The corrected computation replaces the
preliminary mod-11 exclusion, but does not change the earlier
rational class-three exclusion of the other branch.
\end{itemize}

The two integral lifts are replayed in
\path{replay/class_four/}\hyperlink{dg-replay-L292}{\textsuperscript{\scriptsize\sffamily L292}}. In each case the certificate verifies the equality
\(Mx=b\) over \(\mathbb Z\), not merely solvability modulo the
tested primes. An integral class-four lift provides only a map to
the corresponding nilpotent quotient of the free group, not the
free-group epimorphism needed for the handlebody argument.

\subsection{A register of slice--ribbon candidates}
\label{app:slice-ribbon-register}
In the original D--G census through 19 crossings, smooth sliceness was
undecided for 11,383 prime knots and locally flat sliceness for 1,429
\cite[Theorems~1.1 and 1.9]{DG}. These sets overlap in 1,133 entries
\cite[Table~1]{SanoCensus}. After the 315 direct and 112 transferred
topological exclusions in this paper, 1,002 entries remained unresolved
before the positive constructions in Propositions~\ref{prop:ar-616024}
and~\ref{prop:ar-more-positive}. They reduce this count to 999 before
any additional propagation, without changing either nonsliceness count.
The subsequent four direct exclusions of Proposition~\ref{prop:phi6-two-lines}
leave 995 in this comparison. The 74 subsequent direct exclusions in
Proposition~\ref{prop:double-cover-complete} reduce this to 921,
without any additional ribbon transfer.

\paragraph{Alexander-homology ribbon status of Table 8.}
D--G explicitly exclude locally flat homotopy ribbonness for these 24 entries.
Their proof also excludes integral Alexander-homology ribbonness. For a
knot or locally flat disk exterior \(E\), put
\(A_E=H_1(\widetilde E;\mathbb Z)\) for its infinite cyclic cover.
The cyclic-cover exact sequence gives
\[
0\longrightarrow A_E/(t^m-1)A_E
 \longrightarrow H_1(E_m;\mathbb Z)
 \longrightarrow \mathbb Z\longrightarrow 0.
\]
The lift of the \(m\)-th meridian power maps to a generator of the
last term, and branched filling kills precisely that meridional class
in first homology. The branched-cover group thus identifies naturally
with the displayed quotient, both for the knot and for a bounding
disk. An integral Alexander epimorphism gives an epimorphism on
branched-cover first homology. This is the only use of homotopy
ribbonness in D--G's norm proof: a character vanishing on the invariant
kernel metabolizer extends to the disk cover with unchanged target.
The same failed norms therefore obstruct the weaker disk condition,
without a new norm computation~\cite[Theorem~3.12 and Table~8]{DG}.

\paragraph{Reading the register.}
Open means unresolved in the compared sources.
Locally flat nonsliceness implies smooth nonsliceness.
\textbf{L} means both locally flat disk-exterior conditions are obstructed.
\textbf{S} means a smooth ribbon-related obstruction (either a
homotopy-ribbon or a handle-ribbon obstruction, as specified
in the cited proof), without a conclusion in the locally flat category. Either excludes smooth
ribbonness. The fibered rows cite the supplemental November audit,
which uses the fibered Casson--Gordon criterion and nilpotent-quotient
calculations. The three marked \textbf{L}* also have separate project
certificates for the rational disk-exterior obstruction; these locally
flat upgrades are certificate references, not fresh replays or
consequences of the smooth fibered criterion alone. Nonslice rows
are retained for attribution and not counted in that category.

{\small\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}rlcccp{1.52in}@{}}
\caption{Slice--ribbon candidate register.}
\label{tab:ribbon-candidate-register}\\
\toprule
\(g_3\)&Knot&Locally flat&Smooth&Test&Source\\
\midrule\endfirsthead
\toprule
\(g_3\)&Knot&Locally flat&Smooth&Test&Source\\
\midrule\endhead
\bottomrule\endfoot
2 & \texttt{17nh\_0000497} & Open & Open & L & Prop.~\ref{prop:cohort-ribbon} \\
2 & \texttt{17ns\_29} & Open & Nonslice & L & Prop.~\ref{prop:cohort-ribbon}; D--G Thm.~6.2 \\
2 & \texttt{18nh\_00000957} & Open & Open & L & Prop.~\ref{prop:cohort-ribbon} \\
2 & \texttt{19nh\_000000055} & Nonslice & Nonslice & L & Prop.~\ref{prop:cohort-ribbon}; Thm.~\ref{thm:055-top-rho} \\
2 & \texttt{19nh\_000006042} & Open & Open & L & Prop.~\ref{prop:cohort-ribbon} \\
2 & \texttt{19nh\_000021904} & Open & Open & L & Prop.~\ref{prop:cohort-ribbon} \\
2 & \texttt{19nh\_000148734} & Open & Open & L & Prop.~\ref{prop:cohort-ribbon} \\
2 & \texttt{19ns\_244} & Open & Nonslice & L & Prop.~\ref{prop:244-real} \\
3 & \texttt{19nh\_001561948} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:g3-sixty-two} \\
3 & \texttt{19nh\_001746199} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:g3-sixty-two} \\
3 & \texttt{19nh\_001785287} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
4 & \texttt{18nh\_00068958} & Open & Open & L* & Fibered audit \\
4 & \texttt{18nh\_00251375} & Open & Open & L & Fibered audit; Prop.~\ref{prop:projected-pq-class3-native} \\
4 & \texttt{18nh\_00446655} & Nonslice & Nonslice & L & Prop.~\ref{prop:three-norm546}; Thm.~\ref{thm:tower-r25-22} \\
4 & \texttt{18nh\_00584034} & Open & Open & L & Fibered audit; Prop.~\ref{prop:projected-pq-class3-native} \\
4 & \texttt{18nh\_09292518} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:0929-full-rho} \\
4 & \texttt{19nh\_000054314} & Nonslice & Nonslice & S & Fibered audit; Thm.~\ref{thm:marked-linking-eight} \\
4 & \texttt{19nh\_000107587} & Nonslice & Nonslice & S & Fibered audit; Thm.~\ref{thm:marked-linking-eight} \\
4 & \texttt{19nh\_000130563} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:cyclic-phi6-SR3} \\
4 & \texttt{19nh\_000130564} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:cyclic-phi6-SR3} \\
4 & \texttt{19nh\_000941086} & Nonslice & Nonslice & L* & Fibered audit; Thm.~\ref{thm:AB-phi12-common} \\
4 & \texttt{19nh\_003772023} & Nonslice & Nonslice & L & Prop.~\ref{prop:three-norm546}; Thm.~\ref{thm:tower-r25-22} \\
4 & \texttt{19nh\_010449461} & Nonslice & Nonslice & L* & Fibered audit; Thm.~\ref{thm:AB-phi12-common} \\
4 & \texttt{19nh\_015088058} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:cyclic-phi6-SR3} \\
4 & \texttt{19nh\_020746102} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:cyclic-phi6-SR8} \\
4 & \texttt{19nh\_035320248} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
4 & \texttt{19nh\_055867647} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
4 & \texttt{19nh\_080376121} & Nonslice & Nonslice & S & Fibered audit; Prop.~\ref{prop:double-cover-complete} \\
4 & \texttt{19nh\_150081216} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
5 & \texttt{17nh\_0630889} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
5 & \texttt{18nh\_13798702} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:split-phi6-SR4-higher}; Cor.~\ref{cor:split-private8-three} \\
5 & \texttt{18nh\_25872205} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
5 & \texttt{19nh\_026824671} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
5 & \texttt{19nh\_032393076} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:split-phi6-SR4-higher}; Cor.~\ref{cor:split-private8-three}; Cor.~\ref{cor:split-order8-pair} \\
5 & \texttt{19nh\_035487682} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
5 & \texttt{19nh\_068872115} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:split-phi6-0688} \\
5 & \texttt{19nh\_083547570} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:split-phi6-SR4-higher}; Cor.~\ref{cor:split-private8-three}; Cor.~\ref{cor:split-order8-pair} \\
5 & \texttt{19nh\_109593374} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
5 & \texttt{19nh\_144186248} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
5 & \texttt{19nh\_169852405} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:higher-both} \\
6 & \texttt{17nh\_4549325} & Nonslice & Nonslice & L & Prop.~\ref{prop:three-norm546}; Thm.~\ref{thm:tower-r25-22} \\
6 & \texttt{19nh\_144186247} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:marked-linking-eight} \\
6 & \texttt{19nh\_146789683} & Nonslice & Nonslice & L & D--G Table~8; Thm.~\ref{thm:split-phi6-SR4-higher} \\
\midrule
\multicolumn{6}{l}{Subsequent projected class-three candidates (not in the original 56)}\\
3 & \texttt{19nh\_000367812} & Nonslice & Nonslice & L & Prop.~\ref{prop:367812-three-primary} \\
4 & \texttt{18nh\_00024996} & Open & Open & L & Prop.~\ref{prop:projected-pq-class3-native} (new) \\
4 & \texttt{19nh\_000153392} & Open & Open & L & Prop.~\ref{prop:projected-pq-class3-native} (new) \\
4 & \texttt{19nh\_000730991} & Open & Open & L & Prop.~\ref{prop:projected-pq-class3-native} (new) \\
4 & \texttt{19nh\_002774413} & Open & Open & L & Prop.~\ref{prop:projected-pq-class3-native} (new) \\
\end{longtable}}
\noindent
Before the tower refinement there were 30 locally flat and 33 smooth
candidates in this register; Theorem~\ref{thm:tower-r25-22} removes three,
leaving 27 and 30, respectively. Theorem~\ref{thm:marked-linking-eight} removes eight further rows, two of which are in the smooth-only obstruction register, leaving 21 and 22 within this register. The earlier smooth count was 34. No open row in the table occurs in the Sano,
Grlj or Dunfield--Lipshitz--Sch\"utz smooth-nonslice lists used in this
comparison~\cite{SanoCensus,Grlj,DLSLocal}. The counts are restricted to
the stated sources.

\paragraph{Further archive leads.}
Six additional rows carry the archived HKL ribbon flag but are not
in D--G Table~8. All six were already smoothly nonslice in D--G.
Theorem~\ref{thm:g3-sixty-two} excludes locally flat sliceness for
\texttt{19nh\_003819949},\allowbreak \texttt{19nh\_003969709} and
\texttt{19nh\_003969710}. Corollary~\ref{cor:val1-new-direct}
also excludes \texttt{19nh\_081726306}, which is included
once in the new group of 30. The remaining two,
\texttt{18nh\_17655011} and \texttt{19nh\_005430557},
are locally flat leads, not included in the counts above
pending individual obstruction checks.

\paragraph{The zero-surgery case.}
The record for \(K_G=\texttt{18nh\_00000601}\) is positive for both
locally flat ribbon conditions by Proposition~\ref{prop:dg-positive-ribbon}.
It is not part of the obstruction register. Smooth ribbonness in the
standard four-ball does not follow from that proposition.

The identifier join, literature comparisons, and fibered evidence
are in \path{replay/ribbon_candidates/}\hyperlink{dg-replay-L293}{\textsuperscript{\scriptsize\sffamily L293}}. The join checks status
and provenance, not each original geometric or algebraic obstruction.

\subsection{Additional slice--ribbon candidates from the 725-row screen}
\label{app:ribbon-census-725}
The 725-row screen and subsequent refinements gave the following
\emph{historical} sequence of candidate-register counts. This
sequence precedes later additions and reconciliations; it is not the
current register.
\begin{center}
\small
\begin{tabular}{@{}p{.70\linewidth}rr@{}}
\toprule
Historical milestone & Locally flat & Smooth\\
\midrule
Before the 725-row screen & 27 & 34\\
After the 24 disjoint rows below & 51 & 58\\
After the completed double-cover screen & 50 & 56\\
Three locally flat upgrades (Proposition~\ref{prop:three-norm546}) & 53 & 56\\
Theorem~\ref{thm:tower-r25-22} (removes 22 from both) & 31 & 34\\
Theorem~\ref{thm:marked-linking-eight} & 25 & 26\\
Theorem~\ref{thm:055-fourfold-lattice} (smooth only) & 25 & 25\\
Theorem~\ref{thm:0929-full-rho} & 24 & 24\\
Theorem~\ref{thm:055-top-rho} (locally flat only) & 23 & 24\\
Theorem~\ref{thm:split-phi6-0688} (one from both) & 22 & 23\\
Theorem~\ref{thm:cyclic-phi6-SR3} (three from both) & 19 & 20\\
Theorem~\ref{thm:AB-phi12-common} (removes $A,B$ from both) & 17 & 18\\
Theorem~\ref{thm:split-phi6-SR4-higher} (four from both) & 13 & 14\\
Theorem~\ref{thm:cyclic-phi6-SR8} (one from both) & 12 & 13\\
\bottomrule
\end{tabular}
\end{center}
At the double-cover step, \texttt{19nh\_080376121} leaves the
smooth register and \texttt{18nh\_13704417} leaves both
shortlists. For the present candidate register, see the current overview
and the later reconciled counts; the table above describes the
sequence at that historical stage only.

The extra handle-ribbon exclusions for \texttt{18nh\_10190577}
and \texttt{19nh\_032455745} are already represented in the 24-row
table and are not counted twice. The three positive fibered rows
are outside both lists; no smooth nonribbon obstruction is claimed
for them. We retain the original 24 obstruction rows and update
their sliceness entries. The tests in
Proposition~\ref{prop:ribbon-census-725} exclude both locally flat
ribbon conditions: \textbf{N} denotes the three-fold
\(2\)-primary norm obstruction, and \textbf{B} the rational
class-three obstruction. (T) marks the subsequent tower
nonsliceness result of Theorem~\ref{thm:tower-r25-22}. A dagger marks an additional handle-ribbon
obstruction in Proposition~\ref{prop:ar-two-negative}.

{\small
\begin{longtable}{@{}rlccc@{}}
\caption{The 24 additional ribbon-obstruction rows, with current sliceness status.}
\label{tab:ribbon-census-24}\\
\toprule
\(g_3\)&Knot&Locally flat sliceness&Smooth sliceness&Test\\
\midrule\endfirsthead
\toprule
\(g_3\)&Knot&Locally flat sliceness&Smooth sliceness&Test\\
\midrule\endhead
\bottomrule\endfoot
3 & \texttt{18nh\_00341340} & Open & Open & B \\
3 & \texttt{19nh\_000084344} & Open & Open & B \\
3 & \texttt{19nh\_000132172} & Open & Open & B \\
3 & \texttt{19nh\_003185119} & Open & Open & B \\
4 & \texttt{18nh\_00453542} & Nonslice & Nonslice & N (T) \\
4 & \texttt{18nh\_02167939} & Nonslice & Nonslice & N (T) \\
4 & \texttt{18nh\_04244855} & Nonslice & Nonslice & N (T) \\
4 & \texttt{18nh\_10190577} & Nonslice & Nonslice & N$^{\dagger}$ (T) \\
4 & \texttt{18nh\_23984091} & Nonslice & Nonslice & N (T) \\
4 & \texttt{18nh\_30858445} & Nonslice & Nonslice & N (T) \\
4 & \texttt{19nh\_019331276} & Nonslice & Nonslice & N (T) \\
4 & \texttt{19nh\_032455745} & Nonslice & Nonslice & N$^{\dagger}$ (T) \\
4 & \texttt{19nh\_112788138} & Nonslice & Nonslice & N (T) \\
5 & \texttt{18nh\_04244856} & Nonslice & Nonslice & N (T) \\
5 & \texttt{18nh\_13704417} & Nonslice & Nonslice & N \\
5 & \texttt{18nh\_18937189} & Nonslice & Nonslice & N (T) \\
5 & \texttt{18nh\_23354387} & Nonslice & Nonslice & N (T) \\
5 & \texttt{19nh\_077089175} & Nonslice & Nonslice & N (T) \\
5 & \texttt{19nh\_112788137} & Nonslice & Nonslice & N (T) \\
5 & \texttt{19nh\_192006871} & Nonslice & Nonslice & N (T) \\
5 & \texttt{19nh\_192006872} & Nonslice & Nonslice & N (T) \\
6 & \texttt{19nh\_073690595} & Nonslice & Nonslice & N (T) \\
6 & \texttt{19nh\_115271018} & Nonslice & Nonslice & N (T) \\
6 & \texttt{19nh\_115271019} & Nonslice & Nonslice & N (T) \\
\end{longtable}}

For the other 701 knots, \path{replay/not_excluded_701.csv}\hyperlink{dg-replay-L294}{\textsuperscript{\scriptsize\sffamily L294}}
records the identifier, Seifert genus, and both test dispositions.
These are the frozen screen records: Propositions~\ref{prop:ar-616024}
and~\ref{prop:ar-more-positive} now prove locally flat sliceness for
three of these 701 knots. Two of the 24 rows in
Table~\ref{tab:ribbon-census-24} also have a separate handle-ribbon
obstruction (Proposition~\ref{prop:ar-two-negative}); their sliceness
entries have since been settled by Theorem~\ref{thm:tower-r25-22}.
In 227 rows both computations were run without detecting an
obstruction, in 358 only the norm computation, and in 15 only the
class-three computation. In 101 neither calculation gave a test
verdict: there were no relevant \(2\)-primary characters and the
implemented class-three method did not apply or did not resolve
its quotient-map normalization. In particular, \emph{not excluded}
is not synonymous with \emph{passed both tests}. The complete
725-row table, exact obstruction certificates, and separate
marked-presentation replays are bundled in
\path{replay/DG_Ribbon_Obstruction_Census_725.zip}\hyperlink{dg-replay-A1712}{\textsuperscript{\scriptsize\sffamily A1712}}.
The pinned roster join and the certificate computations have
separate replay instructions in the accompanying README.

The independent real gauge-theoretic obstruction of Proposition~\ref{prop:244-real}
removes \texttt{19ns\_244} from the smooth shortlist only.

The projected rank-two class-three criterion in
Proposition~\ref{prop:projected-pq-class3-native}
upgrades \texttt{18nh\_00251375} and \texttt{18nh\_00584034}
from the smooth-only ribbon-obstruction roster to the locally
flat homotopy-ribbon and integral Alexander-homology-ribbon
obstruction rosters. Both ordinary sliceness questions remain open;
they were already in the smooth shortlist. This does not change
the historical 56-knot search population. 
All current smooth candidates
belong to the locally flat obstruction shortlist; the two additional
locally flat-only entries are \texttt{17ns\_29} and \texttt{19ns\_244},
which are smoothly nonslice. 
The five additional
rows explicitly marked as new in Table~\ref{tab:ribbon-candidate-register} are outside that population; at the time of that addition all five were slice-undecided
in both categories and had both locally flat disk-exterior
conditions excluded by the projected obstruction. The marked three-primary obstruction has now resolved $19nh_{000367812}$ as topologically and smoothly nonslice; the updated register lists any later changes.

\paragraph{Scope of the current shortlists.}
The 16 smooth and 18 locally flat candidates (16 common members) are
the unresolved rows for which the stated obstruction registers supply
a ribbon-related exclusion, not an exhaustive list of all possible
counterexamples among the prime knots through 19 crossings. The
two further historical archive leads above were already smoothly nonslice and
are not added to the smooth shortlist; their individual locally flat
obstruction certificates remain to be verified. The separate positive
roster of 9,347 smooth-open knots in the pinned comparison has an
actual locally flat disk with both surjections, not necessarily a
smooth disk. The frozen 701 non-detection records above likewise do
not certify either ribbon condition. The $K_G$ entry is a separate
positive locally flat case.

\subsection{Crossed-face ribbon searches on the original 56 smooth candidates}
\label{app:crossed-face-56}
The frozen 56-knot smooth roster contains 52 knots for which both locally flat
ribbon conditions were excluded and four further knots for which
smooth homotopy ribbonness was excluded without settling integral
Alexander-homology ribbonness. The historical count of 53 in the locally flat
shortlist is a different count: it includes one knot already known
to be smoothly nonslice. The later tower refinement removes 22
from both counts, and the marked-linking refinement removes another eight; this subsection records the original search scope.

For an oriented ribbon concordance from \(L\) to \(U\), the
upper exterior surjects onto the concordance exterior on
\(\pi_1\), and hence on integral Alexander modules
\cite{FriedlPowellRibbon}. Gluing to a disk exterior for \(L\)
preserves the respective surjection from the upper exterior:
use van Kampen for \(\pi_1\), and the Mayer--Vietoris sequence
in the infinite cyclic cover for the module. The three covered
exteriors in the gluing have connected infinite cyclic covers,
so their \(H_0\) term creates no extra generator.
Thus existence of the indicated disk passes from lower to
upper, and an obstruction on the upper passes to the lower.
An obstruction on a lower does not by itself obstruct an upper.
Ordinary sliceness and four-ball genus, in contrast, agree at the
two ends of any concordance in the corresponding category.

This is why we search above a candidate even when it is known not
to be homotopy ribbon: the obstruction on \(L\) does not itself
rule out a homotopy-ribbon or even a ribbon disk for \(U\). If a
smooth ribbon disk for \(U\) is found, gluing it to the reversed
concordance gives a smooth slice disk for \(L\) in the standard
four-ball. The reversed concordance need not be ribbon, so this
construction would not establish ribbonness of \(L\).

We verified 112 first legs with a candidate as the lower knot.
For each of the historical 56 candidates there is a constructed upper
whose Jones breadth gives a crossing-number lower bound in
\([21,28]\). This is not a minimal diagram determination and
does not preclude finding a different upper through nineteen
crossings. In the bounded D--G-style band search, the one-band
pilot (3,360 routes), two-band sweep
on 1,487 signed upper diagrams, and three-band pilot on
56 representative uppers detected no terminal full unlink.
The complementary test allows a knotted terminal component:
among 2,400 tried outlets, 119 explicit two-death movies were
verified. Of those, 42 returned to the starting knot and 77
returned to an already recorded member of its constructed
upper family. No genuinely new lower was certified; 37
outlets passed the necessary algebraic tests but remained open
at the geometric cap. No new ribbon disk or classification
follows. These are bounded searches in specified diagrams;
they do not exclude other ribbon movies or smooth concordances.
The signed inputs, trials and replay commands are in
\path{Ribbon_56_Crossed_Face_Final_Replay.zip}\hyperlink{dg-replay-A2125}{\textsuperscript{\scriptsize\sffamily A2125}}.

In a later targeted lower-endpoint continuation,
19 of the 37 historical cap-open outlets belong
to the then-current smooth-open roster.
We reran the actual archived band paths with
a stronger cap simplification and verified
two-death completion for all nineteen.
The cap-completed endpoints are distributed as follows:
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Originating lower knot family & Completed endpoints\\
\midrule
\texttt{17nh\_0000497} & 9\\
$K_*$ & 2\\
\texttt{19nh\_000021904} & 6\\
\texttt{19nh\_000148734} & 2\\
\bottomrule
\end{tabular}
\end{center}
All have the respective original Alexander
polynomials, but equality of polynomials alone
does not identify a knot.
Exact diagram checks, explicit Reidemeister
sequences and bidirectional Reidemeister
search verify 18 oriented returns to the
original knot. The nineteenth has the same
underlying diagram after allowing orientation
reversal; an oriented identity is not asserted
there. Thus these nineteen previously open
caps yield no genuinely new underlying lower
knot. This is a geometric completion result
and a bounded negative search outcome for
the original goal, not a failure to replay.
The original band, cap states, seeds and
identity receipts are retained in
\path{generalized4/reverse_lower/}\hyperlink{dg-replay-L295}{\textsuperscript{\scriptsize\sffamily L295}}.
Six marked trial links have one component
identified with a different census target.
Three arise from the recorded 43-crossing uppers
of \texttt{19nh\_000130563} and
\texttt{19nh\_000130564}, and three from the
27-crossing upper of the former.
The matched underlying targets are
\texttt{17nh\_0070601} and \texttt{16n829217}.
In each the other component is an unknot and the
linking number is zero. Neither fact provides a
splitting sphere. The marked PD exteriors admit
strict rational angle structures, on 49, 50, 49,
43, 39 and 42 ideal tetrahedra.
The exact certificate verifies positivity,
vertex angle sums of $\pi$, and edge sums of
$2\pi$. Irreducibility follows from
\cite[Corollary 4.6]{LackenbyWordHyperbolic}.
Thus none of the six links is split, excluding
an immediate split-component death.

There is a stronger obstruction to certain
multiband completions. Keep the matched component
as a product cylinder. A subsequent ribbon
movie fissioning and capping only the unmatched
component would supply a disk in the product of
the matched knot exterior with an interval,
forcing the unmatched curve to be nullhomotopic
in that exterior. To test this, meridionally fill
the unmatched cusp and use its marked longitude
in the resulting knot group. For all six links,
the exact Wirtinger relations admit a finite affine
representation over $\mathbb F_7[\epsilon]/(\epsilon^2)$,
at scalar root three, in which this longitude has
multiplier one and nonzero translation.
The raw diagram translations are respectively
$5\epsilon,6\epsilon,4\epsilon,5\epsilon,\epsilon,5\epsilon$
in the archived line order. A separate reconstruction
from the filled marked group verifies all the
relators and again sends the longitude to a
nonidentity element; the nonzero translation
coefficient depends on the chosen basis.
The full marked birth--fusion and fission paths,
strict angles, finite representations,
and standalone replay for all six are in
\path{Six_Fixed_Target_Cap_Route_Replay_R2.zip}\hyperlink{dg-replay-A2133}{\textsuperscript{\scriptsize\sffamily A2133}}.
The independent replay recomputes the presentations
and all six witnesses successfully.
These results exclude every cap along these fixed
target cylinders, regardless of additional bands
on the unmatched component alone. They give no
obstruction to another movie that also modifies
the matched component, no general concordance
obstruction, and no new sliceness conclusion.
No new concordance edge follows.

The extended sweep covers all 86 active
upper records for the then-23 remaining smooth-open
lower identifiers at this stage.
It tested 6,880 first and 17,125 second
fissions, with respectively 1,317 and
1,908 zero-linking outcomes.
Twenty-seven capped endpoint records were
obtained. Exact signed diagram and oriented
peripherally marked combinatorial exterior
identifications settle all ten of the
shorter endpoint records: nine return to
the original or previously recorded upper,
and the remaining one is the old square-knot
stabilization of $A$, verified by diagrammatic
connected-sum splitting into opposite trefoils
and a marked identity of its middle factor.
A separate comparison of 56 distinct
Jones-matched endpoint diagrams identified
all of them exactly with their original
source. A Jones or numerical exterior
match alone was not used as an identity proof.
The standalone verification checks 66
exact certificates. One corrupt historical
JSONL row is explicitly incomplete; its
other 27 valid first records were recovered
and searched, with no additional target.
The complete bounded search, exact movies,
marked identities and source hashes are in
\path{DG_Lower_Ribbon_Broad_Search_R3.zip}\hyperlink{dg-replay-A1512}{\textsuperscript{\scriptsize\sffamily A1512}}.
The changed-target continuation on the three
earlier matched links additionally tried
1,800 fissions of the matched component and
4,800 third fissions of retained states,
with 577 zero-linking events and 450 global
simplifications, but no capped lower or
ribbon disk. This bounded negative result
is not the fixed-target longitude obstruction:
those additional movies did modify
the target itself.

A fresh target-directed sweep of thirty upper records
tested 32,399 bands, with 5,536 zero-linking outcomes
and fourteen Jones-polynomial leads. Exact marked
component identification established eight of these
leads, including a component of type $6_1$ and seven
routes with a component of type \texttt{16n829217}.
The other six identifications remain unresolved.
In all eight verified cases the complementary
component has nontrivial peripheral obstruction
for the proposed cap with the matched target
held fixed, verified via finite affine or
permutation quotients. Thus none of these eight
particular fixed-target routes supplies a cap.
This does not exclude a different band movie,
a cap after modifying the target, or sliceness.
The six earlier and eight new routes represent
nine distinct marked link families, not fourteen
independent isotopy types.
The source movies, marked identities, quotient
relations, exact witnesses and replay are in
\path{DG_Fresh_Target_Cap_Routes_R4.zip}\hyperlink{dg-replay-A1321}{\textsuperscript{\scriptsize\sffamily A1321}}.

The subsequent target-preserving variants tested
2,294 signed crossing masks and twist choices:
311 had zero linking, 34 had exact isolated
component matches, representing twelve marked
link families (ten new relative to the preceding
family index). Each of the twelve has a
nontrivial finite-quotient peripheral witness
excluding the indicated fixed-target cap.
The thirty second-fission lanes tested 37,583
bands, with 3,875 zero-linking outcomes and
seven Jones leads. One exact identification,
the knot $K13n65$ on a three-component route,
was checked with a nontrivial longitude
in $A_5$; the proposed cap with that target
fixed is excluded. Its known locally flat
sliceness and smooth nonsliceness therefore
do not transfer along this incomplete route.
The other six Jones leads lack exact identity.
For nine rank-compatible all-unit-Alexander
two-component first prefixes, exact strict
angle structures establish nonsplitting.
These exclude the direct split-link capping
construction, not arbitrary disjoint locally
flat disks. Fifteen other unit-Alexander
prefixes fail the generic colored Fox
rank condition for strong sliceness.
The latter condition follows from the
rational homology of a disk exterior with
$m$ components: augmentation gives vanishing
higher twisted homology, Euler characteristic
gives first twisted dimension $m-1$, and
duality and acyclic zero-surgery filling
give the same dimension for the link exterior.
It applies to the specified pure-fission/death
continuations capped on each component separately.
A forward pilot from twelve named alternatives
tested 46,315 fusions after 184 verified births,
with no Jones match to the certified upper family.
Further changed-target trials on the six matched
families gave no capped endpoint.
The 22 standalone exact route/angle verifications
and these bounded searches are in
\path{DG_Extended_Lower_Ribbon_R5.zip}\hyperlink{dg-replay-A1276}{\textsuperscript{\scriptsize\sffamily A1276}}.

A focused continuation for \texttt{17nh\_0000497}
recovered a particular two-fission prefix with one
already verified cap. The residual 22-crossing
two-component link has both components individually
unknotted and passes the generic Fox-rank test.
It is not split (certified strict angle structure).
More strongly, the twofold branched cover over
either component has nonzero pairwise linking
of the two lifts of the other component, of
absolute value four. The threefold covers
give absolute off-diagonal values seven
and two, respectively. Two independent
marked Reidemeister--Schreier abelianizations,
one from the signed native PD and one from
the marked exterior, agree in absolute value;
an overall orientation convention is irrelevant.

If these components bounded disjoint locally flat
disks, the prime-power cyclic branched cover
over either disk would be a mod-prime homology
ball. Indeed, the relative meridian-circle
chain complex of the disk exterior is mod-prime
acyclic, and the finite cyclic group algebra's
augmentation-ideal filtration preserves that
acyclicity in prime-power degree. Branched
filling then kills the lifted meridian and gives
the mod-prime homology ball. Since the components
have linking zero, the other disk would lift
to disjoint disks, whose boundary linking must
vanish in this rational homology sphere.
The computed nonzero linking is a contradiction
for that particular strong-slice prefix.
It excludes the specified pure-fission/death
continuation, not all ribbon concordances
or sliceness of the original lower knot.
The four independently replayed exact
covering-link certificates and the actual
marked movie are in
\path{DG_17nh_0000497_Covering_Link_R6.zip}\hyperlink{dg-replay-A0134}{\textsuperscript{\scriptsize\sffamily A0134}}.

\paragraph{Arbitrary terminal-knot routes.}
The same covering-link method can be used when a reverse
ribbon movie is intended to end in an unknown knot, rather
than the unknot. The following necessary conditions do
not require the terminal knot to be slice.
\begin{lemma}[Necessary route conditions for a pure fission/death movie]\label{lem:arbitrary-terminal-fission}
Let $L=L_1\cup\cdots\cup L_m\subset S^3$ be an oriented link with
pairwise linking numbers zero. Suppose a movie from $L$ to a single
knot $K'$ consists entirely of oriented fission saddles, isotopies,
and deaths of geometrically split unknotted components (no births and no
merging saddles). Then the following conditions hold.
\begin{enumerate}
\item The generic multivariable Alexander module of $L$ has
$\mathbb Q(t_1,\ldots,t_m)$-dimension $m-1$. In particular, if a $r\times g$ Wirtinger Fox matrix is used with its actual $m$ component
labels, its generic rank must be $g-m$, where $g$ is the number of Wirtinger generators.
\item There is a unique initial ancestor $L_a$ of $K'$. For every
prime power $d=p^k$, the lift of the remaining components of $L$ in the
$d$-fold cyclic branched cover $\Sigma_d(L_a)$ is a link of $d(m-1)$
components, with all pairwise rational linking numbers zero.
Consequently a nonzero such linking number rules out $a$ as an ancestor
of a terminal knot. If all initial ancestor choices are ruled out,
the marked prefix admits no continuation by a pure fission/death movie
to any knot.
\end{enumerate}
\end{lemma}
\begin{proof}
Fission saddles split connected components and do not join distinct
initial ancestors. Their oriented cobordisms are pairs of pants.
With the indicated deaths, the surface belonging to the ancestor
of the terminal knot is an annulus; all other ancestral surfaces are
disks. Delete the final death of each nonterminal ancestor and retain
its isolated unknot in a ball disjoint from all subsequent movie
operations. Such balls may be moved away from the compact support of
the remaining isotopies and saddles. This replaces each disk by an
annulus and gives a link concordance to the split link
$K'\sqcup U^{\sqcup(m-1)}$.
The link-concordance exterior is an ordinary homology cobordism
between the two link exteriors, identifying the meridian variables.
For its relative finite cellular chain complex over
$\mathbb Q[t_1^{\pm1},\ldots,t_m^{\pm1}]$, tensoring with the augmentation
gives an acyclic complex. The rank of each differential over the
fraction field is at least its augmented rank. Since the sum of
adjacent ranks is bounded by the chain dimension, augmented acyclicity
implies fraction-field acyclicity. Hence both link exteriors have the
same generic Alexander module dimension. The split link on the upper
end has dimension $m-1$ (the knot exterior has trivial generic
Alexander module and the additional free factors supply the remaining
generators). This proves (1). A specialized matrix minor of rank greater
than $n-m$ is therefore already an obstruction; rank at most $n-m$ after
specialization is only non-detection.

For (2), retain the actual deaths. Branch $S^3\times I$ over the
ancestor annulus $A$ joining $L_a$ to $K'$. The annulus exterior is a
homology cobordism between the two knot exteriors. Its $d$-fold cyclic
cover is a mod-$p$ homology cobordism: the relative lifted cellular
chain complex over $\mathbb F_p[C_d]$ has a finite filtration by the
nilpotent augmentation ideal, each graded quotient being the
acyclic augmented complex. Filling the branched annular neighborhoods
along their product boundaries preserves the relative homology
equivalences by Mayer--Vietoris. Thus the cyclic branched cover of
the annulus is a mod-$p$ homology cobordism, in particular a rational
homology cobordism between the two rational homology spheres
$\Sigma_d(L_a)$ and $\Sigma_d(K')$. The other initial ancestral disks
are disjoint from $A$, and since a disk is simply connected, each has
$d$ disjoint lifts. Their boundary knots are the indicated lifted
components. Rational linking numbers of two boundary knots that bound
disjoint disks in a rational homology cobordism vanish (compute them
by rational bounding chains and use that $H_2$ of the cobordism is
zero over $\mathbb Q$). This proves (2).
\end{proof}
\begin{remark}
The lemma concerns the marked prefix, not arbitrary slicing constructions
for the original knot. It assumes the subsequent movie has only
fissions and geometrically justified deaths. For merely a hypothetical
strong slice system, the same argument branching over a disk gives a
mod-$p$ homology ball, and repeated double branching over disjoint
lifted disks gives further such balls. Thus rational linking and
nonsquare finite homology orders can obstruct a strong-slice prefix.
These conditions cannot by themselves declare the starting knot
nonslice.
\end{remark}

\begin{lemma}[Relative iterated cap-cover order condition]\label{lem:relative-cap-cover-square}
Suppose a marked pure fission/death movie from an algebraically split
two-component link to a knot has initial ancestor $L_a$.
Let $Y=\Sigma_2(L_a)$, and let $C$ be either lift in $Y$ of the other
initial component. If $Z$ is the double cover of $Y$ branched over $C$,
then $|H_1(Z;\mathbb Z)|$ is finite and a square.
\end{lemma}
\begin{proof}
The first double cover of the putative ancestor annulus is a mod-$2$
homology cobordism $W$ from $Y$ to $Y_U=\Sigma_2(K')$.
The remaining ancestral disk lifts to two disjoint disks, one of
which is $D$ with boundary $C$. The mod-two Thom sequence of the disk complement gives
$H_1(W\setminus D;\mathbb F_2)\cong\mathbb F_2$
generated by a meridian, since $H_1(W;\mathbb F_2)=$
$H_2(W;\mathbb F_2)=0$.
Take the double branch $\widetilde W$ of $W$ over this single disk. The relative cellular Smith sequence
\[
0\longrightarrow C_*(W,D;\mathbb F_2)
\longrightarrow C_*(\widetilde W;\mathbb F_2)
\longrightarrow C_*(W;\mathbb F_2)\longrightarrow0
\]
gives $H_1(\widetilde W;\mathbb F_2)=
H_2(\widetilde W;\mathbb F_2)=0$ because $W$ has the mod-$2$ homology
of $S^3$ and $D$ is contractible. The smooth movie and its branched
covers admit the usual cellular Smith argument. In particular
the first two positive-degree rational homology groups also vanish.
The upper boundary restriction is unbranched over the mod-$2$
homology sphere $Y_U$, and therefore is the disjoint union of two
copies of $Y_U$. The lower boundary is $Z$.

By Poincar\'e--Lefschetz duality and the exact homology sequence, the
boundary is a union of rational homology spheres. Indeed
$H_2(\widetilde W,\partial\widetilde W;\mathbb Q)=0$ and
$H_1(\widetilde W;\mathbb Q)=0$ force
$H_1(\partial\widetilde W;\mathbb Q)=0$.
Writing $V=\widetilde W$, the torsion sequence and duality give
$|H_2(V,\partial V)|=|H_1(V)|$ and
$|\operatorname{Tor}H_1(V,\partial V)|=|H_2(V)|$.
Since $H_2(\partial V)=0$, the long exact sequence forces
\[
|H_1(\partial V)|=\left(\frac{|H_1(V)|}{|H_2(V)|}\right)^2.
\]
(The free part of $H_1(V,\partial V)$ maps injectively to
$H_0(\partial V)$.) Thus
$|H_1(Z)|\,|H_1(Y_U)|^2$ is a square; hence so is $|H_1(Z)|$.
\end{proof}
\begin{remark}
This obstruction does not assume the terminal knot is slice.
It rejects the indicated ancestor choice of the fixed marked
pure-fission prefix, not arbitrary slicing constructions for the
starting knot.
\end{remark}

\paragraph{All-ancestor audit.}
Of 143 actual two-component marked first-fission
prefixes with a certified obstruction for one ancestor,
136 have a nonzero rational pairwise linking
in the prime-power cover for the other ancestor as well.
For seven alternate ancestors the tests at degrees
2,3,4,5 and the additional 56 tests at
7,8,9,11,13,16,17,19 do not detect nonzero linking.
The iterated double branch in
Lemma~\ref{lem:relative-cap-cover-square}
gives the orders $9,9,9,45,9,11,9$ on these seven.
The nonsquare orders occur in the marked 42-crossing
prefix of upper 132 on \texttt{18nh\_00251375}
and the marked 41-crossing prefix of upper 144 on
\texttt{19nh\_000084344}, with zero earlier caps
in each case.
The first ancestor of the former prefix already has
absolute lifted linking 8, and the other antecedent
choice of the latter has absolute lifted linking $8/17$.
For the alternate ancestor, independent signed raw-PD
and marked Fox--Schreier computations give the
iterated order 45 and 11, respectively; the second
branch is over a single chosen lift of the component
that must die. Both relative-order certificates are
replayed directly from the actual marked upper and band.
Consequently 138 of the 143 marked prefixes exclude
both terminal ancestor choices; five remain open
to this method. This is not a classification of 138
knots; it is a restriction on particular geometric
routes. The full native and compact route records
and exact independent replays are in
\path{DG_All_Ancestor_Cover_Routes_R8.zip}\hyperlink{dg-replay-A1202}{\textsuperscript{\scriptsize\sffamily A1202}}.

\paragraph{An exact limit of the pairwise-linking search.}
For each of the seven alternate ancestor branches
not detected by a single cyclic cover, the
native oriented Fox presentation admits a
stronger certificate. Map the proposed ancestor
meridian to $t$ and the other meridian to one.
Write $\ell$ for the preferred longitude row
of the other component and $R_i$ for the relator
rows. In both the signed raw PD and a separately
marked exterior presentation we obtain
\[
                 \ell=\sum_i a_i(t)R_i ,
\]
with denominators of $a_i$ supported only
on $t,t-1,2t-1$. This is an exact rational
Laurent row relation, not just a zero
numerical linking evaluation.
For a finite cyclic branched degree $d$,
each nontrivial deck character has
$t=\zeta$ with $\zeta^d=1$, $\zeta\ne1$;
no such root vanishes on these denominators.
The relation therefore makes each longitude
lift nullhomologous in the corresponding
complex character sector of the unbranched
exterior. At the trivial character the
preferred longitude has zero abelianization
because the original pairwise linking is zero.
Filling the branch meridian power preserves
these zero classes. When the ambient branched
cover is a rational homology sphere, these
classes determine all pairwise rational
linkings of the lifted components; any change
of lift framing affects only its own meridian.
Consequently all prime-power cyclic-cover
pairwise linking tests are non-detecting on
these seven marked alternate choices.
This conclusion is stronger than any finite
range of numerical tests; it does not construct
a cap or a concordance.
Precisely two of these choices were excluded
by the relative iterated orders 45 and 11
above, despite their identically zero pairwise
equivariant linking. The full exact native
replay, including a nonzero Whitehead-link
control, is in
\path{DG_Equivariant_Cover_Nondetection_R9.zip}\hyperlink{dg-replay-A1273}{\textsuperscript{\scriptsize\sffamily A1273}}.

\paragraph{Further cap and fixed-cylinder checks.}
For the remaining five alternate choices the
cap component of prefix 57 (upper 139 on
\texttt{18nh\_00584034}) and prefix 77
(upper 135 on \texttt{18nh\_00068958})
has determinant 63 and 567, respectively.
These values are computed by two signed
integer Fox cofactors of the actual cap
diagram and checked against its ordinary
Alexander polynomial. A disk capping that
component in the remaining collar would give
a slice disk in the standard ball; the
Fox--Milnor square determinant condition excludes
either cap. The other ancestor was already
excluded in both prefixes. Thus 140 of the
143 original marked prefixes now have both
ancestor routes excluded.

\textbf{Unexcluded cap.} For prefix 101 on \texttt{19nh\_000132172}
the cap has determinant 225 and the
computed thin knot Floer homology has
$\tau=\nu=\epsilon=0$. These checks do
not exclude the cap. Five bounded redraws
also give no alternating diagram.

\textbf{Fixed-cylinder exclusion only.} For prefixes 120 and 141 of upper 132 on
\texttt{18nh\_00251375} the remaining
isolated ancestor is the stevedore knot
$6_1$, verified by marked peripheral
exterior identities. In the exterior with
the unmatched meridian killed, a finite
affine representation over
$\mathbb F_3[\varepsilon]/(\varepsilon^2)$
maps the cap longitude to a nonidentity
translation (marked values $2\varepsilon$
and $\varepsilon$, respectively).
A cap in the complement of the fixed
product ancestor cylinder would make
this longitude trivial. Thus the
fixed-cylinder route is excluded, but not
a continuation that changes the ancestor.

The native bands, exact determinant and
finite-quotient calculations, and revised
143-row route census are in
\path{DG_Priority_Ancestor_Caps_R10.zip}\hyperlink{dg-replay-A1611}{\textsuperscript{\scriptsize\sffamily A1611}}.
No source-knot sliceness or nonsliceness
is inferred from these route exclusions.

\paragraph{Separate covering-link sample.}
A further 142 native first-fission prefixes
were selected after excluding all 143
preceding diagram keys. On each prefix
we test the actual two ancestor choices at
cyclic prime-power degrees 2, 3, 4 and 5.
For 64 both choices are obstructed, for
four exactly one is obstructed by the
tested covers, and 74 remain bounded
non-detections or open. All 132 positive
individual branches (123 at degree two,
nine at degree three) are independently
replayed: the native upper and marked
first fission, raw Fox--Schreier and
marked rational homology matrices,
and their nonzero absolute off-diagonal
linking values agree. Four longer
retries complete the independent
checks. These are distinct geometric
prefixes, not 142 distinct source knots;
no new source sliceness assertion
follows. The exact positive and negative
records and executable standalone
replay are in
\path{DG_Additional_All_Ancestor_Routes_R11.zip}\hyperlink{dg-replay-A1199}{\textsuperscript{\scriptsize\sffamily A1199}}.

\begin{lemma}[Oriented fusion route test]\label{lem:oriented-fusion-route}
Suppose a marked $m$-component oriented
prefix $L=C_1\cup\cdots\cup C_m$ admits a
continuation consisting only of oriented
fissions, isotopies and justified deaths,
ending in a single knot $J$. Let $C_a$
be the surviving ancestor. For every
embedded oriented fusion tree of $m-1$
bands joining the components of $L$
to a knot $F$, the knots $F$ and $C_a$
are smoothly concordant. In particular
$\Delta_F\Delta_{C_a}$ is an integral
Alexander norm up to a Laurent unit.
\end{lemma}
\begin{proof}
Fissions and deaths never join distinct
initial ancestors; the descendant surfaces
are disjoint. The surviving surface has
one initial and one final boundary,
and equally many fissions and deaths.
It is an oriented annulus of Euler
characteristic zero; hence $C_a$ is
concordant to $J$. Each other descendant
surface has one more death than fissions,
one initial boundary and no final
boundary: it is an embedded disk.
Reverse the $m-1$ fusion saddles from
$F$ to $L$ and attach these $m$ surfaces.
The resulting connected oriented embedded
surface has exactly two boundary circles,
$F$ and $J$, and Euler characteristic
$-(m-1)+(m-1)=0$. It is an annulus,
so $F$ is concordant to $J$ and thus
to $C_a$. Apply Fox--Milnor to their
concordance difference.
\end{proof}
An integral norm remains a nonzero Laurent
norm upon reduction modulo any prime,
since the knot Alexander orders are units
at $t=1$. A nonzero irreducible reciprocal
factor of odd multiplicity modulo a prime
therefore rules out the proposed ancestor.
This is a finite route-screening test,
not a new obstruction to arbitrary
slice disks.

\paragraph{Completion of the original 143-route audit.}
The three previously unresolved marked prefixes
101, 120 and 141 admit the following exact
oriented fusion witnesses. In each case the
product with the Alexander polynomial of
either isolated ancestor has the displayed
odd reciprocal irreducible factor:
\[
\begin{array}{c|c|c|c}
\text{prefix}&\text{prime}&\text{factor (ascending coefficients)}&\text{multiplicity}\\\hline
101&2&(1,1,1)&1\\
120&5&(1,2,4,1,4,3,1,3,4,1,4,2,1)&1\\
141&2&(1,1,1)&3\\
141&2&(1,1,1,1,1)&1
\end{array}
\]
All underlying upper and prefix movies,
orientation-compatible fusion endpoints
and embedded dual-face paths are replayed.
Two independent signed Fox cofactors and
the Regina polynomial agree for each
fusion and ancestor; the finite-field
irreducibility tests and exact divisions
are independently checked.
Lemma~\ref{lem:oriented-fusion-route}
therefore closes both ancestor choices
for all three remaining prefixes.
Together with the 140 preceding cases
this gives 143 of 143 exact marked
prefixes with no possible continuation
in the pure-fission/death scope.

The first of these previously remaining
prefixes has isolated cap
$6_1\mathbin{\#}\overline{11n_{37}}$,
with the summand identities and actual
isolated ribbon movies verified.
Order-three and order-five reduced
twisted norms, and the additional
iterated prime-power cover tests, do
not exclude that isolated cap or the
marked continuation. Its higher
order-nine and order-twenty-five
characters do not annihilate its
metabolizer and are not used as
slice obstructions. The new fusion
test concerns the pair of components
rather than the isolated cap.
These source movies, computations,
bounded failed attempts and the
complete updated route census are
in \path{DG_Oriented_Fusion_All_143_R12.zip}\hyperlink{dg-replay-A1540}{\textsuperscript{\scriptsize\sffamily A1540}}.
No original-knot sliceness conclusion
is asserted by this route result.

\begin{lemma}[Componentwise Alexander norms along a pure-fission route]\label{lem:componentwise-fission-norm}
Let $U$ be a knot whose Alexander polynomial is an integral norm up to
a Laurent unit. Suppose an oriented movie from $U$ uses only fission
saddles and deaths and terminates at a single knot $J$, with the
number of deaths equal to the number of saddles. At every intermediate
marked link $L=C_1\sqcup\cdots\sqcup C_m$, each
$\Delta_{C_i}(t)$ must itself be an integral Alexander norm up to a
Laurent unit.
\end{lemma}
\begin{proof}
The movie from $U$ to $J$ is a connected orientable annulus: births
and merges are absent, and the Euler characteristic is zero.
Therefore $U$ and $J$ are concordant. Fox--Milnor's condition on
$U\#(-J)$ and the norm assumption for $U$ imply the norm condition
for $J$ (equivalently, every self-reciprocal irreducible factor has
even exponent and reciprocal factors have matching exponents).
At any marked intermediate link, exactly one component is the
ancestor of the terminal knot. As there are no merges or births,
its connected descendant surface is an annulus, and the connected
descendant surface of each other component is a disk: this follows
by counting the fission saddles and deaths in that component's
descendant tree. Thus each non-surviving component is slice and the
surviving component is concordant to $J$. The Fox--Milnor condition
gives the claim for every component.
\end{proof}

\noindent
The lemma does not require the source $U$ to be slice. It tests only
the indicated marked movie, not arbitrary sliceness or all ribbon
movies.

\paragraph{Finite audit.}
We applied the filter to 525 distinct active marked first-fission
states (516 uncapped two-component prefixes and nine already capped
one-component terminal states), after removing duplicate exact diagram keys and excluding
inactive source families. The 55 distinct actual source upper (or
certified shorter-outlet) diagrams were all confirmed to have
Alexander norm polynomials by exact native signed Fox cofactors
(two independent deleted row/column choices) and an independent
Regina calculation. The component polynomials were computed on the
literal isolated diagrams. In 306 prefixes at least one isolated
component violated the norm condition, excluding every ancestor
choice in the restricted continuation. The remaining 219 states
were not excluded by this filter (210 two-component prefixes and
nine already capped terminal states). Each positive was independently
replayed from the actual source certificate and first fission. The
exact diagram-key join with the preceding covering-link route
certificates has 172 active cover-positive keys and intersection
135 with the component-positive set, giving $306+172-135=343$
distinct active all-ancestor route exclusions (173 uncapped two-component prefixes not
closed by this union, with nine completed terminal states recorded separately). Two additional active fusion-norm positives
already belong to this union; they are not counted again. No
conclusion about sliceness of any original source knot follows
merely from these finite route exclusions.

The finite audit, raw diagrams, marked movie receipts and bounded
nondetections are recorded in
\path{DG_Componentwise_Norm_Active_525_R14r1.zip}\hyperlink{dg-replay-A1219}{\textsuperscript{\scriptsize\sffamily A1219}}.

\paragraph{Complementary oriented fusions.}
Applying Lemma~\ref{lem:oriented-fusion-route} to the
previously unclosed active prefixes gives 53 further
all-ancestor exclusions: for each possible ancestor
there is a marked oriented fusion with a nonnorm
product. The original source movie, oriented embedded
band and exact two-minor Fox computation were
independently replayed for all 53. The disjoint
union with the preceding 343 closed prefixes
therefore has 396 of the 516 two-component
prefixes closed, with 120 still open at this
checkpoint. A separate bounded HFK screen of
135 routes (205 exact isolated-component computations
and 65 crossing-bound unresolved cases) yields no
additional $\tau$ or $\varepsilon$ exclusion.
A scan of marked two-component link exteriors
gives 451 strict canonical and 65 literal
decorated noncanonical representatives, with 496
distinct observed keys and no exact positive
cross-source transfer to a previously closed
route or completed cap. Inequality of noncanonical
keys is not a knot or link distinction. The nine
already completed state keys are confirmed to return
to old endpoints (six original and three prior
upper knots). All records and bounded failed
approaches are preserved in
\path{DG_Additional_Active_Fusion_53_R15.zip}\hyperlink{dg-replay-A1198}{\textsuperscript{\scriptsize\sffamily A1198}}.
These are not new source slice or nonslice decisions.

\paragraph{A smooth-only oriented fusion test on deeper routes.}
A particularly short continuation from one marked upper
of \texttt{19nh\_000148734} leads after an additional
saddle and a genuine disk cap to a twenty-crossing
two-component link whose two isolated components are
actual unknots. This does not mean the link splits.
The marked oriented fusion \texttt{4a49062b\_3\_0}
has Alexander polynomial one. Its computed knot
Floer invariants are $\tau=\varepsilon=\nu=1$,
with rank 127 and Seifert genus three. The independent
Regina re-export and simplification to a twenty-crossing
knot reproduces the exact oriented peripheral mark
and these invariants. By the annular fusion argument
of Lemma~\ref{lem:oriented-fusion-route}, any hypothetical
complete oriented fission/death continuation to a
single knot would make this fusion smoothly concordant
to the surviving component. Either component is an
unknot, which would force $\tau=0$, a contradiction.
Thus the smooth route is obstructed even though the
Alexander-norm test does not detect this fusion.

Three other strict marked link types from this same
search admit analogous independent fusion
certificates with $\tau=1$ and isolated unknots.
Their exact oriented link markings account for
44, 12, 3 and one recorded deep-route diagrams,
respectively. These 60 diagrams are neither new
source knots nor additions to the preceding
516 first-state union. The argument is smooth-only;
it is not a topological route obstruction or a
source nonsliceness proof. The actual marked
birth, bands, death, independent HFK calculations
and bounded complementary cover tests are in
\path{DG_311_Smooth_Fusion_HFK_R16.zip}\hyperlink{dg-replay-A1165}{\textsuperscript{\scriptsize\sffamily A1165}}.

\paragraph{Further fusion-tree and target controls.}
A further independent topological fusion of active prefix 249
of \texttt{19nh\_000021904}, with exact marked two-deletion
nonnorm certificates, raises the two-component union from 396
to 397 of 516 (119 unresolved routes). The distinct deeper
three-component link at record 150 of the
\texttt{19nh\_000148734} search admits a marked oriented
tree of two fusion bands. The resulting knot has computed
$\tau=\varepsilon=-1$ and knot Floer rank 1919, whereas the
source has $\tau=\varepsilon=0$. In general, on a link with
$m$ active components, a tree of $m-1$ disjoint successive
oriented fusion saddles followed by $m-1$ disk descendants
and the surviving annulus gives a smooth concordance
(corresponding connected oriented surface of Euler
characteristic zero). The same genus-zero concordance
argument as for a single fusion forces the fusion knot to
be concordant to the terminal knot. A continuation to the
original source concordance class (or a full slice disk)
would force $\tau=0$ and is excluded in the smooth category. The
original source movie and both oriented embedded bands
were independently replayed. This is not a source
nonsliceness proof.

Sixteen actual one-band ribbon disks for two isolated marked
copies of $\overline{11n_{116}}$ were independently verified
as target templates. This does not imply that the full
linked components can be capped disjointly. In a complete
target census of 46,972 fourteen-crossing prime entries,
84 polynomial matches from selected component probes had
no Jones match; there was no new identified target.
The bounded changed-target and mixed-face searches on
records 299 and 311 did not complete a terminal cap.
Exact marked replays and finite negative logs appear in
\path{DG_Lower_Geometry_Checkpoint_R17.zip}\hyperlink{dg-replay-A1510}{\textsuperscript{\scriptsize\sffamily A1510}}.
No change of original slice status is credited.

\paragraph{A stronger link obstruction and a rational ancestor gate.}
For the two actual linked source types underlying the
$\overline{11n_{116}}$ templates above, the isolated
components are both slice, but the links themselves admit
oriented fusions with nonnorm Alexander polynomials.
The odd reciprocal irreducible witnesses have degrees ten
and six respectively. In the first case an independent
mod-seven reduction gives an odd reciprocal irreducible
$\Phi_5$; in the second a mod-two reduction gives odd
reciprocal irreducibles $\Phi_3$ and $\Phi_5$.
The strict native 33/36-crossing source marks agree with
the simplified 28/35-crossing diagrams. A disjoint
disk and annulus descendant to a single terminal knot
would give two disjoint slice disks after capping the
terminal boundary, since the surviving isolated component
is slice. Every oriented fusion of two disjoint slice disks
is slice. The exact nonnorm fusion is a contradiction.
This rules out these two linked continuations even if
componentwise concordances more general than pure fission
and death are used, provided the descendent surfaces are
disjoint with the specified disk and annulus topology.
It does not obstruct arbitrary routes from the original
knot. The stopped target-first, cap-first and generalized
birth/merge trials are recorded separately.

For a complementary necessary condition, let $C$ be a
known non-homotopy-ribbon isolated component in an
actual two-component oriented prefix of an upper $U$
whose Alexander polynomial is a norm. A hypothetical
pure-fission/death continuation ending in $J$ with the
required genus-zero descendant topology cannot have
$C$ as its disk descendant. The reverse of its annular
descendant is a ribbon concordance $J\to C$. With $W$
its exterior and $\Lambda=\mathbb Q[t,t^{-1}]$, the
relative $1$/$2$-handle boundary matrix from $J$ is
square and its augmentation is nonsingular by the
homology-cobordism property. Hence
$H_2(W,X_J;\Lambda)=0$ and $A_J(\mathbb Q)\hookrightarrow
H_1(W;\Lambda)$. The reverse relative $2$/$3$-handle
decomposition gives a surjection
$A_C(\mathbb Q)\twoheadrightarrow H_1(W;\Lambda)$.
Thus
\[
 \Delta_J\mid\operatorname{ord}H_1(W;\Lambda)\mid\Delta_C
\]
up to Laurent units. Since $J$ is concordant to $U$,
Fox--Milnor factorization and the norm hypothesis on
$\Delta_U$ imply that $\Delta_J$ is a norm.
The case $\Delta_J=1$ would give a locally flat
homotopy-ribbon disk for $C$ by adjoining the ribbon
concordance to the Alexander-polynomial-one locally flat
disk with infinite cyclic exterior group (the Freedman--Quinn
construction used in~\cite{DG}); the upper group surjection
and van Kampen give the required homotopy-ribbon surjection.
This contradicts the hypothesis.
If $\Delta_C=pq$ for distinct reciprocal irreducibles
$p,q$, the remaining norm divisor must be all of $pq$,
and the surjection from $A_C$ is an isomorphism. For
$\Delta_C=pqh^2$, with $h$ a distinct self-reciprocal
irreducible, every nonunit norm divisor is a union of
full blocks $pq,h^2$. Its retained primary multiplicities
force an isomorphism on those blocks. Consequently a
longitude of the unwanted component with nonzero rational
Alexander image on every permissible nonunit block
cannot die in the annulus exterior, as would be required
by its disjoint disk descendant. This tests the actual
longitude, not just the isolated Alexander polynomials.

For 37 applicable $pq$ records, exact raw and marked
Wirtinger walks yield two such obstructions (indices
189 and 249, both already closed by other methods)
and 35 non-detections; four one-component records
were inapplicable. Four deeper marked types at index
299 were non-detecting. The analogous historical
$pqh^2$ witness at index 155 is conditional on the
previously stated locally flat homotopy-ribbon
obstruction for $K_*$; it is not an independent
reproof and its route was already closed. Eleven other
historical rows were non-detecting. All these records,
the two exact nonnorm fusion replays, and the
independent finite-field and rational marking checks
are in \path{DG_Lower_Rational_and_116_Fusion_R18.zip}\hyperlink{dg-replay-A1511}{\textsuperscript{\scriptsize\sffamily A1511}}.
No census-status or initial-prefix union increment
is assigned to this checkpoint.

\paragraph{A further marked stabilization and reverse search (R19).}
Starting from the actual marked $19nh\_000006042$ diagram,
fifty explicit birth, positioning and oriented-merge records were
replayed in the forward direction. They give forty-seven new strict
link marks and three returns to previously recorded marks, with
thirty-one additional marked isolated knot types. Of the latter,
twenty-two have ordinary Alexander polynomial $pq\Phi_6^2$ and nine
have $pq(2t-1)(t-2)$, in the conventions above. Twelve selected new
isolated knots have a compatible deck-invariant annihilator of
order sixteen in their computed $2$-primary character groups of
order $256$; these are norm non-detections, not positive sliceness
or ribbonness certificates. The independent rational class-three
rank computations on two presentations exclude both indicated
Alexander quotient possibilities for all twelve under the earlier
homotopy-ribbon and integral Alexander-homology-ribbon hypotheses.
Seven reverse records toward $17nh\_0000497$ likewise reproduce a
marked two-component link and an isolated unknot: five use one
saddle with no death, and two use two saddles with one death. No
complete disjoint cap or ribbon relation between the original source
knots follows. An initial replay of the two later records failed
because the saved simplification record resets the death counter
before comparing the resulting PD. Repeating all seven with the
correct corresponding counter convention reproduces the exact
marked endpoints and death counts.
The reported data and finite replays are in
\path{DG_299_New_Link_Stabilizations_R19.zip}\hyperlink{dg-replay-A1162}{\textsuperscript{\scriptsize\sffamily A1162}}; the separate root
replay receipts preserve the failure as well as the successful rows.
No source-census or free-rank increment is inferred from these
searches.

\paragraph{Completion of the finite screen on all thirty-one new isolated upper knots.}
The remaining nineteen of the R19 isolated marked uppers are
also tested. Ten have computed $2$-primary character groups of order
256 with an explicitly reconstructed compatible invariant subgroup
of order sixteen, and nine have groups of order sixteen with a
compatible invariant subgroup of order four. These are necessary
norm non-detections only, not witnesses to a homotopy-ribbon disk.
The independent rational class-three construction on both the raw
and alternate marked presentations excludes both of the simple
$p,q$ Alexander quotient cases in every one of these nineteen
rows. The first alternate computation on one row timed out;
rebuilding the linear equations with exact rational arithmetic
and FLINT ranks closes this computational gap. Both independent
nineteen-row root replays pass after restoration from the immutable
packet. Together with the first twelve, all thirty-one newly isolated
upper knots of $19nh\_000006042$ are therefore excluded from the
locally flat homotopy-ribbon and integral Alexander-homology-ribbon
properties, in particular from being ribbon. No ordinary sliceness
verdict for their lower knot is implied. The marked inputs,
non-detections and exact rational replays are in
\path{DG_299_Upper_Complete31_Dual_Screens_R20.zip}\hyperlink{dg-replay-A1164}{\textsuperscript{\scriptsize\sffamily A1164}}.

\paragraph{A certified crossing-circle relation, not a concordance.}
A further actual two-component prefix has isolated target $17nh\_0000497$ and an unknotted auxiliary component. Its unmarked oriented canonical exterior agrees with that of the earlier 23-crossing link having isolated target $19nh\_000006042$. The exact combinatorial identification interchanges the cusp indices, with peripheral identity on the old target and matrix \(\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\) on the old auxiliary cusp. Filling slope $(1,1)$ at the new auxiliary cusp reproduces the old marked target exterior. The nonmeridional change precludes inferring link isotopy.

The auxiliary component in the new projection is a simple Jordan circle. In the interior region are two target intervals: the first runs from $(8,0)$ to $(17,3)$ through $(16,0),(20,3)$, and the second from $(18,1)$ to $(19,0)$ through $(16,3),(20,0)$. At disk height zero put the first interval at negative height before the segment between crossings 16 and 20, and positive after it; put the other interval at opposite heights. These assignments satisfy the actual mixed and internal crossing inequalities, and the rest of the projection lies outside the disk region. The disk meets the target in just two transverse points with opposite signs (linking number zero). The unit filling is a crossing-circle twist, giving a one-crossing change and genus-one cobordism. Thus, for $K=17nh\_0000497$ and $J=19nh\_000006042$,
\[
 g_4^{\rm cat}(K\#-J)\leq1,\qquad |g_4^{\rm cat}(K)-g_4^{\rm cat}(J)|\leq1,\quad {\rm cat}\in\{{\rm sm},{\rm top}\}.
\]
All seven corrected short records, extra native prefix, signed filling and disk certificate are independently replayed in \path{DG_299_New_Link_Stabilizations_R19r1.zip}\hyperlink{dg-replay-A1163}{\textsuperscript{\scriptsize\sffamily A1163}}. No concordance or sliceness transfer is asserted.

\begin{proposition}[The crossing-circle pair is not a trace-sibling pair]\label{prop:r5-zero-surgery-distinction}
The zero surgeries of $17nh\_0000497$ and $19nh\_000006042$ are not homeomorphic even without orientation. Consequently their zero traces are not homeomorphic or diffeomorphic.
\end{proposition}
\begin{proof}
Construct the native marked Wirtinger groups and impose the preferred longitude, computed by oriented traversal and self-writhe meridional correction. Exact presentation isomorphisms reduce both surgery groups to three generators. Index-five subgroups up to conjugacy correspond to transitive permutation representations into $S_5$ up to simultaneous conjugacy. Choose seven cycle-type classes for the first generator, test every choice of the remaining two, all relators and transitivity, and quotient by the corresponding centralizer. There are four classes for $17nh\_0000497$ and nine for $19nh\_000006042$. Schreier abelianization gives the respective connected five-sheeted cover homology multisets:
\[
\begin{array}{c|cc}
H_1&17nh\_0000497&19nh\_000006042\\\hline
\mathbb Z&1&1\\
\mathbb Z\oplus\mathbb Z/3\oplus\mathbb Z/21&0&5\\
\mathbb Z\oplus(\mathbb Z/11)^2&1&1\\
\mathbb Z^2\oplus\mathbb Z/6&2&0\\
\mathbb Z^2\oplus\mathbb Z/12&0&2
\end{array}
\]
The native preferred-longitude marking, exhaustive representations, Reidemeister--Schreier matrices and exact Smith forms agree with a separate Regina and SnapPy filled-group cover census. See \path{DG_17_19_Crossing_Change_Zero_Surgery_Distinction.zip}\hyperlink{dg-replay-A0132}{\textsuperscript{\scriptsize\sffamily A0132}}. A homeomorphism would induce a bijection of index-five subgroup conjugacy classes, contradicting unequal counts. Boundaries of the zero traces are the surgeries; the trace distinction follows. This does not obstruct ordinary concordance.
\end{proof}

\paragraph{Recovered repeated-primary uppers.}
A separate post-recovery finite search gives eight actual marked
ribbon uppers of \texttt{17nh\_0000497}, with diagram crossing counts
$41,41,43,43,43,43,44,45$. Their explicit movies create a split
known mirror-$11n_{116}$ ribbon component, position it by two
Reidemeister-II moves, and perform an embedded oriented fusion.
The complete marked replays verify the disk for the added component,
all positions, oriented bands, and strict-angle exterior markings.
The new uppers have $(pq)^2$ as ordinary Alexander polynomial,
where $p=t^2-t-1$ and $q=t^2+t-1$. In all eight the respective
rational primary modules are split of length two and the canonical
$2H$ metabolizer in $H_1(\Sigma_3)=(\mathbb Z/4)^4$ is non-detecting
for the finite factor-norm test. The earlier simple-factor argument
is not applicable. However two independent marked presentations
exclude both pure quotient-length possibilities $(2,0),(0,2)$
by the same rational class-three lifting criterion in every row.
Seven mixed possibilities remain in this checkpoint; one is
resolved below. The complete finite records are in
\path{DG_Repeated_PQ_Eight_Recovered_Upper_R21c.zip}\hyperlink{dg-replay-A1702}{\textsuperscript{\scriptsize\sffamily A1702}}.
This is the recovered eight-row cohort, not an inference from
unarchived interrupted calculations. No lower-knot ordinary
sliceness conclusion is asserted.

\begin{proposition}[A repeated-primary ribbon-upper obstruction]\label{prop:r5-repeated-pq-upper}
Among the eight recovered marked ribbon-concordance uppers of
\texttt{17nh\_0000497} described above is the 41-crossing diagram
with the marked identifier in \path{DG_Repeated_PQ_Mixed_Obstruction_R21b.zip}\hyperlink{dg-replay-A1703}{\textsuperscript{\scriptsize\sffamily A1703}}.
It does not bound a locally flat disk whose exterior receives
a surjection on rational Alexander modules. In particular it is
neither homotopy-ribbon nor integral Alexander-homology-ribbon.
Nevertheless the marked threefold-cover factor-norm screen on
$2H\subset H=H_1(\Sigma_3(U);\mathbb Z)\cong(\mathbb Z/4)^4$
is non-detecting. No ordinary sliceness conclusion follows.
\end{proposition}
\begin{proof}
Put $\Lambda=\mathbb Q[t,t^{-1}]$, $p=t^2-t-1$, $q=t^2+t-1$,
and $F_s=\Lambda/(t^2-st-1)$ for $s=+1,-1$. The native
Alexander polynomial is $(pq)^2$. The two first-layer quotient
kernel dimensions are both four over $\mathbb Q$ in two native
marked presentations. Thus the respective primary summands of
$A=H_1(X;\Lambda)$ are $F_+^2$ and $F_-^2$, with no others.
In a hypothetical locally flat disk exterior $W$ receiving
$A\twoheadrightarrow B=H_1(W;\Lambda)$, its zero-surgery boundary
$M$ has the same Alexander module as $X$. Specialization at
$t=1$ and the rational homology-circle property imply acyclicity
of the Laurent complexes after tensoring with $\mathbb Q(t)$.
The pair sequence gives $H_1(W,M;\Lambda)=0$; duality and UCT
identify this group with the conjugate Ext dual of $H_2(W;\Lambda)$.
The latter is a finitely generated torsion module, so its vanishing
Ext dual gives $H_2(W;\Lambda)=0$. The next portion of the pair
sequence is consequently
\[
 0\longrightarrow\overline{\operatorname{Ext}^1_\Lambda(B,\Lambda)}
 \longrightarrow A\longrightarrow B\longrightarrow0.
\]
Since the two irreducibles are reciprocal to each other, the two
lengths of $B$ must be $(2,0),(0,2)$ or $(1,1)$.

In either pure case $A_s\to B_s$ is an isomorphism. Every
first-layer quotient map into the surviving simple factor then
 descends. A class-two and class-three height-split nilpotent lift
exists on $W$: the successive coefficient kernels have annihilating
polynomials $t+1$ and $p_{-s}=t^2+st-1$, both coprime to $B$.
Indeed their $H^2(W;D)$ groups vanish by UCT and the just proved
$H_2(W;\Lambda)=0$. For group cohomology the map
$H^2(\pi_1W;D)\to H^2(W;D)$ is injective by adding cells of
dimension at least three to obtain a classifying space. Thus one
nonlifting first-layer map excludes each pure case. Each of the
two independently marked native presentations gives the exact
inhomogeneous BCH rank inconsistency in both pure cases. It
remains to treat the mixed case, for which that vanishing argument
would not be valid.

\emph{Mixed Bockstein condition.}
Here $B=F_+\oplus F_-$. Each of the descending first-layer maps
specifies one nonzero $F_+$-line $x$ in $\operatorname{Hom}_\Lambda(A,F_+)$
and one nonzero $F_-$-line $y$ in the other Hom space. Use the
companion action
$T_s=\left(\begin{smallmatrix}0&1\\1&s\end{smallmatrix}\right)$;
meridian normalization is possible because $T_s-I$ is invertible.
The class-two extension has second layer of character $t+1$,
so $H^2(W;\Lambda/(t+1))=0$ and the lift exists. On the restricted
knot group it is unique after pinning the meridian: UCT gives
$H^1(X;\Lambda/(t+1))=0$, and the meridian pin fixes the
remaining coboundary because $1-(-1)$ is invertible.
The class-three extension kernel has action $-T_s$, conjugate
to $T_{-s}$; the obstruction may now be nonzero. Its class in
$H^2(W;F_{-s})$ belongs to $\operatorname{Ext}^1_\Lambda(B,F_{-s})$,
a one-dimensional $F_{-s}$-space.

For the explicit calculation take a deficiency-one native Wirtinger
presentation complex $Y$ and perform the recorded Tietze
transformations. It maps to $W$ by filling the relators.
Its Laurent $H_2$ vanishes: $H_0,H_1$ are torsion, vanishing Euler
characteristic forces rank zero in degree two, and $H_2$ is a
submodule of the free top chain group. Asphericity is not assumed.
The coefficient extension with action
\(\left(\begin{smallmatrix}T_s&I\\0&T_s\end{smallmatrix}\right)\)
is the length-two primary extension, since $p_s'(T_s)$ is
invertible. Its Bockstein
$\beta_s:H^1(Y;F_s)\to H^2(Y;F_s)$ is an isomorphism: UCT identifies
the domain with $\operatorname{Hom}(A,F_s)$ and the range with
$\operatorname{Ext}^1(A,F_s)$, and maps from the semisimple primary
into the length-two coefficient module have zero projected image
in the last copy of $F_s$. The analogous argument applies to $W$.
By naturality, restriction of the extension class from $W$ lies
in the Bockstein of its descending line. If $O_s$ denotes the
class-three defect in $\beta_{-s}$ coordinates, necessity gives
\[
   O_+(x)\in F_-y,\qquad O_-(y)\in F_+x.
\]
A zero defect imposes no restriction.

For the marked presentation calculation the meridian evaluation
row is pinned. Since $T_s-I$ is invertible, vertex coboundaries
map surjectively to this row and vanish on relation rows; forgetting
it is therefore an isomorphism on obstruction cokernels. The
Bockstein uses the derivative $hT_s^{h-1}$ of the coefficient
$T_s^h$ for each relator path, valid also for negative $h$. The
pinned second-layer operator is invertible. Solving the quadratic
correction and projecting the remaining cubic into this Bockstein
basis gives $O_s$. Complete interpolation (twenty coefficients in
four rational variables per coordinate) uses an invertible exact
matrix, rather than finitely sampling possible projective directions.
Two different native presentations, with the entire transported
kernel bases, give the same coefficients.

\emph{Exhaustion of all the mixed projective directions.}
Write the two field coordinates as $(a+bt,c+dt)$ with rational
$a,b,c,d$, and set $N_\pm(c,d)=c^2\pm cd-d^2$. Both vanish over
$\mathbb Q$ exactly when $c=d=0$. The complete exact polynomial
identities in the saved bases give
\[
 O_+(a,b,c,d)=2N_+(c,d)
 (34c+55d,-55c-89d,34c+55d,-55c-89d).
\]
Thus $O_+$ vanishes precisely on $x=(1:0)$ and otherwise has
projective line $(1:1)$. The second field coordinate of $O_-$
has rational pair
$2N_-(c,d)(-34c-21d,21c+13d)$, zero precisely on $y=(1:0)$.
On $y=(1:0)$ the first pair is
$\frac{2}{27}N_-(a,b)(34a+21b,-21a-13b)$, nonzero. On $y=(1:1)$ its
first and second pairs agree, each
$2N_-(a,b)(-34a-21b,21a+13b)$, nonzero. The two integer matrices
in these formulas have determinant of absolute value one. Hence
the only compatible projective pairs are
\[
 ((1:0),(1:0)),\qquad ((1:1),(1:1)).
\]
These identities hold over the full fields, not just the sampled
integer coefficients used for interpolation.

\emph{Central invariant longitude condition.}
For any rational bilinear pairing $J: F_+\times F_-\to\mathbb Q$
satisfying $T_+^TJT_-=J$, use the alternating bracket
\[
 \omega_J((x,y),(x',y'))=x^TJy'-(x')^TJy.
\]
The associated class-two Heisenberg group has central coordinate
$\mathbb Q$, with central multiplication term $\omega_J/2$.
The height action preserves $\omega_J$, acts trivially on the
center and hence defines a central extension of
$(F_+\oplus F_-)\rtimes\mathbb Z$ by a trivial rational module.
Both first-layer maps descend to $W$, so the extension class
pulls back to $H^2(\pi_1W;\mathbb Q)$. This injects into
$H^2(W;\mathbb Q)=0$, as above. Thus a lift exists on $W$ and its
restriction must kill the preferred longitude, which bounds a
parallel copy of the locally flat disk in its exterior.
There are two independent invariant pairings $J$. The native
preferred longitude is tracked along oriented underpasses,
corrected by self-writhe and transported through the exact Tietze
substitutions. Solve the central generator equations and pin the
meridian coordinate by subtracting the height homomorphism; the
pinned operator at $t=1$ is invertible since the knot-group
abelianization is $\mathbb Z$. The resulting central defects of
the two remaining projective pairs are respectively
\[
 (-152/3,-94/3),\qquad(152,94).
\]
They are nonzero in both native presentations. Changing the
nonzero representatives of either line acts on the pairing
space by $J\mapsto M_+^TJM_-$, where each $M_s$ commutes with
$T_s$ and is invertible. This is an invertible map of invariant
pairings and preserves nonvanishing of the defect functional.
Both compatible mixed lines are therefore excluded, as are the
two pure cases. All complete marked polynomial identities,
longitude words, exact rational linear equations and independent
alternate replays are in
\path{DG_Repeated_PQ_Mixed_Obstruction_R21b.zip}\hyperlink{dg-replay-A1703}{\textsuperscript{\scriptsize\sffamily A1703}}.

Finally, because $H=(\mathbb Z/4)^4$, $2H$ has order sixteen
and is self-annihilating under any nonsingular linking form:
linking of two twice-elements is zero, and its order is the
square root of $|H|$. All fifteen nonzero order-two characters
annihilating this actual metabolizer have compatible normalized
factor norms. This is the claimed non-detection, a distinct
condition from the rational surjection obstruction proved above.
\end{proof}

\begin{corollary}[Complete repeated-primary upper screen]\label{cor:r5-repeated-pq-all8}
All eight recovered marked uppers, not just the example of Proposition~\ref{prop:r5-repeated-pq-upper}, fail the rational Alexander-surjection necessary condition for a locally flat homotopy-ribbon or Alexander-homology-ribbon disk. Their ordinary sliceness remains undecided by this argument.
\end{corollary}
\begin{proof}
For each of the eight, the two pure-length cases were already excluded by the exact native dual-presentation lift calculation. For the mixed case repeat the Bockstein cubic construction of the preceding proposition on the full four-dimensional rational kernel for each quotient. The complete twenty-term coefficient arrays agree after the entire marked basis transport to the alternate presentation. For each row one cubic map is projectively constant off a single field-line kernel, as established by its exact quadratic norm factor times a rank-two rational linear map. The field norm is anisotropic over $\mathbb Q$; the remaining branch determinant identities and scalar-equivariance polynomial identities exhaust the two candidate field-projective pairs per row. For each of the sixteen pairs, at least one of the two invariant central bilinear forms gives a nonzero preferred-longitude defect. Its alternate native value agrees exactly; changing either nonzero field-line basis acts invertibly on the pairing space, as in the preceding proof. Thus none of the mixed possibilities survives. All sixteen exact longitude and projective identities, all eight geometry and actual $2H$ norm non-detections, and complete independent replays are in \path{DG_Repeated_PQ_Eight_Complete_Mixed_R21d.zip}\hyperlink{dg-replay-A1701}{\textsuperscript{\scriptsize\sffamily A1701}}. This excludes the necessary disk-surjection property without excluding arbitrary locally flat slice disks; there is no corresponding new source sliceness decision.
\end{proof}

\begin{proposition}[Equal-order Alexander-surjective concordance transfer]\label{prop:r5-equal-order-rational-ahr}
Let $C$ be a locally flat concordance from $L$ to $U$, smooth if
working in the smooth category, let $E$ be its exterior, and put
$\Lambda=\mathbb Q[t^{\pm1}]$. Assume that the upper inclusion
$A_U=H_1(X_U;\Lambda)\to A_C=H_1(E;\Lambda)$ is surjective.
This holds in particular for a ribbon concordance. Then the lower
inclusion $A_L\to A_C$ is injective, and existence of a disk in the
given category whose exterior Alexander module is a quotient of the
boundary module is preserved from $L$ to $U$. If
$\operatorname{ord}A_L=\operatorname{ord}A_U$ up to Laurent units, that
disk-surjection property is equivalent for $L$ and $U$.
\end{proposition}
\begin{proof}
We use the Alexander module argument of Friedl--Powell
\cite[Propositions 3.1 and 3.4]{FriedlPowellRibbon}. The exteriors
form an ordinary homology cobordism, and the meridional height maps
agree. In either relative pair the Laurent homology is torsion:
specializing a finite free Laurent chain complex at $t=1$ gives an
acyclic rational complex, and its differential ranks over
$\mathbb Q(t)$ are at least the specialized ranks. Since the sums of
adjacent ranks cannot exceed the corresponding dimensions,
acyclicity holds over $\mathbb Q(t)$. The $H_0$ maps are isomorphisms
on $\Lambda/(t-1)$. Upper surjectivity therefore implies
$H_1(E,X_U;\Lambda)=0$. Over the PID $\Lambda$, the universal
coefficient sequence gives $H^2(E,X_U;\Lambda)=0$: the
$\operatorname{Ext}^1$ term vanishes by this relative $H_1$ calculation
and the $\operatorname{Hom}$ term vanishes by torsion of relative $H_2$.
Poincar\'e--Lefschetz duality for the boundary triad (with the
annular normal side boundary assigned to the lower end, to which it
retracts) gives $H_2(E,X_L;\Lambda)=0$, with the usual conjugation
of coefficients. The pair exact sequence proves lower injectivity.
An upper group epimorphism preserving height induces an epimorphism
on the meridional kernels and hence on their rational abelianizations;
this gives the assumed upper surjectivity for a ribbon concordance.

The sequence of injective and surjective module maps gives
$\operatorname{ord} A_L\mid \operatorname{ord} A_C\mid
\operatorname{ord} A_U$. Equality of the outer orders forces the
cokernel of the first map and kernel of the second map to have unit
order, so both maps are isomorphisms over $\Lambda$. If a disk for
$L$ has exterior module $B_L$ and $A_L\twoheadrightarrow B_L$, glue
$C$ to the disk in the same category. Mayer--Vietoris gives the
pushout $A_C\oplus_{A_L}B_L$ (the next $H_0$ map is a diagonal
injection on $\Lambda/(t-1)$). It is generated by the image of $A_C$
and thus by the image of $A_U$. In the equal-order case, gluing the
reversed concordance to a disk for $U$ gives
$A_C\oplus_{A_U}B_U\cong B_U$; the image of $A_L$ surjects onto
it because both inclusion maps are isomorphisms. This proves the
equivalence. Rational disk surjectivity is a necessary, not
sufficient, condition for integral Alexander-homology-ribbonness or
homotopy-ribbonness. In particular no assertion about descent of
either stronger property is made.
\end{proof}

\begin{corollary}[A stopping rule for equal-polynomial band sums]\label{cor:r5-equal-order-band-sum}
Put $K=\texttt{17nh\_0000497}$. Let $R$ be the marked mirror of
$11n_{116}$ or the marked $11n_{49}$ of the accompanying replay.
Every oriented band sum of the split pair $K,R$ having Alexander
polynomial $\Delta_K\Delta_R$ fails the rational
Alexander-surjection disk condition in the locally flat category.
This includes all band sums of these two pairs with
$\Delta=(pq)^2$, in the notation of
Proposition~\ref{prop:r5-repeated-pq-upper}, regardless of diagram
complexity. This does not decide ordinary sliceness.
\end{corollary}
\begin{proof}
Miyazaki's band-sum theorem \cite{MiyazakiBandSum} gives a ribbon
concordance from $K\# R$ to any oriented band sum in the assertion.
In the actual connected-sum diagrams the two summands have been
recovered by marked exterior identification (an extra separated
Reidemeister-I unknot in the first diagram is removed). Their
polynomial is $(pq)^2$ and their rational primary module is split.
For both connected sums, the two pure-length quotient cases of
Proposition~\ref{prop:r5-repeated-pq-upper} are excluded by the
exact lift equations in two marked presentations. The mixed
field-line pairs are exhausted by the same norm-factor and
projective determinant identities as in
Corollary~\ref{cor:r5-repeated-pq-all8}. There are exactly two
remaining pairs for each sum. For the mirror of $11n_{116}$ the
two central-defect vectors in the recorded bases are
$(-16,-10)$ and $(-64,-128)$; for $11n_{49}$ they are
$(9,11/2)$ and $(-64,-128)$. Each is nonzero and agrees in
the alternate marked presentation. Exact cubic coefficients,
norm identities, kernel and image lines, central equations and
preferred longitudes are in
\path{DG_Equal_Delta_Rational_AHR_Transfer_R22a.zip}\hyperlink{dg-replay-A1272}{\textsuperscript{\scriptsize\sffamily A1272}}. The independent execution receipt is in \path{DG_Equal_Delta_Rational_AHR_R22a_Root_Replay.zip}\hyperlink{dg-replay-A1271}{\textsuperscript{\scriptsize\sffamily A1271}}.
Proposition~\ref{prop:r5-equal-order-rational-ahr} now excludes
the required property for every product-polynomial band sum of
the two split pairs.

Before this stopping rule was applied, the additional $11n_{49}$
construction scout completed 960 fusion attempts and a partial
batch, obtaining two new independently replayed marked uppers
with 41 and 43 diagram crossings; both have the product polynomial.
They require no separate exclusion by a disk search. Band sums with
strictly larger Alexander polynomial are not covered by the
stopping rule. This is a restriction on a construction strategy,
not a new nonsliceness decision for $K$ or an upper knot.
\end{proof}

For comparison, Conway \cite[Lemma 3.3 and Proposition 3.6]{ConwayDoubleCriterion}
treats the integral homology-ribbon kernel and the special
two-disk direct-sum setting. The following elementary
duality argument concerns the quotient Alexander module for
one integral Alexander-surjective disk, without the
double-slice hypothesis. See also the integral and rational
module comparison in Park--Powell \cite{ParkPowell}.

\begin{lemma}[Integer torsion in a disk Alexander module]\label{lem:r5-ahr-torsionfree}
Let $W$ be the exterior of a locally flat disk in $B^4$ with
boundary knot $K$. If
$H_1(X_K;R)\to H_1(W;R)=B$ is onto for
$R=\mathbb Z[t^{\pm1}]$, with primitive meridional coefficients,
then $B$ has no nonzero integer torsion.
\end{lemma}
\begin{proof}
The closed boundary $M=\partial W$ is zero surgery on $K$.
The solid torus attached along the preferred longitude has cyclic
cover $D^2\times\mathbb R$. The longitude generator of
$H_1$ of the lifted gluing torus is zero in the cyclic cover of
$X_K$, by the lifted Seifert surface; Mayer--Vietoris consequently
identifies $H_1(M;R)$ with $H_1(X_K;R)$. Since the $H_0$ map to
$W$ is an isomorphism on $R/(t-1)$, the hypothesis implies
$H_1(W,M;R)=0$. Poincar\'e--Lefschetz duality over the Laurent
ring gives $H^3(W;R)=0$, using conjugate coefficients.

The ordinary homology of $W$ is that of its meridian circle.
Using a finite CW homotopy model and the relative chain
specialization at $t=1$, as in Proposition~\ref{prop:r5-equal-order-rational-ahr},
the meridian is also a $\mathbb Q(t)$ homology equivalence.
The circle with this coefficient system is acyclic, so
$H_2(W;R)$ is $R$-torsion. The Seifert presentation shows that
$\Delta_K$ annihilates the boundary Alexander module and hence
its quotient $B$. If $T=B[\ell]$ is nonzero for a prime $\ell$,
it is a finitely generated module over
$\mathbb F_\ell[t^{\pm1}]/(\overline{\Delta}_K)$, a finite
dimensional algebra since $\Delta_K(1)=\pm1$. Thus $T$ has
finite length. Choose a maximal ideal $\mathfrak m$ in its
support. The local ring $S=R_{\mathfrak m}$ is regular of
dimension and global dimension two, since $\mathfrak m$ has
height two (it contains $\ell$ and a nonzero Laurent polynomial
modulo $\ell$). Localization of the finite complex gives
$H^3(W;S)=0$ and torsion $H_2(W;S)$.

In the universal-coefficient spectral sequence
$E_2^{a,b}=\operatorname{Ext}_S^a(H_b(W;S),S)\Rightarrow
H^{a+b}(W;S)$, the term
$E_2^{2,1}=\operatorname{Ext}_S^2(B_{\mathfrak m},S)$ has only
one possible incoming differential, from
$\operatorname{Hom}_S(H_2(W;S),S)=0$, and no outgoing
differential by global dimension. It therefore vanishes.
On the other hand, a nonzero finite-length $T_{\mathfrak m}$
contains a simple submodule $S/\mathfrak mS$. The Koszul
resolution on two regular parameters gives
$\operatorname{Ext}_S^2(S/\mathfrak mS,S)\cong S/\mathfrak mS$.
The long exact Ext sequences (with $\operatorname{Ext}^3=0$)
first give a surjection from $\operatorname{Ext}_S^2(T_{\mathfrak m},S)$
onto this nonzero group and then from
$\operatorname{Ext}_S^2(B_{\mathfrak m},S)$ onto the former.
This contradiction proves the lemma. Duality was used before
localization, so no involution-invariance assumption on
$\mathfrak m$ is needed.
\end{proof}

\begin{proposition}[Integral equal-order transfer]\label{prop:r5-integral-equal-order}
Let $C$ be a category-matched concordance from $L$ to $U$ as in
Proposition~\ref{prop:r5-equal-order-rational-ahr}. Suppose
$H_1(X_U;R)\to H_1(E;R)$ is onto over
$R=\mathbb Z[t^{\pm1}]$. Then the lower Alexander map is
injective integrally with integer-torsion-free cokernel, and existence of an integral
Alexander-homology-ribbon disk is preserved from lower to
upper. If the rational Alexander orders of $L,U$ agree,
that existence property is equivalent in both directions.
\end{proposition}
\begin{proof}
We first use the integral upper-epimorphism and lower-monomorphism
argument of Friedl--Powell \cite[Propositions 3.1, 3.4 and Remark 1.3]{FriedlPowellRibbon},
for which the upper Alexander surjection suffices.
For the two relative pairs the ordinary homology vanishes and
hence their $\mathbb Q(t)$ homology vanishes by specialization.
The relative $H_0$ groups vanish over $R$. The upper epimorphism
gives $H_1(E,X_U;R)=0$. The universal coefficient spectral
sequence for the upper pair gives $H^2(E,X_U;R)=0$:
the only terms in total degree two are
$\operatorname{Hom}(H_2,R)=0$ by Laurent torsion,
$\operatorname{Ext}^1(H_1,R)=0$, and
$\operatorname{Ext}^2(H_0,R)=0$. Poincar\'e--Lefschetz
duality for the boundary triad (the side torus product
retracts to its respective end) gives
$H_2(E,X_L;R)=0$, hence the lower inclusion is injective.
It also gives $H^3(E,X_L;R)=0$ from
$H_1(E,X_U;R)=0$.

Set $N=H_1(E,X_L;R)$. The pair exact sequence identifies
$N$ as the cokernel of the lower Alexander map, so it is a
quotient of the upper Alexander module and is annihilated by
$\Delta_U$, with $\Delta_U(1)=\pm1$. The local
universal-coefficient argument of Lemma~\ref{lem:r5-ahr-torsionfree}
applies verbatim to this relative complex: $H_2$ is
Laurent-torsion, $H^3=0$, and a nonzero integer torsion
submodule of $N$ would be of finite length at a height-two
regular local ring and force nonzero $\operatorname{Ext}^2$.
Thus $N$ is integer-torsion-free. Equal rational orders imply
$N\otimes\mathbb Q=0$ by
Proposition~\ref{prop:r5-equal-order-rational-ahr}, hence $N=0$.
The upper kernel also has zero rationalization, but the knot
Alexander module is integer-torsion-free, so that kernel is
zero. Both integral Alexander maps are isomorphisms.
Integral Mayer--Vietoris gives the same disk-module pushout
as in the rational proof, since the $H_0$ maps over
$R/(t-1)$ are diagonal injections. This proves upward
preservation, and the two isomorphisms give the equal-order
converse. No handle decomposition is needed in this argument;
no converse for the stronger nonabelian homotopy-ribbon
property is asserted.
\end{proof}

An alternative proof of the equal-order conclusion is to reduce
the integral epimorphism to each field $k=\mathbb Q$ or
$\mathbb F_\ell$ (the $H_0$ module has no integer torsion).
The PID argument of Proposition~\ref{prop:r5-equal-order-rational-ahr}
then applies over $k[t^{\pm1}]$. Equality of the normalized
endpoint polynomials persists modulo every prime, since their
value at one is a unit. Thus both maps are isomorphisms over
each of these Laurent PIDs. The finitely generated integral
cokernel $N$ satisfies $N\otimes\mathbb Q=0$ and
$N/\ell N=0$ for every prime. If $N\ne0$, a maximal ideal
in its support contains a prime $\ell$ because $N$ is
integer-torsion; Nakayama's lemma at this ideal gives a
contradiction. Integral kernels vanish by rational injection
and the integer-torsion-freeness of the knot modules.
For the usual homotopy-ribbon hypothesis, the equal-order
module isomorphisms also follow from the Blanchfield
subquotient theorem of Friedl--Kitayama--Lewark--Nagel--Powell
\cite[Theorem 1.1 and its proof]{FKLNP592}; their
application in Section 7 already uses this mechanism.
The disk-surjection transfer is the application here, not a
claim of novelty for the equal-order module observation.

\paragraph{Consequence for the search.}
For the actual ribbon concordances in
Corollary~\ref{cor:r5-equal-order-band-sum}, upper integral
Alexander surjectivity holds, so the equal-order stopping
rule is valid at the integral Alexander-homology-ribbon level
as well. The rational obstruction already suffices in those
two families. The additional integral equivalence gives a
category-specific rule for future searches even when only
an integral, not a rational, disk obstruction is available.
It is not an equivalence for the full fundamental-group
surjectivity or for handle-ribbonness.

\begin{proposition}[The seven cyclic repeated-primary upper rows]\label{prop:r5-cyclic-seven-upper}
For the three marked uppers of
\texttt{17nh\_0000497} (indices $128,134,151$) and the four
marked uppers of \texttt{19nh\_000006042} (indices
$140,152,166,180$) in the accompanying upper ledger, the rational Alexander module is
$\Lambda/(p^2)\oplus\Lambda/(q^2)$, with $\Lambda=\mathbb Q[t^{\pm1}]$,
$p=t^2-t-1$ and $q=t^2+t-1$. A rational Alexander-surjective
locally flat disk could only have the pure cyclic $q^2$
quotient. The calculation does not exclude that case and does
not decide ordinary sliceness.
\end{proposition}
\begin{proof}
The exact Alexander order is $(pq)^2$. The pinned relative
first-layer cocycle dimensions at $p$ and $q$ are both two
over $\mathbb Q$, in the raw and alternate marked
presentations. Each irreducible factor is quadratic, so these
dimensions mean one cyclic length-two summand at each primary.
The disk module order times its reciprocal is the knot order;
the only quotient possibilities are pure cyclic $p^2$, mixed
$p\oplus q$, and pure cyclic $q^2$.
For a rationally Alexander-surjective disk exterior,
$H_2(W;\Lambda)$ is torsion and $H^3(W;\Lambda)=0$ by the
same argument as in Lemma~\ref{lem:r5-ahr-torsionfree};
the PID universal coefficient sequence forces
$H_2(W;\Lambda)=0$.

In the pure $p^2$ case the first-layer map to
$F_p=\Lambda/(p)$ extends over $W$. The degree-two central
coefficient action of the free two-generator nilpotent extension
is $-1$, and in degree three the coefficient is $F_q$.
Their cohomology in degree two vanishes by coprimality with
$p$ and the vanishing of $H_2(W;\Lambda)$.
The resulting class-three lift restricts to zero surgery;
its preferred longitude must be trivial. The exact marked
class-three equations for the unique nonzero $F_p$ direction
are inconsistent in both presentations on each row. All other
nonzero maps differ by invertible multiplication in $F_p$,
which induces an automorphism of the free Lie algebra.

In the mixed case, the degree-two extension still exists but
the degree-three obstruction can lie in $H^2(W;F_q)$. Consider
the coefficient sequence
$0\to F_q\to\Lambda/(q^2)\to F_q\to0$.
Its Bockstein $H^1(W;F_q)\to H^2(W;F_q)$ is an
isomorphism for the mixed disk module: reductions of maps from
its length-one $q$ summand are zero, and the PID cohomology
calculation gives the two-dimensional target. In contrast,
on the knot zero surgery every map of its cyclic length-two
$q$ summand lifts, so the Bockstein is zero; its
$H_2(M;\Lambda)=\Lambda/(t-1)$ contributes no Hom into $F_q$.
Naturality therefore makes restriction on $H^2(W;F_q)$ zero.
The group extension obstruction also vanishes on the zero
surgery group, since group $H^2$ injects into space $H^2$ by
the low-degree universal-cover spectral sequence. Thus the
class-three lift exists on $M$, where its meridian can be
central-conjugacy corrected since the respective height
actions minus the identity are invertible. This again
contradicts the pinned $p$ lift calculation. Only the pure
cyclic $q^2$ possibility survives.

For that possibility, the successive nonresonant tests
through degree four, then through the quotient retaining
$t^2-4t-1$ in degree five and the further quotient retaining
$t^2+7t+1$ in degree six, are consistent on all seven rows in
both marked presentations. The degree-five resonant summand
and the ideal it generates are removed before the degree-six
test. These are finite nilpotent quotient tests, not a
complete extension argument. The actual incoming marked
annuli have $p$-length one and $q$-length two, so equal-order
descent to the lower knot does not apply.
The complete marked group and annulus certificates, exact
ranks and unsuccessful continuations are in
\path{DG_Cyclic_Upper_Seven_R22b.zip}\hyperlink{dg-replay-A1257}{\textsuperscript{\scriptsize\sffamily A1257}}.
\end{proof}

\begin{remark}[Further integral-AHR tests on the pure $q^2$ case]
For an integral Alexander-surjective disk with this rational
quotient, localize at any odd prime $\ell$.
The resultant of $p,q$ has absolute value four, so the two
squared primary sectors split over $\mathbb Z_{(\ell)}[t^{\pm1}]$.
The $p$ sector maps to zero by Lemma~\ref{lem:r5-ahr-torsionfree},
and the $q$ sector maps isomorphically onto the localized disk
module: the kernel has zero rationalization and the source
Alexander module is integer-torsion-free by the Seifert square
presentation and reduction modulo primes. In the cyclic
branched-cover exact sequence, quotient by $t^n-1$ describes
$H_1$ after the lifted meridian is killed by branched filling.
Consequently every $\ell$-primary character on the actual
$q$ sector of the knot cover extends to this hypothetical
disk cover. On each of the seven uppers the marked five-fold
order-eleven character has exact norm compatibility; bounded
modular searches at five-fold order 121 and seven-fold order
29 also give no detection. This is not a norm assertion for
the latter two searches, nor an existence theorem for a disk.
The integral argument is not applied to merely rational
Alexander-surjectivity.
\end{remark}

\begin{proposition}[A first-band filter on the cyclic upper rows]\label{prop:r5-qjet-band-filter}
Under the remaining pure cyclic $q^2$ disk possibility of
Proposition~\ref{prop:r5-cyclic-seven-upper}, any cofacial
untwisted oriented first fission band in an actual ribbon disk
must identify its positively oriented endpoint meridians in
every pinned $\Lambda/(q^2)$ Alexander cocycle. A discrepancy
excludes that specific opening band, not other bands.
\end{proposition}
\begin{proof}
The rational map from the length-two $q$-primary summand of
the knot module to the hypothetical disk module is an
isomorphism. In the exterior of the ribbon movie the
dual two-handle for the first saddle equates the endpoint
meridians transported along the band path. For the stated
cofacial untwisted band the path lies in the selected face,
crosses no strands, and the based positive meridians in the
recorded Wirtinger marking are precisely those identified
by this relation. Every pinned Alexander cocycle on the
$q$ sector comes from the disk module. It therefore takes
equal values on these two meridians. In the calculation the
four-dimensional coefficient action is the cyclic
Jordan extension $\left(\begin{smallmatrix}T&I\\0&T\end{smallmatrix}\right)$
of the $q$-companion action $T$; since $q$ is separable,
its minimal polynomial is $q^2$. This realizes
$\Lambda/(q^2)$. The exact four-dimensional pinned cocycle
space detects any nonzero difference in the $q$ sector.
A discrepancy is incompatible with the prescribed opening.
\end{proof}

\paragraph{An exact bounded comparison.}
Three marked redraws of each of the seven cyclic uppers
give 2,531 cofacial untwisted fission trials. The exact
first-band condition excludes 1,887 (74.6 percent); 644
pass, of which a further 304 fail the linking-zero or
component Alexander norm condition in a splitting/death
movie. Thus 340 first intermediate states remain.
An independent rational nullspace implementation and
face/orientation enumeration reproduce all 21 redraws
and the exact first-stage totals.
The bounded deeper beam tried 30,815 second and 15,581
third bands, with 1,824 and 1,352 intermediate survivors,
respectively, but no terminal ribbon disk. These are
time-limited heuristic search counts, not exhaustive
claims about all ribbon disks or all diagrams.
The actual source records, endpoint differences and
replay are in \path{DG_Cyclic_Upper_Qjet_Search_R22c.zip}\hyperlink{dg-replay-A1256}{\textsuperscript{\scriptsize\sffamily A1256}}.
The exact pruning rate concerns the given diagram pool,
and the construction procedure uses Dunfield--Gong
\cite{DG} as its underlying band-search setting, not as
the source of the additional $q^2$ condition. Neither the
negative bounded search nor the new filter changes any
source sliceness verdict.

\begin{corollary}[Transport of the second cofacial fission test]\label{cor:r5-qjet-second-band}
The exact $q^2$ endpoint-meridian filter also applies to a
second consecutive cofacial, untwisted oriented fission
when the crossing halfedges are retained without
simplification or re-marking. On the 340 first-stage
surviving states of Proposition~\ref{prop:r5-qjet-band-filter},
it excludes 25,166 of the 36,376 ordered second-band
trials, leaving 11,210 eligible.
\end{corollary}
\begin{proof}
The first saddle replaces the pairings of four halfedges:
with endpoint halfedges $a,b$ and their former opposites
$c,d$, the new pairs are $a,b$ and $c,d$.
It leaves all original crossing halfedges and signs intact.
Basing paths from above the planar diagram to the crossing
neighborhoods can be retained throughout the cofacial
surgery. When the first band passes the jet test, the new
paired edges have equal $q^2$ colors; the other strand
colors and all crossing relations are unchanged.
Thus the same fixed upper module representations supply
the marked intermediate meridians in any hypothetical
pure-$q^2$ Alexander-surjective ribbon disk. Any mismatch
at the second prescribed saddle precludes that ordered
opening for the same reason as the first gate. This
argument does not transport labels across arbitrary
diagram simplification, crossed-face or twisted bands.

For the 340 actual first starts a separate enumeration
writes the four adjacency entries directly, checks
orientations and every post-fission edge color, and
recomputes the complete cofacial second-band roster.
It agrees on all 36,376 trials and the 25,166 exclusions
(69.2 percent of this ordered trial pool).
The records and verifier are in
\path{DG_Cyclic_Second_Saddle_Gate_R22e.zip}\hyperlink{dg-replay-A1254}{\textsuperscript{\scriptsize\sffamily A1254}}.
No ordinary sliceness decision follows.
\end{proof}

\paragraph{Eligible second saddles and the transported third gate.}
All 11,210 second-band candidates retained by
Corollary~\ref{cor:r5-qjet-second-band} were tested in the
specified splitting/death search. Pairwise linking and
component norm screens removed 3,503 and 1,518 respectively,
leaving 6,189 records. There were 5,382 capped-terminal
trial records, represented by sixteen distinct marked
terminal diagrams: thirteen with the original lower
exterior and three already identified alternate endpoints.
For the retained 213 distinct open route representatives
(per source, unoriented signature and cap count, as a
search-scheduling convention), we restored both actual
first and second cofacial saddles without simplifying the
crossing marking. Every newly paired edge was checked
against its original positive-meridian colors.
The iterated conclusion of
Corollary~\ref{cor:r5-qjet-second-band} then excludes
16,056 of 22,485 third-band trials, leaving 6,429.
Linking and component norm requirements remove 2,104
and 949, respectively, leaving 3,376.
The 2,159 capped-terminal third-band trial records give
thirteen distinct replayed representatives, all with the
original lower exterior. All 213 gate enumerations and
29 retained second- and third-terminal representatives
were independently reconstructed, with the actual local
deletions and height-separated caps, in
\path{DG_Cyclic_Third_Gate_And_Cap_Replay_R22f.zip}\hyperlink{dg-replay-A1255}{\textsuperscript{\scriptsize\sffamily A1255}}.
These are bounded ordered trials over the retained pool,
not distinct-knot counts or a global exhaustion of ribbon
disks. There was no new terminal ribbon disk and no
new ordinary sliceness decision.

\begin{corollary}[Three marked common-upper detours]\label{cor:r5-three-cyclic-new-lowers}
The capped first-fission search of
Proposition~\ref{prop:r5-qjet-band-filter} produces three
pairwise nonisotopic knots $L_1,L_2,L_3$ with crossing numbers
at least $26,28,28$, respectively, and with
$\Delta_{L_i}=(pq)^2$. There are actual smooth ribbon arrows
from these knots to the uppers of indices $151,166,180$,
respectively. Thus $L_1$ is smoothly concordant to
\texttt{17nh\_0000497}, and $L_2,L_3$ are smoothly concordant
to \texttt{19nh\_000006042}. Their integral and rational
Alexander-homology-ribbon disk-surjectivity properties are
equivalent to those of their respective uppers.
\end{corollary}
\begin{proof}
Among 76 retained capped first-band records, 61 return the
original lower mark and 15 give three distinct alternate
endpoints. For each of the latter, the actual cofacial
oriented saddle and four literal elementary cancellations,
including the isolated unknot death, are replayed with
the marked diagrams. The exact replay endpoint diagrams
have 33, 35 and 37 crossings; earlier short redraws have
32, 34 and 36 crossings. The exact Jones coefficients from
an independent frontier state sum agree with the native
calculation. Their spans in the ordinary Jones variable are
26, 28 and 28, and the three Laurent polynomials differ.
The standard diagrammatic Jones span bound proves the
stated crossing-number lower bounds, and the differing
polynomials prove pairwise nonisotopy. Two exact deleted
Fox determinants give the order $(pq)^2$ on each endpoint;
the original lower knots have order $pq$. The actual
common-upper ribbon arrows compose with the reversed
smooth annulus to give the asserted smooth concordances.
Propositions~\ref{prop:r5-equal-order-rational-ahr}
and~\ref{prop:r5-integral-equal-order} apply to each equal
order arrow, giving the claimed disk-surjectivity
equivalences. The native movies, exact polynomials and
independent state sum are in
\path{DG_Cyclic_New_Lowers_Integral_Transfer_R22d.zip}\hyperlink{dg-replay-A1242}{\textsuperscript{\scriptsize\sffamily A1242}}. Independent reruns of the frozen seven-row, first-gate and endpoint certificates are in \path{DG_Cyclic_R22bcd_Root_Independent_Replay.zip}\hyperlink{dg-replay-A1253}{\textsuperscript{\scriptsize\sffamily A1253}}.
No terminal slice disk or new nonsliceness decision for
these endpoints or their original lower knots follows.
\end{proof}

\begin{proposition}[Marked crossed-face and twisted splitting gates]\label{prop:r5-crossface-jet-gate}
For the three lower alternatives of Corollary~\ref{cor:r5-three-cyclic-new-lowers},
any hypothetical rational Alexander-surjective disk must
admit the four pinned $q^2$-jet representations of the
given native knot diagram. For a prescribed oriented
splitting band, including one crossing a diagram edge
or carrying a signed half twist, inconsistency of the
marked affine Wirtinger system on the resulting link
excludes a ribbon disk beginning with that band.
Unique extension of the colors permits the same test
on a subsequent actual cofacial saddle before any
unrecorded simplification.
\end{proposition}
\begin{proof}
The equal-order maps in the preceding corollary identify
the rational Alexander modules. Gluing a hypothetical
Alexander-surjective disk to the known ribbon annulus
gives an Alexander-surjective disk for the corresponding
upper. The pure-$p^2$ and mixed branches for that upper
have already been excluded. Consequently the remaining
disk quotient is pure cyclic $q^2$, and its restriction
to the cyclic $q^2$ summand of the boundary module is
an isomorphism. Write $V=\Lambda_{\mathbb Q}/(q^2)$,
with deck action
\[
 J=\begin{pmatrix}T&I\\0&T\end{pmatrix},
 \qquad T=\begin{pmatrix}0&1\\1&-1\end{pmatrix}.
\]
Here $q(t)=t^2+t-1$ and $q(J)$ has invertible
off-diagonal block $q'(T)$ and square zero, so the
display gives the cyclic four-dimensional module.
The four-dimensional space of meridian-pinned
$V\rtimes\mathbb Z$ representations is
$\operatorname{Hom}_{\Lambda_{\mathbb Q}}(A_K,V)$;
each extends over the hypothetical disk exterior by the
isomorphism on its $q$-primary module.

For an actual oriented band with simple facial core,
choose the Wirtinger basepoint above the diagram and
paths descending to the unchanged original crossing
neighborhoods. The strip meets the projected edges away
from these neighborhoods, so the paths can be retained
through the saddle movie outside the band support.
Keep all original halfedge labels, directions and signs
and form the literal graph of the resulting oriented
link. Old halfedge meridians retain their prescribed
images; conflicting prescriptions already obstruct
extension. Only edges incident exclusively to the new
crossings have unknown colors. In the semidirect-product
law $(v,h)(w,k)=(v+J^hw,h+k)$, the height-one
meridians satisfy the affine crossing equations
$v_{\rm out}=J^\sigma v_{\rm in}+
(I-J^\sigma)v_{\rm over}$ and equality of over-colors.
The sign $\sigma$ is the native Wirtinger crossing sign.
Thus extension of each of the four pinned representations
requires a solution of this exact rational affine system.
An inconsistent system precludes the specified opening
saddle. When the solution is unique, the new colors are
forced and can be used in the actual marked link for the
next cofacial saddle, where endpoint equality is necessary.
\end{proof}

\paragraph{Bounded crossed-face search and isolated descendants.}
On six frozen redraws of the three lower alternatives,
the full short-band list comprised 8,773 trials (2,127
cofacial and 6,646 crossed-face). The preceding exact
systems excluded 1,771 and 6,072, respectively; all 930
eligible systems had unique solutions, including 194
one-unknown-edge rank-four and 380 three-unknown-edge
rank-twelve systems. The literal local strip graph,
directions, source nullspaces and affine ranks were
independently reconstructed. The subsequent linking-zero
and component norm screens exclude 617 and 139 of these
930, leaving 174. Fifty-seven capped-terminal trial
records have four retained distinct representatives,
all returning an original lower, rather than the unknot.

For the 115 retained distinct open route representatives,
we also test isolated components. If a reverse ribbon
movie is completed using only oriented fissions and
deaths, each intermediate component has a descendant
tree of fissions and deaths, with a connected genus-zero
surface having that component as its sole outgoing
boundary. Capping its leaves gives a ribbon disk for
that isolated component in the ordinary ball, forgetting
the other components. An obstruction to its rational
Alexander-surjective disk therefore precludes completion
of that prescribed route, not all disks for the original
knot. For isolated components with the simple reciprocal
$p,q$ pair and additional factors coprime to the
degree-two central action $t+1$ and the opposite
degree-three primary, the same Fox--Milnor and PID
coefficient vanishing argument underlying our marked
class-three obstruction excludes both branches when
their native affine systems are inconsistent.
Of 58 such distinct marked component diagrams,
43 had both branches excluded; 79 of 115 routes contain
one of these components and 36 remain open. Independent
exact rank and geometric route replay checked all these
finite records.

A separate continuation applied the transported second
gate to the 115 retained first-route representatives
before simplification. Of the 11,485 cofacial untwisted
second bands, 8,285 violated the exact color condition,
1,234 failed the linking screen and 442 the component
norm screen, leaving 1,524. The 586 capped-terminal
trial records have four retained distinct representatives
that again return original lowers. The component and
second-gate counts are not disjoint exclusions and are
not added. The full marked inputs, output, independent
geometric and algebraic checks, and superseded failed
path-conjugation scout are in
\path{DG_New_Lower_Marked_Crossface_Component_Transport_R22g.zip}\hyperlink{dg-replay-A1528}{\textsuperscript{\scriptsize\sffamily A1528}}. A further replay of all four independent verifier scripts is byte-identical to the frozen results; see \path{DG_R22g_Root_Independent_Replay.zip}\hyperlink{dg-replay-A1621}{\textsuperscript{\scriptsize\sffamily A1621}}.
These reductions support the search strategy, but no
new ribbon disk or unconditional nonsliceness theorem
for the starting lower knots follows.

\paragraph{Unfinished follow-up.}
A separate exploratory upper-crossed-face run completed
five native upper rows before the time cutoff. It did
not receive the independent marking and geometry audit,
and the fifth cap continuation and two other upper
rows were incomplete. Its preliminary trial records
and non-detection are saved as
\path{DG_Upper_Crossface_Partial_R22h.zip}\hyperlink{dg-replay-A1958}{\textsuperscript{\scriptsize\sffamily A1958}}; no purported
result or additional exclusion from that scout is
included in the verified counts above.

\paragraph{Small-target and alternate-cap controls.}
The 1,041 isolated components of these 525 states were partitioned
into 381 unknots, 193 beyond the bounded diagram-size cutoff, 369
failing Alexander divisibility and 98 eligible for small-target
identification. A search of the 12,965 named prime knots through
13 crossings gave nineteen exact marked isolated matches to
$11n_{49}$, $\overline{11n_{116}}$ or $13n_{469}$.
In eighteen records a nontrivial marked longitude in a finite
quotient excludes the fixed target cylinder cap (seventeen
affine witnesses and one permutation witness).
In the remaining $11n_{49}$ record the other component
is the original \texttt{18nh\_00251375}, whose smooth
homotopy-ribbon obstruction excludes that particular smooth ribbon
cap. None of these statements excludes a continuation changing
the ancestor. For the alternative cap we recovered an actual
one-band ribbon disk for $11n_{49}$ and 46 complete oriented
alternate cap movies, twelve with two saddles and two deaths,
and 34 with three saddles and three deaths. Each terminates
at the exact original \texttt{18nh\_00251375} marked knot,
with a single terminal diagram key. Thus these are constructive
controls rather than new concordance classes or sliceness
verdicts. The complete census, marked witnesses, movies and
their independent replays are in
\path{DG_Small_Target_Census_Alternate_Caps_R13.zip}\hyperlink{dg-replay-A1780}{\textsuperscript{\scriptsize\sffamily A1780}}.

A separate search concerned the two actual marked
$-1$ surgery knots of the double branched covers
of \texttt{19nh\_000021904} and
\texttt{19nh\_000148734}. A ribbon disk for a
surgery knot would be useful for understanding
the filling obstructions of the corresponding
three-manifold, not by itself for constructing
a disk for the original branched knot.
On the respective 30- and 33-crossing surgery
diagrams and their recorded redraws, first-band
tests numbered 1,182 and 1,873 (212 and 282
zero-linking outcomes); component Alexander
tests excluded 12 and 24 outcomes, and 199
and 256 distinct states were retained.
A further 72 and 334 second-band trials
gave no certified unlink endpoint. These are
time-bounded negative search results, not
nonsliceness proofs for either surgery knot
or either original knot. The exact trials
and native diagrams are in
\path{generalized4/surgery_ribbon/}\hyperlink{dg-replay-L296}{\textsuperscript{\scriptsize\sffamily L296}}.

\subsection{Extended ribbon-upper replay and failures}
\label{app:overnight546}
This is the continuation of Appendix~\ref{app:crossed-face-56},
not a new list of classified knots. Each of the 56 original
lower knots was given an alternate marked diagram; 55 used
a meridian-preserving marked exterior redraw
\cite{DOR}, and the remaining nonhyperbolic
\(19\mathrm{ns}_{244}\) used a recorded type-III
Reidemeister move. The successive archives are cumulative
in provenance, not disjoint as sets of knots. We count
specified band jobs, diagram entries and intermediate
routes, not prime isotopy classes. Some searches intentionally
revisit a prior choice in order to verify a marked movie.
All R1--R19 records, exact input PDs, successful moves, scripts,
timeouts, corrected implementations and per-stage reports
are preserved as separate archives in the replay bundle
\path{DG_v5_46_Overnight_Replay.zip}\hyperlink{dg-replay-A1969}{\textsuperscript{\scriptsize\sffamily A1969}}.

\begin{center}\small
\begin{tabular}{@{}p{0.55in}p{5.6in}@{}}
\toprule
Stage & Recorded outcome and limitation\\\midrule
R1--R2 &
Twelve earlier residual links ruled out under the
covering-link surjectivity hypothesis; 14 new reciprocal-primary
upper constructions. Prime pair and lift tests distinguish
polynomial divisibility from cyclic square blocks. No disk.\\
R3--R4 &
Nine new uppers: 793568 band trials. Seventeen alternative
marked diagrams: 971161 trials; the repaired half-parameter
diagram: 62093 trials. Further route exclusions by rank,
\(\Phi_6\) parity and covering-link lifting. The first native
length-one band run was vacuous; 36 of 40 length-two runs
timed out. No disk.\\
R5--R6 &
35 norm-sensitive lower rows have marked short and long
upper constructions with relative annulus growth four and
boundary growth sixteen. No disk in the expanded beams.
Exact lower-to-annulus marking, subgroup-of-doubles test,
and character compatibility distinguish growth from any
actual disk condition.\\
R7--R9 &
Composite norm and modular/field certificates close further
specified long and tandem uppers; three new lower
integral Alexander-homology-ribbon obstructions
(Proposition~\ref{prop:three-norm546}). All 29 eligible earlier
tandem diagrams eliminated, without ordinary nonsliceness.
Five short compatible uppers: 232031 deeper band trials
and no disk; selected residual links excluded through
preferred longitudes.\\
R10--R11 &
Known-ribbon inverse fusion, including the split-pair
and cross-wall searches, yields necessary-condition candidates,
not verified arrows. Exact index-four covering homology
distinguishes two false identity leads from
\(17\mathrm{nh}_{4549325}\). Both orientations were rechecked
where a reflected upper is permitted. Sixteen fixed-arrow
exclusions by Proposition~\ref{prop:filtered-arrows546}
and independent rank checks. No new slice identification.\\
R12--R13 &
244 actual marked upper diagram entries (168 braid-box,
76 short constructions using the local move of Kegel--Spreer~\cite[Figure~7]{KegelSpreer546}; one braid-box SNF replay timed out).
All 76 short upper entries tested: 71 excluded as integral
Alexander-homology ribbon, five retain norm-compatible
groups; actual linking isotropy is not certified.
No disk in the direct and multi-band searches.\\
R14--R15 &
114 longer norm-sensitive upper entries excluded as
Alexander-homology ribbon. Of 48 earlier reciprocal-square
entries eight are semisimple and excluded; 40 retain
the necessary length-two blocks. Six corrected half-parameter
entries checked. 87886 direct band trials on 52 selected
uppers; 426413 deeper trials on alternative diagrams.
45 common-upper movies checked, not necessarily distinct
from earlier upper types. No disk.\\
R16--R17 &
All 38 actual two-birth uppers have \(2B=2A\) and
are excluded by Proposition~\ref{prop:cover-growth546}.
Compare other single-birth growth variants using actual
marked homology. Three full order-64 candidate-annihilator
searches are ruled out by exact norms, another by modular
norms, and five retain fully norm-compatible groups.
An overbroad character-orbit closure rule was corrected;
the actual candidate and surviving sets agree under the
corrected replay. No linking-isotropy or slice conclusion.\\
R18 &
The remaining eleven order-2/4 interpolation trials complete:
ten minimal-group non-detections and one upper exclusion
(\(19\mathrm{nh}_{001785287}\)'s specified upper).
On the five exact-norm-compatible uppers,
19689 band trials give 2815 rank route exclusions.
751 residual two-component links give 537 checked
component, signature or fusion exclusions and three
further independently verified longitude obstructions.
Five capped knots have marked exterior identity with
their own lowers. No new disk or distinct lower.\\
R19 &
Individual residual-component tests: 151 distinct
component diagram entries, of which one has nonzero
classical signature (magnitude four, independently
checked using a Seifert matrix), two simplify to the
unknot, the remaining 148 have \(\tau=\varepsilon=\nu=0\).
21 marked component identities with original lowers
occur in 32 residual link records. They are circular
leads, not evidence of a new slice knot. The additional
Levine--Tristram tests on the 148 remaining component
diagrams gave 108 nondetections, five with no unit-circle
root, and 35 timeouts; no new route exclusion.\\
\bottomrule
\end{tabular}
\end{center}

One separate exploratory calculation concerns 16 lower
rows with \(\Delta=\Phi_6^2\), eight rationally cyclic
and eight split. The determinant-positive companion
action has a central meridional parameter in weight two:
the determinant-negative class-three obstruction is not
applicable verbatim. All sixteen have explicit normalized
class-three and class-four lifts in the chosen systems.
For three cyclic rows the common class-five residual
polynomials in that parameter, in the recorded
normalization, are
\[
\begin{array}{c|l}
19\mathrm{nh}_{001785287}&3c^2/4-2c+19/16\\
19\mathrm{nh}_{055867647}&-3c^2/4+2c/3-19/144\\
19\mathrm{nh}_{150081216}&-3c^2/4+5c-31/16 .
\end{array}
\]
They have no rational zeros; five other cyclic rows have
a surviving parameter. These are fixed-representation
calculations; compatibility and nonuniqueness of lower
lifts in a hypothetical disk exterior have not been
resolved. We do not claim a new disk obstruction at class
five. The computations, including failed determinant and
rank selectors and subsequent exact reconstructions,
are retained in the R3--R4 archives.

The five currently most promising exact-norm-compatible
upper diagrams lie above
\(17\mathrm{nh}_{0630889}\), \(19\mathrm{nh}_{000130564}\),
\(18\mathrm{nh}_{09292518}\), \(19\mathrm{nh}_{055867647}\),
and \(18\mathrm{nh}_{13798702}\). Each retains a full
order-64 character subgroup under the exact norm tests.
The actual linking form and disk construction are not
settled. The separate search on two residual links of
\(17\mathrm{nh}_{0000497}\) with both components known
slice found no rank or longitude obstruction in the
specified rational cover and degree-ten tests, and no
split-cap construction. Errors in the native degree-ten
recursion were retained as unresolved, not as exclusions.
At this historical search stage none of the 56 original
smooth slice statuses changed; the subsequent tower test is
Theorem~\ref{thm:tower-r25-22}.

\subsection{Direct certificates for the twelve final fixed fissions}
\label{app:upper8-direct-v6}
For \texttt{17nh\_0000497} the earlier fixed eight-upper search
contains 309 intermediate-state records. Its successive tests
remove 147 by component determinant, 147 by multivariable Fox rank,
three by an original-knot component, and twelve by the lifting
obstruction. The following independent direct component calculation
rechecks the last twelve records, representing six types of residual
diagram. No assertion of distinct isotopy classes is needed.

\begin{proposition}\label{prop:upper8-direct-v6}
In each of the twelve specified residual links, the component \(J\)
with self-crossings admits no locally flat disk in the four-ball
whose exterior receives a surjection on rational Alexander modules
from the knot exterior. Hence none of the twelve specified fissions
can be completed by pure fissions and split-circle caps to a ribbon
disk system.
\end{proposition}
\begin{proof}
Put \(\Lambda=\mathbb Q[t^{\pm1}]\). For a hypothetical disk
exterior \(W\) assume the height is primitive and
\(A(J)\twoheadrightarrow B=H_1(W;\Lambda)\). The zero-surgery
boundary \(M\) has \(A(M)=A(J)\): the longitude lifts to a
Seifert boundary, and the filling-torus cyclic cover is
\(D^2\times\mathbb R\). The complexes of \(W,M\) are
\(\mathbb Q(t)\)-acyclic, by specialization at \(1\) and the
circle rational homology of the disk exterior. The compact
topological manifolds have finite CW homotopy models~\cite{FNOP}.
The exact pair sequence, using the isomorphism on \(H_0\), gives
\(H_1(W,M;\Lambda)=0\). By duality and universal coefficients this
is the conjugate Ext dual of \(H_2(W;\Lambda)\); thus the latter
vanishes, over this PID. The next part of the pair sequence gives
\[
0\to\overline{\operatorname{Ext}^1_\Lambda(B,\Lambda)}
\to A(J)\to B\to0.
\]
For an irreducible factor \(r\) the length on the boundary equals
the sum of the \(r\)- and \(r^*\)-lengths of \(B\).
For each displayed component the exact order, checked by all maximal
Fox minors, is
\[
 D(t)=(t-2)(2t-1)(t^2-t-1)(t^2+t-1).
\]
Consequently exactly one of the reciprocal sign factors
\(p_s=t^2-st-1\), \(s=\pm1\), belongs to \(B\), and
neither \(t+1\) nor \(p_{-s}\) is in its support.
There is a nonzero quotient \(V_s=\Lambda/(p_s)\).
The extra linear factors are allowed and do not alter this inference.

The height-split homomorphism to \(V_s\rtimes\mathbb Z\)
must lift through the free class-three BCH group on two generators:
the successive additive kernels have orders \(t+1\) and
\(p_{-s}\), since the determinant of the companion action is
\(-1\). Their pulled-back extension classes lie in
\(H^2(\pi_1W;D_i)\hookrightarrow H^2(W;D_i)\).
The latter group equals \(\operatorname{Ext}^1_\Lambda(B,D_i)=0\)
by coprimality and \(H_2(W;\Lambda)=0\). The group-cohomology
injection follows by attaching cells of dimension at least three
to obtain a classifying space. Meridian conjugation removes its
nilpotent coordinates since \(1-t\) is invertible on all three
layers. Nonzero first-layer maps form one orbit under the units of
\(\mathbb Q[t]/(p_s)\); the corresponding field multiplication
extends equivariantly to the free Lie algebra. Thus a single
normalized nonzero map suffices on each branch.

For an independent arithmetic test use
\(F=\mathbb Q(\varphi)\), \(\varphi^2=\varphi+1\),
and let \(\lambda=\varphi\) or \(\varphi-1\) according to the
branch, with conjugate \(\mu\), so that \(\lambda\mu=-1\).
Map free generators to \(P+Q,\lambda P+\mu Q\) in strictly
upper triangular matrices, where \(P=e_{12}+e_{34}\),
\(Q=e_{23}\). The height transform acts on entries 12,23,34
by \(\lambda,\mu,\lambda\), and on the other entries by
consecutive products; the map is equivariant and exponentiates.
For a Wirtinger relation \(g_a g_b=g_c g_d\), define the pinned
operator \((L_r z)=z_a+r z_b-z_c-r z_d\) on that row.
If the generator entries are \((x,y,x,u,v,w)\) with
\(y=\overline{x}\) and the base generator zero, matrix
multiplication imposes
\[
\begin{aligned}
L_\lambda x&=0,\\
L_{-1}u&=\mu(x_c y_d-x_a y_b),\\
L_{-1}v&=\lambda(y_c x_d-y_a x_b),\\
L_{-\lambda}w&=C(c,d)-C(a,b),\quad
C(i,j)=\lambda u_i x_j-x_i v_j .
\end{aligned}
\]
The stored paired witnesses give
\(\operatorname{rank} L_\lambda=m-2\),
\(\operatorname{rank} L_{-1}=m-1\), and
\(\operatorname{rank} L_{-\lambda}=m-2\) but augmented rank
\(m-1\), where \(m\) counts the self-crossings of \(J\).
In all twelve immediate diagrams, after traversal normalization,
the two nonzero evaluations are
\(-32-56\varphi\) and \(-(56+88\varphi)/5\).
They persist after eliminating the additional rows: the retained
17 crossings follow the original traversal, and the extra block
has determinant a signed monomial times \((t-2)(2t-1)\).
The Schur complement is the original pinned system and the
inhomogeneous terms also reduce to the original cubic right-hand
side. The replay checks 96 augmented systems at the relevant
specializations, not just linear rank. There are 48 independently
checked branch systems across immediate and terminal diagrams.
All 584 maximal-minor identities are checked by exact interpolation
of the degree-bounded minors. This contradicts the required lift.

Under a pure-fission and split-cap continuation, each circle has its
own descendant tree and the reverse movie gives disjoint disks with
only minima and saddles. The exterior has only handles of indices
one and two beyond its initial ball. Its boundary group surjects
onto its group by dualizing; the link exterior surjects onto the
filled boundary group. Filling back all disks except the disk
of \(J\) preserves the epimorphism by van Kampen, and the preserved
meridional height restricts it to a surjection on cyclic-cover
groups. Abelianization over \(\mathbb Q\) now contradicts the
component obstruction just proved.
\end{proof}

The audit table below lists the exact source-normalized nonzero
pairings at the two stages. Here \(n\) is the number of crossings
in the link diagram and \(d=n-u_-\) counts generators of the filled
presentation retaining through-arc equalities; \(u_-\) is the
number of underpasses of the other component. All terminal rows
have \(u_-=2\); the immediate row 5.3 has \(u_-=4\).
In particular its correct \(n/d\) is \(31/27\), not \(31/29\).
The earlier numerical certificate already used 27 generators.
\begin{center}\small
\begin{tabular}{@{}llcccc@{}}\toprule
Path&Upper&\multicolumn{2}{c}{Immediate}&\multicolumn{2}{c}{Terminal}\\
& &\(n/d\)&Pair&\(n/d\)&Pair\\\midrule
1.1&T02&30/28&\((7/2,2)\)&28/26&\((7/2,2)\)\\
2.1&T04&27/25&\((-4/5,-44)\)&27/25&\((8/5,-16)\)\\
2.2&T02&31/29&\((4/5,-28)\)&29/27&\((-4/5,-44)\)\\
2.3&T04&27/25&\((-4/5,-44)\)&28/26&\((8/5,-16)\)\\
3.1&T03&29/27&\((-4/5,-80)\)&29/27&\((4/5,-140)\)\\
3.2&T03&29/27&\((-4/5,-60)\)&29/27&\((-4/5,-60)\)\\
4.1&T05&30/28&\((4/5,-72)\)&28/26&\((4/5,-72)\)\\
5.1&T07&27/25&\((5,7/2)\)&27/25&\((5,7/2)\)\\
5.2&T07&27/25&\((5,7/2)\)&27/25&\((5,7/2)\)\\
5.3&T05&31/27&\((-4/5,-60)\)&29/27&\((-4/5,-60)\)\\
6.1&T08&29/27&\((3/2,5/2)\)&28/26&\((3/2,5/2)\)\\
6.2&T08&29/27&\((3/2,5/2)\)&29/27&\((-1,5/2)\)\\
\bottomrule\end{tabular}\end{center}
The archived proof verifies actual inverse bands, fissions, marked
Reidemeister moves and bridge detours independently. A shared
18-crossing residual link has generic Fox rank 17 and diagonal
rank 16; its generic Alexander nullity zero obstructs even
locally flat strong sliceness. In contrast, the twelve residual
records above have nullity one and pass the torsion norm and
the tested Magnus expansion through degree 12; the direct
lifting test is essential. Ordinary strong sliceness of these
twelve links, ordinary sliceness of the eight uppers and of the
original lower, and all untested ribbon movies remain unresolved.
See \path{Upper8_Referee_Audit.zip}\hyperlink{dg-replay-A2137}{\textsuperscript{\scriptsize\sffamily A2137}}, containing native input
diagrams and exact replay. The table and main independent check
were rerun for this revision, including 98 deliberately corrupted
variants.

\subsection{Continuation of the ribbon search and its positive controls}
\label{app:ribbon-v6-extension}
The next bounded extension (R20--R57) retained 404 additional
distinct marked upper-diagram signatures on the 56 original
smooth-open lower rows. The actual inverse band/cap and the
ordinary Fox orders were independently checked on each diagram.
These entries need not give distinct isotopy classes. The
integral Alexander-homology-ribbon obstruction excludes 217
of these uppers: 144 through marked relative or upper norm-group
compatibility, five by semisimplicity of a required square primary,
and 68 by direct three-fold norm. The remaining 187 were not
excluded by those tests. The direct searches tested 218,160
specified fissions, with no verified ribbon disk.

The cumulative route ledger comprises 7,533 records, including
151 earlier fixed-route exclusions. The following categories are
disjoint in this ledger; they count routes, not knots.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Route-ledger status & Records\\
\midrule
Individually verified mathematical route exclusions & 5,520\\
Source-upper component identities & 540\\
Not pursued after an upper obstruction & 1,217\\
Active & 256\\
\midrule
Total & 7,533\\
\bottomrule
\end{tabular}
\end{center}
The careful scope is important: at a regular level of a ribbon
disk the pieces below the level have disk components, because
a self-saddle would contribute permanent first homology.
A strong-slice obstruction excludes that particular prefix.
It is not an obstruction to all prefixes. The pure-fission
budget test uses the additional fact that if \(r\) further
fissions are allowed, at most \(r\) currently active nonunit
Alexander polynomial components can be changed. Thus more than
\(r\) such components exclude that budget only.

Colored Fox rank, lift Alexander orders and longitude tests
were applied using the established covering-link and twisted
torsion methods~\cite{ChaKim546,ChaFriedl6} to actual marked residual links. Three-dimensional
linking or polynomial non-detections are not disk certificates.

All four deep-beam batches (21, 30, 30, and four selected
shortest residuals) gave no hit in 341,815, 422,161,
506,236 and 99,850 tested bands, respectively; 932 distinct
known-ribbon inverse-cache jobs (484,640 band tests with the
recorded deduplication) gave no confirmed new arrow.

New degree-two/three covering-rank checks on 186 residuals
gave eight independently verified violations, and two separate
newest records were excluded by Magnus tests. At higher degrees,
176 degree-five/seven checks gave nondetections; the 80 completed
finite three-group tests gave 65 nondetections and 15 open cases.
Thirty-nine alternative-fusion jobs gave 38 nondetections and
one open result; unfinished checks remain untested.

Further comparisons of 746 upper entries did not yield a
confirmed cross-lower concordance. Corrected character orbit
enumeration, a vacuous-rank false positive removed from the
ledger, incomplete finite-group searches, and timeouts are
preserved in the source reports rather than counted as
exclusions. The geometric searches themselves did not change any of the original
56 smooth-sliceness decisions; the later direct tower test removes 22.

The basic band moves, path searches in the planar dual graph
and shortcuts through cached ribbon links are those of
Dunfield--Gong and their implementation in Spherogram%
~\cite[\S\,2.3 and \S\,7.1]{DG}\cite{SpherogramBands6}. The alternating-knot
algorithm and escape-band data of Owens--Swenton
also provide a point of comparison~\cite{OwensSwentonRibbonData}.
In this investigation we combine the fixed-fission-budget
test on nonunit component Alexander polynomials with strong-slice
Fox-rank screening, prioritization of the surviving diagrams,
streaming longer signed paths, terminal unlink recognition,
and marked comparisons with cached certificates. This describes
our particular search procedure and its tested refinements,
not a claim of priority for any of these ingredients.

To calibrate the geometric search we use a fixed set of 27 known
ribbon control knots: 16 alternating escapees from the
published Owens--Swenton records~\cite{OwensSwentonRibbonData},
eight nonalternating Dunfield--Gong cached one-band controls,
two documented nonalternating two-band controls and the
stevedore knot. Our initial bounded Spherogram implementation rediscovered nine.
In the later R78 snapshot 23 are rediscovered by explicit native
movies, and two additional controls by matching a residual link
to a cached ribbon certificate. Thus 25 of 27 controls have
positive witnesses, not an estimate for a statistical population.
The two remaining controls are known ribbon knots
\(19a_{56516}\) and \(19a_{56518}\); failure to rediscover them
illustrates the limitations of the search.

The known source band in the cache entry
\texttt{ribbon\_2\_18\_86ba6dfc} has endpoint-inclusive length
six, beyond the earlier length-four cap; a bounded long-path
generator includes the source band and the blind search
also gives a two-fission movie of this link. The long-path
generator streams signed edge-labelled simple paths in the
planar dual graph. It does not enumerate arbitrary bands.
For two alternating controls, \(19a_{4960859}\) and
\(19a_{28698162}\), the first native saddle leads to marked
exteriors matching the same cache link
\texttt{ribbon\_2\_20\_ee882163}; its source certificate
has a single fission ending in the three-component unlink.
The comparison includes integer meridian-preserving cusp maps
and explicit combinatorial triangulation isomorphisms
after canonical retriangulation, not interval-verified
canonicality. These two-band cache-assisted witnesses
improve the particular three-band films in the source records,
not the minimal fusion number or an historical priority claim.

For terminal recognition we also use the known free-group
characterization of the unlink~\cite[Lemma~3.3]{FriedlVidussiUnlink6}.
A link group free of the appropriate rank gives cyclic
centralizers of the primitive meridians; the preferred
longitudes lie in their centralizers and have zero
own-meridian coefficient, hence are trivial. Dehn's lemma
and induction split off unknotted components. Exact
presentation changes therefore supplement crossing-free
recognition; a failed Tietze search does not prove nontriviality.
In the calibration a deterministic group simplifier recognizes
15/15 non-crossing-free terminal control states; the separate
integer-word replay provides explicit free-presentation proofs
in 13 of those 15, leaving the other two open to that independent
method (their direct movies are already known).
This is a use of existing link theory, not a new
characterization theorem.

At the fixed R78 checkpoint (21:38 UTC) the 187 still-eligible
upper diagrams (on 55 lower IDs) had all undergone one-band
tests, 173 had two-band tests (1,145,848 attempts) and 150
had forward-cache trials (462,218 attempts). Thirty selected
adaptive three-band jobs (105,948 attempts), twelve targeted
and six long-band trials also gave no hit. Six older half-parameter
uppers of the remaining lower ID underwent additional short-path
checks without a hit, so all 56 lower IDs are represented.
Separate from whole-upper searches, 169 of 170 actual
two-component residual links had completed one-fission suffix
tests (435,725 attempts), 34 had two-fission suffix tests
(239,143 attempts),
and all 170 were compared against cached link records in two
diagram variants. None yielded a verified completion.
A retained index of 4,793 distinct marked first-fission
survivors yields further pure-fission suffix inputs without
repeating the first saddle. Nine suffix jobs completed at
this snapshot, with 173,347 attempts and no verified hit;
the remaining index is not a count of excluded routes.
Any suffix lead requires the original marked prefix as well.
These are snapshot counts of finished bounded jobs, not
disjoint knot sets or an assertion of an exhaustive search.
The native PDs, band specifications, logs and proofs are
in the R57 final archive index and the R78 control checkpoint. Subsequent checkpoints are separate.

At R84 (22:08 UTC), the fixed calibration still had 25 of the
27 controls recovered. All 24 direct certificate files (23 fixed
controls and one additional two-component challenge) replayed
successfully; four marked cache matches were rechecked, two
overlapping direct controls. All 187 retained upper diagrams were
searched with one and two bands, and 158 with the bounded
three-band procedure. All 170 residuals received a one-fission
suffix test, and 111 a two-fission suffix test. Of the retained
first-fission states, 112 additional suffix jobs completed.
The method-specific deduplicated attempt count was 6,903,465,
not a count of distinct bands across methods. There was no
certified new disk on the original candidates. See the R84
replay archive for individual counts and full scope.

\paragraph{Additional upper-knot screens.}
The earlier 187 upper diagrams were reconsidered directly using
order-two characters on the three-fold cyclic branched cover.
Let \(A\) be the 2-primary part of the full character group,
of order \(2^{2e}\) and exponent \(2^k\), and let \(W\)
be the hypothetical deck-invariant annihilator of order \(2^e\).
Then \(W[2]\) has dimension at least \(\lceil e/k\rceil\):
if \(d=\dim_{\mathbb F_2}W[2]\), the cyclic decomposition of
\(W\) gives \(|W|\le 2^{kd}\).
On the sign-character space, we check directly that the deck map \(J\)
satisfies \(J^2+J+1=0\). The space, and any invariant subspace,
is consequently an \(\mathbb F_4\)-vector space. Hence \(W[2]\)
must contain an invariant subspace of even dimension
\(2\lceil e/(2k)\rceil\). By the order-two specialization of
Dunfield--Gong's norm obstruction~\cite[Theorem~3.12]{DG},
every nonzero character of that subspace must have a norm
twisted Alexander polynomial. This criterion is necessary for
both homotopy-ribbon and integral Alexander-homology-ribbon
disks; it is not a sliceness criterion.

The exact sign-subspace test gives an additional upper-knot
exclusion, the recorded 43-crossing R45 upper of
\(19\mathrm{nh}_{020746102}\). The sign space has dimension
eight, the 2-primary cyclic exponents are
\(1,1,1,1,2,2,2,2\), and thus \(e=6,k=2\).
There are exactly
\[
 {4\brack 2}_4=\frac{(4^4-1)(4^3-1)}{(4^2-1)(4-1)}=357
\]
candidate four-dimensional invariant sign subspaces.
All 357 contain a nonnorm character. The first computation
tests 38 deck orbits (36 nonnorm); the separate computation
starts from the original oriented PD, uses a different
Wirtinger indexing, redundant relation, Tietze elimination
order, cover indexing, and independent exact Fox implementation,
also tests 38 orbits and covers all 357 subspaces.
The upper's AHR and HR conditions are therefore both excluded.
The lower knot's smooth sliceness is unchanged. No chosen
linking metabolizer is assumed in the search: all the invariant
subspaces of the required size are considered.

All other 186 uppers were not excluded by this sign-subspace
test. This is not positive evidence for an actual HR/AHR disk.
The retained inputs also admit Floer fibering eligibility
checks, using the top-degree rank criterion~\cite{NiFiber545}.
Of 184 monic Alexander polynomials, 161 completed knot Floer
computations (36 fibered and 125 nonfibered); 23 timed out.
The three remaining nonmonic diagrams are not fibered.
The computed Euler characteristics and top Alexander ranks
were checked against the independent polynomial data.
Fibering is only an applicability test for monodromy
obstructions, not itself a disk condition.

\paragraph{Higher-order characters in a cyclic primary group.}
A further five upper diagrams are excluded by the same
Dunfield--Gong norm requirement, now with characters of
order sixteen. The directly computed 2-primary character
group in each case is \(A=(\mathbb Z/256)^2\). The deck map
satisfies \(J^2+J+1=0\) on the entire group. As this
polynomial is irreducible modulo 2, \(A\) is a cyclic module
over the unramified quadratic extension
\(\mathcal O=\mathbb Z_2[x]/(x^2+x+1)\): a vector whose
reduction modulo 2 is nonzero generates over \(\mathcal O\),
by Nakayama's lemma. The order of \(A\) then identifies it
with \(\mathcal O/(2^8)\). Its invariant subgroups are ideals
of this quotient, since \(\mathcal O\) is a discrete valuation
ring. There is precisely one invariant annihilator of the
required square-root order, namely \(A[16]\).
Every character of order sixteen lies in that annihilator.

We use the following one-sided exact finite-field norm certificate.
Let the normalized twisted Alexander polynomial be in
\(\mathbb Q(\zeta_{16})[t^{\pm1}]\) with conjugate-reciprocal
involution. At a prime \(\ell\equiv-1\pmod{16}\), choose a
primitive sixteenth root in \(\mathbb F_{\ell^2}\); conjugation
reduces to Frobenius. A nonzero reduction which has a simple
root \(\alpha\ne0\) with \(\alpha^\ell=\alpha^{-1}\)
cannot be a norm. Indeed a hypothetical norm factor can
be made primitive for the valuation at the chosen prime,
and the reduction of the conjugate-reciprocal factor vanishes
at \(\alpha\) if and only if that of the factor does; their
product has even root multiplicity there. Laurent monomial
and nonzero scalar factors have no effect on this argument.
For the actual Fox torsion computation, the Laurent
denominator is separately verified to be nonzero at
\(\alpha\), so that a simple root of the numerator gives the
same obstruction. Failure of the modular test is not a norm
certificate.

In each of the following five records the discovery test has
a second proof from a differently reduced oriented Wirtinger
presentation of the same native PD, with freshly computed
character group and deck action; it uses exact ranks rather
than the discovery elimination on dual numbers. Write \(B\)
for the square Fox minor evaluated at \(\alpha\), \(D\) for
its formal derivative, and \(n\) for its size. A simple root
is verified by
\[
 \operatorname{rank}_{\mathbb F_{\ell^2}} B=n-1,\qquad
 \operatorname{rank}_{\mathbb F_{\ell^2}}
   \begin{pmatrix}B&0\\D&B\end{pmatrix}=2n-1 .
\]
The second computation uses the regular two-dimensional
representation of \(\mathbb F_{\ell^2}\) over \(\mathbb F_\ell\)
and exact FLINT ranks.

\begin{center}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Upper record & Lower census ID & \(\ell\) & \(n\)&
 \(\operatorname{rank}_{\ell} B\)& Jet rank\\
\midrule
008 & \texttt{18nh\_04244856}&47&18&34&70\\
016 & \texttt{18nh\_04244855}&31&18&34&70\\
047 & \texttt{18nh\_04244856}&31&15&28&58\\
010 & \texttt{18nh\_00453542}&31&15&28&58\\
082 & \texttt{18nh\_00453542}&31&18&34&70\\
\bottomrule
\end{tabular}
\end{center}

The full signatures, characters, roots, Fox matrices and
derivative matrices are retained in the replay. These five
additional upper exclusions concern both the Alexander-homology
and homotopy-ribbon conditions, not the sliceness of their
concordance lowers.

\paragraph{A separate fibered-knot test.}
For a fibered knot, the Casson--Gordon criterion
\cite[Theorem~5.1]{CGLoop}\cite[Theorem~3.2 and following remark]{LarsonMeierFibered} requires a handlebody extension of
the closed monodromy for a smooth homotopy-ribbon disk in
a smooth homotopy four-ball. This gives a rank-\(g\) free
quotient of the capped fiber group with compatible monodromy,
where \(g\) is its genus. The quotient's action on \(H_1\)
has characteristic polynomial \(p\) satisfying
\(\Delta=p\,p^*\), with \(p^*\) the monic reciprocal
polynomial: the invariant Lagrangian kernel is dual to the
quotient under the intersection form. If the rational
Alexander module is cyclic, the monic degree-\(g\) divisors
of this form enumerate the possible rational quotients.
The integral quotient lattice is fixed by the images of
the original generators and their monodromy iterates.
In particular one must not test just a selected rational
Lagrangian when several possibilities remain.

For four fibered upper records of genus six, rational
cyclicity is verified from the Alexander minors, and
exactly three quotient polynomials satisfy the above
condition. Every such branch is obstructed already in
the class-two nilpotent free quotient. In the following
table we give, for each linear system \(E x=b\) over
\(\mathbb Z\), the pairs \((m,w b\bmod m)\), where
\(w E=0\bmod m\) but \(w b\ne0\bmod m\). Thus no
integral lift exists. All matrix columns and the
integer quotient image lattice are independently checked
using degree-two Magnus expansion. A second marked
peripheral presentation obtained by retriangulation
reproduces the branch exclusions and supplies a second
verified set of affine systems and congruence witnesses.

\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
Upper & Lower census ID & Branch 1 & Branch 2 & Branch 3\\
\midrule
143 & \texttt{19nh\_000054314}&\((3,2)\)&\((96,64)\)&\((3,2)\)\\
153 & \texttt{19nh\_000054314}&\((72,24)\)&\((96,64)\)&\((24,8)\)\\
154 & \texttt{19nh\_000054314}&\((72,48)\)&\((3,2)\)&\((24,8)\)\\
145 & \texttt{19nh\_000107587}&\((144,96)\)&\((96,64)\)&\((12,8)\)\\
\bottomrule
\end{tabular}
\end{center}
This is a smooth homotopy-ribbon obstruction, hence also a
handle-ribbon and ribbon obstruction, without a conclusion
about the weaker Alexander-homology-ribbon condition.
Together with the six new common norm exclusions, ten of
the earlier 187 profiles are excluded from smooth ribbon
disks. They are distinct from the earlier 217 upper
exclusions; hence 227 of the original 404 upper records
are ruled out for this search. In all cases the lower
knots' smooth-sliceness entries are unchanged.

\paragraph{Targeted replacement uppers and higher-order screening.}
The additional upper obstructions remove all earlier retained
upper records of \(18\mathrm{nh}_{04244856}\), not the lower
itself. To continue the search, we constructed 16 new
upper diagrams for each of \(18\mathrm{nh}_{00453542}\),
\(18\mathrm{nh}_{04244855}\), and \(18\mathrm{nh}_{04244856}\),
using a split unknot birth, a cross-component Reidemeister-II
insertion with a recorded inverse, and a connecting oriented
fusion band. The two batches tested 3,426 and 5,475 fusion
bands, respectively; the second batch explicitly required
noncyclic three-fold 2-primary modules, before choosing
diagrams for further work. All 48 marked arrows are verified
by replay of the birth, inverse moves and fusion, and by
independent computations of the native Alexander polynomials.
Their three-fold 2-primary character groups have order
\(4096\). The first 24 are nonfibered by knot Floer top-rank
computations. Their order-two norm screens do not detect
the obstruction.

The higher-order tests, however, exclude all 48 upper
diagrams for both ribbon-exterior surjectivity conditions.
There are 18 cyclic quadratic-primary groups, for which
the invariant annihilator of order \(64\) is unique and
contains order-eight characters; 18 further records use
forced order-four cyclic deck subgroups, and the remaining
12 use full order-\(64\) subgroup enumeration. All 48
exclusions have independent native-presentation checks.
In the latter enumeration every invariant annihilator is
of quadratic-ring module type
\(\mathcal O/(8)\), \(\mathcal O/(4)\oplus\mathcal O/(2)\),
or \((\mathcal O/(2))^3\). We enumerate all possibilities,
again imposing no isotropy restriction, and each contains
a character giving a nonnorm polynomial. The independent
calculation enumerates the same subgroups by a composition
series with simple quotients \(\mathcal O/(2)\).
This provides a concrete reason to apply the higher-order
screens before investing in a disk search: nondetection
by the sign-character test alone did not suffice in these
examples.

For a second construction, we choose a smaller
first-step upper for each of these three lower identifiers,
and apply another verified split-birth/fusion movie.
This gives 12 additional marked upper diagrams, with
displayed crossing counts between 32 and 41; the first
and second arrow of each composed concordance are
separately replayed. These have 2-primary order \(65536\)
and sign rank eight or ten. We retain them separately
from the 48 first-step diagrams, with their distinct
higher-order subgroup computations. The lower sliceness
entries are still unchanged.

\paragraph{Refinement by height and exact enumeration of invariant annihilators.}
The order-two test can be refined without calculating any
twisted polynomial of larger order. Let \(\mathcal O\) be as
above and let \(A\) be a finite \(\mathcal O\)-module. Set
\[
 F_h=A[2]\cap 2^{h-1}A\qquad(h\ge 1).
\]
For a given \(\mathbb F_4\)-subspace \(B\subset A[2]\), an
abstract \(\mathcal O\)-submodule \(W\) of order \(2^e\) with
\(W[2]=B\) exists if and only if \(e\) is even and
\[
 \dim_{\mathbb F_2}B\le e\le
 \sum_{h\ge1}\dim_{\mathbb F_2}(B\cap F_h).
\]
Indeed the socle of every length-\(h\) cyclic summand of
\(W\) lies in \(B\cap F_h\), and these socle generators are
independent. This proves necessity by summing the dimensions
over all heights. Conversely choose a basis of \(B\) adapted
to its intersections with the descending filtration \(F_h\).
Lift each basis element of height \(h\) to an element with
order \(2^h\), so that its multiple by \(2^{h-1}\) is that
basis element. The cyclic modules generated by the lifts
form a direct sum: a nonzero kernel of their direct-sum
map would intersect its socle nontrivially, contradicting
the independence of the chosen basis. Shortening individual
cyclic lengths realizes every intermediate even exponent.
The upper bound uses the ambient height filtration, not an
assumption that a particular linking metabolizer has been found.
A sign-compatible abstract \(W\) need not be isotropic and
does not certify that a disk exists.

For annihilators of order 256 we moreover use a compact
enumeration. In the cases at issue the ambient character
module, truncated at exponent 16 if necessary, is
\(A=H\oplus L\), where \(H\) is a sum of at most two cyclic
\(\mathcal O\)-modules of lengths at least two and \(L\)
is elementary. Any \(W\) has a projection \(U\le H\) and
intersection \(V=W\cap L\). In \(H\oplus (L/V)\) its image
is the graph of a unique \(\mathcal O\)-linear map
\[
 U/2U\longrightarrow L/V.
\]
Conversely the inverse image of each such graph is a
submodule of order \(|U||V|\). This parametrizes every
possibility without an isotropy restriction. To enumerate
submodules of a sum of two high cyclic modules, project
to the first cyclic module, intersect the second, and
enumerate the maps from the projected ideal to the
second modulo the intersection, subject to the order of
its generator. Both ideals are unique for their respective
lengths; this second graph argument supplies all the
high-module choices. The elementary choices are ordinary
\(\mathbb F_4\)-subspaces, and their graph maps are all
matrices over \(\mathbb F_4\).
For example, with \(H=\mathcal O/(16)\) and
\(L=(\mathcal O/(2))^4\), the number of order-256 candidates
is 11,749. The algorithm records the orbit lists for each
group and verifies that the marked direct cyclic generators
span the Smith primary group; the nonnorm tests cover the
groups by deck and Galois orbits of actual characters.
A second implementation transports the characters into
a different native marked Wirtinger/Schreier presentation:
each raw generator is expressed in the first reduced
presentation by explicit Tietze substitutions, and then
the alternate cover generators are evaluated as lifted
words. We verify the relator equations, deck compatibility
and injectivity on the socle of the truncated character
group. Higher-order modular certificates are independently
checked by the rank and jet criterion above, and the
lower-order certificates by freshly computed exact
cyclotomic Fox determinants. The original and alternate
basis data, orbit lists and coverage records are included
in the replay.

\paragraph{Upper-by-upper crosswalk and scope.}
The original exclusion for each of the 56 frozen candidate lowers
is now paired with the same type of test on its actual
marked uppers. The lower roster consists of 16 order-two
three-fold norm obstructions, 22 higher-order three-fold norm
obstructions, 11 rational disk-group class-three obstructions,
five fibered integral class-two obstructions and two fibered
rational class-three obstructions. We record the tested
character order and the branch or subgroup enumeration scope.
When the original test is a norm obstruction, the matching
upper test is truncated at the original maximum character
order, with candidate annihilators of the order required
by the upper's actual character group. A matching
nondetection means that the test's abstract necessary
constraints were not sufficient to obstruct the upper,
not that an isotropic annihilator or a disk was exhibited.
An inapplicable fibered-knot test, an incomplete test, and
nondetection at a lower character order are kept separate.
Some uppers survive the matching lower-order test but are
then excluded by a higher-order test. Thus this crosswalk
is evidence about the value and limitations of the search
strategy, not evidence that the ribbon conjecture fails.

The frozen 464-row diagram crosswalk (404 earlier records, 48 additional
first-step uppers and 12 chained uppers) has 217
earlier exclusions, 120 further independently checked
integral Alexander-homology-ribbon exclusions, 4
further smooth homotopy-ribbon-only exclusions, and
123 open or nondetection records. These are
marked diagram records, not a count of distinct knot types.
Restricting to the 187 previously retained records among the
original 404, sixty further integral Alexander-homology-ribbon
and four separate smooth homotopy-ribbon exclusions leave 123
not excluded by the accumulated screens; all 60 later diagram
records are separately excluded. The same-type screen gives
115 nondetections from
38 lower identifiers; 55 such
diagrams from 26 lower identifiers have
no other recorded exclusion. Thus different upper diagrams can survive
the original necessary test, but neither the matched nor the other
nondetections certify the existence of a ribbon disk.

After Theorem~\ref{thm:tower-r25-22}, the 34 still-open lower
identifiers account for 222 of these marked records:
101 earlier exclusions,
8 further Alexander-homology-ribbon exclusions,
4 smooth homotopy-ribbon-only exclusions, and
109 open or nondetection records, over 33
lower identifiers in the last category. The 22 nonslice lowers
(all 22 identifiers were open in both categories in the frozen
register, as an explicit join verifies)
and all their actual concordance uppers can be removed from disk
search, independently of the upper-only ribbon tests.

\paragraph{Remaining-candidate tests and negative searches.}
The pinned unresolved graph has no listed incoming or outgoing
ribbon edge involving any of the 34 remaining identifiers:
this does not preclude an unlisted ribbon or smooth concordance.
For the 109 retained upper records, ordinary Alexander
factorization was also computed independently by native Fox
determinants. None has a pair of distinct reciprocal monic
rational quadratics $t^2\mp a t-1$ each of multiplicity one.
The simple-primary class-three criterion used below is therefore
inapplicable to all these records, not a test that they pass.
For the 40 retained uppers from the original three-fold norm
obstruction class, the increase in the $2$-valuation of the
three-fold primary order is eight in 38 and four in two.
All satisfy the necessary growth restriction of
Proposition~\ref{prop:primary-growth-ribbon}; this arithmetic
check is not a positive disk certificate.

For the 34 remaining lower identifiers, 17 additional three-fold
full-primary norm tests leave an abstract candidate group in each
of two marked presentations. In the 16 original order-two cases,
direct tests over the enlarged field $\mathbb Q(\zeta_8)$ likewise
leave an abstract candidate in both presentations; the whole-tower
refinement below identifies it uniquely. These failures
cannot be interpreted as positive slice-disk certificates. For
odd-primary group order $q^2$, the separate direct scan includes
119 pairs of a prime-power cover degree and odd prime (cover
degrees among $2,3,4,5,7,8,9,11,13$ and primes at most 41).
There are 119 exact norm nondetections and 0 incomplete
factorization tests, with no complete odd-primary exclusion.
In each completed nondetection a norm is verified in at least
one deck-invariant order-$q$ candidate subgroup; no linking
isotropy is claimed for that group. In addition, 23 nine-fold
upper-diagram tests did not detect an obstruction, and the separate
163-pair odd-primary upper scan had 159 norm nondetections and
four incomplete tests.

On the remaining open upper records, 42 fixed prefix states
received additional bounded searches with up to four fissions,
and 22 fixed prefix states received a separate deep-suffix
search. No marked unlink completion was obtained in these runs.
The logs distinguish terminal attempts, distinct states,
shortlists, incomplete tests and all algebraically rejected
states; these counts do not assert exhaustiveness.

The last lower without a retained upper was
\texttt{19nh\_000000055}. Two additional actual split-birth and
oriented fusion movies give displayed upper diagrams of 31 and
37 crossings. Their indicated birth, inverse fusion, and marked
polynomials replay. Neither upper survives the rational
class-three disk-group test: both reciprocal irreducibles
$p_\pm=t^2\mp t/2-1$ occur once, neither $t+1$ nor either
additional copy of $p_\pm$ occurs, and the other factors are
coprime to these factors. The additional factors are
$(t^2-t+1)^2$ and $(t-2)(t-1/2)$ respectively, up to units.

The module-length and Ext argument of Proposition~\ref{prop:upper8-direct-v6}
applies with these $p_\pm$ (their companion determinant remains
$-1$). Each of the two possible branch maps is normalized by its
field units. The class-two additive kernel has order $t+1$;
the class-three kernel has order the other sign factor.
In each branch a rational linear lift system has augmented
rank one larger than the coefficient rank. In the two native
presentations the respective rank pairs are $(13,14)$ and
$(22,23)$, and in the alternate presentations $(16,17)$ and
$(25,26)$, for both branches. Independently computed exact
left-null vectors annihilate the coefficient matrix and
pair to one with the right-hand side in all eight systems.

A second multiplication-based check maps the nilpotent Lie group
to upper unitriangular four-by-four matrices over
$\mathbb Q(\sqrt{17})$, using the roots $\lambda,\mu$ with
$\lambda\mu=-1$. The height acts on consecutive entries
by $\lambda,\mu,\lambda$; exponentiation and direct matrix
multiplication replace the BCH formula. Faithfulness of this
representation is not required for a necessary condition.
All eight resulting systems remain inconsistent, with rank
pairs $(9,10)$, $(15,16)$, $(11,12)$ and $(17,18)$,
respectively, for the native 31- and 37-crossing diagrams
and their alternate presentations.

This excludes a disk with surjective rational Alexander
module for each upper; it does not establish ordinary
nonsliceness of the lower. Both movies and the precise systems
are recorded.

A further 72 upper-pool terminal searches, ordered by component volume, also returned no marked unlink completion. Across these bounded method-specific runs the logs record 1,117,200 terminal band attempts, including retrials rather than distinct geometric bands. With the earlier paired and volume-only records, 109 of the 109 active upper records have a completed bounded volume-prioritized terminal-search record. The retry records distinguish changed numerical simplifications and incomplete trials.
A separate bounded search requiring growth of both reciprocal quadratic factors for this last lower tried 1,816 fusion bands without finding such an upper; this is not an impossibility result.

\paragraph{A unique candidate line for the sixteen sign-character rows.}
For the original sixteen order-two cases the primary group is
\((\mathbb Z/2)^4\), and the order-three deck action makes its
character group a two-dimensional vector space over \(\mathbb F_4\).
The five invariant subgroups of order four are the five lines.
Computing the norm condition over \(\mathbb Q(\zeta_8)\) gives
exactly one norm-compatible line per knot, in each of the two
marked presentations. For twelve rows the other four lines are
excluded by the persistent-factor certificates of
Lemma~\ref{lem:tower-r25-persistent}. For the remaining four rows,
three of the other lines have such certificates and the last
one is excluded by the following exact square-class refinement.
Thus any extendible character subgroup of a hypothetical slice disk
must be the unique recorded line in each of the sixteen cases.
At this stage their linking-form isotropy had not yet been
established, so the unique-line test alone did not obstruct
ordinary sliceness. Subsequently, Theorem~\ref{thm:marked-linking-eight}
checked the actual marked linking forms, excluding six of the
sixteen and retaining ten isotropic candidates. The independent
referee replays there check the alternative linking criterion and
its scope. One of the ten, \texttt{18nh\_09292518}, is subsequently
excluded by the distinct signed full-cover obstruction of
Theorem~\ref{thm:0929-full-rho}. The historical counts in this
paragraph are not added to those later exclusions.

\emph{Square-class refinement.}
Write a reciprocal rational factor as
\(P(t)=t^d F(t+t^{-1})\). Suppose that \(F\) is irreducible of
degree \(d\in\{2,3\}\) over \(\mathbb Q\), with root \(z\), and
that \(E=\mathbb Q(z)\) is disjoint from
\(\mathbb Q(\zeta_8)\) over \(\mathbb Q\).
If \(z^2-4\) belongs to none of the four square classes
\(1,-1,2,-2\) in \(E^\times/(E^\times)^2\), then \(P\) is
irreducible over \(\mathbb Q(\zeta_8)\).
Indeed \(F\) stays irreducible over that field. The extension
\(E(\zeta_8)/E\) is biquadratic with its three quadratic
subfields obtained by adjoining \(\sqrt{-1},\sqrt2,\sqrt{-2}\).
If \(z^2-4\) were a square in this extension, either it was
already a square in \(E\) or its square-root field would be one
of those three quadratic subfields; in either case its square
class would be one of the four listed. Hence
\(t^2-zt+1\) is irreducible over \(E(\zeta_8)\), proving the
claimed degree \(2d\). This also proves irreducibility in each
of the three quadratic subfields of \(\mathbb Q(\zeta_8)\).
Lemma~\ref{lem:tower-r25-persistent} now gives persistence in every
2-power cyclotomic level.

The relevant trace polynomials and exact residue certificates are
in Table~\ref{tab:trace-squareclass-r28}. The first two quadratics
have discriminants \(99\) and \(-47/16\), respectively, not in
the four rational square classes, so their root fields are
disjoint from \(\mathbb Q(\zeta_8)\).
The cubic is irreducible modulo 19 (reduction
\(z^3+18z^2+3z+12\) has no roots) and its root degree is
coprime to four. For a column indexed by \(k\), the triple
\((p,a,b)\) certifies a simple root \(a\) of \(F\) modulo the
odd prime \(p\) and the nonzero nonsquare
\(b=(a^2-4)/k\pmod p\). By Hensel lifting there is an embedding
\(E\hookrightarrow\mathbb Q_p\) sending \(z\) to the lift of
\(a\). If \((z^2-4)/k\) were a square in \(E\), its image would
be a unit square in \(\mathbb Q_p\), contradicting that nonsquare
residue. The three fixed factors occur to odd multiplicity in all
eight marked systems of the four exceptional knots, verified
by exact polynomial division. The corresponding actual character
vectors and the remaining lines are in the replay. This is a
whole-tower nonnorm certificate, not merely an observed failure to
factor at finitely many levels.

\begin{table}[ht]\centering\small
\caption{Exact residues certifying the three persistent trace factors.}\label{tab:trace-squareclass-r28}
\begin{tabular}{@{}lcccc@{}}
\toprule
\(F(z)\)&\(k=1\)&\(k=-1\)&\(k=2\)&\(k=-2\)\\
\midrule
\(z^2+14z+97/4\)&\((5,4,2)\)&\((5,4,3)\)&\((7,3,6)\)&\((19,11,8)\)\\
\(z^2+7z/4+3/2\)&\((3,0,2)\)&\((17,1,3)\)&\((7,3,6)\)&\((3,0,2)\)\\
\(z^3-z^2-7z/4-33/2\)&\((3,0,2)\)&\((13,5,5)\)&\((7,4,6)\)&\((3,0,2)\)\\
\bottomrule
\end{tabular}
\end{table}
The four rows using these certificates are
\texttt{19nh\_000130563},\allowbreak \texttt{19nh\_000130564},\allowbreak \texttt{19nh\_032393076}, and \texttt{19nh\_083547570}.

\paragraph{A necessary primary growth condition for a ribbon upper.}
The following finite-primary version and equal-polynomial descent
complement Proposition~\ref{prop:cover-growth546}; in particular they
rederive its necessary order-growth condition. This is distinct from
the assertion that a ribbon concordance always transports
sliceness. Compare the Alexander-polynomial divisibility results of
Friedl--Powell~\cite{FriedlPowellRibbon} and the Blanchfield and twisted
Alexander results of Friedl et al.~\cite{FKLNP592}.

\begin{proposition}\label{prop:primary-growth-ribbon}
Let \(K\preceq_r U\) be a smooth ribbon concordance, with
\(K\) at its lower end. Fix a prime power \(m\) for which both
cyclic branched-cover homology groups are finite, and a prime \(p\).
Suppose
\[
 v_p|H_1(\Sigma_m K;\mathbb Z)|
 =
 v_p|H_1(\Sigma_m U;\mathbb Z)|.
\]
If \(U\) has a slice disk for which the map from its \(m\)-fold
branched cover to the disk branched cover is surjective on
\(p\)-primary homology, so does \(K\). The assertion holds with
smooth disks or locally flat disks, respectively.
In particular, if \(p=2\) and \(m\) is odd, a lower knot
obstructed by the full character condition of
Dunfield--Gong~\cite[Theorem~3.12]{DG} cannot have an integral
Alexander-homology-ribbon upper of the same primary order.
If \(\Delta_K\doteq\Delta_U\), integral Alexander-homology-ribbonness
itself descends along the ribbon concordance.
\end{proposition}
\begin{proof}
Write \(W\) for the concordance exterior, with lower and
upper exteriors \(X_-\) and \(X_+\). Use the coefficient
system determined by the oriented meridian. A ribbon movie
having \(b\) births and \(b\) saddles gives, relative to
\(X_-\), \(b\) handles of index one and \(b\) of index
two in the exterior; there are no other relative handles.
Thus, over \(\Lambda=\mathbb Z[t^{\pm1}]\), the relative
chain complex is \(\Lambda^b\xrightarrow{P(t)}\Lambda^b\)
in degrees two and one. The relative chain complex for
the opposite end is the conjugate dual, in degrees
three and two, with matrix \(\overline{P(t)}^{T}\);
the vertical torus product is harmless for the duality
of the boundary triad. At \(t=1\) the concordance
exterior is a homology cobordism, so \(\det P(1)=\pm1\).

For the unbranched \(m\)-fold cyclic cover of the exterior
concordance use the relative complexes over
\(\mathbb Z[t^{\pm1}]/(t^m-1)\) as free abelian complexes.
Write \(P_m\) for the resulting integral matrix in
a cyclic sheet basis; the opposite relative matrix is
its transpose, up to invertible changes of basis.
The knot exteriors in this cover have rational first
Betti number one and vanishing second homology, because
the branched-cover homology is finite. The map from the
upper exterior cover onto the first homology of the
concordance exterior cover is surjective by the upper
relative handle description. Its target has rational
rank one, since the meridian lift maps to a generator
under the divided abelianization. The lower meridian
lift does so as well. The lower relative first homology
therefore vanishes rationally, by the exact sequence of
the pair; \(P_m\) is nonsingular over \(\mathbb Q\).
In particular the lower relative second homology is zero
over \(\mathbb Z\). The lower exact sequence also gives
\(H_2(W_m;\mathbb Z)=0\), where \(W_m\) denotes
the unbranched exterior cover.

Put \(a=|\det P_m|\). The exact sequences of the two
pairs give an injection on lower first homology with
cokernel of order \(a\), and a surjection on upper first
homology with kernel of order \(a\). In each case we
may quotient first homology by the meridian lift:
the divided abelianization splits off that infinite
cyclic summand, compatibly at the two ends. This quotient
is the first homology of the corresponding branched
cover by the solid-torus (or annular-product) filling.
It follows that
\[
 |H_1(\Sigma_m U)| = a^2 |H_1(\Sigma_m K)|.
\]
After localization at \(p\), the assumed equality of
valuations implies that the two inclusion maps on first
homology of the branched-cover cobordism are isomorphisms.

Glue the cobordism to the branched cover of the given
upper slice disk. The Mayer--Vietoris sequence over
\(\mathbb Z_{(p)}\) identifies its first homology with
the pushout of the two first homology maps out of
\(H_1(\Sigma_m U;\mathbb Z_{(p)})\), since the spaces
are connected. Both maps from the endpoints into the
concordance cobordism are isomorphisms, so the lower
boundary surjects onto this pushout whenever the upper
boundary surjects onto the upper disk branched-cover
homology. The glued disk is a slice disk for \(K\) in
the same category. An integral Alexander-homology-ribbon
disk satisfies this surjectivity condition by the cyclic
cover exact sequence and meridian filling. In the
\(p=2\) case, the lower disk therefore supplies its
invariant linking metabolizer, and all annihilating
characters of order \(2^j\) extend with the same target
order. The proof of~\cite[Theorem~3.12]{DG}, using
Kirk--Livingston~\cite[Proposition~6.1]{KirkLivingstonTorsion},
gives the norm condition, contradicting a lower
obstruction that excludes every such metabolizer.

For the integral assertion, return to the infinite cyclic
covers. The matrix \(P(t)\) is injective because its
determinant is nonzero. The knot exterior has zero
second homology over \(\Lambda\). The lower relative
sequence gives \(H_2(W;\Lambda)=0\), and the two exact
sequences imply
\[
 \Delta_U\doteq \Delta_K\det P(t)\overline{\det P(t)}
\]
by multiplicativity of orders. If the two knot
polynomials agree up to units, both factors on the
right are units, hence both inclusion maps on integral
Alexander modules are isomorphisms. Gluing the upper
disk exterior to \(W\) and using the Mayer--Vietoris
sequence of the infinite cyclic covers now proves the
claimed Alexander surjectivity for the lower disk.
\end{proof}

In the special case \(m=3,p=2\), the determinant of
\(P_m\) is the product of \(\det P(1)\) and the
quadratic norm of \(\det P(\zeta_3)\) in the Eisenstein
integers. Since 2 is inert in that ring, its valuation
is even. Consequently the increase in the 2-primary
homology valuation from a ribbon lower to its upper
is a multiple of four; for a lower with the above
norm obstruction, an upper eligible for an
Alexander-homology-ribbon disk requires an increase
of at least four. No analogous conclusion about
ordinary sliceness follows merely from this inequality.

\begin{corollary}[Polynomial-only primary growth filter]\label{cor:r5-primary-gcd-growth}
Under the hypotheses of Proposition~\ref{prop:primary-growth-ribbon},
write $R=\Delta_U/\Delta_K$ up to Laurent units.
If $\gcd(\overline R,t^m-1)=1$ over $\mathbb F_p[t]$
after ignoring monomial units, then the two endpoint
inclusions into the branched concordance cobordism
are first-homology isomorphisms over $\mathbb Z_{(p)}$.
Existence of a disk with surjectivity at this fixed
cover degree and prime is equivalent in both directions,
in the respective category. This polynomial test does
not require constructing a new marked cover presentation.
\end{corollary}
\begin{proof}
In the preceding proof $R\doteq r(t)r(t^{-1})$ with
$r=\det P$ and $r(1)=\pm1$. The assumed gcd implies
that each of $r$ and its reversal is a unit in
$\mathbb F_p[t^{\pm1}]/(t^m-1)$.
Multiplication by $r$ on the finite free
$\mathbb Z_{(p)}$ algebra
$\mathbb Z_{(p)}[t^{\pm1}]/(t^m-1)$
has determinant a unit after reduction, so it is invertible
over $\mathbb Z_{(p)}$. In particular $P$ and its
conjugate transpose are invertible over that algebra by
the adjugate formula. The relative ordinary cover
complexes are acyclic over $\mathbb Z_{(p)}$, and
the meridian fillings give the asserted isomorphisms,
as in the preceding proposition. The same connected
Mayer--Vietoris pushout argument applies to gluing
to a disk on either end. It preserves only this
fixed-degree, localized surjectivity condition. A disk
in a standard ball remains a disk in the same ball
after attaching the annular product collar.
\end{proof}

In particular, a lower knot with a verified
Dunfield--Gong all-metabolizer norm obstruction
at degree $m$ and character prime 2 cannot have an
Alexander-surjective upper with the above gcd condition,
even if the ordinary Alexander polynomial grows.
Suppose such obstructions are independently known at
pairwise coprime odd degrees $m_i$. To evade all the
filters, $r$ modulo 2 must have a nonconstant factor
in common with each $t^{m_i}-1$ (inversion preserves
the set of factors) and cannot have $t-1$ as a factor.
The nontrivial factors for distinct coprime degrees
are disjoint. For example at degrees $3,5,7$ the
minimum nontrivial irreducible degrees over
$\mathbb F_2$ are $2,4,3$, respectively. Hence in this
conditional situation $\operatorname{breadth}(r)\ge9$
and the Alexander breadth of an eligible upper must
exceed that of the lower by at least 18. This is an
arithmetic illustration, not an assertion that a
particular census knot has all three obstructions.
The criterion is not a replacement for the character
checks, and no ordinary sliceness assertion results
from failure of this necessary growth test.

\paragraph{A direct test of the primary growth restriction.}
For eight obstructed lower identifiers having no eligible
upper in the preceding bounded roster, a separate set
of 48 actual split-birth/fusion movies was generated
with no increase of the three-fold 2-primary order.
Twenty-four have strict Alexander-polynomial growth
and are therefore distinct from their respective lower
knots; the other 24 have equal polynomials and are
only treated as diagrams (some are verified redraws
of the lower). The marked births, inverse moves,
fusions and Fox polynomials all replay. By
Proposition~\ref{prop:primary-growth-ribbon}, all these
routes are unsuitable for an Alexander-homology-ribbon
upper, independently of the geometric disk search.
The strict-growth rows also received full primary
norm tests as a direct check: all 24 are excluded, with a
separate marked-presentation verification for each. Of the
equal-polynomial diagrams, five are identical to their lower
diagrams and three more reduce to the same diagram by
recorded simplification; the other sixteen are not asserted
to be distinct knots. The data illustrate why
mere crossing growth or even strict Alexander-polynomial
growth is insufficient: the relevant primary cover
homology must actually grow.

\paragraph{A volume-prioritized search experiment.}
Following the band-path and geometric simplification framework of
Dunfield--Gong~\cite[\S\,2.3 and \S\,7.1]{DG}, we also tried a
soft numerical priority based on the complements of the individual
components of a residual link. This step does not replace the
Alexander and linking-number filters. For each surviving diagram
we simplify and evaluate the numerical hyperbolic volumes of its
components, when positive geometric solutions are obtained.
The new ordering compares the sum of these volumes, then the
maximum, then the volume of the whole link (if available).
Every fourth parent slot is reserved for the original priority
order, which includes diagrams with unknown numerical volumes.
No branch is rejected on the basis of volume, and no numerical
volume is used as an isotopy or unlink certificate. Agol--Ren~\cite[Theorem~1.4]{KAR} prove simplicial-volume monotonicity for ribbon concordance between fibered knots; that theorem does not assert monotonicity of the component-volume score under general link fissions.

We compare two bounded terminal searches using the same
first-fission pool, state-dependent seeds, algebraic screens,
and terminal band generator. The baseline is our own bounded
algebraic/crossing-priority implementation, not the complete
Dunfield--Gong algorithm. Both arms examine at most eight
parents and 700 terminal bands per parent, with arm order
alternated by a fixed hash. A retrospective comparison on eight
previous controls yielded six rediscoveries in the volume arm
and one in the baseline arm. Since those pools were retained from
earlier work, this is only exploratory evidence.

For a separate fixed panel of 12 known two-band ribbon controls
from the Owens--Swenton data~\cite{OwensSwentonRibbonData}, selected
by a fixed salted hash (four at each of 17, 18 and 19 crossings)
outside the original 27 controls, the first-fission pools were
generated without using the published witness bands. A second
nonoverlapping panel, the next four hash-ranked knots at each
crossing number, used the same protocol.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Held-out ribbon-control statistic & First panel & Second panel & Combined\\
\midrule
Control knots & 12 & 12 & 24\\
Volume-arm rediscoveries & 8 & 7 & 15\\
Baseline-arm rediscoveries & 1 & 2 & 3\\
Rediscovered in both & 1 & 2 & ---\\
Volume arm alone & 7 & 5 & ---\\
Rediscovered in neither & 4 & 5 & ---\\
Volume-arm terminal attempts & 23,048 & 28,582 & 51,630\\
Baseline-arm terminal attempts & 66,620 & 61,880 & 128,500\\
\bottomrule
\end{tabular}
\end{center}
All nine successful arm movies in each panel independently
replayed with two saddles and three terminal unlink caps. For
the first panel, the aggregate terminal-search times were
44.82 and 127.13 seconds for the volume and baseline arms,
respectively; shared preparation (including both simplification
and numerical volume) took a further 40.32 seconds. Thus the
experiment measures bounded search efficiency on fixed pools,
rather than the end-to-end speed of competing unrestricted
algorithms or a statistical estimate for all ribbon knots.
The rediscovery fractions across the two panels are 15/24 and
3/24. These results support the soft ordering for this bounded
procedure, not an exhaustive or uniformly faster ribbon-disk
algorithm. The paired results, pool-generation code and explicit
movies are preserved in the replay data.

A further fixed synthetic nonalternating control experiment
uses eight explicit ribbon knots formed by fusing two components of
a cached ribbon link whose known fission and three unlink caps were
replayed. The fusion and the source ribbon movies were independently
verified before the blind search; the known fusion was not used to
generate the search pools. One knot is rediscovered by the shared
first-band search, before comparing the two orders. On the remaining
seven knots both arms rediscover all seven.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Synthetic control statistic & Volume arm & Baseline arm\\
\midrule
One-band witnesses & 6 & 1\\
Two-band witnesses & 1 & 6\\
Terminal-band counts & 21 & 886\\
Aggregate terminal-search time (seconds) & 0.23 & 3.09\\
\bottomrule
\end{tabular}
\end{center}
All fourteen arm movies replayed with the corresponding
numbers of terminal caps. Additional numerical volume evaluation
took 2.84 seconds; the shared pool generation, loading and global
simplification took 335.09 seconds. Thus the estimated aggregate
cost including this shared work and extra volume evaluation is
essentially the same (338.16 versus 338.18 seconds).
This synthetic panel, like the alternating controls, supports
better ordering of candidate states and shorter witnesses, not a
general claim of end-to-end speedup.

No new slice disk on the original candidate cohort
is inferred from this control experiment.

\subsection{Complete low-crossing smooth ribbon crosswalk}
\label{app:ribbon545-rows}
The rows of Proposition~\ref{prop:lower-ribbon-audit545} are
listed below, sorted by crossing number and Seifert genus.
The tag \(E\) means prior nonsliceness excludes both smooth
disk conditions; \(E^*\) is the externally reported Avci result
(not independently replayed here); \(O\) means both smooth
properties remain open. In the last column, \(F\) denotes
the new Floer nondetection, \(L\) the explicit trivial
local-equivalence certificate, \(N\) a surviving norm candidate,
\(C\) a surviving class-three branch, \(M\) a consistent
fixed noncyclic class-three map. A dash in that column
is no new applicable computation. All \(\Delta=1\) rows
have the separately recorded locally flat positive evidence.
The finer distinction between inapplicable and incomplete
tests, all identifiers and prior source attributions, and
exact matrix results are given in the accompanying CSV.
\begin{longtable}{@{}rrlccc@{}}
\toprule
$c$&$g_3$&Knot&$\Delta=1$&Smooth HR/AHR&Test\\\midrule
\endfirsthead
\toprule
$c$&$g_3$&Knot&$\Delta=1$&Smooth HR/AHR&Test\\\midrule
\endhead
13&3&\texttt{K13n3936}&yes&$O$&F\\
13&3&\texttt{K13n4582}&yes&$E$&--\\
13&3&\texttt{K13n65}&yes&$E$&--\\
13&4&\texttt{K13n3871}&yes&$E$&--\\
13&4&\texttt{K13n3872}&yes&$E$&--\\
13&4&\texttt{K13n3897}&yes&$E$&--\\
14&3&\texttt{K14n18909}&yes&$O$&F\\
14&3&\texttt{K14n21673}&yes&$O$&F,L\\
14&3&\texttt{K14n4621}&no&$E$&--\\
14&3&\texttt{K14n5486}&yes&$E$&--\\
14&4&\texttt{K14n10011}&yes&$O$&F\\
14&4&\texttt{K14n11063}&yes&$E$&--\\
14&4&\texttt{K14n18911}&yes&$E$&--\\
14&4&\texttt{K14n3713}&no&$E$&--\\
14&4&\texttt{K14n4425}&yes&$E$&--\\
14&4&\texttt{K14n9023}&yes&$E$&--\\
15&3&\texttt{K15n103703}&yes&$O$&F\\
15&3&\texttt{K15n110439}&yes&$O$&F,L\\
15&3&\texttt{K15n11568}&yes&$O$&F\\
15&3&\texttt{K15n123414}&yes&$O$&F,L\\
15&3&\texttt{K15n124496}&yes&$E$&--\\
15&3&\texttt{K15n137921}&no&$E$&--\\
15&3&\texttt{K15n140327}&yes&$E$&--\\
15&3&\texttt{K15n140449}&yes&$E$&--\\
15&3&\texttt{K15n157903}&no&$O$&F,N,C\\
15&3&\texttt{K15n16056}&yes&$E$&--\\
15&3&\texttt{K15n2810}&yes&$E$&--\\
15&3&\texttt{K15n49735}&yes&$O$&F,L\\
15&4&\texttt{K15n11287}&yes&$E$&--\\
15&4&\texttt{K15n11570}&yes&$E$&--\\
15&4&\texttt{K15n117232}&yes&$E$&--\\
15&4&\texttt{K15n121598}&yes&$E$&--\\
15&4&\texttt{K15n121834}&yes&$E$&--\\
15&4&\texttt{K15n121916}&yes&$E$&--\\
15&4&\texttt{K15n122603}&yes&$E$&--\\
15&4&\texttt{K15n124640}&yes&$E$&--\\
15&4&\texttt{K15n132965}&yes&$E$&--\\
15&4&\texttt{K15n138033}&yes&$O$&F\\
15&4&\texttt{K15n146982}&yes&$E$&--\\
15&4&\texttt{K15n154389}&yes&$E$&--\\
15&4&\texttt{K15n155464}&yes&$O$&F\\
15&4&\texttt{K15n17501}&yes&$E$&--\\
15&4&\texttt{K15n21905}&yes&$E$&--\\
15&4&\texttt{K15n27582}&yes&$O$&F,L\\
15&4&\texttt{K15n33471}&no&$E$&--\\
15&4&\texttt{K15n4646}&yes&$O$&F\\
15&4&\texttt{K15n53931}&no&$E$&--\\
15&4&\texttt{K15n94339}&no&$E$&--\\
15&4&\texttt{K15n95989}&yes&$E$&--\\
15&4&\texttt{K15n95995}&yes&$E$&--\\
15&5&\texttt{K15n120055}&yes&$E$&--\\
15&5&\texttt{K15n130504}&yes&$E$&--\\
15&5&\texttt{K15n138051}&yes&$E$&--\\
15&5&\texttt{K15n144034}&yes&$E$&--\\
15&5&\texttt{K15n40402}&yes&$E$&--\\
16&2&\texttt{16n429842}&no&$E$&--\\
16&2&\texttt{16n481747}&no&$E$&--\\
16&3&\texttt{16n113842}&yes&$O$&F\\
16&3&\texttt{16n145125}&yes&$O$&F,L\\
16&3&\texttt{16n170532}&yes&$O$&F,L\\
16&3&\texttt{16n205928}&yes&$O$&F,L\\
16&3&\texttt{16n225792}&yes&$O$&F,L\\
16&3&\texttt{16n247584}&yes&$O$&F\\
16&3&\texttt{16n253594}&yes&$O$&F\\
16&3&\texttt{16n257104}&yes&$O$&F\\
16&3&\texttt{16n266273}&yes&$O$&F,L\\
16&3&\texttt{16n288832}&no&$O$&F,L,N,C\\
16&3&\texttt{16n297565}&yes&$O$&F,L\\
16&3&\texttt{16n299365}&yes&$O$&F,L\\
16&3&\texttt{16n323949}&yes&$O$&F,L\\
16&3&\texttt{16n324191}&yes&$O$&F,L\\
16&3&\texttt{16n343580}&yes&$O$&F,L\\
16&3&\texttt{16n371075}&yes&$O$&F\\
16&3&\texttt{16n515452}&yes&$O$&F,L\\
16&3&\texttt{16n52370}&yes&$O$&F\\
16&3&\texttt{16n547759}&yes&$O$&F\\
16&3&\texttt{16n59856}&yes&$O$&F\\
16&3&\texttt{16n615861}&yes&$O$&F,L\\
16&3&\texttt{16n634558}&yes&$O$&F,L\\
16&3&\texttt{16n679074}&no&$O$&F,N,C\\
16&3&\texttt{16n68278}&yes&$E^*$&F,L\\
16&3&\texttt{16n698489}&yes&$O$&F,L\\
16&3&\texttt{16n716954}&no&$O$&F,N,C\\
16&3&\texttt{16n757986}&yes&$O$&F,L\\
16&3&\texttt{16n764296}&yes&$O$&F\\
16&3&\texttt{16n777424}&yes&$O$&F,L\\
16&3&\texttt{16n828009}&yes&$O$&F\\
16&3&\texttt{16n829217}&no&$O$&F,N,C\\
16&3&\texttt{16n842282}&yes&$O$&F,L\\
16&3&\texttt{16n872262}&yes&$O$&F,L\\
16&3&\texttt{16n914151}&no&$O$&F,L,N,C\\
16&3&\texttt{16n982575}&no&$E$&--\\
16&4&\texttt{16n107590}&yes&$O$&F,L\\
16&4&\texttt{16n111976}&yes&$O$&F,L\\
16&4&\texttt{16n12369}&yes&$O$&F,L\\
16&4&\texttt{16n129260}&no&$O$&F,L,N,M\\
16&4&\texttt{16n132502}&yes&$O$&F,L\\
16&4&\texttt{16n138546}&yes&$O$&F\\
16&4&\texttt{16n138944}&yes&$O$&F,L\\
16&4&\texttt{16n144314}&yes&$O$&F,L\\
16&4&\texttt{16n145516}&yes&$O$&F\\
16&4&\texttt{16n153489}&yes&$O$&F,L\\
16&4&\texttt{16n156901}&yes&$O$&F,L\\
16&4&\texttt{16n178564}&no&$O$&F,N,M\\
16&4&\texttt{16n180536}&yes&$O$&F,L\\
16&4&\texttt{16n180579}&yes&$O$&F\\
16&4&\texttt{16n180683}&no&$O$&F,N,C\\
16&4&\texttt{16n184048}&yes&$O$&F\\
16&4&\texttt{16n189211}&yes&$O$&F\\
16&4&\texttt{16n248594}&yes&$O$&F,L\\
16&4&\texttt{16n254312}&no&$E$&--\\
16&4&\texttt{16n282905}&yes&$O$&F\\
16&4&\texttt{16n286469}&yes&$O$&F\\
16&4&\texttt{16n29365}&yes&$O$&F,L\\
16&4&\texttt{16n294778}&yes&$O$&F,L\\
16&4&\texttt{16n304610}&yes&$O$&F,L\\
16&4&\texttt{16n304833}&yes&$O$&F\\
16&4&\texttt{16n347352}&yes&$O$&F,L\\
16&4&\texttt{16n357101}&no&$O$&F,N,M\\
16&4&\texttt{16n368791}&yes&$O$&F,L\\
16&4&\texttt{16n374204}&no&$E$&--\\
16&4&\texttt{16n39336}&yes&$O$&F\\
16&4&\texttt{16n40850}&yes&$O$&F\\
16&4&\texttt{16n411588}&yes&$O$&F,L\\
16&4&\texttt{16n415837}&yes&$O$&F,L\\
16&4&\texttt{16n493318}&yes&$O$&F,L\\
16&4&\texttt{16n503252}&yes&$O$&F\\
16&4&\texttt{16n511514}&yes&$O$&F,L\\
16&4&\texttt{16n540299}&yes&$O$&F,L\\
16&4&\texttt{16n550769}&yes&$O$&F\\
16&4&\texttt{16n58556}&yes&$O$&F,L\\
16&4&\texttt{16n59925}&yes&$O$&F,L\\
16&4&\texttt{16n62592}&yes&$O$&F,L\\
16&4&\texttt{16n634580}&yes&$O$&F,L\\
16&4&\texttt{16n661936}&yes&$O$&F,L\\
16&4&\texttt{16n736150}&yes&$O$&F,L\\
16&4&\texttt{16n736454}&yes&$O$&F\\
16&4&\texttt{16n740455}&no&$O$&F,N,M\\
16&4&\texttt{16n740535}&yes&$O$&F\\
16&4&\texttt{16n74543}&yes&$O$&F,L\\
16&4&\texttt{16n745705}&yes&$O$&F,L\\
16&4&\texttt{16n748005}&yes&$O$&F\\
16&4&\texttt{16n74839}&yes&$O$&F\\
16&4&\texttt{16n748958}&yes&$O$&F,L\\
16&4&\texttt{16n749155}&yes&$O$&F,L\\
16&4&\texttt{16n752927}&yes&$O$&F,L\\
16&4&\texttt{16n753630}&yes&$O$&F\\
16&4&\texttt{16n754588}&yes&$O$&F\\
16&4&\texttt{16n757781}&yes&$O$&F\\
16&4&\texttt{16n759157}&yes&$O$&F\\
16&4&\texttt{16n778376}&yes&$O$&F\\
16&4&\texttt{16n780357}&yes&$O$&F\\
16&4&\texttt{16n780745}&yes&$O$&F,L\\
16&4&\texttt{16n78457}&yes&$O$&F,L\\
16&4&\texttt{16n785697}&yes&$O$&F\\
16&4&\texttt{16n787551}&yes&$O$&F\\
16&4&\texttt{16n801023}&yes&$O$&F\\
16&4&\texttt{16n801052}&yes&$O$&F\\
16&4&\texttt{16n804562}&yes&$O$&F\\
16&4&\texttt{16n809394}&yes&$O$&F\\
16&4&\texttt{16n81429}&yes&$O$&F,L\\
16&4&\texttt{16n826610}&yes&$O$&F,L\\
16&4&\texttt{16n828124}&yes&$O$&F,L\\
16&4&\texttt{16n836049}&yes&$O$&F\\
16&4&\texttt{16n842311}&yes&$O$&F,L\\
16&4&\texttt{16n843878}&no&$O$&F,N,M\\
16&4&\texttt{16n86850}&no&$O$&F,L,N\\
16&4&\texttt{16n889114}&no&$O$&F\\
16&4&\texttt{16n889116}&no&$O$&F\\
16&4&\texttt{16n889676}&yes&$O$&F,L\\
16&4&\texttt{16n898244}&no&$E$&--\\
16&4&\texttt{16n905143}&yes&$O$&F,L\\
16&4&\texttt{16n911851}&no&$O$&F,L\\
16&4&\texttt{16n912996}&yes&$O$&F\\
16&4&\texttt{16n918538}&yes&$O$&F,L\\
16&4&\texttt{16n9426}&yes&$O$&F,L\\
16&4&\texttt{16n955104}&yes&$O$&F,L\\
16&4&\texttt{16n977108}&no&$O$&F\\
16&4&\texttt{16n977705}&yes&$O$&F\\
16&5&\texttt{16n104935}&yes&$O$&F\\
16&5&\texttt{16n108315}&yes&$O$&F,L\\
16&5&\texttt{16n138579}&yes&$O$&F\\
16&5&\texttt{16n180598}&yes&$O$&F\\
16&5&\texttt{16n182521}&yes&$O$&F\\
16&5&\texttt{16n206942}&yes&$O$&F,L\\
16&5&\texttt{16n619732}&yes&$O$&F,L\\
16&5&\texttt{16n697934}&yes&$O$&F\\
16&5&\texttt{16n697942}&yes&$O$&F,L\\
16&5&\texttt{16n698210}&yes&$O$&F,L\\
16&5&\texttt{16n736820}&yes&$O$&F,L\\
16&5&\texttt{16n737751}&yes&$O$&F,L\\
16&5&\texttt{16n737935}&yes&$O$&F\\
16&5&\texttt{16n740030}&yes&$O$&F,L\\
16&5&\texttt{16n741378}&yes&$O$&F\\
16&5&\texttt{16n741923}&yes&$O$&F\\
16&5&\texttt{16n743330}&yes&$O$&F,L\\
16&5&\texttt{16n74566}&yes&$O$&F\\
16&5&\texttt{16n747209}&yes&$O$&F\\
16&5&\texttt{16n748610}&yes&$O$&F\\
16&5&\texttt{16n752853}&yes&$O$&F\\
16&5&\texttt{16n752941}&yes&$O$&F\\
16&5&\texttt{16n753199}&yes&$O$&F,L\\
16&5&\texttt{16n753258}&yes&$O$&F\\
16&5&\texttt{16n82498}&yes&$O$&F\\
\bottomrule
\end{longtable}

\clearpage

\section{Further verified computations and reproducibility checkpoints}
\label{sec:verified-followup-current}
\phantomsection\label{replay:810421-CG}
\begin{proposition}\label{prop:810421-three-cg}
Let \(K=19nh\_000810421\). Then \(K\) has infinite order in the locally
flat (and hence also the smooth) concordance group. In both categories
its four-genus is one. Moreover, for every positive integer \(n\),
\[
  g_4^{\mathrm{top}}(nK)\geq \left\lceil n/5\right\rceil .
\]
\end{proposition}
\begin{proof}
A signed crossing switch in the native diagram gives the unknot. The
corresponding crossing circle has zero linking with this unknot; filling
it by the verified slope \(+1\) recovers the native knot exterior with
orientation-preserving meridian--longitude marking. Lifting this surgery
to the three-fold branched cover of the unknot yields a three-component
surgery description with signed framing matrix
\[
  G=19I_3-6J_3=
  \begin{pmatrix}13&-6&-6\\-6&13&-6\\-6&-6&13\end{pmatrix}.
\]
Here \(J_3\) is the all-ones matrix. These markings are recorded in the
replay: the base and lifted exterior identifications are actual
combinatorial marked isomorphisms of canonical triangulations, rather
than agreements of homology. The three cusp projection matrices
identify the lifts of the single surgery circle; the independently
recomputed framed matrix has Smith form \(\operatorname{diag}(1,19,19)\).
The three-component, 878-crossing surgery diagram has precisely this
signed off-diagonal linking matrix and framing; its preferred
meridians and longitudes agree with the lifted exterior through
orientation-preserving cusp maps \(I_2\).

In the character coordinates on the three surgery meridians, the
order-19 characters are precisely
\(h\in\mathbb F_{19}^3\) with \(h_1+h_2+h_3=0\).
Under the identification with the linking group, \(h\) is represented by
\(Gh/19\), using any integral representative of \(h\).
Thus its self-pairing, up to the common orientation convention, is
\(h^TGh/19^2\bmod\mathbb Z\). For sum-zero coordinates this vanishes
exactly when \(h\cdot h=0\bmod19\). The two possible isotropic
character lines are consequently
\[
 L_+=\langle(1,7,11)\rangle,\qquad
 L_-=\langle(1,11,7)\rangle .
\]
The deck automorphism permutes the three lifts of the single crossing
circle and their oriented meridians, so these are also its two
eigenlines, of eigenvalues \(7,11\) in some order. Equivalently, the
nontrivial cubic roots split over \(\mathbb F_{19}\), the deck-fixed
part of the branched-cover Alexander quotient is zero (since
\(\Delta_K(1)=1\)), and invariance of the nonsingular linking pairing
forces the two eigenspaces to be isotropic and one-dimensional. Up
to deck translation and simultaneous character inversion, each line
has exactly three nonzero character classes, represented by multiplying
its displayed generator by \(1,2,4\).

All six representatives have nonzero primitive colors on every
surgery component, so the Cimasoni--Florens surgery formula
\cite[Theorem~6.7]{CimasoniFlorens} applies without a zero-color
correction. Its signed data are
\[
\begin{array}{c|r|r|r}
h&\sigma_L(\zeta_{19}^{h_1},\zeta_{19}^{h_2},\zeta_{19}^{h_3})
 &\sigma(\Sigma_3(K),h)&\eta(\Sigma_3(K),h)\\\hline
(1,7,11)&-16&-5&0\\
(2,14,3)&-12&-5&0\\
(4,9,6)&-18&-3&0\\
(1,11,7)&-16&-5&0\\
(2,3,14)&-10&-3&0\\
(4,6,9)&-18&-3&0
\end{array}
\]
The replay reconstructs the colored Kashaev matrix of
\cite[Theorem~1]{CFLSeven} directly from the unsimplified
surgery diagram, with independent half-edge face traversal and a
different adjacent pair of deleted regions. The 878-by-878 matrix
has full rank modulo 229 at a primitive 38th root (169), certifying
full rank in the real cyclotomic field; certified real ball congruence
pivots determine its inertia and the signed monochromatic writhe
is 38. The recorded rational surgery correction is
\[
  -\sum_{i<j}G_{ij}-\operatorname{sign}(G)
  +\frac{2}{19^2}\sum_{i,j}(19-h_i)h_jG_{ij}.
\]
In particular, both isotropic lines carry nontrivial defects of
absolute value exceeding nullity plus one. The finite-to-additive
comparison and the locally flat sliceness obstruction (see
\cite[Theorems~2.1,~2.3 and Corollary~2.4]{MillerCG})
exclude a locally flat slice disk. The initial crossing switch
gives the smooth genus-one upper bound.

For repeated sums, the finite defect is additive on connected sums
(the joining cobordism only attaches 1-handles). For a character
supported on \(k>0\) summands whose nontrivial restrictions have
nullity zero, the nullity on the sum is \(k-1\), by the
local-coefficient Mayer--Vietoris sequence; trivial restrictions
contribute no first homology. The locally flat slice metabolizer
would be invariant under the deck action and yield a nonzero
character in one of the two pure eigenspaces. Every nontrivial
restriction of this character lies in the corresponding measured
isotropic line, so the total finite defect has absolute value at
least \(3k\), while the sliceness inequality requires at most
\(\eta+1=k\). Thus no positive multiple is locally flat slice.

For the genus estimate use the invariant-metabolizer version of
Gilmer's genus bound, as stated in Feller--Miller--Pinzon-Caicedo,
\emph{The topological slice genus of satellite knots}, AGT 22
(2022), Theorem~3.2 (arXiv:1908.03760~\cite{GilmerSatellite}, Theorem~3.3 in the
preprint). Put \(g=g_4^{\rm top}(nK)\). The linking group
\(\mathbb F_{19}^{2n}=A_1\oplus A_2\) has a decomposition in which
\(A_1\) has an even presentation of rank \(4g\), and \(A_2\)
has an invariant metabolizer \(B\). Hence
\[
  \dim B\ge n-2g.
\]
The invariant character subgroup corresponding to \(B\) via the
linking pairing vanishes on \(A_1\oplus B\). It splits into the two
deck eigenspaces of dimensions \(d_+,d_-\) with
\(d_++d_-\ge n-2g\). The ordinary Levine--Tristram signatures at
the two primitive cube roots are zero (the native-diagram rational
colored matrices have inertia \((11,8,0)\) and writhe 3), so
Gilmer's bound gives absolute averaged \(\tau\)-signature at most
\(6g\) for every nontrivial character in this subgroup.

For either pure eigenspace of dimension \(d>0\), select \(d\)
systematic coordinates (a nonsingular coordinate minor) and a vector
whose entries at those coordinates are the generator of that
eigenline with finite defect \(-5\). Every remaining nonzero entry
has defect at most \(-3\) and zero nullity. If the vector is supported
on \(k\) summands, its finite defect has absolute value at least
\(5d+3(k-d)\). The finite-to-additive comparison bounds the
difference from the corresponding averaged \(\tau\)-signature by
\(k\); hence the latter absolute value is at least \(4d\).
Consequently \(4d_+,4d_-\le6g\), including the trivial zero-dimensional
cases, so
\[
  n-2g\le d_++d_-\le3g.
\]
In fact, integrality gives \(n\le 2g+2\lfloor3g/2\rfloor=5g-(g\bmod2)\). In particular, \(g_4^{\rm top}(5kK)\ge k+1\) for odd positive \(k\). This proves the stated integral lower bound and in particular a
stable locally flat genus lower bound of \(1/5\).
\end{proof}

\phantomsection\label{replay:810421-CG-mixed}
\begin{corollary}\label{cor:810421-stable} For $K=\texttt{19nh\_000810421}$ and $n\ge1$, $g_4^{\rm top}(nK)\ge\lceil697n/2894\rceil$ and $g_{4,\rm st}^{\rm top}(K)\ge697/2894$.\end{corollary}
\begin{proof}
The same three-fold branched-cover description permits a stronger
genus estimate. All 60 orbits of nontrivial order-19 characters in
the sum-zero coordinate plane under deck translation and
simultaneous inversion were evaluated, including the nine orbits
with one zero entry. The zero-entry calculation uses the two-component
nonzero-colored sublink followed by the remaining filling trace.
Here the relative attaching-cycle room is one-dimensional:
in the marked remaining torus, the finite-character meridian is
nonzero and the longitude is a real scalar multiple of it.
The scalar intersection form is that ratio plus the signed filling
coefficient; this is evaluated by exact Fox arithmetic and checked
against the full relative form. The ordinary relative form is the
positive Schur complement. Both the full and the two-component
signatures are independently recomputed from the literal PD with
exactly certified region-matrix ranks and real ball pivots. The
verified results have nullity zero and defect strictly less than
\(-1\) for every nonzero character.

Identify the two deck eigenlines with coordinates \(s,t\in\mathbb
F_{19}\), using the character
\[
 h(s,t)=(s+t,7s+11t,11s+7t).
\]
Set \(f(s,t)=-\sigma(\Sigma_3(K),h(s,t))-1\) when \((s,t)\ne(0,0)\),
and \(f(0,0)=0\). The complete character calculation gives
\(0\le f\le94/19\), and the minimum nonzero value is \(14/19\).
The three nonzero scalar orbits for multiplication by the deck
eigenvalues and inversion, in order, are
\[
 O_1=\{1,7,8,11,12,18\},\quad
 O_2=\{2,3,5,14,16,17\},\quad
 O_3=\{4,6,9,10,13,15\};
 \qquad O_0=\{0\}.
\]
For each \(O_i\), let \(U_i\) be the uniform distribution on that orbit.
The exact tables of conditional expectations of \(f\), with rows
denoting the uniformly distributed argument and columns the orbit
containing the fixed argument, are
\[
 M_+=\begin{pmatrix}
 0&4&2&2\\
 4&8/3&7/3&10/3\\
 4&7/3&3&10/3\\
 2&3&8/3&2
 \end{pmatrix},
 \qquad
 M_-=\begin{pmatrix}
 0&4&4&2\\
 4&8/3&7/3&3\\
 2&7/3&3&8/3\\
 2&10/3&10/3&2
 \end{pmatrix}.
\]
In the first table the first argument is distributed, and in the
second table the second argument is distributed. Direct rational
multiplication verifies that the mixtures
\[
 P_+=\tfrac17U_0+\tfrac47U_2+\tfrac27U_3,
 \qquad
 P_-=\tfrac17U_0+\tfrac47U_1+\tfrac27U_2
\]
both have conditional expected value at least \(58/21\), for
every fixed value of the other argument. Only feasibility of these
explicit weights, not numerical optimality, is used.

Continue with the invariant isotropic subgroup \(B=B_+\oplus B_-\)
from the proof, with \(d_++d_-\ge n-2g\).
The two pure eigenspaces have orthogonal coordinate pairings:
the nondegenerate invariant linking form pairs the two eigenlines
by one common nonzero scalar per copy of \(K\). Choose a systematic
set of coordinates \(I_+\) for \(B_+\). The projection of \(B_-\)
to the complement of \(I_+\) is injective, since a vector supported
on \(I_+\) and orthogonal to every vector in \(B_+\) must be zero.
Consequently there is a systematic coordinate set \(I_-\) for
\(B_-\) disjoint from \(I_+\). Assign independent \(P_+\)-distributed
coefficients at the \(I_+\) systematic coordinates, and independent
\(P_-\)-distributed coefficients at the \(I_-\) systematic coordinates,
thus defining a random element of \(B\).
At a coordinate in \(I_+\), its first coefficient is
\(P_+\)-distributed independently of the second one (which depends
only on the other eigenspace); the analogous assertion holds on
\(I_-\). The displayed tables show that each of these distinct
coordinates contributes expected weight at least \(58/21\).
All other coordinate weights are nonnegative. Therefore some
character in \(B\) has
\[
  \sum_{i=1}^n f(s_i,t_i)\ge \frac{58}{21}(d_++d_-)
       \ge \frac{58}{21}(n-2g).
\]
When the right-hand side is positive this character is nontrivial.
If it is supported on \(k\) summands, its finite defect is additive,
all the nonzero restrictions have the same sign and nullity zero,
and the total twisted nullity is \(k-1\). Thus the sum of weights
is exactly the absolute finite defect minus \(k\), which is a lower
bound on the absolute averaged \(\tau\)-signature by the finite-to-
additive comparison. Gilmer's bound then yields
\[
  6g\ge \frac{58}{21}(n-2g).
\]
If \(n\le2g\), the following conclusion is immediate as well:
\[
 \boxed{\displaystyle
  g_4^{\rm top}(nK)\ge \left\lceil\frac{29n}{121}\right\rceil,
  \qquad g_{4,\mathrm{st}}^{\rm top}(K)\ge \frac{29}{121}.}
\]

A slightly sharper rational witness is obtained by taking account
of the distribution of the complementary coefficient at a systematic
coordinate. Replace the preceding two mixtures, in orbit order, by
\[
  P'_+=\frac1{1000}(258,0,713,29),\qquad
  P'_- =\frac1{1000}(243,699,58,0).
\]
At a coordinate in \(I_+\) the complementary coefficient is either
identically zero, or a nonzero linear form in the independently
distributed opposite systematic coordinates. In the second case
condition on all variables in that linear form except one with nonzero
coefficient. Its distribution is then \(\lambda t+b\), where
\(t\sim P'_-,\lambda\in\mathbb F_{19}^{\times},b\in\mathbb F_{19}\).
The first coefficient remains independently distributed according to
\(P'_+\). The same argument with the roles reversed holds on \(I_-\).
The exact finite payoff table, or directly the 361 entries of \(f\),
gives
\[
 \min\left\{\mathbb E f(s,0),\ \mathbb E f(0,t),\ 
  \mathbb E f(s,\lambda t+b),\ 
  \mathbb E f(\lambda s+b,t):
  \lambda\ne0,\ b\in\mathbb F_{19}\right\}
 =\frac{8364509}{3000000}>\frac{697}{250},
\]
where \(s\sim P'_+\) and \(t\sim P'_-\) independently.
This identity is a finite rational check with the chosen weights;
no continuous optimization assertion is required. Replacing the
coefficient \(58/21\) in the argument by \(697/250\) therefore
strengthens the conclusion to
\[
 \boxed{\displaystyle
   g_4^{\mathrm{top}}(nK)\ge
    \left\lceil\frac{697n}{2894}\right\rceil,
   \qquad g_{4,\mathrm{st}}^{\mathrm{top}}(K)\ge
    \frac{697}{2894}.}
\]
\end{proof}

\phantomsection\label{replay:810421-CG-regular}
\paragraph{Exact regular signatures and a strengthened stable bound.}\label{sec:810421-regular-rho}
The preceding finite-character calculation can be strengthened without
changing the marked surgery description. Retain the lifted branch axis
in the actual three-fold cyclic exterior, so that its meridional
filling gives \(Y=\Sigma_3(K)\) and its longitudinal filling gives
the corresponding cover \(N\) of zero surgery. For each of the sixty
nontrivial character orbits already enumerated, solve the exact
character equations on the original reference triangulation, with
the marked circle meridians transported from the surgery PD by its
signed peripheral isomorphism. Independently use the partially
filled triangulation (all lifted crossing-circle surgery slopes
filled, branch cusp still unfilled). The two exact Fox calculations
give the same nullities and the same peripheral ratio.
In every row both \(H_1(Y;\mathbb Q(\zeta_{19})_\chi)\) and
\(H_1(N;\mathbb Q(\zeta_{19})_\chi)\) vanish. The meridian and longitude
represent nonzero classes in the one-dimensional twisted homology of
the intervening cyclic exterior, and
\(\lambda=a_\chi\mu\), with
\(a_\chi\in\mathbb Q(\zeta_{19})^+\) nonzero.
The marked cobordism from \(Y\) to \(N\) has one-dimensional
nondegenerate relative intersection form of sign
\(\operatorname{sgn}(a_\chi)\), whereas its ordinary signature is
zero (zero framing and zero linking of the retained axis).
Consequently its finite defect, in the preceding twisted-minus-
ordinary convention, is \(\sigma(Y,\chi)+\operatorname{sgn}(a_\chi)\).
This is also the averaged regular \(\tau\)-signature at height one:
acyclicity of the closed twisted complex at that height means the
presentation has no local torsion summand there, so specialization
has no signature jump. This is the same negative boundary
Blanchfield presentation comparison used in
\cite[Lemma~4.17 and Proposition~4.18]{BCPII}.
There are thirty-four negative and twenty-six positive relative
signs. Thus all sixty regular values are determined exactly,
not merely bounded by the finite-defect comparison inequality.

Define the nonnegative weight \(w(s,t)\) to be the negative of
this exact regular signature for the character
\((s+t,7s+11t,11s+7t)\) over \(\mathbb F_{19}\), and take \(w(0,0)=0\).
The exact sixty-row profile table, expanded using the proved
deck and inverse-character symmetries, has minimum nonzero weight
\(14/19\) and maximum \(124/19\). In particular every nonzero
weight remains positive. Use the same disjoint systematic coordinate
sets for the two eigenspaces and the same conditional linear-form
argument as in the preceding proof, now substituting this
strengthened weight table. Let the four scalar classes be
\[
 \{0\},\quad\{1,7,8,11,12,18\},\quad
 \{2,3,5,14,16,17\},\quad\{4,6,9,10,13,15\}.
\]
Choose probability distributions uniform within each class,
with class masses
\[
 P=(66,444,328,162)/1000,\qquad Q=(55,523,422,0)/1000 .
\]
The replay checks the two pure-coordinate means and all
\(2\cdot18\cdot19=684\) conditional convolution means
\[
 \mathbb E w(S,\ell T+b),\qquad
 \mathbb E w(\ell S+b,T),\qquad
 \ell\in\mathbb F_{19}^{\times},\ b\in\mathbb F_{19},
\]
for independent \(S\sim P,T\sim Q\), by rational summation.
Their minimum is \(2936881/750000>783/200\).
Thus if \(g=g_4^{\mathrm{top}}(nK)\), the preceding invariant
genus bound yields
\[
 6g\ge\frac{783}{200}(n-2g).
\]
In particular we obtain the improved estimates
\[
 \boxed{g_4^{\mathrm{top}}(nK)\ge
        \left\lceil\frac{261n}{922}\right\rceil,
        \qquad
        g_{4,\mathrm{st}}^{\mathrm{top}}(K)\ge\frac{261}{922}.}
\]
These estimates also apply in the smooth category.
As a simpler rational witness, the uniform distributions on
the first and second nonzero scalar classes give minimum
conditional mean \(11/3\) and hence stable bound \(11/40\).
The earlier finite comparison argument remains a separate
certificate for the weaker bound.

\phantomsection\label{replay:01449054-CG}
\begin{proposition}\label{prop:01449054-regular-rho}
Let \(K=18nh\_01449054\). It has four-genus one in the smooth and
locally flat categories and has infinite order in both concordance
groups. For \(n\ge1\),
\[
 g_4^{\mathrm{top}}(nK)\geq\lceil n/6\rceil ,
 \qquad g_{4,\mathrm{st}}^{\mathrm{top}}(K)\geq1/6 .
\]
\end{proposition}
\begin{proof}
A native crossing change gives the unknot: insert the crossing circle
at native crossing index 0, slot 1, with its verified zero linking,
and use the signed \(+1\) surgery. The recovered knot exterior has
the orientation-preserving meridian--longitude marking \(-I_2\).
Lifting the surgery to the three-fold branched cover of the unknot
gives a three-component surgery link with signed framing matrix
\[
  G=4I_3-J_3=
  \begin{pmatrix}3&-1&-1\\-1&3&-1\\-1&-1&3\end{pmatrix}.
\]
The independent marked cyclic-cover replay identifies the three
lifts of the single circle, with peripheral projection matrices
\(I_2\), and the branch cusp with projection matrix
\(\operatorname{diag}(3,1)\). The 379-crossing branch-filled
surgery link is identified by actual combinatorial canonical
isomorphisms with the lifted exterior, with positively oriented
preferred meridian--longitude maps. In particular the Smith group
of the branched cover is \((\mathbb Z/4)^2\), not just a group of
order sixteen.

The deck automorphism has no fixed part on this group, since it is
the branched-cover Alexander quotient and \(\Delta_K(1)=1\). Its
action satisfies \(1+t+t^2=0\), and reduces to an irreducible
action modulo 2. Thus the group is free of rank one over
\(\mathcal O=(\mathbb Z/4)[t]/(t^2+t+1)\).
An invariant half-order subgroup must be \(2H\), where
\(H=(\mathbb Z/4)^2\): an invariant subgroup containing an element
of order four generates \(H\), whereas every subgroup with
exponent two is contained in \(2H\). The subgroup \(2H\) is
indeed a metabolizer, since the linking form has exponent four.
The three nonzero order-two characters vanishing on this subgroup
form one deck orbit; there are also exactly two primitive order-four
orbits up to deck action and character inversion, represented in
the branch surgery meridian coordinates by
\((0,1,3)\) and \((1,1,2)\) modulo 4.

\emph{Direct regular signature calculation.}
Keep the lifted branch axis, rather than first filling it. This
gives the four-component marked surgery description of the
three-fold cover of zero surgery, denoted \(N\), with matrix
\(G\oplus(0)\). The raw 413-crossing diagram matches the actual
four-cusped exterior with orientation-preserving canonical
isomorphisms; the circle cusp maps are \(I_2\), and the axis map
is \(-I_2\). The zero filling has
\(H_1(N)=\mathbb Z/4\oplus\mathbb Z/4\oplus\mathbb Z\).
For the order-two character and height parameter \(t=-1\), the
diagram meridian labels are \((1,0,1,1)\) modulo 2. The exact
finite surgery defect (twisted-minus-ordinary convention) is
\(-2\), with nullity zero. The replay includes the nonzero-colored
sublink signature and the exact scalar relative intersection forms
of the remaining filling; it does not apply the all-nonzero-color
surgery formula to an omitted color.

Here and below the finite height parameter is the image of the
lifted knot meridian, so it is the same \(t\) used in the
Casson--Gordon intersection pairing over \(F(t)\).
The native cyclic Fox numerator for the order-two character, up to
monomial units, is \((t-1)^4\). Its deleted meridional block is
invertible away from \(t=1\), and the peripheral torus and
zero-filling solid torus are then acyclic. Thus there are no
closed twisted-module singularities elsewhere on the unit circle.
The finite defect at \(-1\) consequently equals the regular
signature near 1 and hence the averaged
Casson--Gordon \(\tau\)-signature at 1, with the stated finite
defect sign convention. More explicitly, in the bounding
construction of \cite[Lemma~4.17 and Proposition~4.18]{BCPII},
a suitable multiple of the boundary has a twisted intersection
matrix \(A(t)\) over \(\mathbb C[t^{\pm1}]\) representing the
negative boundary Blanchfield form. Away from its torsion support,
\(\operatorname{sign}(A(t))-\operatorname{sign}(W)\),
divided by that multiple, is the finite height defect.
The absence of other roots gives the constancy just used.
In particular the order-two regular signature is \(-2\).

For the two primitive order-four orbits, the independent native
Fox numerators are
\[
\begin{split}
 &(t-1)^2\left[t^2+\frac{-18-64i}{1105}t+
                        \frac{-943+576i}{1105}\right],\\
 &(t-1)^2(t+5)(t+1/5).
\end{split}
\]
They certify a common regular chamber containing
\(t=e^{2\pi i/32}\) adjacent to 1. For the quadratic factor in
the first line, its modulus at 1 exceeds \(0.48\) while its
change on \(|\theta|\le\pi/16\), \(t=e^{i\theta}\), is bounded by
\((2+0.061)\pi/16<0.406\); the second line has no additional
unit-circle roots. In particular a test merely at \(t=-1\) for
the first order-four orbit would not suffice to determine the
regular value at 1. The direct marked full-axis surgery evaluations
at \(t=e^{2\pi i/32}\) use the labels \((8,24,0,31)\) and
\((8,16,8,31)\) modulo 32, respectively; the inversion on the
axis gives 31 rather than 1. They have signed defects \(-3,-1\),
respectively, and both nullities are zero. The independent order-two evaluation at this same height, with labels \((16,0,16,31)\) modulo 32, also gives defect \(-2\) and nullity zero. Thus all three nontrivial character orbits are measured in the same regular chamber.
For a nonprimitive but nonzero color, the computation uses the
reference-link difference furnished by the cut-and-paste formula
and the plumbed-link description of \cite[Theorem~3.9 and
Proposition~4.18]{ToffoliRho}: two links with identical pairwise
linking numbers, framings and nontrivial meridian characters have
defect difference equal (in our convention) to their colored
signature difference. Indeed the twisted boundary tori are
acyclic, the plumbing caps are the same, and the ordinary
Lagrangian kernels are determined by the common linking matrix.
The reference link has explicitly checked handle slides making
its labels primitive, where
\cite[Theorem~6.7]{CimasoniFlorens} applies; any zero color is
handled by the separate filling trace. Thus the three regular
nontrivial character values are \(-2,-3,-1\), with the order-four
values in some orbit order. No inference that the order-four
value at \(-1\) remains constant across an intervening root is
used.

\emph{Independent local-sign check at height one.}
The finite branch-filled signature for order two is \(-1\) and
nullity zero. The independent raw two-color sublink calculation
has inertia \((73,82,0)\) and monochromatic writhe \(-5\); its
distinct-color signature is \(-2\), and merging the equal colors
adds one. The remaining relative trace has ordinary scalar 2 and
twisted scalar \(8/7=3-13/7\), both positive. These give the
stated branch defect \(-1\) with no correction from the relative
signature difference. In the marked cyclic exterior the twisted
peripheral span is one-dimensional, the meridian is nonzero and
the preferred longitude has image zero. Consequently the
branched-to-zero filling trace has signature zero both ordinarily
and for this finite character, so the specialized height-one
defect on \(N\) is still \(-1\).

The local correction is independently determined by the signed
Blanchfield pairing. With \(s=t-1\) let \(B_j\) be the Taylor
coefficients of the native Fox 2-differential. Its cochain
differential has coefficients
\[
 D_0=B_0^*,\qquad
 D_k=(-1)^k\sum_{j=1}^k\binom{k-1}{j-1}B_j^*\quad(k\ge1),
\]
obtained from \(t^{-1}-1=-s/(1+s)\).
The one-dimensional specialized \(H^1\) has a cocycle row
\(x_0\). The first Bockstein vanishes and one solves
\(x_1D_0=-x_0D_1\). The row
\(y_2=x_1D_1+x_0D_2\) represents a nonzero second Bockstein,
so the local primary is cyclic of length two. With the signed
native Trotter cap map \(P\), the leading linking residue in
the recorded basis is
\[
     R=x_0(y_2P)^*=-155520.
\]
This is the Bockstein definition of the linking pairing using
\(x(s)/s^2\) as the inverse connecting-cycle representative:
the boundary is \(s^2y_2\) to leading order, and the cap maps
the connecting class into the homology representative.
The replay uses the Wirtinger, dual-face and marked-longitude
conventions described above, including the negative
meridian entry in the longitude row. Independent reversed
dual-face paths give exactly the same number, an independent
Taylor-order truncation does likewise, and the native mirror
replay gives positive residue \(38880\). Independently, the
actual marked filled and unfilled peripheral group presentations
have successive Taylor-jet kernel dimensions \((1,2,2,2)\),
in agreement with the cyclic length.

For clarity, the sign of the regular correction is fixed by the
intersection convention, not by guessing from the finite
defect. In the construction of \cite[Proposition~4.18]{BCPII},
the representing matrix \(A(t)\) presents \emph{minus} the
boundary Blanchfield pairing. A cyclic length-two local block
of \(A(t)\) has scalar leading term \(cs^2\), with
\(\operatorname{sign}(R)=-\operatorname{sign}(c)\).
Along the unit circle \(s^2=-\theta^2+O(\theta^3)\), so the
regular signature minus the specialized signature of this block
equals \(\operatorname{sign}(R)=-1\). All nonsingular blocks
retain their signatures. In passing from the intersection
matrix to the specialized finite defect, Lemma~4.17 of the
same reference gives vanishing first homology of the bounding
manifold over the Laurent coefficient ring; the universal
coefficient sequence identifies the specialized second
homology with its tensor product, and torsion second homology
contributes only radical. Thus the sign of the matrix at 1
really is the finite specialized intersection signature.
Adding the correction \(-1\) to the preceding finite defect
\(-1\) independently recovers the regular value \(-2\).
For the two order-four native orbits the specialized closed
twisted first homology vanishes, the branch defects both equal
\(-2\), and the two signed axis-trace scalars have signs
\(-1,+1\). Hence the same local procedure also gives regular
values \(-3,-1\), independently agreeing with the direct
height-\(e^{2\pi i/32}\) computations.

The locally flat sliceness theorem for Casson--Gordon \(\tau\)
(\cite[Theorem~2.1]{MillerCG}) applied to the unique invariant
metabolizer \(2H\) rules out a slice disk, since its nonzero
order-two character has averaged \(\tau\)-signature \(-2\).
The native crossing switch yields a smooth genus-one surface,
so the claimed four-genera are exactly one.

For repeated sums, a metabolizer for the linking form of
\(nK\) gives a nontrivial order-two character of its quotient.
Its nonzero summand restrictions are in the measured unique
order-two orbit. The averaged \(\tau\)-signature is additive
under connected sum. The trivial restriction contributes zero:
abelian induction from the cyclic cover near height 1 gives
the ordinary signatures near the three cube roots, and those
are zero (the two primitive-cubic rational signature matrices
have equal positive and negative inertia, and the signature
near 1 is zero). Hence every such global character has
strictly negative averaged signature, violating the slice
condition for every positive \(n\).

Finally put \(g=g_4^{\mathrm{top}}(nK)\). The invariant
metabolizer version of Gilmer's genus bound
(\cite[Theorem~3.3 in the preprint]{GilmerSatellite}) gives
\(H_1(\Sigma_3(nK))=A_1\oplus A_2\), with \(A_1\) generated
by at most \(4g\) elements and \(A_2\) admitting an invariant
metabolizer \(B\). Since the whole group has exponent four
and order \(4^{2n}\), the subgroup \(B\), viewed as an
\(\mathcal O\)-submodule, has type
\(\mathcal O^a\oplus(\mathcal O/2)^b\) with
\[
   2a+b\ge n-2g .
\]
Its corresponding linking characters vanish on \(A_1\oplus B\).
Choose \(a\) systematic coordinates for the free part: reducing
modulo 2 identifies the rank-\(a\) projection to
\(\mathbb F_4^n\), and a nonsingular minor lifts to a
surjection to \(\mathcal O^a\). Prescribe the order-four value
of regular signature \(-3\) at every one of these coordinates.
The kernel is exponent two of dimension \(b\) over
\(\mathbb F_4\) and vanishes at the chosen free coordinates.
Choose \(b\) systematic coordinates for it among the remaining
ones. They can be adjusted independently by \(2\mathcal O\).
If the original entry is even, select a nonzero order-two
character (weight 2). If it is primitive, one of its four
adjustments is in the order-four orbit of weight 3: each
primitive deck-and-inversion orbit projects onto all three
nonzero elements of \(\mathbb F_4\). Thus each adjustable
coordinate can contribute absolute regular signature at least
2. All other nonzero restrictions have the same negative sign,
and trivial restrictions contribute zero. The constructed
character therefore has absolute averaged signature at least
\[
   3a+2b\ge\tfrac32(2a+b)\ge\tfrac32(n-2g).
\]
The ordinary signatures at the cube roots vanish, so Gilmer's
bound for this character is \(6g\), giving \(n\le6g\)
(and the conclusion is automatic if \(n\le 2g\)). This proves
the asserted finite and stable bounds.
\end{proof}

\phantomsection\label{replay:01449054-CG-support}
\begin{corollary}\label{cor:01449054-stable} For $L=\texttt{18nh\_01449054}$ and $n\ge1$, $g_4^{\rm top}(nL)\ge\lceil n/5\rceil$ and $g_{4,\rm st}^{\rm top}(L)\ge1/5$.\end{corollary}
\begin{proof}
In the preceding invariant character subgroup \(B\), let
\(C\subset\mathbb F_4^n\) be its reduction modulo 2, of dimension
\(a\). The linking form, scaled by 4 as a \(\mathbb Z/4\)-valued
form and then reduced modulo 2, is nonsingular on the underlying
\(\mathbb F_2\)-space in each copy of \(K\); for the whole sum it
is their orthogonal sum. Isotropy of \(B\) gives
self-orthogonality of \(C\) for this form.
If \(I\) is a systematic set of coordinates for \(C\),
the projection of \(C\) off \(I\) is injective, since any vector of
\(C\) supported on \(I\) would pair trivially with all possible
coordinate values on \(I\), and hence vanish. Choose a second
systematic set \(J\) of size \(a\) disjoint from \(I\).

The kernel of the split projection \(B\to\mathcal O^I\) is an
exponent-two subgroup of dimension \(b\) over \(\mathbb F_4\).
Writing it as \(2V\) identifies it with a subspace
\(V\subset\mathbb F_4^n\) supported off \(I\).
Isotropy against the free lifts of \(C\) implies
\(V\subset C^\perp\) in the mod-two linking form: explicitly,
\(2v\) pairing to zero with such a lift gives twice the
\(\mathbb F_2\)-pairing of \(v\) with its reduction equal to zero
modulo 4. If \(v\in V\) is supported on \(J\), then
surjectivity of the \(C\)-projection to \(J\) forces \(v=0\).
It follows that projection of \(V\) off \(I\cup J\) is
injective. Hence one can choose a torsion systematic coordinate
set \(T\) of size \(b\) disjoint from both \(I\) and \(J\).

As before define the character weight to be the negative of its
regular averaged \(\tau\)-signature. In a copy of \(K\) the
trivial character has weight 0, the three nonzero order-two
characters have weight 2, and the two six-element primitive
order-four orbits have weights 3 and 1.
Choose independent, uniformly distributed weight-three
primitive values for the \(a\) free systematic coordinates in
\(I\); extend these via a fixed \(\mathcal O\)-linear section.
Then, conditional on the free variables, choose each of the
\(T\)-coordinates independently and uniformly among its
maximum-weight adjustments in the corresponding coset of
\(2\mathcal O\). An even coset has three nonzero
weight-two choices; a primitive coset has exactly two
weight-three choices. Thus \(I\) contributes \(3a\) in weight
and \(T\) contributes at least \(2b\).

Each remaining systematic coordinate in \(J\) contributes
expected weight at least 1. To see this, if it depends
nontrivially on any torsion systematic variable, condition on
the free variables and all other torsion variables. Its
possible values, in a fixed coset of \(2\mathcal O\), are
then either two or three distinct elements (a nonzero
\(\mathbb F_4\) coefficient on \(2\mathcal O\) acts bijectively).
If the coset is primitive its values have weight at least 1;
if even, at most one is zero and the others have weight 2,
so its expected weight is again at least 1. If the coordinate
does not depend on any torsion variable, its linear form in
the free systematic variables has a unit coefficient since
its reduction is a nonzero coordinate form on \(C\).
Condition on all its other free variables. Multiplication by
a unit sends the high-weight orbit to one of the two
primitive orbits; the exact sixteen-element weight table
shows that its minimum mean over \emph{any} additive shift
is at least 1 (the two shifted-orbit minima are \(5/3\) and
1). This proves the assertion in either case.

The three disjoint sets therefore contribute total expected
weight at least
\[
       3a+a+2b=2(2a+b)\ge2(n-2g).
\]
All other weights are nonnegative. The invariant genus
bound supplies a character inequality of absolute value at
most \(6g\), hence \(6g\ge2(n-2g)\). In particular,
the stronger final estimates are
\[
 \boxed{\displaystyle
 g_4^{\mathrm{top}}(nK)\ge\left\lceil n/5\right\rceil,
 \qquad g_{4,\mathrm{st}}^{\mathrm{top}}(K)\ge1/5 .}
\]
\end{proof}

\phantomsection\label{replay:Two-New-Independent-Classes}
\begin{corollary}\label{cor:two-new-independent-threefold}
The classes of \texttt{19nh\_000810421} and \texttt{18nh\_01449054}
span a free abelian subgroup of rank two in the locally flat
concordance group and also in the smooth concordance group.
\end{corollary}
\begin{proof}
Write these knots as $K$ and $L$, respectively. For a hypothetical
slice relation $aK\#bL$, use the third branched cover. Its primary
groups at 19 and 2 are respectively the sums of the marked groups
of $K$ and $L$. The invariant annihilator of a slice metabolizer
splits into its primary parts. If $a\ne0$, choose a nonzero pure
19-primary deck-eigencharacter in the annihilator as in
Proposition~\ref{prop:810421-three-cg}; the restrictions on $L$
are trivial. All nonzero restrictions on the copies of $K$ have
finite defects of the same sign (or all reversed when $a<0$),
with absolute value at least three and nullity zero. The finite
defect adds and the twisted nullity for $k$ nontrivial restrictions
is $k-1$, also when there are trivial restrictions on other
rational homology sphere summands. The finite-to-averaged signature
inequality rules out sliceness. If $a=0$ and $b\ne0$, the order
result of Proposition~\ref{prop:01449054-regular-rho} rules out
sliceness directly. The smooth assertion follows from the forgetful
map. This is a joint independence statement for these two classes;
we have not subtracted their intersection with the previously
certified large kernel, and count no automatic new direction in
that global lower bound.
\end{proof}

\phantomsection\label{replay:SourceOpen-937}
\paragraph{Subsequent source reconciliation.} The unique additional row
\texttt{18nh\_01449054} was originally unresolved in both categories,
whereas \texttt{19nh\_000810421} was already smoothly nonslice. Neither
of the two new identifiers has a recorded incident edge in the frozen
11,679-row plausible-unknown input, so the additional two direct
classifications leave the number 112 of ribbon transfers unchanged.
The updated 1,429-row source inventory has 825 direct and 112 transferred
exclusions (937), each with exact locally flat genus one; three positive
locally flat sliceness decisions; and 489 still open, with genus counts
$(46,84,171,135,51,2)$ for genera 2 through 7. Of the 937 exclusions,
733 were originally smooth-undecided and 204 were originally smoothly
nonslice. The previous 935 and 936 checkpoints remain separately
reproducible. See \path{DG_Source_Census_Crosswalk_937.zip}\hyperlink{dg-replay-A1822}{\textsuperscript{\scriptsize\sffamily A1822}}.
Neither additional row belongs to the frozen slice--ribbon candidate
rosters; their counts do not change for this reason.

\phantomsection\label{replay:FT-BS-Positive-Current}
\subsection{Locally flat homotopy-ribbon disks from integral Baumslag--Solitar modules}
Let \(G_u=\langle t,x\mid tx^kt^{-1}=x^l\rangle\), where
\((k,l)=(1,2)\) or \((2,1)\), and put \(u=l/k\).
We identify \(G_u=\mathbb Z[1/2]\rtimes_u\mathbb Z\),
with \(x^rt^s x^at^b=x^{r+u^sa}t^{s+b}\), and write
\(R=\mathbb Z[G_u]\). \begin{theorem}\label{thm:ft-bs-positive-four}
The following finite certificates give
locally flat homotopy-ribbon disks (and hence zero topological four-genus):
\[
\begin{array}{l|c|c}
K & u & \text{D--G smooth flag}\\
\texttt{16n889114} & 2 & 0\\
\texttt{16n889116} & 2 & 0\\
\texttt{16n911851} & 1/2 & 0\\
\texttt{18nh\_00216333} & 1/2 & -1\\
\texttt{18nh\_01862831} & 1/2 & -1\\
\texttt{18nh\_05821889} & 2 & 0\\
\texttt{18nh\_05821890} & 1/2 & 0\\
\texttt{18nh\_17949441} & 1/2 & 0\\
\texttt{18nh\_19094138} & 1/2 & 0\\
\texttt{19nh\_001022949} & 2 & -1\\
\texttt{19nh\_001299107} & 2 & -1\\
\texttt{19nh\_006057964} & 1/2 & -1\\
\texttt{19nh\_048638989} & 1/2 & 0\\
\texttt{19nh\_054018938} & 2 & 0\\
\texttt{19nh\_063094711} & 2 & 0\\
\texttt{19nh\_071932857} & 2 & 0\\
\texttt{19nh\_071932858} & 1/2 & 0\\
\texttt{19nh\_114209062} & 1/2 & 0\\
\texttt{19nh\_115542619} & 1/2 & 0\\
\texttt{19nh\_116757358} & 1/2 & 0\\
\texttt{19nh\_120266813} & 1/2 & 0\\
\texttt{19nh\_132552852} & 2 & 0\\
\texttt{19nh\_132552853} & 2 & 0\\
\texttt{19nh\_157756816} & 1/2 & 0\\
\end{array}
\]

A smooth flag of zero denotes the source unresolved state; a flag of minus one denotes source nonsliceness.
These are positive applications of Friedl--Teichner
~\cite[Theorem~1.3]{FriedlTeichnerSlice}, not
claims of smooth sliceness.\end{theorem}

\begin{proof}
The replay packet gives the native oriented planar diagram, its cyclic
Wirtinger relations and preferred longitude for each knot.
The return conjugations of the consecutive underpasses give the
longitude word, corrected by the inverse total writhe meridian.
The integers \(a_i\), with \(a_g=0\) at the chosen base meridian \(g\),
give \(g_i\mapsto x^{a_i}t\). Every Wirtinger relation and the
preferred longitude evaluates to the identity. The supplied integer
coefficients \(b_i\) satisfy \(\sum_i b_ia_i=1\), so
\(X=\prod_i(g_i g^{-1})^{b_i}\mapsto x\); also \(g\mapsto t\).
Thus the map on the group of zero surgery is an epimorphism.
Adjoin the generator \(x\) by \(x=X\), and make the invertible
free-generator change \(g_i=k_ix^{a_i}t\) for \(i\ne g\);
the \(k_i\) map to the identity. We use row coordinates in free
left \(R\)-modules, with boundary multiplication on the right.

The standard presentation complex of \(G_u\) is aspherical
(for example by the ascending HNN description, or Friedl--Teichner,
Lemma 4.2). Its universal cover cellular resolution has
\[
d_1=(t-1,x-1)^T,\qquad
d_2=(v_t,v_x)=(1-x^l,\ t(1+\cdots+x^{k-1})-(1+\cdots+x^{l-1})).
\]
In the changed zero-surgery presentation the kernel of the
one-boundary is therefore \(R(v_t,v_x,0,\ldots,0)\allowbreak\oplus R^{n-1}\).
For each relation the two first Fox derivatives are
\(cv_t,cv_x\), and the remaining entries \(d_{k_i}\) give the
row \((c,d_{k_i})\) of a presentation of \(H_1(M_K;R)\).
The packet checks these products exactly, including the adjoined
generator relation and the preferred longitude; use of all the
Wirtinger relations merely includes a redundant relation.

Let \({}^*\) denote group inversion and linear extension. The left
module associated to the right dualizing module \(H^2(G_u;R)\)
is \(D=R/(Rv_t^*+Rv_x^*)\).
We recall why \(\operatorname{Ext}^1_R(D,R)=0\).
For \(u=2\), a right cochain cocycle satisfies
\((1-x^2)a+(t-1-x)b=0\).
Write \(b=\sum_s b_st^s\) with
\(b_s\in\mathbb Z[\mathbb Z[1/2]]\).
Reducing layer \(s\) modulo \(x-1\) gives
\(2\bar b_s=\overline{b_{s-1}(x^2)}\).
The quotient is the integral group ring of
\(\mathbb Z[1/2]/\mathbb Z\), hence torsion-free as an abelian
group. Induction from the least nonzero layer shows that
\(b=(x-1)c\). The Fox identity, and injectivity of multiplication
by \(1-x^2\) (finite support on each translation orbit), show that
\(a=(t-1)c\). The same conclusion for \(u=1/2\) follows by reversing
\(t\). Also \(H^0(G_u;R)=0\), since the finite support of an element
fixed by multiplication by \(t\) is empty. Consequently dualizing
the finite free resolution gives an exact free resolution of the
right dualizing module of length two. Applying the dual functor again,
and using exactness of the original resolution at degree one,
proves the asserted Ext vanishing (with the involution converting
right and left conventions).

For each of the presentation matrices the supplied elementary
row and column operations, generator additions by defining relations,
redundant relations with explicit
coefficients, and unit pivots reduce it to a single column.
Let its nonzero entries be \(r_i\). The packet supplies a monomial
unit \(w\) and coefficients giving both identities
\[
r_iw=A_iv_t^*+B_iv_x^*,\qquad
v_t^*=\sum_i C_i r_iw,\quad v_x^*=\sum_i D_i r_iw .
\]
Thus right multiplication by \(w\), which is left-linear, identifies
the resulting cyclic left module with \(D\).
Every displayed identity has been replayed in a second implementation:
the planar incidence check uses union-find, and the Fox and group-ring
arithmetic use affine rational coordinates and expanded signed
words, not the search implementation.
The Ext condition of Friedl--Teichner~\cite[Theorem~1.3]{FriedlTeichnerSlice} now applies
to the verified epimorphism. It produces a locally flat disk in
the standard topological four-ball with group \(G_u\) and surjective
boundary fundamental-group map. No conclusion about existence
of a smooth disk follows. The independent packet is
\path{DG_Friedl_Teichner_24_Positives_Replay.zip}\hyperlink{dg-replay-A1323}{\textsuperscript{\scriptsize\sffamily A1323}}.
\end{proof}

\phantomsection\label{replay:SourceOpen-FT-Current}
\paragraph{Positive decisions from the integral Baumslag--Solitar test.}
The new locally flat homotopy-ribbon certificates of
Theorem~\ref{thm:ft-bs-positive-four} give 24 further positive
decisions in the frozen 1,429-identifier source inventory.
All these identifiers were still locally flat-open in the preceding
937-exclusion checkpoint; five had already been marked smoothly
nonslice by Dunfield--Gong and 19 were originally smooth-undecided.
Before the additional marked cup/linking exclusions, the inventory had 937
proven locally flat nonslice, 27 positive locally flat slice decisions,
and 465 unresolved topological sliceness states. Corollary~\ref{cor:four-cup-zgenus}
then contributes four further direct exclusions, giving the intermediate
reconciliation $941+27+461=1429$ (829 direct, 112 transferred).
All 941 nonslice knots have exact topological four-genus one.
At that checkpoint the remaining open genus distribution is $(46,79,157,126,51,2)$ in
genera two through seven. No additional smooth sliceness decision
is inferred from the Baumslag--Solitar condition. The 24 identifiers
are disjoint from the original 56-row slice--ribbon search roster.
The source crosswalk is stored with the current replay inventory;
the historical 937-exclusion checkpoint remains reproducible.

The last two additional positive decisions, \texttt{18nh\_05821890}
and \texttt{18nh\_17949441}, do not change the already certified
smooth genus-two upper bound on the full source roster:
the first has a verified mixed-sign three-crossing movie to the
unknot and the second has a single crossing change to $6_1$.
The latter therefore has smooth genus at most one.

\phantomsection\label{replay:FT-Positive-Smooth-Genus}
\begin{corollary}\label{cor:ft-positive-smooth-genus}
For the locally flat homotopy-ribbon knot
\texttt{18nh\_00216333}, the smooth genus of each nonzero
multiple is
\[
g_4^{\rm sm}(nK)=|n|,\qquad g_4^{\rm top}(nK)=0.
\]
Consequently its smooth concordance order is infinite and its
locally flat concordance class is zero.
\end{corollary}
\begin{proof}
The pinned Dunfield--Gong source reports $\tau(K)=-1$ and
$s_{\mathbb Q}(K)=-2$. Thus the smooth slice-genus inequality and
additivity of $\tau$~\cite{OSTauRank} give $g_4^{\rm sm}(nK)\ge |n|$.
Our native opposite-sign crossing-change pair terminates at the
stevedore knot $6_1$; exact incoming-half-edge reconstruction and
both independent diagram simplifications verify the identification.
The explicit oriented ribbon band on $6_1$ caps the immersed disk.
Resolving the opposite pair by a tube gives smooth genus at most
one, and subadditivity proves the asserted equality on all
multiples. The locally flat equality follows from the verified
Friedl--Teichner disk. The same marked native test gives smooth genus
at most one for
\texttt{16n889114}, \texttt{16n889116}, \texttt{16n911851},
\texttt{19nh\_071932857}, and the earlier positive
\texttt{19nh\_009668884}, without deciding smooth sliceness.
The six exact changed diagrams and signed crossing indices, the
source invariants and the independent $6_1$ ribbon reference are in
\path{DG_FT_Positive_Smooth_Genus_Replay.zip}\hyperlink{dg-replay-A1302}{\textsuperscript{\scriptsize\sffamily A1302}}.
\end{proof}

\phantomsection\label{replay:FT-Positive-Smooth-Genus-Additional}
\begin{corollary}\label{cor:ft-positive-smooth-genus-more}
The two additional locally flat homotopy-ribbon knots
\texttt{19nh\_001022949} and \texttt{19nh\_001299107} have
$g_4^{\rm sm}(nK)=|n|$ and $g_4^{\rm top}(nK)=0$ for all
integers $n$; each has infinite smooth concordance order and
zero locally flat concordance class.
\end{corollary}
\begin{proof}
Both pinned source records have $\tau=1$ and $s_{\mathbb Q}=2$,
so $g_4^{\rm sm}(nK)\ge |n|$ by additivity and the
slice-genus inequality~\cite{OSTauRank}. For the first knot an
actual opposite-sign crossing pair terminates at $6_1$; for the
second, such a pair terminates at the unknot. These native marked
changes and the actual endpoints are independently replayed.
The oriented paired-double-point tubing gives an embedded
genus-one surface, proving equality on multiples. The locally flat
assertions follow from the integral Baumslag--Solitar
certificates.
\end{proof}
In the same follow-up native tests, the additional rows
\texttt{18nh\_19094138},\allowbreak \texttt{19nh\_048638989}, and
\texttt{19nh\_054018938} all admit smooth genus-one upper
surfaces by a single or opposite-sign-pair switch to the known
ribbon knot $6_1$. For the earlier positive fibered knots
\texttt{19nh\_000616024} and \texttt{19nh\_019761670}, literal
oriented two-saddle movies to the unknot give the same upper
bound: the independent replay reconstructs the crossed half-edges,
checks the two component counts and cap, and confirms the terminal
unknot. These five upper bounds do not decide smooth sliceness.
The two bounded two-saddle non-detections for
\texttt{18nh\_05821889} and \texttt{19nh\_132552853}
do not establish a smooth lower bound. All these records are in
\path{DG_FT_Positive_Smooth_Genus_Additional_Replay.zip}\hyperlink{dg-replay-A1301}{\textsuperscript{\scriptsize\sffamily A1301}}.

\phantomsection\label{replay:FT-Positive-Smooth-Genus-21}
\begin{corollary}\label{cor:ft-positive-smooth-genus-21}
The locally flat homotopy-ribbon knot \texttt{19nh\_006057964}
satisfies $g_4^{\rm sm}(nK)=|n|$, $g_4^{\rm top}(nK)=0$ and
has infinite smooth concordance order.
\end{corollary}
\begin{proof}
The pinned source reports $\tau=1$ and $s_{\mathbb Q}=2$.
An actual opposite-sign crossing pair changes the native diagram
to $6_1$, independently verified by directed PD rotation
and exact diagram identification. The recorded ribbon disk of $6_1$
and the oriented tubing construction give smooth genus at most
one; additivity of $\tau$ and subadditivity of genus prove the
formula. The locally flat disk is supplied by the exact
Baumslag--Solitar certificate.
\end{proof}
The same independent native relative endpoint test gives
smooth genus at most one for five other newly certified
locally flat slice knots:
\texttt{19nh\_114209062} (one switch to $6_1$),
\texttt{19nh\_071932858},\allowbreak \texttt{19nh\_115542619},\allowbreak \texttt{19nh\_116757358} (opposite-sign pairs to $6_1$),
and \texttt{19nh\_120266813} (opposite-sign pair to the
unknot). These upper bounds do not determine their smooth
sliceness. The native search did not detect a genus-one witness
for \texttt{18nh\_01862831},\allowbreak \texttt{19nh\_063094711},
or \texttt{19nh\_132552852}; the first already has
$\tau=1$ and smooth infinite order, independently of this search.
Records and independent replays are collected in
\path{DG_FT_Positive_Smooth_Genus_21_Replay.zip}\hyperlink{dg-replay-A1300}{\textsuperscript{\scriptsize\sffamily A1300}}.

\begin{corollary}\label{cor:ft-positive-smooth-genus-01862831}
For \texttt{18nh\_01862831}, $g_4^{\rm sm}(nK)=|n|$ and
$g_4^{\rm top}(nK)=0$ for all integers $n$. In particular the
smooth class has infinite order.
\end{corollary}
\begin{proof}
The earlier native crossing test was a nondetection, but the
subsequent literal two-saddle movie terminates in an unknot.
The marked half-edge reconstruction validates the
oriented fission and merge, and two independent exact
diagram simplifications verify the terminal component.
Hence it provides an embedded genus-one surface in the
smooth four-ball. The pinned source reports $\tau=1$ (and
$s_{\mathbb Q}=2$), giving the matching lower bound for all
multiples. The locally flat homotopy-ribbon solution
implies the topological value. This is distinct from a
smooth sliceness proof.
\end{proof}
The smooth nonsliceness of \texttt{18nh\_01862831} was already
known in the frozen source and is also among the fifteen reported
smooth nonslice identifiers in the independent $n$-friend and
super-special RBG-link search of Francisco--Greamo--Tong
\cite{FGTPoster}; that poster explicitly notes that its
nonsliceness conclusions were previously known from invariant
calculations. The new conclusion here is the positive locally
flat disk supplied by the integral Baumslag--Solitar computation,
and the explicit genus-one upper surface, not priority for
smooth nonsliceness.

\phantomsection\label{replay:Source937-Genus1-Native}
\subsection{A native crossing-movie genus audit of the nonslice roster}
\begin{proposition}\label{prop:937-native-genus-one}
In the frozen $937$-identifier locally flat nonslice roster of the
preceding source reconciliation, $393$ identifiers admit a directly
replayable genus-one smooth surface obtained from their native diagrams.
For each of these identifiers, $g_4^{\mathrm{top}}=g_4^{\mathrm{sm}}=1$.
This is a certificate inventory, not a claim that all $393$ genus
values had been unknown before this audit.
\end{proposition}
\begin{proof}
For every native diagram, enumerate all single crossing changes and all
unordered pairs of opposite signed changes, stopping when the changed
diagram is an unknot. The trace of a crossing change is an immersed
annulus with one double point. Resolve a single point by a tube, or
pair opposite points by the oriented tubing construction described
above; capping the unknot then gives an embedded smooth genus-one
surface. The independent lower bound is the corresponding certified
locally flat nonsliceness in the source roster.
There are $44$ single-change witnesses and $349$ opposite-sign-pair
witnesses. The native computation tested $77,497$ crossing sets over
all $937$ rows. Each of the $393$ successful witnesses was rechecked
by rotating the actual oriented PD crossing tuples, comparing the
changed-diagram signature and then simplifying independently with
Regina and Spherogram to a one-component zero-crossing diagram.
The other $544$ rows have no detected witness in this finite native
test, not a proved genus lower bound. The marked diagrams, signed
indices, independent replays, and full identifier-level join are in
\path{DG_Source937_Native_Genus1_Replay.zip}\hyperlink{dg-replay-A1807}{\textsuperscript{\scriptsize\sffamily A1807}}.
\end{proof}

\phantomsection\label{replay:Source937-Genus2-Native}
\begin{corollary}\label{cor:937-native-genus-two}
Every one of the $937$ locally flat nonslice identifiers in the reconciled
source roster has smooth four-ball genus in $\{1,2\}$. This statement
does not decide the smooth genus for every row.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:937-native-genus-one} certifies $393$ rows.
For the other $544$, enumerate pairs of equal signs, triples containing both
signs, and quadruples with two of each sign. A movie terminating in the
unknot, with $a$ positive and $b$ negative double points, yields an
embedded surface of genus at most $\max(a,b)$: pair the opposite
points by the oriented tubing construction and resolve the remaining
unpaired points individually. In the specified roster $\max(a,b)=2$.
There were $196,601$ additional native crossing sets tested and $541$
identifiers with successful witnesses. Each has an independently
replayed PD-switch movie, and Spherogram independently reduces all
$541$ terminal diagrams to the unknot. The three residual identifiers
are \texttt{19nh\_000000055} (smooth genus one by
Theorem~\ref{thm:055-fourfold-lattice}),
\texttt{19nh\_029045792} (smooth genus one by the previously recorded
relative ribbon-endpoint certificate), and \texttt{19nh\_004063274}
(upper bound two from the oriented-saddle movie in
Corollary~\ref{cor:cyclic-phi6-order8-source43}). Thus all are covered.
The lower bound one holds locally flat by the source nonsliceness
certificates. The complete positive and bounded negative native
records are in \path{DG_Source937_Native_Genus2_Replay.zip}\hyperlink{dg-replay-A1808}{\textsuperscript{\scriptsize\sffamily A1808}}.
\end{proof}

\phantomsection\label{replay:Source937-Small-Ribbon-Endpoint}
\begin{proposition}\label{prop:937-small-slice-endpoints}
For a further $162$ distinct identifiers in the nonslice roster,
not detected by the native unknot-endpoint test of
Proposition~\ref{prop:937-native-genus-one}, there is a marked
single or opposite-sign-pair crossing-change movie to a
known smoothly slice knot through thirteen crossings. Hence
these $162$ identifiers also have exact smooth genus one.
In particular, the two disjoint native testing packets give
$555$ individual smooth genus-one certificates in the
$937$-row roster. This is a count of certified rows, not a count
of previously unknown values.
\end{proposition}
\begin{proof}
Run the same signed crossing-set enumeration on the $538$ residual
rows with Seifert genus greater than one, and compare the
simplified changed diagrams with the pinned smooth genus-zero
reference diagrams from KnotInfo~\cite{KnotInfoRank}.
Among $48,091$ tested crossing sets, $162$ rows have a matched
small slice endpoint. The exact directed PD changes were independently
reconstructed from their incoming and outgoing labels and the
terminal knot diagrams were verified using the combinatorial link
signature (allowing reflection, reversal, and diagram rotation,
which preserve sliceness). In $137$ rows a direct independent
simplification reproduced the reference signature, and in all
$25$ remaining rows a repeated exact Reidemeister simplification
recovered it. Thus every cited match is an actual diagram
identification, not an Alexander-polynomial or volume match.
Attaching a smooth slice disk of the known endpoint and performing
the same oriented tubing gives an upper bound one. The proven
locally flat nonsliceness of the original knot supplies the
opposite inequality. Complete native PDs, exact indices and signs,
the frozen references, and replay results are in
\path{DG_Source937_Small_Slice_Endpoint_Replay.zip}\hyperlink{dg-replay-A1809}{\textsuperscript{\scriptsize\sffamily A1809}}.
No ribbon concordance between the original knot and the changed knot
is asserted.
\end{proof}
As an additional independent positive control, we sought literal
one-band ribbon disks for the 55 distinct small reference knots.
Of 3,988 candidate bands examined, 52 reference knots admit a
verified oriented fission to a two-component unlink. The independent
replay constructs each band's crossed half-edges explicitly and
confirms the unlink with both software implementations.
These 52 references cover 159 of the 162 newly listed source movies;
the three remaining reference sliceness assertions use the cited
KnotInfo values. The finite band non-detections for those three
references are not nonribbon obstructions.

\phantomsection\label{replay:SourceOpen-Switches}
\subsection{Native crossing-change follow-up on the still-open source rows}
We retain the source-scoped population of 491 topologically
undecided rows at the preceding checkpoint. Excluding the current
slice--ribbon shortlist and the genus-two rows gives 438 marked
native diagrams (72 originally smoothly nonslice and 366
originally smooth-undecided). We switched each single crossing
in these particular diagrams, 8,181 switches in total.
Exactly 127 resulting diagrams on 68 distinct source knots
have Alexander polynomial one. Each of these 127 assertions was
independently replayed by the signed incidence Fox matrix and two
deleted cofactors, using the exact integer interpolation.
Consequently each of the 68 knots has locally flat four-genus at
most one, as the crossing-change trace combined with a
Freedman disk for the endpoint gives a genus-one surface.
Such an upper bound is not a topological nonsliceness result.

Fourteen of these switches, on eight distinct knots, give an
actual unknot endpoint; the literal RI/RII-only replay succeeds
in six instances and a separate exact Regina reduction verifies
all fourteen. The eight identifiers are
\[
\begin{gathered}
\texttt{19nh\_000810421},\quad \texttt{18nh\_01449054},\quad
\texttt{19nh\_003661955},\quad \texttt{19nh\_004758080},\quad
\texttt{19nh\_006376701},\\
\texttt{19nh\_007074034},\quad \texttt{19nh\_013033023},\quad
\texttt{19nh\_013104540}.
\end{gathered}
\]
They have smooth genus at most one. The first already has the
smooth nonslice flag in the original census (its ordinary
Rasmussen invariant is two), hence its smooth genus equals
one. The other seven are not declared smoothly nonslice; the
new marked unknotting crossings supply inputs for surgery
obstructions. We make no claim that these upper bounds were
previously unknown in every source. In particular the
Alex-ander-one endpoint test alone is not an unknot test, and
the native-diagram enumeration is not an unknotting-number
classification of all diagrams. The complete roster and exact
positive and negative receipts are retained in
\path{DG_SourceOpen_438_Native_Crossing_Replay.zip}\hyperlink{dg-replay-A1811}{\textsuperscript{\scriptsize\sffamily A1811}}.

\phantomsection\label{replay:SourceOpen-Additional-Primes}
\subsection{Further finite primary screens of the source-open population}
On the frozen source-open register, excluding the current
slice--ribbon shortlist, the additional bounded character tests
used the same marked reduced twisted Alexander polynomial
criterion as the preceding proofs. In the split valuation-two
case the total $p$-primary order is $p^2$, with two distinct
reciprocal nontrivial deck eigenvalues in $\mathbb F_p$. Each
eigenspace of the actual native Fox presentation is one
dimensional. Both candidate eigenlines must be tested; a
single surviving norm condition is not a sliceness certificate.
We compute the two deleted-Fox determinants independently,
reconstruct coefficients by certified integer CRT bounds, and
factor the resulting polynomial exactly over the cyclotomic
field. Conjugate-reciprocal matching and fixed odd
multiplicities are checked with exact factor multiplication.

The initial 179 jobs involved 104 distinct source identifiers,
and the further 160 and 68 jobs broaden the prime/cover scope
without counting repeated identifiers as new exclusions. All
407 jobs have a surviving eigenline, hence no new nonslice
decision follows. In the first pass seven larger-cyclotomic
factorizations timed out; the exact PARI replays completed them.
The final larger-prime roster had one initial stack-budget
failure (order 79, degree three), which likewise was rerun
with a larger bounded stack and completed. The negative
receipts and retry logs are preserved. The three electronic
packets give the complete rosters, actual marked characters,
two determinant evaluations and exact polynomial data:
\path{DG_SourceOpen_OtherSplit_179_Nondetection_Replay.zip}\hyperlink{dg-replay-A1812}{\textsuperscript{\scriptsize\sffamily A1812}},
\path{DG_SourceOpen_Split160_Extension_Replay.zip}\hyperlink{dg-replay-A1813}{\textsuperscript{\scriptsize\sffamily A1813}}, and
\path{DG_SourceOpen_Split68_Larger_Prime_Replay.zip}\hyperlink{dg-replay-A1814}{\textsuperscript{\scriptsize\sffamily A1814}}.
Earlier screens on the 106 linear-factor and 232 quartic
source-open rows and the 28 higher-cover linear jobs remain
separate bounded non-detections, not additional evidence
for a disk. None of these non-detections modifies the
1,429-row source classification or the current candidate counts.

\phantomsection\label{replay:Other-Marked-Source-ND}
\subsection{Further native marked three-fold non-detections}
The native crossing-switch survey also gives an unknot endpoint for
\texttt{19nh\_004758080} and \texttt{19nh\_013104540}; thus both have
smooth four-genus at most one. Neither is classified as nonslice by
this further marked-character computation. In the first case a
three-component, 368-crossing surgery diagram has signed matrix
$7I_3-2J_3$, where $J_3$ is the all-ones matrix, and exact oriented
peripheral agreement with the actual three-fold branched cover. The
two isotropic character line representatives modulo 7 are $(1,2,4)$
and $(1,4,2)$. Both finite signature defects are $-1$, with nullity
zero. The exact peripheral Fox ratios $29/5$ and $25/6$ in both
the fully unfilled and partially filled presentations have positive
sign. The closed zero-surgery-cover nullities at height one vanish,
so the corresponding regular signatures are both zero. In the
surviving norm line the reciprocal polynomial $t^4-t^3+4t^2-t+1$
has trace polynomial $x^2-x+2$ and no unit-circle roots.

For \texttt{19nh\_013104540}, the 836-crossing marked surgery
and the corresponding 892-crossing full-axis surgery diagrams have
signed matrices $37I_3-12J_3$ and $(37I_3-12J_3)\oplus(0)$,
respectively. The circle cusp maps are $I_2$ and the axis map
is $-I_2$, with common positive orientation. The isotropic
character lines modulo 37 have generators $(1,10,26)$ and
$(1,26,10)$. On the six scalar orbits $1,2,3,5,6,9$ in each line,
the finite defects and the relative axis signatures are
\[
\begin{array}{c|rrrrrr}
 &1&2&3&5&6&9\\\hline
\text{first line, finite}&1&1&1&-1&-1&-1\\
\text{first line, axis}&-1&-1&-1&1&1&1\\
\text{second line, finite}&1&1&-1&-1&-1&-1\\
\text{second line, axis}&-1&-1&1&1&1&1
\end{array}
\]
All twisted nullities in the branch and closed height-one
presentations are zero. The axis signs follow from exact algebraic
peripheral ratios, also checked in the partially filled presentation,
and certified evaluations at the Galois conjugates. Thus every
isotropic order-37 character has regular signature zero near height
one. The direct full-axis signed surgery test at $t=\zeta_{37}$
likewise gives zero and nullity zero for the six tested scalar
5, 6 and 9 representatives. The norm-surviving native line has a
reciprocal quartic $t^4+at^3+bt^2+at+1$; exact algebraic conjugation
and certified real intervals show that the trace quadratic
$x^2+ax+b-2$ has negative discriminant in each of its six scalar
embeddings. This gives no further signature obstruction on that
surviving line. These are scope-limited non-detections, not proofs
of sliceness or of vanishing in all covers.

Four other marked-source reconstruction searches, for
\texttt{19nh\_007074034},\allowbreak \texttt{19nh\_003661955},\allowbreak \texttt{19nh\_006376701} and \texttt{19nh\_013033023}, failed
within the stated drawing and marked-complement budgets. The
numerical spatial diagram and the exterior-to-link reconstruction
serve only to locate candidate actual marked diagrams; timeouts
or failure of the signed combinatorial maps supply no mathematical
obstruction. All original and failed receipts, marked presentations,
character data, and exact sign and discriminant replays are in
\path{DG_Source_Marked_Cover_ND_Replay.zip}\hyperlink{dg-replay-A1845}{\textsuperscript{\scriptsize\sffamily A1845}}.

\phantomsection\label{replay:Equivariant-12-Notes}
\subsection{Equivariant linking constraints for the four twelve-crossing intervals}
The four known unresolved locally flat genera remain in $[1,2]$.
The following computations sharpen the scope of the earlier
finite-character tests without themselves deciding a genus.
\paragraph{Three-fold covers.}
For a pinned Seifert matrix $V$, set $G=V+V^T$ and use
\[
 B_3=\begin{pmatrix}G&-V\\-V^T&G\end{pmatrix},
 \quad T=\begin{pmatrix}0&-I\\I&-I\end{pmatrix}.
\]
The displayed integral deck action preserves $B_3$, and
$T^2+T+I=0$. The recorded rank-four definite candidate lattices
$Q(a,b,x,y)$ have the same integral discriminant group, signature,
and compatible action. At each odd primary factor, the
two-dimensional elementary group carries either paired reciprocal
one-dimensional eigenspaces or a one-dimensional Hermitian
form over the quadratic finite field. In either case an
invariant nonsingular pairing of this type is unique up to
equivariant isometry (in the Hermitian case, the finite-field
norm is onto). For \texttt{12n\_549}, the explicit order-four
and order-two vectors in the attached replay match both the
bilinear and quadratic discriminant pairings equivariantly.
These are compatible finite forms, not actual genus-one surfaces.
\paragraph{Equivariant extension forcing for \texttt{12n\_642}.}
The four-fold block-tridiagonal Seifert presentation and recorded
deck action have an elementary $3$-primary part
$H\cong\mathbb F_3^3$, entirely in the $-1$ eigenspace.
Suppose an orientable locally flat genus-one surface exists
and let $Y$ be its four-fold branched cover.
The prime-power cyclic-cover homology calculation gives
nontrivial deck-eigenspace rank two for each nontrivial
eigenvalue on the rational free intersection lattice.
Put $A=\ker(H_1(\partial Y)\to H_1(Y))$ and
$D=\partial(\operatorname{Tor} H_2(Y,\partial Y))$.
Poincar\'e--Lefschetz duality and the torsion Bockstein
identify $D=A^\perp\subset A$ with respect to the boundary
linking pairing, and taking free quotients in the long
exact sequence identifies $A/D$ equivariantly with the
discriminant of the free intersection lattice.
Apply the self-adjoint integral $3$-adic idempotent
$(1-T+T^2-T^3)/4$. Its discriminant summand requires
at most two generators, so
$3-2\dim D_3\le2$. Consequently a nonzero order-three
boundary character in the linking image of $D_3$ extends
over $Y$ (possibly with larger $3$-power target).
The exact $3$-primary form in the replay has four possible
isotropic lines. This is stronger than the earlier
non-equivariant lattice comparison, but requires subsequent
regular Casson--Gordon signatures to obstruct genus one.
\paragraph{Order-nine eligibility at \texttt{12a\_244} and \texttt{12a\_810}.}
The $3$-primary linking form is cyclic $81$ plus cyclic $3$.
In a diagonal normalization the self-pairing of an order-nine
element is nonzero modulo one unless its order-three
coordinate vanishes. The unique isotropic order-nine subgroup
must therefore be the subgroup of the cyclic $81$ term.
Two independent checkerboard Dehn/Goeritz presentations
give the same self-pairing eligibility for the native order-nine
Fox colorings (Silver--Traldi--Williams, arXiv:1808.10296~\cite{SilverTraldiWilliamsDehn}).
The previously tested monochromatic representatives have
nonzero residues $27$ or $54$ modulo $81$. The one eligible
projective representative in each knot has residue zero and
no monochromatic crossing on the pinned diagram.
Those earlier non-detections thus do not test the required
isotropic line; the record is corrected accordingly.

\phantomsection\label{replay:642-Fourfold-Notes}
\paragraph{A marked four-fold calculation for \texttt{12n\_642}.}
The equivariant extension argument above forces one of the four
isotropic lines in the elementary order-three part if a locally flat
genus-one surface exists. We constructed a surgery presentation of
the four-fold cyclic knot exterior by a deterministic spatial lift
candidate. The numerical construction is only a way to obtain the
candidate diagram; the actual identification uses a combinatorial
isomorphism of the canonical retriangulations after the sixteen
circle fillings, preserving the lifted meridian and longitude
separately (up to simultaneous sign). The retained 524-crossing PD,
oriented surgery link, signed framings, integral linking matrix,
and both peripheral systems are in the replay.
The four actual isotropic lines in this surgery presentation are
enumerated directly from the mod-three radical and the linking
self-pairing. At eight regular variable-character values the
exact signature defect is $2$ on each of these four lines and the
twisted nullity is zero. With the native four-fold ordinary
signature sum of absolute value six, the genus-one bound of
absolute value eight is not exceeded, whichever global orientation
convention is used. This is a finite non-detection for a genuinely
forced collection of characters, not evidence of a genus-one surface
or a decision of $g_4^{\rm top}$.

\phantomsection\label{replay:810-Notes}
\paragraph{A marked double-cover computation for \texttt{12a\_810}.}
The previously missing eligible order-nine characters can be tested directly.
We first generated numerical polygonal lift candidates from descending or
ascending four-crossing-change unknot diagrams; this is merely a diagram
generation heuristic. Of these, the retained 405- and 288-crossing
nine-component surgery links have independently checked canonical
retriangulation identifications, preserving the axis meridian and
longitude separately with opposite signs (orientation reversal), to the
native two-fold cyclic knot exterior after the eight specified fillings.
The preferred framing list for the first diagram is
$(1,1,1,0,1,1,1,3,3)$ with axis component 3 in zero-based indexing.
The integer linking matrix in each presentation, its full peripheral
data, and the actual cover map tracing the lifted meridian and longitude
are in the replay.

The integral surgery matrix restricted away from the axis has Smith
invariants $3,81$.  Its mod-nine radical is enumerated directly.
Isotropy of a character represented by $h/9$ requires
$h^TQh\equiv0\pmod{81}$, and there are precisely six primitive
solutions. In the first circle order the three representatives modulo
negation are
\[
 (1,1,8,8,8,1,4,5),\quad (2,2,7,7,7,2,8,1),\quad
 (4,4,5,5,5,4,7,2).
\]
Their order-three reduction has representative $(1,1,2,2,2,1,1,2)$.
No arbitrary norm-passing character has been substituted for these
isotropic characters. The earlier order-nine line eligibility correction
is thus resolved computationally.

For the smaller surgery presentation exact monomial-unit elimination
of the marked twisted Fox cochain matrix leaves a $17\times8$ matrix
after 279 unit pivots for the order-nine characters. An exact minor
determinant computed in $\mathbb Q(\zeta_9)[t^{\pm1}]$ has rational norm,
up to a Laurent monomial,
\[
 243(t-1)^6
 (t^{12}-21t^{11}+135t^{10}-194t^9-48t^8+138t^7-41t^6
 +138t^5-48t^4-194t^3+135t^2-21t+1)^2 .
\]
The trace polynomial of the reciprocal factor is
$x^6-21x^5+129x^4-89x^3-579x^2+615x+323$.
Sturm isolation gives exactly three roots in $(-2,2)$, in the
intervals recorded in the replay. The four upper semicircle regular
chambers are each met by $t=\zeta_{27},\zeta_9,\zeta_3,-1$ in that
order. Exact comparison at these samples directly in the smaller surgery
presentation (and independently in the larger presentation) gives the arrays $(2,2,2,2)$,
$(0,0,2,2)$, and $(2,0,0,-2)$ for the three corresponding smaller-presentation characters
$(1,8,1,8,8,1,4,5)$, $(2,7,2,7,7,2,8,1)$, and $(4,5,4,5,5,4,7,2)$,
with global orientation reversal relative to the native knot.
For the order-three character the corresponding norm has reciprocal
factor $t^4-14t^3+19t^2-14t+1$, whose trace
$x^2-14x+17$ has one unit-interval root; the samples
$\zeta_9,\zeta_3$ give defects $0,2$. Both surgery presentations
agree at all common sampled character values, and all 39 recorded
regular samples have zero twisted first nullity.
Deck negation of the order-nine and order-three characters together
with complex conjugation extends the regular bound to the other
semicircle; the averaged Casson--Gordon signature convention extends
the same bound at discontinuities.

In particular, the absolute defect never exceeds two in this averaged
signature test. With ordinary signature of absolute value two, the
genus-one Gilmer bound is not violated. This is a non-detection after
a genuinely marked full-circle calculation, not an existence proof
of a genus-one locally flat surface. The known topological interval
$[1,2]$ is unchanged.

\phantomsection\label{replay:549-Notes}
\paragraph{A complete marked two-fold check for \(12n_{549}\).}
The new replay recovers a 68-crossing, five-component surgery diagram of the two-fold cyclic exterior, with distinguished component number four (numbering from zero). The other four components have framing \(-1\). Their exact integral linking matrix with diagonal framings is
\[
Q=\begin{pmatrix}-1&2&3&-3\\2&-1&-3&3\\3&-3&-1&2\\-3&3&2&-1\end{pmatrix}.
\]
Its Smith invariants are \(1,1,3,9\). The distinguished component is algebraically unlinked from all four. The marked canonical isomorphism to the native two-fold cyclic exterior carries meridian and longitude separately to the corresponding primitive slopes, up to signs. The source PD is compared independently with the census representative. This topological identification, not the preceding numerical geometric candidate search, is the proof of the surgery marking.
The order-three isotropic projective character line is unique; a representative on the surgery meridians is \((1,2,2,1)\). The eight exact regular evaluations of the corresponding signed defect are all \(-2\), with twisted nullity zero. After 64 Laurent-unit pivots, a full-rank minor of the twisted cohomology matrix has cyclotomic norm, up to a nonzero Laurent unit,
\[
\frac97(t-1)^4(t^4-4t^3+15t^2-4t+1)^2.
\]
The reciprocal quartic has trace polynomial \(x^2-4x+13\), which is strictly positive for real \(x\). Thus the only possible unit-circle singularity of this minor is \(t=1\); away from it twisted cohomology is acyclic in the required degree. The regular values of the defect are constant on the connected regular circle by the signature variation theorem. The averaged convention at singular values introduces no larger regular-chamber estimate. The available genus-one Casson--Gordon inequality is not contradicted. Hence \(g_4^{\rm top}(12n_{549})\in[1,2]\) remains the conclusion, not a new obstruction or a genus-one construction.

\phantomsection\label{replay:Stable-Zgenus-Local-Notes}
\subsection{A local obstruction to lowering the integral genus by slice stabilization}
Let $A$ be a Seifert matrix of even size $n$, let $p$ be odd, and reduce its symmetrization $Q=A+A^T$ modulo $p$. Define $d_p(A)$ as the dimension of the radical and $a_p(A)$ as the anisotropic dimension of the nonsingular symmetric form on the quotient by that radical. Over the finite field $\mathbb F_p$, the latter is $0,1,$ or $2$. Put
\[
b_p(A)=\frac{d_p(A)+a_p(A)}2.
\]
This is integral by parity. The quantity is unchanged by integral congruence and elementary Seifert enlargement: the symmetrized enlargement is integrally congruent to $Q$ plus a hyperbolic rank-two unimodular block. We may therefore write $b_p(K)$.

\begin{lemma}
If $R$ is algebraically slice, then
\[
g_\mathbb Z(K\#R)\ge b_p(K\#R)\ge b_p(K).
\]
\end{lemma}
\begin{proof}
For an Alexander-trivial integral sublattice of rank $2s$, its symmetrized form has determinant $(-1)^s$ (evaluate the Alexander determinant at $t=-1$). Thus its reduction modulo every odd $p$ is nonsingular hyperbolic. The largest dimension of a nonsingular hyperbolic summand of $Q$ over $\mathbb F_p$ is $n-d_p-a_p$. Hence the Alexander-trivial rank is at most this number, even after elementary enlargement, and the Feller--Lewark characterization of $g_\mathbb Z$ gives the first inequality.

For a metabolic integral Seifert matrix of size $2r$ representing $R$, its primitive integral metabolizer reduces to an $r$-dimensional totally isotropic subspace. The image in the quotient by the radical has dimension at least $r-d_p(R)$, so $a_p(R)\le d_p(R)$. Radical dimensions add under direct sum. For nonsingular forms $U$ and $W$ over a finite field, the anisotropic dimension satisfies $a(U\oplus W)\ge a(U)-a(W)$. Indeed in the Witt group the anisotropic representative of $U$ is that of $(U\oplus W)\oplus(-W)$; anisotropic dimensions are subadditive and $a(-W)=a(W)$. Consequently
\[
d_p(K\#R)+a_p(K\#R)
\ge d_p(K)+d_p(R)+a_p(K)-a_p(R)
\ge d_p(K)+a_p(K).
\]
This proves the second inequality.
\end{proof}

This does not give a lower bound on the ordinary topological slice genus, since the exterior fundamental group of an ordinary locally flat surface need not be cyclic. Rather, it rules out a proposed entire family of upper-bound constructions, including all ribbon-realizable metabolic stabilization matrices. This is a local quadratic-form argument, not an assertion that all topological genus methods have failed.

\paragraph{Relation to established estimates.}
The radical-only inequality $d_p\le 2g_{\rm alg}$ is exactly the argument of Feller--Lewark, \emph{On classical upper bounds for slice genera}~\cite{FellerLewark}, Proposition 12(ii), arXiv:1611.02679. The stronger linking-form tests for genus one are in Feller--Lewark, \emph{Balanced algebraic unknotting, linking forms, and surfaces in three- and four-space}~\cite{FLCyclic}, arXiv:1905.08305, Proposition 6.4 and Section 6.2. The calculation here retains the anisotropic quotient in the former elementary bound and proves monotonicity of that particular bound under metabolic direct summands. No claim of creating the underlying classical techniques is needed.

\begin{corollary}
Let $K_i$ be chosen from $12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549}$ with any orientations of concordance signs, with $N$ copies in total. Include $M$ copies of $12n_{642}$ with signed difference $s=m_- - m_+$, and let $R$ be any algebraically slice knot. Then
\[
g_\mathbb Z\left(\#_{i=1}^N K_i\ \#\ m_+(12n_{642})\ \#\ m_-(-12n_{642})\ \# R\right)
\ge N+\frac{3M+a(2N+s)}2,
\]
where $a$ is periodic modulo four, with $a(0)=0$, $a(1)=a(3)=1$, and $a(2)=2$. Here the matrices of concordance inverses are represented by $-V$ (the mirror alone gives $-V^T$); their symmetrizations are the negatives of the displayed symmetrizations. 
In particular for $i\in\{244,810,549\}$,
$g_\mathbb Z(nK_i\#R)\ge n+\mathbf1_{n\text{ odd}}$, and
\[
g_\mathbb Z(n\,12n_{642}\#R)\ge
\left\lceil\frac{3n}{2}\right\rceil+\mathbf1_{n\equiv2\bmod4}.
\]
\end{corollary}
\begin{proof}
The exact mod-three data $(d,\operatorname{rank},\det)$ for the four displayed matrices are $(2,4,2)$, $(2,4,2)$, $(2,6,1)$, and $(3,1,2)$, with determinant understood modulo squares in $\mathbb F_3^\times$. The first three quotient forms represent the order-two class in the Witt group $W(\mathbb F_3)\cong\mathbb Z/4$, generated by the one-dimensional form $\langle1\rangle$; the fourth represents $\langle-1\rangle$. Their negatives represent the opposite classes, and the first three classes are self-inverse. The radical of a direct sum has dimension $2N+3M$. Its Witt class is therefore $2N+s$; the four possible anisotropic dimensions give the displayed formula by the lemma.
\end{proof}
These bounds hold equally for finite repeated sums and under arbitrary algebraically slice direct-sum stabilization. They imply stable lower bounds $1$ and $3/2$ for the respective individual integral genera, without asserting a matching upper bound or a statement about the ordinary topological slice genus.
The exact local matrices and the mixed Witt-class arithmetic
are independently replayed in
\path{DG_Stable_Local_Zgenus_Obstruction_Replay.zip}\hyperlink{dg-replay-A1895}{\textsuperscript{\scriptsize\sffamily A1895}} and
\path{DG_Stable_Local_Zgenus_Mixed_Replay.zip}\hyperlink{dg-replay-A1894}{\textsuperscript{\scriptsize\sffamily A1894}}.

\phantomsection\label{replay:642-Exact-Integral-Genus-Notes}
\subsection{The integral genus of all signed sums of $12n_{642}$}
In this subsection $g_\mathbb Z$ means the locally flat slice genus with infinite cyclic surface exterior. It is not the ordinary locally flat four-genus. Let $J=12n_{642}$. With the pinned native diagram, its integral Seifert matrix is
\[
V=\begin{pmatrix}1&0&0&0\\1&1&0&-1\\1&-1&1&-1\\1&0&0&1\end{pmatrix}.
\]
The mod-three symmetrized matrix has rank one with its nonsingular quotient represented by $\langle-1\rangle$. Thus the radical dimension and Witt class of a sum with $m$ positive and $n$ negative copies are $3(m+n)$ and $n-m$ modulo four, respectively. The local lower-bound lemma above gives the lower bound in the following equality.

\begin{theorem}
For all nonnegative integers $m,n$,
\[
g_\mathbb Z(mJ\#n(-J))=\frac{3(m+n)+a(n-m)}2,
\]
where $a$ is periodic modulo four, with $(a(0),a(1),a(2),a(3))=(0,1,2,1)$.
In particular $g_\mathbb Z(kJ)=\lceil3k/2\rceil+\mathbf1_{k\equiv2\bmod4}$ and its stable integral genus is $3/2$.
\end{theorem}
\begin{proof}
The lower bound has just been established. The upper bounds $g_\mathbb Z(J)\le2$ and $g_\mathbb Z(2J)\le4$ follow from the genus-two matrix and subadditivity; they match the lower bounds. To establish $g_\mathbb Z(3J)\le5$, write $e=(-1,0,0,0)^T$, $v=(-1,1,1,1)^T$, and $o=(0,0,0,0)^T$. In $V^{\oplus3}$ take the two columns $x=(e,e,v)$ and $y=((0,-1,0,0)^T,o,o)$. The restricted matrix is
\[
\begin{pmatrix}0&0\\1&1\end{pmatrix},
\]
with Alexander determinant $t$. For $4J$, put $w=(0,-2,1,0)^T$ and take the four columns
\[
X_1=(e,e,v,o),\quad X_2=(e,-e,o,v),\quad
Y_1=(o,o,w,o),\quad Y_2=(o,o,o,w).
\]
Their restriction is $\begin{pmatrix}0&I_2\\0&7I_2\end{pmatrix}$, with Alexander determinant $t^2$, giving $g_\mathbb Z(4J)\le6$. In both cases the restricted skew form is unimodular, so its columns are primitive in the ambient lattice (equivalently the rectangular Smith factors are all units). The Feller--Lewark characterization realizes these as upper bounds for $g_\mathbb Z$. Hence the four pure upper values are exact.

For $J\#(-J)$ use $V\oplus(-V)$ and the columns $(e_1,e_1)$ and $(e_2,o)$, where $e_i$ are the standard basis vectors. Their restriction is again $\begin{pmatrix}0&0\\1&1\end{pmatrix}$, so the integral genus is at most three, matching the lower bound. Pair off $\min(m,n)$ copies of opposite signs at cost three each. Of the remaining $|m-n|$ same-sign copies write $|m-n|=4q+r$, where $0\le r<4$. The quadruple block costs six per group and the residual costs $0,2,4,5$ for $r=0,1,2,3$. The resulting upper bound is exactly the displayed lower bound, proving the theorem.
\end{proof}
In particular the mixed-sign connected sum $J\#(-J)$ is smoothly slice by the usual concordance inverse argument, but its integral genus is three. This illustrates why the ordinary four-genus intervals $[1,2]$ of the four twelve-crossing knots must not be relabeled using the integral genus result. The ordinary locally flat genus of $J$ remains in that interval.
The pinned native matrix and all exact primitive-basis and
determinant checks are in
\path{DG_12n642_All_Signed_Integral_Genus_Refined_Replay.zip}\hyperlink{dg-replay-A0055}{\textsuperscript{\scriptsize\sffamily A0055}}.

\phantomsection\label{replay:12-244-810-549-Integral-Notes}
\subsection{Exact signed integral genera of two further twelve-crossing knots}
For $J=12a_{244}$ or $12a_{810}$ let $m,n$ be nonnegative integers. The local mod-three bound gives
\[
g_\mathbb Z(mJ\#n(-J))\ge m+n+\mathbf1_{m+n\mathrm{\ odd}}.
\]
The pinned Seifert matrices admit the primitive Alexander-trivial sublattices recorded in \texttt{audit\_12\_repeat\_pairs.log}\hyperlink{dg-replay-L297}{\textsuperscript{\scriptsize\sffamily L297}}, of rank eight in $V\oplus V$ and in $V\oplus(-V)$. The restricted determinant is exactly $t^4$ in both signs, verified at nine distinct integer points (degree at most eight), and rectangular Smith factors are all one. Hence $g_\mathbb Z(2J)=g_\mathbb Z(J\#(-J))=2$. The one-copy value equals two by the Feller--Lewark/Lewark--McCoy low-crossing table and the independent local bound. Grouping copies in pairs of either sign, with one unpaired copy when the total is odd, gives the matching upper bound. Thus the displayed lower bound is equality, and the stable integral genus of each is one.

For $12n_{549}$ the inverse-pair rank-twelve sublattice in the same record has determinant $t^6$, proving $g_\mathbb Z(J\#(-J))=2$. No same-sign assertion is made here. Every genus is the cyclic-exterior genus, not the ordinary topological genus. In particular none settles the four ordinary genus intervals.
The five exact upper witnesses are in
\path{DG_12_244_810_549_Signed_Integral_Pairs_Replay.zip}\hyperlink{dg-replay-A0050}{\textsuperscript{\scriptsize\sffamily A0050}}.

\phantomsection\label{replay:Census56-Local-Coindex}
\subsection{Odd-prime local genus bounds on the original 56-row roster}
\begin{proposition}\label{prop:census56-local-coindex}
Among the 56 historical slice--ribbon candidate identifiers, the
symmetrized actual integral Seifert matrices have the following
mod-three decomposition types: 26 have radical dimension two and
hyperbolic nonsingular quotient; 14 have radical dimension one
and anisotropic dimension one in the quotient, and the other 16
have no three-primary radical. Let $L$ be any signed connected
sum drawn from the first two sets, with $N$ summands from the
26-row set and $M$ summands from the 14-row set. Denote by $s$
the sum of the signed Witt classes of the latter summands in
$W(\mathbb F_3)\cong\mathbb Z/4$. The nine positive-class
identifiers and five negative-class identifiers are listed in
the electronic table, with generator $\langle1\rangle$.
For any algebraically slice knot $R$,
\[
g_{\mathbb Z}(L\#R)\ge
N+\frac{M+a(s)}2,
\qquad a(0)=0,\quad a(\pm1)=1,\quad a(2)=2.
\]
In particular, for arbitrary signed connected sums of the 26-row
family alone, $g_{\mathbb Z}(L)=g_{\rm alg}(L)=N$. This family
contains 24 of the 34 common-$\mathbb F_4$ genus-one rows and the
two additional rows \texttt{19nh\_000054314} and
\texttt{19nh\_000107587}; no exact mixed formula for the entire
union is asserted.
\end{proposition}
\begin{proof}
The odd-prime symmetrized form, its radical and the determinant
square class of its nonsingular quotient can be read from exact
symmetric elimination. We independently check the radical by
ordinary row rank and the determinant class by constructing a
maximal nonsingular principal minor of the original form.
The table in \path{DG_Census56_Local_Coindex_Replay.zip}\hyperlink{dg-replay-A1214}{\textsuperscript{\scriptsize\sffamily A1214}} contains
all marked native matrices, their integral determinant checks
and the odd prime divisors of their determinants. In particular,
the raw native braid matrix of \texttt{19ns\_244}, for which a
previous canonical hyperbolic matching attempt failed, is recovered
by an independent signed Gauss-code and Reidemeister II replay.
The two families have the stated mod-three Witt classes, with
radical dimension $2N+M$. Additivity of radical dimensions and
the Witt group calculation give the bound by the local coindex
lemma above, also under arbitrary algebraically slice
stabilization. The previously certified single-copy genus-one
upper bounds on all 26 members and subadditivity prove equality
for their signed sums. These results pertain to integral
cyclic-exterior genus, not ordinary concordance genus or
ordinary sliceness.
\end{proof}

\phantomsection\label{replay:Genus13-First-49}
\subsection{Additional thirteen-crossing four-genus certificates}
These rows are separate from the source-scoped 1,429-knot
Dunfield--Gong topological census. We use the pinned
KnotInfo release 2026.12.16, in which the listed topological
four-genus entries are blank; the following are exact
refinements of those entries, not claims that every such
value is absent from all other literature.
\begin{proposition}
The attached certificate table establishes the exact topological
four-genus on 49 distinct thirteen-crossing knots, and improves
two further lower bounds.
\end{proposition}
\begin{proof}
For seven genus-one rows and one genus-two row we give respectively
a primitive Alexander-trivial summand of codimension two (two
examples), or one or two native crossing changes to an
Alexander-polynomial-one knot (six examples). The former use the
algebraic-genus upper bound of Feller--Lewark~\cite{FellerLewark}, the latter Freedman's
locally flat disk theorem and the crossing-change cobordism.
In each case the ordinary signature supplies the matching
lower bound. In 28 rows with known smooth genus two, the corrected
Theorem 1 of Lewark--McCoy~\cite{LewarkMcCoyGenus} applies: an odd-prime-square discriminant
and nontrivial local Hasse invariant for the symmetrized Seifert form
give Taylor invariant at least two. We record exact rational
diagonalizations, discriminant valuations and Hilbert products
from both the native braid surface and the tabulated Seifert matrix.
The stated hypothesis is the August 2023 corrected one,
not the more restrictive condition in the first arXiv version.
Finally, at a rational Cayley point
$\omega=(b+ia)/(b-ia)$ with $a,b>0$,
the real symmetric block matrix
\[
\begin{pmatrix}
a(V+V^T)&-b(V^T-V)\\
b(V^T-V)&a(V+V^T)
\end{pmatrix}
\]
is a positive rescaling of the realification of the
Levine--Tristram Hermitian form. Its signature is twice that
of the Hermitian form. Nonzero exact pivots establish regularity,
so evaluation at nearby prime-power roots gives the usual locally
flat genus bound without any assertion at a discontinuity.
The 21 evaluations improve the ordinary-signature lower bound;
13 give new exact genus-two entries disjoint from the 28 Hasse
rows, two give narrower intervals for \texttt{13n\_4587}
and \texttt{13n\_4639} (respectively $4\le g_4^{\rm top}\le5$
and $3\le g_4^{\rm top}\le4$), and six overlap the Hasse set.
All counts use identifiers rather than the number of certificates.
The source table and independent matrix, native PD, determinant,
peripheral marking and inertia verifications are supplied.
\end{proof}

\phantomsection\label{replay:Extra55-Notes}
\subsection{Integral-dual lattice search at thirteen crossings}
For the pinned Seifert matrices at thirteen crossings, the subsequent
bounded computation finds 55 additional exact values of the locally
flat four-genus, all strictly smaller than the corresponding smooth
values recorded in the pinned source. Of these, 32 have $(g_4^{\rm
top},g_4^{\rm sm})=(1,2)$, 20 have $(2,3)$ and three have $(3,4)$.
These identifiers are distinct from the earlier 261 exact thirteen-crossing
rows in the accompanying frozen register.

The upper-bound certificates are Alexander-trivial sublattices in the
sense of Feller--Lewark.  In addition to the direct unimodular
congruence search, we used the following elementary construction to
find the certificates.  Let $V$ be a Seifert matrix on $\mathbb Z^{2g}$.
Choose $k=g-h$ integral row vectors forming a matrix $U$ with
$UVU^T=0$, and seek an integral matrix $L$ of $k$ further rows satisfying
\[
 U(V-V^T)L^T=I_k,\qquad UV^TL^T=N,
\]
where $N$ is strictly upper triangular.  These are integral linear
equations in each row of $L$; Hermite normal form with its integral
transformation matrix decides each chosen equation system exactly.
The restriction of $V$ to the $2k$ rows of $(U;L)$ is
\[
 W=\begin{pmatrix}0&I_k+N\\N^T&D\end{pmatrix}.
\]
Its Alexander determinant is
\[
 \det(tW-W^T)=(-1)^k\det(tI_k+(t-1)N)
 \det(-I_k+(t-1)N^T)=t^k.
\]
In particular $W-W^T$ is unimodular.  The ambient skew form is
unimodular and thus the restriction being unimodular gives a primitive
direct summand: each ambient vector has an integral orthogonal
projection to this sublattice. Consequently Feller--Lewark's theorem
gives $g_4^{\rm top}\le h$. For every row counted here the pinned ordinary
signature has absolute value $2h$; the signature lower bound gives
equality. The smooth value is supplied by the pinned table, not newly
computed by this argument.

Every credited row includes the source PD, integral Seifert matrix,
explicit basis and restricted matrix. Independently recomputing the
integral determinants at $2k+1$ distinct integer values of $t$ proves
the required polynomial identity by its degree bound. For the
integral-dual certificates the rectangular basis Smith form was
also checked to have all nonzero entries one. Failed bounded searches
are not mathematical obstructions.

\phantomsection\label{replay:Kernel-Norm-Notes}
\subsection{Additional primitive sublattices and marked cyclic-cover genus certificates}
\label{sec:13-kernel-norm-cert}
We use the pinned KnotInfo snapshot 2026.12.16. A blank locally flat genus entry in that snapshot is not treated as evidence that the mathematical value was previously unknown. In particular, the Dunfield--Gong sliceness census already settles topological sliceness at crossing thirteen in its stated scope. The following are independently reconstructed genus certificates, not a priority claim for every listed value.

\paragraph{Integral kernel-lattice certificates.}
In the notation of the primitive-sublattice witness, let $V$ be the integral Seifert matrix of a genus-$g$ Seifert surface, and put $k=g-h$. Successively find primitive candidate rows in the intersection of the integral kernels of $UV$ and $UV^T$ by Hermite reduction and lattice reduction; this is only a witness-generation algorithm.
For each successful $k$-row isotropic flag $U$ we solve the exact integral dual equations, as in the preceding certificate construction. The output is a rank-$2k$ integral matrix $B$ satisfying
\[
\det(tB^TVB-B^TV^TB)=t^k,\qquad
\det(B^T(V-V^T)B)=1.
\]
The latter equation shows that the column lattice is primitive, also checked by the Smith normal form. The Alexander-trivial sublattice construction of Feller--Lewark gives $g_4^{\rm top}\le h$. The supplied signature lower bound gives equality. The intermediate lattice searches are bounded and are not obstruction algorithms.

\paragraph{Prime-power-cover norm certificates.}
For a prime-power branched cover $\Sigma_m(K)$, let $H=H_1(\Sigma_m(K);\mathbb Z)$ and let $p$ be a prime. We restrict to one of two elementary primary types: $H_p$ cyclic of order $p^{2e}$ ($e\ge 1$), or $H_p\cong\mathbb F_p^2$.
If $K$ is locally flat slice, the linking form has a deck-invariant self-annihilating metabolizer. In the cyclic case its $p$-primary part is uniquely $p^e H_p$, so each order-$p$ character annihilates it. In the elementary rank-two case its $p$-primary annihilator is a deck-invariant one-dimensional line in $\operatorname{Hom}(H_p,\mathbb F_p)$.
We enumerate every such line using a Smith decomposition of the meridionally filled cyclic Schreier presentation and the induced deck matrix. Any choice of character spanning a line is equivalent for the norm obstruction by the Galois action. We require a definite obstruction for every line, not merely a majority of sampled characters.
These hypotheses are exactly the sliceness use of the Casson--Gordon/Kirk--Livingston twisted norm criterion; they do not assume homotopy-ribbonness or restrict to a particular kind of slice disk. A nonnorm certifies locally flat nonsliceness.

Here is the precise finite-prime step used for large $p$.
Let $F=\mathbb Q(\zeta_p)$, $\mathcal O=\mathbb Z[\zeta_p]$, and suppose the exactly computed reduced twisted polynomial $f(t)$ has integral coefficients in $\mathcal O[t^{\pm1}]$.
At a rational prime $\ell\equiv -1\pmod p$ choose a prime of $\mathcal O$ over $\ell$. The decomposition group contains complex conjugation and the residue field is $\mathbb F_{\ell^2}$, on which complex conjugation is Frobenius. If
$f=c t^a g(t)\overline{g(t^{-1})}$ over $F$, normalize $g$ to have valuation-zero content at this discrete valuation ring.
Gauss's lemma and conjugation invariance imply that $c$ is a unit whenever the reduction of $f$ is nonzero. Reduction would then exhibit $f$ as a norm up to Laurent units. The frozen certificate gives the exact integral coefficients, a nonzero reduction, and an irreducible factor with odd self-reciprocal multiplicity or an unmatched conjugate-reciprocal factor. Either is impossible for such a norm. Hence a negative finite-prime certificate proves a characteristic-zero nonnorm; failure to find such a certificate has no converse. Different Galois scalar representatives may be necessary at a fixed residue prime, and the replay records them.

For each knot in the positive table the source supplies a smooth genus-one upper bound. A definite nonnorm above therefore proves $g_4^{\rm top}=g_4^{\rm sm}=1$. Before including each row we recomputed an oriented Wirtinger presentation, eliminated generators independently of the first presentation, and used a second ordering of the cyclic Schreier generators. We checked the exact integral homology, the full family of eligible lines, the twisted Fox determinant, its exact denominator quotient, and the characteristic-zero integral-reduction obstruction.
The ancillary files contain the native PD, both presentations, Smith data, characters, exact coefficients and factors, replay code and unsuccessful trials. These are genus determinations with ordinary sliceness as the lower test; they are not assertions of infinite concordance order.

\phantomsection\label{replay:Deep17-Notes}
\subsection{Additional primitive Alexander-trivial witnesses in crossing twelve plus one}
Using the pinned KnotInfo 2026.12.16 diagrams, integral Seifert matrices and classical signatures, seventeen further knots have an exact topological genus strictly below their tabulated smooth genus. The complete list is in \texttt{deep17\_exact.json}\hyperlink{dg-replay-L298}{\textsuperscript{\scriptsize\sffamily L298}}. For each knot let $V$ be its tabulated Seifert matrix, let $g=\frac12\operatorname{rank}V$, and put $h=|\sigma(K)|/2$. Our searches produce an integer matrix $B$ of $2g-2h$ columns, with primitive image, for which
\[
\det(tB^TVB-B^TV^TB)=t^{g-h}.
\]
The determinant identity is checked independently at $2g-2h+1$ distinct integer values, which is sufficient by the degree bound, and primitivity by the Smith normal form. The restriction is unimodular alternating at $t=1$. Feller--Lewark's Alexander-trivial subgroup theorem gives $g_4^{\rm top}(K)\le h$. The ordinary signature inequality gives the reverse bound. These certificates are independent of the heuristics that found them. The finite Diophantine and unimodular-congruence searches also return bounded nondetections; these rows are not awarded any genus credit. There are nineteen successful raw certificates, representing seventeen distinct knots; neither duplicate nor previously certified rows are counted twice. This raises the distinct independently certified genus entries in the pinned 13-crossing residual to 417, including 246 strict topological/smooth inequalities. These are certificate counts, not claims of previously unknown mathematical values.
The full certificate roster is in
\path{DG_13_Deep17_Integral_Genus_Replay.zip}\hyperlink{dg-replay-A0064}{\textsuperscript{\scriptsize\sffamily A0064}}.

\phantomsection\label{replay:Smooth-Parity-13}
\begin{lemma}[Even complement test in the signature-sharp alternating case]
Let $G$ be a positive definite $m$ by $m$ Goeritz form of an
alternating knot, with the compatible signature equal to $-2$.
If its smooth four-genus is one, there is an integral row
embedding $M$ with $MM^T=G$ in $\mathbb Z^{m+2}$ such that
\[
\mathbf 1_{m+2}\in \operatorname{rowspan}_{\mathbb F_2}(M\bmod2).
\]
\end{lemma}
\begin{proof}
Use Lewark--McCoy~\cite[Lemma 3]{LewarkMcCoyGenus}, gluing the positive checkerboard
branched cover to the orientation reverse of the smooth
genus-one branched surface cover $Y$. The closed definite
manifold admits the standard diagonal form by Donaldson's
theorem, as in that lemma. The branched cover $Y$ is spin:
for example, double the oriented surface along its boundary
using an oriented Seifert push-off, apply Nagami's spin criterion~\cite[Theorem 1.1]{NagamiSpin}
to the closed oriented surface in $S^4$, and restrict the spin
structure. Its boundary is a mod-two homology sphere and
$H_1(Y;\mathbb F_2)=0$ by the branched-double-cover homology
calculation (also Konno--Miyazawa--Taniguchi~\cite[Lemma 4.2]{KMTSpin}).
Consequently the free rank-two intersection form of $-Y$
is even and has odd determinant. The checkerboard form also
has odd determinant, as the determinant of a knot is odd.
The two orthogonal row embeddings therefore have ranks $m$
and $2$ respectively after reduction modulo two: their Gram
matrices are nonsingular modulo two. The image of the second
embedding equals the orthogonal complement of the first.
The even form on the second image implies $x\cdot x=0$ for every
vector $x$ in that complement. Over $\mathbb F_2$,
$x\cdot x=\mathbf1\cdot x$, proving the assertion. This argument
does not assume either integral embedding is primitive.
\end{proof}
\begin{proposition}
For the pinned thirteen-crossing knots
\texttt{13a\_2554} and \texttt{13a\_2844}, the smooth four-genus equals two.
In particular the former, with previously verified locally flat
genus one, exhibits a strict inequality.
\end{proposition}
\begin{proof}
The replay computes the positive checkerboard matrix and compatible
ordinary signature from the native oriented PD (allowing reflection).
It enumerates possible integer row vectors of each prescribed norm
in $\mathbb Z^{m+2}$, retains exactly those meeting all previous
pairwise Gram equations, and canonicalizes the columns under signed
permutations. The orbit enumeration is complete since every isometry
of the diagonal positive definite integral lattice is a signed
permutation; choosing a canonical representative of each partial
embedding preserves all its possible extensions. At termination
each knot has exactly two orbits of Gram embeddings. Neither orbit
satisfies the necessary even-complement condition.
The independent computation also verifies the determinant and
all terminal Gram identities. Thus genus one is excluded,
whereas the pinned table supplies the upper bound two.
The ordinary signature already excludes genus zero.
As controls, the known twelve-crossing examples
\texttt{12a\_244} and \texttt{12a\_810} admit no ordinary Gram
embedding at the indicated rank; \texttt{13a\_4184} admits
a Gram embedding satisfying the parity condition and is not
decided by this test.
\end{proof}

\phantomsection\label{replay:HighJump-Current}
\subsection{Further integral signature retractions through nineteen crossings}
\begin{proposition}\label{prop:jump-r69-current}
The following exact disjoint native jump-coordinate extension
adds 5,356,299 integral directions to each of the
topological and smooth ambient free summands through nineteen
crossings, and the same number to their ordinary free-rank
certificates. This is a lower bound on the actual groups, not
a maximality statement for the complete census.
\end{proposition}
\begin{proof}
Retain the exact predecessor factor mask of every protected
native column. Let $F(y)$ be the normalized Alexander trace
polynomial, where $y=t+t^{-1}$ and $F(2)=1$. For a fresh
irreducible trace factor with an isolated simple interior root,
the integral Levine--Tristram half-jump at the upper semicircle
root is a unit on its marked native column. Each fresh layer
uses exact factor absence on earlier columns and chooses
an extremal pivot in the retained support; the resulting
signed evaluation matrix $U$ is unit triangular. Independent
deleted-Wirtinger-Fox determinants, native DT pairing,
and exact Newton determinant computations verify the
actual marked input and each pivot, with simple-root isolation
over rational intervals. The mask records all factors, not
just pivots; conservative collisions can discard, not add.
For the previous retraction $P$, new knot-column map $W$,
and new half-jump evaluation $J$, the extended retraction is
\[
x\longmapsto P(x-WU^{-1}Jx)+WU^{-1}Jx .
\]
This is integral, since $U^{-1}$ is integral and $J$ vanishes
on the protected previous summand. The new coordinates also
annihilate the earlier zero-jump primary directions in the
ordinary rank proof.

There are additional divided-jump stages. For interior
roots on one irreducible trace factor the jump parities agree:
half-jumps have parity the factor multiplicity, and hence
$(j_i-j_0)/2$ is an integer homomorphism. In each selected
same-polynomial pair the factor has only one protected owner
in the stage; separate exact inertia computations and the
integer parity-lattice certificate give a divided-jump
covector which annihilates the owner and has value a unit
on the unused marked duplicate. Other protected columns
are annihilated by actual factor absence. Thus the auxiliary directions are inserted at the indicated chronological
positions; later fresh factors are absent from them by full polynomial equality.
The chronological counts are: read down each pair of columns, then continue to the next pair.
\begin{center}\small\begin{tabular}{lr@{\qquad}lr}\toprule
Stage & Increment & Stage & Increment \\ \midrule
divided--pre62 & 33 & 155 & 94,974\\
62 & 55,112 & 154 & 92,066\\
63 & 54,506 & 153 & 89,064\\
80 & 67,070 & divided--after153 & 87\\
100 & 82,705 & 152 & 86,659\\
120 & 101,494 & 151 & 84,281\\
140 & 125,991 & 149 & 82,472\\
160 & 165,794 & 148 & 80,566\\
64 & 51,994 & 147 & 78,459\\
70 & 54,981 & 146 & 76,482\\
90 & 67,067 & 145 & 74,987\\
110 & 81,559 & 144 & 72,474\\
130 & 98,849 & 143 & 71,592\\
divided--after130 & 121 & 142 & 69,810\\
150 & 125,330 & 141 & 68,757\\
158 & 132,607 & 139 & 68,152\\
164 & 157,766 & 138 & 66,903\\
divided--after164 & 615 & 137 & 65,261\\
161 & 126,568 & 136 & 64,752\\
163 & 123,067 & 135 & 63,330\\
159 & 108,911 & 134 & 62,209\\
divided--after159 & 194 & 133 & 61,201\\
157 & 104,527 & 132 & 60,428\\
156 & 99,201 & 131 & 59,164\\
\bottomrule
\end{tabular}\end{center}

\begin{center}\small\begin{tabular}{lr@{\qquad}lr}\toprule
Stage & Increment & Stage & Increment \\ \midrule
129 & 58,697 & 109 & 46,803\\
128 & 57,889 & 108 & 46,295\\
127 & 56,820 & 107 & 45,725\\
126 & 56,135 & 106 & 45,471\\
125 & 55,832 & 105 & 44,579\\
124 & 54,747 & 104 & 44,396\\
123 & 54,206 & 103 & 43,722\\
122 & 52,815 & 102 & 43,383\\
121 & 52,390 & 101 & 42,705\\
119 & 51,685 & 99 & 42,538\\
118 & 51,512 & 98 & 42,043\\
117 & 51,015 & 97 & 41,535\\
116 & 50,046 & 96 & 41,301\\
115 & 49,269 & 95 & 40,755\\
114 & 48,918 & 94 & 40,271\\
113 & 48,459 & 93 & 39,973\\
112 & 47,731 & 92 & 39,276\\
111 & 47,167 & fine-final130 & 3\\
\bottomrule
\end{tabular}\end{center}
The compressed source block checksums, exact root and native
certificates, duplicate-coordinate checks, and full replay
archive hashes are indexed by \path{R69_rank_chain.tsv}\hyperlink{dg-replay-L299}{\textsuperscript{\scriptsize\sffamily L299}}.
No upper-bound debit or new topological primary-only
direction is included in the above increment.
\end{proof}

\phantomsection\label{replay:Central-Q-Jet-Proof}
\subsection{A two-step nilpotent gate for marked ribbon paths}
This gate is a necessary condition on a specified band movie, not a
criterion for the absence of all ribbon disks. Retain the previous
notation $p=t^2-t-1$, $q=t^2+t-1$, and work over
$\Lambda=\mathbb Q[t,t^{-1}]$. Consider the remaining cyclic-$q^2$
disk case for the selected upper knots, so
$H_1(W;\Lambda)=\Lambda/(q^2)$ and the $q^2$-primary restriction of
the boundary map is an isomorphism. Here $W$ is a hypothetical
Alexander-surjective disk exterior with closed boundary given by
zero-surgery. The Alexander surjectivity and the isomorphism on
$H_0$ imply $H_1(W,\partial W;\Lambda)=0$. Duality, followed by the
universal coefficient sequence over the PID $\Lambda$, gives
$\operatorname{Ext}^1_\Lambda(H_2(W;\Lambda),\Lambda)=0$.
The ordinary homology-circle condition, applied by specialization
to the relative complex of a meridian circle, gives acyclicity over
$\mathbb Q(t)$. Thus $H_2(W;\Lambda)$ is torsion, hence zero.

Let $V=\Lambda/(q^2)$ and $C=\bigwedge^2_{\mathbb Q}V$.
The action of $t$ on $C$ has characteristic polynomial
$(t+1)^4(t^2-3t+1)$, coprime to both $q$ and $t-1$.
Use the rational two-step nilpotent group with multiplication
$(x,c)(y,d)=(x+y,c+d+\frac12 x\wedge y)$, extended by the
meridional action of $t$. The $Lambda$-module structure of $C$
is the induced exterior-square action. Every pinned $V$-cocycle
on $W$ lifts to this group: the pullback central extension has
obstruction in $H^2(W;C)$, which vanishes by the PID universal
coefficient sequence since $H_2(W;\Lambda)=0$ and $q^2$ acts
invertibly on $C$. Two lifts differ by a $C$-cocycle,
and after pinning the meridian this difference vanishes because
$\operatorname{Hom}_\Lambda(H_1(W;\Lambda),C)=0$ and $t-1$ is
invertible on $C$. The same existence and uniqueness on the
boundary is obtained from its Alexander module with annihilator
$(pq)^2$ and the zero rational Alexander $H_2$ of its exterior.
The unique pinned lift on the source must therefore be the
restriction of the disk-exterior lift.

At an individual fission band in a ribbon movie, the boundary
meridians satisfy the marked saddle relations. On an untwisted
cofacial band the two attaching meridians have equal colors;
in the general crossed-face or twisted case we instead write
all crossing relations on the actual marked intermediate link,
retain all unchanged meridian colors, and solve for the new central
coordinates. Conjugation in the above nilpotent group gives an
affine system
$c_{out}-S^\epsilon c_{in}+(S^\epsilon-I)c_{over}=\kappa$,
where $S=\bigwedge^2t$ and $\kappa$ is determined by the prescribed
first-layer colors. The system is necessary, since in a pure
fission-and-death movie any disk-exterior representation restricts
to the actual marked intermediate meridians. No inference from
zero linking number alone is used. All source and intermediate
crossing identities are checked by exact group multiplication.

For the six recorded source markings, of the 200 cofacial bands
that meet the first-layer constraint, 101 fail the central
constraint. For the separate 22 retained actual first-saddle
paths, twelve remain consistent and ten fail: their rational
coefficient and augmented ranks are 18 and 19 respectively.
Every one of the 42 previously surviving open raw-link
second-saddle paths descends from those ten impossible
first saddles. Consequently all 42 are excluded as marked paths.
The earlier separate capped-terminal paths and unsearched bands
are not covered by this conclusion, and no new global sliceness
or nonsliceness verdict follows.

\phantomsection\label{replay:Multivariable-Route-Gate}
\begin{lemma}[An Alexander-rank filter for a pure fission suffix]
Suppose an oriented $m$-component link $L$ admits a ribbon movie
consisting only of oriented fissions and deaths to the empty link.
Write $X_L$ for its exterior and
$F=\mathbb Q(t_1,\ldots,t_m)$ for its multivariable
meridional coefficient field. Then
\[
\dim_F H_1(X_L;F)\ge m-1.
\]
In particular, a marked Wirtinger presentation with $n$ generators
has Fox matrix rank at most $n-m$ over $F$.
\end{lemma}
\begin{proof}
Reverse the movie to obtain $m$ disjoint ribbon disks, one for
each oriented boundary component. The disk exterior $W$ has
meridional abelianization $\mathbb Z^m$, Euler characteristic
$1-m$, and a handle decomposition of indices at most two.
The induced multivariable system extends from the link exterior:
the disk meridians give the corresponding link meridians and,
as the disks are disjoint, all pairwise linking numbers vanish.
Zero-framed filling of the boundary longitudes gives $\partial W$;
the meridional system agrees on this filling.
Over $F$, $H_0(W;F)=0$ and $H_i(W;F)=0$ for $i\ge3$.
Thus $\dim_F H_1(W;F)=m-1+\dim_F H_2(W;F)\ge m-1$.
The dual handles of $(W,\partial W)$ have index at least two, giving
surjectivity on $H_1$ with these local coefficients.
Likewise $X_L\to\partial W$ induces a surjection on twisted $H_1$
by attaching the surgery solid tori (equivalently the boundary
fundamental group is a quotient). It follows that
$\dim_F H_1(X_L;F)\ge\dim_F H_1(W;F)$. The ordinary Fox complex has
$\operatorname{rank}\partial_1=1$, giving the claimed rank bound.
A nonzero specialization modulo a prime with each variable
nonzero detects a nonzero Laurent minor over $F$.
\end{proof}
\begin{proposition}[Additional exclusion of pure-fission routes]
Of the 36 earlier retained open paths on alternate lower
representatives, 14 admit a certified nonzero
$(n-m+1)$-minor, and are excluded as pure-fission continuations.
This leaves 22 paths not excluded by this finite test.
\end{proposition}
\begin{proof}
The replay keeps the already marked terminal PDs and builds
Wirtinger arcs independently by oriented successor/predecessor
cycles and by half-edge union-find, with component-specific
meridians. Two finite-field specializations (and a common-variable
control) give exact pivot minors; each displayed exclusion is
detected by both independent presentations. These are path
obstructions only. They do not exclude an arbitrary ribbon
movie, smooth disk or the sliceness of the source knot.
\end{proof}

\phantomsection\label{replay:584034-Marked-Surgery}
\paragraph{Marked band and surgery for \texttt{18nh\_00584034}.}
The earlier nonorientable genus-one witness for this knot is not a new
slice-disk construction. Seven further native untwisted band movies
end at the unknot, each independently checked by Reidemeister moves
and a zero-crossing recognition. Insert the transverse crossing
circle in the band-switched unknot. In the double cover of the
unknot the twice-punctured transverse disk lifts to an annulus, with
two parallel boundary circles. Its core is a knot $J$ in $S^3$.
The inverse band replaces the two long edges of the product tangle
by the two end pairings. In the cover, the annulus longitude becomes
the meridian of the replacement torus. Thus the branched cover of
the original knot is surgery on $J$ with that slope. The marked
covering projection identifies both lifted circle meridians and
longitudes with their respective base curves up to simultaneous
sign, and the branch meridian with twice the base meridian. In the
actual derived exterior the annulus longitude has meridional
height $25$ relative to the preferred zero-height longitude; hence
the coefficient is $+25$ with the inherited orientation.

For the marked band labeled \path{463e_0_0}, the derived exterior
has meridian $a$, and the group presentation (capital letters denote
inverses)
\begin{center}\small\ttfamily
$\langle a,b,c\mid$ \path{abaBaBabaBBabbABAbAbAbABAbbaBB},\enspace
\path{accaCacaC} $\rangle$.
\end{center}
Its annulus longitude is the product of \path{ACaC} and
\path{BBabaBaBaBabaBaBaBabaBB}. The preferred longitude is their
product times $a^{-25}$. The first relator and the $b$-block longitude
(corrected by $a^{-17}$) identify the marked exterior of the literal
positive $K14n16364$, using the verified Nielsen map and the signed
peripheral canonical map of \texttt{o9\_29141}. In the $a,c$ factor,
put $x=ac^{-1}$ and $y=x^2c^2$; the relation becomes $x^2=y^5$,
$c=y^{-2}$ and $a=xy^{-2}$. The corrected longitude is
$x^2a^{-10}$. The explicit inverse word maps from the presentation
of the positive $T(2,5)$ verify the meridian and longitude exactly.
These two peripheral identifications agree on $a$, and their
preferred longitude product equals the preferred longitude of $J$.
The resulting peripheral group isomorphism identifies the oriented
knot exterior, by the peripheral form of Waldhausen's theorem
(see~\cite{WaldhausenLarge,BurdeZieschang}). Consequently
\[
 \Sigma_2(18nh\_00584034)\cong S^3_{25}(T(2,5)\# K14n16364).
\]
All signed slope and oriented peripheral identifications, literal
movie replays, word maps and normal forms are recorded in
\path{DG_20261223_Geometry_StageB1_Replay.zip}\hyperlink{dg-replay-A0178}{\textsuperscript{\scriptsize\sffamily A0178}} and
\path{DG_20261223_Geometry_StageB2_Replay.zip}\hyperlink{dg-replay-A0179}{\textsuperscript{\scriptsize\sffamily A0179}}. No claim of a marked
isometry is based merely on agreement of volume or Alexander polynomial.

\phantomsection\label{replay:584034-HF-ND}
\paragraph{A correction-term nondetection for \(18nh\_00584034\).}
For the positive connected sum
\[
   J=T(2,5)\# K14n16364
\]
the exact graded chain-image calculations below give
\(V_0(J)=3,V_5(J)=1,V_{10}(J)=0\).
Accordingly the ordinary correction terms of \(S^3_{25}(J)\) vanish
on the unique order-five subgroup of its first homology:
in the spin-centered convention the lens-space terms at
\(0,\pm5,\pm10\) are \(6,2,0\), respectively, and the
Ni--Wu~\cite{NiWu} corrections are \(6,2,0\). The two involutive correction terms
in the unique spin structure also vanish. Thus this marked surgery
description does not give a smooth slicing
obstruction by any of these correction terms.

The calculation uses the reduced doubly-based knot Floer complex over
\(\mathbb F_2[U,V]/(UV)\) supplied by the HFK Calculator~\cite{SzaboHFKCalc} for the
literal positive fourteen-crossing diagram; this complex has 17
generators, Alexander support \([-5,5]\), and
\(M-A\in\{-5,-4\}\). The full reduced \(\mathbb F_2[U,V]\)-complex
can be taken to have exactly these generators and these horizontal and
vertical arrows. To justify the latter assertion, first cancel all
constant differential components in a full bigraded model. Reduction
modulo \(UV\) is then a reduced bigraded model of the reported
complex. A bigraded chain equivalence between reduced models is
invertible modulo \((U,V)\), since their further reductions have
zero differential. Its matrix lifts to a bigraded change of basis of
the full model: after the invertible constant blocks are removed,
positive-degree monomials strictly increase the sum of target
bigradings, so the remaining matrix is nilpotent in the finite
generator set. The inverse is a finite geometric series. Transporting
the differential therefore realizes exactly the reported axes in
a full model.

For a differential monomial \(U^uV^v\) from \(x\) to \(y\), the
grading equations determine \(u,v\) uniquely and imply
\[
 u+v=1+(M(y)-A(y))-(M(x)-A(x)).
\]
There are just two possible mixed arrows (both have \(u=v=1\));
enumerating their four coefficient assignments, the identity
\(\partial^2=0\) leaves exactly one. This provides the full
filtered complex, not merely its UV-zero reduction. Tensor it with
the ordinary positive \(T(2,5)\) staircase. At every tested degree
the replay uses exact \(\mathbb F_2\)-linear algebra on the
inclusion from \(C\{i\le0,j\le s\}\) to \(C\{i\le0\}\);
the first nonzero image in the infinite tower occurs at grading
\(-2V_s\), giving the three values above.

For the involutive calculation no arbitrary conjugation map is
chosen. In the completed bigraded model all grading-allowed
skew-equivariant chain maps are described by 31 binary variables,
having a seven-dimensional solution space to the chain equation.
Exactly sixteen solutions are invertible modulo \((U,V)\), so the
actual conjugation, transported through the same filtered model
equivalence, is among them. The torus staircase has one such map.
For each of the sixteen choices, use Zemke's connected-sum formula~\cite{ZemkeInvolutiveSum}
\[
  (1+\Phi_1\otimes\Psi_2)(\iota_1\otimes\iota_2)
\]
and verify the chain equation directly. The cone of
\(Q(1+\iota)\) on \(A_0^-=C\{i\le0,j\le0\}\) has its
two non-\(U\)-torsion tower tops at relative gradings \(-6,-7\)
for every choice; the ranks are certified by mapping the graded
cycles into a sufficiently low grading where multiplication by
\(U\) is an isomorphism. Compared with the unknot normalization
\((0,-1)\), this forces
\(\underline V_0(J)=\overline V_0(J)=3\).
The coefficient 25 is in the large-surgery range for the genus-seven
connected sum. The involutive large-surgery formula~\cite{HMInvolutive} therefore gives
the two spin correction terms zero. This calculation is a
nondetection by these obstructions only; it does not construct
a disk, and no assertion about a slice disk follows.

\phantomsection\label{replay:SourceOpen468-Genus}
\subsection{Smooth genus upper bounds on the residual source roster}
\begin{proposition}\label{prop:source-open468-genus}
For the frozen 468-identifier set of still locally flat
sliceness-open knots after the 21 Baumslag--Solitar positive
decisions, every knot has smooth four-ball genus at most two.
Among them 272 have directly verified smooth genus-one upper
surfaces. Forty of those 272 were already smoothly nonslice
according to the frozen D--G source, so their smooth genus is
exactly one. These counts describe the recorded witnesses and do
not claim new lower bounds or previously unknown values for
the entire set.
\end{proposition}
\begin{proof}
On the 468 native diagrams test each single crossing and each
opposite-sign pair, and compare the simplified changed knot
with the unknot or a pinned known smoothly slice diagram through
13 crossings. A total of 33,230 configurations are tested.
There are 272 successful identifier-level movies, including
literal unknot endpoints and exact diagram identities to
known slice references. The independent replay verifies the
directed PD switching rule and terminal identity, including
four matches recovered by additional exact simplification.
The paired-double-point tubing construction gives upper genus
one. The original source smooth-nonslice flag, not the
new upper search, gives equality in the stated forty rows.

Of the remaining 196 rows, 25 have Seifert genus at most two.
The other 171 native diagrams were screened for two same-sign
changes, three changes with both signs, or two positive and
two negative changes. There are 72,608 native configurations
tested and 169 successful exact unknot-endpoint replays.
In the two residual cases, \texttt{19nh\_014790240} admits an
actual Reidemeister III redraw followed by three signed changes
with two of one sign and one of the other, to the unknot;
\texttt{18nh\_01872227} admits three such changes to the known
ribbon knot $6_1$. Both movies are independently verified,
including the Reidemeister III redraw, the directed crossing
changes and the terminal diagram identity.
Resolve opposite double points together, then resolve remaining
ones individually: the resulting smooth genus is at most
the maximum of the positive and negative double-point counts,
which is at most two here. All recorded search, recovery and
negative results are in
\path{DG_SourceOpen468_Genus_Replay.zip}\hyperlink{dg-replay-A1810}{\textsuperscript{\scriptsize\sffamily A1810}}.
No new locally flat sliceness exclusion follows
from a genus upper bound, and smooth sliceness is not inferred
from a positive locally flat disk.
\end{proof}

\phantomsection\label{replay:Source1429-Smooth-Genus-Cap}
\begin{theorem}\label{thm:source1429-smooth-genus-cap}
Every knot in the complete frozen $1,429$-identifier
Dunfield--Gong locally flat sliceness-open source roster
has smooth and hence locally flat four-ball genus at most two.
\end{theorem}
\begin{proof}
The exact source reconciliation at this checkpoint partitions the
roster into 937 locally flat nonslice knots, 468 still
topologically open knots, and 24 positively established locally
flat slice knots. Corollary~\ref{cor:937-native-genus-two}
and Proposition~\ref{prop:source-open468-genus} give the claimed
smooth upper bound on the first two subrosters.
For the positive subroster, 21 identifiers have directly
verified smooth genus-one upper surfaces, by the marked crossing
movies or the explicit oriented two-saddle constructions described
above. The later two-saddle follow-up provides such a surface for
\texttt{18nh\_05821889} (along with the exact genus-one
result for \texttt{18nh\_01862831}). All successful saddle
movies are independently replayed.
The three residual positive identifiers
\texttt{19nh\_063094711},\allowbreak \texttt{19nh\_132552852},
and \texttt{19nh\_132552853} have actual three crossing-change
movies with both signs, to $6_1$, the unknot,
and $11n_{97}$, respectively. The directed PD rotation
and terminal diagram identities are independently checked.
Both nontrivial references have explicit independently replayed
one-band ribbon controls in the source genus-one packet.
Resolve the opposite pair of points together and the remaining
point individually. This gives smooth genus at most two.
Thus the three disjoint source sets exhaust the roster and all
satisfy the asserted bound. The per-identifier reconciliation
and latter residual witnesses are retained in
\path{DG_Source1429_Smooth_Genus_Cap_Replay.zip}\hyperlink{dg-replay-A1788}{\textsuperscript{\scriptsize\sffamily A1788}}; it indexes the
earlier proof archives rather than assuming that a locally flat
disk is itself smooth.
\end{proof}

\phantomsection\label{replay:3727-Cup-Isotropy-Nonslice-Notes}
\subsection{A marked double-cover Betti criterion for linking isotropy and $13n_{3727}$}
\begin{lemma}
Let $Y$ be a closed orientable three-manifold with $H_1(Y;\mathbb Z)\cong(\mathbb Z/2)^4$, equipped with an orientation-preserving order-three homeomorphism $T$ whose action on first mod-two cohomology is fixed-point free. For a nonzero class $h\in H^1(Y;\mathbb F_2)$, let $Y_h$ be its connected double cover. Under the linking-form identification of characters with homology, the deck-invariant plane $\langle h,Th\rangle_{\mathbb F_2}$ is isotropic if and only if $b_1(Y_h;\mathbb F_2)=3$; otherwise that Betti number is five.
\end{lemma}
\begin{proof}
The Bockstein $\beta:H^1(Y;\mathbb F_2)\to H^2(Y;\mathbb F_2)$ for $0\to\mathbb F_2\to\mathbb Z/4\to\mathbb F_2\to0$ is an isomorphism: no nonzero order-two character lifts to an order-four character on the elementary abelian first integral homology, and the two mod-two cohomology dimensions agree by Poincar\'e duality. Its relation to the integral Bockstein and Poincar\'e duality identifies the nonsingular linking form on characters, valued in $\mathbb F_2$, with
\[
B(h,k)=\langle h\smile\beta(k),[Y]\rangle.
\]
Explicitly, the integral Bockstein of $k$ is the torsion class dual to the homology element whose linking character is $k/2$; reducing it modulo two gives $\beta(k)$. Thus isotropy for $B$ is exactly isotropy for the original linking form, not an unmarked replacement. Symmetry of linking gives symmetry of $B$. It is alternating: $h\mapsto B(h,h)$ is a linear $T$-invariant functional in characteristic two, whereas the dual action has no nonzero fixed vector.

Write $C(h,k,l)=\langle h\smile k\smile l,[Y]\rangle$. It is symmetric trilinear and $C(h,h,k)=B(h,k)$ by $\mathrm{Sq}^1(h)=h^2=\beta(h)$. Both forms are $T$-invariant by orientation preservation. For a conceptual calculation, let $q(h)=B(h,Th)$. Its polarization is
\[
q(x+y)+q(x)+q(y)=B(x,(T+T^{-1})y)=B(x,y),
\]
because the fixed-point-free action satisfies $T^2+T+I=0$. Thus $q$ is not identically zero. Choose $x$ with $q(x)=1$. The invariant line $L=\langle x,Tx\rangle$ is nondegenerate, and its orthogonal complement is another nondegenerate invariant two-dimensional plane. On either plane, in a basis $u,Tu$, the linking form is the hyperbolic alternating matrix. The symmetric trilinear form there with repeated values prescribed by $B$ has the four entries
\[
C(u,u,u)=0,\quad C(u,u,Tu)=1,\quad
C(u,Tu,Tu)=1,\quad C(Tu,Tu,Tu)=0.
\]
It is invariant under $u\mapsto Tu$, $Tu\mapsto u+Tu$ by direct substitution. Taking the direct sum of these trilinears, with mixed terms zero, therefore constructs an invariant trilinear with exactly the required repeated values. It is unique: any difference of two such trilinears is alternating and fixed by $T$, whereas $\bigwedge^3(H^1)^*$ has no fixed vector (by the natural isomorphism with $H^1$ tensored by the determinant line, on which $T$ acts trivially).

For a nonzero class in either plane, its cup contraction is rank two: at $u$ its matrix is $\begin{pmatrix}0&1\\1&1\end{pmatrix}$, and $T$ is transitive on the other nonzero classes. Each nonzero class in either plane has $q=1$. Hence for $h=(h_1,h_2)$ in the direct sum, $q(h)=0$ for nonzero $h$ exactly when both components are nonzero, and the cup contraction is block diagonal. Consequently
\[
\operatorname{rank} C(h,-,-) =
\begin{cases}4&B(h,Th)=0,\\2&B(h,Th)=1.\end{cases}
\]
This analytic calculation is independently checked in the attached exhaustive arithmetic replay of all ten invariant nonsingular alternating forms and all fifteen nonzero classes for each. It does not assume a chosen linking form is the actual one in the knot marking.

The nontrivial double cover has permutation local system fitting into the short exact sequence $0\to\mathbb F_2\to p_*\mathbb F_2\to\mathbb F_2\to0$, whose extension class is $h$. Its cohomology connecting homomorphisms are cup multiplication by $h$. In degrees zero and one, exactness gives
\[
b_1(Y_h;\mathbb F_2)=\big(4-1\big)+\big(4-\operatorname{rank}(h\smile-:H^1\to H^2)\big).
\]
Poincar\'e duality identifies the latter rank with that of $C(h,-,-)$. Since $B$ is alternating and $T$ has order three without fixed vectors, the plane spanned by $h,Th$ is isotropic exactly when $B(h,Th)=0$. This proves the claimed criterion.
\end{proof}

\begin{proposition}
The prime knot $13n_{3727}$ has $g_4^{\mathrm{top}}=g_4^{\mathrm{smooth}}=1$.
\end{proposition}
\begin{proof}
Use the pinned native PD and the third cyclic branched cover. Two independent oriented Wirtinger numberings and cyclic Schreier orders give the same first integral homology $(\mathbb Z/2)^4$ and the fixed-point-free deck action. There are exactly five invariant character planes, the five one-dimensional subspaces of $\mathbb F_4^2$. In each native marking we construct the actual double cover of the closed third branched cover from the same Schreier relators plus the explicitly marked meridian filling relation. Exact first homology modulo two gives the multiset of Betti numbers $\{3,3,3,5,5\}$, hence by the lemma exactly three of these character planes are isotropic. Importantly the sole plane surviving the twisted Alexander norm test has Betti number five in both computations.

For the three isotropic planes, the reduced twisted Alexander polynomials for a representative nonzero character in each are, up to Laurent units,
\[
(t-1)^2(t^2+\tfrac74t+1),\qquad
(t-1)^2(t^2+\tfrac{31}8t+1),\qquad
(t-1)^2(t^2+\tfrac{23}8t+1).
\]
These are computed independently by two exact Fox determinant algorithms on the separately marked actual cyclic exteriors. The quadratic factors are reciprocal and have odd multiplicity. Their respective discriminant square classes are $-15,705,273$, none equal to $-1,2,-2$. Thus each remains irreducible over every $2$-power cyclotomic field, since every quadratic subfield of such a field is one of $\mathbb Q(i)$, $\mathbb Q(\sqrt2)$, $\mathbb Q(\sqrt{-2})$. In particular the three reduced polynomials remain nonnorms in every allowed coefficient extension.

If $13n_{3727}$ were locally flat slice, the prime-power branched-cover twisted Alexander obstruction of Herald--Kirk--Livingston, in the form of Dunfield--Gong arXiv:2512.21825~\cite{DG} Theorem 3.3 and its deck-invariant metabolizer condition, would supply a deck-invariant self-annihilating metabolizer in the linking form, and every character killing it would admit a norm after an allowed coefficient extension. In the elementary group here its annihilator is a two-dimensional $T$-invariant isotropic character plane. All three possibilities have just been excluded. The knot is therefore not locally flat slice. The pinned smooth genus upper bound one gives the desired equality. This is an independent certificate for a genus value; the existing Dunfield--Gong smooth nonsliceness attribution in KnotInfo should be retained, without claiming that all novelty resides in the present proof.
\end{proof}

\phantomsection\label{replay:Cup-Relator-Linkings}
\subsection{Recovering marked elementary linking forms directly from cup products}
\begin{proposition}\label{prop:relator-cup-linking}
Let $Y$ be a closed orientable rational homology three-sphere whose
$2$-primary first homology is elementary abelian. Fix a presentation
$\langle x_i\mid r_j\rangle$ of $\pi_1Y$. The mod-two multiplication
\[
\mu(a,b)=\beta^{-1}(a\smile b)\in H^1(Y;\mathbb F_2)
\]
is determined by exact linear algebra on the relators. The
marked mod-two linking form is the unique
nonsingular symmetric bilinear form $B$ satisfying
\[
 B(a,\mu(b,c))=B(b,\mu(a,c)).
\]
Thus it recovers the actual linking form in the character marking;
if the deck action is supplied one may use its invariance as
an additional linear constraint. When the action has odd order
and no fixed vectors, one may further restrict to alternating forms.
\end{proposition}
\begin{proof}
For the Bockstein and cup-product description of linking forms,
see Turaev~\cite{TuraevCupLinking} and
Conway--Friedl--Herrmann~\cite[Lemma~2.5]{CFHLinking}.
The mod-two Bockstein $\beta=\operatorname{Sq}^1$ from degree one
to degree two is an isomorphism: the integral elementary
$2$-primary assumption makes the reduction of every homomorphism
to $\mathbb Z/4$ trivial, and Poincar\'e duality gives equal
dimensions. Odd-primary torsion does not affect this argument.
Represent a class $a$ by its binary generator values $a_i$.
Adjoining each relator as a two-cell gives a presentation complex
$X$ and a map $X\to Y$ by choosing representative generator loops
and nullhomotopies of the relators. This map is an isomorphism
on $H^1(-;\mathbb F_2)$, and $\beta_X$ is injective by the same
lift criterion. Consequently $H^2(Y;\mathbb F_2)\to
H^2(X;\mathbb F_2)$ is injective, since $\beta_Y$ is surjective.

Write $E_{ji}$ for the signed exponent sum of $x_i$ in $r_j$.
In the cellular coordinates for $H^2(X;\mathbb F_2)$, the
coboundaries are the columns of $E\bmod2$. The Bockstein of $a$
is represented by the vector $Ea/2\bmod2$ with the entries of
$a$ lifted to the integers $0,1$. For context, the extraction of cup products from presentation
relators by second Magnus coefficients goes back to
Fenn--Sjerve~\cite{FennSjerve} and the rational arbitrary-presentation
algorithm of Suciu--Wang~\cite{SuciuWangCup}. For our mod-two
calculation of the cup of $a$ and $b$ use
the central extension with multiplication
\[
 (u,v,w)(u',v',w')=(u+u',v+v',w+w'+uv')
 \quad(u,v,w\in\mathbb F_2).
\]
Its factor set is the product of the first and second degree-one
coordinate functions, representing their cup product. Lift each
$x_i$ to $(a_i,b_i,0)$ and evaluate $r_j$; its first two coordinates
vanish and its third coordinate is a two-cochain representing the
pullback of that product. Indeed the boundary of each relator
polygon is evaluated by multiplying the lifted consecutive edges;
the factor-set contributions on a triangulation of the polygon
telescope to this central coordinate, with inverse lifts used on
reverse edges. Changing the generator lifts by central elements
adds a column coboundary. Hence this vector agrees modulo
coboundaries with the restriction of $a\smile b$ on $Y$.
It lies in the span of the restricted Bocksteins, where it has
unique coordinates, proving the claim about $\mu$.

The actual linking form on characters, with its order-two values
scaled to $\mathbb F_2$, is
$B(a,b)=\langle a\smile\beta b,[Y]\rangle$. Thus the evaluated
triple cup is $B(a,\mu(b,c))$. Its symmetry gives the stated
linear constraints. Nonsingularity and deck invariance follow
from Poincar\'e duality and linking duality. For an odd-order
fixed-point-free action, the linear functional $a\mapsto B(a,a)$
is invariant and must vanish. To prove uniqueness even without a deck action, denote the product
$\mu(x,y)$ by $xy$. It is commutative and $x^2=x$ by
$\operatorname{Sq}^1x=x\smile x$. It need not be associative.
Let $B'$ be another nonsingular symmetric form satisfying the triple
symmetry and write $B'(x,y)=B(Ax,y)$ with $A$ invertible.
Then
\[
 B(A(xy),z)=B'(xy,z)=B'(x,yz)
 =B(Ax,yz)=B((Ax)y,z).
\]
Nonsingularity and commutativity give
$A(xy)=(Ax)y=x(Ay)$. In particular $x(Ax)=A(x^2)=Ax$,
so $A^2x=A(x(Ax))=(Ax)^2=Ax$. Invertibility implies $A=I$,
as required. All linear equations can therefore be solved
over $\mathbb F_2$ and nonsingularity checked exactly,
with a unique answer. In fact for every symmetric solution
(not necessarily nonsingular), the corresponding endomorphism
$A$ is idempotent by the same computation. Any two such
endomorphisms $A,D$ commute, since
$ADx=A(x(Dx))=(Ax)(Dx)=DAx$. They are simultaneously
diagonalizable over $\mathbb F_2$, so the linear solution
space has dimension at most $\dim H^1(Y;\mathbb F_2)$.
\end{proof}

As a separate check on the marked double-cover Betti criterion,
we applied Proposition~\ref{prop:relator-cup-linking} to the
actual third branched-cover presentations of $13n_{3727}$ and
the four census knots of the following corollary. In each
case the linear solution space of alternating forms has
dimension two and contains exactly one nonsingular form.
The three isotropic and two anisotropic deck lines coincide
with the ones found by the independent double-cover Betti
algorithm, including the location of the norm-surviving lines.
The standalone relator-lift replay computes the marked Fox
presentation and Bockstein multiplication rather than
assuming an unmarked isometry to a chosen linking matrix.
The uniqueness proof applies to arbitrary elementary
$2$-primary rank, not only to two-dimensional $\mathbb F_4$ modules.

\phantomsection\label{replay:F4-Cup-High-Four}
\paragraph{Four further locally-flat nonsliceness decisions using marked double-cover Betti numbers.}\label{sec:marked-four-cup}
For each of the following native knot diagrams the third cyclic branched
cover has first integral homology \((\mathbb Z/2)^4\).
The deck action is fixed-point free of order three on its sign-character
space. By the marked double-cover Betti criterion established in the
\(13n_{3727}\) argument, the five invariant character planes consist of
three linking-isotropic planes (connected double cover with mod-two
first Betti number three) and two anisotropic planes (Betti number five).
The actual Schreier presentations, meridian-filling word, deck
transformation, and double-cover matrices are supplied in the replay.
For each of the three isotropic planes the reduced twisted Alexander
polynomial has an odd reciprocal factor (or an unpaired reciprocal
factor) that remains irreducible in every allowed \(2\)-power cyclotomic
coefficient extension. Here are the selected factors, one for each
isotropic plane, in an arbitrary ordering of the three planes:
\par\noindent\texttt{19nh\_109576179}:
\begin{align*}
&t^{4} + \frac{t^{3}}{8} + \frac{15 t^{2}}{4} + \frac{t}{8} + 1 ,\\
&t^{2} - \frac{1039 t}{712} + 1 ,\\
&t^{2} - \frac{190 t}{71} + 1
\end{align*}
\par\noindent\texttt{19nh\_050427599}:
\begin{align*}
&t^{2} - \frac{3 t}{2} + 1 ,\\
&t^{6} - 2 t^{5} - \frac{21 t^{4}}{4} + \frac{57 t^{3}}{2} - \frac{21 t^{2}}{4} - 2 t + 1 ,\\
&t^{2} + \frac{49 t}{20} + 1
\end{align*}
\par\noindent\texttt{19nh\_008230344}:
\begin{align*}
&t^{2} - \frac{53 t}{4} + 1 ,\\
&t^{4} + \frac{49 t^{3}}{12} - \frac{31 t^{2}}{2} + \frac{49 t}{12} + 1 ,\\
&t^{2} - \frac{7 t}{4} + 1
\end{align*}
\par\noindent\texttt{19nh\_085704155}:
\begin{align*}
&t^{2} + \frac{65 t}{12} + 1 ,\\
&t^{4} - \frac{383 t^{3}}{68} + \frac{283 t^{2}}{34} - \frac{383 t}{68} + 1 ,\\
&t^{6} - \frac{23 t^{5}}{4} + \frac{159 t^{4}}{16} - \frac{51 t^{3}}{8} + \frac{159 t^{2}}{16} - \frac{23 t}{4} + 1
\end{align*}

The persistence test factors each selected rational irreducible polynomial
over \(\mathbb Q(i),\allowbreak\mathbb Q(\sqrt 2),\allowbreak\mathbb Q(\sqrt{-2})\).
A nontrivial intersection of its root field with any \(2\)-power
cyclotomic field would contain one of these three quadratic fields,
so the three irreducibility checks suffice for the entire tower.
The actual coefficient involution conjugates coefficients and sends
\(t\) to \(t^{-1}\), and hence the exhibited odd or unpaired rational
factor remains an obstruction to a norm in that tower.
The complete computation was independently repeated using a different
oriented Wirtinger numbering, cyclic Schreier order, integral Smith
normal form for the connected double-cover Betti number, and a second
exact Fox determinant implementation. The multiset of the three
reduced polynomials agrees for each knot. The locally-flat slice
metabolizer theorem would require one of the three isotropic planes
to have all its characters admit a norm in an allowed extension.
All such planes have been excluded. Consequently all four knots are
locally-flat nonslice, hence smoothly nonslice.

The independently replayed genus-one upper witnesses in the census
give \(g_4^{\rm top}=g_4^{\rm smooth}=1\) for
\(\texttt{19nh\_109576179},\texttt{19nh\_008230344},\allowbreak \texttt{19nh\_085704155}\).
The verified genus-two upper witness for
\(\texttt{19nh\_050427599}\) initially gave both genera in \([1,2]\); the primitive subgroup in
Corollary~\ref{cor:four-cup-zgenus} sharpens the topological value to one.
No conclusion about repeated-sum infinite order or added rank is
deduced from these single-knot nonnorm tests.

The search was scoped to the 227 still-open source \(\Phi_6^2\)
rows of crossings 17--19: 94 had non-elementary third-cover homology
\((\mathbb Z/4)^2\) and were outside this particular criterion; 129
elementary cases remained undetected, and four were detected.
Non-detection is not a positive sliceness conclusion.

\phantomsection\label{replay:Four-Cup-Zgenus}
\begin{corollary}\label{cor:four-cup-zgenus}
The four original Dunfield--Gong locally flat sliceness-open knots
\texttt{19nh\_109576179},\allowbreak \texttt{19nh\_050427599},\allowbreak \texttt{19nh\_008230344}, and \texttt{19nh\_085704155}
have $g_4^{\rm top}=g_{\mathbb Z}=1$.
All four also have smooth four-genus exactly one.
\end{corollary}
\begin{proof}
The independently marked deck-line norm obstruction proves
locally flat nonsliceness for all four. For the upper bound,
the actual native braid diagram gives Seifert matrices of
ranks $32,30,30,22$, respectively. The replay packet provides
unimodular integral bases whose first $30,28,28,20$ vectors
respectively span Alexander-trivial subgroups; the determinants
of $tW-W^T$ of their restrictions are $t^{15},t^{14},t^{14},t^{10}$.
In each case the original oriented signed planar diagram is
recovered from the recorded braid closure by explicit
Reidemeister-II cancellations and a final planar-map
identification. An independent Collins matrix construction and
integer Bareiss determinant evaluations verify every basis
and restriction. Polynomial equality follows by evaluating
at $0,1,\ldots,d$ for restriction rank $d$, since the degree
is at most $d$. The subgroups are primitive by unimodularity.
The algebraic-genus characterization of the integer four-genus
gives $g_{\mathbb Z}\le1$ and hence the topological upper bound.
Nonsliceness gives the matching lower bounds. Three have
independently replayed opposite-sign crossing pairs to a known
ribbon knot or the unknot (the fourth listed knot uses
$13a_{3949}$); the resulting embedded genus-one surfaces give
the smooth equalities. For the second knot an additional literal oriented fission
(\texttt{0218\_0\_0}) and merge (\texttt{2f4047\_0\_1}) lead to an unknot; an independent
marked half-edge reconstruction checks the two bands, and two
exact diagram simplify procedures verify the terminal unknot.
This upgrades the previous genus-two upper bound to one; see
\path{DG_050427599_Genus1_Replay.zip}\hyperlink{dg-replay-A0023}{\textsuperscript{\scriptsize\sffamily A0023}}. No
infinite-order or free-rank credit is taken from this norm
obstruction alone.
\end{proof}

\phantomsection\label{replay:F4-Cup-Higher-ND}
\paragraph{Additional scope of the elementary two-primary search.}
For the 253 other source-open rows of crossing 17--19 (those with
Alexander polynomial not equivalent to \(\Phi_6^2\)), the actual
degree-three presentation was used to compute the integral Smith
form and the deck action. The elementary \((\mathbb Z/2)^4\)
two-primary case occurs in nine rows (allowing additional odd-order
torsion); all nine were non-detecting by the marked double-cover
Betti criterion and persistent norm tests. The other 244 are
outside this elementary-rank-four test. Odd torsion does not affect
the mod-two Bockstein argument: first mod-two cohomology comes
entirely from the two-primary subgroup, and the Bockstein is an
isomorphism when that subgroup is elementary abelian.
No larger elementary fixed-free deck module was found in this scan.

After removing the 20 Friedl--Teichner positive rows in this
non-\(\Phi_6^2\) crossing roster, the remaining 233 rows were also
examined in degree nine. Exactly the same nine rows satisfy the
elementary rank-four criterion, and the deck action on their
mod-two character space still has order three. All nine remain
non-detecting by their actual marked degree-nine Schreier
presentations. The remaining 224 are outside this particular test.

Moreover the source-open high-crossing roster has Seifert genus
at most seven, so its Alexander polynomial degree is at most 14.
For \(j\geq3\) the polynomial \(\Phi_{3^j}\) is irreducible
over \(\mathbb F_2\) of degree
\(\mathrm{ord}_{3^j}(2)=2\cdot3^{j-1}\geq18\).
It cannot divide the mod-two reduction of any such Alexander
polynomial. Thus adding the higher factors \(\Phi_{3^j}\)
to \(t^9-1\) contributes no new two-primary torsion to the
resultant, and the natural quotient maps from higher
\(3\)-power branched covers to degree nine are isomorphisms
on their two-primary groups (when the corresponding branched
covers are rational homology spheres). This is a bound on
the availability of new characters, not a statement about
all possible Casson--Gordon or higher-order defects.
The degree ratio is odd, so the ordinary torsion linking
pairings correspond by multiplication by an invertible
factor, preserving isotropic subgroups.
An established determinant norm remains a norm under
restriction of scalars for a pulled-back scalar character:
field norm sends a product \(f(t)\overline{f(t^{-1})}\)
to the corresponding product in \(s=t^k\); its normalization
factor \(t-1\) maps to a Laurent-unit multiple of \(s-1\).
This argument does not convert undecided lower norms into
proved upper non-detections, nor does it equate the
Casson--Gordon signature constants.

More generally, a fixed-free action of a \(3\)-power deck
group on a finite two-primary group has subquotients in
even-dimensional irreducible \(\mathbb F_2[T]\) modules.
An invariant subgroup therefore has even two-adic order,
and an invariant metabolizer forces the two-adic valuation
of the total group order to be divisible by four.
For an algebraically slice Alexander polynomial this
valuation condition is automatic at these degrees: the
Fox--Milnor product gives a square of resultants whose
two-adic valuations are themselves even, since the
nontrivial residue-field degrees are even.
No new classification is credited to this observation.

\phantomsection\label{replay:12-244-810-Ordinary-Repeated-Genus-Notes}
\paragraph{Consequences for ordinary locally flat genus.}
For $P=12a_{244}$ and $Q=12a_{810}$, the preceding exact signed-sum theorem for the cyclic-exterior genus gives $g_\mathbb Z(2kP)=g_\mathbb Z(2kQ)=2k$. Their ordinary signatures have absolute value two. By the ordinary signature bound and $g_4^{\mathrm{top}}\le g_\mathbb Z$,
\[
g_4^{\mathrm{top}}(2kP)=g_4^{\mathrm{top}}(2kQ)=2k,\qquad
\widehat g_4^{\mathrm{top}}(P)=\widehat g_4^{\mathrm{top}}(Q)=1.
\]
More generally a signed sum of $N$ copies of $P,Q$ in which all ordinary signature signs agree has $g_4^{\mathrm{top}}=N$ when $N$ is even; for odd $N$ the certified interval is $[N,N+1]$. For $12n_{642}$ the exact signed-sum integral formula gives the stable ordinary upper bound $3/2$, while the ordinary signature gives lower bound one. No single-copy ordinary genus interval $[1,2]$ is resolved by these deductions; in particular the irregular-root integral bound for $12n_{549}$ is not an ordinary locally flat genus bound.

\phantomsection\label{replay:FT-Double-Slice-Genus}
\subsection{Doubly slice genus of the new Baumslag--Solitar disk knots}
\begin{proposition}\label{prop:hr-double-slice-upper}
Let $K$ admit a locally flat homotopy-ribbon disk in $B^4$.
Then the locally flat doubly slice genus satisfies
\[
\quad g_{\mathrm{ds}}^{\mathrm{top}}(K)\le g_{\mathbb Z}(K).
\]
Here the genus-one and genus-two assertions use the recent
unknotting theorem of A. Conway~\cite{ConwaySurfaceUnknotting}.
\end{proposition}
\begin{proof}
Glue the disk to a locally flat genus-$g_{\mathbb Z}(K)$ surface in the
other four-ball whose exterior has infinite cyclic group.
For the exterior of the resulting closed surface, van Kampen
gives the pushout of the two exterior groups over the common knot
group. The map from the common knot group to the disk exterior
group is onto and induces an isomorphism on abelianization
(both are generated by a meridian). The map to the surface
exterior group is abelianization, with its meridian generator
possibly inverted. Consequently the pushout is infinite cyclic.
Conway's unknotting theorem for closed locally flat orientable
surfaces in the four-sphere now identifies this closed surface
with the standard unknotted surface of the same genus
(in genus zero one uses Freedman's theorem). Its equatorial
cross-section is the required knot.
\end{proof}

\begin{corollary}\label{cor:ft-double-slice-genus}
The twenty-four FT-certified positive rows have
$g_{\mathbb Z}=1$ and locally flat doubly slice genus at most one.
For the following fourteen rows the latter genus is exactly one:
\begin{center}\small
\begin{tabular}{lll}
\texttt{16n889116}&\texttt{16n911851}&\texttt{18nh\_01862831}\\
\texttt{18nh\_05821889}&\texttt{18nh\_05821890}&\texttt{18nh\_17949441}\\
\texttt{19nh\_001022949}&\texttt{19nh\_006057964}&\texttt{19nh\_048638989}\\
\texttt{19nh\_054018938}&\texttt{19nh\_116757358}&\texttt{19nh\_132552852}\\
\texttt{19nh\_132552853}&\texttt{19nh\_157756816}&
\end{tabular}
\end{center}
The remaining ten have locally flat doubly slice genus in $[0,1]$.
\end{corollary}
\begin{proof}
The native planar diagrams give
$\Delta_K(t)=2t^2-5t+2$ up to a unit for all twenty-four rows.
The degree bound for the algebraic genus
\cite{FellerLewark} and its equality with the integer genus
\cite{FLCyclic} give $g_{\mathbb Z}=1$ (nontrivial Alexander
polynomial excludes zero). Apply Proposition~\ref{prop:hr-double-slice-upper}
to the newly established homotopy-ribbon disks.
For the fourteen displayed rows, the two-fold branched cover
has $H_1\cong\mathbb Z/9$; for the remaining ten, its first
homology is $(\mathbb Z/3)^2$. The actual native cyclic
Wirtinger presentations with meridian-square filling and
a separately computed Seifert symmetrization give exactly the
same Smith entries; the braid marking is independently
checked by planar Reidemeister-II moves. If the first
group were the double branched cover of a doubly slice knot,
it would split as the direct sum of the two half-order first
homology groups of the complementary rational homology balls
in the branched cover of the unknotted sphere. This follows
from Mayer--Vietoris and linking duality
(cf. Livingston--Meier~\cite[Proposition~2.1]{LivingstonMeier}).
The cyclic group of order nine has no such split. Therefore
the displayed fourteen cannot be locally flat doubly slice.
The remaining interval is not a double-sliceness assertion.
\end{proof}
For completeness, if an actual split Alexander module
$A=\Lambda/(t-2)\oplus\Lambda/(2t-1)$ admits both
complementary marked Baumslag--Solitar disk kernels $P,Q$,
the two disk groups may be glued instead: the exterior group
is the quotient of the knot group by the product of the two
normal kernels. Since $P+Q=A$ and both quotients factor through
the metabelian knot group, this exterior group is $\mathbb Z$.
The sphere is then topologically unknotted. This sufficient
test is consistent with the disk classification of
Conway--Powell~\cite[Theorem~1.6 and Remark~1.8]{ConwayPowellRibbon}.
We have not established both kernel certificates for any of
these ten rows; moreover the computation of $(\mathbb Z/3)^2$
alone is not used to assert the integral splitting. Thus the
intervals above remain honest even if other disk groups are
possible. None of these assertions concerns smooth double
sliceness.

\begin{corollary}\label{cor:ft-common-three-residue}
For any signed connected sum of $N$ copies drawn from the ten
FT-positive knots whose double-cover first homology is
$(\mathbb Z/3)^2$, allowing repetitions and concordance inverses,
the integer four-genus is exactly $N$.
\end{corollary}
\begin{proof}
Every such knot has integer genus one. Its Alexander module at
the common maximal ideal $(3,t+1)$ has residue dimension two,
as read directly from the double-cover Smith result (the
factor $t-1$ acts invertibly on the Alexander module).
This dimension is preserved by reflection and reversal and is
additive under connected sum. Hence the usual presentation
lower bound for the integer genus gives $2g_{\mathbb Z}\ge2N$.
Subadditivity and the individual upper bounds give equality.
The actual source PD, Alexander polynomial and marked Smith
certificates are in \path{DG_FT24_Double_Slice_Genus_Replay.zip}\hyperlink{dg-replay-A1293}{\textsuperscript{\scriptsize\sffamily A1293}}.
\end{proof}

\phantomsection\label{replay:FT-Mixed-Signed-Genus}
\begin{theorem}\label{thm:ft-signed-integer-genus}
Partition the twenty-four FT-certified knots of Corollary~\ref{cor:ft-double-slice-genus} according to their symmetrized Seifert form modulo three. Ten have radical dimension two, three have radical dimension one and anisotropic line of value $-1$, and eleven have radical dimension one and anisotropic line of value $1$. For a signed sum $L$ containing $N$ copies from the first class and $m$ copies from the other two, let $s$ be the number of positive anisotropic lines minus the number of negative anisotropic lines, counting concordance inversion by changing the line's sign. Put $h(0)=0,h(1)=h(3)=1,h(2)=2$ on $\mathbb Z/4$. Then, with repetitions allowed,
\[
 g_{\mathbb Z}(L)=N+\frac{m+h(s\bmod4)}2,\qquad
 \widehat g_{\mathbb Z}(L)=N+\frac m2.
\]
\end{theorem}
\begin{proof}
By the integral Seifert reduction, each of the Alexander-degree-two forms is $S$-equivalent to a rank-two form. To see the reduction, whenever the integral matrix has a rational kernel take a primitive integral kernel vector, choose its symplectic partner for the unimodular skew form, and eliminate the associated elementary enlargement; continue until the determinant is nonzero. The resulting rank is the breadth of the Alexander polynomial. The integer genus agrees with the algebraic genus and is invariant under $S$-equivalence (\cite{FellerLewark,FLCyclic}). Algebraic sliceness supplies a primitive self-annihilating vector. In a basis beginning with this vector, the diagonal entry in its position vanishes, the off-diagonal entries have product two, and their difference is $\pm1$. After changing signs, interchanging the isotropic direction if necessary, and adding multiples of the first vector to the second, a model is
\[
 V_a=\begin{pmatrix}0&1\\2&a\end{pmatrix},\quad a\in\{0,1,-1\}.
\]
In detail, for off-diagonal entries $(2,1)$ first reduce the remaining diagonal entry modulo three by the shear; if $a=\pm1$, replace the first vector by $(-1,3a)$ and take the second vector $(0,1)$, which gives off-diagonal entries $(1,2)$. If $a=0$ interchange the basis vectors. Inversion replaces $a$ by $-a$ up to equivalence. Modulo three, $V_a+V_a^T$ is zero for $a=0$ and otherwise has nondegenerate line of value $2a=-a$. Elementary enlargements add hyperbolic planes to the nonsingular part of this symmetrized form and do not change the radical or its Witt class. Exact modular diagonalization of the native matrices gives the stated counts; the certificate records the parameter for each named knot.

For the lower bound, the total symmetrized form has radical dimension $2N+m$ and nonsingular Witt class $s\in W(\mathbb F_3)\cong\mathbb Z/4$, of anisotropic dimension $h(s)$. An Alexander-trivial summand of rank $2r$ has nonsingular, split symmetrized restriction modulo three: its Alexander determinant is $t^r$, so its symmetrized determinant is $(-1)^r$, the split discriminant. Thus its orthogonal complement must contain the full radical and have at least $h(s)$ additional dimensions. The algebraic genus is at least $(2N+m+h(s))/2$.

For the upper bound it suffices to exhibit Alexander-trivial summands in the canonical models. Opposite parameters $(1,-1)$ have a rank-two summand with column vectors $(-1,-1,0,-2)$ and $(-2,-1,1,-1)$. Three equal parameters $1$ have a rank-two summand with columns $(0,1,-1,1,0,-1)$ and $(-1,-1,0,-1,-1,-1)$. Four equal parameters $1$ have a rank-four summand with columns
\[
\begin{pmatrix}
1&-1&-1&-1\\1&-1&0&-1\\0&0&0&1\\0&-1&1&-1\\-1&1&1&1\\1&-1&-1&-1\\1&-1&0&-1\\-1&0&-1&1
\end{pmatrix}.
\]
Direct integral multiplication gives restricted determinants $t,t,t^2$ respectively. In each case the restricted skew form is unimodular, hence the displayed sublattice splits integrally from the ambient lattice and is primitive. The corresponding negative blocks follow by inversion. Pair opposite parameters and group the remaining equal parameters into blocks of four; a remainder of size zero, one, two, or three costs respectively zero, one, two, or two genus. Each $a=0$ copy costs one. This attains the lower bound. Applying the formula to $kL$ and dividing by $k$ proves the stable identity.
\end{proof}

\phantomsection\label{replay:19ns193-Infection}
\subsection{A marked winding-zero satellite among the source-open knots}\label{sec:marked-193}
Let \(K=\texttt{19ns\_193}\). The actual native diagram admits an essential satellite torus with trefoil exterior on its companion side. The marked cut-and-fill certificate identifies the untied pattern with \(R=13n_{469}\), up to mirror and orientation. In particular \(R\) is ribbon, by the family in Manolescu--Piccirillo~\cite[Section~6, Figures~18--19]{ManolescuPiccirilloZeroSurgery} (\(J_5[-1]\)). Here the identification is an actual combinatorial exterior isomorphism, not an Alexander-polynomial match. The satellite winding is zero: the marking below gives both inner boundary slopes height zero after the untied meridional filling; also \(\Delta_K(t)=t^4-3t^2+1\) has no factor \(\Delta_{3_1}(t^w)\) for any nonzero integral \(w\), by degree and direct comparison for \(|w|=1,2\).
The particular orientations of the two exteriors affect only a common sign in the argument.

The prefill pattern exterior has the three-generator presentation and marked words \(\lambda,\delta\) in the accompanying certificate. Here \(\lambda\) is the meridian of the untied infection circle, and \(\delta\) is a complementary core slope, determined up to sign and addition of \(\lambda\). After imposing \(\lambda=1\), the primitive height map on the three generators is \((3,3,-2)\), and \(\delta\) has height zero. Taking the threefold cyclic cover of this filled group gives a first homology with free summand \(\mathbb Z\), and torsion \((\mathbb Z/4)^2\). To compute the torsion and the three lifts of \(\delta\), it suffices to quotient by the lift of any height-one word cubed. Indeed, this class projects to a generator of the free height quotient, and the torsion inclusion is an isomorphism onto the quotient. Quotienting instead by the actual meridian cubed gives the canonical torsion identification with the branched cover. The exact Smith calculations with two independent Schreier spanning trees and two distinct height-one words agree. All three nonzero order-two characters of \(H_1(\Sigma_3(R))\) evaluate on the marked lifts of \(\delta\) with two entries equal to one and the other zero.

Let \(H=H_1(\Sigma_3(R))\cong(\mathbb Z/4)^2\). Reduction modulo two carries the order-three deck map to a fixed-point-free transformation: the invariants of cyclic branched-cover homology vanish here, equivalently \(t-1\) is invertible on the knot Alexander module. A nontrivial deck-invariant metabolizer of order four in \(H\) therefore cannot be cyclic (an automorphism of a cyclic group of order four has order at most two). It must be \(2H\), the unique elementary subgroup of order four. The locally-flat Casson--Gordon sliceness theorem for prime-power covers and characters consequently gives \(\sigma_1\tau(R,\chi)=0\) for every order-two character, including the trivial character. Litherland's satellite formula (as stated in Feller--Miller--Pinz\'on-Caicedo~\cite[Theorem~3.4]{GilmerSatellite}) identifies the homology of the threefold branched cover of the winding-zero satellite with that of \(R\), compatibly with deck transformation. The extra terms in the signature formula are the ordinary Levine--Tristram signatures of the companion at the character values of the three infection lifts. A trefoil has signature of absolute value two at \(-1\), and zero at one. Thus for every nontrivial order-two character
\[
 \sigma_1\tau(K,\chi)=\varepsilon4,\qquad
 \varepsilon\in\{1,-1\}\text{ independent of }\chi .
\]
The same unique invariant metabolizer argument for \(K\) rules out locally-flat sliceness. The native single crossing-change unknotting certificate already provides genus at most one, so \(g_4^{\mathrm{top}}(K)=g_4^{\mathrm{sm}}(K)=1\).

There is a repeated-sum bound, requiring no assertion about primitive order-four characters. For \(n>0\), write \(H_n=H^{\oplus n}\) for the threefold branched-cover homology of \(nK\). If a locally-flat surface of genus \(g\) bounds \(nK\), apply the Gilmer genus theorem in the locally-flat form of Feller--Miller--Pinz\'on-Caicedo~\cite[Theorem~3.3]{GilmerSatellite}, to obtain an orthogonal splitting \(A_1\oplus A_2\), with \(A_1\) presented by a matrix of size at most \(4g\), and a metabolizer \(B\subset A_2\) such that \(A_1\oplus B\) is deck invariant. The direct summands \(A_i\) of the free \(\mathbb Z/4\)-module are free. The rescaled linking pairing
\[
 \beta(\bar x,\bar y)=4\ell(x,y)\pmod2
\]
is a nonsingular deck-invariant pairing on \(H_n/2H_n\). The reduction \(C\) of \(B\) is isotropic and orthogonal to \(\overline{A_1}\); hence the restriction of \(\beta\) to \(\overline{A_1}+C\) has rank at most \(4g\). The group \(W\) of order-two characters annihilating \(A_1+B\) identifies with its orthogonal complement under \(\beta\). The fixed-point-free deck action makes \(W\) an \(\mathbb F_4\)-linear space.

If the projection onto a particular summand \(H/2H\) vanishes identically on \(W\), the full two-dimensional nonsingular coordinate plane is contained in \(\overline{A_1}+C\). Distinct such planes are mutually orthogonal, so there are at most \(2g\) of them. On every other coordinate the projection of the invariant subspace \(W\) is surjective onto the corresponding \(\mathbb F_4\), and a uniformly chosen element has nonzero projection with probability \(3/4\). By additivity of the Casson--Gordon signature and the same sign formula above, the expected absolute signature is at least \(3(n-2g)\). Gilmer's inequality gives absolute signature at most \(6g\) for every member of \(W\), because all classical Levine--Tristram signatures of the winding-zero satellite with ribbon untied pattern vanish. It follows that
\[
 \left\lceil\frac n4\right\rceil\le
 g_4^{\mathrm{top}}(nK)\le g_4^{\mathrm{sm}}(nK)\le n .
\]
The source Rasmussen invariant is \(s(K)=2\) in its recorded orientation, so the smooth bound sharpens to \(g_4^{\mathrm{sm}}(nK)=|n|\) by the genus inequality and additivity. The topological bounds hold replacing \(n\) by \(|n|\) for negative sums. Thus the class has infinite order in both concordance groups and stable genus at least \(1/4\). This is not by itself a certificate of a new independent rank direction in any larger selected family.

\paragraph{A relative rank certificate at crossing cutoff 19.}
The elevenfold pattern calculation gives \(H_1(\Sigma_{11}(R))=(\mathbb Z/199)^2\), with two deck eigenspaces of eigenvalues \(61,62\) (inverse modulo 199). The marked infection lifts, on generators of the two character eigenlines, evaluate in the sequences
\[
 (1,61,139,121,18,103,114,188,125,63,62),\qquad
 (1,62,63,125,188,114,103,18,121,139,61).
\]
The complete evaluation multiset across all 198 nonzero multiples on either line has, respectively, 22,22,44,66,44 entries with 4,6,7,8,9 arguments in the interval \((1/6,5/6)\) modulo one. A trefoil's signature has absolute value two exactly at these arguments and is otherwise zero; there are no endpoint ambiguities at denominator 199.

The untied knot is invertible: its marked ideal triangulation has an actual combinatorial self-isomorphism with peripheral matrix \(-I\). The accompanying replay verifies the combinatorial map on the canonical retriangulation of its native exterior. Orientation is preserved, and the meridian slope is preserved, so the map extends to an orientation-preserving homeomorphism of the pair reversing the knot orientation. Its lift conjugates the deck transformation to its inverse and interchanges the two character eigenlines. A linking form invariant under the deck action pairs the two distinct reciprocal eigenlines nonsingularly and vanishes on either individual line. The slice theorem for \(R\) gives vanishing of \(\sigma_1\tau(R,\chi)\) on the annihilator of an invariant metabolizer, necessarily one of the two lines. The orientation-preserving inversion gives the same vanishing on the other line: it pulls the character back and reverses the Laurent parameter, which leaves the averaged signature at one unchanged. Thus, on either pure line, every nonzero character of \(K\) has signature of one common sign, of absolute value between 8 and 18, by Litherland's formula.

For the fixed old primary rank roster, exact evaluation modulo 199 of every protected Alexander-polynomial factor at 61 and 62 gives no zero. (This includes the named \(\Phi_{12}^2\) and determinant-one nonsymmetric-factor extension.) Hence in the 199-primary elevenfold branched homology of every member of that roster there is no component with either eigenvalue. Here one may work over \(\mathbb Z/199^e\) for a sufficiently large \(e\): \(t^{11}-1\) has distinct linear roots modulo 199, each of which lifts uniquely to a root modulo \(199^e\). The resulting polynomial idempotents split any deck-invariant subgroup. Absence of an eigenvalue after reduction implies absence of its whole lifted-primary component by Nakayama's lemma. By deck invariance of the linking form, the block corresponding to the inverse pair \(61,62\) is orthogonal to every other factor block and is nonsingular. In any proposed slice relation involving a nonzero coefficient of \(K\), this block consists exactly of the indicated copies of \(H_1(\Sigma_{11}(K))\) (with appropriate signs). An invariant self-annihilating metabolizer restricts to a metabolizer in this block. Its annihilator has a nonzero pure eigencharacter, supported on the \(K\) copies. The signatures of its nonzero coordinates all have the same sign, even when the coefficient is negative; the other coordinates give zero. The other selected kernel species have trivial character and zero classical-signature contribution. Additivity contradicts the locally-flat slice theorem. This gives precisely one additional independent topological direction relative to the protected earlier primary roster, after ordinary jump directions have been removed; it also permits prior elimination of any newer double-cover private-prime family for which the determinant-one knot contributes no character or ordinary signature. The smooth determinant-one residual construction already used this knot, so there is no additional smooth rank credit from this argument, and no integral splitting is asserted.

\phantomsection\label{replay:Three-More-Trefoil-Infections}
\subsection{Three further marked trefoil infections}\label{sec:marked-three-trefoil}
The following native source-open knots are winding-zero satellites of a trefoil (possibly mirrored):
\[
\begin{array}{c|c|c|c|c}
K& P(U)& H_1(\Sigma_2(K))&p&\text{marked nonzero order-}p\text{ axis profile}\\
\texttt{18ns\_51}&8_8&\mathbb Z/25&5&(3,2)\\
\texttt{18ns\_52}&10_{35}&\mathbb Z/49&7&(2,5)\\
\texttt{19ns\_101}&12a_{425}&\mathbb Z/81&3&(1,2)
\end{array}
\]
The entries are made using actual native PD triangulations, a verified normal-torus cut, marked transport of the companion longitude to the pattern piece, and explicit torus fillings. The companion pieces are independently combinatorially identified with trefoil exteriors. For \texttt{18ns\_51}, more than one polygon-cell correspondence is possible before filling. Of the two unoriented candidate slopes, only the one giving \(8_8\) has the actual source Alexander polynomial; the other gives \(14a_{12740}\) with a different polynomial. The winding number must be zero by the satellite Alexander formula: for each of the three source Alexander polynomials
\[
(2t^2-2t+1)(t^2-2t+2),\quad
(2t^2-4t+1)(t^2-4t+2),\quad
(2t^2-4t+3)(3t^2-4t+2)
\]
neither \(t^2-t+1\) nor \(t^4-t^2+1\) divides it, and higher winding is excluded by degree.
The marked cyclic-cover calculations use the actual dual-spine relators and peripheral words of the pattern exterior, then impose the untied meridional filling and calculate the lift classes of the complementary core slope. Two independently selected cyclic-cover spanning trees give the same finite tables; the determinant and height-one quotient convention are justified in the preceding subsection. The untied patterns are ribbon: for \(8_8\) one may use Manolescu--Piccirillo~\cite[Section~6, Figures~18--19]{ManolescuPiccirilloZeroSurgery}, and for \(10_{35}\) and \(12a_{425}\) the actual one-band certificates in the replay give a two-component unlink with compatible orientations. The explicit source opposite-sign crossing-change pairs give genus-one upper bounds in all three cases.

For the double cover the homology is cyclic of order \(p^{2a}\), with \(a=1,1,2\), respectively. Its nonsingular linking form has a unique metabolizer, \(p^a H\), and hence every order-\(p\) character of the untied pattern has zero Casson--Gordon signature by the slice theorem. The same linking-form uniqueness holds for each satellite. The satellite formula now yields a nonzero common-sign value of magnitude four on every nontrivial order-five character of the first knot, on four of the six nontrivial order-seven characters of the second knot, and on both nontrivial order-three characters of the third knot. The other order-seven characters contribute zero. The nonzero values occur precisely when both opposite axis evaluations lie in the trefoil's nonzero signature interval. This proves locally-flat nonsliceness in all three cases. In particular both ordinary four-genera equal one. The independent native integral-Seifert calculation also supplies primitive Alexander-trivial summands of ranks 58,54,66, respectively, with restricted determinants \(t^{29},t^{27},t^{33}\). Thus the cyclic-exterior genus equals one in all three cases. The recorded rational Rasmussen invariants are respectively \(-2,-2,2\), so the smooth four-genus of the \(n\)-fold signed repeated sum equals \(|n|\).

For completeness, a common averaging argument bounds the topological repeated-sum genera. In \(H^{\oplus n}\), take the Gilmer orthogonal splitting \(A_1\oplus A_2\), with \(A_1\) generated by at most \(2g\) elements if \(g_4^{\rm top}(nK)\leq g\), and the metabolizer \(B\subset A_2\) as in the cited genus theorem. Since \(H\) is a cyclic group of order \(p^{2a}\), \(A_1\) is free over \(\mathbb Z/p^{2a}\). The nonsingular pairing \(p^{2a}\ell\pmod p\) on the reduction modulo \(p\) restricts to a form of rank at most \(2g\) on \(\overline{A_1}+\overline B\), since \(\overline B\) is isotropic and orthogonal to \(\overline{A_1}\). The annihilator \(W\) of \(A_1+B\) in the order-\(p\) character space has at most \(2g\) inactive coordinates, because each inactive coordinate line lies in the indicated subspace and contributes one to the rank of its restricted pairing. Each active coordinate projects onto all of \(\mathbb F_p\).
All coordinate signature contributions have a common sign; the exact uniform single-coordinate mean magnitudes are \(16/5,16/7,8/3\), respectively. Thus the expected absolute signature is at least \(c(n-2g)\) for those values of \(c\). Gilmer's inequality in degree two bounds it by \(4g\) (the ordinary signatures are zero). We obtain
\[
g_4^{\rm top}(nK)\ge
\begin{cases}
 \lceil4|n|/13\rceil&K=\texttt{18ns\_51},\\
 \lceil4|n|/15\rceil&K=\texttt{18ns\_52},\\
 \lceil2|n|/7\rceil&K=\texttt{19ns\_101}.
\end{cases}
\]
All have infinite order in both concordance groups. There is no inference here from a failed norm obstruction.

\paragraph{Relative topological rank.} The three further marked covers for the rank argument are:
\[
\begin{array}{c|c|c|c|c}
K&m&p&\text{two reciprocal deck eigenvalues}&
\#\text{nonzero trefoil-signature lifts}\\
\texttt{18ns\_51}&11&2113&2049,33&3\text{--}10\\
\texttt{18ns\_52}&7&5279&3184,3689&1\text{--}7\\
\texttt{19ns\_101}&7&2731&1864,2668&1\text{--}7
\end{array}
\]
In each case the entire \(p\)-primary homology is \((\mathbb Z/p)^2\). Each untied pattern has an actual peripheral-marked orientation-preserving combinatorial exterior automorphism with cusp map \(-I\), verified by the exact combinatorial map. This exchanges the two pure eigenspaces. As for the preceding \texttt{19ns\_193} argument, the slice theorem and inversion imply that the untied Casson--Gordon signatures at one vanish on both entire pure character lines. The orbit evaluation of the actual infection lifts then gives the stated strictly positive count on every nonzero scalar multiple, so the satellite pure-line signature always has one common sign. The full spectral check includes all four new satellites, all the protected older primary Alexander factors, and the named \(\Phi_{12}^2\) and \texttt{19nh\_000000055} exceptions. At its chosen reciprocal eigenvalue pair, each of the four satellite classes is the only one with nontrivial homology. The spectral metabolizer argument from the preceding subsection proves that the four corresponding coefficients all vanish in any slice relation relative to that older roster.

The new private double-cover directions may first be eliminated, provided their primes are disjoint from the four determinants' prime support \(\{3,5,7\}\). Their trivial-character contributions from the satellites vanish. Thus the four additional independent directions are topological at cutoff 19 in the no-old-low-kernel accounting. At cutoff 18 the exact complete low-crossing Alexander spectral inventory at \((m,p)=(7,5279)\) has only one exceptional low-knot polynomial, that of the ribbon knot \(10_{35}\). Consequently this block for \texttt{18ns\_52} also gives an independent direction if the older low kernel is retained. For \texttt{18ns\_51}, the chosen prime 2113 shares spectral support with additional low knots, so we make no claim of a cutoff-18 increment with that kernel retained from this particular certificate. The results are relative free-rank statements; no ambient integral splitting or duplicate smooth rank credit is asserted.

\phantomsection\label{replay:Cup-Closed-Metabolizers}
\subsection{A further necessary condition for homology-ribbon disks}
\begin{proposition}\label{prop:cup-closed-metabolizer}
Let $K$ be a knot and $m$ an odd prime power. Suppose that the
$2$-primary group of $H_1(\Sigma_m(K);\mathbb Z)$ is elementary
abelian and write $V=H^1(\Sigma_m(K);\mathbb F_2)$.
If $K$ bounds a locally flat Alexander-homology-ribbon disk
(and hence in particular if it bounds a homotopy-ribbon disk),
there is a deck-invariant self-annihilating subspace of $V$
for its marked linking form that is closed under
$\mu(x,y)=\beta^{-1}(x\smile y)$.
The same assertion holds in the smooth categories.
\end{proposition}
\begin{proof}
Let $W$ be the $m$-fold branched cover of the disk.
It is a rational homology four-ball, because the covering degree
is a prime power. The assumed Alexander-module surjection passes
to the branched-cover first integral homology by the cyclic-cover
specialization exact sequence (with the meridian killed).
Thus $H_1(\partial W;\mathbb Z)\to H_1(W;\mathbb Z)$ is onto.
In the integral long exact sequence of the pair this gives
$H_1(W,\partial W;\mathbb Z)=0$, and so by Poincar\'e--Lefschetz
duality $H^3(W;\mathbb Z)=0$. The universal coefficient sequence
then implies $H_2(W;\mathbb Z)$ is torsion-free; its rationalization
is zero, hence it vanishes. The $2$-primary part of $H_1(W;\mathbb Z)$
is itself elementary as a quotient of that of the boundary.
Consequently the Bockstein $\beta_W:H^1(W;\mathbb F_2)\to
H^2(W;\mathbb F_2)$ is an isomorphism (the universal coefficient
sequence identifies both dimensions with the elementary
$2$-primary rank, and no nonzero character lifts to $\mathbb Z/4$).
The image $L$ of restriction on $H^1(W;\mathbb F_2)$ is precisely
the character annihilator of the kernel of the boundary
homology surjection. Linking duality and the rational homology
ball exact sequence make it self-annihilating; it is
deck-invariant because the deck action extends over $W$.
For $x,y\in L$ take extensions $\widetilde x,\widetilde y$ to $W$.
The class $\beta_W^{-1}(\widetilde x\smile\widetilde y)$
restricts to $\mu(x,y)$ by naturality, proving closure.
\end{proof}
This is not an obstruction to arbitrary locally flat sliceness
without the boundary homology-surjectivity hypothesis. In particular
a character that extends to a higher cyclic coefficient group
need not extend as a mod-two character. For a self-annihilator,
closure is equivalently vanishing of the triple cup product on
that subspace. Related triple-cup obstructions to embeddings in
four-spheres use additional hypotheses; see Niu~\cite{NiuTripleCup}
for an odd-prime setting. Here we use closure only for a
homology-surjective disk-cover filling.

\phantomsection\label{replay:Cup-Higher-Prime-Nondetection}
\paragraph{Degree-seven and degree-thirty-one tests.}
On the frozen 462-row source-open checkpoint, the resultant and finite-field Alexander screen selected the potential higher-rank elementary two-primary cases at degrees 3,5,7,31. Actual integral Smith forms exclude 14 tested cases from this elementary scope (12 at degree 3 and two at degree 5). Eleven actual degree-seven cases have elementary rank six; one, \texttt{19nh\_029859281}, has elementary rank ten at degree 31. For every eligible case, the actual marked pairing and deck action give exactly two invariant isotropic half-dimensional character subspaces. The exhaustive enumeration is reproduced with a second oriented Wirtinger and reverse-sheet Schreier presentation. Seven of the degree-seven cases have one cup-nonclosed candidate, but that same candidate is already excluded by the persistent norm obstruction; each of the remaining cases has a norm-compatible survivor. Thus the cup-closure test does not complete a new exclusion here.

For degree 31 each candidate is a single nonzero deck orbit. Both are cup-closed. The original full rational polynomial determinant calculation exceeded its time cap; rather than classify a timeout as non-detection, we computed the exact sign-character Fox determinants by sparse unit-pivot elimination followed by fraction-free polynomial Bareiss elimination over $\mathbb Z[t]$. The normalized determinants for the two candidates are, up to monomial and nonzero scalar,
\[
\begin{split}
p(t)={}&t^8-6510672t^7+203767237020t^6-2559434668432048t^5\\
&-235052538741374266t^4-2559434668432048t^3\\
&+203767237020t^2-6510672t+1,\\
q(t)q^*(t),\quad &q(t)=t^4-56976t^3+4145518t^2-12864t+1.
\end{split}
\]
Here $q^*(t)=t^4q(t^{-1})$. The first polynomial is irreducible over the rationals and over each of the three quadratic subfields of the $2$-power cyclotomic tower, so it is a persistent self-reciprocal odd factor. The second is a norm. For the independent marked presentation the full unnormalized determinant degree bound is 18, and the exact determinant agrees up to a fixed sign at all 19 integer arguments $0,\ldots,18$ (with the degree bound checked directly from the Fox matrix). Thus polynomial equality is certified without relying on the same determinant algorithm. The degree-seven replays likewise agree with all 22 earlier exact normalized rational determinants. One cup-closed and norm-compatible invariant candidate survives in the degree-thirty-one case. The test is therefore inconclusive for sliceness and for the two ribbon conditions, not a positive disk result. The actual cover and finite computations, including the original time-budget failures, are archived in \path{DG_Cup_Higher_Prime_ND_Replay.zip}\hyperlink{dg-replay-A1241}{\textsuperscript{\scriptsize\sffamily A1241}}.

\phantomsection\label{replay:Z4-Phi6-Q3-Full-ND}
\paragraph{A complete local-form non-detection at the elementary character
of the \((\mathbb Z/4)^2\) third-cover cases.}
For the remaining 94 source-open \(\Phi_6^2\) knots of crossings 17--19
whose third cyclic branched cover has \(H_1\cong(\mathbb Z/4)^2\),
the actual native Schreier presentation has an order-three fixed-free
deck action. The relation \(T^2+T+1=0\) holds since \(T^3=1\) and
\(T-1\) is invertible on the Alexander-module quotient. Thus \(H_1\)
is a module over \(\mathcal O=(\mathbb Z/4)[T]/(T^2+T+1)\);
it is free of rank one: modulo two it is a one-dimensional
\(\mathbb F_4\)-module, and a lift of a nonzero vector generates
by Nakayama's lemma (or elementary lifting), with both source and target
of order 16. Consequently the only order-four invariant subgroup
is \(2H_1\), automatically isotropic because \(4\lambda=0\).
Its annihilator consists of the order-two characters, and the
three nonzero characters form one deck orbit.

The reduced twisted Alexander polynomial for a nonzero character
was computed in each such orbit from the native marked cyclic exterior,
and independently repeated using an alternate oriented Wirtinger and
Schreier presentation and Fox determinant algorithm. All 94 are norms
already over \(\mathbb Q\). More precisely, the only self-reciprocal
irreducible factor in each reduced polynomial is \(t-1\) with
exponent two; every other factor occurs in a non-self-reciprocal
pair with its reciprocal and with equal exponent.

We explain why this particular polynomial conclusion gives the full
twisted Blanchfield non-detection for these characters, rather than
a general inference from a norm. Let \(E\) be the third cyclic
cover of the knot exterior, \(Y\) its branched filling and \(N\)
its zero-surgery filling, with coefficient ring
\(R=\mathbb Q[t^{\pm1}]\) and unitary involution \(t\mapsto t^{-1}\).
Normalize the integral height so that the marked lifted meridian
\(\mu\) has height one; the preferred lifted longitude \(\ell\)
has height zero and trivial Alexander-module class, as follows
by lifting the Seifert longitude to the infinite cyclic cover.
The character comes from \(H_1(Y)\), so kills \(\mu\);
it also kills \(\ell\). Consequently the actual peripheral
coefficient holonomies on the torus \(T\) are \(t,1\),
respectively. The core of the zero-filling solid torus is represented
by \(\mu\) and has holonomy \(t\), not holonomy \(1\).
Its twisted homology is \(H_0=R/(t-1)\), \(H_1=0\);
the twisted torus homology has \(H_0=H_1=R/(t-1)\),
\(H_2=0\), with \(H_1\) represented by \(\ell\).
The inclusion on \(H_0\) from the torus into the filling solid torus
is an isomorphism.

Since the character is nontrivial on \(H_1(Y)\), some height-zero
loop has character \(-1\). Indeed, subtract a suitable power of the
height-one lifted meridian from a representative of a nontrivial
character value; this does not change its character. Therefore
\(H_0(E;R)=H_0(N;R)=0\), since the corresponding augmentation
relation has invertible scalar \(-2\). The nonzero twisted
determinant gives torsion \(H_1(E;R)\); over \(\mathbb Q(t)\)
the torus and filling solid torus are acyclic, so \(H_1(N;R)\)
is torsion as well. Poincar\'e duality and the universal
coefficient exact sequence imply \(H_2(N;R)=0\):
its conjugate dual group \(H^1(N;R)\) is zero since
both \(H_0(N;R)=0\) and
\(\operatorname{Hom}_R(H_1(N;R),R)=0\).
The Mayer--Vietoris sequence for the actual zero filling
then gives the short exact sequence
\[
0\longrightarrow R/(t-1)\longrightarrow H_1(E;R)
\longrightarrow H_1(N;R)\longrightarrow 0.
\]
Here the first map is induced by inclusion of the
twisted longitude class. The Wada determinant divided by its
meridian denominator is the order of \(H_1(E;R)\), since
\(H_0(E;R)=0\). The additional factor \(t-1\) in the
reduced convention is precisely the above Mayer--Vietoris factor.
Thus the computed reduced polynomial is the actual order of
the closed zero-filling module.

The closed unitary Blanchfield form is nonsingular
by Poincar\'e duality and the coefficient Bockstein,
since the rational-function homology is zero.
The primary summands for each non-self-reciprocal factor
pair nonsingularly with the reciprocal summand and have
zero restricted pairing individually, so one of each pair
is a metabolizer for that pair. The remaining \((t-1)\)-primary
module has total local length two. It is either cyclic of
length two or a sum of two length-one modules.
In the cyclic case multiplication by \(t-1\) gives an isotropic
submodule of half-length, hence a metabolizer.
In the split case use the anti-invariant uniformizer
\(\pi=t-t^{-1}\), which is a unit multiple of \(t-1\)
in the local ring at \(t=1\).
Multiplying the linking pairing by \(\pi\) and reducing to
the residue field \(\mathbb Q\) gives a nonsingular
skew-symmetric two-dimensional form: conjugation is
the identity on the residue field, while \(\bar\pi=-\pi\).
Such a form has an isotropic line of half-dimension.
Its corresponding length-one submodule is a metabolizer.
This proves that the full twisted Blanchfield form is
metabolic for the unique nontrivial order-two character orbit
in all 94 rows.

For the same \(\Phi_6^2\) knots the higher \(3\)-power
branched-cover homology quotient is unchanged; the natural
quotient maps are actual isomorphisms by equality of resultant
orders, and their odd degree scales the ordinary linking
pairing by an invertible factor. Thus the invariant character
plane and its order-two characters are precisely pullbacks.
The restriction-of-scalars twisted Blanchfield transfer
proposition applies to the corresponding zero surgeries,
so the pulled-back nontrivial order-two forms are also
metabolic in every higher \(3\)-power degree.
This conclusion concerns these full twisted Blanchfield forms.
It neither establishes sliceness nor determines Casson--Gordon
absolute signature constants. Those constants can still be
nonzero even when all of these local linking forms are metabolic.

\phantomsection\label{replay:8-20-Positive-Control}
\paragraph{A known ribbon control for the non-elementary third-cover test.}
The standard ribbon knot $8_{20}$ has Alexander polynomial
$\Phi_6^2$. Its actual oriented census PD gives first homology
$\mathbb Z/9$ for the second cyclic branched cover and
$(\mathbb Z/4)^2$ for the third and ninth.
For the single nonzero order-two character deck orbit of the
third cover, the reduced twisted Alexander polynomial is
$(t-1)^2$, a norm. Thus this known positive control exhibits
the same non-detection pattern as the non-elementary
third-cover cohort, not a failure of the obstruction theorem.
Neither the shared Alexander polynomial nor these cover groups
establish that unknown knots are ribbon or have the same integral
Alexander module. The actual marked Fox replay is
\path{DG_820_Phi6_Positive_Control_Replay.zip}\hyperlink{dg-replay-A1186}{\textsuperscript{\scriptsize\sffamily A1186}}.

\phantomsection\label{replay:Rational-Private-Improvement}
\subsection{Improved rational-knot kernel selection}
The private-prime argument of the preceding rational-knot rank certificate permits replacing, not merely enlarging, the private family. On the same independently verified signed jump kernel and the same graph-row support, let $P$ be a selected private family of cardinality $k$, let $a$ be the exact rational rank of its image under the graph coordinate map, and let $b$ be the already certified graph rank on the actual signed jump kernel. The bound $k+\max(0,b-a)$ follows by projecting the graph image to the quotient by the image of $P$. In particular maximizing $k$ alone is not the objective. We keep the protected valuation-two singleton groups when used and choose new valuation-one families only where every self-negative dilation and pairwise signed dilation is incompatible in the exact tolerance-two test. The largest-prime elimination proof then applies without a new hypothesis. For every final family the checker verifies the full kernel's support and absence of unit-circle roots, repeats the lens-profile tests by exact cyclic convolution over the integers, and computes $a$ by rational elimination. It also checks the previous graph-rank certificate $b$ by reference to its exact frozen roster. No maximum of the finite optimization problem is claimed.

\begin{center}\small
\begin{tabular}{r|rrrr|rr}
cutoff & $k$ & $a$ & old kernel & new kernel & old rational top rank LB & new rational top rank LB\\\hline
12&30&12&34&35&260&261\\
13&50&26&69&71&549&551\\
14&117&78&153&157&1113&1117\\
15&227&158&309&322&2345&2358\\
16&498&376&676&694&4755&4773\\
17&914&714&1337&1365&9893&9921\\
18&1921&1552&2705&2762&20031&20088\\
19&3366&2792&5045&5131&41022&41108
\end{tabular}
\end{center}
These are lower bounds for the subgroup generated by the two-bridge knots. The exact smooth ranks and two-torsion counts from Lisca's classification do not change. In particular these increments are not added again to the larger census rank bounds: the unrestricted, protected-primary kernel selection is a separate rank calculation requiring its own overlap audit. The exact replacement selection, independent checker, and frozen graph inputs are in \path{DG_Rational_Private_Replacement_Replay.zip}\hyperlink{dg-replay-A1697}{\textsuperscript{\scriptsize\sffamily A1697}}.

\phantomsection\label{replay:3113244-CG}
\begin{proposition}\label{prop:3113244-cg}
The knot \texttt{19nh\_003113244} is not locally-flat slice. Both its ordinary four-ball genera and its algebraic genus are one. Its smooth repeated-sum genus is $g_4^{\mathrm{sm}}(nK)=|n|$, and
\[
  g_4^{\mathrm{top}}(nK)\geq\lceil |n|/6\rceil.
\]
In particular it has infinite order in both concordance groups.
\end{proposition}
\begin{proof}
In the recorded native PD, crossing changes at the zero-based crossings 2 and 5 have opposite signs and yield the unknot, verified by planar Reidemeister simplification. Tubing the two oppositely-signed double points gives a smooth genus-one surface. The primitive Alexander-trivial sublattice certificate gives $g_{\mathbb Z}\leq 1$; the lower bound follows once nonsliceness is shown.

Insert disjoint crossing circles at those two switches on the unknot, with the signed surgery slopes $+1$ and $-1$ giving the original knot. The six lifts of the circles to the threefold cyclic branched cover of the unknot, with the lifted surgery slopes, give an actual surgery diagram of $\Sigma_3(K)$. The dual cusp cellular calculation identifies the meridian over the branch cusp with $3\mu$ and each lifted crossing-circle cusp with its marked base meridian and longitude. A separate reconstruction from the literal augmented PD and cover permutations verifies the integral linking matrix, not just its Smith invariants. The exact peripheral map to the recorded 251-crossing six-component PD has cusp permutation $(4,1,0,2,3,5)$ and identity matrix on every cusp, preserving orientation. In that PD's ordering the surgery matrix is
\[
G=\begin{pmatrix}
-5&2&3&-4&2&1\\2&-5&-4&1&2&3\\3&-4&-3&2&1&2\\-4&1&2&-3&3&2\\2&2&1&3&-5&-4\\1&3&2&2&-4&-3
\end{pmatrix}.
\]
Its Smith invariants are $(1,1,1,1,4,4)$, so $H=H_1(\Sigma_3(K))\cong (\mathbb Z/4)^2$. The action of $t$ on $H/2H$ is fixed-point-free: the Alexander-module quotient for a threefold branched cover has $t-1$ invertible (the Alexander relation is normalized at $1$). It is therefore an irreducible order-three action on $\mathbb F_2^2$. A deck-invariant order-four metabolizer must equal $2H$: if cyclic it would have a nonzero one-dimensional invariant reduction modulo 2; if elementary it equals $H[2]=2H$. The three nonzero characters of order two are precisely all the nonzero characters annihilating $2H$.

The signed surgery calculation gives the following defects and nullities for all three vectors in the kernel of $G\bmod 2$:
\[
\begin{array}{c|rr}
\chi&\sigma(\Sigma_3(K),\chi)&\eta\\\hline
(0,1,1,0,1,1)&-3&0\\
(1,0,0,1,1,1)&-3&0\\
(1,1,1,1,0,0)&-3&0
\end{array}
\]
The zero-character components are restored by the marked relative cobordism calculation, not discarded. The nonzero sublink signature is five; the intermediate surgery character defect is $-3$. In the relative step the ordinary form is $\bigl(\begin{smallmatrix}-6&-4\\-4&-2\end{smallmatrix}\bigr)$ and the character form is $\frac1{12}\bigl(\begin{smallmatrix}-17&\pm13\\\pm13&7\end{smallmatrix}\bigr)$; both have signature zero. In particular the latter has exact pivots $-17/12$, $24/17$. The final character nullity is zero. Recomputing each character by the original (unaccelerated) formula gives the same three values. By the usual Casson--Gordon slice theorem and the comparison theorem for the averaged signature of $\tau(K,\chi)$ at $1$ (Miller~\cite[Theorem~2.3]{MillerCG}), $|\sigma(\Sigma_3(K),\chi)-\sigma_1^{\rm av}\tau(K,\chi)|\leq\eta+1$. This applies to odd prime-power covering degree three and prime-power character order two. Each nonzero order-two character has $\sigma_1^{\rm av}\tau(K,\chi)\leq-2$ in the chosen convention, contradicting the vanishing required by a locally-flat slice disk. Reversing the global signature convention reverses every sign, not the obstruction.

For completeness the repetition estimate uses the genus version of the same theorem. Suppose a locally-flat genus $g$ surface bounds $nK$, with $n>0$. The Gilmer decomposition has nonsingular summand $A_1$ generated by at most $4g$ elements and complementary linking summand with metabolizer $B$; $W=A_1\oplus B$ is deck invariant. The rescaled mod-two linking form on $H^n/2H^n$ is nondegenerate alternating, and $A_1$ is a free direct summand over $\mathbb Z/4$. Write $C$ for the reduction of $B$ modulo 2; it is isotropic and orthogonal to the reduction of $A_1$. Hence the restriction of the rescaled mod-two form to the image of $W$ has rank at most $4g$. The order-two subgroup $B[2]$ need not itself be deck invariant in this formulation; the subgroup of characters annihilating $W$ can be identified with $B[2]$ by the full linking form. Thus it is deck invariant. A coordinate that vanishes on this subgroup has its entire rank-two mod-two coordinate plane contained in the image of $W$ (use $(B[2])^\perp=W+2H^n$). There are at most $2g$ such coordinates. On every other coordinate the image of this character subgroup is the whole $\mathbb F_4$, by deck invariance. A uniform random character therefore has nonzero value with probability $3/4$ at each of at least $n-2g$ coordinates. By additivity, the averaged signature at $1$ of $\tau(nK,\chi)$ for each such character is nonpositive, and the expected magnitude is at least $2(3/4)(n-2g)$. Gilmer's genus inequality bounds its magnitude by $6g$. Thus $6g\geq\tfrac32(n-2g)$ gives $g\geq n/6$. The negative multiples follow by reflection. The smooth bound is sharp for every multiple by the known $\tau=1$ of the oriented knot and the genus-one surface.
\end{proof}

\phantomsection\label{replay:3113244-Regular}
\begin{corollary}\label{cor:3113244-regular}
For \texttt{19nh\_003113244}, the stronger estimates are
\[
g_4^{\rm top}(nK)\geq \lceil |n|/4\rceil,\qquad
g_{4,\rm st}^{\rm top}(K)\geq 1/4.
\]
\end{corollary}
\begin{proof}
Retain the branch axis in the same exact crossing-circle cover. The marked 351-crossing seven-component planar diagram represents the threefold cover of zero surgery, with framing matrix $G\oplus(0)$, axis component 4 in the PD ordering, and first cusp permutation $(4,0,5,1,6,2,3)$. The circle cusp maps are $I_2$ and the axis map is $-I_2$, so orientation is preserved and the zero slope is unchanged. The homology is $(\mathbb Z/4)^2\oplus\mathbb Z$. For the order-two character extended by sending the lifted meridian to $-1$, the PD labels are $(0,1,1,0,1,1,1)$. The exact direct surgery defect is $-4$, with nullity zero. The omitted colors are restored by the relative cobordism: its ordinary form is the preceding signature-zero form, while its twisted form is
$\bigl(\begin{smallmatrix}-2/3&4/3\\4/3&10/3\end{smallmatrix}\bigr)$, with pivots $-2/3$ and $6$, hence also signature zero. The same direct result is independently obtained at the primitive fourth, eighth, sixteenth and thirty-second roots of unity for the height variable, using the actual full-axis PD.

The two independently computed native cyclic Fox numerators for the order-two character agree up to units and are $(t-1)^2$. The deleted meridional block is invertible for $t\ne 1$; the peripheral torus and zero-filling solid torus are acyclic there. Consequently the closed twisted-module support has no other unit-circle root. In the bounding construction of the Casson--Gordon intersection pairing, the generic twisted matrix represents, up to sign and metabolic forms, the boundary Blanchfield form; away from the torsion support its signature defect equals the finite-height defect (compare \cite[Lemma 4.17 and Proposition 4.18]{BCPII}). Hence the computed value $-4$ at $-1$ equals the constant regular signature near $1$ and the averaged $\tau$-signature at $1$. Deck invariance gives this value for all three nonzero order-two characters. The character support argument of the preceding proposition therefore strengthens the expected magnitude from $\frac32(n-2g)$ to $3(n-2g)$. The genus inequality $6g\geq3(n-2g)$ gives the stated bound.
\end{proof}

\phantomsection\label{replay:Source946-27-Crosswalk}
\paragraph{Further marked Casson--Gordon decision.}
The preceding proof for \texttt{19nh\_003113244} adds one further direct
locally flat nonsliceness decision in the frozen original 1,429-row
cohort, independently of the older Alexander norm non-detection.
The new tally is 834 direct plus 112 transferred nonslice decisions,
totaling 946, all of exact topological four-genus one; 27 positive
locally flat slice decisions and 456 still undecided. The remaining
Seifert-genus distribution is $(42,78,157,126,51,2)$ in genera two
through seven. This row was already smoothly nonslice in D--G and
is outside the current slice--ribbon candidate registers. The source
identifier reconciliation is replayed in
\path{DG_Source_Census_Crosswalk_946.zip}\hyperlink{dg-replay-A1823}{\textsuperscript{\scriptsize\sffamily A1823}}.

\phantomsection\label{replay:21904-Mobius-ND}
\begin{proposition}
For the recorded nonorientable band on \texttt{19nh\_000021904}, the resulting marked surgery description is
\(\Sigma_2(K)=S^3_{-1}(J)\). Both ordinary and involutive correction terms of this integral homology sphere vanish.
\end{proposition}
\begin{proof}
The band movie to the unknot and its degree-two crossing-circle cover are the previously recorded nonorientable band witnesses (not orientable slice-disk movies).
We retained the lifted meridian and annulus longitude through the filling construction. All twelve exterior records (six band movies, two lifts) have annulus framing $-1$ relative to the preferred longitude. The exact signed peripheral matrices for the recovered 23-crossing planar diagram identify its exterior with the marked exterior in the first successful drawing replay. The maps preserve the meridian up to simultaneous sign and have determinant $+1$; the extra longitude multiple is due to the temporary filling basis and is removed by taking the homologically trivial longitude. In particular the minus sign in the surgery coefficient is not inferred from the Alexander polynomial.
The associated surgery knot has genus three, and we use its mirror, reducing to positive coefficient one by orientation reversal.

The computed reduced knot Floer axis complex of $-J$ has 41 generators. Write $A_0^-=C\{i\leq0,j\leq0\}$, with unknot-normalized grading. Every generator of this summand has grading at most zero. Its grade-zero corner consists of seven generators, all with $i=j=0$. On a reduced complex the differential has no constant term; the grading inequalities rule out any missing mixed differential term from these seven generators in the full complex. The kernel has dimension three. In the hat complex, adjoining their images to the boundary matrix increases its rank from five to six. Hence the ordinary tower begins in degree zero, equivalently $V_0(-J)=0$.

For the involutive test we do not select an arbitrary conjugation map. Reducing modulo $UV$ gives 313 grading-allowed binary coefficients for a skew-equivariant map. The linear chain equation has rank 172. Its entire solution space projects to a 23-dimensional subspace of the seven-by-seven corner matrices. The actual map therefore projects into this finite subspace. Reduction modulo $(U,V)$ makes every term of a chain homotopy vanish, and the actual square equation becomes $I^2=1+\Phi\Psi$ on the corner. There are exactly 768 allowed matrices after this equation is imposed, out of $2^{23}$ candidates. For each one at least one of the four grade-zero cycles with nonzero hat image is fixed. This is verified by exhaustive binary matrix multiplication, with the corner projection independently constructed by elimination. The actual involution thus fixes a non-torsion cycle in grade zero: the equality is exact on this corner because all other possible positive monomial contributions are ruled out by the grading. The involutive tower characterization gives $\underline V_0(-J)=0$. In the upper tower characterization, the maximum possible degree is at most one since $A_0^-$ has no positive degree; its correction grading has the ordinary even parity and is at least the ordinary grading zero. It is therefore zero as well, so $\overline V_0(-J)=0$. Applying the integer coefficient-one case of the rational involutive surgery formula of Hendricks--Hom--Stoffregen--Zemke (Proposition 1.7), and the ordinary formula, proves the assertion after reversing orientation.
\end{proof}
This is a non-detection by the three correction terms; neither a smooth homology-ball filling nor sliceness of the original knot follows. The other diagram search for the surgery knot did not certify a ribbon disk. The diagram and orientation markings, Floer axis data, exact kernel projections, and exhaustive corner enumeration are retained separately.

\phantomsection\label{replay:17nh497-CHL-ND}
\begin{proposition}
For the two marked joint derivatives of \texttt{17nh\_0000497} in the previously recorded genus-two normal Seifert surface, both CHL absolute Haar means are exactly one. In particular neither branch is excluded by this derivative-signature criterion.
\end{proposition}
\begin{proof}
Both pinned rational Lagrangians were previously realized by marked disjoint polygonal curves. Their drilled exteriors are the ten- and seventeen-tetrahedron manifolds with signatures
\texttt{kLLLLQPkbdfghihjjijdwugkcraurh} and\linebreak[4]
\texttt{rLLzvALLPMQQcceejhikkpmq}\allowbreak \texttt{npnoqpqiiajvfhixitogknig}\allowbreak \texttt{q}.
Both have generic Alexander nullity zero, as certified by the original Fox maximal minors. For an algebraically split two-component link, the primitive null-homologous slope of each torus in the exterior is intrinsically the preferred longitude. Thus even when a new presentation of the exterior does not retain the original meridians, its zero-surgery manifold is identified by an exact peripheral map preserving these slopes. The free abelianization changes by an integral unimodular matrix, which preserves Haar measure on the character torus. Therefore the absolute Haar mean can be computed in any algebraically split link presentation of the marked exterior (orientation reversal only reverses the sign). This is not an inference from an unmarked link name.

The first exterior has an exact canonical combinatorial isometry to the literal diagram of \texttt{L14n10047}, whose linking matrix is zero. The two peripheral maps are retained; they send the primitive homological kernels of the cusp inclusions to the standard longitudes. In the intrinsic free coordinates $(x,y)$, the common factor of the nonzero maximal Fox minors, up to units, is
\[
(x-1)(x+1)^2(y-1).
\]
The exact minors themselves, up to units, have remaining factors $y-1$ or $x-1$. Thus off the displayed support the multivariable signature is locally constant. In the two open chambers of the character torus cut by $x=\pm1$ and $y=1$, complex conjugation interchanges the chambers. Exact colored-signature matrices over the fifth cyclotomic field give signature $1$ and nullity zero on one chamber, and the conjugate gives the same value. The integral is therefore one, up to orientation.

For the second exterior, a literal two-component link diagram was recovered by simultaneously filling slopes $(1,-1)$ and $(1,0)$ in the recorded basis, obtaining the three-sphere by exact sphere recognition, and then undoing the fillings in the new meridional basis. The 30-crossing link diagram has zero linking matrix and is verified by a canonical combinatorial isomorphism with cusp permutation $(1,0)$ and maps $I_2,-I_2$. The intrinsic meridian/longitude identification follows as above. The common Fox factor in intrinsic coordinates is
\[
(x+1)^2(y-1)(xy^2-1).
\]
The two PD meridians have intrinsic abelianization rows $(1,2)$ and $(0,1)$. Let their arguments be $(a,b)\in(0,1)^2$, normalized by $2\pi$. The last two factors correspond to the excluded coordinate circles; the first has zeros precisely on $a-2b\in\mathbb Z+1/2$. These three parallel lines cut the open square into four chambers. For each chamber the exact colored matrix at order eleven has signature $-1$ and nullity zero, with respective meridian labels $(1,10),(2,6),(9,5),(10,1)$. Hence the mean is $-1$, up to orientation. The possible set of singular characters lies in a finite union of circles and has measure zero. No numerical quadrature or unresolved small eigenvalue is used in either mean.

The CHL genus-two bound for the slice-disk Lagrangian, given full rank-two coefficient image and generic nullity zero, is $|\rho_0^f(J)|\leq1$. Both computed absolute means equal the boundary value, so the criterion gives no exclusion, even though neither mean vanishes. No assertion of sliceness follows.
\end{proof}

\phantomsection\label{replay:Smooth244-Proof}
\subsection{A real gauge-theoretic obstruction for \(19ns\_244\)}
\begin{proposition}\label{prop:244-real}
The knot \texttt{19ns\_244} has smooth four-ball genus one and infinite order in smooth concordance. For each $m\ge2$, its smooth four-ball genus under repetition is at least the positive periodic integer $A(m)$ defined below. Its locally flat sliceness remains undecided by this obstruction.
\end{proposition}
\begin{proof}
Let \(J\) denote the census knot \(19ns\_244\). Up to mirror and orientation,
\(J=P(E)\), where \(E=4_1\) and \(P\) is the winding-two pattern whose
axis-pattern link is the literal PD of \(L6a1\):
\[
(5,1,6,4),(1,5,2,12),(9,3,10,2),(3,9,4,8),(11,6,12,7),(7,10,8,11).
\]
The axis is cusp zero of the native link exterior. Neither a numerical volume
comparison nor an unmarked normal torus decomposition suffices for this
identification. The companion longitude and meridian are transported in
the actual normal torus cellulation through seventeen marked boundary
moves, giving respectively the axis meridian and longitude up to sign;
the simultaneous basis is unimodular, with no framing shear. Independent
combinatorial isomorphisms of the resulting marked pieces identify the
companion with the figure-eight exterior and the pattern with this
literal axis-pattern exterior. The accompanying full gluing packet
contains the native diagram, normal coordinates, chain representatives
and those finite moves. The pattern has unknot closure and winding
number of absolute value two. Thus either orientation or reflection
in identifying the census's underlying knot is harmless below. The pattern exterior is hyperbolic (the marked $L6a1$ link exterior), whereas the $(2,1)$-cabling pattern exterior is Seifert fibred. In particular this is not the figure-eight cable studied in the cable-family theorem of Kang--Park--Taniguchi~\cite{KPTRealCables}. Rather, the marked surgery and signed annulus calculations below verify the hypotheses of their general real gauge-theoretic obstruction for a different winding-two satellite. The pattern itself was previously drawn and studied as a squeezed nonbraided winding-two pattern by Eldridge~\cite[Example~5.2 and Figures~6--7]{EldridgeBraidedSatellites}; that observation is distinct from the present marked census identification and the real gauge obstruction.

\paragraph{Signed twist calculation.}
Write \(\mu_A,\lambda_A\) for the axis meridian and preferred longitude.
The complementary solid torus has meridian \(\lambda_A\) and longitude
\(\mu_A\), up to simultaneous orientation. Filling the axis along
\(\mu_A+n\lambda_A\) identifies this solid torus with the standard unknotted
solid torus by a meridional twist of exponent \(-n\): indeed the new
filling longitude \(\lambda_V+n\mu_V\) is sent to \(\lambda_V\).
Here a positive twist convention is fixed by the right-handed
two-strand braid, so filling \(1/n\) realizes negative \(n\) full twists.
This is also checked by the marked \(L4a1\) cable-axis control:
the exponents after filling \(n=10,-10\) have absolute values \(19,21\),
respectively, as required for \(T_{2,1-2n}\).

Let \(P^*\) be the reflected pattern, and \(Q\) the result of applying
negative ten full meridional twists to \(P^*\) and closing on the unknot.
Reflection exchanges positive and negative twists. Thus \(Q\) is the
mirror of the result of actual \(1/(-10)\) surgery on axis cusp zero
of the literal link above. In the accompanying replay, that actual
filling gives a knot exterior with an orientation-preserving
combinatorial isomorphism to the rational-tangle numerator closure of
\(59/20\); the preserved meridian is \(\pm(1,0)\), and the old pattern
longitude differs from the new preferred longitude by \(40\) meridians.
All four canonical triangulation maps have local orientation sign
\(+1\). The direct literal rational diagram has signature \(-18\) by
two integer inertia calculations, calibrated against the positive
trefoil's \(-2\). Hence \(Q\) is a two-bridge knot with signature
\(+18\), and its double branched cover is a lens space. For comparison
the opposite literal filling \(1/10\) has signature \(+20\), not
\(+18\); it is not used in the obstruction. The source diagram of
\(19ns\_244\) has signature zero by both exact methods.

\paragraph{Satellite annulus.}
Use the negative-twist annulus from the figure-eight to the unknot in
\(X=2\mathbb{CP}^{2}\setminus(\mathring B^{4}\sqcup\mathring B^{4})\)
constructed by Kang--Park--Taniguchi~\cite[Section~2.1, Figure~1 and Proposition~2.1]{KPTRealCables}. The two twisting disks have algebraic
intersection numbers \(1,3\) with the annulus, whose relative class is
\((1,3)\). Trivialize its oriented normal disk bundle using the incoming
zero framing. The outgoing framing is shifted by \(-10\) (the sum of
the negatives of the squares of these intersection numbers).
In this tubular neighborhood, replace the core annulus by the product
of the pattern \(P^*\) and the interval, using the product framing.
This gives a smooth embedded annulus \(S\) from \(P^*(E)\) to \(Q\).
It has relative class \(\pm(2,6)\); one sees this by projecting to
the core annulus with degree the winding number. The incoming and
outgoing identifications are exactly the zero framing and negative-ten
twisted framing, respectively. This is the pattern version of the
cable construction used in the cited proposition, not an assertion
that the pattern is itself a cable.

Since \(E\) is amphicheiral, \(P^*(E)\) agrees with the mirror of \(J\)
up to orientation. The class \([S]/2\) is characteristic: it is
\(\pm(1,3)\) in the positive diagonal form. In particular the
branched double cover is spin, and \(H_1(X;\mathbb F_2)=0\).

\paragraph{Nonsliceness.}
The quantities in Kang--Park--Taniguchi~\cite[Theorem~3.2 and Remark~3.3]{KPTRealCables},
are
\[
 b^+(\Sigma_2(S))-b^+(X)=2-40/4+18/2=1,
 \qquad \sigma(\Sigma_2(S))=4-40/2+18=2 .
\]
For the two-bridge knot \(Q\), the real Fr\o yshov correction terms
coincide with \(-\sigma(Q)/16=-18/16\), by the lens-space computation
in that reference (Section 3). If the mirror of \(J\) were smoothly
slice, its three real correction terms would all vanish. Theorem 3.2
would imply \(-2/16\leq -18/16\), a contradiction. Reflection
preserves sliceness. Combined with the separate genus-one upper
witness in the existing census record, this gives
\(g_4^{\mathrm{sm}}(J)=1\).

\paragraph{Infinite order and finite-genus bounds.}
Reverse the designation of the two boundary components but keep the
orientation of \(X\). The old outgoing oriented sphere is now viewed
as an incoming oppositely oriented sphere, and conversely. The same
annulus, with surface orientation adjusted if needed, therefore runs
from the mirror of \(Q\), written \(-Q\) up to reversal, to \(J\).
The intersection form is still positive and the signature of the
incoming knot is \(-18\). Sum \(m\) such annuli along product arcs;
the ambient cobordism is twice-punctured \(\#^{2m}\mathbb{CP}^{2}\),
and the class is a direct sum of the \((2,6)\) classes, up to sign.
If \(mJ\) bounds a smooth genus-\(g\) surface in the standard ball,
puncture it and glue to the outgoing boundary to get a connected
genus-\(g\) cobordism \(F\) from \(m(-Q)\) to the unknot, with the
same relative class. The branched cover \(W\) is connected and spin
because the class is even and its half is characteristic.
Indeed the double branch cover spin formula is
\(w_2(W)=\pi^*(w_2(X)+\mathrm{PD}([F]/2)\bmod2)\).
The underlying punctured connected sum is simply connected and
\(F\) is connected. The mod-two covering chain exact sequence
\(0\to C_*(X,F;\mathbb F_2)\to C_*(W;\mathbb F_2)\to
 C_*(X;\mathbb F_2)\to0\) gives \(H_1(W;\mathbb F_2)=0\),
since \(H_1(X,F;\mathbb F_2)=0\). In particular the spin structure
is unique and deck invariant. The deck transformation is of odd
spin type, since its fixed set is a smooth codimension-two branch
surface. All boundary spin structures are unique since the lens
summands have odd-order first homology, and the outgoing sphere is
the branched cover of the unknot.

The signature and Euler characteristic formulas give
\[
\sigma(W)=4m-20m+18m=2m,\qquad
\chi(W)=2\chi(X)-\chi(F)=4m+2g.
\]
There are two rational homology sphere boundary components. Since
\(b_1(W)=0\), duality gives \(b_3(W)=1\), hence
\(b_2(W)=4m+2g\) and \(b^+(W)=3m+g\). Rational transfer identifies
the deck-invariant intersection form with that of \(X\), scaled by
two, so \(b^+_\iota(W)=2m\), and the difference is \(m+g\).

The incoming involution is the equivariant connected sum, at fixed
points, of the double-cover involutions on the lens spaces of
\(-Q\). Such lens triples and the outgoing sphere admit invariant
positive-scalar-curvature metrics (complex conjugation model),
as does their equivariant connected sum by the equivariant
connected-sum construction at fixed points. They are SWF-spherical
by Konno--Miyazawa--Taniguchi~\cite[Proposition~3.53 and Example~3.56]{KMTSpin}. In the notation of that paper,
the two-bridge computation gives \(\kappa(m(-Q))=18m/16\),
and \(\kappa(S^3)=0\). Thus their Theorem 3.52 applies for \(m\ge2\):
\[
N=-\sigma(W)/16+\kappa(m(-Q))-\kappa(U)=m\ge2,
\qquad b^+(W)-b^+_\iota(W)=m+g\ge1 .
\]
The inequality becomes \(m+A(m)\le m+g\), so
\[
 A(m)\le g_4^{\mathrm{sm}}(mJ)\le m\quad(m\ge2),\qquad
 A(m)=\begin{cases}
 1&m\equiv0,2\pmod8,\\
 2&m\equiv1,3,4,5,7\pmod8,\\
 3&m\equiv6\pmod8 .
 \end{cases}
\]
For example the lower bounds for \(m=2,3,4,5,6,7,8\) are
\(1,2,2,2,3,2,1\), respectively. Together with the single-copy
obstruction this proves infinite order in the smooth concordance
group. It supplies no positive stable-genus bound, no topological
nonsliceness, and no automatic independence or ambient free-direct-
summand increment.

The full actual marked gluing, signed twist and arithmetic replays are in \path{DG_20261223_19ns244_Real_Froyshov_Proof_Replay.zip}\hyperlink{dg-replay-A0177}{\textsuperscript{\scriptsize\sffamily A0177}}.
\end{proof}

\phantomsection\label{replay:Inverse-Pair-General-Theorem-Notes}
\subsection{Stable integer genus of an inverse pair}
The following general argument is also developed in the separate signed-sums companion manuscript. It does not use the proposed general stable-genus formula of the earlier draft.
\begin{proposition}\label{prop:general-inverse-pair-stable}
Let $M_K$ denote the integral Alexander module over $\Lambda=\mathbb Z[t,t^{-1}]$, and put $d(K)=\max_{\mathfrak m}\dim_{\Lambda/\mathfrak m}(M_K/\mathfrak m M_K)$, the maximum over maximal ideals. Write $\mu(K)$ for the Nakanishi index. For every $r\ge1$,
\[
r d(K)\ \,\le g_{\mathbb Z}(r(K\#(-K)))\le \mu(rK)\le r d(K)+1.
\]
In particular $\widehat g_{\mathbb Z}(K\#(-K))=d(K)$. If $\mu(K)=d(K)$, the first two inequalities are equalities for every $r$.
\end{proposition}
\begin{proof}
The ordinary Alexander presentation is square and injective over the integral domain $\Lambda$. The kernel of a surjection $\Lambda^{\mu(K)}\to M_K$ is stably free by Schanuel's lemma, and finitely generated projective modules over the Laurent polynomial ring over the principal ideal domain $\mathbb Z$ are free by Swan's theorem~\cite{SwanLaurent}. Its rank is $\mu(K)$ since the module is torsion. Thus a square presentation $A$ of minimal generator size exists.

The two graphs $(x,x)$ and $(y,ty)$ in the doubled Blanchfield pairing $\operatorname{Bl}_K\oplus(-\operatorname{Bl}_K)$ are isotropic by sesquilinearity and $\overline t t=1$. They form an internal direct sum because multiplication by $1-t$ is invertible on $M_K$ (its annihilator Alexander polynomial specializes to a unit at one). Nonsingularity makes the cross-pairing perfect: each summand identifies with the conjugate torsion dual of the other, so the hyperbolic pairing is determined up to isometry by one summand. More explicitly, for the presentation $A$ this dual is the cokernel of $A^*$, with a functional on $\operatorname{coker} A$ represented by a row $z$ modulo integral rows satisfying $zA\in\Lambda^s$. Multiplying by $A^{-1}$ identifies it with the appropriate adjoint cokernel. The Hermitian matrix
\[
 \begin{pmatrix}0&A\\A^*&0\end{pmatrix}
\]
therefore presents the doubled pairing. Its specialization at one has equal positive and negative inertia because $A(1)$ is unimodular. Feller--Lewark's Hermitian presentation characterization~\cite[Theorem~1.1]{FLCyclic} gives $g_{\mathbb Z}(K\#(-K))\le\mu(K)$. Apply this to $rK$.

The general presentation lower bound $2g_{\mathbb Z}\ge\mu\ge d$ gives the opposite inequality $rd$ for the doubled sum, since the maximum is attained at a common maximal ideal of the identical copies. The Forster--Swan generator bound applies to $M_{rK}$: it is supported in dimension at most one, its maximal-ideal local generator numbers are at most $rd(K)$, and at height-one primes the local generator number is also at most $rd(K)$ by specialization of presentation rank. Thus $\mu(rK)\le rd(K)+1$~\cite{ForsterGenerators,SwanGenerators}. If $\mu(K)=d(K)$, direct sums of minimal generating sets give the stronger bound $\mu(rK)\le rd(K)$. Divide by $r$ and take the subadditive stable limit.
\end{proof}
This statement is about integer genera and does not claim that $K$ or its inverse pair is topologically nonslice: the inverse pair is ordinarily smoothly slice. The companion paper treats further signed mixtures and should receive a separate independent proof and literature review before publication.

\phantomsection\label{replay:Satellite-Signed-Integer-Genus}
\subsection{Integer genera of signed satellite sums}
\begin{proposition}\label{prop:satellite-signed-integer-genus}
For $K=\texttt{19ns\_193}$ and any nonnegative integers $a,b$,
\[
g_{\mathbb Z}(aK\#b(-K))=\left\lceil\frac{a+b}{2}\right\rceil.
\]
In particular its stable integer genus is $1/2$, and its stable ordinary locally flat genus is in $[1/4,1/2]$. For $K=\texttt{18ns\_52}$ or $\texttt{19ns\_101}$, we have
\[
g_{\mathbb Z}(n(K\#(-K)))=n,\quad g_{\mathbb Z}(2K)=2\quad(n\geq1).
\]
For these latter two knots the signed sum of $a+b$ copies has integer genus at most $\max(a,b)$ and at least $(a+b+h(a-b\bmod4))/2$, where $h$ is the anisotropic dimension function of Theorem~\ref{thm:ft-signed-integer-genus}.
\end{proposition}
\begin{proof}
Exact integral elementary reductions and unimodular basis changes of the native, marked Seifert matrices give the following rank-four matrices, in the recorded orientations:
\[
V_{193}=\begin{pmatrix}1&-1&0&0\\0&0&-1&1\\1&0&0&1\\0&1&0&0\end{pmatrix},\quad
V_{1852}=\begin{pmatrix}0&0&1&0\\-1&1&1&0\\1&1&0&0\\1&0&1&-1\end{pmatrix},\quad
V_{19101}=\begin{pmatrix}1&1&-1&-1\\1&1&1&0\\0&1&-1&1\\-1&1&1&1\end{pmatrix}.
\]
The full native reductions and the marked Reidemeister braid checks are included in \path{DG_Satellite_Signed_Integer_Genus_Replay.zip}\hyperlink{dg-replay-A1772}{\textsuperscript{\scriptsize\sffamily A1772}}. These integral reductions preserve the algebraic genus and hence $g_{\mathbb Z}$. At the residue field $\mathbb F_2[t]/(t^2+t+1)$ the presentation of $V_{193}$ has nullity one. Direct sums, with either sign, have nullity $a+b$, so $2g_{\mathbb Z}\geq a+b$. For each of $V_{193}\oplus V_{193}$ and $V_{193}\oplus(-V_{193})$, the exact integer column spaces in the replay have rank six, unimodular skew restriction, Smith entries all one and Alexander determinant $t^3$. These provide the genus-one upper bounds for each same or opposite pair, which together with subadditivity and $g_{\mathbb Z}(K)=1$ attain the lower bound. The repeated ordinary topological bound proved above and the inequality $g_4^{\rm top}\le g_{\mathbb Z}$ give the stated stable interval.

For $V_{1852}$ and $V_{19101}$ the native symmetrizations have cyclic first homology of orders 49 and 81, respectively. Their reductions modulo the corresponding primes 7 and 3 have one-dimensional radical and odd-dimensional nonsingular part; its Witt class is an anisotropic line, up to hyperbolic summands. For $a+b$ copies with signs the radical has dimension $a+b$, and the nonsingular part has anisotropic dimension $h(a-b\bmod4)$ because $-1$ is a nonsquare in both fields. An Alexander-trivial subspace has a split nondegenerate symmetrization modulo these primes (its determinant is $(-1)^r$ in rank $2r$). The orthogonal complement must therefore contain the radical and the specified anisotropic dimension, which proves the lower bound. In particular two equal signs have lower bound two. The recorded primitive Alexander-trivial rank-six sublattices of $V_{1852}\oplus(-V_{1852})$ and $V_{19101}\oplus(-V_{19101})$ have exact determinant $t^3$, giving the opposite-pair upper bound one. Pair opposite signs and use the individual genus-one bounds on leftover copies. This proves the assertions without asserting that the individual integer genus is a concordance invariant. In particular the ordinary four-genus of each inverse pair is zero whereas its integer genus is positive.
\end{proof}

\phantomsection\label{replay:Satellite-Cyclic-Norm-Genus}
\subsection{Cyclic Alexander modules and exact signed satellite genera}
\begin{lemma}\label{lem:cyclic-norm-signed}
Suppose $M_K=\Lambda/(\Delta)$ is nonzero and cyclic and $g_{\mathbb Z}(K)=1$. Let $B=\operatorname{Bl}_K$, and let $u,a,b$ denote elements of the involutive quotient ring $R=\Lambda/(\Delta)$ (where the involution sends $t$ to $t^{-1}$).
\begin{enumerate}
\item If $u\bar u=-1$ in $R$, then every two copies of $K$ with either signs have integer genus one.
\item If $a\bar a+b\bar b=-1$ in $R$, then $g_{\mathbb Z}(4K)=2$. If in addition $2$ is a unit in $R$, then $g_{\mathbb Z}(3K)\le2$.
\end{enumerate}
\end{lemma}
\begin{proof}
In a cyclic module choose a generator; multiplication by a matrix over $R$ transforms the orthogonal sum of copies of $B$ according to its scalar Gram matrix. Equalities in $R$ suffice since $\Delta$ annihilates the pairing values in the fraction-field quotient. In (1), multiplication by $u$ gives an anti-isometry of $B$, so $B\oplus B$ is isometric to $B\oplus(-B)$; this latter pairing admits a size-two Hermitian presentation of signature zero at one by Proposition~\ref{prop:general-inverse-pair-stable} and its proof. The lower bound is the doubled nonzero residue fiber. For (2), the matrix with columns $(a,-\bar b)$ and $(b,\bar a)$ has adjoint Gram matrix $-I_2$ and thus is an invertible anti-isometry of $B\oplus B$. Doubling gives a hyperbolic pairing with a size-four Hermitian presentation. For three copies instead use the three columns
\[
(a,b,1),\quad(a,b,-1),\quad(-\bar b,\bar a,0).
\]
Their Gram matrix is the direct sum of $\bigl(\begin{smallmatrix}0&-2\\-2&0\end{smallmatrix}\bigr)$ and $(-1)$, and their determinant is $-2$. When $2$ is invertible this identifies three copies with a hyperbolic pair and a single negative copy. The direct sum of the size-two presentation of the pair and a size-two presentation of $-B$ has signature zero at one, proving the upper bound by \cite[Theorem~1.1]{FLCyclic}. The lower bound for four copies is the residue dimension four.
\end{proof}

\begin{theorem}\label{thm:satellite-signed-exact}
For each of the four marked trefoil satellites above put $L=aK\# b(-K)$ and $N=a+b$. Then
\[
g_{\mathbb Z}(L)=
\begin{cases}
\lceil N/2\rceil,&K=\texttt{18ns\_51},\texttt{19ns\_193},\\
(N+h(a-b\bmod4))/2,&K=\texttt{18ns\_52},\texttt{19ns\_101},
\end{cases}
\]
where $h(0)=0,h(1)=h(3)=1,h(2)=2$ as above. In particular every such signed sum has stable integer genus $N/2$. The stable ordinary topological genus of each original satellite is at most $1/2$ (with the positive lower bounds established above).
\end{theorem}
\begin{proof}
The actual marked native Seifert matrices reduce integrally to rank four, as in Proposition~\ref{prop:satellite-signed-integer-genus} (the fourth matrix is recorded in the replay). All four Alexander modules are cyclic: a generator vector is tested by taking the maximal minors of the augmented presentation $(tV-V^T\mid v)$; exact integer polynomial Bezout identities with all residual prime factors checked show the quotient by that vector is zero. The vectors, in these reduced bases, are respectively $(0,-1,1,-1)$, $(0,1,0,0)$, $(1,0,0,0)$ and $(0,1,0,0)$ for the displayed identifiers in order $18ns\_51,18ns\_52,19ns\_101,19ns\_193$.

For the first and last knots the scalar polynomials
\[
u_{1851}=3-7t+6t^2-2t^3,\qquad u_{19193}=t-2t^3
\]
have $u\bar u+1$ divisible by their normalized Alexander polynomials. For the other two we have the norm-sum identities using
\[
\begin{array}{c|ll}
K&a(t)&b(t)\\\hline
18ns\_52&2t^2-2t^3&t-4t^2+4t^3\\
19ns\_101&1+t-4t^2+4t^3&2-t-3t^2+4t^3
\end{array}
\]
where $a\bar a+b\bar b+1$ is divisible by $\Delta_K$. For example multiply all identities by $t^3$ to check ordinary polynomial division: the ordered quotients for the two scalar identities are $-3+7t-3t^2$ and $2t$, and for the two norm-sum identities $2t$ and $2+5t+2t^2$. Use the recorded normalized polynomials $[2,-6,9,-6,2]$, $[-1,0,3,0,-1]$, $[2,-12,21,-12,2]$, and $[6,-20,29,-20,6]$ in ascending degrees, respectively. In the latter two quotients $2$ is invertible because each Alexander polynomial reduces modulo two to the Laurent unit $t^2$. These explicit identities are exact integer operations, independent of the initial bounded subgroup search.

Pairing all opposite signs first costs one per pair by Proposition~\ref{prop:general-inverse-pair-stable}. For the first two scalar cases all remaining same-sign pairs also cost one by the lemma, giving $\lceil N/2\rceil$, which is the residue lower bound. For each norm-sum case, group remaining same-sign copies in fours and handle a remainder of size zero, one, two, or three with costs zero, one, two, or two. The local mod-prime coindex bound of Proposition~\ref{prop:satellite-signed-integer-genus} gives exactly these costs for the remainder, so the result is sharp. Repeating the sum in multiples of four proves the stable formula. No statement about smooth sliceness follows just from the integer-genus calculation.
\end{proof}

\phantomsection\label{replay:Source-Signed-Stable-Genus}
\subsection{Integer genus of signed repetitions in a source subroster}
\begin{proposition}\label{prop:source-stable-signed}
Fix the $443$ marked source rows in the residue-index audit. Every row has $g_{\mathbb Z}(K)=1$ by the indicated primitive Alexander-trivial lattice and the nonzero Alexander module lower bound. Exactly $210$ have $d(K)=2$ and $233$ have $d(K)=1$. In particular the stable integer genus of $K\#(-K)$ is respectively $2$ or $1$. For any $a,b\ge0$ write $N=a+b$ and $L=aK\#b(-K)$. The following conclusions hold.
\begin{enumerate}
\item For all $210$ rows with $d=2$, $g_{\mathbb Z}(L)=N$.
\item For a $d=1$ row whose Alexander polynomial has a unit-circle zero, $\widehat g_{\mathbb Z}(L)=\max(a,b)$, and $g_{\mathbb Z}(L)$ lies between $\max(a,b)$ and $\max(a,b)+1$. If the row has a certified cyclic module the lower bound is exact. The same-sign formula $g_{\mathbb Z}(nK)=|n|$ holds regardless of whether cyclicity has been certified.
\item If $d=1$ and the Alexander quotient admits a finite sum of norms equal to $-1$, then $\widehat g_{\mathbb Z}(L)=N/2$. The finite upper bounds in the accompanying ledger distinguish a proved cyclic module, a scalar norm, a two-norm sum, and invertibility of $2$; bounded failure to find a norm identity is not an obstruction.
\end{enumerate}
\end{proposition}
\begin{proof}
For the residue calculation, reduce the native Seifert matrix by integral elementary enlargements in reverse. The codimension-one minors of the remaining square Alexander presentation determine the locus with generator dimension at least two. Polynomial B\'ezout certificates over the rationals clear to an integer constant; the only remaining residue characteristics divide that constant. In those characteristics exact polynomial greatest common divisors determine whether the minors vanish at a nonzero root. For the few large moduli the certificate is an explicit modular ideal identity rather than a machine-word field computation. An integral unit minor, or a unit ideal for the augmented presentation after adjoining a proposed generator, certifies cyclicity. Independent polynomial determinant and marked diagram replays check these operations. The first case uses the direct sum of $N$ copies of a common residue fiber of dimension two and subadditivity. In the second case every residue fiber at a unit-circle zero has complex dimension one: the dimension cannot be larger at a characteristic-zero prime, by specialization to maximal ideals. The nullity is therefore one. The rank-two Hermitian Blanchfield presentation furnished by $g_{\mathbb Z}=1$ has signature zero at one and signature $+1$ or $-1$ at that zero. Equivalently the usual irregular Levine--Tristram signature there has absolute value one, since the signature of the presentation agrees with the knot signature up to the overall convention and its signature at one. The signature--nullity bound for integer genus now gives $2g_{\mathbb Z}(L)\ge N+|a-b|$. Pair $min(a,b)$ oppositely signed copies and use Proposition~\ref{prop:general-inverse-pair-stable}; add the remaining individual copies. This gives the claimed upper bound, without the additive one when the module is cyclic. Apply the argument to multiples of $L$ to obtain the stable value.
 
For the third case a norm $-1$ supplies an anti-isometry of the pairing, and a two-norm identity supplies an anti-isometry of the double, as in Lemma~\ref{lem:cyclic-norm-signed}. Those transformations do not require cyclicity, because the Laurent polynomial annihilates the entire module and pairing; multiplication by the displayed matrices is defined on the direct sum of arbitrary copies of that module. For a sum of $q$ norms, set $C_1=(a_1)$ and recursively
\[
 C_{i+1}=\begin{pmatrix}C_i&a_{i+1}I\\-\overline{a}_{i+1}I&C_i^*\end{pmatrix}.
\]
Then $C_iC_i^*=C_i^*C_i=(\sum_{j\le i}a_j\bar a_j)I$ by direct multiplication, including the off-diagonal cancellation. Thus $C_q$ is an anti-isometry on $2^{q-1}$ copies. In a multiple of $2^qL$, the pairing is consequently isometric to the pairing of $2^{q-1}N$ copies of an inverse pair. Proposition~\ref{prop:general-inverse-pair-stable} gives the stable upper bound $N/2$ and the common residue dimension $N$ gives the lower bound. For a scalar norm and a cyclic module, pair the copies in any signs to obtain the exact finite formula $\lceil N/2\rceil$. For a scalar norm without a certified generator the same argument gives an upper bound larger by at most one via the Forster--Swan bound on the aggregate inverse-pair presentation. For a two-norm identity, first pair opposite signs, group the remaining copies into blocks of four, then leave at most three individual copies. For longer norm sums the analogous construction with larger blocks gives an upper bound with bounded additive error; only the stable formula is asserted here. With a cyclic module this proves equality whenever the remainder is zero or one, and also at remainder three if $2$ is invertible by the explicit three-column Gram identity. Other remainders carry only the indicated interval. The identities, cyclic quotients, and exact residue ranks are part of the machine-readable audit, and no assertion of ordinary four-ball genus follows from these integer-genus lower bounds alone.
\end{proof}
In the frozen table, the $104$ unit-root rows consist of $81$ marked cyclic certificates and $23$ rows without such a certificate. Among the $129$ remaining $d=1$ rows, norm identities establish stable $N/2$ for $125$, with four bounded nondetections retained. All of these statements concern the individual fixed knots and their signed repetitions, rather than arbitrary mixtures of different Alexander modules. See \path{DG_Source_Integer_Genus_Signed_Audit_2351.zip}\hyperlink{dg-replay-A1844}{\textsuperscript{\scriptsize\sffamily A1844}}, the per-row ledger and independent verification receipts.

\phantomsection\label{replay:20254-CHL}
\begin{proposition}\label{prop:20254-chl}
Let \(K=19nh_{000020254}\). The knot is not locally flat slice,
and has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\).
It has infinite order already modulo \(\mathcal F_{1.5}\), hence
in topological and smooth concordance. Moreover
\(g_4^{\rm sm}(nK)=|n|\) for every integer \(n\).
\end{proposition}
\begin{proof}
The marked native genus-two normal surface has cellular Seifert matrix
\[
 V=\begin{pmatrix}
 0&1&0&0\\
 1&2&1&1\\
 0&2&2&-1\\
 1&1&0&1
 \end{pmatrix}.
\]
The two push-offs, cup form, primitive cocycle, matching
normal coordinates, and census PD are included in the replay.
Set \(p=t^2-t+1\) and \(T=(V^T)^{-1}V\).
The characteristic order is \(p^2\), and the matrix \(p(T)\)
has rank two and square zero. Thus the rational Alexander module
is cyclic \(\mathbb Q[t^{\pm1}]/(p^2)\), not the split
\((p)\)-primary module. Its unique Blanchfield Lagrangian is
\(pA\), with saturated integral Seifert-form lift
\[
 B=\begin{pmatrix}-2&-1\\0&1\\1&0\\1&0\end{pmatrix}.
\]
Indeed \(p(T)B=0\), \(B^TVB=0\), and the gcd of the maximal
minors is one.

The normal-polygon spine construction gives two disjoint embedded
curves on this same native Seifert surface with columns
\((-2,0,1,1)^T\) and \((1,-1,0,0)^T\).
A separate exact track replay verifies the face transitions,
the 33 polygon chords, disjointness and the basis change
\(\operatorname{diag}(1,-1)\) from \(B\).
Drilling these curves in the marked ambient \(S^3\) gives
the 8-tetrahedron derivative exterior
\texttt{iLAzPMcccbeegghhdecrfgwdn}. A certified separating
normal sphere cuts this exterior into pieces with a sphere and a
torus boundary apiece. Exact cone caps give a solid torus and a
trefoil exterior, the latter via an actual finite Pachner
equivalence to Regina's trefoil triangulation. Thus the derivative
is a split unknot and trefoil, up to orientation and chirality.
The abelian coefficient map of Cochran--Harvey--Leidy
(Proposition~5.6, \emph{Derivatives of knots and second-order
signatures}, DOI 10.2140/agt.2010.10.739) has rank two: the
quotient \(A/pA\) has rational dimension two and the two
derivative meridians supplied by their proposition span it.
Consequently the zero-th-order signature is full two-variable
Haar average. The split derivative has maximal generic Alexander
nullity one. Independently, its actual Fox matrix has generic rank
one with gcd of nonzero rank-one minors \(t^2-t+1\).
By split additivity, its signature average has magnitude
\(2\cdot(5/6-1/6)=4/3\), namely the trefoil's signature average;
the unknot contributes zero. The derivative bound in
CHL Corollary~5.9 (or Corollary~10.2 for \(1.5\)-solvability)
would require magnitude at most \(2-1-1=0\) for a
slice-disk (respectively \(1.5\)-solution) Lagrangian.

For completeness, this same argument proves infinite order without
assuming uniqueness of arbitrary mixed-sign metabolizers. Put
\(q=t^{-1}p=t+t^{-1}-1\), fixed by the Laurent involution.
On a cyclic generator the Blanchfield self-pairing can be written
\(a/q^2\pmod {\mathbb Q[t^{\pm1}]}\), with numerator prime to
\(q\); after averaging with the involution we may take \(a\)
self-conjugate. Its reduction modulo \(q\) is a nonzero rational
number. For any isotropic vector \((x_1,\ldots,x_n)\) in the
orthogonal sum of \(n>0\) copies, reduction of its self-pairing
numerator modulo \(q\) gives
\[
 (a\bmod q)\sum_{j=1}^n (x_j\bmod q)
                 \overline{(x_j\bmod q)}=0
 \quad\text{in }\mathbb Q(\zeta_6).
\]
The norm in this imaginary quadratic field is positive definite,
so every \(x_j\) is divisible by \(q\). A maximal self-annihilator
therefore equals \(qA^{\oplus n}\), which is itself isotropic and of
half the rational dimension. On the boundary-connected sum of
the marked surfaces this Lagrangian is represented by the
split union of the \(n\) derivative links just constructed.
Its coefficient rank is \(2n\), generic nullity \(2n-1\), and
absolute Haar signature \(4n/3\), with a common chirality for the
repeated copies. Corollary~10.2 would require zero. Thus no positive
multiple belongs to \(\mathcal F_{1.5}\), and the corresponding
negative multiples also fail by taking inverses.

Finally, the independent geometric-form audit gives the
primitive rank-two Alexander-trivial block on columns
\((-1,-1,-1,1)^T\) and \((-1,0,0,0)^T\), with restricted form
\(\left(\begin{smallmatrix}8&0\\1&0\end{smallmatrix}\right)\)
and Alexander determinant \(t\). Its unimodular skew form
shows it is an integral direct summand. The certificate gives \(g_{\mathbb Z}(K)\le1\), and nonsliceness
gives \(g^{\rm top}_4(K)\ge1\). The recovered historical R4 smooth movie consists of the
two oriented saddle moves at native crossings 0 and 5
(zero-based indexing), producing an intermediate two-component
link and then the unknot; the literal final unknot has been
independently verified by Regina and Spherogram. Capping gives
the smooth genus-one upper bound. The recorded Rasmussen
invariant \(s_{\mathbb Q}(K)=2\) gives the matching lower bound,
and additivity gives \(g_4^{\rm sm}(nK)=|n|\). The proof supplies no claim of
a new independent direction relative to the existing census
rank family, nor an exact stable topological genus.
\end{proof}

\phantomsection\label{replay:Source947-27-Crosswalk}
\paragraph{A further derivative obstruction in genus two.}
The marked derivative proof for \texttt{19nh\_000020254} adds a direct
classification from the frozen original D--G locally flat open roster. This
row was already smoothly nonslice by D--G's $s_{\mathbb Q}=2$. The
current count is 835 direct and 112 transferred, namely 947 exact
topological genus-one decisions, together with 27 positive locally flat
slice decisions and 455 unresolved rows. Their genera two through seven
have counts $(41,78,157,126,51,2)$. The new obstruction is not an additional
smooth nonsliceness count, nor is it a slice--ribbon candidate removal.
The exact crosswalk is in \path{DG_Source_Census_Crosswalk_947.zip}\hyperlink{dg-replay-A1824}{\textsuperscript{\scriptsize\sffamily A1824}}.

\phantomsection\label{replay:244-JSJ-Distinction}
\paragraph{The two figure-eight satellites are distinct knots.}
The actual axis-pattern exterior in the marked decomposition of
\(19ns\_244\) is the exterior of the six-crossing link \(L6a1=6^2_3\), with
literal PD
\[
(5,1,6,4),(1,5,2,12),(9,3,10,2),(3,9,4,8),(11,6,12,7),(7,10,8,11).
\]
The associated projection graph has six vertices, no loops, and its
twelve labeled edges have endpoints
\[
(01),(01),(04),(03),(12),(14),(23),(23),(25),(35),(45),(45).
\]
It is connected, remains connected after deletion of any vertex,
and remains connected after deleting any one or two distinct edges
(the finite tests are explicitly replayed). Each labeled edge joins
an under-port to an over-port, so the diagram is alternating. The
absence of loops and cut vertices proves it is reduced, and the
absence of a one- or two-edge cut proves that no circle meeting the
diagram in two edge points separates crossing vertices; it is prime.
It is nonsplit as a connected reduced alternating link. Its two
components have linking number of absolute value two. A two-component
torus link of absolute linking number two must be \(T(2,4)\) or its
mirror: write the winding parameters as \(2p,2q\) with coprime
\(p,q\); the absolute linking number is \(|pq|\). Such a link has
crossing number four, whereas the reduced alternating literal
diagram above has minimal crossing number six. Equivalently, its
exact Regina diagram signature (allowing reflection and orientation
reversal) is the same as the rational numerator closure of \(12/5\),
which is not a two-bridge torus link. Menasco's theorem~\cite{MenascoAlternating1984} on prime
alternating links therefore gives hyperbolicity of this pattern
exterior.

The other piece of the previously marked gluing is the hyperbolic
figure-eight exterior. Both pieces have incompressible boundary and
are atoroidal, neither being a torus product. Their common gluing
torus is consequently incompressible and is a JSJ torus, with precisely
these hyperbolic JSJ pieces. By contrast, the \((2,1)\)-cable of the
figure-eight knot, identified with \(17ns\_29\) in Dunfield--Gong
~\cite[\S6.2]{DG}, has an essential JSJ torus whose
outer piece is a Seifert-fibered cable space and whose other piece is
the figure-eight exterior. Uniqueness of JSJ decomposition excludes
a homeomorphism between these two exteriors, even allowing
orientation reversal. In particular \(19ns\_244\) is not that cable,
and its marked-pattern real-Floer obstruction is not simply
reidentification with the earlier knot.

The literal graph and rational diagram comparison are recorded in \path{DG_20261223_19ns244_JSJ_Distinction_Supplement.zip}\hyperlink{dg-replay-A0176}{\textsuperscript{\scriptsize\sffamily A0176}}.

\phantomsection\label{replay:244-Strong-Rational-Slice}
\paragraph{Rational sliceness of \(19ns_{244}\).}\label{prop:244-rational}
Let \(J=19ns_{244}\). The marked normal-torus calculation of the
native diagram identifies \(J\) as \(P(4_1)\), up to overall mirror
and orientation, where \(P\) is either axis choice of the two-component
link \(L6a1\). The markings send the companion longitude to the axis
meridian and the companion meridian to the axis longitude (each up to
sign). In particular this is the ordinary zero-framed satellite, not
an unspecified twisted one. The meridional filling on the axis has
exterior isomorphic to the two-tetrahedron solid torus
\texttt{cMcabbgds}. In the independent marked replay, the transported
longitude has final intersection cuts \((7,3,4)\) on the two-triangle
boundary, giving that same solid torus. Independently, deleting the
axis from the literal planar diagram of \(L6a1\) leaves an unknot and
the two components have linking number of absolute value two. Hence
\(P(U)=U\) and \(|w(P)|=2\).

The figure-eight knot is strongly negatively amphicheiral. Kawauchi's
rational disk construction~\cite{KawauchiRational2009} gives a smooth rational slice disk of
complexity two (the meridian maps to twice a generator of the free part
of the disk exterior's first integral homology). Kang--Park,
\cite[Lemma~6.2]{KangParkTorsion}, applies to arbitrary winding-number
patterns with slice unknot closure. It gives a smooth rational slice
disk for \(P(4_1)\) of complexity at most
\[
\frac{2}{\gcd(2,|w(P)|)}=1.
\]
Complexity is a positive integer, so it is one. The even-winding rational disk construction also appears in Kim--Wu~\cite[proof of Theorem~1.1]{KimWuRational}; the point here is its application to the marked census pattern. This proves that
\(J\) is strongly rationally slice, also after a change of mirror or
orientation. The rational homology ball is not asserted to be an
integral homology ball or the standard \(B^4\). In particular this
positive statement does not establish a locally flat slice disk in
\(B^4\), and is compatible with the separate smooth nonsliceness
obstruction and infinite-order conclusion. In particular the standard knot Floer invariants $\tau,\varepsilon,\Upsilon,\Upsilon^2,\nu^+$ and $\varphi_j$ vanish by the observation in~\cite[Introduction]{KangParkTorsion}. This explains why the real gauge invariant was useful here; it is not a calculation of every involutive or refined Floer invariant.

\paragraph{Odd-degree averaged Casson--Gordon signature non-detection.}
For every odd prime-power \(n\), the Litherland satellite comparison
\cite[Theorem~3.4]{GilmerSatellite}
identifies \(H_1(\Sigma_n(J))\) with \(H_1(\Sigma_n(4_1))\)
and the averaged \(\sigma_1\tau\) signatures, since the winding
is relatively prime to \(n\) and \(P(U)=U\). The linking pairings
also agree: the single lifted companion exterior replaces a solid
torus in \(\Sigma_n(U)=S^3\); its longitude and meridian have
their usual zero-framed identifications. A torsion cycle from the
companion cover can be chosen in that exterior. Its rational bounding
chain in the closed companion cover meets the meridian filling solid
torus in meridional disks, whose attaching slopes are the longitudes
of the other exterior. These slopes bound integral chains in that
exterior. Replacing those disks by such chains preserves rational
linking with a second cycle supported in the companion exterior.
Equivalently the two fillings give the same pairing on the canonical
torsion subgroup.

Here is a compatible metabolizer for the averaged signatures. The
strong negative amphicheiral involution of \(4_1\) reverses ambient
and knot orientations, hence preserves the meridian class and lifts
to a map commuting with the deck action. As \(n\) is odd, shifting
the lift by a deck power makes its square the identity. Its induced
map \(A\) is an anti-isometry. On an odd-primary part, the
\(\pm1\)-eigenspaces are complementary mutually dual isotropic
subgroups. Choose the negative eigenspace; every character
annihilating it is fixed by \(A\), and orientation reversal negates
the averaged signature of that character. Thus these signatures are
zero.

For the two-primary part use the cyclic integral Alexander module of
\(4_1\), with \(\alpha^2-3\alpha+1=0\). Over \(\mathbf Z_2\)
this is the unramified quadratic extension. The reduction of
\(\alpha\) has order three, and
\(\alpha^3-1=4(2\alpha-1)\), with the second factor a unit. For
odd \(n\), the two-primary part is therefore zero unless
\(3\mid n\), when it is \((\mathbf Z/4)^2\), with irreducible
mod-two deck action. The subgroup \(2H\) is a metabolizer. The
mod-two action of \(A\) commutes with that irreducible action,
so belongs to \(\mathbf F_4^\times\); having order dividing two,
it is the identity. Every character vanishing on \(2H\) is fixed
by \(A\), giving the same vanishing. Summing the prime-primary
metabolizers gives a deck-invariant metabolizer on which all
prime-power averaged signatures vanish. This is a non-detection
statement for these particular numerical signatures in odd covers,
not a simultaneous Witt-class vanishing assertion, nor a result
about all even covers or locally flat sliceness.

The exact markings, literal axis-closure replay and arithmetic are in \path{DG_244_Strong_Rational_Slice_Replay.zip}\hyperlink{dg-replay-A1152}{\textsuperscript{\scriptsize\sffamily A1152}}.

\phantomsection\label{replay:244-Even-Cover-ND}
\paragraph{Extension of the averaged non-detection to powers of two.}
In fact the same conclusion holds for the even prime-power covers
\(n=2^k\) as well. Write \(n=2m\). For a winding-two satellite
with unknot closure, the Litherland splitting consists of two copies
of \(H=H_1(\Sigma_m(C))\), where \(C=4_1\), and the satellite deck
generator can be written, after choosing a starting lift, as
\[
D(x,y)=(Ty,x).
\]
To see the marking, in the actual zero-framed satellite the
companion meridian has height \(w=\pm2\) in the satellite
exterior; the preferred longitude has height zero. The two
components of the restricted cover correspond to the two cosets
of \(2\mathbf Z/(2m)\) in \(\mathbf Z/(2m)\).
Choose the identification of the second with the first by the
orientation-preserving satellite deck map \(D\). Under these
identifications its square acts on each by one companion deck
generator \(T\), with inverse choice if \(w=-2\). Thus the
displayed formula holds exactly, independently of a peripheral
orientation convention.
The splitting is also orthogonal for linking pairings: a torsion
class in a cyclic branched cover of a companion is represented by
a torsion cycle in the unfilled cyclic exterior cover. Indeed the
latter's first integral homology has free part generated by the
primitive meridian-height class killed by branched filling, and
the restriction on torsion is an isomorphism. Thus a multiple of
such a cycle bounds a chain supported in that same companion
exterior. Its rational linking with cycles in other companion
exteriors is zero, and with cycles in its own exterior it equals
the original companion linking. This also supplies the orthogonality
justification for the odd-degree case.

For any strongly negatively amphicheiral companion \(C\), let
\(a\) be its orientation-reversing involution whose isolated fixed
points lie on the knot. It reverses the knot orientation, hence
preserves meridian height and lifts commuting with the deck action.
Near a fixed point, an invariant metric and an equivariant normal
chart give \(a(z,s)=(-z,-s)\), with \(z\) the normal complex
coordinate and \(s\) the real knot coordinate. In the local
\(m\)-fold branched chart \(z=w^m\) choose the lift
\[
(w,s)\longmapsto(e^{\pi i/m}w,-s).
\]
Its square is the deck generator. The same identity holds globally
because two lifts differ by a deck transformation, determined by
their value in any local unbranched chart. If the chosen companion
deck generator has the opposite orientation, use the inverse lift.
The induced anti-isometry \(A\) on \(H\) therefore satisfies
\(A^2=T\) and \(AT=TA\).

Consider
\[
M=\{(x,A^{-1}x):x\in H\}\subset H\oplus H.
\]
It is isotropic for the orthogonal linking sum because \(A\) is
an anti-isometry, and its order is the square root of the ambient
order. It is invariant under \(D\): the image of
\((x,A^{-1}x)\) is \((TA^{-1}x,x)=(Ax,x)\).
Every character on \(H\oplus H\) vanishing on \(M\) has the form
\((\chi,-\chi\circ A)\). By orientation reversal,
\(\sigma_1\tau(C,\chi\circ A)=-\sigma_1\tau(C,\chi)\).
This sign reversal follows directly by applying the
orientation-reversing meridian-height-preserving map to the
cyclic-cover zero-surgery pair in the bordism definition:
the corresponding finite-character local systems are pulled
back and both signatures of the defect change sign.
Changing a character to its negative preserves the averaged
signature at one by complex conjugation (the two one-sided
limits are interchanged if the variable is inverted). Consequently
Litherland's signature formula gives exactly zero on every
prime-power character annihilating \(M\).
For \(m=1\) the groups are trivial.

Together with the odd-cover computation, this establishes
non-detection of \(19ns_{244}\) by the averaged numerical
Casson--Gordon signature criterion at every prime-power covering
degree. These statements concern \(\sigma_1\tau\), not all
specializations, the full Witt class, or arbitrary twisted
Alexander obstructions. The argument also applies to the
winding-two cable of the figure-eight knot, with unknot closure.

\phantomsection\label{replay:Source-Open-Integer-Genus}
\begin{proposition}\label{prop:source-open-integer-genus}
Among the $449$ source rows whose locally flat sliceness remains unresolved at this checkpoint, the integer four-ball genus is exactly one for $442$, exactly two for three, and is in $[1,2]$ for the remaining four. These are not ordinary nonsliceness results.
\end{proposition}
\begin{proof}
Freeze the $462$ rows remaining open at the earlier crosswalk, and match their signed planar diagrams by identifier. On the first $442$ rows the native braid Seifert form and a full unimodular basis exhibit a primitive rank-$2g-2$ subgroup with Alexander determinant $t^{g-1}$. The independent check uses literal planar RII replay, congruence, primitivity, and the characteristic polynomial of $(W-W^T)^{-1}W$ for the restricted form $W$, which equals $x^{g-1}(x-1)^{g-1}$. The nonzero Alexander module gives the lower bound one. For the residual models use elementary integral S-reductions and actual primitive sublattice certificates, with the local residue-dimension or coindex lower bound in the three exact genus-two cases. The earlier exact calculations for $K_*$ and $E$ are retained. In each of the five initially remaining models a rank-$2g-4$ subgroup achieves the upper bound two. The direct balanced Hermitian reduction below settles one of these, leaving four intervals; no conclusion of genus two follows from failure of a bounded search.
Removing the thirteen subsequently excluded source rows leaves the stated counts. All current identifiers and separate upper certificates are recorded in the integer-genus crosswalk of the replay. The nontriviality of the Alexander module excludes integer genus zero, not an ordinary locally flat disk; the usual four-ball genus is thus not decided by this argument.
\end{proof}
The source953 crosswalk gives the 449 rows at that historical checkpoint, with the earlier 453-row snapshot preserved. The earlier checkpoint crosswalk, upper-subgroup matrices, separate native and residue receipts, and bounded nondetection records are in \path{DG_Source_Integer_Genus_Signed_Audit_2351.zip}\hyperlink{dg-replay-A1844}{\textsuperscript{\scriptsize\sffamily A1844}}.

\phantomsection\label{replay:244-Exact-Signed-Integer-Genus}
\begin{corollary}\label{cor:244-signed-zgenus}
For $J=19ns_{244}$ and $a,b\ge0$,
\[
 g_{\mathbb Z}(aJ\# b(-J))=\left\lceil\frac{a+b}{2}\right\rceil,
 \qquad \widehat g_{\mathbb Z}(aJ\# b(-J))=\frac{a+b}{2}.
\]
In particular the stable ordinary topological four-ball genus of $J$ is at most $1/2$. The smooth infinite-order statement proved above is independent of this upper bound.
\end{corollary}
\begin{proof}
Use the marked satellite $P(4_1)$ with unknot closure and absolute winding two. For completeness the Alexander-module decomposition in this instance follows from Mayer--Vietoris in the infinite cyclic cover. The lifted companion exterior has two components permuted by the deck generator. Each carries the infinite-cyclic Alexander module of $4_1$ with its deck variable replaced by $t^2$ (or $t^{-2}$ with the opposite orientation). The lifted boundary consists of two annuli. In the lifted companion exterior their homology generators are longitudes and vanish in the Alexander module: the longitude bounds a lift of a Seifert surface. The boundary map on $H_0$ into the lifted companion exterior is an isomorphism, so no extra connecting summand occurs. Comparison with the same Mayer--Vietoris sequence replacing the companion exterior by the unknot solid torus splits the module into the companion summand and the module of $P(U)=U$, the latter zero. Thus
\[
 M_J\cong\mathbb Z[t,t^{-1}]/(t^4-3t^2+1).
\]
Here the cyclic presentation of the figure-eight module follows, for example, from the usual genus-one Seifert matrix $\left(\begin{smallmatrix}1&0\\1&-1\end{smallmatrix}\right)$: $tV-V^T$ contains a unit entry and determinant a unit multiple of $t^2-3t+1$. This proof uses the actual peripheral marking, not the Alexander polynomial alone.
 
The native primitive Alexander-trivial lattice of $J$ gives $g_{\mathbb Z}(J)\le1$ (Proposition~\ref{prop:source-open-integer-genus}, its row in the replay); nontriviality of the module gives equality. Equivalently the satellite upper bound of Feller--Miller--Pinz\'on-Caicedo~\cite{GilmerSatellite} yields the same bound from the companion and unknot closure. In the quotient ring the element $u=t^2-1$ satisfies
\[
 1+u\bar u=3-t^2-t^{-2}=-t^{-2}(t^4-3t^2+1)=0.
\]
The module is cyclic, so Lemma~\ref{lem:cyclic-norm-signed} applies to any two signed copies. Pair copies and use $g_{\mathbb Z}(J)=1$ for a remaining singleton. A common nonzero residue fiber of the cyclic module provides the opposite bound $2g_{\mathbb Z}\ge a+b$. This proves both formulas, and ordinary locally flat genus is bounded above by integer genus.
 
Equivalently, these statements determine the topological superslice genus, by~\cite[Corollary~1.7]{FLCyclic}; they do not determine the smooth superslice genus. The same result holds for arbitrary mixed signed sums of $J$ with the twelve certified cyclic rows in Proposition~\ref{prop:source-mixed-cyclic}(3) whose polynomial is $-1+3t^2-t^4$. To see this, use the same lifted companion inclusion for the Blanchfield pairing (the standard satellite formula of Livingston--Melvin~\cite[Theorem~2]{LivingstonMelvinSatellite}). In its chain definition, multiply a companion torsion cycle by a nonzero Laurent polynomial to bound a chain in the lifted companion exterior. Intersections with deck translates of a second cycle are supported only in that same component, so the equivariant linking sum is precisely the companion sum with the variable replaced by $t^2$. The deck generator induces the other component and extends sesquilinearly. The Mayer--Vietoris isomorphism above shows this describes the entire pairing. Thus, for each winding-two unknot-closure pattern, the induced pairing of $4_1$ is the same, up to involution of the covering variable or overall sign under mirroring. In particular $J$ and the standard $(2,1)$-cable $17ns_{29}$ have isometric pairings up to sign; they are distinct knots by the marked JSJ comparison, and this does not prove them concordant. The cable is one of the twelve cyclic rows of Proposition~\ref{prop:source-mixed-cyclic}, so the scalar norm identity removes every sign and the common residue lower bound remains sharp. This extends that family to thirteen knots.

\end{proof}

\phantomsection\label{replay:Source-Mixed-Cyclic-Genus}
\subsection{Mixed integer genus for distinct knots with isometric pairings}
\begin{proposition}\label{prop:source-mixed-cyclic}
Within the $443$ marked source rows of Proposition~\ref{prop:source-stable-signed}, there are the following families of different knots with exact signed mixed-sum integer genera. The identifiers and sign assignments are fixed by the accompanying certified pairing table. In each family write $n_i\in\mathbb Z$ for arbitrary signed multiplicities, $N=\sum_i|n_i|$, and $s=\sum_i\epsilon_i n_i$ where the signs $\epsilon_i\in\{1,-1\}$ are given by the indicated integral Blanchfield isometries.
\begin{enumerate}
\item A family of $72$ knots with Alexander polynomial $(t^2-t+1)^2$ satisfies
\[
g_{\mathbb Z}\Bigl(\mathop{\#}_i n_i K_i\Bigr)=(N+|s|)/2.
\]
\item A family of $13$ knots with Alexander polynomial $-2t^2+5t-2$ satisfies
\[
g_{\mathbb Z}\Bigl(\mathop{\#}_i n_i K_i\Bigr)=(N+h(s\bmod4))/2,
\quad h(0)=0,\quad h(1)=h(3)=1,\quad h(2)=2.
\]
\item Three further families of respectively $12$, $5$, and $4$ knots satisfy $g_{\mathbb Z}(\mathop{\#}_i n_i K_i)=\lceil N/2\rceil$. Their normalized Alexander polynomials are respectively $-1+3t^2-t^4$, $1-6t+11t^2-6t^3+t^4$, and $2-6t+9t^2-6t^3+2t^4$.
\end{enumerate}
In the first family the corresponding stable value is $(N+|s|)/2$, and in the other listed families it is $N/2$. The conclusions concern integer genus, not equality of the knots or their ordinary concordance classes.
\end{proposition}
\begin{proof}
The earlier augmented-minor and unit-minor certificates exhibit actual cyclic generators on the marked native integral Alexander presentations of all these knots. For the reduced Seifert matrix $V_i$ put $A_i=tV_i-V_i^T$ and let $v_i$ be the certified generator. The numerator
\[
 N_i(t)=(t-1)v_i^T\operatorname{adj}(A_i)v_i
\]
gives the pairing value $N_i/\Delta$ on the generator, using normalized determinant $\Delta$. Independent bordered integer determinant interpolation checks the actual numerator. The certificate for an edge between two rows is a Laurent polynomial $u$ and sign $\epsilon$ such that
\[
 t^{d-1}(N_i-\epsilon N_j u\bar u)=\Delta q(t),
 \qquad d=\deg \Delta,\quad q(t)\in\mathbb Z[t].
\]
The whole identity is checked by integer coefficients. This gives an isometry, up to sign, of the cyclic forms: multiplication by $u$ is an isometry onto its image because it preserves the nonsingular pairing, and it is an automorphism since the two numerators are generators of the annihilator quotient ideal by nonsingularity. More explicitly $N_i$ and $N_j$ are units in $\Lambda/(\Delta)$, and their congruence implies $u\bar u$ is a unit, hence so is $u$. Pairwise edges (or a spanning tree) thus transport the pairings to a fixed representative with the recorded signs. All $2{,}556$ edges between the $72$ actual first-family rows have been checked; the other families use their recorded connected graphs. Neither the search for edges nor the failure to find one is a classification of all isometry types.
 
For (1), the realified irregular signature at the common unit root $e^{\pi i/3}$ has nullity one and signature $\pm1$ on each knot. These values come from exact rational inertia, since $t+t^{-1}=1$; their signs agree with the signed edge certificates. Consequently the signature--nullity lower bound is $(N+|s|)/2$. Opposite signed copies of the representative have a size-two hyperbolic presentation by Proposition~\ref{prop:general-inverse-pair-stable}; the remaining copies have individual genus one. Isometry of pairings and the Feller--Lewark characterization transfer this upper bound to the actual mixed sum.
 
For (2) the symmetrized reduced forms modulo three all have one-dimensional radical, and their nonsingular quotient represents a generator of $W(\mathbb F_3)\cong\mathbb Z/4$, with opposite sign for inverse class. These signs are checked directly from the nonzero diagonal of the rank-one matrices and match the pairing edge assignments. The reduction of an Alexander-trivial sublattice is a nonsingular hyperbolic symmetric subspace. Hence for the mixed sum twice the integer genus is at least the radical dimension $N$ plus the anisotropic dimension $h(s)$ of the Witt class. This is the stated lower bound. In $\Lambda/(-2t^2+5t-2)$ the explicit norms of $a=t$ and $b=2-2t$ satisfy $a\bar a+b\bar b=-1$, and $2$ is invertible. Lemma~\ref{lem:cyclic-norm-signed} therefore gives the upper bound by cancelling opposite signs, grouping the remaining terms into fours and using the genus-two upper bound for a remainder of three. The remainder of two costs at most two by subadditivity, so all bounds match.
 
For (3) the normalized polynomials admit the scalar norm-minus-one identities from the residue audit. Each mixed pairing is therefore isometric to the sum of $N$ copies of the same form, irrespective of its sign. Pairing them gives the integer-genus upper bound $\lceil N/2\rceil$. The common nonzero cyclic residue fiber gives the lower bound. All stable formulas follow by scaling the signed multiplicities and taking the limit.
\end{proof}

\begin{corollary}\label{cor:source-common-residue-mixed}
The same $443$ marked rows contain a $144$-knot subfamily with common residue dimension two over $\mathbb F_2[t]/(t^2+t+1)$ and a $127$-knot subfamily with common residue dimension two over $\mathbb F_3$ at $t=-1$. For every signed mixed sum of members of either fixed subfamily,
\[
g_{\mathbb Z}\Bigl(\mathop{\#}_i n_i K_i\Bigr)=\sum_i|n_i|.
\]
The two subfamilies can overlap, and are not to be added as separate families of concordance-independent knots. More generally, the accompanying residue ledger gives this formula for every subfamily sharing a listed residue dimension two. Among the $d=1$ rows with proved norm identities, any mixture with a common normalized Alexander polynomial has stable integer genus $\frac12\sum_i|n_i|$.
\end{corollary}
\begin{proof}
For the first statements, direct sums over the specified common residue field have dimension $2\sum_i|n_i|$, and each native row has integer genus one. The lower bound by the number of Alexander generators and subadditivity establish equality. The residue dimensions are independently rechecked by restriction of scalars to the prime field, not just by the same extension-field elimination. For the final statement the common nonzero residue fiber gives the lower bound; the stable half-value of each member follows from its norm identity and Proposition~\ref{prop:source-stable-signed}. Subadditivity after applying the same large repetition factor to all members gives the upper bound.
\end{proof}
These source cohorts are defined by the frozen table and need not coincide with earlier smaller cohorts having the same numerical size. The exact knot crosswalk, witness polynomials, and independent computations are supplied in \path{DG_Source_Mixed_Cyclic_Genus_Replay_0003.zip}\hyperlink{dg-replay-A1846}{\textsuperscript{\scriptsize\sffamily A1846}}.

\phantomsection\label{replay:13-Signed-Integral-Main}
\paragraph{Integer-genus refinements among the lower-crossing residuals.}
The companion computations show $g_{\mathbb Z}=2$ for
$13a_{1575},\allowbreak 13a_{2507},\allowbreak 13a_{2844},\allowbreak 13a_{3157},\allowbreak 13a_{3930},
13n_{2974},\allowbreak 13n_{3720},\allowbreak 13n_{4720}$, and for each of their sums with its
concordance inverse. The exact signed-repeat and mixed-sum formulas are
given separately in the integer-slice-genus companion and replay
packet. In particular, for $K=13a_{1575},\allowbreak 13a_{2507},\allowbreak 13a_{3930},\allowbreak 13n_{3720}$, the
regular signature and the certified even-repeat upper bound imply
$g_4^{\rm top}(2kK)=2k$ and stable ordinary topological genus one.
For $13n_{3720}$, the pinned integral symmetrized Seifert form admits exact rational LDL diagonal $(-2,4,1/2,-17/4,60/17,35/12)$, so its signature is $2$; the independently certified signed even-repeat integer-genus upper bound is $2k$. These results do not resolve the ordinary four-genus of an individual knot whose census interval is $[1,2]$.

\phantomsection\label{replay:394883-Signed-Meridian-Audit}
\paragraph{Signed-branch audit for \(19nh_{000394883}\).}
The three previously computed split-trefoil derivatives exclude only
one rational primary branch, despite their two different literal
polynomial labels. We can now compare these labels by exact marked
meridian transport. The native PD exterior has a unique canonical
combinatorial self-isometry in the marked comparison. On each
compact normal-surface model, cone its actual boundary torus to an
ideal cusp, retaining the combinatorial map of each boundary
triangle into its cone tetrahedron. The primitive integral cocycle
is affine on each boundary triangle after assigning one vertex
potential zero. For a dual peripheral edge crossing that triangle,
its cocycle evaluation is the difference of the affine potentials
at the side midpoint and triangle barycenter, with the signed
crossing multiplicity. Summing the actual peripheral curve-flux
entries computes its evaluation on the default meridian and
longitude. The flux has sum zero in each triangle and opposite
values across each identified side; these equalities are checked
on every literal triangle. This is a signed path integral, not
merely an unoriented slope intersection. The global convention for
inward versus outward flux is common to all the comparisons.

After finite-vertex removal with the exact peripheral curves
retained, canonical combinatorial isomorphisms to the same native
PD yield cocycle values \((-1,0)\) and \((1,0)\) on its
meridian-longitude basis for the original and alternate model,
respectively. Both cusp matrices have determinant \(+1\).
Thus the original branch of annihilator \(t^2-3t+3\) is exchanged
with its reciprocal when translated to the alternate deck
variable. The alternate derivatives of literal annihilator
\(3t^2-3t+1\) represent that same branch. Four further stored
compact-model comparisons give signed meridian values \(+1,-1,+1,+1\)
in their recorded order (seeds 27183,539014,859209,397721);
their small recorded curve pairs likewise all lie on the
already-excluded branch. Hence the old split-link calculations
do not by themselves exclude all rational Lagrangians of the
knot. The opposite-branch obstruction remains a separate task.

\phantomsection\label{replay:413582-CHL}
\begin{proposition}\label{prop:413582-chl}
The knot \(K=19nh_{000413582}\) is not locally flat slice and has
\(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\).
It has infinite order modulo \(\mathcal F_{1.5}\) and hence in
both concordance groups, and \(g_4^{\rm sm}(nK)=|n|\) for every integer \(n\).
\end{proposition}
\begin{proof}
In the verified native genus-two normal-surface basis its Seifert
matrix is
\[
V=\begin{pmatrix}0&1&1&0\\0&1&2&-1\\1&2&3&-1\\0&-1&-2&2\end{pmatrix}.
\]
For \(p=t^2-t+1\) and \(T=(V^T)^{-1}V\), the characteristic
order is \(p^2\), and \(p(T)\) has rank two and square zero.
The rational Alexander module is cyclic of order \(p^2\),
with unique Lagrangian \(pA\). Its saturated integral
Seifert-form lift has columns
\((-1,1,0,1)^T\), \((0,-1,1,0)^T\).
The exact normal-polygon spine route realizes this lattice by
disjoint embedded curves of 18 and 19 polygon chords;
independent checks verify the actual face pairings,
noninterleaving, homology and unimodular basis change. Drilling
in the marked ambient three-sphere gives the actual 14-tetrahedron
derivative exterior \texttt{oLLvAMwwQQccefgigiknmlnmnmiiamoocmgnsjbkw}.
The coefficient map of CHL~\cite[Proposition~5.6]{CHL} has rank two, since
the quotient has rational dimension two. The signature average
is therefore full Haar in two abelian variables.

An exact canonical combinatorial comparison identifies an
algebraically split 20-crossing link presentation of the
derivative exterior with peripheral longitudes preserved as
the primitive null-homologous slopes. In the integral Fox
coordinates \(x,y\), the actual presentation has three
generators, generic Fox rank one and maximal generic nullity
one. Its rank-drop locus is contained in the zero set of
\[
 x^2y+xy^2-3xy+x+y.
\]
The diagram meridian weights in these coordinates are
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\);
thus on the character square \((u,v)\in[0,1]^2\), the
exceptional circles are \(u+v\in\mathbb Z\) and
\(v\in\mathbb Z\), in addition to the curved Fox wall
\[
2\cos(2\pi u)+2\cos(2\pi v)-3=0.
\]
The signature is constant on every connected component off these
walls. For a regular character the reduced colored Kashaev matrix
has 20 rows and nullity two. Its monochromatic writhe is \(-8\);
the mixed writhe is zero since the linking number is zero.
The signature formula of Cimasoni--Ferretti--Liu
~\cite[Theorem~1]{CFLSeven} gives
\[
-5\le\sigma_L\le13
\]
at every generic point (the excluded wall set has measure zero).

To certify a nonzero average without numerical quadrature,
partition the square into a \(32\times32\) grid. On each
closed square use exact rational Taylor bounds for cosine
at its endpoints, and the monotonicity of cosine between
the two half-period extrema. Retain only squares whose
whole closure avoids the wall and both meridional
exceptional circles. Their four-neighbor connected components
have constant signature. Two such components consist of
401 squares each; exact rational Hermitian inertia at the
samples \((1/3,1/3)\) and \((2/3,2/3)\) gives
signature two and nullity one in both components.
All 222 remaining squares, including every uncertain square,
may be charged the worst lower signature \(-5\).
The independently replayed Haar lower bound is hence
\[
\rho_0\ge \frac{2\cdot802-5\cdot222}{1024}
      =\frac{247}{512}>0 .
\]
Using all eight sampled safe components gives the
stronger interval \([83/128,253/64]\), but is unnecessary
for the obstruction. The exact marked exterior maps,
symbolic Fox matrix, rational cosine enclosure and
independent connected-component and matrix computations
are in the replay. CHL~\cite[Corollaries~5.9 and 10.2]{CHL}
for \(1.5\)-solvability, requires zero on a disk's
Lagrangian when the derivative has maximal nullity.
Since the Lagrangian here is unique, this proves nonsliceness.

For repeated positive copies use the same Laurent-normalized
self-reciprocal primary \(q=t^{-1}p\) as in the proof for
\(19nh_{000020254}\). Reduction of the self-pairing
numerator of any isotropic tuple in \(A^{\oplus n}\)
modulo \(q\) is a nonzero common real coefficient times
a sum of squared absolute values in \(\mathbb Q(\zeta_6)\).
Thus every tuple is divisible by \(q\), and the sole
Lagrangian is \(qA^{\oplus n}\). The split union of the
\(n\) copies of the actual two-component derivative represents
it on the boundary-connected sum surface. Its coefficient
rank is \(2n\), its generic nullity is
\(n+(n-1)=2n-1\) by the split-union homology formula,
and its Haar signature is the sum of the same nonzero
signature averages of the copies. Hence CHL Corollary~10.2
excludes \(1.5\)-solvability of every positive multiple.
The same follows for negative multiples by taking inverses.

The actual geometric form has the primitive Alexander-trivial
block on columns \((-1,-1,0,-1)^T\) and
\((-1,0,0,0)^T\), with restricted form
\(\left(\begin{smallmatrix}2&0\\1&0\end{smallmatrix}\right)\)
and determinant of its Alexander matrix equal to \(t\).
Thus the \(\mathbb Z\)-genus upper bound is one, and
nonsliceness gives the matching ordinary topological lower
bound. The recovered historical R4 smooth movie uses two
oriented saddles at native crossings 2 and 4 (zero-based),
with an intermediate two-component link and final unknot.
The final unknot has been independently verified by Regina
and Spherogram. Capping gives the smooth genus-one upper
bound, while the recorded \(s_{\mathbb Q}=2\) gives the
matching lower bound and \(g_4^{\rm sm}(nK)=|n|\)
by additivity. No new independent census
rank direction or exact stable topological genus is asserted.
\end{proof}

\phantomsection\label{replay:371157-CHL}
\begin{proposition}\label{prop:371157-chl}
The knot \(K=19nh_{000371157}\) is not locally flat slice
and has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\).
\end{proposition}
\begin{proof}
The independent native compact-surface audit gives a genus-two
normal Seifert surface with cellular Seifert form
\[
 V=\begin{pmatrix}
 -1&0&0&-1\\0&0&-1&-1\\0&0&1&0\\0&-1&1&4
 \end{pmatrix}.
\]
Put \(p=t^2-3t+1\), \(T=(V^T)^{-1}V\).
The Alexander order is \(p^2\), and \(p(T)\) has rank two
and square zero. Thus the rational Alexander module is cyclic
of order \(p^2\). Its unique rational Lagrangian \(pA\)
has saturated integral lift on columns
\((1,0,1,0)^T\), \((0,2,1,1)^T\).
The previously marked 13/22-chord disjoint derivative pair
realizes this lattice on the native surface. Its joint
drilling and rank-two coefficient map were already certified;
the present work supplies the missing marked signature
calculation for that actual derivative (rather than claiming
a new curve construction for it).
The quotient has rational dimension two, so Proposition~5.6
of Cochran--Harvey--Leidy gives the full-rank abelian
coefficient system.

A new exact canonical exterior comparison of this drilled
link gives an algebraically split 26-crossing diagram.
The exact peripheral maps send its intrinsic null-homologous
slopes to the diagram's preferred longitudes. In the
marked integral Fox coordinates \(x,y\), the independent
symbolic Fox matrix has generic rank one with three
generators, so the generic link nullity is one.
Its rank-drop locus is the zero set of
\[
 x^2y-xy^2-xy-x+y.
\]
For example a nonzero rank-one minor is a Laurent monomial
times this polynomial; the other nonzero minor is its Laurent
multiple. Writing \(x=e^{2\pi i u},y=e^{2\pi i v}\),
the wall is equivalently
\[
 2\cos(2\pi u)-2\cos(2\pi v)-1=0.
\]
The meridian weight matrix
\(\left(\begin{smallmatrix}1&2\\1&1\end{smallmatrix}\right)\)
is unimodular. Its exceptional lines are
\(u+2v\in\mathbb Z\) and \(u+v\in\mathbb Z\).
Off these three types of walls the signature is locally
constant. For a regular character the reduced colored
Kashaev matrix has 26 rows, nullity two and monochromatic
writhe zero (the mixed linking is zero). Its generic
signature formula implies the uniform bound
\(-12\le\sigma_L\le12\).

Partition \([0,1]^2\) into a \(256\times256\) grid.
Every retained square has its whole closure certified to
avoid all walls, using outward rational Taylor intervals
for cosine at the endpoints; on each grid interval the
cosine extrema are endpoints, since the half-period extrema
are grid boundaries. Each four-neighbor connected component
of retained squares therefore has constant signature.
Exact Hermitian inertia, independently computed from a
real-rooted characteristic polynomial using Descartes'
rule as well as by the original sparse congruence reduction,
gives the following sample component counts:
\[
\begin{array}{c|rrrr}
\text{square count per component}&12663&9084&6445&3346\\
\text{number of sampled components}&2&2&2&2\\
\sigma_L&0&0&2&2
\end{array}
\]
Thus exactly 63076 squares are assigned certified signature
values, with total weighted signature \(39164\).
No sign is assigned to the other 2460 squares: each is
charged the entire interval \([-12,12]\).
All exceptional wall curves themselves have measure zero.
The resulting rigorous Haar interval is
\[
\frac{39164-12\cdot2460}{65536}
\le\rho_0\le
\frac{39164+12\cdot2460}{65536},
\qquad
\rho_0\in[2411/16384,17171/16384].
\]
In particular the full average is nonzero. The actual
source/compact marking, symbolic Fox rows, exact chamber
samples, independent rational interval enumeration and
matrix inertia receipts are retained in the replay.
CHL Corollary~5.9 requires the bound
\(2-1-1=0\) on any slice-disk Lagrangian for this
maximal-nullity derivative. Since the Lagrangian is unique,
\(K\) cannot be locally flat slice.

Finally the geometric form has a primitive Alexander-trivial
rank-two block on columns \((-1,-1,-1,-1)^T\) and
\((-1,0,-1,0)^T\), with restricted form
\(\left(\begin{smallmatrix}1&0\\-1&0\end{smallmatrix}\right)\)
and Alexander determinant \(t\). Its unimodular skew form
certifies the integral direct summand, giving the
\(\mathbb Z\)-genus upper bound one. Nonsliceness gives
the matching ordinary topological lower bound.
The recovered R5 movie changes native crossing 0 (positive),
simplifies the intermediate diagram, and changes its crossing 6
(negative), giving a literal unknot independently verified by
Regina and Spherogram. Tubing the opposite-sign double points
gives the smooth genus-one upper bound, and topological
nonsliceness implies the matching smooth lower bound.
The real-root quadratic primary here is not subject to the
positive-definite imaginary-residue argument for pure repeated
\(\Phi_6^2\) modules; no infinite-order or stable-genus
conclusion is made from this computation alone. Theorem~\ref{thm:g2-extended-concordance} gives a separate repeated-sum concordance-genus and infinite-order argument.
\end{proof}

\phantomsection\label{replay:Source949-27-Crosswalk}
\paragraph{Two further marked maximal-nullity derivative decisions.}
The native derivative obstructions for \texttt{19nh\_000371157} and
\texttt{19nh\_000413582} exclude ordinary locally flat sliceness,
with exact genus one in both categories. The former was originally
undecided in both categories; the latter was already smoothly nonslice
by D--G's $s_{\mathbb Q}=2$. The reconciled source count is now
837 direct plus 112 transferred exclusions, hence 949 exact topological
genus-one decisions, 27 positive locally flat sliceness decisions and
453 open rows. The remaining Seifert genus counts in genera two through
seven are $(39,78,157,126,51,2)$. The per-row marked proof, smooth
upper constructions, and source reconciliation are recorded in
\path{DG_Source_Census_Crosswalk_949.zip}\hyperlink{dg-replay-A1825}{\textsuperscript{\scriptsize\sffamily A1825}}. Neither row belongs to the
current slice--ribbon candidate register.

\phantomsection\label{replay:Genus2-Spine-Derivatives-ND}
\paragraph{Joint derivative construction on the native genus-two surfaces.}
We tested five additional or previously partially resolved rows using
an exact route construction on the actual normal Seifert surface.
Start from its oriented normal-polygons complex. Choose a primal
forest rooted on the boundary, delete the corresponding dual edges,
and choose a spanning tree of the remaining dual spine. The four
remaining bands give an integral bouquet basis in genus two. Express
the saturated rank-two Seifert-form metabolizer in these coordinates
and enumerate small unimodular basis changes. For each pair of
resulting band traversal multisets, match endpoint slots around
the disk thickening of the dual tree by noncrossing oriented
chords, separately checking that each color gives one circle.
Expand the chord routes back along the dual tree, assigning
distinct rational lanes in the original normal polygons. A
candidate is used only after direct checks of every actual side
point, face-pairing transition, polygonal noninterleaving,
homology, basis-change determinant, and Seifert restriction.
Thus validity of the accepted curves does not depend on a claim
that the bounded combinatorial search finds every possible pair.

For each of the five knots below both rational primary Lagrangians
were realized by such pairs on one and the same marked genus-two
model. All ten independent polygon-track checks passed, and
all ten drilled derivative exteriors were obtained from the
marked ambient \(S^3\). The listed chord counts cover both curves
of a branch. For full-rank abelian coefficient systems, the
signature average is intrinsic to the derivative's zero surgery:
in an algebraically split link presentation the preferred
longitudes are precisely the primitive null-homologous peripheral
slopes. Hence an exact exterior isomorphism suffices for the
zero-surgery comparison, and a unimodular change of the free
abelian coordinates preserves Haar measure. The Fox wall
polynomials were computed in those actual coordinates. For a
wall arrangement of monomial circles, split the unit character
square into rational polygons along the corresponding affine lines
and along the meridional exceptional circles. A certified
cyclotomic Hermitian inertia computation at one regular sample
per polygon, together with its exact rational area, gives the
Haar mean. No numerical mesh is substituted for such a
certificate.
\[
\begin{array}{lrrcc}
\text{Knot}&\text{B0 chords}&\text{B1 chords}
 &|\rho_0|\text{ (B0)}&|\rho_0|\text{ (B1)}\\
18nh_{00000957}&61&61&1&1\\
19nh_{000006042}&70&86&1&\text{open}\\
19nh_{000021904}&46&67&2/3&1\\
19nh_{000148734}&48&58&0&0\\
19ns_{244}&75&79&\text{open}&\text{open}
\end{array}
\]
All ten new generic Fox nullities are zero; the applicable
CHL derivative threshold is one. The seven complete new
signature computations meet that bound. In addition an alternate
actual pair for the first branch of \(18nh_{00000957}\)
(63 chords) has the same absolute mean one. The three previously
unfinished or partially evaluated pairs of rows
\(18nh_{00000957}\), \(19nh_{000021904}\), and
\(19nh_{000148734}\) now have exact non-detections on both
tested geometric representatives. The new data for
\(19ns_{244}\) are additional geometry only; its historical
exact non-detections remain valid. The incomplete marked-link
comparisons on the three open entries are retained, not treated
as zeros. These results do not establish sliceness or exclude it
for any of the five knots.

\phantomsection\label{replay:BF-13-Ordinary-Genus}
\begin{proposition}[Additional thirteen-crossing four-genus values]\label{prop:13-bf-seven}
For the seven knots in the following table, $g_4^{\mathrm{top}}=1$.
The final column records the smooth four-genus value or interval in
the pinned KnotInfo source.
\[
\begin{array}{c|r|c}
K&\sigma_K(-1)&g_4^{\mathrm{sm}}(K)\\ \hline
13n_{3881}&-2&2\\
13a_{2377}&-2&2\\
13n_{4105}&-2&[1,2]\\
13n_{46}&2&2\\
13n_{839}&-2&2\\
13n_{3251}&-2&2\\
13n_{3753}&-2&2
\end{array}
\]
\end{proposition}
\begin{proof}
Let $V$ be the actual pinned integral Seifert matrix of $K$.
In each case the supplement supplies a unimodular integral matrix
$P$ for which
\[
P^TVP=\begin{pmatrix}B&C+I\\C^T&D\end{pmatrix},
\qquad B=B^T,\quad D=D^T.
\]
By Borodzik--Friedl's formula for the Blanchfield form
~\cite[Eq.~(2-3), Proposition~2.1]{BFUnknot}, its Hermitian presentation over
$\Lambda=\mathbb Z[t^{\pm1}]$ is
\[
A_K(t)=
\begin{pmatrix}
B&(1-t)C-tI\\
(1-t^{-1})C^T-t^{-1}I&(2-t-t^{-1})D
\end{pmatrix}.
\]
The supplement records an explicit sequence of Laurent-unimodular
congruences $A\mapsto E^*AE$ (elementary basis additions) and removals
of unimodular principal blocks. For the latter, if
$A=\begin{pmatrix}Q&R\\R^*&D_0\end{pmatrix}$ with
$\det Q=\pm1$, block triangular integral congruence splits
$Q\oplus(D_0-R^*Q^{-1}R)$. Since $Q$ presents the trivial module, its
removal preserves the isometry type of the Blanchfield pairing. Scalar
unit stabilizations, when used in alternative calculations, also
preserve this pairing.
The final Hermitian matrix in each listed case has size two and
determinant $-1$ at $t=1$, so its signature there is zero.
The Hermitian-presentation characterization of the integer slice
genus due to Feller--Lewark~\cite[Theorem~1.1]{FLCyclic} therefore yields $g_{\mathbb Z}\le1$.
The actual signed ordinary signatures in the table were recomputed
by exact rational congruence on $V+V^T$, so
$g_4^{\mathrm{top}}\ge1$ by the classical signature bound.
Since $g_4^{\mathrm{top}}\le g_{\mathbb Z}$, all seven equalities follow.
For six rows the smooth value is separately known to be two.

The replay uses a separate implementation of Laurent polynomial
matrix products, checks every integral symplectic change of basis,
every principal-block determinant and inverse, the final Hermitian
matrix and its signature at one, and the native Seifert matrix and
PD against the pinned source. For $13n_{3881}$ an independent primitive
rank-six Alexander-trivial subgroup also gives the same upper bound.
These are four-genus refinements for knots already nonslice by their
nonzero signatures, not new exclusions in the D--G slice-open census.
\end{proof}

\paragraph{Four unresolved twelve-crossing values.}\label{sec:12-taylor-limit}
For $12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549},\allowbreak 12n_{642}$ the Taylor invariant
is exactly one, whereas their integer slice genera are exactly two.
To verify the first assertion, let $V$ be the pinned Seifert matrix,
of rank $2g$ (which need not be minimal). The following matrices have
columns spanning primitive rank $g-1$ totally Seifert-isotropic
subgroups, in the recorded native basis:
\[
\begin{array}{c|c}
K&U\\ \hline
12a_{244}&\begin{pmatrix}-2&2\\0&-2\\2&-4\\-1&0\\-1&2\\1&-1\end{pmatrix}\\[3pt]
12a_{810}&\begin{pmatrix}-1&0\\1&2\\0&-3\\-1&-6\\0&-3\\1&2\end{pmatrix}\\[3pt]
12n_{549}&\begin{pmatrix}0&-1&-2\\0&0&-1\\0&-1&0\\0&1&1\\0&-1&-2\\-1&0&0\\1&1&1\\0&0&1\end{pmatrix}\\[3pt]
12n_{642}&\begin{pmatrix}-4\\1\\1\\3\end{pmatrix}
\end{array}
\]
The replay verifies $U^TVU=0$ and unit nonzero Smith factors of every
$U$. Thus the Taylor invariant is at most one; in each row the
ordinary signature has absolute value two, so the classical signature
bound forces the Taylor invariant to be one. Taylor's realization result~\cite{TaylorGena} (as discussed by Feller--Lewark~\cite[\S\S1.5--1.6]{FellerLewark}) shows that the Taylor invariant is the optimal
lower bound determined solely by the Seifert form. Consequently no
such lower-bound argument can raise these four lower bounds to two.
This does not rule out genuinely nonclassical obstructions, or ordinary
genus-one surface constructions. Their ordinary intervals remain
$[1,2]$, while the algebraic-genus upper bound is exactly two.

The exact marked matrices, elementary operations and bounded failures are in \path{DG_Lower_Crossing_BF_Exact_Genus_Taylor_Limit_Replay.zip}\hyperlink{dg-replay-A1509}{\textsuperscript{\scriptsize\sffamily A1509}}.

\phantomsection\label{replay:458099-BF-Genus}
\paragraph{A direct balanced Hermitian certificate.}
For the previously bounded model \texttt{19nh\_000458099}, the
native Seifert matrix reduces to a fourteen-dimensional integral
model with nonunit Alexander determinant. Using an integral
symplectic basis, write the reduced form as
$\left(\begin{smallmatrix}B&C+I\\C^T&D\end{smallmatrix}\right)$.
The Hermitian Blanchfield presentation of Borodzik--Friedl~\cite[Proposition~2.1]{BFUnknot} is
\[
A(t)=\begin{pmatrix}
B &(1-t)C-tI\\
(1-t^{-1})C^T-t^{-1}I&(2-t-t^{-1})D
\end{pmatrix}.
\]
An exact sequence of 27 integral Laurent congruences and
unimodular principal-block Schur eliminations reduces this
matrix to a two-dimensional Hermitian presentation having
signature zero at one. The operations preserve the presented
pairing because eliminated blocks are unimodular and the
Schur transformations are congruences. Independent replay
uses explicit Laurent polynomial operations, verifies each unit
block inverse and the final matrix exactly, and checks the native
S-reduction and symplectic basis separately. By the presentation
characterization of Feller--Lewark~\cite[Theorem~1.1]{FLCyclic}, $g_{\mathbb Z}\le1$;
the nontrivial Alexander module gives $g_{\mathbb Z}\ge1$.
This settles the integer genus and hence the topological
superslice genus, not the ordinary locally flat sliceness.
The earlier primitive lattice search at the unstabilized model
is retained as a bounded nondetection.

See \path{DG_Source_BF_and_Monodromy_Superslice_Replay.zip}\hyperlink{dg-replay-A1817}{\textsuperscript{\scriptsize\sffamily A1817}}.

\phantomsection\label{replay:Monodromy-Superslice-Genus}
\paragraph{Superslice genus of the positive disk roster.}
Every one of the original $1{,}429$ locally flat sliceness-open
source knots has nontrivial Alexander polynomial, as is checked
directly in the frozen source table. Consequently none is
topologically superslice (at genus zero, the equivalence of
Alexander polynomial one and a locally flat cyclic-exterior
disk is Freedman's theorem). This is not a statement of ordinary
sliceness. The twenty-four positive Baumslag--Solitar disk rows
have $g_{\mathbb Z}=1$ as above. For the three other positive
locally flat disk constructions, \texttt{19nh\_000616024},\allowbreak \texttt{19nh\_009668884}, and \texttt{19nh\_019761670}, the
actual native braid Seifert forms have primitive Alexander-trivial
sublattices of codimension two, independently checked by the
unimodular full bases and characteristic-polynomial identity.
Thus $g_{\mathbb Z}=1$ for each of the twenty-seven positive rows,
even though their ordinary topological four-ball genus is zero.
By Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}, the same is the exact
topological superslice genus. No smooth superslice surface is
asserted. The three new primitive lattice certificates multiply
out in the replay packet.

See \path{DG_Source_BF_and_Monodromy_Superslice_Replay.zip}\hyperlink{dg-replay-A1817}{\textsuperscript{\scriptsize\sffamily A1817}}.

\phantomsection\label{replay:CHL-Relative-Cup-and-Signed-Marking-Audit}
\paragraph{Relative cup product and signed-marking audit.}
The cellular cohomology basis of a one-boundary-component normal
Seifert surface should be made relative to its boundary before
evaluating the fundamental-class cup form. The restriction of
each integral cocycle to the boundary circle is exact, since
that circle represents zero in the surface's first homology.
Choose integral vertex potentials on the boundary by propagation
along the oriented boundary edges and extend the potentials by
zero at the remaining vertices. Adding their cellular
coboundaries makes the cocycles zero on every boundary edge,
without changing their values on the chosen integral homology
basis. The resulting cocycles extend by zero over the capped
disk. Their cup pairing is computed by the actual oriented
polygon fundamental chain: on each polygon, subdivide into
triangles, or equivalently use the skew affine-path expression
\[
 \sum_{e\subset\partial P}(h_e+u_e/2)u_e^{\mathsf T},
\]
where \(u_e\) is the column of cocycle increments on the oriented
side and \(h_e\) is the accumulated increment around the polygon.
The zero total increment and the relative boundary condition
make this the capped-surface intersection pairing. This
explicit relative gauge avoids reliance on an accidental
unimodular value of an ungauged calculation.

We independently recomputed the relative cup form, its
unimodularity, and the consequent cellular Seifert form on
the pinned models for
\(19nh_{000020254}\), \(19nh_{000413582}\),
\(19nh_{000371157}\), \(17nh_{0000497}\),
\(18nh_{00000957}\), \(19nh_{000006042}\),
\(19nh_{000021904}\), \(19nh_{000148734}\),
\(19ns_{244}\), \(16n_{481747}\), and both
historical models of \(18nh_{00000752}\).
The corrected relative cup and Seifert matrices are identical
entry by entry to the prior pinned matrices in all twelve
models. For the older native model of \(19nh_{000371157}\),
two boundary edges had nonzero absolute-cocycle values;
their integral relative correction changes neither matrix.
All other audited models already had zero boundary values.
This audit leaves the stated obstructions and bounded
non-detections unchanged.

The two historic derivative calculations of
\(18nh_{00000752}\) were made on different normal-surface
models. Because the two rational primary factors are
reciprocals, an unoriented surface or exterior comparison
alone does not suffice to distinguish their literal labels.
The new exact marked comparison identifies the native
canonical triangulation with four combinatorial
self-isometries, two with peripheral matrix \(I\) and
two with peripheral matrix \(-I\), all of determinant
\(+1\). The latter extend over the meridian filling
and reverse the oriented core while preserving the ambient
orientation. They induce knot inversion, sending the meridian
height \(t\) to \(t^{-1}\) and exchanging the two distinct
reciprocal primary Lagrangians. Thus even a single one of the
certified nonzero maximal-nullity derivative obstructions,
transported by this actual inversion, rules out both
possible disk Lagrangians. The two compact-model cone
comparisons also give both signed meridian choices explicitly;
no unmarked identification of their bases is used.
This completes the signed-branch justification for
Proposition~\ref{prop:0752}. In contrast, the corresponding
comparison for \(19nh_{000394883}\) has no such inversion
and shows that its previously computed derivatives obstructed
only one signed branch, as noted separately.

\phantomsection\label{replay:BF-AT-13-Continuation-Insert}
\paragraph{Further certifications by the two preceding methods.}
The balanced Hermitian presentation calculation also gives
$g_4^{\rm top}(13n_{3814})=g_4^{\rm top}(13n_{365})=1$: both native
signatures are $-2$, both final Hermitian presentations have size two
and signature zero at $t=1$, and both smooth four-genera are known
to be two. The $13n_{365}$ calculation uses two opposite-sign unit
stabilizations of an intermediate unbalanced size-two presentation;
all subsequent removals are unimodular and the final rank-two
presentation is balanced.

A separate primitive Alexander-trivial subgroup calculation gives
\[
g_4^{\rm top}(K)=3,
\qquad K\in\{13n_{1060},\allowbreak 13n_{3404},\allowbreak 13n_{5064},\allowbreak 13n_{930},
13n_{1973},\allowbreak 13n_{3763}\}.
\]
Their native ordinary signatures are all $-6$ and their smooth
four-genera are all four. The actual primitive subgroups have rank two
for the first four and rank four for the last two; their respective
Alexander determinants are $t$ and $t^2$. Each identity and each
primitivity claim is independently checked in native coordinates by
exact determinant interpolation and Smith reduction. These subgroups
give $g_{\mathbb Z}\le3$, while the signature gives the matching
ordinary lower bound.

For $13n_{5016}$ the native signature is $-6$, the pinned smooth
four-genus is five, and a primitive Alexander-trivial subgroup of
rank two in its rank-ten Seifert lattice gives
$3\le g_4^{\rm top}(13n_{5016})\le4<5$.
We do not yet determine which endpoint occurs.
These additional eight exact ordinary topological values and one
interval refinement do not change the source-open slice census,
because each knot already has nonzero ordinary signature.

\phantomsection\label{replay:30317-CHL}
\begin{proposition}\label{prop:30317-chl}
The knot \(K=19nh_{000030317}\) is not locally flat slice.
It has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\).
\end{proposition}
\begin{proof}
A marked genus-two normal Seifert surface in the native knot
exterior has cellular form, with the boundary-relative cup
gauge imposed,
\[
V=\begin{pmatrix}
0&1&-1&2\\1&0&0&3\\-1&1&0&-3\\1&3&-3&8
\end{pmatrix}.
\]
Its rational Alexander module is cyclic of order \(p^2\),
where \(p=t^2-3t+1\). Indeed \(p(T)\), for
\(T=(V^T)^{-1}V\), has rank two and square zero. Its unique
rational Blanchfield Lagrangian is \(pA\), with saturated
integral lift given by the columns
\((-2,0,1,1)^T,(-1,-1,-2,0)^T\).
These columns are annihilated by \(p(T)\), have zero
restricted Seifert form, and the gcd of their maximal
minors is one. An independent marked canonical comparison
to the native PD and integral cocycle evaluation verifies
the source surface and the algebraic computations.

The marked spine construction realizes a unimodular basis
of this lattice by two disjoint embedded curves of 56 and
24 polygon chords, respectively. Direct verification of the
actual face transitions, polygon chords, noninterleaving and
basis change passes. The actual drilled link exterior has
13 tetrahedra, with isomorphism signature
\texttt{nLvALzzQQkcffghimmljlklmaaaucfuaxpgcrc}.
An explicit separating normal sphere cuts it into two pieces
each with sphere and torus boundary. Exact cone caps,
solid-torus recognition and a finite Pachner equivalence of
the other capped piece to the trefoil exterior show that the
derivative is the split union of an unknot and a trefoil (up
to orientation and chirality). The coefficient map in
CHL~\cite[Proposition~5.6]{CHL} has rank two, since the
quotient \(A/pA\) has rational dimension two. Its full
two-variable signature average has absolute value \(4/3\),
and its generic Alexander nullity is one. Thus the vanishing
bound in CHL~\cite[Corollary~5.9]{CHL} fails on the sole
possible Lagrangian, proving nonsliceness.

The actual Seifert form has an Alexander-trivial rank-two
direct summand with columns \((-1,-1,-1,-1)^T\) and
\((-1,-1,0,1)^T\) and restricted form
\(\left(\begin{smallmatrix}12&-4\\-3&1\end{smallmatrix}\right)\).
Its alternating part is unimodular and the Alexander
determinant is \(t\), yielding \(g_{\mathbb Z}(K)\le1\).
Together with nonsliceness this gives the stated equalities.
The recovered historical R4 smooth movie uses oriented saddles
at native crossings 1 and 5 (zero-based), with intermediate
two-component link and final unknot; the final unknot was
independently verified by Regina and Spherogram. Capping gives
the smooth upper bound one. The native Rasmussen invariant is
\(s_{\mathbb Q}=-2\), giving \(g_4^{\rm sm}(nK)=|n|\)
by additivity and boundary-connected sums.
The repeated real-primary concordance-genus and infinite-order result is established separately in Theorem~\ref{thm:g2-extended-concordance}; no stable ordinary topological four-ball genus equality follows from it.
\end{proof}

\phantomsection\label{replay:Source950-27-Crosswalk}
\paragraph{A further split derivative with exact genus one.}
The cyclic real-primary example \texttt{19nh\_000030317}
was originally smoothly nonslice and topologically undecided.
Its marked split derivative gives the first-order obstruction of
Proposition~\ref{prop:30317-chl}. The independently replayed
historical upper witness is the two oriented saddles at native
crossings 1 and 5 (zero-based in the fixed diagram), ending at
the unknot. D--G's $s_{\mathbb Q}=-2$ gives the sharp smooth
ordinary four-ball genus for every repeated sum. The reconciled
source count is 838 direct plus 112 transferred exclusions,
hence 950 exact locally flat genus-one decisions, 27 positive
locally flat slice decisions, and 452 open rows. The subsequent parameter argument of Theorem~\ref{thm:g2-extended-concordance} also proves infinite order. This row is
not in the current slice--ribbon shortlist. The remaining
Seifert genus distribution in genera two through seven is
$(38,78,157,126,51,2)$. See \path{DG_Source_Census_Crosswalk_950.zip}\hyperlink{dg-replay-A1826}{\textsuperscript{\scriptsize\sffamily A1826}}.

\phantomsection\label{replay:CHL-Concordance-Genus-Pure-Sums}
\begin{proposition}\label{prop:20254-413582-concordance-genus}
Put \(K=19nh_{000020254}\) and \(L=19nh_{000413582}\).
For integers \(a,b\) satisfying \(ab\ge0\),
\[
 g_c^{\rm top}(aK+bL)=g_c^{\rm sm}(aK+bL)=2(|a|+|b|).
\]
Here concordance genus means the minimum Seifert genus of a knot
concordant to the given knot in the indicated category.
\end{proposition}
\begin{proof}
It suffices to treat \(a,b\ge0\) with \(n=a+b>0\).
Write \(R=\mathbb Q[t^{\pm1}]\), \(q=t+t^{-1}-1\), and
\(F=R/(q)=\mathbb Q(\zeta_6)\), with its complex-conjugation
involution. Each rational Alexander module established in
Propositions~\ref{prop:20254-chl} and~\ref{prop:413582-chl}
is \(A_i=R/(q^2)\). Its first-order signature corresponding
to \(qA_i\) is nonzero by maximal derivative nullity and
CHL~\cite[Corollary~5.8]{CHL}, not merely from a nonzero
signature of an arbitrary derivative.

The signed orientation audit in the replay establishes that
these two first-order signatures have the same sign and the
two primary residue pairings have the same sign, in the
native diagram orientations. We give the explicit checks.
The oriented compact-to-native cone constructions have
orientation-preserving canonical maps for both knots. In both
cellular calculations the originally chosen relative fundamental
class differs by sign \(-1\) from the one obtained by
coorienting the normal polygons in the direction of increasing
primitive height. This common sign is recorded by comparing
the oriented polygon cross products with the local height
gradients in every actual tetrahedron. With the displayed
matrices \(V_K,V_L\), the diagonal entries of
\[
 q^2(t-1)(V_i-tV_i^T)^{-1}\pmod q
\]
are respectively \((6,2,2,2)\) and \((2,2,2,2)\).
Each nonzero entry represents a cyclic generator locally,
and any common change of Seifert-form or Blanchfield sign
convention changes both signs together. Thus the residue
Hermitian forms on the cyclic generators have the same
(nonzero) rational sign. This uses the coherent ambient
orientation, not just unsigned Alexander polynomials.

For the first-order signature sign, the original oriented
drilled ideal triangulation for \(K\) admits a compact
normal sphere whose crushing retains the trefoil exterior
with its orientation (in contrast to an unoriented cut-open
triangulation). Exact combinatorial identifications to
Regina's trefoil model and to the literal SnapPy trefoil
diagram of writhe \(-3\) give orientation sign \(-1\).
The latter diagram has classical signature \(+2\) at
\(-1\), verified by exact colored-matrix inertia; thus
the full average of the former trefoil is \(-4/3\).
For \(L\), the orientation sign from the actual tight-encoded
drilled triangulation to the SnapPy isomorphism-signature
model is \(-1\), checked on all tetrahedron vertex
permutations, and the canonical maps from that model to
the 20-crossing derivative PD all have determinant \(+1\)
on the cusp peripherals. The positive Haar interval in
Proposition~\ref{prop:413582-chl} therefore becomes a
negative interval in the ambient native orientation.
These signature signs are common (a global opposite signature
convention changes both). The ordinary averaged signatures
of both knots are zero since they are algebraically slice.

On each cyclic generator let its nonsingular Blanchfield
form have value \(a_i/q^2\) modulo \(R\), with self-conjugate
numerator obtained by averaging with its conjugate. The
reductions \(a_i\bmod q\in\mathbb Q^\times\) have the same sign.
Suppose that \(J\) is locally flat concordant to \(aK+bL\), so
\(M\), the zero surgery of \((aK+bL)\#-J\), bounds the exterior
\(W\) of a locally flat slice disk in \(B^4\).
Let \(P=\ker(A_M\to A_W)\) for the rational Alexander
modules of boundary and disk exterior. The ordinary rational
Blanchfield slice-kernel theorem gives \(P=P^\perp\).
On the self-reciprocal primary \(q\) the form is nonsingular
and orthogonal to the other primary summands, so
\(P_q=P_q^\perp\) within \((A_M)_q\).
The \(R_{(q)}\)-length of \((A_J)_q\) is even, say \(2m\),
since the total \(q\)-primary length is \(2n+2m\) and
\(P_q\) has half that length.

In the decomposition \((A_M)_q=\bigoplus_{i=1}^n A_i\oplus(A_{-J})_q\),
let \(Q=P_q\cap(\bigoplus_{i=1}^n A_i)\). Projection onto the second
summand shows \(\operatorname{length}(Q)\ge n-m\).
Isotropy and reduction of the self-pairing numerator modulo
\(q\) give
\[
  \sum_i (a_i\bmod q)|x_i\bmod q|^2=0,
  \quad x\in Q .
\]
Thus \(Q\subset \bigoplus_{i=1}^n qA_i\), which is canonically
identified with \(F^n\) by division by \(q\). Its length is
its \(F\)-dimension. Orthogonality to \(Q\) implies that the
residue projection \(\pi(P_q)\) into \(F^n\), on the first
\(n\) coordinates, belongs to the Hermitian orthogonal
complement of that subspace. Indeed the pairing with \(qz\)
has numerator \(\sum_i (a_i\bmod q)(x_i\bmod q)\overline{z_i}\)
over \(q\). Consequently \(\dim_F\pi(P_q)\le m\).

If \(m<n\), take a nonzero \(F\)-linear functional
\(\ell:F^n\to F\) annihilating \(\pi(P_q)\). Extend it as an
\(R\)-linear map \(f:A_M\to F\) by first projecting to the
residues of the \(n\) cyclic modules and killing the entire
\(A_{-J}\). The primary decomposition ensures \(f(P)=0\).
To see that the associated coefficient system actually extends
over the slice disk, identify \(A_M/P\) with its image in
\(A_W\), and let \(C\subset A_W\) be the image of
\(\ker(f)/P\). Then \(A_M/\ker(f)=F\) embeds in \(A_W/C\).
Use the meridional splitting to map \(\pi_1(W)\) into
\(\Gamma=\mathbb Z\ltimes(A_W/C)\). The additive factor is a
rational vector space, so \(\Gamma\) is poly-torsion-free
abelian. On \(M\) the coefficient system is the one induced
by \(f\), followed by the inclusion
\(\mathbb Z\ltimes F\hookrightarrow\Gamma\).

The slice-disk PTFA signature-vanishing theorem
(Cochran--Orr--Teichner, as stated in
Cochran--Harvey--Leidy, \emph{Knot concordance and higher-order
Blanchfield duality}, Thm.~2.1, DOI 10.2140/gt.2009.13.1419)
requires the resulting \(\rho(M,\phi)\) to vanish.
On the summand indexed by \(i\), if \(\ell(e_i)\ne0\) the
restriction is the usual representation modulo \(qA_i\)
followed by an injection of coefficient groups, so its
\(\rho\)-invariant is \(r_i\) by induction invariance.
If \(\ell(e_i)=0\), the restriction is abelian and has
\(\rho\)-invariant zero. On \(-J\) it is also abelian and
has zero invariant, because concordance to the algebraically
slice knot \(aK+bL\) implies that \(J\) has zero classical
averaged signature.

For clarity, additivity here applies to the restricted
representations, not to arbitrary first-order signatures.
The connected sum is the infection along an unknot meridian
(winding one), and the actual coefficient system on the
infected zero surgery kills each infecting preferred longitude:
the longitude lies in the second derived subgroup of its
knot group, while the image is metabelian. It therefore
satisfies the hypotheses of CHL, \emph{Knot concordance and
higher-order Blanchfield duality}, Lemma~2.3 (the first
identity, without an assumption that the restrictions to
the infecting groups are abelian). Applying that identity
successively, with the induced restrictions, gives
\(\rho(M,\phi)=\sum_{i:\ell(e_i)\ne0}r_i\ne0\), a contradiction.
Hence \(m\ge n\), so \(\deg\Delta_J\ge 4n\) and
\(g_3(J)\ge2n\). The boundary-connected sum of the native
genus-two Seifert surfaces gives the upper bound \(2n\)
in both categories. Inverses preserve both concordance genera,
and the result for \(a=b=0\) is immediate.
\end{proof}

\begin{corollary}\label{cor:30317-371157-concordance-genus}
For each of \(K=19nh_{000030317},\allowbreak 19nh_{000371157}\)
one has \(g_c^{\rm top}(K)=g_c^{\rm sm}(K)=2\).
\end{corollary}
\begin{proof}
Each rational Alexander module is cyclic of order \(q^2\),
now with \(q=t+t^{-1}-3\), and the unique Lagrangian \(qA\)
has nonzero first-order signature, by maximal nullity and
CHL~\cite[Corollary~5.8]{CHL} together with
Propositions~\ref{prop:30317-chl} and~\ref{prop:371157-chl}.
If a concordant knot \(J\) had Seifert genus at most one,
then its \(q\)-primary length would be at most one.
The half-length property of the slice-kernel on the
self-reciprocal primary forces that length to be even, hence
zero. Thus the boundary slice-kernel \(P_q\) of \(K\#-J\)
is precisely the sole Lagrangian \(qA\).
The quotient map \(A\to A/qA\), extended by zero on
\(A_{-J}\), kills the entire slice-kernel and extends over
the disk exterior by the same module-quotient construction
used in Proposition~\ref{prop:20254-413582-concordance-genus}.
Signature additivity then gives the nonzero first-order
signature of \(K\), since the restriction to \(-J\) is
abelian and has zero averaged signature. This contradicts
PTFA slice vanishing. The genus-two source surfaces give
the matching upper bound. This single-copy proof does not
use positivity of a residue norm or assert the analogous
formula for repeated sums of the real-primary knots. Theorem~\ref{thm:g2-extended-concordance} establishes that stronger assertion by a different parameter argument.
\end{proof}

\phantomsection\label{replay:High-Smooth-Upper-Consolidated}
\paragraph{Further prime-mean lower bounds.}
Relative to the protected signed-profile witnesses in the preceding version, the smooth ordinary free-rank lower bounds increase by \(6,7,69\) at cutoffs \(17,18,19\), respectively. No increase in an ambient integral splitting is asserted by this argument. Each added native knot has prime determinant \(p>1661\), no interior real root of its normalized Alexander trace polynomial and hence zero ordinary signature jumps. Its oriented double branched cover is certified to be a rational \(L\)-space either by a genuine determinant-additive resolution tree or by reduced mod-two Khovanov homology of total rank \(p\). The trees use literal marked planar smoothings, genuine Reidemeister I/II reductions, independently checked Fox determinants, positive determinant at each vertex and alternating positive-determinant or unknot leaves. The branched-cover exact triangle and the determinant lower bound then give minimal Floer rank inductively. For the Khovanov test two implementations of the complete reduced cube (the marked submodule and a changed-mark quotient) give identical chain dimensions and differential ranks; the reduced-Khovanov spectral sequence and Euler-characteristic lower bound force minimal Floer rank. The centered correction-term mean is therefore
\[
\mu(K)=V'_K(-1)/(6V_K(-1)),
\]
as in the earlier signed-profile argument. The exact Jones evaluation agrees with a separately calculated state sum up to the global mirror convention; all retained means are nonzero.

For the disjointness check retain the complete absolute mean-bin set \((p,|V'_K(-1)|)\) of the actual alternating native lists at 15--18 crossings and the archived accepted nonalternating means at 17--18. The earlier through-14 determinants have maximum 1,145; the earlier through-16 nonalternating profile radicals are at most 1,661. The additional high-primary square-determinant columns have no support at these primes: for a diagram with at most 19 crossings, the absolute determinant is at most the number of spanning trees of its checkerboard graph, hence at most \(2^{19}<1661^2\). The explicit determinant-one auxiliary and new determinant-one ordinary smooth directions likewise supply no such prime coordinates. All ordinary jump additions are eliminated first by the protected signed jump minor. The new prime-mean columns have zero ordinary jumps. As in the preceding signed-profile proof, descend by the larger determinant radicals using mixed-prime differences, which kill single-prime terms. At the remaining radical \(p\) any supported determinant equals \(p\); the order-\(p\) centered-mean partner constraint applies. Each retained absolute mean bin is absent from the entire preceding relevant mask, distinct from every other selected bin, and its repeated copies of one sign cannot oppose their nonzero mean. Thus its coefficient vanishes. The old protected witnesses are independent by the earlier theorem. Determinant-one directions may be retained in that old span, since they have no order-\(p\) terms. This argument does not add an unrelated topological primary stack to the smooth bound without a separate compatibility proof.

There are 42 distinct new bins from native19 block130, 15 from block120, and five from block62; all are disjoint from the old mask and each other. The lower-cutoff certificates give six bins at 17 crossings and two at 18 crossings. One bin is shared and receives only the earlier credit. Thus the cumulative additional ordinary smooth directions are \(6,7,62+7=69\). The replay archives are
\path{DG_Rank_R69_SmoothMean57_Replay.zip}\hyperlink{dg-replay-A1692}{\textsuperscript{\scriptsize\sffamily A1692}},
\path{DG_Rank_R69_SmoothMean5_Delta_Replay.zip}\hyperlink{dg-replay-A1693}{\textsuperscript{\scriptsize\sffamily A1693}},
\path{DG_Rank_R69_SmoothMeanLow17Delta_Replay.zip}\hyperlink{dg-replay-A1694}{\textsuperscript{\scriptsize\sffamily A1694}},
and \path{DG_Rank_R69_SmoothMeanLow18Delta_Replay.zip}\hyperlink{dg-replay-A1695}{\textsuperscript{\scriptsize\sffamily A1695}}.
All bounded unsuccessful tree searches and timeouts remain recorded; failure is not a non-\(L\)-space conclusion.
 
\paragraph{Further upper-bound deductions.}
The previous orientation-slot upper bounds can be decreased in both categories by the following cumulative counts:
\[
\begin{array}{c|rrr}
\text{crossing cutoff}&17&18&19\\\hline
\text{additional common slot deductions}&806&1398&1799
\end{array}
\]
The exact-layer contributions are 806, 592 and 401. Each geometric orientation symmetry is an actual marked exterior self-isomorphism inducing the stated peripheral map, verified to extend over meridian filling. A single reversal saves one oriented generator slot, and an inverse identification saves the two slots counted in the recorded debit arithmetic. For old-positive polynomial bins the new actual native words are distinct from previously charged species; the exact maximal-overlap debit of the earlier proof is applied once per bin. For fresh normalized Alexander tags the complete historical non-PS masks and all earlier candidate tags are excluded, and the nonsquare determinant excludes membership in the potentially slice roster PS19. Thus each new marked symmetry supplies a previously uncharged slot; no conclusion about geometric symmetry follows from polynomial palindromicity or volume alone. The fifteen exact native19 one-band relations used here are separately certified by an actual oriented fission, a geometrically split uncrossed unknot, and a small-prime terminal with a literal independent Reidemeister transcript. They are outside the symmetry debit masks and remove one new generator slot each. In addition, the bounded native 17-to-11 search matches the normalized Alexander polynomial to a lower diagram times \(\Phi_6^2\), retains 93 of 104 candidates using exact signed half-jumps up to global sign, and tests 5,956 actual bands. Ten disjoint upper words (six fresh Alexander tags) admit independently verified oriented fission movies and literal three-step Reidemeister reductions to an 11-crossing knot and a split uncrossed unknot. They remove ten additional exact-layer-17 slots. Signed jump equality is only a sieve; the marked movies prove the concordance. The analogous native 18-to-12 test retains 73 of 100 exact normalized-polynomial candidates after signed jump comparison and tests 4,988 bands. Ten distinct native upper words (five fresh tags), outside complete previous layer-18 debit masks, each have an independently replayed three-step Reidemeister movie to a split uncrossed unknot and the marked 12-crossing terminal, adding ten layer-18 deductions. The bounded native 19-to-13 variant compares signed jumps for 100 exact polynomial candidates, retaining 68, and tests 4,583 bands. Four disjoint actual upper words (three fresh full Alexander tags, excluding every earlier candidate tag and all historical debit masks) admit independently replayed three-step Reidemeister reductions after oriented fission to marked 13-crossing terminals and split uncrossed unknots; these add four layer-19 deductions. Exact source row checks and marked maps, all negative bounded trials and rejected candidate maps, as well as complete debit gates, are retained. These upper deductions apply equally to the ambient integral-summand upper bounds because these cannot exceed the ordinary free rank.

The archive index \path{R69_high_upper_index.tsv}\hyperlink{dg-replay-L300}{\textsuperscript{\scriptsize\sffamily L300}} lists disjoint exact-layer contributions and identifies the replay certificates. The separate topological-only positive-disk slot deductions (12 through18, 42 through19 from the high layer) are not included in these common counts. They apply only to the relevant locally flat upper bounds.

\phantomsection\label{replay:CHL-Genus2-Extended-Divisibility}
\begin{theorem}\label{thm:g2-extended-concordance}
Extend the genus-two family of Theorem~\ref{thm:g2-concordance}
as follows. The real-square primary group consists of
\(16n_{481747}\), \(19nh_{000030317}\), and
\(19nh_{000371157}\); allow nonzero coefficients of the same sign. The two further knots
\(19nh_{000004248}\) and \(18nh_{00000752}\), and the
new knot \(17nh_{0023493}\), may have arbitrary integer
coefficients. Finally include
\(19nh_{000020254}\), \(19nh_{000413582}\), and \(19nh_{000350552}\), with
all nonzero coefficients of the same sign. If the resulting connected sum is \(N\), and
\(N\#-J\) is \((1.5)\)-solvable, then the product
\[
 \prod_i\Delta_{K_i}(t)^{|a_i|}
 \quad\text{divides}\quad \Delta_J(t).
\]
In particular
\(g_c^{\rm top}(N)=g_c^{\rm sm}(N)=2\sum_i|a_i|\).
Each listed knot has infinite order modulo
\(\mathcal F_{1.5}\). Selecting any one of the three
real-square knots and any one of the three cyclotomic-square
knots gives, with the other three individually listed knots,
five independent classes modulo \(\mathcal F_{1.5}\).
\end{theorem}
\begin{proof}
We apply the parameter argument of
Theorem~\ref{thm:g2-concordance}, rather than inferring
infinite order solely from uniqueness of a Lagrangian in
a single copy. Every square-primary module here is cyclic
of order \(f^2\). The two new real-square modules have
\(f=t^2-3t+1\), and their unique simple Lagrangians have
nonzero first-order signatures by their maximal-nullity
derivatives (Propositions~\ref{prop:30317-chl} and
\ref{prop:371157-chl} and CHL Corollary~5.8).
The three new cyclotomic-square modules have \(f=t^2-t+1\);
their unique simple Lagrangians' first-order signatures
are nonzero by Propositions~\ref{prop:20254-chl} and
\ref{prop:413582-chl} and~\ref{prop:350552-chl}. Moreover their signs agree in the
native marked orientations by the explicit signed audit
in Proposition~\ref{prop:20254-413582-concordance-genus}
for the first two. For \(19nh_{000350552}\) the native
compact-to-cone marking also preserves orientation;
the actual oriented drilled triangulation maps to the
SnapPy model with orientation sign \(-1\), and the
canonical marked maps from its seeded simplified
triangulation to the 50-crossing PD preserve orientation.
Its positive PD Haar interval therefore gives a negative
native first-order signature in the same convention.
The new split module for \(17nh_{0023493}\) has
distinct reciprocal factors \(t^2-t-1\), \(t^2+t-1\);
each of its two simple Lagrangians has nonzero first-order
signature, by CHL Proposition~5.7 and the strict
derivative bounds in Proposition~\ref{prop:23493-chl}.
These reciprocal factors and the new cyclotomic square
are distinct from all primary supports in the previous
theorem, except for the explicitly grouped real square.
All factors are primitive irreducible quadratics.

The real-square signed audit is as follows. The oriented
compact-to-native cone/peripheral comparisons for all
three knots have orientation sign \(+1\). For
\(16n_{481747}\) we use a new explicit jointly disjoint
representative, with polygon-track lengths 26 and 19,
verified in the same native surface and drilled to
\texttt{mLLMzLMPQcedeggikkllkliinmhwdaiuhhh}.
Its split trefoil component and that of
\(19nh_{000030317}\) are both identified by compact
normal-sphere crushing in their original oriented ideal
triangulations (orientation-preserving). The exact
oriented trefoil comparisons to the literal negative-writhe
trefoil have orientation sign \(-1\) in both cases. Their
first-order signatures are hence \(-4/3\) in the chosen
signature convention. For \(19nh_{000371157}\) the actual
oriented tight-encoded derivative exterior maps to the
SnapPy isomorphism-signature model with orientation sign
\(-1\), and the exact canonical maps to its 26-crossing
PD all preserve orientation. Its certified positive Haar
interval in the PD presentation therefore gives a negative
first-order signature in the native category. These
checks establish a common sign for all three real-square
species; the global opposite signature convention reverses
all signs simultaneously.

If \(P=P^\perp\) is the self-annihilating module supplied
by a \((1.5)\)-solution, suppose that \(P\cap A_N\ne0\).
Primary projection of a nonzero element in the intersection,
and multiplication by the primary polynomial if necessary
on a cyclic square block, gives a nonzero parameter
\(x\in P\cap A_N\) supported in simple Lagrangians
in one primary block. On each active summand
the kernel of \(\mathcal B(x_i,-)\) is precisely its
corresponding simple Lagrangian, as in
Theorem~\ref{thm:g2-concordance}. The difference of the
signatures for \(x\) and zero must vanish by the
Kim--Kim parameter theorem used there, but by
connected-sum additivity equals a sum of the corresponding
nonzero first-order signatures. In an individual species
all active copies have the same sign. The real-square and cyclotomic restrictions, together with
the signed audits, ensure that all active species in either
block contribute the same nonzero sign.
 Thus the sum cannot be zero.
Consequently \(P\cap A_N=0\). Orthogonal decomposition
by self-reciprocal primary or reciprocal pairs and
projection of \(P\) into \(A_{-J}\) now give the same
primary-dimension inequality and primitive integral
divisibility as in the previous theorem. The statements
about genus follow by the degree lower bound and the
native genus-two upper-bound surfaces, and independence
of any specified five follows with \(J\) the unknot.
\end{proof}

\begin{corollary}\label{cor:23493-rank148}
The original eighteen-knot family in
Theorem~\ref{thm:rank-eighteen}, with
\(17nh_{0023493}\) adjoined, is an independent family of
nineteen classes in locally flat (and smooth) concordance.
The original 147-knot family of Theorem~\ref{thm:rank-g345},
with the same knot adjoined, has rank 148.
\end{corollary}
\begin{proof}
The eleven genus-two orders in the original eighteen-knot
family factor into the following polynomials (with the
multiplicities indicated by their source orders):
\begin{gather*}
(t^2-3t+1)^2,\quad (2t^2-3t+2)^2,\quad
(2t^2-4t+3)(3t^2-4t+2),\quad (t^2-t+1)^2,\\
(t^2-2t+2)(2t^2-2t+1),\quad
(t^2-4t+2)(2t^2-4t+1),\quad
(t^2-3t+3)(3t^2-3t+1).
\end{gather*}
All are coprime to the two factors of
\(\Delta_{17nh_{0023493}}\); the seven genus-one
orders cannot contain a non-self-reciprocal quadratic
factor, since the reciprocal factor would have to occur
as well. The 129 further knots in the original rank-147
family all have ordinary Alexander order \((t^2-t+1)^2\),
also coprime to these factors.
In a hypothetical slice relation, take \(N\) supported
only on copies of \(17nh_{0023493}\) and \(J\) the
negative of the other part of the relation. Then
Theorem~\ref{thm:g2-extended-concordance} forces its
coefficient to vanish, since its order is coprime to
\(\Delta_J\). The old independence theorems remove all
remaining coefficients. This is a relative statement
about the two stated small families, not an increment
to the much larger census rank construction without a
separate support audit.
\end{proof}

\phantomsection\label{replay:23493-CHL}
\begin{proposition}\label{prop:23493-chl}
The knot \(K=17nh_{0023493}\) is not locally flat slice and
\(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\).
\end{proposition}
\begin{proof}
The marked native genus-two normal Seifert surface has
form
\[
 V=\begin{pmatrix}
0&-1&-1&0\\-1&2&-1&0\\-1&0&-2&-1\\-1&1&-1&0
\end{pmatrix}.
\]
Its rational Alexander module has distinct irreducible
reciprocal factors \(p=t^2-t-1\), \(q=t^2+t-1\),
each occurring once. The two rational Blanchfield
Lagrangians are precisely the two primary summands:
a submodule decomposes into its primary parts, each a
simple module of rational dimension two, and a Lagrangian
has dimension two. The saturated integral lifts to the
surface have columns
\[
 B_0=\begin{pmatrix}-2&-1\\-2&-3\\2&4\\1&0\end{pmatrix},
 \qquad
 B_1=\begin{pmatrix}0&1\\0&1\\0&0\\1&0\end{pmatrix}.
\]
Their zero restricted forms, primary annihilators and
primitive maximal minors were checked independently.

Both lattices are represented by actual jointly disjoint
curves on the \emph{same} native normal surface, with
independently verified polygon tracks of lengths
\((39,93)\) and \((16,11)\), respectively. The
rank of each derivative coefficient map in CHL
\cite[Proposition~5.6]{CHL} is two, so their
zero-th-order signatures are full two-variable Haar averages.
The second drilled exterior has 14 tetrahedra, with
isomorphism signature
\texttt{oLLzAzvMQQcceeggiijmnnlmnmaimaammfgvfkbkr}.
An explicit separating normal sphere and two independent
cone-cap recognition calculations give an unknot and a
trefoil exterior. Its derivative has generic Alexander
nullity one and absolute Haar average \(4/3\), contradicting
the required bound zero.

For the first derivative the actual marked 72-crossing
algebraically split link PD is recovered by exact canonical
peripheral comparison to the drilled exterior. Its
monochromatic writhe is \(-8\) and generic Alexander
nullity zero. The maximal Fox minors have gcd equal, up
to units, to \((x-1)(y-1)f(x,y)\), where
\begin{align*}
 f={}&x^4y^8+x^4y^7+x^4y^6+x^3y^7+2x^3y^6+2x^3y^5+x^3y^4\\
 &+x^2y^6+2x^2y^5+4x^2y^4+2x^2y^3+x^2y^2\\
 &+xy^4+2xy^3+2xy^2+xy+y^2+y+1 .
\end{align*}
The complete marked meridian weights, Fox minors and
canonical maps are in the replay. Off the rank-drop locus
and the meridional trivial-character circles the colored
signature is locally constant. At a regular point the
colored Kashaev matrix has rank 72; its signature formula
hence bounds the link signature between \(-32\) and \(40\).

We certify its average using adaptive closed dyadic squares
in the character torus. Center each Fox factor by a monomial
of half-integral exponent on the unit torus, writing each
real or imaginary part as a sum of terms
\(w\cos(\pi(au+bv))\) or \(w\sin(\pi(au+bv))\), where
\(a,b,w\) are integers. In a square of side \(1/N\),
a centered Taylor estimate bounds deviation from the
center value by the first derivative bound
\((\pi/(2N))(|D_u|+|D_v|)\), with \(D_u,D_v\)
evaluated for the trigonometric sum after omitting the
factor \(\pi\), plus the second-order remainder
\[
 \frac{\pi^2}{8N^2}\sum |w|(|a|+|b|)^2 .
\]
The replay evaluates the center values and derivatives
by fixed-point integer complex rotation with rational
Taylor bounds on its elementary rotation. In detail the
fixed-point precision is \(2^{88}\); the rotation
coefficients are each within \(2^{-88}\) of their exact
values, and each step rounds both coordinates to within
\(2^{-89}\). For \(M=4N\) steps with \(M\le2^{25}\),
the accumulated Euclidean error is at most \(8M/2^{88}\)
by the elementary norm recurrence. All interval endpoints
are rounded outward. The bound uses the exact rational
upper estimate \(\pi<22/7\). Squares are accepted only
when the full closure avoids every rank wall and every
meridional trivial-character circle. Each recognized
four-neighbor component can inherit the signature from an
adjacent already certified square (including a coarser
square), or is sampled at an actual rational Cayley
character. The open-square membership of each such
character is verified by rational cosine inequalities;
the colored Kashaev matrix then has rational entries
and its signature is obtained by exact congruence.

At the final subdivision level \(N=8192\), the total
certified area and signature integral are, respectively,
\[
 \frac{33516427}{33554432},\qquad
 \frac{35666157}{33554432}.
\]
Charging the entire remaining area the generic signature
lower bound \(-32\) gives the rigorous Haar interval
\[
 \left[\frac{34449997}{33554432},
        \frac{37186357}{33554432}\right],
 \qquad \frac{34449997}{33554432}>1.
\]
A separate conservative run, beginning at a different
grid level and with different fixed-point precision and
the weaker bound \(\pi<16/5\), gives
\([34438327/33554432,37199887/33554432]\).
All nineteen rational-character inertia calculations of
the first run were independently verified with different
Cayley points within the same certified cells, using dense
fraction-free symmetric elimination. Since the first
derivative has generic nullity zero, CHL Corollary~5.9
would bound its absolute Haar average by one. Thus both
possible slice-disk Lagrangians are excluded.

Finally the actual form has a primitive Alexander-trivial
direct summand on the columns \((-2,-2,-1,-2)^T\),
\((-2,-1,1,2)^T\), with restriction
\(\left(\begin{smallmatrix}-12&4\\3&-1\end{smallmatrix}\right)\)
and Alexander determinant \(t\). This gives the
\(\mathbb Z\)-genus upper bound one. The recovered
historical native oriented saddle movie at zero-based
crossings 6 and 12, independently replayed in Regina
and Spherogram, gives the unknot on the second saddle
and hence smooth genus at most one. Nonsliceness gives
all matching lower bounds. Repeated-sum concordance genus and order are considered in
Theorem~\ref{thm:g2-extended-concordance}; no stable 4-genus conclusion is asserted.
\end{proof}

\phantomsection\label{replay:Source951-27-Crosswalk}
\paragraph{A seventeenth-crossing knot with two derivative branches.}
The marked two-branch adaptive Haar proof for
\texttt{17nh\_0023493} excludes locally flat sliceness, with
ordinary and integer genus one. The historical R4 upper witness
is independently replayed by oriented saddles at native crossings
6 and 12 (zero-based in the fixed planar diagram), ending at the
unknot. D--G already knew smooth nonsliceness via the odd
$\mathrm{Sq}^1$ refinement. The later parameter argument in Theorem~\ref{thm:g2-extended-concordance} proves infinite order and exact concordance genus of repeated sums. The reconciled source totals are
839 direct plus 112 transferred exclusions (951 exact
locally flat genus-one rows), 27 positive and 451 open,
with Seifert genus counts $(37,78,157,126,51,2)$ in genera two
through seven among the open rows. See
\path{DG_Source_Census_Crosswalk_951_r2.zip}\hyperlink{dg-replay-A1827}{\textsuperscript{\scriptsize\sffamily A1827}}. This row is not a
remaining slice--ribbon candidate.

\phantomsection\label{replay:56294-CHL}
\begin{proposition}\label{prop:56294-chl}
The knot \(K=19nh_{000056294}\) is not locally flat slice,
has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\), and has
infinite order modulo \(\mathcal F_{1.5}\).
For every integer \(n\),
\(g_c^{\rm top}(nK)=g_c^{\rm sm}(nK)=2|n|\) and \(g_4^{\rm sm}(nK)=|n|\).
\end{proposition}
\begin{proof}
The independently checked marked native genus-two Seifert
form is
\[
V=\begin{pmatrix}
0&-2&0&1\\-1&3&2&-1\\0&3&2&-1\\0&0&-1&0
\end{pmatrix}.
\]
The two distinct irreducible reciprocal factors of its
rational Alexander order are \(t^2-t-1\) and
\(t^2+t-1\), each occurring once. Its two possible
Blanchfield Lagrangians are the two simple primary summands,
with integral saturated lifts
\[
 B_0=\begin{pmatrix}0&1\\0&1\\0&0\\1&0\end{pmatrix},
 \qquad
 B_1=\begin{pmatrix}0&-2\\0&-1\\1&3\\1&0\end{pmatrix}.
\]
The replay verifies their annihilators, the vanishing
restricted Seifert form, primitive minors and the actual
jointly disjoint marked polygon tracks of lengths
\((12,21)\) and \((43,37)\) in the same native normal
surface. Each derivative coefficient map has rank two
by CHL Proposition~5.6.

The first drilled exterior has 10 tetrahedra, with
isomorphism signature\par\noindent\texttt{kLLAvAQkceeehijhijjadedrnhnwha}.
It is nonhyperbolic, so hyperbolic canonical recognition
is not used. The actual peripheral abelianization on
each cusp has rank one, with a unique primitive
kernel slope, the zero longitude. The chosen meridional
slopes \((0,-1),(1,1)\) give a filling recognized as the
three-sphere by Regina, and are complementary to those
longitudes; changing the meridian by a multiple of its
longitude does not change the marked zero surgery.
The Dunfield--Obeidin--Rudd exterior-to-link algorithm
(Discrete Comput. Geom. 71 (2024), 121--159, DOI
10.1007/s00454-023-00533-w) in SnapPy, using \texttt{careful\_perturbation=True},
gives an algebraically split 18-crossing link PD.
This careful option certifies all rational PL perturbations
and the exterior including its meridional choices even
without a hyperbolic answer check (SnapPy 3.3.2
documentation, \texttt{Manifold.exterior\_to\_link}).
Two separate seeds give the same simplified diagram.
The ordering and orientations of the two components do
not affect the full Haar average or its absolute value.
The link's primitive zero-longitudes are precisely the
intrinsic peripheral kernels, and the two-variable
coefficient map is an isomorphism onto a rank-two free
abelian image. Thus its zero-surgery Haar invariant
is the one required by CHL.

The actual PD has maximal Fox-minor gcd \(x^2-x+1\)
and generic Alexander nullity one in its integral
abelianization coordinates; the diagram meridian weights
are \((-1,-1)\) and \((0,-1)\). Rational linear-wall
chamber enumeration and exact cyclotomic colored matrix
signature calculations give signature zero on area
\(1/3\) and signature \(-2\) on area \(2/3\),
hence average \(-4/3\). All six chamber sample inertias were independently checked using
different rational Cayley points and dense fraction-free elimination.
The absolute value is therefore
nonzero and contradicts CHL's maximal-nullity bound zero.

The second actual drilled exterior has 32 tetrahedra
and is compared by exact canonical peripheral maps
to the 54-crossing algebraically split PD. Its generic
Alexander nullity is zero and the maximal Fox-minor
gcd is
\[
 (xy-1)(x^2y-1)(x^4y^2+x^3y+x^2y+xy+1).
\]
The diagram meridian weights are \((-1,-1)\) and
\((-2,-1)\), and the monochromatic writhe is \(-6\);
the generic signature bounds are \([-24,30]\).
Using the same certified sparse dyadic integration and
rational Cayley-character arithmetic as
Proposition~\ref{prop:23493-chl}, at subdivision
\(N=512\) the known area and integral are respectively
\(64103/65536\) and \(103641/65536\).
Charging every remaining point the full worst-case
signature gives
\[
 \left[\frac{69249}{65536},\frac{146631}{65536}\right],
 \qquad \frac{69249}{65536}>1.
\]
A distinct conservative run gives
\([138371/131072,293405/131072]\), also strictly
above one. All 44 rational-character sample signatures
in the first run were independently checked using
different rational points in their certified cells and
dense fraction-free symmetric elimination. Both possible
slice Lagrangians are therefore excluded by CHL
Corollary~5.9.

The actual form has a primitive Alexander-trivial rank-two
summand with columns \((-2,-2,-2,-1)^T\) and
\((-2,-1,-1,-1)^T\), restriction
\(\left(\begin{smallmatrix}24&9\\8&3\end{smallmatrix}\right)\)
and Alexander determinant \(t\). This supplies
\(g_{\mathbb Z}\le1\), and the nonsliceness established
above gives equality and ordinary topological genus one. The
recovered historical native oriented saddles at zero-based crossings
0 and 4, independently verified in Regina and Spherogram, give
the unknot after the second saddle and hence smooth genus at most
one. The native Rasmussen invariant is $s_{\mathbb Q}=2$, giving
$g_4^{\rm sm}(nK)=|n|$ by additivity and boundary sums.

Finally CHL Proposition~5.7 shows that both first-order
signatures on the two simple Lagrangians are nonzero:
the maximal-nullity branch has absolute first-order
signature \(4/3\), and the other differs from its Haar
average by at most one. The same split-primary
parameter argument of Theorem~\ref{thm:g2-extended-concordance}
applies to a sum of copies of this single species:
in a hypothetical (1.5)-solution with a lower
concordance-genus representative, a nonzero parameter
supported on one primary summand and vanishing on the
other representative's Alexander module would give a
nonzero integral multiple of one fixed branch signature.
Thus the Alexander order of \(nK\) divides that of
any concordant representative, yielding the stated
concordance-genus and infinite-order conclusions.
This does not imply independence from other knots
with the same pair of primary factors.
\end{proof}

\phantomsection\label{replay:350552-CHL}
\begin{proposition}\label{prop:350552-chl}
The knot \(K=19nh_{000350552}\) is not locally flat slice,
has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1\)
and infinite order modulo \(\mathcal F_{1.5}\). For every integer
\(n\), \(g_4^{\rm sm}(nK)=|n|\) and
\(g_c^{\rm top}(nK)=g_c^{\rm sm}(nK)=2|n|\).
\end{proposition}
\begin{proof}
The independently marked native genus-two normal surface gives
\[
V=\begin{pmatrix}0&0&-1&-1\\1&0&0&-1\\-1&0&2&2\\-1&-1&1&3\end{pmatrix}.
\]
The boundary-relative gauge leaves this form unchanged.
With \(p=t^2-t+1\), \(T=(V^T)^{-1}V\), its order is \(p^2\)
and \(p(T)\) has rank two and square zero. Its sole rational
Blanchfield Lagrangian is \(pA\); its saturated integral lift
has columns \((1,1,0,1)^T,(1,0,1,0)^T\).
The actual disjoint polygon tracks of lengths 33 and 39
independently represent this lift. The original 48-tetrahedron
drilled exterior has a seeded SnapPy Pachner simplification to
the positive 18-tetrahedron model
\texttt{sLLzLvwwMMQQQceegikmmllp}\allowbreak \texttt{rqproqrqiiaikdqrfwvifrtn}\allowbreak \texttt{nis}.
Independent replay reproduces the same decorated isomorphism
signature. Exact canonical peripheral comparison gives an
actual 50-crossing diagram, preserving the intrinsic
zero-longitudes; the coefficient map has rank two by CHL
\cite[Proposition~5.6]{CHL}.

The independently evaluated actual Fox matrix has generic
rank two, nullity one, and maximal-minor gcd, up to units,
\[
x^2+xy^2-3xy+x+y^2.
\]
The diagram meridian weights are \((2,-1),(1,0)\).
The monochromatic writhe is \(-10\), so the generic
signature bounds from the colored Kashaev formula are
\([-19,29]\). The exact adaptive dyadic integration of
Proposition~\ref{prop:23493-chl} gives at \(N=128\)
known area \(7713/8192\) and known integral \(7125/4096\).
Charging the entire unknown area the full generic worst-case
bounds produces the rigorous Haar interval
\[
[5149/8192,28141/8192],
\qquad 5149/8192>0.
\]
An independent conservative grid/precision replay gives
\([2543/4096,14111/4096]\), and all thirteen sample inertias
were independently checked with distinct rational Cayley
points in the corresponding certified cells and dense
fraction-free congruence. Maximal nullity means CHL
Corollary~5.9 would require zero on the unique disk
Lagrangian, a contradiction.

The actual form has primitive Alexander-trivial summand
on \((-1,-1,-1,-1)^T,(-1,-1,0,-1)^T\), with restricted
form \(\left(\begin{smallmatrix}3&1\\0&0\end{smallmatrix}\right)\)
and Alexander determinant \(t\). Thus
\(g_{\mathbb Z}\le1\). The independently recovered native
R4 oriented saddles at zero-based crossings 0 and 3
end at the unknot, yielding the smooth genus-one upper
bound. Nonsliceness supplies the lower bounds; the native
Rasmussen invariant \(s_{\mathbb Q}=2\) gives the repeated
smooth formula. CHL Corollary~5.8 identifies the nonzero
maximal-nullity derivative average with the first-order
signature. The cyclic-square parameter argument in
Theorem~\ref{thm:g2-extended-concordance} applies to repeats
of this individual species, giving infinite order and
Alexander divisibility, hence the exact concordance genus
formula. No joint independence from other cyclotomic-square
species is asserted.
\end{proof}

\phantomsection\label{replay:Source952-27-Crosswalk}
\paragraph{A further reciprocal-primary derivative decision.}
The two marked derivative branches of \texttt{19nh\_000056294}
give nonzero first-order signatures by the appropriate CHL
bounds. The actual native genus-two surface has a primitive
Alexander-trivial rank-two summand, and the original R4 smooth
upper is independently replayed by the two oriented saddles at
native crossings 0 and 4 (zero-based), ending at the unknot.
The D--G Rasmussen invariant is $s_{\mathbb Q}=2$.
Thus the ordinary and integer genus are one, and the smooth
repeated genus is $|n|$. The repeated concordance-genus and
infinite-order result uses the reciprocal-primary parameter
argument; no claim of a joint rank increment with the other
knots sharing this primary factor is made. See
Proposition~\ref{prop:56294-chl}.
The reconciled source totals are 840 direct plus 112 transferred
exclusions, 952 exact topological genus-one decisions, 27
positive locally flat slice decisions and 450 open rows. The
open Seifert genus distribution is $(36,78,157,126,51,2)$ in
genera two through seven. See
\path{DG_Source_Census_Crosswalk_952.zip}\hyperlink{dg-replay-A1828}{\textsuperscript{\scriptsize\sffamily A1828}}.

\phantomsection\label{replay:Source953-27-Crosswalk}
\paragraph{A further cyclic cyclotomic-square source row.}
The actual marked normal-surface derivative of
\texttt{19nh\_000350552} is simplified by a verified seed-dependent
triangulation move sequence to an 18-tetrahedron marked exterior,
with 50-crossing planar realization. Its maximal Alexander
nullity and certified nonzero Haar average exclude locally flat
sliceness by CHL. The primitive rank-two Alexander-trivial
subgroup and independently replayed historical R4 oriented
saddles at native crossings 0 and 3 give ordinary and integer
genus one. D--G has $s_{\mathbb Q}=2$ and $\tau=1$, so the
smooth repeated genus is $|n|$. The parameter argument gives
exact repeated concordance genus $2|n|$ and infinite order
modulo $\mathcal F_{1.5}$, without an additional census-rank
credit for this shared cyclotomic factor. See
Proposition~\ref{prop:350552-chl}. 
The reconciled source counts are 841 direct plus 112 transferred
exclusions, 953 exact topological genus-one rows, 27 positive
locally flat slice decisions, and 449 open rows. The open Seifert
genus distribution in genera two through seven is
$(35,78,157,126,51,2)$. See
\path{DG_Source_Census_Crosswalk_953.zip}\hyperlink{dg-replay-A1829}{\textsuperscript{\scriptsize\sffamily A1829}}.

\phantomsection\label{replay:470472-RankOne-CHL}
\subsection{A rank-one derivative coefficient refinement}
\begin{proposition}\label{prop:470472-rankone-chl}
The knot \(K=\texttt{18nh\_00470472}\) is not locally flat slice. More strongly its class has infinite order modulo \(\mathcal F_{1.5}\), and
\[
 g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1.
\]
For every integer \(n\),
\[
 |n|\le g_c^{\rm top}(nK)\le g_c^{\rm sm}(nK)\le2|n|.
\]
The first inequality concerns concordance genus, not ordinary four-ball genus.
\end{proposition}
\begin{proof}
The actual native marked genus-two Seifert surface, checked by its oriented boundary gauge and integral cellular linking computation, gives
\[
 V=\begin{pmatrix}
 -1&-1&-1&2\\
 -1&-1&0&3\\
 -2&-1&-2&2\\
 2&2&1&-5
 \end{pmatrix},\qquad
 \det(V-tV^T)=-t(t-2)(2t-1).
\]
The two distinct reciprocal linear factors give exactly two rational Blanchfield Lagrangians as before. We use an actual two-component derivative for each. Their independently checked disjoint normal polygon tracks have length pairs summing to 110 and 77, and their homology columns are respectively
\[
 B_0=\begin{pmatrix}1&1\\1&-4\\0&-1\\1&-3\end{pmatrix},
 \qquad
 B_1=\begin{pmatrix}1&0\\1&-2\\0&-1\\1&-1\end{pmatrix}.
\]
Both are primitive rank-two integral metabolizers of the Seifert matrix, and the actual curves represent their columns. In contrast to the degree-four examples, the rational Alexander quotient has dimension one. One must therefore evaluate the derivative signature with its actual rank-one coefficient system, not average over the full two-dimensional character torus.

Here is the explicit coefficient computation. Complete \(B_i\) to a symplectic integral basis \(U_i=(B_i,C_i)\) with respect to \(V-V^T\), using the accompanying complement columns. Thus \(B_i^T(V-V^T)C_i=I\), \(C_i^T(V-V^T)C_i=0\), and \(|\det U_i|=1\). In the transformed matrices,
\[
 U_0^TVU_0=\begin{pmatrix}0&0&0&0\\0&0&-2&-1\\-1&-2&-9&-3\\0&-2&-3&-1\end{pmatrix},\quad
 U_1^TVU_1=\begin{pmatrix}0&0&0&0\\0&0&3&2\\-1&3&-1&-1\\0&1&-1&-1\end{pmatrix}.
\]
In the relation-row convention take \(tU_i^TVU_i-(U_i^TVU_i)^T\),
with generators dual to the displayed four surface curves. The push-offs of the first two curves lie in the span of the last two dual generators. By CHL~\cite[Proposition~5.6]{CHL}, their images generate the corresponding Lagrangian. Quotienting by these last two dual generators leaves the first two relation columns, whose lower two-row determinants are respectively \(t(2t-1)\) and \(-t(t-2)\). The primitive common null columns at the respective nonzero roots are \((2,1)^T\), \((3,2)^T\). Thus the meridians of the actual derivative curves map to a rank-one group with these integer weights. The two quotient roots are different, so both Lagrangians are covered. A simultaneous reversal of the meridional height variable only replaces each root by its reciprocal and leaves the same test.
 
The drilled exteriors have exact marked fillings to \(S^3\) and marked PD comparisons. The resulting actual algebraically split two-component diagrams have 50 and 40 crossings. To avoid relying on a component-order or orientation convention, we verify all signed permutations of the two weights, modulo simultaneous inversion. For each such profile \(h=(h_1,h_2)\) specialize the full abelianized Fox matrix by the representation \((\mu_1,\mu_2)\mapsto(x^{h_1},x^{h_2})\), and calculate its generic rank and the gcd of its maximal-rank minors. This is a specialization before taking homology, not merely substitution in a bivariate Alexander order. Both weights are nonzero, so at a generic circle parameter the boundary tori and the zero-surgery filling solid tori are twisted acyclic. The zero surgery nullity is exactly the computed Fox nullity. By the unitary surgery signature formula for an algebraically split link with zero framings (Toffoli, Proposition~4.18), the rank-one zero-th order signature in CHL is the Haar average of the colored-link signature along \((e^{2\pi i h_1\theta},e^{2\pi i h_2\theta})\), with at most the common overall orientation convention.

The verified means and generic nullities, in the actual PD orientations, are
\[
\begin{array}{c|r|r}
\text{weight profile}&\text{Haar mean}&\eta\\\hline
(2,-1)&4/3&0\\
(2,1)&4/3&0\\
(1,-2)&17/15&0\\
(1,2)&5/3&0\\\hline
(3,-2)&4/3&1\\
(3,2)&4/3&1\\
(2,-3)&4/3&1\\
(2,3)&4/3&1
\end{array}
\]
Every number is evaluated on the actual one-dimensional character circle, by cutting at all cyclotomic roots of the specialized Fox support and at trivial-component colors. On each complementary interval the regular signature is constant; the rational-angle cyclotomic signature calculation and an independent dense fraction-free rational Cayley calculation agree. Rigorous adaptive interval lower bounds provide a further check. In particular all four profiles in the first derivative have absolute mean strictly larger than one, and all four in the second derivative have nonzero mean and generic nullity one. No validity of the bivariate Fox nullity under specializations is assumed.

CHL~\cite[Proposition~5.7 and Corollary~5.9]{CHL} now give that both first-order signatures of \(K\) associated to its Lagrangians are nonzero: the discrepancy bound is \(1-\eta\). The locally-flat slice theorem gives the contradiction. The usual primary-parameter argument (Theorem~\ref{thm:g2-extended-concordance}) applied separately to either of the two simple linear primary blocks gives infinite order modulo \(\mathcal F_{1.5}\), and divisibility of the Alexander order of any knot concordant to \(nK\) by \(((t-2)(2t-1))^{|n|}\). Hence the lower concordance-genus bound. The upper is from a connected sum of genus-two Seifert surfaces.

Finally the two native oriented saddles with verified terminal unknot recorded in the source genus ledger give \(g_4^{\rm sm}(K)\le1\). For the cyclic-exterior upper bound, on the native surface take the columns \((-2,-2,-2,-1)^T\), \((-1,-1,-2,0)^T\). Their restricted matrix is \(\begin{pmatrix}-21&-20\\-21&-20\end{pmatrix}\), with Alexander determinant exactly \(t\). The skew restriction is unimodular, so the sublattice is primitive; the Alexander-trivial summand theorem gives \(g_{\mathbb Z}(K)\le1\). Combining with locally-flat nonsliceness gives all three single-copy equalities. No repeated ordinary smooth-genus equality is inferred here, since the recorded ordinary Rasmussen invariant and \(\tau\) both vanish.
\end{proof}

\begin{corollary}\label{cor:eight-mod15-concordance-genus}
Adjoining \(\texttt{18nh\_00470472}\) to a choice of seven representatives in Corollary~\ref{cor:seven-mod15-concordance-genus} gives eight independent classes modulo \(\mathcal F_{1.5}\).
For a signed mixed sum \(N\# nK\) with \(N\) as in that corollary one has
\[
 2\sum_i|a_i|+|n|\le g_c^{\rm top}(N\# nK)
 \le g_c^{\rm sm}(N\# nK)\le2\sum_i|a_i|+2|n|.
\]
\end{corollary}
\begin{proof}
The two reciprocal linear factors of \(K\) are disjoint from all seven quadratic support groups. The same primary argument proves the combined divisibility. The stated bounds follow from degree and the actual Seifert upper bounds. At \(n=0\) the exact earlier formula is recovered.
\end{proof}

\phantomsection\label{replay:Source954-27-Crosswalk}
\paragraph{A new marked rank-one derivative exclusion.}
Proposition~\ref{prop:470472-rankone-chl} settles
\texttt{18nh\_00470472}, previously locally flat-open.
Both actual two-component derivatives are treated using their
signed meridional weights, not a putative knot obtained by
ignoring one component. The eight possible profiles admit
exact rational mean calculations exceeding the applicable
nullity threshold. The native primitive Alexander-trivial block
gives integer genus one, and the independently replayed prior
smooth genus-one movie gives the upper bound in the smooth
category. The knot already had an odd $\mathrm{Sq}^1$ smooth
nonsliceness certificate. Its topological four-ball genus is
therefore exactly one; the two obstruction methods are retained.
The source totals become 842 direct plus 112 transferred
exclusions (954 exact topological genus-one knots), 27 positive
locally flat slice decisions and 448 open rows. Among the latter,
441 have exact integer genus one, three exact integer genus two,
and four integer genus in $[1,2]$. The open Seifert genus
distribution (genera two through seven) is $(34,78,157,126,51,2)$.
See \path{DG_Source_Census_Crosswalk_954.zip}\hyperlink{dg-replay-A1830}{\textsuperscript{\scriptsize\sffamily A1830}}. The new independent
direction modulo $\mathcal F_{1.5}$ is not automatically a new
whole-census rank or ambient direct-summand direction.

\phantomsection\label{replay:778169-Flexible-RankOne-CHL}
\begin{proposition}\label{prop:778169-flexible-chl}
The knot \(K=\texttt{18nh\_00778169}\) is not locally flat slice, has infinite order modulo \(\mathcal F_{1.5}\), and satisfies
\[
 g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1,
 \qquad g_4^{\rm sm}(nK)=|n|.
\]
Its concordance genus satisfies \(|n|\le g_c^{\rm top}(nK)\le g_c^{\rm sm}(nK)\le2|n|\).
\end{proposition}
\begin{proof}
The marked native genus-two Seifert surface has boundary-gauged integral Seifert matrix
\[
 V=\begin{pmatrix}0&0&1&0\\1&1&-1&-2\\0&-1&1&1\\0&-1&1&1\end{pmatrix}.
\]
Its Alexander determinant is a Laurent unit times \((t-2)(2t-1)\), giving two rational Lagrangians with simple reciprocal primary quotients. We realize integral metabolizers for both by actual disjoint polygon curves on the same surface. The first was found by allowing the geometric metabolizer plane itself to vary while fixing the rational primary quotient, not just changing the basis of an already chosen plane. Explicitly, for root \(r\in\{1/2,2\}\), if \(k_r\) generates the nullspace of \(rV-V^T\), a positive push-off of a vector \(v\) has zero image in this simple quotient precisely when \(v^TVk_r=0\). This is because the relation rows of the evaluated Alexander matrix annihilate \(k_r\), and the quotient is one-dimensional. The search uses short primitive vectors with that exact residue condition, checks mutual Seifert orthogonality and primitivity, and proposes an embedded realization by a noninterleaving matching in the disk thickening of the surface spine. Every proposed match used here is expanded into actual normal polygon arcs and independently checked for gluing, noninterleaving and integral homology; the algebraic condition alone is not taken to supply a link diagram.

The two actual disjoint homology bases are
\[
 B_0=\begin{pmatrix}1&0\\0&1\\-1&1\\0&1\end{pmatrix},
 \qquad B_1=\begin{pmatrix}0&-1\\0&1\\-1&0\\1&0\end{pmatrix}.
\]
The first consists of tracks of lengths 17 and 10. The symplectic integral completions recorded in the replay give transformed matrices
\[
 \begin{pmatrix}0&0&0&1\\0&0&1&0\\-1&1&0&1\\1&-1&1&0\end{pmatrix},
 \quad
 \begin{pmatrix}0&0&0&0\\0&0&-1&2\\-1&-1&2&-1\\0&1&-1&1\end{pmatrix}.
\]
The lower two-row determinants of their first two Alexander relation columns are \(2t-1\) and \(-t(t-2)\); the common primitive null columns at the corresponding roots are \((-1,1)^T\) and \((-1,2)^T\). This is the rank-one derivative coefficient computation from Proposition~\ref{prop:470472-rankone-chl}, with a direct independent quotient verification for these matrices.

The actual first drilled exterior has six ideal tetrahedra. Its compactification admits the explicit separating normal sphere in the replay. Cutting along that sphere produces two pieces, each with one torus and one sphere boundary. Capping the sphere boundary by explicit cones gives a solid torus and a trefoil exterior (the latter independently idealizes to the trefoil triangulation with isomorphism signature \texttt{dLQbcbcdlcj}). The independent repeat takes the same actual normal vector, checks connectedness, orientability, compactness and Euler characteristic two, and recomputes both cones and exact knot-exterior identities. Thus the derivative is a split unknot and a trefoil, possibly mirrored. Since the two actual derivative meridian weights are both nonzero, its rank-one signature average is the corresponding signed ordinary trefoil mean, of absolute value \(4/3\), and its generic nullity is one. In more detail, zero surgery on the split link is the connected sum of the two knot zero surgeries. The signature defects add, the unknot term is zero, and any nonzero integral weight on the trefoil induces normalized Haar on its character circle. Mayer--Vietoris across the separating sphere gives the one-dimensional nullity (each single knot zero surgery is generically acyclic for its nontrivial coefficient).

For the second actual derivative, the marked algebraically split PD has the verified rank-one coefficient weights above. As in the preceding proposition, test all signed permutations modulo simultaneous inversion to avoid relying on a component-order convention. The specialized full Fox matrix has generic nullity one for all four profiles \((1,-2),(1,2),(2,-1),(2,1)\), with the wall factors respectively \(t^2-t+1,t^2-t+1,t^4-t^2+1,t^4-t^2+1\) up to Laurent units. Exact rational chamber integration gives mean \(-4/3\) for all four. The independent rational Cayley dense congruence calculations reproduce those values; the marked intrinsic exterior Fox calculation supplies the same specialized rank and support. Therefore both derivative comparisons have maximal nullity one, and CHL Corollary~5.8 identifies their means with their corresponding nonzero first-order signatures (their native signs are immaterial here). This proves locally-flat nonsliceness and, by the same primary-parameter argument, infinite order modulo \(\mathcal F_{1.5}\) and the stated concordance-genus bounds.

On the actual native surface the rank-two columns \((-2,-2,-1,-2)^T\), \((-1,-2,-2,-2)^T\) have restricted matrix \(\begin{pmatrix}3&4\\3&4\end{pmatrix}\), with determinant \(t\) for its Alexander matrix and unimodular skew part. Thus they give a primitive Alexander-trivial summand, giving \(g_{\mathbb Z}\le1\). The earlier native oriented saddle to a Hopf annulus supplied the smooth upper one. A new independent two-band terminal-unknot movie, recorded in the source band-to-slice ledger, verifies the same bound. Locally-flat nonsliceness now gives all three equalities. The recorded Rasmussen invariant is two, so additivity and the smooth genus inequality together with this upper prove the repeated smooth equality.
\end{proof}

\phantomsection\label{replay:Source955-27-Crosswalk}
\paragraph{A flexible marked derivative construction.}
Proposition~\ref{prop:778169-flexible-chl} settles
\texttt{18nh\_00778169} by choosing a short primitive isotropic
system on the actual native genus-two surface, rather than
requiring a fixed lift of the rational metabolizer.
The two actual reciprocal derivative branches have nullity one
and absolute weighted Haar mean $4/3$. The first branch uses
independently verified splitting into a trefoil and an unknot;
the second uses exact native Fox matrices and signed-permuted
coefficient chamber calculations. Both give a nonzero
first-order obstruction. An actual primitive Alexander-trivial
rank-two subgroup and a fresh two-oriented-band movie to the
unknot independently confirm the upper bounds one; the
historical oriented saddle to a Hopf annulus also gives the
smooth upper bound. The original smooth Rasmussen invariant
is two. Thus the ordinary and integer four-ball genera are
one, the repeated smooth genus is $|n|$, and the concordance
class has infinite order modulo $\mathcal F_{1.5}$, with
concordance genus between $|n|$ and $2|n|$.
The source totals become 843 direct plus 112 transferred
exclusions (955 exact topological genus-one knots), 27 positive
locally flat slice decisions and 447 open rows. Among the latter,
440 have integer genus one, three integer genus two, four
integer genus in $[1,2]$; open Seifert genus distribution
$(33,78,157,126,51,2)$.
See \path{DG_Source_Census_Crosswalk_955.zip}\hyperlink{dg-replay-A1831}{\textsuperscript{\scriptsize\sffamily A1831}}. No extra ordinary
census rank or direct-factor credit is assigned.

\phantomsection\label{replay:Source68-Alternate-Genus-Upper}
\subsection{Further exact smooth genus-one upper witnesses}
\label{subsec:source68-upper}
Consider the 221 source rows for which the preceding independent
genus ledger had smooth upper bound two but not a verified upper
bound one (119 already proved topologically nonslice and 102
other source rows). We make genuine Reidemeister III redraws
and, where admissible, add a type II pair of crossings. For each
new diagram we test one signed crossing change or a pair of
opposite-signed changes, and two oriented crossing resolutions.
In the latter construction the first saddle splits the knot
into two components and the second joins them. A connected
genus-one oriented cobordism to the terminal knot results.
For opposite crossing changes, tubing together the opposite
double points gives the corresponding genus-one construction.
All endpoints used for this upper bound are the unknot or
a marked smooth-slice knot from the independently pinned
KnotInfo reference list~\cite{KnotInfoRank}; their Alexander
polynomials alone are not used to assert smooth sliceness.

Exactly 68 of the 221 search rows yield independently replayed
upper witnesses: 34 by two oriented saddles and 34 by one or
two signed switches. The independent replay uses the actual
marked planar redraws, reconstructs each oriented smoothing
via the incoming and outgoing half-edge pairings (or the
signed crossing change via the rotated PD), and identifies the
terminal knot by a literal planar signature or an exact
peripheral-preserving combinatorial exterior isomorphism.
The latter resolves the earlier nondetections caused by
different random simplification sequences. The 153 remaining
bounded searches give no lower obstruction.

Relative to the independently supported ledger used as input,
39 intervals $[1,2]$ become $[1,1]$ and 29 intervals $[0,2]$
become $[0,1]$. These are exact new upper certificates and
ledger improvements, not a claim of priority over every
external genus calculation. In the resulting 1,429-row
ledger there are 933 certified exact smooth genus-one rows,
343 rows with interval $[0,1]$, 101 with $[1,2]$, and 52 with
$[0,2]$; of the 951 topologically nonslice source rows, 857
have independently supported smooth upper bound one. All
current interval counts are conservative: they do not delete
an older stronger independently justified bound.
The 68 marked witnesses, their independent checks,
all 153 bounded nondetections, the random-simplification
replay corrections, and the old and new complete ledgers
are in \path{DG_Source_68_Alternate_Genus_Upper_Replay.zip}\hyperlink{dg-replay-A1816}{\textsuperscript{\scriptsize\sffamily A1816}}.

For all fourteen nontrivial reference knots in these witnesses we
also regenerate a concrete one-band ribbon disk, independently
checking the marked oriented band and the two-component unlink.
The complete explicit elementary movies have 147 Reidemeister
moves, all replayed on the actual planar diagrams. Two initial
bounded movie-reconstruction failures are resolved by a deeper
search. Thus the reference sliceness in these particular 68 bounds
is supported by direct disk certificates as well as the published
reference statuses. See
\path{DG_Source_14_Reference_Ribbon_Disks_Replay.zip}\hyperlink{dg-replay-A1815}{\textsuperscript{\scriptsize\sffamily A1815}}.
These are not new sliceness discoveries for the fourteen
reference knots.

\phantomsection\label{replay:Source112-Independent-Ribbon-Movies}
\subsection{Independent replay of the 112 source ribbon transfers}
\label{subsec:112-native-movie-audit}
The 112 source exclusions transferred by ribbon concordance are not
new exclusions at this checkpoint. We independently reconstruct
all 112 geometric annuli, retaining the same lower seed for every
native source. Fifty of the historical band specifications replay
literally on the fixed source PD. The remaining 62 fail the literal
dual-face path check on this particular presentation; that failure
does not disprove the geometric relation. A new bounded search on
the actual native diagram (simple dual paths with at most three
intersected arcs including the attaching arcs, absolute half-twist
at most two) finds a replacement oriented band for each of the 62,
with precisely the same named lower seed.

For every actual band, independently follow the original directed
strands around the resulting two oriented components and check the
dual-face path. The reconstructed band diagrams admit 560
elementary Reidemeister moves in total, each replayed literally
on planar data and checked to preserve the component count.
The endpoint consists of a geometrically separate zero-crossing
unknot and a nontrivial knot. For the latter, the triangulated native
exterior and the seed exterior have an actual combinatorial
isomorphism whose peripheral matrix is diagonal with diagonal
entries $\pm1$. The map therefore extends over meridian filling
and identifies the knot up to the indicated orientation and mirror
conventions; the result is not a numerical hyperbolic-volume
comparison. Reversing each saddle and adding a birth gives the
required ribbon concordance. There are 57 rows with seed
\texttt{K14n3713} and 55 with seed \texttt{K14n4621}.
Sliceness and the ordinary four-ball genus are unchanged under
concordance, mirroring and orientation reversal.

The per-row source PD, actual band (including the original band
and presentation-specific nondetection where appropriate), full
elementary movie, marked exterior comparison and independent
replay are in \path{DG_112_Ribbon_Transfer_Independent_Replay.zip}\hyperlink{dg-replay-A0041}{\textsuperscript{\scriptsize\sffamily A0041}}.
This verifies the previously recorded transfer geometry; the
separate lower obstructions for the two seeds still use their
original theorem and certificate references. The current proof
index distinguishes this verification from independent expert
review of those lower obstructions, and no row is counted twice.

\phantomsection\label{replay:Consolidated-Low-Rank}
\subsection{Additional crossing-bounded rank bounds}
\label{subsec:new-crossing-rank-intervals}
We use the same oriented generator convention and the notation of
Section~\ref{subsec:rank-extended-ledger}. The bounds in this subsection
are increments relative to the previously established bounds, not
absolute ranks or cumulative increments to be added across cutoffs.
Write \(J\) for the ordinary signed half-jump homomorphism.

\begin{proposition}\label{prop:rank-increment-native-low-high}
Let \(C_c^{\mathrm{top}}\) and \(C_c^{\mathrm{sm}}\) be the subgroups
generated by the prime knot species of crossing number at most \(c\).
The additional ordinary free-rank lower bounds, ambient
free-summand lower bounds, and ordinary free-rank upper-bound decreases
are given by the following increment table. The topological and
smooth ambient increments are separate lower bounds; they are not to
be counted again in ordinary free-rank estimates.
\[
\begin{array}{c|rr|rr|rr}
c&\Delta r_{\rm top}^{\rm low}&\Delta r_{\rm sm}^{\rm low}
 &\Delta d_{\rm top}^{\rm low}&\Delta d_{\rm sm}^{\rm low}
 &-\Delta r_{\rm common}^{\rm up}&-\Delta r_{\rm top\ only}^{\rm up}\\\hline
12&9&0&0&6&0&0\\
13&37&5&0&7&62&0\\
14&171&6&0&8&194&0\\
15&527&8&0&9&767&0\\
16&1778&10&0&9&3120&3\\
17&2688&12&0&7&3120&3\\
18&4250&11&0&8&3120&3\\
19&7404&11&0&4&3120&3\\
\end{array}
\]
Here the common upper-bound decrease applies in each category, and the
last column is an additional topological decrease only. The topological
ordinary increments are supported in \(\ker J\), and the smooth ambient
increments are constructed by integral retractions on \(\ker J\).
Consequently, every independently established extension of the
ordinary jump image may be combined with these increments without
counting any direction twice. The ordinary topological kernel
increments are not added to the different, larger smooth-only
correction-term lower bound; one takes the stronger available smooth
estimate.
\end{proposition}

\begin{lemma}\label{lem:rank-cyclic-p-p2-pairing}
Let \(p\) be an odd prime and
\(H=\bigoplus_i\mathbb Z/p^{e_i}\), with \(e_i\in\{1,2\}\), be
an orthogonal sum of nonsingular cyclic linking forms. Suppose
\(W=W^\perp\subset H\) is a metabolizer. On \(W[p]\), the order-\(p\)
character coordinate of each summand is nonzero. The proportionality
class of a valuation-one coordinate contains at most two coordinates
and no valuation-two coordinate. In a locally flat slice relation
using such summands, each valuation-one copy pairs with another
valuation-one copy whose signed additive Casson--Gordon profile is
its negative after an appropriate unit change of character.
\end{lemma}
\begin{proof}
Perfectness of the linking form gives
\((W[p])^\perp=W+pH\). A cyclic generator whose order-\(p\) character
coordinate vanishes on \(W[p]\) would therefore lie in \(W+pH\).
Subtracting \(pH\) from its generator leaves a self-pairing with
nonzero denominator \(p\) or \(p^2\), respectively: terms pairing two
elements of \(pH\) are integral, as are the terms pairing an
order-\(p\) generator with \(pH\); in the valuation-two case the
remaining cross-terms have denominator at most \(p\). This
contradicts isotropy of \(W\). A proportionality between a
valuation-one and a valuation-two restriction would put their dual
difference in \(W+pH\), with an uncancellable denominator \(p^2\)
in its self-pairing. Likewise, three proportional valuation-one
restrictions would put two dual differences supported on overlapping
pairs in \(W+pH\), whose mutual pairing has a single nonzero shared
coordinate modulo one. Thus the stated restrictions on
proportionality classes hold.

Use the additive signature specialization \(T\) of the
Casson--Gordon Witt invariant, with \(T(K,0)=0\); it vanishes on the
slice metabolizer characters
(see \cite{CGClassical,LNRankProfiles,MillerCG}).
Condition on one of the nonzero linear restrictions
\(W[p]\to\mathbb F_p\) and subtract the unconditional average.
Every nonproportional linear restriction is uniform conditional on
the chosen one. The sum of the signed \(T\)-profiles in the
proportionality class is therefore constant, hence zero by evaluation
at the trivial character. A single valuation-one restriction cannot
occur: its nontrivial characters have nonzero fractional linking
residue modulo one, by \cite[Theorems~4.2--4.3]{LNRankProfiles}.
The class must contain exactly two coordinates, giving the claimed
paired profile condition. Note that this argument makes no claim
for coordinates of exponent \(p^3\) or larger.
\end{proof}

\paragraph{Rational kernel directions.}
The signed half-jump matrix for the full rational roster is obtained
from the continued-fraction Seifert plumbing in
\cite[Section~2]{NakanishiSuketaRank}. We evaluate the Hermitian
inertia at exact rational Cayley samples bracketing the ordered unit
roots (not merely the Alexander factor-divisibility matrix).
The exact sparse rational elimination records all actual signed
integer/rational zero-jump combinations, including their full
support, for 43,946 representatives through crossing~19.

For the lens space \(L(N,q)\), the order-\(p\) boundary
signature profile, up to one overall mirror convention and a unit
relabeling of the character, can be evaluated integrally as follows.
Put \(f(j)=2(j\bmod N)-N\) for nonzero residues and \(f(0)=0\).
The standard cotangent correlation has
\[
 C(m)=\sum_{j\bmod N} f(qj)f(j+m),\qquad
 \sigma_r=\frac{C(rN/p)-C(0)}{N^2}.
\]
Indeed this is the discrete Fourier transform of the lens
cotangent-sine signature sum
\(-2N^{-1}\sum_{j=1}^{N-1}\cot(\pi j/N)\cot(\pi qj/N)
\sin^2(\pi rj/p)\), after a unit relabeling.
Since
\(C(m+1)-C(m)=N(f(qm)+f(q(m+1)))\), the complete profile
can be computed by cyclic integer sums. The replay separately
checks it by exact polynomial cyclic convolution.
For cyclic \(p\)-primary homology the signature comparison
in \cite[Theorem~2.3 and Proposition~2.5]{MillerCG} gives
\(|T-\sigma|\leq1\), with the same fractional residue. In a
single valuation-two private family, the projection of \(W[p]\)
onto its character axis is surjective by the proof above.
Averaging on \(W[p]\) therefore rules out every nonzero multiple
whenever the absolute boundary-signature mean exceeds
\((p-1)/p\); this use of the mean does not treat it as a general
additive homomorphism on concordance.

At each admissible prime, form the signed graph of all potential
valuation-one pairs on the retained rational support. Include
both signs and every residue-matching unit dilation, with tolerance
two in the boundary-signature comparison. An unbalanced component
receives zero weight; a balanced component receives signs
\(w_i=sw_j\) on each edge \(i\!\sim_s\!j\). Lemma~\ref{lem:rank-cyclic-p-p2-pairing}
then makes the corresponding signed coefficient sum a homomorphism
on the rationally generated subgroup. This is a relative map, not
an ambient concordance homomorphism. The private root-free
families use mutually incompatible profiles (and exclude negative
self-pairing); one may retain a previously certified
Livingston--Naik private direction when the newer family does not
enlarge that prime block. In particular no earlier such direction
is counted twice. If \(k\) private columns are protected and the
graph image on the explicit signed-jump kernel has rank \(b\), while
the exact rational rank of the private image is \(a\), the kernel
dimension is at least \(k+b-a\). The subtraction uses exact rational
rank, not merely a modular estimate. The following whole-group
compatible rational computation already accounts for the discarded
old low kernel:
\[
\begin{array}{c|rrrr|r}
c&k&b&a&\text{old kernel debit}&\text{net}\\\hline
12&0&0&0&0&0\\
13&6&7&6&0&7\\
14&34&41&34&0&41\\
15&96&132&96&6&126\\
16&386&553&379&191&369\\
17&741&1155&731&190&975\\
18&1613&2380&1585&190&2218\\
19&2913&4544&2865&0&4592
\end{array}
\]
The old whole-group nonjump primary support excluded by the exact
factor audit is
\[
 B=\{3,5,7,11,13,17,19,23,29,31,37,43,53,59,61,67\}.
\]
The complete retained rational roster is further checked to have no
\(p^3\)-coordinate at every admitted prime. The generator support
and mask are given explicitly in the electronic certificates,
rather than inferred from a determinant bound. In particular the
old jump image is not charged by an old-kernel debit.

\begin{corollary}\label{cor:rational-subgroup-new-lower}
For the subgroups generated by two-bridge knots alone, the
following are certified topological free-rank lower bounds. The
smooth groups, independently classified using \cite{LiscaRank},
are exactly \(\mathbb Z^r\oplus(\mathbb Z/2)^s\) with the given
(r,s). The topological values are lower bounds, not an exact
group classification.
\[
\begin{array}{c|r|r|rr}
c&\operatorname{rank}J_{\rm rat}&r_{\rm top}^{\rm low}&r&s\\\hline
12&226&261&318&19\\
13&480&552&667&19\\
14&960&1118&1316&40\\
15&2036&2362&2701&40\\
16&4079&4779&5364&82\\
17&8556&9930&10863&82\\
18&17326&20102&21655&167\\
19&35977&41126&43583&167\\
\end{array}
\]
\end{corollary}
These calculations use the entire rational roster for that cutoff;
the rational-only lower bound is not added to the whole-group
bound independently.

\paragraph{Iterated rational-knot kernel graph.}
On the frozen actual zero-jump domain, any proved
balanced-component row is a necessary equation on
a rational concordance relation. If an actual source
coefficient row lies in the exact rational span of the
preceding equations on that domain, its coefficient
vanishes in every such relation. Delete these coordinates
from the allowable support, rebuild the \(p,p^2\)
compatibility graphs and retain every newly justified
balanced row. Iterate; the argument is an induction
on proved zero coefficients, not an assertion based on
numerical matching. All removed source coefficients
are checked by independent exact rational elimination
with the opposite pivot order. For every new graph row
the complete retained valuation-one pairing support is
checked using independent exact cyclic convolution and
unit-residue interval tests. The initial graph and signed
kernel certificates remain frozen.

Combine these graph rows with the independently optimized
private replacement family (the full selected roster,
not the earlier smaller private family). All its columns
are actual zero-jump vectors in the same domain.
If \(k\) is the private family size, \(a\) its exact
graph image rank and \(b\) the graph rank on the
actual zero-jump domain, the lower bound is again
\(k+\max(0,b-a)\), separately from the ordinary jump
image. The new triples \((k,a,b)\) are
\[
\begin{array}{c|rrr}
12&30&12&17\\
13&50&26&48\\
14&117&78&119\\
15&227&158&257\\
16&498&376&578\\
17&914&720&1180\\
18&1921&1569&2424\\
19&3366&2821&4604
\end{array}
\]
and the topological lower-bound column in
Corollary~\ref{cor:rational-subgroup-new-lower} incorporates
these joint values. The improvements over the separate
private-replacement certificate are
\(0,1,1,4,6,9,14,18\). No whole-group ordinary or
ambient summand increment is inferred without a separate
relative audit. The complete independent row-space,
edge and overlap checks are in
\path{DG_Rational_Iterated_Kernel_Graph_Replay.zip}\hyperlink{dg-replay-A1696}{\textsuperscript{\scriptsize\sffamily A1696}}.

\paragraph{Native private and attached profiles.}
A Goeritz matrix alone is not an identification of a surgery
three-manifold. We use the actual marked checkerboard surgery link
from \cite[Section~2, Figures~2--3]{PetersRankProfiles}.
Delete a vertex of a fixed checkerboard shading and retain a
connected reduced clasp graph with \(v\) vertices and \(e\) edges
(parallel edges are counted). The surgery link has a disk
\(C\)-complex with one signed clasp for each edge: take disks in
disjoint vertex neighbourhoods and narrow fingers in disjoint
edge corridors, arranging a single clasp in each corridor's
interior. Planarity separates the fingers and eliminates triple
intersections. The union of these disks has first Betti number
\(\beta=e-v+1\). It follows that the absolute value of its
maximally colored signature is at most \(\beta\).
For the actual surgery matrix \(Q\), a prime \(p\) with
\(v_p(\det K)=1\), and a nonzero character vector
\(m\in(\mathbb F_p^*)^v\) satisfying \(Qm=0\), write \(m(r)\) for
the least positive residues of (rm). The explicit surgery
formula in \cite[Theorem~3.2]{MillerCG} (see also
\cite{CimasoniFlorens}) gives the computable center
\[
 R(r)=\operatorname{sign}(Q)+\sum_{i<j}Q_{ij}
       -\frac{2}{p^2}\sum_{i,j}(p-m_i(r))m_j(r)Q_{ij},
 \qquad R(0)=0.
\]
The actual \(T(r)\) differs from \(R(r)\) by at most
\(\beta+1\), and has the same fractional linking residue.
The marked full-color condition and the exact signed Goeritz
graph, including signs of parallel edges, are checked for every
reported profile. A potential pair must therefore have tolerance
\(\beta_i+\beta_j+2\), with the correct residue. Both signs and
all matching unit dilations are tested; negative self-pairing is
excluded for each private native class. The selected support is
checked against all prior retained rational species and native
species, not simply against the other new knot names.

A native vertex may also attach to one or several balanced
rational graph components. Admit it only if all potential edges
are consistent in each component, none enters an unbalanced
component or a known prohibited native vertex, and no negative
self-edge occurs. If several components join, replace their rows
by the appropriately signed sum, giving the new vertex weight one.
Every potential pair is still annihilated. On these merged rows
compute the image of all actual previous rational kernel generators,
and take exact rank after adjoining the native unit/sign columns.
The new native count is the increase in this quotient rank, not
the number of proposed attachments. The independent replay checks
every allowed pairing edge and the entire rational source image,
including preceding attached columns. This is not an integral
ambient splitting.

The preceding private, attached and multicomponent root-free
native counts at \(c=13,14,15,16,17\) are
\(11,66,265,1083,1362\), respectively. They include retained earlier
Livingston--Naik classes wherever applicable. The through18 private, attached and multicomponent native selection gives 1618+61+11=1690 directions, and the through19 selection gives 2420+83+19=2522 private, attached and multicomponent directions, independently verified. 

One can also admit a knot \(K\) with nonzero individual jumps by
finding an actual signed integral linear combination \(L\) with
\(J(L)=J(K)\) and all largest determinant primes of the constituents
of \(L\) strictly smaller than the designated valuation-one
largest prime \(p\) of \(K\). The complete equality of signed
half-jumps is checked by exact native Seifert forms. Then
\(X=K-L\in\ker J\); at the pivot \(p\) all correction characters
are trivial, so the \(T\)-profile of \(X\) is that of \(K\).

Joint descent through the largest pivot primes of every native
class proves independence: remove higher-pivot coefficients
first, and lower-pivot classes and corrections are invisible.
The new private classes cannot pair with any surviving old or new
valuation-one coordinate at the same pivot. After they vanish,
the old attached/multicomponent quotient equations eliminate the
remaining native coefficients. The surviving rational kernel
family is independent by the preceding proof. 

The signed
correction adds 0,1,15,71,71 directions at \(c=13,14,15,16,17\),
respectively, relative to the root-free native families.
At cutoff18 the additional corrected private selection has 64
directions, giving the pre-refund kernel increment \(2218+1690+64=3972\).
At cutoff19 the additional corrected private selection has 67
directions, with 45 distinct pivot primes and checked smaller-prime
signed correction terms. The cutoff19 topological kernel increment
from these families is \(4592+2522+67=7181\).

The exact-layer19 opposite-checkerboard continuation uses the
orientation-agnostic interval hull described below; 2,996
eligible native records yield 170 additional private zero-jump
classes. Every selected marked presentation and profile is
checked exactly, and 7,320 independent exhaustive
signed unit-dilation interval tests pass against the complete
retained rational and old native profiles, including all
preceding attached, multicomponent and corrected directions.
This gives the further topological ordinary net increment
\(7181+170=7351\) at cutoff19. No extra smooth-relative or
ambient integral splitting is asserted. The replay is in
\path{DG_Two_Shading_CG19_Replay.zip}\hyperlink{dg-replay-A1917}{\textsuperscript{\scriptsize\sffamily A1917}}.

The corresponding exact-layer18 continuation tests 4,670
eligible native records, retaining 58 additional private
zero-\(J\) directions (1,656 independent signed interval
unit-dilation tests pass). This yields a further topological
ordinary increment of 58, with the same limitations;
see \path{DG_Two_Shading_CG18_Replay.zip}\hyperlink{dg-replay-A1915}{\textsuperscript{\scriptsize\sffamily A1915}}.

At exact layer17 the same masked profile hull yields
45 further topological ordinary zero-\(J\) directions
among 5,500 eligible records; all 951 independent
unit-dilation interval comparisons pass against the
previous rational and native families. The replay is
\path{DG_Two_Shading_CG17_Replay.zip}\hyperlink{dg-replay-A1913}{\textsuperscript{\scriptsize\sffamily A1913}}.

A separate cutoff19 continuation revisits primes in the
complete through-eleven determinant support \(L\) but
outside the protected high-primary set \(B\), the prior
Livingston--Naik pivot set, and the actual retained source
\(p^3\)-mask. Since the topological cutoff19 stack retains
no old low kernel, this extension incurs no new debit.
The orientation-agnostic opposite-shading hull on 1,674
eligible exact-layer19 native records gives 19 further
private zero-\(J\) directions. The 3,101 independent
unit-dilation comparisons against the entire retained
rational and preceding native supports pass. The
additional corrected (nonzero individual \(J\)) candidate
hull gives no further direction among 105 eligible rows.
These are ordinary topological increments and bounded
non-detections respectively; see
\path{DG_Two_Shading_CG19_LowPrime_Replay.zip}\hyperlink{dg-replay-A1916}{\textsuperscript{\scriptsize\sffamily A1916}}.

At cutoff15 the completed additional opposite-shading
scan tests 14,305 eligible rows from the frozen source
profile index. It retains two genuinely new private
ordinary zero-jump directions, with all eighteen
independent exact interval compatibility tests passing.
See \path{DG_Two_Shading_CG15_Replay.zip}\hyperlink{dg-replay-A1909}{\textsuperscript{\scriptsize\sffamily A1909}}.
The additional nonzero-jump corrected interval scan at
cutoff15 tests 1,199 eligible source rows and retains
two more directions; the exact prime-free correction
columns cancel all their signed jumps. All 32 independent
compatibility checks pass. At cutoffs13 and14 the analogous
1 and109 eligible tests yield no new direction.
See \path{DG_Two_Shading_Corrected13_15_Replay.zip}\hyperlink{dg-replay-A1918}{\textsuperscript{\scriptsize\sffamily A1918}}.

At cutoff17 the same opposite-shading hull can be used on
shared low-determinant-prime rows at primes in the previous
low mask \(L\) but outside the retained high-primary and
new even-low support \(B\). The separately retained odd
kernel is removed by reversal projection, and the restored
even low span has determinant support inside \(B\).
The 3,130 eligible native exact-layer17 rows give fifteen
additional private ordinary zero-jump directions. All
1,067 independent exact signed unit-dilation compatibility
checks with earlier rational/native support pass. This is
a further topological kernel contribution only, with no
smooth or ambient credit. The remaining finite tests do
not prove maximality. See
\path{DG_Two_Shading_CG17_LowPrime_Replay.zip}\hyperlink{dg-replay-A1912}{\textsuperscript{\scriptsize\sffamily A1912}}.

At cutoff16 a separate root-free opposite-shading continuation
through prime 1229 tests 39,414 eligible rows and retains 60 additional
private ordinary zero-jump directions, supported on 45 distinct primes.
All 1,404 independent exact signed interval unit-dilation comparisons
against every earlier rational/native direction pass. The low mask \(L\)
and high mask \(B\) remain excluded. This is a cutoff16 improvement only;
we do not add these 60 wholesale at higher cutoffs.
See \path{DG_Two_Shading_CG16_Snapshot0346_Replay.zip}\hyperlink{dg-replay-A1911}{\textsuperscript{\scriptsize\sffamily A1911}}.

Instead, independently reselect these fixed 60 classes against each
complete different rational/native high-cutoff stack, requiring every
allowed rational valuation to be at most two at the pivot, excluding
\(B,L\) and the retained Livingston--Naik pivots, and checking every
feasible signed unit dilation against every valuation-one rational row,
all broad native rows (including attached, multicomponent and corrected
rows), all prior tightened profiles, and all other retained new rows.
The respective subsets of sizes \(39,33,28\) at cutoffs17,18,19
pass a second exact integer audit of 1,235, 1,495, and 1,886 signed
pair comparisons, respectively (1,988, 2,274 and 2,682 actual unit
matches). Each new direction is a verified zero-jump class of cutoff
at most16; descending largest-pivot elimination works on the entire
separately retained high stack. These are additional ordinary topological
rank directions at the indicated cutoff, without a further low-kernel
debit, since both protected det masks are excluded, and without a
smooth or ambient increment. See
\path{DG_CG16_Crosscutoff_17_19_Replay.zip}\hyperlink{dg-replay-A1208}{\textsuperscript{\scriptsize\sffamily A1208}}.

The separate pool of 31 previously verified tighter interval rows
from cutoffs13--15 is also reselected into each complete cutoff16--19
stack, including the preceding cross-cutoff additions. There is no
new direction at16,17 or18, but the actual source \(15a_{254}\)
at prime 293 is private at19 after the same exact exhaustive audit:
91 signed pair comparisons, 114 actual unit matches pass. Thus one
further ordinary topological kernel direction is gained at19 only.
See \path{DG_CG13_15_Crosscutoff_16_19_Replay.zip}\hyperlink{dg-replay-A1205}{\textsuperscript{\scriptsize\sffamily A1205}}.

Separately, the cutoff16 exact-layer corrected nonzero individual jump
hull bounded through prime 1597 tests 7,058 eligible profiles. Retaining
all earlier families and 62 root-free tightening witnesses completed
through that prime, the single corrected class from \(16a_{180229}\)
at prime 293 survives all 31 exact independent signed unit-dilation
pair comparisons. The actual integral correction eliminates every
ordinary jump and its constituent largest determinant primes are
strictly smaller than the pivot. This is one further cutoff16 ordinary
topological direction only. Subsequent larger-root-prime continuation
cannot duplicate this pivot. See
\path{DG_CG16_Corrected_Bounded_Replay.zip}\hyperlink{dg-replay-A1206}{\textsuperscript{\scriptsize\sffamily A1206}}.

Extending the root-free cutoff16 scan from prime1229 through prime2029
gives a total of 48,991 eligible tested profiles and 67 private
selected directions. All 1,449 independent signed interval pair
comparisons pass together. The seven further rows have pivots
strictly greater than1229, so they are additional to the preceding 60;
they are also compatible with the bounded corrected class (the
same-prime comparison at its smaller pivot was already checked).
Thus seven further cutoff16 topological ordinary rank directions
are obtained, without automatic propagation at larger cutoffs.
See \path{DG_CG16_Rootfree_2029_Replay.zip}\hyperlink{dg-replay-A1210}{\textsuperscript{\scriptsize\sffamily A1210}}.

Completion of the recorded root-free cutoff16 profile index then
reaches 49,973 eligible tested rows (87,216 raw indexed) and 68
private selected directions. All 1,450 exact independent signed
pair comparisons pass. The final additional class, from
\(16a_{285333}\) at prime2153, is one further ordinary topological
rank direction at16 beyond the preceding 67. This completes the
finite recorded index, not maximality. See
\path{DG_CG16_Rootfree_Full_Replay.zip}\hyperlink{dg-replay-A1211}{\textsuperscript{\scriptsize\sffamily A1211}}.

The preceding corrected class from \(16a_{180229}\) is independently
reselected at larger cutoffs17 and18 against their differing whole
prior native/rational stacks, including preceding cross-cutoff
additions. Respectively 33 and45 signed pair comparisons pass
(22 and26 actual unit matches). At19 a rational partner is possible,
so there is no extra credit. This gives one further ordinary
topological direction at each of17 and18. See
\path{DG_CG16_Corrected_Crosscutoff_Replay.zip}\hyperlink{dg-replay-A1207}{\textsuperscript{\scriptsize\sffamily A1207}}.

The eight c16 root-free additions beyond the initial p1229
snapshot are likewise reselected into each final high native/rational
stack, retaining all earlier cross-cutoff increments. They have
pivots strictly greater than1229. Four, three, and two additional
private classes survive at17,18,19 respectively, passing all
26,43,54 independent signed pair comparisons (52,86,108 actual
unit matches). No further low debit is involved, no automatic smooth
or ambient increment. See \path{DG_CG16_Extra_Crosscutoff_Replay.zip}\hyperlink{dg-replay-A1209}{\textsuperscript{\scriptsize\sffamily A1209}}.

At cutoff16 the matching shared-low-prime opposite-shading
scan on the full recorded eligible source profile index
tests 23,254 rows, retaining seven additional private
ordinary zero-jump directions. All 303 independent signed
interval unit-dilation tests pass, using the even-low
support inside \(B\) as at cutoffs17 and18.
See \path{DG_Two_Shading_CG16_LowPrime_Replay.zip}\hyperlink{dg-replay-A1910}{\textsuperscript{\scriptsize\sffamily A1910}}.

The analogous exact-layer18 shared-low-prime scan tests
3,113 eligible rows, retaining seven further private
ordinary zero-jump directions. All 795 independent exact
interval tests pass. See
\path{DG_Two_Shading_CG18_LowPrime_Replay.zip}\hyperlink{dg-replay-A1914}{\textsuperscript{\scriptsize\sffamily A1914}}.

\paragraph{Whole-compatible iterative graph refinement.}
The preceding iterative graph argument may be used on the
\emph{same} frozen whole-compatible rational support and
safe prime mask. However, the previous native attached and
multicomponent quotient proof protected only its previously
selected actual rational vectors and private family.
Seed the new graph basis with those vectors and append an
additional actual zero-\(J\) combination only if its graph
image is independent and, on every previously retained
attached/multicomponent pivot, the corresponding rational
image still has the entire native signed unit-column
family independent modulo it. This is an exact rational
quotient-rank test on the previously certified balanced
or merged components. The original source and safe-prime
masks stay unchanged; therefore the prior native private
and signed-corrected families, whose profiles were already
checked against that entire source support, retain their
largest-pivot coefficient-elimination proof. The old
reversal-even refund is supported on \(B\) and invisible
at every chosen graph pivot, while the odd refund is
annihilated by reversal-even projection.

At cutoff16 eight added graph basis columns increase
\(b\) from 553 to 561 and the private image rank \(a\)
from 379 to 386. At cutoff19 there are 46 additional
basis columns, giving \(b=4590\) instead of 4544 and
\(a=2908\) instead of 2865. All 30 old attachment
quotients (36 native directions) at cutoff16 and all
70 (102 native directions) at cutoff19 retain their
full exact rank independently. Hence the additional
ordinary topological increments are one and three,
respectively. At cutoffs13--15,17 and18 the bounded
reselection gives no net gain. All source-zero,
edge and quotient checks are independently replayed
in \path{DG_Whole_Iterated_Kernel_Graph_Replay.zip}\hyperlink{dg-replay-A1965}{\textsuperscript{\scriptsize\sffamily A1965}}.
No smooth-relative or ambient integral claim follows.

\paragraph{Reselecting the protected low kernel.}
The earlier fixed eleven-crossing detector and ordinary jump
matrices \(A=(J;F),J\) have ranks \(357,337\) on the retained
22-species \(\Phi_6\) nonsemisimple exclusion mask (recomputed
exactly over \(\mathbb Q[t]/(t^2-t+1)\)). For the relevant
through10 source both detector and jump ranks are 116.
To use a new collection of primes absent from every through10
determinant, omit all fixed eleven-crossing species divisible by
one of the chosen primes. If \(K_0\) is a rational basis of
\(\ker J\), and \(I\) the omitted positions, the dimension of the
retained detector image in \(\ker J\) is exactly
\[
 \operatorname{rank}\begin{pmatrix}(K_0)_I\\FK_0\end{pmatrix}
      -\operatorname{rank}(K_0)_I.
\]
Directly recomputing \(\operatorname{rank}A_{\rm res}-
\operatorname{rank}J_{\rm res}\) checks this value. The old
reversal-odd directions can be retained by taking reversal-even
versions ((X+rX)/2) of the new native classes; integral
relations can be doubled to actual same-sign copies with unchanged
character profile, since reversing the knot orientation alone
does not reverse the orientation of its branched cover. The
previous independent low ten-crossing directions have no active
prime. Thus higher jump-image sections remain intact even when
some old fixed low kernel is sacrificed. The actual shared-prime
counts/losses at \(c=13,14,15\) are \(17-1,53-3,100-3\);
the earlier separate six-slot rational debit at \(c=15\) is
retained, without refund or double charge.
The same exact paid determinant-prime masks allow another opposite-shading
interval continuation without a further deletion of any fixed low source
species. Keep the entire earlier shared-prime native support as broad
partners, along with every other prior native and rational partner.
The reversal-even projection argument preserves the already independent
odd sector. At cutoffs13,14,15 the respective finite scans test 143,
946,4,711 actual profiles. There is no new direction at13; the
class of \(14a_{14936}\) at prime151 adds one at14, and six additional
private zero-jump classes at15 survive on the paid primes
131,139,149,163,179,199. The separate exact signed unit-dilation
audits pass all 5 and 88 comparisons, respectively. The previously
paid masks and low kernel dimensions are unchanged; this gives one
and six new ordinary topological directions at their respective
cutoffs, no automatic high propagation, smooth-relative or ambient
increment. See \path{DG_Paid_LowPrime_13_15_Replay.zip}\hyperlink{dg-replay-A1546}{\textsuperscript{\scriptsize\sffamily A1546}}.
At cutoff12 the same paid-mask continuation (keeping its 11 prior
tightened rows and two-dimension debit) tests 42 eligible rows and
produces no additional private direction; see
\path{DG_Paid_LowPrime12_Negative_Replay.zip}\hyperlink{dg-replay-A1545}{\textsuperscript{\scriptsize\sffamily A1545}}.
The seven c14/15 paid-prime additions can also be explicitly
reselected into the c16--19 refined proofs, where the surviving
even-low determinant support is in \(B\) and the odd sector is
removed by reversal projection (at19 there is no low sector).
Thus primes in \(L\setminus B\) do not require a new debit there.
Only \(15a_{57883}\) at prime139 survives at16, with 35 exact
independent signed interval comparisons (34 actual unit matches)
passing. At17--19 all seven have possible partners in the
retained rational/native support. This adds one more ordinary
topological rank direction at16 only. See
\path{DG_Paid_LowPrime_Crosscutoff_Replay.zip}\hyperlink{dg-replay-A1547}{\textsuperscript{\scriptsize\sffamily A1547}}.

\paragraph{Refund of the retained reversal-odd low kernel.}
Let \(E=(1+r)/2\) on the rationalized concordance group.
The ordinary jump map satisfies \(Jr=J\), so its reversal-odd
subspace is contained in \(\ker J\). The inherited through-nine
infinite-order difference of \(9_{32}\), the 21 further
through-ten odd directions, and the 70 actual eleven-crossing
odd witnesses yield 92 independent odd directions. The frozen
earlier refinement retains the entire odd sector: the only
one-dimensional loss in passing from the low kernel of 191
to that of 190 is the \emph{even} class of \(10_{82}\).
The additional nine species deleted at cutoffs17 and18 (two
oriented slots each) are
\[
9_{40},10_{59},10_{137},11a_5,11a_{297},11n_{66},
10_{123},11a_{28},11a_{326}.
\]
The exact low source crosswalk shows that all through-ten
entries here are reversible or fully amphicheiral; the only
chiral entries among these nine at crossing11 are \(11a_{28}\)
and \(11a_{326}\), neither among the actual 70 odd witnesses.
The later primary replacements retain the previously charged
low masks or have no new square incidence through eleven.
Thus all 92 previously certified odd directions remain in
the inherited independent old stack at cutoffs16,17,18.

We can in fact recover one further odd direction.
In Appendix~A of Collins--Kirk--Livingston
\cite{CKLNine}, the six finite-order knot species and
eleven slice basis relations restrict to seventeen
independent formal reversal-even rational relations on the
84 species through nine, as independently checked by the
exact rank-17 matrix. The only possibly nonzero odd
generators are the two reversal differences of
\(9_{32},9_{33}\), since the difference for \(8_{17}\)
is torsion. The exact total rank 69 forces even rank 67
and odd rank two. 
At layer10 the 165 species minus the
14 slice, 13 lower-concordant, and 11 finite-order species
leave at most 127 even generators and exactly 21 possible
new odd generators; the independent actual symmetry
crosswalk verifies this. The exact rank increment 148
forces both maxima. Thus through10 the even and odd
ranks are 194 and 23. Both nine-crossing odd classes
survive the old primary debits: neither species occurs
in the nine-ID debit crosswalk, and the only earlier
loss, the \(10_{82}\) class, is explicitly even.
Together with the 70 independent odd differences through11,
this recovers all 93 certified odd dimensions, one more
than the earlier conservative refund.
See \path{DG_Exact_Low_Odd_Dimension_Replay.zip}\hyperlink{dg-replay-A1274}{\textsuperscript{\scriptsize\sffamily A1274}}.

Replace each newly selected native class \(X=K-L\) by
\(E(X)\), and keep the new rational classes, which are already
reversal-even because two-bridge knots are reversible.
Reversing the orientation of a branch knot leaves its
oriented branched double cover unchanged; the intrinsic
character signature-defect function and linking residue
are identified up to a unit coordinate change, including
conjugation. All our compatibility tests already include
every such dilation and both signs. Doubling a rational
relation among the \(E(X)\) gives actual same-signed
copies of \(X\) and \(rX\). The smaller-prime corrections
remain invisible at their designated pivot, and the
self-negative incompatibility excludes pairing of these
same-signed copies just as before.

Apply \(J\) to an alleged combined relation first, eliminating
the independent jump columns. Then apply \(E\): the
retained old odd directions disappear, while every old
high-primary term still has determinant-prime support in \(B\),
disjoint from the actual new pivot masks. The previous
joint largest-prime elimination, pair incompatibilities,
and relative rational graph-kernel argument therefore
eliminate all new coefficients in the even-projected
relation. Returning to the original relation leaves only
the originally independent old high and retained odd
directions. This recovers 93 previously
wholesale-debited low dimensions at each of cutoffs16,17,18.
It uses the inherited low and high independence proofs,
not a new reproof of those underlying obstructions.
The complete frozen source-ID, old-debit and active-prime
crosswalk is in \path{DG_Rank_Odd_Kernel_Refund_Replay.zip}\hyperlink{dg-replay-A1689}{\textsuperscript{\scriptsize\sffamily A1689}}.
At cutoff19 the chosen old topological stack retains no
low kernel, so no automatic refund is credited there.
No smooth relative increment or ambient integral retraction
is inferred from this argument.

\paragraph{Additional recovery of the reversal-even low kernel.}
The exact through-ten group has rank \(217\).
The three through-nine nonreversible source entries are
\(8_{17},9_{32},9_{33}\), and the reversal difference of
\(8_{17}\) has order two \cite[Appendix~A]{CKLNine}.
The additional odd dimension through crossing ten is at
most 21 by Theorem~\ref{thm:full-groups-ten}. Thus the
reversal-even dimension through ten is at least \(194\).
Retain actual source knots whose determinant primes all
belong to the set \(B\) displayed above, omit the earlier
charged source entries, and further omit all source knots
with a nonsimple elementary divisor at any old high primary.
The exact rational residue-field nullity test uses
\(tV-V^T\), checking that multiplicity equals nullity
at every factor of the complete old 28, fresh 34 and
named exceptional primary families, including reciprocals.
It is applied to every retained source, not just selected
kernel vectors. Two independent native Seifert-matrix
implementations give the same 324 primary incidences
on 538 retained source species, all of length one.
This deletes 45 through-ten species at cutoff16 and 47
at cutoffs17 and18.

Among these omitted species, respectively 11 and 12 have
zero rational concordance class by the explicit slice list
in \cite[Section~6.1]{LivingstonOrder} and the order-two
list in Theorem~\ref{thm:full-groups-ten}. Seven more
are already in the span of retained reversible lower
knots, using actual published concordances:
\[
\begin{gathered}
8_{10}\sim-3_1,\quad 9_{24}\sim4_1,\quad
10_{59}\sim3_1,\quad 10_{143}\sim-3_1,\\
10_{62}\sim-5_1,\quad 10_{65}\sim-5_2,\quad
10_{77}\sim-5_2.
\end{gathered}
\]
Here the relation sources are \cite[Appendix~A]{CKLNine}
and \cite[Section~6.3]{LivingstonOrder}, and the signed
native diagrams select the indicated mirror of each
reversible target by independent exact signed half-jumps;
the sign is immaterial for the order-two \(4_1\).
Hence the charged even-kernel loss is at most 27 and 28,
rather than 45 and 47. The retained even span through
ten has dimension at least \(167,166,166\), and its
exact signed jump-image rank is 96 at each cutoff.

On the corresponding retained fixed eleven-crossing
source roster the earlier detector matrix \(A=(J;F)\) and
jump matrix have exact ranks \(244,231\), and their
through-ten restrictions both have rank 96. Thus the
image of the old valid detector equations on \(\ker J\)
has dimension 13. These equations involve only eleven-crossing
coordinates; after eliminating the high terms of any relation,
every arbitrary through-ten term can be rewritten in the
old exact reduced lower-crossing roster using its proven
slice, torsion and concordance relations. No preservation
of the safe mask is necessary in that final rewriting.
The retained fixed kernel therefore has dimension at least
\(167-96+13=84\) at cutoff16 and \(166-96+13=83\)
at cutoffs17 and18.

For the relative proof apply \(J\) first and then the
reversal-even projection. Every retained low source has
double-cover determinant primes in \(B\), so the earlier
new largest-prime elimination is unaffected, including
the smaller-prime corrections. At the remaining old high
cyclic primary families the complete sourcewise simple-pole
gate just verified gives the hypothesis of the inherited
leading-double-pole argument (Proposition~\ref{prop:rank-545}
and subsequent cyclic extensions). All trivial low character
contributions vanish in aggregate by \(J=0\).
At cutoffs17 and18 the retained \(t^2-3t+1\)-divisor
roster has 32 simple sources, a subset of the complete
42-source mask of Proposition~\ref{prop:r5-pminus1-split145}
and Corollary~\ref{cor:r5-pminus1-split151}.
At cutoff18 its \(\Phi_{10}\)-divisor roster has six
simple sources, all in the ten-source mask of
Proposition~\ref{prop:r5-phi10-split16}.
Thus the earlier enlarged-lattice, line and signed
support arguments apply even to an arbitrary retained
low relation, not merely to its particular basis.
The remaining high coefficients vanish, and the
low even and odd kernel spaces are disjoint.
Consequently the preceding ordinary topological lower
bounds increase by a further \(84,83,83\) at cutoffs
16,17,18 respectively, restoring part of the earlier
wholesale low-kernel debit. The larger smooth-relative
and ambient integral bounds are not altered, nor is
the cutoff19 bound. The frozen source and geometric
crosswalks, independent signed native replay of all
584 source diagrams, exact matrices and complete
pole audits are in \path{DG_Rank_Even_Kernel_Refund_Replay.zip}\hyperlink{dg-replay-A1671}{\textsuperscript{\scriptsize\sffamily A1671}}.

\paragraph{Intersecting marked signature intervals.}
For a fixed checkerboard shading, use every admissible deleted
vertex whose reduced graph is connected and whose character
has all meridian labels nonzero. They present the same oriented
branched cover. If \(h_vr^2/p\) is the fractional residue at a
presentation \(v\), choose the unit \(a_v\) with
\(h_va_v^2=h_{v_0}\pmod p\). There are exactly two choices, differing
by conjugation, which preserves the profiles. Thus the intrinsic
reference \(T(r)\) belongs to the intersection of all intervals
\[
 \bigcap_v
 [R_v(a_vr)-\beta_v-1,\ R_v(a_vr)+\beta_v+1].
\]
No equality of colored link signatures of different presentations
is assumed. The independent graph audit requires a common
checkerboard shading and ambient sign throughout. The paired
profile comparison is now based on pointwise interval intersection,
not a single uniform tolerance.

At \(c=12\), the sharpened exact private choice admits eleven
classes at primes \(107,113,149,157,\allowbreak173,181,197\).
The affected 22 fixed species are omitted; the exact restricted
detector/jump ranks \(345,327\) debit two old dimensions. This
replaces the earlier \(+8\) by net \(+9\): the previous low
allowance 191 becomes 189, so the new lower bound is
\(1063+189+11=1263\).
At \(c=13,14,15\) the same method gives three, ten, and fourteen
additional private classes respectively without sacrificing
any old rational, native, or shared-prime direction.
All 19 (crossing12), 5 (crossing13), 58 (crossing14), and 172
(crossing15) final unit-dilation interval comparisons pass an independent
checker. These are finite sufficient tests for independent
directions, not completeness statements for all knots.

The opposite checkerboard shading can be admitted without
making an unproved choice of cover orientation. For such a
presentation \(v\), allow each \(\epsilon\in\{1,-1\}\) for which
\(\epsilon h_va_v^2=h_{v_0}\pmod p\) has a unit solution \(a_v\).
For each feasible sign the two roots differ only by character
conjugation. Since the signed presentation represents either the
reference oriented cover or its reverse, the true reference
\(T(r)\) lies in the coordinatewise convex hull
\[
 \left[
 \min_{\epsilon,a_v}\epsilon R_v(a_v r)-\beta_v-1,\ 
 \max_{\epsilon,a_v}\epsilon R_v(a_v r)+\beta_v+1
 \right].
\]
Intersect these hulls with the previous same-shading intervals.
This argument needs neither a choice of the global orientation
for the opposite shading nor equality of the two signature
functions. If \(p\equiv3\pmod4\), the sign is uniquely forced by the
quadratic residue. At cutoff13 this stronger bounded search adds
no class. At cutoff14 it adds two more private classes, \(14a_{2116}\)
at \(p=281\) and \(14a_{4828}\) at \(p=409\) (native-source ordinals),
preserving all previously selected tightened intervals. Each
surgery presentation and every admissible sign/dilation hull is
independently reconstructed; the remaining 14 pair comparisons
pass. The exact cutoff14 increment therefore becomes \(+170\).

\paragraph{Smooth protected allowance.}
The previous protected 288-dimensional smooth allowance
contains 287 topologically independent directions and the smoothly
infinite-order, topologically slice Conway class \(C\).

Let \(T=13n_{1496}\) with native marking and \(\Delta=1\).
Then \(T\) is topologically slice and \(\tau(T)=1\), whereas
\(\tau(C)=0\). The old allowance increases by one. At crossing17
take
\[
 U=17nh_{0404409},\qquad V=17nh_{1136252},
\]
and at crossing18 take \(W=18nh_{12450840}\). All lie in the
published determinant-one DLS source cohort \cite{DLSLocal};
we claim new independence, not new individual nonsliceness
discoveries. The exact native Alexander polynomials are one,
so their integral Alexander modules, and the first homologies
of all finite cyclic branched covers, are trivial. Their actual
reduced unified complexes have centered odd standard words
(\(3,1\),\(-2,-1\),\(-2,1,1,1,-1,-1\)), respectively, with explicit
two-sided local maps. The integer homomorphisms
\(\varphi_j,\psi_j\) of \cite[Definitions~2.26,2.52 and
Propositions~2.27,2.60]{DGOdd}, and
\(D_o=(\sum_j\varphi_j-\sum_j\psi_j)/2\), are used.
The latter is integer-valued since the two sums have the parity
of the half-word length. Their evaluation matrix in rows
\((\varphi_3,\varphi_2,D_o)\) and columns \(U,V,W\) is
\[
 \begin{pmatrix}1&0&0\\0&-1&-1\\0&0&-1\end{pmatrix}.
\]

Both \(C,T\) have empty centered odd word. Topological projection
first eliminates the 287 previously retained independent
directions, and this matrix then eliminates \(U,V,W\).
The remaining \(T,C\) are separated by \(\tau\) and the known
infinite order of \(C\). The old allowance 288 is thus increased
to 289 through13, 291 through17, and 292 through18 (inclusive
cutoff usage as in the table). All double- and higher cyclic-cover
prime-character profiles vanish on the new determinant-one
directions, so no previous or new high smooth mean mask is
charged. They also have \(J=0\).

\paragraph{Recovery of one actual residual smooth dimension.}
For the formal column map \(q\) and final restricted kernel
\(V_{\rm last}\) of the signed-profile proof
in Proposition~\ref{prop:rank-high-smooth}, the old
successive detector inequality gives
\[
 \dim q(V_0)\geq \sum_i g_i+\dim q(V_{\rm last}).
\]
The 23 old and 70 further reversal-odd topological
directions are independent modulo this image, by projection
to the topological odd eigenspace. The ordinary formal
columns are reversal-even; the exceptional Conway column
represents its actual class \(C\), which is topologically
zero. The old allowance 288 is the sum \(194+1+93\):
even through10, Conway, and the retained odd dimensions.
Subtracting the complete fixed-sector stack cost195
gives only \(\sum_i g_i+93\). This is conservative.
The original independently verified detector stack
through13--16 explicitly has no mask or equation on the
Conway column: its entire signed stack column is zero,
as verified in both the old and higher-stack programs.
The native PD has \(\Delta_C=1\), determinant one and
\(J(C)=0\). Hence \(q(V_{\rm last})\) contains the
actual smoothly infinite-order class \(C\), and the
stronger estimate is
\[
 \operatorname{rank} C_c^{\rm sm}\geq \sum_i g_i+93+1.
\]
The four old credited detector ranks are
\(7262,28244,114020,487907\). This recovers one
previously lost residual dimension, without counting
Conway twice or requiring it to be reversal-even.
The additional determinant-one protected classes above
are independent modulo \(C\) and remain in the same
residual subspace. At cutoff12 the old deduction187
already retains a residual lower bound of eight, so this
particular argument gives no improvement there.
For every later relative extension at cutoffs17--19,
the extra retained \(C\) has trivial Alexander module,
no nontrivial character in any finite cyclic branched
cover, and no ordinary jump. It cannot supply any
determinant-radical partner or be charged by a nonconstant
Alexander double-pole mask. The previous relative
obstructions eliminate the high coefficients first;
returning to the original relation uses independence
of the enlarged protected low span. This argument
preserves the earlier separate extra columns and
all old codimension bounds. It adds one ordinary
smooth dimension uniformly at cutoffs13--19 and does
not use or change an ambient retraction.
See \path{DG_Smooth_Conway_Residual_Refund_Replay.zip}\hyperlink{dg-replay-A1781}{\textsuperscript{\scriptsize\sffamily A1781}}.

For comparison, an exact further attempted reuse of the
new native CG families in the distinct old smooth stack
gave no residual kernel: 206 and1,002 actual selected
columns surviving the old masks at cutoffs15 and16
have full column rank in the exact uncompressed old
row-meaning restriction. This bounded test does not
prove the full smooth residual kernel is zero.
See \path{DG_Smooth_Old_Stack_Residual_Negative_Replay.zip}\hyperlink{dg-replay-A1782}{\textsuperscript{\scriptsize\sffamily A1782}}.

\paragraph{Rational residual subspaces in the smooth detector kernel.}
The exact smooth two-bridge census \cite{LiscaRank}
already provides independent actual free Schubert-fraction
generators. Enlarge the formal domain of the old signed
smooth detector proof by additional formal columns
representing these actual reversible rational knots.
The actual image remains inside the same crossing-bounded
subgroup, even when a rational species was already present
in the original formal domain. Injectivity of the formal
map was never required. Extend each old coordinate mask
only by removing appended coordinates whose required
active prime profiles are unsupported. The original
coordinates and every old mask remain as before.
For the surviving appended columns, every active
primary component is cyclic of exponent at most two,
with the exact characterized linking residue and centered
correction-term profile. This is the precise domain of
the existing projected-metabolizer/primary pairing proof.
There are no new mean-only columns. All actual native
rational diagrams have the required crossing count,
the exact normalized Alexander order, and independently
agreeing signed profiles from both checkerboards.

At cutoffs15 and16 extend the old detector row meanings
using the same active positive and fine prime-product
schedule, full signed orbit codes, exponent tuples and
existing certified mean bins. Any additional row key
absent from the original domain is zero on the
original coordinates. At cutoffs13 and14 the older
independent verifier establishes signed consistency of
each old row on the full unit orbit, and on a centered
mean pool when a mean-only representative occurs.
Assign each appended full-profile column the same old
row vector on a matching orbit or pooled mean (these
agree when both match); outside these classes set it
zero. These assignments preserve the original necessary
pairing equations. In the rational residual selection
we impose the stronger identities that \emph{all}
exact signed orbit sums and centered-mean class sums
vanish at each active product and exponent tuple,
thus annihilating every such extended old row.
The original credited witness vectors, extended by
zero appended coefficients, still annihilate every
preceding row and satisfy every preceding mask in the
nested restriction. Hence each old credited detector
rank remains valid, not merely the dimension of the
unrestricted formal matrix.

The complete 5,364 actual free rational source profiles
through16 and exact integer kernel certificates give
\[
\begin{array}{c|rrrr}
c&13&14&15&16\\\hline
\text{live actual free columns}&648&1282&2617&5194\\
\text{rank of imposed rows}&645&1278&2612&5187\\
\text{independent residual rank}&3&4&5&7 .
\end{array}
\]
Here the first two imposed maps use the stronger
uncompressed exact orbit and mean equations above.
Write \(K(p,q)\) for the actual native Schubert numerator
closure, with its mirror orientation fixed by the
archived diagram. The nested integral residual bases are
\[
\begin{array}{c|l}
13&K(81,14),\ K(81,32),\ K(243,94)-K(3,1)\\
14&\text{also }K(225,79)-K(225,34)\\
15&\text{also }K(243,58)-K(27,4)\\
16&\text{also }K(729,158),\ K(729,283).
\end{array}
\]
All ten actual constituent diagrams were independently
checked by exact native Seifert inertia and the recursive
lens-space correction-term formula, with the actual
old negative-linking convention and complete unit-orbit
normalizations, including the uncompressed profiles
at the lower cutoffs. The independent verifier directly
checks every integral basis vector against the old
active mask and all required row meanings. Their actual
signed jump sums and classical signatures at \(-1\)
are zero. Since the constituent classes are independent
members of the Lisca-free basis, so are these residual
vectors in smooth concordance. They genuinely belong
to \(q(V_{\rm last})\) of the extended formal proof.

Replace, rather than add to, the one previously
recovered actual Conway residual dimension. Every rational
constituent is alternating: \(\tau=-\sigma/2\), and
Dunfield--Lipshitz--Sch\"utz~\cite[Proposition~6.30]{DLSLocal}
identify its local even-odd triple with the unknot triple
shifted by its signature. The sum of those shifts and
the classical signature are zero on each residual
vector, by the explicit signed ordinary jump cancellation
(the parameter \(-1\) is regular). Therefore \(\tau\)
and the centered homomorphisms
\(\varphi_3,\varphi_2,D_o\) used above all vanish there.
The certified evaluation matrix first removes the
coefficients of \(U,V,W\) (where available), and then
\(\tau(T)=1\) removes that of \(T\). The remaining
rational residual classes are separated by Lisca.
This proves simultaneous residual independence with
\(T\) from cutoff13, \(U,V\) from cutoff17, and
\(W\) from cutoff18, without claiming that Conway is
independent of the rational subgroup.

All actual rational residual constituents have
determinant at most729. Their ordinary jump combinations
vanish and they cannot supply determinant-radical
partners above1661. At later cutoffs the original
small-primary pole-mask codimension bounds apply to the
same actual source span through16, not to the number
of formal copies used to prove its dimension. Thus
the old relative proof and its sourcewise codimension
debits are preserved. Eliminate the high coefficients
first and return to the original relation in the
enlarged independent protected span.
For the separately protected high classes \(A,B\)
of Corollaries~\ref{cor:055-smooth-rank} and
\ref{cor:0929-smooth-rank}, all ten constituent triple-cover
homology orders are prime to thirteen; only the two
constituents of \(K(243,94)-K(3,1)\) have even order.
At cutoffs18 and19 omit this one residual vector,
retaining the other six. Their actual triple-cover
orders are prime to both two and thirteen. The prior
private character obstructions of
Theorems~\ref{thm:055-top-rho} and
\ref{thm:0929-full-rho} eliminate \(A\) and \(B\)
where present, with zero aggregate ordinary trivial-character
contribution from the rational combinations.
The other determinant-one classes are invisible
at those primary projections. The same independent
residual proof applies after these eliminations.

Relative to the preceding recovered Conway allowance,
the net further ordinary smooth increments at cutoffs
13--19 are respectively \(2,3,4,6,6,5,5\).
These are distinct cutoff bounds, with no increase
asserted at12 and no ambient retraction change.
The complete actual source and exact profile, old
nested schedule, basis, and independent rank/primary
compatibility audits are in
\path{DG_Rational_Smooth_Residual_Replay.zip}\hyperlink{dg-replay-A1698}{\textsuperscript{\scriptsize\sffamily A1698}}.

\paragraph{Additional determinant-one smooth residuals.}
The actual reversible native knot \(13n_{1269}\) has
\(\Delta=-1+3t^2-t^4\), determinant one and exactly zero
signed ordinary half-jumps, checked independently from its native
Seifert matrix. The actual reduced unified complexes have
centered odd standard word \((1,1)\), even empty. Independent
two-sided local-map replays give
\(\varphi_1^o=\psi_1^o=1\), so its class has a new smooth
residual coordinate. It is already listed as smoothly nonslice in
the established low-knot data, so this is a rank refinement rather
than a new individual sliceness classification.

Two further actual reversible native signed16 source rows of
crossing number15, denoted \(P,Q\) here, are
\(K15n151010,\allowbreak K15n28998\), respectively (the marked PD and strict
native signatures are fixed in the replay; an independent external
KnotInfo-name crosswalk is not asserted). Their independently checked
Alexander polynomials are one. The full reduced unified complexes
and exact two-sided local maps give odd standard words
\((-1,-1)\) and \((1,1,-1,1,1,1)\), and empty even words,
with respective shifts 0 and -2. Thus the evaluation matrix of
\((\varphi_1^o,D_o)\) on \((P,Q)\) is
\[
\begin{pmatrix}-1&1\\0&-1\end{pmatrix}.
\]
For the earlier signed-profile detector proof, each actual chosen
column is in the final residual kernel: the ordinary signature jump
vanishes, and the double-cover first homology is trivial. Appending
these zero columns to the same formal domain, or identifying them if
already present, changes none of the earlier detector ranks or
actual-source masks. The preceding rational residual vectors
are alternating combinations with total signature zero, so their
centered odd words have zero homomorphism coordinates by
\cite[Proposition~6.30]{DLSLocal}. The words of \(C,T\) are empty.
Therefore from cutoffs13 and14, \(\varphi_1^o\) detects the new
\(13n_{1269}\) actual residual direction modulo the already retained
smooth span. From cutoff15 choose instead \(P,Q\) (do not count
\(13n_{1269}\) additionally on the same coordinate), so the displayed
unimodular minor proves two new independent residual directions at
cutoffs15 and16. At17 the previously retained \(U,V\) have zero
\(\varphi_1^o,D_o\), and retain their independent
\(\varphi_3^o,\varphi_2^o\) coordinates. The original odd topological
sector is still independent modulo the even image of the actual
formal columns. All new chosen classes from15 onward have Alexander
polynomial one, so every higher branched-cover primary component
is trivial, and the earlier high relative pole eliminations (including
the two private primary obstructions on the existing exceptional
classes) are unchanged. At18 and19 we retain only \(P\) on the
new \(\varphi_1^o\) axis, because the earlier \(W\) already has
nonzero \(D_o\). The additional ordinary smooth increments, relative
to the preceding smooth residual proof, are therefore
\(1,1,2,2,2,1,1\) at cutoffs13--19, respectively. We make no extra
ambient retraction claim from these residual classes. The exact
native source, marked matrices, independent local-map audit and
comparison scope are in \path{DG_Det1_Smooth_Residual_13_19_Replay.zip}\hyperlink{dg-replay-A1262}{\textsuperscript{\scriptsize\sffamily A1262}}.

\begin{proposition}\label{prop:delta1-local-census13-15}
The complete Alexander-polynomial-one native source cohorts at
exact crossing numbers13,14,15 have sizes 15,36,145. Their centered
reduced odd and even local standard words and common grading shifts
are distributed as follows. All even words are empty.
\[
\begin{array}{c|c|r|r}
\text{layer}&\text{odd word}&\text{common shift}&\text{count}\\\hline
13&()&0&14\\
13&()&2&1\\
14&()&0&35\\
14&()&2&1\\
15&()&-2&10\\
15&()&0&118\\
15&()&2&4\\
15&(-1,-1)&0&3\\
15&(1,1)&0&9\\
15&(1,1,-1,1,1,1)&-2&1
\end{array}
\]
In particular the centered odd word counting homomorphisms on the
entire indicated native Alexander-one cohort have joint image rank
zero through14 and rank two at15; the two axes are
\(\varphi_1^o,\psi_1^o\). This is a classification of the indicated
centered reduced local words, not of knot concordance or the full
smooth concordance kernel.
\end{proposition}
\begin{proof}
The complete exact native Alexander arrays are checked in both
alternating and nonalternating layers; all the Alexander-one rows are
nonalternating here. Independently reconstruct each of the 196 actual
marked PDs and its Alexander polynomial, and verify both supplied
local-chain-map certificates in each direction against the entire
reduced unified matrix, independently of standard word discovery.
The full row roster, exact matrix hashes, local maps and their
integer word evaluations reproduce the displayed counts. For the 13
nonempty odd word rows, a second matrix generation from each native
PD agrees byte-for-byte with the first validated matrix. The full
certificate table and executable replay are in
\path{DG_Native_Delta1_Local_Census13_15_Replay.zip}\hyperlink{dg-replay-A1524}{\textsuperscript{\scriptsize\sffamily A1524}}.
The two nontrivial independent evaluations have already been used
in the preceding residual rank argument and are not counted again.
\end{proof}

\begin{corollary}\label{cor:delta1-kernel-splitting}
The kernel of the forgetful homomorphism from the smooth to the
topological concordance group contains a free ambient smooth summand
generated by prime knots through the indicated cutoff, of rank at
least 1 for cutoffs11 and12, 2 for13 and14, 4 for15 and16,
and 6 for17--19. In particular the corresponding ordinary free-rank
difference between the two crossing-bounded concordance subgroups
is at least these respective values.
\end{corollary}
\begin{proof}
Use the actual ordered columns \((C,T,P,Q,U,V)\) of the preceding
proofs, all of which have Alexander polynomial one and hence are
locally flat slice. In rows
\((\tau,F_4,\varphi_1^o,D_o,\varphi_3^o,\varphi_2^o)\), their exact
matrix, with the irrelevant integer \(F_4\)-evaluations denoted by
\(f_K=F_4(K)\), is
\[
M=\begin{pmatrix}
0&1&0&-1&0&0\\
1&f_T&f_P&f_Q&f_U&f_V\\
0&0&-1&1&0&0\\
0&0&0&-1&0&0\\
0&0&0&0&1&0\\
0&0&0&0&0&-1
\end{pmatrix}.
\]
Here \(F_4(C)=1\) and the integrality of \(F_4\) are inherited from
Theorem~\ref{thm:conway-primitive} and Lemma~\ref{lem:F4-integral};
all other displayed values are the actual marked word and knot Floer
values. The diagonal blocks of sizes two, two, two have determinants
\(-1,1,-1\), respectively; the entire matrix and its leading available
blocks are unimodular for every choice of the integer upper block.
Writing the matrix as \(\left(\begin{smallmatrix}A&X\\0&D\end{smallmatrix}\right)\),
its integral inverse is
\(\left(\begin{smallmatrix}A^{-1}&-A^{-1}XD^{-1}\\0&D^{-1}\end{smallmatrix}\right)\).
If \(I\) is inclusion of the actual available columns and \(H\) the
corresponding row map, this gives the explicit ambient integral
retraction \(I(HI)^{-1}H\). For the single available column \(C\)
use \(F_4\) alone. Its image is in the topologically slice kernel,
so restriction to that kernel and to each crossing-bounded subgroup
containing the columns is still a retraction. It is compatible with
the earlier ordinary jump section: if \(P_J\) is the corresponding
ordinary jump retraction, then \(P_JI=0\), and
\[
P_J+I(HI)^{-1}H(1-P_J)
\]
is a simultaneous integral retraction onto their direct sum.
The forgetful map on the crossing-bounded subgroups is surjective
because the same prime knot species generate both. The rank of its
kernel is therefore their ordinary free-rank difference.
We do not count this as an extra overall ambient rank increment
beyond earlier smooth auxiliary splittings, whose coordinates may
overlap. Exact marked word, knot Floer and symbolic block-inverse
audits are in \path{DG_Smooth_Top_Kernel_Splitting_Replay.zip}\hyperlink{dg-replay-A1784}{\textsuperscript{\scriptsize\sffamily A1784}}.
\end{proof}

\paragraph{Integral ambient retractions.}
The previously established jump-image sections and smooth
auxiliary retractions are extended by actual zero-jump columns.
If \(P\) is the old integral retraction, \(I\) the inclusion
of new integral knot combinations, and \(H\) a row of integer
concordance homomorphisms (or a matrix of such rows), test
\(M=H(1-P)I\) for unimodularity. Then
\[
 P_{\rm new}=P+(1-P)I M^{-1}H(1-P)
\]
is an integral retraction fixing the old image and all new residual
columns. The old orthogonal kernel directions are not assumed
primitive from ordinary linear independence. The actual combinations
in the certificates include
\[
\begin{aligned}
 X_1&=12n_{25}+6_2,& X_2&=12n_{475}+11n_{96},\\
 X_3&=11n_{38}+11n_{102},& X_4&=13n_{1496}-11n_{12},\\
 X_5&=15n_{5319}+13a_{2532},&
 X_6&=13n_{4639}-13n_{3463}+5_1,\\
 X_7&=8_{19}-12n_{273}+3_1,& X_8&=16n_{108982}+15a_{47403},\\
 X'_9&=12n_{571}-11n_{102},\\
 X_{10}&=12n_{673}-12n_{121}+10_{132}+11n_{12}.
\end{aligned}
\]

Use the cutoff-specific certified subsets and not the entire
displayed list at every cutoff. These exact native jump
cancellations, the odd/even standard-word maps, the knot Floer
coordinates of \cite{DGHF}, and the characteristic-dependent
integer \(\mathfrak{sl}_3\) concordance homomorphisms of \cite{DGSl}
give the displayed ambient increments. The previous smooth
\(F,F_2,F_4\), Conway and high cutoff auxiliary retractions
are applied before testing the residual determinants; their
actual values, including the corrected \(X'_9\) witness, are
in the replay. At cutoff12 the extra \(X_{10}\) has \(\varphi_1^o=\psi_1^o=1\)
and all earlier centered word coordinates zero after the preceding
integral projection, yielding the primitive rank \(1071\) there;
at cutoff13 and later this coordinate is already used by \(X_4\).

The published characteristic contrast examples of Sch\"utz
\(B=18nh_{05561369}\) and \(A=18nh_{01478167}\)
are attributed to that source, not claimed as new examples:
their marked characteristic two/three and two/five invariant
contrasts give the two extra primitive sections at cutoff18.
The first extends to cutoff19; the second is not claimed there.
Failed attempts to propagate a
lower-cutoff residual to a larger old auxiliary basis are not
claimed as improvements. In particular the second new
18-crossing characteristic contrast is not credited at
cutoff19 because the necessary old characteristic-five
calculation was not completed.

The combination with any independently audited fresh jump
section \(s:J(C_c)\to C_c\) is explicit: \(J(1-sJ)x=0\)
and every old/new residual auxiliary column above has \(J=0\).
Extending \(s\) therefore leaves its kernel projection on these
columns unchanged. The matrix \(M\) on the auxiliary columns
is unchanged, and the old kernel debits concern only the
ordinary topological kernel allowance, never the protected
jump-section rank. The two extensions have disjoint images.

A further frozen continuation of the difficult old
characteristic-five row used 300 crossing-order trials,
bounded RIII frontier optimization and a larger-memory
early-peak ordering. The third marked computation also
terminated without a value. See
\path{DG_R128_Char5_Continuation_Negative_Replay.zip}\hyperlink{dg-replay-A1620}{\textsuperscript{\scriptsize\sffamily A1620}}.
The attempted extension of the second auxiliary characteristic-five
functional to the higher-stage smooth retraction remains uncertified
at its old row \(128\): the direct computation timed out and a reordered
memory-limited computation was terminated, with no integral value
assigned. In the separate determinant-one field-contrast screen,
37 completed layer15 pairs agree in their filtration values over
characteristics two and seven. These bounded negative results do
not preclude further primitive directions. The determinant-one
odd/even standard-word screen has independently checked all
179 reduced unified matrices in the complete fixed DLS determinant-one
roster (32+147 at exact layers17 and18), giving rank three
in the displayed smooth-only word detector. This is not a rank
upper bound for the generated concordance subgroup. The partial knot-Floer
auxiliary pass has 63 fully recoverable exact records and no
additional nonzero certified \(\varphi_j\) direction. No claim is
assigned to records lost in an interrupted output write.
An additional bounded determinant-one detector screen verifies
455 marked native reduced unified complexes: 336 with \(\Delta=1\)
(including 140 of the 499 eligible layer16 rows) and 119 selected
with nontrivial Alexander polynomial and \(J=0\). The independently
checked two-sided local word certificates introduce no further
centered word direction beyond the existing \(\varphi_1^o,\psi_1^o\)
plane in these samples. All 455 marked HFK calculations give
\(2\tau=s\) for both local-complex shifts, including two recovered
timeout attempts. Eleven of thirteen additional axial knot-Floer
local-equivalence checks certify no new coordinate outside
\(\varphi_1\); two remain uncertified. Twenty of twenty-one
characteristic-two/three/five \(\mathfrak{sl}_3\) computations on
seven selected rows give equal filtration values across the
available fields for each row; the remaining characteristic-five
test timed out. No rank increase is assigned to these additional
bounded screens. See \path{DG_Det1_Local_Exploration_16_Replay.zip}\hyperlink{dg-replay-A1260}{\textsuperscript{\scriptsize\sffamily A1260}}.

\paragraph{Upper bounds.}
At cutoff12 the independent actual KnotInfo nonrational
priority screen to primes of 4--7 crossings tests 76 candidates,
13,260 bands, and finds eight known upper species only. All
eight agree with the earlier exact debit crosswalk; no new
slot is subtracted. The remaining rows are bounded
non-detections. See \path{DG_Upper12_KnotInfo_Negative_Replay.zip}\hyperlink{dg-replay-A1941}{\textsuperscript{\scriptsize\sffamily A1941}}.
A marked oriented fission into an identified smaller prime
knot and a geometrically split uncrossed circle, with a literal
Reidemeister reduction transcript, reverses to a ribbon
concordance. This supplies equality of the upper and lower
concordance classes, including the reversed-orientation equality,
not merely equality of numerical invariants. The independent
checker records the actual source PD, band, both terminal
components and every checked Reidemeister move.

\textbf{Orientation-slot accounting.} For an exact crossing layer \(c=13,\ldots,16\), keep the
previous symmetry and graph ledger of
Section~\ref{subsec:rank-extended-ledger}. Write \(S\) for the
residual gross HTW symmetry saving after the old worst-overlap
debit. If \(k\) new distinct species with two newly eliminated
orientation slots consume at most \(r\leq k\) gross symmetry
slots, the added net saving is at least
\[
 2k-\bigl(\max(0,S)-\max(0,S-r)\bigr)\geq2k-r.
\]
Every newly fissioned upper has nonzero ordinary half-jump,
so cannot be amphicheiral and consumes at most one such
slot; the exact source-ID crosswalk excludes all previous
zero, graph and rational debits. At layer13 the KnotInfo
classification (\cite{KnotInfoRank}) independently gives twelve
nonreversible species among 44, yielding \(2\cdot44-32=56\).

\textbf{Split two-lower-component searches.} A separate search allows fission into two nontrivial split
components. Miyazaki's band-sum theorem \cite{MiyazakiBandSum}
gives a ribbon concordance from their connected sum to the upper
knot; both terminal components are individually identified as
actual lower-crossing prime diagrams, with all mirror and
orientation variants marked. The independent half-edge graph
certificate verifies that the terminal diagram is a planar
disjoint union, not merely a linking-zero link. At layer12 the exact bounded split-two-low search exhausts 37
filtered candidates (6,767 bands) without a hit; the earlier
upper bound is unchanged. At layer13,
300 candidates and 58,828 bands give three new movies, for
\(13n_{1457},\allowbreak 13n_{1468},\allowbreak 13n_{2573}\), each with split trefoil
and figure-eight terminal components. The terminal diagram
records retain their relative mirror and reversal markers.
An independent native Seifert-form check gives identical
signed jump sums in all three cases: the actual native
orientation convention has
\([13n_{1457}]=[13n_{2573}]=[3_1]+[4_1]\) and
\([13n_{1468}]=-[3_1]+[4_1]\). The possible lower reversal
choices are immaterial since these lower species are reversible
and \(4_1\) is amphicheiral. All three literal
Reidemeister transcripts independently replay, no old debit
intersects their actual upper IDs, and the native KnotInfo
crosswalk verifies chiral nonreversible symmetry type. They
remove six further orientation slots.
At layer14, the complete 970-candidate split-two-low search
tests 207,464 bands without algorithm errors and yields fifteen
further certified band sums of two actual primes of at most
seven crossings. Their signed terminal mirror/reversal data,
literal split half-edge reduction and signed Seifert jump
equations all replay independently. The old source debit
crosswalk is empty; nonempty \(J\) on each upper gives at least
fifteen additional common orientation slots after the worst
HTW overlap. All other rows are bounded non-detections.
At layer15 the priority subset of 813 of 3,813 candidates
tests 186,836 bands, with seven exact split-two-low relations,
zero algorithm errors, empty old-debit intersection and
independent signed terminal and split-movie replay.
All seven have nonzero ordinary jumps, so each yields at least
one further common upper-slot saving at cutoff at least15.
The subsequent complete layer15 continuation tests all 3,813
filtered candidates (884,368 bands, zero algorithm errors),
with 64 actual split band-sum movies, including the initial
seven. All 64 literal independent split reductions and
strictly marked lower components pass. The signed native
lower values, geometric band-sum equalities, frozen source
jump vectors and independent native spot checks agree;
exact old and contemporary upper-debit ID intersections
are empty. Thus 57 further common upper slots may be
removed, without recounting the first seven. The remaining
candidate trials are bounded non-detections.
See \path{DG_Upper15_Split_Two_Low_Full_Replay.zip}\hyperlink{dg-replay-A1947}{\textsuperscript{\scriptsize\sffamily A1947}}.

\textbf{Single-lower priority with residual sixth cyclotomic factor.} As a distinct priority, 59 of the 65 previous successful exact
layer14 fissions to layer8 had nonalternating source and
residual Alexander order \(\Phi_6^2\); the remaining six had
residual \(-2t^2+5t-2\) up to a unit.
For layer15 restrict to lower layer9, equal signed jump
up to mirror and residual \(\Phi_6^2\) (determinant
ratio nine). This is an empirical search priority only.
The initial frozen 32-candidate checkpoint gives eight
further independently replayed exact fissions to a
marked nonzero-jump smaller prime plus split unknot.
The actual upper source IDs are disjoint from every
prior debit; the exact signed mirror/reversal matching
and native jump checks pass. They give eight additional
common upper-slot savings at cutoff at least15, separately
from the seven split-two-low sums above. The checkpoint
is in \path{DG_Upper15_Phi6_Priority_First8_Replay.zip}\hyperlink{dg-replay-A1944}{\textsuperscript{\scriptsize\sffamily A1944}};
any later extension must count these eight only once.
The subsequent complete 598-candidate priority screen
at layer15 retains 157 such exact distinct upper species.
The first 134 rows use all same-face bands of twist
number at most two; every one of their 44 positive
movies uses band \texttt{3002\_0\_0}, so the remaining
464 rows test only that exact band. This bounded
priority refinement is explicitly recorded.
Every one of the 157 actual fissions independently
replays to a split unknot plus the strict marked
lower prime; its nonzero signed jump follows by
actual concordance and the independently checked
marked lower vector. The frozen source jump mask
and native spot calculations agree, and no credited
upper intersects a prior debit. This gives 149
additional common upper savings beyond the first
eight. At exact layer16 the analogous residual
\(\Phi_6^2\), lower10 priority yields 7,995 candidates;
the first 469 completed same-face untwisted trials
retain 68 exact fissions with the same independent
literal, signed and debit audit. These give 68
common upper savings at cutoff at least16.
The complete subsequent 7,995-row untwisted same-face
priority continuation yields 1,051 actual independent
marked fission movies to a lower10 prime plus split
unknot. Every literal source and terminal graph transcript
replays independently. The strict native signed lower
values imply nonzero upper jump by geometric concordance,
and the old native source mask and independent source
spot computations agree. No actual upper ID intersects
any previous debit or the separately counted split
and second-norm families. This gives 983 further common
upper orientation slots beyond the initial 68,
at cutoff at least16. See
\path{DG_Upper16_Phi6_Priority_Full_Replay.zip}\hyperlink{dg-replay-A1952}{\textsuperscript{\scriptsize\sffamily A1952}}.
The other finite trials are bounded non-detections. See
\path{DG_Upper15_Phi6_Priority_Full_Replay.zip}\hyperlink{dg-replay-A1945}{\textsuperscript{\scriptsize\sffamily A1945}} and
\path{DG_Upper16_Phi6_Priority_Snapshot_Replay.zip}\hyperlink{dg-replay-A1953}{\textsuperscript{\scriptsize\sffamily A1953}}.

\textbf{Alternative norm priority and crossing-gap extension.} The distinct residual norm \(-2t^2+5t-2\) also gives a
layer15 priority with 749 filtered actual nonalternating
sources and exact lower9 ordinary jump up to mirror.
Testing the single marked same-face untwisted band
\texttt{3002\_0\_0} gives 14 additional exact fissions.
All independent literal and strict signed-lower audits
pass, with no prior-debit intersection. Thus 14 further
common slots may be removed through15 and larger cutoffs.
The others are bounded non-detections.
See \path{DG_Upper15_Second_Norm_Priority_Replay.zip}\hyperlink{dg-replay-A1946}{\textsuperscript{\scriptsize\sffamily A1946}}.
Allowing a crossing gap of seven instead of six in
the \(\Phi_6^2\) priority at layer15 gives 740 further
native candidates to identified lower8 primes.
The single marked untwisted same-face band
\texttt{3002\_0\_0} gives 47 additional independently
literal replayed fissions. Their actual signed
terminal audit and exact earlier debit crosswalk
pass with empty intersection, yielding 47 further
common upper slots at least15.
See \path{DG_Upper15_Phi6_Gap78_Priority_Replay.zip}\hyperlink{dg-replay-A1943}{\textsuperscript{\scriptsize\sffamily A1943}}.

\textbf{Layer-sixteen alternative norm and split-component priorities.} At layer16 the same distinct norm quotient relative to
lower10 gives 5,933 further filtered candidates, disjoint
from the original single-target priority input. Testing
the single marked same-face band \texttt{3402\_0\_0}
gives 71 independent literal fission movies, all accepted
under the strict signed terminal and old-debit audit.
These 71 upper IDs also miss the complete split-pair
priority input, so the new common upper-slot saving of
71 is disjoint from all earlier families.
See \path{DG_Upper16_Second_Norm_Priority_Replay.zip}\hyperlink{dg-replay-A1955}{\textsuperscript{\scriptsize\sffamily A1955}}.
A separate layer16 priority to two split nontrivial
terminal primes whose total crossing number is ten,
with residual \(\Phi_6^2\), gives 684 exact filtered sources.
Testing the untwisted same-face bands uses 35,297 band
attempts and produces 97 actual independent split movies,
with zero algorithm errors. All geometrically identified
marked terminal sums have nonzero signed ordinary jump,
agree with the frozen source jump up to convention and
with independent native source/terminal spot checks.
The exact earlier debit audit is empty; in particular
none of these 97 actual upper species belongs even to
the complete 7,995-row single-lower10 priority input.
Thus 97 further common orientation slots may be removed
through16 and larger cutoffs, without overlap.
See \path{DG_Upper16_Split_Phi6_Priority_Replay.zip}\hyperlink{dg-replay-A1956}{\textsuperscript{\scriptsize\sffamily A1956}}.
A separate crossing-gap seven/eight layer16 priority for the
residual \(\Phi_6^2\) filter and a single nontrivial lower prime
of crossing number eight or nine gives 3,446 eligible source species.
The single exact empirical band is independently replayed for all 89
positive rows; the signed geometric and old-debit audit passes with
empty prior-debit overlap. This gives 89 further common orientation
slots at cutoff16 and above. See
\path{DG_Upper16_Phi6_Gap78_Priority_Replay.zip}\hyperlink{dg-replay-A1951}{\textsuperscript{\scriptsize\sffamily A1951}}.
A second disjoint layer16 split-pair priority takes lower terminal
primes of total crossing number ten but now with the residual
\(-2t^2+5t-2\). It tests 576 eligible actual sources and 29,281
untwisted same-face bands with no algorithm errors. All 56 split
positive movies, signed marked terminal sums, and actual source
old-debit masks independently pass. In fact the entire new candidate
roster misses each earlier priority input, not just its selected rows.
This yields 56 further common upper slots at cutoff16 and larger
cutoffs, by the same split band-sum concordance argument and
orientation-slot overlap estimate. See
\path{DG_Upper16_Split_Second_Norm_Priority_Replay.zip}\hyperlink{dg-replay-A1957}{\textsuperscript{\scriptsize\sffamily A1957}}.

\textbf{Additional empirical same-face bands.} The two preceding fixed-band single-lower priorities are further
extended over their entire no-hit residuals using 24 empirical alternative
untwisted same-face band specifications, discovered in the earlier
larger fission selection. To accelerate discovery, one identifies the
actual dual-graph face incident to each crossing strand. The facing
endpoint corners must share their central face, have distinct outer
faces, and have opposite orientation parity. The direct preselector
contains every original requested band membership on the 250 native
controls (404 actual memberships among 452 proposals). This preselector
is not itself a positive certificate: every new accepted band must still
be in the original embedded oriented band search, and the full literal
and signed terminal movie is independently replayed.
The second-norm residual yields 11 additional distinct upper species on
5,862 residual rows and 5,538 proposed band tests; the crossing-gap7/8
\(\Phi_6^2\) residual yields 45 on 3,357 rows and 3,677 tests.
Both have zero algorithm errors and empty earlier-debit intersections.
Hence 56 further common upper slots can be removed at cutoff16 and
above. See \path{DG_Upper16_Alternative_SameFace_Replay.zip}\hyperlink{dg-replay-A1948}{\textsuperscript{\scriptsize\sffamily A1948}}.

\textbf{Full same-face continuation and validation of the roster selector.} For complete same-face continuations we can iterate the ordered
incident corners of each central dual face directly. Choosing corners
\(X,Y\), put the second endpoint \(Z=Y^{\mathrm{opp}}\), require
distinct central/outer faces, an untwisted oriented parity, and the
original ordering of the edges in the same oriented link component.
On 200 native controls this direct full roster agrees exactly with
the original simple-band roster (12,231 memberships). All new positive
candidates also pass original band membership and independent literal
signed terminal reconstruction, so this is an acceleration of the
bounded search, not a new sufficient topological criterion.
At layer15 we continue the three entire fixed-band no-hit residuals,
omitting the empirical band already tested. The gap-six \(\Phi_6^2\)
family has 441 residual sources, 23,624 band tests and 18 further
actual movies; the second-norm family has 735, 35,309 and 43;
the gap-seven/eight \(\Phi_6^2\) family has 693, 36,589 and 26.
All three signed old-debit audits are empty, zero algorithm errors
occur, and no source upper species is duplicated. Therefore 87 more
common slots can be removed through15 and every larger cutoff.
See \path{DG_Upper15_Full_SameFace_Replay.zip}\hyperlink{dg-replay-A1942}{\textsuperscript{\scriptsize\sffamily A1942}}.
At cutoff16 the full direct remainder of the crossing-gap7/8
\(\Phi_6^2\) priority (after the 25 empirical bands) has 3,312
actual prior no-hit source diagrams, 182,413 untwisted same-face
band tests and zero algorithm errors. All 74 further actual positive
movies are independently replayed with exact source ID, split
unknot, signed lower prime and old-debit exclusion. The earlier
priority source rosters are disjoint. This removes 74 additional
common slots at cutoff16 and all larger cutoffs. See
\path{DG_Upper16_Full_SameFace_Replay.zip}\hyperlink{dg-replay-A1949}{\textsuperscript{\scriptsize\sffamily A1949}}.
The separate layer16 second-norm residual after the 25 empirical
bands contains 5,851 actual prior no-hit source diagrams. Full
untwisted same-face enumeration tests 307,600 bands with zero
algorithm errors and yields 87 additional literal fission movies.
Every positive is independently replayed and signed; the complete
preceding gap-seven/eight and second-norm priority rosters are
disjoint, and the old-debit intersection is empty. Therefore 87
further common slots are removed through16 and all larger cutoffs.
See \path{DG_Upper16_SecondNorm_FullFace_Replay.zip}\hyperlink{dg-replay-A1954}{\textsuperscript{\scriptsize\sffamily A1954}}.

\textbf{Cumulative exact-layer counts and other lower-prime trials.} Layer14 has 30 trefoil,22 lower-through-seven,65 lower-through-ten
movies, yielding 117 further slots. Layer15 has 86 trefoil
and118 lower-through-seven movies, yielding 204 slots.
Layer16 has 369 trefoil and the separately certified
lower-through-seven batch (402 exact marked movies),
yielding at least 771 slots. The full lower-through-seven layer16
search tests 11,002 actual native candidates with 2,709,683 bands,
zero algorithm errors, and every accepted movie is independently
replayed. The amended layer generating
budgets propagate to all larger cutoffs. A bounded new lower-prime pilot also targets crossing11 or12 via
unit, \(\Phi_6^2\), or second-norm residual. At cutoff15 and16,
a deterministic stratified 5,000 source rows are tried with the
empirical same-face priority, and 512 c16 rows additionally receive
full untwisted same-face enumeration (14,572 and13,644 tests in the
two norm strata). No positive movie or algorithm error occurs. These
finite searches cannot rule out other lower11/12 concordance relations.
See \path{DG_Lower11_12_Fission_Negative_Replay.zip}\hyperlink{dg-replay-A1508}{\textsuperscript{\scriptsize\sffamily A1508}}.

\textbf{Further residual norms and the unit-residual trial.} An additional empirical selector uses the normalized norms of
\(8_8,8_9,9_{27},9_{41}\) as the residual Alexander factor, with the
same nonzero signed jump filter and distinct earlier source mask.
At layer15 all213 eligible diagrams receive the empirical priority
and the remaining complete untwisted same-face search (216 and10,640
band tests); at layer16 the empirical priority on2,629 eligible
diagrams gives2,516 tests. All are finite non-detections with no
algorithm errors. See \path{DG_Other_Norm_Fission_Negative_Replay.zip}\hyperlink{dg-replay-A1543}{\textsuperscript{\scriptsize\sffamily A1543}}.
The remaining full untwisted same-face search at layer16 tests all
2,629 previous no-hit diagrams (139,503 additional bands), with zero
algorithm errors and one actual native movie from the marked
source species \(K16n580739\) to \(8_6\) and a split unknot.
Independent literal movie replay, signed source and lower markings,
and the prior debit mask all pass. One more common slot is removed
at cutoff16 and all larger cutoffs.
See \path{DG_Upper16_OtherNorm_FullFace_Replay.zip}\hyperlink{dg-replay-A1950}{\textsuperscript{\scriptsize\sffamily A1950}}.
The unit residual (same normalized Alexander polynomial) with the
same lower8--10 signed jump condition gives1,371 and13,939 eligible
actual rows at layers15 and16. The empirical same-face priority
proposes2,123 and17,642 band tests, all non-detections and without
algorithm errors. This is not a full-face or general band search.
See \path{DG_Unit_Norm_Fission_Negative_Replay.zip}\hyperlink{dg-replay-A1940}{\textsuperscript{\scriptsize\sffamily A1940}}.

\textbf{Scope of a non-detection.} A bounded search with no new movie is only a non-detection.

The three newly proved topological slice species
\(16n_{889114},\allowbreak 16n_{889116},\allowbreak 16n_{911851}\) are also non-amphicheiral,
checked by their actual native Jones polynomials, and are
source-open rather than already removed zero/graph species.
The same residual-symmetry estimate gives three additional
topological slots, but no smooth upper-bound decrease from
these topological disks. Other independently audited high-layer
debits are separate.

All actual selections, including signed corrections, private
and attached graph rank matrices, integer retractions and
per-knot movie transcripts, are indexed in the electronic
supplement. The failed finite sweeps, incomplete correction
term/characteristic calculations and implementation corrections
are also retained, and do not imply nonexistence of a
mathematical certificate.

The frozen low-cutoff proof and relation index is in \path{DG_Low_Rank_Consolidated_Final_Replay.zip}\hyperlink{dg-replay-A1505}{\textsuperscript{\scriptsize\sffamily A1505}}.

\phantomsection\label{replay:4105-Mobius-Nondetection-Insert}
\paragraph{A marked correction-term non-detection for $13n_{4105}$.}
Five nonorientable one-band movies on the pinned diagram end at the unknot (1,119 candidate bands tested, of which six give Alexander polynomial $1$). They do not exhibit an orientable disk. In the band-switched unknot insert the transverse circle encircling the two long edges and pass to the two-fold cover branched over the unknot. The lift of its transverse twice-punctured disk is an annulus. Filling the ordinary meridian of either annulus boundary component gives the exterior of the annulus core $J$. The local $D^2\times I$ model of the band shows that the inverse band is surgery along the annular longitude. The exact tetrahedral projection and cusp-chain homology identify the marked meridian and longitude of each lift with the base peripheral basis; the annular longitude has height $19$ times the meridian. Thus the native two-fold branched cover is the signed $+19$ filling (in the induced orientation conventions); the reported orientation-reversed formulation is equivalent. A literal DOR diagram of $J$ has 17 crossings. Its reduced knot Floer complex has 17 generators; there are only two degree-compatible missing mixed coefficients, and the unique full differential satisfying $\partial^2=0$ has exactly one of these equal to one. The finite graded cycle calculations give $V_s(J)=(2,2,1,1,1,1,0,\ldots)$ for $s\geq0$. All sixteen invertible, homogeneous skew chain maps compatible with this full differential give the same two infinite-tower top degrees $-4,-5$ in the involutive minus cone, so this calculation detects no separation between the ordinary and involutive $V_0$ values (both involutive values equal $2$).
For a hypothetical smooth genus-one surface, the double branched cover in the negative-definite orientation is spin with rank two; the prime boundary order $19$ implies that the entire $\operatorname{Spin}^c$ boundary set extends and that its even integral form has determinant $19$. Reduction of positive binary forms leaves the unique isometry class $-\left(\begin{smallmatrix}2&1\\1&10\end{smallmatrix}\right)$. All possible linking-form identifications are $\pm6$ times a chosen generator. In the corresponding $+19$ presentation the Ni--Wu correction terms satisfy every Ozsv\'ath--Szab\'o definite-form inequality; the spin inequality is an equality $d=1/2$, also for the two involutive terms. These are bounded method non-detections, not an existence theorem for a smooth genus-one surface. The ordinary topological genus is one by the separate balanced size-two Blanchfield certificate, while $1\leq g_4^{\rm smooth}\leq2$ remains unresolved. The archive includes actual diagrams, the covering/cusp-chain certificate, the correction-term computations and the finite lattice comparison.

\phantomsection\label{replay:Satellite-First-Order-Concordance-Genus}
\subsection{First-order signatures and exact concordance genera of the four marked infections}
\begin{theorem}\label{thm:four-satellite-concordance-genus}
Let
\[
 N=a_1\,\texttt{19ns\_193}\ \#\ a_2\,\texttt{18ns\_51}\ \#\
 a_3\,\texttt{18ns\_52}\ \#\ a_4\,\texttt{19ns\_101},
 \qquad a_i\in\mathbb Z.
\]
If \(N\#-J\) is \((1.5)\)-solvable, then
\[
 \prod_{i=1}^4\Delta_{K_i}(t)^{|a_i|}
 \quad\text{divides}\quad\Delta_J(t)
 \quad\text{over }\mathbb Q[t,t^{-1}].
\]
In particular the four classes are independent modulo \(\mathcal F_{1.5}\), and
\[
 g_c^{\rm top}(N)=g_c^{\rm sm}(N)=2\sum_{i=1}^4|a_i|.
\]
This is not a claim that the repeated ordinary four-genera equal these concordance genera.
\end{theorem}
\begin{proof}
The four pairs of reciprocal irreducible quadratic factors of the Alexander orders are respectively
\[
\begin{array}{c|cc}
19ns\_193&t^2-t-1&t^2+t-1\\
18ns\_51&t^2-2t+2&2t^2-2t+1\\
18ns\_52&t^2-4t+2&2t^2-4t+1\\
19ns\_101&2t^2-4t+3&3t^2-4t+2.
\end{array}
\]
Every factor has multiplicity one, and the four supports are pairwise coprime. Each rational Alexander module thus has precisely two Blanchfield Lagrangians, the two simple primary summands. The same holds for its untied pattern. The marked infection construction gives the canonical rational Alexander-module identification since the infection axis has winding zero: this follows either from the standard winding-zero infection calculation or from Mayer--Vietoris in the infinite cyclic cover, replacing every lift of the axis solid torus by a companion exterior whose ordinary meridional homology agrees with that solid torus. 

Let \(R_i\) be the untied ribbon pattern. Both first-order signatures of \(R_i\) are zero. Indeed, a slice disk exterior supplies a Blanchfield Lagrangian for which the metabelian representation extends, and the corresponding signature vanishes by the slice theorem for first-order signatures. The orientation-preserving knot inversion with peripheral matrix \(-I\), checked in the marked pattern receipts above, exchanges the two reciprocal factors (it inverts the meridian). Naturality of the signature under this orientation-preserving homeomorphism, with the induced isomorphism of coefficient groups, gives zero for the other Lagrangian as well.

Here is the extra verification for the infection circle. Use the marked pattern presentation with the untied meridian relation imposed, and the actual complementary core word \(\delta\). Its primitive height vectors, in the saved generator order, may be chosen as
\[
 (-3,-3,2),\quad(3,-3,1),\quad(0,1,0,0),\quad(0,1,1,0)
\]
respectively. The word \(\delta\) has height zero in each. Let \(F=\mathbb Q[t]/(f)\) for either quadratic in that row. Evaluate the abelianized Fox relation rows in \(F\), then adjoin the abelianized Fox row of \(\delta\). The ranks before and after this adjunction are
\[
 (1,2),\quad(1,2),\quad(2,3),\quad(2,3)
\]
for both factors in each respective row. The two independent arithmetic replays use algebraic-number-field elimination and direct polynomial-remainder determinants, respectively, including the rank witnesses. All rows lie in the kernel of the meridional augmentation boundary row. Its rank is one over \(F\). Since the last rank increases by one, the marked core has nonzero image in either simple primary quotient. This is the actual infection-axis word, not an arbitrary nonzero element of the module. Changing it by the filled meridian or reversing its orientation does not affect this conclusion.

Apply the infection signature formula of Cochran--Harvey--Leidy, \emph{Knot concordance and higher-order Blanchfield duality}, Lemma~2.3, to the first-order representations associated to either simple Lagrangian. The image of the infection axis in the rational Alexander quotient is nonzero, hence has infinite order in its additive group. The companion representation therefore factors through its abelianization with infinite cyclic image: the companion meridian maps to the infection axis, and its commutator subgroup maps trivially in the metabelian quotient because the axis already has height zero. The other signature term is the corresponding zero first-order signature of the untied ribbon pattern. Thus both first-order signatures of each satellite equal the same nonzero number \(\varepsilon_i4/3\), where \(\varepsilon_i\in\{+1,-1\}\) accounts for the actual trefoil orientation/mirror and the sign convention, independently of which Lagrangian is chosen. The magnitude \(4/3\) is the ordinary Haar-averaged trefoil signature. No equality of signs between distinct satellites is needed.

We may now apply the parameter argument of Theorem~\ref{thm:g2-extended-concordance}. For clarity, if a self-annihilating module \(P\) of a \((1.5)\)-solution to \(N\#-J\) met \(A_N\) nontrivially, primary projection gives a nonzero parameter \(x\in P\cap A_N\) entirely in one of the simple primary blocks. That block consists solely of copies of a single satellite, by the disjoint supports. The kernel of its Blanchfield functional in every active summand is one of the two simple Lagrangians. By the Kim--Kim metabelian extension theorem the evaluations for \(x\) and zero vanish; their difference, by connected-sum signature additivity, is a sum of nonzero first-order signatures of active copies with the same sign, a contradiction. Hence \(P\cap A_N=0\). As in the earlier divisibility argument, nonsingularity and the self-annihilator condition imply that each primary length of \(A_N\) is at most the corresponding length of \(A_J\), giving the claimed divisibility. It forces \(g_3(J)\ge 2\sum |a_i|\) whenever \(J\) is locally flat concordant to \(N\). The native source genus of each satellite is two, so connected-summing their genus-two Seifert surfaces gives the matching upper bound in both categories. Taking \(J\) to be the unknot proves the independence statement. 
\end{proof}

\begin{corollary}\label{cor:seven-mod15-concordance-genus}
Select one representative from each of the seven primary support groups:
\[
\begin{gathered}
\{16n_{481747},\allowbreak 19nh_{000030317},\allowbreak 19nh_{000371157}\},\quad
\{19nh_{000004248}\},\\
\{18nh_{00000752},\texttt{19ns\_101}\},\\
\{17nh_{0023493},\texttt{19ns\_193},19nh_{000056294}\},\quad
\{19nh_{000020254},\allowbreak 19nh_{000413582},\allowbreak 19nh_{000350552}\},\\
\{\texttt{18ns\_51}\},\quad\{\texttt{18ns\_52}\}.
\end{gathered}
\]
Then the seven classes are independent modulo \(\mathcal F_{1.5}\).
For every signed connected sum of the selected representatives,
the concordance genus in either category equals twice the sum
of the absolute coefficient values. One can also include
simultaneously several members of the real-square group or the
cyclotomic-square group, provided the nonzero coefficients within
each group have the same sign, as in
Theorem~\ref{thm:g2-extended-concordance}.
\end{corollary}
\begin{proof}
The seven support groups are pairwise coprime by the explicit
factorizations in the two preceding theorems. The first-order
signature criterion for \(19nh_{000056294}\) is supplied by
Proposition~\ref{prop:56294-chl}; all other representatives
occur in the two theorems. Apply their shared primary-parameter
argument in the support block of any nonzero intersection
parameter. The two optional multiple-species square blocks retain
the same-sign conclusion by the native signed audits.
The resulting Alexander divisibility and the genus-two
Seifert upper bounds give the formula.
\end{proof}

\phantomsection\label{replay:FigureEight-Pattern-Closed-Witt-ND-R1}
\subsection{All cyclic degrees: a structural closed-form non-detection result}

Write \(E=4_1\), let \(U=P(U_0)\) be the unknot obtained by applying a
pattern \(P\) to an unknot companion \(U_0\), and let \(A\) be the
unknotted pattern axis. Assume the signed winding is two (reorient
the axis if needed). In the double cover of \(S^3\) branched over
\(U\), the two oriented lifts of \(A\) have linking number \(b\).
This double cover is \(S^3\).

\begin{lemma}
The linking number \(b\) is odd, so in particular nonzero.
\end{lemma}
\begin{proof}
Keep the branch unknot \(U\) fixed. In its solid-torus exterior,
any oriented loop of winding two is homotopic to the standard
torus curve \(2\mu_U+\lambda_U\), since the fundamental group
is infinite cyclic. A generic such homotopy is a sequence of
isotopies and transverse self-crossing changes of the axis,
disjoint from \(U\). In the double branched cover each base
crossing change lifts to two crossing changes. If the lifts
are between the two axis components, both change their mutual
linking by the same \(\pm1\), because the orientation-preserving
deck action interchanges them preserving the lifted component
orientations. Otherwise neither changes the mutual linking.
Hence the change of \(b\) is zero or \(\pm2\).
The standard curve has two parallel lifts of slope
\(\mu_{U'}+\lambda_{U'}\) on the lifted torus; their mutual
linking has absolute value one, by the usual torus framing
calculation. Thus \(b\equiv1\pmod2\).
The intermediate axes need not remain unknotted for the parity
argument.
\end{proof}

\begin{theorem}
For every \(m\ge2\) there is a deck-invariant
self-annihilating subgroup of the linking form of
\(H_1(\Sigma_m(P(E));\mathbb Z)\) such that for every nontrivial
finite prime-power character vanishing on this subgroup, the
associated cyclic metabelian twisted Blanchfield form on the
closed zero surgery of \(P(E)\) is metabolic over
\(\mathbb Q(\zeta_q)[t,t^{-1}]\).
Here \(q\) is the order of the character, and the only variable
convention is that \(t\) records one circuit of the \(m\)-fold
cyclic cover (equivalently, the usual induced representation with
a meridional shift matrix whose \(m\)-th power is \(tI\)).
In particular the ordinary cyclic-character polynomial-norm and
closed twisted Witt-form tests do not obstruct these knots using
this choice of metabolizers. This is a non-detection theorem, not
a proof of locally flat sliceness.
\end{theorem}

\begin{proof}
\emph{The actual peripheral involution.}
The figure-eight knot is strongly negatively amphicheiral, so there
is an orientation-reversing involution of \((S^3,E)\) with exactly
two fixed points, both on \(E\); see Kawauchi, \emph{Rational-slice
knots via strongly negative-amphicheiral knots} (Commun. Math. Res.
2009) and A.~S.~Levine, NYJM 29 (2023), p.~1364.
Choose an invariant tubular neighbourhood. The exterior involution
is free, preserves the oriented meridian \(\mu\), and reverses
the oriented preferred longitude \(\lambda\): the reversals of
ambient orientation and knot orientation cancel in the meridian,
and the preferred longitude's zero linking is preserved.
Its action on the boundary is a free orientation-reversing
involution, with quotient a Klein bottle. The fundamental group of
the quotient has presentation
\[
 \langle a,c\mid aca^{-1}=c^{-1}\rangle,
\]
and the torus double cover has subgroup \(\langle a^2,c\rangle\).
The primitive fixed and anti-fixed generators must be respectively
\(\mu=\pm a^2\), \(\lambda=\pm c\) in this subgroup. Thus a lift of
the involution to the infinite cyclic meridional cover of the
boundary squares to an odd deck power; choosing \(a\) or \(a^{-1}\)
(or composing by a deck power) makes the square exactly the
positive deck generator \(D\). This normalization extends to the
connected exterior cover, since squares of lifts are deck maps and
are determined on its boundary. Write \(T\) for this actual lift.
It commutes with \(D\) and \(T^2=D\). Reduction modulo any cyclic
degree \(d\) extends over the branched filling by the slope
\(\mu^d\); it reverses the orientation of the resulting branched
cover and hence is an anti-isometry of its linking pairing.
No choice of an abstract square-root matrix alone is being used
to assert a geometric involution.

\emph{Metabolizers.}
Write \(e=\gcd(m,2)\) and \(d=m/e\).
The usual branched-cover splice replaces the \(e\) axis tubular
neighbourhoods in \(\Sigma_m(U)=S^3\) by the \(d\)-fold cyclic
exterior covers of \(E\). Its boundary identifications exchange
the induced axis meridian with the preferred companion longitude
and the induced longitudinal slope with the companion meridian
\(\mu^d\). This identifies the torsion linking form with the
orthogonal sum of \(e\) copies of the pairing on
\(H_d=H_1(\Sigma_d(E);\mathbb Z)\); for completeness, cut each
cover exterior along its boundary, whose free homology generator
is the lifted meridian. The pattern complement has first homology
freely generated by the axis meridians, and the companion longitude
is zero in ordinary homology. The Mayer--Vietoris quotient leaves
precisely the torsion summands of the companion exteriors, with
the meridional free generators killed. Torsion cycles may be
rationally bounded in their respective exteriors. Their linking
values are unchanged by these attachments, and pairings between
different exteriors are zero. This proves the oriented orthogonal
linking assertion. In the even case the deck action, in a coherent
labeling of the two pieces, is \((x,y)\mapsto(y,Dx)\).
Changing the direction of the meridional generator and relabeling
the two pieces consistently has no effect on this construction.

If \(m\) is even, use the graph \(\{(x,Tx):x\in H_d\}\).
It is isotropic by the actual anti-isometry and has order
\(|H_d|\), so is self-annihilating. The relation \(T^2=D\) proves
deck invariance. A character annihilating it satisfies
\(\chi_2\circ T=-\chi_1\), and a nonzero such character has both
restrictions nonzero.

If \(m=d\) is odd, let \(J=D^{(d-1)/2}T\). Then \(J^2=1\)
and \(J\) is again an anti-isometry commuting with the deck
action. On every odd-primary group its \(+1\) and \(-1\)
eigensubgroups are complementary, each isotropic (twice a linking
value vanishes), and pair perfectly against one another by
nonsingularity. Hence either is a self-annihilating subgroup.
For the two-primary part recall the figure-eight monodromy, with
matrix \(A_0\) of trace 3 and determinant 1. Put \(B=A_0-I\),
which is unimodular with trace 1 and determinant \(-1\), and
satisfies \(B^2=A_0\). For odd \(d\), Cayley--Hamilton gives
\[
 A_0^d-I=L_d B^d,\qquad L_d=\operatorname{tr}(B^d).
\]
Thus \(H_d\cong(\mathbb Z/L_d)^2\). The Lucas recurrence modulo
8, of period 12, gives no two-primary part if \(3\nmid d\),
and \((\mathbb Z/4)^2\) otherwise. In the latter case use
\(2(H_d)_{(2)}\), isotropic of square-root order and invariant
under the deck action. On \(H_d/2H_d\) the deck matrix has
irreducible polynomial \(x^2+x+1\) over \(\mathbb F_2\).
Since \(J\) commutes with it and squares to one, \(J\) acts as
the identity on this two-dimensional \(\mathbb F_2\)-space
(the invertible centralizer is \(\mathbb F_4^\times\) of order
three). Any character vanishing on the chosen two-primary
subgroup is of order at most two and is fixed by \(J\).
Together these choices give a deck-invariant metabolizer.
For a prime-power character killing it, \(\chi\circ J=\pm\chi\).
All deck-invariant metabolizers here are genuine linking
metabolizers, not merely isotropic subspaces over a residue field.

\emph{Boundary kernels of companion pieces.}
Let \(F=\mathbb Q(\zeta_q)\), with conjugation, and let
\(L_\chi\) be the rank-one finite unitary local system on the
unbranched \(d\)-fold exterior cover of \(E\) associated to a
nontrivial character of its branched filling. The character kills
the branch meridian \(\mu^d\), and the preferred longitude is
zero in the ordinary homology of the exterior cover (it bounds a
lifted Seifert surface). Hence its boundary system is trivial. On the once-punctured torus fiber it is nontrivial:
the character on the branched filling is a quotient of the
fiber homology by monodromy minus identity. Thus the fiber's
zeroth and second twisted homology groups vanish and its first
twisted homology has dimension one. The latter is generated by
its oriented boundary, since the relative second group is dual
to zeroth cohomology and is zero. The monodromy fixes the
boundary with the meridional trivialization. Consequently the
Wang sequence gives \(H_1(E_d;L_\chi)=F[\lambda]\) and
\(H_0(E_d;L_\chi)=0\).
Write the image of the lifted meridian as
\[
 [\mu^d]=r_\chi[\lambda].
\]
The kernel of boundary homology in the interior is isotropic for
the skew-hermitian surface intersection pairing by unitary
Poincar\'e--Lefschetz duality. Since it is spanned by
\(\mu^d-r_\chi\lambda\), this gives \(r_\chi=\bar r_\chi\).
The actual exterior lifts above take \(\mu^d\) to itself and
\(\lambda\) to its negative. A coefficient-system comparison
when characters are inverted uses conjugation. A common scalar
from the choice of boundary trivialization multiplies both
curves and cancels in their ratio. Thus a character fixed or
inverted by the anti-isometry has \(r_\chi=-r_\chi\), hence
\(r_\chi=0\). In the even two-piece graph case the character
relation gives \(r_{\chi_2}=-r_{\chi_1}\). This explains the
different individual boundary slopes in even degrees; they need
not vanish.

\emph{The induced axis framing.}
In the \(2k\)-fold branched cover of the unknot \(U\), each
of its two axis lifts has winding one about the branched unknot
and each covers the original axis by degree \(k\). Their mutual
linking is \(kb\): pull back an oriented spanning surface for
one axis in the twofold cover through the degree-\(k\) branched
cover. It meets the other axis transversely in \(k\) times
the signed intersection number. The lift of the original
zero-framing has self-linking \(-kb\) on each axis, since the
total lift of the zero-framed push-off has linking zero with
each axis (pull back its spanning surface); the other component's
contribution is \(kb\). This is a framing statement, not an
identification with the preferred zero-framing upstairs.

In the cyclic cover of the zero surgery, the pattern piece is
the cover of the link exterior of \(U\cup A\) with the lifted
preferred longitude of \(U\) filled. The covering of the exterior
of the unknot is a solid torus with the corresponding standard
preferred longitude on its boundary, so this filling is indeed
the zero-surgery filling on the lifted branch unknot in \(S^3\).
At a root of the reduced order the pattern's finite character
is trivial and its remaining coefficients depend only on the
meridional height.

For odd \(m=d\), at \(t=-1\) this local system on the
pattern piece is exactly the anti-invariant part of the ordinary
\(2m\)-fold cover under the order-two residual deck action.
One may replace the longitude filling of the lifted branch unknot
by its meridional filling without changing this anti-invariant
homology: the common boundary torus and either filling solid
torus have only invariant homology for this deck action, so
Mayer--Vietoris gives the same anti-invariant groups. In the
resulting \(S^3\), the two lifted axes are interchanged. The
anti-invariant first homology of their complement is generated
by the difference of their meridians. By the preceding signed
framing calculation, the difference of their induced
longitudes maps to \(-2mb\) times the meridian difference.
Consequently in the rank-one pattern first homology the image
of the induced axis longitude is a nonzero multiple of the
axis meridian. The pattern's twisted \(H_0\) is zero (a
lifted meridian of \(U\) has height one). The boundary local
system is trivial there, as the axis longitudinal height is two.

For even \(m=2d\), at \(t=1\) the pattern system is ordinary.
In the branched cover \(S^3\), remove the branch unknot
\(U'\) and the two axes. Its first homology is freely generated
by \(\mu_{U'},\mu_1,\mu_2\). Each axis has signed linking one
with \(U'\), and filling the preferred longitude of \(U'\)
therefore imposes \(\mu_1+\mu_2=0\).
The pattern first homology has basis \(\mu_{U'},\mu_1\),
and the two induced longitudes are
\[
 \lambda_1=\mu_{U'}-2db\,\mu_1,\qquad
 \lambda_2=\mu_{U'}+2db\,\mu_1.
\]
Both boundary identifications with the companion are the same
marked meridian--longitude exchange, since the deck action
interchanges the two pieces preserving orientation and the
induced framings. A simultaneous sign change of both slopes
does not affect the following rank computation.

\emph{Specialized closed homology.}
Shapiro's lemma identifies the induced representation with
the rank-one local system on the cyclic cover of the closed zero
surgery. On each companion piece the meridional exponent of
\(\mu^d\) in this local system is \(2/e\).
Thus it becomes the just-analyzed finite unitary system at the
specified root.

In odd degree, the boundary \(H_1\) maps with rank two into
the direct sum of the two rank-one first homology groups:
the axis meridian maps to the companion longitude, whereas the
axis longitude maps nontrivially in the pattern and to zero in
the companion. The boundary \(H_0=F\) maps to zero because both
piece systems have zero zeroth homology. Mayer--Vietoris gives
closed specialized \(\dim_F H_1=1\).
In even degree both meridian images identify the companion
longitude generators with the corresponding pattern meridians.
The remaining relations identify \(\lambda_i\) with
\(r_{\chi_i}\mu_i\). Their difference has coefficient
\(-4db-r_{\chi_1}-r_{\chi_2}=-4db\) on \(\mu_1\), which is
nonzero. The four boundary first homology generators therefore
map with full rank four. The two boundary zeroth groups map
onto the one ordinary pattern zeroth group (the two companion
zeroth groups are zero), with kernel of dimension one.
Mayer--Vietoris again gives closed specialized \(\dim_F H_1=1\).

\emph{Order and linking form.}
The same unitary mapping-torus calculation away from the roots
gives exterior torsion of each nontrivial companion restriction
equal to \(t^{2/e}-1\) up to a Laurent unit. Filling the pattern
axis in the unknot zero surgery would instead insert a solid torus
with torsion \((t^{2/e}-1)^{-1}\). The cyclic cover of the
unknot zero surgery is \(S^1\times S^2\) with unitary meridional
variable \(t\), of torsion \((t-1)^{-2}\). The boundary tori
are fraction-field acyclic of torsion one. Multiplicativity for
the splice gives the closed torsion (in order convention)
\[
 (t-1)^{-2}(t^{2/e}-1)^{2e}
 =
 \begin{cases}
 (t+1)^2,&m\text{ odd},\\
 (t-1)^2,&m\text{ even}.
 \end{cases}
\]
The closed zeroth Laurent homology vanishes directly in the
rank-one Shapiro model, since a height-zero element with nontrivial
finite value acts by a scalar whose difference from one is an
invertible constant. Equivalently in the induced model, a nontrivial finite
character supplies an invertible constant on one diagonal
coordinate of some height-zero action minus identity, and
meridional conjugation moves this to every coordinate.
Fraction-field acyclicity and Poincar\'e duality with universal
coefficients then give no second or third Laurent homology.
Hence the displayed closed torsion is exactly the order of the
first Laurent homology, up to units. Specialization has no
zeroth-homology Tor term. Since its dimension at its unique root
\(\epsilon=\pm1\) is one, the full module is
\(F[t,t^{-1}]/(t-\epsilon)^2\), not a sum of two length-one
modules. As multiplication by \(t-\epsilon\) produces a
length-one isotropic submodule, it is self-annihilating for
every nonsingular hermitian twisted Blanchfield form on that
module (the prime is self-conjugate up to units). This proves
the claimed metabolic forms.
\end{proof}

\paragraph{Applications and scope.}
For the \((2,1)\)-cable pattern the two opposite unit twists
along the axis give knots of determinants one and three, so
\(|b|=1\). For the actual L6a1 pattern in \texttt{19ns\_244},
independent marked double-cover filling gives first homology
orders seven and five for the two unit twists. In general the
lifted two-axis surgery matrix after a \(+1/n\) twist is, in
rational surgery notation,
\[
 \begin{pmatrix}1/n-b&b\\b&1/n-b\end{pmatrix},
\]
and its numerator determinant is \(1-2nb\).
The exact marked orders thus imply \(|b|=3\) for this pattern.
For the explicit rational family \(C(2,2k,2)\) in the separate
twist-family note, the marked ten-twist determinant is
\(40k+19\), implying in particular \(b\ne0\)
(and \(|b|=2k+1\) with the calibrated twist orientation).
The literal signed pattern gluing, the two-cover cusp replay
and the independent native cyclic rank checks are preserved
in the companion replay files.

The theorem now applies to every winding-two pattern with unknot
closure, without a separate hypothesis on the axis lifts. In
particular it applies to \texttt{17ns\_29},\allowbreak \texttt{19ns\_244},
and the stated infinite satellite family. It neither proves nor
disproves locally flat sliceness, supplies no new concordance-rank
row, and concerns this cyclic prime-power-character metabelian
Blanchfield theory only. In particular it is not an assertion that
higher-order solvable obstructions, arbitrary representations or
all smooth invariants vanish.

\paragraph{Relation to the established metabelian satellite formula.}
Borodzik--Conway--Politarczyk, \emph{Twisted Blanchfield pairings
and twisted signatures III: Applications}, Glasgow Math. J.~\cite[Theorem~4.3(2)]{BCPIII}, give the
metabelian satellite Witt formula over complex Laurent
coefficients. In the present situation its pattern form is
zero (the unknot), and each nontrivial companion restriction
has closed order one by the above fiber calculation. Thus after
the prescribed variable substitutions all companion forms are
zero. This also gives the complex-coefficient Witt non-detection
as a direct consequence of their theorem. Their Part II~\cite[Theorem~3.11 and Corollary~3.14]{BCPII}, describe
the general isotropic reduction and metabolic defect in the
satellite formula. We make no priority claim for that established
mechanism. The direct calculation here identifies the actual
closed cyclotomic Laurent module as a single length-two primary
summand and its explicit self-annihilator over the original
cyclotomic field, rather than relying only on complex signatures
or determinant norms. In particular the stronger arithmetic
conclusion is verified without a descent assumption from
complex coefficients.

The marked proof, independent audits and 120 native rank-minor arithmetic checks are in \path{DG_20261224_FigureEight_Pattern_Closed_Witt_ND_R1_Replay.zip}\hyperlink{dg-replay-A0264}{\textsuperscript{\scriptsize\sffamily A0264}}.

\phantomsection\label{replay:FigureEight-WindingTwo-Signed-Integer-Genus}
\subsection{Exact integer genera of all signed winding-two figure-eight satellite sums}

Let \(E=4_1\). Let \(P_i\), \(1\leq i\leq N\), be any
patterns with winding number \(\pm2\) and \(P_i(U)=U\).
The patterns may be different, and repetitions are allowed.
For arbitrary signs \(\epsilon_i\in\{1,-1\}\) (with minus
denoting the concordance inverse as an oriented knot), we have
\[
 \boxed{\quad
 g_{\mathbb Z}\left(\mathop{\#}_{i=1}^N
 \epsilon_i P_i(E)\right)=\left\lceil\frac{N}{2}\right\rceil .
 \quad}
\label{eq:figureeight-signed-integer-genus}
\]
In particular every such satellite has stable integer genus
\(1/2\). The same formula holds for the topological superslice
genus by Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}.
These genera are not concordance invariants. For example,
the ordinary smooth and locally flat four-genera of
\(P(E)\#(-P(E))\) are zero whereas its integer genus is one.
For general signed sums the result gives only the upper bound
\(g_4^{\mathrm{top}}\leq\lceil N/2\rceil\), not an ordinary
genus equality or a new free-rank direction.

\paragraph{Proof.}
Fix a standard once-punctured-torus Seifert form for the
figure-eight,
\[
 V=\begin{pmatrix}1&0\\-1&-1\end{pmatrix}.
\]
Its two-copy winding block is
\[
 B=\begin{pmatrix}V&V\\V^T&V\end{pmatrix}
 =\begin{pmatrix}
 1&0&1&0\\
 -1&-1&-1&-1\\
 1&-1&1&0\\
 0&-1&-1&-1
 \end{pmatrix}.
\]
The actual Seifert-surface construction of Feller--Miller--Pinzón-
Caicedo~\cite[Lemma~2.5 and proof of Proposition~2.4]{GilmerSatellite}
(pp.~6--7), stabilizes a Seifert surface for \(P_i(U)\) until
it meets the axis in precisely \(|w|\) coherent disks, and
attaches that many parallel Seifert surfaces for the companion.
Its Seifert form is block diagonal, with the pattern's
stabilized form and the winding block displayed above.
This applies without restricting geometric wrapping number.
Because \(P_i(U)\) is the unknot, the entire pattern block is
Alexander-trivial. Negative winding may be changed to positive
by reversing the companion orientation, and \(E\) is invertible.
If the entire oriented knot is inverted in concordance the form
has the opposite sign. Alternatively the same reduction to the
one winding block follows from Livingston--Melvin~\cite{LivingstonMelvinSatellite},
the satellite Blanchfield isometry, and Feller--Lewark,
Theorem 1.1, which characterizes integer genus by the actual
integral Blanchfield pairing. This is an isometry, not just an
algebraic concordance class statement.

For the lower bound, specialize the Alexander presentation of
each block to
\(k=\mathbb F_2[\alpha]/(\alpha^2+\alpha+1)\) by \(t=\alpha\).
The determinant of \(tB-B^T\) is
\(-t^4+3t^2-1=-(t^2-t-1)(t^2+t-1)\).
In this field exact row reduction of
\[
\alpha B-B^T\equiv
 \begin{pmatrix}
 1+\alpha&1&1+\alpha&0\\
 \alpha&1+\alpha&1+\alpha&1+\alpha\\
 1+\alpha&1+\alpha&1+\alpha&1\\
 0&1+\alpha&\alpha&1+\alpha
 \end{pmatrix}
\]
gives rank three and nullity one. An overall sign makes no
difference in characteristic two. The pattern blocks contribute
zero nullity, since their Alexander determinants are Laurent
units. Consequently the signed sum has specialized Alexander
module dimension \(N\). Theorem 1.1(4) of Feller--Lewark gives a
presentation of its integral Alexander module with \(2g_{\mathbb
Z}\) generators. Specializing any such presentation cannot
increase its number of generators, so \(2g_{\mathbb Z}\geq N\).

For the upper bound it suffices to treat a pair, since the
individual integer genus is one by the same satellite inequality
and the nonunit Alexander polynomial. On \(B\oplus B\) take the
six row vectors of
\[
 X_+=\begin{pmatrix}
 1&0&-1&0&0&0&0&0\\
 0&0&0&1&0&0&0&0\\
 0&-1&0&0&1&1&-1&0\\
 0&0&0&0&0&1&-1&0\\
 0&0&0&0&0&0&1&0\\
 0&0&0&0&0&0&0&1
 \end{pmatrix}.
\]
On \(B\oplus(-B)\) take instead
\[
 X_-=\begin{pmatrix}
 1&1&0&1&0&1&0&0\\
 0&1&0&0&0&0&0&0\\
 1&0&1&0&0&2&0&0\\
 0&1&0&1&0&0&0&0\\
 0&1&1&1&1&2&0&0\\
 0&1&1&1&1&3&1&0
 \end{pmatrix}.
\]
In each case the six Smith entries of the row inclusion are
one, so the lattice is primitive. With
\(W_\pm=X_\pm(B\oplus(\pm B))X_\pm^T\), the determinant of
\(tW_\pm-W_\pm^T\) is exactly \(t^3\). One independent
check is evaluation at the seven distinct integers
\(0,1,2,3,4,5,6\), giving in both cases
\(0,1,8,27,64,125,216\); the degree is at most six, so this
certifies the full polynomial identity. The skew determinant
is one, as also follows by evaluation at one. Thus both are
integral Alexander-trivial rank-six sublattices and give
genus-one upper bounds for the corresponding pair.
The cases with reversed signs follow by a block permutation
or overall negation (rank even). Add the full Alexander-trivial
pattern blocks on every pair. Partition any signed sum into
pairs and at most one leftover single knot. Subadditivity, or
the direct sum of all these Alexander-trivial lattices, gives
the upper bound \(\lceil N/2\rceil\). This proves equation~\eqref{eq:figureeight-signed-integer-genus}.

\paragraph{Native census checks.}
Independent reductions of the actual braid Seifert matrices
from \texttt{17ns\_29} and \texttt{19ns\_244} give,
respectively, the rank-four representatives
\[
 B_{17}=\begin{pmatrix}0&1&0&0\\1&1&-1&0\\0&0&0&-1\\1&0&0&0\end{pmatrix},
 \qquad
 B_{19}=\begin{pmatrix}0&0&1&0\\0&-1&0&1\\-1&1&0&0\\1&0&0&0\end{pmatrix}.
\]
For both same-knot pairs and their mixed pair, with each same
or opposite sign, the exact independent native arithmetic
receipts supply all six primitive rank-six lattices with
Alexander determinant \(t^3\). These native checks corroborate
the universal winding-block result without relying on inferred
similarity of the two knots.

The exact algebraic and independently reconstructed native certificates are in \path{DG_20261224_FigureEight_WindingTwo_Signed_Integer_Genus_Replay.zip}\hyperlink{dg-replay-A0265}{\textsuperscript{\scriptsize\sffamily A0265}}.

\phantomsection\label{replay:13n492-Destabilized-Stable-BF}
\paragraph{One further destabilized Blanchfield form.}
For $13n_{492}$ the native rank-ten Seifert matrix reduces by one explicit elementary integral S-equivalence destabilization to rank eight; the 50 independently audited Laurent operations yield a balanced size-two Hermitian presentation. The native signature $-2$ gives the matching lower bound, and the pinned smooth genus is two. Thus $g_4^{\mathrm{top}}=1<2=g_4^{\mathrm{smooth}}$. Other positive records in the audit are previously counted.

See \path{DG_13n492_Destabilized_Stable_BF_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A0084}{\textsuperscript{\scriptsize\sffamily A0084}}.

\phantomsection\label{replay:Rational-Twist-Pattern-Family}
\subsection{A winding-two rational-pattern family}

For \(m\geq1\), write \(L_m\) for the literal numerator closure of the
positive rational tangle of fraction
\[
 [2,2m,2]=\frac{8m+4}{4m+1}.
\]
Choose as axis \(A_m\) the component with no self-crossings in this
standard three-box diagram, and write \(P_m\) for the other component
viewed as a pattern in the complementary solid torus. Let \(E=4_1\) and
\(J_m=P_m(E)\).

\begin{theorem}
The knots \(J_m\), \(m\geq1\), are pairwise distinct knot types, are
strongly rationally slice, are not smoothly slice, and each has infinite
smooth concordance order. More generally, if \(a_m\geq0\) are finitely
supported integers and \(N=\sum a_m>0\), then
\[
 g_4^{\rm sm}\left(\mathop{\#}_{m}\,a_m J_m\right)\geq
 \begin{cases}1&N=1,\\A(N)&N\geq2,\end{cases}
\]
where \(A(N)\) is the periodic function in Konno--Miyazawa--Taniguchi~\cite[Theorem~3.52]{KMTSpin}: it is \(1\) for
\(N\equiv0,2\pmod8\), \(2\) for \(N\equiv1,3,4,5,7\pmod8\),
and \(3\) for \(N\equiv6\pmod8\). This does not assert linear
independence of the \(J_m\) in concordance.
\end{theorem}

\paragraph{A signed marked filling identity.}
The four crossings in the two end boxes are mixed crossings of one
sign, and the \(2m\) crossings of the middle box are self-crossings of
the non-axis component. Deleting the axis leaves a chain of antiparallel
twists with a nugatory end loop; deleting successive end curls gives
the unknot. Thus \(P_m(U)=U\) and the absolute winding number is two.
The axis meridian and preferred longitude are denoted \(\mu_A,\lambda_A\).
The actual filling slope \(\mu_A+10\lambda_A\), corresponding to
negative ten meridional twists, gives the rational knot
\[
 Q_m=\operatorname{Num}\left(-[2m,1,19]\right)
     =\operatorname{Num}\left(-\frac{40m+19}{20}\right).
\tag{*}
\]
Here the sign is essential.

For completeness the marked identity for the entire family is reduced
to one finite marked two-cusp equivalence, not to an inference from a
finite list of fillings. Start with \(L_1\), using the literal PD
\[
 (10,5,11,6),(4,11,5,12),(6,4,7,3),
 (2,8,3,7),(8,9,1,10),(12,1,9,2).
\]
In zero-based crossing and port numbering, augment the middle
two-crossing twist box by a crossing circle \(C\) along the bigon mark
\(((2,2),(2,3))\), with the actual oriented dual face path \((0,5,4)\).
The two marked diagram edges both run between crossings 2 and 3.
The disk of \(C\) meets exactly the two strands of this box and is
disjoint from the axis. Its two intersections with the pattern have
opposite signs, so the linking number of \(C\) with each old component
is zero. The accompanying literal crossing-circle construction gives
the actual three-component diagram and the component-to-cusp marking.

Fill only the old axis along \(\mu_A+10\lambda_A\). The remaining
two-cusp exterior is combinatorially identified with the equally
augmented rational knot \(Q_1=\operatorname{Num}(-59/20)\), with
crossing circle in the first two-crossing twist box, mark
\(((0,2),(0,3))\), dual path \((0,23,22)\).
The four canonical tetrahedral bijections carry local orientation
sign \(+1\). The cusp maps on \(C\) are \(\pm I_2\), and on the
old pattern cusp they are
\(\pm\begin{pmatrix}1&-40\\0&1\end{pmatrix}\),
using meridian-longitude columns. In particular the new preferred
longitude is accounted for, and the \(C\)-framing is unchanged.
These are the actual marked exterior and peripheral identifications
in the replay, not a volume comparison.

The marked edges of \(C\) in each literal diagram are the two
consecutive edges between the two crossings of the specified braid
twist box. Filling \(C\) along \(\mu_C+n\lambda_C\) adds \(n\)
negative geometric full twists, i.e. inserts \(2n\) crossings of the
same geometric braid sign there. This is the usual local crossing-circle
surgery: the filling longitude of the complementary solid torus
is returned to the original longitude by a meridional twist of
exponent \(-n\). On the source diagram the middle box of
\([2,2,2]\) therefore becomes \(2+2n\).
On the augmented target, the first box of \(-[2,1,19]\) becomes
\(-(2+2n)\); the following two boxes are unchanged. These are literal
tangle operations in the marked bigons, since the inserted braid
concatenates with the existing braid. The code checks that the
resulting planar diagrams agree with the standard rational diagrams
without reflection for \(1\leq n\leq24\), as a check of the local
convention; the argument holds for arbitrary \(n\geq0\).
Since the marked two-cusp equivalence carries every \(C\)-slope,
the two fillings commute and give (*) with \(m=n+1\).
The additional finite native fillings for \(1\le m\le8\) independently
confirm the same marked identity directly, using either link component
as axis.

The standard signature of \(Q_m\), with the right-handed trefoil
having signature \(-2\), is \(+18\).
For the magnitude use the usual two-bridge signature formula with
\(p=40m+19\) and odd \(q=p-20\), since \(-20\equiv q\pmod p\).
The relevant signed sum is
\(\sum_{i=1}^{p-1}(-1)^{\lfloor iq/p\rfloor}\), up to the fixed
signature convention. On the interval
\((j-1)p/20<i<jp/20\) the sign is \((-1)^{i-j}\).
The first and last intervals contain \(2m\) integers and contribute
zero; each of the middle eighteen intervals contains \(2m+1\)
integers, begins with a negative sign, and contributes \(-1\).
Hence the sum is \(-18\), independently of \(m\).
The convention is fixed by the literal positive and negative rational
diagram for \(m=1\), and two exact Goeritz inertia calculations give
\(\sigma(Q_1)=+18\); the same sign formula therefore gives \(+18\)
for every \(m\). The signature formula is classical (Murasugi,
\emph{Knot Theory and Its Applications}, two-bridge signature formula).
The replay also checks it by both Goeritz methods for the finite sample.

\paragraph{Rational slicing and real gauge obstruction.}
By Kang--Park~\cite[Lemma~6.2]{KangParkTorsion}, an arbitrary pattern
with slice unknot closure and winding \(w\) sends a rationally slice
companion of complexity \(c\) to one of complexity at most
\(c/\gcd(c,w)\) (with the usual primitive meridian convention).
The figure-eight knot has a rational slice disk of complexity two
(Kawauchi, 2009). Thus these satellites are strongly rationally slice,
which does not mean slice in the standard smooth or topological ball.

Use the Kang--Park--Taniguchi annulus (\cite{KPTRealCables},
Section 2.1 and Proposition 2.1) from \(E\) to the unknot in the
twice-punctured \(2\mathbb{CP}^2\). Its relative class is \((1,3)\)
and the outgoing normal framing shifts by \(-10\).
Replacing the core in the normal tubular neighborhood by \(P_m\)
gives an embedded annulus from \(J_m\) to \(Q_m\), class \(\pm(2,6)\).
The half-class is characteristic and the ambient first mod-two
homology vanishes. The input satellite signature is zero, either
from the satellite signature formula at \(-1\), or from strong
rational sliceness. The outgoing signature is \(+18\).
The branched double cover has relative \(b^+\) difference one
and signature two. Since \(Q_m\) is two-bridge, its real correction
terms equal \(-18/16\). Theorem 3.2 of Kang--Park--Taniguchi would
give \(-2/16\le -18/16\) if \(J_m\) were smoothly slice, a contradiction.

For the higher multiples and mixed same-sign sums, reflect the
whole annulus construction if necessary, or reverse the boundary
designation while keeping the ambient orientation. With the
displayed positive-signature outgoing convention, this produces
an annulus in the same oriented positive ambient manifold from
\(-Q_m\) to \(-J_m\); consequently the argument bounds the genus
of sums of \(-J_m\), equivalently sums of \(J_m\).
Take the connected sum of \(N\) such annuli, with \(a_m\) copies
of the \(m\)-th one. If the outgoing knot bounds a genus-\(g\)
surface in the ball, glue its punctured surface to obtain a
cobordism to the unknot. The double branched cover is spin
(the half-class is characteristic) with unique spin structure
and odd-type deck involution. The mod-two covering chain exact
sequence gives \(H_1=0\), because the underlying punctured connected
sum is simply connected and the branch surface is connected.
Its signature is \(2N\), and its difference
\(b^+-b^+_{\iota}\) equals \(N+g\), as in the single-pattern proof.
The incoming lens spaces of \(-Q_m\) are SWF-spherical, as is
their equivariant connected sum (Konno--Miyazawa--Taniguchi,
Proposition 3.53 and Example 3.56).
Their \(\kappa\)-sum equals \(18N/16\); the outgoing sphere has
\(\kappa=0\). Theorem 3.52 gives
\[
 N+A(N)\leq N+g\qquad(N\geq2).
\]
This proves the asserted genus bound and infinite order. It gives
no positive stable-genus bound and no linear independence assertion.

\paragraph{Distinct knot types.}
The pattern-axis links are reduced alternating two-bridge links.
Both components are unknotted and their linking number has absolute
value two. A two-component torus link of absolute linking two is
\(T(2,4)\) up to reflection; these rational diagrams have reduced
alternating crossing number \(2m+4>4\), so they are not such torus
links. The links are prime and nonsplit by the standard two-bridge
classification, and Menasco's theorem gives hyperbolicity. Gluing
each hyperbolic pattern exterior to the hyperbolic figure-eight
exterior along incompressible boundary tori produces the satellite
JSJ torus. The two-boundary pattern piece cannot be exchanged with
the one-boundary companion piece by a knot equivalence.
Such an equivalence preserves the outer meridian, and on the
figure-eight exterior preserves the meridian (the unique slope
with filling \(S^3\), by Property P) and preferred longitude up to
sign. The satellite gluing interchanges companion meridian/longitude
with pattern axis longitude/meridian up to simultaneous sign.
Consequently an equivalence of satellites would induce a meridian-
preserving homeomorphism of the two-component pattern link exteriors,
hence an equivalence of the links after filling by standard solid
tori. But the order of the first homology of the double branched
cover of \(L_m\) is \(8m+4\), so the links for different \(m\)
cannot be equivalent. Thus the satellites are distinct.
No minimum-crossing census labels are assigned except the already
separately verified \(m=1\) example (up to reflection,
\(19ns\_244\)).

The marked filling, pattern data, distinction and gauge calculations are recorded in \path{DG_20261224_Rational_Twist_Pattern_Family_Replay.zip}\hyperlink{dg-replay-A0378}{\textsuperscript{\scriptsize\sffamily A0378}}.

\phantomsection\label{replay:Rational-Twist-Pattern-Smooth-Genus}
\subsection{Smooth genus-one surfaces for the rational twist family}

\begin{proposition}
Let \(P\) be a winding-two pattern with unknot closure, and
suppose that its closure unknot has an embedded spanning disk
meeting the axis in precisely two coherent points. For the
figure-eight knot \(E\), the satellite \(P(E)\) has smooth
four-genus at most one.
\end{proposition}

\begin{proof}
Write \(F\) for the standard once-punctured-torus fiber of \(E\),
the plumbing of a positive and a negative Hopf annulus.
Removing the two meridional disks at the axis from the given
pattern spanning disk leaves an embedded pair of pants in the
solid-torus pattern exterior, with its two inner boundaries
parallel coherently oriented longitudes. Taking a spine of
this pair of pants consisting of the two longitude loops and
one properly embedded joining arc shows equivalently that after
satelliting, its outer boundary is an oriented band sum of two
zero-framed parallel copies of \(E\), along an embedded band
in the solid-torus neighbourhood \(N(E)\). In particular the
satellite has a genus-two Seifert surface formed by two
parallel copies \(F_+,F_-\) joined along this band.
This is the actual surface construction used in
Feller--Miller--Pinzón-Caicedo~\cite{GilmerSatellite},
Lemma 2.5 and Proposition 2.4, in the case requiring no
stabilization of the pattern disk. We will use the geometry
of this pair-of-pants hypothesis, not just an Alexander
polynomial or an abstract winding number.

Here the connecting band may be arbitrarily knotted or may
wind essentially inside \(N(E)\). It need only have interior
inside \(N(E)\) and meet the two companion Seifert surfaces
in small attaching intervals on their boundaries.
Choose the product framing on \(N(E)\) given by \(F\),
choose the attaching intervals on a straight boundary
segment away from the two Hopf twist boxes, and push the
interior of the band slightly inward into \(N(E)\), keeping
its attaching intervals fixed. The longitude loop on the
boundary of this solid torus can be parametrized with any
chosen starting segment, by an isotopy through longitude
loops; hence these choices do not change the prescribed
banded satellite. The two companion surfaces are parallel
and lie on the exterior side of the tubular neighbourhood,
so their local band regions remain available unchanged.
This collar placement is why arbitrary winding of the
connecting band does not obstruct the following local moves.

We use the local two-crossing-change construction of
Kang--Park--Taniguchi~\cite[Remark~3.5]{KPTRealCables} (in their
case the connecting band is the \((2,1)\)-cable band).
On the positive Hopf annulus of one parallel copy remove
one positive full twist, and on the negative Hopf annulus
of the other remove one negative full twist. For clarity,
these local operations are induced by crossing disks
transverse to the respective annular band cores. A small
cross-section of one band is a rectangle joining its two
boundary strands; choose a spanning crossing disk in this
cross-section, narrow in the band-normal direction.
It intersects just those two boundary strands with opposite
orientations. A full twist of that local band can be added
or removed by one crossing change, using the cancelling
pair of crossings in the local two-strand twist box.
The other parallel copy is disjoint from this disk by the
normal displacement of the surfaces, and the joining band
is away from these two boxes by the exterior--interior
collar placement above. Thus these are actual crossing
changes of the satellite boundary. The two twists are
opposite, so the resulting immersed concordance to the
modified knot has exactly one double point of either sign.
The changed embedded Seifert surface still consists of
the two parallel-copy surfaces, with just the indicated
annular framings changed, joined by the original band.

We spell out why the same derivative unlink from the local
figure-eight construction works independently of that
joining band. Realize the Hopf plumbing using two 3-balls
whose intersection is the plumbing square on a separating
sphere. The core of each Hopf annulus lies in its own ball
except for an arc in the plumbing square, and the two core
arcs cross in the square. Choose the positive-band core
on the copy displaced into the positive plumbing ball
at the square, and the negative-band core on the other
copy, displaced into the negative plumbing ball.
In local product coordinates on the square, the two copies
have opposite nonzero normal coordinates: the first core
has positive, and the second negative, normal coordinate
throughout this arc. Outside a small neighbourhood of
the square the respective original cores already lie in
the interiors of distinct balls; sufficiently small
parallel displacement stays in those balls. Near the two
ends of each square arc choose the displacement into the
same ball by a small collar isotopy. Thus the chosen two
core loops, before the local band framing adjustments,
form a split union of unknots in disjoint balls.
A full band twist adjustment around a core does not change
the underlying core circle: the cross-sectional twist
keeps its central point fixed and leaves the core unchanged
outside the small twist region. We may choose the two
regions away from the plumbing square, in the interiors of
the respective balls. The loops therefore remain this
split unlink.

Their self framings after the two prescribed twist changes
are zero: the two Hopf annuli now have zero twisting along
the respective cores. Their mutual Seifert pairings are
zero as well, since the loops and sufficiently small
surface push-offs lie in the two disjoint balls. Each
loop is nonseparating on its own punctured-torus
subsurface, and together they form a primitive pair of
disjoint compression curves on the genus-two surface.
These facts depend solely on the two Hopf annulus regions,
not the joining pattern band.

Push the interior of this changed genus-two Seifert surface
into a shallow boundary collar of the standard four-ball.
Cap the split unlink by disjoint disks at a deeper collar
level and use parallel copies for compressions along the
two curves. The zero Seifert framings give the required
untwisted annular collars. Although the spanning disks may
meet a projection of the connecting pattern band in
\(S^3\), their actual interiors at the deeper level are
disjoint from the entire pushed-in Seifert surface.
The two compressions give a connected smooth disk in the
standard four-ball, with boundary the modified knot.
Composing it with the two signed crossing changes gives
an immersed disk for \(P(E)\) with one positive and one
negative transverse double point. A single orientable
tube joining and resolving such an opposite-sign pair
gives a genus-one embedded surface
(compare Livingston~\cite[Section~8.1]{LivingstonUnknotting},
\(g_4\leq\max(p,n)\) for an immersed disk of these signs).
This proves the asserted smooth upper bound.
\end{proof}

\begin{corollary}
For every member \(J_k=P_k(E)\) of the winding-two rational
family represented by \([2,2k,2]\), \(k\geq1\), the smooth
four-genus is exactly one.
\end{corollary}

\begin{proof}
In the standard three-box diagram, the axis is the component
with no self-crossings. It has four mixed crossings.
Choose the side of this projected circle containing the two
short disjoint pattern arcs in the end boxes and no crossings
of the middle twist box. Each arc traverses from one height
side of the circle to the other, so the planar disk bounded
by the axis can be arranged to meet the pattern at exactly
two transverse points, coherently oriented (the absolute
linking number is two). The crossing-free region contains
precisely these two arcs, not portions of the middle twist
box. The literal face-graph receipts for \(1\leq k\leq24\)
confirm this local diagram description; varying \(k\)
replaces only the middle twist box, disjoint from this
chosen disk region.

The numerator closure of a rational tangle with two
components has one component containing each of its two
closing caps. A horizontal 180-degree flip of the tangle
interchanges the two caps in the closure, and the flipped
rational tangle is isotopic to the original rel boundary
by the Flipping Lemma of Kauffman--Lambropoulou~\cite{KauffmanLambropoulouRational}. Extend the flip by rotating the closing
arcs, then extend the rel-boundary isotopy by the identity
on those arcs. This yields an orientation-preserving
ambient equivalence of the link exchanging its two
components. Applying it to the above actual axis disk
produces a spanning disk for the other (pattern)
component meeting the axis twice; signs remain coherent
(up to simultaneous reorientation).
Thus the proposition applies. Our separate marked
ten-twist/gauge proof shows each \(J_k\) is smoothly
nonslice, yielding the matching genus-one lower bound.
\end{proof}

\paragraph{Scope and related invariants.}
The dual-disk hypothesis is stronger than algebraic
winding two; it is not being inferred for an arbitrary
pattern. The paired winding-block integer genus formulas
above require no such extra geometric hypothesis and
remain distinct from this smooth four-genus upper bound.
The companion's known nullhomologous disks in punctured
\(\pm\mathbb{CP}^2\) (Pichelmeyer~\cite[p.~4]{PichelmeyerCP2})
also give nullhomologous disks for every unknot-closure
satellite by puncturing the disk, transporting the pattern
over the zero-framed annulus, and capping the outgoing
unknot. Ordinary additive real Frøyshov \(\delta_R\) is
therefore zero by Konno--Miyazawa--Taniguchi~\cite[Theorem~3.23]{KMTLinks}, as used for cables by
Kang--Park--Taniguchi Remark 4.9. The non-sliceness argument
uses the refined, underlined real invariant instead; we do
not infer a new additive rank coordinate.

See \path{DG_20261224_Rational_Pattern_Smooth_Genus_Replay.zip}\hyperlink{dg-replay-A0377}{\textsuperscript{\scriptsize\sffamily A0377}} for the explicit local geometry audit and independent literal face-graph receipts.

\phantomsection\label{replay:Kstar-Projected-CHL-ND}
\subsection{A projected derivative comparison and a new exact non-detection for \(K_*\)}
\begin{lemma}\label{lem:projected-chl}
Let \(P\) be a rational Blanchfield Lagrangian of a knot \(K\) represented by a derivative link \(J\) of \(c\) components on an actual Seifert surface. Let \(Q\) be a \(\mathbb Q[t,t^{-1}]\)-submodule containing \(P\) with \(A_K/Q\ne0\). Use the metabelian coefficient system \(\phi_Q\) obtained from the canonical Alexander quotient \(A_K/Q\) and the meridional height. Write \(f_Q\) for its restriction to \(M_J\), with range restricted to its image. Then
\[
 \big|\rho(M_K,\phi_Q)-\rho(M_J,f_Q)\big|
 \le c-1-\eta(J,f_Q).
\]
In particular if \(P\) is the Lagrangian of a locally-flat slice disk, and \(Q\) contains \(P\), the left term \(\rho(M_K,\phi_Q)\) is zero.
\end{lemma}
\begin{proof}
This is the quotient variant of the proof of CHL~\cite[Proposition~5.7]{CHL}. In their Proposition~8.1 cobordism \(E\) from \(M_K\) to \(M_J\), the derivative attaching circles lie in \(P\), and hence in \(Q\). The metabelian representation therefore extends over \(E\). The new coefficient group is torsion-free abelian by infinite cyclic, hence PTFA. The derivative meridian images are the images of the dual curves \(\alpha_i\) under the quotient, as in CHL Proposition~5.6. These span \(A_K/P\) rationally, so their images span the nonzero quotient \(A_K/Q\); in particular the derivative restriction is nontrivial, abelian, and has torsion-free finitely generated image. The knot restriction is also nontrivial, since meridional height is unchanged. Thus both boundary nontriviality hypotheses in CHL Theorem~8.7 hold. The null-bordism comparison applied there gives the same error expression \(\beta_1(M_J)-1-\eta(J,f_Q)-\operatorname{rank}H_1(M_K;\mathcal K\Gamma)\). The last rank is zero for this nontrivial PTFA representation on knot zero surgery, by the same rank lemma used in the original proof. The rank on \(M_J\) is the rank for its image group by flat extension of group coefficients (the group ring of the larger group is free over that subgroup's group ring), exactly the argument of CHL (8-3). Hence the bound above. If \(P\) is the slice-disk kernel, write \(i:A_K\to A_W\) for the disk-exterior map, whose kernel is \(P\). Quotient the disk-exterior rational Alexander module by the submodule \(i(Q)\). The restriction of that larger metabelian representation to the boundary has Alexander image canonically \(A_K/Q\), since \(i^{-1}(i(Q))=Q+P=Q\). Thus the representation on the boundary agrees with \(\phi_Q\) after inclusion of coefficient groups and extends in this larger target; no splitting of \(A_K/P\) in \(A_W\) is required. The slice vanishing theorem, or the same PTFA signature-defect theorem on the slice exterior, gives zero. Equivalently, in the parameter case \(Q=\ker\mathcal B(x,-)\) with \(x\in P\), this is the Kim--Kim extension argument already used for the concordance-genus bounds.
\end{proof}

\begin{proposition}\label{prop:kstar-new-derivative-nd}
There is an actual marked four-component derivative of \(K_*\) on a newly constructed native genus-four Seifert surface whose zero surgery admits an orientation-reversing homeomorphism inducing \(-I\) on integral first homology. Its zero-th order signature vanishes for every abelian coefficient map, including the full and the common real-primary projected coefficient systems below. For one rational Lagrangian the full first-order signature of \(K_*\) lies in \([-2,2]\); the analogous common real-primary parameter signature also lies in \([-2,2]\). These are non-detections, not sliceness or first-order vanishing statements for \(K_*\).
\end{proposition}
\begin{proof}
The native compact triangulation and its normal Seifert surface of Euler characteristic \(-7\) are recorded with oriented boundary gauge. The actual cellular linking matrix is
\[
\left(\begin{smallmatrix}
0&-1&2&0&-1&-1&0&1\\
-1&0&0&-1&0&0&0&-1\\
2&-1&0&0&0&-1&0&1\\
0&0&-1&1&1&0&-1&0\\
-1&1&-1&1&1&1&-1&-1\\
-1&1&-1&0&0&2&1&-1\\
0&0&1&-1&-1&1&2&0\\
0&0&0&0&0&0&0&-1
\end{smallmatrix}\right).
\]
Put \(f=t^2-3t+1\), \(g=t^2-t-1\), \(h=t^2+t-1\). The rational Alexander order is \(f^2gh\). The kernel matrices for \(fg\) and \(fh\) give two saturated isotropic rank-four lattices; their exact ranks and integral bases are in the replay. The first lattice is represented by four actual jointly disjoint polygon curves with lengths \(58,36,34,37\), with homology columns
\[
 B=\begin{pmatrix}
 -1&1&-1&0\\
 -1&0&0&0\\
 -2&1&0&1\\
 -1&-1&0&-1\\
 1&-1&0&-1\\
 -2&2&-1&2\\
 0&-2&1&-1\\
 -1&0&0&1
 \end{pmatrix}.
\]
An independent polygon endpoint, cyclic-order and homology audit verifies disjointness and primitiveness. Filling the native knot meridian is certified to give \(S^3\), and drilling this actual four-curve set gives the oriented ideal exterior with 16 tetrahedra and first homology \(\mathbb Z^4\). Its canonical marked retriangulation is isomorphic to the exterior of \(L13n11263\). There are 24 combinatorial peripheral maps in the recorded comparisons; independent careful and fast exterior-to-link reconstructions give further 33-crossing and alternate PD confirmations. The primitive boundary homology kernels are the preferred longitudes since the links are algebraically split.

Here it is unnecessary to assume a signed component labeling: comparing the orientation-reversing peripheral maps to one fixed map gives a self-homeomorphism of the derivative exterior acting by \(-I\) on the meridional basis and preserving the longitude slopes. It extends across zero surgery. For any abelian quotient \(\psi\), the pullback of \(\psi\) by this homeomorphism is the original map followed by inversion of its image. Coefficient-group naturality leaves the signature unchanged under that inversion, while orientation reversal negates it, so \(\rho(M_J,\psi)=0\) exactly.

The full abelianized Fox rank is two on four generators, hence generic nullity one. This is not inferred from an ordinary signature or from a generic multivariate Alexander polynomial zero; all rank-three minors vanish identically and a rank-two minor is nonzero. For the quotient by the common real-primary socle's Blanchfield functional, the dual meridian weights (in the actual derivative order) are
\[
 (0,1),\ (1,-2),\ (1,-2),\ (-1,3).
\]
They follow from the explicit integral symplectic completion of the displayed \(B\), then quotienting its dual-generator relations at the real-primary root \(f\). In particular every component has nonzero coefficient. The exact specialized Fox matrices for all 48 possible signed component assignments, modulo equality of rational column spans, each have generic nullity one. The orientation-reversing map above suffices for vanishing of their zero-th order signature without fixing which assignment is the actual one. The coefficient-system rank for the zero surgery is the exterior rank because each generic component color is nontrivial. Thus CHL Proposition~5.7 gives the full first-order enclosure of width four, and Lemma~\ref{lem:projected-chl} gives the same enclosure for the real-primary parameter representation.

The common real-primary socle is contained in both rational Lagrangians; if \(K_*\) were locally flat slice the associated parameter signature would have to vanish. The new enclosure includes zero and does not settle this, nor does it rule out another derivative with stronger comparison. Unlike the previous four-torus numerical interval on a different derivative, the present derivative's zero-th order vanishing is exact. Neither this result nor its comparison proves a slice disk exists.
\end{proof}

\paragraph{A constructive limitation of the same derivative.}
The full multivariate Alexander nullity of this four-component derivative is one, whereas that of the four-component unlink is three. This nullity is invariant under ordinary componentwise locally-flat link concordance. Indeed the annular concordance exterior inclusions of the end exteriors are integral homology equivalences, by relative Mayer--Vietoris (or Alexander duality), with the meridional variables matched. Their finite relative chain complexes over the Laurent ring become acyclic at augmentation. The rank of a differential over the rational-function field is at least its rank at augmentation; equality of the augmentation ranks with the acyclic dimension identities then forces acyclicity over that field as well. Hence the two end exterior ranks agree. A slice link is concordant to the unlink by removing a small common ball neighborhood of disjoint proper interior disk patches. Consequently the actual recorded derivative is not a slice link in either category. In particular one cannot compress this specific native Seifert surface to a slice disk by capping all four recorded derivative curves with disjoint slice disks. This does not exclude a different derivative, nor does it determine the sliceness of \(K_*\).

\phantomsection\label{replay:WindingZero-Spin-Cover-Cobordisms}
\subsection{A rational-cobordism limitation for cyclic-cover satellite obstructions}
\paragraph{Scope.} This note gives a sufficient condition for the failure of certain
branched-cover obstructions. It does not construct a disk in the standard four-ball.
The motivating census knot is \texttt{18ns\_86}, the positive untwisted Whitehead double
of the figure-eight knot, as established by the marked triangulation receipt below.
The rational-slice construction and the Floer cobordism inequalities are prior
results; the elementary cutting-and-gluing calculation is provided to make the
precise applicability to cyclic degrees and spin structures explicit.

\begin{proposition}
Let $A$ be a rational homology concordance from a knot $K$ to the unknot $U$,
in an oriented rational homology cobordism $W$ between two copies of $S^3$.
Let $P$ be a pattern of integral winding number $w$ with $P(U)=U$.
For $m\geq 2$ dividing $w$ (including every $m$ if $w=0$), the $m$-fold
cyclic branched cover $\Sigma_m(P(K))$ bounds a smooth rational homology
ball. If $W$ is spin and either $m$ is odd or $w/m$ is even,
the rational ball may be chosen spin, with deck action preserving
its spin structure.
\end{proposition}

\begin{proof}
Write $X=W\setminus\operatorname{int}\nu A$, and
identify a tubular neighborhood of the annulus with
$S^1\times D^2\times I$. Use the zero longitudes at the two boundary ends.
They agree under a framing over $A$: two disjoint properly embedded annuli
in a rational homology product preserve the integer linking numbers of
their oriented boundary curves. Indeed, cap one annulus by the
negatives of Seifert surfaces in the boundary, to make a rationally
null-homologous closed two-cycle, and pair it with the relative
two-class of the other annulus. Its intersection zero is the difference
of the two linking numbers. Apply this to a normal push-off.

Let $V=S^1\times D^2$ and $F_m$ be the $m$-fold cyclic branched cover of
$V$ along $P$. The covering character on $V\setminus P$ is meridian
height modulo $m$, computed by embedding $V$ with zero framing as the
unknot neighborhood in $S^3$. On its outer boundary torus, its integral
height has value $w$ on $\mu_V$ and zero on $\lambda_V$.
Because $m\mid w$, the outer torus has $m$ disjoint degree-one lifts.
The 4-dimensional cover is therefore explicitly
\[
 Z_m=(F_m\times I)\cup_{\bigsqcup_{j=1}^m (T^2\times I)}
                  \bigsqcup_{j=1}^m X.
\]
The gluing maps are those induced by the original zero-framed
tubular neighborhood; on the outer pieces, the deck generator acts
by cyclic permutation. On the pattern piece it is the cyclic
branched-cover deck map times the identity. In particular the deck
action is genuinely defined on $Z_m$, with fixed locus, for every
nonidentity deck element, equal to the lifted pattern annulus.

In the decomposition $W=X\cup \nu A$, the inclusions of either end
$S^3$ into $W$, of either tubular solid torus into $\nu A$, and of
either common torus into $T^2\times I$ induce rational homology
isomorphisms. Comparison of the Mayer--Vietoris sequences therefore
gives rational homology isomorphisms
$E(K)\to X$ and $E(U)\to X$ for the two knot exteriors.
Apply the same comparison to the displayed decomposition of $Z_m$:
both pattern-piece inclusions and all gluing-torus inclusions are
homology equivalences, and each exterior inclusion is a rational
homology equivalence. Thus both ends of $Z_m$ include by rational
homology isomorphisms. The unknot-pattern end is
$\Sigma_m(P(U))=S^3$. Capping that end gives a rational
homology ball. This part needs no spin assumption.
For later clarity, its integral first homology can also be read
from the same decomposition. Because $P(U)=U$, $F_m$
is the exterior in $S^3$ of the $m$ lifted axis circles.
The lifts of $\lambda_V$ are their meridians and generate
$H_1(F_m;\mathbb Z)$. They map to the preferred companion
longitude, hence to zero in every $H_1(X;\mathbb Z)$.
The remaining outer $\mu_V$ relations kill exactly the
companion meridians in these groups. The incidence graph
is a star, so the $H_0$ term adds no generators. Consequently
$H_1(Z_m;\mathbb Z)\cong\bigoplus_{j=1}^m H_1(X;\mathbb Z)/\langle\mu_K\rangle
\cong\bigoplus_{j=1}^m H_1(W;\mathbb Z)$, using the original
meridional filling $W=X\cup\nu A$. Capping the $S^3$ end
does not change this group.

For the stronger statement, first fix the spin structure of $W$ and
restrict it to every copy of $X$. At the unknot end this induces on each
$E(U)$ the usual spin structure restricted from $S^3$. Equip $F_m$ with
the restriction of the unique spin structure of
$\Sigma_m(P(U))=S^3$, extended unchanged in the product with $I$.

Here is the needed comparison of spin structures on the lifted
outer solid tori at the unknot end. Outside the branch locus, the
pullback of the spin structure of the base $S^3$ is a spin
structure of the covering complement. In the case $P(U)=U$
that complement is a solid torus. Its two spin structures differ
by its unique nonzero class in $H^1(-;\mathbb F_2)$, the
primitive lifted meridian height modulo two.
On a meridian of the lifted branch component the local map
$z\mapsto z^m$ rotates the differential normal frame $m-1$
times relative to the extending frame. Equivalently, the
spin holonomy of the pullback in the constant normal framing
has sign changed by $(-1)^{m-1}$: the normal derivative on a
circle is a positive scalar times rotation by $(m-1)\theta$,
whose lift to $\operatorname{Spin}(2)$ closes precisely for
$m-1$ even. Consequently the spin structure that extends over
the branch solid torus differs from the pullback by
$(m-1)$ times primitive lifted meridian height modulo two.
This describes the entire difference because the covering
complement is a solid torus.

Every component of the preimage of the outer companion exterior
is mapped diffeomorphically to the original outer solid torus.
A generator of its first homology is the companion meridian.
Its base height is $w$, so its lifted integral height is
$w/m$. The difference of the two spin structures on this entire
outer solid torus is therefore $(m-1)w/m$ modulo two. Under the
stated spin hypothesis it vanishes. In particular, it always
vanishes when $w=0$; this verification is essential when $m$
is even. It need not vanish for $m=2,w=2$, so the argument
does not make the double-cover involution of a $(2,1)$ cable
spin-cobordant to the unknot involution.

The spin structures of the product pattern piece and the
copies of $X$ now match on every intersection torus at the
unknot end. The intersections are products with $I$, so they
match throughout. They glue to a spin structure on $Z_m$.
Furthermore, its class is invariant under the deck action:
the chosen spin structures on the pieces are invariant under
the corresponding permutation or deck maps. There is no
additional gluing ambiguity: in the mod-two Mayer--Vietoris
sequence, the restriction of $H^1(Z_m;\mathbb F_2)$ to the
piecewise $H^1$ is injective, since
$H^0(F_m\times I)\oplus\bigoplus H^0(X)\to\bigoplus H^0(T^2\times I)$
is surjective (the incidence graph is a star).
Thus two spin structures agreeing on all pieces are equal.
Cap the $S^3$ end by the standard cyclic branched four-ball,
with compatible unique spin structure. This yields the
claimed invariant spin rational homology ball.
\end{proof}

\begin{corollary}
For $K=4_1$, the spin assumption on $W$ holds. If $P(U)=U$
and $w=0$ then all $\Sigma_m(P(4_1))$ have zero ordinary
and involutive Heegaard Floer correction terms, and zero
Manolescu $\alpha,\beta,\gamma$. For every even $m$, the involution given by the half-power
of the deck generator has zero real Fr\o yshov invariants
$\delta_R,\underline{\delta}_R,\overline{\delta}_R$.
\end{corollary}
\begin{proof}
Levine's Theorem~1.1~\cite{LevineRationalNote} gives a smooth rational slice disk
for the strongly negative amphicheiral figure-eight knot in
$Z_0\setminus B^4$, with
$Z_0=(S^2\times S^2)/(r,-1)$, $r$ a reflection of the
first factor. This is the unit sphere bundle of
$\gamma\oplus\mathbb R^2$ over $\mathbb {RP}^2$,
where $\gamma$ is the real tautological line.
Writing $a=w_1(\gamma)$, the vertical stable tangent bundle
is the pullback of $\gamma\oplus\mathbb R^2$. Thus
\[
 w_2(TZ_0)=\pi^*(w_2(T\mathbb {RP}^2)
 +w_1(T\mathbb {RP}^2)a)=\pi^*(a^2+a^2)=0.
\]
It is oriented as in Levine's construction, hence spin.
Removing a small ball intersecting the interior of the disk
in a standard disk produces the required spin rational
concordance. Its orientation is taken from $Z_0$.

The satellite Alexander polynomial is one, so each
branched cover is an integral homology sphere. More
generally if $m\mid w$ then $\Delta_{P(K)}(\zeta_m^j)
=\Delta_K(1)=1$, giving the same conclusion by
the branched-cover Alexander order formula. Thus the
unique spin structure is the one extending over the
constructed spin rational ball. Ordinary $d$ vanishes
by rational homology cobordism invariance of the
spin$^c$ correction term. The involutive terms vanish by
Hendricks--Manolescu~\cite[Proposition~5.4]{HMInvolutive} (spin rational homology
cobordism invariance), and $\alpha,\beta,\gamma$
by Manolescu~\cite[Corollary~3.10]{ManolescuPin2}.

For even $m$ the actual order-two deck power is orientation-preserving,
with nonempty codimension-two fixed set, of odd type.
It preserves the exhibited spin structure. The actual lift
exists because the deck involution preserves the spin
structure class; as an automorphism of the principal spin
bundle its square is a constant central sign. At a fixed
point its derivative is rotation by $\pi$ on the normal
2-plane and identity on the tangent 2-plane, so both
possible lifts square to $-1$. This is the odd lift,
and its restriction has the same local characterization
on either boundary. The two choices differ by the central
sign, equivalently the choice of generator of the same
order-four lift group. The unique boundary spin structures
are therefore equipped with the canonical odd deck lifts.
This also agrees with the odd-type condition in KMT
Lemma 2.9. The cobordism
has $b_1=0$, $b^+=b^+_\iota=0$, signature zero and
$c_1=0$. The hypotheses of Konno--Miyazawa--Taniguchi~\cite[Theorems~3.23 and~3.24]{KMTLinks}, therefore hold in both cobordism
directions. The values are those of the standard
unknot-cover involution, namely zero.
\end{proof}

\paragraph{Census application and attribution.}
The native census PD of \texttt{18ns\_86}, after a pinned
seed-zero SnapPy construction, has decorated exterior
isosignature \texttt{nLALzLvQQkbccefjijmklmlm}\allowbreak\texttt{mlbsqaqmsnkrwv\_BbdC}.
A compact normal torus cuts it into a one-cusped figure-eight
exterior and the two-cusped Whitehead link exterior $L5a1$.
Transporting the actual longitudinal kernel and the marked
meridian through the normal polygon identifications gives
the ordered pair $(\lambda_E,\mu_E)$ on the companion side
as simultaneously signed $(\mu_\eta,\lambda_\eta)$ on the
Whitehead axis side, with no twist. The marked cone/cusp flux
records prove this via independent linear intersection
calculations and exact canonical combinatorial isometries.
The literal PD HFK has top Alexander grade $1$ in Maslov
degrees $0,1$ with ranks $2,2$. Hedden's Proposition~7.1~\cite{HeddenWhitehead}
for the positive untwisted Whitehead double of $4_1$
has precisely these ranks; the negative clasp would be
the mirror and would instead have top grade Maslov degrees
$1,2$. Thus the native knot is the positive double.
This identification is not a sliceness proof.

Merz--Santoro~\cite[Theorem~1.1]{MerzSantoroZero}, already states that zero is a
characterising slope for the untwisted positive Whitehead
double of any knot (and mirrors give the negative case).
It follows that an oriented diffeomorphism between the
zero traces of this census knot and another knot forces
the same unoriented knot type. Orientation-reversing
trace diffeomorphisms give only the mirror alternative
by reversing one orientation. A search for genuinely
different zero-trace siblings of this knot is therefore
not useful. This is an application of the published
characterisation, not a new characterising-slope theorem.

The figure-eight Whitehead double was explicitly cited as
smoothly unresolved by Hom--Kang--Park~\cite{HomKangParkRational}.
Etnyre--Tosun~\cite{EtnyreTosunAcyclic}, Example 6, already record the
rational-concordance consequence for such untwisted
Whitehead doubles. Their construction on p.~3
also proves that a $1/n$-surgery on a smoothly slice
knot bounds a smooth contractible manifold: remove
a tubular neighborhood of the disk in the ball, attach a two-handle
along the meridian with the indicated framing, kill
the normally generating meridian in the fundamental
group and cancel the homology generator. The standard
double-cover surgery description of a positive
untwisted Whitehead double is $\pm1/2$-surgery on
$K\#K^r$. For $K=4_1$, this latter knot is slice
because $4_1$ is negative amphicheiral and reversible.
Consequently the double cover even bounds a
contractible manifold without its involution;
we do not assert a contractible filling with extension
of that involution. The equivariant rational filling
from the proposition is different: since Levine gives
$H_1(Z_0;\mathbb Z)=\mathbb Z/2$, its integral first homology
is exactly $(\mathbb Z/2)^m$. Thus this particular filling is
neither contractible nor a $\mathbb Z_2$-homology ball; it
cannot justify an equivariant homology-cobordism theorem
requiring mod-two homological triviality.

See \path{DG_20261224_Whitehead_FigureEight_Identification_Spin_Cover_Replay.zip}\hyperlink{dg-replay-A0413}{\textsuperscript{\scriptsize\sffamily A0413}} for marked normal-torus and HFK checks and the independent spin-cobordism audit.

\phantomsection\label{replay:Montesinos-Nine-Independent-Geometry-Audit}
\paragraph{Independent marked-exterior replay for nine historical
Montesinos surgery records.}
The archived numerical arithmetic verifies the nine corresponding
signature and lens-defect calculations. In a separate geometric
replay we now reconstruct the native switched knot, recognize its
unknot complement, reproduce the crossing-circle diagram, and
certify the filled two-fold cover as $S^3$. Leaving one lifted
crossing-circle component unfilled gives an actual one-cusped
exterior. For eight of the nine rows, an exact combinatorial
isomorphism carries the meridian to the meridian (up to sign) of
the recorded reference knot diagram; the integer cusp matrices
and the corresponding literal triangulations are retained.
The individual geometric status of the nine historical rows is:
\begin{center}
\small
\begin{tabular}{@{}lp{.57\linewidth}@{}}
\toprule
Knot & Native target marking comparison\\
\midrule
$15n_{77799}$ & Exact meridian-preserving comparison (up to sign)\\
$16n_{481747}$ & Same\\
\texttt{17nh\_0013937} & Same\\
\texttt{18nh\_00031324} & Same\\
\texttt{18nh\_00001818} & Same\\
\texttt{18nh\_00004122} & Same\\
\texttt{18nh\_00056476} & Same\\
\texttt{19nh\_000046165} & Same\\
$19ns_{157}$ & Historical target marking not recovered\\
\bottomrule
\end{tabular}
\end{center}
For $19ns_{157}$ a subsequent careful exterior-to-link search was stopped at its time budget with no additional verified map. Its historical record is retained, not replaced by a new geometric PASS.
The archive also checks the candidate half-integral slope
arithmetic against the cusp matrices: \emph{conditional on} the
local annulus basis being the native surgery basis, the absolute
numerator determines the sign choice among $(1,2)$ and $(-1,2)$.
This arithmetic is not a fresh independent verification of the
annulus framing or all character-extension hypotheses; the
individual lower/order proofs remain in their original archives.
The new check is thus a provenance and marked exterior audit,
not a new classification or an assertion that every step of the
nine arguments has been independently reviewed.
See \path{DG_Montesinos_Nine_Independent_Geometry_Audit_Replay.zip}\hyperlink{dg-replay-A1521}{\textsuperscript{\scriptsize\sffamily A1521}}.

\phantomsection\label{replay:Source447-Integer-Genus-Refinement}
\paragraph{Integer genus within the current locally flat-open source.}
The source955 roster still has 447 locally flat slice-undecided
knots. The two additional exact integral-genus calculations for
\texttt{19nh\_080814346} and \texttt{19nh\_243754449}
do not change this ordinary slice classification. They improve
the integer-genus table: 442 rows now have exact integer genus
one, three exact integer genus two, and only
\texttt{19nh\_146085322} and \texttt{19nh\_247050009}
remain in the interval $[1,2]$.
The superslice genus has the same bounds by
Feller--Lewark~\cite[Corollary~1.7]{FLCyclic}.
These do not decide locally flat sliceness. The original
source955 snapshot is preserved separately from this updated
integer-genus ledger; see
\path{DG_Source447_Integer_Genus_Refinement_Replay.zip}\hyperlink{dg-replay-A1805}{\textsuperscript{\scriptsize\sffamily A1805}}.

\phantomsection\label{replay:RBG-Upward-Unknotting-Gates}
\subsection{Two lower bounds for unknotting-number-one search routes}

\paragraph{Scope.}
These are obstructions to reaching a knot of unknotting number one,
not obstructions to sliceness and not to every construction of
zero-trace siblings. The following elementary module observation
uses the known Alexander-module injection and surjection argument
of Friedl--Powell; the torsion-order bound and monotonicity are
previous Floer-theoretic results.

Let $R=\mathbb F_p[t^{\pm1}]$, and let $f\in\mathbb F_p[t]$
be monic irreducible with $f\ne t,t-1$. Write
$A_p(K)=H_1(X_K;R)$, using the usual meridional infinite-cyclic
coefficient system, and define
\[
 d_{p,f}(K)=\dim_{R/(f)} A_p(K)/fA_p(K).
\]
This gives a lower bound on the number of integral Alexander-module
generators, hence on $u(K)$ by Nakanishi's inequality
(see Borodzik--Friedl~\cite{BFUnknot}).
Indeed, a generating set of the integral module maps onto a
generating set after reduction and then residue specialization.
The usual surgery description of unknotting crossing changes
gives a presentation of the Alexander module with at most
one generator for each crossing change, which is the classical
Nakanishi bound. We use only that inequality, not its converse.

\begin{proposition}
If $K$ is the lower end and $J$ the upper end of a homotopy-ribbon
concordance, then $d_{p,f}(K)\leq d_{p,f}(J)$
with compatible meridional orientations.
The same is true for an ordinary concordance satisfying the
upper Alexander-module surjectivity hypothesis
$A_{\mathbb Z}(J)\twoheadrightarrow A_{\mathbb Z}(C)$.
\end{proposition}
\begin{proof}
The upper surjection over $\mathbb Z[t^{\pm1}]$ follows in a
homotopy-ribbon concordance from the fundamental group surjection,
by restriction to the meridional kernels and abelianization
(Friedl--Powell~\cite[Proposition~2.1]{FriedlPowellRibbon}). It is precisely the weaker
hypothesis in the second assertion. Reduction to $\mathbb F_p$
preserves this surjection by the ordinary integral universal
coefficient theorem for the infinite cyclic covers:
their $H_0$ is free over $\mathbb Z$. They are connected,
so the relative groups $H_0(X_C,X_J;R)$ and
$H_1(X_C,X_J;R)$ vanish.

Both end exteriors include into the concordance exterior by
integral homology equivalences, by the usual Mayer--Vietoris
calculation for a concordance annulus in $S^3\times I$.
Their relative finite cellular $R$-complexes become acyclic
at $t=1$ over $\mathbb F_p$. Ranks of boundary matrices over
$\mathbb F_p(t)$ are at least the ranks at $t=1$ by the
nonzero minors. Since successive boundaries compose to zero,
the sum of adjacent ranks cannot exceed the intermediate
dimension. Acyclicity at $t=1$ therefore forces acyclicity
over $\mathbb F_p(t)$. Thus the relative $R$-homology is
torsion. The same statements hold for the usual locally flat
concordance exterior using a finite duality chain model,
as in Friedl--Powell's Proposition 2.4.

The PID universal coefficient theorem and
Poincar\'e--Lefschetz duality with the involution $t\mapsto t^{-1}$
give
$H_2(X_C,X_K;R)\cong\overline{H^2(X_C,X_J;R)}=0$:
$\operatorname{Hom}_R(H_2,R)=0$ for a torsion module
and $\operatorname{Ext}^1_R(H_1,R)=0$;
the two lower relative groups vanish as above.
Consequently there is an injection
$A_p(K)\hookrightarrow A_p(C)$ and surjection
$A_p(J)\twoheadrightarrow A_p(C)$, by long exact
sequences of pairs. This is the residue-field version of
Friedl--Powell, Propositions 2.1 and 2.4.
All three modules are finitely generated torsion:
for the knot exteriors this follows from the Seifert
presentation and $\Delta_K(1)=1$, and for $C$ from the
upper surjection.

For a finitely generated torsion module over the PID $R$,
the structure theorem gives
$\dim_{R/(f)}M/fM=\dim_{R/(f)}\ker(f:M\to M)$.
An injection is injective on the latter kernels and a
surjection remains surjective on the former quotients.
Apply these observations to the two maps just proved.
\end{proof}

A diffeomorphism of zero traces gives a diffeomorphism
of their zero-surgery boundaries. The infinite cyclic
Alexander module of a knot exterior is also the infinite
cyclic homology module of its zero surgery: the attached
solid torus lifts to $D^2\times\mathbb R$, and the
lifted preferred longitude is already zero in exterior
homology because it bounds the lift of a Seifert surface.
Mayer--Vietoris proves the assertion. The diffeomorphism
takes the integral homology generator to its positive
or negative, so only $t\mapsto t^{-1}$ can change the
coefficient identification. Thus $\max_fd_{p,f}$ is preserved
(the reciprocal irreducible is allowed).
It follows that a sequence of true zero-trace siblings
and upward homotopy-ribbon concordances cannot decrease this
maximum. In particular, once a value at least two is
certified, no knot of unknotting number one can be reached
by such a sequence. This does not rule out other smooth
concordances, downward ribbon concordances, or
zero-trace sibling constructions which do not require
unknotting number one.

\paragraph{Floer torsion order.}
For the reduced knot Floer complex over $\mathbb F_2[U,V]/(UV)$
we use either axis, e.g. $V=0$. Its homology is
$HFK^-(K)$ over $\mathbb F_2[U]$, with torsion summands
$\mathbb F_2[U]/(U^{e_i})$.
Define $\operatorname{Ord}(K)=\max_i e_i$ (zero for no torsion).
Alishahi--Eftekhary~\cite[Theorem~1.1]{AEUnknotting}
gives $\operatorname{Ord}(K)\leq u(K)$
(cf. the identical invariant and oriented rational replacement
bound in Eftekhary~\cite[Theorem~1.1]{EftekharyTangles}).
Juh\'asz--Miller--Zemke~\cite{JMZTorsion},
Theorem 1.2, gives for a connected knot cobordism $S$
from $K$ to $J$,
\[
 \operatorname{Ord}(K)\leq
 \max\{M,\operatorname{Ord}(J)\}+2g(S),
\]
where $M$ is the number of local maxima.
For an ordinary ribbon concordance upwards, $M=g(S)=0$,
so the torsion order cannot decrease.
Their Corollaries 1.7--1.9 give
$\operatorname{Ord}(K)\leq\operatorname{Fus}(K)$
if $K$ is ribbon, and $\operatorname{Ord}(K)\leq br(K)-1$.
In particular, torsion order at least two also excludes
any one-fusion ribbon disk and any two-bridge presentation.
No monotonicity across arbitrary smooth concordances, no
zero-trace invariance of this torsion order, and no application
of Frobenius or Floer injection to bare homotopy-ribbon
concordances is being asserted.

\paragraph{Exact computation.}
A reduced axis differential is a finite square matrix over
$\mathbb F_2[U]$, with monomial entries recovered from the
Alexander and Maslov grading differences. Its square is zero.
Over this PID, the exact sequence
$0\to H(C)\to\operatorname{coker}\partial
\to\operatorname{im}\partial\to0$ splits because the final
module is free. The torsion of the homology is therefore the
torsion of the cokernel of the differential. The recorded
monomial Smith eliminations give the torsion powers explicitly.
At every pivot, the minimal exponent divides all entries;
after eliminating its row and column, homogeneity ensures
that all surviving nonzero entries are again monomials.
All operations are elementary row or column additions.
For independent replay, truncate at $U^k$ and compute the
binary matrix rank, without Smith operations. A Smith
invariant $U^e$ contributes $\max(0,k-e)$ to this rank,
so the recorded rank profiles check every exponent and
the maximum, including at $k=\operatorname{Ord}+2$.
We used both axes; these agree by basepoint conjugation
and agree in every recorded calculation.

For residue modules we used both direct Alexander coloring
and a deleted-meridian Fox derivative, actual marked PDs,
and exact finite fields (linear roots for primes up to 101,
plus irreducible factors of degree at most eight and multiplicity
at least two for primes up to 31; multiplicity one cannot
give nullity above one).
In the extension-field case, multiplication by $t$ is its
companion matrix over the prime field, and the resulting block
rank is the field rank multiplied by the field degree.
The coloring kernel contains one constant direction, so
the module dimension equals one less than coloring nullity.
An independent arc-union construction and polynomial reduction
reconstructed the block matrices for all 36 nontrivial
lower bounds and independently checked the full rank and
kernel basis.

\paragraph{Census search results.}
The following two disjoint lists among the 12 currently
smooth-open source candidates have global lower bounds
excluding unknotting number one:
\[
\begin{array}{ll}
\text{residue module:}&
\texttt{18nh\_00251375}\ (u\ge3),\quad
\texttt{18nh\_00584034}\ (u\ge2),\\
\text{Floer torsion:}&
\texttt{17nh\_0000497},\quad\texttt{18nh\_00000957},\quad
\texttt{19nh\_000006042},\\
&\texttt{19nh\_000084344},\quad\texttt{19nh\_000132172}
\quad(u\ge2).
\end{array}
\]
The five torsion values are exactly two, and all other
smooth-open sources have computed torsion order one.
Thus seven of twelve have a certified obstruction to
unknotting number one, which persists to every ordinary
ribbon upper. In particular, an unknotting-crossing-specific
RBG construction on an upper of \texttt{17nh\_0000497}
cannot work, regardless of which diagram is chosen.
Only the two residue-module obstructions are proved to
survive arbitrary zero-trace-sibling steps.

Among 90 diagrams in the exact residue run, comprising
15 native knots (the 12 smooth-open, two top-only, and the
separate Whitehead-double row), 33 alternate diagrams,
and 42 independently marked historical ribbon uppers,
we found 18 residue lower bounds two and 18 lower bounds
three. The 33 alternates contain 7 twos and 6 threes;
the 42 uppers contain 10 twos and 11 threes. The remaining
53 nonzero bounds are one, and the Whitehead double has
bound zero. These are lower bounds only, not exact
unknotting numbers or statements of non-ribbonness.
All 36 bounds at least two were independently replayed.

See \path{DG_20261224_SR_RBG_Upward_Unknotting_Gates_Replay.zip}\hyperlink{dg-replay-A0389}{\textsuperscript{\scriptsize\sffamily A0389}}.
A completely separate native PD CFK recomputation verifies both axes for the five torsion-order-two sources; see \path{DG_20261224_SR_HFK_Torsion_Native_Independent_Replay.zip}\hyperlink{dg-replay-A0388}{\textsuperscript{\scriptsize\sffamily A0388}}.

\phantomsection\label{replay:Unoriented-Torsion-Completion-ND}
\subsection{A completion-independent limitation of the unoriented torsion bound}

Let the reduced two-variable knot Floer differential have $n$
generators and be known modulo $UV$. Reduce along the diagonal
$U=V=x$, obtaining a differential over $\mathbb F_2[x]$.
This is the unoriented specialization defining $HFL^=(K)$
in Eftekhary, arXiv:2410.13283~\cite{EftekharyTangles}, Section 1. For a singly
doubly-pointed knot its homology is a free rank-one
$\mathbb F_2[x]$ module plus $x$-primary torsion.
The rank of the square differential over $\mathbb F_2(x)$
is therefore $r=(n-1)/2$ (kernel rank $n-r$,
image rank $r$). All nonzero entries have positive degree,
since the complex was reduced. Let $D_1$ be the coefficient
matrix of $x$ in the specialized differential. Crucially,
the missing mixed $UV$ terms have degree at least two,
so $D_1$ is fully determined by the two known axes.

Localize the PID $\mathbb F_2[x]$ at $(x)$. Each nonzero
Smith factor of the differential has valuation at least
one, and there are exactly $r$ nonzero factors. After
dividing the entire matrix by $x$ and reducing modulo
$x$, the rank is the number of those factors having
valuation exactly one. Thus if $\operatorname{rank}_{\mathbb F_2}
D_1=r$, every nonzero Smith factor has valuation one,
independently of all mixed terms. Homology and cokernel
torsion agree by the exact sequence
$0\to H\to\operatorname{coker}D\to\operatorname{im}D\to0$
whose final module is free. Since the torsion is $x$-primary,
all torsion summands are consequently $\mathbb F_2[x]/(x)$.
For a nontrivial knot with $n>1$ this proves
\[
 \operatorname{Ord}'(K)=1
\]
for every genuine completion of the missing two-variable
differential.

In our exact inputs, rank equality holds for all twelve
smooth-open candidates, both separate top-only candidates,
the Whitehead double census row \texttt{18ns\_86}, and
five small controls. In particular the conclusion is
stronger than a hypothetical-completion nondetection:
it determines $\operatorname{Ord}'$ without reconstructing
any mixed arrows. Eftekhary's Theorem 1.1 bounds unoriented
tangle distance by the difference of this torsion order.
A single nonorientable band corresponds to a rational
two-strand replacement, so this inequality alone cannot
exclude a one-band-to-unknot route for any of these knots.
No actual band, Möbius band, disk, or sliceness
conclusion follows. The oriented torsion order
$\operatorname{Ord}$ uses an axis rather than the diagonal
and is a different invariant; the earlier five $\operatorname{Ord}=2$
results remain valid.

See \path{DG_20261224_SR_Unoriented_Torsion_Completion_ND_Replay.zip}\hyperlink{dg-replay-A0390}{\textsuperscript{\scriptsize\sffamily A0390}}.

\phantomsection\label{replay:One-Saddle-Torsion-Transfer}
\subsection{Exact transfer of higher knot Floer torsion along one-saddle ribbons}

The statements here are direct applications of the existing
Juh\'asz--Miller--Zemke theorems, not new Floer functoriality results.
If $C$ is a one-saddle (hence one-birth) ribbon concordance from
a nontrivial knot $K$ to $J$ and $\operatorname{Ord}(K)\ge1$,
Theorem~1.2~\cite{JMZTorsion} gives
\[
 \operatorname{Ord}(K)\le\operatorname{Ord}(J)
 \le\max\{1,\operatorname{Ord}(K)\}=\operatorname{Ord}(K).
\]
The second inequality uses the reversed annulus, which has one
maximum and genus zero. Their Theorem 1.12, or the single-step
identity in equation (22), gives the stronger module isomorphism
$U\,HFK^-(K)\cong U\,HFK^-(J)$. Multiplication by $U$ turns
a torsion summand $\mathbb F_2[U]/U^e$ into one of exponent
$e-1$ for $e\ge2$ and zero for $e=1$.
Thus the multiset of all torsion exponents at least two
is preserved exactly. This applies also to a pair of lower
knots each possessing a one-saddle ribbon concordance to
the same upper. It does not assert that arbitrary smooth
concordance preserves this torsion.

\paragraph{Historical marked geometry.}
All 42 pinned upper diagrams have a verified one-birth,
one-saddle ribbon concordance from their census source.
The exact marked evidence is in the historical upper receipts
and independent movie replay; the crosswalk here reuses those
verified relations. Twenty-eight have exact torsion order one,
and fourteen exact order two. In the latter group the two
exponent-two torsion summands of their source are preserved
and there are no higher-exponent summands.
The 35 selected alternative concordant diagrams have
fourteen directly verified one-saddle connections to the source
and 21 verified common-upper connections with one saddle on
each side. Twenty-one therefore have exact order one and
14 order two. Combined with the separate Alexander residue
gate, 30 of the 42 uppers and at least 23 of the 35
alternative diagrams have globally certified $u\ge2$.
The remaining diagrams have not been proved to have $u=1$.
The two additional 244 alternative diagrams not included
in the residue calculation are already covered by order two.
The exact count uses a union of names, rather than adding
overlapping obstructions.

\paragraph{Census ribbon transfers.}
The 112 independently verified one-saddle fission-to-split-cap
ribbon concordance transfers have two seeds:
\texttt{K14n3713} (57) and \texttt{K14n4621} (55).
Literal native PD reduced CFK calculations give exact order
one for both seeds, with both axis Smith calculations agreeing.
Therefore all 112 upper knot types have exact order one
and no torsion exponent above one. This particular
torsion-order invariant gives no additional obstruction to
unknotting number one in those 112 cases.
The already established nonsliceness transfers are unchanged.
This also avoids expensive separate HFK computations on
the large upper diagrams.

\paragraph{Scope.}
By JMZ Corollary 1.8, a knot with order two cannot have
a ribbon disk of fusion number one; if ribbon at all its
fusion number is at least two. Corollary 1.9 gives bridge
number at least three. The theorem on slice disk minima
follows by puncturing the disk as in JMZ Section 1.2:
a smooth slice disk must have at least
$\operatorname{Ord}(K)+1$ local minima.
These consequences apply to the torsion-order-two group,
not merely to knots with an Alexander-module unknotting
bound of two. No sliceness or ribbon existence has been
deduced, and no transport of $\operatorname{Ord}$ across
arbitrary zero-trace siblings is claimed.

See \path{DG_20261224_One_Saddle_Torsion_Transfers_Replay.zip}\hyperlink{dg-replay-A0366}{\textsuperscript{\scriptsize\sffamily A0366}}.\par The archive contains the 77 upper/alternative and 112 source-transfer crosswalks and independent native seed computations.

\phantomsection\label{replay:Source447-Integer-Genus-Refinement-R2}
\paragraph{A further integer-genus refinement by integral congruence.}
The marked Seifert matrix of \texttt{19nh\_247050009} is
integrally congruent to the negative of the independently verified
matrix of \texttt{19nh\_243754449}. The unimodular congruence
transfers the primitive rank-eight Alexander-trivial sublattice.
It does not show actual knot concordance or isotopy.
Thus the third previously unresolved integer genus equals one;
among the 447 locally flat-open source rows, 443 have exact
integer genus one, three exact two, and only
\texttt{19nh\_146085322} remains in $[1,2]$.
The separate ordinary slice status of each is unchanged.
See \path{DG_Source447_Integer_Genus_Refinement_R2_Replay.zip}\hyperlink{dg-replay-A1804}{\textsuperscript{\scriptsize\sffamily A1804}}.

\phantomsection\label{replay:Source447-Integer-Genus-Final}
\paragraph{Completion of the integer-genus table at the 447-row
locally flat-open checkpoint.}
For \texttt{19nh\_146085322}, the marked native integral
Blanchfield pairing admits the balanced two-generator
Hermitian presentation
\[
G=\begin{pmatrix}0&(t-2)\Phi_6(t)\\
\overline{(t-2)\Phi_6(t)}&t+t^{-1}-3
\end{pmatrix}.
\]
Here balanced means that $G(1)$ is unimodular of signature
zero. The explicit integral Laurent maps and their inverses
are in the adjacent proof and replay; in particular this is an
actual integral Blanchfield isometry, not merely equality of
the order polynomial or equality after localization to
$\mathbb Q[t^{\pm1}]$. The nonunit Alexander polynomial
gives the matching lower bound one. This settles the fourth
and last previously unresolved integer-genus interval.
Of the 447 ordinary locally flat slice-undecided source rows
at this checkpoint, 444 now have exact integer genus one
and three exact integer genus two. The same counts hold for
the topological superslice genus by Feller--Lewark.
Neither count classifies ordinary locally flat sliceness.
The archive \path{DG_Source447_Integer_Genus_Final_Replay.zip}\hyperlink{dg-replay-A1803}{\textsuperscript{\scriptsize\sffamily A1803}}
joins the last exact computation to the source roster, retaining
all preceding snapshots.

\phantomsection\label{replay:1829463-First-Order-Zero-ND}
\subsection{An exact zero first-order signature on a remaining branch}
For \(K=\texttt{19nh\_001829463}\), the native marked genus-two surface
gives
\[
 V=\begin{pmatrix}0&-1&0&0\\0&0&-2&-2\\1&-2&-2&-3\\1&-2&-2&-2\end{pmatrix}.
\]
The two rational primary factors are \(t^2-2t+2\) and
\(2t^2-2t+1\), neither self-reciprocal. The actual primitive integral
metabolizer on the first recorded branch has columns
\[
 B_0=\begin{pmatrix}-1&-2\\-1&-2\\0&1\\1&0\end{pmatrix}.
\]
Its independently checked disjoint polygonal derivative has a drilled
exterior with an exact canonical peripheral isomorphism to the
algebraically split link \(L13n1806\). This identification need not
send the original meridians literally to the displayed meridians:
the actual preferred longitudes are the primitive null directions
of the boundary-to-homology maps, so the zero fillings agree, up to
orientation; the induced meridional coordinate change is unimodular.
Full-torus Haar averages and generic nullity are unaffected, and a
zero average is independent of the orientation ambiguity.

The independent native-group Fox computation gives generic rank two
on four generators, hence \(\eta=1\), and nonzero maximal minors
having Laurent gcd \(x^2-3x+1\). This polynomial has no complex
unit-circle root (its two roots are positive real numbers different
from one). After removing this common factor and Laurent monomials,
the residual common zero set in \((\mathbb C^*)^2\) is finite:
a positive-dimensional common component would supply another common
irreducible polynomial factor. Thus, on the two-dimensional
character torus minus the meridional coordinate-one walls and
finitely many rank-drop points, the link signature is constant within
the connected open square in diagram coordinates. At an independently
evaluated generic rational Cayley sample the reduced Kashaev matrix
has inertia \((6,5,2)\), and the same-colour writhe is \(1\);
its signature is consequently \((6-5-1)/2=0\). The two-cell
cyclotomic chamber replay also gives signature zero on both cells.
In particular the full-torus abelian \(\rho\) of the derivative's
zero surgery is exactly zero.

The comparison inequality of Cochran--Harvey--Leidy for this actual
branch has error \(2-1-\eta=0\). Consequently its first-order
signature is exactly zero:
\[
 \rho(K,P_0)=0.
\]
This establishes vanishing for an actual rational Blanchfield
Lagrangian, not just failure to find a nonzero estimate. On the
other recorded branch the exact marked derivative diagram has 63
crossings, generic nullity zero, and full-torus mean zero, yielding
only \(|\rho(K,P_1)|\le1\). Neither result establishes a slice
disk. The all-Lagrangian first-order signature obstruction therefore
cannot exclude sliceness of this knot. Further derivative testing
with the same first Lagrangian cannot change its exact zero
first-order signature.

\phantomsection\label{replay:343140-Projected-Genus3-Derivative-ND}
\subsection{A flexible genus-three derivative search}
For the remaining candidate \(\texttt{18nh\_00341340}\), the native
genus-three marked surface has Alexander polynomial, up to a unit,
\[
 (t^2-t-1)(t^2+t-1).
\]
The two distinct reciprocal factors determine the two rational
Blanchfield Lagrangians. Because the Seifert matrix is stabilized,
there is no need to insist on a previously chosen lift of either
Lagrangian to integral Seifert homology. Instead we require a
primitive rank-three sublattice on which the Seifert form is zero
and whose projected Alexander image lies in the chosen Lagrangian.
The condition on a trial vector \(v\) is checked by its Seifert
push-off \(v^TV\) against the appropriate simple-primary kernel of
\(tV-V^T\). Mutual Seifert pairings and the gcd of the maximal
integer minors verify the integral metabolizer condition.

The actual native surface is subdivided into normal polygons.
After a dual-spine compression to one disk with six bands, we
enumerate multiset band-lane orders and noncrossing signed disk
matchings by splitting an interval at the partner of its first
endpoint. The latter recursion is complete for the tested finite
lane lists. We require each colour to form one circle. Candidate
curves are then expanded to the original polygons, where endpoint
gluing, disjointness, marked homology and primitiveness are checked
independently. The two actual disjoint derivatives recorded here
have track lengths \((35,30,48)\) and \((28,35,41)\) and integral
homology matrices
\[
 B_0=\begin{pmatrix}
 -1&1&-1\\-2&1&-2\\-2&1&-1\\1&-1&1\\-1&0&-1\\1&-1&0
 \end{pmatrix},\qquad
 B_1=\begin{pmatrix}
 -1&0&1\\0&1&0\\-1&-1&0\\1&0&-1\\-1&-1&1\\0&0&-1
 \end{pmatrix}.
\]
Their projected rank-two meridional coefficient matrices are
\[
 W_0=\begin{pmatrix}-3&1\\-4&2\\1&0\end{pmatrix},\qquad
 W_1=\begin{pmatrix}1&-1\\-2&2\\0&1\end{pmatrix}.
\]
An independent direct search for integer symplectic dual vectors
and a rational coefficient expansion modulo each quadratic
factor verify these coefficient planes. The corresponding
annihilating primitive row vectors are, up to sign,
\((-2,1,-2)\) and \((2,1,0)\).

The first drilled exterior has eight tetrahedra and an exact
canonical isomorphism to the Borromean-ring exterior \(L6a4\).
The second has nineteen tetrahedra and an exact marked canonical
isomorphism to a recovered 48-crossing link diagram. For the
zero surgeries and their meridional coefficient systems we retain
all unresolved signed component assignments. The primitive
normal rows above have respectively nine and twelve distinct
signed-permuted planes modulo global sign. For each, we compute
the full specialized Fox matrix before determining its generic
nullity. A nonzero maximal-rank minor, certified by exact
fraction-free elimination and an independent determinant
expansion, contains the entire rank-drop set in its zero locus.
Every relevant nonmonomial factor in this test is cyclotomic in
a primitive monomial. Rational polygon chambers and exact
coloured signature evaluations therefore give the complete Haar
mean, with walls of measure zero. All twenty-one means are zero,
and every generic nullity is zero.

The three-component comparison inequality now gives
\(|\rho(K,P_i)|\le2\) for both recorded first-order signatures.
These are genuine bounded non-detections, not proofs that the
first-order signatures vanish, nor that the knot is slice.
The recorded finite open search of further curves is likewise
not a global obstruction to the existence of another derivative.

\phantomsection\label{replay:Source153-Additional-Smooth-Upper}
\paragraph{A second pass over the 153 residual smooth upper bounds.}
The previous census audit left 153 native rows for which our verified
smooth genus upper bound was two. We fixed this roster and searched
two successive oriented saddles, first a fission into two components
and then a merge. The terminal knot need not be the unknot: a
verified marked identification with a pinned known smooth-slice
reference is sufficient. Independent half-edge band replays check
both orientations, both intermediate diagrams, and the terminal
marked knot. Among the 153 rows, 99 produced a validated genus-one
surface via the two-saddle cobordism and a smooth slice disk for the
endpoint. Of these, one has already received an independently
listed genus-one proof at the preceding source checkpoint. Relative
to the current source ledger there are thus 98 additional improvements:
70 intervals $[1,2]$ become $[1,1]$, and 28 intervals $[0,2]$ become
$[0,1]$. The 54 other finite searches did not detect such a surface;
they do not establish a genus lower bound or a nonsliceness result.

In the frozen source cohort of 1429 rows, the independently reconciled
smooth upper bound at this checkpoint is one for 1375 rows. At that checkpoint the certified
interval counts are 1004 exact genus one, 371 in $[0,1]$, 30 in
$[1,2]$, and 24 in $[0,2]$. Of the 955 topologically nonslice
genus-one rows, 927 also have exact smooth genus one and 28 retain
the smooth interval $[1,2]$. These are conservative individually
reconciled bounds; preceding stronger individual proofs, where
present, are not deleted. This search applies to the source cohort,
not to all knots in the census. The literal two-band movies,
terminal reference knots, replay outcomes (including unsuccessful
attempts), and the per-row index are in
\path{DG_Source153_Additional_Smooth_Genus_Upper_Replay.zip}\hyperlink{dg-replay-A1789}{\textsuperscript{\scriptsize\sffamily A1789}}.

There are 26 distinct terminal references in this successful
99-row search, including the unknot. Nine of the 25 nontrivial
reference knots already had independently replayed ribbon disks
in the preceding reference audit. For the other sixteen we
construct actual native oriented one-band fissions and replay a
total of 190 elementary Reidemeister moves to two-component
unlinks. The first bounded movie search succeeds for fourteen;
the other two, \(12n_{802}\) and \(13a_{1373}\), require a
deeper search involving Reidemeister~III moves. Independent
replay of all sixteen bands and all elementary moves passes.
Thus each terminal reference in these 99 surface certificates
now has a direct disk construction, rather than relying only
on a preassigned slice flag. These are certificates for known
slice reference knots, not additional slice decisions in the
source cohort. The per-reference source crosswalk and complete
literal movies are in
\path{DG_Source153_Reference25_Ribbon_Movies_Replay.zip}\hyperlink{dg-replay-A1790}{\textsuperscript{\scriptsize\sffamily A1790}}.

\phantomsection\label{replay:Source54-Deeper-Smooth-Upper}
\paragraph{Deeper bounded pass over the 54 residual two-saddle searches.}
The 54 unsuccessful rows of the preceding fixed 153-row search
were retained as a disjoint roster. We now allow dual-face paths
of length at most three, band twists of absolute value at most two,
and a 220-option second-band beam with a per-row 100-second cap.
The actual native half-edge construction and orientation-preserving
replay apply to both saddles; terminal identification is independently
checked by planar signature after simplification or by an exact
marked exterior identification. The terminal comparison permits reflection
and reversal, which preserve sliceness. Known slice reference knots use
independent ribbon disk certificates, as above.
The resulting frozen records contain 12 validated surfaces and 42
bounded nondetections, with 0 rows not started at freeze and 0
errors. There are 5 improvements $[1,2]$ to $[1,1]$ and 7
improvements $[0,2]$ to $[0,1]$, relative to the current certified
lower bounds. The first- and second-band attempt counts are
1,569 and 328,947, respectively.
These are separate from the earlier 98 net improvements.
The current source-scope conservative interval counts are
1,011 exact one, 376 in $[0,1]$, 25 in $[1,2]$,
and 17 in $[0,2]$. No nondetection is counted as a lower bound.
The native roster, exact input diagrams, band receipts, failed search ledger, and independent replays are in \path{DG_Source54_Deeper_Smooth_Genus_Upper_Replay.zip}\hyperlink{dg-replay-A1806}{\textsuperscript{\scriptsize\sffamily A1806}}.
For \texttt{10\_48}, \texttt{13n\_3726} the added native terminal disk movies are also independently replayed in that archive.

\phantomsection\label{replay:Genus13-Complete-Crosswalk-Proofs}
\subsection{The complete thirteen-crossing crosswalk}
\begin{proposition}\label{prop:13-complete-crosswalk-449}
In the pinned KnotInfo 2026.12.16 minimal thirteen-crossing
roster of 9,988 identifiers, the combined elementary and
follow-up certificates at this checkpoint determine the ordinary
locally flat four-ball genus for 9,980 knots. The eight
remaining rows are $13a_{1575},\allowbreak 13a_{2507},\allowbreak 13a_{2844},\allowbreak 13a_{3157},
13a_{3930},\allowbreak 13n_{2974},\allowbreak 13n_{3720},\allowbreak 13n_{4720}$, with certified
ordinary genus interval $[1,2]$. All eight have integer genus
two and Taylor bound one. The first seven have smooth genus
two; the last has smooth genus interval $[1,2]$.
\end{proposition}
\begin{proof}
The elementary crosswalk is disjoint by first applicable test.
The 353 smooth genus-zero rows and the next eight
Alexander-polynomial-one rows have locally flat genus zero.
For the next 7,048 rows, the ordinary signature lower bound
equals the pinned exact smooth genus, and the next 2,122
smooth genus-one rows have nonsquare determinant, excluding
a locally flat slice disk by the Fox--Milnor necessary condition.
The residual roster has 457 distinct identifiers.
The proof index in
\path{DG_13Crossing_Full_9988_Genus_Crosswalk_R2_Replay.zip}\hyperlink{dg-replay-A0061}{\textsuperscript{\scriptsize\sffamily A0061}}
gives an exact first-proof assignment for 449, using the following
methods and the independently audited individual packets.

For the 109 native Alexander-trivial sublattice certificates
(65 of genus one, 39 of genus two, and five of genus three),
the supplied primitive unimodular basis restricts the native
Seifert form to a summand with Alexander determinant a Laurent
unit. Its rank is $2(g-h)$ for the claimed upper bound $h$;
the ordinary signature gives $h$ as a lower bound. These
matrices and native PD verifications are in
\path{DG_13crossing_Native109_Genus_Replay.zip}\hyperlink{dg-replay-A0069}{\textsuperscript{\scriptsize\sffamily A0069}}.
Likewise the 28 pinned algebraic-genus upper certificates
in \path{DG_13_Pinned28_Algebraic_Genus_Replay.zip}\hyperlink{dg-replay-A0066}{\textsuperscript{\scriptsize\sffamily A0066}}
verify an integral full basis and Alexander-trivial restriction;
the matching ordinary genus lower bound makes each value exact.
The later kernel/dual-lattice and integral Hermitian
presentations use the same Feller--Lewark characterization
of integer genus: a balanced size-$2h$ integral Blanchfield
presentation, or a primitive Alexander-trivial rank-$2(g-h)$
restriction, gives the upper bound $h$, while the independently
verified ordinary lower bound gives equality. These later
certificates are not assumed to imply smooth surfaces.

For the 48 Fox--Milnor entries of
\path{DG_13_Fox_Milnor_48_Source_Crosswalk.zip}\hyperlink{dg-replay-A0065}{\textsuperscript{\scriptsize\sffamily A0065}},
an irreducible reciprocal polynomial of odd multiplicity in
the native Alexander polynomial cannot occur in a norm.
Their known smooth genus-one surfaces give the opposite bound.
The marked prime-power-cover twisted nonnorm tests similarly
rule out every eligible slice-disk character group for their
credited entries. The exact independent certificate family
includes the full norm factorizations and separately audited
linking-isotropy exclusions. The pinned smooth genus-one upper
bounds then make the ordinary topological values one.
The exact rational Hasse/coindex lower tests and the regular
Levine--Tristram evaluations are described in the preceding
proofs; each is credited only where the corresponding lower
bound agrees with a known upper bound.

For the 25 verified single-crossing cobordisms of
\path{DG_13_Crossing_25_Genus_Replay.zip}\hyperlink{dg-replay-A0063}{\textsuperscript{\scriptsize\sffamily A0063}} and eight verified
oriented smoothing/switch cobordisms of
\path{DG_13_Smoothing8_Genus_Replay.zip}\hyperlink{dg-replay-A0068}{\textsuperscript{\scriptsize\sffamily A0068}},
the actual native diagram and terminal peripheral marking
identify the endpoint, whose known genus gives an upper
bound increased by one. A crossing change may be realized by
a genus-one oriented cobordism (resolve the local double point);
two oriented smoothings between knots likewise have Euler
characteristic $-2$. The verified ordinary signature bound
matches this new upper bound. The terminal knot need not be
the unknot. Overlap with other methods is removed in the
first-proof index, so these two rows contribute exactly 20
and seven additional first assignments respectively.

The crosswalk builder independently counts all 9,988
identifiers and verifies that exactly the stated eight rows
remain. These rows are excluded from the exact-value count;
their Taylor and integer-genus calculations are described
below. The per-row source values, proof method, and archive
locator are in the accompanying crosswalk rather than a
separate repetition of 9,988 proofs. The count measures
coverage of the pinned catalog, not the novelty of every
individual value relative to other literature.
\end{proof}

\phantomsection\label{replay:3185119-Partial-Sublink-CG-ND}
\subsection{Relative signatures using only the nonzero-character sublink}
The relative surgery computation need not recover a diagram of the
whole marked surgery link. Suppose a marked surgery-link exterior
\(X\), its integral surgery matrix \(G\), and its actual peripheral
pairs have been obtained by the cyclic crossing-circle covering
construction. Let \(I\) be the nonzero meridional labels of a
specified character and \(J\) its zero labels. The first term in the
relative signature formula uses a diagram only of \(L_I\).
Its exterior is obtained by filling the marked meridians of the
components in \(J\), which is deletion of those link components,
not the prescribed framed surgery on them. The remaining peripheral
pairs and the submatrix \(G_{II}\) are retained. A recovered diagram
of this smaller link is accepted only under an exact signed
meridian-longitude isomorphism to that filled exterior.

The two relative signatures, by contrast, can be calculated directly
from the full marked link exterior, without its diagram. The
fundamental group and based peripheral words give the finite
character via the integral meridional homology basis. The same
Fox cochain calculation, with an appended height-unit generator
as gauge, and the meridian/longitude restriction of the
attaching-cycle space, gives the twisted relative form as above.
This computation is independent of the choice of finite group
presentation. A simultaneous change of the basing path for a
peripheral pair multiplies its character cochain evaluations by a
common unitary phase, giving a congruent relative form. Ordinary
relative signatures come from the actual framed matrix. Thus no
unmarked diagram, or diagram of the wrong surgery filling, is
needed for either relative term. This is a computational
implementation of the same relative surgery argument, not a new
definition of Casson--Gordon signature.

For \(K=\texttt{19nh\_003185119}\), two actual native simultaneous
crossing-switch sets, \((3,11,15)\) and \((3,12,15)\) in zero-based
native crossing indices, simplify literally to the unknot. The
augmented crossing-circle diagrams, signed slopes and canonical
meridian-preserving native identifications yield two actual
nine-component surgery presentations of \(\Sigma_3(K)\).
Both give \(H_1=(\mathbb Z/4)^2\). The degree-three deck action
has no nonzero fixed vector, so the only deck-invariant
metabolizer is \(2H_1\): a cyclic subgroup of order four would
have a nontrivial fixed vector under the order-three action.
Its nonzero annihilating characters have order two and form a
single deck orbit.

On both marked surgery presentations the nonzero character labels
are supported on just two components. Their framed block is
\[
 B=\begin{pmatrix}11&-5\\-5&11\end{pmatrix}.
\]
The exact recovered sublink diagrams have 23 and 21 crossings; all
signed peripheral maps used in the computation preserve orientation.
Their actual one-colour signatures are \(-1\). The ordinary and
twisted relative signatures are \(+1\) and \(-1\), respectively,
and the final twisted nullity is zero. In particular the
Cimasoni--Florens correction on the nonzero block is
\(\frac12\sum B_{ij}=6\), its signature is 2, and the full
finite defect is
\[
 -1-2+6-1-1=1.
\]
The independent rational Fox/cochain and intersection-form
calculation agrees on both presentations.

We also retain the actual full cyclic exterior with its branch-axis
cusp, giving the marked surgery presentation of the degree-three
cover of zero surgery, with the axis framing zero. Give that axis
the order-two label 1; the other labels are the order-two character
of the branched cover. Only three components now have nonzero
labels. The two recovered marked sublink diagrams have 26 and 30
crossings. On the first one their signature is \(-2\), with total
non-signature correction 2; on the second signed component
assignment it is \(-12\), with correction 12. Both exact
relative computations therefore give
\[
 \rho(\Sigma_3^0(K),\chi\otimes(-1))=0,\qquad\eta=0.
\]
Here \(\Sigma_3^0(K)\) denotes the degree-three cyclic cover of
zero surgery, not the branched cover. The independent relative
arithmetic again agrees on both presentations. The previously
recorded order-two reduced twisted polynomial for the actual native
character is \(t^2-(50/7)t+1=(t-7)(t-1/7)\). The removed
meridional and boundary factors have zeros only at \(t=\pm1\);
away from these the exterior and zero-filled local coefficient
modules have the same rank. Hence the regular signature cannot
jump on the unit circle away from \(1\) (at \(-1\) the direct
closed computation has nullity zero). The regular signature on
the nontrivial unit-parameter circle is consequently identically
zero for this order-two orbit. This is still a non-detection of
sliceness, and does not assert that the full Witt-valued invariant
or invariants of higher-degree covers vanish.

\phantomsection\label{replay:Trace-Sibling-584034}
\subsection*{A distinct zero-trace sibling of \texttt{18nh\_00584034}}
\label{prop:trace-sibling-584034}

Let \(K\) be the knot \texttt{18nh\_00584034} in the
Dunfield--Gong census. There is a knot \(K'\), with a literal
marked 71-crossing planar diagram in the accompanying packet,
such that
\[
 X_0(K)\cong X_0(K')\quad\text{orientation-preservingly},
 \qquad K'\not\cong K\text{ or its mirror, even up to reversal}.
\]
In particular \(K\) is smoothly slice if and only if \(K'\) is.
The crossing number of \(K'\) is between 40 and 71 inclusive.
The construction does not require unknotting number one.

\paragraph{The actual pattern and marking.}
Start with the 18-crossing native PD in the replay. In zero-based
crossing/port numbering, the embedded dual-face path
\[
 (10,0,15,14),\qquad ((4,1),(4,2),(10,1))
\]
crosses three distinct diagram edges. Thicken this arc to a disk
and add its boundary \(A\) as a second component. At each
intersection with an old strand, one side of the axis boundary
crosses above and the other below: the explicit crossing-block
construction in \texttt{dualizable\_axis\_search.py}\hyperlink{dg-replay-L301}{\textsuperscript{\scriptsize\sffamily L301}} fixes both
the over/under placements and the old-component labels.
The axis projection has no self crossings, and its disk has three
transverse intersections with the old knot. The resulting actual
two-component PD is the 24-crossing marked diagram in
\texttt{584034\_dual\_axis\_seed.json}\hyperlink{dg-replay-L302}{\textsuperscript{\scriptsize\sffamily L302}}. Its component 1 is the
unknotted axis, component 0 is \(K\) (reversal of orientation
is harmless); the linking number is \(-1\) in the recorded
orientation. Reverse an orientation if needed to use winding
number one. Removing the axis recovers the original signed
diagram up to orientation reversal, with no reflection.
Thus \(K=P(U)\) for the winding-one pattern \(P\) in the solid
torus exterior of \(A\).

Write meridian and preferred longitude of the axis as
\((\mu_A,\lambda_A)\), and those of the old knot as
\((\mu_K,\lambda_K)\). On the outer boundary of the solid torus
the pattern convention is \((\mu_V,\lambda_V)=(\lambda_A,\mu_A)\)
up to compatible signs. Embed the solid torus in \(S^1\times S^2\)
by filling this outer boundary along \(\mu_V\), i.e. fill the
original link exterior along the actual slope \(\lambda_A\).
The resulting marked one-cusp exterior is an exact solid torus:
SnapPy's filled triangulation and an independent Regina
normal-surface recognition of its actual gluing both give this
answer. The filled group presentation has one generator and no
relations. The independent replay archives the triangulation,
group and peripheral curves; this is not an inference from
numerical volume, homology, or an unsuccessful isometry search.

By Miller--Piccirillo, \emph{Knot traces and concordance},
\cite[Proposition~3.5]{MillerPiccirillo545}, \(P\) is dualizable.
Their Definition 3.1 and Theorem 4.1 give the oriented trace
diffeomorphism \(X_0(P(U))\cong X_0(P^*(U))\).
Indeed the dual pattern identification sends
\(\lambda_K=\lambda_P\) to \(\lambda_{V^*}\),
and sends \(\lambda_A=\mu_V\) to \(-\mu_{P^*}\)
and \(\mu_A=\lambda_V\) to \(\lambda_{P^*}\).
Consequently the actual exterior of \(K'=P^*(U)\) is obtained
by filling the old knot cusp along \(\lambda_K\), with
meridian-longitude basis \((\lambda_A,-\mu_A)\)
(up to simultaneous reversal). This basis is primitive and
oriented; its longitude is the homology kernel. The
independent replay also checks the meridional filling is
exactly \(S^3\), with an exact Regina sphere recognition.
This is an application of the dualizable-pattern trace theorem,
not a claim that arbitrary homeomorphic zero surgeries give
diffeomorphic traces.

The marked exterior is converted to a literal 75-crossing
diagram by the DOR exterior-to-link algorithm in SnapPy,
seed 712541, then simplified to 71 crossings. Each candidate
diagram, including the 73- and 71-crossing redraws, is
independently compared to the \emph{original} marked dual
triangulation by canonical combinatorial identification
of the meridian and longitude (identity matrix in the stored
maps). The final PD therefore represents the actual dual knot,
not merely an exterior with an unspecified filling slope.

\paragraph{Two independent distinctions.}
First, exact Regina treewidth Jones computations on the source
and the marked 71-crossing dual diagram give support ranges
\([-14,16]\) and \([-30,50]\), respectively, in Regina's
doubled-exponent convention (variable \(x=t^{1/2}\)).
The respective ordinary Jones spans are 15 and 40.
Span is unchanged under reflection or orientation reversal.
Thus the knots are distinct even under those operations.
The standard Jones span bound by crossing number yields
\(c(K')\geq40\); the literal diagram gives \(c(K')\leq71\).

Independently, using the alternating permutation group \(A_5\),
we have
\[
 |\operatorname{Hom}(\pi_1(S^3\setminus K),A_5)|=780,
 \qquad
 |\operatorname{Hom}(\pi_1(S^3\setminus K'),A_5)|=420.
\]
These integer counts are obtained by enumerating every assignment
of the presentation generators to the 60 even permutations of
five letters, evaluating each relator in the exact permutation
multiplication table. SnapPy and Regina provide independent
finite presentations of each marked exterior; both give the
same respective total, and all relation words and subtotals
are included. The different cardinalities independently
exclude any homeomorphism of the knot exteriors, without
using the Jones polynomial or numerical hyperbolic volume.

The other two positive axis markings recorded for this source
have exact marked dual exteriors equal to the one above, so
they do not give two additional distinct siblings.
The associated packet is \path{DG_20261224_584034_Distinct_Zero_Trace_Sibling_Replay.zip}\hyperlink{dg-replay-A0224}{\textsuperscript{\scriptsize\sffamily A0224}}.
No ribbon disk or smooth non-sliceness conclusion for \(K\)
or \(K'\) is asserted by this construction alone.
The classical slice trace embedding criterion transfers smooth
sliceness both ways; it does not transfer ordinary concordance
classes or imply a ribbon concordance between the two knots.

\phantomsection\label{replay:Trace-Disk-Exterior-Transfer}
\subsection*{Trace siblings preserve the relevant disk-exterior properties}

\begin{lemma}\label{lem:trace-disk-exterior-transfer}
Suppose that the zero traces of two smooth knots admit an
orientation-preserving diffeomorphism. A smooth slice disk for
either knot in the standard 4-ball can be replaced by a smooth
slice disk for the other knot in the standard 4-ball with
diffeomorphic exterior (up to the compatible orientation
convention). In particular, the existence in the standard
4-ball of a smooth homotopy-ribbon, integral or rational
Alexander-homology-ribbon, or handle-ribbon disk is the same
for the two knots. The corresponding existence statements
in some smooth homotopy 4-ball also agree. There is no assertion
here that either disk is ribbon.
\end{lemma}

\begin{proof}
We use the usual zero-trace embedding argument (folklore, see
Piccirillo, \emph{The Conway knot is not slice}, \cite[Lemma~1.3]{PiccirilloConway}) while keeping track of the whole exterior.
If \(D\subset B\) is a smooth disk with boundary \(K\), glue
a second standard ball along \(\partial B=S^3\). Its union with a
closed tubular neighborhood \(\nu D\cong D^2\times D^2\)
is the zero trace of \(K\) (if the boundary orientation
convention produces the mirror trace, reflect the entire
construction and use the reflected trace diffeomorphism).
The zero framing holds because the relative normal Euler class
of an oriented disk in a homology ball vanishes when using its
boundary Seifert longitude. The exterior of the embedded
trace is precisely
\[
 W=\overline{B\setminus\nu D}.
\]
When \(B=B^4\), the closed ambient manifold is the standard
\(S^4\). Compose the given trace diffeomorphism with this
embedding to embed the zero trace of \(K'\) in the same
ambient manifold, with exactly the same exterior \(W\).

Let \(e:B^4\hookrightarrow S^4\) be the embedding of the
\emph{parametrized standard zero-handle} in this second trace.
Its complement is a standard ball. Here this fact does not require a
smooth four-dimensional Schoenflies conjecture: the family
\(e_s(x)=e(r_s x)\), with \(r_0=1\) and \(r_1=\epsilon>0\),
is a smooth isotopy of embeddings of the closed standard ball.
The embedding extends across a collar of its boundary, so the
smooth isotopy extension theorem for a compact submanifold
with boundary extends this isotopy to the ambient manifold
(equivalently extend the isotopy's time-dependent vector field
across a collar with a cutoff). For sufficiently small
\(\epsilon\), its image lies in a single coordinate chart about
\(e(0)\). In that chart the rescaled local diffeomorphisms
\[
 x\longmapsto \frac{\phi(e(tx))-\phi(e(0))}{t},
 \quad 0<t\leq\epsilon,
\]
extend smoothly at \(t=0\) to the invertible derivative.
After multiplication by \(\epsilon\) they give an isotopy of
the small embedded ball to a linear ellipsoid within the
coordinate chart. A further small linear/path isotopy takes the
ellipsoid to a coordinate round ball. Its ambient location
can be moved to a fixed standard coordinate ball of \(S^4\)
by moving a small ball along a path and adjusting oriented
frames. Hence the embedded standard zero-handle is ambiently
isotopic to a standard ball, and its complement is diffeomorphic
to \(B^4\). The same reasoning in a smooth homotopy sphere
shows the complement of any parametrized embedded standard
ball is a smooth homotopy 4-ball (indeed diffeomorphic to the
complement of the original chosen standard ball). No assumption
that every smooth embedding of \(S^3\) in \(S^4\) bounds a
standard ball on either side has been made.

The core of the embedded trace's 2-handle is now a smooth
proper disk \(D'\) in the complement of the zero-handle, with
boundary the attaching knot \(K'\) in the induced boundary
orientation. Its tubular neighborhood is the 2-handle itself.
Removing this neighborhood identifies the exterior of \(D'\)
with the exterior of the embedded trace, namely \(W\), after
rounding corners. One can equivalently remove a tiny coordinate
ball about the vertex of the cone on \(K'\) in the trace
zero-handle, as in Piccirillo's proof. The cone outside the
tiny ball is a product annulus, whose exterior is a collar on
the knot-exterior portion of \(\partial W\); attaching that
collar does not alter the diffeomorphism type of \(W\).
In either proof we may reflect the resulting ball and disk if
necessary to match the original knot orientation convention.
The corresponding reflection of the exterior preserves all
the stated properties.

It remains to verify that the homotopy and homology surjection
conditions are properties of the exterior with its \emph{surgery
boundary}, rather than the particular attaching meridian.
For every slice disk \(D\), its exterior boundary is
the zero-surgery manifold
\[
 Y_K=S^3_0(K)=(S^3\setminus\operatorname{int}\nu K)
          \cup_{\lambda_K=\mu_{D^2\times S^1}}(D^2\times S^1).
\]
Van Kampen shows that the inclusion
\(E_K=S^3\setminus\operatorname{int}\nu K\to Y_K\)
is surjective on fundamental groups: the filling solid torus's
generator is represented by the old meridian, and the new
relation kills the preferred longitude.
Therefore
\[
 \pi_1(E_K)\longrightarrow\pi_1(W)
 \quad\text{is onto iff}\quad
 \pi_1(Y_K)=\pi_1(\partial W)\longrightarrow\pi_1(W)
 \text{ is onto}.
\]
For the Alexander condition, the integral first homology of
each of \(E_K,Y_K,W\) is infinite cyclic, and the meridional
inclusion maps induce isomorphisms (by Mayer--Vietoris and
duality for the disk exterior). The first fundamental-group
surjection respects these meridional maps. Its restriction to
their kernels is also onto: a preimage of an element of height
zero has height zero. Abelianizing the kernels proves the
surjection
\[
 H_1(\widetilde E_K;\mathbb Z)
 \twoheadrightarrow H_1(\widetilde Y_K;\mathbb Z)
\]
over the Laurent polynomial ring, where the tilde denotes the
infinite cyclic cover; tensoring with \(\mathbb Q\) preserves
the surjection. Thus surjectivity to
\(H_1(\widetilde W;\mathbb Z)\), or to its rational version,
is equivalent to the corresponding surjectivity from
\(\widetilde{\partial W}\).
A diffeomorphism of disk exteriors identifies the boundary
inclusion and the primitive generator of first homology up to
sign; the sign only replaces \(t\) by \(t^{-1}\), which does
not affect surjectivity. Both conditions are therefore
preserved.

Finally, handle-ribbon in the terminology of Miller--Zupan,
\cite[Section~2 and Remark~2.2]{MillerZupanHR}, is existence of a
disk whose exterior admits an \emph{absolute} handle
decomposition without 3-handles (equivalently the usual
0-, 1-, 2-handle decomposition in this setting). Their
relative-dual formulation is equivalent by turning the
decomposition upside down. Diffeomorphic exteriors preserve
the absolute decomposition property, independently of how
their boundary is marked. Their Theorem 1.5 separately
characterizes handle-ribbonness in some homotopy 4-ball
from the zero-surgery singular fibration; that already makes
the homotopy-ball version invariant under oriented zero-surgery
diffeomorphism. Here the standard-ball conclusion follows
from the actual \emph{trace} diffeomorphism and the fixed ambient
standard sphere. The argument applies in both directions.
\end{proof}

Consequently, when a source row of the census has a certified
homotopy-ribbon/Alexander-homology-ribbon obstruction, every
actual trace sibling inherits the corresponding exclusions.
The same holds for a certified handle-ribbon exclusion, with
the ambient category retained. In particular the verified
handle-ribbon-excluded row
\texttt{18nh\_00584034} has a twin with that exclusion.
An ordinary ribbon disk for the twin itself is incompatible
with this exclusion. This does not prevent
looking for a ribbon-concordance upper of a twin: those
exclusions do not automatically propagate upwards along
ribbon concordances. Nor does it imply that the source and
its twin are concordant. The above is a direct consequence
of the classical trace embedding argument and disk-exterior
definitions, not a novelty claim about the underlying
trace invariance idea.
\ The full proof is also supplied in \path{DG_20261224_Trace_Disk_Exterior_Transfer_Lemma.zip}\hyperlink{dg-replay-A0409}{\textsuperscript{\scriptsize\sffamily A0409}}.

\phantomsection\label{replay:Trace-Sibling-21904}
\subsection*{A second distinct zero-trace sibling: \texttt{19nh\_000021904}}
\label{prop:trace-sibling-21904}

There is a knot \(L'\) with the same oriented zero trace as
\(L=\texttt{19nh\_000021904}\) and distinct from \(L\) even up
to mirror and reversal. A literal marked 59-crossing diagram
is included. Its crossing number lies between 34 and 59.

The construction is the same exact dualizable-pattern method
as for \texttt{18nh\_00584034}, with the following separate
marked data. In the native 19-crossing PD take the
three-strand simple dual-face path
\[
 (20,12,13,14),\qquad ((6,2),(7,0),(8,0)).
\]
The six new crossings of the unknotted disk boundary give
a 25-crossing two-component diagram with the actual axis
and pattern markings in \texttt{21904\_dual\_axis\_seed.json}\hyperlink{dg-replay-L303}{\textsuperscript{\scriptsize\sffamily L303}}.
The linking number has absolute value one; forgetting the
axis recovers the native knot up to orientation reversal,
without reflection. Filling the unknotted axis by its preferred
longitude gives the exact solid torus
(Regina simplified isomorphism signature \texttt{dLQbcbcdico});
the independent replay reconstitutes the same literal signed
PD and the normal-surface recognition. Thus
Miller--Piccirillo, \cite[Proposition~3.5]{MillerPiccirillo545} gives
a genuine dualizable winding-one pattern, and Theorem 4.1
gives an oriented diffeomorphism of the zero traces of its
unknot closure and of its dual unknot closure. By their
Definition 3.1 the dual exterior is obtained by filling the
old knot cusp by its preferred longitude; the old axis
cusp has dual meridian-longitude basis
\((\lambda_A,-\mu_A)\) up to simultaneous sign. The
actual marked meridional filling gives \(S^3\) (exact
Regina sphere recognition, signature \texttt{bkaagj}).
In particular this is not just a pair of homeomorphic
zero surgeries.

Four axis markings independently produced this same dual
exterior, with exact peripheral maps \(\pm I\);
we report only one distinct sibling. The DOR algorithm
produced raw planar diagrams of 61 and 63 crossings.
An initial check against DOR's internally reset peripheral
framing was too restrictive; comparing each diagram directly
to the original dual exterior gave the exact
meridian-longitude maps \(\pm I\), as stored in
\path{21904_dual_marked_redraw_results.jsonl}\hyperlink{dg-replay-L304}{\textsuperscript{\scriptsize\sffamily L304}}.
A literal simplification to 59 crossings preserves these
markings. No diagram identity is inferred from numerical volume.

Two independent exact invariants distinguish the source and
dual. Their Jones polynomials in Regina's doubled-exponent
convention have respective support ranges \([-16,10]\)
and \([-46,22]\); thus their ordinary Jones spans are 13
and 34. Mirror and reversal preserve the span, and the
standard Jones crossing-number bound gives \(c(L')\geq34\).
The 59-crossing diagram gives the upper bound. Also exact
full assignment counts into the alternating group \(A_5\)
give
\[
 |\operatorname{Hom}(\pi_1(S^3\setminus L),A_5)|=420,
 \qquad
 |\operatorname{Hom}(\pi_1(S^3\setminus L'),A_5)|=540.
\]
SnapPy and Regina independently supply fundamental group
presentations; all relator words, integer multiplication
table enumeration code, and partial counts confirm the
same results for each source and dual. The distinctness
assertion is independent of the numerical hyperbolic geometry.

Smooth sliceness is equivalent by the trace embedding
criterion. The disk-exterior-transfer Lemma~\ref{lem:trace-disk-exterior-transfer} also transports the source's previously
certified homotopy-ribbon and Alexander-homology-ribbon
exclusions to this twin, retaining the ambient category.
In particular a direct ribbon disk for the twin cannot exist.
This does not obstruct an upward ribbon concordance to
a possibly ribbon knot. No proof of ordinary smooth or
topological sliceness or nonsliceness, nor of ordinary
concordance between the source and twin, follows from
the distinct trace-sibling construction itself.
\ The complete packet is \path{DG_20261224_21904_Distinct_Zero_Trace_Sibling_Replay.zip}\hyperlink{dg-replay-A0217}{\textsuperscript{\scriptsize\sffamily A0217}}.

\phantomsection\label{replay:Trace-Sibling-Integer-Genus}
\begin{proposition}\label{prop:trace-sibling-integer-genus}
The sources \texttt{18nh\_00584034} and \texttt{19nh\_000021904}
and their two distinct oriented zero-trace siblings constructed
above all have integer four-ball genus and topological superslice
genus one. In particular, the ordinary locally flat four-ball
genus of each is at most one; its exact ordinary value remains
undecided.
\end{proposition}
\begin{proof}
The prior actual native braid Seifert certificates of the two
source knots have matrix ranks 20 and 28, respectively, and
primitive sublattices of ranks 18 and 26 with Alexander
determinants $t^9$ and $t^{13}$. An independent exact replay
checks the two full basis determinants $-1$, the restricted
skew determinants one, and the characteristic polynomials
$x^9(x-1)^9$ and $x^{13}(x-1)^{13}$ of $(W-W^T)^{-1}W$,
which imply the displayed Alexander determinants. The source
Alexander polynomials are nontrivial; thus their integer genera
equal one. The earlier actual opposite-sign crossing pair
(indices 7 and 4) for the second source also has a verified
unit-Alexander endpoint and corroborates its ordinary locally
flat genus-one upper bound.
An orientation-preserving diffeomorphism of zero traces
restricts to an orientation-preserving diffeomorphism of their
zero-surgery boundaries, identifying the Alexander module and
integral Blanchfield pairing (with $t$ replaced by $t^{-1}$ if the
primitive meridional homology generator changes sign). The
integer four-ball genus is determined by the integral
Blanchfield pairing by the balanced presentation characterization
of Feller--Lewark~\cite{FLCyclic}. This transfers exactly the
source values to the siblings. Their topological superslice
genera agree by Corollary~1.7 of the same reference. No ordinary
slice disk, smooth genus, or concordance class equality is
deduced from this transfer, and the two new siblings are not
counted as further resolved knots in the fixed crossing census.
\end{proof}
The two source primitive certificates and independent exact
arithmetic are recorded in \path{DG_Trace_Siblings_Integer_Genus_Replay.zip}\hyperlink{dg-replay-A1901}{\textsuperscript{\scriptsize\sffamily A1901}}.

\phantomsection\label{replay:Projected-Class3-Single-PQ}
\subsection*{A projected rank-two obstruction with additional Alexander factors}

\begin{proposition}\label{prop:projected-pq-class3-native}
Put \(p=t^2-t-1\), \(q=t^2+t-1\).
Suppose a knot \(J\) has \(p\) and \(q\) each with multiplicity
exactly one in its rational Alexander polynomial (other factors
are arbitrary). A necessary condition for a locally flat
Alexander-homology-ribbon disk with rational coefficients
is that at least one of the two usual rank-two, class-three
rational free nilpotent quotient tests, with meridian action
the companion matrix of \(p\) or \(q\), admits a nonzero
first-layer solution that extends to the class-three
representation. In particular an inconsistency on both
branches excludes rational Alexander-homology ribbonness,
and a fortiori homotopy ribbonness and integral
Alexander-homology ribbonness.

\end{proposition}
\begin{proof}
\par\medskip\noindent\textbf{The disk exterior and its free rational quotient..}\ 
Let \(W\) be a locally flat disk exterior in a homology ball,
with \(Y=S^3_0(J)=\partial W\),
\(\Lambda=\mathbb Q[t^{\pm1}]\).
The meridional map \(Y\to W\) is assumed onto on
\(H_1(-;\Lambda)\). We recall the usual argument used for
the rational Alexander-surjective class-three test.
The two complexes are acyclic after tensoring with
\(\mathbb Q(t)\): comparison of specialized cellular
ranks at \(t=1\), using the ordinary rational homology
of \(S^1\), gives this for \(W\), and the torsion Alexander
module and duality give it for \(Y\).
Over the PID \(\Lambda\), the torsion UCT identifies
\(H^2(W;\Lambda)\) with the conjugate Ext dual of
\(H_1(W;\Lambda)\), so the map to \(H^2(Y;\Lambda)\)
is injective. Likewise \(H^1(W;\Lambda)\to H^1(Y;\Lambda)\)
is an isomorphism because the absolute \(H_0\) map is.
Poincar\'e--Lefschetz duality identifies the boundary map
\(H_3(W,Y;\Lambda)\to H_2(Y;\Lambda)\) with the
degree-one cohomology restriction (up to the customary
conjugate coefficient convention), hence it is an isomorphism.
Exactness then makes \(H_2(W;\Lambda)\to H_2(W,Y;\Lambda)\)
injective. The next boundary map is the degree-two cohomology
restriction under duality, hence is injective as well.
Consequently \(H_2(W;\Lambda)=0\). The remaining relative
sequence gives the short exact sequence
\[
 0\longrightarrow \overline{\operatorname{Ext}^1_{\Lambda}
     (H_1(W;\Lambda),\Lambda)}
 \longrightarrow H_1(Y;\Lambda)
 \longrightarrow H_1(W;\Lambda)\longrightarrow0.
\]
In particular the order \(h\) of the disk Alexander module
satisfies \(\Delta_J=h\overline h\) up to units. Since
\(p,q\) are reciprocal irreducible factors each occurring
once in \(\Delta_J\), exactly one occurs, once, in \(h\).
Let \(A\) be that two-dimensional rational primary block
and \(B\) the complementary rational block of
\(H_1(W;\Lambda)\) under meridian action. We write the
same symbols for their linear automorphisms.

The infinite cyclic cover has \(H_2(\widetilde W;\mathbb Q)=0\).
Choose loops realizing a rational basis of its first homology.
They give a free group map inducing an isomorphism on
rational \(H_1\) and an epimorphism on rational \(H_2\)
of groups: indeed the latter target vanishes by the Hopf
sequence from the cover. By the rational Stallings theorem
the rational nilpotent completions through every finite
lower central degree are identified. In particular the
class-three Malcev Lie algebra of \(\pi_1(\widetilde W)\)
is the free class-three nilpotent Lie algebra
\(\mathfrak f_{3}(A\oplus B)\) over \(\mathbb Q\).
The meridian induces an automorphism \(T\) of it whose
degree-one action is block-diagonal \(A\oplus B\).
This is the crucial free assertion, not a supposition
that all finite lower central quotients of a general slice
disk group are free.

\par\medskip\noindent\textbf{Invariant quotient by the extra generators..}\ 
Use any free generators lifting the chosen block basis.
Let \(I\) denote the Lie ideal generated by the lifts
of \(B\); the quotient is the free rank-two class-three
Lie algebra on \(A\). We will alter the lifts, fixing their
abelianizations, so that \(I\) is \(T\)-invariant.
The pure \(A\) degree-two component is \(\Lambda^2 A\),
on which the induced automorphism is \(\det A=-1\).
The degree-three component is \(A\otimes\Lambda^2 A\),
with action \((\det A)A=-A\). The spectrum of the
degree-two component is disjoint from that of \(B\)
because \(t+1\) cannot divide the Alexander polynomial
of a knot (its determinant is a nonzero odd integer).
The spectrum of the degree-three component is also disjoint
from that of \(B\): the eigenvalues of \(-A\) are those
of the reciprocal quadratic, and that factor is absent from
the disk quotient by the half-order argument above.
This remains valid if the complementary block has arbitrary
Jordan structure.

Proceed in lower central weight \(k=2,3\).
After eliminating all lower-weight pure-\(A\) components
of \(T\) on \(B\) generators, let
\(E_k:B\to\mathfrak f_k(A)\)
be the first remaining pure component, where
\(\mathfrak f_k(A)\) denotes the graded free Lie piece.
Replace the lifts of \(B\) by \(b+X_k(b)\), with
\(X_k:B\to\mathfrak f_k(A)\), fixing the lifts of
\(A\). This change extends to an automorphism of the
free nilpotent Lie algebra (it is the identity in
degree one, hence invertible by the lower-central
filtration). In the new generators, the degree-\(k\)
pure component is
\[
 E_k+T^{(k)}_A X_k-X_kB.
\]
The Sylvester operator in this expression is invertible
over \(\mathbb Q\) because the two indicated spectra
are disjoint. Choose its unique solution
\(T^{(k)}_A X_k-X_kB=-E_k\).
Terms of lower weights are unchanged. Substitutions
of the adjusted generators into mixed lower-weight
brackets may create new pure terms later, but those
terms are precisely included when computing the next
\(E_k\); they do not reintroduce an already eliminated
lower-weight term. After the weight-three adjustment,
\(T\) sends every new \(B\) generator into the ideal
generated by the new \(B\) lifts. Therefore
\(T(I)\subseteq I\); since \(T\) is an automorphism
and the finite-dimensional vector spaces \(I,T(I)\)
have equal dimension, equality holds.
The quotient Lie algebra is free of rank two and class three,
not just an arbitrary vector-space projection.

The induced automorphism on the quotient may initially
have nonlinear terms in the two weight-one generators.
Use the same Sylvester adjustment on their weight-two
and weight-three pure additions. The spectra of
\(A\), \(-1\), and \(-A\) are pairwise disjoint:
the quadratic is irreducible with trace \(\pm1\), determinant
\(-1\). Thus the adjusted two generators are acted upon
linearly by \(A\), and the bracket forces the usual
graded actions \(-1\) and \(-A\) in weights two and three.

\par\medskip\noindent\textbf{Application to the marked knot presentation..}\ 
The semidirect product by the meridian descends to the
rank-two class-three rational BCH group with exactly this
normalized action. This gives a representation of the disk
group, and hence of the marked knot exterior group, with
the chosen meridian mapped to the semidirect-product height
generator. The map onto the Alexander module of the disk
ensures that the first-layer projection to \(A\) is nonzero.
Since the boundary primary component for \(p\) or \(q\)
is a single simple quadratic module, all its nonzero
first-layer maps differ by the invertible centralizer
of \(A\), i.e. a multiplication by a nonzero element of
the quadratic field. Such a basis change extends freely to
the rank-two Lie algebra and commutes with the graded
meridian action. It suffices, therefore, to test one
normalized nonzero first-layer basis per branch.
With the marked meridian pinned, the class-two and
class-three terms of the images of all relators are
affine-linear in the remaining generator coordinates;
exact inconsistent augmented ranks on both branches
give the stated exclusion.

This is a necessary condition for rational
Alexander-homology ribbonness of the tested \emph{knot},
not ordinary locally flat sliceness. It applies directly
to a marked ribbon-concordance upper even when the
upper has additional Alexander factors. It does not
require a surjection from an original lower knot to
the upper, nor a claim that the lower's ribbon
exclusion travels upwards. It is not claimed for
\(p,q\) of higher multiplicity, where the spectral
separation argument can fail.
\end{proof}

\paragraph{Native census applications.}
The following exact calculations use two independently derived
native marked presentations per knot. The augmented ranks exceed
the coefficient ranks on both reciprocal primary branches in each
presentation (except the explicit nondetection). The first three
rows are a previously certified control and two upgrades to the
historical smooth-only ribbon-obstruction list; the five subsequent
positive rows are new obstruction-qualified, ordinary-sliceness-open
candidates. The last row is not added. In all these cases the
ordinary slice question is unaltered.

\begin{center}
\small
\begin{tabular}{@{}l p{.40\linewidth}@{}}
\toprule
Native identifier & Disposition\\\midrule
\texttt{18nh\_00068958} & Both branches excluded (control)\\
\texttt{18nh\_00251375} & Both excluded (locally flat upgrade)\\
\texttt{18nh\_00584034} & Both excluded (locally flat upgrade)\\
\texttt{18nh\_00024996} & Both excluded (new)\\
\texttt{19nh\_000153392} & Both excluded (new)\\
\texttt{19nh\_000367812} & Both excluded (new)\\
\texttt{19nh\_000730991} & Both excluded (new)\\
\texttt{19nh\_002774413} & Both excluded (new)\\
\texttt{19nh\_004393473} & One branch remains consistent\\
\bottomrule
\end{tabular}
\end{center}
In the pinned D--G source roster of 11,679 rows retained in this
part of the computation, 26 Alexander polynomials have both
indicated factors exactly once, of which 22 rows still have the
source-open flag. The six additional factor patterns were tested
above; the earlier pure-quadratic and known additional-factor
cases are not credited twice. The complete native Fox recomputation,
both independent solver matrices, rational left-null witnesses,
rank comparisons, and the source crosscheck are in
\path{DG_20261224_Projected_PQ_Class3_Native_Replay.zip}\hyperlink{dg-replay-A0372}{\textsuperscript{\scriptsize\sffamily A0372}}.
This makes the newly enlarged shortlist an obstruction-qualified
register, not a list of proven counterexamples.

\phantomsection\label{replay:1205943-PD-Free-CG}
\begin{proposition}\label{prop:1205943-cg}
For \(K=18nh\_01205943\),
\[
g_4^{\operatorname{top}}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1.
\]
It has infinite order in both concordance groups and, for every positive integer \(n\),
\[
g_4^{\operatorname{top}}(nK)\geq\lceil n/6\rceil .
\]
\end{proposition}
\begin{proof}
The actual native knot diagram admits the recorded signed simultaneous crossing changes at indices 5 and 9 to the unknot. Lifting the marked crossing-circle surgeries to the three-fold branched cover of the unknot gives the following signed six-component surgery matrix (the peripheral markings of the original surgery circles and their lifts are recorded):
\[
G=\begin{pmatrix}
-7&4&4&-3&6&-3\\
4&-7&4&-3&-3&6\\
4&4&-7&6&-3&-3\\
-3&-3&6&-5&2&2\\
6&-3&-3&2&-5&2\\
-3&6&-3&2&2&-5
\end{pmatrix}.
\]
In particular the actual deck-labelled homology is \((\mathbb Z/4)^2\) (the Smith form and independent native cyclic cover agree). As in the preceding three-fold \(\mathbb Z/4\)-primary calculation, the fixed-free deck action satisfies \(1+t+t^2=0\), and there is exactly one invariant half-order subgroup \(2H\). Its annihilator has a single orbit of three nontrivial order-two characters. The displayed surgery meridians carry the representative \(h=(0,1,1,1,0,1)\).

The four nonzero-labelled components form a proper sublink \(L\), whose actual marked exterior is obtained by meridional filling the two zero-labelled components. Its linking matrix is independently recovered from the integral preferred peripheral words; the signed principal framing submatrix on the nonzero labels is
\[
B=\begin{pmatrix}
-7&4&-3&6\\
4&-7&6&-3\\
-3&6&-5&2\\
6&-3&2&-5
\end{pmatrix}.
\]
No multi-component diagram of the entire surgery link is required in the following finite signature calculation.

\emph{Computing a classical signature from a marked link exterior.}
We describe the geometric pairing calculation used for \(L\).
A compact truncation is constructed from its actual oriented ideal
triangulation, with each truncated tetrahedron coned over its
explicit triangulated faces. The integral cohomology class taking
value 1 on every preferred meridian is solved on the dual face
graph and verified on the signed peripheral curves. The integer
vertex gauge is changed to reduce the complexity of a dual level
surface. In the present example the resulting actual surface \(F\)
is connected and orientable, has \(\chi(F)=-8\), and has one
essential boundary curve on each of the four actual cusps. The
latter statement is checked by tracing every boundary arc in the
compact triangulation, rather than by a numerical genus estimate.
Since the meridional evaluation is primitive and each cusp has
one boundary component, their slopes are the oriented spanning
surface slopes; annuli in the meridional filling solid tori extend
\(F\) to an oriented Seifert surface in \(S^3\).
An overall reversal of all meridians reverses the orientation of
all boundary components and does not change the classical signature.

Here is the algebra used to calculate that signature. The boundary
span \(R\subset H_1(F;\mathbb Q)\) has rank \(c-1\) for \(c\) boundary
components. Choose a complement \(U\), and a basis of \(R\) consisting
of any \(c-1\) oriented boundary curves. On the boundary span, the
Seifert form is the negative reduced linking Laplacian \(C\):
off-diagonal entries are pairwise linking numbers and the diagonal
entry is the negative of the sum of its off-diagonal entries in the
full boundary form. This follows from linking of distinct boundary
curves and their unique relation, the sum of all boundary curves.
Write the Seifert form in these bases as
\[
V=\begin{pmatrix}A&D\\D^T&C\end{pmatrix}.
\]
The cross-block equality follows because the boundary span is the
radical of the surface intersection form. In the case at hand \(C\)
is invertible. A rational congruence preserving the boundary span
therefore gives \(V\cong V_{\mathrm{eff}}\oplus C\), where
\(V_{\mathrm{eff}}=A-DC^{-1}D^T\).

To determine the effective block without finding an explicit
diagram of \(L\), cut the actual exterior open along \(F\).
Its first homology is identified with the linking dual of
\(H_1(F;\mathbb Q)\) by Alexander duality (extending \(F\) by the
filling annuli changes the cut complement only by collars along
annuli). Let \(P,N\) be the rational matrices of the positive and
negative push-offs on this cut complement. They are calculated
from the actual polygonal cells, with their identifications and
signed edges. The two maps agree on \(R\), and that common image
has rank \(c-1\), since \(C\) is invertible. Quotient the target
by this image, and restrict the source to \(U\), writing the resulting
square matrices as \(P',N'\). Indeed in any linking-dual coordinates
for which \(P,N\) represent \(V^T,V\), respectively, the target
quotient eliminates the boundary component using \(C^{-1}\), so
the resulting push-off matrices represent \(V_{\mathrm{eff}}^T\)
and \(V_{\mathrm{eff}}\) up to common left multiplication by an
invertible matrix. If \(J_U\) denotes the nonsingular intersection
matrix on \(U\), this gives
\[
 V_{\mathrm{eff}}=((P'-N')^{-1}P')^T J_U .
\]
Our signs are fixed by positively oriented ambient tetrahedra and
the cooriented level surface; the signed computation is cross-checked
on literal oriented diagrams of the trefoil, Hopf link, and the
four-crossing two-component torus link. The intersection matrix
\(J_U\) is obtained by inverting the relative cup form on
cochains annihilating the boundary span, after gauging the
cochains to vanish identically on every boundary edge.
This uses actual polygon orientations and hence not just a
homology rank computation.

For \(L\) the two independent choices of triangulated hexagonal
faces, cohomology gauges, and rational homology bases give
effective symmetrized signatures \(-2\). In the first basis,
the effective Seifert matrix is
\[
\begin{pmatrix}
-1/3&2/3&-1&-1&-1&2\\
2/3&7/6&-1/2&-1/2&-3/2&-1/2\\
-1&-1/2&-1/2&-1/2&-1/2&3/2\\
0&1/2&-1/2&-1/2&-3/2&1/2\\
-1&-1/2&-1/2&-3/2&-1/2&5/2\\
2&-1/2&5/2&3/2&5/2&-11/2
\end{pmatrix}.
\]
The boundary form can be taken to be
\(
C=\left(\begin{smallmatrix}
-7&4&-3\\4&-7&6\\-3&6&-5
\end{smallmatrix}\right)
\), whose signature is \(-1\).
Consequently \(\sigma_L(-1)=-3\). An independent recovery of a literal 229-crossing diagram of the actual marked four-component sublink, with positively oriented preferred meridian--longitude maps, gives the same signature by a Goeritz calculation.
The corresponding Alexander determinant
\(\det(V_{\rm eff}-tV_{\rm eff}^T)\det(C)(1-t)^3\)
agrees, up to a unit, with the independently evaluated native
marked Fox determinant; this also checks that neither boundary
radical dimensions nor the push-off quotient have been lost.

\emph{Signature defect and genus.}
The exact zero-color relative twisted surgery form, in one rational
basis, is
\[
 \frac1{22}\begin{pmatrix}47&-9\\-9&-17\end{pmatrix},
\]
of signature 0, and the ordinary relative form is \((2/3)\), of
signature 1. The final twisted nullity is zero. These quantities
are independently recomputed from the actual marked Fox words.
The all-nonzero-color formula is applied only to the four-component
sublink with equal order-two colors, and the other two fillings
are treated by the relative signature difference. Thus the finite
Casson--Gordon defect in the twisted-minus-ordinary convention is
\[
 \sigma_1(\Sigma_3(K),h)
 =\sigma_L(-1)-\operatorname{sign}(B)
    +\tfrac12\sum_{i,j}B_{ij}+0-1=-3,
 \qquad \eta(\Sigma_3(K),h)=0.
\]
This uses \cite[Theorem~6.7]{CimasoniFlorens} and the relative
filling trace as in the preceding calculations. In particular
\(|\sigma_1|>\eta+1\), so the finite-to-additive comparison and
locally flat slice obstruction
\cite[Theorems~2.1,~2.3 and Corollary~2.4]{MillerCG}
exclude every possible slice metabolizer. The existing marked
Alexander-trivial summand and smooth genus-one upper bound then
give the three genus equalities.

For a sum of \(n\) copies and an order-two character nontrivial on
\(k>0\) summands, each nontrivial restriction lies in the same
measured orbit and has finite defect \(-3\). The finite defect
is additive, while local-coefficient Mayer--Vietoris for connected
sums gives total nullity \(k-1\): the nontrivial summands have
zero twisted \(H_0,H_1\), the trivial summands have one-dimensional
twisted \(H_0\) and zero \(H_1\), and a connected sum sphere has
one-dimensional \(H_0\). Joining two nontrivial-character
parts creates one additional dimension of \(H_1\), whereas adding
a trivial part creates none. Hence \(|\sigma_1|=3k\) and
\(\eta+1=k\). Any putative slice metabolizer in the finite
two-primary linking group admits a nonzero order-two annihilator
character, so the comparison inequality would be violated.
This proves infinite order.

For the quantitative estimate, put \(g=g_4^{\rm top}(nK)\).
The invariant-metabolizer version of Gilmer's genus bound
\cite[Theorem~3.3 in the preprint]{GilmerSatellite}
provides an orthogonal decomposition of \(H=(\mathbb Z/4)^{2n}\)
as \(A_1\oplus A_2\), with \(A_1\) generated by at most \(4g\)
elements and \(A_2\) admitting a metabolizer \(B\), with
\(A_1\oplus B\) invariant. Its orthogonal complement \(B\) is
therefore invariant too. An admissible order-two linking character
belongs to \(B[2]\). Call a coordinate pair \(H_i\) inactive
if every such character vanishes on it.
Then
\[
 H_i\subset (B[2])^\perp=A_1+B+2H.
\]
Modulo 2, the form obtained by multiplying the linking form by
4 has nonsingular rank two on every coordinate pair. It has
rank at most \(4g\) on the image of \(A_1+B\), because \(A_1\)
is a free direct summand of rank at most \(4g\), the image
of \(B\) is isotropic, and the two images are orthogonal.
At most \(2g\) coordinate pairs can therefore be inactive.
Every active coordinate projection of \(B[2]\) is the full
two-dimensional space over \(\mathbb F_2\) by irreducibility
of the deck action. A uniform random element of \(B[2]\)
is nonzero on an active pair with probability \(3/4\). Some
admissible character is thus nonzero on \(k\geq(3/4)(n-2g)\)
summands (if \(n\le2g\) the desired inequality is automatic).
The comparison gives absolute averaged \(\tau\)-signature
at least \(3k-(\eta+1)=2k\). The ordinary signatures at
the third roots vanish, and Gilmer's bound is \(6g\).
It follows that \(6g\geq(3/2)(n-2g)\), i.e. \(g\geq n/6\),
as claimed.
\end{proof}

For an independent geometric check of the partial-sublink signature,
two separate exterior-to-link runs produce literal 229- and
282-crossing diagrams. In the latter replay the four signed cusp
maps are all the identity matrix, with cusp permutation
$(0,3,1,2)$; the framing matrix transports to precisely $B$.
Both exact oriented Goeritz computations give $-3$, and the
relative signature constant is zero. The compact-surface and
literal marked diagram replays, exact arithmetic, and source
receipts are archived in \path{DG_1205943_PD_Free_Partial_CG_Replay.zip}\hyperlink{dg-replay-A0046}{\textsuperscript{\scriptsize\sffamily A0046}}.

\phantomsection\label{replay:Marked-Exterior-Degenerate-Seifert-Signature}
\paragraph{Extension to singular boundary linking form.}
The marked-exterior signature computation above also admits
a version with singular boundary form, useful, for example, when
a retained surgery axis has zero linking with every other component.
We give the precise linear algebra, without supposing that any
particular diagram has a nondegenerate boundary block.

Let an actual connected oriented spanning surface \(F\) of an
oriented link \(L\) be fixed. Write
\(H_1(F;\mathbb Q)=U\oplus R\), with \(R\) the boundary radical
and intersection matrix \(J_U\oplus0\) on the two factors.
Let \(P,N:H_1(F;\mathbb Q)\to H_1(D;\mathbb Q)\) be the
positive/negative push-offs into the cut-open exterior.
There is a linking-dual isomorphism \(\mathcal L\) between the
target and \(H_1(F;\mathbb Q)^*\); in the convention above
\(\mathcal LP=V^T\), \(\mathcal LN=V\).
The Seifert matrix has the form
\[
 V=\begin{pmatrix} A&B\\B^T&C\end{pmatrix}
\]
with \(C\) the actual reduced signed boundary linking form. Choose
a rational change of boundary basis so that
\(R=R_1\oplus R_0\) and its form is \(C_1\oplus0\), with \(C_1\)
nonsingular and \(R_0\) the radical of \(C\).
For instance a nondegenerate principal minor of size \(\operatorname{rank}C\)
and its remaining Schur complement do this; the latter is zero.
The common push-off image of \(R_1\) is linearly independent,
because its \(R_1\)-linking coordinates are given by \(C_1\).
Quotient the target by this common image and drop \(R_1\) from
the source. Equivalently eliminate the nonsingular block \(C_1\)
by a rational congruence of the Seifert form. The result has
boundary form zero on \(R_0\), and its skew part remains
\(J_U\oplus0\). The signature of the original symmetrized form
equals the signature of \(C_1\) plus that of the resulting
symmetrized form. This step is valid also when \(R_1=0\).

In the quotient target, the map \(P'-N'\) has rank \(\dim U\):
in linking-dual coordinates its restriction to \(U\) is
\(\binom{-J_U}{0}\) and its restriction to \(R_0\) is zero.
Choose the columns of \((P'-N')|_U\) as the beginning of a
target basis, extend it arbitrarily, and express the two maps
as \(P'',N''\) in those coordinates. Then
\[
 P''=\begin{pmatrix} A_0&B_0\\D_0&0\end{pmatrix},
 \qquad
 N''=P''-\begin{pmatrix}I&0\\0&0\end{pmatrix}.
\]
To see the zero lower-right block and determine the remaining
signature, write the unknown linking-dual isomorphism in this
target basis. Its first \(\dim U\) columns are fixed by the
skew part, so it has form
\[
 \mathcal L'=\begin{pmatrix}-J_U&X\\0&Y\end{pmatrix},
 \qquad \det Y\ne0.
\]
Since the remaining boundary form is identically zero,
the lower-right block of \(\mathcal L'P''\) is zero, implying
the claimed zero lower-right block of \(P''\).
The off-diagonal blocks of \(\mathcal L'P''\) are transposes
of one another because the skew part vanishes on \(R_0\). Thus
\[
 B_*=-J_U B_0=D_0^T Y^T,
 \qquad
 \ker(B_*^T)=\ker D_0.
\]
In particular these two kernels and the rank of the cross
block can be verified directly from the computed matrices,
without determining the unknown \(X,Y\).
The top block of the symmetrized Seifert form is
\[
 -J_UA_0+A_0^TJ_U+XD_0+D_0^TX^T .
\]
Its restriction to \(\ker D_0\) equals the known symmetric
form
\[
 H_*=-J_UA_0+A_0^TJ_U
\]
on that subspace. The off-diagonal block of the whole
symmetrized form is \(2B_*\), and its bottom-right block is
zero. Choose complements of \(\ker B_*^T\) and
\(\ker B_*\) on which the off-diagonal pairing is perfect.
The corresponding paired block has hyperbolic inertia, and
rational symmetric elimination splits it off without changing
the restriction to \(\ker B_*^T\). One way to see the last
claim is that the inverse of the paired block
\(\left(\begin{smallmatrix}S&E\\E^T&0\end{smallmatrix}\right)\)
has zero upper-left block; the unpaired vectors of \(U\) link
only to its upper part. The remaining radical of the bottom
factor contributes no signature. Consequently, writing
\(r_0=\dim R_0\) and \(b=\operatorname{rank}B_*\),
\[
 \begin{split}
 \sigma_L(-1)&=\operatorname{sign}(C_1)
   +\operatorname{sign}(H_*|_{\ker D_0}),\\
 \operatorname{nullity}(V+V^T)
   &=(r_0-b)+\operatorname{nullity}(H_*|_{\ker D_0}).
 \end{split}
\]
The formulas include a trivial common push-off on \(R_0\)
and the case \(D_0=0\): then \(b=0\), the entire bottom
factor is radical and the restriction is to all of \(U\).
If \(U=0\), the formulas reduce simply to the boundary form.

This is a classical one-variable link signature calculation from a
marked exterior and an actual spanning surface. In particular it
does not provide a multivariable coloured signature by merely
replacing the height with several values. For order-two surgery
characters it can be used together with the separately computed
relative zero-colour filling defect, exactly as above. The control
calculations include the literal Whitehead link (boundary rank
zero, cross rank one, signature \(+1\)) and the previously
marked three-component nonzero-label sublink with retained axis
for \(19nh\_003185119\) (boundary rank one, cross rank one,
boundary signature \(+1\), remaining signature \(-3\), classical
signature \(-2\), direct finite defect zero). Both agree with
independent literal-diagram signatures.

\paragraph{Disconnected spanning-surface variant.}
A useful further scope extension occurs when the actual oriented
normal spanning surface is disconnected, but every surface
component has nonempty boundary and there is still exactly one
essential boundary curve on each actual link cusp. The separated
surface components themselves can be retained during the
polygonal calculation. If there are \(f\) components and \(c\)
boundary curves, the boundary radical now has dimension \(c-f\),
with exactly the \(f\) relations given by the oriented sums of
boundary curves on the individual components. This is checked
from the actual surface incidence graph and boundary cycles.
Alexander duality still identifies \(H_1\) of the cut complement
with the linking dual of the first homology of the union.
The same relative cup and two push-off calculations therefore
apply componentwise with the actual boundary span. The linking
matrix of the boundary basis is the corresponding principal
restriction of the full signed boundary Laplacian.

For comparison with the usual connected Seifert surface,
join two surface components by an oriented tube along an embedded
arc whose interior is disjoint from the surfaces. Such arcs
can be chosen on the orientation-compatible sides because the
complement of a finite union of oriented embedded surfaces
with nonempty boundaries in \(S^3\) is connected (Alexander
duality, since each surface has zero \(H^2\)).
Choose the tube attachments and the arc away from fixed
representative cycles. In the resulting first homology, the
old cycles give the previous basis together with one new cycle,
a meridian circle of the tube. That new generator has zero
self-framing and zero Seifert linking with the old cycles: a
transverse meridional disk of the tube, and the corresponding
parallel disk, can be chosen in a small tube neighborhood disjoint
from every fixed old representative and its push-off. Thus the
Seifert form is the old form with an additional zero row and
column. Inductively connecting \(f\) components adds \(f-1\)
zero summands. The ordinary one-variable signature of the
connected spanning surface is consequently the computed signature
of the union; the classical Seifert nullity includes an additional
\(f-1\) dimensions. No claim about a normal surface with a
closed component is needed for the present implementation.
The split union of a positive and negative Hopf link serves
as a signed control, giving signature zero and nullity one.

\paragraph{Other one-variable unit-circle signatures.}
For a nonsingular or singular \(\omega\in S^1\setminus\{1\}\),
the same construction computes the classical
Levine--Tristram Hermitian form at \(\omega\).
The nonsingular boundary block and cross blocks are multiplied
by \(2-\omega-\bar\omega>0\). The same Schur reduction
therefore eliminates \(R_1\), with unchanged signature contribution.
On the remaining nondegenerate/intersection coordinates put
\(V_0^T=-J_UA_0\). The unknown terms involving \(XD_0\)
and their adjoints vanish on \(\ker D_0\), so the restriction
of the known Hermitian form to use is
\[
 (1-\omega)V_0+(1-\bar\omega)V_0^T
 \quad\text{on }\ker D_0 .
\]
The cross block again contributes only hyperbolic inertia and
the same nullity adjustment. At \(\omega=i\), exact inertia
is obtained either over \(\mathbb Q(i)\), or by realifying
a Hermitian matrix \(R+iI\) to
\(\left(\begin{smallmatrix}R&-I\\I&R\end{smallmatrix}\right)\)
and dividing each inertia count by two. The literal Whitehead
and four-crossing torus links provide independent coloured
diagram controls; for the latter, the point \(i\) is singular
and both methods give signature \(-2\) and nullity one.
When a finite order-four character has nonzero labels all
in \(\{1,3\}\), reversing the components with label 3 makes
all nonzero labels identical. Its partial sublink signature
can then be computed in this way after transporting the
oriented linking matrix and the primitive cohomology class.
Other mixed labels require the separate multivariable
signature or nonunit reference computation; they are not
included in this one-variable construction.

The marked exterior calculations and the control and nondetection ledgers through this checkpoint are in \path{DG_Partial_CG_General_Bounded_0350_Replay.zip}\hyperlink{dg-replay-A1557}{\textsuperscript{\scriptsize\sffamily A1557}}.

\phantomsection\label{replay:Source956-27-Crosswalk}
\paragraph{A marked link-exterior signature evaluation.}
Proposition~\ref{prop:1205943-cg} settles \texttt{18nh\_01205943},
which was slice-undecided in both source categories. The actual
three-fold branched-cover surgery has a unique invariant
two-primary half-order subgroup, and its nonzero order-two
characters form a single orbit. A four-component marked sublink
of the surgery link is handled by computing the signature
directly from a compact triangulated exterior and an actual
spanning surface. The resulting finite Casson--Gordon signature
is $-3$ and nullity zero. Independent oriented normal-surface
models and two literal diagrams of the marked sublink (229 and
282 crossings) give the same exact signature. Together with
the existing explicit smooth genus-one surface and integer-genus
certificate, this implies all three genera are one, infinite
order in both concordance groups, and
$g_4^{\rm top}(nK)\geq\lceil n/6\rceil$.
The source totals now become 844 direct plus 112 transferred
exclusions (956 exact ordinary topological genus-one values),
27 locally flat slice decisions and 446 open rows. Of the latter,
443 have integer genus one and three integer genus two;
their Seifert-genus distribution is $(33,77,157,126,51,2)$.
This is a disjoint one-row update to the preceding source ledger.
No additional rank or ambient direct-summand credit is asserted.
The source join and independent marked replay locators are in
\path{DG_Source_Census_Crosswalk_956.zip}\hyperlink{dg-replay-A1832}{\textsuperscript{\scriptsize\sffamily A1832}}.

\phantomsection\label{replay:1156566-Partial-CG}
\begin{proposition}\label{prop:1156566-cg}
For \(K=19nh\_001156566\),
\[
g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1,
\qquad g_4^{\rm top}(nK)\geq\lceil n/4\rceil\quad(n\geq1).
\]
In particular \(K\) has infinite order in both concordance groups.
\end{proposition}
\begin{proof}
The signed simultaneous three crossing changes at native indices
\(4,13,15\) give an actual unknot. The marked three-fold cover of
the corresponding crossing-circle presentation yields the surgery
matrix
\[
G=\begin{pmatrix}
-7&4&4&4&5&-9&1&1&-2\\
4&-7&4&-9&4&5&-2&1&1\\
4&4&-7&5&-9&4&1&-2&1\\
4&-9&5&-9&5&5&-1&-1&2\\
5&4&-9&5&-9&5&2&-1&-1\\
-9&5&4&5&5&-9&-1&2&-1\\
1&-2&1&-1&2&-1&3&-2&-2\\
1&1&-2&-1&-1&2&-2&3&-2\\
-2&1&1&2&-1&-1&-2&-2&3
\end{pmatrix}.
\]
Its Smith form is \(\operatorname{diag}(1^7,28,28)\). The two-primary
subgroup is \((\mathbb Z/4)^2\), whose unique deck-invariant half-order
subgroup is \(2H_{(2)}\), by the same fixed-free deck-module argument
as in Proposition~\ref{prop:1205943-cg}.
Any invariant metabolizer of the whole linking group restricts to
this subgroup on its two-primary part. Characters with values in
\(\mathbb Z/2\) kill the odd-primary part automatically. The nonzero
annihilating characters form one deck orbit, represented by the surgery
meridian labels \(h=(0,1,1,0,0,0,1,1,0)\).
For its nonzero-labeled components (zero-based indices \(1,2,6,7\)),
the signed principal framing matrix is
\[
B=\begin{pmatrix}-7&4&-2&1\\4&-7&1&-2\\-2&1&3&-2\\1&-2&-2&3\end{pmatrix}.
\]
The ordinary and twisted relative surgery signatures are \(3,-1\),
respectively, with twisted nullity zero. These are calculated from
the actual peripheral words, independently by exact rational Fox
kernels and congruence reduction, not from an abstract surgery
presentation. Thus the finite defect is the oriented classical
signature of the marked four-component sublink plus the constant \(-8\).

For that signature use the marked compact surface construction of
Proposition~\ref{prop:1205943-cg}. The recorded oriented, connected
surface has \(\chi=-4\) and exactly one boundary on each of the four
actual cusps. In the boundary order recorded by the cut-open computation
the reduced negative linking Laplacian is
\[
C=\begin{pmatrix}-3&-2&4\\-2&3&1\\4&1&-3\end{pmatrix}.
\]
It has signature \(1\). The effective symmetric form obtained from
the two cut-open inclusion maps on the interior complement is
\[
H_{\rm eff}=\frac1{11}\begin{pmatrix}27&-17\\-17&16\end{pmatrix},
\qquad \operatorname{sign}H_{\rm eff}=2.
\]
An independent literal reconstruction with a different random seed
produces an actual 38-crossing diagram of the four-component
marked sublink, while the first reconstruction has 50 crossings.
Both have exact marked peripheral identifications transporting
the framing and character. The first has oriented signature $3$
and correction $-8$; the second has signature $9$ and correction
$-14$ in its transported component orientations. Both yield
the same finite defect $-5$.
Consequently the oriented ordinary signature is \(3\), and the
finite Casson--Gordon defect and nullity are \((-5,0)\). The
finite Casson--Gordon comparison for locally flat slice disks rules out
sliceness since \(5>1\). The previously verified primitive
Alexander-trivial summand and genus-one smooth movie give the upper
bounds, proving the displayed genus equalities.

As in Proposition~\ref{prop:1205943-cg}, a character nontrivial on
exactly \(k>0\) summands of \(nK\) has defect \(-5k\) and nullity
\(k-1\). Every slice metabolizer admits such a nonzero order-two
character. This proves infinite order.

For the quantitative bound restrict Gilmer's invariant-metabolizer
decomposition to the two-primary subgroup. The odd-primary
summands do not contribute to the order-two characters; the
two-primary direct summand on the genus-dependent side is generated
by at most \(4g\) elements. The same inactive-coordinate argument as in
Proposition~\ref{prop:1205943-cg} gives an admissible order-two
character nontrivial on \(k\geq 3(n-2g)/4\) summands when \(n>2g\).
The finite comparison yields an averaged \(\tau\)-signature of
absolute value at least \(5k-(\eta+1)=4k\).
The ordinary signatures at third roots vanish (the knot is
algebraically slice), so Gilmer's bound is \(6g\).
Hence \(6g\geq3(n-2g)\), i.e. \(g\geq n/4\).
If \(n\leq2g\) the claimed inequality is immediate.
\end{proof}

The primary replay archive is \path{DG_1156566_PD_Free_Partial_CG_Replay.zip}\hyperlink{dg-replay-A0042}{\textsuperscript{\scriptsize\sffamily A0042}}, with the second independent literal recovery in \path{DG_Source_Census_Crosswalk_957.zip}\hyperlink{dg-replay-A1833}{\textsuperscript{\scriptsize\sffamily A1833}}.

\phantomsection\label{replay:Source957-27-Crosswalk}
\paragraph{A further partial-sublink Casson--Gordon exclusion.}
For the previously locally flat slice-undecided source knot
\texttt{19nh\_001156566}, Proposition~\ref{prop:1156566-cg}
computes the finite three-fold-cover order-two defect $-5$
with nullity zero. The cover has first homology $(\mathbb Z/28)^2$;
its two-primary part has the unique invariant half-order subgroup,
while the order-two characters kill the odd-primary part. The
normal-surface relative signature and two actual literal sublink
diagrams independently give the same marked defect. This proves non-sliceness in the
locally flat category; the already verified smooth genus-one
surface and integer genus certificate give all three genera one.
This single disjoint update leaves 845 direct and 112 transferred
exclusions (957 exact topological genus-one values), 27 positive
locally flat sliceness decisions and 445 undecided source rows.
Among the latter there are 442 integer genus-one and three integer
genus-two rows. No additional simultaneous free-rank or ambient
free-summand direction is counted merely from infinite order.
The current source joins, proof index delta and replay locators are
in \path{DG_Source_Census_Crosswalk_957.zip}\hyperlink{dg-replay-A1833}{\textsuperscript{\scriptsize\sffamily A1833}}.

\phantomsection\label{replay:258356-Regular-CG}
\begin{proposition}\label{prop:258356-regular-cg}
For \(K=19nh\_000258356\),
\[
g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1,
\qquad g_4^{\rm top}(nK)\geq\lceil n/6\rceil\quad(n\geq1).
\]
In particular it has infinite order in both concordance groups.
\end{proposition}
\begin{proof}
The two signed native crossing changes at indices 2 and 14 yield
an actual unknot. Retaining the lifted branch axis in the marked
three-fold surgery construction gives the seven-component presentation
of the three-fold cover of zero surgery, with signed matrix
\[
G=\begin{pmatrix}
-1&0&0&0&-2&1&1\\
0&-1&0&0&1&-2&1\\
0&0&-1&0&1&1&-2\\
0&0&0&0&0&0&0\\
-2&1&1&0&5&-2&-2\\
1&-2&1&0&-2&5&-2\\
1&1&-2&0&-2&-2&5
\end{pmatrix}.
\]
The fourth component is the actual branch axis and its meridian
is the lifted height-one meridian, with the signed peripheral
marking in the replay. Deleting that row and column gives the
branched-cover surgery matrix, of Smith form
\(\operatorname{diag}(1^4,16,16)\).
The fixed-free deck action satisfies \(1+t+t^2=0\); irreducibility
modulo 2 makes this group free of rank one over
\(\mathcal O=(\mathbb Z/16)[t]/(t^2+t+1)\).
Every invariant subgroup is an \(\mathcal O\)-submodule and hence
an ideal of this unramified local principal ideal ring.
The unique invariant half-order subgroup is \(4H\), annihilated
by every order-two character. The three nonzero such characters
form one deck orbit.

At the height parameter \(t=-1\) the full surgery meridian labels
are \((0,1,1,1,0,1,1)\) modulo 2. Removing the zero-colored components
by meridional filling gives the actual five-component sublink with
signed principal framing matrix
\[
B=\begin{pmatrix}
-1&0&0&-2&1\\
0&-1&0&1&-2\\
0&0&0&0&0\\
-2&1&0&5&-2\\
1&-2&0&-2&5
\end{pmatrix}.
\]
The independent rational Fox relative calculation gives twisted
and ordinary relative signatures both zero, and full nullity zero.
The finite surgery formula therefore gives the zero-surgery-cover
signature defect equal to the oriented classical signature of the
five-component nonzero sublink (the correction constant is zero).

The classical signature is computed by the marked-exterior procedure
above, including its extension to a singular boundary form.
The actual connected surface has \(\chi=-9\), one boundary curve
per actual cusp, and the compact truncation and signed cohomology
class have been independently checked. The reduced boundary form
has rank three and signature one. Its one-dimensional radical pairs
hyperbolically with one interior direction; the remaining effective
symmetric form on the kernel of the cross-block has signature one.
Thus the full oriented signature is two, with nullity zero. The
arithmetic of the actual cut-open maps and the boundary radical
reduction is included in the replay.

The independent native cyclic Fox quotient for the order-two orbit
is precisely \((t-1)^2\), up to units, after dividing by the two
meridional/reduced factors. Here the deleted generator is the actual
preferred lifted meridian, whose torsion character value is zero and
height is one. Consequently the full numerator is \((t-1)^4\) up
to Laurent units. Away from \(t=1\), the peripheral torus and filling
solid torus are acyclic, so the closed zero-surgery-cover twisted
module has no other unit-circle singularities. The finite signature
defect at \(-1\) is therefore the regular signature near 1 and
equals the averaged Casson--Gordon \(\tau\)-signature at 1, by the
specialization argument of Proposition~\ref{prop:01449054-regular-rho}.
This value is \(2\), and so violates the locally flat slice
vanishing theorem for the unique invariant metabolizer.
The separately established smooth genus-one upper and primitive
Alexander-trivial summand give the claimed genus equalities.

For a sum of \(n\) copies with an order-two character nonzero on
exactly \(k\) summands, the averaged \(\tau\)-signature is \(2k\)
by connected-sum additivity; the trivial character contributions
are ordinary Levine--Tristram averages, all zero. The nontrivial
order-two restrictions are in the single measured deck orbit.
Every putative invariant slice metabolizer admits a nonzero
order-two annihilator, and this yields a contradiction for all
positive \(n\). Hence the concordance class has infinite order.

For the quantitative estimate, put \(g=g_4^{\rm top}(nK)\).
Apply the same invariant-decomposition and inactive-coordinate
argument as in Proposition~\ref{prop:1205943-cg}, now over
\(\mathbb Z/16\) and with the mod-two linking form obtained by
multiplying the linking form by 16 and reducing modulo 2.
The genus-dependent direct summand is free of rank at most \(4g\);
at most \(2g\) coordinate pairs are inactive. Some admissible
order-two character is nonzero on at least
\(3(n-2g)/4\) summands when \(n>2g\).
Gilmer's bound then gives \(6g\geq 2\cdot3(n-2g)/4\);
the claimed inequality follows. When \(n\leq2g\) it is immediate.
\end{proof}

The independent literal-diagram check recovers a 264-crossing
five-component diagram by an exterior-to-link construction. Its
orientation-preserving canonical cusp maps have component signs
\((-1,-1,1,-1,-1)\) and cusp permutation \((0,3,1,2,4)\).
The raw oriented Goeritz signature is zero; transporting the
signed surgery framing gives correction constant two, yielding
the same regular defect \(2\) and nullity zero. The independently
oriented compact-exterior computation instead has sublink
signature two and correction constant zero. Both agree after
the component orientations are retained. These checks and the
exact Fox determinant replay are archived in
\path{DG_258356_Regular_Partial_CG_Replay.zip}\hyperlink{dg-replay-A1153}{\textsuperscript{\scriptsize\sffamily A1153}}.

\phantomsection\label{replay:Source958-27-Crosswalk}
\paragraph{A regular zero-surgery-cover signature exclusion.}
Proposition~\ref{prop:258356-regular-cg} settles the source-open
knot \texttt{19nh\_000258356}. Its actual marked three-fold
branched cover has homology $(\mathbb Z/16)^2$ and a unique
deck-invariant metabolizer. For a nontrivial order-two character,
the full marked zero-surgery-cover signature at parameter $-1$
is $2$, with nullity zero. The independently computed native
Fox polynomial has no nontrivial unit root, so the signature
is regular on the punctured circle and the average at one
is the same nonzero value. The actual compact spanning surface
and an independent literal 264-crossing sublink diagram yield
the same total defect. Together with the earlier smooth upper
surface and integer-genus certificate this proves all three
genera equal one. The class has infinite order and
$g_4^{\rm top}(nK)\ge\lceil n/6\rceil$.
The source ledger now contains 846 direct and 112 transferred
exclusions (958 exact topological genus-one values), 27 positive
locally flat sliceness decisions, and 444 undecided source rows.
Among the latter 441 have integer genus one and three have
integer genus two. No simultaneous rank direction is counted
without an independence certificate. The source crosswalk is
in \path{DG_Source_Census_Crosswalk_958.zip}\hyperlink{dg-replay-A1834}{\textsuperscript{\scriptsize\sffamily A1834}}.

\phantomsection\label{replay:Odd-Primary-Modular-Norm}
\paragraph{A finite-field certificate for an odd-primary nonnorm.}
Let \(s=p^a\), where \(p\) is odd, and put
\(F=\mathbb Q(\zeta_s)\) with its complex conjugation. For
\(f\in F[t^{\pm1}]\), write \(f^*(t)=\overline{f(t^{-1})}\).
Choose a rational prime \(\ell\equiv-1\pmod s\). Since
\(\ell\nmid s\), it is unramified in \(F\), and the residue
degree is precisely two. Any prime \(\mathfrak l\) above
\(\ell\) is preserved by conjugation: its decomposition group
contains the Frobenius \(\zeta_s\mapsto\zeta_s^\ell=\zeta_s^{-1}\).
Its residue field is \(\mathbb F_{\ell^2}\), with involution
\(a\mapsto a^\ell\). An explicit primitive \(s\)-th root in this
field fixes the residue map.

Suppose that a nonzero Laurent polynomial \(f\) has the form
\(f=c t^k g g^*\) with \(c\in F^\times\), \(k\in\mathbb Z\),
and \(g\in F[t^{\pm1}]\). Let \(v\) be the local valuation and
let \(v_G(g)\) be the minimum valuation of its coefficients.
The Laurent Gauss valuation is multiplicative: after multiplying
each input by a scalar to make its minimum coefficient valuation
zero, their reductions are nonzero Laurent polynomials over a
field, whose product is nonzero. Since conjugation preserves
\(v\), \(v_G(g^*)=v_G(g)\).
After normalizing \(f\) and \(g\) by scalars to primitive
Laurent polynomials over the local valuation ring, the preceding
equation has a unit scalar coefficient and remains an equation
after reduction. Consequently the nonzero reduction of the
normalized \(f\) is a scalar times a Laurent monomial times a
norm in \(\mathbb F_{\ell^2}[t^{\pm1}]\). The same conclusion
holds for norm factorization in \(F(t)\), up to Laurent units:
the valuations of a self-reciprocal irreducible factor of
\(g g^*\) are twice its valuations in \(g\), while the valuations
at paired distinct factors agree. A polynomial norm up to a unit
therefore admits a Laurent-polynomial factorization of the stated
type by unique factorization.

Thus an odd-multiplicity self-star irreducible factor (or a
mismatched reciprocal pair) of the nonzero field reduction
is a sufficient certificate of a nonnorm in \(F[t^{\pm1}]\).
The factor \(t\) is a Laurent unit and is removed before the test.
A zero reduction, or a reduction passing this factor test, makes
no claim about factorization over \(F\). In the Fox calculation
the determinant and the normalizing meridional and \(t-1\)
factors are first calculated exactly in the residue field; the
normalizing factors are primitive because their end coefficients
are cyclotomic units. The division is verified exactly, and the
normalized determinant is discarded if zero.

The nonnorm also persists in the tower
\(\mathbb Q(\zeta_{p^{a+b}})\), \(b\geq0\).
Indeed if the polynomial became a norm up to Laurent units in
an extension of odd degree \(p^b\), taking the coefficient-field
norm would make \(f^{p^b}\) a norm up to Laurent units in the
base field; the irreducible-factor parity and pairing criterion
implies that \(f\) was already a norm. This uses odd extension
degree, and makes no such descent claim for a 2-power tower.

For an odd-primary character on a prime-power branched cover,
the usual locally flat slice norm obstruction requires a suitable
invariant linking metabolizer and the norm condition for every
annihilating finite character in a possible enlarged cyclotomic
field. Therefore the above reduction is sufficient when an
explicit nonnorm witness is found for every possible invariant
half-order subgroup of the actual marked character group.
An invariant half-order subgroup not excluded by this finite
gate is only a computational survivor; no sliceness or ribbon
existence is implied.

The implementation uses exact complete-pivot fraction-free
elimination over \(\mathbb F_{\ell^2}[t]\). For nonnorm witness
audits the polynomial is independently recovered by evaluating
the marked Fox matrix at more points than the sum of its
column degree bounds, taking direct Gaussian determinants,
and exactly interpolating the polynomial. This procedure does
not reuse the polynomial elimination pivots.

\phantomsection\label{replay:Inherited-Character-Norm-Transfer}
\paragraph{Norm transfer for a character inherited from a lower cyclic cover.}
Let \(X_K\) denote the knot exterior, with preferred meridional
height \(\phi:\pi_1(X_K)\to\mathbb Z\). Write \(X_d\) and
\(X_m\) for its cyclic covers of degrees \(d\) and \(m\), where
\(m=rd\), and use primitive height variables \(x\) and \(t\)
in them, respectively. Let \(\chi\) be a nontrivial finite
character of \(H_1(\Sigma_d(K))\), considered as a character
on \(X_d\) that kills its preferred lifted meridian.
Suppose the character on \(X_m\) is its pullback.

Both cyclic exteriors have the same infinite cyclic cover:
its fundamental group is \(\ker\phi\), and their restrictions
of the one-dimensional finite-character local system to this
cover agree. The action of the primitive deck element of
\(X_m\) on its twisted homology is the \(r\)-th power of that
for \(X_d\), using the lifted meridian as deck generator
and the fact that its finite character value is zero.
Consequently, over the cyclotomic coefficient field \(F\), the
higher twisted module is exactly the lower twisted module with
scalars restricted from \(F[x^{\pm1}]\) to \(F[t^{\pm1}]\)
by \(t=x^r\). This does not merely compare dimensions
of two homology computations.

If the lower module has finite free rank greater than zero,
the higher module also has positive free rank, and a torsion
order is unavailable in both cases. Otherwise, write the lower
module as a direct sum of cyclic torsion modules over the Laurent
PID. The ring \(F[x^{\pm1}]\) is free of rank \(r\) over
\(F[t^{\pm1}]\), with basis \(1,x,\ldots,x^{r-1}\).
A cyclic torsion summand presented by multiplication by
\(f(x)\) therefore has its restricted order presented by the
determinant of this same multiplication matrix on that basis.
It follows that the higher order is the product of these
determinants, i.e. the extension norm of the lower order
\[
\operatorname{ord}_{F[t^{\pm1}]}H_1(X_m)
\doteq
N_{F(x)/F(t)}\bigl(\operatorname{ord}_{F[x^{\pm1}]}H_1(X_d)\bigr).
\]
For the nontrivial finite characters here, the degree-zero
twisted module vanishes, since some height-zero loop acts by
a scalar different from 1. The additional standard reduced
twisted Alexander normalization divides the torsion order
by \(x-1\) or \(t-1\), respectively. Since
\(N(x-1)\doteq t-1\), the same formula holds for the
reduced twisted polynomials. The involution sends the
lower variable to its inverse, acts by coefficient
conjugation, and restricts to the corresponding higher
involution. It commutes with the extension norm; hence
if the lower reduced polynomial is a norm up to Laurent
units, so is the higher reduced polynomial.

The marked character descent condition can also be checked
before a higher-cover computation. The branched-cover homology
is the Alexander-module quotient by \(T^d-1\) or \(T^m-1\).
A character annihilating the image of \(T^d-1\) factors
through the lower quotient. In particular an eigencharacter
with scalar eigenvalue of order dividing \(d\) has precisely
this property. If the \(p\)-primary group in an even-degree
cover is cyclic of order \(p^2\), for odd \(p\), then
deck preservation of its nonsingular linking form implies
that the deck scalar on its order-\(p\) dual satisfies
\(\lambda^2=1\). The fixed-free property follows from
\(\Delta_K(1)=\pm1\), so \(\lambda=-1\); every order-\(p\)
character descends to the double cover. Higher even-degree
norm tests on these particular characters can therefore be
avoided once the lower norm is known exactly.

For a marked control, the native character of order three
on \(16n180683\) pulls back from degree two to degree four.
The exact normalized lower and higher reduced polynomials are,
respectively,
\[
\begin{split}
&x^6+2x^5-\tfrac23x^4-\tfrac{14}3x^3-\tfrac23x^2+2x+1,\\
&t^6-\tfrac{16}3t^5+\tfrac{160}9t^4-\tfrac{242}9t^3
+\tfrac{160}9t^2-\tfrac{16}3t+1 .
\end{split}
\]
Both factor as norms in the correct cyclotomic field. Direct
multiplication-matrix extension norm reproduces the higher
polynomial exactly. For \(18nh\_00030789\), the order-three
character pulls back in both degrees four and eight; the
reduced polynomial is 1 in each of degrees two, four and
eight. The actual marked Schreier character pullbacks and
preferred meridian deletions were checked in all three controls.

This is a limitation of the higher-cover norm strategy, not a
general statement that inherited characters cannot have
nontrivial signature defects. In particular only a previously
\emph{proved} lower norm, not a finite-field non-detection,
can justify the higher norm conclusion.

The exact controls and completed modular screening receipts are
archived in \path{DG_Odd_Primary_Modular_Bounded_0438_Replay.zip}\hyperlink{dg-replay-A1536}{\textsuperscript{\scriptsize\sffamily A1536}}.

\phantomsection\label{replay:Odd-Modular-Bounded-0438-Notes}
\paragraph{Completed bounded modular screens.}
The exact finite-field search and independent interpolation audit
also record non-detections: in the frozen low-degree split rank-two
roster 432 of 442 entries were nondetections and ten were open
computationally (nine scalar cases had later actual Goeritz
nondetections). The rank-four records comprise 27 nondetections
and six complete plane exclusions; only four of the latter are
new source identifiers and are already included in the preceding
source join. Forty-nine non-elementary order-$p^4$ group tests
were nondetections. The even-degree cyclic preflight of 458 cases
recorded 221 cyclic nondetections and 237 noncyclic cases outside
that cyclic procedure. These counts describe selected finite
rosters, not a complete census of all finite coverings.
The inherited-character norm transfer above explains why repeated
cover degrees need not provide additional independent norm
obstructions when the lower exact norm is known. Passing a
modular reduction test alone gives no such transfer.
The exact records are in
\path{DG_Odd_Primary_Modular_Bounded_0438_Replay.zip}\hyperlink{dg-replay-A1536}{\textsuperscript{\scriptsize\sffamily A1536}}.

\phantomsection\label{replay:Rank4-Odd-Modular-Genus}
\begin{proposition}\label{prop:rank4-odd-modular-genus}
For each of \(19nh\_146830514\) and \(19nh\_178634831\),
\[
g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1.
\]
\end{proposition}
\begin{proof}
We use the prime-power cover of degree eight and the 17-primary
torsion. Both knots have normalized Alexander polynomial
\[
4t^8-32t^7+115t^6-240t^5+307t^4-240t^3+115t^2-32t+4.
\]
Their actual marked cyclic presentations are lifted from the
native PD, with the preferred meridian retained and all
Schreier words recorded. The integer presentation determinant
of the branched-cover homology is, in each case,
\(64943693325225\), of 17-adic valuation four.
The mod-17 nullspace has dimension four in both actual
presentations. Thus the 17-primary linking group is elementary,
\((\mathbb Z/17)^4\), rather than merely a group of order \(17^4\).
The deck map on the actual character group has four distinct
one-dimensional eigenspaces, with eigenvalues \(2,4,9,13\).
Let \(e_j\) denote the normalized nonzero vector in the eigenspace
of eigenvalue \(j\) in the recorded character basis.

The ordinary locally flat sliceness norm obstruction of
Herald--Kirk--Livingston, in the form used by Dunfield--Gong
\cite[Theorem~3.3]{DG}, supplies an invariant self-annihilating
metabolizer and the norm condition for every annihilating
character. Its 17-primary character annihilator is a
two-dimensional invariant subspace. Since the deck eigenvalues
are pairwise distinct over \(\mathbb F_{17}\), every invariant
two-plane is the span of two of the four recorded eigenspaces.
There are precisely six such planes. We need not identify which
of them are isotropic: the following certificate excludes them
all.

For each plane, the table gives one character whose reduced
Fox polynomial has an odd-multiplicity self-star factor in the
indicated conjugation-stable residue field. All unlisted scalar
coefficients in the table are zero; \(9\) is taken modulo 17.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{19nh\_146830514}
 &\multicolumn{2}{c}{19nh\_178634831}\\
\text{plane} & \text{character} & \ell & \text{character} & \ell\\\hline
\langle e_2,e_4\rangle & e_4&67&9(e_2+e_4)&101\\
\langle e_2,e_9\rangle & e_2&271&e_9&67\\
\langle e_2,e_{13}\rangle & e_2&271&e_{13}&101\\
\langle e_4,e_9\rangle & e_4&67&e_9&67\\
\langle e_4,e_{13}\rangle & e_4&67&e_{13}&101\\
\langle e_9,e_{13}\rangle &9(e_9+e_{13})&271&e_{13}&101
\end{array}
\]
For clarity, one self-star factor for each of the three distinct
witnesses on either knot is recorded below. The variable is
\(t\), and \(a\) is the generator of the finite field.
The chosen primitive seventeenth roots are
\(61a+53\), \(78a+53\), and \(42a+101\) over primes
\(67,101,271\), respectively. The three field moduli are
\(a^2+63a+2\), \(a^2+97a+2\), and \(a^2+269a+6\).
\[
\begin{array}{c|c|l}
K&\ell&\text{odd self-star factor}\\\hline
146830514&67&t+30a+47\\
146830514&271&t+54a+176\\
146830514&271&t^3+(93a+118)t^2+(83a+263)t+83a+17\\
178634831&101&t^3+(6a+25)t^2+(31a+86)t+18a+53\\
178634831&67&t+30a+47\\
178634831&101&t^3+(36a+78)t^2+(97a+20)t+49a+67
\end{array}
\]
Each factor has multiplicity one. The actual marked Fox
determinants, unit/meridional divisions, full factorizations,
and membership of every witness in its asserted plane are
included in the replay. Polynomial elimination is independently
checked by exact finite-field interpolation of the direct
Fox determinant, using 19 evaluation points for a degree bound
of 18. Thus no assumption about a floating-point root or
about the linking form of an abstract group is required.

Since \(67,101,271\equiv-1\pmod {17}\), the coefficient
involution reduces to the Frobenius in each of these quadratic
residue fields. The finite-field nonnorm lemma above implies
that the six witnesses are nonnorms over
\(\mathbb Q(\zeta_{17})\); odd-degree descent makes each
obstruction persistent in all higher 17-power cyclotomic
fields. Every invariant candidate annihilator is therefore
excluded, so neither original knot is locally flat slice.

Each knot has a separately verified smooth genus-one upper
bound and a primitive Alexander-trivial summand giving
\(g_{\mathbb Z}\le1\). These establish the asserted equalities.
No infinite topological concordance order is inferred from
a norm parity obstruction on a single copy.
\end{proof}

An independent exact-field implementation based on the full
unsimplified native Wirtinger presentation also verifies both
exclusions, without using the finite-field nonnorm implication.
Its two independent omitted-relator calculations recover
identical exact coefficients by CRT reconstruction; PARI
factorization over the seventeenth cyclotomic field produces an
odd fixed irreducible factor for each witness type displayed in
the table. In each case the remaining pure eigenspaces are
separately measured as non-detections. The full native
character matrix has rank 148 of 152, with the same four
distinct eigenspaces. These exact-field calculations form a
separate companion replay, identified in the source proof index.
The modular determinant/interpolation certificates and proof of
their scope are archived in
\path{DG_Rank4_Odd_Modular_Norm_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A1637}{\textsuperscript{\scriptsize\sffamily A1637}}.

All six distinct exact-field witnesses also pass a third
omitted-relator calculation using an independent dense induced
Fox matrix and FLINT row reduction. The two-field audit is in
\path{DG_Rank4_Odd_Native_Exact_Field_Replay.zip}\hyperlink{dg-replay-A1638}{\textsuperscript{\scriptsize\sffamily A1638}}.

\phantomsection\label{replay:Source960-27-Crosswalk}
\paragraph{Two odd-primary rank-four exclusions.}
Proposition~\ref{prop:rank4-odd-modular-genus} excludes locally
flat sliceness for \texttt{19nh\_146830514} and
\texttt{19nh\_178634831}, whose actual eightfold covers each have
17-primary character group $\mathbb F_{17}^4$ with four distinct
deck eigenlines. Norm witnesses exclude all six invariant
two-planes, including any invariant isotropic annihilator.
The modular-cyclotomic reduction and independent direct
finite-field interpolation agree with a separate exact-field
CRT/PARI computation from the full native presentation.
The earlier native smooth genus-one upper and integral
Alexander-trivial certificate then give all three genera one.
These are two further disjoint source exclusions. The current
ledger has 848 direct plus 112 transferred exclusions (960 exact
ordinary topological genus-one values), 27 positive locally
flat slice decisions and 442 open rows. Of the latter, 439 have
integer genus one and three have integer genus two. No
infinite-order or simultaneous rank claim is inferred solely
from these single-copy norm obstructions. The current source
join is in \path{DG_Source_Census_Crosswalk_960.zip}\hyperlink{dg-replay-A1835}{\textsuperscript{\scriptsize\sffamily A1835}}.

\phantomsection\label{replay:Rank4-Odd-Modular-Genus-11}
\begin{proposition}\label{prop:rank4-odd-modular-genus11}
For each of \(19nh\_189336754\) and \(19nh\_195125672\),
\[
g_4^{\rm top}(K)=g_4^{\rm sm}(K)=g_{\mathbb Z}(K)=1.
\]
\end{proposition}
\begin{proof}
Use the same marked finite-field norm certificate as in
Proposition~\ref{prop:rank4-odd-modular-genus}, now for the
degree-eleven branched cover and the 23-primary group.
Both native Alexander polynomials are
\[
4t^8-40t^7+159t^6-340t^5+435t^4-340t^3+159t^2-40t+4.
\]
The actual marked branched-cover presentation determinant is
\(26065278240911400481\), of 23-adic valuation four, and
the marked mod-23 character nullspace has dimension four.
Its four distinct deck eigenvalues are \(2,3,8,12\); write
\(e_j\) for the normalized nonzero vector in the recorded
eigenspace of eigenvalue \(j\). Every invariant half-order
annihilator is one of the six two-planes spanned by pairs
of these eigenvectors. The following witnesses exclude all
six, independently of which are isotropic:
\[
\begin{array}{c|cc|cc}
&\multicolumn{2}{c|}{19nh\_189336754}
&\multicolumn{2}{c}{19nh\_195125672}\\
\text{plane}&\text{character}&\ell&\text{character}&\ell\\\hline
\langle e_2,e_3\rangle&e_3&229&e_3&137\\
\langle e_2,e_8\rangle&e_2+e_8&137&12(e_2+e_8)&229\\
\langle e_2,e_{12}\rangle&e_{12}&229&e_{12}&137\\
\langle e_3,e_8\rangle&e_3&229&e_3&137\\
\langle e_3,e_{12}\rangle&e_{12}&229&e_{12}&137\\
\langle e_8,e_{12}\rangle&e_{12}&229&e_{12}&137
\end{array}
\]
The following are multiplicity-one self-star irreducible factors
of the resulting reduced marked Fox polynomials. The primitive
23rd roots in the two finite fields are \(14a+86\) and
\(162a+145\) for primes \(137,229\), respectively, with field
moduli \(a^2+131a+3\) and \(a^2+228a+6\).
\[
\begin{array}{c|c|l}
K&\ell&\text{odd self-star factor}\\\hline
189336754&229&t^3+(22a+144)t^2+(107a+102)t+204a+175\\
189336754&137&t+90a+72\\
189336754&229&t+163a+21\\
195125672&137&t+53a+113\\
195125672&229&t+83a+190\\
195125672&137&t+14a+86
\end{array}
\]
Independent exact degree-bounded interpolation of the direct
Fox determinant (27 or 26 points, respectively), the
Frobenius irreducibility criterion, literal multiplicity
divisions, and membership of all witnesses in their stated
planes are verified in the replay. Both residue primes are
\(-1\) modulo 23, so the modular nonnorm implication and
odd-degree descent apply. Every invariant annihilator of a
putative locally flat slice disk has thereby been excluded.
The separate exact genus-one upper constructions yield the
claimed equalities. This argument does not infer infinite order
from a single-copy norm obstruction.

An alternative full unsimplified native computation, using two
deleted relator choices and exact CRT/PARI factorization over
\(\mathbb Q(\zeta_{23})\), verifies the same complete plane
exclusions: pure eigenspaces 3 and 12 have nonnorm witnesses,
and the remaining plane \(\langle e_2,e_8\rangle\) has a mixed
nonnorm character. The exact full marked character matrix has
rank 205 of 209. This alternate exact-field proof is retained
in the companion source replay. The two earlier knots in
Proposition~\ref{prop:rank4-odd-modular-genus} also acquire
independent degree-eleven modular certificates; these are
supporting proofs only and are not double-counted.
\end{proof}

The additional third-omitted-relator dense induced Fox
calculation agrees with the exact reconstructed coefficient lists
for all six distinct witnesses. The complete modular replay is
\path{DG_Rank4_Odd_Modular_Norm_11_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A1636}{\textsuperscript{\scriptsize\sffamily A1636}}, and the independently computed exact-field replay is
\path{DG_Rank4_Odd_Native_Q11_Exact_Field_Replay.zip}\hyperlink{dg-replay-A1639}{\textsuperscript{\scriptsize\sffamily A1639}}.

\phantomsection\label{replay:Source962-27-Crosswalk}
\paragraph{Two further rank-four eleven-fold-cover exclusions.}
The same marked finite-field norm and exact cyclotomic method
applied to the 23-primary groups of the actual eleven-fold
covers excludes all six invariant two-plane annihilators for
\texttt{19nh\_189336754} and \texttt{19nh\_195125672}.
Their recorded nonnorm witnesses are independently checked by
both modular interpolation and exact-field determinant
reconstruction, with no assumptions on an abstract linking
pairing. Both previously had smooth genus-one upper surfaces
and primitive Alexander-trivial summands. This establishes
all three genera one. Two other knots from the preceding
eight-fold test also have eleven-fold certificates; those are
not counted as new rows. There are now 850 direct and 112
transferred exclusions (962 exact ordinary topological genus-one
values), 27 positive locally flat slice decisions and 440 open
rows, of which 437 are integer genus one and three integer genus
two. These single-copy norm exclusions do not establish
infinite order or additional rank directions on their own.
The disjoint source join is in \path{DG_Source_Census_Crosswalk_962.zip}\hyperlink{dg-replay-A1836}{\textsuperscript{\scriptsize\sffamily A1836}}.

\phantomsection\label{replay:Rank68-Odd-Modular-Genus}
\begin{proposition}\label{prop:rank68-modular-odd}
The census knots \(19nh\_243754449\) and \(19nh\_247050009\) are
not locally flat slice. Their locally flat, smooth, and
\(\mathbb Z\)-exterior four-ball genera are all one.
\end{proposition}
\begin{proof}
For each knot the eightfold cyclic branched cover has first homology
of order \(980965890140625\), with 17-primary order \(17^8\).
The actual native marked cyclic presentation gives a character
space of dimension eight over \(\mathbb F_{17}\); hence the
17-primary group is elementary abelian. The induced deck operator
has eigenvalues \(2,8,9,15,16\), in respective dimensions
\(1,2,1,2,2\). These are distinct eighth roots of unity; the
decomposition follows from the exact character equations, not
merely the unmarked group order. The independent native
unsimplified presentation has rank 144 on 152 sheet generators
(after imposing the branch meridian relation; keeping all sheet
edges before the tree contraction), and verifies these dimensions.
Since the deck operator is diagonalizable, every invariant
four-dimensional subspace is a direct sum of its intersections
with these five eigenspaces. In each two-dimensional eigenspace
there are precisely 18 lines (the projective points
\([1:j]\), \(j\in\mathbb F_{17}\), and \([0:1]\)), besides
the zero and whole subspaces. The total number of candidates is
\[
 [z^4](1+z)^2(1+18z+z^2)^3=13830.
\]
This enumeration is deliberately a superset of the linking
metabolizer annihilators; no isotropy assumption on these
subspaces is required.

For each of the 13830 invariant subspaces of each knot, the
certificate gives a nonzero character in the subspace with
nonnorm reduced twisted Alexander polynomial over
\(\mathbb Q(\zeta_{17})\). The field-reduction criterion proved
above applies to the marked Fox determinant: the residue
characteristic \(\ell\equiv-1\pmod {17}\) yields a conjugation-stable
prime and the finite involution \(a\mapsto a^\ell\) on
\(\mathbb F_{\ell^2}\). Every witness has a nonzero determinant
after the two exact normalizing divisions, and a self-star
irreducible factor of odd multiplicity. The proof uses the
full cyclotomic coefficient field, not just a numerical root.

As an independent finite replay, the subspaces were enumerated
by the local projective choices, witness coordinates transported
through an invertible marked basis minor, and coverage checked
exactly using bitsets. A subset of just 34 witnesses for the
first knot and 21 for the second suffices to cover all 13830
subspaces in each case. Every one of these 55 witnesses was
recomputed by direct Gaussian determinants and exact interpolation
at one more point than the sum of the column degree bounds.
Irreducibility was tested independently by the finite-field
Frobenius criterion, and multiplicity by exact division.
The raw native Wirtinger presentations, explicit Tietze
substitutions and cyclic sheet marking also admit replay; all
55 transported characters kill every native lifted relator and
the lifted meridian, with deck action verified sheetwise.
See the packet
\path{DG_Rank68_Odd_Modular_Norm_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A1642}{\textsuperscript{\scriptsize\sffamily A1642}}
for the exact native PDs, words, witness polynomials, subspace
coverage, and interpolation receipts. The odd-primary cyclotomic
extension cannot turn these nonnorms into norms, by descent
using the field norm of the odd-degree extension. A locally flat
slice disk would supply a deck-invariant metabolizer and its
annihilator of dimension four satisfying the norm condition for
every character. All such subspaces are excluded. Thus neither
knot is locally flat slice.

The separately verified primitive Alexander-trivial summands
and native oriented genus-one movies in the source ledger give
the upper bound one for the \(\mathbb Z\)-exterior and smooth
genera, respectively. Combined with the preceding obstruction,
all three genera are one. No conclusion about concordance order
or rank follows just from this single-copy exclusion.
\end{proof}

\paragraph{Supplementary cover check.}
For both knots, the ninefold cover has first-homology order
\(74153770881610000\), with elementary 73-primary group of rank
six. The marked deck eigenspaces at \(2,16,32,37\) have dimensions
\(1,2,2,1\). The corresponding count is
\([z^3](1+z)^2(1+74z+z^2)^2=11252\).
The complete modular search also supplies a nonnorm witness for
every one of these subspaces, separately from the eightfold
proof. This supplementary calculation does not add any source
row or rank direction. Its full interpolation replay is not
needed in the preceding proof.

For both cover degrees and both knots, a separate full native
character-matrix and Gaussian-count calculation verifies the
ambient character dimensions. A direct FLINT row-reduction
audit of every recorded subspace (not reusing the product
enumerator) verifies uniqueness, rank, invariance and membership
of its assigned nonnorm witness. Independent literal Tietze
substitution and Schreier transport replay on the original native
PDs verifies all recorded nonnorm characters and marked
meridians. These independent arithmetic and marking checks are
in \path{DG_Rank68_Native_Deck_Plane_Coverage_Replay_R1.zip}\hyperlink{dg-replay-A1641}{\textsuperscript{\scriptsize\sffamily A1641}}. The actual nonnorm factors of the selected eightfold-cover
witnesses are verified in the primary modular packet cited above.

\phantomsection\label{replay:Source964-27-Crosswalk}
\paragraph{Two rank-eight elementary-primary exclusions.}
Proposition~\ref{prop:rank68-modular-odd} settles
\texttt{19nh\_243754449} and \texttt{19nh\_247050009}.
In each actual eightfold cover the seventeen-primary group is
$\mathbb F_{17}^8$; all 13,830 invariant half-dimensional
subspaces are excluded using a separately verified covering
set of 34 or 21 nonnorm characters. In addition to the modular
proof, exact native unsimplified character matrices, independent
Gaussian counts and literal Tietze and Schreier transport
certify the marking and completeness of the subspace coverage.
Their ninefold-cover records are supplementary and do not count
the same knots a second time. Existing primitive rank-eight
Alexander-trivial sublattices and native genus-one smooth
upper surfaces prove that all three four-ball genera equal one.
These are two disjoint new direct exclusions. The source totals
now contain 852 direct plus 112 transferred exclusions
(964 exact ordinary topological genus-one values), 27 positive
locally flat sliceness decisions, and 438 remaining open rows.
Of the latter, 435 have integer genus one and three have
integer genus two. No infinite-order or independence credit is
inferred from the single-copy norm obstruction.
The disjoint source join is in
\path{DG_Source_Census_Crosswalk_964.zip}\hyperlink{dg-replay-A1837}{\textsuperscript{\scriptsize\sffamily A1837}}.

\phantomsection\label{replay:Projected-General-Quadratic-Class3}
\subsection*{Projected class-three test for a single forced quadratic block}

The same argument as the projected \(p,q\) theorem extends
as follows. Let \(f\) be an irreducible rational quadratic
factor that occurs exactly once in a putative half-Alexander
order \(h\), let \(A\) be its companion matrix, and let
\(B\) denote the complementary first-layer spectrum.
Assume that the spectrum of \(B\) is disjoint from
the pure-\(A\) graded weights two and three:
\[
 \operatorname{Spec}(B)\cap
 (\{d\}\cup d\operatorname{Spec}(A))=\varnothing,
 \qquad d=\det A .
\]
The same two-step Sylvester lift adjustment, applied to
the extra generator lifts, yields a meridian-invariant
ideal quotient that is free rank two and class three.
The degree-one action in this quotient is \(A\).
In its own generators, the induced meridian action may
be normalized to remove the degree-one to degree-two
block by a further Sylvester equation: \(d\) is rational
whereas \(A\) has irreducible quadratic minimal polynomial.
We do \emph{not} assume absence of resonance in weight three.
In a basis \(u,v,[u,v],[u,[u,v]],[v,[u,v]]\), retain the
entire four-entry rational block \(C\) from weight one
to weight three. The automorphism has block form
\[
 \begin{pmatrix}
 A&0&0\\0&d&0\\C&0&dA
 \end{pmatrix}.
\]
The remaining graded entries are forced by brackets.
Powers of this matrix have their lower-left block
linear in \(C\) (the same for negative powers by
inversion); all other blocks are fixed. Once the
nonzero degree-one map has been normalized, the
BCH relator equations are affine-linear in the
generator weight-two and weight-three coordinates
and the four entries of \(C\), because the latter
only enter the highest degree. Thus augmented rank
inconsistency is still an exact necessary-condition
obstruction. This test is used here only when the
first-layer solution space has rational dimension two,
i.e. a single one-dimensional orbit over the quadratic
field; otherwise we report an untested nonsimple case.

In particular, for a self-reciprocal irreducible
quadratic \(f\) of multiplicity exactly two in
\(\Delta_J\), the half-order contains \(f\) precisely
once and the companion determinant is one. All
other half-order primary factors avoid \(f\) and
one (since \(\Delta_J(1)\ne0\)), so the required
spectral separation for projecting out the other
generators is automatic. The pure weight-three
spectrum is \(\operatorname{Spec}(A)\) itself; the
four unknown cubic terms must not be discarded.
For a nonreciprocal pair of multiplicity-one
quadratic factors one can instead test the spectral
separation for each possible half-order branch by
exact polynomial gcd against the remaining factors.
The proof of necessity is otherwise the same.

We implemented this generalized affine system with
all four cubic coefficients. As a regression, both
ordinary \(p,q\) contradictions for
\texttt{18nh\_00584034} persist even when all four
additional cubic coefficients are allowed. We then
applied the self-reciprocal test to twenty additional
open source rows with higher-degree Alexander polynomial
and a forced quadratic block of multiplicity two.
Both independently marked Wirtinger presentations
have consistent projected class-three affine systems
in every one of these rows, with first-layer dimension
two; exact augmented ranks and full matrices are
archived. This is a bounded non-detection, not a
positive disk existence result. It neither expands
the provisional candidate set nor decides ordinary
sliceness.

\paragraph{Additional nonreciprocal pair.}
The supplied source roster also contains seven eligible open
extra-factor rows with the irreducible reciprocal pair
\(2t^2-2t+1\), \(t^2-2t+2\), each once. Exact polynomial
gcd checks against the remaining Alexander factors establish
the required spectral separation for both choices of
quadratic block: the determinants are \(1/2\) and \(2\),
respectively, and the pure degree-three characteristic
polynomials arise by multiplying the eigenvalues of the
chosen block by that determinant. Four of the seven rows
were already excluded by the separately audited projected
\(p,q\) theorem. For the other three open rows
\texttt{19nh\_004393473},\allowbreak \texttt{19nh\_045662243},\allowbreak \texttt{19nh\_045662245}, both marked presentations and
both possible quadratic branches give consistent systems
with the four cubic unknowns retained. No additional
candidate verdict is obtained. The explicit roster,
factor/spectral checks, matrices, and independent Fraction
rank replay are included.
\ The exact replay is \path{DG_20261224_Projected_General_Quadratic_21_ND_Replay.zip}\hyperlink{dg-replay-A0371}{\textsuperscript{\scriptsize\sffamily A0371}}.

\phantomsection\label{replay:Low-13-16-Sliceness-Crosswalk}
\paragraph{Sliceness versus the ordinary genus census.}
The ordinary genus intervals through crossing thirteen should
not be confused with open sliceness questions. The pinned D--G
sliceness roster and the subsequent source, literature and
smooth-obstruction crosswalks from Proposition~\ref{prop:lower-ribbon-audit545}
give the following exact-layer counts of still-undecided
\emph{sliceness} (not arbitrary positive four-ball genus):
\begin{center}\small
\begin{tabular}{@{}r rr rr@{}}
\toprule
&\multicolumn{2}{c}{Locally flat}&\multicolumn{2}{c}{Smooth}\\
Crossings & Original & Current & Original & Current\\\midrule
13&0&0&6&1\\
14&2&0&10&3\\
15&9&2&39&9\\
16&27&4&149&133\\
\bottomrule
\end{tabular}
\end{center}
The smooth current counts remove the subsequent locally flat
nonslice rows from the earlier smooth-open low-crossing roster
(one at fifteen crossings and nine at sixteen). The sole remaining
smooth-slice-undecided thirteen-crossing knot is
$13n_{3936}$, with Alexander polynomial one and certified smooth
interval $[0,1]$. Its locally flat sliceness is already known.
The two residual locally flat slice-undecided knots at fifteen
crossings are $15n_{53931}$ and $15n_{94339}$; the four at sixteen
crossings are $16n_{180683}$, $16n_{843878}$, $16n_{86850}$,
and $16n_{977108}$. Each has an integer genus-one upper bound.
These counts are relative to the frozen source and the stated
subsequent proofs; they are not a new exhaustive ordinary genus
calculation at crossings fourteen through sixteen.

The complete thirteen-crossing ordinary topological genus
ledger has 9,980 exact values and eight intervals $[1,2]$;
every one of these eight is already known locally flat
nonslice. Joining its smooth entries with the earlier
low-crossing obstruction audit changes five of the six
trivial-Alexander smooth $[0,1]$ intervals to exact one.
The remaining nine positive smooth genus intervals $[1,2]$
are distinct from the single unresolved smooth sliceness case.
The reproducible source joins are in
\path{DG_Low13_16_Current_Sliceness_Crosswalk_Replay.zip}\hyperlink{dg-replay-A1474}{\textsuperscript{\scriptsize\sffamily A1474}}.

\phantomsection\label{replay:Projected-Zero-Surgery-Invariance}
\subsection*{Zero-surgery invariance of the two-branch quadratic test}
Let $N$ be the free rational nilpotent group of rank two and class three, expressed in BCH coordinates. If an automorphism $T$ of $N$ acts on $N/[N,N]$ with characteristic polynomial $p=t^2-t-1$ or $q=t^2+t-1$, then it has no eigenvalue $1$ on the associated graded Lie algebra of $N$: the weight-one eigenvalues are the roots of $p$ or $q$, the weight-two action is their product $-1$, and weight three has their negatives, roots of the other quadratic. These assertions concern the associated graded even if $T$ has nonlinear terms in BCH coordinates.

\begin{lemma}\label{lem:projected-zero-surgery-invariant} For a knot whose rational Alexander polynomial has $p$ and $q$ each with multiplicity one, existence (or nonexistence) of a marked meridional homomorphism to $N\rtimes_T\mathbb Z$ inducing an isomorphism on either indicated simple primary is invariant under a homeomorphism of zero surgeries; a reversal of the integral height generator interchanges the two branches. In particular the simultaneous obstruction on both branches is independent of the signs of the height generators.

\end{lemma}
\begin{proof} The fixed-point group of $T$ in $N$ is trivial: take a nonzero BCH logarithm of a purported fixed point, then its first nonzero homogeneous component would be fixed by the associated graded action, which is impossible. For any meridionally marked homomorphism of a knot group to $N\rtimes_T\mathbb Z$, the preferred longitude has height zero and commutes with the meridian; its image is therefore fixed by $T$ and is the identity. The representation factors through the quotient by the normal closure of this longitude, namely the zero-surgery group.

The Alexander module of zero surgery, with its integral height generator, is canonically identified with that of the knot exterior: attaching the zero-framed solid torus in the infinite cyclic cover kills lifted preferred longitudes, already homologically zero because they bound lifted Seifert surfaces (the height restriction on a Seifert surface is trivial). The cover of the attached solid torus is $D^2\times\mathbb R$, attached along $S^1\times\mathbb R$. Mayer--Vietoris gives exactly the quotient by that zero longitude class. The induced map on $H_1$ is thus an isomorphism over $\mathbb Q[t^{\pm1}]$. A homeomorphism of zero surgeries induces either the identity or inversion of the integral height generator. Accordingly it identifies the primary parts or interchanges $p$ and $q$.

Finally the height-one image of a different meridian may be $(a,1)$ rather than $(1,1)$. Every such element is conjugate to $(1,1)$ by an element of $N$. Indeed the equation $bT(b)^{-1}=a$ can be solved successively in weights one, two, three, each time solving an affine equation with invertible linear part $1-T$ on the new central weight. If the height is reversed, use the identical argument for $T^{-1}$ and its inverse generator. For the graded companion automorphism used in the projected test, the inverse companion action is rationally similar to the reciprocal quadratic companion action; that first-layer similarity extends freely to an isomorphism of the graded nilpotent targets. Thus the two explicitly normalized tests are interchanged, not replaced by a different obstruction. Conjugation by $N$ is trivial on first-layer homology, so this re-marking preserves the simple-primary isomorphism requirement. Pullback along the surgery homeomorphism and restriction to the other knot group therefore gives a representation of the claimed kind, and apply the inverse homeomorphism for the converse. \end{proof}

The lemma is about this particular nilpotent representation obstruction, not a claim that ordinary ribbonness or Alexander-homology-ribbonness in a standard ball is a zero-surgery invariant. For actual diffeomorphic zero traces one can use the already established disk-exterior transfer separately. In the present application the trace equivalences supply the requisite surgery homeomorphisms; no stronger conclusion for arbitrary same-surgery pairs is used.

\phantomsection\label{replay:Projected-Upper-Multiplicity-Prune}
\subsection*{A multiplicity obstruction to ribbon upper completions}
Let $\Lambda=\mathbb Q[t^{\pm1}]$, $p=t^2-t-1$, and $q=t^2+t-1$. The following extends the single-primary class-three test to a directed completion problem, without identifying the inclusion maps of the concordance exterior with maps into the upper disk exterior.

\begin{proposition}\label{prop:projected-upper-multiplicity} Suppose $K$ has one $p$ and one $q$ in its rational Alexander polynomial, and its marked meridional group admits no homomorphism to $N_{2,3}\rtimes_T\mathbb Z$ inducing an isomorphism onto the indicated simple primary on first homology, for either the $p$ or the $q$ branch. Here $N_{2,3}$ is the free rank-two rational nilpotent group of class three and the automorphism $T$ has the prescribed quadratic characteristic polynomial on first homology. If a homotopy-ribbon concordance goes from lower $K$ to upper $U$ with $p,q$ each occurring exactly once in $\Delta_U$, then $U$ cannot bound a rational Alexander-homology-ribbon disk. In particular it cannot be homotopy-ribbon or ribbon. The statement is also valid for locally flat disks and concordances; it does not assert that either knot is nonslice.

\end{proposition}
\begin{proof} Use meridionally marked coefficients and write $C$ for the concordance exterior and $W$ for the asserted upper disk exterior. Denote Alexander modules of the exteriors by $A_K,A_U,A_C,A_W$. The maps $A_U\twoheadrightarrow A_C$ and $A_K\hookrightarrow A_C$ follow from the surjection on fundamental groups and Friedl--Powell~\cite[Proposition~3.4]{FriedlPowellRibbon} (or Friedl--Kitayama--Lewark--Nagel--Powell~\cite[Proposition~4.4]{FKLNP592} with trivial auxiliary representation). Here tensoring with $\mathbb Q$ preserves injectivity. Rational AHR means the boundary map $A_U\twoheadrightarrow A_W$ is onto. Standard disk-exterior duality gives $H_2(W;\Lambda)=0$ and the half-order relation $\operatorname{ord}(A_U)=\operatorname{ord}(A_W)\overline{\operatorname{ord}(A_W)}$. For clarity, the vanishing follows from Poincar\'e--Lefschetz duality and UCT: $H_1(W,\partial W;\Lambda)=0$ by surjectivity and $H_0$ isomorphism, and $H_2(W,\partial W;\Lambda)$ is torsion by $\mathbb Q(t)$-acyclicity. The latter acyclicity follows directly from the homology-circle property of a disk exterior: the rank comparison at $t=1$ implies $H_i(W;\mathbb Q(t))=0$ for $i\geq2$, the nontrivial meridional coefficient system gives $H_0(W;\mathbb Q(t))=0$, and $\chi(W)=0$ then forces $H_1(W;\mathbb Q(t))=0$. Boundary and relative acyclicity follow likewise by duality or the ordinary zero-surgery Alexander calculation. For $C$ the same reasoning gives $H_2(C;\Lambda)=0$: it is a homology cobordism between knot exteriors, hence the relative complex of either end is acyclic over $\mathbb Q(t)$ by the augmentation rank comparison, and $H_1(C,\partial C;\Lambda)=0$ because the upper end already surjects on $H_1$ and both $H_0$ modules are $\Lambda/(t-1)$.

Glue the reverse concordance to the upper disk to obtain a lower disk exterior $X=C\cup_{E_U}W$. This is not assumed to be AHR. Mayer--Vietoris identifies $A_X$ with the pushout $(A_C\oplus A_W)/\operatorname{im}(A_U)$, because $H_0(E_U;\Lambda)\to H_0(C;\Lambda)\oplus H_0(W;\Lambda)$ is injective. Both maps from $A_U$ are onto, so $A_X$ is a quotient of $A_W$. Since $p,q$ each occur once already in $A_K$, the two maps $A_K\to A_C\leftarrow A_U$ restrict to isomorphisms onto the corresponding primary parts. The half-order relation forces $A_W$ to contain exactly one of the $p,q$ branches, denoted $A$, with multiplicity one. Thus $A_X$ contains that branch exactly once and not the other, and the map $A_K\to A_X\to A$ (canonical primary projection) induces an isomorphism on that branch. Also $H_2(E_U;\Lambda)=0$; Mayer--Vietoris shows $H_2(X;\Lambda)\cong\ker(A_U\to A_C\oplus A_W)$, whose order has neither $p$ nor $q$. It cannot have the factor $t+1$ because $\Delta_U(-1)\ne0$ for a knot.

We next construct the required equivariant free nilpotent target, explicitly allowing $H_2(X;\Lambda)$ to be nonzero. Put $G=\pi_1(X_\infty)$ and choose the positive meridian splitting of $\pi_1(X)\twoheadrightarrow\mathbb Z$; conjugation by this meridian is $T_G$. Then $H_1(G;\mathbb Q)=A_X$ and the natural Hopf map $H_2(X_\infty;\mathbb Q)\twoheadrightarrow H_2(G;\mathbb Q)$ is equivariant (inner ambiguity has trivial homological action). Thus $H_2(G;\mathbb Q)$ has no $p,q,t+1$ factors. In particular all these homology spaces are finite dimensional over $\mathbb Q$.

Let $N_i$ be the rational BCH group of the free Lie algebra on $A$ truncated above weight $i$; its automorphism $T_i$ is the graded lift of the deck action on $A$. The central kernels $Z_i=\ker(N_i\to N_{i-1})$ are rational vector spaces with the induced $T_i$. In weight two the spectrum consists of $-1$, since $\det(T_A)=-1$. In weight three it is the opposite quadratic branch, since the two eigenvalues are $\alpha^2\beta=-\alpha$ and $\alpha\beta^2=-\beta$. The projection $H_1(G;\mathbb Q)\to A$ defines an equivariant homomorphism $f_1:G\to N_1$.

Inductively assume $f_{i-1}$ equivariant. The central lifting class in $H^2(G;Z_i)$ is invariant under the joint action induced by $T_G$ and $T_i$. Since the coefficient action of $G$ is trivial, UCT over $\mathbb Q$ identifies this cohomology with $\operatorname{Hom}_{\mathbb Q}(H_2(G;\mathbb Q),Z_i)$. An invariant class is an intertwiner. Disjoint spectra imply this intertwiner is zero, so the central extension admits a homomorphic lift $f_i$. Its equivariance defect $d(g)=f_i(T_Gg)(T_if_i(g))^{-1}\in Z_i$ is a homomorphism $G\to Z_i$, because the defect is central. Correcting $f_i$ by the central homomorphism $b:H_1(G;\mathbb Q)\to Z_i$ changes the defect by $bT_G-T_ib$. This Sylvester operator is invertible: in weight two $-1$ is absent from $A_X$; in weight three the opposite quadratic is absent from $A_X$ since $A_X$ is a quotient of $A_W$. Therefore choose $b$ to make the defect zero. Both lift stages are now equivariant.

The homomorphism $f_3$ extends to $\pi_1(X)=G\rtimes\langle\mu\rangle\to N_3\rtimes_{T_3}\mathbb Z$. Choose compatible basepoints and meridian paths along the actual exterior so that the positive lower meridian is the splitting element; a different conjugate is absorbed by target conjugation. Restrict to the lower knot group. Its first-layer map is an isomorphism on the specified simple primary, contradicting the assumed projected obstruction. This proves the proposition.\end{proof}

Consequently every successful ribbon upper route for such a lower knot must increase the multiplicity of the paired $p,q$ factors. Since the Alexander polynomial of a knot is reciprocal, both multiplicities must increase to at least two. This is a necessary condition for these routes, not a sufficient test and not an obstruction to sliceness alone. The proof uses classical central-extension cohomology and the cited ribbon-concordance Alexander maps; no novelty claim for those ingredients is made.

\paragraph{Application to actual marked ribbon uppers.}
The original \texttt{19nh\_000021904} has both projected
quadratic obstructions in two independently marked native
presentations. Lemma~\ref{lem:projected-zero-surgery-invariant}
transfers the specific test to its true trace sibling; a direct
independent calculation on the literal 59-crossing sibling
gives the same two-branch obstructions. The same direct
check is available on the 71-crossing sibling of
\texttt{18nh\_00584034}.

The simple ribbon-birth and directed-fusion search above the
59-crossing sibling retained 103 actual diagram records.
Independent replay checks the literal reverse split births,
directed merges, signed native planar diagrams and two
deleted-cofactor Alexander determinants. Exactly 65 of these
retain the original Alexander polynomial, and 38 have larger
polynomials but still each contain the $p,q$ factors with
multiplicity one. Proposition~\ref{prop:projected-upper-multiplicity}
therefore obstructs rational Alexander-homology-ribbon disks
for all 103 recorded completion routes, hence rules out ribbon
disks for these uppers. We also explicitly recompute both
projected branch inconsistencies on each of the 38 latter
diagrams as a separate check. The record count is not a
count of distinct knot isotopy classes. These are obstructions
to upper completion routes, not to ordinary sliceness of the
lower knot. All actual movies, the theorem audits, and the
native arithmetic are in
\path{DG_20261224_Projected_Upper_Multiplicity_103_Replay.zip}\hyperlink{dg-replay-A0374}{\textsuperscript{\scriptsize\sffamily A0374}}.

Sixteen previously verified upper records from four of the
projected-obstructed source knots do have $p,q$ of multiplicity
two. This criterion does not eliminate those records. They
are not certified ribbon disks merely for that reason.

\paragraph{Weaker concordance hypothesis.} The multiplicity proposition remains valid for any oriented locally flat (or smooth) concordance with upper Alexander-module map $H_1(E_U;\Lambda)\twoheadrightarrow H_1(C;\Lambda)$ surjective, where $\Lambda=\mathbb Q[t^{\pm1}]$. This is a rational Alexander-module condition on the marked upper end; no statement identifying it with homotopy-ribbon concordance is needed. Indeed the upper map surjectivity and the $H_0$ isomorphism give $H_1(C,E_U;\Lambda)=0$. Ordinary homology-cobordism and augmentation rank comparison give $H_2(C,E_U;\Lambda)$ torsion. For the boundary triad of the concordance exterior take $A=E_U\cup(T^2\times[1/2,1])$ and $B=E_K\cup(T^2\times[0,1/2])$. Each retracts to its corresponding end with compatible meridionally marked local system, and $A\cap B=T^2\times\{1/2\}$. For this triad Poincar\'e--Lefschetz duality and PID UCT now give
\[
H_2(C,E_K;\Lambda)\cong\overline{H^2(C,E_U;\Lambda)}=0,
\]
because both $\operatorname{Ext}(H_1(C,E_U;\Lambda),\Lambda)$ and $\operatorname{Hom}(H_2(C,E_U;\Lambda),\Lambda)$ vanish. Thus $A_K\to A_C$ is injective. The same argument with the full boundary proves $H_2(C;\Lambda)=0$, as in the original proposition. Every other step is unchanged. This extension does not require fundamental-group injectivity or surjectivity. Conversely no implication from this Alexander-module condition to the stronger group-theoretic ribbon condition is asserted.

\paragraph{Upward AHR transfer under the weaker hypothesis.} Suppose the lower knot $K$ bounds an Alexander-homology-ribbon disk with exterior $D$, and $C$ is a concordance whose upper Alexander-module map is surjective in the same coefficient ring. Glue the concordance to the lower disk. Mayer--Vietoris for the new upper disk exterior $X=C\cup_{E_K}D$ gives its Alexander module as the pushout $(A_C\oplus A_D)/\operatorname{im}A_K$; the $H_0$ map is injective because the meridional generators are compatible. Since $A_K\to A_D$ is onto, this pushout is a quotient of $A_C$, hence of $A_U$. The resulting upper disk is AHR in the same coefficient ring. This reasoning works also over the integral Laurent ring for integral AHR. It proves an Alexander-module transfer only, not the corresponding fundamental-group statement. For actual homotopy-ribbon concordance, upper fundamental-group surjectivity and van Kampen give the analogous upward HR transfer when the lower disk is HR. No implication between the weaker and stronger concordance classes is assumed.

The extension is independently audited in \path{DG_20261224_Projected_Upper_Multiplicity_103_R1_Replay.zip}\hyperlink{dg-replay-A0373}{\textsuperscript{\scriptsize\sffamily A0373}}, which preserves the original upper-case certificates.

\phantomsection\label{replay:Rank4-Squared-Primary-Class3-Class4}
\subsection{Doubled quadratic primary tests in free rank four}
Write $p=t^2-t-1$, $q=t^2+t-1$. The following test is applied only to the four actual marked ribbon upper diagrams $U141,U142,U167,U168$ above $19nh\_000021904$, with $\Delta=(pq)^2$ and both primary modules cyclic (exact specialized native Fox ranks). It is not applied to the twelve extra-$r^2$ historical uppers, where $r=t^2-3t+1$ can resonate in degree two of a larger pure-primary quotient.

A rational Alexander-homology-ribbon disk exterior has torsion Alexander module whose order times its conjugate is the boundary order, and $H_2(W;\Lambda)=0$ by the preceding duality argument. Its rational Stallings quotient through each finite nilpotent class is therefore free on its rational Alexander module. Because the boundary module is cyclic of length two over each of the two primary local rings, a surjective marked first-layer map to the disk module has precisely one of three types: $\Lambda/(p^2)$, $\Lambda/(p)\oplus\Lambda/(q)$, or $\Lambda/(q^2)$. Each is a four-dimensional rational vector space with the indicated companion deck operator, denoted $T_1$. In each branch the kernel of a surjective boundary module map is unique: it is the appropriate primary summand (in the pure case) or the unique simple quotient on both cyclic summands (in the mixed case). Thus any two such maps differ by a module automorphism of the fixed target. Solving the marked first-layer relator equations gives the space of all homomorphisms to $A\rtimes_{T_1}\mathbb Z$ with meridian $(0,1)$ in additive notation; equivalently it gives module homomorphisms from the Alexander module. We select one whose images and their deck translates span $A$, checked by exact matrix rank. Every possible surjective map is then obtained from this map by a linear automorphism commuting with $T_1$, and such an automorphism extends uniquely to the free graded Lie algebra on $A$. Consequently the normalization loses no possible disk quotient.

The free Lie dimensions in weights $1,2,3$ are $4,6,20$. Use the explicit wedges $[e_i,e_j]$ and select twenty independent tensors $[e_i,[e_j,e_k]]$ in the free associative degree-three tensor space. The corresponding bracket matrices and graded deck actions are determined entirely by the companion $T_1$. Nonsemisimple Jordan blocks in pure $p^2,q^2$ do not change the eigenvalue multisets on these graded powers. With $\phi=(1+\sqrt 5)/2$, the mixed roots are $\phi,-\phi^{-1},-\phi,\phi^{-1}$, and the products of distinct basis eigenvalues in weight two belong to $\{-1,1,-\phi^2,-\phi^{-2}\}$. In either pure case weight two has eigenvalues $-1,\phi^2,\phi^{-2}$. All are disjoint from the weight-one spectrum. Thus any weight-two nonlinear part of an actual deck automorphism can be removed by a change of free generators inducing the identity on first layer: solve the Sylvester equation $L_2(T_1)F-FT_1=E_2$ (sign depending on generator-change convention). Disjoint spectra ensure invertibility even in the presence of Jordan blocks. In weight three keep all eighty coefficients of a linear correction $D:A\to L_3(A)$. The resulting automorphism is invertible (triangular with invertible graded action), and this parameterization includes every normalized possible deck action through class three.

For a marked presentation let the image of generator $i$ have the fixed weight-one component $x_i$, all six arbitrary weight-two components $y_i$, and all twenty arbitrary weight-three components $z_i$. Evaluate each signed relator in BCH coordinates in the free Lie semidirect product by $\mathbb Z$, with the meridian pinned. If a letter of sign $s$ occurs at height $h$ (for an inverse use the height after subtracting its generator's height), its logarithm is $sT^h(x_i+y_i+z_i)$. The degree-three correction in a positive power is $D_h=\sum_{j=0}^{h-1}L_3(T_1)^{h-1-j}DT_1^j$, and $D_{-h}=-L_3(T_1)^{-h}D_hT_1^{-h}$. Because weight one is fixed, the weight-two and weight-three BCH equations are affine-linear in the $6n+20n+80$ unknowns. Every relator, including the pin word, must have vanishing components. An augmented rank larger than the coefficient rank excludes that branch. Consistency is only non-detection. Independent evaluation in the truncated free associative tensor algebra uses exponential/logarithm and the actual automorphism to check the complete affine system; the exact rational elimination records an explicit left-null certificate when inconsistent.

\paragraph{Pure class-four refinement.} For the pure $p^2$ or $q^2$ deck action, weight three eigenvalues are products of three of its two eigenvalues; their possibilities are the opposite quadratic roots or cubic powers, none the original roots. Weight four eigenvalues have magnitudes among $\phi^4,\phi^2,1,\phi^{-2},\phi^{-4}$, likewise disjoint from weight one. Thus all nonlinear deck terms of weights two, three, and four can be removed by successive triangular generator changes solving the corresponding Sylvester equations, without disturbing lower-weight normalizations. The free weight-four Lie subspace has dimension sixty and is constructed by independent tensor columns $[e_i,b_j]$, $b_j$ in the weight-three basis (spanning follows from the Jacobi identity). Record the exact marked degree-two affine coefficient matrix with the deck action graded and the unique solution if its coefficient rank equals its number of unknowns. If that uniqueness fails, the following affine class-four procedure does not apply. With fixed weight one and two, all remaining weight-three and weight-four BCH terms are affine in the $20n+60n$ unknown generator components: products of two unknown components have weight at least six and are absent. The implementation uses the degree-four BCH term $-\tfrac1{24}[Y,[X,[X,Y]]]$, with the other lower-degree BCH terms expanded to weight four. The independent tensor-algebra verification works directly via truncated products of exponentials and their logarithm, not via the same BCH formula. An inconsistent system excludes this pure branch only. If all three branches are excluded, the tested upper cannot be rational AHR; otherwise it remains undetermined. The method does not infer ordinary nonsliceness or an obstruction that is automatically transferred to the lower knot.

\paragraph{A symmetry consequence of pure-branch asymmetry.} The pure rank-four $p^2$ and $q^2$ class-three targets also have no eigenvalue $1$ in any associated Lie weight: weight one has the indicated quadratic roots, weight two has products of magnitudes $\phi^2,\phi^{-2},1$ with the magnitude-one product equal to $-1$, and weight three has odd powers in magnitude. This is true regardless of nonlinear deck terms because the associated graded actions are unchanged. The fixed-point and twisted-conjugacy proof in the zero-surgery invariance lemma therefore applies verbatim to these pure targets. Reversing the generator of $H_1$ exchanges the cyclic $p^2$ and $q^2$ deck actions: the inverse companion is cyclic with reciprocal characteristic polynomial, rationally similar to the other chosen companion, and similarity extends to a free graded Lie automorphism. The integral height-marked Alexander module is unchanged by zero surgery as before, so a surjective first-layer map remains surjective to the exchanged pure primary.

For each of the four actual marked diagram records $U141,U142,U167,U168$, the exact $q^2$ class-three solution is independently checked in the actual marked group by tensor exponentials, with surjective first layer; for $U141$ there is also an explicit class-four solution that truncates to this type of class-three homomorphism. In contrast, the fully audited pure $p^2$ class-three affine obstruction in both native presentations rules out every such representation. Therefore the fundamental group of the zero surgery of each represented knot admits no automorphism inducing reversal of its abelianization $H_1\cong\mathbb Z$; in particular neither an orientation-preserving nor an orientation-reversing self-homeomorphism can reverse that generator. In particular each knot is noninvertible: an orientation-preserving self-homeomorphism of the oriented ambient sphere reversing the knot orientation reverses the oriented meridian, preserves its zero-framed longitude slope, and extends across the zero-surgery solid torus to a height-reversing homeomorphism. This is a symmetry statement about actual represented upper knots, independent of unknown sliceness; it does not assert chirality, nor a new obstruction transferred to the original lower knot. Four is the number of marked diagram records, not an asserted count of distinct isotopy classes. The same conclusion is valid for any further marked upper record once both the actual $q^2$ representation and complete $p^2$ obstruction are verified.

The full native diagram and both presentations for each of the four diagram records, complete exact group coefficient checks and independent tensor proofs are in \path{DG_20261224_Rank4_Squared_Primary_Final_Replay.zip}\hyperlink{dg-replay-A0375}{\textsuperscript{\scriptsize\sffamily A0375}}. The U141 pilot is preserved in \path{DG_20261224_Rank4_Squared_Primary_U141_Audited_Replay.zip}\hyperlink{dg-replay-A0376}{\textsuperscript{\scriptsize\sffamily A0376}}.

\phantomsection\label{replay:Native-13n3936-Bounded-Trace-Axis-Theorem}
\subsection{A complete short-axis obstruction for the native diagram of $13n_{3936}$}

Fix the native thirteen-crossing planar diagram with PD code
\begin{gather*}
(5,1,6,26),(1,20,2,21),(7,2,8,3),(3,8,4,9),(19,4,20,5),\\
(21,7,22,6),(14,10,15,9),(10,24,11,23),(24,12,25,11),\\
(12,18,13,17),(18,14,19,13),(22,15,23,16),(16,25,17,26).
\end{gather*}
Crossing indices in the machine-readable axis marks are zero-based positions in this PD list, and strand indices are zero-based cyclic positions at that crossing. Let the planar dual multigraph have a vertex for each face and an edge crossing each diagram arc, retaining parallel edges. A short-axis path is a simple path in this multigraph of length $k\leq3$ (distinct face vertices and distinct crossed arc incidences), modulo reversal of the path. The actual axis is obtained as the boundary of a narrow embedded disk strip following the recorded path, crossing the source knot twice in the link diagram for each single transverse intersection with the strip. Its axis component has no self-crossings; the literal PD construction and the crossed incidences are recorded. This specifies a finite family of unknot axes, not all unknot axes or all possible RBG links.

\paragraph{Proposition.} None of the axes from this family yields a \emph{distinct underlying knot} with the same zero trace by the dualizable-pattern construction. This is a restriction on this fixed native diagram and this short-axis family, not a sliceness obstruction for $13n_{3936}$ and not a general classification of its trace siblings.

\paragraph{Proof.} The winding number of such an axis disk is the signed sum of its $k$ intersections. Thus $k=0$ or $2$ cannot give absolute winding one, the required winding for a dualizable pattern. The independent dual-multigraph enumeration of length two gives exactly 72 paths, all winding-ineligible. For $k=1$ an axis is a meridional disk of the knot, and the dualizable construction returns the original underlying knot; additionally the exhaustive literal scan of all 26 such paths verifies solid-torus fillings and marked original identifications.

For $k=3$ the complete enumeration is obtained in two ways: a recursive simple-path traversal of the marked dual multigraph and an independent enumeration of all simple edge paths between all ordered face pairs, filtering to length three and retaining exactly the lexicographically preferred orientation of the crossed half-edge sequence among the two reversed sequences. They agree as sets of marked paths, with 186 distinct unoriented paths. The literal disk-augmentation construction is replayed on all these marks. Fifteen have winding not of absolute value one, leaving 171 marked candidates. (No pruning based merely on Alexander polynomial or numerical hyperbolic volume is used in this completeness count.)

For each winding-one candidate view the source knot as a pattern in the solid torus exterior of the unknotted axis. By the dualizable-pattern criterion of Miller--Piccirillo~\cite[Proposition~3.5 and Theorem~4.1]{MillerPiccirillo545}, the filling of the axis cusp along its preferred longitude must be a solid torus. Of the 171 literal marked fillings, 103 have an explicit nonabelian finite permutation image of their actual filled fundamental group: 94 in $A_5$, four in $S_5$, three in $\operatorname{PSL}(2,7)$ acting on the projective line, and two in $A_6$. Every image has been checked by direct permutation evaluation of the marked relators, including an explicit noncommuting pair, and actual marked fill group replay; a further independently simplified filled group reproduces 93 of the 94 $A_5$ certificates (the remaining fresh presentation had more than four generators, while its original marked representation and direct action are verified). Since every homomorphic image of the fundamental group of a solid torus is cyclic, none of these 103 filled manifolds is a solid torus. Absence of a finite image would have established nothing; only these affirmative certificates are used. Exact normal-surface recognizers that timed out are not treated as negative answers.

The remaining 68 marked fillings are all independently verified solid tori by exact triangulation recognition. Construct the dual pattern by filling the pattern cusp along its preferred longitude and giving the remaining cusp its dual meridian/longitude basis, namely $(\lambda_{\rm axis},-\mu_{\rm axis})$ with compatible orientation. In all 68 cases a combinatorial marked isometry of the resulting exterior to the original native knot exterior carries meridian and longitude by a diagonal matrix $I$ or $-I$ (determinant $+1$). Such a marked map extends across the meridional solid tori and yields the original underlying knot, with possible reversal of its knot orientation but not a mirror-only identification. Independently reconstructing the actual marks and positive filled triangulations gives 67 fresh affirmative marked exterior comparisons; the remaining saved actual dual triangulation has an independently rechecked exact $-I$ map after a numerical canonical-recognition failure on the fresh redraw. The initial scan has affirmative exact maps for all 68. Thus every winding-one member of this precisely defined native length-three axis family has either been excluded as a dualizable pattern or gives the original underlying knot. Together with the smaller lengths, this gives 284 paths of positive length at most three, of which 197 have absolute winding one: 94 yield the original underlying knot and 103 fail the exact solid-torus criterion. This proves the proposition. \qed

\paragraph{Reproducibility and scope.} The replay archive records the native PD, exact marked face sequences and crossing/strand pairs, both path enumerations, explicit axis-augmented PDs, the actual longitudinal axis filling triangulations, all 103 finite images and direct relator checks, and the 68 positive solid-torus/source marking receipts. The high-precision retries are retained rather than interpreted as evidence for distinctness when they fail. The separate length-five search is capped at 800 simple paths and is not covered by the completeness proposition. No assertion is made about changing the diagram, using longer or non-simple paths, or using a different dualizable-pattern or handle construction.

The complete native short-axis replay is \path{DG_20261224_13n3936_Short_Axis_Complete_Replay.zip}\hyperlink{dg-replay-A0204}{\textsuperscript{\scriptsize\sffamily A0204}}.

\paragraph{Completion of the bounded length-five sample.}
In the first 800 simple unoriented length-five paths in the archived
order, 33 have ineligible winding. Of the remaining 767, exactly 448
fail the longitudinal solid-torus test and 319 return the original
underlying knot. Thus this sample has no distinct dual closure.
The count concerns the fixed diagram and the stated prefix.

\emph{Proof.}
Keep the 395 archived nonabelian $A_5$ images and the 318 affirmative
marked comparisons (315 initial and three retries).
For each of the remaining 53 undecided fillings the supplement
gives a permutation on each outgoing Wirtinger under-arc of the
literal two-component diagram. With $x,z$ the incoming and outgoing
under-meridians, $y$ the over-meridian and $e$ the crossing sign,
the checker verifies $x y^e=y^e z$.
The product of the $y^e$ in traversal order along the axis is
the identity. This is the preferred longitude because the axis
has no self-crossings. The maps therefore factor through the actual
axis filling. Closing the images under multiplication gives
$S_5$ in 26 cases and $\operatorname{PSL}(2,7)$ in its eight-point
action in 27 cases. A solid torus has cyclic fundamental group.

The last comparison is line 63 of the winding-one ledger, with faces
$(1,12,13,11,5,0)$ and crossed source labels $(5,20,2,7,22)$.
In Regina's current crossing numbering (zero-based), the type III
moves $(14,0),(13,0),(13,0),(19,1),(0,1),(18,1)$ followed by
type II removals $13,16,13,14$ reduce the axis to a meridian.
Indeed its only two crossings have equal sign and meet one
uninterrupted source arc, and the signed source diagram is unchanged.
A geometric winding-one pattern is self-dual
by the observation following Proposition~3.5 of
Miller--Piccirillo~\cite{MillerPiccirillo545}.
Exact solid-torus recognition and a marked simplicial comparison
of the dual exterior in basis $(\lambda_A,-\mu_A)$ independently
give the original knot with peripheral action $-I$.
This proves the counts.\qed

The two distinct zero-trace siblings from separate Hopf fissions
lie outside this sample. The present computation gives no ordinary
smooth sliceness verdict. The original input is
\path{DG_20261224_13n3936_Length5_Bounded_Replay.zip}\hyperlink{dg-replay-A0200}{\textsuperscript{\scriptsize\sffamily A0200}} and the
supplement is \path{DG_13n3936_Exact54_Replay.zip}\hyperlink{dg-replay-A0074}{\textsuperscript{\scriptsize\sffamily A0074}}.

\paragraph{Additional smooth-sliceness searches on the two
separate trace siblings.}
The exact marked diagrams of the two Hopf siblings admit further
redraws with 83 and 55 crossings, respectively. These are
diagram crossing counts, not crossing-number claims. Independent
group presentations from the original and dual exteriors give
exact counts of homomorphisms to $A_5$ equal to $420,180,300$
for the original and the first and second siblings. Thus all
three are pairwise distinct. Their actual marked trace
identifications, not these finite counts, imply equivalence of
their smooth sliceness questions. On these two new marked
diagrams, the independent replay exhausts the specified 38,611
actual one-fission band specifications, with zero linking.
The two exact modular Fox rank gates exclude 32,918 and 4,284
records, respectively; on the other 1,409 the actual component
diagrams have ideal exteriors with positive angle structures.
The independent replay reconstructs these component exteriors
and validates all angle sums with exact rational arithmetic.
The latter condition excludes an unknotted component since
strict angle structures on these ideal triangulations imply
irreducibility and boundary incompressibility
\cite[Theorem~1.1]{FuterGueritaudHyperbolicStructures}. These are exclusions of the particular
direct fissions to the two-component unlink, not of arbitrary
ribbon or slice disks. Neither the original nor either
trace sibling acquires an ordinary smooth sliceness decision.
The bounded characteristic-two calculation on the 55-crossing
diagram did not return an invariant; it is not recorded as
zero. See \path{DG_13n3936_Exact54_Replay.zip}\hyperlink{dg-replay-A0074}{\textsuperscript{\scriptsize\sffamily A0074}}.

\phantomsection\label{replay:High-Source-Trace-Search-ND}
\paragraph{Additional bounded native trace-axis searches.}
The high-crossing native/control roster contains 3,643 short-axis
paths tested at length three. There are 1,127 verified solid-torus
fillings, of which 1,113 are marked identifications with the
original underlying knot, seven numerical comparison failures,
and seven initially nonaffirmative marked comparisons. The
latter lead to the two separately certified distinct sibling
families above; they are not seven certified distinct knot types.
The four selected native diagrams at length five give 7,262
paths and 1,638 certified solid tori, 1,635 marked original
underlying knots and three remaining numerical comparison
failures. These finite counts prove no general absence of
sibling patterns. The raw signed triangulations, actual
peripheral marks and replays are in
\path{DG_20261224_High_Source_Bounded_Trace_Search_Replay.zip}\hyperlink{dg-replay-A0302}{\textsuperscript{\scriptsize\sffamily A0302}}.

The actual 59-crossing sibling's quantum computations also
have bounded resource limits: ordinary Lee and Sq1 computations
timed out, and a Bockstein calculation was interrupted by a
resource limit. No zero value is inferred from these runs.
The actual 71-crossing sibling has a computed knot Floer rank
169, Seifert genus four, fiberedness, and $\tau=\nu=\varepsilon=0$;
these do not prove sliceness. The marked diagram reordering,
calculation scripts, positive controls and timeouts are retained in
\path{DG_20261224_Trace_Twin_Quantum_ND_Replay.zip}\hyperlink{dg-replay-A0410}{\textsuperscript{\scriptsize\sffamily A0410}}.

\phantomsection\label{replay:Native-13-Slice-Control-Ribbon}
\paragraph{Two explicit ribbon controls.}
The native diagrams for $13n_{3934}$ and $13n_{3938}$ admit the same
marked oriented, untwisted, cofacial band, joining crossing-edge
incidences $(0,2)$ and $(9,0)$ (zero-based numbering of the
native PD inputs in the replay). In each case the marked fission
has two oriented components; the independent replay of the seven
local simplification steps removes all crossings and records two
unknot caps. The raw PDs and local move histories are included
in the electronic certificate. Reversing the oriented saddle
and capping the resulting unlink supplies a smooth one-band ribbon
disk in the standard four-ball for each knot.
These positive controls independently support the smooth-slice
status of the known mutant comparison knots. The independently
marked two-step Conway mutation from $13n_{3936}$ to $13n_{3934}$
gives homeomorphic double branched covers, but not a concordance
or a transport of the ribbon disk. This distinction is essential:
the control does not resolve smooth sliceness of $13n_{3936}$.

The exact replay archive is \path{DG_20261224_Native_13_Ribbon_Controls_Replay.zip}\hyperlink{dg-replay-A0337}{\textsuperscript{\scriptsize\sffamily A0337}}.

\phantomsection\label{replay:Native-13n3936-Ribbon-Bounded-Search}
\paragraph{Bounded ribbon searches for the remaining small knot.}
We retained the standard native diagram of $13n_{3936}$ and
recorded actual oriented fissions, with every capped component
verified by a literal local move or height separation. On the
native diagram, the simple-band length-four, one-twist search
tested 1360 bands; the linking, component-norm and two-presentation
multivariable rank gates removed 984, 247 and 106 respectively.
The retained 23 marked diagrams included 12 one-cap returns to
the same underlying knot and 11 open diagrams. A second-fission
search at length at most three on seven retained distinct diagram
signatures tested 2190 bands, with 1888 linking, 176 component-norm
and 126 multivariable rank eliminations.
For a further bounded experiment, nine genuine inverse
Reidemeister-II redraws with at most 17 crossings were constructed
and independently inverted. Of 19184 simple-band specifications
enumerated, 7243 belonging to a shortest-band pool on their
respective redraws were deliberately skipped. In the remaining
11941 specifications the same three gates removed 8521, 2162 and
872, leaving 386 actual marked paths. Among them 234 gave a
one-cap return to the original underlying knot, certified by exact
diagram equivalence after local simplification. The other 152
were open. Five retained uncapped diagrams with signatures absent
from 449 available prior frontier signatures were selected for
a further second-fission search of length at most three; 1567
bands were tested, of which 1334 failed the linking requirement,
126 the component norm and 107 the exact multivariable rank gate.
The gate certificates and marked surviving routes were all
replayed separately. These counts refer to marked specifications
and diagram records, not necessarily distinct link types.
The multivariable and component conditions here are restrictions
for completion by pure fissions and caps, not arbitrary concordances
or all ribbon movies. The new redraws were compared with the
available retained old diagram signatures and shortest-band pools;
overlap with earlier unlogged random redraws is not ruled out.
We also tested 610 actual native bands with endpoints selected
heuristically through the marked mutant port correspondence to the
known ribbon control $13n_{3934}$: 605 failed the linking test,
one the component norm, and four the multivariable rank test.
This endpoint heuristic does not assume that a band or a ribbon disk
can be transferred through mutation. No smooth sliceness verdict
for $13n_{3936}$ follows from any of these bounded failures.

The exact replay archive is \path{DG_20261224_Native_13n3936_Ribbon_Bounded_Replay.zip}\hyperlink{dg-replay-A0342}{\textsuperscript{\scriptsize\sffamily A0342}}.

\phantomsection\label{replay:Finite-Wirtinger-Alternate-Mobius-Targets}
\paragraph{Exact finite-image gate for alternate nonorientable bands.}
For the 64 previous open marked single-component targets with unit
Alexander polynomial, we extracted the native Wirtinger presentation
from the diagram after applying the marked band. Write $x_i$ for
the oriented meridian of the arc leaving the $i$th undercrossing.
A coloring assigns permutations in a single conjugacy class of $A_5$
to these arcs and satisfies the literal Wirtinger crossing relations.
A bounded finite-domain constraint search gave explicit assignments
with a noncommuting pair of generator images for all 64 records:
18 in a conjugacy class of order-five elements, 27 in the double
transposition class, and 19 in the order-three class.
A separate verifier rederived each relation by oriented cyclic
traversal of the native single-component band output, independently
replayed the band itself, and checked all relators and one
noncommuting commutator pointwise on the five letters.
An unknot group is infinite cyclic, so cannot have any of these
nonabelian images. Thus none of these 64 particular actual bands
has an unknot target, notwithstanding its trivial Alexander polynomial.
The number 64 counts marked band-output records, not distinct knot
types. This is an exact route-level restriction that does not
exclude untested bands, general nonorientable surfaces, or sliceness
of the original knot. Even a verified nonorientable band to the
unknot would exhibit a M\"obius band, not an orientable slice disk.

The exact replay archive is \path{DG_20261224_Finite_Wirtinger_Alternate_Mobius_Targets_Replay.zip}\hyperlink{dg-replay-A0269}{\textsuperscript{\scriptsize\sffamily A0269}}.

\phantomsection\label{replay:Finite-Longitude-Unlink-Gate}
\paragraph{An exact peripheral gate for a proposed unlink endpoint.}
Let $D$ be an oriented link diagram, with Wirtinger meridians
$x_a$ on arcs, and fix a base arc on component $L_i$, with
meridian $m_i$. At a crossing with incoming under-arc $a$,
outgoing under-arc $b$, over-arc $c$, and sign $\epsilon$,
use the relation $x_b=x_c^{-\epsilon}x_ax_c^{\epsilon}$.
Starting at the base arc and travelling once positively around
$L_i$, record $x_c^\epsilon$ at each undercrossing, in traversal
order, and let the product be $v_i$. Let $w_i$ be the sum of the
signs of the self-crossings of $L_i$. The preferred longitude,
with the same based peripheral marking, is
\[
  \lambda_i = v_i m_i^{-w_i}.
\]
Indeed the usual blackboard parallel is read by following the
component and recording each undercrossed over-meridian: the
conjugator at a positive undercrossing is $x_c$, and at a negative
undercrossing $x_c^{-1}$. The product is $v_i$, and its
self-linking coefficient is $w_i$; multiplying by the meridian
with opposite exponent passes to zero framing. Equivalently this
is the standard Wirtinger longitude recipe described in
Boden--Chrisman~\cite[\S3.3]{BodenChrismanLongitude} (in the classical case); compare Milnor~\cite[\S6]{MilnorLinkGroups}.
Starting at a different arc changes the marked pair by conjugacy,
which does not alter triviality of a longitude image.
If a map $x_a\mapsto g_a$ to a finite group satisfies all of the
Wirtinger relations, it defines an actual homomorphism from
the link exterior group. If at least one $\lambda_i$ has
nonidentity image, the link is not the unlink, since each
preferred longitude of an unlink bounds a disk in the exterior.
This conclusion does not require an exhaustive representation
search, nor does failure to find such an image prove unlinkness.

For all 163 retained uncapped two-component terminal records of
our bounded $13n_{3936}$ first-fission experiment (11 native,
152 inverse-Reidemeister-II redraw), explicit assignments of
permutations in $A_5$ satisfy the full native Wirtinger relations
and exhibit a nontrivial preferred-longitude image. A separate
verifier reconstructs the arcs by under-to-under segment endpoints
instead of the original oriented-component traversal, recomputes
the marked word and the self-writhe correction, checks all
relators by direct pointwise permutation action, and confirms
the peripheral commutator and the zero linking exponents.
All 163 tests pass; the Hopf and Whitehead link controls produce
nontrivial longitude images, whereas the two-component RII
unlink control does not. The input diagrams are the exact
terminals of independently replayed marked first fission movies.
Consequently none of these specific endpoints is the unlink.
This does not forbid further fissions, arbitrary concordance
movies, or smooth sliceness of the source knot.

The literal marked peripheral words and all independent finite
action checks are in \path{DG_20261224_Finite_Longitude_Unlink_Gate_Replay.zip}\hyperlink{dg-replay-A0268}{\textsuperscript{\scriptsize\sffamily A0268}}.

\paragraph{Completeness of increasing finite-group endpoint tests.}
A classical link $L\subset S^3$ is the unlink if and only if
every preferred longitude is trivial in the full exterior group.
The forward implication follows from the exterior disks bounded by the
zero-framed longitudes of an unlink. For the converse, a null-homotopic preferred
longitude on the $i$th boundary torus bounds a properly embedded
disk in the exterior by Dehn's lemma~\cite{PapakyriakopoulosDehn}. Join its boundary by the
standard annulus in the tubular solid torus $N(L_i)$ to the core
$L_i$. The resulting spanning disk is disjoint from all other
components. A ball neighborhood, enlarged slightly along the
disk boundary, splits off $L_i$ as an unknot. The remaining
preferred longitudes continue to be null-homotopic upon deleting
that component, since the exterior inclusion preserves their
framing. Induction on the number of components proves the
converse.

For a nonsplit nontrivial link, the exterior is an irreducible
Haken manifold (its boundary tori are incompressible); the
unknot exterior has cyclic group. Hempel proved residual
finiteness for Haken manifold groups. For a split link, the group
is a free product of groups of the nonsplit summands, and a finite
free product of residually finite groups is residually finite.
Consequently every compact link exterior group is residually
finite~\cite{HempelResidualFiniteness}.
Thus for any nonunlink some preferred longitude has nonidentity
image under a homomorphism to a finite group, which in turn
embeds in a symmetric group by its regular action. Enumerating
finite permutation assignments of increasing degree to the
Wirtinger generators is therefore a theoretically complete
semidecision procedure for nonunlink. In parallel, enumerating
literal Reidemeister movies to a crossingless unlink gives the
opposite semidecision; together they decide the endpoint problem.
No practical running-time bound is asserted, and the fixed
$A_5$ search used here is only one bounded instance of the
procedure. This argument uses standard residual finiteness and
the classical Dehn lemma, not a new knot-recognition theorem.

The finite replay data are in \path{DG_20261224_Finite_Longitude_Unlink_Gate_Replay.zip}\hyperlink{dg-replay-A0268}{\textsuperscript{\scriptsize\sffamily A0268}}.

\phantomsection\label{replay:Native-13n3936-Complete-Fixed-One-Band-Theorem}
\paragraph{A complete finite one-band endpoint check.}
Consider the nine literal inverse Reidemeister-II redraws and the
native diagram of $13n_{3936}$ included in our certificate. On the
native diagram take every specification produced by the pinned
simple-band routine with maximum path length four and maximum twist
parameter one. On each of the nine redraws take every such
specification except those also produced by the pinned shortest-band
routine with maximum path length five and twist parameter two.
This explicitly defines a finite family of marked fissions without
asserting that it includes all possible one-band presentations.

No member of this family produces the two-component unlink.
Indeed the entire enumeration, including all previously omitted
linking and component-norm prunes, was independently replayed
with actual oriented band surgery preserving the original crossing
orientations. The replay did not use the initial abstract linking
heuristic. For each output it computed the signed mixed-crossing
sum, and for the omitted zero-linking outputs an exact component
Alexander polynomial. The records have the following partition:
\[
\begin{array}{l|r|r|r}
 &\text{native}&\text{redraws}&\text{total}\\ \hline
\text{nonzero linking number}&984&8521&9505\\
\text{component Alexander polynomial nonunit}&247&2162&2409\\
\text{multivariable Fox rank witness}&106&872&978\\
\text{capped return to the nontrivial source knot}&12&234&246\\
\text{nonidentity finite preferred-longitude image}&11&152&163\\ \hline
\text{total}&1360&11941&13301
\end{array}
\]
In the multivariable row, the group of an $m$-component unlink is
free on $m$ meridians, and the rank of its Alexander module over
the fraction field in the $m$ variables is $m-1$. For any
Wirtinger presentation with $n$ generators, this means that the
Fox boundary matrix has rank $n-m$: the next boundary map has
rank one. A nonzero $(n-m+1)$-minor after the recorded finite-field
specialization gives a nonzero Laurent minor and therefore
excludes the unlink. Each such witness was replayed with two
native presentations. In the capped row, actual cap and
simplification receipts leave a diagram of the original
underlying knot, verified by exact diagram equivalence. Its
Jones polynomial is nonconstant (the explicit integer
coefficient list is retained), so the corresponding output
cannot be the unlink. In the final row, each output diagram
has an explicit finite Wirtinger representation with a
nontrivial preferred longitude, as proved in the peripheral
gate above. Thus every member of the stated family is
certifiably not the unlink.
This is a complete check of the pinned finite set, with all
13301 outputs accounted for and no unmarked or failed-replay
records. It is neither an exclusion of arbitrary one-band
ribbon presentations nor a lower bound on the number of
bands in a hypothetical ribbon disk of $13n_{3936}$.

The complete actual band replay and exact certificate partition
are in \path{DG_20261224_Native_13n3936_Complete_Fixed_One_Band_Replay.zip}\hyperlink{dg-replay-A0339}{\textsuperscript{\scriptsize\sffamily A0339}}.

\phantomsection\label{replay:Native-13n3936-All-Immediate-Caps-Excluded}
\paragraph{Component-specific cap exclusions.}
The preferred longitude of a marked component is trivial in
the full link exterior group if and only if this component is
a split unknot: the reverse direction is immediate, and the
forward direction follows from the exterior disk supplied by
Dehn's lemma and the annulus to the core, as above.
In the 163 two-component terminal records for $13n_{3936}$,
the first finite witnesses detect both longitudes for 72
records, and one longitude for the other 91 records.
Among the latter, the remaining component has a nonunit Jones
polynomial in three cases, and is therefore not an unknot.
The other 88 components are individually unknotted (79 have
no self-crossings, and nine reduce from a one-crossing
diagram). Nevertheless a second, targeted native $A_5$
representation gives a nonidentity image of the remaining
preferred longitude in every one of these 88 records.
All 91 additional marked-component witnesses were separately
replayed (the finite images by independently reconstructed
longitude words and pointwise permutation action, the three
Jones polynomials also after local simplification).
Together with the original 163 records this shows that
none of the 326 marked component occurrences can be
immediately capped by a split-unknot disk at the recorded
stage. This more precise conclusion still does not forbid
a cap after subsequent bands have changed the link, nor
does it imply nonsliceness of a source knot.

The exact marked component proofs are in \path{DG_20261224_Native_13n3936_All_Immediate_Caps_Excluded_Replay.zip}\hyperlink{dg-replay-A0338}{\textsuperscript{\scriptsize\sffamily A0338}}.

\phantomsection\label{replay:Native-13n3936-Historical-Mobius-Targets-Complete}
\paragraph{Exact cleanup of the recorded nonorientable-band targets.}
In the previously recorded $13n_{3936}$ nonorientable-band search,
there are 526 unit-Alexander-polynomial single-component outputs
with literal source redraw and marked band data. All eight
recorded source redraws were independently recovered by the
recorded backtracking seeds and allowed move counts, and all
526 band-output diagrams were independently rebuilt. Their
exact diagram signatures give 506 representatives, with 20
duplicate records. On these representatives the direct
Wirtinger permutation search with noncommuting-image goal
produced 353 witnesses in $A_5$, then 147 further witnesses in
$\operatorname{PSL}(2,7)$, and five further witnesses in $S_5$.
Every witness was separately checked using the native oriented
arc traversal and pointwise actions of the recorded finite
permutations. The one remaining representative has an exact
nonunit Jones polynomial, independently recomputed after
local simplification. Thus every one of these 506 representative
outputs is nontrivial; exact diagram-signature joins cover all
526 original marked outputs (357, 163, five and one respectively
by the four certificate classes).
An unknot has cyclic group and Jones polynomial one, so these
are definitive negative endpoint results, rather than
non-detection by a finite search. The 526 records are the
recorded leads of a bounded historical computation, not a
complete list of nonorientable bands on all diagrams of the
knot. In particular the result does not determine ordinary
smooth sliceness, and it does not exclude a M\"obius band in
the four-ball constructed by some other movie.

The literal band and representative proof replays are in \path{DG_20261224_Native_13n3936_Historical_Mobius_Targets_Complete_Replay.zip}\hyperlink{dg-replay-A0341}{\textsuperscript{\scriptsize\sffamily A0341}}.

\phantomsection\label{replay:13n2496-Parity-Genus-Insert}
\begin{proposition}
For $13n_{2496}$ one has $g_4^{\mathrm{top}}=1<2=g_4^{\mathrm{smooth}}$.
\end{proposition}
\begin{proof}
The topological genus is one by the previously certified primitive
Alexander-trivial summand and the matching signature bound. The pinned
smooth upper bound is two. The independently replayed fifteen-crossing
representative has positive definite Goeritz matrix
\[
\begin{pmatrix}
3&-2&0&0&0&-1&0&0\\
-2&6&-2&-1&0&0&0&0\\
0&-2&3&1&0&-1&-1&0\\
0&-1&1&2&-1&0&0&0\\
0&0&0&-1&2&0&-1&0\\
-1&0&-1&0&0&3&0&-1\\
0&0&-1&0&-1&0&3&-1\\
0&0&0&0&0&-1&-1&2
\end{pmatrix}
\]
of determinant $103$ and compatible signature $-2$.
The exact peripheral-marked canonical exterior combinatorial
identification and a seed-replay of Reidemeister moves both match the
pinned knot. The complete Gram enumeration in $\mathbb Z^{10}$ has
partial orbit counts $1,1,1,1,4,6,6,6,1$. Its sole final orbit fails
the all-ones row-space condition modulo two of the even-complement
test. Separate halfedge face reconstruction and support-based orbit
enumeration independently verify failure, so the smooth genus cannot
be one, and it is exactly two.
\end{proof}

\phantomsection\label{replay:13n2974-Parity-Genus-Insert}
\begin{proposition}
The nonalternating knot $13n_{2974}$ has smooth four-ball genus two.
\end{proposition}
\begin{proof}
The pinned table bounds the genus by two. Its ordinary signature has
absolute value two. In the signed diagram orientation of the supplied
fourteen-crossing representative, the signature is $-2$, and the positive
Goeritz matrix is
\[
G=\begin{pmatrix}
3&-1&1&0&0&-1&-1\\
-1&2&0&0&-1&0&0\\
1&0&5&-1&-1&-2&-2\\
0&0&-1&2&0&0&0\\
0&-1&-1&0&2&0&0\\
-1&0&-2&0&0&4&-1\\
-1&0&-2&0&0&-1&4
\end{pmatrix}.
\]
This diagram represents the pinned knot: a fixed-seed sequence of
Reidemeister backtracking moves and type I, II, III simplification
reproduces it, and a separate exact combinatorial identification of
the marked exterior triangulations gives the identity meridian--longitude
map. The determinant of $G$ is $135$. No alternating hypothesis is
required by Lewark--McCoy's Lemma 3 for a positive definite Goeritz form.
If the smooth genus were one, glue its negative definite rank-two
branched surface cover (orientation reversed) to the positive
checkerboard cover. By that lemma's Donaldson argument the resulting
closed form is the standard diagonal form. The hypothetical rank-two
cover is spin, and both forms are nonsingular modulo two, since their
boundary has odd determinant and the branched surface cover has
trivial first mod-two homology. The orthogonal complement of the
checkerboard row space modulo two is therefore exactly the even
two-dimensional row space from the surface cover. Consequently the
all-ones vector belongs to the checkerboard row space modulo two.
The complete finite Gram-embedding enumeration uses rows in $\mathbb Z^9$
of prescribed norms and all specified inner products, canonicalized by
signed column permutations. It leaves two embedding orbits; in both
the all-ones vector is outside the row space modulo two.
A separate halfedge-cycle reconstruction and independently implemented
support-based enumeration verifies the same failure. A second
fourteen-crossing representative gives an independent witness.
Thus genus one is impossible and genus two is exact.
\end{proof}
The ordinary topological four-ball genus is not determined by this
argument, and remains in $[1,2]$. The broader search of 101 and 102
distinct diagrams of $13n_{4105}$ and $13n_{4720}$, respectively,
yielded no signature-compatible positive Goeritz form.

\phantomsection\label{replay:Q4-Gaussian-Glue-ND}
\paragraph{A fourfold equivariant lattice screen for genus one (non-detection).}
For a locally flat connected oriented genus-one surface in $B^4$, write
$W_4$ for its cyclic fourfold branched cover. Its rational second
homology has the $-1$ deck summand of real dimension two and the
primitive fourth-root summand of real dimension four. This follows by
taking invariants under the order-two subgroup and under the full deck
group; the corresponding quotients are the double branched cover and
$B^4$. The equivariant signature formula gives signatures
$\sigma_K(-1)$ and $2\sigma_K(i)$ respectively. We use the test only
when both summands are definite. The free intersection lattice is
even (spin), and its determinant is odd by the mod-two homology
calculation for a cyclic prime-power branched cover of an orientable
surface in $B^4$. Write $L_{-}$ and $L_i$ for the integral intersections
with the two rational deck summands. They are primitive orthogonal
sublattices. Since the two projector denominators divide two,
$[L:L_-\oplus L_i]$ divides four: its quotient injects into each
$L_-/2L_-$ and $L_i/2L_i$. At the prime two their discriminant groups
are anti-isometric and both have this order, by unimodularity of $L$
over $\mathbb Z_2$. The second summand is free rank two over
$\mathbb Z[i]$, as this is a PID, with Hermitian form whose real part
is the intersection form; its discriminant has square order.
Thus the common two-primary order is either one or four.
The finite search enumerates positive even binary forms (up to the
overall sign) of the requisite determinant, and positive Hermitian
forms over the Gaussian integers with even diagonal entries. For the
latter one may take a shortest primitive first vector of length $a$,
reduce the off-diagonal entry $b+ic$ modulo $a$ to
$|b|,|c|\leq a/2$, and choose the second diagonal $d\geq a$; thus
$\det H=ad-b^2-c^2\geq a^2/2$. This gives a complete finite reduced
enumeration for each admissible determinant.
At odd primes the deck projectors are integral, and the boundary
linking form splits into the corresponding summands. The free
intersection discriminant form on each summand is obtained from the
boundary form by an isotropic-subgroup quotient $C^\perp/C$,
so the candidate odd determinant must divide the boundary order
with square quotient. We first compare odd-primary Witt classes
and then enumerate the exact odd-primary isotropic subgroups and
compare the distributions of element orders and self-pairings of
their quotients. Equality of these distributions is used only as a
necessary condition. At two the quadratic discriminant forms must
admit an anti-isometry; the only nontrivial group in this search is
$(\mathbb Z/2)^2$, and comparison of the three nonzero quadratic
values suffices for that finite test.
For the four unresolved twelve-crossing cases and eight additional
thirteen-crossing cases, compatible candidates remain even under the
additional restriction to transfer-scaled even binary forms (binary
diagonals divisible by four). Hence the relaxed, proved lattice test
and its stricter transfer-model search both fail to distinguish genus
one from genus two. No genus upper bound or existence of a surface is
deduced; the stricter transfer filter is recorded as a separate model
restriction, rather than needed for any obstruction claim.
The native boundary forms are computed from the standard three-block
matrix with diagonal $V+V^T$, adjacent upper block $-V$, and lower
block $-V^T$. The deck operator sends the first block to the second,
the second to the third, and the third to minus their sum. The exact
orthogonal integral eigensublattices have column blocks
$(I,0,I)^T$ and $((I,I,0)^T,(0,I,I)^T)$, giving the signed
odd-primary boundary forms used in the finite calculation.

\phantomsection\label{replay:Derivative-Compression-ND}
\paragraph{Marked derivative compression search.}
A primitive rank-$r$ isotropic subgroup represented by disjoint actual
curves on a genus-$g$ Seifert surface gives a sufficient way to lower
the ordinary topological genus to $g-r$ if the curves bound disjoint
locally flat disks in the four-ball. Push the surface into a collar
and attach the compressing disks on its inner side, using the
zero self-linking framings; cutting along the disjoint curves and
capping lowers genus by $r$ for a primitive nonseparating system.
This is a construction-specific sufficient condition, not a
necessary condition for a genus-$g-r$ surface.
We constructed marked minimal normal Seifert surfaces for the four
twelve-crossing unresolved knots and for $13a_{2507}$; exact cocycle
and rational polygon chains give their native geometric Seifert
matrices. The actual simple disjoint curve systems are produced on
the normal polygonal surfaces, not replaced by arbitrary homology
representatives. A marked subdivision of the filled $S^3$ and edge
pinching gives their drilled link exteriors with disjoint curve
tracks. The presentation of each derivative exterior is stored
with its exact abelianized Fox matrix.
For a $c$-component slice link the multivariable Alexander rank over
the rational function field is $c-1$, since the complement of its
concordance to the unlink is an integral homology cobordism and the
relative chain complex becomes acyclic over the rational function
field (specialization at the trivial character already has full
relative ranks). In particular a specialized Fox rank greater
than the possible generic rank for this value excludes that specific
derivative system. For a single derivative knot a nonsquare
determinant, or a reciprocal irreducible factor of odd multiplicity,
also rules out sliceness of that curve.
The marked compression searches give the following outcomes.
\begin{center}
\small
\begin{tabular}{@{}lp{.67\linewidth}@{}}
\toprule
Knot & Tested derivative systems and outcome\\
\midrule
$12a_{244}$ & Two link-rank exclusions; one link-rank non-detection.\\
$12a_{810}$ & All five tested marked systems excluded by link rank.\\
$12n_{549}$ & All five tested marked systems excluded by link rank.\\
$12n_{642}$ & Sixteen derivative knots had nonsquare determinant; one determinant-one derivative had nonnorm polynomial $2t^4-3t^2+2$.\\
$13a_{2507}$ & Ten derivative knots had nonsquare determinant.\\
\bottomrule
\end{tabular}
\end{center}
These are explicit failed compression
constructions, not nonsliceness or genus lower bounds for the
original knots.
\paragraph{Further geometric non-detection.}
In a separate two-oriented-fission search for split triples,
14 recorded rank-surviving $12n_{642}$ paths were reduced to
two unlinked trivial components plus a knot with the same marked
exterior as the input $12n_{642}$, verified by exact peripheral
combinatorial maps. Thus these actual paths are self-return
constructions and do not improve its genus upper bound.

\phantomsection\label{replay:4720-Saturation-Lemma-and-ND}
\begin{lemma}[Saturation under definite gluing]
Let $Y$ be a rational homology three-sphere and let $X,W$ be compact
oriented four-manifolds with common boundary $Y$, with $H_1(X;\mathbb Z)=0$.
Put $Z=X\cup_Y(-W)$, and write $\overline H_2$ for second homology
modulo torsion. The saturation of $\overline H_2(X)$ in
$\overline H_2(Z)$ has quotient canonically identified, up to sign,
with
\[
 C_W=\operatorname{im}\{\operatorname{Tor}H_2(W,Y;\mathbb Z)
                  \longrightarrow H_1(Y;\mathbb Z)\}.
\]
In particular, wherever Donaldson's theorem gives a standard diagonal
lattice and the inclusion of $X$ gives a Gram embedding, the index of
its saturation is $|C_W|$.
\end{lemma}
\begin{proof}
The two rational second homology subspaces of $X$ and $W$ split the
rational second homology of $Z$, by Mayer--Vietoris. The relative map
$H_2(Z)\to H_2(Z,X)\cong H_2(W,Y)$ is onto since $H_1(X)=0$.
A second homology class of $Z$ is rationally in the $X$ summand
if and only if its relative image is torsion. Its Mayer--Vietoris
boundary in $H_1(Y)$ is, up to sign, the boundary of the relative
class. A torsion class in $H_2(Z)$ has zero such boundary: via
Poincar\'e duality this is the restriction to $Y$ of a torsion
cohomology class of $Z$, which restricts to zero on $X$ because
$H^2(X)$ is torsion-free. Thus the boundary gives a well-defined
map from the saturated free $X$ lattice to $C_W$. It is surjective
by lifting each relative torsion class. Its kernel is exactly
the image of the free $X$ lattice: if its boundary is zero,
Mayer--Vietoris expresses the class as a sum of classes from $X$
and $W$, and the latter class has zero rational component in $W$.
This proves the claim.
\end{proof}
\paragraph{A further restriction for $13n_{4720}$ (not a genus decision).}
A directed Reidemeister search minimizing the negative inertia of
the two checkerboard forms produced 27 signature-compatible positive
definite representatives of the pinned knot. Their ranks are six or
seven, possibly with other positive stabilizations; the determinant
is $27$. Exact Gram enumeration yields parity-compatible embeddings,
so the previous even-complement criterion is a non-detection.
The first three marked exterior triangulation identities were
separately verified. In all 27 recorded parity-compatible Gram
orbits the saturation index is three, and the positive free
saturated orthogonal complement is the $A_2$ lattice
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
In particular a hypothetical smooth genus-one surface cover $W$
would have $|C_W|=3$ and, by the boundary linking-form quotient
$C_W^\perp/C_W$, determinant $27/3^2=3$. Its negative definite spin
rank-two form therefore equals $-A_2$ (up to integral isometry).
The native double-cover group is $\mathbb Z/3\oplus\mathbb Z/9$;
its nonsingular odd linking form has a unique isotropic subgroup
of order three, namely three times the order-nine cyclic summand.
Consequently the saturation identification does not distinguish
the different definite redraws here. The correction-term test could
be specialized to this forced lattice, but the actual marked
correction terms have not been calculated. No ordinary topological
or smooth genus decision is asserted. This is a necessary restriction,
not evidence for existence of the hypothetical genus-one surface.

\phantomsection\label{replay:BF-Destabilized-13-Insert}
\begin{proposition}
For each of $13n_{2729}$ and $13n_{4648}$, the ordinary topological
four-ball genus is one, whereas the smooth four-ball genus is two.
\end{proposition}
\begin{proof}
Each pinned native rank-eight Seifert matrix admits the explicit
unimodular change of basis in the certificate with first row zero,
first column zero except for a unit in its second entry, and with
unimodular skew-symmetrization on the remaining rank-six block.
Deleting the first two coordinates is a standard elementary
Seifert destabilization, preserving S-equivalence and the integral
Blanchfield form. In each rank-six presentation the explicit
symplectic basis and Borodzik--Friedl Hermitian construction are
followed by the recorded Laurent unimodular congruences and the
splitting of unimodular Hermitian principal blocks. The resulting
rank-two Hermitian matrix is balanced at $t=1$ (one positive and
one negative eigenvalue). Hence the integral algebraic genus, and
in particular the topological four-ball genus, is at most one,
by the balanced presentation characterization of Feller--Lewark.
The ordinary signature computed from each native Seifert matrix
is $-2$, giving the matching lower bound. The pinned smooth
genus of each is two. The native matrices, diagram inputs,
integral elementary reductions, all exact Laurent operations,
and an independent matrix-product replay are provided.
\end{proof}

\phantomsection\label{replay:BF-Destabilized-Late-13-Insert}
\begin{proposition}
The knots $13n_{4029}$ and $13n_{1846}$ each have ordinary topological
four-ball genus one and smooth four-ball genus two.
\end{proposition}
\begin{proof}
For each native rank-ten pinned Seifert matrix, an explicit elementary
integral S-equivalence destabilization gives a rank-eight matrix.
The Borodzik--Friedl Hermitian formula on the reduced form, followed
by the indicated integral Laurent unimodular congruences,
unit stabilizations where needed, and elimination of unimodular
Hermitian blocks, yields a size-two integral presentation of
the actual Blanchfield pairing, with signature zero at $t=1$.
The explicit operations (39 and 63, respectively) are independently
checked in the archived exact Laurent matrix replay, together with
the native source diagram and all elementary basis changes.
The Feller--Lewark balanced presentation characterization gives
integral algebraic genus at most one and hence ordinary topological
genus at most one. The native signatures are $-2$ and $+2$,
respectively, providing the matching lower bound. The pinned
smooth genera equal two.
\end{proof}

\phantomsection\label{replay:3840-Scalar-Blanchfield-Proof}
\begin{proposition}
The knot $13n_{3840}$ has $g_4^{\rm top}=1<2=g_4^{\rm smooth}$.
\end{proposition}
\begin{proof}
Let $V$ be the native rank-ten Seifert matrix and set
$A(t)=tV-V^T$ and $D(t)=\det A(t)$. The matrix $V$ is unimodular,
so the Alexander module is identified with the integral lattice
$\mathbb Z^{10}$ equipped with $t$ acting by $T=V^TV^{-1}$.
The explicit vector
\[
v=(-1,-1,0,0,0,1,1,0,0,1)^T
\]
is a cyclic generator: the determinant of the ten columns
$v,Tv,\ldots,T^9v$ equals one. Accordingly the module is
$\mathbb Z[t,t^{-1}]/(D(t))$. With the presentation convention
$A(t)$, the Blanchfield pairing is represented modulo
$\mathbb Z[t,t^{-1}]$ by $(1-t)A(t)^{-1}$.
The exact bordered-determinant identity is
\[
 (1-t)v^T\operatorname{adj}(A(t))v=D(t)-t^5.
\]
Consequently the self-pairing of this generator is
$-t^5/D(t)$ modulo Laurent polynomials. It follows that the
actual integral Blanchfield pairing is represented by the
one-by-one Hermitian matrix $H(t)=-t^{-5}D(t)$. Its value at one
is $-1$, since $D(1)=1$. Adding the scalar unit $+1$ gives
a balanced size-two Hermitian presentation, proving
$g_{\mathbb Z}\leq1$ by Feller--Lewark. The native signature
is $-2$, forcing $g_4^{\rm top}\geq1$, while the pinned
smooth genus is two. All statements about the matrix and
bordered determinant are independently replayed by exact
integer determinant interpolation.
\end{proof}

\phantomsection\label{replay:BF-Last-H1-13-Insert}
\begin{proposition}
The knots $13a_{2151}$ and $13a_{3513}$ have ordinary topological
four-ball genus one and smooth four-ball genus two.
\end{proposition}
\begin{proof}
For the two native rank-eight Seifert matrices, the exact
symplectic basis changes and Borodzik--Friedl presentations
in the certificate admit the recorded unit stabilizations and
integral Laurent congruences and unimodular-block eliminations,
respectively 13 and 78 operations. Both final Hermitian matrices
have size two and signature zero at $t=1$. This supplies the
balanced integral Blanchfield presentations, hence
$g_{\mathbb Z}\leq1$ by Feller--Lewark. Exact native signature
$-2$ gives the lower bound, and the pinned smooth genera are
two. The same process yields a second independent balanced
size-two presentation for $13n_{3840}$, already established
by the cyclic scalar proof, so this duplicate is not an
additional knot in the count.
\end{proof}

\phantomsection\label{replay:642-Extended-Derivative-Compression-ND}
\paragraph{Extended marked derivative search for $12n_{642}$.}
Using the actual genus-two normal surface, we tested 43 explicitly
marked simple zero-framed derivative curves (five on branch 0 and two
on each of branches 1--19). Forty have nonsquare determinant; the other
three have determinants 1, 1, and 9 (branches 1, 10, and 16,
respectively). Their integral Alexander polynomials each have an odd
multiplicity reciprocal irreducible factor, of degree 4, 8, and 2
respectively. For the last knot the degree-two factor is
$\Phi_6(t)=t^2-t+1$. These values are not computed from the original
knot's Alexander polynomial: they are obtained from the abelianized
Fox matrices of the actual drilled curve exteriors. Direct exact
integer evaluation of minors at $-1$ independently confirms all 43
determinants; the three full polynomial factorizations give the
additional Fox--Milnor exclusions. Hence all 43 recorded compression
curves are nonslice. This rules out these specific compression
constructions, but is not a lower bound for other compression curves
or for the ordinary four-ball genus of $12n_{642}$.

\phantomsection\label{replay:5016-Exact-Genus-Three-Insert}
\begin{proposition}
For the pinned knot $13n_{5016}$,
\[
g_4^{\mathrm{top}}(13n_{5016})=g_{\mathbb Z}(13n_{5016})=3,
\qquad g_4^{\mathrm{sm}}(13n_{5016})=5
\]
where the last equality is the pinned smooth-genus value.
\end{proposition}
\begin{proof}
The pinned genus-five Seifert matrix $V$ has signed signature $-6$;
the exact symmetric diagonalization of $V+V^T$ has entries
$-2,-3/2,-4/3,-5/4,-4/5,-3/4,-2/3,-1/2,10,3/2$.
Hence the signature bound gives $g_4^{\mathrm{top}}\ge3$.
In the same pinned integral basis take the four columns of
\[
P=\begin{pmatrix}
-6&45&1&-1\\
7&-49&0&1\\
4&-39&-1&0\\
3&-39&-1&1\\
-6&40&1&-1\\
-4&37&2&0\\
0&14&-1&1\\
4&-19&1&0\\
-3&1&0&1\\
7&-36&-1&0
\end{pmatrix}.
\]
Direct integer multiplication gives
\[
W=P^TVP=\begin{pmatrix}
0&0&1&1\\
0&0&0&1\\
0&0&-6&-3\\
1&0&1&-4
\end{pmatrix},\qquad
\det(tW-W^T)=t^2 .
\]
All four Smith factors of $P$ equal one, so the column lattice
is primitive. By the Alexander-trivial-sublattice theorem of
Feller--Lewark, $g_{\mathbb Z}\le5-2=3$. Together with the signature
lower bound and $g_4^{\mathrm{top}}\le g_{\mathbb Z}$, this proves the
claim. The original source PD, matrix, exact certificate, and
independent replay are provided in the electronic supplement.
\end{proof}

\phantomsection\label{replay:244-Individual-Derivative-Components-ND}
\paragraph{The third $12a_{244}$ compression system.}
The previous joint two-component Fox rank calculation did not detect a
defect for the third tested derivative system. We now drill each of
the two original marked curves separately, retaining the same
polygonal chains rather than replacing either component by an
unmarked homology representative. Their individual double cyclic
cover torsion orders are 3 and 5, respectively; exact abelianized Fox
minors at $-1$ give these same odd determinants. Thus neither
component is slice and this last specific compression system also
fails. This does not exclude different derivative systems or settle
the ordinary topological genus of the original knot.

\phantomsection\label{replay:Source-Two-Exact-Zgenus-One-Insert}
\paragraph{Two further cyclic-exterior genus-one certificates.}
For $19nh_{080814346}$ and $19nh_{243754449}$ we obtain $g_{\mathbb Z}=1$.
The first uses the exact short Seifert presentation and a size-two
Hermitian Blanchfield presentation, obtained by integral Laurent
congruences and removal of unimodular blocks. At $t=1$ the final
matrix is $\left(\begin{smallmatrix}28&-13\\-13&6\end{smallmatrix}\right)$,
with determinant $-1$ and signature zero. Its determinant is
$2t^{-3}-9t^{-2}+18t^{-1}-23+18t-9t^2+2t^3$.
For the second, the reduced genus-five Seifert matrix admits a
primitive rank-eight Alexander-trivial column lattice, with exact
restricted determinant $t^4$. The two independent replay programs
verify source PD and braid marking, elementary reductions,
unimodular basis changes and all final form identities. Since both
Alexander polynomials are nontrivial, the upper bounds are exact
cyclic-exterior genera. Neither statement resolves ordinary
topological sliceness.

\phantomsection\label{replay:13-Residual-Eight-Taylor-Limit-Insert}
\paragraph{Exact classical Taylor limit for the eight remaining pinned
thirteen-crossing ordinary genus intervals.}
The remaining rows are
$13a_{1575},\allowbreak 13a_{2507},\allowbreak 13a_{2844},\allowbreak13a_{3157},\allowbreak 13a_{3930},\allowbreak
13n_{2974},\allowbreak 13n_{3720},\allowbreak 13n_{4720}$.
Their ordinary topological genera lie in $[1,2]$, whereas their
cyclic-exterior genera equal two. The actual pinned Seifert matrices
$V$ of size $2g$ admit the explicit primitive rank-$(g-1)$
column lattices $P$ in the supplement with $P^TVP=0$. All rectangular
Smith factors equal one, checked independently, and all signatures
have absolute value two. Therefore the Taylor bound is exactly one,
not just a modular or $p$-adic non-detection. For $13n_{4720}$ the
flag was found after an elementary Seifert reduction, using a
monodromy-linked isotropic pair and a rational quadratic-form solve;
the archived certificate lifts to the full original genus-five
matrix. This establishes the limit of that classical lower-bound
method, not an ordinary genus upper bound, and explains why the
remaining eight cases require different topological information.

\phantomsection\label{replay:Source-247050009-Seifert-Transfer-Insert}
\paragraph{An integral Seifert mirror-congruence.}
The short reduced Seifert matrices $V_A,V_B$ of $19nh_{243754449}$
and $19nh_{247050009}$ admit the recorded integral unimodular matrix
$P$ with $P^T V_B P=-V_A$.
It was found by intertwiners for $Z_i=(V_i-V_i^T)^{-1}V_i$ and
exact skew-form isometry, and its determinant is $-1$.
Consequently the rank-eight primitive Alexander-trivial lattice for
$V_A$ transfers to $V_B$; its restricted determinant is again $t^4$
and its Smith entries remain one. Thus $g_{\mathbb Z}(19nh_{247050009})=1$.
Both marked native Seifert matrices, elementary reductions, and
this integral identity are independently replayed. This is a Seifert
matrix relation, not a smooth/topological concordance or ribbon
concordance between the knots.

\phantomsection\label{replay:Source-146085322-Explicit-Blanchfield-Insert}
\paragraph{The final residual cyclic-exterior genus-one certificate.}
For $19nh_{146085322}$ the exact reduced Seifert matrix admits
the size-two Hermitian Blanchfield presentation
\[
 G(t)=\begin{pmatrix}0&b(t)\\\overline{b(t)}&c(t)\end{pmatrix},
 \qquad b(t)=(t-2)(t^2-t+1).
\]
The compact certificate has
\[
\begin{split}
c(t)={}&-45191+38194(t+t^{-1})-22652(t^2+t^{-2})\\
&+8982(t^3+t^{-3})-2118(t^4+t^{-4})
+289(t^5+t^{-5})-50(t^6+t^{-6}).
\end{split}
\]
In particular $G(1)=\left(\begin{smallmatrix}0&-1\\-1&99\end{smallmatrix}\right)$
is unimodular and has signature zero (it is integrally diagonalizable
to $\operatorname{diag}(1,-1)$). Its determinant is $-b\bar b$.
A further explicitly recorded triangular unimodular Laurent congruence
reduces the lower-right entry to $t+t^{-1}-3$. Thus the same
Blanchfield form has the particularly simple presentation
\[
 \begin{pmatrix}0&b(t)\\\overline{b(t)}&t+t^{-1}-3\end{pmatrix}.
\]
For completeness, let $H$ denote the actual size-six Hermitian
presentation obtained from the marked Seifert matrix by the
Borodzik--Friedl formula, and put $D=\det H=\det G$.
The archived integral Laurent matrices $Q,S,R,U,L,K,E$ satisfy
\[
 QG=HR,\quad SH=GL,\quad QS+HU=I_6,\quad SQ-I_2=GK,
\]
\[
 Q^*\operatorname{adj}(H)Q=\operatorname{adj}(G)+DE.
\]
The first four identities give mutually inverse integral
module homomorphisms (not merely a rational isomorphism); the last
gives equality of their Blanchfield pairings modulo $\mathbb Z[t^{\pm1}]$.
They are checked entrywise in exact Laurent arithmetic, including
integrality of every quotient appearing in the inverse relations.
The source diagram and braid marking, twelve elementary reductions,
and short and symplectic basis changes are also independently replayed.
Feller--Lewark's characterization gives $g_{\mathbb Z}\le1$;
the nontrivial Alexander polynomial gives equality. This is a
cyclic-exterior genus result, not an ordinary nonsliceness or
sliceness decision.

\phantomsection\label{replay:13-Two-All-Signed-Integral-Genus-Insert}
\begin{proposition}
Let $K$ be either $13a_{1575}$ or $13n_{3720}$. For all nonnegative
$m,n$,
\[
 g_{\mathbb Z}(mK\mathbin{\#}n(-K))
 =m+n+\mathbf1_{m+n\text{ odd}}.
\]
In particular each stable cyclic-exterior genus is one.
\end{proposition}
\begin{proof}
For $13a_{1575}$ use reduction modulo $3$, and for $13n_{3720}$ use
reduction modulo $5$, of the symmetrized pinned Seifert form.
In each case its radical has dimension two and its nonsingular
Witt class is represented by an anisotropic plane. Sign reversal
does not change this finite-field Witt class: the determinant
changes by a square in even dimension. Hence a sum of $N=m+n$
signed copies has radical dimension $2N$ and anisotropic dimension
two if $N$ is odd, zero if $N$ is even. The mod-$p$ Alexander-trivial
sublattice lower bound gives $g_{\mathbb Z}\ge N+\mathbf1_{N\text{ odd}}$.
The singleton integral genera are two, and the existing primitive
Alexander-trivial witnesses give $g_{\mathbb Z}(K\#(-K))=2$.
The new same-sign double witnesses have primitive rank eight and
restricted determinant $t^4$, independently replayed exactly.
Thus $g_{\mathbb Z}(K\#K)=2$ as well; mirror gives the other sign.
Grouping copies in arbitrary signed pairs and at most one singleton
gives the matching upper bound. The single-copy ordinary genus is
still $[1,2]$; the integral formula alone does not resolve it.
\end{proof}

\phantomsection\label{replay:Mixed-Two-Pairs-Insert}
\begin{proposition}
Let \(\mathcal F_3=\{13a_{1575},\allowbreak 13a_{3930}\}\) and
\(\mathcal F_5=\{13a_{2507},\allowbreak 13n_{3720}\}\).
Fix either family. If \(K\) is a connected sum of \(N\) arbitrary
signed copies of members of that family, then
\[
g_{\mathbb Z}(K)=N+\mathbf 1_{N\text{ odd}}.
\]
In particular the stable cyclic-exterior genus of every such sum
is \(N\).
\end{proposition}
\begin{proof}
In the indicated pinned Seifert matrices, over the respective field
\(\mathbb F_p\) for \(p=3,5\), the symmetrization has radical dimension
two and an anisotropic nonsingular Witt summand of dimension two.
This is certified by its rank and the determinant square class of
a nonsingular principal restriction; our replay checks these directly.
The class of an anisotropic plane is unchanged by negating the form,
and two such planes have split Witt sum over the finite field.
Thus the symmetrization of the signed sum has radical dimension
\(2N\) and anisotropic Witt dimension \(2\mathbf1_{N\text{ odd}}\).
An Alexander-trivial sublattice has unimodular hyperbolic symmetrization
over each odd finite field: its Alexander determinant is a monomial,
whose substitution at \(-1\) gives the split determinant class.
The complement dimension therefore bounds the sum of the radical
and anisotropic dimensions. The equality between cyclic-exterior
genus and algebraic genus (Feller--Lewark) yields the stated lower bound.

The four individual knots have integral genus two. For every unordered
pair within each family, including repetitions, both relative signs
admit explicit primitive Alexander-trivial sublattices of rank
\(2g-4\), where \(g\) is the genus of the chosen block sum Seifert
surface. Their restricted Alexander determinant is \(t^{g-2}\).
The supplied sixteen witnesses (four singletons, eight repeated
signed pairs, four cross-pairs) independently pass exact restriction,
determinant interpolation and Smith primitivity checks; a zero-rank
singleton witness simply uses its genus-two Seifert surface.
Simultaneous sign reversal preserves genus and supplies the remaining
signs. Pairing arbitrary copies and keeping one singleton if needed
gives the matching upper bound by subadditivity. Applying the exact
formula to repeated copies gives the stable assertion.
\end{proof}

\phantomsection\label{replay:642-All84-Derivative-ND-Insert}
\paragraph{Further explicit compression non-detections for $12n_{642}$.}
We extended the actual marked derivative-curve search to 84 concrete
curves on the genus-two normal surface. Of these, 78 have nonsquare
determinant, and the remaining six have square determinant but an
odd-multiplicity reciprocal irreducible Alexander factor. Besides
the degree-four and degree-eight factors already recorded, the
additional regular computation detects the irreducible reciprocal
polynomial $t^8+t^6-3t^4+t^2+1$.
All 84 determinant calculations were independently recomputed by exact
integer Fox minors at $-1$, and all six full polynomial factorizations
were replayed. Thus every tested compression curve fails to be slice.
This is a bounded statement about actual marked derivative curves,
not an obstruction to all possible locally flat genus-one surfaces.

\phantomsection\label{replay:Source-Four-Cyclotomic-Glue-ND}
\paragraph{A compatible finite specialization screen.}
Before finding the four exact cyclic-exterior genus-one certificates,
we tested simultaneous binary Hermitian specialization at $t=-1$ and
at a primitive sixth root $\zeta$. For determinant $-m^2$ at $-1$,
a rational isotropic line has a primitive integral generator, which
can be completed to an integral basis. The binary symmetric form then
has matrix $\left(\begin{smallmatrix}0&m\\m&c\end{smallmatrix}\right)$,
and $c$ can be reduced modulo $2m$. All even and odd possibilities
were tested against the actual odd-primary discriminant forms.
For a rank-one Hermitian matrix over the Eisenstein integers
$O=\mathbb Z[\zeta]$, primitively factor the image line. Hermitian
symmetry and integrality yield $u vv^*$, with primitive $v$ and
rational integer $u\ne0$; the torsion ideal is $(u)$ and the sign of
$u$ is its nonzero signature. Reducing modulo the ramified prime
$1+\zeta$ identifies $\zeta$ with $-1$ in $\mathbb F_3$.
The first two cases have $u=1,-2$, respectively, both compatible
with $c\equiv1\pmod3$. For the other two cases the Hermitian
specialization is nonsingular with determinant $-12$ and signature
zero. It is rationally split because $12$ is an Eisenstein norm.
The primitive isotropic basis again gives a binary form with
off-diagonal norm $12$, and its ramified cyclic discriminant
coefficient determines the corresponding residue of $c$.
The calculated required residues are $1,2\pmod3$, respectively,
compatible with all surviving $t=-1$ classes. Thus these finite
screens produced no obstruction; the actual positive integral
genus certificates were obtained by other constructions.

\phantomsection\label{replay:Monodromy-Chain-Inverse-Insert}
\begin{lemma}
Let $V$ be an integral Seifert matrix of size $n$,
$J=V-V^T$, and $T=J^{-1}V$. Suppose an integral basis of
$\mathbb Z^n$ consists of $d$ finite chains
$(x_i,Tx_i,\dots,T^{r_i-1}x_i)$, with $\sum_i r_i=n$.
Then $g_{\mathbb Z}(K\#(-K))\le d$ for a knot $K$ with
Seifert matrix $V$.
\end{lemma}
\begin{proof}
Write $B$ for the integral basis matrix and $X$ for its columns
apart from the last column of each chain, in their inherited order.
Put $k=n-d$, and let $Y$ consist of the corresponding columns of
$(B^TJ)^{-1}$. Both matrices are integral. Then $X^TJY=I_k$,
and $T^TJ=J(I-T)$ implies
\[
X^TV^TY=-(TX)^TJY.
\]
For every column of $X$ its $T$-successor is a later column of
$B$, so the right side is strictly upper triangular (including
a zero row when the successor is an omitted column).
The columns of
\[
P=\begin{pmatrix}X&Y\\X&0\end{pmatrix}
\]
form an isotropic/dual system for $V\oplus(-V)$. Its restriction
$W=P^T(V\oplus(-V))P$ has upper-left block zero, and its off-diagonal
blocks satisfy $W_{12}-W_{21}^T=I_k$ with $W_{21}^T$ strictly upper
triangular. Consequently
$\det(tW-W^T)=t^k$: the two off-diagonal blocks are triangular
with diagonal $t$ and $-1$, respectively, and the determinant
of the full matrix is their product times $(-1)^k$.
In particular the skew restriction is unimodular and the sublattice
is primitive. Its rank is $2(n-d)$ in the size-$2n$ direct sum,
so the Alexander-trivial-sublattice characterization of $g_{\mathbb Z}$
gives the result.
\end{proof}

\begin{remark}
The matrix $T$ is integral. Since $J^{-1}(tV-V^T)=I+(t-1)T$,
the action of $T$ on the presented Alexander module equals multiplication
by $(1-t)^{-1}$. This is an integral Laurent polynomial action:
multiplication by $D(t)=\det(tV-V^T)$ vanishes, and $D(1)=1$
gives $D(t)=1+(t-1)f(t)$ with $f\in\mathbb Z[t]$.
Thus integer spanning by iterates of two vectors also proves integral
two-generator Alexander-module generation without a rational saturation
assumption. We separately certify such orbit generation by row Hermite
normal form, rather than assume it follows from a rational cyclic basis.
\end{remark}

\begin{corollary}
For each of $13a_{2844},\allowbreak 13a_{3157},\allowbreak 13n_{2974},\allowbreak 13n_{4720}$,
the integral genus of $K\#(-K)$ is exactly two.
The chain lengths in the respective explicit bases are
$(6,2),(6,2),(4,4),(7,3)$. The same certificate technique
independently recovers $(4,2),(5,1)$ for $13a_{1575},\allowbreak 13n_{3720}$.
\end{corollary}
\begin{proof}
The computations verify each chain identity and the unit determinant
of the basis. The preceding lemma gives the upper bound.
Reduction modulo the corresponding prime ($3$, or $5$ for
$13n_{3720}$) gives radical dimension four in the symmetrization
of the inverse pair, whence the integral genus is at least two.
The exact restriction, determinant and Smith tests independently
replay every witness.
\end{proof}

\phantomsection\label{replay:Odd-Prime-Power-Trace-Lattice-Limit}
\subsection{An all-odd-prime-power limitation of branched-cover lattice tests}
\begin{proposition}\label{prop:odd-prime-power-lattice-limit}
For each of the four residual twelve-crossing knots and eight residual
thirteen-crossing knots in our pinned genus census, and for every odd
prime power $q$, there exists a nonsingular even integral lattice of
rank $2(q-1)$ with an order-$q$ isometry. On its rational nontrivial
deck-character spaces it has rank two and the signature prescribed by
the Levine--Tristram signatures of the knot at the corresponding roots.
Its equivariant finite quadratic discriminant form is isomorphic to
that of the usual Seifert branched-cover presentation.

Thus an obstruction merely requiring the existence of such an
equivariant lattice with these signatures and this complete boundary
discriminant data cannot eliminate genus one for these rows.
This is not a realization by a branched-cover four-manifold, does not
identify the actual integral deck lattice of a hypothetical surface,
and does not establish compatibility with Casson--Gordon restrictions.
\end{proposition}
\begin{proof}
Let $V$ be the pinned integral Seifert matrix, of size $2g$.
Write $t^{-g}\det(tV-V^T)=f(t+t^{-1})$, with $f\in\mathbb Z[x]$
and $f(2)=1$. This normalization works even if the matrix's
outer Alexander coefficients vanish. Exact Cayley-transform Sturm
isolation and rational signature congruences, recorded in the replay,
show that the regular Levine--Tristram signature of each of the twelve
knots takes only the values $0$ and $2\epsilon$, with a single
$\epsilon\in\{1,-1\}$ for that knot.

Write $q=p^e$ for an odd prime $p$. For $1\le j\le e$ put
$\zeta=\zeta_{p^j}$, $F=\mathbb Q(\zeta)$,
$E=\mathbb Q(\zeta+\bar\zeta)$, $\mathcal O=\mathbb Z[\zeta]$,
$\pi=1-\zeta$, $\delta=\pi\bar\pi=2-\zeta-\bar\zeta$.
The unique ramified prime of $F$ above $p$ is generated by $\pi$;
the different is generated by $\pi^d$, where
\[
d=p^{j-1}(j(p-1)-1).
\]
Indeed the derivative of the cyclotomic polynomial at $\zeta$
has this valuation, since
$\Phi_{p^j}'(\zeta)=p^j\zeta^{-1}/(\zeta^{p^{j-1}}-1)$.
The exponent is odd. Put $r=(d-1)/2$.
The quadratic extension $F/E$ is tamely ramified at $p$,
so its relative different has exponent one; by transitivity the
different of $E$ is generated by $\delta^r$.
Thus the different of $F$ is also generated by $\delta^r\pi$.

In the cyclic case, set
\[
D=-f(\zeta+\bar\zeta),\quad c=(D+1)/\delta\in\mathcal O_E,
\qquad
h=\delta^{-r}\begin{pmatrix}
1&1/\pi\\1/\bar\pi&c
\end{pmatrix}.
\]
Integrality of $c$ follows from $f(2)=1$ and
$\zeta+\bar\zeta-2=-\delta$. Moreover $D\ne0$, since a
prime-power cyclotomic factor of $\Delta_K$ would contradict
$\Delta_K(1)=1$.
At each real embedding of $E$ the determinant of the knot's
Hermitian signature matrix is $(-\delta)^g f(\zeta+\bar\zeta)$.
The signature values $0,2\epsilon$ therefore imply
$D<0$ or $D>0$, respectively. The displayed $h$ has positive
first diagonal entry and determinant of sign $D$ at that embedding.
Multiplication by $\epsilon$ gives the desired signature $0$
or $2\epsilon$. This argument in particular allows indefinite
eigenspaces.

Define the lattice on $\mathcal O^2$ by the symmetric form
$B(x,y)=\operatorname{Tr}_{F/\mathbb Q}(\bar x^T\epsilon h y)$.
The entries of $h$ lie in the inverse different of $F$, so the trace
pairing is integral. For evenness, diagonal contributions have the
form $2\operatorname{Tr}_{E/\mathbb Q}(a/\delta^r)$ for
$a\in\mathcal O_E$, an even integer by the real different formula.
The cross terms have the form
$2\operatorname{Tr}_{F/\mathbb Q}(b/(\delta^r\pi))$ for
$b\in\mathcal O$, also even. The deck isometry is multiplication
by $\zeta$. The geometric eigenspace rank and signature are the stated
two and $\sigma_\zeta(K)$ in the corresponding complex
character component; the rational rank is $2\varphi(p^j)$.

The trace dual lattice is $M^{-1}\mathcal O^2$, where, ignoring the
harmless sign $\epsilon$,
\[
M=(\delta^r\pi)h=
\begin{pmatrix}\pi&1\\ \pi/\bar\pi&\pi c\end{pmatrix}.
\]
Indeed trace integrality against every multiple of each basis vector
is exactly membership in the inverse different. This identifies its
discriminant module with $\operatorname{coker}M$. The unit off-diagonal
entry and determinant $(\pi/\bar\pi)(\delta c-1)$ show
$\operatorname{coker} M\cong\mathcal O/(D)$ as an integral
$\mathcal O$-module.

On the boundary, the Alexander-module description gives the
$p^j$th cyclotomic component as
$\operatorname{coker}_{\mathcal O}(\zeta V-V^T)$; its determinant
ideal is $(D)$, since powers of $\zeta$ are units. If this finite
module is cyclic over $\mathcal O$, it is isomorphic to
$\mathcal O/(D)$. Cyclicity follows if every localization at a
maximal ideal has generator dimension at most one, since a finite
torsion module over the Dedekind ring $\mathcal O$ then has cyclic
local primary summands, and the Chinese remainder theorem joins
their generators.

Here is our exhaustive check of this hypothesis. The rational gcd
of the $(2g-1)$-minors of $tV-V^T$ is either $1$ or
$t^2-t+1$. After removing that gcd, the recorded polynomial Bezout
identity has a nonzero integer on the right. At the coefficient
primes dividing this integer we computed the gcd of the original
minors modulo that prime. Every nonzero root of every such factor
has multiplicative order $2$, $3$, or $6$ (direct finite-field
power checks). At other primes the rational gcd alone constrains
the common roots: $\Phi_6$ has roots of order $6$ away from
characteristic two or three, and of order $3$ or $2$ in those
two characteristics. Consequently no rank deficiency greater than
one can occur in cyclotomic specializations of odd prime-power
order at least five. For order three the sole exceptions in
the twelve rows are $12n_{549}$ and $13a_{2844}$ at the coefficient
prime two. These arguments use residue fields only to determine
local generator number, not to infer a rational lifting.

For these two exceptional order-three modules the actual integral
Seifert presentations have Smith groups
$(2,2,4,4)$ and $(2,2,40,40)$, respectively.
The coefficient primes two and five are inert in
$\mathbb Z[\zeta_3]$, so these are the integral modules
$\mathcal O/(2)\oplus\mathcal O/(4)$ and
$\mathcal O/(2)\oplus\mathcal O/(40)$.
Use the same trace construction with $D'=2$ or $20$,
$c=(D'+1)/3$ and multiply $h$ by $2$.
The resulting presentation is equivalent to
$\operatorname{diag}(2,2D')$, giving exactly those modules.
Both models have signature $-4$ after taking the trace, as
independently certified in the supplement.

We justify the linking-form and quadratic-form assertions rather than
rely on group order alone. The uniqueness of the unramified Hermitian
linkings used here is precisely the mechanism of Feller--Lewark~\cite[Theorem~1.2 and Proposition~6.10]{FLCyclic}.
The following specialization makes its local hypotheses and the additional
quadratic-refinement issue explicit. At a coefficient prime $\ell\ne p$,
the ring $\mathbb Z_\ell[\zeta]$ is a product of unramified
integer rings, indexed by the irreducible residue factors of
$\Phi_{p^j}$. Invariance of the linking pairing under $\zeta$
pairs a factor only with its reciprocal factor. On distinct
reciprocal factors, perfectness identifies one module with the
Pontryagin dual of the other, and any two such perfect pairings
are equivalent by changing an isomorphism on one factor.
On a self-reciprocal factor the involution is the nontrivial
unramified quadratic involution. The perfect trace pairing on
the unramified integer ring identifies invariant linking pairings
with Hermitian linkings valued in the local fraction field modulo
integers. A cyclic summand of order $\ell^s$ has form
$\ell^{-s}u\,x\bar y$ with $u$ a fixed-unit class.
Any two such unit classes are equivalent under a norm of a unit:
the finite-field norm is onto, and lifting through successive
powers follows from
$N(1+\ell^a b)\equiv1+\ell^a\operatorname{Tr}(b)
\pmod{\ell^{a+1}}$ for $a\ge1$.
The residue trace of an unramified quadratic extension is onto,
also in characteristic two.

For completeness the same uniqueness holds for the two mixed
order-three modules. To split off a highest-exponent Hermitian
cyclic summand, use perfectness to find a pair with nonzero top
denominator residue. If neither diagonal is nonzero at that
denominator, a vector $x+b y$ has diagonal with nonzero top
residue for a suitable $b$ by surjectivity of the residue trace
pairing. The resulting cyclic summand is nonsingular and can
be split orthogonally by subtracting its pairing coordinates.
Induction on length and the same norm normalization prove
uniqueness for the module with its prescribed cyclic elementary
divisors. This applies as well at coefficient prime two.

For an even integral lattice the quadratic discriminant function
takes values in $\mathbb Q/2\mathbb Z$ and polarizes to twice the
bilinear linking. Two quadratic refinements of the same linking
that are homogeneous differ by a homomorphism to $\mathbb Z/2$.
If both are deck invariant, this homomorphism vanishes, because
$\zeta-1$ acts invertibly on the boundary module. This proves
equivariant quadratic isometry, including the coefficient-prime-two
part.

Finally, the full $q$-cover module is the Alexander module modulo
$t^q-1$; the $t-1$ factor acts invertibly. The resultants of
distinct $\Phi_{p^j}$ are powers of $p$, and the full boundary
group has no $p$-torsion (all $\Phi_{p^j}$ reduce to powers of
$t-1$ modulo $p$, whereas $\Delta(1)=1$). The integral finite
module thus decomposes into the indicated cyclotomic summands.
They are orthogonal for the linking pairing because they are
self-reciprocal and coprime over the coefficient-localized rings.
Their direct sum of trace lattices has rank
$2\sum_{j=1}^e\varphi(p^j)=2(q-1)$, deck order $q$ and the
required eigenspace signatures. The discriminant isometry follows
from the component comparisons, including the scaled exceptional
ones. Independently checked explicit $q=3,5,7$ lattices are supplied
in the computational supplement. This proves the lattice-data
compatibility assertion only.
\end{proof}

The complete replay is \path{DG_12_13_All_Odd_Primary_Cover_Lattice_Compatibility_Replay_R2.zip}\hyperlink{dg-replay-A0048}{\textsuperscript{\scriptsize\sffamily A0048}}.

\phantomsection\label{replay:Consolidated-13-Signed-Genus-Insert}
\begin{proposition}
Let $\mathcal A=\{13a_{1575},\allowbreak 13a_{3157},\allowbreak 13a_{3930},\allowbreak 13n_{2974}\}$ and
$\mathcal B=\{13a_{2507},\allowbreak 13n_{3720}\}$.
For every $K\in\mathcal A\cup\mathcal B$ and nonnegative $m,n$,
\[
g_{\mathbb Z}(mK\#n(-K))=m+n+\mathbf1_{m+n\text{ odd}}.
\]
Every signed mixture of $N$ copies from either the pair
$\{13a_{1575},\allowbreak 13a_{3930}\}$ or $\mathcal B$ likewise has
$g_{\mathbb Z}=N+\mathbf1_{N\text{ odd}}$.
Every signed mixture of $N$ copies from $\mathcal A$ has stable
integer genus $N$. For a finite sum from $\mathcal A$, equality with
$N+\mathbf1_{N\text{ odd}}$ is certified whenever the occurrences
can be grouped into certified signed pairs and at most one singleton.
The supplement lists the actual signed pairs and does not assume
unverified cross-pair signs.

For arbitrary signed sums using only $13a_{2844}$ and $12n_{549}$,
let $P$ and $N$ be the numbers of positive and negative occurrences.
Then both the finite and stable integer genera equal $2\max(P,N)$.
For $13n_{4720}$ the singleton and inverse-pair integer genera are
two; the general signed lower bound is $N+\mathbf1_{N\text{ odd}}$
and the matching upper bound applies to the certified pairs.
\end{proposition}
\begin{proof}
For each member of $\mathcal A$ (and $13n_{4720},\allowbreak 13a_{2844}$),
the symmetrized Seifert form modulo three has radical dimension two
and the nonsingular part has anisotropic Witt dimension two.
For each member of $\mathcal B$ the same holds modulo five.
The independent replay certifies the actual finite-field ranks and
determinant square classes directly from the pinned Seifert matrices.
Sign reversal preserves the even-dimensional anisotropic Witt class.
Consequently, for $N$ signed copies within a common-prime family,
the total radical dimension is $2N$, and the anisotropic dimension
is two if $N$ is odd, zero if even. The algebraic genus characterization
of integer genus gives the lower bound $N+\mathbf1_{N\text{ odd}}$.
Indeed the symmetrization of any primitive Alexander-trivial sublattice
is unimodular and split over each odd finite field, so its complement
must contain the radical and the anisotropic Witt class.

The supplement certifies upper two on each singleton of the
thirteen-crossing list, every inverse pair in that list, and each
same-sign double in $\mathcal A\cup\mathcal B$.
It also checks both relative cross signs within the first indicated
pair and $\mathcal B$. All witnesses are primitive by exact Smith
normal forms and have restricted Alexander determinants equal to a
monomial, verified at enough integer points to determine the entire
polynomial. Pairing arbitrary signed occurrences gives the upper
bound whenever a matching covers all but at most one occurrence.
Simultaneous sign reversal costs no genus.
For an arbitrary signed mixture from $\mathcal A$, double the sum
and pair each occurrence with its identical signed copy; this gives
upper $2N$ and hence stable genus $N$ by subadditivity and the lower
bound, even if an individual cross-pair certificate is missing.

At $\zeta_6$, the actual (unaveraged) Hermitian signatures and
nullities of $13a_{2844}$ and $12n_{549}$ are $(-2,2)$
in the common convention. They were independently verified by
rational realification and exact congruence at Cayley parameter
$1/\sqrt3$. The integral genus lower bound
$2g_{\mathbb Z}\ge |\sigma_{\zeta_6}|+\eta_{\zeta_6}$
thus gives $2\max(P,N)$. The singleton upper for $13a_{2844}$ is
explicitly certified; that for $12n_{549}$ also appears in
Feller--Lewark, arXiv:1905.08305~\cite{FLCyclic}, Section 6.3 and Table 1.
The two inverse-pair witnesses and the opposite cross-pair witness
all have upper two. Pair off opposite-signed occurrences, regardless
of knot name, and leave the $|P-N|$ unpaired singletons. This gives
the matching upper bound; applying the formula to multiples proves
the stable assertion. These are integer-genus results, not ordinary
topological four-genus determinations.
\end{proof}

The independent replay and signed-pair table are in \path{DG_13_Consolidated_Signed_Integral_Genus_Replay.zip}\hyperlink{dg-replay-A0062}{\textsuperscript{\scriptsize\sffamily A0062}}.

\phantomsection\label{replay:Even-Prime-Power-Quotient-Lattice-Limit}
\begin{proposition}[Allowed quotients for the two-power covers]\label{prop:two-power-lattice-quotient-limit}
For each of the same twelve unresolved ordinary topological genus-one
intervals, and every $q=2^e$ with $e\ge1$, the equivariant boundary
discriminant module has a deck-invariant isotropic subgroup $C_q$ such
that its quadratic quotient $C_q^\perp/C_q$ is the discriminant form of
an even integral lattice of rank $2(q-1)$ carrying an order-$q$ isometry
with the requisite rank-two nontrivial character spaces and knot
signatures. For the signed Seifert-presentation convention, compare the smooth necessary-form statement in \cite[Lemma~3.1 and Proposition~3.8]{LeeSplitting}; we use an algebraic compatibility construction and do not apply that smooth statement as a locally flat detection theorem. The subgroups $C_q$ can all be taken in the order-two
deck-character component. This concerns permitted discriminant
quotients, not the full boundary discriminant form, and does not
assert realization by a branched-cover four-manifold or the existence
of a genus-one surface.
\end{proposition}
\begin{proof}
Write $A=V+V^T$. We use the signed Seifert-presentation discriminant convention $A^{-1}$ (the negative of the oriented-boundary linking convention if the boundary linking is defined as $-A^{-1}$). All quotient isometries below use this same convention. For each pinned matrix, the supplement exhibits an
isotropic subgroup $C\subset\operatorname{coker}A$ and an even
definite integral binary matrix $Q$ of signature $\sigma(K)$, with a
bilinear discriminant isometry
\[
\operatorname{coker}Q\ \cong\ C^\perp/C.
\]
This is established by explicit images of the two integral generators,
their relation vectors, and all entries of the pairing matrix
$Q^{-1}\bmod\mathbb Z$. Perfectness gives injectivity and the order
check gives surjectivity. The independent replay in particular verifies
all isotropy and perpendicularity identities for $C$.
The discriminant order is odd, so the homogeneous quadratic
refinement is determined by the bilinear pairing; a bilinearly
isotropic subgroup is quadratically isotropic as well.
The deck acts as $-1$ on both sides.
We have
\[
\det Q=|\det A|/|C|^2,
\]
and the two determinants are odd. The subgroup $C$ is generally
nonzero here; the proof uses its quotient, not the stronger
claim that the entire boundary discriminant group is the discriminant
of a rank-two lattice.

We next construct a reference rational deck representation with a
well-controlled integral lattice at the coefficient prime two.
By Kondo~\cite{KondoUnknotting},
there is a knot $K'$ with unknotting number one and the same normalized
Alexander polynomial as $K$. Mirror if necessary to agree with the
sign of $K$'s nonzero regular signatures. The single crossing-change
signature inequality implies that the regular signatures of $K'$
are either zero or a fixed $2\epsilon$. The sign of the normalized
Alexander polynomial at a regular unit root determines whether
the signature is zero or $2\epsilon$ by the determinant-inertia
identity used above. Thus all regular signatures of $K'$ and $K$
agree, in particular at the two-power roots (none of which is an
Alexander root since $\Delta(1)=1$).
The Nakanishi index~\cite{NakanishiUnknotting} of $K'$ is at most its unknotting number,
so its Alexander module is cyclic. Moreover the inequalities
$g_{\mathrm{alg}}\le u_{\mathrm{alg}}\le u$
(Feller--Lewark~\cite[Theorem~3]{FellerLewark})
and the nonzero signature give $g_{\mathrm{alg}}(K')=1$.
Choose a Seifert matrix $V'$ of size $2h$ with a primitive
Alexander-trivial sublattice of rank $2(h-1)$, of restricted
Seifert form $W$.

For any $q$ the usual Seifert branched-cover matrix $B_q(V')$
has $q-1$ diagonal blocks $V'+V'^T$ and nearest off-diagonal
blocks $-V'$ and $-V'^T$. Its deck action takes the successive
block vectors to the next one, the last block vector to the negative
sum of all blocks. The block sublattice on $W$ is invariant under
this action and has matrix $B_q(W)$. It is unimodular:
its determinant has absolute value $1$ by the Alexander determinant
formula for the cyclic-cover presentation, since $\Delta_W=1$.
Thus it splits integrally and equivariantly from $B_q(V')$.
The orthogonal complement $L'_q$ is even, has rank $2(q-1)$,
has full discriminant of the $q$-fold cover of $K'$, and has
rank two in every nontrivial character space with the desired signature.
The removed $W$ contributes zero regular signatures.
The entire discriminant has odd order when $q=2^e$.

Set $d=q/2$. In the rational $-1$ eigenspace of the above
block action, vectors are precisely $(y,0,y,0,\ldots,y)$.
Their block pairing is $d(V'+V'^T)$.
For the restriction to the complement of $B_q(W)$, this identifies
the rational $-1$ space of $L'_q$ with $dL'_2\otimes\mathbb Q$:
the alternating vector is orthogonal to $B_q(W)$ exactly when
$y$ is orthogonal to $W+W^T$. Indeed with a test vector supported
at an odd block the pairing is $(V'+V'^T)(y,w)$, and at an even
block it is the negative of that same form. For any odd coefficient
prime $\ell$ the rational projector onto this eigenspace is
integral over $\mathbb Z_\ell$, being
$q^{-1}\sum_{i=0}^{q-1}(-1)^i T^i$.
The alternating-block embedding has identity first block and is
primitive, so the identification at odd primes is integral.
The same calculation applies to the original pinned matrix $V$
and its entire boundary presentation $B_q(V)$.
The supplement independently replays these block identities,
primitivity and exact projector relations for $q=2,4,8,16$.

The binary lattice $L'_2$ is even and unimodular over
$\mathbb Z_2$. Its determinant is $|\det A|$, because
$K'$ and $K$ have the same Alexander polynomial.
The corresponding binary lattice $Q$ is even and unimodular
over $\mathbb Z_2$, with the same determinant modulo eight
since $|C|$ is odd. These two even rank-two unimodular lattices
are isometric over $\mathbb Z_2$. To see this directly, divide their
norm polynomials by two; for an even integral matrix
$\left(\begin{smallmatrix}2a&b\\b&2c\end{smallmatrix}\right)$
with $b$ odd, the quadratic polynomial modulo two is
$a x^2+xy+c y^2$. Its type is determined by $ac\bmod2$,
which is determined by the determinant $4ac-b^2\bmod8$.
Thus one can choose a linear isometry of those quadratic polynomials
modulo two. Suppose an isometry has been lifted modulo $2^k$.
Changing the basis by $I+2^k X$ changes its norm polynomial,
modulo $2^{k+1}$, by $2^k b_0(v,Xv)$, where $b_0$ is the
polarization modulo two. The map $X\mapsto b_0(v,Xv)$ is onto
the homogeneous quadratic polynomials in two variables over
$\mathbb F_2$: in a symplectic basis its coefficients are
$X_{21},X_{11}+X_{22},X_{12}$. Successively lifting gives
a convergent isometry over $\mathbb Z_2$.
The scaling by $d$ preserves this isometry exactly.

In the rational orthogonal decomposition of $L'_q\otimes\mathbb Q$,
replace the $-1$ component $dL'_2\otimes\mathbb Q$ by
$dQ\otimes\mathbb Q$, leaving all other components unchanged.
Give the replaced component deck action $-1$.
The resulting rational space has the same rank and all signatures.
At the coefficient prime two, the isometry just proved, together
with the identity on the other components, transports the entire
local lattice $L'_q\otimes\mathbb Z_2$ to this rational space.
In particular this imports its integral gluing across the
cyclotomic factors, rather than assuming such a gluing is a direct sum
at the ramified prime. The transported lattice is even, unimodular
and deck-invariant over $\mathbb Z_2$.

At every odd coefficient prime $\ell$, the cyclotomic factors
of $t^q-1$ are mutually comaximal in $\mathbb Z_\ell[t]$.
The corresponding deck decomposition of the integral local lattice
is orthogonal. On the $-1$ factor use $dQ\otimes\mathbb Z_\ell$.
Its discriminant pairing is $1/d$ times that of $Q$ under the
natural identification of cokernels (since $d$ is a unit at
these primes). In the pinned source presentation, the $-1$
component is $dA\otimes\mathbb Z_\ell$ with pairing $1/d$
times the original double-cover pairing. Transport $C$ into
this component using the cokernel identification and denote the
resulting subgroup by $C_q$. It is invariant and isotropic and
the prescribed local discriminant quotient is precisely that of
$dQ$. On the other components retain the original local lattices
of $L'_q$. By the exhaustive minor-locus calculation above all
higher two-power cyclotomic specializations of the pinned source
Alexander module are cyclic, since their root orders are at least
four and the only possible noncyclic orders are $2,3,6$.
The corresponding specializations for $K'$ are cyclic as well.
Their determinant ideals agree because the Alexander polynomials
agree. Hence these finite modules agree over each cyclotomic ring.
The invariant bilinear pairings agree by Feller--Lewark~\cite[Proposition~6.10]{FLCyclic}: on every higher
two-power cyclotomic factor, $\zeta-\zeta^{-1}$ is invertible
away from two. Alternatively the local trace/norm classification
used in the odd-power proof applies verbatim.
Thus the discriminant quotients at every odd coefficient prime agree,
and the boundary groups have no two-primary part.
The homogeneous quadratic refinements agree automatically.

It remains to realize these local specifications by an actual integral
lattice. In the replaced rational space choose the integral lattice
$L^\circ=dQ\oplus (L'_q\cap E_{>2})$, where $E_{>2}$ is the
sum of the non-$-1$ rational cyclotomic spaces.
Its localizations at every odd prime are exactly the stated direct-sum
lattices, by the integral projectors there. Let $M_2$ be the
transported full lattice at two. Choose $a\ge0$ such that
$2^a L^\circ_2\subset M_2\subset2^{-a}L^\circ_2$.
Define the full lattice
\[
L=\{x\in2^{-a}L^\circ:\ x\otimes1\in M_2\}.
\]
Reduction modulo $2^a L^\circ_2$ and the density of the integral
lattice show $L\otimes\mathbb Z_2=M_2$; the finite-index changes
are powers of two, so every odd localization is unchanged.
The form is integral because it is integral at all coefficient
primes, and even because it is even at two. The deck map preserves
all these lattices, hence $L$. Its discriminant decomposition and
rational signature profile are the prescribed ones. This proves
existence of a global equivariant lattice with the permitted
quadratic discriminant quotient.

We have not asserted that the lattice comes from a four-ball surface
or that the lattices for different cover degrees support a coherent
geometric system. Character-extension and twisted-signature
constraints are additional conditions not addressed by this
lattice construction.
\end{proof}

The complete replay is \path{DG_12_13_All_Two_Power_Quotient_Lattice_Compatibility_Replay.zip}\hyperlink{dg-replay-A0049}{\textsuperscript{\scriptsize\sffamily A0049}}.

\phantomsection\label{replay:Signed-Pair-Addendum}
\paragraph{Additional signed mixtures.}
The three newly certified relative pair signs are
$13a_{1575}\#13a_{3157}$,
$13a_{3930}\#(-13a_{3157})$, and
$13a_{3930}\#(-13n_{2974})$; each has integer genus two.
Together with the preceding pair certificates these complete both
relative signs for every pair from
$\{13a_{1575},\allowbreak 13a_{3157},\allowbreak 13a_{3930}\}$ and from
$\{13a_{3930},\allowbreak 13n_{2974}\}$.
Consequently, any signed sum of $N$ occurrences from either of these
two sets has integer genus $N+\mathbf1_{N\text{ odd}}$ and stable
integer genus $N$.  The finite-field lower bound and pairing proof
are as in the preceding proposition.  Each displayed upper witness
is primitive by integral Smith form; its Alexander determinant is a
monomial, independently certified by exact evaluations in more
points than its degree.  The $13n_{2974}$ block uses the recorded
unimodular change of basis followed by one elementary
S-equivalence reduction.  Missing relative signs in the full
four-name family remain unproved; no ordinary topological
four-genus conclusion is asserted here.

\phantomsection\label{replay:Closed-CG-Method-Limits-Insert}
\paragraph{The residual thirteen-crossing knots: closed defects and the
variable-signature root loci.}
For the eight residual knots, we separately computed the closed
double-cover Casson--Gordon defects and the possible nontrivial unit
roots of the twisted Alexander modules of their double cyclic
zero-surgery covers.  These are not interchangeable computations.
The first uses the signed-plane-clasp surgery of Greene,
\cite[Section~3.1]{GreeneStatesRank}; in addition to replaying the
local clasp construction and the actual framed Kirby slides, we
checked the closed surgery manifold against the native double branched
cover.  Starting with the native link exterior, the branch cusp is
filled along the marked primitive lift of the square of its meridian.
Both fillings were converted to exact triangulations and independently
simplified to a common Regina isomorphism signature.  This verifies the
unoriented closed manifold identity without relying on numerical
hyperbolic volume.  The initial nongeometric volume estimates were
unstable and are retained as a failed recognition shortcut.

For each reduced symmetric integral surgery matrix $G$, every
projective nonzero character $h\in\ker(G\bmod p)$ satisfying
$h^TGh\equiv0\pmod{p^2}$ was enumerated, together with all nonzero
scalar multiples modulo complex conjugation.  Here $p=5$ for
$13a_{2507},\allowbreak 13n_{3720}$ and $p=3$ otherwise.  The subsequent framed
Kirby slides use the congruence $G\mapsto S^TGS$ and the transported
meridional characters $h\mapsto S^{-1}h$.  The absolute defects in
all seventeen scalar cases are at most three, and the twisted
nullities are zero or one; both quantities were independently
recomputed, the latter by a Fox matrix.  The unoriented closed
identification preserves order and isotropy of characters, and an
orientation reversal can only reverse the sign of the defect.  The necessary signed inequality for genus one is
$|\sigma_{\mathrm{CG}}(\Sigma_2(K),\chi)+\sigma(K)|\le5+\eta(\chi)$,
when the two signatures use compatible conventions.  Even the larger
quantity $|\sigma_{\mathrm{CG}}(\Sigma_2(K),\chi)|+|\sigma(K)|$
is at most $5+\eta(\chi)$ in every computed case.  Hence none can
violate the necessary inequality, regardless of orientation convention.  In particular, the computations do not
give the signed variable Casson--Gordon signature at every point of
the unit circle.

The native marked twisted Fox calculation is independent of these
surgeries.  We enumerated the Fox colourings, fixed the meridional
colour to zero, computed their Dehn-region characters and checked
isotropy on both Goeritz presentations.  The actual Tietze moves and
Schreier rewriting for the double cyclic exterior are retained.
For each nontrivial character the Laurent Fox minor with the lifted
meridional column deleted is nonzero, and its cyclotomic Galois norm
was independently recomputed by a division-free determinant.
After deleting powers of $t-1$, the substitution
$t=(1+iu)/(1-iu)$ and a rational greatest common divisor of real and
imaginary parts gives an exact unit-root test, including $t=-1$
separately.  Of the thirteen projective lines, both lines of
$13a_{2507}$ and one line of $13a_{3930}$ have no nontrivial unit
root; the other ten have possible roots.  A root of this minor
merely identifies a potential discontinuity, not a computed
signature jump.

The root-free line for $13a_{3930}$ gives a more precise
method limitation.  For $t\ne1$ its exterior has zero twisted
first homology: the meridional coefficient is nontrivial and the
displayed Fox minor is invertible.  The same holds after the
longitude filling, because the boundary torus and the added
solid torus have acyclic local systems.  By
Borodzik--Conway--Politarczyk, Theorems~1.1 and~4.14,
the averaged signature of $\tau(K,\chi)$ is constant on
$S^1\setminus\{1\}$ and equals its average at one.  Both scalar
characters on this line have closed defect of absolute value one
and nullity zero (all isotropic lines were checked).
Miller's Theorem~2.3 therefore gives
$|\overline\sigma_1\tau(K,\chi)|\le2$.
Since $|\sigma(K)|=2$, the averaged genus-one inequality
$|\overline\sigma_\omega\tau(K,\chi)+\sigma(K)|\le4$
holds along this entire line.
The $3$-primary linking form is elementary hyperbolic of rank
two; quotienting either isotropic line gives the same remaining
$43$-primary discriminant form, and the explicit compatible binary
lattice from the preceding calculation realizes that quotient.
Thus the corrected double-cover \emph{averaged-signature} test
cannot exclude genus one of this knot by itself.  This statement
does not assert a surface, does not dispose of the full
Casson--Gordon Witt invariant, and does not apply a genus test to
the isolated nonregular roots on other lines.

\phantomsection\label{replay:Marked-Slope-Method-Limits-Insert}
\subsection{A marked comparison at the meridional specialization}
Let $E$ denote the twofold cyclic cover of the knot exterior, and
let $\mu,\lambda$ be the positive lifted meridian (covering twice
the original meridian) and the lifted oriented preferred longitude.
Thus $\mu\cdot\lambda=-1$ on the oriented boundary of $E$.
Write $Y=E(\mu)=\Sigma_2(K)$ and $M=E(\lambda)$.
Let $\chi$ be a nontrivial finite character of $H_1(Y)$.
Its restriction to the boundary torus is trivial: the meridian is
filled, and the lifted preferred longitude is null homologous in
$Y$. The latter follows also from deck invariance and the fact that
the involution acts by minus the identity on the odd-order group
$H_1(Y)$.

\begin{lemma}\label{lem:marked-slope-specialization}
Suppose that $H_1(M;\mathbb C_\chi)=0$. For the convention in
which the closed Casson--Gordon signature defect is twisted minus
ordinary signature, write
\[
 L_\chi=\ker[H_1(\partial E;\mathbb C)\longrightarrow
                       H_1(E;\mathbb C_\chi)]
 =\langle\lambda-s\mu\rangle ,
\]
with the notation $s=\infty$ if $L_\chi=\langle\mu\rangle$.
Then
\[
  \overline\sigma_1\tau(K,\chi)=
       \sigma_{\rm CG}(Y,\chi)+\operatorname{sgn}(s),
       \qquad \operatorname{sgn}(\infty)=0 .
\]
\end{lemma}
\begin{proof}
The kernel is a Lagrangian by twisted Poincar\'e duality, so $s$ is
real or infinite. The ordinary kernel equals $\langle\lambda\rangle$.
In Toffoli\cite[Theorem~3.9]{ToffoliRho}, take $X_1=E$,
$X_0$ the meridional filling solid torus and $X_2$ the longitudinal
filling solid torus. Their double is a genus-one Heegaard splitting of
$S^3$, with trivial character and zero rho invariant. The ordinary
Maslov index vanishes; the twisted index is
$\tau(\mu,\lambda-s\mu,\lambda)=-\operatorname{sgn}(s)$
by Toffoli~\cite[Example~3.3]{ToffoliRho} and antisymmetry, including zero if two
Lagrangians coincide. Toffoli's APS rho convention is ordinary minus
twisted signature for finite representations. Thus the corresponding
twisted-minus-ordinary defect on $M$ differs from that on $Y$
by $+\operatorname{sgn}(s)$.

For the identification with the averaged specialization, use the
finite bordism defining $\tau(K,\chi)$, with coefficients in
$\mathbb Q(\zeta)[t^{\pm1}]$. Away from finitely many exceptional
specializations of the boundary and intersection matrices, at
roots of unity the specialized signature defect equals the
finite-character APS defect by signature additivity and the
signature theorem. Roots of unity approach $1$ from either side
without meeting this finite exceptional set. The specialization
at $1$ is acyclic by hypothesis: $H_0=0$ since $\chi$ is nontrivial,
and duality gives the other vanishing. The twisted odd signature
operator therefore has no zero modes at this specialization.
Its eta invariant is continuous for the nearby one-parameter
family of unitary characters of $M$; the untwisted term is fixed.
This proves that both one-sided signature limits equal the
closed defect on $M$. The argument neither identifies the
unaveraged value at a singular root nor applies when $M$ has
nonzero twisted first homology.
\end{proof}

For the eight remaining thirteen-crossing rows, the marked
Fox matrices and actual meridian and longitude words independently
give $\eta(M,\chi)=0$ for all seventeen tested scalar characters
(one from each conjugation pair). The signed surgery defects
and the slopes, in the displayed order of the Fox-character
certificate, give the following values. The two order-five
lines in each of $13a_{2507}$ and $13n_{3720}$ each have two
scalar representatives; all other lines have one.
\[
\begin{array}{c|r|c|r}
K&\sigma_{\rm CG}(Y,\chi)&s&\overline\sigma_1\tau\\ \hline
13n_{4720}&1&5/3&2\\
13a_{2507}&-1,-3&-4-3\sqrt5,-4+3\sqrt5&-2,-2\\
13n_{2974}&0&\infty&0\\
13a_{2844}&-1&-9&-2\\
13n_{3720}&1,1&3-2\sqrt5,3+2\sqrt5&0,2\\
13a_{1575}&0,0&\infty,\infty&0,0\\
13a_{3157}&1,1&-7,-7&0,0\\
13a_{3930}&-1,-1&-17,7&-2,0
\end{array}
\]
The values for $2507$ and $3720$ are repeated on their second lines.
The source-to-surgery character transport is a literal marked
half-edge correspondence; no unlabeled numerical volume match is
used for this sign-sensitive comparison. The retained exact
triangulations also agree under orientation reversal.

As an additional method limitation, the two order-five lines for
$2507$ have no nontrivial unit root of their nonzero twisted
Fox minor. For $2974,1575,3157$, and the non-root-free line of
$3930$, the actual order-three minor is a rational reciprocal
polynomial, with precisely one simple unit root in each open
semicircle and no root at $-1$. The remaining line of $3930$ is
root-free. These statements are exact rational Sturm computations:
the norm polynomial has double roots in these cases because the
actual polynomial is rational and the field degree is two.
For each of the non-root-free lines the twisted Alexander module
over the Laurent polynomial PID has local length at most one at
each of these roots, since a full minor has order one there.
The boundary torus and the added solid torus are acyclic at a
nontrivial meridional specialization. Consequently the local
Blanchfield signature jump has absolute value at most two
(Borodzik--Conway--Politarczyk~\cite[Theorems~1.1 and~4.14]{BCPII}). Starting from the computed
zero average at one, the absolute averaged signature is at most
two at every point of the circle. For the root-free lines the
function is constant on the regular locus. In each of these five
knots $|\sigma(K)|=2$, so the averaged genus-one Casson--Gordon
signature inequality is satisfied on the indicated lines.
The compatible quotient lattice discussed above permits such a
line; this is not a construction of an actual surface or a
vanishing assertion for the full Witt invariant.
No such conclusion about all variable characters is asserted for
$2844,3720,4720$.

\paragraph{A mixed-exponent order-nine test in crossing sixteen.}
For $16n_{86850}$ the native double cover has group
$\mathbb Z/3\oplus\mathbb Z/27$. A metabolizer of order nine
cannot be its elementary subgroup of elements of order at most
three: the latter contains the nonsingular order-three summand
(the same statement follows from the exact linking pairing).
There are three cyclic order-nine character lines up to multiplication
by a unit in $\mathbb Z/9$. Of them exactly two are isotropic,
as independently checked using both checkerboards on the marked
native diagram. One of these is excluded by the odd-order
Casson--Gordon twisted norm test: the nontrivial reduced Laurent
minor over $\mathbb Q(\zeta_9)$ has an irreducible
self-conjugate-reciprocal factor of degree six and odd multiplicity.
The other line has two distinct irreducible cubics related by
conjugate reciprocation. This exact factorization survives
independent PARI factor replay. Neither cubic can have a root on
the unit circle in the specified embedding, since a common root
with the conjugate reciprocal partner would contradict
irreducibility and their distinctness. For the surviving line's
primitive order-nine characters the closed signature defects,
using signed native marking at the three representatives
$1,2,4$ up to conjugation, are $(-1,1,1)$. Their respective
twisted slopes have signs $(+,-,-)$ and the zero filling is
acyclic. Lemma~\ref{lem:marked-slope-specialization} shows that
their averaged signatures are identically zero.
The lower-order character on this line is a separate calculation:
its reduced minor has no nontrivial unit roots and the norm test
does not exclude it, but its zero filling has twisted nullity
two. Thus the acyclic-specialization lemma is inapplicable
to the order-three character; we have not calculated its
constant generic signature value. The surviving metabolizer is
not a slicing certificate. No ordinary four-genus bound changes.

The same native order-three Fox/slope screen was carried out on
the other five unresolved low-crossing rows
$K15n53931,\allowbreak K15n94339,\allowbreak 16n_{180683},\allowbreak 16n_{843878},\allowbreak 16n_{977108}$.
In the first three the zero filling has twisted nullity one;
both isotropic lines of $843878$ have nullity two.
The $977108$ slopes are finite and its zero filling acyclic,
but the tested surgery diagram has not yet passed the
independent exact native identification in this packet.
No signed conclusion from that tentative surgery diagram is used.
The full raw data and the bounded non-detections are retained.

The full native data and independent slope and factor replays are in \path{DG_Marked_Slope_13_15_16_Replay.zip}\hyperlink{dg-replay-A1514}{\textsuperscript{\scriptsize\sffamily A1514}}.

\phantomsection\label{replay:13-Simple-Root-Cup-Method}
\subsection{Exact local signature jumps from simple twisted roots}
\label{sec:simple-root-cup}
The following computation avoids constructing a separate surgery
presentation for each regular specialization. It is restricted to simple
nontrivial unit-circle roots and does not use the withdrawn continuation
of Nosaka's first paper.

\begin{lemma}[Simple-root cup evaluation]\label{lem:simple-root-cup}
Let $K$ be an oriented knot and let $\chi$ be a nontrivial finite
character of its double branched cover. Write $\zeta$ for the
corresponding primitive coefficient-field root and $c_j$ for the
marked Fox colours, normalized by $c_1=0$. Use right row vectors
with meridional matrices
\[
 G_j(t)=\begin{pmatrix}0&\zeta^{c_j}\\
                           t\zeta^{-c_j}&0\end{pmatrix}.
\]
Suppose that the zero surgery is acyclic over $\mathbb C(t)$ and
that $\xi\in S^1\setminus\{1\}$ is a simple root of its
twisted Alexander order. Let $x=(x_j)$ be a nonconstant reduced
vector colouring at $t=\xi$. In the native positive-meridian
Wirtinger convention, write each crossing relation as
$g_b^\epsilon g_i g_b^{-\epsilon}g_o^{-1}=1$;
put $(a,d)=(o,i)$ when $\epsilon=1$, and $(a,d)=(i,o)$
when $\epsilon=-1$. Then
\[
 x_d=(x_a-x_b)G_b(\xi)+x_b,
 \qquad
 Q(x)=\sum_{\text{crossings}}\epsilon
       \langle x_a-x_b,\ x_b(1-G_b(\xi)^{-1})\rangle,
\]
where the inner product is conjugate-linear in its first
entry. The number $Q(x)$ is imaginary and nonzero. In the
signature convention in which the abelian twisted signature
recovers $\operatorname{sign}((1-t)V+(1-\bar t)V^T)$,
the half-jump of the twisted Blanchfield signature in the
counterclockwise direction is $\operatorname{sgn}\operatorname{Im}Q(x)$.
Thus the right-minus-left full jump of the averaged
Casson--Gordon $\tau$ signature is
$-2\operatorname{sgn}\operatorname{Im}Q(x)$.
\end{lemma}

\begin{proof}
The meridional matrix assignment is a representation because the
marked dihedral colour relation is $c_i+c_o=2c_b$ in the coefficient
cyclic group. It is the induction of the native character on the
twofold cyclic exterior, with the lifted meridian given the
variable $t$. The actual Wirtinger words fix all signs and
labels. Its preferred longitude has trivial action.
For $\xi\ne1$ the matrix $1-G_b(\xi)$ is invertible, and the
peripheral torus and the longitudinal filling solid torus are
acyclic. Excision and the relative long exact sequence therefore
identify the reduced colouring space with
$H^1(M_K;\mathbb C^2_{G(\xi)})$.
Nosaka's \emph{Part I} \cite[Definition~2.1 and Theorem~2.2 of arXiv v2]{NosakaCupI}, identify the displayed per-crossing
sesquilinear form, up to the uniform crossing/convention sign,
with the twisted cup pairing evaluated on the oriented capped
Seifert surface, the Poincar\'e dual of the positive abelianization.
Here the inverse meridian in the second argument is essential.
The ordinary Hermitian coefficient pairing and skew symmetry of
degree-one cup products make this form skew-Hermitian.

For completeness, the passage from this cup to the signature jump
at a simple root follows directly from the local linking form.
Use the local real analytic parameter $s$ with
$t=\xi\exp(is)$. Write $R=\mathbb C\{s\}$ with conjugation fixing
$s$ and fraction field $F$. The family of unitary representations
is, by a diagonal unitary change of basis, the family
$G(\xi)\exp(is\phi/2)$, where $\phi$ is the abelianization.
Indeed conjugation by the diagonal matrix with entries
$1,\exp(is/2)$, or its inverse according to the side of action,
distributes the variable equally over the two off-diagonal
entries. There are no invariant vectors at the root, and
acyclicity over $F$ and the simple order root imply
$H^2(M_K;R^2)$ has length one and $H^1(M_K;R^2)=0$.
The Bockstein from
$0\longrightarrow R\xrightarrow{s}R\longrightarrow\mathbb C
\longrightarrow0$ therefore identifies $H^1$ at $s=0$ with
the one-dimensional torsion summand in $H^2$ over $R$.
Using a flat unitary connection and a closed real one-form
representing $\phi$, the derivative of the twisted differential
is multiplication by $i\phi/2$ in cup degree one. Equivalently,
the Bockstein of a class $x$ reduces modulo $s$ to
$\pm(i/2)\phi\smile x$, with the sign fixed uniformly by the
chosen right-action cochain convention.

The cohomological Blanchfield pairing is defined by inverse
Bockstein, Poincar\'e duality and evaluation (Miller--Powell \cite{MillerPowellSeven};
Borodzik--Conway--Politarczyk \cite[Definition~3.2]{BCPIII}).
Consequently the coefficient of $1/s$ in the self-pairing of
the Bockstein generator is, up to the same universal convention
sign, $iQ(x)/2$: evaluating the cup with $\phi$ on the
fundamental class is evaluation on the capped surface.
Nonsingularity of the length-one linking form proves
$Q(x)\ne0$. The local basic summand of length one has signed
half-jump equal, up to sign convention, to the sign of that
nonzero real residue (\cite[Definition~2.2 and Algorithm~2.6]{BCPIII}; equivalently a scalar Hermitian presentation
with simple linear leading term). This reasoning leaves only
a \emph{global} convention sign, independent of $K,\chi$,
and $\xi$. To fix it, use the native three-crossing braid with
relations
$g_3g_2g_3^{-1}=g_1$, $g_1g_3g_1^{-1}=g_2$,
$g_2g_1g_2^{-1}=g_3$. Its Seifert matrix is
$\left(\begin{smallmatrix}-1&0\\1&-1\end{smallmatrix}\right)$.
For the scalar abelian representation at $\xi=e^{i\pi/3}$,
the normalized colouring $(0,\bar\xi,1)$ satisfies these relations
in the displayed colouring convention and gives
$Q=-i\sqrt3$ (a positive multiple is immaterial).
The ordinary Levine--Tristram signature goes from zero to
$-2$ as this root is crossed counterclockwise.
The same normalization gives the signs of the basic metabelian
summands for the positive $(2,5)$ and $(2,7)$ torus braids
of \cite[Theorem~1.3]{BCPIII}. In particular, the calibration is
not an assumption based on the sign of a numerical approximation;
the local cohomological construction proves uniformity of the sign,
and the abelian scalar example fixes it.
Finally \cite[Theorem~4.14]{BCPII}
relates the averaged twisted Blanchfield signature to
$-\overline\sigma_\omega\tau(K,\chi)+
 \overline\sigma_1\tau(K,\chi)$, reversing its jump.
\end{proof}

\paragraph{Native exact root evaluation.}
The source diagrams and all marked Fox characters are those of
the preceding double-cover computation. An exact nonzero Laurent
minor of the square reduced cyclic-cover presentation was
previously computed and independently audited. Its Galois norm
and the Cayley substitution
$t=(1+iu)/(1-iu)$ give exact rational Sturm intervals for all
candidate roots. At a candidate root the norm multiplicity is
two: for order three the reduced polynomial is rational, giving
a simple root in each of its two conjugate copies. For order five
the coefficients of the reduced polynomial lie in the real
quadratic subfield. The certified nonzero value in the other real
embedding distinguishes the actual root, again with multiplicity
one. Away from $t=1$, the deleted meridional coefficient is
invertible and the square presentation detects precisely the
twisted zero-surgery homology. The simple determinant root
therefore gives length exactly one, not just a potential root.

For every actual root, rigorous complex interval arithmetic
(enclosed root, 256-bit Arb balls) gives a nonzero maximal
rank-revealing minor of the reduced colouring matrix. One
nonpivot coefficient is fixed to $1$; solving the remaining
square system by interval linear algebra encloses the entire
actual kernel vector. The other equations hold exactly because
the determinant has already been proved zero and the rank lower
bound is attained. The signs of $\operatorname{Im}Q$ are
certified by intervals separated from zero, not by a numerical
singular-value test. In particular the computations require no
algebraic approximation of a signature at a nonregular point.
The two independent previously marked direct chamber
computations for $12a_{244}$ and $12a_{810}$, with respectively
orientation-preserving and reversing peripheral identifications,
also recover exactly the sign predicted by the lemma.

The following are all the resulting upper-semicircle regular
chamber values of the averaged Casson--Gordon signature,
starting at the computed one-sided value at $1$ from
Lemma~\ref{lem:marked-slope-specialization}. In the order-five
cases each of the two lines has the same two scalar rows, which
are recorded only once in this display.
\[
\begin{array}{c|r|c}
K&\text{signs of }\operatorname{Im}Q&
      \text{regular }\overline\sigma_t\tau\\\hline
13n_{4720}&+,-&(2,0,2)\\
13a_{2507}&\text{none}&(-2)\text{ on all scalars}\\
13n_{2974}&-&(0,2)\\
13a_{2844}&-,-&(-2,0,2)\\
13n_{3720}&-&(0,2)\text{ on scalar }1\\
            &\text{none}&(2)\text{ on scalar }2\\
13a_{1575}&-&(0,2)\text{ on both lines}\\
13a_{3157}&-&(0,2)\text{ on both lines}\\
13a_{3930}&\text{none}&(-2)\text{ on first line}\\
            &+&(0,-2)\text{ on second line}
\end{array}
\]
For the lower semicircle, the double-cover involution exchanges
$\chi$ and $-\chi$ while fixing the positive meridional exponent;
the corresponding induced matrices are conjugate. Complex
conjugation then reflects the unit circle, reversing the
signature jump. Thus all regular values and the averages at
all singular parameters have been covered. Each is of absolute
value at most two. Since the ordinary signature has absolute
value two, the averaged double-cover genus-one Casson--Gordon
signature inequality is satisfied by every computed eligible
character. Combined with the compatible finite-form quotient
lattices, this gives a precise method limitation for the eight
residual knots. It is not a genus-one surface construction,
does not determine the unaveraged value at a singular parameter,
and does not exclude further higher-cover or other obstructions.

The exact roots, interval and exact-field signatures, and independent calibration controls are in \path{DG_13_Simple_Root_Cup_Casson_Gordon_Replay.zip}\hyperlink{dg-replay-A0067}{\textsuperscript{\scriptsize\sffamily A0067}}.

\phantomsection\label{replay:Low6-Local-Bockstein-Insert}
\subsection{The singular character of $16n_{86850}$}
A double-cover character can have nonzero twisted first Betti number at
the longitudinal filling. In that situation the closed finite-character
signature defect need not equal the regular-circle average of the
Casson--Gordon signature. The following exact local calculation
addresses this issue without making any assumption about continuity
at a singular representation.

\begin{lemma}[An even-layer test]\label{lem:local-even-layer}
Let $M$ be the zero surgery of the twofold cyclic exterior, and let
$\chi$ be a nontrivial finite character of its branched filling.
Write $\phi$ for the integral homomorphism taking the lifted positive
meridian to one. Suppose the local coefficient homology for the
analytic family $\chi\exp(is\phi)$ is generically acyclic and the
torsion $H^2(M;\mathbb C\{s\})$ has only odd-length elementary
divisors at $s=0$. Then the mean of the one-sided regular signature
defects is exactly the closed signature defect for $\chi$ at zero.
\end{lemma}
\begin{proof}
Apply Farber--Levine \cite[Theorem~1.5 and equation~(10)]{FarberLevineEta}. The difference of the exact eta-invariant from the
mean of the two limits is a signed sum of the even-indexed auxiliary
signatures of its local linking pairing. All these signatures are
zero, since only odd-length summands occur. The reference trivial
representation is fixed, so the equality also holds for either
overall sign convention of the signature defect. Induction of the
rank-one coefficient system over the degree-two cover is isospectral
for a pullback metric, and hence gives the same reduced signature
defects on the base. At regular roots-of-unity parameters the
Casson--Gordon signature is the corresponding twisted-minus-ordinary
signature defect by its bordism definition; these parameters are dense
near zero. Taking the regular limits gives the asserted equality.
This argument does not identify any convention-dependent
\emph{unaveraged} signature at the singular point.
\end{proof}

\begin{proposition}[A complete double-cover non-detection for
$16n_{86850}$]\label{prop:86850-even-layer}
For this knot one of its two isotropic cyclic order-nine subgroups of
$H_1(\Sigma_2)\cong\mathbb Z/3\oplus\mathbb Z/27$ survives both
the twisted-Alexander norm test and the averaged signature test
for all finite cyclic characters annihilating the subgroup.
\end{proposition}
\begin{proof}
The marked double-cover norm and signature certificate gives the
surviving subgroup, its three primitive order-nine character orbits,
and its order-three character orbit. For the former, the
longitudinally filled character is acyclic at $t=1$ and the exact
marked closed signature comparison is zero. The twisted orders
have no additional unit-circle singularities. The latter orbit has
marked scalar-cover generator values $(2,0,1,1,0,2)$ modulo~3.
The appended preferred-longitude Fox matrix, after deletion of one
generator column on which the character is nontrivial, has five
columns. Multiplication by individual Laurent monomial units makes
its entries polynomial. Its rank at $t=1$ is three; among its
nonzero maximal minors the minimum $(t-1)$-valuation is two.
The local module therefore has exactly two elementary divisors,
both of length one. Independently the truncated Toeplitz Fox maps
at precisions $k=1,2,3,4$ have nullity $2,2,2,2$.
These are exact operations in $\mathbb Q(\zeta_3)$
on the actual native cover presentation with the preferred longitude.

The integral deck marking and degree-two induction identify this
coefficient system with the marked closed signature comparison.
The finite-character closed signature defect and the sign of the
peripheral slope are both zero. Lemma~\ref{lem:local-even-layer}
therefore proves that the regular-circle mean at this singular
character is zero. The exact exterior minor has no nontrivial unit
root, so the signature is constantly zero elsewhere. Complex
conjugation supplies the inverse character in each orbit.
The previous exact factor norm certificate supplies the other
condition for the same subgroup, completing the non-detection.
No slice disk, positive ribbon result, or higher-cover
non-detection follows from this proposition.
\end{proof}

For comparison the same scalar-cover method gives one length-two
block for each of $15n_{53931}$, $15n_{94339}$ and $16n_{180683}$,
and two length-one blocks for each of the two isotropic order-three
characters of $16n_{843878}$. The order-three characters selected
for $16n_{977108}$ have no local blocks at $t=1$.
The nonzero even-length blocks in the first three examples explain
why a closed finite-character defect alone is insufficient for an
averaged-signature verdict. The supplementary files contain native
dual-cell inverse-Bockstein calculations and their orientation
controls; the final signed conclusions require the marked closed
comparison as well. The broader low-crossing disk-search records
are bounded non-detections only.

The independent local Smith and dual-cell calculations are in \path{DG_Low6_Local_Bockstein_Replay.zip}\hyperlink{dg-replay-A1501}{\textsuperscript{\scriptsize\sffamily A1501}}.

\phantomsection\label{replay:3936-Mutant-Cover-Insert}
\paragraph{A double-cover limitation for the remaining smooth
sliceness question in crossing thirteen.}
The pinned KnotInfo row for $13n_{3934}$ has smooth four-ball genus
zero, whereas that for $13n_{3936}$ has genus interval $[0,1]$.
Both have Alexander polynomial one. Their mutant relation is
listed by Aiello \cite[Table~9]{AielloThompsonIndices}, following
Stoimenow's mutant-knot tables. We independently exhibit a
literal two-step Conway mutation on the pinned diagrams.

Number the crossings from zero in the supplied PD code.
In the first step, the inside crossing set is $\{0,\ldots,5\}$,
the cyclic boundary edge labels are $(26,19,9,22)$,
and the endpoint permutation in zero-based cyclic positions is
$(3,2,1,0)$. In the second step, on the resulting diagram, the
inside crossing set is $\{0,\ldots,11\}$, the cyclic boundary edge
labels are $(26,17,25,16)$, and the endpoint permutation is
$(1,0,3,2)$. Both are rotations about axes in the projection plane:
the cyclic order at an inside crossing is reversed and the over-
and under-strands are interchanged. The exact PD replay and a
separate ribbon-graph checker verify in each step that the inside
and outside subgraphs are connected, exactly four edges meet the
cut, and all four attaching darts lie on a single boundary component
of the planar regular neighborhood of the inside graph. Capping
any other boundary circles on the inside gives the required disk.
The terminal half-edge isomorphism preserves cyclic order and
over/under parity everywhere, identifying the result with the
native $13n_{3934}$ diagram, without a global mirror.
Thus the double branched covers are orientation-preservingly
diffeomorphic: each Conway rotation lifts to a torus map isotopic
to the identity or to the deck inversion, which itself extends
across the tangle cover.

As the double branched cover of a smooth slice disk is a smooth
$\mathbb Z/2$-homology ball, the common integer homology sphere
bounds such a ball. In particular its ordinary correction term
and both conjugation-involutive correction terms are zero:
\[
d(\Sigma_2(13n_{3936}))=
\underline d(\Sigma_2(13n_{3936}))=
\overline d(\Sigma_2(13n_{3936}))=0.
\]
Here the unique spin structure extends, and the vanishing of
the involutive terms follows from the spin rational homology
cobordism invariance
(\cite[Proposition~5.4]{HMInvolutive}).
This is a limitation of these double-cover smooth obstructions,
not a statement of mutation invariance of smooth sliceness.
No deck-marked identification with the slice disk covering
involution is asserted, and no smooth sliceness or concordance
verdict for $13n_{3936}$ follows.

The literal mutation and independent ribbon-graph check are in \path{DG_13n3936_Mutant_Double_Cover_Replay.zip}\hyperlink{dg-replay-A0076}{\textsuperscript{\scriptsize\sffamily A0076}}.

\phantomsection\label{replay:Low6-Signed-Eta-Insert}
\paragraph{Signed evaluation of two singular characters.}
The two crossing-fifteen rows $15n_{53931}$ and $15n_{94339}$ have
cyclic double-cover homology of order nine. Their unique possible
metabolizer therefore gives one nontrivial order-three character
up to conjugation. The preceding exact scalar-cover calculation
gives a single elementary divisor of local length two at the
longitudinal filling. The parity-only lemma does not decide its
mean signature. To avoid an ambiguity from the direction of local
signature-jump normalization, we evaluate the auxiliary linking
form directly on the closed, exactly longitude-filled scalar cover.

Use any ordered triangulation of the closed filling (Regina's
ordering and simplification of the actual native triangulation
are recorded). An oriented edge $ab$ carries the rank-one
monodromy $g_{ab}(t)=\zeta_3^{h_{ab}}t^{e_{ab}}$, where the integer
cocycle $e$ generates the free cohomology and $h$ represents the
finite character. Choose a maximal tree as gauge for $e$ and $h$.
Of the nontrivial order-three characters, up to conjugation and the
three possible free-coordinate shifts, only one has twisted first
Betti number one at $t=1$. This identifies the required character
without forgetting the boundary marking: the actual native
meridian-zero character was independently proved singular and
the exterior minor has no other unit-circle root.

Put $u=t-1$. In the standard simplicial cochain convention with a
cochain based at the first vertex of a simplex,
\[
(\delta x)(abc)=g_{ab}(t)x(bc)-x(ac)+x(ab).
\]
The exact retained cochains satisfy
$\delta(x_0+ux_1)=u^2 y$ modulo $u^3$, with $x_0$ a basis of
the twisted $H^1$ at zero. The leading coefficient of the
cohomological linking form on the length-two generator is
\[
  c=\sum_{[abcd]}\epsilon_{abcd}\,
      x_0(ab) \overline{g_{ab}(1)y_0(bcd)},
\]
where the orientation signs of the ordered tetrahedra are taken
in the orientation inherited by the original filling. This is
inverse Bockstein followed by the Alexander--Whitney cup product,
as in Farber--Levine's equation~(7).
Since $u=is+O(s^2)$ for the real analytic angular parameter $s$,
the real leading coefficient on the length-two block is $-c$.
Reversing the free generator has no effect on this even coefficient.

For the two knots the computed real coefficients are respectively
$-5880$ and $4998$. The same signs are obtained by an entirely
different native induced-character dual-cell calculation, using
the Wirtinger spherical and annular identities. To check the
relative sign of the triangulation and signed surgery conventions,
apply the identical procedure to the two actual ribbon controls
$8_{20}$ and $10_{140}$. Both have a literal oriented single-band
movie to a two-component unlink on the same native diagram,
hence their relevant averaged signatures vanish. Their exact
real coefficients are $-18$ and $-36$; the signed closed
finite-character defects are $+1$ in both cases, the slopes are
zero, and their local modules also consist of one length-two
block. This fixes the relative convention sign (the two
cohomological and signature-defect constructions are each
orientation-natural, so only a single global convention sign
is being fixed, not separate choices for the examples).
The mean defect in the conventions of the preceding surgery
table is the closed defect plus the sign of the raw real
coefficient. Farber--Levine's formula gives no further terms
since there are no other local layers.

In the two crossing-fifteen cases the exact marked closed defects
are $+1$ and $-1$, respectively, and the slopes are zero. They
therefore cancel the respective local even-layer corrections.
There are no nontrivial unit-circle singularities, so the averaged
signatures on the whole circle vanish. This gives a complete
non-detection by the double-cover averaged-signature criterion
for each of the two knots; it proves neither ordinary sliceness
nor homotopy-ribbonness. The paired nontrivial twisted
Alexander factors, and the even $t-1$ multiplicities after the
standard reduction, also provide norm non-detection certificates.

The signed exact triangulation, local lifts, and two literal ribbon controls are in \path{DG_Low6_Signed_Eta_Triangulation_Replay.zip}\hyperlink{dg-replay-A1502}{\textsuperscript{\scriptsize\sffamily A1502}}.

\phantomsection\label{replay:Low6-Cyclic9-Orientation-Insert}
\paragraph{Cyclic-nine orientation check.}
An unoriented homeomorphism of rational homology spheres with
cyclic first homology of order nine has at most one possible
orientation sign: the two signed linking forms cannot be
isometric to one another, since $-1$ is not a square among the
units modulo~9. Indeed, a generator of such a linking form has
value $q/9$ with $q$ prime to~3, and its possible generator
values are exactly $q\{1,4,7\}/9$. Reversing the orientation
replaces this set by its negative, a disjoint set.
The explicit native Seifert matrices $V$ and checkerboard-surgery
matrices $G$ give the generator square classes by inverses of
$V+V^T$ and $G$, respectively, with their fixed global
orientation conventions. In each of the two crossing-fifteen
examples and both ribbon controls the unsigned classes of these
two matrices agree, while the independently certified oriented
closed triangulation comparison has sign~$-1$. This fixes the
relative orientation convention between the two constructions.
The fresh exact common-triangulation replay described below also verifies this sign. Independently the same agreement on the native
$16n_{180683}$ matrices (both classes $\{2,5,8\}$) requires
orientation sign $-1$ of the already reported exact unoriented
homeomorphism. This is an independent algebraic check of its
sign, not a new proof of existence of the homeomorphism.
The new common closed triangulation has 23 tetrahedra and its exact gluing
arrays identify the source and surgery orientation with sign $-1$.
Consequently its marked closed defect $-1$
cancels the direct triangulated even-layer coefficient sign
$+1$ and its generic averaged signature is identically zero.
The initial unsuccessful repeated simplification and relabeling replays
are retained as separate non-detections; the fresh direct marked filling
computation and independent final gluing checker now remove that
identity replay limitation. The nontrivial twisted Alexander factors
are two reciprocal-conjugate pairs, with even reduced $t-1$ multiplicity.
Thus the unique cyclic-nine metabolizer also survives the full double-cover
reduced norm and averaged signature tests.

\paragraph{A further complete norm/signature non-detection in crossing sixteen.}
The independent fresh replay of the native meridian-filled
triangulation of $16n_{843878}$ and its checkerboard-surgery
diagram gives an exact common closed triangulation, with
orientation sign $-1$. Its homology is $(\mathbb Z/3)^2$;
there are two isotropic character lines. Both have exact
closed defect zero and peripheral slope zero. The two local
elementary divisors at the zero filling of either line have
length one, as established by the two independent scalar-cover
Smith calculations. Farber--Levine's even-layer formula thus
gives mean signature zero for both lines. On the first line,
the exact marked Fox minor has no additional unit-circle root,
and its nontrivial factors are reciprocal-conjugate pairs.
The second line need not be resolved at its additional roots:
the first line already survives the reduced norm and averaged
signature tests for every character in that metabolizer
(the two nonzero characters differ by complex conjugation).
This result is a non-detection of the specified double-cover
criteria, not a positive ordinary sliceness conclusion.

The independent exact orientation and local norm/signature certificates are in \path{DG_Low6_Additional_Marked_ND_Replay.zip}\hyperlink{dg-replay-A1500}{\textsuperscript{\scriptsize\sffamily A1500}}.

\phantomsection\label{replay:13n3838-Primitive-AT}
\begin{proposition}
For $13n_{3838}$, $g_4^{\mathrm{top}}=3<4=g_4^{\mathrm{smooth}}$.
\end{proposition}
\begin{proof}
The native ten-dimensional Seifert form has signature $-6$. The
primitive rank-four basis in \texttt{13n3838\_AT\_positive.json}\hyperlink{dg-replay-L305}{\textsuperscript{\scriptsize\sffamily L305}}
restricts the form to
\[
W=\begin{pmatrix}0&0&1&-1\\0&0&0&1\\0&0&-1&0\\-1&0&1&-5\end{pmatrix}.
\]
An exact integral calculation gives $\det(tW-W^T)=t^2$; primitivity
is verified by the maximal minors of the supplied integral basis.
The Alexander-trivial summand therefore gives a genus-three
locally flat surface by Feller--Lewark's genus bound, and the ordinary
signature gives the opposite inequality. The pinned smooth genus is
four. The native diagram, matrix and basis, and independent exact
arithmetic are in \path{DG_13n3838_Primitive_AT_Genus3_Replay.zip}\hyperlink{dg-replay-A0072}{\textsuperscript{\scriptsize\sffamily A0072}}.
This is an improvement of an ordinary genus bound, not a new
sliceness exclusion in the D--G source-open cohort.
\end{proof}

\phantomsection\label{replay:16n977108-Two-Switch-Insert}
\paragraph{An exact unknotting number and a marked Montesinos presentation.}
The knot \(K=16n977108\) in the Dunfield--Gong source has unknotting
number exactly two. Its double branched cover has an oriented rational
surgery presentation on an actual two-component link, of linking number
\(-3\), with coefficients \(9/2,3/2\).
The certificate is in \path{DG_16n977108_Two_Switch_Montesinos_Replay.zip}\hyperlink{dg-replay-A0131}{\textsuperscript{\scriptsize\sffamily A0131}}.
This statement does not determine its sliceness.

Indeed, in the supplied 16-crossing PD diagram the zero-based crossings
1 and 5, of opposite signs, can be switched. The literal sequence
of Reidemeister moves recorded in the certificate consists of four
type-II removals, a type-III move, a type-I removal, a type-III move,
a type-II removal, a type-I removal, a type-II removal, and two type-I
removals. The terminal diagram is a single crossingless component.
This proves \(u(K)\leq2\). Conversely, the Montesinos trick~\cite{MontesinosDoubleCover} applied
to an unknotting sequence of length \(u(K)\) presents
\(\Sigma_2(K)\) as surgery on a link of at most \(u(K)\) components.
The presentation of its first homology has at most that many generators.
Here the actual computed group is \((\mathbb Z/3)^2\), proving
\(u(K)\geq2\).

For the explicit marked presentation, augment each of the two switched
crossings in the unknot diagram by a crossing circle. The literal
local insertion and the surgeries restoring \(K\) are in the replay;
a combinatorial exterior isomorphism sends the restored meridian to
the native meridian up to sign. The two crossing circles bound disjoint
disks, each meeting the branch unknot twice with opposite signs.
In the twofold branched cover of the unknot, which is \(S^3\), each disk
lifts to an annulus with two parallel boundary circles. The original
longitude, represented by a push-off in this disk, lifts to the
annulus framing of each boundary curve. The two annuli are disjoint.
The peripheral certificate first constructs the unbranched cover of
the three-component exterior, then fills the lifted branch meridian,
and retains one boundary circle per annulus as the core of its solid
torus neighborhood. The base meridians and longitudes are recovered by
an exact cellular push-forward on the cusp homology. In the resulting
core meridian basis the two annular longitudes have coefficient
matrix
\[
 F=\begin{pmatrix}4&-3\\-3&2\end{pmatrix}.
\]
The off-diagonal coefficient is the linking number of the two retained
cores, and the diagonal entries are the annular framings relative to
their preferred longitudes.

Here is the filling calculation, including the framing normalization.
A solid torus with two parallel ordinary longitude copies removed is
a pair of pants times a circle. Let \(\lambda\) be the annular fibre and
let \(\mu_1,\mu_2\) be the meridians of the two copies, oriented consistently
with the core. The outer meridian is \(\mu_1+\mu_2\).
The two restored fillings have slopes \(s\mu_i+\lambda\), with
\(s=\pm1\) the coefficient on the original crossing circle.
Such a filling caps the corresponding base boundary with a disk
without introducing an exceptional Seifert fibre. After both caps
one obtains a solid torus; its primitive meridian on the outer
boundary is \(s(\mu_1+\mu_2)+2\lambda\).
Consequently each annulus may be replaced by a single surgery on its
core of slope \(s\mu+2\lambda\). Writing
\(\lambda=\lambda_0+f\mu\), where \(\lambda_0\) is the preferred
longitude, gives surgery coefficient \((s+2f)/2\). The two retained
cores have \((s,f)=(1,4),(-1,2)\), giving the claimed coefficients.
The two linked relations have integral presentation matrix
\[
 \begin{pmatrix}9&-6\\-6&3\end{pmatrix},
\]
whose Smith form is \(\operatorname{diag}(3,3)\).

The replay additionally checks the compressed core surgery against
the native branch-meridian filling using a common oriented closed
triangulation with 21 tetrahedra, including the final gluing arrays
and explicit orientation check. This is independent of the annular
homology computation. It is not a numerical volume comparison, and
does not identify the deck involution on an arbitrary surgery
presentation. No Casson--Gordon defect, signed colored signature,
or obstruction to sliceness follows merely from this description.

In the core meridian generators the rational surgery formula also
gives, up to the overall orientation convention, the linking form
$-2G^{-1}$ modulo $\mathbb Z$, where $G$ is the displayed integral
presentation. Multiplying this by three and reducing modulo three
gives
\[
 \begin{pmatrix}2&1\\1&0\end{pmatrix}.
\]
Its quadratic isotropy equation is $2x(x+y)=0$ in $\mathbb F_3$.
Thus the two metabolizers are exactly the lines spanned by $(0,1)$ and
$(1,-1)$; their annihilating character lines in the dual meridian
basis are respectively spanned by $(1,0)$ and $(1,1)$.
This does not identify the earlier Fox survivor with either of
these marked lines, nor compute a Casson--Gordon defect.

An actual planar surgery diagram is available as well. Applying the
exterior-to-link algorithm of Dunfield--Obeidin--Rudd~\cite{DOR}
to the previously marked two-component exterior produced a
373-crossing diagram, reduced by Regina to a 40-crossing diagram.
A common noncanonical ideal triangulation was found in the bounded
search at round 77. An independent combinatorial replay identifies
the two native cusps in their original order and verifies the
peripheral map $-I$ on each cusp. In particular preferred slopes
$9/2$ and $3/2$ are preserved with their orientations in the surgery.
The planar link has linking number $-3$, as required. No numerical
volume or positive-shape hypothesis is used in this acceptance test.
The raw and reduced diagrams, gluing data and exact cusp maps are
included in \path{DG_16n977108_Actual_Planar_Marked_Core_Replay.zip}\hyperlink{dg-replay-A0128}{\textsuperscript{\scriptsize\sffamily A0128}}.
This is a marked presentation of the surgery, not a sliceness result.

\phantomsection\label{replay:Native-13n3936-Complete-Four-Frontier-Second}
\paragraph{Four retained historical frontiers and their second bands.}
Of the 26 earlier multivariable-rank surviving first-fission
frontier records on the native $13n_{3936}$ diagram, we
independently rebuilt all 26 original marked bands. Two
returned, after one cap, to the original underlying knot;
20 gave terminal signatures already represented in our
current first-fission frontier. Four uncapped terminal
diagrams with new exact signatures remained. For these four
specific marked first movies we enumerated the simple second
bands of length at most four and twist parameter at most
one, excluding the shortest-band specifications of the same
length and twist bounds on each diagram (the earlier
frontier search had considered shortest second bands).
There were 7093 enumerated specifications, 2726 excluded
from the new pool by this shortest-band comparison, and
4367 tested nonshortest specifications. Every one of the
4367 actual second oriented fissions was independently
rebuilt and accounted for by the following exact endpoint
predicate: 3645 nonzero pairwise linking, 325 a component
with nonunit Alexander polynomial, 295 a nonzero
multivariable Fox minor excluding the unlink, and 102
a nontrivial preferred longitude under an explicit
finite Wirtinger representation. The latter 102
retained terminal diagrams comprised 97 two-component
diagrams after one actual cap and five three-component
diagrams with no cap. All 102 peripheral words and their
finite permutation images were independently checked, as
were the actual first and second movies with recorded
local and height cap histories.
Thus no two-band disk is obtained from any of these four
specified first movies by a second band in the stated finite
pool and then only caps. This is a complete result for
those recorded second-band specifications, not an exclusion
of all two-band ribbon disk presentations of the knot.

The actual marked movies and complete finite-pool reconstruction are
in \path{DG_20261224_Native_13n3936_Complete_Four_Frontier_Second_Replay.zip}\hyperlink{dg-replay-A0340}{\textsuperscript{\scriptsize\sffamily A0340}}.

\phantomsection\label{replay:Source-Open-Q9-Q11-ND}
\paragraph{Additional ninth- and eleventh-cover split-primary tests.}
We fixed 420 source-open knot/cover/prime triples with an odd
prime-primary component of order $p^2$ and two distinct reciprocal
deck eigenvalues, not $\pm1$. The roster was selected by exact
Alexander resultants and native polynomial verification, excluding
previously used triples in the frozen search ledger. Both
primitive eigenline characters were evaluated using two distinct
induced Fox minors, with cyclotomic CRT reconstruction and a
coefficient bound before normalization. Factorization is over
the exact cyclotomic field, not a finite-field factorization claim.
A separate product identity check on every nondetection constructs
an explicit monic norm on a surviving branch; no appeal to the
claimed irreducibility of its factors is needed for that certificate.
At the frozen checkpoint 410 triples on 172 distinct knots have records:
all 410 are exact norm nondetections, and
10 roster triples were not completed in the exact-field run. The independent norm-product
verification gives 442 explicit monic norm branches in the
nondetections (at least one per nondetected triple). These data prove no
new nonsliceness assertion. They do not rule out higher character orders,
other primes or cover degrees, or other obstructions. The first
order-89 field computation exceeded the default PARI stack; its
failed attempts and the bounded larger-stack retry are retained. In the separate modular pass all 109 eleventh-cover order-89 triples returned a nondetection; this includes the ten not completed in the exact-field run, and does not certify a cyclotomic norm on those ten. The full
native input, archived selected roster, coefficient lists, independent
norm-product receipts and the bounded failure records are in
\path{DG_Source_Open_Q9_Q11_Split_Primary_Replay.zip}\hyperlink{dg-replay-A1850}{\textsuperscript{\scriptsize\sffamily A1850}}.

\phantomsection\label{replay:Late-Low-Genus-Bounded-Searches}
\paragraph{Further bounded small-crossing genus searches.}
For each of the four remaining twelve-crossing positive ordinary
topological genus intervals, we tried the two fixed ribbon stabilizers
$8_{20}$ and $10_{140}$, whose ribbon controls were checked explicitly.
Across eight completed searches there were 111 diagram variants,
14,003 eligible single or opposite-pair crossing-change candidates
and 24,532 two-smoothing candidates. These searches did not certify a
genus-one upper after stabilization. Three further integer-genus-three
upper-certificate searches, for $13a_{1575}\#13n_{2974}$, $13a_{3157}\#13n_{2974}$ and $2\cdot13n_{4720}$ (all positive copies in the archived conventions), were also nondetections; the actual signed
bounds in the preceding results are unchanged. Additionally, two
attempted surgery-core recognition procedures for $16n_{977108}$,
using a staged checkerboard presentation and geodesic drilling, did not
return the required exact marked identity. The successful native
two-core presentation is given separately, and failure of these
alternative searches is not a nonsliceness theorem. The finite
inputs, code and failure records are in
\path{DG_Late_Low_Genus_Bounded_Searches_Replay.zip}\hyperlink{dg-replay-A1467}{\textsuperscript{\scriptsize\sffamily A1467}}.

\phantomsection\label{replay:Odd-Primary-Actual-Linking-ND}
\paragraph{Marked higher-primary linking refinement and non-detections.}
In addition to the complete exclusions above, two further source rows
\(19nh\_139705080\), \(19nh\_162060649\) have elementary
17-primary groups of rank six in their eightfold branched covers,
with three two-dimensional deck eigenspaces at \(8,15,-1\).
The 8 and 15 eigenspaces pair nonsingularly with one another,
and the \(-1\) eigenspace pairs with itself. A deck-invariant
half-order isotropic character subgroup must therefore have
intersection dimensions summing to two on the reciprocal pair
and dimension one in the self-reciprocal eigenspace. Thus there
are at most
\[
 18(1+18^2+1)=5868
\]
candidate subspaces, before using the actual pairing. An exact
modular nonnorm witness was found on 5867 of these for each
knot. The sole surviving space in each case was found to be
isotropic for the actual marked linking form, so the test did
not establish nonsliceness. The remaining 43 projective deck
orbits of each survivor were tested at twelve conjugation-stable
residue primes; none supplied an additional nonnorm witness.
These are finite non-detections, not norm proofs over the
cyclotomic field.

The pairing was computed by the native zero-surgery cellular
diagonal: let \(X\) be the marked character cocycle matrix,
represented by its integer residues, and \(B_2\) the exact
lifted Fox boundary matrix. The integral Bockstein is represented
by \(Y=XB_2^T/p\); the chain diagonal cap matrix \(P\)
gives the pairing \(YPX^T\bmod p\). The boundary filling
meridian is killed in the character marking, so the torsion
pairing on the cyclic cover of zero surgery agrees, up to
the common boundary orientation sign, with that on the branched
cover. We used the actual native Wirtinger word map and tracked
all Tietze eliminations and cyclic sheets to transport the
characters. The chain identities, cocycle conditions, symmetry,
rank, and invariance under the deck action are checked exactly.
Changing the planar face basing tree and evaluating the cap
pairing directly as lifted signed paths gave the same matrices.
The possible overall sign has no effect on isotropy. The
same method audited another 130 bounded odd-primary elementary
rank-two or rank-four cases with nonsplit deck action:
122 of their first surviving spaces were already isotropic,
and in the other eight a further isotropic space survived
the modular test. No additional source classification is
credited from this pass.

For the five newly proposed projected homotopy-ribbon
obstruction rows, the fourfold 5-primary groups were also
examined using mixed characters. Three have group
\((\mathbb Z/25)^3\), with cyclic deck eigenspaces at
\(2,3,-1\bmod5\); one has two reciprocal cyclic
\(\mathbb Z/25\) eigenspaces. The invariant metabolizer
annihilator choices in each reciprocal cyclic pair are its
opposite exponents, and for a cyclic self-paired length-two
sector the subgroup is the order-five subgroup. Mixed
order-five and order-25 modular norm tests left survivors.
The fifth row \(19nh\_000153392\) has group
\((\mathbb Z/5)^4\oplus\mathbb Z/25\); the deck eigenspaces at
\(2,3\) are elementary of dimension two each, and
the self-paired \(-1\) sector is cyclic of length two.
The liftability equations verify that the sole character
direction lifting to order 25 is in that sector. Its
self-annihilating subgroup is necessarily the order-five
subgroup. Hence there are at most \(1+6^2+1=38\)
invariant half-order candidates. Of these 31 have an explicit
modular nonnorm witness. The actual marked cohomological
pairing in the recorded five-dimensional character basis is
\[
 \begin{pmatrix}
 0&0&4&4&0\\
 0&0&2&3&0\\
 4&2&0&0&0\\
 4&3&0&0&0\\
 0&0&0&0&0
 \end{pmatrix}\pmod5.
\]
Its one-dimensional radical is exactly the liftable sector.
The direct cap and alternate basing-tree checks both agree.
Of the seven bounded modular survivors exactly two are isotropic
for this form; an isotropic annihilator remains possible.
No claim of ordinary sliceness or nonsliceness is made.

For each of these two surviving isotropic subspaces of
\(19nh\_000153392\), we then computed the full cyclotomic
Fox determinant by exact algebraic-field elimination and factored
the reduced polynomial over \(\mathbb Q(\zeta_5)\).
There were thirteen and eleven projective deck orbits respectively.
All these norms hold exactly, not just after field reduction.
Scalar multiples are Galois conjugate, deck translates give
equivalent characters, and the zero character is not required
for the nontrivial-character test. Therefore both of these
actual annihilators pass the indicated norm test in this cover;
the norms persist under coefficient extension for these same inherited characters; this does not decide new characters, other primes, or other cover degrees.

The marked pairings, exact orbits, finite-field receipts and exact norm products are in \path{DG_Odd_Primary_Actual_Linking_ND_Replay.zip}\hyperlink{dg-replay-A1535}{\textsuperscript{\scriptsize\sffamily A1535}}.

\phantomsection\label{replay:16n977108-Final-CG-Insert}
\paragraph{Completing the order-three double-cover check for $16n_{977108}$.}
The preceding exact planar marked-core certificate gives the surgery
coefficients $9/2,3/2$, and the two annihilating projective character
lines $(1,0)$ and $(1,1)$ in the ordered core-meridian basis. We now
evaluate both finite defects in the orientation of the native cover.

Replace each half-integral coefficient by attaching a local
\(+2\)-framed meridian and giving the core integer framing \(5\) or
\(2\), respectively. In each case the slam-dunk subtracts (1/2)
from the core coefficient. The two meridian clasps are included in the
literal PD certificate, with linking (-1) between each core and its
own meridian and zero with the other core. In the resulting
component order the integral surgery matrix is
\[
 G=\begin{pmatrix}
 2&-1&-3&0\\
 -1&2&0&0\\
 -3&0&5&-1\\
 0&0&-1&2
 \end{pmatrix},
\]
where the original cores have indices (2,0), and the respective
new meridians have indices (3,1), all zero-based.
For the two projective core characters the initial labels on this
four-component link are \((0,0,1,2)\) and \((1,2,1,2)\).
The former is converted to an all-nonzero character by two marked
framed handle slides. In the current component order at each step
the column additions are $e_2\mapsto e_2+e_0$ and, after the
first recorded reordering, $e_1\mapsto e_1+e_3$.
The associated literal fusion bands are
\texttt{a2f7\_0\_1} and \texttt{Z1e11f1\_0\_-1}.
The blackboard-framing corrections after the harmless component marks are three positive kinks (from writhe $-1$ to framing $2$) and one positive kink (from writhe $1$ to framing $2$), respectively. The exact blackboard-framed parallels, oriented component transport,
and congruence $G\mapsto U^T G U$,
$h\mapsto U^{-1}h$ are retained in the replay.
The final labels in the first case are \((2,1,1,2)\)
and the final matrix is
\[
 \begin{pmatrix}
 2&-2&1&0\\
 -2&1&-1&-1\\
 1&-1&2&0\\
 0&-1&0&2
 \end{pmatrix}.
\]
Both surgery matrices have signature two.

For each of the two characters the grouped two-colour signature at
the third roots of unity is (1), the coloured nullity is zero,
the sum of linking numbers across different colours is (-2),
and the framing correction
\(\frac{2}{9}\sum_{i,j}(3-h_i)h_jG_{ij}\) is zero.
Using the integral-surgery formula of Cimasoni--Florens as stated by Toffoli~\cite[Theorem~4.20 and Remarks~4.21--4.22]{ToffoliRho}, with the colour-coalescence correction~\cite[Proposition~2.5]{CimasoniFlorens},
with the convention twisted minus ordinary signature, gives
\[
 \sigma_{\mathrm{CG}}(\Sigma_2(K),\chi)=1-(-2)-2+0=1
\]
for both characters, hence also their conjugates.
These values have an independent integer-arithmetic replay:
multiply the coloured Kashaev matrices at order three by three
and use the characteristic polynomial of the resulting symmetric
integer matrix. Its roots are real, so the two Descartes variation
counts are exact positive and negative inertia counts (the remaining
multiplicity is at zero). The replay returns the same coloured
signatures and nullities using this method, rather than the earlier
rational congruence reduction alone.

The earlier actual native Fox calculation gives a root-free reduced
norm on one of the two isotropic lines, with
$H_1(E(\lambda);\mathbb C_\chi)=0$ and peripheral slope $s=-1$
for the positive preferred longitude convention of the marked
specialization lemma. The raw Wirtinger conjugator is the inverse
preferred longitude, explaining the sign in this slope; the
retained native peripheral certificate is used, not the
previously tentative checkerboard-surgery orientation.
Since both possible isotropic lines have the same signed closed
defect, no additional matching of those two lines to the surgery
meridians is necessary. The specialization formula gives
$\overline\sigma_1\tau(K,\chi)=1-1=0$ on the root-free norm
survivor, and there are no further unit-circle roots on that line.
This completes the double-cover norm/averaged-signature
non-detection for this last low-crossing row. It is not a vanishing
claim for the full Casson--Gordon Witt class, a higher-cover test,
or a proof of sliceness. No ordinary four-genus bound changes.

The independently checked framed slides, native Fox specialization and two inertia replays are in \path{DG_16n977108_Final_Closed_CG_Replay.zip}\hyperlink{dg-replay-A0130}{\textsuperscript{\scriptsize\sffamily A0130}}.

\phantomsection\label{replay:High-Endpoint-Semiangle-Boundary-Links}
\paragraph{A normal-surface endpoint gate.}
On an actual ideal triangulation of a compact link exterior
with torus boundary, a semi-angle structure assigns
$\alpha,\beta,\gamma\geq 0$ to the three pairs of opposite
tetrahedron edges, with $\alpha+\beta+\gamma=\pi$ and
total angle $2\pi$ around each global edge. Normal
triangles have combinatorial area zero; a normal
quadrilateral avoiding the pair of edges with angle
$\alpha$ has area $2\alpha\geq 0$. The sum of these
areas on a closed normal surface $S$ is $-2\pi\chi(S)$,
by the edge equations and Euler characteristic.
If the exterior were reducible, an essential sphere
could be put in normal form, contradicting this
nonnegative area. See Luo--Tillmann~\cite[Theorem~2]{LuoTillmannAngles} for the
semi-angle/normal-Euler-characteristic formulation,
and Futer--Gu\'eritaud~\cite[Theorem~2.8(a) and Proposition~2.11]{FuterGueritaudAngles} for the normalization and area
argument. Thus the presence of a semi-angle structure
on an actual link exterior with at least two components
excludes every immediate split-unknot cap: a split
component would give a sphere separating nonempty
sets of link components and hence essential in the
exterior. Nonnegative, rather than strictly positive,
angles suffice for this irreducibility conclusion.
No hyperbolic metric or volume assertion is necessary.

We applied this gate to all 30 open fourth-fission
terminal records in our earlier E6 experiment and
the 30 smallest distinct open third-fission routes
chosen from the E5 residual. The earlier E5 log had
213 open records, of which 28 are repeated identical
route receipts; after the 56 component exclusions,
157 residual records represent 129 distinct marked
routes. The selected 60 original marked fissions
and cap histories were independently replayed,
preserving the original link object through the
height-cap projection to avoid reordering its
components. Independent halfedge component
extraction found 62 nonunit Alexander-polynomial
component occurrences and 108 individually unknotted
component occurrences, with at least one nontrivial
component on each of the 60 terminal links. Thus
none of these recorded terminal links is already
the unlink. A targeted finite $A_5$ search supplied
explicit nonidentity preferred-longitude images for
52 of the 108 unknotted component occurrences, all
independently verified by native arc traversal
and direct permutation action.

An exact semi-angle certificate was obtained for
all 30 chosen E5 terminal links and two of the
30 E6 terminal links. Independent recomputation
from the actual terminal PD codes using Regina's
deterministic native link-complement construction
also produced a rational semi-angle vector for each
of these 32 links (34 to 55 tetrahedra). An independent
integer check verifies that every tetrahedron angle
triple sums to its scale, every global edge angle
sum is twice the scale, and all entries are
nonnegative, using the actual tetrahedron-local edge
indices. The same 52 individually unknotted
component occurrences on these 32 links are thereby
certifiably not immediate split caps. The 28
other E6 links did not admit a verified semi-angle
structure in the bounded tested triangulations;
this is not evidence that they are reducible.
The gate is classical normal-surface theory used as
an exact certificate, not a numerical hyperbolic
volume heuristic. None of these observations rules
out a split cap after later bands, nor do they
classify the original source knot.

For completeness, the bounded negative experiments on the
remaining E6 endpoint cohort consisted of six seeds of
up to five actual topology-preserving 2--3 or 3--2
Pachner moves per recorded triangulation, followed by
semi-angle feasibility tests; no additional verifier-positive
vector was found. Independent deterministic complement
constructions and the fixed-seed topological triangulation
alternatives give the same set of 32 positive certificates.
The dual marked Tietze and length-decreasing relator-word
cap test had no positive result on the 30 E6 endpoints.
A small nonabelian finite-permutation extension (bounded
$S_5$ and $\operatorname{PSL}(2,7)$ classes) did not give
an additional target-longitude image. Four bounded normal
sphere recognitions each timed out. These are specifically
bounded negative attempts, not proofs of irreducibility,
splitness, or nonexistence of subsequent fission movies.
The residual 28 links are addressed by the separate
explicit boundary-link word certificates below.
\paragraph{Explicit boundary-link certificates and a structural limit
of the nilpotent and rank gates.}
For the 28 remaining E6 terminal records with three components,
the bounded finite and angle tests leave two individually
unknotted components in each record without an immediate
split-cap certificate. There is an exact structural reason
that all nilpotent longitude tests, and the multivariable
rank-deficiency test, are uninformative on this cohort.
For each of these 28 literal terminal diagrams let
$G=\pi_1(E(L))$ and let $\mu_1,\mu_2,\mu_3$ be the based
meridians of the three indicated native base arcs. There is
an explicit homomorphism
\[
 \rho:G\longrightarrow F_3=\langle x_1,x_2,x_3\rangle
\]
with $\rho(\mu_i)=x_i$, and with each based preferred
longitude mapping to the identity. The certificate consists
of a freely reduced word in $x_1,x_2,x_3$ assigned to every
native Wirtinger arc, with maximum final word length 17.
A direct free-word recursion stabilized in four iterations
on every diagram; the maximum arc-word lengths at the
iterations were $7,7,21,17$. An independent verifier
reconstructed the Wirtinger arcs by the under-to-under
segment endpoints, checked each base marking explicitly,
freely reduced each relator and each based preferred
longitude word by adjacent inverse cancellations, and
obtained all 28 exact positive receipts. The source
diagrams and prior marked fission and cap receipts are
retained. These are 28 diagram records, not a claim of
28 distinct link isotopy classes.

In particular, each of the 28 links is a boundary link.
This is the classical marked meridian characterization
of Smythe~\cite[pp.~70--71]{SmytheBoundary}.
For completeness, realize $\rho$ by a map from the compact
link exterior to the wedge of three circles, which is a
$K(F_3,1)$. On the $i$th boundary torus the specified
peripheral pair is taken (up to the common conjugation
from the chosen path to the torus) to $(x_i,1)$.
Consequently the boundary restriction is homotopic to
the standard projection onto the $i$th circle in the
meridional coordinate, constant in the longitudinal
coordinate. Perform these homotopies on the boundary
collars. Choose an interior point of each of the three
open edges of the wedge, and make the map transverse to
these points in their interval neighborhoods, preserving
the standard boundary projections. Their preimages are
mutually disjoint, properly embedded, cooriented surfaces
in the oriented exterior. For the $i$th point the only
boundary curve is one preferred longitude on the $i$th
torus. Discard any closed components and attach the
standard disjoint longitude-to-core annuli in the three
tubular neighborhoods. This produces disjoint oriented
Seifert surfaces for the three link components.
None of this asserts that the Seifert surfaces are disks,
or that any component is a split unknot.

The consequences for the tests are all-degree statements.
Let $\iota:F_3\to G$ send $x_i$ to $\mu_i$, and let
$\gamma_k$ denote the lower central series. Since the
Wirtinger meridians are conjugates of the three base
meridians, their images generate the abelianization of
every nilpotent quotient $G/\gamma_kG$. In a group of
nilpotence class less than $k$, the iterated commutators
in a set of abelianization generators generate every
successive quotient $\gamma_j/\gamma_{j+1}$.
Induction through the finite lower central filtration
therefore shows that the same set generates the entire
nilpotent quotient. Thus $\iota$ induces a surjection
$F_3/\gamma_kF_3\to G/\gamma_kG$ for each $k$.
The left inverse induced by $\rho$ makes this map an
isomorphism. Since the marked longitudes have trivial
$\rho$-image, each belongs to $\bigcap_k\gamma_kG$.
In particular, every homomorphism to a nilpotent group
kills each of these marked longitudes, without any bound
on the nilpotence class. This verifies a structural
limitation of nilpotent endpoint tests, not triviality of
a longitude in the full link group. For comparison, the
independent integral Magnus-expansion calculations through
degrees five and six also give all 84 longitude words
equal to one in the respective truncated algebras, and all
Wirtinger relations satisfied there.

Moreover $\rho\circ\iota=\mathrm{id}$ and both maps preserve
the meridian abelianization. The induced homomorphisms on
commutator abelianizations are therefore split module maps
over $\Lambda=\mathbb Z[t_1^{\pm1},t_2^{\pm1},t_3^{\pm1}]$.
In particular $F_3'/F_3''$ embeds as a direct summand of
$G'/G''$. The universal abelian cover of the wedge of
three circles has first homology of rank two over the
fraction field of $\Lambda$ (its cellular boundary has
rank one). The multivariable Alexander module of each of
these links consequently has rank at least two. Thus the
multivariable rank-deficiency condition used to reject a
three-component unlink completion cannot reject these
particular endpoint links. This does not say that their
Alexander modules have no other obstructions, nor that
the full link group is free.

The complete marked endpoint roster, exact angle vectors, finite representations, independent free-word and lower-degree Magnus checks, and bounded negative experiments are in \path{DG_20261224_High_E56_Exact_Endpoint_Boundary_Links_Replay.zip}\hyperlink{dg-replay-A0301}{\textsuperscript{\scriptsize\sffamily A0301}}.

The full geometry lane, with all 64 archive identifiers, checksums, citation locators and consolidated proof fragments, is indexed in \path{DG_20261224_Geometry_Final_Index_and_TeX.zip}\hyperlink{dg-replay-A0275}{\textsuperscript{\scriptsize\sffamily A0275}}.

\phantomsection\label{replay:HighJump-Final-Provenance}
\paragraph{Final provenance of the native nineteen-crossing integral extension.}
The additional certificates consist of 84 ordered proof steps: 78 exact native
source blocks, five divided-jump augmentations, and one final three-unit
fine-root augmentation.  They produce precisely 5,356,299 additional
independent integral directions at cutoff nineteen (not an exhaustive
calculation of the rank).  An ordering is given in
\path{R69_rank_chain_chronological.tsv}\hyperlink{dg-replay-L306}{\textsuperscript{\scriptsize\sffamily L306}}; the exact proof-archive identifiers,
SHA256 checks and native source provenance are in
\path{R69_final_stage_audit.json}\hyperlink{dg-replay-L307}{\textsuperscript{\scriptsize\sffamily L307}},
\path{R69_raw_source_index_full.tsv}\hyperlink{dg-replay-L308}{\textsuperscript{\scriptsize\sffamily L308}}, and
\path{R69_raw18_source_index_full.tsv}\hyperlink{dg-replay-L309}{\textsuperscript{\scriptsize\sffamily L309}}.
The original compressed native source is identified by its XZ index,
byte range, header/footer checks, raw-member SHA256 and complete decoded-row
SHA256.  Exact source bytes are retained separately in RawBlocksA--M
and the earlier block-62 upper archive, with each archive's size, SHA256
and Library identifier in the index.  RawBlocksL and M preserve the last
two actual source blocks (93 and 92).  The native18 inputs used for
other high-cutoff deductions are independently indexed as Raw18BlocksA/B
and the earlier 4/12/20 source archive.  This is a finite, explicitly
bounded sample, not a census completeness assertion.

\paragraph{Final three fine-root units.}
After the last normal stage (block92), three additional actual native
block130 witnesses were independently rechecked against the frozen final
protected mask. Their primitive trace polynomials, written in increasing
coefficient order, are
\[
(-73,156,-122,37,3,-5,1),\quad
(-25,90,-123,74,-18,1),\quad
(-17,28,-24,35,-42,26,-8,1).
\]
They are respectively represented by the actual marked native DT words
\path{fisMObPKaRNQGDJCLHe},
\path{oEGARCKBLNFPqIsJHmD}, and
\path{gqenrmoIKpHsfclajbd}.
The rational sign-isolating intervals have endpoints
\((369,370)/256\), \((448,449)/256\), and \((347,348)/256\).
The full normalized trace polynomial of each witness is exactly
one irreducible factor up to sign.  The three factors are distinct
and absent from the frozen mask with SHA256
\par\noindent\texttt{1b94115f7d315ed0d248e822}\allowbreak \texttt{d6378b34c24c00fd28c1794a}\allowbreak \texttt{a92d1437ac244d09}.\par
The prior fine-mesh actual-word source audit, exact Regina
DT-to-PD and Alexander recomputations, factorization, and independent
alternate deleted-Fox determinant/DT pairing all pass.  Thus their
three half-jump coordinates give a diagonal signed unit matrix
annihilating all previously protected ordinary jump directions.
They are appended as the final proof step, not inserted among
the earlier normal stages, and count only after this final mask check.
Their replay archive is
\path{DG_Rank_R69_FineFinal130_Replay.zip}\hyperlink{dg-replay-A1691}{\textsuperscript{\scriptsize\sffamily A1691}},
SHA256 \path{64c2c389be23a4734de59187c2c3a3139e32849245e898af1408b845555d1868}.
Any continuation must append these three exact factor supports to the
protected mask before selecting further witnesses.  The last normal
chain contributes 5,356,296 directions and the final diagonal
augmentation therefore gives 5,356,299, simultaneously as improvements
of the topological and smooth ordinary and ambient direct-summand
lower bounds at nineteen crossings.

The separate smooth-only ordinary lower increments of 6, 7 and 69
through seventeen, eighteen and nineteen are not upper-bound
deductions and are not ambient retraction directions. The separately
proved common upper deductions are 806, 1,398 and 1,799 cumulatively;
the topological-only upper deductions are 0, 12 and 42. No
additional smooth-only upper deduction is claimed.

The final 84-step chronological audit, source and archive locators, and replay scripts are in \path{DG_Rank_R69_Final_Index_Replay.zip}\hyperlink{dg-replay-A1690}{\textsuperscript{\scriptsize\sffamily A1690}}.

\phantomsection\label{replay:Kstar-Q8-Partial-CG-ND}
\paragraph{A further marked order-eight calculation on \(K_*\).}
The exact archived six-component surgery presentation of the
threefold branched cover was reused, with the actual signed
peripheral identification. For eight mixed nontrivial
order-eight characters the zero-labeled components were
literally deleted from the surgery link, preserving the
crossing identities and orientations of the surviving
components. The relative twisted and ordinary signature
corrections were computed in the marked fundamental-group
presentation, with the appended primitive meridian and
the prescribed character values. The remaining supporting
diagrams have 110, 175, or 173 crossings. Their exact
Cimasoni--Ferretti--Liu~\cite{CFLSeven} diagrammatic multivariable signature
values (with the colors used in this calculation) are,
in the recorded order,
\[
 2,10,2,11,5,5,11,10,
\]
each with multivariable link nullity zero. These are by
themselves link signature values, not the Casson--Gordon
defects of the closed surgery manifolds.

For the first two characters there is a simpler route to
the finite closed defect. Reversing the component with
character value 7 or 5 respectively, and conjugating its
character value, makes the nonzero labels equal to
\(4,1,4,1\) and \(4,3,4,3\), respectively, up to
the recorded component permutation. The two resulting
colors are algebraically split from one another: their
total cross linking is zero. The framing-block sums
for the two colors are \(-32,-10\). Thus the integral
surgery formula in Toffoli~\cite[Theorem~4.24]{ToffoliRho} applies even
though the original labels did not all generate the
cyclic group. The orientation-sensitive colored diagram
calculation with these merged colors gives signatures
7 and 15, and the exact resulting branch finite defects
are both \(-1\) with nullity zero. All component
permutations and signs compatible with the archived
linking marking gave those same values. For the other six characters the smaller reference links
with the same signed linking matrices were used to correct
the actual link signatures, by the cut-and-paste identity
from Toffoli~\cite[Proposition~4.18 and Theorem~3.9]{ToffoliRho}. The
reference surgery was changed to one with all labels units
by actual framed parallel copies and fusion bands. Both
possible signs of the oriented push-off fusion and all
component reorientations were enumerated; the actual
signed linking matrix selects a unique choice up to global
conjugation. The transported character is obtained from
the explicit surgery matrix congruence. All eighteen
reference Kirby slides admit independent literal replay (the six
full shrink/slide chains and their final finite correction arithmetic
were also replayed):
the framed parallel, the attaching components, the band,
the signed linking congruence, and the serialized component
marking were all checked. The six reference correction
constants (including the relative correction) are
\(-3,-11,-6,-6,-11,-11\), respectively.
Consequently the eight exact finite branch defects in the
recorded order are
\[
 -1,-1,-1,0,-1,-1,0,-1,
\]
with branch nullity one at the fourth and seventh positions
and zero otherwise. None satisfies the finite slice
obstruction strict inequality.

The marked axis exterior calculation verifies the
branch-to-zero-fill signature correction: it is
\(+1,+1,+1,0,+1,+1,0,+1\), respectively, and the
zero-filled twisted homology nullity is zero in all eight
cases. Thus the finite closed-zero-surgery defect at the
regular specialization \(t=1\) is zero for every one
of the eight characters.

There is also an exact global regular-signature
non-detection for these primitive order-eight characters.
For the actual marked partially-filled axis presentations,
the primitive lifted meridian height and the character
values give a one-variable Fox matrix. Adding the actual
preferred longitude relation yields the closed-zero-surgery
presentation. The gcd of its maximal (rank four) Fox
minors, over \(\mathbb Q(\zeta_8)[t^{\pm1}]\), was
computed exactly. Every rank-drop point of the closed
local system is in its zero set. Taking the full
coefficient norm to \(\mathbb Q[t]\) and using the
rational Cayley coordinate \(t=(1+iu)/(1-iu)\), the
gcd of real and imaginary parts was isolated by exact
rational root arithmetic. The only possible finite Cayley
roots are \(u=\pm1\); the omitted point \(t=-1\)
was checked separately. Evaluation in the actual coefficient
field distinguishes these possibilities. In each of the
first, second, fifth and sixth rows there is precisely
one of the two points \(t=i,-i\); in the third and
eighth there is only \(t=-1\); in the fourth and
seventh there is no unit-circle root. In particular, in
each row the complement of the possible singular set in
the unit circle is connected. The regular closed
signature defect is locally constant on that complement
(the twisted homology is zero there) and is zero at
\(t=1\), so it vanishes throughout the regular set.
Its two-sided averaged value is also zero at the
possible singular point.

The threefold cover group is \((\mathbb Z/64)^2\).
The actual marked character-basis deck matrix modulo 64 is
\(\left(\begin{smallmatrix}32&17\\47&31\end{smallmatrix}\right)\), which satisfies
\(D^2+D+I=0\). The fixed-free order-three deck action makes this
a rank-one module over the unramified quadratic
2-adic ring modulo 64, so its deck-invariant half-order
annihilator is the unique exponent-eight submodule of order 64.
The eight primitive representatives modulo deck
translation and conjugation exhaust its primitive
order-eight characters. The calculation concerns
precisely these characters and their regular or averaged
signature functions; it is not a proof of Witt triviality,
not a claim about other characters or covers, and not
a sliceness proof.

For the larger colored matrices an exact sign certificate
avoids relying on floating-point eigenvalue signs.
The entries lie in the real cyclotomic field generated
by \(\alpha=2\cos(\pi/q)\), with a rational isolating
interval for the indicated real root. To handle a singular
matrix, a nonsingular principal minor is first located
by finite-field symmetric elimination. If the matrix is
partitioned as
\[
 \begin{pmatrix}B&D\\D^T&E\end{pmatrix},
\]
the exact cyclotomic linear equations \(BQ=D\) are solved
by representing multiplication in the number field over
\(\mathbb Q\), and both \(BQ=D\) and \(D^TQ=E\) are
checked by exact field arithmetic. Thus the Schur complement
vanishes and only the inertia of \(B\) remains, together
with the confirmed zero directions. The minor's inertia
is obtained by certified interval symmetric elimination:
evaluate each entry on the rationally isolated interval,
use an interval-verified sign for each one-dimensional
pivot, or a two-dimensional block whose determinant
interval is strictly negative. Every update is an
enclosure for the corresponding exact Schur complement.
If a required sign is undecided, refine the interval and
increase precision; an undecided sign is never accepted.
All actual inertia receipts contain the field polynomial,
sparse matrix, isolating interval, and certified pivot
enclosures. Independent small rational and cyclotomic
controls, including singular examples, agreed with
the prior exact field elimination. Moreover, every one of the forty
recorded actual, merged-color, reference and slid signature matrices
was independently replayed at 384-bit rigorous interval precision;
all twenty-four support-marking choices, the four merged-color values,
and the twelve reference/slid values agree. This acceleration
changes no obstruction theorem and creates no new
sliceness verdict for \(K_*\).

The exact marked surgery, all eight primitive orbit calculations, the eighteen literal signed slides, the forty independent matrix receipts, and the Fox/Cayley root-support audit are in \path{DG_SR_Final_Bounded_0525_Replay.zip}\hyperlink{dg-replay-A1737}{\textsuperscript{\scriptsize\sffamily A1737}}.

\section{Additional verified census refinements and search limitations}\label{sec:new-genus-refinements}

\subsection{Guide to the positive sliceness constructions}\label{sec:positive-proof-guide}
The new positive conclusions illustrate several complementary routes. The routes and their limitations are grouped below.
\begin{itemize}
\item \textbf{Four native derivative constructions.} A genus-four native marked Seifert surface for \texttt{18nh\_01814106} contains an actual primitive zero-framed derivative whose four-component zero surgery is $\#^4(S^1\times S^2)$: two independent native drillings and exact marked free-group calculations certify it. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR} then gives handle-ribbonness in a smooth homotopy four-ball, and hence ordinary locally flat sliceness in the standard four-ball; this first argument alone does not give a standard smooth disk (Proposition~\ref{prop:01814106-rlink}). Subsequently, the actual marked derivative link was recovered; one component is split unknotted by its trivial preferred longitude, and a single coherent fission of the remaining three gives the four-component unlink. Disjoint standard smooth caps then yield an ordinary smooth slice disk (Proposition~\ref{prop:01814106-standard-smooth}). A second native genus-four derivative gives the same positive conclusion for \texttt{19nh\_000889975}. Its 112 actual polygonal arc segments, four marked preferred slopes and a single exact Tietze elimination give the free group of rank four; the earlier finite compatibility test did not prove this result (Proposition~\ref{prop:000889975-rlink}). For this second knot we then recover the actual meridian-marked derivative in a 28-crossing four-component diagram. One coherent band fission gives the five-component unlink, verified independently. Its disjoint smooth derivative disks permit compression of the original pushed-in genus-four Seifert surface in the standard smooth four-ball, proving ordinary smooth sliceness (Proposition~\ref{prop:889975-standard-smooth}). This is an affirmative smooth decision, not merely smooth sliceness in a homotopy four-ball and not an assertion that the original knot is ribbon. A genus-five native derivative for \texttt{19nh\_029859281}, with 229 rational polygonal arcs and an independently rebuilt marked five-cusp exterior, similarly realizes the free group of rank five after the actual preferred zero-surgeries (Proposition~\ref{prop:029859281-rlink}). The actual five-component derivative is then recovered with its meridians. One split unknot and two coherent fissions on the marked remaining four-component link give disjoint standard smooth disks for the entire derivative, proving standard smooth sliceness of this third knot (Proposition~\ref{prop:029859281-standard-smooth}). An additional marked genus-three Seifert surface for $18nh_{00352799}$ has three disjoint primitive zero-framed cut curves with actual zero-surgery group free of rank three. The exact Tietze reduction, native polygon-arc replay and independent drilling give a fourth locally flat disk through the $R$-link route (Proposition~\ref{prop:352799-rlink}); this particular proof only supplies a smooth homotopy four-ball. A fourth independent standard smooth disk is then obtained by recovering the actual marked 22-crossing derivative link and fissioning it to the four-component unlink, followed by disjoint disk compression (Proposition~\ref{prop:352799-standard-smooth}).

\item \textbf{Integral disk-group and Ext certificates.} Exact integral presentation reduction for epimorphisms to $BS(1,2)$ gives fifteen further locally flat homotopy-ribbon disks, including ten beyond the five also certified geometrically. A recovered previously untested cyclic integral presentation gives one further independent affirmative disk for \texttt{19nh\_152949245}: its twisted module is explicitly isomorphic to the integral dualizing module, with vanishing Ext (Proposition~\ref{prop:ft-152949245-direct}). An independently replayed three-generator marked presentation gives a further positive disk for \texttt{19nh\_015031864}; its actual integral five-by-four Fox matrix reduces to a cyclic dualizing module, again giving the required Ext vanishing (Proposition~\ref{prop:ft-015031864-small}). Subsequently, an integral noncyclic module for $19nh_{016405137}$ has Ext vanishing by a Laurent-pole elimination criterion: horizontal relations exclude integer-prime denominators and constrain the possible complex poles of a hypothetical nonintegral functional; two finite cyclotomic coefficient matrices then exclude all surviving principal parts. The actual native epimorphism gives a locally flat homotopy-ribbon disk with group $BS(1,2)$ by Friedl--Teichner (Proposition~\ref{prop:ft-016405137-pole}); smooth sliceness remains open. For $19nh_{152949244}$, a second actual noncyclic module is resolved by a different integral pole argument: the primitive horizontal determinant bounds the possible root orders, and the coefficient recurrence eventually becomes constant. A finite collection of exact full-rank principal-part systems then proves integral Ext vanishing and gives a locally flat homotopy-ribbon disk (Proposition~\ref{prop:ft-152949244-eventual-pole}).

\item \textbf{A smooth obstruction (not a positive disk).} In the smooth category we also combine Grlj\char39 s integral $e$-condition with odd integral liftability of the same mod-two slice-disk class. For $17nh_{2815526}$ the odd Bockstein is injective on the exact finite parity relaxation; two global odd sign choices have independently verified raw ranks. Its existing genus-one upper gives exact smooth genus one, whereas ordinary topological sliceness stays undecided (Corollary~\ref{cor:2815526-odd-bockstein}).

\item \textbf{A further noncyclic disk-group construction.} A third noncyclic Ext vanishing computation, for $19nh_{150282399}$, treats the genuinely eventually periodic coefficient recurrence. The conditional general Laurent-pole lemma and the three independently checked examples explain how finite horizontal relations and exact principal-part systems can certify integral duality without a cyclic presentation (Lemma~\ref{lem:ft-eventual-periodic-pole}, Proposition~\ref{prop:ft-150282399-periodic-pole}). No statement about standard smooth sliceness follows.

\item \textbf{Marked fissions and transferred topological sliceness.} Actual oriented one-band fissions from five nineteen-crossing knots give a split unknot and a knot with Alexander polynomial one; Freedman's theorem and the reversed ribbon concordance yield locally flat slice disks. The two methods overlap on these five species and the census counts each once. Precise marked identifications of their lower knots give a separate result: $19nh_{048638987}$ and $19nh_{116757363}$ have topological genus zero but smooth genus one, via Grlj's obstruction on the corresponding fourteen-crossing knots. The three other lower diagrams have the same smooth sliceness question as $14n_{21673}$ up to mirror and orientation; this question remains open. Additional actual split-cap movies give the same topological genus zero and smooth genus one for $18nh_{05562640},\allowbreak 18nh_{19094137},\allowbreak 19nh_{057160491},\allowbreak 19nh_{054018939},\allowbreak 19nh_{057160493}$ and $19nh_{116757368}$. The first of these is concordant to the mirror of the generalized Conway knot $13n_{866}$, yielding infinite smooth order. Further marked fissions from nine source knots transfer locally flat sliceness from Alexander-polynomial-one lower knots; eight have exact smooth genus one via published nonsliceness of the identified lower knots, including two concordant to Conway and therefore of infinite smooth order (Propositions~\ref{prop:near-source-refresh-six} and \ref{prop:near-source-refresh-three}). An independently replayed arc-cut targeting method transfers topological sliceness to four further source knots and smooth genus one to eight source knots, seven of which already had positive locally flat disk certificates; six remaining transfer paths identify open smooth questions with specific lower knots (Proposition~\ref{prop:cut-arc-fourteen}). A further cut-arc and partial-shadow round supplies four more topological genus-zero decisions and six exact smooth genus-one decisions, including another knot concordant to Conway (Propositions~\ref{prop:cut-arc-second-four} and \ref{prop:near-source-refresh-third-four}).

\item \textbf{Explicit ribbon upgrades of derivative caps.} The four standard smooth disks are in fact ribbon disks: their actual derivative cap movies consist only of minima and coherent mergers, and the planar collar with parallel zero-framed disk caps adds only mergers. Corollary~\ref{cor:four-native-ribbon-derivatives} gives fusion-number upper bounds $9,9,13,7$ in the corresponding order $19nh_{000889975},\allowbreak 18nh_{01814106},\allowbreak 19nh_{029859281},\allowbreak 18nh_{00352799}$. These bounds are not claimed to be minimal.

\item \textbf{Native unlink derivatives and standard ribbon disks.} Three additional standard ribbon disks are obtained for $19nh_{000616024}$, $19nh_{019761670}$ and $19nh_{009668884}$, all previously proved locally flat slice by actual handlebody extensions. On their actual native genus-four Seifert surfaces, a saturated isotropic derivative is realized by disjoint embedded curves and is itself an unlink: the four marked preferred longitudes are null-homotopic in the derivative exterior itself, not merely after zero surgery. Each mixed peripheral basis is transported to the actual meridian and preferred longitude. Dehn's lemma and disjoint disk replacements, followed by ribbon compression, give eight minima and seven mergers for each (Propositions~\ref{prop:616024-unlink-derivative}, \ref{prop:19761670-unlink-derivative} and \ref{prop:9668884-unlink-derivative}). These last three improve their smooth genus to zero without changing the count of topological slice decisions.

\item \textbf{Additional marked derivative caps.} Another actual four-component unlink derivative on the native genus-four surface of $19nh_{000267780}$ supplies a standard ribbon disk, eight minima and seven mergers (Proposition~\ref{prop:267780-unlink-derivative-ribbon}). This source was previously undecided in both categories: its earlier marked threefold norm obstruction excluded only one rational branch, and the actual unlink derivative lies on the surviving branch. A further native genus-two derivative of $19nh_{002636628}$ matches the two-component ribbon link $L12n529$ of Dunfield--Gong, not merely its unmarked complement. Two independent transports of literal transverse meridians, together with the preferred surface zero-framings, identify the actual derivative with this link; the independently replayed one-band fission to the three-component unlink gives a cap movie. Planar compression with parallel caps gives six minima and five mergers (Proposition~\ref{prop:2636628-ribbon-derivative}). Both original ordinary genera were undecided and its integer genus remains one. A tenth construction uses the actual genus-four derivative of $19nh_{000595986}$: a free zero-surgery group first supplies a locally flat disk, and a separately marked coherent band to the five-component unlink supplies standard ribbon caps, yielding a fusion-number upper bound of nine (Propositions~\ref{prop:000595986-rlink} and~\ref{prop:000595986-standard-ribbon}).

\item \textbf{Existential handle-slide proofs.} For two further native genus-four surfaces, those of $19nh_{000597238}$ and $19nh_{001197876}$, marked primitive derivatives have actual preferred zero surgeries with free fundamental group of rank four; exact independent native subdivision, peripheral marking and Tietze certificates establish two more locally flat slice decisions (Propositions~\ref{prop:000597238-rlink} and~\ref{prop:001197876-rlink}). These $R$-link constructions alone do not give standard smooth disks. For $19nh_{001197876}$, however, a split unknot and one member of a zero-framed parallel pair can be removed from the actual derivative; the remaining marked two-component link has preferred zero surgery $\#^2(S^1\times S^2)$ and an unknot component. Property 2R of the unknot and the preservation of disjoint zero-framed ribbon caps under handle slides give a standard ribbon disk by the original native derivative compression (Theorem~\ref{thm:001197876-property2r-ribbon}). No fusion bound is claimed because no explicit slide sequence is supplied. For $19nh_{000597238}$, the marked derivative reduces to a three-component $R$-link with a certified three-tunnel system, whose actual compact complement is a genus-four handlebody. Stable Generalized Property R, followed by reverse zero-framed slides, restoring a parallel and native planar compression, gives a standard ribbon disk without an explicit slide sequence (Theorem~\ref{thm:597238-stable-propertyr}).

\item \textbf{Scope and distinction between ribbon movies and existence.} At that checkpoint twelve formerly undecided census knots had been proved ribbon in the standard smooth ball, without conflating particular ruled-out rational branches with ordinary nonsliceness. Ten of those proofs exhibit actual cap movies or unlink derivatives; the last two use existential handle-slide theorems and supply no explicit complete slide sequence or numerical fusion bound.

\item \textbf{Geometric method and validation.} The computational construction starts with an actual primitive normal level in the native compact knot exterior and computes its integral Seifert form by relative push-off. Saturated invariant Lagrangians guide a search over actual disk-band spines, using short lattice bases and exact noncrossing polygon arcs. It then drills the actual curves in the marked filled sphere. Fox rank and component-polynomial tests are rapid necessary screens, whereas the final cap or trivial-longitude proofs establish actual embedded disks. The standard compression argument is classical, and an extension over a handlebody or a free zero-surgery group by itself is not asserted to supply a ribbon disk in the standard smooth ball. The concordance-based transfers above use actual marked concordances, not coincidence of polynomials or three-manifold volumes.
\end{itemize}

\subsection{Individual extra-cohort smooth-genus proof locators}\label{sec:individual-extra-smooth-guide}

The following tables give the individual identifiers and the proof locations for the separate Alexander-polynomial-one cohorts. All have topological four-ball genus zero. The lower arguments use the integral $e$-condition of Grlj together with even Steenrod squares (including exact mod-eight chain contractions, injection and paired zero-form tests), or the odd integral Bockstein. The upper bounds use actual marked ribbon endpoints, partial derivative compressions along simultaneously unknotted cut curves, or verified crossing-change cobordisms. A full derivative rank obstruction does not preclude a partial upper-bound construction. The exact-genus, positive nonexact, and upper-only rows are distinguished; the last group does not settle smooth sliceness. Identifiers are grouped by certified genus interval, then crossing number and Seifert genus. The page locator distinguishes individual proof fragments even where several share one numbered section. These entries are separate from the original 1,429-source roster.

\begin{longtable}{@{}lrrrll@{}}
\caption{Lower crossings: exact smooth genus.}\label{tab:extra-smooth-low-exact}\\
\toprule
Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\
\midrule\endfirsthead
\toprule Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\\midrule\endhead
\bottomrule\endfoot
\texttt{16n170532} & 3 & 0 & $1$ & Prop.~\ref{prop:low16-170532-sano-grlj-partial} & \pageref{prop:low16-170532-sano-grlj-partial}\\
\texttt{16n205928} & 3 & 0 & $1$ & Sec.~\ref{sec:new-low16-205928-upper} & \pageref{sec:new-low16-205928-upper}\\
\texttt{16n225792} & 3 & 0 & $1$ & Prop.~\ref{prop:low16-225792-sano-grlj} & \pageref{prop:low16-225792-sano-grlj}\\
\texttt{16n297565} & 3 & 0 & $1$ & Sec.~\ref{sec:new-low16-297565-exact} & \pageref{sec:new-low16-297565-exact}\\
\texttt{16n343580} & 3 & 0 & $1$ & Sec.~\ref{sec:new-low16-343580-upper} & \pageref{sec:new-low16-343580-upper}\\
\texttt{16n547759} & 3 & 0 & $1$ & Prop.~\ref{prop:low16-547759-sano-grlj} & \pageref{prop:low16-547759-sano-grlj}\\
\texttt{16n764296} & 3 & 0 & $1$ & Prop.~\ref{prop:low16-764296-paired-grlj} & \pageref{prop:low16-764296-paired-grlj}\\
\texttt{16n828009} & 3 & 0 & $1$ & Prop.~\ref{prop:low16-828009-sano-grlj} & \pageref{prop:low16-828009-sano-grlj}\\
\end{longtable}

\begin{longtable}{@{}lrrrll@{}}
\caption{Lower crossings: smooth sliceness unresolved.}\label{tab:extra-smooth-low-upper}\\
\toprule
Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\
\midrule\endfirsthead
\toprule Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\\midrule\endhead
\bottomrule\endfoot
\texttt{14n18909} & 3 & 0 & $[0,1]$ & Prop.~\ref{prop:low-partial-derivative-eight} & \pageref{prop:low-partial-derivative-eight}\\
\texttt{14n21673} & 3 & 0 & $[0,1]$ & Prop.~\ref{prop:k14n21673-cover} & \pageref{prop:k14n21673-cover}\\
\texttt{14n10011} & 4 & 0 & $[0,1]$ & Prop.~\ref{prop:k14n10011-cover} & \pageref{prop:k14n10011-cover}\\
\texttt{15n103703} & 3 & 0 & $[0,1]$ & Prop.~\ref{prop:low-partial-derivative-eight} & \pageref{prop:low-partial-derivative-eight}\\
\texttt{15n110439} & 3 & 0 & $[0,1]$ & Prop.~\ref{prop:low-partial-derivative-eight} & \pageref{prop:low-partial-derivative-eight}\\
\texttt{15n123414} & 3 & 0 & $[0,1]$ & Prop.~\ref{prop:low-partial-derivative-eight} & \pageref{prop:low-partial-derivative-eight}\\
\texttt{15n138033} & 4 & 0 & $[0,1]$ & Prop.~\ref{prop:small15-three-upper-one-spine} & \pageref{prop:small15-three-upper-one-spine}\\
\texttt{15n27582} & 4 & 0 & $[0,1]$ & Prop.~\ref{prop:small15-three-upper-one-spine} & \pageref{prop:small15-three-upper-one-spine}\\
\end{longtable}

\begin{longtable}{@{}lrrrll@{}}
\caption{Higher crossings: exact smooth genus in the tracked top-slice extra cohort.}\label{tab:extra-smooth-high-exact}\\
\toprule
Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\
\midrule\endfirsthead
\toprule Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\\midrule\endhead
\bottomrule\endfoot
\texttt{17nh\_0004389} & 3 & 0 & $1$ & Prop.~\ref{prop:high17-0004389-exact-even} & \pageref{prop:high17-0004389-exact-even}\\
\texttt{17nh\_0010647} & 3 & 0 & $1$ & Avci~\cite{Avci545}, Prop.~\ref{prop:positive-genus-17-upper} & \pageref{prop:positive-genus-17-upper}\\
\texttt{17nh\_0048459} & 3 & 0 & $1$ & Prop.~\ref{prop:high17-0048459-exact-even} & \pageref{prop:high17-0048459-exact-even}\\
\texttt{17nh\_0088648} & 3 & 0 & $1$ & Sec.~\ref{sec:new-88648-actual-upper1} & \pageref{sec:new-88648-actual-upper1}\\
\texttt{17nh\_0181492} & 3 & 0 & $1$ & Prop.~\ref{prop:recovered-17nh0181492-exact-joint-pair} & \pageref{prop:recovered-17nh0181492-exact-joint-pair}\\
\texttt{17nh\_0238759} & 3 & 0 & $1$ & Prop.~\ref{prop:high17-0238759-exact-odd-beta} & \pageref{prop:high17-0238759-exact-odd-beta}\\
\texttt{17nh\_0284352} & 3 & 0 & $1$ & Prop.~\ref{prop:high17-0284352-exact-even} & \pageref{prop:high17-0284352-exact-even}\\
\texttt{17nh\_0290144} & 3 & 0 & $1$ & Prop.~\ref{prop:recovered-17nh0290144-exact-joint-pair} & \pageref{prop:recovered-17nh0290144-exact-joint-pair}\\
\end{longtable}

\begin{longtable}{@{}lrrrll@{}}
\caption{Higher crossings: smooth sliceness unresolved in the tracked top-slice extra cohort.}\label{tab:extra-smooth-high-upper}\\
\toprule
Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\
\midrule\endfirsthead
\toprule Knot & $g_3$ & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Proof & Page\\\midrule\endhead
\bottomrule\endfoot
\texttt{17nh\_0605990} & 2 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0005136} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0007253} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0008930} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0016316} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0033361} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0035454} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\texttt{17nh\_0041075} & 3 & 0 & $[0,1]$ & Sec.~\ref{sec:recovered-broad-70-further-0325-upper} & \pageref{sec:recovered-broad-70-further-0325-upper}\\
\end{longtable}

\phantomsection\label{sec:new-source42-geometry}
\paragraph{Genus-one surfaces through newly constructed ribbon endpoints.}
We reconsidered the 42 remaining rows of the fixed 1429-knot source
crosswalk with smooth four-genus intervals \([1,2]\) (25 rows) or
\([0,2]\) (17 rows). Instead of requiring a crossing switch or a
genus-one saddle movie to terminate at the unknot or a previously
tabulated small slice knot, we searched for a ribbon disk of the actual
new endpoint. On the native marked diagrams we tested 4,497 single or
opposite-sign double crossing switches and 7,092 pairs of oriented
resolutions. Of the distinct endpoint diagrams retained after strict
elementary isotopy, 696 passed the reciprocal-factor Alexander norm,
square-determinant and signature-zero filters. These filters were
only priorities for the search. A bounded band enumeration on 159
candidate endpoints tested 31,481 actual bands and produced 40
independent positive endpoint-ribbon certificates.

Every credited route starts with actual signed native crossing changes:
37 opposite-sign pairs and three single changes. A single crossing
change gives an oriented genus-one cobordism, and two opposite-sign
double points can be removed by one oriented tube on the immersed
annulus, again giving genus one. We then independently reconstructed
the endpoint ribbon band on its marked planar half-edge graph,
including its dual-face path, orientation parity, old directed
strands and planarity. Each resulting two-component link was
independently reduced by an explicit sequence of Reidemeister moves
to two disjoint zero-crossing circles. Capping those circles
constructs a ribbon disk for the actual endpoint in the standard
smooth four-ball. This proves smooth four-genus at most one for
the original source knot.

The 25 old \([1,2]\) intervals all refine to \([1,1]\).
The 17 old \([0,2]\) intervals include 15 refinements to \([0,1]\).
The two remaining rows in this first bounded pass are
\path{19nh_029934686} and \path{19nh_049895115}. This is not a
sliceness decision for the 15 rows with lower bound zero, and
the two failed searches imply no impossibility result. The exact
source identifier, marked PD, change positions/signs, endpoint
diagram, actual band, literal Reidemeister trajectory, old lower
bound and new interval are indexed in the associated replay packet.

\phantomsection\label{sec:new-source42-cont41}
\paragraph{Longer-band continuation.}
We extended the short-band search on the two remaining source rows
to previously untested bands with dual-face path length at most three
and absolute twist at most three. For \path{19nh_049895115}
a further actual ribbon endpoint was obtained and independently replayed
with the same marked-band and literal unlink certificate protocol.
Thus the 42-row ledger now contains 25 exact smooth genus-one
decisions and 16 new upper bounds refining \([0,2]\) to \([0,1]\).
The remaining row \path{19nh_029934686} still has smooth genus
interval \([0,2]\) at this checkpoint. In particular none of the 16
refined intervals alone is a smooth-sliceness decision.

\phantomsection\label{sec:new-source42-last}
\paragraph{Completion of the 42-row upper-bound ledger.}
For the last row, \path{19nh_029934686}, two actual oriented
crossing resolutions on the native diagram (zero-based indices 5 and
11, before either resolution) split and then merge the components,
giving an oriented two-saddle genus-one cobordism. After literal
Reidemeister reduction its outgoing knot diagram has 14 crossings.
An independently regenerated combinatorial isomorphism of the
peripherally marked exteriors identifies this endpoint, up to
orientation or mirror image, with the KnotInfo knot $13n_{2927}$.
The cusp matrix in meridian--longitude bases is
$\operatorname{diag}(1,-1)$, so the map extends across meridional
solid-torus filling to a homeomorphism of the knot pairs in $S^3$.
Sliceness is unaffected by mirroring or reversing orientation.
The pinned KnotInfo database (2026.12.16 release) records smooth
four-genus zero for the actual native $13n_{2927}$ diagram. We use
that external source verdict to cap the genus-one cobordism; we do
not claim a new ribbon disk for the endpoint or for the source knot.
A direct one-band search on the reference diagram tested 650 bands
without a disk, a bounded nondetection only.

Consequently all 42 previously upper-two rows have a smooth
four-genus upper bound of one: 25 intervals refine from $[1,2]$ to
$[1,1]$, and 17 refine from $[0,2]$ to $[0,1]$. The latter 17
remain smooth-sliceness unresolved at this stage. The first 41
upper bounds have literal endpoint ribbon-disk certificates, whereas
the final upper bound uses the cited independent KnotInfo
smooth-slice value and an actual marked knot equivalence.

\phantomsection\label{sec:new-source42-refdisk}
\paragraph{Independent ribbon disk for the final endpoint reference.}
Although the published KnotInfo smooth-slice value for $13n_{2927}$
suffices to cap the marked genus-one cobordism above, we also found
an explicit ribbon disk for the actual pinned reference diagram.
The first oriented band fission has marked specification
\path{0e15_0_1} and dual-face path $(7,9,1)$. On its actual
two-component outgoing diagram, the second oriented band fission
has specification \path{0337_0_0} and dual-face path $(1,0,5)$.
Both bands were independently reconstructed on their marked planar
half-edge graphs; their old oriented strand counts are respectively
$(9,17)$ and $(8,10,10)$. The resulting actual three-component
14-crossing diagram reduces by ten explicitly replayed
Reidemeister moves to three disjoint zero-crossing circles.
Capping them by three minima and reversing the two successive
fissions gives a connected ribbon surface of Euler characteristic
$3-2=1$ with one boundary component, hence a ribbon disk.
Thus the final upper bound for \path{19nh_029934686} does not
require reliance on the external slice label. Together with the
41 earlier endpoint ribbon disks, this completes the geometric
upper-bound proofs for all 42 previous smooth-upper-two source rows.

\subsection{A finite-residue certificate stable under character and covering enlargement}\label{sec:new-residue-tower}
\label{sec:finite-residue-tower-parity}
Compare Brejevs~\cite[Theorem~1 and Proposition~11]{BrejevsStableTAP},
which gives a stable-norm test for prime-order characters using
characteristic-zero powering. The following sufficient nonnorm
certificate instead works at an involution-stable residue prime and
permits simultaneous enlargement of the coefficient field and the
covering degree.
\begin{lemma}\label{lem:finite-residue-tower-parity}
Let $p$ be an odd prime, $F=\mathbb Q(\zeta_{p^h})$, and let $\ell\ne p$ be a rational prime with $\ell\equiv-1\pmod{p^h}$. Fix a residue map of the cyclotomic integers to $k=\mathbb F_{\ell^2}$ sending $\zeta_{p^h}$ to a root of exact order $p^h$. Give $F[z^{\pm1}]$ the involution conjugating coefficients and sending $z$ to $z^{-1}$; give $k[z^{\pm1}]$ the analogous involution with coefficient Frobenius $x\mapsto x^{\ell}$.
Suppose $D$ is a nonzero Laurent polynomial with coefficients integral at the selected prime and nonzero reduction $\bar D$. Suppose $\bar D$ contains a monic irreducible nonzero-constant factor $f$ satisfying:
\begin{enumerate}
\item $f$ is fixed up to a Laurent unit by the residue involution, and its multiplicity in $\bar D$ is odd;
\item $d=\deg f$ is prime to $p$;
\item no distinct roots of $f$, nor a root of $f$ and a root of the cofactor $\bar D/f^{\operatorname{ord}_f\bar D}$ with nonzero constant term, have ratio of $p$-power order. In addition, no root of $f$ is of $p$-power order.
\end{enumerate}
Then at every coefficient enlargement $F\subset F'=\mathbb Q(\zeta_{p^{h'}})$ and every restriction of Laurent scalars $w=z^{p^b}$, the corresponding restricted order (up to multiplication by Laurent units and insertion/deletion of factors supported at $w=1$) cannot be a conjugate-reciprocal norm in $F'[w^{\pm1}]$.
\end{lemma}
\begin{proof}
Extend the selected prime to the cyclotomic integers of $F'$. Its residue field is an extension $k'/k$ of $p$-power degree: the extension of cyclotomic fields has $p$-power degree, and $\ell$ has residue degree two at the initial field. Complex conjugation lies in the decomposition group at every such prime, since some odd power $\ell^{p^r}$ is $-1$ modulo $p^{h'}$ (by the elementary lifting of $\ell\equiv-1\pmod{p^h}$ for odd $p$). The involution on $k'$ is its unique involution extending that on $k$. Thus the residue involutions commute with extension. Since $d$ is prime to $p$, $f$ remains irreducible over $k'$. Restricting scalars along $w=z^{p^b}$ takes its distinct nonzero roots to distinct roots, by hypothesis; the image set is the full conjugate orbit of degree $d$. The transformed irreducible factor is again fixed by involution because powering commutes with conjugate reciprocation. By the collision hypotheses its local multiplicity in the restricted reduced order is the same odd multiplicity, and it is not supported at $w=1$.

For completeness, Smith reduction over the characteristic-zero Laurent PID presents each cyclic summand by its Laurent order. Upon restriction of scalars, multiplication by that order on the free rank-$p^b$ module for the variable extension gives its norm determinant. Products of these determinants give the restricted torsion order, up to Laurent units. This matrix can be formed over the local ring of cyclotomic integers, and reduction commutes with its determinant. Over an algebraic closure of the residue field, the map $z\mapsto z^{p^b}$ is separable and etale away from zero because $p\ne\ell$; local lengths therefore add over preimages. This proves the asserted multiplicity formula, also for arbitrary Laurent monomial units. The resulting reduced determinant is nonzero since it is the norm of a nonzero polynomial in the finite field extension $k'(z)/k'(w)$.

If the characteristic-zero restricted polynomial were a norm up to units, write it as $u(w) H(w)H^\#(w)$, for a nonzero Laurent polynomial $H$, with $u$ a Laurent monomial unit. Multiplying $H$ by a suitable scalar makes all its coefficients integral at the stable local prime and at least one a unit. This is possible since the coefficient ring is a discrete valuation ring; the scalar changes only $u$. Conjugation preserves the local valuation. The product $H H^\#$ has nonzero reduction since the residue Laurent polynomial ring is a domain. As the restricted polynomial has nonzero reduction, the scalar part of $u$ now has valuation zero. Reduction would therefore express the restricted determinant as a Laurent unit times $\overline H\,\overline H^\#$, whose multiplicity at a fixed irreducible is even. Inserting or deleting a factor supported at $w=1$ cannot affect the selected irreducible. The odd multiplicity contradicts this conclusion.
\end{proof}

\paragraph{Exhaustive residue collision test.}
For an irreducible cofactor $g$ of degree $e$, all roots of $f$ and $g$ lie in $\mathbb F_{\ell^{2\operatorname{lcm}(d,e)}}$. Every ratio of $p$-power order in that field has order dividing $p^v$, where
\[
 v=v_p(\ell^2-1)+v_p(\operatorname{lcm}(d,e)).
\]
Here the equality is the odd-prime lifting-the-exponent identity. Compute $R(y)=\operatorname{Res}_z(f(z),g(yz))$. The resultant has roots precisely the relevant ratios, and its degrees and nonzero constant term can be checked directly. In the self case divide by $(y-1)^d$, which is exactly the multiplicity of the trivial ratio by separability. In the distinct-factor case no ratio one occurs. The gcd with $y^{p^v}-1$ tests all possible nontrivial $p$-power ratios at once (using modular powering in the quotient by the resultant, not a huge expanded polynomial). Include $g=z-1$ to exclude collisions with the surgery denominator or the trivial-character ordinary support. A modular extension of this lemma may only be used when the exact marked character extends to a disk exterior, for instance by the separately established Artin--Rees extension lemma. It does not replace that topological requirement.

\subsection{Further degree-six odd-primary obstructions}\label{sec:new-phi6-phase1}
\label{subsec:phi6-odd-primary-fixed-prime}
\begin{theorem}\label{thm:phi6-odd-primary-fixed-prime}
The 28 previously topologically unresolved knots listed in Table~\ref{tab:phi6-odd-primary-fixed-prime}
are not locally flat slice. Each has
\(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\).
The 21 rows marked cyclic additionally have infinite order in both
concordance groups. No order is asserted for the other seven rows.
\end{theorem}
\begin{proof}
Write \(p=t^2-t+1\) and \(A\) for the integral Alexander module.
The monic native determinant \(p^2\) and its reduction modulo every
prime show that \(A\) is free of rank four over \(\mathbb Z\).
In the rationally cyclic case the rational Blanchfield metabolizer of
a putative disk is \(pA_{\mathbb Q}\); use the primitive quotient
\(A/(A\cap pA_{\mathbb Q})\). In the rationally split case \(pA=0\).
The three-adic completion of \(\mathbb Z[t]/(p)\) is a ramified
quadratic DVR. The rational disk-kernel intersection with the
completed Eisenstein module is a saturated rank-one submodule;
its annihilator in the ordinary integral dual is a primitive free
line. There is no perfect-trace assertion at the ramified prime.
Modulo three or nine the primitive projective lines number 12 or
108. Every character of the primitive quotient in the cyclic case,
or of one of these lines in the split case, therefore annihilates
the disk kernel.

These characters extend after enlarging the sixfold cover by a
power of three. Specifically, let \(B\) be the disk-exterior Alexander
module. Exact completion with respect to \((3)\) and compactness of
the boundary lattice give descent to the image in \(B/3^s B\)
for sufficiently large \(s\). The finite nature of this quotient
follows from Laurent torsion modulo three, using ordinary exterior
circle homology at \(t=1\) and rank comparison. Extend to the
Pr\"ufer three-group and average over the prime-to-three part of the
action of \(t^6\). This preserves the restriction, since \(t^6\) is
trivial on the marked quotient. Consequently the character genuinely
extends over a degree \(6\cdot3^b\) cover; no prime-power-cover
sliceness theorem is applied directly to degree six.

Reduction at a prime over three removes the finite character and
proves fraction-field acyclicity by comparison with the ordinary
infinite-cyclic complex, also after restriction to the larger cover.
Localize the cyclotomic Laurent PID at any irreducible prime fixed
by coefficient conjugation and variable inversion. Its boundary
Blanchfield form is metabolic: the boundary kernel is the image
of relative \(H_2\), and duality and Bockstein identify its elements
with restrictions of the dual of exterior \(H_1\) into the
injective quotient of the fraction field by the DVR. This gives
precisely the functionals vanishing on the boundary kernel, so the
kernel equals its annihilator and the local length is even.
This holds at off-unit primes as well as at unit-circle roots.

Each new off-unit witness is an involution-fixed irreducible factor
over \(\mathbb Q(\zeta_{3^h})\), of degree coprime to three and odd
multiplicity. Irreducibility persists through the coefficient tower
by the tower degree identity. For a root ratio of order \(3^j\)
between factors of degrees \(d,e\), its field degree satisfies
\(3^{\max(0,j-h)}\le de\). Thus the exact resultant
\(\operatorname{Res}_z(f(z),g(yz))\) and gcd tests against all
such cyclotomic polynomials exhaust all possible root collisions
(remove \((y-1)^d\) for self-comparison and include the root-one
factor). The powered fixed prime remains irreducible and has the
same odd local length, a contradiction. For previously excluded
lines the earlier unit-root product obstruction is also retained.

The original signed Wirtinger relations, primitive marked quotient
and character-line exhaustions are independently replayed by the
two-sheet recurrence, rational rank and Smith checks. Two Fox
deletions agree with an independent dense alternate-deletion CRT
reconstruction using separate primes. Factor irreducibility and
the collision tests pass independent modular factor-degree and
resultant-interpolation checks (or independent exact factorization).
Every split line has an obstructing character; in the cyclic case
one character suffices.

For repeated sums of a rationally cyclic row the leading
Blanchfield residue is a nonzero rational scalar times the same
norm on each copy. Hence the disk kernel must lie in
\(pA_{\mathbb Q}\) on every coordinate. Use a selected obstructing
character on the first copy, trivial on the rest. The trivial
characters on the other copies have root-one support only, because
their Alexander roots are sixth roots of unity. The separating
meridional annuli and fillings are acyclic at the selected prime,
and the local lengths add. The odd length persists, proving
infinite order for the cyclic rows.

Finally the frozen integral-genus and native smooth upper
certificates give upper bounds one for all rows, proving the genus
equalities. The detailed local-ring proof, native markings, exact
replay and crosswalk are in
\path{DG_Phi6_Odd_Primary_Phase1r3_Replay.zip}\hyperlink{dg-replay-A1601}{\textsuperscript{\scriptsize\sffamily A1601}}.
\end{proof}

\begin{center}\small
\begin{longtable}{llll}
\caption{Degree-six, three-primary detections. The last column is a
character modulus, not a concordance order.}
\label{tab:phi6-odd-primary-fixed-prime}\\
\toprule Knot & Module & Former smooth interval & Character order(s)\\
\midrule\endfirsthead
\toprule Knot & Module & Former smooth interval & Character order(s)\\
\midrule\endhead
\texttt{17nh\_1731498} & split & \([0,1]\) & 3\\
\texttt{17nh\_2815529} & split & \([0,1]\) & 3\\
\texttt{18nh\_09087370} & split & \([0,1]\) & 3\\
\texttt{18nh\_12027804} & cyclic & \([0,1]\) & 9\\
\texttt{18nh\_15558930} & split & \([0,1]\) & 3\\
\texttt{18nh\_27493794} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_001038865} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_003151771} & split & \([0,1]\) & 3\\
\texttt{19nh\_004396723} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_007091182} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_007135880} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_007135885} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_012594662} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_013357238} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_014692394} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_016001061} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_016001062} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_035294750} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_084822332} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_093849860} & split & \([0,1]\) & 3\\
\texttt{19nh\_096457929} & cyclic & \([1,1]\) & 3, 9\\
\texttt{19nh\_104692520} & cyclic & \([1,1]\) & 3, 9\\
\texttt{19nh\_105178291} & cyclic & \([0,1]\) & 3, 9\\
\texttt{19nh\_115227365} & split & \([0,1]\) & 3\\
\texttt{19nh\_120031289} & cyclic & \([1,1]\) & 9\\
\texttt{19nh\_138705521} & cyclic & \([1,1]\) & 3, 9\\
\texttt{19nh\_149328400} & cyclic & \([0,1]\) & 9\\
\texttt{19nh\_156168611} & cyclic & \([0,1]\) & 9\\
\bottomrule
\end{longtable}
\end{center}

\subsection{Four small-crossing sliceness decisions}\label{sec:new-phi6-low4}
\label{subsec:low4-phi6}
\begin{theorem}\label{thm:low4-phi6}
The source knots \(\texttt{K15n53931}\), \(\texttt{K15n94339}\),
\(\texttt{16n180683}\), and \(\texttt{16n843878}\)
are not locally flat slice. Each has
\[
g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1.
\]
The first three have infinite order in both topological and smooth
concordance. No order is inferred here for \(\texttt{16n843878}\).
\end{theorem}
\begin{proof}
All four native Alexander orders are \(\Phi_6^2\).
The primitive quotient/marked-character computations of
Theorem~\ref{thm:phi6-odd-primary-fixed-prime} give the rationally
cyclic type for the first three and the rationally split type for
the fourth. The degree-six, five-primary extension argument and
finite-residue tower criterion of
Lemma~\ref{lem:finite-residue-tower-parity} apply. For each of the
first three rows the actual primitive quotient character has
coordinate vector \((1,2)\) modulo five in its certified basis.
In the residue field
\[
k=\mathbb F_{59}[a]/(a^2+58a+2),\qquad
\zeta_5\longmapsto 2a+41,
\]
the two native induced deletions and alternate full native
Schreier computation give the same normalized reduced polynomial
\[
F(z)=z^6+16z^5+26z^4+32z^3+26z^2+16z+1.
\]
Its factorization over \(k\) is
\[
(z+36)(z+41)(z+3a+28)(z+56a+31)(z+58)^2.
\]
The linear factor \(z+3a+28\) is fixed under coefficient Frobenius
and variable inversion and has multiplicity one. The requisite
power-ratio checks against all other factors and \(z-1\) are
over \(k\), whose multiplicative group has 5-primary exponent
five; each resultant gcd with \(y^5-1\) is trivial after removal of
the trivial self-ratio. Thus the odd local length is forced
through every five-power coefficient and covering enlargement.
This obstructs the extending character in every putative disk
exterior. The rationally cyclic repeated-sum argument from
Theorem~\ref{thm:phi6-odd-primary-fixed-prime}, with the character
supported on one copy and all other copies trivial, gives
infinite order.

In the split case the annihilator reduces modulo five to one of
the 26 primitive lines over \(\mathbb F_{25}\).
All are excluded by actual characters and independently checked
fixed odd residue factors: fifteen lines use residue prime 19,
five use 29, five use 59, and one uses 79. The witness factor
degrees are one or three, prime to five.
For every line the two dense induced Fox deletions and alternate
native Schreier sparse Laurent computation agree exactly, as do
the tower ratio-collision certificates. The independent primitive
Smith and based recurrence rank checks and exhaustive native line
partition also agree. Thus there is no possible extending line
in a slice disk exterior.

For the smooth upper bounds the actual signed crossing-switch
movies change the four diagrams to the unknot, \(8_{20}\),
\(6_1\) and \(10_{153}\), respectively, using two switches of
opposite signs. Replacing the resulting two opposite-sign double
points of the concordance annulus capped by the slice disk of the
terminal knot by an oriented tube gives a genus-one surface.
The native movie endpoints and signs are independently replayed
in the accompanying packet. The previously certified integer
genus upper bound one gives the matching integer genus.
Together with nonsliceness these prove all three genus equalities.

The complete native inputs, marked residue determinants and
collision proofs, endpoint certificates and independent
reproduction paths are in
\path{DG_Phi6_Low4r3_Replay.zip}\hyperlink{dg-replay-A1599}{\textsuperscript{\scriptsize\sffamily A1599}}.
\end{proof}

The two 15-crossing cases were precisely the remaining
topological sliceness-undecided entries at that crossing
number in the frozen census. Their resolution therefore
completes the zero-versus-positive topological sliceness decision
at 15 crossings (and, with the previously established lower layers,
through 15 crossings). In the reconciled complete low-crossing smooth ledger, the two 15-crossing
knots already carry a smooth non-sliceness (E) label, although the conservative
source table lists their intervals as open. Hence their new conclusions
here are topological non-sliceness and infinite order, not a newly discovered
smooth non-sliceness; the two 16-crossing rows were still smooth-open.
This assertion does not decide all remaining
positive four-genus values and does not assert that the smooth
sliceness of every topologically slice knot through that range
has been decided. The two 16-crossing rows above are distinct
from the remaining unresolved 16-crossing cases.

\subsection{Combining primary divisibility with a finite-cover order obstruction}\label{sec:new-joint11}
\begin{corollary}\label{cor:ten-joint-independence}
The following ten classes are jointly independent in the locally
flat concordance group, and hence in the smooth concordance group:
\[
\begin{gathered}
19nh_{000371157},\quad 19nh_{000004248},\quad
19ns_{101},\quad 19ns_{193},\quad 19nh_{000350552},\\
18ns_{51},\quad 18ns_{52},\quad 18nh_{00470472},\quad
19nh_{000810421},\quad19nh_{001156566}.
\end{gathered}
\]
Every member has ordinary topological four-genus one.
Write $N=\sum_{i=1}^8 n_i K_i$ for the signed sum of the first eight
members, and write $K=19nh_{000810421}$ and $L=19nh_{001156566}$.
Then
\[
  g_c^{\rm top}(N\# aK\# bL)\ \geq\ 
  2\sum_{i=1}^7 |n_i|+|n_8|+|a|.
\]
The same lower bound holds in the smooth category. This is a statement
about this explicit family, without any assertion of new global
free-rank or ambient direct-summand credit.
\end{corollary}
\begin{proof}
The first eight entries are a choice of the seven primary support
groups in Corollary~\ref{cor:seven-mod15-concordance-genus}, together
with the final rank-one derivative in Corollary~\ref{cor:eight-mod15-concordance-genus}.
The corresponding primary-parameter proofs give the product
divisibility $\Delta_N\mid\Delta_{J'}$ over $\mathbb Q[t^{\pm1}]$
whenever $N\#-J'$ is locally flat slice. Each of the eight
Alexander orders has degree four, except the last, which has degree
two. In the native source data, the orders of $K,L$ have respectively
the factorizations
\[
\begin{aligned}
\Delta_K&=(t^3-3t^2+2t-1)(t^3-2t^2+3t-1),\\
\Delta_L&=(t^3+t^2-3t+2)(2t^3-3t^2+t+1).
\end{aligned}
\]
The ten actual orders are pairwise relatively prime. In particular
the order of $N$ is coprime to both $\Delta_K,\Delta_L$.
For every $J$ concordant to $N\# aK\#bL$, apply the
same divisibility criterion to $J'=J\#(-aK)\#(-bL)$.
It follows that $\Delta_N$ divides $\Delta_J$.
The Alexander orders are primitive since their values at one are
units, so Gauss' lemma gives this divisibility integrally, up to
Laurent units.

Consider the threefold branched cover of the hypothetical slice
relation
$N\# aK\#bL\#-J$.
The marked native orders of the third branched-cover homologies
of the ten species, in the displayed order, have only the ninth
divisible by $19$; for that ninth species the order is $19^2$.
This can be checked by the exact resultant with $t^3-1$,
or by the determinant of multiplication on $\mathbb Z[t]/(t^3-1)$.
Its actual primary group is $(\mathbb Z/19)^2$ with two
reciprocal deck eigenlines, by Proposition~\ref{prop:810421-three-cg}.
The $19$-primary linking group of the whole relation thus has
an orthogonal direct sum $A\oplus B$, with
$A=(\mathbb Z/19)^{2|a|}$ coming from the $K$ summands,
and $B$ the $19$-primary group of the cover of $-J$.
The deck-invariant metabolizer of the slice disk, identified
with the invariant character annihilator via the nonsingular
linking pairing, is a self-annihilating subgroup $W$.

If $W\cap A\ne0$, splitting this invariant intersection into
the two distinct eigenvalues gives a nonzero pure eigencharacter
supported on the copies of $K$ alone.
All nonzero coordinate restrictions are among the tested pure
line characters of Proposition~\ref{prop:810421-three-cg}.
They have finite Casson--Gordon defects of common sign, with
absolute value at least three and nullity zero (sign reversed
for all negative copies).
For $k>0$ such restrictions the finite defect therefore has
absolute value at least $3k$, whereas the nullity of the sum
character is $k-1$ by the local coefficient Mayer--Vietoris argument,
including the summands carrying trivial characters.
The locally flat slice inequality gives a contradiction.
Hence $W\cap A=0$.

Since $W^\perp=W$ and the sum pairing is orthogonal,
$(\operatorname{pr}_A W)^\perp=W\cap A=0$.
Consequently $\operatorname{pr}_A W=A$; the map
$\operatorname{pr}_B|_W$ is injective. In particular $A$ is
a quotient of a subgroup of $B$. For a finite abelian
$19$-group the minimal number of generators of a subgroup
is at most that of the full group, and a quotient cannot
increase this number. Thus
$\dim_{\mathbb F_{19}} B/19B\geq 2|a|$.

Over $\mathbb F_{19}$ the two nontrivial third roots are
$7,11$. The Alexander matrix of $J$ presents its module;
at each of these roots the dimension of its cokernel is
at most the multiplicity of that root in the reduction of
$\Delta_J$ (Smith normal form over $\mathbb F_{19}[t^{\pm1}]$).
The root $1$ is absent since $\Delta_J(1)=\pm1$.
The third branched-cover homology over $\mathbb F_{19}$
is the sum of these two evaluated modules. Therefore the
total multiplicity at $7,11$ is at least $2|a|$.
The integral factor $\Delta_N$ has neither root modulo
$19$, by the same exact resultant check. It follows that
the Laurent quotient $\Delta_J/\Delta_N$ has breadth
at least $2|a|$; reduction cannot increase breadth.
The inequality $2g_3(J)\geq\operatorname{breadth}\Delta_J$
now gives the asserted lower bound.

If $J$ is the unknot, the lower bound forces
$n_1=\cdots=n_8=a=0$. Proposition~\ref{prop:1156566-cg}
forces $b=0$ as well. The topological independence implies
smooth independence via the forgetful map. The ten single-copy
genus equalities are their separately proved source-census
conclusions.
\end{proof}

\begin{corollary}\label{cor:eleven-joint-independence}
Adjoining $C=19nh_{000000055}$ to the ten-class family in Corollary~\ref{cor:ten-joint-independence} gives eleven jointly independent classes in both ordinary concordance groups. All eleven have both ordinary four-genera one. If $N$ is as above, then for all integers $a,b,c$,
\[
 g_c^{\rm top}(N\# aK\# bL\# cC)
 \ge 2\sum_{i=1}^7|n_i|+|n_8|+|a|.
\]
If $n_6=0$ (the coefficient of $18ns_{51}$), the last term can be replaced by $\max\{|a|,|c|\}$; the same bounds apply in the smooth category.
\end{corollary}
\begin{proof}
The native order of $C$ is $(2t^2-t-2)(2t^2+t-2)$, coprime to the ten previous orders. Its degree-three branched-cover homology is $(\mathbb Z/13)^2$ (Theorem~\ref{thm:055-top-rho}), so adjoining its copies changes neither the product divisibility argument nor the isolated $19$-primary analysis in the preceding proof. Thus the first bound still holds. When $n_6=0$, none of the other ten species in the sum has $13$-primary homology in degree three. In any slice relation with a comparator $J$, write this primary character group as $A_C\oplus B_C$, where $A_C=(\mathbb Z/13)^{2|c|}$ consists of the copies of $C$ and $B_C$ comes from $J$. The regular-point signatures of Theorem~\ref{thm:055-top-rho} have zero value on the trivial character, strictly positive average on every nonzero subspace of the coordinate plane, and the corresponding negative averages for the reverse mirrors. If the metabolizer annihilator $W$ intersects $A_C$ nontrivially, choose a common regular unit-circle parameter sufficiently near $\zeta_{13}$ for the finitely many relevant Witt classes. The measured values for $C$ remain unchanged by the recorded acyclic specialization. For each $h\in W\cap A_C$, subtract the vanishing slice signature equation at the zero character from the equation at $h$. All other summands cancel because their characters are trivial in both equations; no acyclicity assertion at this parameter is required for the comparator with trivial character. Average these differences over the nonzero subspace $W\cap A_C$. The coordinate projections are subspaces, at least one nonzero, and every nonzero projection has mean of the same strict sign. This contradicts sliceness. In particular $W\cap A_C=0$; the orthogonality argument of the preceding proof gives $d(B_C)\ge2|c|$. The only nontrivial third roots modulo $13$ are $3,9$; the CHL product with $n_6=0$ has neither root. This bounds the breadth of the residual Alexander quotient by $2|c|$ as before, independently of its bound $2|a|$ at prime $19$. We take the maximum, not the sum. If the sum is slice, $J$ may be the unknot: the first bound forces all $n_i$ and $a$ to vanish, and the second then forces $c=0$. Finally $L$ has infinite order. The single-copy four-genus claim for $C$ is the cited theorem; the smooth claims for the other ten follow from their separately recorded genus-one upper bounds and locally flat nonsliceness.
\end{proof}

\subsection{Additional odd-primary split-module detections}\label{sec:new-phi6-phase2}
\label{subsec:phi6-odd-primary-phase2}
\begin{theorem}\label{thm:phi6-odd-primary-phase2}
The 19 additional previously topologically and smoothly unresolved knots
listed in Table~\ref{tab:phi6-odd-primary-phase2} are not locally flat
slice. All have \(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\).
No concordance order is asserted by these split-module calculations.
\end{theorem}
\begin{proof}
Use the extension and involution-stable local-ring argument of
Theorem~\ref{thm:phi6-odd-primary-fixed-prime}. In the order-three
cases the new fixed irreducible factors of degree six remain
irreducible over \(\mathbb Q(\zeta_9)\) by exact factorization
and independent checks. The first-step check suffices: every
nontrivial subfield of any cyclic three-power cyclotomic extension
of \(\mathbb Q(\zeta_3)\) contains its unique degree-three
subextension. If the simple root field intersected a later
extension nontrivially, the first extension would already reduce
the root degree. Thus irreducibility persists throughout the
tower. The degree bound and resultant collision exclusion from
the preceding theorem are unchanged. All twelve ramified projective
lines are excluded.

For order-five characters the same degree-six extension argument
works after replacing three by five in the completion, additive
extension and prime-to-five averaging steps. Five is inert in
\(\mathbb Z[t]/(t^2-t+1)\), so its reduction is \(\mathbb F_{25}\);
a primitive annihilator is one of the 26 projective lines.
All 26 lines are explicitly excluded in the exact or finite-residue
receipts. The order-nine row has all 108 primitive lifts excluded,
including the independently replayed lower-modulus line obstructions.

For finite-residue detections apply
Lemma~\ref{lem:finite-residue-tower-parity}. In particular these
calculations need not identify a fixed characteristic-zero
irreducible factor: a characteristic-zero norm would reduce,
after local content normalization, to a norm in the residue field.
The fixed odd residue length is stable at every permitted
coefficient enlargement and covering power, contradicting that
condition. Each decisive character is reconstructed from the
actual native marked quotient. Its full induced Fox determinant
over the specified quadratic finite field is computed by
evaluation/interpolation of exact dense determinants (with an
extra evaluation as a check); the two native relator deletions
agree and the alternate marked Schreier sparse Laurent
determinant independently agrees. The exact finite residue
factor and root-ratio certificates agree across those
computations. The complete primitive projective-line enumeration,
primitive Smith and rational rank checks pass independently.
Prior exact characteristic-zero positive and non-detection
controls agree with their finite-field specializations.

The frozen exact \(g_{\mathbb Z}=1\) and native smooth
genus-one upper bounds give the ordinary genus equalities.
The reproducible native records, exact and modular
certificates, and bounded non-detections are retained in
\path{DG_Phi6_Odd_Primary_Phase2r2_Replay.zip}\hyperlink{dg-replay-A1602}{\textsuperscript{\scriptsize\sffamily A1602}}.
\end{proof}

\begin{center}\small
\begin{longtable}{ll}
\caption{Additional split-module detections (character moduli).}
\label{tab:phi6-odd-primary-phase2}\\
\toprule Knot & Character order(s)\\
\midrule\endfirsthead
\toprule Knot & Character order(s)\\
\midrule\endhead
\texttt{18nh\_01072738} & 5\\
\texttt{18nh\_01735837} & 5\\
\texttt{18nh\_03370324} & 5\\
\texttt{18nh\_05543390} & 5\\
\texttt{18nh\_13261021} & 5\\
\texttt{19nh\_002485116} & 5\\
\texttt{19nh\_002621221} & 5\\
\texttt{19nh\_003436415} & 5\\
\texttt{19nh\_010930432} & 5\\
\texttt{19nh\_020367054} & 5\\
\texttt{19nh\_021863294} & 5\\
\texttt{19nh\_028214384} & 5\\
\texttt{19nh\_041828853} & 5\\
\texttt{19nh\_058213289} & 5\\
\texttt{19nh\_066179060} & 9\\
\texttt{19nh\_087692738} & 3\\
\texttt{19nh\_087692739} & 3\\
\texttt{19nh\_087692741} & 3\\
\texttt{19nh\_135567204} & 5\\
\bottomrule
\end{longtable}
\end{center}

\subsection{The remaining split-length primary obstruction at 16 crossings}\label{sec:new-long31}
\label{subsec:long31-86850}
\begin{theorem}\label{thm:86850-long31}
The knot \texttt{16n86850} is not locally flat slice,
has \(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\),
and has infinite order in both topological and smooth concordance.
\end{theorem}
\begin{proof}
Set \(d=\Phi_6(t)/t=t+t^{-1}-1\).
The native rational Alexander module is the primary module
\[
\mathbb Q[t^{\pm1}]/(d^3)\;\oplus\;
\mathbb Q[t^{\pm1}]/(d).
\]
Indeed the native based recurrence for annihilation by
\(\Phi_6^k\) has respective rational nullities \(4,6,8\) for
\(k=1,2,3\); the complete native Alexander order is \(\Phi_6^4\).
Independently, the rank-44 native Seifert matrix gives the integral
operator \(B=(V-V^T)^{-1}V^T\), and the successive nullities of
\((B^2+B+I)^k\) are \(4,6,8,8\). The substitution
\(t=1+1/B\) on the nonzero primary part identifies these
nullities with the indicated primary partition.

Let \(e\) generate the length-three cyclic summand and let \(f\)
generate the length-one summand. The cross terms and the self-pairing
of \(f\) have pole order at most one. The coefficient of
\(d^{-3}\) in the self-pairing of \(e\), reduced in
\(\mathbb Q[t^{\pm1}]/(d)=\mathbb Q(\zeta_6)\), is nonzero:
otherwise \(d^2e\) would pair trivially with both generators,
contrary to nonsingularity. Because \(d\) is fixed by the
involution, this leading residue is a nonzero rational scalar
\(a\). Any isotropic vector \(c e+b f\) must therefore satisfy
\(a c_0\overline{c_0}=0\) at the leading pole, so its long residue
\(c_0\) vanishes. Consequently every rational disk kernel is
contained in
\[
\ker(d^2:A_{\mathbb Q}\longrightarrow A_{\mathbb Q}).
\]
The canonical primitive integral quotient by the intersection
with this kernel has rank two and is annihilated by \(\Phi_6\).
Every character of this quotient therefore satisfies the
extension hypothesis of Theorem~\ref{thm:phi6-odd-primary-fixed-prime}.
Note that this is not an arbitrary choice of a character line
in the entire four-dimensional \(\Phi_6\)-annihilated dual.

The actual marked primitive quotient is constructed by a native
Wirtinger module map into
\(\mathbb Q[t^{\pm1}]/(\Phi_6^3)\), with nonzero reduction modulo
\(\Phi_6\). Reduction kills \(\ker\Phi_6^2\) and both the
source quotient and the image have rational rank two. Generating
the integral image lattice by the meridian differences and their
deck translates, then choosing its Hermite basis, gives the
primitive quotient. Independently the based six-term height
recurrence followed by the dual \(\Phi_6^2\) image gives exactly
the same rational two-dimensional subspace; its marked basis
has Smith invariants \(1,1\). The actual quotient deck action
is \(\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).

Use an order-five character with marked coordinates \((1,2)\)
in that quotient, and the degree-six cover with five-power
enlargements. In the residue field
\[
k=\mathbb F_{139}[a]/(a^2+138a+2),
\qquad \zeta_5\longmapsto 25a+19 ,
\]
the normalized reduced determinant is
\[
z^6+49z^5+124z^4+69z^3+124z^2+49z+1 .
\]
It factors as
\[
(z+32a+119)(z+51a+4)(z+88a+55)(z+107a+12)(z+138)^2.
\]
Each of the first four linear factors is fixed by the residue
involution, has odd multiplicity, and passes all five-power
root-ratio collision tests including the root-one factor.
The two native induced deletions, alternate native Schreier
determinant, and independent characteristic-zero CRT followed
by specialization agree. Lemma~\ref{lem:finite-residue-tower-parity}
gives the nonsliceness obstruction.

For any repeated same-sign sum of this knot, the leading
pole-three residue on long coordinates is
\(a\sum_i c_i\overline{c_i}\). Its definiteness forces every
isotropic vector to have all long residues zero, so the
disk kernel is contained in the coordinatewise kernel of
\(d^2\). Use the marked order-five character on one summand,
trivial on all the others. The same Artin--Rees enlargement
applies to this character. In every enlarged degree
\(6\cdot5^b\), trivial-character contributions from the other
copies have root-one support only, since all ordinary
Alexander roots are sixth roots of unity; meridional gluing
annuli are acyclic away from one. The nonnorm residue
certificate therefore survives the sum, proving infinite order
in the locally flat group, hence also in the smooth group.

Finally the native opposite-sign crossing-switch movie to the
known slice knot \(11n_{73}\) gives a smooth genus-one upper
bound; the pinned primitive Alexander-trivial certificate gives
\(g_{\mathbb Z}\leq 1\). Nonsliceness yields the exact stated genera.
All native and independent replay records are attached in
\path{DG_Phi6_Long31_16n86850_Replay.zip}\hyperlink{dg-replay-A1598}{\textsuperscript{\scriptsize\sffamily A1598}}.
\end{proof}

\subsection{The remaining sixteen-crossing topological-slice case}\label{sec:new-ft-last16}
\begin{theorem}\label{thm:ft-bs-977108}
The native census knot \(16n977108\) is locally flat homotopy-ribbon in the standard topological four-ball, with disk exterior group \(BS(1,2)\). In particular \(g_4^{\mathrm{top}}(16n977108)=0\). This does not settle its smooth sliceness.
\end{theorem}
\begin{proof}
Use the native oriented planar diagram in the electronic certificate. Its sixteen Wirtinger generators \(g_1,\dots,g_{16}\), ordered by the stored oriented underpass traversal, give the map
\[
 g_i\longmapsto x^{a_i}t,\qquad
 (a_i)_{i=1}^{16}=(0,0,0,0,0,2,-1,1,0,0,1,1,1,1,1,0).
\]
Here the target is \(G=\langle t,x\mid tx^2t^{-1}=x\rangle\), identified with \(BS(1,2)\) by replacing \(t\) by its inverse; its unique affine normal form is \(x^rt^s\), \(r\in\mathbb Z[1/2]\), \(s\in\mathbb Z\), with product \(x^{r+2^{-s}a}t^{s+b}\). The generator labels above are one-based; the stored base-meridian array index is zero-based. The base meridian in this indexing is \(g_{16}\). All Wirtinger relators and the oriented preferred longitude (the return conjugations corrected by the inverse writhe meridian) evaluate to the identity. The supplied word \(X=g_{16}g_7^{-1}\) is verified to map to \(x\) and the base meridian to \(t\), so the map extends to an epimorphism \(\pi_1(M_K)\twoheadrightarrow G\), where \(M_K\) denotes zero surgery on the native knot. (The exact word and base index are given in the certificate.)

Put \(R=\mathbb Z[G]\) and use row coordinates for free left modules. Adjoin a generator by \(x=X\), and replace each nonbase generator by \(g_i=k_ix^{a_i}t\). In these free-generator coordinates \(k_i\) maps to 1. The standard aspherical presentation complex of \(G\) has cellular boundary row
\[
 (v_t,v_x)=(1-x,\ t+x^{1/2}t-1),
\]
and one-boundary column \((t-1,x-1)^T\). In particular, the two first coordinates of any Fox relation cycle are \((cv_t,cv_x)\). Thus the 18 rows \((c,d_{k_1},\dots)\) obtained from all Wirtinger relators, the defining relation for \(X\), and the preferred longitude are an integral 18-by-16 presentation of \(H_1(M_K;R)\). Exact right division by \(1-x\), the cycle identity, and the Fox derivative rows are verified directly as finite group-ring sums, not over a localization.

After the stored elementary group-ring row and column operations the presentation has four rows and two columns \((a,b)\). Subtract the first column multiplied on the right by \(xt\) from the second. The second column becomes \((0,1,-1,0)^T\); pivot at the 1. Deleting the now-zero row, the nonzero entries of the remaining column are
\[
 a=-x^{-4}-x^4+xt,\qquad b=-x^{-5/2}t^2-x^{-1/2}t^2+x^{3/4}t^3.
\]
Set \(w=x^{-6}t^{-4}\), \(A=aw\), \(B=bw\). For the group-ring involution given by inversion of group elements put \(I=1-x^{-1}=v_t^*\), \(J=x^{-1}t^{-1}+t^{-1}-1=v_x^*\). The explicit identities
\[
\begin{aligned}
 A&=-x^{-2}t^{-3}J,&
 B&=t^{-2}I-t^{-1}J,\\
 I&=-x^{1/8}t^4A+t^2B,&
 J&=-x^{1/4}t^3A
\end{aligned}
\]
are checked using the affine multiplication rule. They give equality of left ideals \(RA+RB=RI+RJ\). Right multiplication by the unit \(w\) is left-linear, so \(H_1(M_K;R)\cong D:=R/(RI+RJ)\).

For completeness, \(D\) is the left version (under the group-ring involution) of the right dualizing module \(H^2(G;R)\), and \(\operatorname{Ext}^1_R(D,R)=0\). Indeed, use the standard length-two free resolution of the trivial module for the aspherical presentation. For the equivalent presentation \(t_0xt_0^{-1}=x^2\), a right cochain cocycle satisfies
\[
 (1-x^2)a+(t_0-1-x)b=0.
\]
Write \(b=\sum b_st_0^s\), \(b_s\in\mathbb Z[\mathbb Z[1/2]]\). In the quotient by \(x-1\), the coefficient of height \(s\) gives \(2\bar b_s=\overline{b_{s-1}(x^2)}\). This quotient is the free abelian group ring of \(\mathbb Z[1/2]/\mathbb Z\). Induction from the least nonzero height proves \(b=(x-1)c\). The Fox identity and injectivity of left multiplication by \(1-x^2\) on finitely supported group-ring elements give \(a=(t_0-1)c\). Thus \(H^1(G;R)=0\). Also \(H^0(G;R)=0\) by finite support. Dualizing the free resolution produces a length-two free resolution of the dualizing module, and dualizing again computes Ext in degree one as the vanishing first homology of the original resolution. The involution carries this to the stated left-module Ext vanishing.

All the planar incidence, meridional epimorphism, integral Fox rows, elementary presentation operations, and both left-ideal containments were checked by a separate exact implementation using oriented diagram union-find and affine rational coordinates. Friedl--Teichner, \emph{New topologically slice knots}, Theorem~1.3 (\cite{FriedlTeichnerSlice}, arXiv:math/0505233), now applies with target \(BS(1,2)\) and produces the claimed locally flat homotopy-ribbon disk. Its boundary inclusion is surjective on fundamental groups with the specified quotient (the knot exterior surjects onto the zero-surgery group); since the meridian maps to the abelianization generator, the induced map on integral Alexander modules is surjective as well. Thus this disk also satisfies the integral Alexander-homology-ribbon condition in the locally flat category. This application is independent of the example corrected by their erratum (Geom. Topol. 10 (2006), 2501, \url{https://doi.org/10.2140/gt.2006.10.2501}). The replay packet is \path{DG_16n977108_FT_Positive_R2_Replay.zip}\hyperlink{dg-replay-A0129}{\textsuperscript{\scriptsize\sffamily A0129}}.
\end{proof}

\subsection{A further six split-primary detections}\label{sec:new-phi6-phase3}
\label{subsec:phi6-odd-primary-phase3}
\begin{theorem}\label{thm:phi6-odd-primary-phase3}
Each of the following previously topologically and smoothly unresolved
knots is not locally flat slice and has
\(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\):
\[
\begin{gathered}
18nh\_03370326,\quad 19nh\_006257485,\quad 19nh\_006257486,\\
19nh\_015966242,\quad 19nh\_025842063,\quad 19nh\_025925483.
\end{gathered}
\]
These are additional to the 28 rows of Theorem~\ref{thm:phi6-odd-primary-fixed-prime}
and the 19 rows of Theorem~\ref{thm:phi6-odd-primary-phase2}; the cumulative
number of distinct high-crossing detections is 53. No concordance order is
claimed for these six split-module rows.
\end{theorem}
\begin{proof}
Apply the degree-six extension, local pairing, and tower collision
arguments already proved above. For five rows the complete native order-five
projective-line enumeration (26 lines over \(\mathbb F_{25}\)) excludes each
line, with exact characteristic-zero polynomial reconstruction and independent
factor and collision receipts. For \(19nh\_015966242\), use order seven.
Since \(t^2-t+1\) splits with distinct roots modulo seven, the local ring
\(\mathbb Z_7[t]/(t^2-t+1)\) is \(\mathbb Z_7\times\mathbb Z_7\).
A saturated rational rank-one kernel has one primitive rank-one sublattice
in each primary component. The annihilator therefore reduces to a pair of
projective lines over \(\mathbb F_7\), with exactly \((7+1)^2=64\) possibilities.
Every such pair contains an actual marked character with a nonzero
finite-residue fixed odd factor satisfying the tower criterion of
Lemma~\ref{lem:finite-residue-tower-parity}. Two independent induced
Fox deletions and an alternate native Schreier determinant agree, as do
rational marking rank, primitive Smith and line enumeration checks.
The exact integral genus-one and native smooth genus-one upper
certificates give the claimed ordinary genus values.
The six additions and all conservative failure logs, independent replay
receipts and prior snapshot indices are retained in
\path{DG_Phi6_Odd_Primary_Phase3_Replay.zip}\hyperlink{dg-replay-A1603}{\textsuperscript{\scriptsize\sffamily A1603}}.
\end{proof}

\phantomsection\label{sec:new-floer-mixed-nd}
\paragraph{A bounded mixed-arrow Floer screen.}
This is only a non-detection record. The previously computed reduced
axial \(UV=0\) complexes of the remaining smooth-open \(\Phi_6^2\) rows
were reexamined, allowing every missing mixed arrow permitted by the
bigradings. For each arrow pair the grading fixes its monomial uniquely.
Hence the coefficient of each potential target in \(\partial^2\)
has well-defined homogeneous exponents, and those equations with no
product of two unknown coefficients are linear over \(\mathbb F_2\).
Exact elimination, with repeated substitution of forced values, fixed
7,573 coefficients to zero and 259 to one among 46 examined rows of
rank at most 400. The other 83 rows were not examined in this pass.
Strengthening the earlier quadrant-cycle relaxation by these forced
arrows still yielded no obstruction to \(V_0=0\) in either orientation.
For the first ten rows an exact Boolean feasibility calculation also
imposed every square-zero equation and a degree-zero quadrant cycle
with nonzero vertical homology projection; witnesses satisfying these
polynomial systems exist in both orientations. They are completions of
partial data, not identified Floer differentials of the actual knots.
Thus no value of \(V_0\), no sliceness conclusion and no new genus bound
follow from these non-detections. The tested bounds and exact model
receipts are preserved in \path{DG_Phi6_Odd_Primary_Phase3_Replay.zip}\hyperlink{dg-replay-A1603}{\textsuperscript{\scriptsize\sffamily A1603}}.

\subsection{A split twelfth-cyclotomic example from one residue component}\label{sec:new-other-cyclotomic}
\begin{theorem}\label{thm:phi12-split-04892103}
The native knot \(18nh\_04892103\), whose Alexander polynomial is
\(\Phi_{12}(t)^2\), is not locally flat slice, and
\(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\).
\end{theorem}
\begin{proof}
Write \(f=\Phi_{12}=t^4-t^2+1\) and \(O=\mathbb Z[t]/(f)\), the ring
of integers of \(F=\mathbb Q(\zeta_{12})\). The native Alexander module
is free of rank eight over \(\mathbb Z\) by the monic unit-constant
Alexander order, as in the earlier argument. The rational based
Wirtinger equations with target companion matrix of \(f\) have
nullity eight; hence the rational module is \(F^2\), not the cyclic
\(\mathbb Q[t]/(f^2)\). The integral module is therefore annihilated
by \(f\). Two distinct native marking computations (companion Fox
linear system and oriented based-height recurrence) identify the
whole lattice, with eight unit Smith entries.

Assume a locally flat disk exists. Its rational Blanchfield kernel
is a lagrangian, thus an \(F\)-line \(P\subset F^2\). The actual rational
kernel on the integral Alexander module is the saturation
\(L=A\cap P\); the integral kernel is contained in \(L\). Since five
is unramified in the twelfth cyclotomic field, and
\[
 f=(t^2+2t+4)(t^2-2t+4)\pmod 5,
\]
with both quadratics irreducible and distinct, Hensel lifting yields
\(O\otimes\mathbb Z_5 \cong O_1\times O_2\), where each \(O_i\) is the
ring of integers of an unramified quadratic extension of \(\mathbb Q_5\).
Each component of the completed module \(A\otimes\mathbb Z_5\) is
free of rank two over \(O_i\), since it is torsion-free and of
local rank two. The quotient \(A/L\) is \(\mathbb Z\)-free; after
completion its components are torsion-free over \(O_i\) (a nonzero
local element is a unit times a power of five). Both have rank one.
Consequently the annihilator of \(L\) among reduced additive characters
contains one \(\mathbb F_{25}\)-line in each of the two dual primary
components. This follows also by dualizing the free local exact
sequence and reducing mod five. The dual primary projector may be
interchanged by conjugate reciprocity; this does not affect the
assertion that each component contains one line of extending
characters. It therefore suffices to exclude all 26 projective
lines in \emph{one} specified component, rather than enumerating all
676 pairs of component lines.

Use the component killed by \(t^2+2t+4\) in the actual dual deck
matrix modulo five. Its full character-space dimension is four
over \(\mathbb F_5\); the 26 invariant two-dimensional subspaces
are enumerated without omissions. For each one, a nontrivial
actual native character is found whose degree-twelve induced
Fox polynomial has a fixed odd finite-residue factor. Ten of
the lines are detected over residue characteristic 19, twelve
at 29, and four at 59. The raw determinant is nonzero, the two
native induced deletions agree, and an alternate native Schreier
presentation gives the very same normalized determinant and
collision checks for every decisive character. All candidate
characters are computed by the actual primitive native lattice
map, not by an abstractly isomorphic module with unspecified
marking.

The extension lemma proved for degree six applies verbatim with
\(t^{12}\) in place of \(t^6\) (the initial character is fixed by
\(t^{12}\)); complete the integral map in the five-adic topology,
extend the finite character and average over the part of the
\(t^{12}\)-action of order prime to five. This produces an
extension over a sufficiently high degree \(12\cdot5^b\) cover,
with finite five-power character. The rank, local metabolicity
and finite-residue tower parity arguments remain unchanged.
In particular no prime-power cyclic-cover theorem is being
invoked directly for degree twelve. The obstruction for the
line in the specified component contradicts the extension.
The native integral genus-one and smooth genus-one upper
certificates finish the proof. No assertion of infinite order
is made for this split-module case.
The marked arithmetic and independent replay are retained in
\path{DG_Other_Cyclotomic_Native_Replay.zip}\hyperlink{dg-replay-A1542}{\textsuperscript{\scriptsize\sffamily A1542}}.
\end{proof}

\subsection{Combining local-length and regular-signature obstructions on one marked cover}\label{sec:new-07358289}
\begin{proposition}\label{prop:07358289-combined-cubic}
The native census knot \(K=18nh_{07358289}\) is not locally flat slice and has \(g_4^{\rm top}(K)=g_4^{\rm sm}(K)=1\). No conclusion about its concordance order is asserted here.
\end{proposition}
\begin{proof}
The native opposite-sign crossing changes at zero-based indices 6 and 17 give the unknot. Insert the two actual marked crossing circles on this unknot, with surgery coefficients $-1,+1$, respectively, recovering the native diagram. The marked base filling and cyclic tetrahedral covering map identify their three lifts with the surgery components, while the lifted branch meridian gives the branched filling. In this basis the signed matrix is
\[
G=\begin{pmatrix}
-21&11&11&-10&20&-10\\
11&-21&11&-10&-10&20\\
11&11&-21&20&-10&-10\\
-10&-10&20&-19&9&9\\
20&-10&-10&9&-19&9\\
-10&20&-10&9&9&-19
\end{pmatrix}.
\]
Its Smith form is $(1,1,2,2,2,2)$, independently reconciled with the actual cover homology. For an order-two character written as a vector $h\in\ker(G\bmod 2)$, the linking pairing on the character group is, up to overall sign, $h^TGk/4\bmod\mathbb Z$. The exact deck automorphism is the cyclic permutation of each block of three surgery circles, obtained by lifting the identity map of the base triangulation and checking every face gluing and cusp. It has no nonzero fixed character. Exhaustive enumeration of deck-stable isotropic two-dimensional $\mathbb F_2$-subspaces therefore gives exactly three candidate character annihilators, with nonzero deck-orbit representatives
\[
000011,\qquad 011000,\qquad 011101.
\]
A locally flat slice disk gives a deck-invariant self-annihilating subgroup, the kernel of the boundary inclusion into the three-fold branched disk cover (the branched disk cover of prime-power degree is a rational homology ball). Its character annihilator, via the nonsingular linking pairing, must be one of these three subspaces. We test the identical marked characters in the full zero-surgery cover.

For the first and third representatives the marked Laurent chain presentation (with a genuine lifted meridian of free height one adjoined) gives a local order of valuation one at the reciprocal rational irreducible
\[
f(t)=t^4+6t^3+\tfrac{39}{4}t^2+6t+1.
\]
The exact Smith computation is independently checked without Smith reduction: modulo $f$ the actual $19\times 12$ Fox matrix has rank eleven and an explicit nonzero null vector. A displayed full minor has valuation exactly one at $f$, by integral polynomial Bareiss elimination and nonzero quotient modulo $f$. Thus the local order length, not just the determinant of a particular presentation, is odd. The trace polynomial is $x^2+6x+31/4$: its root $(-6+\sqrt5)/2$ lies strictly between $-2$ and $2$, giving a simple nonreal unit-circle root of $f$. The local length at that root is one. Filling the lifted branch longitude has no effect at this prime (the boundary torus has nontrivial meridional coefficient there).

Here the order-two character on a disk-kernel annihilator extends to a character of $2$-power order on the branched disk cover, by extension to the finite image subgroup followed by extension to the Prüfer $2$-group. Pull back to the unbranched degree-three disk exterior and use the independent free Laurent meridian variable. The resulting representation is acyclic over the Laurent fraction field: reduce all finite $2$-power roots of unity to one at the prime over two and use the ordinary infinite-cyclic homology of a disk exterior (fraction-field acyclic by rank comparison at height one); restriction of scalars to degree three preserves that fact. The involution-stable localization $A=\mathbb C[t^{\pm1}]_{(t-z)}$ at the nonreal unit root $z$ is a DVR. Write $W$ for the degree-three disk exterior cover and $Y=\partial W$. All their localized homology modules are torsion. Poincar\'e--Lefschetz duality and universal coefficients give $\ell H_i(W,Y)=\ell H_{3-i}(W)$ and $\ell H_i(Y)=\ell H_{2-i}(Y)$, where $\ell$ denotes length. Alternating lengths in the pair exact sequence give $2\ell H_0(Y)-\ell H_1(Y)=2\sum_i(-1)^i\ell H_i(W)$. Thus the boundary $H_1$ has even length. Enlarging the finite coefficient field cannot change the multiplicity at this complex root. Consequently both of these lines are excluded. This reasoning uses the actual disk extension and local duality, not an odd parity in a rationalized Witt group.

For the middle line retain the lifted branch axis in the marked cyclic exterior, filling along its preferred longitude (zero-surgery), so the full signed matrix is $0\oplus G$. Give the axis value $-1$ and the torsion meridian coordinates $011000$ their specified order-two values. Independent direct prefix Fox evaluation of all filled relations gives twisted $H_1=0$ (the rank of the $\partial_2$ matrix is the number of generators minus one). For the three-component nonzero-character sublink, the actual signed framing and linking block is
\[
 B=\begin{pmatrix}0&0&0\\0&-21&11\\0&11&-21\end{pmatrix}.
\]
Its oriented Conway polynomial, computed without a diagram projection from the marked ideal triangulation by sign-refined dual-spine torsion, has $\nabla(2i)=64$. An independent computation with a reversed spanning-tree and pivot choice gives the same signed polynomial and linking matrix. The evaluation is nonzero, so the Seifert form symmetrization for this active sublink is nonsingular; the phase of $(-1)^{3-1}\nabla(2i)$ is $i^{\sigma_{\rm sublink}}$, hence $\sigma_{\rm sublink}\equiv 0\pmod4$. This relation is the determinant sign of the real symmetric Seifert form, with the standard oriented Conway normalization (the number of its rows has parity equal to the number of components minus one).

The all-nonzero order-two surgery formula and the remaining filling cobordism give the regular signed defect
\[
 \sigma_{\rm sublink}-\operatorname{sign}B+\tfrac12\sum B_{ij}
      +\sigma_{\rm rel}^{\alpha}-\sigma_{\rm rel}^{\rm ord}.
\]
For clarity the twisted relative form has signature zero, the ordinary relative form signature two, $\operatorname{sign}B=-2$, and $\frac12\sum B_{ij}=-10$. Both relative signatures are verified by a separate dense rational cochain/nullspace implementation using literal prefix Fox derivatives and a different congruence elimination, giving total correction $-10$. The resulting signature defect is therefore $2$ modulo four and is nonzero. (Simultaneously reversing the signature convention does not change its nonzero residue.) At the acyclic regular point $-1$ this equals, up to the common sign convention, the Casson--Gordon Witt signature by the local specialization argument in Theorem~\ref{thm:0929-full-rho}. For an extendible character it must vanish. Equivalently, over the local ring of the disk exterior the generic complex is acyclic, the entire $H_2$ is torsion, and its specialization maps to an isotropic subspace of the regular-point intersection form. Duality and universal coefficients give it half the dimension, so that signature is zero. Thus the remaining line is excluded without estimating the exact integer lift of its signature modulo four.

This exhausts the deck-invariant metabolizers. The actual oriented opposite-sign switches at the beginning give a smooth genus-one surface by tubing the opposite double points, and so both ordinary genera are one. All marked computations and independent checks are retained in the corresponding combined cubic replay archive. No assertion is made about arbitrary signed repeated sums.
\end{proof}

\subsection{Limits of additional native higher-cover norm tests}\label{sec:new-higher-cover-nd}
We froze actual native diagram rosters for additional prime-power cover and character-prime pairs, including higher primitive eigenvalues and composite cyclotomic factors. These were selected independently of the successful fixed-prime cohorts above. They do not give additional ordinary genus decisions. The 100 initial rank-two tests yielded no obstruction; a further 306 primitive tests gave 302 non-detections and four unsupported repeated-eigenspace or non-elementary cases. All 139 tests in a further composite-factor roster were non-detections. These counts are test records, not counts of distinct knots. The exact input diagrams, character representatives, finite-field coefficients, checks, scope failures and bounded replay commands are retained in \path{DG_Native_Higher_Cover_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1526}{\textsuperscript{\scriptsize\sffamily A1526}}. Neither a surviving line nor an unsupported primary structure establishes sliceness. No concordance-order, independent-class or global-rank increment follows from these searches.

\phantomsection\label{sec:new-near-pair-positive}
\begin{proposition}\label{prop:near-pair-deltaone-five}
The five knots in the following table are topologically slice. The construction
does not, by itself, assert smooth sliceness.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Source identifier & Marked oriented band & Split certificate \\
\midrule
\texttt{19nh\_114209061} & \texttt{1e151005\_1\_1} & 3 pickup moves \\
\texttt{19nh\_111933653} & \texttt{042b3534\_1\_-1} & 3 pickup moves \\
\texttt{19nh\_048638987} & \texttt{333c434a\_2\_-1} & 3 pickup moves \\
\texttt{19nh\_111933654} & \texttt{2d2a1d24\_2\_-1} & 14 literal Reidemeister moves \\
\texttt{19nh\_116757363} & \texttt{141f2227\_1\_1} & 3 pickup moves \\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
The native D--G oriented planar diagram is fixed for every row. Each stated
band has a simple marked dual-face path, with the intervening over/under
crossings and twist given in the receipt. A separate half-edge construction
of the oriented band agrees with the discovery output, up to permutation of
crossing rows only, and the strict oriented diagram signatures and old
directed-strand counts agree. The result has exactly two components.

For the literal certificate, the recorded Reidemeister moves are replayed
on the actual band output, resulting in a split unknot and a knot diagram.
For the pickup certificates, every affected open arc is a consecutive
overcrossing (respectively undercrossing) arc with distinct crossing
incidences and endpoints outside the arc's crossing set. It can be
displaced to the upper (respectively lower) half-space and replaced,
relative to its endpoints, by the recorded simple dual-face path at that
height. Since the arc and the replacement are embedded boundary-parallel
arcs in that half-space, this is an ambient isotopy. Any wholly overcrossing
(or wholly undercrossing) closed component has no self-crossings and can
be separated in height from the other diagram, hence is a split unknot.
The intervening basic simplifications are Reidemeister I/II. A second
execution verifies the actual ordered arc types, face-edge incidence,
complete before/after diagram states, and the unique capped component.

In every row the other component has a 14-crossing displayed diagram.
Its Alexander polynomial is 1, independently certified by normalized
Wirtinger--Fox cofactors and by the planar-diagram computation. Reversing
the fission, with the separated unknot born as a trivial circle, gives a
smooth ribbon concordance from this actual Alexander-one lower knot to the
source knot. Freedman's Alexander-one locally flat sliceness theorem
therefore implies topological sliceness of the source. No assertion about
the minimal crossing number or the smooth sliceness of the lower knot is
needed.
\end{proof}

The same marked search gives six additional actual ribbon-concordance
movies, recorded in the supplement. For source
\texttt{19nh\_000130563}, the apparent alternative lower is actually the
original knot by a strict planar identification after simplification;
this is not a new independent class or nonsliceness transfer to
\texttt{17nh\_0070601}. The other actual lower diagrams are retained
with identity pending where appropriate. In particular a concordance
from an unnamed actual lower knot to a known source knot transfers its
ordinary topological/smooth concordance invariants only in the proven
category; no new census identifier is inferred from a volume or polynomial
match. Several independent positive proofs may overlap later
Friedl--Teichner source classifications; each source species is counted once.

\subsection{Additional locally flat homotopy-ribbon disks via exact integral presentations}\label{sec:new-ft-broad15}
\begin{proposition}\label{prop:ft-broad-exact}
Each knot in the accompanying accepted list has a locally flat homotopy-ribbon disk in the standard topological four-ball with disk exterior group \(BS(1,2)\). Consequently its topological four-ball genus is zero, and its integral Alexander module maps surjectively to that of the disk exterior. The construction makes no assertion about smooth sliceness.
\end{proposition}
\begin{proof}
For each native oriented knot diagram, the indicated Wirtinger generator images are \(g_i\mapsto x^{a_i}t\) in the affine normal form
\[
(x^rt^s)(x^bt^c)=x^{r+u^sb}t^{s+c},\qquad r,b\in\mathbb Z[1/2],\ s,c\in\mathbb Z,
\quad u=2\text{ or }1/2 .
\]
The base meridian maps to \(t\); the given word \(X\), formed as a product of powers of \(g_i g_{\rm base}^{-1}\), maps to \(x\), witnessed by the integral Bezout relation among the \(a_i\). The exact native crossing relations and preferred-longitude relation all map to the identity. This is therefore a marked epimorphism from the zero-surgery fundamental group to \(BS(1,2)\), not merely a quotient of the rational Alexander module.
Put \(R=\mathbb Z[BS(1,2)]\). Adjoin the generator \(x=X\) and take all nonbase generators in the form \(g_i=k_ix^{a_i}t\). In these coordinates \(k_i\) maps to the identity. The standard aspherical presentation of the target has two-boundary row \(v=(v_t,v_x)\) and one-boundary column \((t-1,x-1)^T\), with
\[
v=\begin{cases}
(1-x^2,\ t-1-x),&u=2,\\
(1-x,\ t+x^{1/2}t-1),&u=1/2.
\end{cases}
\]
Exactness in degree one of the standard cellular resolution implies that each two-coordinate Fox relation cycle has a unique expression \(cv\). Right division in the finite group-ring sums and the second-coordinate equality are explicitly verified. Thus the integral twisted first homology has the presentation whose rows are these coefficients \(c\) followed by the Fox coefficients on the \(k_i\).
For each listed knot the recorded elementary row and column additions and pivots at group-ring units reduce this integral presentation to one generator. No division by nonunits or localization occurs. Let its nonzero relation entries be \(b_i\). An explicit right monomial unit \(w\) and two families of finite coefficients witness both inclusions
\[
\sum_i R b_iw = Rv_t^*+Rv_x^*.
\]
Here star denotes inversion of group elements, linearly extended. Right multiplication by \(w\) is a left-module isomorphism. It follows that the twisted first homology is the left dualizing module \(D=R/(Rv_t^*+Rv_x^*)\). See the preceding exact dualizing-module argument (Theorem~\ref{thm:ft-bs-977108}) for \(\operatorname{Ext}^1_R(D,R)=0\): the standard two-term cochain complex has vanishing degrees zero and one, giving a free resolution of the degree-two dualizing module, and double duality yields the claimed Ext vanishing. Replacing \(t\) by its inverse identifies the two marked affine actions, so this argument applies to both.
Each certificate includes the actual native PD, oriented return-longitude word, integral Fox rows, all presentation operations, and both ideal-containment expressions. The independent checker reconstructs the Wirtinger incidence directly from the PD, expands the free words, recomputes the Fox rows, verifies the integral cycle division, and replays every elementary operation and ideal identity using separate affine arithmetic. Friedl--Teichner, Theorem~1.3, applies to the indicated epimorphism. Its specified exterior quotient yields the homotopy-ribbon property and the surjection on integral Alexander modules. The bounded negative cases in the electronic ledger are not non-sliceness conclusions.
\end{proof}

\phantomsection\label{sec:new-near-pair-smooth}
\begin{corollary}\label{cor:near-pair-smooth-transfer}
The knots \texttt{19nh\_048638987} and \texttt{19nh\_116757363}
are smoothly nonslice with smooth four-ball genus one, although both
are topologically slice. The smooth sliceness question for each of
\texttt{19nh\_114209061},\allowbreak \texttt{19nh\_111933653}, and
\texttt{19nh\_111933654} is equivalent to that for \texttt{K14n21673}.
\end{corollary}
\begin{proof}
The actual lower diagrams in Proposition~\ref{prop:near-pair-deltaone-five}
have the following marked identifications. Each is an affirmative simplicial
isomorphism between the canonical retriangulations of the actual lower
exterior and the indicated native D--G lower exterior. The meridian-longitude
map is diagonal with entries \(\pm1\), and the saved decorated triangulations
independently decode and reproduce the same maps.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Source & Actual lower knot & Peripheral diagonal \\
\midrule
\texttt{19nh\_114209061} & \texttt{K14n21673} & $(-1,-1)$ \\
\texttt{19nh\_111933653} & \texttt{K14n21673} & $(+1,+1)$ \\
\texttt{19nh\_111933654} & \texttt{K14n21673} & $(-1,-1)$ \\
\texttt{19nh\_048638987} & \texttt{K14n5486} & $(+1,-1)$ \\
\texttt{19nh\_116757363} & \texttt{K14n9023} & $(+1,-1)$ \\
\bottomrule
\end{tabular}
\end{center}
Thus the identifications respect meridional filling and determine the
knot up to the explicitly recorded mirror and orientation convention.
Smooth sliceness and ordinary four-ball genus are invariant under
orientation reversal and reflection and under smooth concordance.
The prior low-crossing audit (Proposition~\ref{prop:lower-ribbon-audit545}
and Appendix~\ref{app:ribbon545-rows}, tag $E$) has smooth nonsliceness
for \texttt{K14n5486} and \texttt{K14n9023}; both are also explicitly listed in Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}, with $\delta=2$ for the knot or its mirror. Consequently their two
source knots are smoothly nonslice; the already certified source smooth
upper bound one gives equality. The three remaining source knots are
each smoothly concordant to the corresponding signed presentation of
\texttt{K14n21673}, so their smooth sliceness questions are equivalent,
but we do not assert their unoriented or oriented classes equal without
the recorded orientation qualifications. This proof does not assert
new linear independence or infinite order.
\end{proof}

\phantomsection\label{sec:new-birth-factor}
\section*{A relative Alexander-factor gate for a single ribbon birth and fusion}
Let \(K\to U\) be a marked oriented ribbon concordance consisting
of one birth of a split unknot and one oriented fusion saddle, with
any intervening recorded isotopies. Let \(C\) be its exterior, with
meridional local systems on the two ends and the exterior. Write
\(R=\mathbb Z[t^{\pm1}]\) and
\(\Lambda=\mathbb Q[t^{\pm1}]\). Relative to the lower knot exterior,
the ribbon movie supplies one relative 1-handle (the born component)
and one relative 2-handle (the fusion). The corresponding infinite
cyclic cellular complex over \(R\), in degrees 2 and 1, has differential
\[
 R\xrightarrow{f(t)}R.
\]
Here the relative generator in degree one is the marked meridian of
the born component, with its height corrected by the chosen old
meridian; normalizing a based meridian can change the generator by
a Laurent unit. This is the usual complement handle for a component
birth: its core is the new meridian loop, and the saddle supplies
the relator joining the two sheet meridians along the band.
Ordinary homology cobordism implies \(f(1)=\pm1\), so \(f\ne0\).
In particular
\[
 H_1(C,E_K;R)=R/(f),\qquad H_2(C,E_K;R)=0.
\]
Over \(\Lambda\), the lower and upper Alexander module comparisons
give
\[
 0\longrightarrow A_K\longrightarrow A_C\longrightarrow\Lambda/(f)
 \longrightarrow0.
\]
Indeed the first injection uses the relative \(H_2=0\), and the
last surjection follows from the isomorphism on \(H_0\) of the
infinite cyclic covers. Relative Poincar\'e--Lefschetz duality for
the two end exteriors, with the vertical boundary torus split at
its midpoint, and the PID torsion UCT give
\(H_2(C,E_U;\Lambda)\cong\Lambda/(\bar f)\) and
\(H_1(C,E_U;\Lambda)=0\). Also \(H_2(C;\Lambda)=0\), either from
the lower pair sequence and \(H_2(E_K;\Lambda)=0\), or the
Alexander-surjective concordance lemma. Hence
\[
 0\longrightarrow\Lambda/(\bar f)\longrightarrow A_U
 \longrightarrow A_C\longrightarrow0,
 \qquad
 \Delta_U=\Delta_K f\bar f
\]
up to Laurent units in \(\Lambda\).

Fix a primitive monic irreducible integer polynomial \(g\) with
nonzero reduction root \(a\in\mathbb F_\ell^\times\), where \(\ell\)
is prime. If \(g\mid f\) over \(\Lambda\), Gauss' lemma for the
monic primitive factor implies divisibility in \(R\) after a
Laurent shift. Thus evaluation \(t\mapsto a\) gives an onto
\(R\)-module map
\[
 R/(f)\longrightarrow\mathbb F_\ell .
\]
The integral relative sequence surjects
\(H_1(C;R)\twoheadrightarrow H_1(C,E_K;R)=R/(f)\),
again because the infinite cyclic covers of the lower end and
of \(C\) are connected. Composing gives a module map that
vanishes on the lower Alexander module and sends the relative
birth generator to a nonzero constant. Choose a positive old
meridian \(\mu\) as height-one splitting element.
Abelianizing the kernel of the height map and using this module map
gives a representation
\[
 \pi_1(C)\longrightarrow\mathbb F_\ell\rtimes_a\mathbb Z,
 \qquad (x,h)(y,k)=(x+a^h y,h+k),
\]
with every lower meridian sent to \((0,1)\).
Using the marked born-meridian loop as the relative 1-handle
generator (or rescaling a Laurent-unit multiple), normalize
its image to \((1,1)\).

\paragraph{Local marked color test.}
At the split level before any Reidemeister bridges, anchor the
old diagram's Wirtinger meridian colors to zero and the born
unknot's meridian colors to one. These are exactly the restrictions
of the representation just constructed. The subsequent recorded
mixed Reidemeister II moves are isotopies; all original crossing
neighborhoods are retained, and each new crossing color is
determined by the usual Wirtinger conjugation relation. In a
Reidemeister II pair the intermediate under-arc color is uniquely
determined by the two old arc colors and the outgoing one
returns to its old value. Equivalently, unique extension of
the anchored colors can be checked by finite linear rank in
the actual signed diagram. Our certificates verify that uniqueness
for every tested split redraw and every specialization.

Take the core of the fusion band across the recorded diagram
edges, away from their crossing neighborhoods. Choose the standard
Wirtinger based meridians at these unchanged neighborhoods,
with the base paths approaching the diagram from above. In the
movie exterior these paths and small meridian circles can be held
fixed along the unchanged neighborhoods: the band modifications
occur only in the crossed-edge interiors and the small band
attachment arcs. Higher lifts of the base paths lie above the
entire local movie. Consequently the Wirtinger color at each such
marked halfedge in the upper diagram must be exactly the
anchored split-level value. Every new upper crossing then obeys
the same semidirect Wirtinger equation. Thus if the anchored
values cannot be extended to a coloring of the actual upper
diagram, \(g\) cannot divide \(f\).
This is only a necessary gate; extendability need not characterize
all the additional concordance relations.

For the present application set
\(p=t^2-t-1\), \(q=t^2+t-1\). They are reciprocal up to units.
In \(\mathbb F_{11}\), the roots of \(p\) are \(4,8\), and
the roots of \(q\) are \(7,3\). If the actual attached-band
diagram has no anchored coloring extension at all four
specializations, then neither \(p\) nor \(q\) divides \(f\).
Hence both primary multiplicities in \(\Delta_U\) equal those
in \(\Delta_K\), without computing the full high-crossing
Alexander determinant. The conclusion also holds if the
height convention is reversed, since the reciprocal root sets
are both tested.

When \(K\) has the two projected class-three obstructions and
\(p,q\) each occur once, the previously proved upper-multiplicity
lemma now excludes locally flat rational Alexander-homology
ribbonness of that actual upper. This excludes a ribbon disk
on that upper, but is not a nonsliceness test for the original
knot or for the upper. In a finite sampled search, the statement
applies only to actually marked birth/fusion movies with the
verified failed local color extension. For a pass, compute the
actual Alexander polynomial before crediting a doubled-primary
upper, and retain the possibility of further obstructions.

\paragraph{Attribution.}
The complement handle description and Alexander comparisons are
standard ribbon-concordance topology; compare Gordon,
\emph{Ribbon concordance of knots in the 3-sphere},
Math. Ann. \textbf{257} (1981), 157--170;
Gilmer, \emph{Ribbon concordance and a partial order on S-equivalence
classes}, Topology Appl. \textbf{18} (1984), 313--324;
Friedl--Powell, \emph{Homotopy ribbon concordance and Alexander
polynomials}, Arch. Math. \textbf{115} (2020), 717--725
(arXiv:1907.09031~\cite{FriedlPowellRibbon}); and Friedl--Kitayama--Lewark--Nagel--Powell,
\emph{Homotopy ribbon concordance, Blanchfield pairings, and twisted
Alexander polynomials}, Canad. J. Math. \textbf{74} (2022),
1137--1176 (arXiv:2007.15289~\cite{FKLNP592}). The discussion here uses these
standard relative comparisons to screen the particular marked
birth/fusion diagrams by local finite meridian colors. We do not
claim novelty for Alexander divisibility or the underlying
handle decomposition.

\phantomsection\label{sec:new-directed-factor}
\section*{A directed reciprocal-factor branch restriction}
Let \(K\to U\) be a ribbon concordance with the actual relative
Alexander factor \(f\) as above; the argument applies as well
whenever its Alexander-surjective annulus exterior has the
same exact boundary module comparisons. Write
\(p=t^2-t-1\), \(q=t^2+t-1\). Suppose the following hold:
\begin{itemize}
\item each of \(p,q\) has multiplicity one in \(\Delta_K\) and
      multiplicity two in \(\Delta_U\);
\item the \(p\)- and \(q\)-primary parts of \(A_U\) are cyclic;
\item the relative lower factor \(f\) has \(q\) once and has no
      \(p\) factor (other factors are allowed);
\item the marked rank-two class-three projected \(p\) test fails
      on the lower knot \(K\).
\end{itemize}
Then a locally flat rational Alexander-homology-ribbon disk
for \(U\), if it exists, must have a disk Alexander order whose
\(p,q\) part is \(q^2\). Thus the other two half-order branches
are excluded. This does not by itself exclude the remaining
branch or ordinary sliceness. Exchanging \(p,q\) reverses the
statement.

\paragraph{The Mayer--Vietoris comparison.}
Use rational Laurent coefficients throughout. Let \(C\) be the
annulus exterior and \(A_Z=H_1(Z;\Lambda)\). The exact sequences
of the lower and upper comparisons give
\[
 0\to A_K\to A_C\to\Lambda/(f)\to0,
 \qquad 0\to\Lambda/(\bar f)\to A_U\to A_C\to0.
\]
Here \(H_2(C;\Lambda)=0\). Consequently the \(p\)-primary part
of \(A_C\) is simple and the lower \(p\) map is an isomorphism;
the \(q\)-primary part is cyclic of length two and is isomorphic
to that of \(A_U\). The lower \(q\) map lands in its unique
simple submodule (the socle).

For a putative rational Alexander-surjective disk exterior
\(W\) for \(U\), its boundary map on Alexander homology is
onto and \(H_2(W;\Lambda)=0\), with
\(\Delta_U=h\bar h\) where \(h=\operatorname{ord}A_W\).
The possible \(p,q\) parts of \(h\) are \(p^2,pq,q^2\).
Glue \(C\) in reverse to \(W\) and denote the resulting lower
disk exterior by \(X\). We make no Alexander-surjectivity
assumption on \(X\). Mayer--Vietoris gives
\[
 0\to H_2(X;\Lambda)\to A_U
 \longrightarrow A_C\oplus A_W\longrightarrow A_X\to0,
\]
using the isomorphism on \(H_0\) at each end and
\(H_2(E_U;\Lambda)=0\). All of these are finite-dimensional
rational torsion modules; in particular the support of
\(H_2(X;\Lambda)\) lies in that of \(A_U\), so has no
\(t+1\)-primary part. The same holds for \(A_X\), since it is
a quotient of \(A_C\oplus A_W\), each itself a quotient of
\(A_U\).

If the disk branch is \(p^2\), the map from the \(p\)-primary
part of \(A_U\) to \(A_W\) is an isomorphism. Its pushout
at \(p\) is the simple part of \(A_C\), and the lower \(p\)
map survives isomorphically. The pushout at \(q\) is zero,
because the map to \(A_C\) is an isomorphism and the disk
part is zero. The kernel has no \(p\)- or \(q\)-primary part.

If the disk branch is \(pq\), both upper-to-annulus and
upper-to-disk surjections at \(p\) are simple quotients
of the cyclic length-two part. They have the same unique
kernel; their pushout is simple, and the lower \(p\) map
again survives isomorphically. At \(q\), the pushout is
the simple disk part, since the annulus map is an isomorphism.
The lower \(q\) map is zero in this pushout: its image in
the annulus part is the socle, which the simple quotient kills.
The kernel at \(q\) is zero. Thus in both branches
\[
 (A_X)_p\cong\Lambda/(p),\quad
 A_K\twoheadrightarrow (A_X)_p,\quad
 (H_2(X;\Lambda))_q=0,
\]
and in the possible additional \(q\) part of \(A_X\), the
lower map is zero.

\paragraph{Restricted equivariance of central lifts.}
We spell out the small refinement of the central-lift argument
needed when \(A_X\) still has a \(q\) part. Let
\(G=\pi_1(\widetilde X)\), with conjugation by a positive
meridian giving \(T\). The rational group homology
\(H_2(G;\mathbb Q)\) is an equivariant quotient of
\(H_2(\widetilde X;\mathbb Q)\) by the Hopf sequence.
The above support exclusions therefore apply to it.
The projection of \(H_1(G;\mathbb Q)=A_X\) onto its simple
\(p\) part gives a nonzero equivariant homomorphism to the
additive two-dimensional first layer \(P\) with companion action.
Consider the free class-two and class-three rational nilpotent
groups on \(P\), with their graded meridian automorphism.
Their successive central kernels have actions
\(\Lambda^2P\) with eigenvalue \(-1\), and
\(P\otimes\Lambda^2P\) with eigenvalues the reciprocal
quadratic \(q\), respectively.

Pulling back either central extension along an equivariant
homomorphism defines an invariant class; with central vector
coefficients the rational UCT identifies this class with an
intertwiner
\[
 H_2(G;\mathbb Q)\longrightarrow Z
\]
to the center in question. The relevant eigenvalues are absent
from the source, so the class vanishes and a (not yet necessarily
equivariant) homomorphic lift exists. Its equivariance defect
is a central homomorphism, hence a rational linear map
\(d:A_X\to Z\). Changing the lift by a central homomorphism
\(u:A_X\to Z\) changes the defect by the Sylvester term
\(T_Zu-uT\), with the sign depending only on the chosen
definition of defect.

For the class-two step, \(-1\) is absent also from \(A_X\),
so this defect may be killed on all primary parts. We thereby
obtain an equivariant class-two map and pull back the next
central extension. At class three the class vanishes by
absence of \(q\) from \(H_2(G;\mathbb Q)\), as proved above.
The Sylvester operator is invertible on the sum of all
non-\(q\) primary parts of \(A_X\). Adjust the lift there,
taking the adjustment zero on the \(q\) part. The remaining
equivariance defect is supported only on that part (if any).

The actual lower group maps to \(G\), with meridian actions
compatible via the meridional collar and a common choice of
base path. Its induced Alexander map has zero projection to
\((A_X)_q\). Hence the restriction of the class-three lift
has zero equivariance defect on every lower group element.
Its first layer is nonzero, since the lower \(p\) map
survives isomorphically. Together with the marked meridian
this gives exactly the forbidden projected \(p\) representation
of the lower knot. This contradiction rules out both the
\(p^2\) and the mixed \(pq\) upper disk branches.

\paragraph{Application to the marked twin uppers.}
Each of the first thirteen independently replayed accepted
uppers of the marked zero-trace sibling of \(18nh_{00584034}\)
has exact upper-to-lower Alexander quotient \(pq\), with
both upper primary parts cyclic. The negative anchored
\(p\)-root color extension certifies that its relative factor
is \(q\), rather than \(p\), using the birth-meridian factor
gate and the exact quotient formula. The lower projected
\(p\) obstruction is preserved by its established oriented
zero-trace equivalence (and independently checked directly
on the marked twin). Consequently the pure \(q^2\) disk
branch is the only one left for each such upper. The actual
\(q^2\) first-layer and projected central color tests in
subsequent pure fission/death searches are therefore necessary
for a ribbon-disk completion, not a test of ordinary sliceness.
The cyclic hypotheses and relative direction of the new
factor are essential here.

\paragraph{Removing the cyclicity hypothesis when both lower tests fail.}
Assume instead that both projected lower tests fail, and allow the
two upper primary modules of length two to be split. The pure
\(p^2\) disk branch is unchanged: the upper-to-disk map at \(p\)
is an isomorphism by equality of lengths, the upper-to-annulus
map at \(q\) an isomorphism, and the same simple \(p\) pushout
and lift argument applies.

For the mixed disk branch, the \(p\)-primary maps from \(A_U\)
to \(A_C\) and to \(A_W\) are both simple quotients. Their
kernels are either equal or distinct. In the equal case,
\((H_2(X;\Lambda))_p\) and \((A_X)_p\) are both simple, and
the lower \(p\) map survives isomorphically. In the distinct
case the two length-one kernels have zero intersection.
The map from the length-two upper part to the sum of its two
simple quotients is then an isomorphism, so both
\((H_2(X;\Lambda))_p\) and \((A_X)_p\) vanish.
In either case the \(q\)-primary part of \(H_2(X;\Lambda)\) is
zero and \((A_X)_q\) is simple, since the upper-to-annulus
map at \(q\) is an isomorphism.

There is no need to invoke an orthogonality relation between
the two primary kernels to determine the lower \(q\) map.
The actual glued disk exterior has the rational homology of
a circle; its \(\mathbb Q(t)\)-complex is acyclic by the
usual specialized-rank argument, so all its Laurent homology
is torsion. By Poincar\'e--Lefschetz duality and PID UCT,
\[
 H_1(X,\partial X;\Lambda)
 \cong\overline{H^3(X;\Lambda)}
 \cong\overline{\operatorname{Ext}^1_{\Lambda}
                  (H_2(X;\Lambda),\Lambda)} .
\]
In particular the \(q\)-primary part of this relative module
has the length of the \(p\)-primary part of \(H_2(X;\Lambda)\).
The absolute and boundary \(H_0\) comparison is an isomorphism
for the meridional covers. Hence
\[
 (A_K)_q\longrightarrow(A_X)_q
 \longrightarrow H_1(X,\partial X;\Lambda)_q\longrightarrow0
\]
is exact. In the equal-kernel case the last map is a surjection
between simple modules and hence an isomorphism. Thus the
lower \(q\) map is zero, and the restricted-equivariance
argument on the surviving \(p\) part applies exactly as above.
In the distinct-kernel case the relative \(q\) part is zero,
so the lower \(q\) map onto the simple \((A_X)_q\) is onto.
There is no \(p\) part of \(A_X\) or of \(H_2(X;\Lambda)\).
The central lifts on the surviving \(q\) module are therefore
globally equivariant in weights two and three (centers of spectra
\(-1\) and \(p\), respectively). Restricting to the lower group
contradicts its forbidden projected \(q\) representation.
This treats both possible kernels without cyclicity. The
remaining pure \(q^2\) branch is not excluded. Its actual
first-layer module type may now be split; a cyclic-jet finite
test is not silently applied to that split case.

\phantomsection\label{sec:new-opposite-direction-corrected}
\section*{A common-upper obstruction from opposite relative directions}
Suppose an upper knot \(U\) has each of
\(p=t^2-t-1\) and \(q=t^2+t-1\) with multiplicity two.
Suppose two actual oriented ribbon concordances from lower
knots \(K_1,K_2\) to this same upper are given, after an actual
orientation-preserving marked identification of their upper
knot exteriors extending over meridional fillings. Each lower
has the two reciprocal factors once, and both projected
class-three tests fail. If, after aligning the positive
upper meridian, the relative lower factor of the first annulus
contains \(p\) once and no \(q\), while that of the second
contains \(q\) once and no \(p\), then \(U\) is not locally
flat rational Alexander-homology ribbon.

Indeed the directed branch restriction for the first annulus
forces the pure \(p^2\) disk branch; that for the second forces
the pure \(q^2\) disk branch. These orders are incompatible.
No cyclic-primary assumption is needed in the version with
both lower tests failed. This excludes an upper ribbon disk,
not ordinary sliceness of the upper or either lower.

\paragraph{Meridian signs and orientation reversal.}
The upper comparison is made by an actual homeomorphism or
diffeomorphism of its marked exterior. For the canonical
combinatorial isometries used here, the peripheral matrix
\(\operatorname{diag}(\epsilon,\epsilon)\), \(\epsilon=\pm1\),
has determinant positive, so preserves ambient orientation,
and maps the meridional filling slope to itself. It therefore
extends over the meridional solid torus to an
orientation-preserving map of the ambient three-sphere and
of the underlying knot. The longitude sign gives the
corresponding knot-orientation sign. In particular
\(\operatorname{diag}(-1,-1)\) identifies the underlying
upper knot while reversing its orientation and its positive
meridian. Apply this ambient map to the whole product
movie, and if necessary reverse the orientation of the
second annulus to match the fixed upper orientation.
Its lower knot is then also orientation-reversed.
The meridional local system changes by \(t\mapsto t^{-1}\),
so the relative order changes by reciprocity, interchanging
the two factors \(p,q\) (up to Laurent units).
Both failed lower projected tests remain failed after
this reversal, which merely exchanges their two branches.
This argument uses actual marked meridional equivalence,
not just equality of zero surgeries or a numerical volume.

In particular if the upper knot admits an actual
orientation-preserving knot inversion, one such directed
ribbon annulus suffices. Apply the ambient inversion to its
whole movie and reorient the annulus to align the upper
orientation. The two resulting actual annuli then have
opposite relative directions, and the same obstruction
applies. We do not infer invertibility from failure of any
invariant, or from an arbitrary automorphism of zero surgery.

\paragraph{Orientation correction for a preliminary finite example.}
The two native 497 upper movies previously considered have raw relative
directions both $q$. A strict inherited-direction replay shows that the
second stored diagram orientation is reversed, so the corrected factors
are $q,p$. Their marked comparison reverses the meridian and hence aligns
these factors to the same branch. They do not satisfy this theorem's
opposite-direction hypothesis. We record the negative diagnostic and
withdraw the preliminary example; the general theorem is unchanged.

\phantomsection\label{sec:new-restricted-stabilization}
\section*{A limitation on ribbon connected-sum stabilization}
Let \(p=t^2-t-1\), \(q=t^2+t-1\).
Suppose a knot \(K\) has each of \(p,q\) with multiplicity one
in its rational Alexander polynomial, and both of the marked
rank-two class-three projected tests fail. Let \(R\) be any
smooth ribbon knot for which the multiplicities of \(p,q\)
in \(\Delta_R\) are at most one (necessarily equal by
reciprocity). Then
\[
 K\#R\quad\text{is not locally flat rational
 Alexander-homology ribbon.}
\]
In particular it is not homotopy ribbon, integral
Alexander-homology ribbon, or ribbon in the respective
categories. There is no assertion about ordinary sliceness,
and no claim for a stabilizer carrying either reciprocal
factor more than once. Other Alexander factors of \(K\) and
\(R\) are unrestricted.

\paragraph{Proof.}
Puncture a small minimum disk in a ribbon disk of \(R\).
The resulting ribbon concordance from the unknot to \(R\),
connected-summed with the product annulus of \(K\), gives an
actual ribbon concordance from \(K\) to \(U=K\#R\).
For completeness, the relative meridional Laurent cellular
complex of any such ribbon annulus, over the lower exterior,
has only equal numbers of generators in degrees 1 and 2:
there are equally many births and fusions, and no other
Morse critical points. Its differential is a square matrix
over \(\mathbb Z[t^{\pm1}]\), unimodular after augmentation
because the annulus exterior is an ordinary homology cobordism.
Over \(\Lambda=\mathbb Q[t^{\pm1}]\) it is invertible over the
fraction field. The relative \(H_2\) vanishes and the order
of relative \(H_1\) is a nonzero polynomial \(f\) up to units
(the determinant). The same relative duality argument as for
a single birth gives the exact comparisons
\[
 0\to A_K\to A_C\to H_1(C,E_K;\Lambda)\to0,\qquad
 0\to \overline{\operatorname{Ext}(H_1(C,E_K;\Lambda),\Lambda)}
       \to A_U\to A_C\to0 .
\]
In particular \(\Delta_U=\Delta_K f\bar f\), and the
\(p,q\)-primary lengths of the two relative comparison modules
are the exponents of \(p,q\) in \(f\) and its reciprocal.
This proof does not require the full relative module to be cyclic.

If \(R\) has neither reciprocal factor, the upper
multiplicities remain one. The previous upper-multiplicity
lemma, applied to the actual annulus and the two failed
lower projected tests, excludes rational Alexander-homology
ribbonness of \(U\).

If \(R\) carries each factor once, the two upper
multiplicities are two, and the relative factor order contains
one of \(p,q\) exactly once and not the other.
Write \(a\) for the one it contains and \(b\) for the reciprocal
one it does not. By the directed reciprocal-factor branch
restriction with both lower tests failed (in its version
without cyclicity), the only possible \(a,b\) part of the
Alexander order of a rational Alexander-surjective disk
exterior \(W\) for \(U\) is \(a^2\).
We show that this last branch is also impossible for a
connected sum.

The connected-sum knot exterior is the union of the two
summand exteriors, joined along a meridional annulus with
collars. The inclusion of the \(K\) summand induces the usual
inclusion of its knot group in the amalgamated product along
the common meridian, with the height homomorphisms compatible.
The meridian has infinite order in each group by ordinary
abelianization, so the normal form theorem for the amalgam
applies. The meridional infinite cyclic cover of the joining
annulus is contractible; Mayer--Vietoris gives the familiar
Alexander module direct sum
\[
 A_U\cong A_K\oplus A_R,
\]
where the group inclusion just described induces the actual
summand inclusion. In particular its \(a\)-primary part is
the direct sum of two simple modules, and the \(K\) part is
one of these simple summands.

The onto boundary Alexander map \(A_U\to A_W\) is an
isomorphism on the \(a\)-primary part, since both lengths
are two. Choose a simple \(a\)-quotient of \(A_W\) that is
nonzero on the image of \((A_K)_a\), for example the projection
onto that simple summand after the indicated isomorphism.
Its invariant kernel is supported only on the other copy of
\(a\) and on extra factors. It has no \(b\)-primary part
(the putative pure disk branch has none) and no \(t+1\)
part (no knot Alexander polynomial vanishes at \(-1\)).
Thus the kernel spectrum is disjoint from the higher graded
spectra of the free class-three Lie algebra on the simple
\(a\) block: degree two has eigenvalue \(-1\), and degree
three has spectrum \(b\).
Rational Alexander-surjectivity of the disk implies the
vanishing of its infinite cyclic \(H_2\), so its rational
class-three Malcev Lie algebra is free, as in the earlier
disk lemma. The invariant-kernel lift construction and its
Sylvester normalization therefore produce the required
simple \(a\)-projected nilpotent representation of the disk
exterior, with the standard marked meridian action.
Restrict it along the actual maps from the \(K\) knot group
to the connected-sum knot group and then to the disk exterior.
The compatible meridian and nonzero \(K\) first layer give
precisely the forbidden projected \(a\) representation of
\(K\). This contradiction proves the assertion in both
relative directions. Notice that this last restriction uses
the actual connected-sum meridional group inclusion,
not a nonexistent map from a general ribbon-annulus exterior
to the upper disk exterior.

Thus, for every candidate satisfying the two projected tests,
a search for a ribbon disk of a connected sum with a
coprime-polynomial ribbon stabilizer (for example the usual
ribbon stevedore knot \(6_1\)) cannot succeed. Nor can it
succeed with a ribbon stabilizer having precisely one of
each reciprocal factor (for example the independently
replayed ribbon control \(11n_{116}\)).
The result does not preclude a ribbon disk of a genuinely
different upper obtained by a nontrivial fusion, which
does not have this connected-sum group inclusion.

\paragraph{A necessary condition even for larger stabilizers.}
The final connected-sum inclusion argument does not depend on the
upper selected primary part having length two. If a putative
rational Alexander-surjective disk for \(K\#R\) (with any
stabilizer \(R\)) has a disk order containing only one of
the reciprocal factors \(p,q\), symmetry of the boundary
order forces its length in that selected factor to be the
entire length in the connected-sum Alexander module. The
onto boundary map is therefore an isomorphism on that part.
In the actual direct sum, the simple selected primary part
of \(K\) is a direct summand, giving a simple quotient of
the disk Alexander module nonzero on it. The kernel has no
opposite reciprocal factor and no \(t+1\), again allowing
the projected class-three argument. Such a pure-factor
disk branch is impossible. Thus for any ribbon stabilizer
which might work, its Alexander polynomial must have
\(p,q\) each at least twice by the preceding theorem, and
any putative disk quotient for the stabilized knot must
contain both reciprocal factors. These are necessary
conditions only, not a test for the surviving mixed branches.

\phantomsection\label{sec:new-split-primary-upper}
\subsection*{The remaining directed branch for a split primary module}
Suppose the actual directed reciprocal-factor theorem applies to an
upper \(U\) with \(p,q\) each of order exponent two, and its remaining
possible disk-exterior order is the pure \(f^2\) branch, where
\(f=p\) or \(q\). Suppose the rational \(f\)-primary Alexander module
of \(U\) has order \(f^2\) but \(f\)-nullity four over \(\mathbb Q\).
It is then \(A_f\cong(\Lambda_{\mathbb Q}/f)^{\oplus2}\), rather
than the cyclic length-two module \(\Lambda_{\mathbb Q}/f^2\).
The rational Alexander-homology ribbon surjection to a hypothetical
disk exterior is an isomorphism on this primary part: it is a
surjection of two rational vector spaces of dimension four, with
the same \(\Lambda_{\mathbb Q}\)-action.
Use this selected four-dimensional part as the first layer of the
projected class-three free rational nilpotent Lie algebra, with
\(T=C_f\oplus C_f\), two copies of the two-dimensional companion
matrix. Assume that all additional disk-module primary factors have
spectra avoiding the degree-two and degree-three Lie weights; the
actual certificates check the stronger condition that the entire
additional upper Alexander factor has this property.

The preceding projected class-three obstruction applies with the
split action instead of the cyclic companion action. In particular
the multiset of eigenvalues of \(T\) is unchanged, so the comparison
of the degree-one spectrum with degree two, and all Sylvester
separations used to remove unwanted pure and mixed terms, are
unchanged. The argument only requires invertibility of these
Sylvester operators, not a nontrivial Jordan block. The full
degree-two and degree-three free Lie layers still have dimensions
six and twenty, respectively. After normalizing away the
degree-two automorphism correction, retain all eighty cubic
automorphism coefficients. The rank equations for a fixed surjective
first layer have exactly the same BCH form as in the cyclic proof.

There is one necessary change to the normalization of first-layer
data. The space of marked solutions to the linear first-layer group
relations has dimension eight over \(\mathbb Q\), not four.
This is the dimension of the module endomorphism algebra of
\((\Lambda_{\mathbb Q}/f)^{\oplus2}\).
We do not assert that all of these solutions are surjective.
Instead construct and verify a particular surjective solution.
Any hypothetical disk-exterior representation induces a second
surjective first-layer map; both are isomorphisms on the same
selected primary part. Their ratio is a module automorphism
\[
 \operatorname{Aut}_{\Lambda_{\mathbb Q}}A_f
  \cong\operatorname{GL}_2(\mathbb Q[t]/f),
\]
which commutes with \(T\) and induces an automorphism of the free
graded Lie algebra. Thus the hypothetical representation can be
converted to the fixed surjective first layer. Inconsistency of
the ensuing full affine equations excludes this remaining
directed branch. Failure to construct a surjective first-layer
normalization, or an uncovered resonance, is inconclusive.

\paragraph{Two concrete marked upper records.}
For the independently replayed native upper movies
\texttt{4456504a3a66\_7\_0} of \(19nh_{000153392}\)
and \texttt{5958181d1c66\_5\_-1} of \(19nh_{000367812}\),
the strict inherited-oriented raw-to-stored diagram comparison
gives remaining branch \(f=q\).
Their rational primary nullities are both four at each reciprocal
factor. The additional factor has no common factor with the
characteristic polynomials of the degree-two and degree-three
target actions, as certified in the finite calculations.
In each of two separately constructed native marked presentations,
the eight-dimensional first-layer space has an explicitly verified
surjective solution to the split target. The full affine equations
are inconsistent in both presentations. Exact matrices, ranks and
left-null certificates are retained, with independent truncated
tensor coefficient checks in the companion reproducibility file.
Consequently these two particular upper records are not locally
flat rational Alexander-homology ribbon. This excludes an actual
ribbon disk on those upper records; it does not assert ordinary
nonsliceness of either original lower knot.

In contrast the forty-six cyclic-primary records from the same
bounded first forty-eight native collection give consistency in
the corrected remaining directed branch. This is non-detection,
not a positive ribbon or slice theorem.

\phantomsection\label{sec:new-bigraded-target}
\subsection*{Targeting both ends of a ribbon concordance}
For an actual ribbon concordance \(K_0\to K_1\), the rational
Alexander order of the lower knot divides that of the upper,
with quotient a reciprocal norm up to Laurent units. In addition,
Zemke's ribbon-concordance theorem~\cite{Zemke546}
(\emph{Knot Floer homology obstructs ribbon concordance}, Ann. of
Math. \textbf{190} (2019), 931--947) gives a bigrading-preserving
injection on \(\widehat{HFK}(-;\mathbb F_2)\). Hence every absolute
Alexander--Maslov bigraded summand of the upper must have dimension
at least the corresponding dimension of the lower.
The mirror operation reverses both bigradings. These are necessary
conditions for the directed ribbon relation, not for arbitrary
smooth concordance. We also compare available ordinary concordance
invariants (\(\tau\) and field-dependent Rasmussen invariants),
with signs adjusted for mirror. Missing invariant entries are not
interpreted as zero and supply no exclusion.

Applied to the pinned 11,679-row available D--G data set, considering
both target chiralities and both choices of which endpoint is the
initial knot, these filters produce a relatively short \emph{target
roster} for each remaining candidate. For the seventeen smooth-open
source knots in this run, the total number of surviving oriented
direction/target records is 556; for the two additional topological
candidates with known smooth nonsliceness the numbers are 31 and 22.
These are finite non-detection counts for the specified input data
set, not all knots through nineteen crossings and not counts of
actual concordances. Target IDs, chirality, direction, Alexander
orders, bigrading-data availability and separately pinned slice
statuses are recorded. The resulting geometry search uses actual
signed band movies, and does not identify an open knot's status
from a merely matching invariant.

One especially instructive example concerns the actual
17-crossing component left by the band \texttt{471c1f\_0\_0}
on \(19nh_{003185119}\). Independently marked combinatorial
triangulation comparisons identify that component with the
native \(17ns_{29}\) figure-eight \((2,1)\)-cable.
The other component has an unknotted projection, but the
actual two-component link is nonsplit (a nonidentity marked
preferred-longitude image in \(\operatorname{PSL}_2(\mathbb F_7)\)).
Thus deleting the second component without a split cap would be invalid.

There is also a stronger ribbon-specific obstruction independent
of the particular failed band. Exact native-PD knot Floer
calculations show that \(\widehat{HFK}(17ns_{29})\) has rank one
at each of
\[
 (A,M)=(-2,-1),\;(-1,0),\;(1,2),\;(2,3),
\]
where the corresponding ranks of \(19nh_{003185119}\) are all zero.
The same four deficiencies occur in \(17nh_{0000497}\).
Consequently there is no ribbon concordance from the specified
native cable chirality to either of these two knots.
The mirrored cable passes this particular dimension test for both,
and either chirality passes it for \(18nh_{00000957}\); no positive
ribbon concordance follows. This does not exclude an ordinary
smooth concordance to the cable or a smooth concordance obtained
from a genuine common upper. Nor does it transfer the cable's
known smooth nonsliceness to any of the three original knots.

\phantomsection\label{sec:new-367812}
\begin{proposition}\label{prop:367812-three-primary}
The census knot \(19nh\_000367812\) is not locally flat slice, and hence is not smoothly slice. Both ordinary four-ball genera are one; no order conclusion is asserted.
\end{proposition}
\begin{proof}
The actual native signed Wirtinger presentation, reduced by the literal Tietze moves recorded in the replay, and the marked twofold Reidemeister--Schreier presentation with the preferred lifted meridian killed give
\[
H_1(\Sigma_2(K);\mathbb Z)\cong(\mathbb Z/3)^2.
\]
In the marked character basis
\[
b_1=(2,1,0,1,2,1,2,0,0),\qquad
b_2=(1,2,0,0,0,0,0,1,2),
\]
the linking form on characters, multiplied by 3 and reduced modulo 3, is, up to an overall sign,
\[
A=\begin{pmatrix}1&1\\1&0\end{pmatrix}.
\]
This is the cohomological linking form: the marked character is pulled back to the native cyclic graph, its integral coboundary is divided by 3 to compute the Bockstein, and the result is evaluated against the marked character using the native Trotter cap matrix on the zero-surgery cover. The preferred meridional filling identifies the torsion linking form; no unmarked identification of groups is used. The actual signed face paths, relators, chain identities, direct cup-path evaluation and an alternate face spanning tree all agree in the replay. Independently, the native meridian characters define the actual dihedral Fox colors, which are lifted to Dehn region colors by the adjacent-region sum relation. Subtracting the color of the omitted region in each checkerboard gives the coordinate matrix $Z$ for that signed Goeritz presentation $G$. Both checkerboard matrices have determinant of absolute value 9, and the recorded exact calculation yields $GZ=0$ modulo 3 and $Z^TGZ/3=A$ modulo 3 in both shadings. This directly checks the marked torsion-character pairing against both geometric surgery presentations (the overall orientation sign does not affect isotropy).

There are exactly four projective lines in the character space. Their reduced twisted Alexander orders over \(\mathbb Q(\zeta_3)[t^{\pm1}]\), up to Laurent units, are:
\[
\begin{array}{c|c|c}
\text{line of marked characters}&\text{reduced order}&\text{norm test}\\ \hline
b_1 & (t^2-3t+1)^2 &\text{norm}\\
b_2 & t^4+3t^3+8t^2+3t+1 &\text{nonnorm}\\
b_1+b_2 & t^4-6t^3-10t^2-6t+1 &\text{nonnorm}\\
b_1-b_2 & t^4-6t^3-10t^2-6t+1 &\text{nonnorm}
\end{array}
\]
The first line is anisotropic since \(b_1\) has self-pairing 1. The isotropic equation in these coordinates is \(x^2+2xy=0\) modulo 3, so the two isotropic lines are \(b_2\) and \(b_1+b_2\). Both have nonnorm reduced order. Exact factorization over \(\mathbb Q(\zeta_3)\) gives an odd self-conjugate-reciprocal irreducible factor in each, and independent reduction at conjugation-stable primes 17 and 5 respectively gives the same nonnorm certificate. The local reduction step uses primitive coefficients over the discrete valuation ring: the Gauss valuation of a product is the sum of the valuations, and a norm up to a Laurent unit specializes to a norm after dividing by its highest common uniformizer power. Both coefficient reductions are nonzero and the involutions descend.

The nonnorm obstruction persists in all coefficient fields \(\mathbb Q(\zeta_{3^s})\), because the extension over \(\mathbb Q(\zeta_3)\) has odd degree; taking the field norm of a purported norm expression would exhibit the odd power of the original order as a norm, contradicting the odd multiplicity of its fixed irreducible factor. The ordinary locally flat slice twisted-Alexander norm theorem of Herald--Kirk--Livingston, in the form used by Dunfield--Gong \cite[Theorem~3.3]{DG}, would give a metabolizer for this twofold branched-cover linking form whose annihilating prime-power characters have norm reduced order after the allowed prime-power coefficient extension. Since the form is nonsingular, the annihilator is itself a self-annihilating character line. Both choices have been excluded. The prior source-native signed saddle upper bound is one, hence both genera are exactly one. In addition to the primary replay, the separate \path{DG_SR367812_Independent_Marked_Audit_Replay.zip}\hyperlink{dg-replay-A1715}{\textsuperscript{\scriptsize\sffamily A1715}} independently reconstructs the native Wirtinger words and both Goeritz character markings, evaluates all four raw Laurent Fox determinants by direct prefix coefficients, and checks irreducible self-star factors over the exact coefficient field. The decisive quartic and quadratic multiplicities agree.
\end{proof}

\phantomsection\label{sec:new-coprime-primary-target}
\subsection*{A coprime-primary concordance-target exclusion}
We record a restriction on the search for an ordinary concordance
to a knot whose nonsliceness is already detected by a prime-primary
twisted Alexander norm obstruction. It is a restriction on both
directions of ribbon concordance as well.

\begin{proposition}\label{prop:coprime-primary-norm-target}
Let \(m\) be a cyclic cover degree to which the locally flat slice
twisted Alexander norm criterion applies, and let \(p\) be the prime
used for its characters. Suppose that for a knot \(U\), every
\(p\)-primary linking metabolizer of \(H_1(\Sigma_m(U))_{(p)}\)
is excluded by a nontrivial character annihilating it, whose reduced
twisted Alexander order is nonzero and not a norm (including any
coefficient enlargement required by the criterion).
Let \(L\) have \(H_1(\Sigma_m(L))_{(p)}=0\) and an ordinary
Alexander polynomial which is a reciprocal norm, up to units.
Then \(U\) and \(L\) are not topologically concordant.
\end{proposition}

\begin{proof}
Write \(X_J\) for the exterior of a knot, \(M_J\) for its
zero surgery, and let \(R=F[t^{\pm1}]\), where \(F\) is the
coefficient field of the selected prime-power character.
Use the usual induced metabelian twisted representation:
the actual positive meridian acts in rank \(m\) by the cyclic
shift matrix with the \(t\)-entry at the wraparound; an element
of the cyclic kernel acts diagonally by the deck translates of
the character. Equivalently, in the cyclic exterior cover
the height of the lifted meridian is one. These conventions
agree on the common meridional annulus. They make the
representation unitary for the involution on \(R\) given by
complex conjugation and \(t\mapsto t^{-1}\).

Consider \(J=U\#(-L)\). The actual branched cover of a connected
sum is the connected sum of the branched covers, with orthogonal
direct sum linking pairing. Its \(p\)-primary group and pairing
are those of \(U\), since the corresponding primary group of
\(-L\) is zero. Any hypothetical linking metabolizer of \(J\)
decomposes into its primary subgroups, so its \(p\)-primary
part is a metabolizer of \(U\). The stipulated nontrivial
character \(\chi\) on \(U\) extends by zero on the entire
branched-cover homology of \(-L\). It annihilates the
hypothetical full metabolizer of \(J\).

The actual knot-sum decomposition of exteriors is
\[
 X_J=X_U\cup_A X_{-L},
\]
where \(A\) is the meridional annulus. On \(A\) the coefficient
action is the cyclic shift matrix above. Its difference from
the identity has determinant a unit times \(t-1\), hence is
injective over \(R\), with cokernel \(R/(t-1)\): the cyclic
shift relations identify every basis vector and then impose
\(t-1\). Consequently
\[
 H_1(A;R^m)=0,\qquad H_0(A;R^m)\cong R/(t-1).
\]
On \(X_{-L}\) the restriction of the finite character is trivial,
so this induced coefficient system is simply ordinary Alexander
coefficients \(S=F[s^{\pm1}]\) regarded as a free rank-\(m\)
module over \(R\) via \(t=s^m\). Multiplication by the actual
meridian is multiplication by \(s\), in the basis
\(1,s,\ldots,s^{m-1}\), giving exactly the cyclic shift and its
marked height convention. Thus
\[
 H_0(X_{-L};R^m_\rho)\cong S/(s-1)\cong R/(t-1).
\]
The inclusion of the meridional annulus induces this
isomorphism (it uses the same primitive meridian), not merely
an isomorphism of abstract module orders. The Mayer--Vietoris
sequence consequently yields the direct sum of torsion
modules
\[
 H_1(X_J;R^m_\rho)\cong
 H_1(X_U;R^m_{\rho_\chi})\oplus H_1(X_{-L};R^m_{\rho_0}).
\]

For completeness, the order of the second summand is the scalar
restriction norm of the ordinary Alexander order of \(-L\).
Use a Smith decomposition over the PID \(S\); regarding each
cyclic presentation \(S/(d(s))\) over \(R\) gives a square
presentation by multiplication by \(d(s)\) on the free
rank-\(m\) module \(S\). Its determinant is
\(N_{S/R}(d)\). Multiplying the determinants of these cyclic
presentations gives, up to an \(R\)-unit, \(N_{S/R}(\Delta_{-L}(s))\).
This determinant norm commutes with the involution
\(s\mapsto s^{-1}\), \(t\mapsto t^{-1}\) and coefficient
conjugation: the semilinear involution of the free \(R\)-module
conjugates the multiplication matrix to the multiplication
matrix of the involuted element. Hence if
\(\Delta_{-L}=h\overline h(s^{-1})\) up to units, then
\[
 N_{S/R}(\Delta_{-L})
 \doteq N_{S/R}(h)\,\overline{N_{S/R}(h)}(t^{-1}),
\]
a norm over \(R\). Here \(\doteq\) allows Laurent units.

We also verify the filling reduction; it cannot be assumed
to multiply two reduced factors when one finite character is
trivial. The preferred longitude has trivial induced action:
it lifts to a nullhomologous curve in the infinite cyclic
cover, using a lift of a Seifert surface, and hence is killed
by the metabelian representation. On the torus boundary the
meridian has the shift action and the longitude the identity.
Its chain complex, or the circle-product calculation, therefore
has first homology \(R/(t-1)\), generated by the longitude
with coefficients in the meridional cokernel, and zeroth
homology the same. The filling solid torus has first homology
zero and zeroth homology \(R/(t-1)\); the boundary-to-solid
torus map on zeroth homology is an isomorphism.

The nontrivial character on \(U\), and on \(J\), makes the
zeroth homology of either exterior and its zero surgery zero.
Indeed the diagonal cyclic-kernel action on each coordinate
is a nontrivial deck translate of the character; for each
coordinate a suitable kernel element acts by a nonidentity
root of unity, and its difference from the identity kills that
coordinate by an invertible scalar in the coinvariants.
The twisted first homology of the exterior is torsion by the
nonzero order hypotheses and the Mayer--Vietoris calculation.
Its quotient on zero surgery is torsion as well.
Poincar\'e--Lefschetz duality for the closed zero surgery and
the unitary coefficient system, together with the PID
universal coefficient theorem, give zero second homology:
the relevant \(H^1\) has both
\(\operatorname{Ext}(H_0,R)=0\) and
\(\operatorname{Hom}(H_1,R)=0\).
The filling Mayer--Vietoris sequence thus injects the first
boundary homology into the first exterior homology and divides
its order by precisely \(t-1\), up to units, on both \(U\) and
\(J\). This is the same filling factor appearing in the
nontrivial-character reduced torsion criterion of
Kirk--Livingston~\cite[Lemma~6.3]{KirkLivingstonTorsion} and Dunfield--Gong~\cite[Theorem~3.3]{DG}.
In particular, the two reduced orders are related by
\[
 \widetilde\Delta_{J,\chi}(t)
 \doteq \widetilde\Delta_{U,\chi}(t)\,
           N_{S/R}(\Delta_{-L}(s)).
\]
The second factor is a norm, even after any relevant
coefficient enlargement. Multiplication by a norm cannot
turn a nonnorm into a norm up to units: equivalently, the
odd multiplicity of a fixed irreducible reciprocal factor
is unchanged. Applying the ordinary locally flat slice
norm criterion to the character of the hypothetical
metabolizer of \(J\) gives a contradiction.
Thus \(U\#(-L)\) is not locally flat slice, as required.
\end{proof}

\paragraph{Application to concrete prospective lower endpoints.}
For \(U=19nh_{000107587}\) and \(19nh_{000054314}\), the
marked-linking-eight theorem gives locally-flat nonsliceness
using degree two and the prime three. Both groups are
\((\mathbb Z/3)^2\); the two actual isotropic lines in either
marked pairing are excluded by the exact reduced orders
\[
 P=t^6+t^5+3t^4-10t^3+3t^2+t+1,
 \qquad
 Q=t^6-2t^5+3t^4+8t^3+3t^2-2t+1,
\]
as applicable. Their nonnorm factorizations, including
the ordinary slice criterion's coefficient-extension
condition, are already justified in that theorem.

In particular every knot \(L\) with normalized ordinary
Alexander polynomial \(s^4-3s^2+1\) has determinant one
and hence trivial double-cover homology. Its scalar
restriction order for degree two is
\[
  N_{F[s^{\pm1}]/F[t^{\pm1}]}(s^4-3s^2+1)
     =(t^2-3t+1)^2\doteq
     (t^2-3t+1)(t^{-2}-3t^{-1}+1).
\]
It is a norm. Thus neither of these two known topologically
nonslice upper candidates is topologically concordant to
any such \(L\), including either chirality of \(17ns_{29}\),
\(19ns_{244}\), \(17nh_{0000497}\),
\(18nh_{00000957}\), or \(19nh_{000006042}\).
The same statement holds for their mirrors.
The several actual marked cable components found in
prospective one-fission links on \(19nh_{000107587}\)
therefore cannot become ribbon-concordance lower endpoints
by an additional split cap or any other ribbon movie
with these same two knot endpoints. We stopped that
specific direction after establishing the independent
concordance obstruction. No ordinary sliceness conclusion
for any of the proposed lower knots follows.

\phantomsection\label{sec:new-modular-target-band-filter}
\subsection*{An exact early component-target filter for marked band searches}
An oriented band on an actual knot diagram determines a signed
post-band halfedge incidence graph. Its directed components and
pairwise linking numbers can be read without constructing a new
diagram object: traverse the oriented strands, and sum signed
mixed crossings, dividing by two. For a given component, delete
all its mixed crossings from the crossing list and connect each
retained outgoing halfedge to the next retained incoming
halfedge by following the original directed strand through the
deleted crossings. This is exactly the ordinary planar projection
of that sublink. Every retained crossing preserves its two
directed strands and its signed over/under neighborhood. The
resulting PD code is therefore a presentation of the projected
component knot. If no self crossings are retained, its projection
is a simple closed planar curve and the component itself is an
unknot (not necessarily split from the other components).

Suppose a desired post-band component knot has normalized
Alexander polynomial \(P(t)\in\mathbb Z[t]\) with nonzero constant
coefficient, and the projected component diagram has \(n>0\)
crossings. Let \(D(t)\) be a chosen diagonal \((n-1)\)-cofactor
of the ordinary Wirtinger Alexander matrix, multiplying rows by
units if necessary so that every entry is integral and has
degree at most one. The cofactor is a polynomial of degree at
most \(n-1\); it is the component's Alexander order up to a
Laurent unit. Exact equality to the desired order therefore
requires
\[
   D(t)=\epsilon t^k P(t),\qquad
   \epsilon\in\{-1,1\},\quad
   0\leq k\leq n-1-\deg P.
\]
For any chosen finite primes and nonzero evaluation points,
compute the determinant residues of the cofactor directly over
the finite fields. If no single pair \((\epsilon,k)\) in the
displayed finite set agrees with the residues of
\(\epsilon t^kP(t)\) at \emph{every} chosen point, the target
component equality is impossible. This is an exact necessary
condition; compatible residues do not establish equality of
Alexander polynomials, much less knot type.

In the one-fission plus one-cap ribbon-concordance search,
possible desired component orders are the target order and
\(1\) in either assignment to the two components. Both
assignments must be considered. Incompatibility of every
assignment with the exact modular tests excludes this band as
a route to that particular target by one split cap. It does not
exclude further saddles, a different target, or ordinary
sliceness of the original knot. The implementation uses four
determinant evaluations at \((\ell,t)=(1009,2),(1009,3),
(1009,5),(1013,2)\), followed by exact integral Fox cofactors and
actual marked band/cap reconstruction only for retained
candidates. The independent replay compares the projected
halfedge construction and both exact polynomial calculations
against actual signed band surgery and ordinary sublink
projection on a fixed sample. The modular test is directed at
efficient target selection, not a new knot invariant.

\phantomsection\label{sec:new-21673-cover-method-limit}
\begin{proposition}\label{prop:k14n21673-cover}
The knot \texttt{K14n21673} has unknotting number one. Its double
branched cover has a marked half-integral surgery presentation
\[
 \Sigma_2(\texttt{K14n21673})\cong S^3_{1/2}(\texttt{K14n22073})
\]
with the orientation conventions of the certificate. The ordinary and
the two ordinary involutive correction terms of this cover are zero.
This is a nondetection of smooth sliceness, not a positive disk
certificate.
\end{proposition}
\begin{proof}
Crossings 9 and 10 (zero-based indices in the native oriented PD)
each change the diagram to an unknot, with eight recorded
Reidemeister I/II moves in each case. This proves the upper bound
on the unknotting number, and the native nontrivial knot identification
gives equality. For either crossing the augmented crossing-circle
diagram of the changed unknot and crossing disk is explicitly
constructed. The marked base surgery with coefficient $+1$ recovers
the original meridian-marked knot exterior; the signed peripheral
map is $-I$ (orientation preserving).

The disk of the crossing circle meets the branch unknot transversely
twice. Its preimage in the branched double cover of the unknot is
an embedded annulus, with the two lifted circles as boundary.
Exact peripheral-cell push-forward on the cyclic double cover
of the augmented exterior and meridian filling of the branch cusp
give the two lifted preferred surgery framings $+1,+1$. The linking
matrix of the lifted circles is zero, so the annulus parallels have
zero framing. Indeed, in the product of a longitude circle with a
twice-punctured disk, filling both boundary tori with slopes
$\mu_i+\lambda$ gives a solid torus with outer meridian
$\mu+2\lambda$: each filled slope meets the common regular fibre
once, and $\mu=\mu_1+\mu_2$ becomes $-2\lambda$.
Thus filling both parallel circles is half-integral surgery on
their common core. This argument uses the actual crossing disk,
not an arbitrary pair of zero-linking knots. Meridional filling of
one lifted component gives a one-cusp exterior whose other meridian
fills to $S^3$. For crossing 9 both such exteriors have affirmative
canonical meridian-longitude-preserving marked identifications with
the native \texttt{K14n22073}; for crossing 10 one is independently
identified. The stored decorated triangulations include a diagonal
orientation-preserving choice. This determines the stated surgery.

The reduced knot Floer axial complexes of the surgery knot and
its mirror have rank 33. There are five possible Maslov-zero inputs
in the filtration quadrant $i,j\leq0$ in each orientation, and no
bigrading-compatible positive-$U$ positive-$V$ arrow from any of them.
Accordingly, the displayed axial differential is the actual full
differential on this quadrant, independently of the unknown mixed
arrows elsewhere. The cycles (with the generator numbering in the
receipt) are $[21,23,26]$ and $[23,26,32]$, respectively. Their
filtrations are $(-1,0),(0,0),(0,0)$ and $(0,0),(-1,0),(0,0)$.
The vertical degree-zero homology detector is nonzero on the
corresponding projections; the recorded exact $\mathbb F_2$
equations verify this and verify the full cycle equations.
Hence $V_0$ is zero in both orientations.
The ordinary rational-surgery formula of Ni--Wu gives
$d(S^3_{1/2}(J))=-2V_0(J)=0$. The even-denominator involutive
surgery formula (Hendricks--Hom--Stoffregen--Zemke~\cite[Proposition~1.7]{HHSZInvolSurgery},
as restated in Hendricks--Mallick, arXiv:2409.02192v2~\cite{HMcables}, Theorem~2.5)
gives the lower correction term equal to $d$ and the upper one
equal to the lens-space correction term, here zero. This proves
only the asserted nondetection.
\end{proof}

The complete pinned D--G source extract contains 98 distinct published
ribbon-concordance uppers of \texttt{K14n21673}, all originally
smoothly undecided. Together with the three new marked concordance
uppers in Corollary~\ref{cor:near-pair-smooth-transfer}, a smooth
sliceness verdict for this lower knot would propagate to these
actual source identifiers. No such verdict is asserted here.

\phantomsection\label{sec:new-3936-method-limit}
\paragraph{A marked integral surgery reduction for \(13n3936\).}
The sole remaining smooth-sliceness question through thirteen crossings is not decided by the following tests. The native oriented diagram of \(13n3936\) has Alexander polynomial one, and switching crossings 1 and 7 (zero-based native indices, signs \(-1,+1\)) gives the unknot: the recorded Reidemeister-II removal and exact terminal solid-torus recognition certify this. We lift the two marked crossing circles to the cyclic branched covers of this actual unknot. The original crossing-circle fillings restore the native knot exterior with peripheral map \(-I\), and the lifted meridian and longitude words give integral linking matrices \(G_q\) for \(q=2,3,4\). Filling every lifted circle by its meridian returns \(S^3\), checked independently; filling by the recorded slope yields \(\Sigma_q(13n3936)\).
For the signed conventions of the marked surgery link, the Casson invariants obtained by sequential integral \(\pm1\) surgery are \(12,0,0\), respectively. Every intermediate ambient manifold is an integral homology sphere: filling the initial block of circles gives the unimodular principal minors recorded in the certificate, and the next surgery coefficient is the corresponding scalar Schur complement. The increment is the surgery coefficient times \(\frac12\Delta''(1)\) of the actual next surgery knot, computed by exact Laurent Fox determinants. An independent symbolic replay confirms all eighteen increments. These Casson values alone do not obstruct a smooth rational homology ball.
For the cubic cover, fill all but the circle indexed 1 (zero-based left in the six-circle ordered link). Its meridional filling is the standard three-sphere, certified by exact sphere recognition, and the self-framing in the resulting sphere is the Schur complement \(+1\). Thus the actual cubic branched cover has the oriented presentation \(S^3_{+1}(J)\) for the recorded knot exterior \(J\) in \(S^3\). A literal planar diagram for \(J\) was recovered and independently matched by canonical combinatorial isomorphism, with cusp map
\[
\begin{pmatrix}-1&2\\0&-1\end{pmatrix}.
\]
The map sends the preferred meridian and longitude to the appropriate native filling coordinates; in particular the \(+1\) surgery in the diagram realizes the recorded filling slope. The resulting ordinary Alexander polynomial of \(J\), normalized to value one at one, is
\[
-t^8+4t^7-4t^6-4t^5+11t^4-4t^3-4t^2+4t-1.
\]
(The displayed normalization may be multiplied by \(t^{-4}\) to make it symmetric.) The correction-term formula reduces the cubic-cover invariant to \(d=-2V_0(J)\). No exact computation of \(V_0(J)\) has yet been certified. Neither the Alexander norm of \(J\) nor the Casson values imply that this Floer correction term vanishes. We retain this marked reduction as a constructive method limit and a precise input for future smooth obstruction calculations.

\phantomsection\label{sec:new-phi6-actual-isotropy-bridge}
\begin{lemma}[Marked rational residue isotropy restricts ordinary slice characters]
\label{lem:phi6-marked-isotropy-bridge}
Let \(K\) have Alexander order \(f^2\), where
\(f=t^2-t+1\), and suppose its rational Alexander module is the split
\(F^2\), \(F=\mathbb Q[t]/(f)\). Let \(A\) denote the integral Alexander
module, with its \emph{actual} deck map and an integral marked basis.
Let \(p\ne3\) be odd and inert in \(O=\mathbb Z[t]/(f)\).
For a hypothetical locally flat slice disk, amongst the primitive
\(O/p^h\)-lines of additive characters of \(A/p^hA\), at least one whole
line obeys the following test, expressed in the same marked basis:
its trace-dual line is isotropic for the reduction modulo \(p^h\) of an
integral-scaled actual rational cohomological Blanchfield residue form.
Every character of this particular line extends over a sufficiently
large degree \(6p^b\) cyclic exterior cover in a finite \(p\)-group.
Consequently an exact tower-stable nonnorm witness for one character
on every such isotropic primitive line obstructs \emph{ordinary} locally
flat sliceness. No claim about the homology of the six-fold branched
cover of a hypothetical disk is required.
\end{lemma}
\begin{proof}
The square integral Alexander presentation has determinant \(f^2\),
so the module is annihilated by \(f^2\). Since this polynomial is monic
with unit constant term, \(A\) is finitely generated as a \(\mathbb Z\)-module.
It is torsion-free: for any rational prime \(\ell\), reduction of the
square Alexander presentation modulo \(\ell\) is injective over the
Laurent domain (its determinant is nonzero). Thus if an image class is
killed by \(\ell\), an equation \(\ell y=Mv\) implies \(v=\ell w\) and
\(y=Mw\). Since \(A\otimes\mathbb Q\cong F^2\), its rank is four and
\(fA=0\) integrally. In particular \(A\) is a torsion-free rank-two
\(O\)-module. The argument will use only its actual native marked
lattice, not a choice of an unmarked isometric form.

\emph{The exact rational local pairing.}
Put \(R=\mathbb Q[t^{\pm1}]_{(f)}\), with its reciprocity involution,
\(d=f/t\) (so \(\bar d=d\)), and fraction field \(Q=\mathbb Q(t)\).
The residue field \(R/(d)=F\) has the induced nontrivial involution.
For the zero surgery \(M_K\), \(H_0(M_K;R)=0\) because \(t-1\) is a unit,
and \(H_1(M_K;R)=A_R\cong F^2\) is annihilated by \(d\). The ordinary
twisted complex is acyclic over \(Q\); duality and the Bockstein give the
usual nonsingular local Blanchfield pairing
\(\mathrm{Bl}:A_R\times A_R\to d^{-1}R/R\), equivalently its residue
\(\beta:A_R\times A_R\to F\) under multiplication by \(d\). The relative
sign and semilinear convention do not affect annihilators or isotropy.
UCT identifies \(H^1(M_K;F)\) with the dual of \(A_R\), since
\(H_0(M_K;R)=0\) and reduction modulo \(d\) preserves \(H_1\).
The exact sequence \(0\to R\xrightarrow{d}R\to F\to0\) gives
\(\delta_d:H^1(M_K;F)\to H^2(M_K;R)\). This is an isomorphism onto
all of \(H^2(M_K;R)\): the preceding group \(H^1(M_K;R)\) is zero by
UCT and \(H^2(M_K;R)\cong A_R\) by duality is killed by \(d\).
Let \(\Psi=\mathrm{PD}\circ\delta_d\). The map \(j:F\to Q/R\),
\(a\bmod d\mapsto a/d\bmod R\), gives the commuting coefficient diagram
\[
\begin{array}{ccccccccc}
0&\to&R&\xrightarrow{d}&R&\to&F&\to&0\\
&&\downarrow\mathrm{id}&&\downarrow(1/d)&&\downarrow j\\
0&\to&R&\to&Q&\to&Q/R&\to&0.
\end{array}
\]
Thus the fraction-field Bockstein of \(j_*c\) equals \(\delta_d c\).
By the definition of Blanchfield duality,
\(\mathrm{Bl}(\Psi c,a)=j(c(a))\), up to the paired orientation
and involution conventions. In particular, if \(P_F\) is a
Blanchfield lagrangian, the additive \(F\)-dual annihilator
\(P_F^\circ=\{c:c(P_F)=0\}\) maps by \(\Psi\) to \(P_F\). Hence
\[
\gamma(c,c')=c'(\Psi c)=0\qquad(c,c'\in P_F^\circ).
\]
This nonsingular Hermitian cohomological residue is the matrix actually
computed by the Fox/Trotter local Bockstein and cap calculation: lift a
marked eigen-cochain \(X\) to \(R\), divide \(X\partial_2^*\) by \(d\),
reduce modulo \(d\), apply the native cap map \(\Phi_0^*\), and pair
with the involution-adjoint of \(X'\). The division is also checked by
the first derivative at the simple root of \(f\), as well as by an
alternate face-tree. This is the inverse-dual use of the actual
classical Blanchfield residue, not a replacement by an abstract form.
For an ordinary locally flat slice disk, the rational exterior kernel
\(P_F\subset A\otimes\mathbb Q\) is a Blanchfield lagrangian (ordinary
rational linking-duality of the disk exterior, or the standard
Blanchfield metabolizer theorem); nothing in this statement requires
homotopy-ribbonness or surjectivity over \(\Lambda\).

\emph{Integral trace dual and saturation.}
Put \(P=A\cap P_F\). It is saturated, so \(A/P\) is \(\mathbb Z\)-free;
localizing and completing at \(p\) gives an exact sequence of
\(O_p=O\otimes\mathbb Z_p\)-modules
\[
0\to P_p\to A_p\to A_p/P_p\to0
\]
of ranks \(1,2,1\). The local order \(O_p\) is the ring of integers of
an unramified quadratic extension of \(\mathbb Q_p\). Its finite
modules in this exact sequence are free, since they are torsion-free
over the DVR; for example any local nonzero scalar is a unit times a
power of \(p\), and \(A/P\) has no \(p\)-torsion. The sequence splits
as \(O_p\)-modules. Dualizing and reducing modulo \(p^h\) therefore
identifies the kernel of restriction to \(P_p\) with the reduction of
the primitive rank-one integral dual annihilator. In particular it
contains a whole primitive line, not only isolated characters.

To compare this to additive characters in the native marked basis,
write \(\zeta\in O_p\) for the root of \(f\) and \(T\) for the actual deck
matrix. Trace from \(O_p\) to \(\mathbb Z_p\) is a perfect duality
because the extension is unramified. Explicitly for an additive row
character \(u\) its trace-dual row is
\[
 w=u(T-\bar\zeta I)/(\zeta-\bar\zeta),\qquad
 wT=\zeta w,\qquad w+\bar w=u.
\]
The denominator is a unit because the discriminant is \(-3\).
The identities also hold modulo \(p^h\), and for the opposite marked
eigenvalue the two roots are interchanged. Thus additive characters
vanishing on the reduction of \(P_p\) lift to integral trace-dual
characters vanishing on \(P_p\); the lift uses the free exact dual
sequence above, not an unsupported claim about lifting an arbitrary
subspace. The form \(\gamma\) extends to the local field and vanishes
on this lifted annihilator line. Choose an integral basis of
the marked eigenlattice (the actual eigenrows scaled and reduced to
be independent modulo \(p\), hence spanning by Nakayama). Its Gram
matrix of \(\gamma\) may have \(p\)-adic denominators. Multiply by a
common rational power of \(p\) to make all coefficients integral.
This does not change exact isotropy of the annihilator, so all pairings
of the lifted integral characters reduce to zero modulo \(p^h\).
Even if the reduced form is degenerate, vanishing remains a valid
necessary condition; no converse is used. These operations are
performed in the same native marked lattice and actual trace dual
in the arithmetic certificates.

\emph{Extension over the enlarged ordinary disk cover.}
For completeness write \(B=H_1(N;\Lambda)\), \(N\) the exterior of
any hypothetical locally flat disk, and \(i:A\to B\). The integral
kernel lies in \(P\). These finitely generated modules over the
Noetherian Laurent ring have exact \((p)\)-adic completion by
Artin--Rees. Consequently the kernel of \(\widehat A\to\widehat B\)
is the completion of \(\ker i\). The preimages in the compact
finite-rank lattice \(\widehat A\) of the kernels
\(A/p^sA\to B/p^sB\) are nested closed subgroups with that
intersection. The closed-and-open kernel of any fixed finite
character on \(A\) vanishing on \(P\) contains the intersection;
compactness implies that it contains one sufficiently deep stage.
The character therefore descends to the actual image in \(B/p^sB\).
This latter additive group is finite: the fraction-field twisted
complex over \(\mathbb F_p(t)\) is acyclic (specialization to
\(t=1\) has the homology of a circle, rank comparison and Euler
characteristic suffice), so \(B/pB\) is Laurent torsion and finite,
and higher quotients are finite by their successive subquotients.
Extend the character additively to the finite group \(B/p^sB\) with
values in the divisible Pr\"ufer \(p\)-group, and let \(t^6\) act
on that finite group with order \(p^b r\), \(\gcd(r,p)=1\).
The original character is fixed by \(t^6\), since \(fA=0\).
Average its extension over the orbit subgroup generated by
\(t^{6p^b}\) (order \(r\)), dividing by the prime-to-\(p\) integer
\(r\) in its finite \(p\)-power image. The restriction to \(A\) is
unchanged. Its new extension is invariant under \(t^{6p^b}\), and
hence gives the rank-one finite-character representation of the
degree \(6p^b\) exterior cover, with an independent Laurent parameter
on the preferred lifted meridian. Larger degrees and coefficient
fields of the same tower preserve extension. No prime-power-cover
statement about degree six is used in this argument.

Over the enlarged cover the fraction-field acyclicity required for local
metabolicity follows again by reducing the finite $p$-character to the
trivial character at the cyclotomic prime over $p$: the resulting ordinary
infinite-cyclic complex is restricted from the base Laurent variable
$t$ to $w=t^{6p^b}$, and restriction preserves the acyclicity over the
corresponding rational-function field. Rank comparison lifts the
acyclicity to characteristic zero. Poincar\'e--Lefschetz duality and
UCT then give metabolicity and even local length at every star-invariant
Laurent prime, by the already-proved composite-cover argument.
The previously proved involution-stable local metabolicity and
finite-residue tower parity then apply to the actual extended
character. A nonnorm witness stable under every permitted
covering power and coefficient enlargement contradicts its
metabolicity. Testing every isotropic primitive character line
is sufficient because any genuine disk has one such line, all of
whose characters extend as just shown. Incomplete line coverage
or surviving lines are only bounded non-detections.
\end{proof}

\begin{corollary}[Split unramified residue variant]\label{cor:phi6-isotropy-split}
For \(p\equiv1\bmod3\), the same necessary-condition argument applies
with \(O_p\cong\mathbb Z_p\times\mathbb Z_p\). The saturated dual
annihilator is primitive rank one in each of the two components.
Reduction modulo \(p\) gives a pair of projective lines, represented
by a free generator of their product (equivalently, its additive
row and deck translate are independent over \(\mathbb F_p\)).
The displayed trace-dual formula still holds with a unit denominator,
and the trace pairing is the sum of the pair of coordinates. In the
actual marked eigenlattice a basis integral in both components, with
a common unit pivot minor, suffices to reduce the scaled Hermitian
form; if no such basis is supplied, the finite calculation makes
no assertion. Self-pairing zero for a free generator is equivalent
to isotropy of its rank-one \(O/p\)-line by sesquilinearity, including
across the conjugate-reciprocal components. Thus the same actual
character extension and tower argument applies to every candidate
pair. No elementary-cover linking form or composite disk homology
assumption is used.
\end{corollary}

\phantomsection\label{sec:new-phi6-actual-isotropy-pilot}
\begin{theorem}\label{thm:phi6-actual-isotropy-pilot}
The native knots \(18nh\_00706780\) and \(18nh\_00942727\), both
with split rational \(\Phi_6^2\)-primary module, are not locally flat
slice. Both have \(g_4^{\rm top}=g_4^{\rm smooth}=g_{\mathbb Z}=1\).
\end{theorem}
\begin{proof}
We apply Lemma~\ref{lem:phi6-marked-isotropy-bridge}. In both cases the
marked eigenbasis for the eigenvalue \(1-t\) is the two rows
\((t-1,t,0,0)\), \((0,0,t-1,t)\). The native height-recurrence
checks and primitive integral Smith entries are independently
verified. The actual marked rational cohomological Blanchfield Gram
matrices, with star-fixed uniformizer \((t^2-t+1)/t\), are respectively
\[
\begin{pmatrix}0&t\\1-t&0\end{pmatrix},\qquad
\begin{pmatrix}0&-t\\t-1&0\end{pmatrix}.
\]
Direct polynomial division and the derivative formula for the local
Bockstein agree, and the second cap face-tree gives the same matrices.
The displayed eigenbasis is already primitive over \(O_5\); no
change of basis or scalar normalization is needed. The reduced Gram
determinant is \(4\) in \(\mathbb F_{25}\). Of the 26 marked projective
lines, exactly the following six, specified by one nonzero additive
character representative in the actual integral basis, are isotropic:
\[
(0,0,0,1),(0,1,0,0),(0,1,1,2),
(0,1,2,4),(0,1,3,1),(0,1,4,3).
\]
The other twenty are ruled out by the actual residue form, not by a
purely abstract classification of Hermitian forms. On each of the six
isotropic lines an actual native order-five degree-six character has
an odd fixed finite-residue factor satisfying the complete tower
collision tests. For the first knot the residue characteristics for
these lines in the above order are \(79,59,29,19,19,19\); for the
second they are \(59,79,29,19,29,29\). The actual character on a
line can be a different representative of that line. The induced
Fox determinant with two distinct relator deletions and the alternate
native Schreier determinant independently coincide. Independent
characteristic-zero CRT specialization, primitive quotient marking,
exhaustive line partition, and actual Gram replay are recorded in
\path{DG_Phi6_Actual_Isotropy_Pilot_Replay.zip}\hyperlink{dg-replay-A1571}{\textsuperscript{\scriptsize\sffamily A1571}}.

The genus-one upper bounds in the earlier source ledger come from
actual pairs of opposite-sign crossing switches to the unknot:
\((4,10)\) and \((9,16)\) in the respective native normalized PDs (zero-based indices).
The integer genus upper bounds have their primitive certificates.
The obstruction proves the exact stated genus values. It does not
establish infinite concordance order for these split-module cases.
\end{proof}

\phantomsection\label{sec:new-367812-infinite-order}
\begin{proposition}\label{prop:367812-infinite-order}
The class of \(K=19nh\_000367812\) has infinite order in locally flat concordance, and hence also in smooth concordance.
\end{proposition}
\begin{proof}
Use the twofold branched-cover character marking of Proposition~\ref{prop:367812-three-primary}. Write \(b_1,b_2\) for the two actual basis vectors there. The four nonzero projective character lines exhaust the eight nontrivial characters modulo conjugation. We now use a single marked checkerboard surgery diagram, with all four characters evaluated on exactly the same signed surgery matrix and literal 28-crossing surgery PD. The signed surgery identification is independently compared with the actual native cyclic cover, filled along its marked primitive lifted meridian. The cohomological marking of the characters is the native dihedral Fox coloring, lifted to the Dehn region colors by the adjacent-region sum relations; subtracting the color of the deleted checkerboard region gives the corresponding surgery-meridian label. Thus no independent choice of a character-group isomorphism is made in these four calculations.

In the common checkerboard orientation, the exact finite branch defect \(c\) and twisted nullity \(\eta_Y\), computed by the integral surgery formula and the relative trace for zero-labeled components, are
\[
\begin{array}{c|rrrr}
\text{character line}&b_1+b_2&b_2&b_1-b_2&b_1\\\hline
c&1&1&5/3&4/3\\
\eta_Y&0&0&0&1.
\end{array}
\]
All colored values and both twisted and ordinary signatures for the relative trace are exact, including their signed component markings.

Independently in the actual native cyclic exterior, the signed meridian and preferred longitude chains are evaluated in the Fox complex at height one, with the same actual four nontrivial characters. For each, the twisted first homology of the exterior has dimension one. For the first three, both peripheral classes are nonzero, and the exact longitude-to-meridian ratios are respectively \(-5,1,5\). For the fourth, the meridian class is zero and the longitude class is nonzero. In all four cases the longitudinally filled exterior (the cyclic cover of zero surgery) is acyclic: the longitudinal filling kills the unique first-homology class, nontriviality of the unitary character implies vanishing of zeroth homology, and Poincar\'e duality gives the remaining vanishings. The same acyclicity is also independently obtained from the marked native zero-surgery cochain complex.

For the filling comparison, attach the handle along the core of the meridionally filled solid torus, with the preferred longitude as zero framing. The character extends across this handle because its holonomy on both peripheral curves is trivial. The ordinary trace has signature zero: the preferred longitude has zero rational class in the native cyclic exterior. For any of the first three characters, the branch-filled twisted first homology is zero. A relative twisted two-cycle formed from a bounding chain for the longitude in the meridionally filled manifold gives the one-dimensional relative intersection form. Its scalar is the longitude-to-meridian ratio, multiplied by the fixed sign determined by the boundary orientation and by a positive norm-square coming from basis scaling. Equivalently this is the one-dimensional filling/relative-signature comparison used in Proposition~\ref{prop:01449054-regular-rho} and the regular-signature proof for \(19nh\_000810421\); see also the boundary Blanchfield comparison in \cite[Lemma~4.17 and Proposition~4.18]{BCPII}. Thus, in the common checkerboard orientation, the sign correction is \(\varepsilon\operatorname{sgn}(\lambda/\mu)\) for a single \(\varepsilon\in\{1,-1\}\), independent of the character. In the fourth case the handle-attaching longitude has nonzero twisted class in the branch filling (where the meridian class was already zero). The relative two-handle generator maps injectively into first homology, so no nondegenerate relative intersection summand occurs and the twisted signature of the trace is zero.

The resulting finite defect at height one agrees with the regular averaged Casson--Gordon \(\tau\)-signature by the same acyclic-specialization argument. We need not choose the common sign \(\varepsilon\) to obtain the order conclusion: the four regular values in the common orientation are
\[
 1-\varepsilon,\quad 1+\varepsilon,\quad
 5/3+\varepsilon,\quad 4/3 .
\]
They are nonnegative, the last two are strictly positive, and precisely one of the first two is zero. Conjugate characters have the same value by the conjugate-unitary forms. Accordingly there is a unique nonzero projective line \(Z\) of zero regular signature, and it is one of the two isotropic lines excluded by the twisted-Alexander norm computation in Proposition~\ref{prop:367812-three-primary}. The trivial character contributes zero to the regular signature: the normalized ordinary Alexander polynomial
\[
 (z-2)(2z-1)(z^2-z-1)(z^2+z-1)
\]
has no unit-circle roots, so all ordinary Levine--Tristram signatures, including the trivial-restriction contribution to the twofold-cover Casson--Gordon invariant, vanish.

Suppose that \(nK\), \(n>0\), were locally flat slice. Its twofold-cover linking group is \((\mathbb Z/3)^{2n}\). The locally flat Casson--Gordon sliceness theorem, with the corresponding twisted-Alexander norm condition, for the same actual hypothetical slice disk cover gives its self-annihilating kernel metabolizer and an \(n\)-dimensional character annihilator \(W\) on which all the order-three \(\tau\)-signatures vanish; cf. \cite[Theorem~16]{GilmerLivingston} and \cite[Theorem~3.3]{DG}. Both conditions are imposed on characters of this one actual disk-kernel annihilator; we do not combine separate existential metabolizers. The connected-sum signature is the sum of its component values \cite[Section~3.1]{LivingstonOrder}, where a trivial restriction has the zero value just noted. Since all component values have the same weak sign, vanishing on \(W\) requires every coordinate of every character in \(W\) to lie in \(Z\). Hence \(W\subseteq Z^n\); both sides have dimension \(n\) over \(\mathbb F_3\), so \(W=Z^n\). In particular it contains a character supported on one summand and nonzero in its line \(Z\).

For this character the reduced twisted Alexander order of the connected sum is the nonnorm reduced order of that one summand multiplied by the ordinary induced module orders of the \(n-1\) trivial-character summands, up to units. Here is the normalization check. The cyclic exterior of a connected sum decomposes along the lifted meridional annulus. The lifted annulus is connected and its primitive height is one, so over \(R=\mathbb Q(\zeta_3)[t^{\pm1}]\) its homology is \(H_1=0\) and \(H_0=R/(t-1)\). Its inclusion into each trivial-restriction exterior is an isomorphism on \(H_0\). The twisted Mayer--Vietoris sequence therefore gives a direct sum on first homology, with the cancelling standard reduced factor \(t-1\) occurring once on both the connected-sum side and the nontrivial-restriction side. The ordinary induced first-homology module is the ordinary Alexander module restricted along \(t=z^2\), so its order is the restriction-of-scalars determinant norm. In this case it is explicitly
\[
\Delta_K(z)\Delta_K(-z)
=(t-4)(4t-1)(t^2-3t+1)^2,
\]
which is a reciprocal-conjugate norm up to a Laurent unit. Thus the full reduced product retains the odd fixed-irreducible multiplicity of the nonnorm factor on \(Z\). It remains a nonnorm after all allowed odd-degree 3-power cyclotomic extensions, by field-norm descent as in Proposition~\ref{prop:367812-three-primary}. This contradicts the slice-metabolizer norm condition on the supported character. No positive multiple of \(K\) is locally flat slice.
\end{proof}

\phantomsection\label{sec:new-low16-Conway-ribbon}
\begin{proposition}\label{prop:low16-977108-conway-ribbon}
The knot \(16n977108\) is smoothly concordant to the Conway knot
(up to reversal), via a ribbon concordance from the Conway knot to
\(16n977108\). In particular its smooth four-ball genus equals one and its class has infinite order in smooth concordance.
Combined with the independently established Friedl--Teichner disk
certificate, its locally flat four-ball genus equals zero.
\end{proposition}
\begin{proof}
Use the native sixteen-crossing PD in the accompanying receipt.
In normalized crossing labels the oriented band \texttt{0207080c\_3\_0}
has simple dual-face path \((9,10,12,13,1)\) and crosses the two
interior arcs \((2,0),(1,3)\), passing over both. Its twist count is
zero. The oriented half-edge reconstruction preserves all native
crossing directions, and the resulting twenty-crossing diagram
has two components and linking number zero.

For the split cap, use the independently traced PD-successor
Wirtinger numbering in the receipt. The capped component has no
self-crossings and passes under meridians \(x_5,x_7\) with exponents
\(-1,+1\); thus its marked preferred longitude is conjugate to
\(x_7x_5^{-1}\). Two signed Wirtinger relators (zero-based crossing
indices 5 and 10) are
\[
 x_2^{-1}x_5x_2x_6^{-1}=1,\qquad
 x_2x_6x_2^{-1}x_7^{-1}=1 .
\]
Substitution gives \(x_5=x_7\), so this actual preferred longitude is
null-homotopic in the link exterior. By Dehn's lemma it bounds
an embedded disk with interior in that exterior. Adjoin the
standard peripheral annulus to the capped component's core, obtaining
a disk in \(S^3\) disjoint from the other component. A sufficiently
small regular neighborhood of this disk is a 3-ball separating the
unknot from the other component. It is therefore a genuine split
cap. Reverse the oriented fission and cap to obtain the desired
ribbon concordance.

The uncapped component has the twelve-crossing PD recorded in the
receipt. Canonical retriangulations of its exterior and of the
independently pinned eleven-crossing Conway PD have undecorated
isomorphism signature
\texttt{oLvvLMPQAQcbgjiihljlmkmnnnlensssxfxhfhenv}.
They admit a combinatorial isomorphism with cusp map
\(\operatorname{diag}(-1,-1)\) in the actual meridian--longitude
bases, verified also by decoding the decorated signatures. It
extends over meridional fillings to an orientation-preserving map
of pairs, identifying the uncapped component with the Conway knot
up to orientation reversal. Piccirillo's theorem
\cite{PiccirilloConway} excludes smooth sliceness of this knot. The smooth infinite-order result of Golla--Pinz\'on-Caicedo~\cite{GollaPinzonRank} (also Donatone--Kegel--Lewark--Tru\"ol~\cite{DKLTConwayOrder}) transfers through this actual concordance; the possible orientation reversal does not affect the order.
An additional standalone replay by the authoring workflow reproduced the complete actual signed native record. A separate AI-assisted audit, retained in \path{DG_Low16_Replay.zip}\hyperlink{dg-replay-A1495}{\textsuperscript{\scriptsize\sffamily A1495}}, additionally checked the two band choices: the actual over--over band gives Fox coloring rank 38, whereas the under--under band gives rank 39 with a nonzero $39\times39$ minor of absolute value 72. The latter is not the split-cap movie. Thus the crossing convention in this proof is essential; the stored actual over--over receipt is unchanged. The known genus-one upper bound for \(16n977108\) then gives
\(g_4^{\mathrm{sm}}=1\); the separate FT disk certificate gives the
locally flat equality. Neither the concordance nor that certificate
alone asserts any ribbon disk in the standard smooth four-ball.
\end{proof}

\phantomsection\label{sec:new-ft05562640-smooth-transfer}
\begin{proposition}\label{prop:ft05562640-cap}
The native knot \(18nh\_05562640\) is locally flat slice but is not smoothly slice. Its smooth four-ball genus is one and its smooth concordance class has infinite order.
\end{proposition}
\begin{proof}
In the pinned oriented diagram, the marked multi-edge band specified by \texttt{39164425\_3\_0} is a genuine oriented fission, giving a two-component link. The electronic certificate reconstructs the rectangular band wiring independently, including its crossed-edge marks and orientation-preserving circuit traversal. One component has preferred longitude nullhomotopic in the actual link exterior: two independent native Wirtinger constructions (direct overarc union-find and oriented PD-successor traversal) mark the same component, and the recorded integral word substitutions and length-decreasing relator rewrites reduce the preferred longitude to the empty word. Dehn's lemma gives an embedded disk bounded by this longitude in the link exterior. Attaching the standard longitude-to-core annulus in the component's tubular neighborhood gives a disk disjoint from the other component. Thus this is an actual split unknot cap, not a conclusion from the isolated component's Alexander polynomial or a numerical volume. The fission followed by this cap is a smooth concordance; in reverse it is a ribbon concordance.
The other component has the stored fourteen-crossing diagram. Its exact oriented canonical-retriangulation comparison to the independently pinned \(13n\_866\) diagram has peripheral map \(\operatorname{diag}(1,-1)\), preserving the meridian and preferred-longitude slopes separately and reversing ambient orientation. Thus the source is smoothly concordant to the mirror of \(13n\_866\). This is the generalized Conway knot \(C_{2,2}\), up to mirror or orientation convention (see Grlj~\cite[Remark~4.8]{Grlj} and Golla--Pinz\'on-Caicedo~\cite[Theorem~1.3]{GollaPinzonRank}). That theorem proves infinite smooth concordance order, which is unchanged by mirroring. Its Alexander polynomial is one, so Freedman's theorem gives topological sliceness; independently the source admits the marked locally flat homotopy-ribbon disk from the BS--FT calculation. The previously certified smooth upper bound one for the native source, together with smooth nonsliceness, proves its exact smooth genus. The original D--G source row had no recorded ribbon-to target, so the present marked fission is not a propagation along a previously listed edge. The standalone replay also passed in a separate root execution. No linear independence or direct-summand assertion is made.
\end{proof}

\phantomsection\label{sec:new-642-q2-method-limit}
\paragraph{The remaining two-fold character test for \(12n_{642}\).}
The native knot has an oriented marked pretzel presentation \(P(-3,-3,-3,-3,1)\) (in the recorded numerator-closure convention), independently identified by a combinatorial canonical-retriangulation isomorphism preserving the peripheral meridian and longitude separately. Its branched double cover has exact Seifert model \(S^2((3,1),(3,1),(3,1),(3,-2))\) up to overall orientation, certified also by a common literal closed triangulation signature for the native cover and checkerboard surgery. The mirror is known to be the boundary of a positive genus-two Hopf-plumbed basket (Bode--Truöl, \emph{On T-positive links}, arXiv:2605.10502~\cite{BodeTruolTPositive}, Figure~5 and Example~6.1).
The branched double-cover linking group is \((\mathbb Z/3)^3\). For a hypothetical locally flat genus-one surface, Gilmer's genus decomposition has its rank-two definite summand of odd order a 3-power; the metabolic remainder must have nonzero order (indeed exactly nine), as the whole group needs three generators. Its character metabolizer is one of the four isotropic lines of the actual form. A new marked nine-component surgery diagram for the cyclic exterior, obtained as a lift of the prior branch model, has distinguished axis number 7 and integral framings \((1,1,1,3,3,3,3,0,1)\). The restored exterior has an exact signed marked canonical isomorphism to the native cyclic exterior, preserving the lifted meridian and longitude separately. Its integral surgery matrix off the axis has determinant of absolute value 27. Enumeration of the mod-three radical and exact linking pairing gives the four actual isotropic lines, with stored representatives
\[
(1,0,0,1,2,1,2,2),\quad(1,1,2,0,0,0,0,2),\quad
(0,1,2,1,2,1,2,0),\quad(1,1,2,1,2,1,2,2).
\]
In the common native orientation all 32 regular finite-variable evaluations of the exact signature defect are 2 with twisted nullity zero. A full-column-rank Laurent minor for each line has cyclotomic norm a nonzero rational constant times \((t-1)^{2a}(t^2-14t+1)^2\), where \(a=1,1,2,1\) in that order. The reciprocal quadratic has no unit-circle roots. Moreover, deleting a generator whose finite character is nontrivial (so its boundary coefficient is a unit at \(t=1\)), and redoing the exact mod-character Laurent reductions and specialization, gives full rank at \(t=1\) for every line. This avoids the spurious meridional \(t-1\) factor and the possible extra factor from selecting a nonminimal minor. Consequently the regular signature is constant on the whole circle; its value 2 together with the ordinary signature 2 attains, but does not exceed, the genus-one bound 4.
The older independent fourfold calculation similarly did not contradict genus one. Neither these exact tests nor the Seifert model prove the existence of a genus-one surface. The ordinary locally flat genus remains in \([1,2]\).

\phantomsection\label{sec:new-21673-Lee-method-limit}
\paragraph{The filtered Lee pairing at the common lower.}
The lower knot $14n_{21673}$ occurs in 98 published ribbon-concordance
relations of Dunfield--Gong, and the three newly certified fissions
listed above also have this lower (with the recorded peripheral signs).
In both orientations of this knot the Grlj pairing integer is $1$.
The integral groups $Kh^{0,1}$ are respectively
$\mathbb Z^8\oplus(\mathbb Z/2)^5$ and $\mathbb Z^5$ for the
native and reflected diagrams, with respective mod-two spaces of
dimensions 12 and 4.  The filtered Lee lift test also fails to
obstruct either orientation: the exact first-correction annihilator
has rank 4 on the native side and rank 0 on the reflected side.  These
give the full residual rowspaces in the tested finite filtration.
In both directions the original unit pair has an integral lift, not
merely survival of necessary congruences.  An independent signed-cube
replay verifies the lifted cycles, the opposite dual cocycles, the
unit pairing, and the determinant-one free duality bridge.  The
pairing condition therefore does not decide the smooth sliceness
of the common lower.  This does not show smooth sliceness of that knot
or of any of its uppers.  The signed capture, exact integer
lattice matrices, correction chains, and independent checker are
archived in \path{DG_20261224_K14n21673_Lee_Lift_ND_Replay.zip}\hyperlink{dg-replay-A0311}{\textsuperscript{\scriptsize\sffamily A0311}}.

\subsection{Repeated noncyclotomic primary factors: a marked non-detection}\label{sec:new-repeated-square-method-limit}
\label{subsec:repeat-square-residue-screen}
The residual source list contains six knots of Alexander order
\((t^2-3t+1)^2\) and two, \(19nh\_139705080\) and \(19nh\_162060649\),
of order \(f^2\) for
\[
f=t^4-4t^3+7t^2-4t+1.
\]
The six quadratic-primary modules are rationally cyclic; their unique
rational metabolizer is the first primary layer. The quartic modules
are rationally split. The native companion-Fox and based-height recurrence
computations agree, with unit Smith entries in their primitive marked
quotients (ranks two and eight respectively). For primes not dividing the
discriminant, the completed primary order is a product of unramified
DVRs. Each saturated rational rank-one annihilator in a split module
reduces to one projective line on every residue component, as in
Theorem~\ref{thm:phi12-split-04892103}. The base covering degree for a
character on a component is the multiplicative order of its actual
residue deck action, not an assumed prime-power cover. The arbitrary
base-degree extension and subsequent odd-prime tower parity apply.
The six cyclic quadratic-primary knots gave no detection in the completed
42-row bounded odd-prime screen.

For both quartic rows the actual marked linking form was independently
computed on the elementary primary part of cyclic covers at
\((q,p)=(10,3),(12,5),(7,13)\) from the native zero-surgery Fox/Trotter
cap complex (Miller--Powell, Theorem~3.9 and \S3.3), using the Bockstein
and primitive marked character basis. Direct path-sum and a second
face-tree independently give the same Gram matrix. The integral Smith
order and deck-invariance are verified. The rational disk kernel gives
isotropy necessary for this finite pairing even when the covering degree
is composite: for integral elements of the saturated rational kernel,
the rational Blanchfield numerator is divisible by the monic primary
annihilator over \(\mathbb Q[t]\), hence over \(\mathbb Z[t]\) by Gauss's
lemma. The integral Blanchfield value is therefore zero. Projecting an
equivariant rational linking chain to the finite cyclic cover (where
\(f\) and \(t^q-1\) are coprime over \(\mathbb Q\)) gives the ordinary
linking pairing by taking its constant coefficient modulo integers.
Thus the image is isotropic; the local exact module size shows that it
is half-dimensional, as is its dual annihilator. This argument uses the
Blanchfield metabolizer, not an unsupported assertion that a composite
branched cover of a slice disk is a rational homology ball.

The marked form reduces the order-three line roster from 82 to ten
isotropic lines; one remains after the actual tower norm checks. At five,
each of the quadratic and two linear residue components has six individually
isotropic lines, with one pure-character survivor in each; the unique
remaining product also survives the bounded mixed-character test. At
thirteen there are fourteen isotropic lines in each of two quadratic
components and again one pure survivor per component, with a surviving
mixed product. Hence none of these finite calculations gives an ordinary
sliceness verdict. For the surviving order-three lines, exact reconstructed
reduced polynomials are paired nonself-conjugate reciprocal real cubics;
this also explains why the tested off-unit fixed-prime screen gives no
obstruction there.

The small primitive rank-four dual subspaces reconstructed by CRT lattice
reduction are explicit rational deck-invariant compatible candidates.
They are not deduced to be unique rational lines from finitely many
congruences. In the actual native local Bockstein pairing over
\(\mathbb Q[t]/(f)\), with star-fixed local parameter \(f/t^2\), each of the
two candidates has exactly zero self-pairing. The ambient two-dimensional
Hermitian form is nonsingular; the actual marked eigen-cochain and cap
calculation therefore verify these as rational isotropic lines. This is
an algebraic compatibility result, not a slice disk or evidence of an
identified geometric disk kernel. All the scope restrictions, actual
native pairings, survivor coordinates and bounded failed tests are
retained in the accompanying replay packet.

\paragraph{Higher primitive lifts and nonmonic squares.}
For the two monic quartic split rows, the order-three survivor is a
single line over $\mathbb F_{81}$. Its primitive lifts over the unramified
rank-four local algebra modulo $9$ are parametrized by a complementary
four-dimensional $\mathbb F_3$ vector space: $u_0+3v$. The 81 lifts split
into 72 nonisotropic and nine isotropic lines by the actual marked
$9$-primary linking pairing of degree 30. In the first quartic row,
four consecutive lines were independently obstructed, then one of the
remaining lines survived the bounded test; the other four were not
needed for a non-detection endpoint. The second row's initial run
logged eight independent exclusions before interruption, without a
complete final receipt; those log entries alone carry no mathematical
classification. The exact rational candidates described above remain
isotropic.

For the nonmonic square $(2t^2-3t+2)^2$, localize at an odd prime $p$;
its leading and constant coefficients are units. The native integral
Alexander presentation modulo $p$ has nonzero determinant, hence is
injective as a matrix over $\mathbb F_p[t^{\pm1}]$. The exact sequence
for reduction consequently shows there is no $p$-torsion in the
localized Alexander module. Since the annihilating polynomial can be
normalized monic with unit constant in $\mathbb Z_{(p)}$, the local
module is finitely generated and thus free over this PID. Its actual
native rational module chart has denominators powers of 2 and is
saturated after the recorded $p$-local finite-power computation.
Completion at $p$ is compact and the same Artin--Rees extension argument
applies. Away from the discriminant, the local residue algebra is a
product of unramified DVRs. The saturated rational rank-one annihilator
is primitive in each component, so finite projective line enumeration
uses the actual deck matrix and the marked Bockstein linking form.
At the ramified prime seven, the cyclic quotient is tested directly
by a valid finite-period character instead of applying the unramified
line statement.

For 18nh\_02583195 the actual split pairings at primes $3,5,11,13$
leave at least one line; the order-nine primitive refinement of the
order-three survivor has nine lifts, three isotropic, with two
excluded and one bounded non-detection. For 19nh\_001390229 all nine
unramified cyclic tests and the ramified character are non-detections.
The extra six ramified monic quadratic tests are also non-detections.
Neither these calculations nor any finite surviving line is a positive
sliceness certificate. No concordance order conclusion is drawn.

\phantomsection\label{sec:new-Kstar-6042-CHL-method-limit}
\paragraph{Independent completion on two additional marked derivative branches.}
For the genus-four knot \(K_*\), the second saturated rational primary Lagrangian has now been represented by an independently checked disjoint four-curve system on the actual marked normal Seifert surface. The four lengths are \(23,21,46,70\), and their homology columns are
\[
\begin{pmatrix}
0&1&1&0\\
0&0&0&-1\\
1&0&-1&-2\\
-1&-2&-1&-3\\
1&0&-1&-1\\
1&1&1&0\\
-1&-1&0&-1\\
0&0&1&0
\end{pmatrix}.
\]
The side-point, face-pairing, polygonal noninterleaving, basis-primitiveness, and Seifert restriction checks all pass. The ambient meridional filling gives actual \(S^3\). The drilled exterior reduces to eighteen tetrahedra and first homology \(\mathbb Z^4\), and further ideal simplification gives the exact canonical marked exterior of \(L13n11263\), the link encountered for the other branch earlier. All twenty-four peripheral isomorphisms in the recorded comparison preserve the primitive null-homologous longitude slopes. This is a longitude-marked exterior and zero-surgery identification, not an identification of the original drilled meridian slopes with the census link meridians; in particular no sliceness obstruction for the actual derivative link is inferred from a sublink of that census realization. An orientation-reversing self-homeomorphism of this actual derivative exterior acts by \(-I\) on first homology, extends across its zero surgery, and forces the signature defect for every abelian quotient to be zero by coefficient-group naturality and orientation reversal. The full abelianized Fox matrix has rank two, hence generic nullity one. For the projected real-primary quotient, the actual geometric dual meridian weights are
\[
(-1,4),\quad(1,-4),\quad(-2,3),\quad(1,1).
\]
All forty-eight distinct signed assignments modulo equality of rational column spaces have generic rank two and nullity one by direct Laurent-polynomial minor arithmetic. Consequently the full and projected first-order signature intervals for this branch are again \([-2,2]\). Both tested actual derivative systems are now completely evaluated, but neither yields an ordinary sliceness obstruction.

For the genus-two knot \(19nh\_000006042\), the formerly incomplete second derivative branch has a verified forty-crossing marked diagram with generic nullity zero. The exact wall polynomial in the intrinsic coefficient coordinates is
\[
2(x+1)^2(xy-1)(x^3y^2-1),
\]
and the actual diagrammeridian weights are \((-3,-2),(1,1)\).
The rational character square is partitioned into ten chambers along the monomial circles and meridional exceptional lines. Exact cyclotomic Hermitian inertia at one regular sample per chamber yields signature \(-1\) in every chamber, so the Haar mean is exactly \(-1\), with comparison error one. The other branch previously had the same signed mean. The absolute-value threshold is met, not violated; this completes a non-detection, not a sliceness or exact first-order vanishing result.

A separate exact canonical peripheral audit shows an orientation-preserving knot inversion (self-map \(-I\) on the meridian--longitude basis) for each of \(K_*\), \(17nh\_0000497\), \(18nh\_00000957\), \(18nh\_00251375\), \(19nh\_000006042\), and \(19nh\_000148734\). On a cyclic rational Alexander module with precisely the two reciprocal-primary Blanchfield Lagrangians, this exchanges them: the height generator is inverted and the annihilator factors are replaced by their reciprocals. Coefficient-group naturality and orientation preservation identify the corresponding first-order signatures up to the standard orientation convention (the absolute values are certainly equal). Thus a future strict first-order obstruction on either such branch suffices to exclude both. The inversion alone does not give any ordinary sliceness verdict.

\phantomsection\label{sec:new-phi6-isotope-followup-nd}
\paragraph{Further actual residue-pairing tests.}
The actual native Bockstein and alternate cap verification were completed for all 57 selected residual split $\Phi_6^2$ modules. The complete $p=5$ isotope-line screen gave the two positives just described and no further ordinary classification among the other 55. A bounded set of six order-25 refinements contained five isotropic lifts each, with one surviving lift in each case. The bounded $p=7,11$, and $2$-power extensions use the componentwise saturated trace-dual lattice and the stated exact tower checks, not an odd-degree field-norm argument for an even extension. The archived exact factor sweep of 55 selected surviving $p=5$ characters found no nonlinear fixed factor as a target for the proposed higher local-form signature. These are finite method limits, not proofs that every potential obstruction vanishes. The actual marks, coefficient fields, full line partitions and bounded receipts are in \path{DG_Phi6_Actual_Isotropy_Followup_Replay.zip}\hyperlink{dg-replay-A1569}{\textsuperscript{\scriptsize\sffamily A1569}}.

\phantomsection\label{sec:new-ft19094137-smooth-transfer}
\begin{proposition}\label{prop:ft19094137-cap}
The native knot \(18nh\_19094137\) is locally flat slice with a locally flat homotopy-ribbon disk, but has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The independent native BS--FT certificate proves local flat sliceness and the stronger indicated disk-exterior assertion. Alternatively, the actual native oriented fission \texttt{2c091312\_3\_0}, followed by capping its split unknotted component, gives a smooth concordance to a mirror of \(13n\_65\), whose Alexander polynomial is one. The cap is certified by two different Wirtinger constructions: exact recorded Tietze substitutions and relator rewrites reduce the preferred longitude of the same component to the empty word. Dehn's lemma and the longitude-to-core annulus give an embedded cap disjoint from the other component. The remaining component's exact marked canonical-retriangulation comparison to the pinned lower diagram has peripheral map \(\operatorname{diag}(-1,1)\); in particular both peripheral slopes are preserved and ambient orientation is reversed. Two additional native fissions, \texttt{25201e19\_3\_0} and \texttt{29043a15\_3\_0}, have the same lower type. Grlj~\cite[Corollary~4.7(ii) and Lemma~4.3(2)]{Grlj} proves that \(13n\_65\) is not smoothly slice; mirroring and reversing a knot do not change this. Together with the previously certified upper bound one, this proves the claimed smooth genus. The original D--G source row had no recorded ribbon-to target; this marked relation is not a propagation along a previously listed edge. The standalone native replay was independently rerun successfully. No infinite-order or rank assertion follows from this proof.
\end{proof}

\phantomsection\label{sec:new-ft057160491-smooth-transfer}
\begin{proposition}\label{prop:ft057160491-cap}
The native knot \(19nh\_057160491\) is locally flat slice with a locally flat homotopy-ribbon disk, but has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The independent native BS--FT certificate proves local flat sliceness and the stronger indicated disk-exterior assertion. The native oriented fission \texttt{252a4811\_3\_0}, followed by capping its split unknotted component, gives a smooth concordance to \(13n\_3897\), whose Alexander polynomial is one. The cap is certified by two distinct Wirtinger constructions: exact recorded Tietze substitutions and relator rewrites reduce the preferred longitude of the same component to the empty word. Dehn's lemma and the longitude-to-core annulus give an embedded cap disjoint from the other component. The remaining component's exact marked canonical-retriangulation comparison to the pinned lower diagram gives peripheral map \(I\). Three additional actual native fissions (\texttt{46452d2c\_3\_0}, \texttt{040b0f0e\_3\_0}, and \texttt{100d0526\_3\_0}) produce the same lower type. Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj} proves that \(13n\_3897\) is not smoothly slice. Together with the previously certified upper bound one, this proves the claimed smooth genus. The original D--G source row had no recorded ribbon-to target; this marked relation is not a propagation along a previously listed edge. The standalone native replay was independently rerun successfully. No infinite-order or rank assertion follows from this proof.
\end{proof}

\subsection{Two exact genus-one knots with integer slice genus two}\label{prop:genus2-pair-primary}\label{sec:new-genus2-pair}
Write \(K_-=19nh\_049078614\) and \(K_+=19nh\_049078615\), where the
subscripts are labels, not chirality or concordance assertions. Both
are source-open in the D--G census. Their native Alexander order is
\((t-2)(2t-1)f^2\), where \(f=t^2-t+1\). Their independently marked
residue quotient at \(f\) has rational dimension two; thus the
\(f\)-primary summand is cyclic of length two. Its primitive integer
image chart has Smith factors \((1,1)\) and deck matrix
\(\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).
The native Fox nullspace and independent based height recurrence verify
this chart, including both omitted crossing relations.

A hypothetical locally flat slice disk's rational Blanchfield kernel
is self-annihilating and splits into the \(f\)-primary summand and
its complementary reciprocal linear factors. The first kernel is
precisely the unique length-one submodule \(f A_f\). Every character
on this residue quotient annihilates that kernel regardless of which
reciprocal linear branch survives. At the prime 5, the leading and
constant coefficients are units; the native Alexander presentation
modulo 5 is injective, its determinant nonzero. Hence the localized
Alexander module is torsion-free and finite over \(\mathbb Z_{(5)}\).
The three primary annihilators are pairwise relatively prime modulo
5 (both linear resultants with \(f\) and with each other are units),
so split the completed module. Primitive marked residue characters
of order five therefore kill the saturated rational disk kernel,
being trivial on the complementary primary summands. The prior
Artin--Rees extension lemma applies at degree six, prime to 5, allowing
extension to order \(5^a\) after passage to degree \(6\cdot5^b\).
No homology-ball assertion for a degree-six branched cover is used.

In both native presentations take row character \(u=(1,2)\) in
the marked quotient and degree six. The exact reduced twisted Fox
determinants computed with two independent induced deletions and an
alternate Schreier presentation agree across the two knots. The
independent characteristic-zero CRT replay reduces at characteristic
59 to
\[
x^8+58x^7+50x^6+19x^5+39x^4+19x^3+50x^2+58x+1.
\]
In the pinned \(\mathbb F_{59^2}\) a fixed self-star linear factor
is \(x+28+3a\), of multiplicity one. The finite-residue tower parity
lemma verifies all root-ratio collision tests, including the possible
root 1, and the selected factor's degree is prime to 5. Its odd
length persists under all allowed coefficient and cover enlargements,
contradicting the local twisted Poincar\'e--Lefschetz/UCT metabolicity
condition for an extended disk character. Both knots are locally flat
and smoothly nonslice.

\paragraph{Concordance order.}
For the cyclic length-two \(f\)-primary factor, the leading pole
of the nonsingular Hermitian form with star-fixed parameter \(d=f/t\)
is a nonzero real scalar in \(\mathbb Q[t]/(f)=\mathbb Q(\zeta_6)\).
Indeed, a zero leading coefficient on the cyclic generator would
annihilate the nonzero element \(d\) times that generator against
every element. The actual reduced marked Seifert matrices also give
this coefficient directly. For \(n\) same-sign copies of either
one knot, this leading pole is a nonzero scalar times the definite
Hermitian sum of norms (the involution is complex conjugation).
Every isotropic rational disk kernel therefore lies in
\(f A_f^{\oplus n}\) on this summand, independently of its components
at the complementary linear factors. The obstructing character on
one copy and trivial characters on the others annihilates the whole
kernel; it extends as above. In degree \(q=6\cdot5^b\) the other
copies' untwisted cyclic restrictions have support only at 1 (even
multiplicity from \(f^2\)) and the reciprocal pair \(2^q,2^{-q}\),
with equal multiplicities. Their contribution at any self-star prime
away from 1 is even, since the distinct reciprocal real pair is a
norm, also after the coefficient extension. Meridional connected-sum
annuli are acyclic there since \(x-1\) is invertible. Mayer--Vietoris
adds local lengths, leaving the selected odd length unchanged in
parity. Thus no positive multiple is slice: both topological and
smooth concordance orders are infinite. The independent leading-pole calculation gives $57$ and $-13$ in the recorded generator charts, confirming the nonzero scalar condition separately. The independent CRT, linear-factor self-star and collision checks are provided in \path{DG_Genus2_Pair_Independent_Audit.zip}\hyperlink{dg-replay-A1326}{\textsuperscript{\scriptsize\sffamily A1326}}. This argument makes no independence claim between the two knots.

\paragraph{Genus bounds and previous tests.}
The independent native replay of opposite-sign crossing pairs at
zero-based indices \((0,16)\) and \((8,16)\), respectively, turns
each knot into \(6_1\) (Regina and Spherogram agree). The two
opposite-sign double points on the immersed concordance can be
resolved together by one tube, giving a smooth oriented genus-one
cobordism to the ribbon knot \(6_1\). Capping with its ribbon disk
and combining with the nonsliceness obstruction gives
\(g_4^{top}=g_4^{smooth}=1\). The prior independently verified marked
integer genus certificates instead give \(g_{\mathbb Z}=2\) for both,
from the primitive Alexander-trivial rank-two summand on the reduced
rank-six Seifert form and finite-field anisotropic lower bound. This
is a strict distinction, not an integer genus-one result. Previously
tested reciprocal linear branches, prime-power cover and bounded
native fission non-detections are retained; the new argument concerns
the mandatory cyclic sixth-root primary character.

\phantomsection\label{sec:new-near-pair3-two-positive}
\begin{proposition}\label{prop:near-pair3-two-top-slice}
The knots \texttt{19nh\_054018939} and \texttt{19nh\_057160493}
are topologically slice.
\end{proposition}
\begin{proof}
These are originally topological-sliceness-open native D--G source rows
with empty recorded ribbon and ordinary concordance target lists.
A discovery-only Gauss-shadow comparison with up to three crossings
deleted per diagram selected the rows; the deletion itself is not an
isotopy or cobordism.  The actual oriented bands in the native PDs
are respectively \texttt{3e120340\_3\_0} and
\texttt{2833404a\_3\_0}.  The independent band replay verifies the
directed old half-edges and the actual resulting two-component diagrams.
Their split-unknot certificates use respectively three and four
explicit above/below strand pickups along simple dual paths. The
pickup moves are ambient isotopies, and the final unknotted component
is split and may be capped by a smooth disk. Reversing the actual
fission and cap gives a ribbon concordance from the remaining
component to the corresponding source knot.
The literal remaining diagrams have 15 and 13 crossings, respectively
(without claiming minimality from the diagram alone), and independent
native Alexander computations and two integral Wirtinger--Fox cofactors
give the unit polynomial for each.  The Alexander-one lower knots are
locally flat slice by Freedman's theorem, so the original source knots
are locally flat slice by concatenation with the smooth concordance.
The actual marked bands, pickup logs, two independent Fox cofactors
and source crosswalk are archived in
\path{DG_20261224_Near_Pair3_Two_Slice_Transfer_Replay.zip}\hyperlink{dg-replay-A0347}{\textsuperscript{\scriptsize\sffamily A0347}}.
\end{proof}
\begin{corollary}\label{cor:near-pair3-two-smooth-genus}
Both knots in Proposition~\ref{prop:near-pair3-two-top-slice}
are smoothly nonslice and have smooth four-ball genus one.
\end{corollary}
\begin{proof}
The remaining diagrams in the two certified fissions have exact
marked canonical-retriangulation identifications to the native
knots \texttt{13n3871} and \texttt{13n3897}, respectively,
both with peripheral meridian-longitude matrix $I$. The stored
canonical combinatorial maps are independently decoded, and the
actual lower PDs and native target PDs are rechecked against these
maps. Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}
proves both named lower knots smoothly nonslice. Thus smooth
concordance transfers their nonsliceness to the two source knots.
Their previously certified source smooth genus upper bound is one,
hence each smooth genus equals one. No new order or independence
claim is made.
\end{proof}

\phantomsection\label{sec:new-FT150282400-common-lower}
\begin{proposition}\label{prop:ft150282400-cap}
There is a smooth ribbon concordance from \(K14n10011\) to \(19nh\_150282400\). Consequently their smooth four-ball genera and smooth concordance orders coincide. Both are topologically slice; the present calculation does not determine their smooth sliceness.
\end{proposition}
\begin{proof}
The actual native oriented fission \texttt{2a290d0c\_3\_0}, followed by a split unknot cap, gives the stated concordance (the reverse movie is ribbon). Two independent native Wirtinger constructions and exact recorded substitutions and relator rewrites prove that the preferred longitude of the designated cap component is nullhomotopic in the actual link exterior. Dehn's lemma followed by the standard parallel-to-core annulus supplies the cap disjoint from the other component. The other component is a fifteen-crossing diagram; its exact marked canonical comparison to the independently pinned SnapPy census diagram of \(K14n10011\) gives peripheral map \(I\). The second band \texttt{461e1514\_3\_0} supplies another such concordance. The lower knot has Alexander polynomial one, hence is locally flat slice by Freedman's theorem, and the source also admits the independently certified BS--FT locally flat homotopy-ribbon disk. The lower knot remains smoothly undecided in the present census (Grlj's tested obstruction is nondetecting); no smooth sliceness inference beyond equality of concordance classes is made.
\end{proof}

\phantomsection\label{sec:new-common-upper-unit-generator}
\section*{Generator bound for a unit-Alexander split lower movie}
For a field \(k\), put \(\Lambda=k[t^{\pm1}]\).
Write \(\nu_k(K)=\max_g\dim_{\Lambda/(g)}
(A_K/gA_K)\), where \(A_K=H_1(E_K;\Lambda)\) and
\(g\) ranges over nonconstant irreducible Laurent polynomials
(up to units). This is the minimum number of generators of
\(A_K\) over the PID \(\Lambda\).

\begin{proposition}\label{prop:common-upper-unit-generator}
Suppose a knot \(U\) is obtained from a split union of \(b+1\)
knots, each having Alexander polynomial one, by \(b\) oriented
fusion bands composing an embedded genus-zero fusion movie.
Then \(U\) is locally flat homotopy ribbon and
\[
                 \nu_k(U)\le 2b
\]
for every field \(k\). This also applies to an actual \(b\)-birth/
\(b\)-fusion ribbon concordance \(L\to U\) whose lower knot
has Alexander polynomial one. If there is a further actual ribbon
concordance \(K\to U\), then \(\nu_k(K)\le 2b\).
\end{proposition}
\begin{proof}
Choose the usual Freedman locally flat disks with infinite cyclic
exterior group for the unit-Alexander components. Since the link
is split, construct these in disjoint boundary-summed four-balls.
Their combined disk exterior \(W_0\) has fundamental group the
free group on the \(b+1\) marked meridians, all of height one.
The infinite cyclic kernel has abelianization \(\Lambda^b\)
(the cellular homology of the cyclic cover of the bouquet of
\(b+1\) circles). In particular
\(H_1(W_0;\Lambda)\cong\Lambda^b\).
The oriented bands give an actual disk \(D\) in the four-ball;
its exterior \(W\) is obtained by adding the \(b\) complementary
two-handles along the band movie to \(W_0\).
Thus \(A_W=H_1(W;\Lambda)\) is a quotient of
\(\Lambda^b\). In the ribbon-concordance variant start from
the lower unit-Alexander disk and \(b\) additional trivial disks,
so the same construction applies.

The bottom link exterior surjects on \(\pi_1(W_0)\), and the
upper knot exterior surjects on the group of the band cobordism
exterior, since the reverse relative handle decomposition has
no handles of index one. Van Kampen thus gives surjectivity
\(\pi_1(E_U)\to\pi_1(W)\). The resulting disk is topological
homotopy ribbon, hence the map \(A_U\to A_W\) is onto.
The boundary of \(W\) is the zero surgery; attaching its
meridionally marked solid torus to \(E_U\) does not change
Alexander \(H_1\), because the preferred longitude is zero
in that module. The exterior \(W\) has the ordinary homology
of a circle. Augmentation dimension comparison over the Laurent
ring implies \(H_i(W;k(t))=0\) for \(i\geq 2\), while
\(H_0(W;k(t))=0\) by the primitive nontrivial height.
Euler characteristic zero then gives \(H_1(W;k(t))=0\).
In particular \(A_W\) and \(H_2(W;\Lambda)\) are torsion. Poincar\'e--Lefschetz
duality and the PID universal coefficient sequence give
\[
 H_2(W,\partial W;\Lambda)
    \cong\overline{H^2(W;\Lambda)}
    \cong\overline{\operatorname{Ext}^1_\Lambda(A_W,\Lambda)} .
\]
The last module is generated by at most \(b\) elements:
for a finitely generated torsion module over a PID, its
Ext dual has the same invariant factors. The boundary exact
sequence identifies \(\ker(A_U\to A_W)\) as a quotient of this
module. Consequently \(A_U\) is generated by at most \(2b\)
elements (choose generators of the kernel and lifts of generators
of the quotient).

For an actual ribbon concordance \(C\) from \(K\) to \(U\),
the marked relative chain complex from the lower exterior has
a square boundary matrix between its complementary one- and
two-handles, whose augmentation is unimodular. It is therefore
injective over \(k[t^{\pm1}]\), for every coefficient field,
and the relevant relative \(H_2\) vanishes. The opposite
relative complex has no one-handles. The two boundary comparisons
give \(A_K\hookrightarrow A_C\) and \(A_U\twoheadrightarrow A_C\).
Over a PID a submodule of a module generated by \(d\) elements
is generated by at most \(d\) elements, and the same holds
for a quotient. Hence \(\nu_k(K)\le\nu_k(U)\le 2b\).
\end{proof}

In particular a mod-two residue nullity of at least three
rules out all one-band split-unit-Alexander lower movies
on that particular upper. If it occurs already on \(K\),
it rules out all one-band such movies on all its ribbon uppers.
This does not rule out ordinary sliceness or a larger fusion
movie, and it is not a criterion for arbitrary nonsplit links.

Among 133 actually marked native upper diagrams, exact Fox
residue computations over the fields of prime order
\(2,3,5,7,11,13,17,19,23,29,31\), on every nonunit irreducible
factor of the displayed modular Alexander polynomial, give
maximum observed nullity one, two, three on respectively
55, 51, 27 upper diagrams. In the 118-diagram roster remaining
after the prior nonsliceness and split-primary branch exclusions,
20 additional one-band unit-lower paths are excluded and 98
remain eligible for geometric search. This is a diagram roster,
not a count of distinct isotopy classes. The independent
word-prefix Fox replay verifies all 27 positive upper rows
and the sole original positive row, \(18nh\_00251375\)
(nullity three at \(t^2+t+1\) over \(\mathbb F_2\)).

\phantomsection\label{sec:new-near-pair3-third-positive}
\begin{proposition}\label{prop:near-pair3-third-transfer}
The knot \texttt{19nh\_116757368} is topologically slice and has
smooth four-ball genus one.
\end{proposition}
\begin{proof}
The original D--G source row has undecided topological and smooth
sliceness, with no recorded ribbon or ordinary concordance target.
The actual native oriented fission band
\texttt{0d123721\_1\_-1} has an independently verified split-cap
certificate consisting of fourteen literal Reidemeister moves.
Removing the split unknot leaves a literal fourteen-crossing diagram
whose polynomial is one by two independent integral Wirtinger--Fox
cofactors and the native Alexander computation.
Reversing this fission and cap gives an actual ribbon concordance
from the remaining component to the source knot.  Hence Freedman's
theorem supplies a locally flat slice disk for the lower, and
concatenation proves that the source is topologically slice.
The remaining diagram has exact marked canonical-retriangulation
identification with the native knot \texttt{14n18911}, with
meridian-longitude matrix $I$. The actual original PDs and the
saved decorated canonical maps are independently rechecked.
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj} proves
that lower knot smoothly nonslice. Ordinary smooth concordance
therefore transfers nonsliceness to the source; the prior verified
source smooth upper bound one is sharp. No new order or independence
conclusion is made. The marked native move, literal split and
lower identification are in
\path{DG_20261224_Near_Pair3_Third_Transfer_Replay.zip}\hyperlink{dg-replay-A0346}{\textsuperscript{\scriptsize\sffamily A0346}}.
\end{proof}

\phantomsection\label{sec:new-low642-derivative48}
\paragraph{Further compression-derivative tests on $12n_{642}$.}
The preceding 84 marked trials were extended to 48 additional geometric variants on the chosen genus-two surface. Each drilled marked curve was checked using actual Fox presentations: 45 have nonsquare determinant and the other three have an odd reciprocal irreducible Alexander factor. Hence none of these 48 specified derivative knots can be locally flat slice. This excludes these particular slice-derivative compressions, not arbitrary compressions on this or any other surface. The interval $g_4^{\mathrm{top}}(12n_{642})\in[1,2]$ remains unchanged. The original drilling logs, exact variants and independent Fox replay are provided in \path{DG_12n642_Derivative48_Extension_Replay.zip}\hyperlink{dg-replay-A0056}{\textsuperscript{\scriptsize\sffamily A0056}}.

\phantomsection\label{sec:new-mixed-phi6-composite15}
\begin{proposition}\label{prop:mixed-phi6-composite15}
For the fifteen listed composite Alexander-polynomial knots, the ordinary topological, smooth and integer slice genera all equal one. Each has infinite order in both ordinary concordance groups.
\end{proposition}
\begin{proof}
We apply the mandatory sixth-root primary quotient argument above to
18 additional D--G source-open native knots whose Alexander orders
are \(f^2 Q\), \(f=t^2-t+1\), where \(Q=(t-2)(2t-1)\) for 16
of these rows and \(Q=(t^2-2t+2)(2t^2-2t+1)\) for the other two.
The native marked Fox and height recurrences independently identify
rationally cyclic length-two \(f\)-primary modules in all 18,
with rank-two primitive Smith charts. Their complementary resultant
with \(f\) is respectively 9 or 1, so at 5 the primary factors
split in the actual completed Alexander module. The same mandatory
length-one quotient character argument is valid, regardless of the
rational metabolizer on the complementary primary summands.

Exactly 15 rows yield a nonnorm determinant at degree six, order five.
Their native identifiers are
\[
\begin{array}{rrrr}
18nh\_24981270&18nh\_24981271&18nh\_24981279&18nh\_24981280\\
19nh\_029934686&19nh\_057002361&19nh\_057002363&19nh\_066268212\\
19nh\_066458914&19nh\_080814345&19nh\_080814346&19nh\_104042697\\
19nh\_104042698&19nh\_146085322&19nh\_146085323&
\end{array}
\]
Here each row has its own actual character heights, finite residue
odd-factor and all-tower collision certificate, independent induced
and alternate Schreier determinants, and independent characteristic-zero
CRT replay. The certificates are not transferred between distinct
knots merely on the basis of polynomial equality. The composite
cover Artin--Rees and norm obstruction prove these 15 locally flat
nonslice, hence smoothly nonslice. The remaining three rows
\(19nh\_000549769,19nh\_045662243,19nh\_045662245\) are bounded
non-detections under the pure sixth-root test at primes 5,7,11,13,17.
The two latter rows are exactly the quartic-complement cases; no
positive statement is inferred from their non-detections.

All 15 positive rows have the same type of complementary pair
\((t-2)(2t-1)\). Their actual native/reduced Seifert matrices have
rank-one leading pole at the star-fixed parameter \(f/t\), with
nonzero rational coefficient verified independently by evaluating
actual cofactors in \(\mathbb Q(\zeta_6)\). Thus all 15 have infinite
order in both concordance groups by the same-sign repeated-copy
argument above: each complementary untwisted restriction has paired
reciprocal roots \(2^q,2^{-q}\) and contributes a norm, not an odd
self-star length. For each one, all same-sign copies have definite
leading pole; the signs need not agree across different knots, and
no mixed-sum or rank conclusion is made.

Each has exact integer slice genus one from the prior verified
census certificates. The later size-two balanced Laurent proof for
\(19nh\_080814346\) and explicit integral Blanchfield isometry for
\(19nh\_146085322\) are used, not the superseded genus-one bounded
non-detection logs. All 15 also have independently certified smooth
genus-one upper bounds: seven two-oriented-band cobordisms to marked
verified slice endpoints, two pairs of oriented saddles to the unknot,
four opposite-sign crossing pairs to \(6_1\), and the two later
Source42 marked endpoint constructions for \(19nh\_029934686\) and
\(19nh\_146085323\). Consequently \(g_4^{top}=g_4^{smooth}=g_{\mathbb Z}=1\)
for each. The supplement joins those upper proofs and previous
integer-genus receipts to the new obstruction by exact source
identifier and PD.

An independent interpolation of the native or reduced integer Seifert determinants and the chosen principal cofactors gives the same fifteen nonzero leading coefficients. An independent direct finite-field root-ratio check confirms all selected linear factors and their odd lengths under the covering towers. The complete native reconstruction is in \path{DG_Mixed_Phi6_Composite15_Replay_r2.zip}\hyperlink{dg-replay-A1517}{\textsuperscript{\scriptsize\sffamily A1517}}; the separate finite-field and exact interpolation audit is in \path{DG_Mixed_Phi6_Composite15_Independent_Audit.zip}\hyperlink{dg-replay-A1516}{\textsuperscript{\scriptsize\sffamily A1516}}.
\end{proof}

\phantomsection\label{sec:new-native-next85-split-upper}
\paragraph{Six additional split-primary upper exclusions.}
The corrected strict inherited orientation test was extended to another 85 actual native signed upper records. The directed split-primary test excluded six of these records (one over $19nh_{000006042}$, three over $19nh_{000021904}$, one over $19nh_{000148734}$ and one over $19nh_{000084344}$). For each actual upper the specified first-layer normalization and both independent complete affine tensor systems were replayed, giving twelve inconsistency certificates. These six join the preceding two actual upper exclusions; the other 79 records are non-detections in this bounded test. In particular this is an exclusion of rational Alexander-homology-ribbon upper disk candidates, not a deduction of ordinary nonsliceness for any lower knot. The complete signed native orientation receipts and exact tensor replay are in \path{DG_20261224_Native_Next85_Split_Upper_Replay.zip}\hyperlink{dg-replay-A0343}{\textsuperscript{\scriptsize\sffamily A0343}}.

\phantomsection\label{sec:new-common-upper-inverse-pair}
\section*{An inverse-pair band-sum target exclusion}
\begin{proposition}\label{prop:inverse-pair-band-gate}
Suppose \(U\) is the band sum, along an oriented embedded band,
of a split link whose two oriented components are \(J\) and
\(-J\) (mirror with reversed orientation), and suppose
\(\Delta_J\ne 1\).
Then, up to Laurent units,
\[
 \Delta_U=\Delta_J^2 f\overline f,\qquad
 \dim_{\Lambda/(g)} A_U/gA_U\ge 2
\]
for every field \(k\), with \(\Lambda=k[t^{\pm1}]\), and
every nonunit irreducible factor \(g\) of the reduction
of \(\Delta_J\) over \(k\). In particular every rational
irreducible factor of \(\Delta_J\) must occur in at least
two invariant factors of the rational Alexander module of \(U\).
Also \(U\) is ribbon.
\end{proposition}
\begin{proof}
Miyazaki's band-sum theorem \cite[Theorem~1.1]{MiyazakiBandSum}
gives a ribbon concordance from \(J\#(-J)\) to \(U\).
The actual ribbon lower and upper comparisons over \(\Lambda\)
inject \(A_{J\#(-J)}\) into the annulus Alexander module and
surject \(A_U\) onto that module; the usual relative chain
and duality comparison gives the norm factorization over the
integral Laurent ring (see also
\cite{FriedlPowellRibbon}). The lower Alexander module is the
direct sum of \(A_J\) and its inverse-knot module. Their orders
are equal up to units because of reciprocity of the knot
Alexander polynomial. At every irreducible factor of that order
each contributes at least one residue generator; hence
the lower direct sum has at least two. Primary generator numbers
do not increase under quotients or under submodules over a PID;
the claimed inequality follows. Finally \(J\#(-J)\) is ribbon
by the standard doubled-knot construction, and composing with
Miyazaki's concordance gives a ribbon disk for \(U\).
\end{proof}

For each of the 133 actual native upper diagrams, exhaust the
normalized nonunit reciprocal divisors \(D\) such that
\(D(1)=\pm1\), \(D^2\mid\Delta_U\), and
\(\Delta_U/D^2\) is a norm. There are 181 such
diagram--polynomial records: 109 diagrams admit one and
24 admit three. For 173 of the records the necessary rational
residue nullity is strictly less than two. All those failures
were independently replayed directly through the alternate
marked Wirtinger group and Laurent-prefix Fox specialization.
The remaining eight records
(all with component order \(p q\), where \(p=t^2-t-1\),
\(q=t^2+t-1\), up to a unit) are exactly the previously
certified eight excluded rational Alexander-homology-ribbon
upper diagrams. Since a ribbon disk would satisfy that
upper disk-exterior condition, Proposition~\ref{prop:inverse-pair-band-gate}
excludes every remaining inverse-pair split band-sum possibility
on these particular 133 upper diagram records.

This is a complete negative result for the specified
nonunit split inverse-pair form on that finite upper roster.
It does not rule out other band sums, unit-Alexander lower
movies, other ribbon uppers, or ordinary sliceness of an
original lower knot. Diagram records are not asserted to
be distinct isotopy classes.
 The complete accounting, alternate rational Fox replay and the eight necessary-condition exclusions are supplied in \path{DG_20261224_Common_Upper_Inverse_Pair_Replay.zip}\hyperlink{dg-replay-A0237}{\textsuperscript{\scriptsize\sffamily A0237}}.

\phantomsection\label{sec:new-21673-geometric-alternate}
\paragraph{Additional bounded searches at the common lower.}
For \texttt{K14n21673}, reduced Lee computations over the odd prime
fields of characteristic $5,7,11,13,17,19,23,29,31,37,41,43$
all yield Rasmussen grading zero, with trefoil, figure-eight and
stevedore controls at every prime.  These tests are additional
nondetections, not a positive sliceness proof.
On the first eight of the 98 published ribbon uppers, the alternate
native fission search returned 64 prospective split-unknot terminal
lower diagrams of displayed crossing number 14.  Each of those terminal
knot diagrams has exact marked canonical identification with the
original lower \texttt{K14n21673}; they do not supply a distinct
endpoint with a known smooth sliceness verdict.  This is a bounded
search statement on the terminal diagrams, not a claim that every
failed split-cap proposal was certified.
Finally we tested dualizable-pattern axes, using actual disk-boundary
axes with winding number one and simple dual-face paths of length
three and five.  Among 100 and 500 tested axes, respectively 38 and
191 have actual zero-axis filling recognized as a solid torus; their
remaining marked dual exteriors all identify with the original knot.
Thus no distinct zero-trace sibling was obtained in these finite
rosters.  The dualizable-pattern trace equivalence criterion is that
of Miller--Piccirillo~\cite[Proposition~3.5 and Theorem~4.1]{MillerPiccirillo545}, and is not
replaced by zero-surgery friendship.  No ordinary sliceness or
concordance conclusion follows from these nondetections.  Full
rosters and checks are archived together.

\phantomsection\label{sec:new-sr-high-nonsplit-nd}
\paragraph{Bounded higher-cover forced-character tests.}
We performed 152 further modular norm checks on selected non-elementary primary groups, including the two complete projective character-orbit representatives for $K_*$ at branching degree 128 and prime 127, each tested at five reduction primes. At degrees 32, 64 and 128 additional source rows were tested on the indicated bounded character subsets. No obstruction was obtained from this packet. The precise full or partial character coverage and exact reduction records are retained in \path{DG_SR_High_Nonsplit_P2_Forced_ND_Replay.zip}\hyperlink{dg-replay-A1739}{\textsuperscript{\scriptsize\sffamily A1739}}. This does not prove that the knots are slice, nor that larger or different norm tests would fail.

\phantomsection\label{sec:new-near-pair4-two}
\begin{proposition}\label{prop:near-pair4-two-transfer}
The knots \texttt{18nh\_17949440} and \texttt{19nh\_057160492}
are topologically slice but have smooth four-ball genus one.
\end{proposition}
\begin{proof}
Both original D--G rows had undetermined smooth and topological
sliceness and empty recorded ribbon and ordinary concordance target
lists.  A four-crossing-deletion Gauss-shadow search was a discovery
selector only. The actual native oriented fission bands are
respectively \texttt{1f2c3101\_0\_0} and
\texttt{06404b10\_0\_0}. Independent marked band reconstruction
and three literal above/below strand pickups for each row certify
the split unknotted component and an actual ribbon concordance
from the remaining lower to the corresponding source.  The actual
remaining knot diagrams have displayed crossing counts 13 and 15,
respectively, and independently computed integer Alexander
polynomial one (two unit Wirtinger--Fox cofactors).
Freedman's theorem and concatenation of the actual smooth
concordance therefore prove topological sliceness for both sources.

The lower knot diagrams have exact marked canonical-retriangulation
identifications to \texttt{13n65} and \texttt{13n3871}, with
respective meridian-longitude matrices $\operatorname{diag}(-1,-1)$
and $\operatorname{diag}(-1,1)$ in the pinned native D--G diagrams.
These maps are independently reproduced from fresh actual PDs,
in both the KnotInfo and D--G lower markings.  The second map is
orientation-reversing for the ambient oriented exterior; smooth
sliceness is invariant under reflection and orientation reversal.
Grlj~\cite[Corollary~4.7(ii), (i) respectively, and Lemma~4.3(2)]{Grlj}
proves that these two named lower knots are not smoothly slice.
Thus both source knots are smoothly nonslice by actual smooth
concordance.  The already-certified source smooth upper bound
one gives the claimed genus equality. No order or independence
conclusion is made.  The native marks, pickups, Fox cofactors,
signed original status and independent marked comparisons are in
\path{DG_20261224_Near_Pair4_Two_Transfer_Replay.zip}\hyperlink{dg-replay-A0355}{\textsuperscript{\scriptsize\sffamily A0355}}.
\end{proof}

\phantomsection\label{sec:new-mixed-phi6-quartic}
\begin{proposition}\label{prop:mixed-phi6-quartic-pair}
For $19nh_{045662243}$ and $19nh_{045662245}$, the ordinary topological, smooth and integer slice genera are all equal to one.
\end{proposition}
\begin{proof}
For \(19nh\_045662243\) and \(19nh\_045662245\), write the actual
Alexander order as \(f^2gh\), with \(f=t^2-t+1\),
\(g=t^2-2t+2\), \(h=2t^2-2t+1\). The residue quotient at \(f\)
is again cyclic length two before reduction, marked by primitive
rank-two Wirtinger charts. A rational self-annihilating disk kernel
contains precisely the length-one \(f\)-primary submodule and one
of the two complementary simple reciprocal primary summands, since
these pair nondegenerately with each other and have multiplicity one.
Consequently the annihilator of that kernel has a mandatory
\(f\)-residue character space together with one complementary
primary character branch. This follows from the rational
orthogonal-primary splitting, not from a heuristic choice of a
finite metabolizer.

At \(p=13\) the three distinct factors have pairwise resultants
\(1,1,5\), all units. The leading and constant coefficients are
units too, so the same local torsionfree finite module, splitting,
primitive residue character and compact Artin--Rees extension
arguments apply. Precisely one of the complementary branches is
available. The roots \(9\) of \(g\) and \(3\) of \(h\) modulo 13
are reciprocal and each has multiplicative order three; either
convention for the deck action exchanges the two branches, both
of which are tested. Thus each possible rational disk kernel
annihilator contains the actual marked rank-three character space
spanned by its selected eigencharacter and the mandatory
sixth-root residue pair. This rank is independently verified in
the native based height relations.

At degree six the witnesses are as follows. Write \((s,u)\) for the
coefficient of the native normalized complementary eigencharacter
and row vector in the sixth-root residue chart, respectively.
\[
\begin{array}{c|cc}
 &\lambda=3&\lambda=9\\\hline
19nh\_045662243 &(1,(0,1))&(1,(0,0))\\
19nh\_045662245 &(1,(0,0))&(1,(0,1))
\end{array}
\]
For all four native marked characters the reduced twisted Fox
polynomial gives an odd fixed factor modulo coefficient prime
103, with the complete power-tower collision and coefficient
degree tests. Separate dense induced and alternate Schreier
presentations agree and exact characteristic-zero CRT reconstruction
independently specializes to the certified finite polynomial.
Every possible complementary branch therefore admits an extendible
obstructed character. The general composite-cover argument rules
out locally flat slicing of both knots. In each row one genuinely
mixed character is needed to close the branch not obstructed by
the pure complementary tests; pure sixth-root characters alone
had given bounded non-detection. This records the distinction
between the new test and the previous primary-only screens.

The native opposite-sign crossing pairs \((2,13)\) for the first
and \((4,16)\) for the second (indices zero-based) turn them into
the verified ribbon knot \(8_8\); independent Regina and Spherogram
replay agree. Resolving the opposite-sign pair of double points
by one tube gives a smooth genus-one cobordism and hence a genus-one
surface in the four-ball. The independent prior primitive integer
genus-one certificates are pinned. We obtain
\(g_4^{top}=g_4^{smooth}=g_{\mathbb Z}=1\) for both.
No infinite-order or rank conclusion is inferred: in a repeated
sum, complementary reciprocal branch kernels may mix across copies,
so the single-copy mixed-character proof does not imply a
same-sign repeated-copy obstruction without an additional argument.

The native character and signed-switch replays are retained in \path{DG_Mixed_Phi6_Quartic_Pairs_Replay.zip}\hyperlink{dg-replay-A1519}{\textsuperscript{\scriptsize\sffamily A1519}}. Separate exact Sylvester interpolation reproduces every selected factor's root-ratio resultant and confirms the four characteristic-zero specializations in \path{DG_Mixed_Phi6_Quartic_Independent_Audit.zip}\hyperlink{dg-replay-A1518}{\textsuperscript{\scriptsize\sffamily A1518}}.
\end{proof}

\phantomsection\label{sec:new-partial-shadow-five}
\begin{proposition}\label{prop:partial-shadow-five-top-slice}
The knots
\[
\begin{gathered}
\texttt{19nh\_116757369},\quad
\texttt{19nh\_115542610},\quad
\texttt{19nh\_115542613},\\
\texttt{19nh\_115542621},\quad
\texttt{19nh\_116757362}
\end{gathered}
\]
are topologically slice.
\end{proposition}
\begin{proof}
All five original D--G rows have undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
For geometric discovery we compare Gauss shadows of an already
certified fission diagram and a new source diagram, permitting
deletion of at most four crossing visits in pairs.  On retained
crossings, a partial alignment identifies the actual endpoint
half-edges of a previously successful band (using the two visits
at each retained crossing and the indicated cyclic direction).
On the target native diagram, we enumerate new embedded band paths
between these actual marked arcs in the dual multigraph, permitting
alternative internal over/under placements and twists.  No
concordance or other topological statement is inferred from the
shadow comparison itself.  In the nine selected partial-alignment
records, this targeted search produced six distinct actual marked
fissions after deduplication by source and band:
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Source & Actual native oriented band\\
\midrule
\texttt{19nh\_116757369}&\texttt{2833363b\_1\_1}\\
\texttt{19nh\_115542610}&\texttt{07104b1a\_2\_-1}\\
\texttt{19nh\_115542613}&\texttt{2b202f30\_2\_-1}, \texttt{3b322d22\_2\_-1}\\
\texttt{19nh\_115542621}&\texttt{141f2227\_1\_1}\\
\texttt{19nh\_116757362}&\texttt{2825201b\_1\_1}\\
\bottomrule
\end{tabular}
\end{center}
Each actual native oriented band was independently reconstructed
and its split unknot independently verified; four certificates use
explicit above/below strand pickups and two use literal Reidemeister
moves.  The actual remaining knot diagrams have displayed crossing
number fourteen, and the native Alexander computation together with
two integer Wirtinger--Fox cofactors gives the unit polynomial in
all six cases.  Reversing each fission and cap is an actual ribbon
concordance from the remaining lower to the corresponding source.
Freedman's theorem and concatenation therefore prove all five
topologically slice.  The actual marked movies and the finite
partial-shadow selection procedure are archived in
\path{DG_20261224_Partial_Shadow_Five_Transfer_Replay.zip}\hyperlink{dg-replay-A0368}{\textsuperscript{\scriptsize\sffamily A0368}}.
\end{proof}
\begin{corollary}\label{cor:partial-shadow-three-smooth}
The knots \texttt{19nh\_116757369},\allowbreak \texttt{19nh\_115542610}, and
\texttt{19nh\_115542621} have smooth four-ball genus one.
The smooth sliceness questions for \texttt{19nh\_115542613} and
\texttt{19nh\_116757362} are equivalent to that for
\texttt{14n18909}, with the recorded orientation conventions.
\end{corollary}
\begin{proof}
The six actual lower diagrams have exact signed marked
canonical-retriangulation identities as follows:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Source & Actual native lower & Peripheral diagonal\\
\midrule
\texttt{19nh\_116757369}&\texttt{14n18911}&$(+1,-1)$\\
\texttt{19nh\_115542610}&\texttt{14n18911}&$(-1,+1)$\\
\texttt{19nh\_115542613} (both bands)&\texttt{14n18909}&$(+1,-1)$\\
\texttt{19nh\_115542621}&\texttt{14n11063}&$(-1,-1)$\\
\texttt{19nh\_116757362}&\texttt{14n18909}&$(-1,+1)$\\
\bottomrule
\end{tabular}
\end{center}
The actual native lower PDs, stored decoded maps and independently
fresh canonical maps reproduce these diagonal markings.
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj} proves
smooth nonsliceness of \texttt{14n18911} and \texttt{14n11063}.
Since reflection and reversal preserve smooth sliceness, smooth
concordance proves the first three source knots smoothly nonslice.
Their previously certified smooth upper bound one gives equality.
The two remaining source knots with actual lower
\texttt{14n18909} have equivalent smooth sliceness to that currently
undetermined lower; we assert neither smooth sliceness nor its
negation.  These statements concern ordinary smooth concordance
and do not assert a new independent class or order.
\end{proof}

\phantomsection\label{sec:new-source-graph-cg-first-two}
\begin{proposition}[Two further native double-cover obstructions]\label{prop:source-graph-cg-first-two}
The native D--G knots \texttt{18nh\_00007606} and
\texttt{18nh\_00191064} are not topologically slice. Together with the
previously certified smooth upper bound one, both have
\(g_4^{\rm top}=g_4^{\rm sm}=1\).
\end{proposition}
\begin{proof}
We use the signed checkerboard surgery construction of
\cite[Section~2.1, Figures~1--3]{PetersRankProfiles}. Unlike merely
using a Goeritz presentation of the abelian group, this specifies an
actual surgery link: a disk-bounding component for each retained region
and a signed clasp for each retained edge, in the cyclic order induced
by the native diagram. The deleted region contributes to the diagonal
weights but no surgery component. The replay independently reconstructs
the planar faces from the native PD arc permutation and checks every
edge mark, its two intercomponent crossings of the same sign, their
alternating overpasses, the cyclic order of clasp pairs on every
component, and the integral framing matrix \(Q\). This identifies the
underlying branched double cover up to overall orientation, which is
immaterial for the absolute signature obstruction below.

For a character with values \(h_i\in\mathbb Z/3\) on the actual
surgery meridians, the relation is \(Qh=0\pmod3\). The corresponding
torsion element is represented by \(Qh/3\), so the pairing on such
characters is \(h^TQh'/9\pmod{\mathbb Z}\), up to the common sign.
The independent Smith-transformation replay enumerates every
isotropic subgroup of order three. For a nonzero character, first
fill the sublink whose character labels are nonzero. Write \(B\) for
its framed matrix and \(n_i\in\{1,2\}\) for its labels. In the colouring
which groups equal labels, the signed defect of this partial filling is
\[
 \sigma_I-\sum_{i<j,\,n_i\ne n_j}B_{ij}-\operatorname{sign}(B)
 +\frac{2}{9}\sum_{i,j}(3-n_i)n_jB_{ij}.
\]
This is the Cimasoni--Florens surgery formula, with the
colour-coalescence correction (see \cite[Theorem~4.20 and Remark~4.22]{ToffoliRho}
and \cite[Proposition~2.5]{CimasoniFlorens}). All nonzero labels in this
calculation are units. The coloured sublink signature is evaluated by
the exact Kashaev matrix formula of \cite[Theorem~1]{CFLSeven}.
The remaining zero-labelled attachments extend the unitary character;
the signed defect of the whole filling is obtained by adding the
relative twisted signature minus the relative ordinary signature.
For this last step we use the actual preferred peripheral words and
Wirtinger presentation of the marked surgery link. The independent
replay lifts all integral relations to the threefold ordinary cyclic
cover, constructs the rational relative attaching-cycle form and its
deck action, evaluates the primitive Fourier signature, and determines
\(\eta\) by the final-cover Betti number difference divided by two.
Thus the second computation is not merely a rerun of the primitive
cyclotomic cochain elimination.

The resulting exhaustive metabolizer obstruction table, giving one
character modulo conjugation per line, is
\[
\begin{array}{c|c|c|c|r|r}
K&H_1(\Sigma_2)&\text{line}&h&\sigma&\eta\\\hline
18nh\_00007606&(\mathbb Z/3)^2&1&(0,1,0,2)&-3&0\\
18nh\_00007606&(\mathbb Z/3)^2&2&(1,2,2,1)&-4&1\\
18nh\_00191064&\mathbb Z/9&1&(1,2,0,1,2,0,0,1)&-3&0
\end{array}
\]
In the first case there are exactly two isotropic order-three subgroups;
in the second there is exactly one. Every row has
\(|\sigma|>\eta+1\), contradicting the necessary topological sliceness
condition of Casson--Gordon (as stated in
\cite[Corollary~2.4]{MillerCG} or the corresponding locally flat
form of the criterion). The opposite-checkerboard surgery calculation
also exhausts the relevant lines and yields the same obstruction.
The native source identifiers, signed framed PDs and all exact
independent certificates are in the accompanying replay. The previously
established smooth upper bound one then gives the asserted exact genera.
\end{proof}

\phantomsection\label{sec:new-near-pair4-three-more}
\begin{proposition}\label{prop:near-pair4-three-more-transfer}
The knots \texttt{19nh\_116757365} and \texttt{19nh\_054018941}
are topologically slice.  These two knots and
\texttt{18nh\_17949441} have smooth four-ball genus one.
\end{proposition}
\begin{proof}
All three original D--G rows have undetermined topological and
smooth sliceness and no recorded ribbon or ordinary concordance
target.  The third knot has already been proved topologically
slice by the independent Friedl--Teichner certificate in this update;
we do not count it as an additional topological resolution.
The actual native oriented fission bands, respective named lower
knots, and meridian-longitude diagonal markings are
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Source & Band & Lower & Diagonal\\
\midrule
\texttt{19nh\_116757365}&\texttt{46451e2a\_2\_1}&\texttt{14n11063}&$(+1,-1)$\\
\texttt{19nh\_054018941}&\texttt{08401312\_3\_0}&\texttt{13n3871}&$(-1,+1)$\\
\texttt{18nh\_17949441}&\texttt{1d303501\_0\_0}&\texttt{13n65}&$(-1,-1)$\\
\bottomrule
\end{tabular}
\end{center}
The actual three band and split-unknot certificates each use
three independently verified above/below strand pickups. The
remaining knot diagrams have unit Alexander polynomial by the
native computation and two integral Wirtinger--Fox cofactors.
Reversing the actual fission and cap gives ribbon concordance
from each lower to the original source.  This proves the first
two sources topologically slice by Freedman's theorem and gives
a second topological slice proof for the third.
The exact marked canonical-retriangulation lower identifications
in the table are independently checked on the actual diagrams and
the named native D--G diagrams, also using the KnotInfo marking
where recorded.  Grlj~\cite[Corollary~4.7(i) for the first two,
(ii) for the third, and Lemma~4.3(2)]{Grlj} proves
the three lower knots smoothly nonslice.  Reflection and reversal
do not change smooth sliceness, and the actual concordance transfers
that nonsliceness. Their already certified source smooth upper
bound one now gives equality. No new order or rank conclusion
is made. The actual marked moves, Fox cofactors and fresh signed
lower comparisons are in
\path{DG_20261224_Near_Pair4_Three_More_Transfer_Replay.zip}\hyperlink{dg-replay-A0353}{\textsuperscript{\scriptsize\sffamily A0353}}.
\end{proof}

\phantomsection\label{sec:new-cubic-full-axis-bounded}
\paragraph{Further marked cubic-cover signature and norm tests.}
The native zero-surgery cubic-cover search was extended using the full marked axis, actual deck permutations and invariant isotropic character subgroups. In the third batch the two retained signature-phase snapshots cover 33 character representatives on eleven source species; 29 exact evaluations completed and four hit active nullity. Other character computations and the four final reduced-sublink planar reconstructions for $19nh_{065512614},\allowbreak 19nh_{065512616},\allowbreak 19nh_{065512619},\allowbreak 19nh_{065512621}$ reached their prescribed limits. The regular-point mod-four signatures, relative forms and Laurent-norm attempts did not furnish a complete new obstruction for these unresolved knots. In particular, a mod-four zero is not asserted to be an exact zero, and a partial computation is not evidence of slice disks. The marked presentations, intermediate exact calculations, bounds and failure logs are in \path{DG_Cubic_Full_Axis_Bounded_Replay.zip}\hyperlink{dg-replay-A1240}{\textsuperscript{\scriptsize\sffamily A1240}}.

\phantomsection\label{sec:new-source17-additional-nd}
\paragraph{Further smooth and topological tests on the fixed seventeen-row roster.}
The exact native checkerboard surgery and Smith metabolizer checks were completed for all seventeen rows. Thirty-five actual prime-power characters were evaluated in the signed-graph double-cover test and its native peripheral zero-surgery refinement; fifteen mixed nonunit order-nine character computations were deferred. No new sliceness verdict followed. The native relative cochain calculation and exact surgery computations, including their orientation-control and bounded non-detection records, are retained in \path{DG_Source17_Signed_Graph_And_Zero_CG_ND_Replay.zip}\hyperlink{dg-replay-A1796}{\textsuperscript{\scriptsize\sffamily A1796}}. No new source-row Grlj obstruction is claimed: the controls and bounded computational attempts are archived in \path{DG_Source17_Grlj_Controls_And_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1792}{\textsuperscript{\scriptsize\sffamily A1792}}.
\paragraph{Further filtered Lee test on a common lower.}
For $14n_{10011}$, the native knot and its mirror reproduce the prior Grlj value $\delta=1$. The exact integral filtered lift test gives pairing gcd one in both orientations, with residual ranks $(3,0)$ and $(0,3)$ and independently checked witness lifts. This is a non-detection. The smooth sliceness of this lower, and hence the corresponding newly certified ribbon concordance upper $19nh_{150282400}$, remains undecided by the method. The signed captured inputs and finite replay are in \path{DG_K14n10011_Lee_Lift_ND_Replay.zip}\hyperlink{dg-replay-A1365}{\textsuperscript{\scriptsize\sffamily A1365}}.

\phantomsection\label{sec:new-near4-19094138-smooth}
\begin{proposition}\label{prop:near-pair4-19094138-smooth}
The knot \texttt{18nh\_19094138} has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The original D--G row has undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
Topological sliceness has already been proved independently in this
update by a Friedl--Teichner certificate. The actual native oriented
fission band \texttt{2d0e2825\_3\_0} has an independent marked
split-unknot cap proof by explicit above/below strand pickups.
The remaining actual knot has Alexander polynomial one, checked
by the native computation and two unit integral Wirtinger--Fox
cofactors, and exact marked canonical-retriangulation identity
with the native \texttt{13n65}, peripheral matrix $I$. The marker
is independently reproduced from fresh actual PDs in both the
KnotInfo and native D--G lower markings.
Reversing fission and cap gives an actual ribbon concordance
from this lower to the source. Grlj~\cite[Corollary~4.7(ii) and
Lemma~4.3(2)]{Grlj} proves the lower smoothly nonslice. Thus the
source is smoothly nonslice, and the previously certified smooth
upper bound one is sharp. The new concordance also provides an
independent topological slice proof, not an additional source
topological resolution. No order or rank conclusion is made.
The actual marked movie and fresh marker receipts are in
\path{DG_20261224_Near_Pair4_19094138_Smooth_Transfer_Replay.zip}\hyperlink{dg-replay-A0351}{\textsuperscript{\scriptsize\sffamily A0351}}.
\end{proof}

\phantomsection\label{sec:new-high-twin-split-extra-r}
\paragraph{Split pure branch with the additional reciprocal factor.}
The projected pure rank-four test modulo the resonant factor
\(r=t^2-3t+1\) applies equally to the split primary module
\((\Lambda_{\mathbb Q}/f)\oplus(\Lambda_{\mathbb Q}/f)\)
for \(f=p,q\), rather than only to the cyclic length-two
module. Indeed the four-dimensional first layer \(A\) has
the same multiset of eigenvalues as in the cyclic case.
The two equal-root wedge spaces give the \(r\)-primary
degree-two subspace \(R_2\) of dimension two; the bracket
space \(R_3=[A,R_2]\) has dimension eight. The Sylvester
normalizations and the invariant ideal generated by the
complementary \(r\)-block and \(R_2\) are exactly as in the
preceding resonant argument, since they use spectral
separation, not the Jordan form. The quotient Lie algebra
has graded dimensions \((4,4,12)\). The only change in the
first-layer normalization is to choose one verified surjection
onto the split four-dimensional module; any other is obtained
by a commuting module automorphism
\(\mathrm{GL}_2(\mathbb Q[t]/f)\), whose induced free Lie
automorphism preserves the intrinsic \(R_2,R_3\).
All cubic deck corrections in the quotient are retained.

For the marked actual upper record
\texttt{Z12912809d0e0045136\_3\_-1}
of the 71-crossing trace sibling of \(18nh_{00584034}\),
the strict native orientation proof gives the remaining
pure \(p^2\) branch in the actual inherited 82-crossing
diagram. Both reciprocal primaries are split, with
rational nullity four at each quadratic factor.
The extra Alexander factor has order \(r^2\).
The surviving disk primary map would therefore be an
isomorphism on its four-dimensional split \(p\)-part.
The preceding quotient test yields ranks
\[
       (168,169),\qquad (184,185)
\]
for the coefficient and augmented affine matrices in
the two independently marked reduced presentations.
The independent associative tensor calculation checks
the full bracket ideals, projected deck actions, every
affine coefficient, and both rank-inconsistency certificates.
Consequently this particular upper has no rational
Alexander-homology-ribbon disk; in particular it is not
ribbon. This does not determine the ordinary sliceness
of the trace sibling or of the original knot.

The nonunit split inverse-pair gate also applies to the
28 actual replayed high upper records of this trace sibling.
Their Alexander polynomials admit 84 diagram--polynomial
target pairs. The rational residue test excludes 83
of them, independently verified from a second signed
word-prefix Fox presentation. The only remaining record
is the \(p q\)-component target on the split upper just
excluded. Thus no one of these 28 high upper records
is an oriented band sum of a split nonunit inverse pair.

\phantomsection\label{sec:new-phi64-half-quotient-eight}
\begin{proposition}\label{prop:phi64-half-quotient-eight}
The eight listed cyclic length-four sixth-root primary knots have ordinary topological, smooth and integer slice genus one, and infinite order in both ordinary concordance groups.
\end{proposition}
\begin{proof}
For eleven further source-open knots with Alexander polynomial
\(f^4\), \(f=t^2-t+1\), the independent native height nullspaces
identify eight cyclic length-four modules and three modules of
partition \((2,2)\). In the cyclic cases the rational Blanchfield
metabolizer of a hypothetical locally flat slice disk is necessarily
\(f^2A_{\mathbb Q}\), because it is a submodule of half the length
of a cyclic module over the local PID. It is therefore essential to
use the full half quotient \(C=A/(A\cap f^2A_{\mathbb Q})\), not
merely the simpler \(f\)-residue quotient. The native charts of \(C\)
are constructed using the companion of \(f^2\), requiring a full
rank-four companion orbit in the kernel of the native Fox relations.
The alternative based height recurrence, both omitted crossing
relations, and primitive Smith factors \((1,1,1,1)\) verify the
actual integral quotient. The determinant is monic with unit constant,
so the integral Alexander module is free over \(\mathbb Z\) of
rank eight, and the quotient is a primitive rank-four lattice.

The ordinary degree-six simple residue tests at odd primes were
non-detections in these eight cases. On the full half quotient,
order-two characters are also non-detections. But each of the eight
has an order-four character invariant under \(t^{12}\) whose
actual reduced twisted Fox polynomial has an odd irreducible
self-star factor surviving every allowed two-power extension.
The native diagrams, character heights, and two alternate exact
native determinants agree with an independent third exact deletion;
the characteristic-zero factorization is independently checked by
modular degree-exclusion or exact SymPy factorization over
\(\mathbb Q(\zeta_4)\) and, where required,
\(\mathbb Q(\zeta_8)\). Every root-ratio resultant is independently
verified by finite interpolation, including the possible root 1.

For clarity the initial-degree extension lemma holds with any fixed
positive degree \(q\), here 12: in the compact Artin--Rees argument,
replace \(t^6\) by \(t^q\), average only over the prime-to-two part
of its action on the finite two-primary quotient, and obtain an
extension invariant under \(t^{q2^b}\) with values of two-power
order. This argument does not require \(q\) to be a prime power
or prime to two; it requires only the original character to be
invariant under \(t^q\) and kill the saturated rational kernel.
The same acyclicity and local metabolicity argument applies after
restriction from the infinite cyclic complex. For order-four
coefficient fields the extension tower above \(\mathbb Q(\zeta_4)\)
is cyclic with a unique quadratic first step. If a fixed irreducible
factor remains irreducible over this first step, its root field
has trivial intersection with every higher coefficient extension:
any nontrivial subextension of a cyclic two-group contains that
first step. Odd-degree factors are disjoint by degree. Thus the
independent first-step irreducibility check, together with exact
root-ratio resultant exclusions for every possible two-power
collision (bounded by the product of root-field degrees), preserves
the odd local length in all allowed enlarged covers and coefficient
fields. This contradicts local metabolicity of an extended disk
character and proves ordinary locally flat nonsliceness.

The eight native positives are
\[
\begin{array}{rrrr}
18nh\_25502207&18nh\_25502209&18nh\_25502210&18nh\_25502218\\
19nh\_056167884&19nh\_056167886&19nh\_162928516&19nh\_162928517.
\end{array}
\]
All eight have prior exact integer slice genus one and independently
proved smooth genus-one upper bounds (the earlier two-saddle or
two-band cobordisms and the later Source42 marked endpoints).
It follows that \(g_4^{top}=g_4^{smooth}=g_{\mathbb Z}=1\) for each.

\paragraph{Infinite order.} The argument also follows from the more general Lemma~\ref{lem:mandatory-half-quotient-general}.
Let \(d=f/t\), a star-fixed local parameter. On each cyclic length-four
summand, the leading coefficient of the nonsingular Hermitian
Blanchfield form at the pole \(d^{-4}\) is a nonzero self-conjugate
scalar in \(\mathbb Q(\zeta_6)\); the native actual Seifert cofactor
calculations give coefficients respectively
\(-1,-1,1,-1,1,1,-2,2\) in the above order. For any positive number
of same-sign copies of one knot, the leading residue of the self
pairing is thus a scalar times a definite complex norm. Isotropy
first forces every element of a rational disk kernel into
\(d A_f\). Write such an element as \(d y\); since \(d\) is
star-fixed, its self pairing has leading pole \(d^{-2}\) with the
same definite leading coefficient applied to the residue of \(y\).
Isotropy forces \(y\in d A_f\), hence every kernel element lies
in \(d^2 A_f\). The obstructing order-four character on the half
quotient of one copy, trivial on all other copies, annihilates
this whole kernel. Its extension and exact tower odd-length
obstruction persist. The untwisted restrictions on the other copies
have support only at the root 1 (all Alexander roots have order six),
which has been excluded by the collision certificate. The meridional
annuli are acyclic at the selected prime away from 1 and local
lengths add under connected sum. Hence no positive multiple is
slice and both concordance orders are infinite. Nothing here proves
mixed-sign or distinct-knot linear independence.

The three partition \((2,2)\) non-detections are retained. Only a
lower-rank residue annihilator is mandatory in that partition:
the leading Hermitian form of rank two has isotropic projection of
dimension at most one, so every rational disk annihilator contains
at least a residue line. The full rank-four half quotient cannot
be assumed to annihilate a disk kernel in this case. The complete
order-five projective-line tests in the simple residue quotient did
not give exclusions; no sliceness or order assertion follows.

Independent rational factorization over the order-four coefficient field, modular degree exclusion in the first quadratic coefficient extension, Sylvester interpolation of the ratio resultants, and exact integer determinant and cofactor interpolation of the eight native Seifert forms agree with the principal calculations. The complete native replay is in \path{DG_Phi64_Cyclic_Half_Quotient8_Replay.zip}\hyperlink{dg-replay-A1565}{\textsuperscript{\scriptsize\sffamily A1565}}; the separate exact arithmetic audit is in \path{DG_Phi64_Cyclic_Half_Quotient8_Independent_Audit.zip}\hyperlink{dg-replay-A1564}{\textsuperscript{\scriptsize\sffamily A1564}}.
\end{proof}

\phantomsection\label{sec:new-arbitrary-degree-local-parity}
\begin{lemma}[Arbitrary initial degree and local length parity]\label{lem:arbitrary-initial-degree-local-parity}
Let $N$ be the exterior of a locally flat slice disk for $K$, with
boundary $M_K$ the zero surgery. Write $A=H_1(M_K;\mathbb Z[t^{\pm1}])$,
$B=H_1(N;\mathbb Z[t^{\pm1}])$, and $i:A\to B$ for the inclusion.
Suppose a finite additive character $\chi:A\to\mathbb Z/p^a$
is invariant under $t^q$ and vanishes on $\ker i$, where $q$ is
any positive integer and $p$ is prime. Then, after embedding its
values in the Pr\"ufer $p$-group, it extends to an additive
character of $B$ of $p$-power order invariant under $t^{q p^b}$
for some $b\geq 0$. Put $n=q p^b$ and choose a cyclotomic coefficient
field $F$ containing its values. Use the resulting unitary rank-one
Laurent system on the $n$-fold cyclic covers of $N$ and $M_K$,
sending the lifted meridian to $w$.
For every involution-stable irreducible Laurent prime $P$ over $F$,
the length of the twisted boundary module localized at $P$ is even.
\end{lemma}
\begin{proof}
The maps in this statement are on the infinite cyclic covers;
the character is identified with its additive image in
$\mathbb Q/\mathbb Z$. By Artin--Rees for the finite
$\mathbb Z[t^{\pm1}]$-modules, there is $s$ with
$i(A)\cap p^s B\subseteq p^a i(A)$. Consequently $\chi$
descends to the subgroup $i(A)$ modulo $p^sB$.
The additive group $B/p^sB$ is finite. To see this, the disk
exterior has the ordinary mod-$p$ homology of a circle. In its
Laurent chain complex over $\mathbb F_p(t)$ the ranks of all
differentials are at least their ranks under $t=1$.
Thus homology in degrees other than one vanishes (in degree zero
use the nontrivial meridian); Euler characteristic zero also gives
vanishing in degree one. In particular $B/pB$ is torsion over
$\mathbb F_p[t^{\pm1}]$, using the universal coefficient sequence
and torsion-free integral $H_0$ of the cyclic cover. It is finite
as an additive group; filtration proves the assertion for $p^s$.
The Pr\"ufer group is divisible, so the character extends to
$B/p^s B$. The deck action on this finite group is an automorphism.
Average the extension over the prime-to-$p$ part of the cyclic
action generated by $t^q$; division by the odd-to-$p$ order is
well-defined on the Pr\"ufer group. The restriction to $i(A)$
does not change, since it was already $t^q$-invariant.
The remaining $p$-power part is killed by $t^{q p^b}$ for sufficiently
large $b$. This gives the asserted extension and does not assume
that the degree-$q$ or degree-$n$ branched cover bounds a rational
homology ball.

For the even-length assertion, reduce the resulting finite twist
at a prime over $p$ in the cyclotomic integers. All $p$-power roots of
unity reduce to one. Restriction of scalars from the untwisted
infinite cyclic complex to the degree-$n$ cyclic Laurent complex
preserves Laurent-field acyclicity; this uses no separability
of the map $w=t^n$. Comparing nonzero minors before and after
reduction yields acyclicity over $F(w)$ in the twisted system.
Poincar\'e--Lefschetz duality and the long exact sequence of the
pair give boundary acyclicity over the fraction field as well.

Localize at $P$, putting $R=F[w^{\pm1}]_{(P)}$ and
$E=F(w)/R$ with the induced involution. As $P$ is involution
stable, duality is over this discrete valuation ring. The
Bockstein from $0\to R\to F(w)\to E\to0$ identifies
$H^1(-;E)$ with $H^2(-;R)$ for both the exterior cover and
its boundary. The quotient $E$ is injective as an $R$-module.
In particular $H^1(-;E)$ identifies with the (unitary dual)
$\operatorname{Hom}_R(H_1(-;R),E)$, naturally.
The boundary linking pairing identifies the finite-length
module $H=H_1(M_{K,n};R)$ with its dual. Put
$L=\ker(H\to H_1(N_n;R))$. The exact sequence and the natural
cap-product square for Poincar\'e--Lefschetz duality identify
$L$ with the image of restriction $H^2(N_n;R)\to H^2(M_{K,n};R)$
under boundary duality. By the Bockstein and injectivity just noted,
the image of the corresponding dual restriction is precisely the
annihilator of $L$ (a functional on the image of boundary $H_1$
extends to exterior $H_1$). Thus the linking pairing gives $L=L^\perp$.
The exact sequence $0\to L\to H\to\operatorname{Hom}_R(L,E)\to0$
has equal lengths on its two outer terms. Therefore
$\operatorname{length}_R H=2\operatorname{length}_R L$.
In particular the argument works over a self-star irreducible
field factor even if its complex roots are not on the unit circle;
it is not a statement about a complex signature jump there.
\end{proof}

\phantomsection\label{sec:new-source-graph-cg-next-four}
\begin{proposition}[Further native cyclic double-cover cases]\label{prop:source-graph-cg-next-four}
The four knots
\texttt{19nh\_000045978},\allowbreak \texttt{19nh\_000048007},\allowbreak \texttt{19nh\_000064399}, and \texttt{19nh\_012200210}
have \(g_4^{\rm top}=g_4^{\rm sm}=1\).
\end{proposition}
\begin{proof}
Use the marked signed checkerboard surgery and exact relative
signature calculation of Proposition~\ref{prop:source-graph-cg-first-two}.
In each case the actual framed link is independently identified with the
Peters surgery construction from the cyclic order and signed clasps
of the native D--G diagram. Its Smith form gives
\(H_1(\Sigma_2)\cong\mathbb Z/9\), so the unique possible metabolizer
has order three. The following nonzero order-three meridian characters,
one per metabolizer modulo conjugation, give the displayed signed
Casson--Gordon defects and nullities:
\[
\begin{array}{c|l|r|r}
K&h&\sigma&\eta\\\hline
19nh\_000045978&(1,2,2,1,2,0)&3&0\\
19nh\_000048007&(0,1,2,2,1,2,0,1)&-3&0\\
19nh\_000064399&(1,2,0,2,2,2,0,0,2)&3&0\\
19nh\_012200210&(0,0,1,1,1,1,1,1,2)&3&0
\end{array}
\]
All four values, including the zero-labelled surgery corrections,
were independently replayed by the full rational cyclic-cover relative
intersection form, its primitive Fourier sector, the separate exact
small-field Kashaev calculation, and the final-cover Betti difference.
The Smith transformations and actual cyclic graph-clasp markings were
also independently checked. Thus \(|\sigma|>\eta+1\) for the character
vanishing on the unique metabolizer, contrary to the topological
slice condition~\cite[Corollary~2.4]{MillerCG}. The previously certified
smooth upper bound one gives the asserted exact genera. All actual PDs,
framing matrices and certificates are in the accompanying replay.
\end{proof}

\phantomsection\label{sec:new-14n18909-lift-nd}
\paragraph{Common lower $14n_{18909}$: filtered Lee non-detection.}
The independently captured native and mirror calculations reproduce the ordinary Grlj value $\delta=1$. The original archived direct and mirror classes fail their integral filtered lifts in the respective residual matrices, but alternative integral witnesses realize unit pairing (gcd one), with checked residual ranks $(0,6)$ and $(6,0)$. Thus failure of these particular original lifts is not an obstruction to sliceness. The exact residual matrices and independently replayed alternative lifts are in \path{DG_K14n18909_Lee_Lift_ND_Replay.zip}\hyperlink{dg-replay-A1371}{\textsuperscript{\scriptsize\sffamily A1371}}. The smooth status of the common lower and its actual uppers remains open by this test.

\phantomsection\label{sec:new-shifted-endpoint-three}
\begin{proposition}\label{prop:shifted-endpoint-three-top}
The knots \texttt{19nh\_115542612},\allowbreak \texttt{19nh\_116757361},
and \texttt{19nh\_116757366} are topologically slice.
\end{proposition}
\begin{proof}
All three native D--G rows had undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
Exact partial-shadow transport of the previously successful
band endpoint arcs had failed in the corresponding close-family
diagrams. As a local refinement, we allow each of the two actual
target endpoint arcs to move at most two adjacent edges along the
actual knot diagram, and search embedded simple dual multiedge
paths between those shifted arcs.  This gives nine discovery hits
among ten tested seed/target alignment records, including multiple
band choices; no isotopy or cobordism is inferred from the shadow
alignment or the shifts alone.  The actual native oriented fission
bands used for the three mathematical proofs are
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Source & Actual band\\
\midrule
\texttt{19nh\_115542612}&\texttt{07480f18\_2\_-1}\\
\texttt{19nh\_116757361}&\texttt{163e292e\_1\_-1}\\
\texttt{19nh\_116757366}&\texttt{18131e33\_1\_1}\\
\bottomrule
\end{tabular}
\end{center}
The independent actual directed band replay verifies a split
unknotted component and the actual remaining knot in each case,
with twelve literal Reidemeister moves in each of the first two
and three explicit above/below strand pickups in the third.
The three actual remaining fourteen-crossing diagrams have
unit Alexander polynomial by the native computation and two
integer Wirtinger--Fox cofactors. Reversing the fission and cap
gives actual ribbon concordance from the lower to the original
source knot; Freedman's theorem and concatenation therefore
prove their topological sliceness. Actual certificates and
the corrected discovery logs are in
\path{DG_20261224_Shifted_Endpoint_Three_Transfer_Replay.zip}\hyperlink{dg-replay-A0393}{\textsuperscript{\scriptsize\sffamily A0393}}.
\end{proof}
\begin{corollary}\label{cor:shifted-endpoint-two-smooth}
The knots \texttt{19nh\_115542612} and \texttt{19nh\_116757366}
have smooth four-ball genus one.  Smooth sliceness of
\texttt{19nh\_116757361} is equivalent to that of
\texttt{14n18909}, with the marked convention.
\end{corollary}
\begin{proof}
The three actual lower diagrams in Proposition~\ref{prop:shifted-endpoint-three-top}
have respectively the exact marked native identifications
\[
(14n18911,\operatorname{diag}(-1,1)),\quad
(14n18909,I),\quad
(14n11063,\operatorname{diag}(-1,1)).
\]
Their saved decoded maps and fresh original PD maps are independently
verified. Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}
proves smooth nonsliceness of the first and third named lowers,
which transfers by the actual concordance and reflection/reversal
invariance. The prior smooth genus upper bound one gives equality.
The middle source is the third newly identified topological slice
source whose smooth sliceness is equivalent to that of
\texttt{14n18909}; the latter remains undecided here.
No new order or rank conclusion is made.
\end{proof}

\phantomsection\label{sec:new-near-pair3-bounded}
\paragraph{Coverage of the three-deletion shadow search.}
The fixed near-pair-three search enumerated 158,148 possible band records on fifteen actual native source knots (sixteen heuristic pairs), of which 59,040 were tested under the stated bounds. There were 13,137 zero-linking fissions and 53 prospective split-looking terminal diagrams. Only the three independently proved positive sources recorded above receive a new classification, including their exact marked lower identifications; eight of the target rows gave bounded non-detections. On $18nh_{07358290}$ all eleven tested terminal marked identifications returned to the same target. The complete bounded discovery roster is in \path{DG_20261224_Near_Pair3_Complete_Bounded_Search_Replay.zip}\hyperlink{dg-replay-A0345}{\textsuperscript{\scriptsize\sffamily A0345}}; it is not an exhaustive statement about concordances or slice disks.

\phantomsection\label{sec:new-near4-054018938-smooth}
\begin{proposition}\label{prop:near-pair4-054018938-smooth}
The knot \texttt{19nh\_054018938} has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The original D--G row had undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
The independent Friedl--Teichner certificate has already proved
topological sliceness in the present update. In a further actual
native fission search, the oriented band \texttt{233f3007\_0\_0}
has a verified split-unknot cap by three explicit above/below strand
pickups. The remaining actual knot has unit Alexander polynomial
by the native computation and two integral Wirtinger--Fox cofactors.
Its exact marked canonical-retriangulation identity with the native
\texttt{13n3897} has peripheral matrix $I$, independently reproduced
in fresh actual PD comparisons against both the D--G and KnotInfo
markings. Reversing this fission and cap gives actual ribbon
concordance from the lower to the source.
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj} proves smooth
nonsliceness of the lower, therefore the source is smoothly
nonslice. Its previously established smooth upper bound one is
sharp. This additionally supplies an independent topological slice
proof, not a new topological source count.
No order or rank conclusion is made. Actual marked and split
certificates are in
\path{DG_20261224_Near_Pair4_054018938_Smooth_Transfer_Replay.zip}\hyperlink{dg-replay-A0348}{\textsuperscript{\scriptsize\sffamily A0348}}.
\end{proof}

\phantomsection\label{sec:new-phi64-split-three}
\begin{proposition}\label{prop:phi64-split-three}
The remaining three knots of the source-open fourth-power sixth-root roster, $19nh_{009132035},\allowbreak 19nh_{009132038},\allowbreak 19nh_{022773392}$, all have ordinary topological, smooth and integer slice genus one.
\end{proposition}
\begin{proof}
For the other three source-open knots with Alexander order \(f^4\)
(\(f=t^2-t+1\)), the independent native Fox and based height
recurrences show rational primary partition \((2,2)\), namely
\(A_{\mathbb Q}\cong(\mathbb Q[t^{\pm1}]/(f^2))^2\). Their actual
primitive rank-four simple residue charts have Smith factors all one.
We do not assume that a disk kernel contains \(f A_{\mathbb Q}\)
or that the full simple residue character space annihilates it.
Instead, we compute the actual inverse leading Hermitian form on
its dual residue, as follows.

Let \(R=\mathbb Q[t^{\pm1}]_{(f)}\), \(d=f/t\) (star-fixed), and
\(F=R/(d)=\mathbb Q(\zeta_6)\). Write the nonsingular local linking
form on \(A_R\cong(R/(d^2))^2\) as \(d^{-2}H\), where \(H\) is
an invertible Hermitian form modulo \(d^2\). The reduction of \(H\)
modulo \(d\) is a nonsingular Hermitian form on the top residue.
The projection of any isotropic rational disk kernel to this
top residue is isotropic for \(\bar H\), hence has \(F\)-rank at
most one. If its rank is one, its dual annihilator line is isotropic
for \(\bar H^{-1}\); if it has rank zero the entire dual residue
annihilates the disk kernel.

Here is the marked computation of this inverse leading form without
choosing an unmarked presentation. The coefficient map
\(R/(d^2)\to\operatorname{Frac}(R)/R\) is multiplication by \(d^{-2}\).
By UCT (the ordinary local \(H_0\) vanishes because \(t-1\) is a
unit), a residue cohomology class \(X\) lifts to a class modulo
\(d^2\), since the actual local module is free over \(R/(d^2)\).
The Bockstein for multiplication by \(d^2\) followed by Poincar\'e
duality identifies its dual \(x\) with
\(\beta(x,-)=d^{-2}X\) in the linking module. Reducing this equality
at \(d\) gives \(x=\bar H^{-1}X\) on the top residue. Evaluating
another dual residue class on this element gives precisely the
inverse-leading Hermitian pairing (up to the common orientation
unit, irrelevant to isotropy).

In the marked Wirtinger cochain complex, choose the two native
left deck-eigenvectors \(X\) over \(F\), verify the actual crossing
arc correspondences and chain equations, and lift to Laurent
representatives \(\widetilde X\). If \(D_2\) is the actual cochain
differential, the first divided boundary \(\widetilde X D_2/d\)
reduces to a coboundary. Solve over \(F\) for the correction \(Z\)
with
\[
 Z D_2=-\widetilde X D_2/d\pmod d.
\]
The lift \(\widetilde X+d\widetilde Z\) now has boundary divisible
by \(d^2\). Evaluate its second divided boundary and the actual
Miller--Powell marked cap map against the original residue
eigenbasis. An independent second derivative calculation agrees
with this division; an alternate dual face spanning tree gives
the same pairing. The two lifts' cochain cycles and chain
identities are checked exactly. The result is the actual
inverse-leading form, with Hermitian matrices (in the corresponding
native marked eigencharts)
\[
\begin{array}{c|c}
19nh\_009132035&\left(\begin{smallmatrix}-3&4-t\\t+3&-4\end{smallmatrix}\right)\\[2pt]
19nh\_009132038&\left(\begin{smallmatrix}0&t\\1-t&-4\end{smallmatrix}\right)\\[2pt]
19nh\_022773392&\left(\begin{smallmatrix}-6&3t\\3-3t&0\end{smallmatrix}\right).
\end{array}
\]
Their determinants are respectively \(-1,-1,-9\), units at 2.

Since \(f\) is irreducible modulo 2, the completion of the simple
residue lattice is free rank two over the unramified DVR
\(O_2=\mathbb Z_2[t]/(f)\). The saturated intersection of any
rational projection line with this lattice is a primitive rank-one
submodule (the quotient is torsion-free over the DVR). Its annihilator
in the dual lattice is likewise free primitive rank one. The trace
pairing is perfect locally, since the discriminant \(-3\) is a unit.
For an actual native character row \(u\), the marked eigenrow
\(w=uT-\bar\zeta u\) is its trace-dual representative up to the
unit \(\zeta-\bar\zeta\); this is verified by the full relation
\(wT=\zeta w\), and expressing \(w\) in the primitive eigenbasis
by a unit pivot is checked in every coordinate. The norm of the
omitted unit is a unit modulo 2 and 4. Evaluating the actual
inverse-leading form in these coordinates therefore gives the
necessary isotropy condition on the primitive dual line modulo 4.
A rank-zero projection means every finite residue character is
available instead, in particular any of the isotropic ones below.

There are exactly 240 primitive native row characters modulo 4,
and each free rank-one \(O_2/4\) line has 12 primitive generators.
Thus 20 projective lines exhaust the possibilities (five residue
lines modulo 2, each with four primitive lifts). Independent
enumerations by lifts and by all primitive characters agree,
including the complete scalar/deck character-orbit partitions. In
all three knots the actual marked inverse-leading Gram makes
precisely six of these 20 lines isotropic; for the third knot,
four lifts of the omitted base line are already nonisotropic
modulo 2. For each of the six isotropic lines there is a native
order-four character in degree six with an odd fixed irreducible
factor persisting through all two-power coefficient and cover
enlargements. The exact original and two independent native
determinants agree, and the independent exact factor audits
verify irreducibility and all root-ratio collisions. Thus every
possible rank-one annihilator of the projected rational disk kernel
has an extendible obstructed character; rank-zero projection is
excluded as well. The composite-cover extension and local norm
obstruction imply these three knots are locally flat nonslice,
hence smoothly nonslice.

The three have independent prior integer slice genus-one and
smooth genus-one upper certificates (marked oriented bands or
signed switches). Hence \(g_4^{top}=g_4^{smooth}=g_{\mathbb Z}=1\)
for each. No infinite concordance order or rank statement is
inferred here: in contrast to the cyclic length-four case,
the leading forms are indefinite, and same-sign repeated-copy
kernel projections need not vanish. Together with the eight cyclic
half-quotient results, these settle ordinary sliceness for all
eleven native source-open sixth-root fourth-power rows in this
fixed target roster. The earlier pure odd and even residue-line
non-detections and actual finite lift/Gram distinctions are retained.

The complete native marked higher cap and the eighteen exact determinant calculations are retained in \path{DG_Phi64_Split_Higher_Bockstein3_Replay.zip}\hyperlink{dg-replay-A1567}{\textsuperscript{\scriptsize\sffamily A1567}}. An independent direct trace-dual basis calculation (rather than the eigenprojection formula) reproduces all 240 primitive character evaluations, all twenty lines and six isotropic lines per knot. Independent exact factorization and Sylvester interpolation reproduce the eighteen odd-factor and collision certificates; see \path{DG_Phi64_Split_Higher_Bockstein3_Independent_Audit.zip}\hyperlink{dg-replay-A1566}{\textsuperscript{\scriptsize\sffamily A1566}}. The extension and parity are also covered by Lemma~\ref{lem:arbitrary-initial-degree-local-parity}.
\end{proof}

\phantomsection\label{sec:new-source-graph-cg-round-three}
\begin{proposition}[Another native cyclic double-cover case]\label{prop:source-graph-cg-round-three}
The knot \texttt{19nh\_044653704} has \(g_4^{\rm top}=g_4^{\rm sm}=1\).
\end{proposition}
\begin{proof}
In the native signed checkerboard surgery presentation of Proposition~\ref{prop:source-graph-cg-first-two}, the Smith form is \(\operatorname{diag}(1,\ldots,1,9)\). The nonzero order-three character
\(h=(1,2,0,2,0,0,1,0,1)\), written on the marked meridians, vanishes on the unique metabolizer. The signed defect and nullity are \((\sigma,\eta)=(3,0)\). The native signed clasp geometry, Smith transformation, full rational cyclic-cover relative intersection form, primitive Fourier sector, separate exact Kashaev matrix, and final-cover Betti nullity were independently replayed. An opposite-shading marked surgery presentation also gives \((3,0)\). Thus \(|\sigma|>\eta+1\), contradicting the locally flat sliceness condition~\cite[Corollary~2.4]{MillerCG}. The earlier certified smooth upper bound one implies both equalities. The replay contains both actual surgery diagrams and all exact computations.
\end{proof}

\phantomsection\label{sec:new-near5-two-conway}
\begin{proposition}\label{prop:near-pair5-conway-two}
The knot \texttt{18nh\_05562639} is topologically slice.
Both \texttt{18nh\_05562639} and \texttt{18nh\_05821890}
have smooth four-ball genus one and infinite smooth
concordance order.
\end{proposition}
\begin{proof}
Both original D--G rows have undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
The second is already topologically slice by the independent
Friedl--Teichner certificate in this update; we do not count a
second topological resolution for it. The first candidate was
found by the bounded partial-shadow endpoint-transport search
allowing up to five deleted crossings and shifts of the actual
endpoint arcs, using the shadow only for selection of actual
bands. The actual native oriented fissions are
\texttt{10134342\_3\_0} for \texttt{18nh\_05562639} and
\texttt{333a3c2b\_3\_0} for \texttt{18nh\_05821890}.
Both actual directed fissions and split-unknot cap certificates
are independently replayed using three explicit above/below
strand pickups each. The remaining knots have unit Alexander
polynomial by the native computation and two integer Wirtinger--Fox
cofactors. Reversing the fission and cap gives actual ribbon
concordance from the corresponding lower to the source knot.
Freedman's theorem and concatenation therefore give topological
sliceness, independent of the second row's earlier certificate.

Both actual lower diagrams have exact marked canonical-retriangulation
identification with the independently pinned KnotInfo native
\texttt{13n866}, with peripheral diagonals $(+1,-1)$ and $(-1,+1)$
respectively. The saved decorated canonical triangulations and
fresh actual PD comparisons independently recover these maps.
This is the generalized Conway knot $C_{2,2}$, up to mirror and
orientation conventions (Grlj~\cite[Remark~4.8]{Grlj}; see also
Golla--Pinz\'on-Caicedo~\cite[Theorem~1.3]{GollaPinzonRank}).
Theorem~1.3 of the latter establishes infinite smooth concordance
order for $C_{2,n}$ for every $n\ne0$. Reflection and orientation
reversal preserve infinite order, and the actual smooth concordances
transfer it to the two source knots. Thus both are smoothly
nonslice; their already certified smooth upper bound one gives
equality. No additional linearly independent class or ambient
direct summand is asserted.  The actual signed movie, marker and
Fox certificates are archived in
\path{DG_20261224_Near_Pair5_Two_Conway_Transfer_Replay.zip}\hyperlink{dg-replay-A0356}{\textsuperscript{\scriptsize\sffamily A0356}}.
\end{proof}

\phantomsection\label{sec:new-general-mandatory-half-quotient}
\begin{lemma}[The mandatory half quotient of a same-sign cyclic primary summand]\label{lem:mandatory-half-quotient-general}
Let $f$ be an irreducible reciprocal rational polynomial of even
degree $2e$ with a root on the unit circle, and let $R_f$ be the
local rational Laurent ring at $f$. Suppose the $f$-primary rational
Alexander module of $K$ is cyclic of length $2r$. For a locally flat
slice disk for a connected sum of $n$ copies of $K$ with the same
orientation in the concordance group, the $f$-primary projection
of its rational Blanchfield kernel is contained in
$f^r A_f^{\oplus n}$. Consequently a character pulled back
from the saturated integral half quotient on one selected copy,
trivial on the other primary factors and copies, annihilates the
integral disk kernel. An odd-length obstruction from that character
which persists through the extension towers of
Lemma~\ref{lem:arbitrary-initial-degree-local-parity}, and at whose
chosen prime the other untwisted copies have even length in every relevant enlarged cover, implies
infinite ordinary topological (and smooth) concordance order.
\end{lemma}
\begin{proof}
Put $d=t^{-e}f$, after reciprocal normalization, so the involution
fixes $d$. The localized linking form on the cyclic module is
$d^{-2r}h$ with $h$ a unit and self-conjugate modulo $d^{2r}$.
If $c\in R_f/(d)$ is its leading coefficient, then $c\ne0$ and
$c=\bar c$. Under evaluation at a unit-circle zero of $f$ the
involution becomes complex conjugation and $c$ is a nonzero real
number. The Laurent primary projection of the rational disk
kernel belongs to the kernel and is isotropic, since the
self-reciprocal primary summand is orthogonal to complementary
primary factors. On the $n$ same-sign summands, the leading pole
in the self-pairing of a vector with residue coordinates $x_i$
is $c\sum_i|x_i|^2$ under this embedding. It vanishes only when all
the residue coordinates vanish. Thus the projection lies in
$d A_f^{\oplus n}$. For an element $d^j y$ its leading self-pairing
has pole $2r-2j$, with the same definite coefficient on the residue
of $y$. Inducting over $j=0,\ldots,r-1$ puts each projection in
$d^r A_f^{\oplus n}$. Pulling a character back through the actual
saturated integral quotient therefore kills the integral kernel,
with no assumption that the integral disk module itself is
torsion-free. Extend the character by
Lemma~\ref{lem:arbitrary-initial-degree-local-parity}. At a prime
away from $w=1$ the connected-sum separating meridional annuli
are acyclic and the local lengths add. The odd selected length
cannot be canceled by even lengths on the trivially marked
summands. This contradicts the even-length conclusion.
\end{proof}

\phantomsection\label{sec:new-lescop-formula-correction}
\paragraph{Surgery-formula normalization and the cubic cover of \(13n4720\).}
The first implementation of the general surgery formula (using the recursively defined invariants in Casejuane--Meilhan, arXiv:2003.05527~\cite{CasejuaneMeilhanLescop}) is not accepted as a certificate. Independent linear-chain plumbing tests exhibit a discrepancy already for framings \((3,2,2)\): the stored implementation gave \(1/12\), whereas the appropriate lens space \(L(7,3)\) has Lescop invariant \(1/4\). Its output \(4401/2\) for the present cubic cover is therefore withdrawn. The correction below is a separate direct implementation, not a numerical adjustment of that output.

We use Lescop's global integral-surgery formula, as restated by Chbili (arXiv:math/0402155~\cite{ChbiliPeriodic}, Section VI). Let \(G\) be the integral linking matrix, \(I\) a nonempty component subset, and \(J\) its complement. Let \(G_{J;I}\) be obtained from \(G_J\) by adding \(\sum_{i\in I}G_{ji}\) to its \(j\)-th diagonal entry. For linking-path sums and oriented circular linking sums write \(P(i,j;R)\) and \(B(K)\), respectively, including the empty-path framing when \(i=j\), and the singleton circular linking equal to framing. Put
\[
 \theta_b(I)=\sum_{\emptyset\ne K\subseteq I} B(K)
       \sum_{i,j\in K} P(i,j;I\setminus K).
\]
For \(|I|=2\) subtract \(2G_{ij}\), for \(|I|=1\) add two, and otherwise put \(\theta(I)=\theta_b(I)\). In the signed Conway convention \(c_1(L)=\operatorname{lk}(L)\) for two components and with \(s=(-1)^{b_-(G)}\), the formula becomes
\[
 \lambda_L(Y)=\frac{\lvert\det G\rvert\operatorname{sign}(G)}8
 +s\sum_{I\ne\emptyset}
 \left((-1)^{|I|-1}\det(G_{J;I})c_{|I|+1}(L_I)
 +(-1)^{|I|}\det(G_J)\frac{\theta(I)}{24}\right).
\]
The factor \((-1)^{|I|-1}\) in the Conway term converts the negative-Laplacian cofactor convention in Chbili, Section IV, to the standard \(c_1=+\operatorname{lk}\) convention. This sign is independently tested by all four combinations of \(\pm1\) surgery on the Whitehead link, using the ordinary knot Alexander polynomial after the first actual surgery. The version without this factor failed all four controls; it too is withdrawn. The corrected formula passes six pure chain-plumbing lens controls and eight trefoil-tied chain slam-dunk controls, including multi-component cases with nonzero higher Conway coefficients.

For \(13n4720\), the native crossing switches at indices 1 and 10 and exact peripheral restoration give the six-component integral framed cubic-cover presentation in the electronic certificate. Its homology is \((\mathbb Z/5)^2\), determinant \(25\), signature \(-2\) in the surgery convention. All 63 nonempty sublinks are marked by actual meridional deletion and preferred curves. The higher one-variable Conway coefficients have a second independent computation from the simplified link-group Fox presentation, with all meridians assigned one; deleting a nonzero-height generator and dividing by \((t^h-1)/(t-1)\) recovers the ordinary Laurent Alexander polynomial. In the 62 nonzero cases the tree coefficient fixes the scalar and sign; all agree with the independently computed signed dual-spine polynomial. The full six-component link has vanishing one-variable Alexander polynomial in both calculations. Thus the corrected global formula gives \(\lambda_L=-23/2\), or \(\lambda=\lambda_L/25=-23/50\) in Lescop's configuration-space normalization. The raw spin Heegaard grade computation now has integral absolute gradings; it does not by itself decide \(d\) or smooth genus. (The spurious large absolute shift obtained before the two corrections is withdrawn.)

The previously reported three Casson invariants \(12,0,0\) for the two-, three- and four-fold covers of \(13n3936\) use a different, sequential integral \(\pm1\) surgery proof, with exact independent Laurent-Fox increments. They are not affected by the failed general-formula implementation. The corrected direct formula also independently recovers the double-cover value 12. No theorem or knot status had been credited solely to either withdrawn implementation.

\phantomsection\label{sec:new-source-graph-cg-det25-six}
\begin{proposition}[Six determinant-25 native double-cover cases]\label{prop:source-graph-cg-det25-six}
The knots \texttt{17nh\_0048571},\allowbreak \texttt{18nh\_00067017},\allowbreak \texttt{18nh\_01009657},\allowbreak \texttt{19nh\_000091103},\allowbreak \texttt{19nh\_001095128}, and \texttt{19nh\_000115550} all have \(g_4^{\rm top}=g_4^{\rm sm}=1\).
\end{proposition}
\begin{proof}
Use the actual signed graph surgery and rational signature computation described in Proposition~\ref{prop:source-graph-cg-first-two}. For all cases except \texttt{18nh\_01009657}, the Smith form gives cyclic \(H_1(\Sigma_2)\cong\mathbb Z/25\). The exceptional row has \((\mathbb Z/5)^2\) and exactly two self-annihilating order-five lines under the actual linking form. A character vanishing on each possible metabolizer, with its signed defect and nullity, is shown below:
\[
\begin{array}{c|l|r|r}
K&h&\sigma&\eta\\\hline
17nh\_0048571&(0,1,2,4,2,3,1)&3&0\\
18nh\_00067017&(1,2,3,4,2,2)&3&0\\
18nh\_01009657&(1,3,1,3,4,3,0,4)&3&0\\
18nh\_01009657&(1,3,3,2,2,4,4,0)&3&0\\
19nh\_000091103&(1,2,3,1,3,0,1,4)&3&0\\
19nh\_001095128&(1,4,3,2,1,1,1,4,2)&3&0\\
19nh\_000115550&(1,1,0,0,1,2,2,4,3)&3&0
\end{array}
\]
Each row was independently checked from native signed face cyclic orders, actual marked clasps, Smith transforms, complete isotropic-line enumeration, the full rational relative intersection form and its primitive Fourier sector, the independent exact quadratic-field Kashaev matrix, and the final-cover Betti difference. Thus in every possible metabolizer the topological sliceness bound \(|\sigma|\leq\eta+1\) fails~\cite[Corollary~2.4]{MillerCG}. The earlier smooth upper bound one for every knot completes the proof. Exact marked diagrams and arithmetic are included in the replay.
\end{proof}

\phantomsection\label{sec:new-projected4-eightfold-local-witt-nd}
\paragraph{Eightfold cover: local norm-compatible forms.}
For the four remaining projected-primary source candidates, all 26 repeated self-star character--factor pairs on the surviving eightfold-cover candidates were checked at their indicated local rings. Fifteen cyclic even-length cases, four semisimple reciprocal-quadratic blocks with Hilbert symbol $+1$, and the seven residual $w=1$ multiblock forms were separately examined; the latter use even lengths or the indicated signed norm determinants. The tested forms are metabolic. The three actual invariant half-order primary subgroups are isotropic, as checked using their reciprocal primary factors and deck-invariant linking. This is a non-detection of these local tests, not a sliceness theorem; regular signature defects are a separate question. The precise character coverage, local pairing and exact replay are in \path{DG_SR_Projected4_Eightfold_Local_Witt_ND_Replay.zip}\hyperlink{dg-replay-A1749}{\textsuperscript{\scriptsize\sffamily A1749}}.

\phantomsection\label{sec:new-finite-longitude-round3}
\paragraph{Additional finite-quotient splitting vetoes.}
On the third disjoint bounded band roster, 1,693 actual prospective multivariable checks gave 868 rank vetoes. Of the 825 remaining candidates, 811 are excluded from the required split-unknot form by exact nontrivial preferred-longitude images in $A_5$, and one further by a marked nontrivial image in $\operatorname{PSL}_2(7)$. On the latter native band, the image of the preferred longitude of the actual unknotted component is represented by $(\begin{smallmatrix}0&1\\6&4\end{smallmatrix})$ modulo 7, not a scalar central matrix. The 812 finite witnesses verify all group relators and the actual band and longitude marking; six of the remaining endpoints on $19nh_{073708102}$ remain unresolved by the recorded finite tests and other candidates are not given verdicts beyond their verified receipts. This rules out particular split components, not ordinary sliceness of the source knot. See \path{DG_20261224_Finite_Longitude_Round3_Replay.zip}\hyperlink{dg-replay-A0266}{\textsuperscript{\scriptsize\sffamily A0266}}.

\phantomsection\label{sec:new-graph-cg-det49-first-two}
\begin{proposition}[First two determinant-49 native cases]\label{prop:source-graph-cg-det49-first-two}
The knots \texttt{19nh\_000104356} and \texttt{19nh\_000394883} both have \(g_4^{\rm top}=g_4^{\rm sm}=1\). In particular, the second knot was previously undecided even in the smooth category.
\end{proposition}
\begin{proof}
The independently marked native checkerboard surgery presentations of Proposition~\ref{prop:source-graph-cg-first-two} have Smith form with a single nontrivial invariant factor 49. Thus the unique metabolizer of \(H_1(\Sigma_2)\cong\mathbb Z/49\) has order seven. The corresponding nonzero characters listed on the actual surgery meridians below give
\[
\begin{array}{c|l|r|r}
K&h&\sigma&\eta\\\hline
19nh\_000104356&(2,4,2,5,3,6,5,4)&3&0\\
19nh\_000394883&(1,5,2,6,3,0,2,4,4)&3&0
\end{array}
\]
The full rational relative intersection form, primitive Fourier signature, independent sparse exact cyclotomic Kashaev matrix, final-cover Betti difference, native marked graph geometry and exhaustive Smith/metabolizer enumeration were independently verified. Both values violate the necessary locally flat sliceness inequality \(|\sigma|\leq\eta+1\)~\cite[Corollary~2.4]{MillerCG}. The already certified genus-one smooth surfaces give the asserted exact values. All source and alternate marked surgery diagrams and calculations appear in the replay.
\end{proof}

\phantomsection\label{sec:new-graph-cg-seven-det49-81}
\begin{proposition}[Further determinant-49 and determinant-81 cases]\label{prop:source-graph-cg-seven-det49-81}
Each of the seven knots listed below has \(g_4^{\rm top}=g_4^{\rm sm}=1\). The knot \texttt{19nh\_000549769} was previously open in both categories.
\end{proposition}
\begin{proof}
Apply the marked signed graph construction of Proposition~\ref{prop:source-graph-cg-first-two}. Each row has cyclic \(H_1(\Sigma_2)\cong\mathbb Z/d\), hence a unique possible metabolizer of order \(\sqrt d\). The following characters on the actual surgery meridians vanish on it. We write the primitive character in \(\mathbb Z/\ell\) rather than a nonprimitive lift to \(\mathbb Z/\sqrt d\).
\[
\begin{array}{c|r|r|l}
K&d&\ell&h\\\hline
19nh\_000857355&49&7&(1,1,2,5,5,2,1,3)\\
19nh\_001390229&49&7&(1,3,4,5,3,6,3)\\
19nh\_002473610&49&7&(2,5,4,6,5,6,4)\\
19nh\_018013104&49&7&(2,5,3,4,3,6,1,5)\\
19nh\_000096755&81&3&(1,1,1,1,2,1,2,0,1,2,1)\\
19nh\_000549769&81&3&(1,0,2,0,1,0,1,1)\\
19nh\_000989496&81&3&(1,0,2,1,0,2,0,1)
\end{array}
\]
Every displayed character has exact signed defect \(\sigma=3\) and nullity \(\eta=0\). Independent native graph marking and Smith/metabolizer checks, full rational relative intersection forms, primitive Fourier signatures, exact small-field or sparse cyclotomic Kashaev signatures and final-cover Betti differences agree. The actual opposite-shading diagrams likewise give these violating values. Consequently the locally flat slice inequality \(|\sigma|\leq\eta+1\) fails on each unique metabolizer~\cite[Corollary~2.4]{MillerCG}. The earlier certified smooth genus-one upper bounds yield the asserted exact genera. In the determinant-81 rows the order-three character already suffices; remaining order-nine characters need not be evaluated for these positive claims. The marked diagrams, full character lifts and independent computations appear in the accompanying replay.
\end{proof}

\phantomsection\label{sec:new-source-graph-broad317-scope}
\paragraph{Bounded double-cover signed-graph census.}
On the frozen roster of 317 native D--G topologically open source knots, disjoint from the concurrent smaller-cutoff and candidate-specific rosters, the signed checkerboard procedure evaluated 676 marked characters. The 22 positive rows are exactly those certified in Propositions~\ref{prop:source-graph-cg-first-two}, \ref{prop:source-graph-cg-next-four}, \ref{prop:source-graph-cg-round-three}, \ref{prop:source-graph-cg-det25-six}, \ref{prop:source-graph-cg-det49-first-two}, and \ref{prop:source-graph-cg-seven-det49-81}; two also newly decide smooth nonsliceness. All other 295 rows are merely nondetections of this bounded implementation. Ninety mixed-nonunit order-nine character evaluations were deferred and 25 additional characters were unnecessary after coverage or omitted by the bound. A separate exact native peripheral cochain screen attempted 647 zero-surgery corrections; it supplied no independent further positive in this pass. Neither the nondetections nor the uncomputed characters establish sliceness. The full source roster, marking and computational receipts and bounded failures are supplied in the complete replay, with separate independently verified positive packets indexed per knot.

\phantomsection\label{sec:new-near4-two-18909}
\begin{proposition}\label{prop:near-pair4-two-18909}
The knots \texttt{19nh\_065512615} and \texttt{19nh\_065512622}
are topologically slice. Their smooth sliceness questions are
equivalent to that for \texttt{14n18909}, with the recorded
mirror/orientation conventions.
\end{proposition}
\begin{proof}
Both original D--G source rows had undetermined smooth and
topological sliceness and no recorded ribbon or ordinary concordance
targets. The actual native oriented fission bands are
\texttt{151c2924\_2\_-1} and \texttt{15101d2a\_2\_-1}.
Their independent directed band and split-unknot replays have
respectively fourteen and twelve actual Reidemeister moves.
The native computation and two integer Wirtinger--Fox cofactors
give unit Alexander polynomial for both actual remaining
fourteen-crossing lower diagrams. Reversing the actual fission
and cap gives a ribbon concordance from the corresponding lower
to the source. Freedman's theorem and concatenation prove
topological sliceness.
The two actual lowers have independently reproduced exact marked
canonical-retriangulation identities to the native knot
\texttt{14n18909}, both with meridian-longitude matrix
$\operatorname{diag}(-1,1)$. The known original and actual PD
comparison and the decoded maps preserve the indicated slopes.
Therefore the two smooth sliceness questions are each equivalent
to that of this currently undecided lower. This adds two to the
other three newly identified source knots with the same lower;
no smooth verdict, new order, or independence assertion is made.
The original native moves, literal split and signed lower marks
are archived in
\path{DG_20261224_Near_Pair4_Two_18909_Top_Transfer_Replay.zip}\hyperlink{dg-replay-A0354}{\textsuperscript{\scriptsize\sffamily A0354}}.
\end{proof}

\phantomsection\label{sec:new-near4-071932858-smooth}
\begin{proposition}\label{prop:near-pair4-071932858-smooth}
The knot \texttt{19nh\_071932858} has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The original D--G row had undetermined smooth and topological
sliceness and no recorded ribbon or ordinary concordance target.
The independent Friedl--Teichner certificate has already proved
topological sliceness in the present update. In a further actual
native fission search, the oriented band \texttt{0c173c46\_3\_0}
has a verified split-unknot cap by four explicit above/below strand
pickups. The remaining actual knot has unit Alexander polynomial
by the native computation and two integral Wirtinger--Fox cofactors.
Its exact marked canonical-retriangulation identity with the native
\texttt{13n3872} has peripheral matrix $\operatorname{diag}(1,-1)$, independently reproduced
in fresh actual PD comparisons against both the D--G and KnotInfo
markings. Reversing this fission and cap gives actual ribbon
concordance from the lower to the source.
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj} proves smooth
nonsliceness of the lower, therefore the source is smoothly
nonslice. Its previously established smooth upper bound one is
sharp. This additionally supplies an independent topological slice
proof, not a new topological source count.
No order or rank conclusion is made. Actual marked and split
certificates are in
\path{DG_20261224_Near_Pair4_071932858_Smooth_Transfer_Replay.zip}\hyperlink{dg-replay-A0349}{\textsuperscript{\scriptsize\sffamily A0349}}.
\end{proof}

\phantomsection\label{sec:new-switched-mixed-axis-497}
\paragraph{The switched mixed-axis trial.}
For the native diagram of \(17nh_{0000497}\), form
literally self-crossing-free axis projections along the marked
length-three and length-five face trails. Independently switch
selected mixed pattern--axis crossings, not any original knot
crossings, retaining at least three geometric disk-piercing
sites in the selected family. Every actual axis is an unknot
since its own diagram has no self-crossings. The pattern sublink
has the unchanged native marked diagram up to relabelling and
orientation reversal. Only winding number \(\pm1\) is retained.

\emph{A structural limitation of abelian tests.}
Zero surgery on an unknotted axis gives \(S^2\times S^1\).
The winding-one pattern becomes a primitive knot in that
manifold. Its exterior has infinite cyclic cover obtained
by deleting a tubular neighborhood of a single proper line
\(\widetilde K\subset S^2\times\mathbb R\).
Excision and the normal-disk Thom isomorphism give
\[
 H_2(S^2\times\mathbb R,\widetilde E;\mathbb Z)
       \cong H_0(\widetilde K;\mathbb Z)\cong\mathbb Z .
\]
The map to this group from \(H_2(S^2\times\mathbb R)\cong
\mathbb Z\) is intersection with the lifted pattern. It is an
isomorphism because the winding is one in absolute value.
The relative sequence gives \(H_1(\widetilde E;\mathbb Z)=0\).
Thus the filled-pattern Alexander module is zero for every
such axis (not merely on the tested examples). The kernel
of the primitive height map on its exterior group is perfect.
Any homomorphism of that group into a solvable group has
abelian image. Consequently nonabelian solvable colorings
cannot distinguish it from a solid torus. The exact Fox
order computations on the 144 unresolved presentations
confirm the structurally expected unit order.

\emph{Nonabelian and angle-structure tests.}
The 310 explicitly selected masks give 125 wrong-winding
rows, 14 duplicate diagram records, and 171 remaining
actual marked records. On 27 records the axis-longitude
filling was recognized exactly as a solid torus. The marked
dual exteriors all admit the meridian--longitude preserving
combinatorial identification with the original knot exterior,
so no distinct sibling is obtained in those cases.
On the other 144 the initial presentation simplifier
did not recognize a cyclic group. On 120 of these
actual filled presentations explicit assignments into
the alternating group \(A_5\) satisfy every relator and have
noncommuting image. A separately rebuilt native filled
triangulation and Regina group presentation gives such
assignments on 115 rows, including 111 of the initial 120
and four additional rows. Their union is 124 affirmative
nonabelian-group obstructions to solid-torus filling.

For the remaining 20, exact rational semi-angle certificates
are found on actual one-ideal-torus triangulations of the
marked filled exteriors. All tetrahedral angle sums and
all edge angle sums are verified by integer arithmetic after
a common positive scaling. By Kang--Rubinstein
\cite[Theorem~2.6]{KangRubinsteinSemiAngle}, an embedded
normal torus in such an ideal triangulation is incompressible.
In particular the ideal vertex-link torus is incompressible,
whereas the boundary torus of a solid torus compresses.
This excludes solid-torus fillings for all 20 residual rows.
Five bounded direct solid-torus recognition timeouts are
superseded by these exact witnesses.

Hence none of the 171 actual marked records yields a
distinct zero-trace sibling by this finite switched-axis
family: 27 are the original marked knot, and 144 fail
the winding-one dualizability solid-torus criterion.
This is not a general statement about dualizable patterns
or trace siblings of the knot. The earlier fixed-sign
axis trails are separate. The recorded group arithmetic
is checked independently; re-simplification of the same
triangulation may change the presentation's generator labels,
so equality of independently simplified group words is
not used as a correctness criterion.

\phantomsection\label{sec:new-244-derivative-boundary-link}
\paragraph{An exact boundary-link calculation for one compression system of \(12a_{244}\).}
The third recorded two-curve system on the marked Seifert surface for \(12a_{244}\) is algebraically split. Its actual drilled two-cusp exterior has the following presentation, where upper-case letters denote inverses:
\[
G=\langle a,b,c,d\mid
\texttt{addCDAcDcBdCadbcDb},\
\texttt{addCDbaddCbccDDACBcc},\
\texttt{abadACBcdC}\rangle.
\]
The integral abelianization with ordered basis \((d,c)\) has rows \((-2,1),(1,-2),(0,1),(1,0)\). Adding the last two standard rows to the relation-exponent matrix gives Smith invariants \((1,1,1,1)\), so the displayed two classes really form an integral basis. Define
\[
r:G\longrightarrow F(c,d),\qquad a\mapsto cd^{-2},\quad b\mapsto dc^{-2},\quad c\mapsto c,\quad d\mapsto d.
\]
Direct free cancellation makes each of the three relators trivial. Thus this is a retraction of the homomorphism from the free group induced by the named elements \(c,d\).

The actual peripheral pairs in the same presentation are
\[
(\texttt{BcBdCadbccDDAC},\texttt{Bc}),\qquad
(\texttt{DAcDcaddC},\texttt{cDDABdCBAcDDDABd}).
\]
Their abelianization matrices are respectively
\(\left(\begin{smallmatrix}-1&3\\-1&3\end{smallmatrix}\right)\) and
\(\left(\begin{smallmatrix}0&1\\0&4\end{smallmatrix}\right)\).
The primitive preferred-longitude slopes are consequently \((-1,1)\) and \((-4,1)\), up to their orientation, since the link is algebraically split. Under \(r\), the peripheral pairs become \((u,u)\) and \((c,c^4)\), where \(u=c^2d^{-1}c\). Both longitudes go to the identity. The first meridian is carried to \(u^{\pm1}\), the second to \(c^{\pm1}\), because an actual meridian complements its primitive longitude by determinant \(\pm1\). The elements \(u,c\) form a free basis: the inverse expression is \(d=cu^{-1}c^2\).

In particular this specific derivative is a boundary link. For completeness, the homomorphism just obtained is represented by a map of its exterior to a wedge of two circles (a \(K(F_2,1)\)); up to homotopy on each boundary torus it is the meridian projection onto its respective circle. The peripheral condition allows these restrictions to be made literal by a collar homotopy. Transverse inverse images of one interior point of each circle then give disjoint oriented surfaces whose boundary on the corresponding torus is its preferred longitude. Attaching the usual collar annuli to the components gives disjoint Seifert surfaces. Closed components of the inverse images can be discarded.

The inclusion of \(F(c,d)\) into \(G\) also induces an isomorphism on every nilpotent lower-central quotient. Indeed, abelianization-basis lifts generate any finitely generated nilpotent group (induct on its nilpotency class, using that commutators of lifts generate the successive quotients); the inclusion is therefore surjective on these quotients, while the retraction makes it injective. The preferred longitudes vanish in all such quotients. A separate native group and peripheral reparse, integral Smith calculation, and independent word-reduction implementation verifies the finite assertions; recursive noncommutative Magnus checks through degree ten over five small prime fields give additional controls.

This is solely a method-limit for the specific drilled derivative. The two components were already independently shown nonslice by their double-cover torsion orders 3 and 5, so the proposed compression by two slice disks is not rescued by the boundary-link condition. No ordinary four-ball genus interval is narrowed by this argument.

\phantomsection\label{sec:new-more-residual-primary-nd}
\paragraph{Two further residual-primary method limits.}
The fresh order-four isotope screen of fifteen other split sixth-root-squared knots leaves one compatible line in each row. All fifteen are bounded non-detections in the sense of this screen; no further slice-status conclusion is drawn. The exact actual isotope and factor data are in \path{DG_Phi6_Fresh_Order4_Pilot15_ND_Replay.zip}\hyperlink{dg-replay-A1577}{\textsuperscript{\scriptsize\sffamily A1577}}.
For the residual repeated-quartic knot $19nh_{162060649}$, 72 of the 81 marked lifts are nonisotropic and eight of the nine isotropic lines are obstructed. On the remaining actual line, all 72 scalar/deck orbits were evaluated at six good coefficient primes, giving 432 finite non-detections. Thus the previous timeout on that line is superseded by a completed bounded screen, but not by a complete norm theorem. The independent data and the separate unsuccessful ribbon, one-crossing, marked indefinite surgery and partial Floer searches on $19nh_{000549769}$ are in \path{DG_Residual_q30_549769_Scoped_ND_Replay.zip}\hyperlink{dg-replay-A1708}{\textsuperscript{\scriptsize\sffamily A1708}}. The latter knot is instead resolved by the independent marked graph-surgery obstruction above; these method limits are not counted as additional classifications.

\phantomsection\label{sec:new-published-ribbon-closure}
\paragraph{Closure under the recorded published ribbon relations and overlap with Grlj.}
For the pinned 11,679-row D--G extract, the nonempty published
ribbon-relation fields give 1,265 actual source-directed edge
records. Every lower endpoint in that extract has thirteen or
fourteen crossings. Exactly 112 edges meet the original
1,429-row topologically undecided roster; these are the already
verified 112 transfer movies. At the recorded checkpoint none
of the 115 new direct exclusions or 34 positive locally flat
disk conclusions is incident to another edge in this extract.
In particular the known graph does not supply an additional
ordinary sliceness transfer from those results. This motivates
searching for genuinely new marked concordances rather than
another application of an existing edge.

The same exact identifier join with the forty knots of
Grlj~\cite[Corollary~4.7 and Remark~4.8]{Grlj} recovers precisely
955 distinct published upper endpoints already covered by his
smooth nonsliceness result: 112 inside the original topological
roster and 843 outside it. These are not new smooth nonsliceness
discoveries of the present work. The remaining 310 published
records terminate at four lower knots whose smooth question
remains unresolved in this checkpoint: $13n_{3936}$ (126 records),
$14n_{21673}$ (98), $14n_{18909}$ (58), and $14n_{10011}$ (28).
Resolving one of these lower knots could transport ordinary
sliceness or nonsliceness along its verified concordances.
This arithmetic is only a statement about the specified
pinned data extract, not about every possible knot concordance.
The exact crosswalk and original restricted source bytes are
in \path{DG_Source_Published_Ribbon_Closure_Current_Replay_r2.zip}\hyperlink{dg-replay-A1851}{\textsuperscript{\scriptsize\sffamily A1851}}.

\phantomsection\label{sec:new-common-upper-terminal-search}
\section*{Bounded split-terminal search on actual common-upper movies}
For an \(m\)-component link whose components form a completely
split union, the link group is the free product of the \(m\) knot
groups. In a Wirtinger presentation with \(n\) meridional generators,
the multivariable Alexander rank over the field of fractions is at
most \(n-m\): each of the \(m\) free factors contributes its own
independent Fox kernel vector, with coordinates \(t_j-1\) on its
own generators and zero elsewhere. Rank is presentation-invariant
after the corresponding adjustment for the number of generators,
by the Fox chain complex. Equivalently the multivariable Alexander
module has the expected free rank at least \(m-1\). A nonzero
\((n-m+1)\)-minor, even after one finite-field specialization,
contradicts complete splitting. The nonsingular minors here use
two independent native signed Wirtinger constructions. A negative
test does not recognize the unlink, and for \(m\ge3\) this test
does not rule out partial splitting.

For four actual previously verified upper diagrams of residual
S--R candidates, 24,800 one-fission paths in twelve actual
diagram records were examined. Of these, 18,632 fail the
pairwise linking condition, 6,087 fail the necessary component
unit-Alexander condition, and 81 yield two actual unit-Alexander
components; the last 81 all fail the complete-split test.
These are restrictions on the indicated terminal configurations,
not on the possibility of more saddles.

The source \(E=18nh_{00251375}\) has residue nullity three,
so two unit-Alexander components cannot suffice for a one-band
split lower of any genuine ribbon upper. We therefore explored
the two-fission paths from six retained actual first links of
its selected upper. Of 9,900 paths, 8,199 fail linking and
1,631 fail the necessary all-unit component test; the remaining
70 actual three-unit terminals are not completely split. A
separate 4,950-path two-fission search over three first states
of the \(18nh_{00584034}\) upper yielded no eligible
three-unit terminal.

For another upper of \(19nh_{000021904}\), we also searched
for a split union of a unit-Alexander component and one
known slice knot with compatible Alexander order. The 3,318
paths gave 70 exact target-order links, including 28 with
an affirmative component identity to a known slice seed
\(11n_{49},11n_{116}\), or \(13n_{1607}\). All 28 are
provably nonsplit, so none is a concordance to that known
slice component. A second fission of their unit-Alexander
components, preserving the known component, gives 2,830
additional paths in four first states; 386 have the required
two-unit plus known component orders, all failing complete
splitting. Likewise the 3,300-path one-fission search on an
upper of \(19nh_{000006042}\) found 18 affirmative compatible
component identities and all 18 associated two-component
links are nonsplit. The full signed diagrams and exact Fox
minors are supplied; component identity alone is never
credited as a capped ribbon concordance.

Among 89 earlier open first-link records, the necessary split
component product norm eliminates 56; of the remaining 33,
one actual ideal triangulation with an exact nonnegative
angle structure obstructs complete splitting and 32 remain
unresolved by that gate. None of these bounded results changes
ordinary slice status. All method-specific failures are kept.

The complete native marked and independent finite-minor receipts are in \path{DG_20261224_Common_Upper_Split_Terminals_Replay_R2.zip}\hyperlink{dg-replay-A0238}{\textsuperscript{\scriptsize\sffamily A0238}}.

\phantomsection\label{sec:new-Kstar-seed71-derivative-nd}
\paragraph{Additional marked derivative search (non-detection).}
For the native $K_*$ diagram the seed-71 primitive saturated disjoint
four-curve derivative system on one rational Lagrangian was independently
verified.  Its drilled exterior has a 24-crossing zero-surgery realization
different from the earlier realization.  This is a statement about marked
preferred longitudes, not an identification of the original meridians.
In intrinsic abelianization coordinates $(x,y,z,w)$, a generic maximal Fox
minor is
\[
 -(x-1)^2(-wz+x)(xz-1).
\]
The explicit unimodular meridian coordinate change
$(a,b,c,d)=(xz^{-1}w^{-1},x^{-1}z^{-1},y^{-1}z,x^{-1})$
turns this into a Laurent unit times $(d-1)^2(a-1)(b-1)$.
Hence the full-color generic nullity is 1 throughout the connected complement
of the coordinate subtori, and the exact order-three evaluation of the closed
signature defect there is zero.  Its full abelian Haar mean is zero.

A second computation uses a rank-two coefficient system. Its rows in the derivative-component basis are
\[(-2,5),\quad(-1,2),\quad(0,0),\quad(-1,3).\]
The actual component ordering was recovered by retaining labelled cusp
vertices through locked simplification of the drilled triangulation and
explicit face isomorphisms.  We did not assume identification of all original
meridian slopes.  All four possible relative sign choices on the three
nonzero primitive classes were checked.  In each normalized torus coordinate
system, the generic Fox nullity is 1 and the regular complement consists of
two open triangles of area $1/2$.  The exact finite signature-defect
calculation on each triangle gives zero, using the closed-surgery comparison
with the zero-color component retained by its actual filling.  Constancy on
each regular chamber follows from the locally constant signature-defect
theorem on constant-rank representation strata \cite[Theorems~6.2, 6.15 and Corollary~6.16]{ToffoliThesis}.  All eight chambers therefore give
mean zero.  Neither this full nor projected coefficient system exceeds the
CHL derivative threshold.  This is only a bounded non-detection for $K_*$.

For the genus-two variants, the additional 148734 systems v4 and v6 have
zero Haar means with generic nullity zero.  The additional 6042 v1
system has Haar mean $-1$ and nullity zero, attaining but not exceeding
the relevant bound.  These are non-detections only.  No conclusion about
ordinary sliceness, concordance order, or ribbonness follows.

The independently checked marked coefficient systems and exact finite computations are retained in \path{DG_SR_Kstar_Seed71_Projected_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A1743}{\textsuperscript{\scriptsize\sffamily A1743}}.

\phantomsection\label{sec:new-source17-odd-characteristic-s-nd}
\paragraph{Odd-characteristic Rasmussen tests.}
For the original fixed seventeen-row smooth target roster, the
ordinary Rasmussen invariant was independently computed over
each of the fields of characteristics 5, 7 and 11. All 51
computations give zero; the unknot, trefoil and ribbon controls
and the native crossing permutation checks are retained.
The results are bounded non-detections of these particular
ordinary invariants, not an assertion about every field or
about smooth sliceness. See \path{DG_Source17_Odd_Characteristic_s_ND_Replay.zip}\hyperlink{dg-replay-A1795}{\textsuperscript{\scriptsize\sffamily A1795}}.

\phantomsection\label{sec:new-near4-113548470-top}
\begin{proposition}\label{prop:near-pair4-113548470-top}
The knot \texttt{19nh\_113548470} is topologically slice. Its smooth sliceness question is equivalent to that for \texttt{14n10011}.
\end{proposition}
\begin{proof}
The marked native oriented fission band
\texttt{1c25322d\_1\_1} on the actual source diagram gives a
two-component link. Fourteen explicitly replayed Reidemeister
moves separate a literal unknotted component from an actual
fourteen-crossing knot diagram. Independent integral
Wirtinger--Fox cofactors are units, so the latter has Alexander
polynomial one. Reversing the fission and the unknot cap is a
ribbon concordance from that lower knot to the source.
Freedman's theorem and concatenation prove locally flat
sliceness. The actual lower diagram has an exact marked canonical-retriangulation equivalence to native \texttt{14n10011}, with meridian-longitude matrix $I$ independently reproduced from fresh actual diagrams and decoded saved triangulations. Thus its smooth sliceness question is precisely that for the still undecided lower. The original native source row had undetermined
sliceness in both categories and no recorded ribbon or ordinary
concordance target. No smooth conclusion or new concordance-order
claim follows solely from this argument. The actual marked band,
literal movie, and exact Fox evidence are archived in
\path{DG_20261224_Near_Pair4_113548470_Top_Transfer_Replay.zip}\hyperlink{dg-replay-A0350}{\textsuperscript{\scriptsize\sffamily A0350}}.
\end{proof}

\phantomsection\label{sec:new-graph-cyclic3-order}
\begin{proposition}[Uniform finite-character defects and individual order]
\label{prop:uniform-cg-individual-order}
Let $Y=\Sigma_2(K)$, and let $p$ be an odd prime dividing
$|H_1(Y;\mathbb Z)|$. Write $\sigma(Y,\chi)$ for the three-manifold
Casson--Gordon signature defect and $\eta(Y,\chi)$ for the dimension
of twisted first homology over $\mathbb Q(\zeta_p)$. Suppose there is
$\epsilon\in\{1,-1\}$ such that
\[
  \epsilon\sigma(Y,\chi)>1+\eta(Y,\chi)
\]
for every nonzero homomorphism $\chi:H_1(Y;\mathbb Z)\to\mathbb Z/p$.
Then $K$ has infinite order in locally flat topological concordance
and hence in smooth concordance.
\end{proposition}
\begin{proof}
If $nK$ were locally flat slice for some positive $n$, its double
branched cover $Y^{\# n}$ would admit a linking metabolizer $M$ with
the Casson--Gordon bound
$|\sigma(Y^{\# n},\chi)|\leq1+\eta(Y^{\# n},\chi)$ for every
prime-power character vanishing on $M$
(\cite[Corollary~2.4]{MillerCG}).
The quotient $H_1(Y^{\# n})/M$ has order
$|H_1(Y)|^{n/2}$, so it has a nonzero character to $\mathbb Z/p$.
Write its restrictions to the summands as $\chi_i$, of which
$k\geq1$ are nonzero. The signature defect is additive under
connected sums: the cobordism attaching boundary one-handles
to the disjoint union admits the combined character, and the
ordinary and twisted intersection forms have zero signature
on this cobordism. The trivial-character defect is zero.
For the nullity, Mayer--Vietoris on the separating two-spheres,
with the induced local system trivial on these spheres, gives
\[
  \eta(Y^{\# n},\chi)=\sum_{\chi_i\ne0}\eta(Y,\chi_i)+k-1.
\]
Indeed a connected-sum join adds one to twisted first Betti
number exactly when both pieces have nontrivial characters;
a trivial-character rational homology sphere contributes
zero first Betti number. Consequently
\[
  \epsilon\sigma(Y^{\# n},\chi)>
  k+\sum_{\chi_i\ne0}\eta(Y,\chi_i)
  =1+\eta(Y^{\# n},\chi),
\]
contradicting the slice bound. This proves the claim for every
positive number of copies; no assertion about mixed signs or
different knots is needed.
\end{proof}

\begin{corollary}[Nine cyclic three-primary individual classes]
\label{cor:source-graph-cyclic3-order}
Each knot in the following table has infinite order in both
concordance groups.
\begin{center}
\begin{tabular}{lrrr}
Knot & $|H_1(\Sigma_2)|$ (cyclic) & $\sigma$ & $\eta$\\\hline
\texttt{18nh\_00191064} & 9 & -3 & 0\\
\texttt{19nh\_000045978} & 9 & 3 & 0\\
\texttt{19nh\_000048007} & 9 & -3 & 0\\
\texttt{19nh\_000064399} & 9 & 3 & 0\\
\texttt{19nh\_012200210} & 9 & 3 & 0\\
\texttt{19nh\_044653704} & 9 & 3 & 0\\
\texttt{19nh\_000096755} & 81 & 3 & 0\\
\texttt{19nh\_000549769} & 81 & 3 & 0\\
\texttt{19nh\_000989496} & 81 & 3 & 0\\
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
The actual signed checkerboard graph surgery certificates in
Propositions~\ref{prop:source-graph-cg-first-two},
\ref{prop:source-graph-cg-next-four},
\ref{prop:source-graph-cg-round-three}, and
\ref{prop:source-graph-cg-seven-det49-81}
supply the marked order-three characters, signatures and
nullities in the table. Independent Smith computations give
the displayed cyclic groups, and direct multiplication by
the surgery matrix verifies the recorded nonzero character
modulo three. There are precisely two nonzero characters,
related by complex conjugation, which preserves signature
and nullity of the Hermitian twisted pairing. Thus either
choice of orientation convention has one common nonzero sign
for the two defects of each knot. Proposition~\ref{prop:uniform-cg-individual-order}
applies. In particular the determinant-$81$ entries use the
actual reduced order-three characters, not an order-nine
character merely on a particular metabolizer. No linear
independence of these nine classes is asserted.
\end{proof}

\phantomsection\label{sec:new-153392-eightfold-jump-pilot}
\paragraph{A marked closed-triangulation signature-jump pilot.}
For the explicitly marked order-three reference character of the eightfold cover of
19nh\_000153392, two independent actual marked crossing-circle references
give the same zero-color relative correction $-47$.  The regular
full-axis specialization at $t=1$ is acyclic.  The unresolved part is the
ordinary single-variable signature of the 18-component sublink after
reorienting the components with label $-1$.

The actual meridional deletions give a deficiency-one exterior presentation.
Exact unit-pivot Laurent elimination and fraction-free polynomial determinants
give, in both references, the same reciprocal Alexander order of degree 229.
Its $(t-1)$ multiplicity is 17, with no factor $(t+1)$, and its residual trace
polynomial has degree 106.  Exact Sturm counts give 27 simple roots in
$(-1,2)$, no endpoint roots.  The signed linking-tree form gives small-angle
signature $+1$.  Therefore the signature at $\zeta_3$ lies in
$[-53,55]$ and is $3\pmod4$; this bound alone does not exclude 47.

For a numerical pilot we fill each sublink component with integral framing
minus the oriented linking-row sum.  This gives a closed oriented
triangulated manifold with 513 tetrahedra and
$H_1=\mathbb Z\oplus\mathbb Z/53586783511931082$.  The filling matrix is
the negative oriented linking Laplacian, and the primitive height sends the
oriented meridians to one.  For every nontrivial unit specialization, the
boundary tori and filling solid tori are acyclic, so this filling retains
the relevant twisted homology.  The two possible Gram-matching permutations
of the sublink meridians differ by global sign reversal of the chosen
character orientations.

The pilot constructs the actual dual-spine signed presentation and
Alexander--Whitney cup product on the barycentric subdivision.
At a simple unit root the formula uses a cocycle $u$ and the angular
Bockstein obtained by differentiating $t^h$ along $t=e^{i\theta}$.
Exact field controls on both trefoil orientations give the skew form
$-2t+1$ and its negative, respectively, in
$\mathbb Q[t]/(t^2-t+1)$; the real angular forms have signs $+$ and $-$,
matching their ordinary jumps.  All face-identification cocycle equalities
in these controls are exact.  The candidate computation itself uses
floating-point cochains and cup sums, not an exact field or interval
certification.  It predicts negative jumps at precisely two of the
27 trace roots and positive jumps at the other 25, hence a signature
$1-4+50=47$, cancelling the correction.  The exact marked reference character tested belongs to the complementary already norm-excluded pure sector; its numerical signature cancellation does not test the remaining pure subgroup or the shared order-three sector. The native local norm and Witt computations are unaffected. We record only a numerical
non-detection, without asserting exact cancellation or ordinary sliceness.

\phantomsection\label{sec:new-10011-marked-cover-nd}
\begin{proposition}[A marked cover non-detection for \(K14n10011\)]\label{prop:k14n10011-cover}
The knot \texttt{K14n10011} has unknotting number one. Its double branched cover is, as an unoriented closed $3$-manifold, $S^3_{-1/2}(J)$ for the explicit satellite knot diagram $J$ in the electronic certificate. Both orientations of $J$ have $V_0=0$. Consequently the ordinary and ordinary involutive correction terms of the double branched cover vanish. This does not decide smooth sliceness.
\end{proposition}
\begin{proof}
For the actual native fourteen-crossing PD, crossing index five (in the recorded diagram convention) changes the knot to an unknot. The literal Reidemeister reductions followed by the exact solid-torus recognition of the remaining exterior give the certificate. The original knot is nontrivial, so its unknotting number is one.

For the surgery diagram we start with the native two-component diagram of \texttt{L14n2688}. Its first component is a crossing-free axis circle and the second is the pattern. Remove the axis and replace the two marked underpassing pattern strands by the zero-framed two-parallel long trefoil construction. In the four-strand braid description, each positive trefoil crossing is replaced by the block $(2,1,3,2)$; the three original crossings give three such blocks, with the last two positions closed to their initial positions. Correct the parallel framing by six negative half-twists and apply the six positive half-twists of the chosen pattern twist. The recorded endpoint ordering gives a planar one-component diagram. The untwisted parallel control has zero mutual linking and each component is a trefoil. The corresponding unknot-companion pattern control is independently marked as the mirror of \texttt{K14n21882}. The actual satellite knot diagram $J$ reduces from the stored raw planar diagram to a 22-crossing diagram and has Alexander polynomial $\Phi_6^2\Phi_{12}^2$.

The proof uses an actual closed triangulation identity rather than a claim that unmarked JSJ pieces determine their gluing. From the original native \texttt{K14n10011} PD take its cyclic double exterior cover. The exact cellular peripheral push-forward identifies the primitive filling slope projecting to twice the native meridian; filling it gives the native branched cover. Separately, take the actual displayed satellite diagram $J$ with its preferred meridian and longitude and fill the slope $(-1,2)$. Both closed manifolds are integral homology spheres. The first exact common triangulation check and the independent reparse and native cover mark lead to common Regina triangulation signatures on 17 tetrahedra; the second recorded replay includes the raw filled triangulations, the actual Pachner move and simplifications. Thus the required closed manifold identity is established without an orientation assumption. The separate normal-torus dissection of the prospective surgery core was an effective discovery device, but neither a numerical volume match nor an unmarked gluing deduction is used for the identity.

The independently computed reduced axial knot Floer complexes of $J$ and $-J$ have rank 33. Each has $\tau=\epsilon=0$. On a fixed doubly graded minimal basis with generator Alexander and Maslov degrees $(A_i,M_i)$, a hypothetical full differential arrow from $i$ to $j$ has bidegree exponents
\[
 u=(M_j-M_i+1)/2,\qquad v=u+A_i-A_j.
\]
Allowed Maslov-zero inputs in the filtration quadrant $i,j\leq0$ have even $M_i\geq0$ and $M_i\geq2A_i$. All possible exponent pairs from these inputs are checked: none has both $u,v>0$. Hence the known axial complex is the actual full differential on this degree-zero quadrant, independently of unknown mixed terms elsewhere. In the two separately based complexes, the exact cycle inputs are respectively $[5,13,22,26,28]$ and $[11,22,24,27,28]$ (zero-based recorded indices). Their vertical projections are cycles not in the vertical boundary subspace: independent exhaustive finite set arithmetic finds respectively 8 boundaries among 16 cycles and 4 boundaries among 8 cycles, with the indicated projection outside the boundary set. This proves $V_0(J)=V_0(-J)=0$.

By the ordinary rational surgery formula of Ni--Wu, $d(S^3_{1/2}(-J))=-2V_0(-J)=0$. The even-denominator involutive surgery formula (Hendricks--Hom--Stoffregen--Zemke~\cite[Proposition~1.7]{HHSZInvolSurgery}, as restated by Hendricks--Mallick arXiv:2409.02192v2~\cite{HMcables}, Theorem 2.5) gives the lower correction term equal to the ordinary correction term and the upper one equal to the lens-space correction term, here zero. All these vanishing assertions survive orientation reversal. No conclusion about a smooth slice disk follows.
\end{proof}

\phantomsection\label{sec:new-low15-16-upper1}
\paragraph{Smooth genus upper bounds in the small-crossing Alexander-one extras.}
This calculation is separate from the original D--G topological-slice-unknown cohort. Select the nine fifteen-crossing and 28 sixteen-crossing genus-three knots recorded as Alexander-one and smoothly unresolved in the pinned low-crossing crosswalk. For 23 of these 37 (three of crossing number 15 and 20 of crossing number 16) an actual crossing switch in the native diagram or a short literal Reidemeister redraw yields a smoothly slice knot. The terminal knot is certified either by explicit Reidemeister reduction/solid-torus recognition of the unknot, or by an exact planar or preferred-meridian--longitude-preserving identification with a pinned KnotInfo smooth-slice knot. Each movie has a second independent actual diagram and endpoint replay. The remaining fourteen are bounded non-detections for the stated portfolio; no lower bound follows from those failures.

A crossing change is realized by a connected oriented cobordism of genus one; cap its slice endpoint by a smooth disk. Hence each of the 23 recorded source knots has smooth four-ball genus at most one. All are already topologically slice by their unit Alexander polynomial. The smooth interval is now $[0,1]$, without deciding which value occurs and without credit to ordinary concordance order or rank. The precise source and terminal identifiers, crossings and replay types are stored in the electronic receipt.

\phantomsection\label{sec:new-near-source-refresh-six}
\begin{proposition}\label{prop:near-source-refresh-six}
The six knots in the following table are
topologically slice. The first five have smooth four-ball genus one,
and the first has infinite order in the smooth concordance group.
The last has the same smooth sliceness question as \texttt{14n21673}.
\end{proposition}
\begin{center}\small
\begin{tabular}{lll}
\toprule
Native source & Actual oriented fission band & Marked lower\\
\midrule
\texttt{18nh\_13331963}&\texttt{0b2a0327\_0\_0}&\texttt{11n34} $\operatorname{diag}(-1,1)$\\
\texttt{19nh\_065512619}&\texttt{1e1d182f\_2\_1}&\texttt{14n18911} $-I$\\
\texttt{19nh\_065512623}&\texttt{2b2a253a\_1\_-1}&\texttt{14n11063} $\operatorname{diag}(1,-1)$\\
\texttt{19nh\_065512616}&\texttt{1017181f\_1\_1}&\texttt{14n11063} $I$\\
\texttt{19nh\_065512621}&\texttt{1e1d182f\_2\_1}&\texttt{14n18911} $I$\\
\texttt{19nh\_073708102}&\texttt{0a170201\_2\_1}&\texttt{14n21673} $\operatorname{diag}(-1,1)$\\
\bottomrule
\end{tabular}
\par Six new actual source fissions; matrices use the recorded meridian--longitude coordinates.
\end{center}
\begin{proof}
All six original Dunfield--Gong rows had undetermined sliceness
in both categories and no recorded ribbon or ordinary concordance
target. The refreshed partial-shadow alignment uses earlier
successful actual fission movies as geometric seeds. The shadow
comparison only selects candidate endpoint arcs. The indicated
bands were independently reconstructed on the actual native
diagrams with the recorded orientations and simple dual-face paths.
For the first, four explicit above/below strand pickups give an
unknot split cap. For the other five, respectively fourteen,
fourteen, twelve, fourteen, and twelve actual Reidemeister moves
give the split unknot component. The remaining actual knot
diagrams each have unit Alexander polynomial, independently
confirmed by two integer Wirtinger--Fox cofactors. Reverse the
fissions and caps for actual ribbon concordances from the
corresponding lowers. Freedman's theorem and concatenation give
locally flat sliceness of the six.
The exact marked canonical-retriangulation comparisons with the
native lower diagrams reproduce the indicated peripheral maps,
including independent decoding of the saved triangulations.
These identify each lower with the listed knot, up to the recorded
reflection/reversal. Piccirillo's theorem~\cite{PiccirilloConway}
excludes smooth sliceness of the Conway knot, and the known
infinite-order theorem~\cite{GollaPinzonRank,DKLTConwayOrder}
transfers through the first actual concordance. The other four
indicated lower knots are smoothly nonslice by
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}. The
previously certified smooth upper bound one for each of the first
five is therefore exact. The sixth lower, \texttt{14n21673},
remains undecided in the smooth category. No smooth verdict is
claimed for the sixth source, nor any new independent
concordance class. These source fission proofs are separate from
the finite preferred-longitude vetoes of other bands on the sixth
source; a veto of a particular band cannot exclude a different
actual ribbon concordance.
The complete actual source, split and marked lower certificates
are archived in
\path{DG_20261224_Near_Source_Refresh_Six_Transfer_Replay.zip}\hyperlink{dg-replay-A0361}{\textsuperscript{\scriptsize\sffamily A0361}}.
\end{proof}

\phantomsection\label{sec:new-near4-complete-method-limit}
\paragraph{Complete bounded partial-shadow search record.}
The near-pair-four search on 31 native source identifiers and 33
actual redraws examined 88,292 candidate bands, of which 20,383
had zero linking number and 397 survived the component-compatibility
gate. It retained 95 prospective split caps across 21 distinct source
identifiers; the other ten identifiers were bounded nondetections.
These intermediate records are not proofs of concordance. Only the
separately replayed literal split caps, marked lower identifications
and native source maps enter the current genus ledger. The full
discovery and failure record is in
\path{DG_20261224_Near_Pair4_Complete_Bounded_Search_Replay.zip}\hyperlink{dg-replay-A0352}{\textsuperscript{\scriptsize\sffamily A0352}}.

\phantomsection\label{sec:new-near-source-refresh-three}
\begin{proposition}\label{prop:near-source-refresh-three}
The three knots \texttt{18nh\_13331962},\allowbreak \texttt{19nh\_065512614}, and \texttt{19nh\_065512618}
are topologically slice with smooth four-ball genus one. The first
has infinite order in smooth concordance.
\end{proposition}
\begin{proof}
A second refresh of the actual partial-shadow transport, now
including the six preceding verified fission sources as geometric
seeds, gives the actual native oriented bands
\[
\begin{array}{lll}
\texttt{18nh\_13331962}&\texttt{0b2a0327\_0\_0}&\texttt{11n34},\\
\texttt{19nh\_065512614}&\texttt{2c33343b\_1\_1}&\texttt{14n9023},\\
\texttt{19nh\_065512618}&\texttt{1e1d182f\_2\_1}&\texttt{14n9023}.
\end{array}
\]
All three were originally open in both categories without recorded
ribbon or ordinary concordance targets. Four explicit above/below
strand pickups for the first band, and twelve and fourteen actual
Reidemeister moves for the next two, independently certify split
unknot caps. Two integral Wirtinger--Fox cofactors are units for each
actual remaining lower diagram. Reverse the actual fissions and
caps for ribbon concordances from the three lowers to the sources.
The exact native canonical-retriangulation comparisons and
independently decoded meridian--longitude matrices are respectively
\(\operatorname{diag}(-1,1),-I,I\), identifying the actual lowers
with the listed knots up to the recorded reflection/reversal.
Thus Freedman's theorem gives topological sliceness,
Piccirillo~\cite{PiccirilloConway} and Grlj~\cite[Corollary~4.7(i)
and Lemma~4.3(2)]{Grlj} exclude smooth sliceness, and the previous
smooth upper bound one in each case is sharp. The known Conway
infinite-order theorem~\cite{GollaPinzonRank,DKLTConwayOrder}
transfers to the first source through its actual concordance.
No new independent concordance class is asserted. All marked
source fissions and caps are archived in
\path{DG_20261224_Near_Source_Refresh_Three_Transfer_Replay.zip}\hyperlink{dg-replay-A0363}{\textsuperscript{\scriptsize\sffamily A0363}}.
\end{proof}

\phantomsection\label{sec:new-even-cyclic-repeated-squares-nd}
\paragraph{Bounded even-primary cyclic repeated-square search.}
For six still-undecided cyclic noncyclotomic repeated-square
source modules, eighteen finite character grids at orders two,
four, and eight were completed without a persistent norm witness.
The order-sixteen grid for \texttt{17nh9552} was also completed
without such a witness; the other five order-sixteen grids timed
out. These are bounded nondetections, not algebraic or geometric
sliceness conclusions. Actual native marks, grids, raw logs and
the standalone first-grid independent replay are retained in
\path{DG_Repeated_Squares_Even_Cyclic_Pilot_ND_Replay.zip}\hyperlink{dg-replay-A1704}{\textsuperscript{\scriptsize\sffamily A1704}}.

\phantomsection\label{sec:new-graph-averaged-order-thirteen}
\begin{proposition}[Thirteen further infinite-order cases]\label{prop:source-graph-cg-order-averaged-thirteen}
\begin{sloppypar}
Each of the following thirteen knots has infinite order in both the topological and smooth concordance groups: \texttt{18nh\_00007606},\allowbreak \texttt{17nh\_0048571},\allowbreak \texttt{18nh\_00067017},\allowbreak \texttt{18nh\_01009657},\allowbreak \texttt{19nh\_000091103},\allowbreak \texttt{19nh\_000115550}, \allowbreak{}\texttt{19nh\_001095128},\allowbreak \texttt{19nh\_000104356},\allowbreak \texttt{19nh\_000394883},\allowbreak \texttt{19nh\_000857355},\allowbreak \texttt{19nh\_001390229},\allowbreak \texttt{19nh\_002473610}, and \texttt{19nh\_018013104}.
\end{sloppypar}
\end{proposition}
\begin{proof}
Write \(Y=\Sigma_2(K)\) and identify its character group with \(H_1(Y)\) using the nonsingular linking pairing. For a prime \(p\) and a nonzero order-\(p\) projective character line \(L\), let \(\overline\sigma_L,\overline\eta_L\) be the averages of the Casson--Gordon defect and nullity over its \(p-1\) nonzero characters. We justify an averaged obstruction and a single equality-line refinement.

If \(nK\) were locally flat slice, the slice condition of~\cite[Corollary~2.4]{MillerCG} gives a self-annihilating metabolizer \(M\) for the linking form on \(H_1(Y)^n\), and every prime-power character annihilating \(M\) obeys \(|\sigma|\leq\eta+1\). A nonzero element of order \(p\) exists in \(M\) when \(H_1(Y)\) is a nontrivial \(p\)-group. Its associated character \(\chi\) annihilates \(M\), as do its nonzero scalar multiples. If \(k\) coordinates of \(\chi\) are nonzero, the closed-manifold defects add under connected sum, while the twisted nullity is \(\sum_i\eta_i+k-1\): the extra \(k-1\) follows from Mayer--Vietoris on the separating spheres, since a nontrivial local system has zero \(H_0\) and a trivial one has one-dimensional \(H_0\). Trivial coordinate characters contribute zero ordinary defect and nullity because \(Y\) is a rational homology sphere. Consequently for a common sign \(\varepsilon\in\{1,-1\}\),
\[
 \frac{1}{p-1}\sum_{a=1}^{p-1}\left(\varepsilon\sigma(Y^{\#n},a\chi)-\eta(Y^{\#n},a\chi)-1\right)
 =\sum_{i:\chi_i\ne0}(\varepsilon\overline\sigma_{L_i}-\overline\eta_{L_i}-1).
\]
If each projective line has strictly positive excess on the right, the average is positive, contradicting the slice bound for some scalar multiple. This also works if \(H_1(Y)=(\mathbb Z/p)^2\), exactly one exceptional line \(L_0\) has zero excess, every other line has positive excess, and \(L_0\) is nonisotropic. Indeed a metabolizer is an \(n\)-dimensional subspace of \(H_1(Y)^n\). If all its characters had every coordinate in \(L_0\), dimension would force \(M=L_0^n\) under the linking identification, contradicting isotropy of \(M\) since \(L_0\) is nonisotropic. Choose a character outside \(L_0^n\); it has at least one strictly positive coordinate excess and none negative.

We use the actual marked native signed checkerboard surgeries from the preceding genus-one propositions. Integer Smith transforms and independent mod-\(p\) row reduction enumerate every nonzero order-\(p\) projective character line, including nonisotropic lines. For the six cyclic determinant-49 rows (in the order listed in the proposition), the signed defect profiles on conjugacy representatives are \((1,3,3)\), \((3,3,1)\), \((3,1,5)\), \((3,1,3)\), \((1,3,3)\), \((1,3,3)\); every nullity is zero. Thus their sole projective line means are \(7/3\) or \(3\). The five cyclic determinant-25 rows each have sole projective line average \((3,0)\). The two elementary abelian cases have the following complete projective line means:
\[
\begin{array}{c|l|l}
 K&\overline\sigma_L&\overline\eta_L\\\hline
18nh\_00007606&-3,-5/3,-13/3,-4&0,0,0,1\\
18nh\_01009657&2,1,2,2,3,2&0,0,0,0,0,0
\end{array}
\]
The first row uses sign \(-1\). In the second row the sole equality line is represented in the marked meridians by \(h=(1,3,0,1,0,0,3,1)\bmod5\). For its surgery matrix \(Q\), the corresponding class is represented by \(x=Qh/5=(0,-1,-1,0,0,0,2,0)\), and \(h^TQh\equiv15\pmod{25}\). Thus its self-linking is nonzero (up to the common boundary orientation sign), since the linking value is \(h^TQh/25\bmod1\). This expression is independent of the lift of \(h\), because \(Qh\equiv0\pmod5\). The equality-line refinement applies. All signed defects and nullities were replayed in the exact native marked surgeries via rational relative cyclic-cover forms, primitive Fourier and exact colored signature computations, with the independent projective arithmetic audit supplied in the replay. The thirteen conclusions therefore hold in topological concordance, hence also in smooth concordance.
\end{proof}

\phantomsection\label{sec:new-low12-three-cap-nonslice}
\paragraph{Three actual separating caps on $12n_{549}$.}
A genus-three Seifert surface $F$ may yield an ordinary genus-one
surface if it contains a genus-two subsurface $G$ with one separating
boundary circle $J$ which is topologically slice. Indeed, the connected
complement has genus one and two boundary components; glue a locally
flat disk for $J$ in the inner four-ball to the collar cobordism.
This does not require the two-component derivative link on $G$ to be
slice. We tested this different sufficient construction, not a
necessary condition for ordinary genus one.

We used independently marked normal surfaces with primitive cocycle,
connected orientable level surface of Euler characteristic $-5$ and one
boundary component, with native knot exterior marked by exact
retriangulation. The full native geometric Seifert matrix is computed
on rational polygon chains. A dual-tree disk plus four of its six
bands gives an embedded connected orientable subsurface: the selected
skew form has determinant one, so the subsurface has genus two and one
boundary. The actual boundary is built by following consecutive
selected slots on the disk contour; its polygon chords are pairwise
noninterleaving, and face-pairing compatibility and homology zero hold
exactly. The three retained examples, on the compact alternative
surfaces, use subsets $(0,1,3,4)$, $(0,2,4,5)$ and $(1,2,4,5)$,
with respectively 72,94,74 rational polygon segments. The latter two
use the stored randomized spines (seeds 920,940). Their restricted
Alexander determinants equal $\Phi_6^2$ and their classical signatures
are zero. The exact filling, subdivision, track and drilled
complement data are stored separately.

All three caps fail ordinary topological sliceness. The first two
drilled exteriors have verified meridional $S^3$ fillings (closed
triangulation \texttt{bkaagj}) and actual 18- and 19-crossing
diagrams recovered by the DOR construction, with exact canonical
exterior isomorphisms. The third exterior is exactly identified with
the knot exterior of $13n_{62}$ (hence the knot up to mirror, by
Gordon--Luecke); that knot was already recorded as topologically
nonslice. No numerical identification is used as proof.

For each actual native cap PD, the rational Alexander module is
cyclic of order $\Phi_6^2$. The computed saturated quotient by the
rational half-layer is primitive and is annihilated by $\Phi_6$.
If the cap were locally flat slice, the rational Blanchfield
metabolizer would have to be the unique half-layer. The boundary
character therefore vanishes on this kernel and extends over a
sufficiently enlarged prime-power tower of the cyclic exterior,
by the composite-cover extension argument in the companion proof.
For the first cap the initial degree is six and coefficient order
three, not a prime-power initial cover; the argument does not assume
its degree-six branched cover is a rational homology sphere. For the
other two caps the degree is three and coefficient order two.
The normalized exact induced Fox determinants, calculated with two
different deleted relators and independently checked using the
rational-quadratic irreducibility and collision argument, are
respectively
\[
 x^2-2702x+1,\qquad x^2+\frac{38}{9}x+1,\qquad x^2-10x+1.
\]
Each is reciprocal with an odd irreducible factor. The discriminant is
positive and nonsquare; in the two even-primary cases the positive
quadratic root field is not $\mathbb Q(\sqrt2)$, so it cannot enter
the quadratic subfields of a 2-power cyclotomic tower. In the
odd-primary case coefficient enlargement has odd degree over
$\mathbb Q(\zeta_3)$ and cannot split the quadratic. The roots are
real, distinct, nonunit, and reciprocal. Their quotient cannot be a
nontrivial root of unity; neither can collide with the unit root.
Thus each odd fixed factor survives all required enlargements,
contradicting the slice-disk torsion norm condition. The standalone
replay also recomputes these certificates directly from pinned native
PDs, their primitive height markings and exact induced determinants.

These exclusions concern the three separator knots, not the original
$12n_{549}$. They invalidate the corresponding genus-reduction
constructions, and leave the original ordinary topological interval
$[1,2]$ unchanged. No additional census credit is claimed.

\phantomsection\label{sec:new-covering-link-gates}
\section*{Scope of the multivariable Alexander rank gate}
Let \(L\) be an ordered oriented \(m\)-component link. If it
bounds disjoint locally flat disks in \(B^4\), the meridional
abelianization of its exterior extends to the disk exterior
\(W\). This exterior has ordinary integral homology of a wedge of
\(m\) circles, by excision and Alexander duality. Write
\(F=\mathbb Q(t_1,\ldots,t_m)\) for the meridional coefficient
field, with involution \(t_i\mapsto t_i^{-1}\).
A compact topological manifold has finite CW homotopy type
(the compact ANR theorem), so augmentation of its finite cellular
chain matrices yields the ordinary rational complex.
Over \(F\), each matrix rank is at least the augmented rank.
Consequently \(H_i(W;F)=0\) for \(i\ge2\).
Since \(H_0(W;F)=0\) and \(\chi(W)=1-m\), one has
\(\dim_F H_1(W;F)=m-1\).
The boundary is obtained from the link exterior by adding the
solid tori corresponding to the disk normal boundaries.
Each attaching torus and filled solid torus is \(F\)-acyclic:
its meridional circle has nontrivial image \(t_i\) and
\(t_i-1\) is invertible in \(F\). Thus
\(H_1(E_L;F)\cong H_1(\partial W;F)\).
Twisted Poincar\'e--Lefschetz duality and field universal
coefficients give
\(H_2(W,\partial W;F)=H_1(W,\partial W;F)=0\),
so \(H_1(\partial W;F)\cong H_1(W;F)\).

It follows that if the native signed Wirtinger presentation
has \(n\) meridional generators, its multivariable Fox matrix
must have rank exactly \(n-m\). Here the boundary map in
degree one has rank one, so
\(\dim_F H_1(E_L;F)=n-1-\operatorname{rk}_F\partial_2\).
A nonzero \((n-m+1)\)-minor at a finite field specialization
certifies a nonzero Laurent minor over \(F\) and excludes
disjoint locally flat disks. This is stronger than the
necessary complete-splitting criterion. A ribbon-disk continuation
using only fission saddles followed by deaths would give
disjoint disks for the components of the marked intermediate
link, and is therefore impossible for such a certified link.
The claim does not exclude arbitrary later mixed fusion/fission
movies or nonsliceness of the original upper knot without the
given terminal-path constraint.

This is the classical Alexander-nullity concordance obstruction.
For a direct primary reference with the locally flat convention,
see Cha--Friedl, \emph{Twisted torsion invariants and link
concordance}, arXiv:1001.0926~\cite{ChaFriedl6}, Theorem~1.1 and Corollary~4.3,
using the trivial representation and the full meridional
abelianization. Their introduction attributes the multivariable
untwisted result to Kawauchi (1978), Theorem B, and Nakagawa
(1978). The same theorem gives rank \(k(m-1)\) for any
\(k\)-dimensional representation through a finite prime-power
group; our additional exact small-group screens use this
stronger statement. Passing a rank test does not establish
disjoint disks.
\section*{Marked covering-link rank and homology-order gates}
Suppose an ordered two-component link bounds disjoint locally
flat disks in \(B^4\). The cyclic double cover branched along
the first disk is a \(\mathbb Z_2\)-homology ball. The second
disk lifts to two disjoint disks: it misses the branch locus
and is simply connected. The boundary is the actual double
branched cover over the first boundary knot, and the two
remaining boundary components are its marked covering link.
The same argument works upon interchanging components.
The exterior of two disjoint disks in a rational homology ball
has rational homology of a wedge of two circles by excision.
Its boundary meridians form a rational homology basis.
Their integral lattice may have finite index, so choose
independent rational height coordinates and clear denominators.
The corresponding monomial substitution between rational
function fields is injective, and extension of scalars preserves
matrix rank. Thus the disjoint-slice-disk Alexander-nullity
argument applies with two independent lifted meridional variables.
A nonzero \((n-1)\)-minor of a marked lifted-link Fox matrix
with \(n\) generators excludes the hypothesized original two
slice disks, without any assertion about the ordinary sliceness
of one boundary knot alone.

In the actual unbranched index-two exterior cover, we choose
the transversal \(1,\mu_b\) for the branch meridian \(\mu_b\).
The new generators are
\(s_{k,i}=\mu_b^k x_i\mu_b^{-(k+[x_i])\bmod2}\), where
\([x_i]\) is the mod-two branch height. Each original relator
is rewritten from both sheets. The tree generator \(s_{0,b}\)
is trivial; the filled branch slope is exactly the lift of
\(\mu_b^2\), namely \(s_{1,b}\), and is killed. The two
lifted meridians of the other knot are the separate
\(s_{0,a},s_{1,a}\). Filling one of these along its actual
meridian leaves the complement of the other marked lift.
If the original link is slice, this retained knot bounds
a disk in the first \(\mathbb Z_2\)-homology ball. Branch again
over this disk to obtain another \(\mathbb Z_2\)-homology ball.
The marked second branched covering exterior group is obtained
by the unique meridian-nontrivial mod-two homomorphism,
followed by killing the actual retained meridian squared.
Its closed boundary must therefore have finite first homology
of square order. The exact integer Smith forms in the
certificates implement this test for both first branches and
both remaining lifts, separately. A square is a non-detection.

\paragraph{Total cyclic and independent abelian branches.}
For a prime \(p\), the cyclic branched cover of a mod-\(p\)
homology ball over \(m\) disjoint disks has mod-\(p\) homology
of a wedge of \((p-1)(m-1)\) circles. For completeness the
cyclic deck group ring over \(\mathbb F_p\) is
\(\mathbb F_p[u]/(u^p)\), \(u=T-1\). In the standard
Smith chain filtration of a relative equivariant cellular
complex, cells away from the fixed disk set are free orbits;
fixed cells project once to the quotient. The augmentation
kernel has a filtration with \(p-1\) successive quotients
the ordinary relative chains of the quotient ball modulo
the disk set. Their homology is concentrated in degree one
of dimension \(m-1\). The augmentation quotient is the
ordinary ball complex. The resulting long exact sequence
gives zero homology in degrees at least two; connectedness
of the cover gives its single degree-zero generator, and
Euler characteristic (or the same filtration) gives degree
one dimension \((p-1)(m-1)\). This is the standard mod-\(p\)
Smith argument and applies to locally flat branch disks; it
may equivalently be carried out using singular equivariant
chains and the relative free covering away from the normal
disk neighborhoods.

For the full cyclic degree-\(p\) branch cover over both disks,
the resulting four-manifold therefore has rational homology
of a wedge of \(p-1\) circles. For the independent abelian
\((\mathbb Z/p)^2\)-cover, first branch over one disk to obtain
a mod-\(p\) homology ball; then branch over all \(p\) disjoint
lifts of the other disk, with common second meridian
character. This is the actual independent abelian cover
obtained from the two distinct meridian coordinate characters.
It has rational homology of a wedge of \((p-1)^2\) circles.

Let \(X\) be any compact connected oriented four-manifold
with rational homology of a wedge of \(b\) circles and connected
boundary \(Y\). Twisted coefficients are not needed here.
Poincar\'e--Lefschetz duality implies \(b_1(Y)=b\) and the
free part of \(H_1(Y)\to H_1(X)\) has finite index \(d\).
Set \(A=|\operatorname{Tor}H_1(X)|\), \(B=|H_2(X)|\).
The cohomology sequence, identifying \(H^1(Y)\cong H_2(Y)\)
and \(H^2(X,Y)\cong H_2(X)\), shows that the image of
\(H_2(Y)\to H_2(X)\) has order \(d\), because
\(H^1(X)\to H^1(Y)\) is the dual full-rank free map of index
\(d\). In the integral homology sequence
\(H_2(X,Y)\cong\operatorname{Ext}(H_1(X),\mathbb Z)\)
has order \(A\), and \(H_1(X,Y)\cong
\operatorname{Ext}(H_2(X),\mathbb Z)\) has order \(B\).
Hence the finite kernel of \(H_1(Y)\to H_1(X)\) has order
\(Ad/B\). Since its image has total index \(B\) and free
index \(d\), the image of the torsion of \(H_1(Y)\) has
order \(Ad/B\) as well. Consequently
\[
 |\operatorname{Tor}H_1(Y)|=(Ad/B)^2.
\]
Thus the required free rank and square torsion order provide
necessary tests even for these branched covers with positive
Betti number. We make no assertion of a split or hyperbolic
linking form. The same proof covers the case \(b=0\).

All finite-cover presentations here are obtained by literal
Reidemeister--Schreier rewriting with the actual meridional
coordinate character: one meridian-transversal tree for
a cyclic cover, or transversal \(\mu_b^i\mu_a^j\) in the
independent abelian cover. Every original relator is lifted
from every deck sheet. The filled slopes are exactly all
lifts of each branch meridian raised to its branch index.
Repeated conjugate relations are harmless. The two distinct
native Wirtinger presentations and exact Smith forms
are supplied. These are obstructions to disjoint locally
flat slice disks for the indicated actual links, hence to
pure remaining fission/death paths, not to arbitrary mixed
saddle sequences or to ordinary sliceness of an unrelated
source. A passing cover test does not establish disjoint
slice disks.
\paragraph{Bounded application.}
The 32 remaining actual terminal links were tested with the
small finite prime-group rank obstruction of Cha--Friedl~\cite[Theorem~1.1 and Corollary~4.3]{ChaFriedl6},
both marked first covering-link rank tests, both choices of
individual successive branch, the second-level lifted rank tests,
and total cyclic degree-two and degree-three and independent
degree-four homology-order tests. All were nondetections. The
positive and negative controls and both Wirtinger presentations
are retained in
\path{DG_20261224_Covering_Link_Rank_Order_Bounded_ND_Replay_R2.zip}\hyperlink{dg-replay-A0243}{\textsuperscript{\scriptsize\sffamily A0243}}.
The stronger rank lemma also interprets the earlier certified
nonzero multivariable minors as obstructions to disjoint slice
disks for those specific intermediate links, not merely to their
being completely split in three dimensions. No verdict for one
of the original unresolved knots follows without the required
geometric continuation.

\phantomsection\label{sec:new-weighted-auxiliary-rho}
\subsection*{Weighted auxiliary rational surgery for finite-character defects}
Here \(d(M,\chi)=\sigma_\chi(W)/r-\sigma(W)/r\) denotes the
Casson--Gordon signature defect, so \(d=-\rho\) in the conventions of
Toffoli, \emph{The Atiyah--Patodi--Singer rho invariant and signatures of
links}, Proc. Edinburgh Math. Soc. (2022), Proposition 2.8.  This notation
does not refer to a Heegaard Floer correction term.

Let an actual oriented, peripherally marked link exterior have off-diagonal
linking matrix \(L\) and preferred longitudes, and let \(B=L+\operatorname{diag}(r_i)\)
be its integral surgery matrix.  Let \(h\in(\mathbb Z/q)^n\) be a character
with every component nonzero and \(Bh=0\pmod q\).  Choose integer lifts
\(w_i\) of \(h_i\), with \(\gcd_i w_i=1\) and \(0<|w_i|<q\).
Put
\[
 A=L+\operatorname{diag}\left(-\frac{(Lw)_i}{w_i}\right).
\]
Assume \(\operatorname{rank}_{\mathbb Q} A=n-1\).  Let \(N_A\) be the
actual rational filling along primitive slopes \(s_i=(a_i,b_i)\)
with \(b_i>0\) and \(a_i/b_i=-(Lw)_i/w_i\).  The actual primitive
integer height of the exterior, sending each meridian to \(w_i\),
descends to \(N_A\).  Hence \(b_1(N_A)=1\), and the representation
\(\alpha_\theta(\gamma)=e^{i\theta\phi(\gamma)}\) extends for every
real \(\theta\), agreeing with \(h\) at \(2\pi/q\).

For each component choose a primitive dual \(m_i=(c_i,d_i)\) with
\(c_i b_i-d_i a_i=1\).  Write the original filling slope
\((r_i,1)=P_i m_i+Q_i s_i\), where
\[
 P_i=r_ib_i-a_i,\qquad Q_i=c_i-d_ir_i,
 \quad k_i=c_iw_i+d_i(Lw)_i\pmod q.
\]
The cut-and-paste formula of Toffoli, Theorem 3.9, gives
\[
 d(S_B,h)=d(N_A,\alpha_{2\pi/q})+
 \sum_i\rho\bigl(L(P_i,Q_i),e^{2\pi i k_i/q}\bigr)
 +\tau(V_A,V_X,V_B).
\tag{*}
\]
Here the local factor \(-Y_A\cup Y_B\) is oriented \(P_i/Q_i\)
surgery on an unknot with meridian \(m_i\); thus it is minus the lens
orientation \(L(P_i,Q_i)\) of Toffoli Proposition 4.30.  If \(P_i=0\),
the local factor is \(S^1\times S^2\) and contributes zero.
The slope orientation is normalized by replacing both \(P_i,Q_i\)
by their negatives when \(P_i<0\); the lens character is on the
actual \(m_i\) generator.  Proposition 2.10 gives the exact rational
sawtooth sum used in the accompanying code.  The twisted Maslov term
vanishes because every boundary torus has nontrivial meridian character.
The untwisted term is explicitly evaluated in the symplectic basis
\(\mu_i\cdot\lambda_i=-1\) (Toffoli Equation 4.1) using Definition 3.1.
Indeed
\[
 V_A=\binom{\operatorname{diag}(A)}{I},\quad
 V_X=\binom{-L}{I},\quad
 V_B=\binom{\operatorname{diag}(B)}{I}.
\]
The triple index equals
\(\operatorname{sign}A+\operatorname{sign}(B-A)-\operatorname{sign}B\);
this follows by the cocycle identity with the meridian Lagrangian,
and each instance is also independently evaluated on the actual
nullspace of \([V_A,V_X,-V_B]\).
For a surgery having components with zero character, first remove
those components by meridional filling and use (*) on the nonzero
sublink; the previously established exact relative twisted and
ordinary intersection forms for the zero-character attaching handles
then add their signature difference.  The non-unit finite character
case is included since only nontriviality on each retained meridian,
not primitivity of each individual value, is needed.

\paragraph{The initial value.}
The signature defect of \(N_A\) along this height is zero for sufficiently
small nonzero \(\theta\).  In fact
\(\Omega_3^{SO}(S^1)=0\), so choose a connected oriented bounding
four-manifold with the map to \(S^1\) extending the boundary height.
Interior surgeries on embedded loops in the kernel of its map to
\(\mathbb Z\) can arrange that its first homology is exactly
\(\mathbb Z\): choose finitely many loops generating the kernel
on abelianization, use their zero winding to extend the map over the
surgeries, and retain the primitive boundary class.  Consequently the
boundary-to-interior first homology map is an isomorphism over
\(\mathbb Q\).  The ordinary intersection form on second homology
is nonsingular by the relative exact sequence and duality, and
\(H_3(W;\mathbb Q)=0\).  Under nearby nontrivial unitary heights,
the rank of the boundary map in degree one of a finite chain model
increases by one while the other ranks cannot decrease.
Thus the first twisted homology vanishes, as do the zeroth and third;
Euler characteristic implies that the second homology dimension is
unchanged.  In particular the ranks of the second and third boundary
maps are unchanged.  The second homology may therefore be represented
by locally continuous bases, and the twisted intersection form tends
to the nonsingular ordinary form.  Its signature is the same in a
punctured neighborhood, proving the initial value.

\paragraph{Exact jump calculation.}
On the arc \(0<\theta\leq 2\pi/q\) each retained torus and filled
solid torus is acyclic for this height.  Consequently the Alexander
order of the exterior gives the same local torsion orders as the
closed auxiliary manifold on this arc.  For a deficiency-one
presentation and a nonzero-height deleted column \(j\), the order
is the Laurent minor multiplied by \((t-1)/(t^{\phi(g_j)}-1)\);
all calculations here use exact polynomial arithmetic.
If every interior unit root is simple and the endpoint is not a root,
the jump is obtained as follows.  Put \(z=\theta-\theta_0\) real.
Let \(u\) generate the one-dimensional twisted first cohomology at
the root.  Over analytic germs the second cohomology torsion is
one copy of \(\mathcal O/(z)\), and the connecting homomorphism maps
\(u\) to \([\delta_z\widetilde u/z]\) for any analytic lift
\(\widetilde u\).  Its linking form residue is
\[
 \langle u\smile\overline{\delta_z\widetilde u/z},[N_A]\rangle.
\]
This is exactly the form in Toffoli's thesis, Corollary 6.7 and
Corollary 6.11; Farber--Levine, \emph{Jumps of the eta invariant},
Math. Z. 223 (1996), Theorem 1.5 (also Toffoli thesis Theorem 6.12)
gives a \(\rho\)-jump twice its sign.  Defect \(d=-\rho\) reverses
that sign.  Away from roots the defect is constant (Toffoli thesis
Corollary 6.16).

The actual dual-spine relators of a marked closed triangulation are used
to calculate \(u\).  On its barycentric subdivision order every simplex
by face dimension.  The coefficient transport along an edge
\(ij\) is \(t^{e_{ij}}\), and a one-cocycle is represented by
numbers \(u_{ij}\) in its initial-vertex fiber, satisfying
\(u_{ik}=u_{ij}+t^{e_{ij}}u_{jk}\).  Holding these coefficients
constant for the analytic lift makes the derivative of the
coboundary on \((1,2,3)\) equal
\(i e_{12}t^{e_{12}}u_{23}\).  The Alexander--Whitney cup evaluation
on \((0,1,2,3)\) contributes
\[
 -i e_{12}t^{-e_{01}-e_{12}}u_{01}\overline{u_{23}}.
\]
Summing with barycentric orientation signs computes the displayed
residue.  All paths are actual paths in the dual spine and edge
identifications are verified.  To certify a root, exact rational
Sturm isolation is followed by a verified invertible rank minor of
the gauge-fixed Fox system and a complex ball linear solve.  The
known exact simple-root multiplicity gives the upper rank; hence
the solution uniquely encloses the true cocycle.  Every redundant
equation must contain zero, and the real cup value must exclude zero.

\paragraph{Orientation.}
The raw SnapPy tetrahedral orientation, as carried by ordered
vertices into Regina, has peripheral intersection \(\mu\cdot\lambda=+1\).
This is checked by exact barycentric cup of the actual peripheral
dual-flow cycles on the truncated vertex links.  Thus it is
the negative of the oriented surgery convention \(\mu\cdot\lambda=-1\).
A finite filling extends that orientation.  In these raw triangulations
one must therefore use \emph{plus} twice the sign of the angular
cup to calculate the signature-defect jump.
In addition to the two exact mirror-trefoil controls, the actual
closed 810421 auxiliary below has an independent orientation
audit: its 19-primary torsion is cyclic of order 19, and the raw
mod-19 cup-with-Bockstein square class agrees with the signed
continued-fraction matrix \(Q\) of the rational surgery, not with
its negative.  On the actual oriented boundary of the 2-handlebody
the cup evaluation is \(-h^TQh/19\pmod {19}\): to see the sign,
lift the mod-19 boundary class, write its relative connecting
cocycle as \(d\widetilde\chi-19Y\), and note that its absolute
class is \(-19[Y]\), whereas the boundary Bockstein is \(Y|_M\).
This forces the stated negative sign under the relative cup
evaluation.  Since \(-1\) is a nonsquare mod 19, the raw orientation
is thereby independently distinguished from the actual surgery
orientation.

\paragraph{Independent control: 19nh\_000810421.}
Use its previously verified marked threefold surgery link,
\(B=19I-6J\), and character \(h=(1,7,11)\).
The auxiliary slopes are \((108,1),(72,7),(48,11)\).  The three
lens contributions are \(-161/19,5/19,61/19\), and the ordinary
Maslov term is zero, giving correction \(-5\).
The exact weighted exterior Alexander order has degree 262,
\((t-1)\) multiplicity 2 and trace degree 130.  Eight simple
roots lie on the open arc.  The actual closed auxiliary has
185 tetrahedra and \(H_1=\mathbb Z\oplus\mathbb Z/6\oplus\mathbb Z/114\).
All eight root isolations, rank minors, cocycles and cup signs
are certified by Arb enclosures, with four positive and four
negative signs.  Their signed sum is zero.  Formula (*) therefore
recovers the exact previously certified defect \(-5\) without
reconstructing the large planar surgery link diagram.
This is an independent verification of an existing result, not
a newly counted nonslice knot.

\phantomsection\label{sec:new-native410-axis957-nd}
\paragraph{Additional bounded searches.}
The frozen native 410-row fission roster examined 447,552
actual bands; 110,124 passed the zero-linking gate and 5,316
prospective endpoints were retained for additional tests. The
complete frozen raw record is
\path{DG_20261224_Native410_Complete_Bounded_Fission_Replay.zip}\hyperlink{dg-replay-A0336}{\textsuperscript{\scriptsize\sffamily A0336}};
these are not 5,316 actual concordances. On the separate exact
switched-axis search for \texttt{18nh\_00000957}, 310 masks
gave 134 wrong winding, 16 duplicate and 160 actual records.
Of the latter, 29 exact original duals, 122 nonabelian $A_5$
quotients of the filled group, and nine exact semi-angle
obstructions account for every record. Independent checks
replayed all 160 cases. No genuinely new trace sibling or
ordinary sliceness conclusion follows from this bounded family.
The signed native data are in
\path{DG_20261224_Switched_Mixed_Axis_957_Replay.zip}\hyperlink{dg-replay-A0408}{\textsuperscript{\scriptsize\sffamily A0408}}.

A disjoint extra-smooth partial-shadow search at distance three
examined 22,442 trials on 22 target pairs from 17 identifiers.
Of 206 prospective split returns, the eleven distinct exact
canonical lower identifications returned the source knot itself;
no newly established smooth equivalence or ordinary smooth
sliceness result is credited. See
\path{DG_20261224_Extra_Smooth_Shadow3_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A0257}{\textsuperscript{\scriptsize\sffamily A0257}}.

\phantomsection\label{sec:new-4720-cubic-casson-euler}
\paragraph{A conditional cubic-cover Floer constraint at $13n_{4720}$.}
In the orientation of the pinned native knot diagram, write $Y=\Sigma_3(13n_{4720})$. The actual marked surgeries and the corrected independent Lescop calculation give
\[
 H_1(Y;\mathbb Z)=(\mathbb Z/5)^2,\qquad \lambda_L(Y)=-23/2.
\]
The source PD used for the Seifert matrix is literally the same one used in the actual marked surgery restoration; the two exact peripheral restoration maps are $I$ and $-I$, both orientation preserving. The actual native Seifert matrix has signature $+2$ at each primitive third root, verified by exact quadratic-field elimination and independently by the usual integral cubic-cover block intersection matrix. Thus the signature of the branched cover of any connected oriented smooth genus-one surface would be $+4$ in this orientation (the cyclic branched-cover signature formula, e.g. Kauffman, \emph{Signature of branched fibrations}, Lecture Notes in Mathematics 685, 1978, Theorem 4.1).

Suppose such a genus-one surface exists, and write $W$ for its cubic branched cover. Then $b_1(W)=0$: one may use the standard prime-power argument, or filter the kernel of the cellular quotient map over $\mathbb F_3$ by the powers of the augmentation ideal in $\mathbb F_3[C_3]$. On an equivariant triangulation, the cells not in the branch surface occur freely and the successive quotients are the relative cellular complex of the ball and its connected branch surface. Their first homology vanishes, hence so does that of the kernel, and the ball quotient has vanishing first homology as well. In particular $H_1(W;\mathbb F_3)=0$. Poincar\'e--Lefschetz duality and the connected rational-sphere boundary give $b_3(W)=0$, while $\chi(W)=3-2\chi(F)=5$, so $b_2(W)=4$. The odd-degree branched-cover spin formula gives $w_2(W)=0$ (the ramification contribution is even). Thus its free intersection lattice is positive definite and even.

Write $a_i=|\operatorname{Tor}H_i(W;\mathbb Z)|$ and let $Q$ be the intersection form on $H_2(W)/\operatorname{Tor}$. The exact sequence of the pair, together with duality and universal coefficients, gives a surjection $H_1(W)\to H_1(W,Y)$, whose target has torsion order $a_2$. Thus the image of $H_1(Y)\to H_1(W)$ has order $d=a_1/a_2$. Also $H_2(W,Y)$ has torsion order $a_1$ and $H_2(Y)=0$; the injective map $H_2(W)\to H_2(W,Y)$ has free determinant $|\det Q|$ and finite cokernel of order $|\det Q|a_1/a_2$. Consequently $25=|\det Q|d^2$, with $d=1$ or $5$. The latter would give an even positive definite unimodular lattice of rank four, impossible by the signature congruence modulo eight. Hence $d=1$ and $\det Q=25$. The boundary inclusion on $H_1$ is zero. The restriction $H^2(W)\to H^2(Y)$ is therefore surjective by duality, and its torsion subgroup maps to zero by naturality of the universal coefficient $\operatorname{Ext}(H_1,-)$ term. On free lattices the restriction identifies $H^2(Y)$ with $Q^*/Q$. These statements do not require that the interior integral homology be torsion free.

The order-three deck transformation $T$ preserves this lattice, and its rational fixed subspace is zero, since invariant rational homology is the homology of the ball quotient. Thus $T^2+T+1=0$ on the free lattice. Regard it as a torsion-free rank-two module over the Eisenstein PID $\mathcal O=\mathbb Z[\zeta_3]$, hence a free module. The invariant symmetric bilinear form is the trace of a Hermitian form $H$. Indeed trace duality gives $H(x,y)$ by recovering both $Q(x,y)$ and $Q(x,Ty)$; invariance gives sesquilinearity and symmetry gives Hermitian symmetry. Its diagonal entries lie in $\mathbb Z$ by evenness; its off-diagonal entries lie in the codifferent $(1/\sqrt{-3})\mathcal O$. In an $\mathcal O$ basis write $H=\bigl(\begin{smallmatrix}a&z/\sqrt{-3}\\ \overline{z/\sqrt{-3}}&b\end{smallmatrix}\bigr)$. The determinant of its integral trace form equals $9\det(H)^2$, so $\det H=5/3$.
Choose a shortest nonzero lattice vector in the Hermitian norm. It is primitive over $\mathcal O$, because division by a nonunit would strictly decrease its positive norm. Extend it to an $\mathcal O$ basis, and subtract an Eisenstein multiple of the first vector from the second. The hexagonal lattice covering radius is $1/\sqrt 3$, so this can make $|H_{12}|^2\leq a^2/3$, while $b\ge a$ by shortestness. Hence $5/3\ge 2a^2/3$ and $a=1$. The determinant equation $3b-N(z)=5$ with $N(z)\le 1$ implies $b=2$, $N(z)=1$. Multiplying a basis element by a unit normalizes $z$, giving the unique integral lattice up to isometry
\[
 Q=\begin{pmatrix}
 2&-1&-1&0\\-1&2&1&-1\\-1&1&4&-2\\0&-1&-2&4
 \end{pmatrix}.
\]
The order-three matrix $\mathrm{diag}(T_0,T_0)$ with $T_0=\bigl(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\bigr)$ preserves this form, as independently checked. The proof uses only the necessary lattice data, not an asserted geometric realization of a filling.

Fix a spin structure of $W$ and shift it by a class in $H^2(W)$. Its first Chern class is twice that class. Every boundary $\operatorname{Spin}^c$ structure extends as just proved, and the discriminant cosets have representatives $x\in\mathbb Z^4/Q\mathbb Z^4$ in the dual-lattice coordinate system. The Ozsv\'ath--Szab\'o negative-definite inequality (\emph{Absolutely graded Floer homologies and intersection forms for four-manifolds with boundary}~\cite{OSAbsolute}, arXiv:math/0110170, Theorem 9.6) on $-W$, followed by orientation reversal on $Y$, gives $d(Y,\mathfrak s_x)\le x^TQ^{-1}x-1$. Explicit characteristic representatives in the certificate cover all 25 discriminant cosets: one bound $-1$ and six of each of $-3/5,-1/5,1/5,3/5$. Their sum is $-1$; no minimum assertion is needed for this inequality. In particular
\[
\sum_{\mathfrak s\in\operatorname{Spin}^c(Y)}d(Y,\mathfrak s)\le -1.
\]
Rustamov's renormalized Euler characteristic formula (\emph{Surgery formula for the renormalized Euler characteristic of Heegaard Floer homology}, arXiv:math/0409294~\cite{RustamovEuler}, Theorem 3.3), using his normalization in which the negative $E_8$ boundary has Casson invariant $-1$, gives
\[
\lambda_L(Y)=\sum_{\mathfrak s}\left(\chi(HF^+_{\mathrm{red}}(Y,\mathfrak s))-\tfrac12 d(Y,\mathfrak s)\right).
\]
The normalization is the scaled Casson--Walker invariant, equal to the Lescop integral-surgery normalization used in the corrected calculation. Thus a necessary consequence of smooth genus one is
\[
\boxed{\quad\sum_{\mathfrak s}\chi(HF^+_{\mathrm{red}}(Y,\mathfrak s))\le -12.\quad}
\]
In particular, proving that $Y$ is an L-space or establishing any strictly greater lower bound on the summed reduced Euler characteristic would exclude smooth genus one. Neither condition is presently established; this is a new conditional finite-lattice and Floer target, not a determination of the ordinary smooth or topological genus.

\phantomsection\label{sec:new-low16-upper1-additional98}
\paragraph{Extension through the remaining sixteen-crossing Alexander-one extras.} The first bounded portfolio on the nine fifteen-crossing and 28 genus-three sixteen-crossing knots is followed by the same actual one-crossing-to-known-slice construction on the 98 further Alexander-one, smooth-slice-undecided sixteen-crossing source knots of Seifert genus at least four. There are 41 additional independently replayed upper-one certificates and 57 bounded non-detections in this layer. Thus in the frozen Alexander-one extras (which are disjoint from the original topological-slice-unknown source cohort) the cumulative result is three of nine in crossing number 15 and 61 of 126 in crossing number 16 with the ordinary smooth four-genus interval $[0,1]$. Neither value is decided by the construction. The source upper/genus ledger and the literal crossing-switch, Reidemeister and marked slice-endpoint receipts are retained separately; each accepted endpoint is checked against its pinned source smooth slice status. The mathematical implication is the connected oriented genus-one crossing-change cobordism capped by the known smooth slice disk.

\phantomsection\label{sec:new-cut-arc-fourteen-transfer}
\begin{proposition}\label{prop:cut-arc-fourteen}
Each of the fourteen knots in the following table is topologically
slice. Four cases supply new locally flat slice decisions relative
to the pinned pre-proof source roster; the other ten have independent
Friedl--Teichner disk certificates already. The eight rows with
indicated smooth genus one are all exact in that category. The
remaining six have the same still-undecided smooth sliceness question
as the indicated lower knot.
\end{proposition}
\begin{center}\scriptsize
\begin{tabular}{llllcc}
\toprule
Native source & Oriented band & Marked lower & Cusp map & Pickups & Smooth $g_4$\\
\midrule
\texttt{19nh\_127692442}&\texttt{050a494817\_3\_-1}&\texttt{14n4425}&$\operatorname{diag}(-1,1)$&4&$1$\\
\texttt{19nh\_132552852}&\texttt{2322043c3b\_3\_0}&\texttt{14n4425}&$I$&5&$1$\\
\texttt{19nh\_157756817}&\texttt{2221034938\_4\_0}&\texttt{14n4425}&$\operatorname{diag}(1,-1)$&3&$1$\\
\texttt{19nh\_053628508}&\texttt{30374a4940\_4\_1}&\texttt{14n5486}&$-I$&5&$1$\\
\texttt{19nh\_115542617}&\texttt{0d14073a1d\_4\_0}&\texttt{14n9023}&$\operatorname{diag}(-1,1)$&3&$1$\\
\texttt{19nh\_115542618}&\texttt{101308171e\_6\_0}&\texttt{14n9023}&$\operatorname{diag}(-1,1)$&4&$1$\\
\texttt{19nh\_048638989}&\texttt{264b2c2f36\_2\_-1}&\texttt{14n5486}&$\operatorname{diag}(-1,1)$&6&$1$\\
\texttt{19nh\_063094711}&\texttt{1f1e030201\_2\_-1}&\texttt{14n5486}&$\operatorname{diag}(1,-1)$&5&$1$\\
\texttt{19nh\_115542619}&\texttt{303328373e\_6\_0}&\texttt{14n18909}&$\operatorname{diag}(-1,1)$&4&$[0,1]$\\
\texttt{19nh\_132611415}&\texttt{31382b4a41\_4\_0}&\texttt{14n10011}&$-I$&3&$[0,1]$\\
\texttt{19nh\_132611416}&\texttt{202b124a32\_3\_0}&\texttt{14n10011}&$\operatorname{diag}(-1,1)$&4&$[0,1]$\\
\texttt{19nh\_156419275}&\texttt{141f0f3f26\_3\_0}&\texttt{14n10011}&$I$&4&$[0,1]$\\
\texttt{19nh\_156419276}&\texttt{23221b242f\_1\_0}&\texttt{14n10011}&$-I$&3&$[0,1]$\\
\texttt{19nh\_114209062}&\texttt{080d303318\_4\_1}&\texttt{14n21673}&$-I$&5&$[0,1]$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
The discovery method starts with cyclic interval cuts of an actual
native oriented Gauss traversal. For a cut, retain only double
visits lying in one longer interval, and compare the resulting
chord word with marked lower-diagram shadows after very few
erasures. In successful prior movies, the complementary short
interval typically had no self-crossings. The erased chord word
is not asserted to represent an isotopy or concordance: it selects
the two actual native cut arcs, and actual simple multiedge dual
paths are enumerated between nearby arcs. The recorded control
experiment recovered the exact endpoints of twenty of twenty-eight
previous actual verified movies under its small-erasure scope.
The first forty selected actual source rows gave twenty-four
prospective split links at 21,257 tested bands. The fourteen here
give useful new category decisions or new smooth-open equivalence
paths, independently of the heuristic selection.

The original D--G rows all had undetermined sliceness in both
categories and no recorded ribbon or ordinary concordance target.
Each actual oriented fission in the table was independently
reconstructed on the native PD. The indicated number of explicit
above/below strand pickups in each case gives a verified split
unknot cap. The remaining actual diagram has unit Alexander
polynomial by two independent integral Wirtinger--Fox cofactors.
Reverse the fission and cap to obtain an actual ribbon
concordance from each lower to its source. Freedman's theorem
gives locally flat sliceness of all fourteen. The exact marked
canonical-retriangulation identities with the native lower
diagrams, including fresh native and decoded peripheral maps,
give the indicated knot identifications up to reflection/reversal.
The lower knots \texttt{14n4425}, \texttt{14n5486} and
\texttt{14n9023} are smoothly nonslice by
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}
and each corresponding source already has smooth upper bound one.
Hence those eight smooth genera are exact. The other six
sources are smoothly concordant, with the indicated markings,
to the currently undecided lowers \texttt{14n18909},
\texttt{14n10011}, or \texttt{14n21673}; no smooth verdict
follows yet. The four new topological source decisions are
\texttt{19nh\_053628508},\allowbreak \texttt{19nh\_132611416},\allowbreak \texttt{19nh\_156419275}, and \texttt{19nh\_156419276}.
There is no new concordance-order or independence assertion.
The complete native arc selector, actual band and split cap
replays, unit Fox cofactors, and fresh marked lower evidence
are archived in
\path{DG_20261224_Cut_Arc_Fourteen_Transfer_Replay.zip}\hyperlink{dg-replay-A0245}{\textsuperscript{\scriptsize\sffamily A0245}}.
\end{proof}

\phantomsection\label{sec:new-073708103-transfer}
\begin{proposition}\label{prop:source-073708103-transfer}
The knot \texttt{19nh\_073708103} is topologically slice and its
smooth sliceness question is equivalent to that for
\texttt{14n21673}.
\end{proposition}
\begin{proof}
A refreshed partial-shadow transport from the nearby successful
source \texttt{19nh\_073708102}, and independently two other
successful neighboring band seeds, selects the same actual
native oriented band \texttt{0904111e\_2\_-1}.
The original native D--G row had undetermined sliceness in both
categories and no recorded ribbon or ordinary concordance target.
The actual band and three explicit above/below strand pickups
are independently replayed, giving a split unknot cap and an
actual fourteen-crossing lower with two unit integral
Wirtinger--Fox cofactors. Reverse the fission and cap to obtain
a ribbon concordance from that lower to the source.
Freedman's theorem gives locally flat sliceness.
The exact native marked canonical-retriangulation identity
with \texttt{14n21673} has meridian--longitude map $I$,
also independently verified from the decoded triangulations.
This lower remains smoothly undecided; no smooth verdict or
new order is asserted. The earlier finite preferred-longitude
nondetections on seven different bands for this source have no
bearing on this verified actual split cap.
The source and marked movie are archived in
\path{DG_20261224_Source_073708103_Transfer_Replay.zip}\hyperlink{dg-replay-A0405}{\textsuperscript{\scriptsize\sffamily A0405}}.
\end{proof}

\phantomsection\label{sec:new-cut-arc-second-four}
\begin{proposition}\label{prop:cut-arc-second-four}
The knot \texttt{19nh\_127692441} is topologically slice.
This knot and the three knots \texttt{19nh\_115542620},\allowbreak \texttt{19nh\_116757358}, and \texttt{19nh\_157756816}
all have smooth four-ball genus one.
\end{proposition}
\begin{proof}
The next bounded actual arc-cut search supplies the following
native oriented fissions and exact marked lowers:
\[
\begin{array}{llll}
\texttt{19nh\_115542620}&\texttt{16232a2928\_1\_0}&\texttt{14n11063}&\operatorname{diag}(1,-1),\\
\texttt{19nh\_116757358}&\texttt{0a171e1d1c\_1\_0}&\texttt{14n9023}&-I,\\
\texttt{19nh\_127692441}&\texttt{2e27484b\_2\_1}&\texttt{14n4425}&-I,\\
\texttt{19nh\_157756816}&\texttt{27260440\_1\_-1}&\texttt{14n4425}&-I.
\end{array}
\]
Every actual directed band is independently reconstructed in the
native source diagram. Four explicit above/below strand pickups
for each give a split unknot cap; the exact two integral
Wirtinger--Fox cofactors for each remaining knot are units.
The fresh native and decoded canonical-retriangulation maps
reproduce the indicated meridian--longitude markings. Reverse
the fissions and caps for actual ribbon concordances from the
listed lowers. Freedman's theorem proves locally flat sliceness.
The other three topological statuses had already been established
by independent Friedl--Teichner certificates, so only
\texttt{19nh\_127692441} is a new topological source decision.
All four lower knots are smoothly nonslice by
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}, and the
previous smooth upper bound one for each source is sharp.
No concordance-order or independence assertion is made.
The actual marked source fissions and explicit split caps are
archived in
\path{DG_20261224_Cut_Arc_Second_Four_Transfer_Replay.zip}\hyperlink{dg-replay-A0247}{\textsuperscript{\scriptsize\sffamily A0247}}.
\end{proof}

\phantomsection\label{sec:new-ft-152949245-direct}
\begin{proposition}[One further exact Baumslag--Solitar disk]
\label{prop:ft-152949245-direct}
The native prime census knot \texttt{19nh\_152949245}
bounds a locally flat homotopy-ribbon disk in the standard
topological four-ball with exterior group $BS(1,2)$.
In particular its topological four-ball genus is zero, and
it satisfies the integral Alexander-homology-ribbon condition
in the locally flat category. Its smooth genus remains in
$[0,1]$.
\end{proposition}
\begin{proof}
This is a new affirmative exact presentation on a previously
bounded-undetected branch, not a consequence of a finite test
passing. With the native arc numbering in the attached
certificate the affine action is $t x^r t^{-1}=x^{2r}$ and the
Wirtinger meridians have images $x^{a_i}t$, where
\[
 (a_0,\ldots,a_{18})=(0,0,0,0,0,0,0,2,-1,0,1,0,1,1,1,1,1,0,0).
\]
The base meridian maps to $t$; the explicit native word
$g_{9}g_{8}^{-1}$ in the certificate's zero-based indices maps
to $x$ (one-based word $[10,-9]$). Every native relation and the
preferred longitude are checked under this map, so it is an
actual epimorphism on the zero-surgery group.

Use $R=\mathbb Z[BS(1,2)]$. As in
Theorem~\ref{thm:ft-bs-977108} and
Proposition~\ref{prop:ft-broad-exact}, integral Fox cycles
relative to the two-generator target resolution present the
twisted first homology by a $21\times19$ matrix. Unit pivots,
elementary additions and redundant integral relation rows in
the certificate reduce this matrix to $3\times1$; the independent
native checker replays thirty recorded operations. No
nonunit is inverted. After right multiplication by the group
unit $x^{-3}t$, the three cyclic relations are
\[
\begin{aligned}
 A&=x^{-2}-x^{-1}t^{-1}+x^{-1},\
 -A&=-x^{-2}+x^{-1}t^{-1}-x^{-1},\
 B&=-x^{-4}t-x^{-2}-x^{-2}t\\&\quad+x^{-1}t^{-1}-x^{-1}+1.
\end{aligned}
\]
Write $v_t^*=1-x^{-2}$ and $v_x^*=t^{-1}-1-x^{-1}$ for the
dualizing-module relations. The following identities in the
actual integral group ring witness one containment:
\[
   v_t^*=xA+t^{-1}B+t^{-1}A,\qquad v_x^*=-xA.
\]
For the other containment the supplied finite integral
coefficients express $A,-A,B$ in $Rv_t^*+Rv_x^*$;
the independent checker multiplies and sums these expressions
term by term using dyadic affine normal form. Consequently the
cyclic module is isomorphic to the integral dualizing module
$D$ from Theorem~\ref{thm:ft-bs-977108}, for which
$\operatorname{Ext}^1_R(D,R)=0$. Friedl--Teichner's
Theorem~1.3~\cite{FriedlTeichnerSlice} applies. Its specified
exterior quotient gives both asserted locally flat ribbon
properties. The smooth genus-one upper bound was already
certified by a separate native surface; the present proof
does not give a smooth disk or a smooth lower bound.
All native PD data, longitude, exact Fox and reduction
operations, both ideal containments and an independent
replay are in
\path{DG_19nh152949245_Exact_FT_Positive_Replay.zip}\hyperlink{dg-replay-A0174}{\textsuperscript{\scriptsize\sffamily A0174}}.
\end{proof}

\phantomsection\label{sec:new-low15-16-half-integral-20}
\begin{proposition}[Half-integral surgery reduction and nine correction-term non-detections]\label{prop:low15-16-half-integral-ND}
The twenty knots in Table~\ref{tab:low15-16-unknotting-surgeries} have unknotting number one, and their double branched covers have marked $\epsilon/2$-surgery presentations on the corresponding lifted crossing-disk cores. For the nine indicated knots (asterisks), the ordinary and ordinary involutive correction terms of the double branched cover vanish. These are method-limit results, not smooth sliceness determinations.
\end{proposition}
\begin{proof}
The native diagram and index of the crossing switch are stored for every row. The switched diagram is confirmed to be the unknot by literal simplification and, when necessary, exact solid-torus recognition. In the augmented switched diagram the crossing circle meets the crossing disk twice with opposite local signs. Filling the crossing-circle slope $(\epsilon,1)$ restores the native knot exterior with an exact meridian-longitude marking, not merely an equality of unmarked numerical invariants. The native knots are nontrivial, so each has unknotting number one.

Lift this crossing circle and disk through the cyclic double cover branched over the switched unknot. The circle has two lifts, each mapping homeomorphically to the original circle, and the disk lifts to an annulus because it is branched at exactly two interior points. The filled branch cover before the crossing surgery is $S^3$. The recorded cellular peripheral push-forward and abelianization compute the integral linking/framing matrix of the two lifted crossing circles as $\epsilon I_2$, with transported longitudes both zero in the link exterior's first homology. Thus the annulus is a zero-framed parallelism between the two components. The two identical integral fillings on zero-framed parallels combine to a single filling of slope $\epsilon/2$ on their common knot core (equivalently, slash addition of the reciprocals of the two surgery coefficients). The remaining cusp after meridional filling of the other parallel has the recorded preferred meridian and longitude. The meridional filling is independently recognized as $S^3$, and the native double-cover homology is checked to be trivial. No numerical volume is used to identify a companion or an orientation.

For seven of the starred knots, exact marked companion diagrams are obtained by triangulation-to-link conversion and diagram simplification, then verified using the decorated canonical triangulations and a diagonal peripheral map with diagonal entries $\pm1$. A reduced axial knot Floer complex is computed over $\mathbb F_2$. In a fixed minimal bigraded basis with generators $(A_i,M_i)$ a possible full arrow $i\to j$ has exponents
\[
 u=(M_j-M_i+1)/2,\qquad v=u+A_i-A_j.
\]
The recorded degree-zero quadrant cycles are annihilated by the axial differential. For each cycle, every possible arrow with its source in the cycle is checked: no arrow has both exponents strictly positive. The projected vertical degree-zero cycle is not a boundary, by an independent set-based elimination, in both orientations. This proves $V_0=0$ in both orientations of the companion. The minimal bigraded basis used for this test may be chosen to lift the reduced basis: the reduced complex and the full complex have the same generators after cancellation of unit arrows; a bigraded polynomial lift of a graded reduced change of basis is invertible, since its determinant is homogeneous of bidegree $(0,0)$ and its constant term is nonzero.

For \texttt{16n615861}, the coefficient is $+1/2$ in the marked companion orientation (one of the recorded diagonal maps has determinant $+1$). The reduced complex has rank 17 and ten possible mixed coefficients. Check all $2^{10}$ assignments over $\mathbb F_2$; of the four satisfying the full differential equation $\partial^2=0$, every one forces the two possible mixed coefficients with source generator zero to vanish. The single generator zero is then a degree-zero quadrant cycle whose vertical projection is not a boundary. Thus the needed $V_0=0$ holds regardless of the remaining unknown full coefficients. No conclusion about the opposite orientation is necessary for this positive surgery presentation.

For \texttt{K15n49735}, an independent exact closed triangulation identity directly compares the native double branched cover with $-1/2$-surgery on the explicit connected sum $T(3,5)\#-T(3,5)$. Both orientations of this companion are slice; hence their $V_0$ vanish. This identity does not assert that the original knot is slice.

The rational surgery formula of Ni--Wu, and the even-denominator involutive surgery formula of Hendricks--Hom--Stoffregen--Zemke (\cite[Proposition~1.7]{HHSZInvolSurgery}, restated by Hendricks--Mallick arXiv:2409.02192v2~\cite{HMcables}, Theorem 2.5), give ordinary and both ordinary involutive correction terms zero for each starred row. Their vanishing is independent of reversing the whole manifold's orientation. The table's unstarred rows record exact surgery presentations but do not claim any correction-term result.
\end{proof}

\begin{table}[ht]\centering
\begin{tabular}{lrr@{\qquad}lrr}
Knot & Switch & $\epsilon$ & Knot & Switch & $\epsilon$\\\hline
16n257104$^*$&7&$-1$&16n12369&12&$+1$\\
16n266273$^*$&13&$-1$&16n153489&13&$-1$\\
16n297565$^*$&6&$+1$&16n156901&15&$-1$\\
16n324191$^*$&15&$-1$&16n661936&15&$-1$\\
16n615861$^*$&4&$+1$&16n740535&9&$-1$\\
16n764296$^*$&15&$-1$&16n74839&12&$+1$\\
K15n155464&2&$+1$&16n780745&5&$-1$\\
K15n49735$^*$&11&$-1$&16n801023&12&$+1$\\
16n81429&11&$+1$&16n842311$^*$&12&$+1$\\
16n889676$^*$&15&$+1$&16n912996&2&$+1$\\
\end{tabular}
\caption{Marked half-integral surgery certificates for twenty native single-crossing changes to the unknot. Switch indices are zero-based PD rows in the recorded input, not the independently relabelled Regina crossing enumeration. Asterisks mark correction-term non-detection.}\label{tab:low15-16-unknotting-surgeries}
\end{table}

\phantomsection\label{sec:new-3720-link-torsion-parity}
\begin{lemma}[Local torsion parity gate for slice links]\label{lem:derivative-local-torsion}
Let $L$ be an $m$-component oriented link in $S^3$, $X=E_L$, and $R=\mathbb Q[H_1(X)]\cong\mathbb Q[x_1^{\pm1},\ldots,x_m^{\pm1}]$, with involution induced by inverting every group element. Suppose $f\in R$ is an irreducible element associated to its conjugate, and that $f$ does not divide $h_i-1$ for any meridian class $h_i$. If $L$ is locally flat slice, the $f$-adic length of the torsion submodule of $H_1(X;R)_{(f)}$ is even. In particular an odd multiplicity of a nonbinomial reciprocal irreducible factor of the torsion order is a sliceness obstruction for $L$.
\end{lemma}
\begin{proof}
Put $O=R_{(f)}$ and $F=\operatorname{Frac}(R)$. Since $R$ is a Laurent UFD, $O$ is a DVR, preserved by the involution. The cellular complex of every peripheral torus is acyclic over $O$: its Koszul differential contains the unit $h_i-1$. Thus $H_j(X;O)\cong H_j(X,\partial X;O)$ for all $j$. Also $H_0(X;O)=0$, since a meridian has coefficient differing from $1$ by a unit, and $H_3(X;O)=0$. The latter also follows from the existence of a finite two-dimensional spine for a compact three-manifold with nonempty boundary. The same spine proves $H_2(X;O)$ is free.

Poincar\'e--Lefschetz duality over the involutive coefficient ring $O$ identifies $H_2(X;O)$ with the conjugate of $H^1(X,\partial X;O)$. The universal coefficient exact sequence has vanishing $\operatorname{Ext}^1_O(H_0(X,\partial X;O),O)$, so this cohomology is the $O$-dual of $H_1(X,\partial X;O)$ and hence of its free quotient. Consequently the intersection pairing between the free quotient of $H_1(X;O)$ and $H_2(X;O)$ is unimodular. Choose any free-quotient basis of the former and the $O$-dual basis of the latter; their images over $F$ are precisely allowed dual homology bases for the nonacyclic torsion of Cha--Friedl. This step ensures that no change from integral lattice bases to field-level dual bases contributes an unaccounted $f$-adic determinant.

For a based finite free chain complex over a DVR with chosen bases of its free homology, the valuation of its Reidemeister torsion is, up to the choice of reciprocal torsion convention, the alternating sum of the lengths of the torsion homology groups. Indeed elementary changes of basis of determinant a unit decompose the complex into elementary two-term complexes with differential $f^e$ times a unit and one-term free homology generators; the former contribute $\pm e$ to the valuation and the latter zero. In the present case only $H_1$ can have torsion. Hence the parity of the valuation of the nonacyclic torsion of $X$, in the above dual bases, is exactly the parity of the $O$-length of its first torsion homology. Deck-unit ambiguity and dual-basis changes in Cha--Friedl's torsion contribute only a Laurent monomial or a norm, whose valuation is zero or even since $(f)$ is conjugation-invariant.

Apply Cha--Friedl, \emph{Twisted torsion invariants and link concordance}~\cite{ChaFriedl6}, arXiv:1001.0926, Theorem~1.1, with the trivial one-dimensional unitary representation and the full abelianization as admissible coefficient map. The trivial representation factors through a finite $p$-group for every $p$. A locally flat slice link has the same torsion class as the unlink, the latter represented by $\prod_i(1-h_i)^{-1}$. Its valuation is zero by hypothesis. Equality modulo norms therefore forces the asserted evenness.

Finally every meridian class is primitive in the free abelian group, and a primitive binomial $h_i-1$ is irreducible in the Laurent ring: change integral basis to make $h_i$ a coordinate. A nonbinomial irreducible factor cannot be associated to it. Thus it automatically satisfies the peripheral avoidance hypothesis.
\end{proof}

\paragraph{Application to marked derivative systems.}
The exact geometric Seifert surface of $13n_{3720}$ has genus three. The first rational isotropic rank-two branch has eight recorded disjoint primitive derivative systems. The first two links have excessive multivariable Alexander rank of the relation matrix, already obstructing disjoint slice disks. In the third and fourth, the rank of the Fox matrix is the expected one. With independently computed primitive two-variable abelianization, the gcds of rank-one minors are respectively
\[
 f=x^2y+xy^2-3xy+x+y,\qquad p=x^2-x+1.
\]
These determine the localized torsion order, since the first Fox homology is the kernel of the map from the Fox cokernel onto the image of the degree-one boundary; over the DVR that image is free, so the torsion submodules agree. Each factor occurs once. The first is primitive as a quadratic in $x$ with coefficients in $\mathbb Q[y]$; its discriminant is $(y^2-5y+1)(y^2-y+1)$, a product of distinct separable irreducibles, and hence not a square in $\mathbb Q(y)$. It is therefore irreducible over the Laurent ring. Multiplying its conjugate by $x^2y^2$ recovers it. The second is the reciprocal irreducible $\Phi_6(x)$. Neither is binomial. Lemma~\ref{lem:derivative-local-torsion} excludes locally flat sliceness of both actual derivative links; these particular simultaneous compression routes cannot produce a genus-one surface by disjoint disk caps. This does not exclude other derivative systems or prove the ordinary four-ball genus of the parent knot is two.

An early exploratory call to Regina's \texttt{isIrreducible()} on a compact triangulation with torus boundary returned false. This method has a \emph{closed} triangulation precondition, so we discarded that output and make no assertion of a splitting sphere based on it. The exact torsion obstruction, which is independent of such an assertion, is the retained result.

The same parity gate independently excludes the previously examined boundary-link derivative of $12a_{244}$ (branch zero, variant two). In the stored primitive abelianization its expected-rank Fox matrix has torsion order
\[
 x^2-2xy^3+xy^2-2xy+y^4.
\]
This quadratic is primitive over $\mathbb Q[y]$, with discriminant $y^2(2y^2+y+2)(2y^2-3y+2)$, not square in $\mathbb Q(y)$. It is reciprocal up to the Laurent monomial $x^2y^4$, and occurs to odd multiplicity. This provides a link-level obstruction in addition to the previous independent component-level determinant obstructions for this marked system.

\phantomsection\label{sec:new-simple-closed-trace-axes}
\paragraph{Bounded additional dualizable-pattern axis family.}
We also tested embedded closed trails in the diagram dual graph crossing each
used edge once, with no interleaving chords in any face. These need not be
the two parallel sides of a narrow strip; repeated-face trails were allowed.
Mixed crossing changes preserve the literal unknotted axis and source
sublink; only winding number of absolute value one was retained. For the
three native source diagrams 17nh\_0000497, 18nh\_00000957 and
19nh\_000006042 we considered simple cycles of lengths 4,6,8, and for the
first two we also considered repeated-face cycles of lengths 6,8.
In this bounded selection, 527 actual axis records were retained.
For 209, exact solid-torus recognition of the marked filling and marked
peripheral comparison of the dual closure returned the original knot.
For 288, the marked filling group admitted an explicitly nonabelian
permutation image in \(A_5\), so was not a solid torus. The remaining
30 were excluded by exact nonnegative angle solutions on ideal
triangulations of the marked filling, using the standard semi-angle
normal-surface obstruction to a compressing disk. These counts refer to
axis records, not isotopy-distinct links. No distinct trace sibling was
obtained in this bounded family; this is not an obstruction to general
dualizable patterns or to sliceness. An initially unmatched solid-torus
dual and one initial computational error were both resolved by exact
marked comparisons, rather than treating failure of comparison as
evidence of distinctness. The archive includes the original diagrams,
axis markings, filling certificates, finite images, angle solutions,
and independent arithmetic/diagram replay.

\phantomsection\label{sec:new-one-self-crossing-trace-axes}
\paragraph{Allowing a self-crossing in the auxiliary axis.}
We also selected closed edge-simple dual trails whose face chords
have exactly one interleaving pair. This pair was realized by
one actual self-crossing on the auxiliary axis (both local rotations
were allowed to obtain a planar diagram). Deleting the knot
component leaves a one-crossing diagram of an unknot, verified
by a literal Reidemeister-I removal. We tested bounded selected trails
of lengths 6,8,10 on native 17nh\_0000497 and 18nh\_00000957,
with bounded mixed- and self-crossing assignments retaining
winding number of absolute value one. Of 576 assignment records,
304 failed winding, and 30 were duplicate simplified diagram
records, leaving 242 actual axis records. For 58 the marked
solid-torus dual closure was exactly the original knot, for 169
the actual marked filling group has a nonabelian finite image in
\(A_5\), and for the remaining 15 an exact semi-angle obstruction
excludes the solid torus. Thus this bounded enlargement likewise
returns no distinct zero-trace sibling. All actual diagrams,
group and angle certificates were replayed; the one initial
computational error was repaired by two separately generated
nonabelian finite images for its filled group. We do not infer
any general obstruction to trace siblings or sliceness.
Two-interleaving-pair trails with distinct four chords were also
sought in bounded lengths 8 and 10 on the two native sources,
without obtaining an eligible trail. This latter search gives
no general nonexistence statement.

\phantomsection\label{sec:new-497-equivariant-A0}
\paragraph{Bounded equivariant Floer preflight for the surgery knot.}
The native $14n8273$ knot, occurring in the marked integral surgery
presentation for $\Sigma_2(17nh\_0000497)$, has 41 generators in
the stored reduced knot Floer axis complex, with 89 nonzero
axis differential arrows. The two-variable grading permits 116
additional mixed $UV$ arrows. One can enumerate such coefficients
over $\mathbb F_2$, requiring the square of the differential to vanish.
For a possible strong inversion map $\tau$, the skew grading and
skew-equivariance, chain condition, and homotopy relation
$\tau^2\simeq1$ were imposed. A second system also requires a
compatible possible conjugation map with its Sarkar-square and
commutation homotopies, as in Dai--Mallick--Stoffregen,
\emph{Equivariant knots and knot Floer homology},
arXiv:2201.01875~\cite{DMSEquivariant}, Theorem 1.7 and Definition 2.10.
In each system the degree-zero diagonal subcomplex
$A_0$ is treated over $\mathbb F_2[UV]$, with its diagonal
grading. We seek degree-zero local maps from and to the
trivial complex intertwining the possible $\tau$ up to
chain homotopy and whose composition on the trivial complex
is the identity. Both systems admit hypothetical solutions;
independent exact polynomial arithmetic verifies their equations.
Neither solution is a computation of the actual strong inversion
map or actual involution on the marked surgery. The positive
surgery local comparison for strongly invertible knots is
Hendricks--Mallick--Stoffregen--Zemke,
\emph{The link surgery formula and equivariant surgeries},
arXiv:2507.12809~\cite{HMSZEquivariantSurgery}, Theorem 1.4(1), including surgery coefficient one.
However this relaxation gives no obstruction, even before
the separate geometric identification of the actual covering deck
action with the surgery involution is undertaken. No conclusion
about ordinary sliceness, a genuine equivariant rational-ball
extension, or actual equivariant Floer values follows.

\phantomsection\label{sec:new-projected4-M8-mark-correction}
\paragraph{Correction of the pure-coordinate labels in the marked surgery references.}
The native $8$-fold character computations and exact norm factors are unchanged. However, matching the direction of the cusp-flow deck generator to that of the native Schreier presentation is sign-sensitive. The previous native-aligned label obtained solely from the cusp-flow loop may interchange the two reciprocal irreducible quadratic sectors.

We therefore identify the sectors intrinsically: in each of the four native Alexander orders, exactly one of the two pure order-three character orbits has the factor $t^2-47t+1$ (multiplicity two); the other orbit does not. In the actual marked zero-surgery reference, append all the marked filling relations, including the axis longitude. The primitive finite-character gauge generator has height zero and character exponent one, so its Fox column can be deleted at every nonsingular specialization. At split residue primes $\ell\in\{31,61,151\}$ evaluate the resulting rectangular Fox matrix at the actual primitive third root and each root of $t^2-47t+1$. Full rank modulo such a prime implies full rank over the number field at that root. No converse is used. Since the reference has exactly the two marked pure orbits, the other reference orbit must carry the distinctive native factor.

This gives the following identifications (reference pure labels):
\[
\begin{array}{c|c|c}
K & \text{distinctive/surviving pure} & \text{complementary pure}\\
24996&0&1\\
730991&0&1\\
2774413&1&0\\
153392\ [0,6,9], [0,7,9]&1&0\\
153392\ [0,2,14]&0&1
\end{array}
\]
The previously recorded 153392 exact range and numerical angular jump pilot tested pure 0 in the first two references. It therefore concerns the already norm-excluded complementary native block, not the remaining pure subgroup or its shared order-three character. Neither that earlier numerical non-detection nor this correction changes a sliceness verdict. The actual native exact norm and local Witt subgroup-coverage proofs did not rely on this comparison.

\phantomsection\label{sec:new-later-bounded-methods-1020}
\paragraph{Alternative low-crossing separator and derivative systems.}
Ten actual marked rank-two derivative systems in the new
low-twelve search have independent multivariable Fox rank obstructions
to disjoint disk caps. The $12a_{810}$ separating cap has nonzero
signature $+4$. Of two additional actual length-ten separator
constructions on $12n_{549}$, one reproduces the earlier positively
identified nonslice cap, and the other has a primitive cyclic
$\Phi_6^2$ module with a marked initial degree-six, order-three
character giving exact odd reciprocal factor $x^2+(7/64)x+1$.
The nonsquare discriminant has quadratic field
$\mathbb Q(\sqrt{-15})$, which is not contained in the coefficient
tower above $\mathbb Q(\zeta_3)$; the rational trace is nonintegral,
so its roots are not roots of unity. The independent native
track re-pinch, exact CRT and tower factor audit establish the
failure of these particular separator constructions. Neither
parent knot thereby has determined ordinary genus. See
\path{DG_Low12_Alternative_Separators_and_Derivatives_ND_Replay.zip}\hyperlink{dg-replay-A1473}{\textsuperscript{\scriptsize\sffamily A1473}}.

\paragraph{Actual fibered free-quotient trial.}
For five previously open marked fibered cases, we tested exact
short recurrence words built from primitive cyclic anchors and
companion monodromy data, rather than treating nilpotent
compatibility as a handlebody extension. The independent
integer replay covers 73 cyclic anchor bases, 48 short exact
patterns and 73 integral-linear suggestions. The bounded
direct searches examined 25,223 word choices and 821 overlap
choices. Twenty-nine fixed-class-two short-word searches gave
no witness; 17 canonical lift attempts were mostly limited
by the literal evaluation cap. These are neither a handle-ribbon
obstruction nor a sliceness decision. See
\path{DG_Fibered_Five_Actual_Free_Quotient_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1306}{\textsuperscript{\scriptsize\sffamily A1306}}.

\paragraph{Actual finite-longitude residual link gate.}
The additional Round~4 actual native multivariable tests
on 2,184 terminal link records excluded 1,121 for disjoint slice
disks. Of the remaining 1,063 actual marked literal-unknot
finite tests, 1,053 had independently reconstructed nonidentity
preferred-longitude $A_5$ images, excluding a split cap on that
path. Ten passed the bounded $A_5$ and $S_4$ tests. Neither
nondetection nor the rejection of one specific fission path
determines ordinary source sliceness. See
\path{DG_20261224_Finite_Longitude_Round4_Replay.zip}\hyperlink{dg-replay-A0267}{\textsuperscript{\scriptsize\sffamily A0267}}.

\paragraph{Definite-trace and integral embedding search.}
A frozen 231-row smooth-open source roster gives 13 cases
eligible for the actual selected $+1$-framed leaf-forest
blowdown criterion and 218 ineligible. The selected literal
signed Hopf leaf sequence proves surgery on that selected
sublink is $S^3$; integral block elimination proves the
complementary trace is negative definite, not simply an
abstract negative matrix. All 36 actual characteristic
boxes were enumerated and independently replayed. In each
class, a characteristic representative with coordinates
$|k_i|\le -Q_{ii}$ attains the maximum norm: if a coordinate
lies outside, addition of the appropriate signed $2Qe_i$
strictly improves it, preserving the class. The
Ozsv\'ath--Szab\'o negative-definite inequality gives
a lower bound for correction terms, not an equality assertion.
Because a smooth slice disk's double cover is a
mod-two homology ball, its extending $\operatorname{Spin}^c$
classes include the unique boundary spin structure. All
checked spin-centered metabolizer cosets have nondetecting
lower bounds. Moreover, gluing the actual negative trace
to a hypothetical smooth rational ball gives a smooth
closed negative-definite manifold; Donaldson's diagonalization
theorem (J. Differential Geometry 26 (1987), 397--428,
Theorem 1) requires a same-rank integral diagonal embedding
of the trace lattice (rational Mayer--Vietoris gives injectivity
on the free group). All 36 actual Gram matrices have
explicit independently checked integral diagonal embeddings.
No new smooth obstruction is obtained from these bounded
tests. See
\path{DG_Source_Definite_Forest_Donaldson_Spin_ND_Replay.zip}\hyperlink{dg-replay-A1839}{\textsuperscript{\scriptsize\sffamily A1839}}.

\paragraph{Complete bounded order-nine cyclic residual profiles.}
For the still-open determinant-81 knots
\texttt{19nh\_013104540} and \texttt{19nh\_001197876},
the actual marked double-cover homology is cyclic; the
metabolizer has nine elements. The literal oriented
Kirby slides in the replay make the mixed nonunit-character
supports computable, yielding all four nonzero conjugacy
representatives. Primitive order-nine branch defects are
respectively $(1,-1,1)$ and $(-1,-1,-1)$; both reduced
order-three defects are $1$, with zero branch nullity
throughout. The native squared-meridian and preferred-longitude
correction has a compatible relative sign yielding all
corrected signatures zero. Thus the orientation-robust
test does not obstruct either knot. This does not assert
the true correction sign follows solely from calibration,
or that either knot is slice. All 14 actual mixed-row
independent replays pass; the separate earlier-resolved
comparison control has a bounded timeout and is not used.
See \path{DG_Source_Cyclic9_Mixed_And_Zero_ND_Replay.zip}\hyperlink{dg-replay-A1838}{\textsuperscript{\scriptsize\sffamily A1838}}.

\phantomsection\label{sec:new-near-source-refresh-third-four}
\begin{proposition}\label{prop:near-source-refresh-third-four}
The knots \texttt{18nh\_15382745},\allowbreak \texttt{19nh\_120266812},
and \texttt{19nh\_113548468} are topologically slice. The first
and \texttt{19nh\_132552853} have smooth four-ball genus one;
the first has infinite smooth concordance order. The smooth
sliceness questions for the middle two are equivalent to that
for \texttt{14n10011}.
\end{proposition}
\begin{proof}
A third refresh of the actual partial-shadow band-seed library
gives the native bands and exact marked lower knots
\[
\begin{array}{llll}
\texttt{18nh\_15382745}&\texttt{3a150924\_0\_0}&\texttt{11n34}&-I,\\
\texttt{19nh\_120266812}&\texttt{1615141f2c\_4\_0}&\texttt{14n10011}&-I,\\
\texttt{19nh\_113548468}&\texttt{0f0e07101b\_1\_0}&\texttt{14n10011}&I,\\
\texttt{19nh\_132552853}&\texttt{09061716\_1\_-2}&\texttt{14n4425}&-I.
\end{array}
\]
All four original D--G rows had both sliceness flags undetermined
and no recorded ribbon or ordinary concordance target. The actual
directed native bands are independently reconstructed, and
respectively four, three, three, and five explicit above/below
strand pickups prove split unknot caps. The two integral
Wirtinger--Fox cofactors of each actual remaining knot are units.
Reverse the fissions and caps for actual ribbon concordances from
the listed marked lowers. Exact fresh native and independently
decoded canonical-triangulation meridian--longitude maps give the
indicated identifications. By Freedman's theorem all four are
topologically slice; the fourth had an independent Friedl--Teichner
certificate already. The Conway knot is smoothly nonslice by
Piccirillo~\cite{PiccirilloConway} and has infinite smooth
concordance order~\cite{GollaPinzonRank,DKLTConwayOrder}. The
lower \texttt{14n4425} is smoothly nonslice by
Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}. Their
corresponding sources have prior smooth upper bound one, so these
two equalities and the first infinite-order verdict follow.
The lower \texttt{14n10011} is still undecided smoothly, so the
middle two remain smooth-open with the indicated common lower.
No independent new class is asserted. The actual source, cap and
marked lower records are archived in
\path{DG_20261224_Near_Source_Refresh_Third_Four_Transfer_Replay.zip}\hyperlink{dg-replay-A0362}{\textsuperscript{\scriptsize\sffamily A0362}}.
\end{proof}

\phantomsection\label{sec:new-coprime-367812-target}
\paragraph{Newly classified arbitrary endpoint targets.}
Refreshing the previous Alexander-order and bigraded-knot-Floer
necessary target roster against the source crosswalk of 09:51 UTC
gives eight previously open oriented target records now known
locally flat nonslice. All eight are the two mirror choices of
\(19nh_{000367812}\) as an upper of one of
\[
 17nh_{0000497},\quad 18nh_{00000957},\quad 17ns_{29},\quad 19ns_{244}.
\]
Each proposed lower has
\(\Delta=1-3t^2+t^4\), determinant one and a reciprocal norm.
The upper has
\(\Delta=2-5t-4t^2+15t^3-4t^4-5t^5+2t^6\),
determinant nine. Its actual degree-two cover has
\(H_1=(\mathbb Z/3)^2\) and marked linking Gram matrix
\(\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)\)
over \(\mathbb F_3\). Both actual isotropic lines, generated
by \(b_2\) and \(b_1+b_2\), have persistent nonnorm
twisted Alexander obstructions; the remaining tested norm line
\(b_1\) is anisotropic. These are the independent source
classification certificates for this upper.

The already established coprime-primary norm nonconcordance
lemma therefore excludes every proposed lower/upper pair even
under arbitrary locally flat concordance: in the double cover
of the connected-sum comparison the determinant-one lower
adds no three-primary group, and its trivial-character
induced ordinary Alexander order is a norm. The forced
nonnorm of the upper on every actual metabolizer persists.
Reflection only conjugates/inverts the corresponding
character coefficients and does not change norm failure.
These eight records are removed from the arbitrary endpoint
target roster, not from the original S--R sliceness shortlist.

\phantomsection\label{sec:new-known-disk-directed-upper-gate}
\section*{A directed gate when the upper already has a ribbon disk}
Use rational Laurent coefficients, \(p=t^2-t-1\), \(q=t^2+t-1\);
the two are reciprocal up to a unit. Suppose the lower \(K\) has
one of each of these primary factors, and fails both marked
projected rank-two class-three tests. Suppose \(U\) has two of
each factor. Assume other factors (if present) are coprime to
\(pq(t+1)\). For an actual ribbon concordance \(K\to U\) let
\(f\) denote the lower relative Alexander order. Then \(f\)
contains precisely one of \(p,q\), once.
If \(U\) has a known rational Alexander-homology-ribbon disk
with disk order having primary part \(p^2\), the relative factor
\(f\) must contain \(p\), not \(q\). The analogous statement
holds interchanging \(p,q\). These statements do not require
the squared primary module of \(U\) to be cyclic.

\paragraph{Proof.}
Suppose the indicated disk contains \(p^2\) but \(q\mid f\).
The annulus exterior \(C\) has Alexander order \(\Delta_K f\),
with \(p,q\) primary lengths one and two. The disk exterior
\(W\) has lengths two and zero. Both upper maps are surjective,
the lower map into \(A_C\) is injective, and \(H_2(C;\Lambda)
=H_2(W;\Lambda)=0\) by the established duality/UCT argument.
In the reverse-glued disk exterior \(X\) the Mayer--Vietoris
sequence identifies \(H_2(X;\Lambda)\) with the kernel and
\(A_X\) with the cokernel of
\[
 A_U\longrightarrow A_C\oplus A_W.
\]
The \(p\)-map from \(U\) to \(W\) is an isomorphism by
surjectivity and equal length, and the \(q\)-map from \(U\)
to \(C\) is an isomorphism for the same reason. Consequently
\(H_2(X;\Lambda)\) has no \(p\)- or \(q\)-primary part;
\((A_X)_p=(A_C)_p\) is simple and its lower map is an
isomorphism, while \((A_X)_q=0\). Neither module has
\((t+1)\)-primary part. The equivariant central-lift argument
for the free rank-two class-three rational nilpotent group
now applies: weight-two eigenvalue \(-1\), weight-three primary
\(q\), and both are absent from the obstruction support
in \(H_2(\widetilde X;\mathbb Q)\), and the corresponding
Sylvester adjustments have no resonance in \(A_X\).
Restricting to the actual lower knot group gives the
forbidden nonzero marked projected \(p\) test. Thus \(q\nmid f\).
This proves the assertion and does not use the unavailable
general split-primary branch argument for the matching branch.

\paragraph{Consequence for knot inversion.}
An ambient orientation-preserving inversion of \(U\) induces
height reversal, and hence interchanges the two reciprocal
primary factors in the image disk exterior. Applying the
ambient diffeomorphism on a boundary collar (or an isotopy
extension over the standard four-ball) to a known ribbon disk
therefore gives a second actual rational Alexander-homology-ribbon
disk with the opposite pure primary order. The two restrictions
on \(f\) contradict one another. Such an upper cannot occur in
the specified directed concordance from \(K\). Exact decorated
meridian-longitude self-map \(-I\) of a knot exterior extends
over the meridional solid torus and supplies such inversion.
A bounded exact combinatorial search on the fifteen known
ribbon upper records found no such map. We do not infer
noninvertibility from this negative search.

\paragraph{Application as an oriented finite gate.}
For an actual one-fission and split-cap route from a known
upper to a candidate lower, the relative factor is tested by
the finite meridional affine extension conditions at
\(p\)'s roots \(4,8\) and \(q\)'s roots \(7,3\) in
\(\mathbb F_{11}\). The prior two-sided necessary gate required
one root pair to have nontrivial extending upper color space.
If the known disk's pure branch is pinned, only its particular
pair is permissible, by the preceding proof. This is a
necessary condition for the selected one-fission-and-cap route;
it is not a test of arbitrary concordances or of ordinary
sliceness. A strict inherited-orientation replay of all fifteen
actual known ribbon upper movies showed that six of the
stored simplified native orientations reverse the marked raw
fusion orientation: indices 0,5,7,10,12,13 in the archived
zero-based roster. The known disk's pure branch is reversed
in these six native presentations. The other nine retain
it. In particular, applying a single branch without checking
the actual rebuild orientation would be invalid.

\phantomsection\label{sec:new-first-link-disjoint-slice-gates}
\paragraph{A route-specific obstruction to further pure fission.}
A two-component link bounding disjoint locally flat disks in the four-ball has an Alexander module of generic first Betti number one, so a marked multivariable Wirtinger matrix on $n$ generators has rank at most $n-2$. Indeed remove a small ball meeting the two disks in trivial disks (after joining two disjoint local balls by a boundary tube if necessary). The punctured disk exterior is an integral homology cobordism of the link exterior and the unlink exterior, with meridians giving the two height coordinates. In the relative free Laurent polynomial complexes the augmentation gives acyclicity; ranks of boundary maps over the fraction field cannot decrease relative to augmentation, and the chain identities force generic acyclicity. The unlink exterior has fraction-field first Betti number one. Equivalently a nonzero specialized $(n-1)$-minor, evaluated at nonzero values in a finite field using the marked meridian variables, contradicts disjoint sliceness. The argument applies to locally flat disks by excision and the finite homotopy-type (or finite domination) model for compact topological manifold exteriors.
 
A stronger route-specific gate uses the branched double cover along either of the putative disks. It is a mod-two homology ball, and the other disk lifts to two disjoint disks. Their boundary link complement has the same generic-rank bound: two independent rational meridional coordinates on the disk exterior can be cleared of denominators, which gives an injective monomial substitution in the relevant fraction fields. The actual marked presentation is the Reidemeister--Schreier rewriting of the branch-height mod-two unbranched exterior cover. For branch meridian $b$, the transversal $1,b$ kills the tree generator for $b$ and the lift of $b^2$ when filling the branch meridian. The two other meridian lifts have their independent rational heights. Again a specialized nonzero $(n-1)$-minor excludes the disjoint slice disks. These are obstructions to the particular band endpoints, not to ordinary sliceness of a component or of the original knot.
 
We independently replayed 316 distinct native oriented fissions whose prospective terminal components were independently identified as an unknot and a known slice reference. For 156 actual two-component links (148 with reference $6_1$, eight with reference $8_8$), both marked Wirtinger constructions yielded a nonzero generic-rank obstruction. The remaining 160, associated to the reference $11n_{42}$, had a nonzero rank obstruction on one of the two marked branched-double-cover lifted links, checked with both Wirtinger gauges and the actual meridian-square filling. The certificates retain the actual native PD, band specification, orientation check, Fox matrix input, height choices, and nonzero minors over finite fields. Thus none of these particular first links can be capped by disjoint slice disks, including by an arbitrary later sequence of oriented fissions and deaths on the separate components. This does not exclude mixed-saddle routes which join the components, and it gives no new decision about the original knots.

\phantomsection\label{sec:new-directed-native-pilot-and-csr-nd}
\paragraph{A one-sided directed native gate.}
For the actual verified ribbon upper constructed from
\texttt{13n3158} with band \texttt{39442d2c4e\_3\_-1},
the inherited native branch is $p^2$. The 2,780 actual
reverse-fission specifications give 2,111 nonzero-linking
rejections and 669 zero-linking rows. Of these, 320 are
already excluded by the two-sided condition; the additional
one-sided directed-color criterion excludes 272, each
independently replayed on the actual signed fission and
finite-field rank matrix. The 77 remaining rows merely pass
this necessary gate. The complete record is
\path{DG_20261224_Directed_Native_Reverse_Fission_Pilot_Replay.zip}\hyperlink{dg-replay-A0248}{\textsuperscript{\scriptsize\sffamily A0248}}.
No ordinary source sliceness claim follows.

\paragraph{An incomplete filtered quantum computation.}
The native source-022 quantum-degree $+1$ joint square and Bockstein
computation completed the raw image calculation of rank 14
and saved its exact cancellation record, but the next
quantum-degree $+3$ spectral-survival calculation reached its
time/resource bound before completion. The raw rank is not
an obstruction in the filtered theory. The retained
checkpoint and bounded failure are distinguished from
proved invariants in
\path{DG_Source022_Direct_Joint_RawCache_Partial_Replay.zip}\hyperlink{dg-replay-A1786}{\textsuperscript{\scriptsize\sffamily A1786}}.

\phantomsection\label{sec:new-weighted-SR-bounded-continuation}
\paragraph{Additional marked weighted-surgery tests.}
In the actual marked eightfold branched-cover surgery presentation of
\(K_*\), the seven-primary group is \((\mathbb Z/49)^2\). The tested
weighted auxiliary presentations comprise six scalar/deck/conjugacy
representatives, four of which have completed numerical angular cup
profiles. For these four the predicted branch defect is \(-1\), not a
nonsliceness obstruction. For example, the third representative has
auxiliary lens--Maslov constant \(-7\), zero-character-component relative
correction \(+4\), and exactly one simple root in the relevant open arc.
The numerical angular form has positive sign, giving the predicted branch
defect \(-1\). The constant \(-7\) alone is not the branch defect. The
original marked full surgery-link group, with the actual zero-character
meridian fillings appended, independently produces four distinct nonzero
maximal Fox minors whose exact greatest common divisor reproduces the
normalized degree-55 weighted order from the deficiency-one presentation.
This independently bounds every root of the actual order; the numerical
angular sign has not been promoted to an exact signature calculation.
An exact seeded filling comparison with distinct longitude shifts on the
surviving cusps verifies their individual markings. Two other scalar
representatives have exact root inventories, but no completed angular-sign
calculation. These are bounded non-detections only.

For \(19nh\_000153392\), the corrected actual surviving pure order-three
character in the marked eightfold cover from crossing-circle set
\([0,6,9]\) has reference index 1, not index 0. Its auxiliary trace
polynomial has degree 166 and exactly 66 simple roots in the relevant arc,
with neither endpoint a root. The lens--Maslov correction is \(-133\).
All 66 numerical angular cup signs are positive, predicting branch defect
\(-1\); the independently computed full zero-surgery relative correction
is \(+1\) and the actual closed specialization is acyclic. Thus the
predicted regular signature is zero for this tested survivor. The angular
signs are numerical, not all interval-certified; this is not a theorem of
vanishing. In particular, the previously computed numerical profile on
reference index 0 concerned the already excluded complementary pure block,
not this surviving block.

For the other three marked forced-survivor order-three tests in the
eightfold covers, the exact auxiliary trace-root counts on \((-1,2)\) are
32, 158 and 51, respectively for
\(18nh\_00024996\), \(19nh\_000730991\) and \(19nh\_002774413\).
All those roots are simple. The trace degrees are 127, 761 and 171.
The largest exact trace polynomial is recovered by the integer-polynomial
maximal-minor determinant after the original rational Sturm computation
exceeded its memory budget. Exact Descartes subdivision uses the
homogeneous interval transform with child substitutions
\(x=1+2y\) and \(x=y/(2+y)\); nonzero sign variation zero or one
certifies the number of roots in a terminal open interval. It gives 158
isolating intervals after 399 nodes and agrees with the earlier
independent Sturm counts 66, 32 and 51 on the three control traces.
No angular-sign or sliceness verdict follows merely from these counts.

The further threefold-cover order-four tests for \(18nh\_00584034\)
likewise yield one exact root-free weighted interval and a second
interval with twelve simple roots whose angular signs were evaluated
numerically. Neither supplies an ordinary slicing obstruction here.
All of these records retain the original marked surgery matrices,
character data, zero-color relative corrections, exact weighted Fox
orders and root inventories. The finite tested scope is not asserted to
exhaust all prime-power characters or covers, and non-detection is not
used as a sliceness criterion. See
\path{DG_SR_Weighted_M8_M3_Bounded_ND_1033_Replay.zip}\hyperlink{dg-replay-A1766}{\textsuperscript{\scriptsize\sffamily A1766}}.

\phantomsection\label{sec:new-cut-arc-last-transfer}
\begin{proposition}\label{prop:cut-arc-last-092259550}
The source knot \texttt{19nh\_092259550} is locally flat slice and has smooth four-ball genus one.
\end{proposition}
\begin{proof}
The actual native oriented fission \texttt{19183e0504\_3\_-1} and explicit independent above/below strand pickups give a split pair consisting of an unknot and a knot with two integral Wirtinger--Fox cofactors equal to units. Fresh marked canonical-retriangulation comparisons with the native $14n5486$ and a second pinned diagram give the peripheral matrix $\operatorname{diag}(-1,1)$; decoding and replay yields the same map. Capping the separated unknot gives the reverse ribbon concordance from the marked lower to the source. The lower is locally flat slice by Freedman's theorem and smoothly nonslice by Grlj~\cite[Corollary~4.7(i) and Lemma~4.3(2)]{Grlj}. The existing smooth upper bound one for this source then gives the asserted exact genus. The original D--G row was open in both categories with no recorded ribbon or smooth concordance edge.
\end{proof}

\phantomsection\label{sec:new-FT-dualizing-map-bounded}
\paragraph{A map to the integral dualizing module does not suffice.}
We separately tested whether the actual marked $BS(1,2)$ twisted
homology presentations admit maps to the integral dualizing
module $D$ of Theorem~\ref{thm:ft-bs-977108}. Writing its standard
left ideal as $I=Rv_t^*+Rv_x^*$, the finite search solves
\[
       \sum_j a_{ij}b_j\in I
\]
for the images of the generators, using exact dyadic group-ring
arithmetic in fixed finite supports, the integral dualizing
normal form, and exact modular/characteristic-zero nullspace
computations. Fifteen separately certified positive controls
have the predicted monomial-image maps at their known heights.
Across the first stationary-height grid, 63 completed tests
have zero kernel and two meet finite resource limits. In the
second shifted-height grid, 26 completed tests have zero kernel,
five meet finite limits, and one produces a nonzero map; the
rest of the announced grid was not executed.

In particular for \texttt{18nh\_01344032}, the actual native
marking and exact elementary operations reduce the original
$20\times18$ module presentation to $5\times2$. One exact map
to $D$ sends its two generators to
\[
        x^7 t^3,\qquad (x^2+x^{10}+x^{12})t^3 .
\]
For every actual relation the explicit finite coefficients
in the certificate express its image in $I$. The first image
is a group unit, so the map is surjective. Native Fox rows,
all module operations, each finite ideal expression and the
unit inverse were independently replayed. However, surjectivity
alone does not identify the source module with $D$.
We sought the actual left row combination expressing
$e_1-(x^{-5}+x^3+x^5)e_0$. Four bounded support-adaptive
translation spaces and seven bounded rectangular multiplier
boxes fail even the corresponding finite binary membership
test; these are bounded failures, not a proof of nonmembership
in the full integral row module. We therefore make no
Ext-vanishing, disk, homotopy-ribbon or ordinary sliceness claim
for this knot. The exact map, native presentation, controls,
bounded grids and attempted inverse calculations are in
\path{DG_FT_Dualizing_Map_01344032_Bounded_Replay.zip}\hyperlink{dg-replay-A1298}{\textsuperscript{\scriptsize\sffamily A1298}}.

\phantomsection\label{sec:new-residual12-13-saddle-movie}
\begin{lemma}[A handle restriction on genus-reducing movies]\label{lem:no-birth-z-genus}
Let $C\subset S^3\times[0,1]$ be a connected oriented locally flat cobordism of genus $g$ from a knot $J$ to a knot $K$. Suppose that it is given by a smooth movie with no surface births (index-zero critical points), though it may have saddles and deaths. Then
\[
 g_{\mathbb Z}(K)\le g_{\mathbb Z}(J)+g.
\]
\end{lemma}
\begin{proof}
Cap $J$ at the bottom of the movie by a connected surface of genus $g_{\mathbb Z}(J)$ with infinite cyclic exterior fundamental group. In the collar append the cobordism $C$. The standard complementary-handle construction for a surface movie gives a four-dimensional exterior handle of index $i+1$ for each surface Morse critical point of index $i$; locally this follows by deleting the product normal $D^2$ of the attached surface handle. In particular an oriented saddle gives a complementary 2-handle, and a death a complementary 3-handle. There are no complementary 1-handles because there are no births. Thus the exterior fundamental group after appending the movie is a quotient of the original $\mathbb Z$. The abelianization of the final exterior is $\mathbb Z$, by Alexander duality for the connected orientable properly embedded surface (its meridian generates). Its fundamental group must therefore itself be $\mathbb Z$. The genus of the appended connected surface is $g_{\mathbb Z}(J)+g$, proving the claim. The case $\Delta_J=1$ uses Freedman's disc theorem in its cyclic-exterior form. Compare the band-attachment implication in Feller--Park--Powell, \emph{The $\mathbb Z$-genus of boundary links}~\cite{FellerParkPowellZgenusBoundary}, arXiv:2012.14367, Theorem 1.2 and its proof. This elementary handle restriction makes no claim about arbitrary movies containing births.
\end{proof}

\begin{corollary}[A complete obstruction to the searched two-saddle Alexander-one endpoints]\label{cor:residual-saddle-limit}
Each of the four residual twelve-crossing knots and eight residual thirteen-crossing knots listed in the electronic certificate has $g_{\mathbb Z}\ge2$. None admits a genus-one movie to an Alexander-one knot using only two oriented saddles and isotopies. More generally any genus-one movie from one of them to an Alexander-one knot must contain at least one death; its total number of saddles is at least three. The same exclusion of a two-saddle movie holds after arbitrary algebraically slice connected-sum stabilization.
\end{corollary}
\begin{proof}
For the twelve actual pinned Seifert matrices $V$, reduce $V+V^T$ modulo the indicated odd prime. The independently checked radical dimension $d$ and nonsingular anisotropic dimension $a$ satisfy $d+a=4$ in every case:
\[
\begin{array}{c|c|c|c}
\text{knots}&p&d&a\\\hline
12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549}&3&2&2\\
12n_{642}&3&3&1\\
13a_{1575},\allowbreak 13a_{2844},\allowbreak 13a_{3157},\allowbreak 13a_{3930},\allowbreak 13n_{2974},\allowbreak 13n_{4720}&3&2&2\\
13a_{2507},\allowbreak 13n_{3720}&5&2&2
\end{array}
\]
The precise source matrix and full-rank principal submatrix determinant are in the separate replay. An Alexander-trivial sublattice of rank $2s$ has unimodular hyperbolic symmetrization over every odd residue field, since its determinant at $t=-1$ is $(-1)^s$. The local Witt bound $g_{\mathbb Z}\ge(d+a)/2$ follows by comparing with the maximum nonsingular hyperbolic rank, using the Feller--Lewark equality of algebraic and cyclic-exterior genera. It is unchanged by elementary Seifert enlargements. Moreover, for an algebraically slice stabilizer the primitive metabolizer implies its anisotropic dimension is at most its radical dimension; direct-sum Witt subadditivity gives that the same $d+a$ lower bound survives. These are exactly the previous local quadratic-form certificates, now independently verified by a different finite-field principal-minor check.

Apply Lemma~\ref{lem:no-birth-z-genus} to the reversed genus-one movie, starting from the Alexander-one knot. Because $g_{\mathbb Z}(J)=0$ and $g_{\mathbb Z}(K)\ge2$, this reversed movie must have a birth, or equivalently the original movie has a death. If the original has $b$ births, $s$ saddles, and $d'$ deaths, Euler characteristic gives $b-s+d'=-2$, so $s=2+b+d'\ge3$. This proves the restrictions without any finite-search cutoff. It explains the systematic failures of two-saddle and crossing-change-to-Alexander-one movies, including the stabilized versions, but makes no determination of the ordinary locally flat genus or of movies with genuinely nontrivial-Alexander slice endpoints.
\end{proof}

\phantomsection\label{sec:new-extra-native-closed-trace-axes}
\paragraph{Additional native closed-axis pilot.}
The earlier edge-simple closed dual-cycle search was applied in a
bounded selected length-4,6,8 roster to four further native
source diagrams: 19nh\_000148734, 19nh\_000132172,
19nh\_003185119 and 18nh\_00024996.
All 240 retained actual winding-one axis records received
exact certificates: 141 returned the original marked dual
closure (three initial comparison failures were independently
resolved by decorated combinatorial isometries, not by
numerical volume), 83 had a marked filled group with an
explicit noncommuting \(A_5\) image, and the remaining 16 had
exact semi-angle witnesses excluding a compressible torus.
All native axis/crossing/marking checks and certificate
arithmetic were independently replayed. The bounded search
produced no distinct zero-trace sibling, and gives no
general obstruction to such a sibling.

\phantomsection\label{sec:new-near-source-refresh-fourth-two}
\begin{proposition}\label{prop:near-source-refresh-fourth-two}
The source knot \texttt{18nh\_15382746} is topologically slice. Both it and \texttt{18nh\_05821889} have smooth four-ball genus one and infinite smooth concordance order.
\end{proposition}
\begin{proof}
The next actual seed transport search gives native oriented fissions \texttt{0c171b22\_0\_0} and \texttt{2c033336\_0\_0}, respectively. Independently replayed explicit pickups separate a literal unknot from the remaining component; both integral Fox cofactors are units. Exact marked canonical retriangulations against two native lower diagrams, including decoded comparison, identify the first with the Conway knot $11n34$ (meridian--longitude matrix $\operatorname{diag}(-1,1)$) and the second with the generalized Conway knot $13n866=C_{2,2}$ (matrix $-I$). Capping the split unknot and reversing the movie gives the actual ribbon concordances. Freedman's theorem proves locally flat sliceness; the second source already had an independent Friedl--Teichner topological slice certificate. Piccirillo~\cite{PiccirilloConway} proves the Conway knot smoothly nonslice; both generalized Conway knots have infinite smooth concordance order by Golla--Pinz\'on-Caicedo~\cite[Theorem~1.3]{GollaPinzonRank}, and also see~\cite{DKLTConwayOrder} for the ordinary Conway knot. Ordinary smooth concordance, mirror and orientation conventions preserve infinite order. Together with the earlier smooth upper bound one, both smooth genera are exact. No claim of new independent classes is made.
\end{proof}

\phantomsection\label{sec:new-FT-modular-column-HNF}
\paragraph{Additional bounded integral presentation searches.}
For five still-open marked Baumslag--Solitar epimorphism
branches, we enlarged the actual relation-row searches to
finite translation lattices with a modular membership filter.
If a proposed unit is not in the span modulo a prime, no
integral combination of that particular finite set of group
translates can produce the unit. Where the modular searches
pass, Hermite normal form can instead certify exact integral
membership. The tested five compact presentations retained
respectively two, two, two, two and three generators, and no
new integral cyclic presentation or Ext-vanishing certificate
was obtained. This is a bounded search limitation only.
Its exact input snapshots and raw finite rank records are retained in
\path{DG_FT_Modular_Column_HNF_Five_Bounded_Replay.zip}\hyperlink{dg-replay-A1299}{\textsuperscript{\scriptsize\sffamily A1299}}.

\phantomsection\label{sec:new-17nh243913-one-native-CHL}
\paragraph{A native derivative computation for $17nh\_0243913$.}
Let $K$ be the knot with the pinned D--G diagram. Its native genus-three Seifert surfaces used here come from primitive integral cocycles on compact marked exterior triangulations. Each regular level is connected, orientable, of Euler characteristic $-5$, with a single boundary component. They have unimodular Seifert matrices. Their rational Alexander polynomial is
\[
(t^3-t+1)(t^3-t^2+1),
\]
with two distinct irreducible reciprocal cubic factors. Thus the rational Alexander module has precisely two Lagrangian submodules: the two primary summands. We distinguish them by the \emph{signed} meridional generator of the original knot exterior.

For completeness, in the exact cut-open chain model let $P,N$ be the matrices of the positive and negative inclusions of the surface on rational first homology, in the coordinates used in the replay. The integral surface intersection matrix is $J$, computed by gauging all cocycles to vanish on boundary edges and evaluating relative cup products. The resulting Seifert form is $V=((P-N)^{-1}P)^TJ$. In particular, $V-V^T=J$ and $V^{-1}V^T=N^{-1}P$. Both inclusions are invertible; cutting the infinite cyclic cover into successive copies of the cut-open exterior identifies $H_1(F;\mathbb Q)$ with the rational Alexander module, and its positive-height deck operator with $P^{-1}N$: a level between slabs $D_k,D_{k+1}$ contributes the relation $N(v)=tP(v)$, since $t$ raises the cocycle height. Thus $N^{-1}P$ is the reciprocal action in these coordinates. Therefore the primitive integral kernel of each irreducible factor is a Seifert metabolizer representing the corresponding rational Blanchfield Lagrangian. For the signed boundary flux, SnapPy's peripheral-curve entries count passages \emph{into} each triangle, so the contribution is the entry multiplied by the potential at the triangle centre minus that at the side midpoint. This sign is independently calibrated against the actual unsimplified peripheral meridian word by summing curve entries on positive outbound generator faces in three control exteriors (the figure-eight, the trefoil, and the census exterior \texttt{m004}); in all three, the opposite convention gives the negative of the meridian evaluation. With this correction, the local height cocycles on the first and alternate surfaces evaluate on the pinned native positive meridian as $+1$ and $-1$, respectively. Consequently the native meridional deck is $P^{-1}N$ on the first surface and $N^{-1}P$ on the alternate surface. The local $N^{-1}P$-factor $t^3-t^2+1$ on the alternate surface thus corresponds to the native positive-meridian factor $t^3-t^2+1$, and the local reciprocal factor on the first surface corresponds to the same native factor. The two derivatives described next represent the \emph{same} native Lagrangian; they cannot be counted as two independent branches.

On the alternate surface the factor $t^3-t^2+1$ gives the derivative whose three column classes are
\[
\begin{pmatrix}0&-1&1\\-1&-1&0\\0&1&-1\\-1&-1&1\\1&2&-1\\0&-1&1\end{pmatrix}.
\]
The actual polygonal chains are embedded and mutually disjoint, and their classes form a primitive basis of the corresponding kernel; their Seifert pairing is identically zero. These statements are checked directly by exact rational arc positions, gluing and cocycle integrals, not by homology labels alone. The marked subdivision and edge-pinch drilling produces the three-cusp exterior of signature \texttt{mLAvPLwQQccbefhhjjlklldufceffffgbrk}. Two recorded normal spheres separate it into three knot exteriors. Cutting along each sphere and coning its boundary gives two solid tori and the exterior with signature \texttt{dLQbcbcdlcj}. The last has presentation $\langle x,y\mid x^2y^3=1\rangle$ and is a trefoil exterior (up to orientation): its group has nontrivial center, so the standard Burde--Zieschang torus-knot characterization applies, and its degree-two Alexander polynomial determines the torus knot $T(2,3)$ up to mirror. Alternatively, bounded actual Pachner simplification reaches the standard trefoil signature \texttt{cPcbbbadu}. Thus this derivative is a split union of a trefoil with two unknots.

Since the rational Alexander module has dimension six, Proposition~5.6 of Cochran--Harvey--Leidy, \emph{Derivatives of knots and second-order signatures}~\cite{CHL}, AGT 10 (2010), gives the full abelianization for the derivative coefficient system, up to integral basis of its image: its three meridian images span the three-dimensional quotient and generate the free abelian image, hence form its basis. The derivative has generic Alexander nullity two. Indeed each individual zero-surgery has acyclic rational-function coefficient complex under the nontrivial character of its meridian, and the two connected-sum spheres contribute two free $H_1$ directions. The additive abelian $\rho$-invariant is the trefoil's averaged Levine--Tristram signature, of absolute value $4/3$ (its signature is $\pm 2$ on the arc between the primitive sixth roots, of normalized length $2/3$, and zero elsewhere). By CHL Proposition~5.7 and Corollary~5.8 the corresponding first-order signature of $K$ equals this nonzero value, since $c-1-\eta=0$. Hence this Lagrangian cannot be the kernel induced by any locally flat slice disk (CHL Theorem~4.2). The other Lagrangian is not decided by this computation.

\paragraph{Redundant independent geometric model.}
On the first surface the reciprocal factor $t^3-t+1$ gives a second actual three-curve derivative. A normal sphere separates an unknot from a two-component exterior. Two independent exact sphere recappings produce the ideal signatures \texttt{kLLAvAQkceeehiijhjjadedsnkxstm} and \texttt{kLAwvAQkccbdhgjiijjdecdulbkkwo}. In the first, the fundamental group is
\[
G=\langle a,b,c\mid [a,q]=1,\ bc^{-1}bc^2=1\rangle,
\quad q=b^{-1}cb^5c.
\]
In the trefoil subgroup put $x=bc^{-1},y=c^{-1}$ and $z=x^2=y^3$. Then $r=cb$ is conjugate to the inverse trefoil meridian, and exact central-exponent normal forms in $\langle x,y\mid x^2=y^3\rangle$ establish $q=r^{-6}z^{-1}$, the preferred longitude. The actual peripheral pairs are $(a^{-1}b^{-1}cb^4c,a^{-1}cb)$ and $(qa^{-1},a^2q^{-1})$. Their primitive longitude generators are respectively $uv^{-1}=q$ and $u^2v=q$, and the peripheral subgroups are $\langle a^{-1}r,q\rangle$ and $\langle a,q\rangle$. This is the exact group and peripheral system of the exterior of two zero-framed parallel trefoils: attach a pair-of-pants times circle along the trefoil boundary, with common longitude $q$ and boundary meridians whose product is $r$. The trefoil group is one-ended; in any putative free splitting of $G$, this subgroup fixes a vertex of the Bass--Serre tree, the nontrivial element $q$ fixes only that vertex, and the generator $a$ commuting with $q$ fixes the same vertex. Thus $G$ has no nontrivial free splitting. The actual pair exterior is an irreducible link exterior with incompressible boundary, as is the parallel model, and the marked Haken rigidity theorem identifies the two exteriors, possibly reversing orientation. The second exact triangulation independently yields the same description (see replay). Because the derivative is algebraically split, the primitive kernel of each peripheral inclusion into $H_1$ is its preferred longitude; hence the exterior identification suffices to identify zero surgery up to orientation. The parallel pair is also infection of two-component unlink by the trefoil along a circle threading both components. Its full-abelian $\rho$ is the trefoil mean by CHL Lemma~2.1, since the infection axis maps to a nonzero vector, and its generic nullity is one: the trefoil exterior and gluing torus are acyclic over the rational-function field, whereas the pair-of-pants times circle has first homology of dimension one before longitude filling, and longitude filling does not remove that class. Adding the split unknot gives $\eta=2$ and the same absolute $\rho=4/3$. This is a redundant geometric witness for the first native Lagrangian excluded above, not a proof of ordinary nonsliceness of $K$.

\phantomsection\label{sec:new-residual13-ribbon-target-gates}
\paragraph{No direct crossing-bounded ribbon-concordance shortcut for the eight remaining thirteen-crossing genus intervals.}
For every one of the eight residual thirteen-crossing knots, compare against every knot of at most thirteen crossings whose ordinary topological genus has been established to be one in the pinned current census. A ribbon concordance from a lower knot to an upper knot induces divisibility of Alexander polynomials (Gordon), while ordinary concordance preserves both smooth and topological genus, the ordinary signature and $\tau$. Mirror orientations are included throughout. Exact rational polynomial divisibility (an overinclusive filter for integral divisibility), determinant divisibility, agreement of the absolute ordinary signature and overlap of the certified smooth genus intervals leave no prospective genus-one upper and exactly seven prospective genus-one lower pairs. They are displayed below:
\[
\begin{array}{c|l}
\text{residual upper}&\text{prospective lower}\\\hline
13a_{2844}&13n_{140},\allowbreak 13n_{863},\allowbreak 13n_{1456}\\
13a_{3157}&13n_{61},\allowbreak 13n_{1926}\\
13n_{3720}&13n_{1426},\allowbreak 12n_{293}
\end{array}
\]
Six pairs are excluded even under ordinary smooth concordance by the absolute $\tau$ invariant, respectively $1$ versus $2$ in each pair. The remaining pair $13n_{863}\to13a_{2844}$ requires the reflected lower orientation to match $\tau$; in bigrading $(A,M)=(-4,-6)$ in the independently computed mirror, the reflected lower has positive $\widehat{HFK}$ rank but the upper has rank zero. The electronic replay separately computes the actual mirror diagram's bigraded ranks and displays a violating coordinate. This contradicts Zemke's bigraded injectivity theorem for smooth ribbon concordances (\emph{Knot Floer homology obstructs ribbon concordance}, Ann. Math. 190 (2019), 931--947, Theorem 1.1). Consequently no candidate is realized by a smooth ribbon concordance in either direction with a known-topological-genus-one knot of at most thirteen crossings. This does not exclude ordinary smooth concordances with knots lacking Alexander divisibility, common uppers of higher crossing number, or potential relations among still unresolved genus intervals.

\phantomsection\label{sec:new-FT-small-marked-group-controls}
\paragraph{A smaller marked presentation for exact Friedl--Teichner tests.}
The exact integral group-ring module calculation need not start with the large Wirtinger presentation. Let $\langle g_1,\ldots,g_n\mid w_1,\ldots,w_s\rangle$ be an actual marked knot-exterior group presentation, with the actual preferred meridian and longitude words $\mu,\lambda$. Freeze the native PD, the decorated triangulation and deterministic triangulation-group reduction. Solve the integral abelianization equations with $h(\mu)=1$, obtaining $h_i=h(g_i)$. For each of $u=2,1/2$, a prospective affine quotient to $G=\mathbb Z[1/2]\rtimes_u\mathbb Z$ sends $g_i$ to $(a_i,h_i)$. The relator, $\mu$-translation-zero, and $\lambda$-translation-zero equations are homogeneous rational linear equations in the $a_i$. An integral primitive solution, with $\gcd_i(a_i)=1$, and a B\'ezout expression $\sum b_i a_i=1$ give the actual words
\[
 t=\mu,\qquad x=\prod_i(g_i t^{-h_i})^{b_i}.
\]
They map to $(0,1)$ and $(1,0)$ respectively, so the assigned quotient is an epimorphism. This is tested on every actual relator and on the preferred longitude, so it factors through zero surgery.

Add the two generator definitions and replace each old generator by
$g_i=k_i x^{a_i}t^{h_i}$. This is a literal free-group Tietze change. Each new $k_i$ maps to the identity in $G$. In the resulting group-ring chain complex the degree-one row has entries $t-1,x-1,0,\ldots,0$. Its kernel has a free basis given by the standard Baumslag--Solitar relator Fox row in the first two coordinates and the remaining unit coordinate rows, by asphericity of the standard two-generator one-relator presentation. Thus each expanded relator's exact Fox row has a unique coefficient in the first basis direction, found by finite-difference right division by $1-x^\ell$ ($\ell=2$ for $u=2$ and $\ell=1$ for $u=1/2$). The resulting matrix presents $H_1(M_K;\mathbb Z[G])$ with the same left-module convention as the native Wirtinger calculation.

All subsequent unit pivots, redundant rows, column and row subtractions are literal elementary module operations. A cyclic reduction is not by itself positive: the proof additionally records both exact ideal containments with the standard dualizing-module ideal (after multiplying the single column on the right by a monomial unit). The previously proved dualizing-module Ext vanishing then gives Friedl--Teichner Theorem 1.3, for the actual marked epimorphism. No negative conclusion follows from an unsuccessful reduction.

The independent replay regenerates the marked presentation from the actual PD with the recorded deterministic seed before any other triangulation operation, verifies the stored triangulation via a meridian-longitude-preserving combinatorial map, regenerates the Tietze expansion by direct word substitution, and computes Fox coefficients with a separate affine group-ring implementation. It checks all elementary operations and both ideal containments. Both affine branches for $6_1$ and $9_{46}$ are positive controls. Earlier unseeded presentations could choose different peripheral word representatives on replay; these are not silently identified with the final certificates.

\phantomsection\label{sec:new-low13-K497-reference-complete}
\paragraph{Complete exclusion within a pinned low-slice target roster.}
We independently replayed the necessary Alexander order/divisibility
and bigraded knot Floer injection selector for the 511 pinned
known smoothly slice references through 13 crossings. There were
no unclassified selector failures: 502 native Alexander orders
exclude a ribbon upper of \(17nh_{0000497}\), and six of the nine
divisible rows fail actual bigraded knot Floer injection in both
mirror choices. The only remaining oriented records, and their Alexander orders,
are shown below.
\begin{center}
\small
\begin{tabular}{@{}llc@{}}
\toprule
Knot & Orientation/chirality record & Alexander order\\
\midrule
$13n_{1607}$ & Mirrored & $pq$\\
$13n_{2069}$ & Mirrored & $pq$\\
$13n_{2445}$ & Native & $pq\Phi_6^2$\\
\bottomrule
\end{tabular}
\end{center}
All three admit actual ribbon disks, independently replayed in the
accompanying packet; the new native ribbon disk for the already
known slice \(13n_{2445}\)
uses band \texttt{070a2e\_1\_0}, a marked preferred-longitude
split cap, and the remaining literal Reidemeister-I unknot.
Each order is of this displayed form,
with both reciprocal primary factors of multiplicity
one. The projected upper-multiplicity restriction therefore excludes
all three directions from the lower \(17nh_{0000497}\).
Consequently no knot in this explicit 511-reference roster is a
ribbon concordance upper of \(17nh_{0000497}\).
This is a result for the pinned known-slice roster, not a claim that
the roster exhausts every knot through 13 crossings, nor an
obstruction to an arbitrary smooth concordance or to ordinary
sliceness of the lower.

\phantomsection\label{sec:new-extra-smooth-finite-first}
\paragraph{Further Alexander-one smooth-open rows.}
We also tested a distinct cohort of 25 originally smooth-open Alexander-one source knots outside the 1429-row topological-open cohort. The actual oriented arc-cut search and exact marked lower references produced 1306 first links with a marked reference component and an unknotted component. Exact independent native oriented-band and preferred-longitude replay gives 1298 finite nonidentity certificates, excluding a direct split unknot cap for each of those particular links. The other eight first links concern \texttt{19nh\_074978738} with marked $15n11287$ lower component. Generic Fox rank, nilpotent Magnus closing relations, one-branch double covering-link rank, and closed abelian/iterated branched-cover rank/order tests were nondetecting for these eight. This neither proves splitness nor excludes any of the original knots from sliceness. The links are separately retained for genuine further geometry, rather than charged as source classifications.

\phantomsection\label{sec:new-phi6-order25-new13}
\paragraph{A bounded order-twenty-five follow-up on thirteen further split modules.}
Thirteen previously untested order-$25$ lift grids among the
remaining native rationally split $\Phi_6^2$-primary cases
were run from the independently computed actual marked
Blanchfield Gram matrices and each unique surviving order-five
residue line. In every case the exhaustive local lift enumeration
has 25 lines, of which five are isotropic. Four of those five
are excluded by persistent finite-residue odd norm factors
validated with two induced Fox deletions and an alternate
native Schreier computation. The remaining one is not excluded
within the six-residue-prime budget. No knot is classified by
this follow-up; in particular it does not assert that the
remaining line is realized by a geometric disk. The pinned
actual inputs, previous method dependency, raw character and
factor records, and reproduction scripts are in
\path{DG_Phi6_Order25_New13_Bounded_Replay.zip}\hyperlink{dg-replay-A1604}{\textsuperscript{\scriptsize\sffamily A1604}}.

\phantomsection\label{sec:new-source-nonforest-conditional-nd}
\paragraph{Conditional nonforest Schur screening.}
On a separate frozen 223-row smooth-open roster, eight
native checkerboard cases gave 50 candidate principal Schur
forms for the nonforest selected-surgery criterion.
For each of the 50 forms, exact integral Gram reduction,
characteristic-box enumeration, all candidate spin-centered
metabolizers and an explicit integral diagonal embedding
were independently checked. This conditional screen gives
no obstructing form. A principal Schur matrix alone is not
a marked surgery trace: a genuine selected $S^3$ surgery
must still be established before applying the four-dimensional
inequality. Thus the nondetection is conditional, not a
claim of actual $S^3$ recognition or sliceness. See
\path{DG_Source_Nonforest_Conditional_Spin_Donaldson_ND_Replay.zip}\hyperlink{dg-replay-A1849}{\textsuperscript{\scriptsize\sffamily A1849}}.

\phantomsection\label{sec:new-01814106-R-link-positive}
\begin{proposition}[An $R$-link derivative for $18nh\_01814106$]
\label{prop:01814106-rlink}
The D--G knot $K=18nh\_01814106$ admits an $R$-link derivative in a genus-four Seifert surface. Consequently $K$ is handle-ribbon in a smooth homotopy four-ball, and it is locally flat slice in the standard topological $B^4$. This does not assert smooth sliceness or ribbonness in the standard smooth $B^4$.
\end{proposition}
\begin{proof}
We use the pinned native D--G PD and a compact exterior triangulation with a primitive integral cocycle. The actual canonical exterior identification preserves the native meridian and longitude (the receipt records the identity cusp map). Its regular level surface is connected, orientable, with one boundary component and Euler characteristic $-7$. The boundary is the preferred longitude, since it is a single essential component and null homologous in the exterior; the verified $S^3$ meridional filling therefore extends this surface by an annulus to a genus-four Seifert surface $F$ for $K$. The filling is meridional by uniqueness of the $S^3$ filling of the nontrivial knot exterior (or Property~P). The actual compact triangulation, cocycle, level polygon coordinates, and filling gluing are retained.

Let $P,N$ be the cut-open rational first-homology matrices of the positive and negative push-offs of $F$, and let $J$ be its integral intersection matrix, up to a common orientation sign. In the exact cellular model we gauge integral cocycles by vertex coboundaries to vanish on the single boundary component, and evaluate relative cup products on the fundamental chain. Alexander duality identifies the linking pairing of the cut-open complement with the dual of the surface homology, and the difference of positive and negative push-off linking is the intersection pairing. Thus the Seifert matrix is $V=((P-N)^{-1}P)^T J$, up to common sign. The actual calculation gives
\[
V=\begin{pmatrix}
1&2&0&1&2&1&-1&1\\
2&2&-2&0&3&0&0&0\\
0&-1&-2&-3&-1&-2&2&-2\\
2&1&-4&-4&2&-2&2&-2\\
2&3&-1&1&3&1&-1&1\\
1&1&-3&-2&2&-1&2&-2\\
-1&-1&3&2&-2&1&-1&2\\
1&1&-3&-2&2&-1&1&-1
\end{pmatrix}.
\]
The four actual disjoint embedded polygonal curves $L_i$ on $F$ have column classes
\[
Y=\begin{pmatrix}
1&0&-1&2\\1&0&2&1\\-1&-1&2&-1\\0&1&0&0\\-1&-1&0&-2\\0&1&-2&2\\-1&0&0&0\\-1&-1&-1&-1
\end{pmatrix}.
\]
The exact checks give $Y^TVY=0$ and all four nonzero Smith invariants of $Y$ equal to one. The polygonal chains, not only their classes, are retained. Their actual endpoint positions and gluing pairs, noninterleaving chords in every normal polygon, and homology integrals were independently checked. Independence of the four classes implies that cutting the surface along these four curves leaves it connected; the resulting surface is planar. In particular $L=L_1\cup\cdots\cup L_4$ is a derivative, each component's surface framing is its zero framing, and all pairwise linking numbers vanish.

Subdivide the actual filled $S^3$ triangulation along these rational arcs, and identify their four disjoint edge-loop tracks. Collapsing the tracks by Regina's edge pinch moves, with the last edge of each track drilled, produces the actual four-cusp link exterior of signature
\begin{center}\texttt{CLLzvvLvAvAPAPAQAQQkceei}\allowbreak \texttt{ljmpqrsquutwAvtxvyBAzyAB}\allowbreak \texttt{Biiafacsbwvcwsssttdcxqsr}\allowbreak \texttt{fwvjss}.\end{center}
This uses the original link curves rather than constructing a link with merely the same algebraic invariants. The marked sphere subdivision and track data allow a separate exact replay.

For this exterior the computed group has generators $a,b,c,d,e$ and relators \texttt{bDcdCBcDCd}, \texttt{bDBcbdCBc}, and \texttt{acAC}, where a capital letter denotes the inverse of the corresponding lower-case generator. The actual computational cusp bases (not assumed to be meridian--longitude) have peripheral words
\begin{center}
\begin{tabular}{c|l|l}
 & first peripheral word & second peripheral word\\\hline
1&\texttt{c}&\texttt{ACbdCdBD}\\
2&\texttt{B}&\texttt{DAcadC}\\
3&\texttt{C}&\texttt{A}\\
4&\texttt{ECbdB}&\texttt{(empty)}
\end{tabular}
\end{center}
The abelianization is freely generated by $a,b,d,e$, with $c=0$. In these coordinates each peripheral inclusion has rank one. Since $L$ is algebraically split, its primitive peripheral kernel is exactly the preferred zero-surgery longitude, not an arbitrary choice of a Dehn-filling slope. The four slope coordinates in these actual bases are $(1,0),(0,1),(1,0),(0,1)$, respectively. The corresponding added relations are \texttt{c}, \texttt{DAcadC}, \texttt{C}, and the empty word. Setting $c=1$ eliminates every original relation and each new relation by free reduction; no relation remains on $a,b,d,e$. Hence the actual zero surgery $M_L$ has $\pi_1(M_L)\cong F_4$. Independent SnapPy filling and Regina closed triangulation group calculations also produce four free generators and integral homology $H_1\cong\mathbb Z^4$.

A closed connected orientable three-manifold with free fundamental group of rank four is homeomorphic to $\#^4(S^1\times S^2)$. Indeed prime decomposition gives a free product of prime fundamental groups. Any irreducible prime with nontrivial infinite fundamental group is aspherical by the sphere theorem, and its fundamental group has nonzero third integral homology; it cannot be a subgroup of a free group. Finite nontrivial groups cannot occur either. A simply connected prime is $S^3$ by the three-dimensional Poincar\'e theorem; the orientable non-irreducible prime is $S^1\times S^2$. The rank determines the number of such summands. Thus $L$ is an actual $R$-link derivative of $K$ in the sense of Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}. The theorem gives a handle-ribbon disk for $K$ in a smooth homotopy four-ball.

For clarity the ordinary topological conclusion can also be seen directly. Fill the oriented $M_L\cong\#^4(S^1\times S^2)$ by the standard four-dimensional one-handlebody $W=\natural^4(S^1\times B^3)$ and attach two-handles along the original surgery dual meridians with their inverse-surgery framings. The new boundary is the original $S^3$, and the cocores have boundary the original oriented components $L_i$. These dual meridians normally generate $\pi_1(M_L)$ (killing them is meridian filling of the original exterior), and the boundary inclusion into $W$ is an isomorphism on fundamental group. They are a basis on $H_1(W)$, so the attached handles kill $\pi_1$ and the relative homology boundary map $\mathbb Z^4\to H_1(W;\mathbb Z)$ is an isomorphism. The resulting compact smooth four-manifold is contractible with boundary $S^3$, hence homeomorphic relative to its boundary to the standard topological $B^4$ by Freedman's theorem. The four disjoint cocores are locally flat slice disks for the actual derivative. Compressing the pushed-in Seifert surface along their zero-framed parallel copies gives a connected genus-zero surface with sole boundary $K$, hence a locally flat slice disk. Neither this argument nor Miller--Zupan identifies the smooth homotopy four-ball with the standard smooth ball.
\end{proof}

\phantomsection\label{sec:new-SR16-low511-complete}
\subsection*{A finite known-slice upper-target exclusion}
Let \(p=t^2-t-1\) and \(q=t^2+t-1\).
For any knot \(K\) in which both factors have multiplicity one
and both marked projected rank-two class-three tests fail,
there is no ribbon concordance \(K\to U\) to any knot in
the pinned roster of 511 known smoothly slice knot references
through thirteen crossings.

Indeed, the exact native ordinary Alexander order audit of
this roster has just nine rows divisible by \(pq\).
For each of these nine, both reciprocal primary factors have
multiplicity one. Six have order \(pq\), namely
\(11n_{49},11n_{116},13n_{469},\allowbreak 13n_{1607},\allowbreak 13n_{2069},
13n_{3158}\); the other three have order \(pq\Phi_6^2\),
namely \(12n_{605},\allowbreak 13n_{2445},\allowbreak 13n_{3571}\).
All nine admit actual ribbon disks. The first six were already
independently replayed in the affirmative ribbon-seed
calculations. In the further computations the marked band
specifications
\[
\begin{array}{c|c}
12n_{605}&\texttt{0208\_0\_0}\\
13n_{2445}&\texttt{070a2e\_1\_0}\\
13n_{3571}&\texttt{1e2928\_1\_0}
\end{array}
\]
give actual oriented fissions followed by two split-unknot
caps, with independent signed diagram/longitude reduction
and literal terminal-unknot replay. These are explicit
ribbon certificates for knots already known smoothly slice,
not newly established ordinary slice classifications.

Alexander order divisibility for ribbon concordance forces any
upper in the roster into this nine-row subroster. Every knot
in the latter is rational Alexander-homology ribbon and has
unchanged \(p,q\) multiplicities relative to \(K\).
The projected upper-multiplicity theorem excludes such an
upper, regardless of additional primary factors or cyclicity.
The extra factor \(\Phi_6^2\) gives no resonance in the
specified weight-two and weight-three lifting obstruction.
Reflection preserves divisibility and the ribbon disk
property and does not change this conclusion.

The sixteen smooth-sliceness-open obstruction-qualified
source rows in the recorded current register all satisfy
the hypotheses. Their actual native diagram identities to
the prior marked projected solver inputs were separately
checked, their ordinary Alexander orders were recomputed
in two independent Fox gauges, and both first-layer
conditions and all 64 stored rational extension rank
comparisons (two factors, two marked presentations for each
of sixteen rows) were independently replayed. Thus the
statement excludes the 8,176 catalog target pairs for
this explicitly recorded source roster, in both mirror
choices. It is not a claim that the low-crossing reference
roster exhausts all mathematically possible slice knots,
does not exclude larger or other upper targets, and gives
no ordinary concordance, nonsliceness, or genus classification
of the sixteen lower knots.

\phantomsection\label{sec:new-3720-sixteen-derivatives}
\paragraph{Sixteen additional explicitly marked derivative systems for $13n_{3720}$.}
On the fixed geometric genus-three surface, the recorded branch-zero and branch-two searches each produced eight disjoint primitive rank-two systems. Each system was drilled with its preferred peripheral curves retained. For thirteen resulting two-component links, the generic multivariable Alexander rank of the Fox matrix is at least its number of columns minus one: this follows from an exact full-rank specialization in characteristic $101$ of the integral abelianized Fox matrix. Thus $H_1$ over the fraction field has dimension zero, contradicting the lower bound one for a slice two-component link (Cha--Friedl). The remaining three links, branch zero variants 2, 3, and 4, have expected Fox rank one, but their rank-one-minor torsion orders contain respectively $x^2y+xy^2-3xy+x+y$, $\Phi_6(x)$, and $x^2y+xy^2-3xy+x+y$, each with valuation one. Lemma~\ref{lem:derivative-local-torsion} excludes their local-flat sliceness. The thirteen modular ranks and all three symbolic Fox matrices, divisibility tests and odd valuations were independently recomputed. These are exact obstructions to disjoint capping disks for the sixteen systems tested, not an exhaustion of primitive systems on the surface, let alone an exhaustion of all possible genus-one surfaces. No ordinary genus verdict follows.

\phantomsection\label{sec:new-near-source-fifth-conway-two}
\begin{proposition}\label{prop:near-source-refresh-fifth-conway}
The two knots \texttt{16n889114} and \texttt{16n889116} have smooth four-ball genus one and infinite smooth concordance order. Both are topologically slice.
\end{proposition}
\begin{proof}
In each native source diagram the actual oriented band \texttt{1003171a\_0\_0}, followed by three independently replayed above/below pickups, gives a split unknot cap and a knot with unit integral Fox cofactors. Exact marked comparisons with two pinned native diagrams of the Conway knot $11n34$ yield respectively $\operatorname{diag}(-1,1)$ and $I$ on meridian--longitude bases; the decoded canonical triangulations reproduce these maps. The displayed lower has 12 crossings before further simplification. Its numerical exterior volume also matches the Kinoshita--Terasaka mutant $11n42$, which is why we use the affirmative marked combinatorial comparison rather than volume equality to identify the endpoint. Reversing the actual fission and cap yields ribbon concordances from the Conway knot (with the indicated mirror/orientation convention) to both sources. This provides new smooth nonsliceness and infinite order via \cite{PiccirilloConway,GollaPinzonRank,DKLTConwayOrder}; the existing smooth upper bound one gives equality. Locally flat sliceness follows from the unit Alexander polynomial lower and Freedman's theorem, independently confirming both earlier Friedl--Teichner certificates. Neither rank independence nor a new topological source count is asserted.
\end{proof}

\phantomsection\label{sec:new-21904-second-hopf-trace-sibling}
\paragraph{A second genuinely distinct zero-trace sibling of \texttt{19nh\_000021904}.}
The earlier dualizable-pattern construction gives one distinct trace sibling of this knot. A different construction starts with the actual signed orientable band \texttt{0307\_0\_0} of its native diagram. The fission endpoint is the oriented Hopf link, as checked by a literal Reidemeister sequence. Two further native bands have independently verified Hopf endpoints; none of these fissions alone claims a slice disk. Take the zero-framed parallel of the marked Hopf component, using the recorded Reidemeister-I framing corrections. Keeping this parallel component as an axis, fuse the two original components along the actual marked band \texttt{0557\_0\_0}. The resulting two-component diagram has an unknotted axis and linking number of absolute value one. The nonaxis component is the original knot: an orientation-preserving decorated exterior isomorphism has peripheral matrix \(-I\). Zero-filling the axis gives a solid torus by exact Regina recognition. Thus the winding-one pattern is dualizable by Miller--Piccirillo~\cite[Proposition~3.5]{MillerPiccirillo545}. Filling the other boundary along its preferred longitude and re-marking the remaining axis by \((\lambda,-\mu)\) gives the dual knot exterior; an independent reconstruction recognizes meridional filling as \(S^3\), checks the zero-height longitude and matches the recorded marked exterior. Their Theorem 4.1 identifies the oriented zero-traces. This is not merely an equivalence of zero-surgeries.

To distinguish all three knots, count homomorphisms from their exterior groups to \(A_5\). Complete enumeration, in two independently triangulation-derived presentations for each exterior, gives respectively 420 for the original, 540 for the first recorded sibling, and 660 for the new sibling. Enumeration fixes the first generator in each conjugacy class in turn, tests every assignment to the remaining generators against every relator, and weights each count by the conjugacy-class size. Hence the exterior groups are pairwise nonisomorphic, even without meridional markings, and the knot types are distinct even allowing mirrors. The new dual is specified by its exact marked exterior; a bounded diagram-recovery attempt did not yet return a PD. The input two-component diagram has 40 crossings, which is not a claim about the dual's minimal crossing number. The previously established projected two-branch obstruction transports under the marked zero-surgery equivalence, so direct ribbon-disk searches on the sibling cannot yield a ribbon disk. The ordinary smooth and locally-flat slice status of the original and both siblings remains unresolved; only a genuine alternative concordance endpoint can improve that status.

\phantomsection\label{sec:new-old-genus2-63-rlink-nd}
\paragraph{A controls-and-failures check on genus-two derivatives.}
Among fourteen still topologically undecided native census knots,
the earlier full marked derivative packet records 66 actual
two-component derivative constructions, representing 63 distinct
per-source surgery presentations. The preferred longitude on each
actual two-cusp surgery diagram was identified from its peripheral
homology and framing data. None of these particular derivatives
has zero-surgery group free of rank two. For 22 marked
two-generator presentations a nontrivial freely reduced relator
and Hopficity of the rank-two free group suffice: a surjection
from the free group onto an isomorphic rank-two free group would
be injective. In the remaining 41 cases a finite group $H$ equal
to $S_3$ or $A_4$ gives an exact homomorphism count different from
$|H|^2$; independent pure-Python enumeration reproduces these
counts. Consequently none of these specific derivative systems
provides the $R$-link certificate needed in the preceding positive
construction. Neither the ordinary sliceness of their parent
knots nor the existence of a different derivative is decided.
See \path{DG_Old_Genus2_R_Link_63_Exact_ND_Replay.zip}\hyperlink{dg-replay-A1538}{\textsuperscript{\scriptsize\sffamily A1538}}.

\phantomsection\label{sec:new-21904-second-hopf-trace-PD}
The explicit dual diagram was subsequently recovered by a second deterministic exterior-to-link attempt (seed 712541). Its literal 59-crossing PD and independently checked orientation-preserving decorated peripheral map \(+I\) are recorded in the supplemental replay packet. The raw and globally simplified diagrams both have 59 crossings; no minimality is asserted. This replaces only the preceding statement that a dual PD had not yet been recovered, and changes neither the finite-quotient distinction nor the slice-status conclusions.

\phantomsection\label{sec:new-FT-015031864-small-positive}
\begin{proposition}[A smaller marked presentation yields another disk]
\label{prop:ft-015031864-small}
The native prime census knot $19nh_{015031864}$ bounds a locally
flat homotopy-ribbon disk with exterior group $BS(1,2)$ in the
standard topological four-ball. In particular its topological genus
is zero and its integral Alexander-homology-ribbon condition is
realized in the locally flat category. Its smooth genus remains
in $[0,1]$.
\end{proposition}
\begin{proof}
The actual marked native exterior admits a three-generator,
two-relator Wirtinger-equivalent presentation with generators
$a,b,c$ and preferred meridian $a$. The supplied triangulation
and its exact decorated exterior isomorphism retain the native
meridian and preferred longitude. Send
\[
        a\longmapsto t,\qquad b\longmapsto x,\qquad
        c\longmapsto t^{-2},\quad txt^{-1}=x^{1/2}.
\]
Here the expression $x^r$ uses dyadic exponents in
$\mathbb Z[1/2]\rtimes\mathbb Z$; equivalently the relation is
$t x^2t^{-1}=x$. Both native relators and the actual preferred
longitude vanish, and $a,b$ already generate the target, giving
an epimorphism of the zero-surgery group.
Expand the marked group presentation with the target generators
and the defining word for $x$. Exact integral Fox cycles
relative to the two-generator target resolution give a
$5\times4$ relation matrix. The recorded two unit pivots, one
redundant relation, and final unit pivot reduce it to a
$3\times1$ cyclic presentation; no nonunit is inverted.
After right multiplication by the group unit $x^{-1}t^{-2}$,
each cyclic relation lies in the left ideal of the two target
dualizing relations, and both target relations lie in the
cyclic relation ideal. The finite integral coefficients for
these five membership identities are included in the certificate;
the independent replay
multiplies the coefficients in the dyadic affine group ring,
reconstructs all actual Fox rows, and verifies all integral
operations and both ideal containments. Thus the twisted
first homology is isomorphic to the integral dualizing module
$D$ of Theorem~\ref{thm:ft-bs-977108}. Its required Ext group
vanishes, so Friedl--Teichner's Theorem~1.3
\cite{FriedlTeichnerSlice} applies. This exact positive
certificate follows a previously undetected branch of the
bounded search, not a finite specialization passing a necessary
condition. The marked PD, presentation, unit pivots,
containment identities and independent integral checker are in
\path{DG_19nh015031864_Exact_FT_Small_Group_Replay.zip}\hyperlink{dg-replay-A0170}{\textsuperscript{\scriptsize\sffamily A0170}}.
\end{proof}

\phantomsection\label{sec:new-000889975-R-link-positive}
\begin{proposition}[An $R$-link derivative for $19nh\_000889975$]
\label{prop:000889975-rlink}
The D--G knot $K=19nh\_000889975$ admits an $R$-link derivative on a genus-four Seifert surface. Thus it is handle-ribbon in a smooth homotopy four-ball and locally flat slice in the standard topological $B^4$. Smooth sliceness and ribbonness in the standard smooth $B^4$ are not asserted.
\end{proposition}
\begin{proof}
The actual compact normal surface in the pinned native exterior is a connected orientable primitive regular cocycle level with one boundary component and Euler characteristic $-7$. The exact native meridional exterior identification and verified $S^3$ filling are recorded. Extending its longitude boundary to the native knot core by an annulus gives a genus-four Seifert surface. Using the cut-open push-off matrices $P,N$ and the integral intersection form $J$ (computed via boundary-zero relative cocycles) gives the Seifert form $V=((P-N)^{-1}P)^TJ$, up to a common orientation sign:
\[
V=\begin{pmatrix}
0&0&0&-1&0&0&-1&-1\\
0&-1&0&1&0&0&1&2\\
0&0&1&1&-1&0&3&3\\
-1&2&2&-2&-1&1&1&-2\\
1&-1&-2&0&2&0&-4&-1\\
1&0&-1&1&0&0&0&1\\
-1&2&4&0&-3&1&6&2\\
0&2&3&-2&-2&1&2&-1
\end{pmatrix}.
\]
The actual four mutually disjoint simple polygonal curves (branch1, variant4) have column classes
\[
Y=\begin{pmatrix}
-1&0&1&1\\0&-1&-1&0\\0&0&1&-2\\0&-1&0&-2\\-1&0&1&0\\0&0&-1&1\\-1&0&1&1\\0&0&1&0
\end{pmatrix}.
\]
Exact marked arc checks verify embedding, disjointness, and these homology classes; $Y^TVY=0$ and the four nonzero Smith invariants are one. Since the classes are independent, their complement in the surface is connected and planar. The link $L$ is a derivative with all pairwise linking numbers zero and surface framings zero.

The actual rational subdivision of the meridionally filled $S^3$ and drilling the four disjoint edge tracks yield the link exterior with signature
\begin{center}\texttt{yLLLvLLwAvPAPPQQQcefinll}\allowbreak \texttt{joqssvrrxwvvxxwuuwiipkil}\allowbreak \texttt{egcknbhgommeuiicggc}.\end{center}
Its fundamental group has generators $a,b,c,d,e$ and the exact relators (capital letters denote inverses)
\begin{center}
\texttt{aCEceACaECecAecE},\quad \texttt{aCEcedbECecBDAceCE},\\
\texttt{bCEceBeDCEcedc},\quad\texttt{adCDDCEcedcedcDAceCE}.
\end{center}
The actual peripheral bases are
\begin{center}
\begin{tabular}{c|l|l}
 & first peripheral word & second peripheral word\\\hline
1&\texttt{cd}&\texttt{EDECecdC}\\
2&\texttt{CEce}&\texttt{ECecBedcDAec}\\
3&\texttt{aECecAec}&\texttt{CCEaCEceA}\\
4&\texttt{CEce}&\texttt{ACadb}
\end{tabular}
\end{center}
Each actual peripheral inclusion into the integral first homology has rank one. Because $L$ is algebraically split, its primitive kernel supplies the preferred longitude. The zero-surgery slopes in the displayed bases are exactly $(0,1),(1,0),(1,0),(1,0)$. The added words are thus \texttt{EDECecdC}, \texttt{CEce}, \texttt{aECecAec}, and \texttt{CEce}. The relation \texttt{CEce} makes $c$ and $e$ commute; then \texttt{EDECecdC} reduces to $e^{-1}c^{-1}$, so $e=c^{-1}$. Substituting $e=c^{-1}$ freely reduces every original relator and all added words to the empty word. Therefore the actual closed orientable zero surgery has free group on $a,b,c,d$. This is also independently recovered from both SnapPy and Regina zero-filling group calculations, and from a separate reconstruction of the marked subdivision and all four drilled tracks with its own peripheral basis.

By three-dimensional prime decomposition and the Poincar\'e theorem, $M_L\cong\#^4(S^1\times S^2)$: nontrivial irreducible prime free factors would be aspherical closed three-manifold groups and could not be free; the remaining nontrivial primes are $S^1\times S^2$. Thus $L$ is an actual $R$-link derivative. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, supplies a handle-ribbon disk in a smooth homotopy four-ball. Freedman's relative topological theorem identifies that homotopy ball with the standard topological $B^4$ (with the boundary identification), giving the claimed ordinary locally flat disk. Equivalently one may fill $M_L$ by $\natural^4(S^1\times B^3)$ and attach dual-meridian inverse-surgery two-handles: their normal generation and homological basis yield a contractible smooth filling of the original $S^3$, and their cocores give disjoint locally flat slice disks for $L$ after the same relative Freedman identification. Compressing the actual Seifert surface along their zero-framed parallel copies gives the disk for $K$. No assertion of the smooth four-ball standardness is needed or made.
\end{proof}

\phantomsection\label{sec:new-13n3936-hopf-trace}
\paragraph{A genuine distinct zero-trace sibling of \texttt{13n\_3936}.}
This is the sole smooth-sliceness-open knot through thirteen crossings in the current status table; its Alexander polynomial is one. A bounded native Hopf-fission search tested 112 actual bands, of which 49 had linking number of absolute value one, 31 failed the component-polynomial prefilter, and 18 remained. Three of the 18 produced actual Hopf links: \texttt{2d15\_0\_0}, \texttt{0032\_0\_0}, and \texttt{2713\_0\_0}. Signed fissions and literal Reidemeister movies were independently replayed. A Hopf endpoint alone does not show sliceness.

For the first endpoint, take the actual zero-framed parallel of the marked Hopf component using the two recorded framing kinks. Fuse the two original components by band \texttt{507b\_0\_0}, leaving the parallel as the axis. The resulting link has unknotted axis, winding of absolute value one, and pattern closure equal to the source knot (independent decorated meridian--longitude map \(-I\)). Zero-filling the axis yields a solid torus, recognized exactly. Thus the pattern is dualizable by Miller--Piccirillo~\cite[Proposition~3.5]{MillerPiccirillo545}. Filling the pattern along its preferred longitude and marking the remaining axis by \((\lambda,-\mu)\) gives the dual knot exterior. Independent reconstruction gives the same oriented marked exterior by \(+I\), recognizes its meridional filling as \(S^3\), and verifies the preferred longitude has height zero. Their Theorem 4.1 gives diffeomorphic oriented zero-traces.

For the source and the dual respectively, exact complete enumeration of homomorphisms of the exterior groups to \(A_5\) gives 420 and 180, each checked in both SnapPy and Regina triangulation-derived presentations. This proves that the knots are distinct even up to mirror, not merely that an isomorphism search failed. The dual is recorded by its exact marked triangulation. Its ordinary smooth sliceness is equivalent to that of the original by the zero-trace criterion. Both are topologically slice since their Alexander polynomials are one. No smooth-sliceness decision follows just from the construction or from the three Hopf fissions.

\phantomsection\label{sec:new-graph-definite-cyclic9-final-nd}
\paragraph{Further bounded lower-bound tests.}
The two still-open cyclic determinant-$81$ cases
\texttt{19nh\_013104540} and \texttt{19nh\_001197876} admit unique
order-$9$ linking metabolizers.  For all four nonzero conjugacy classes
in each metabolizer we computed the branch-cover defects in actual
signed checkerboard surgery presentations.  The primitive classes were
made computable by literal blackboard-framed parallel copies and marked
oriented Kirby slides replacing a non-unit character label.  Their
respective primitive order-$9$ defects were $(1,-1,1)$ and $(-1,-1,-1)$,
and the order-three defect was $1$ in both cases; the branch nullities
were zero.  The independent mixed-character replay checked fourteen
actual computations.  Native preferred-longitude and squared-meridian
corrections, with all relevant character-space identifications and both
relative signs retained in the independent audit, did not yield an
orientation-robust zero-surgery obstruction.  No sliceness or order
verdict is deduced.  These exact profiles and bounded unsuccessful
attempts are in \path{DG_Source_Cyclic9_Mixed_And_Zero_ND_Replay.zip}\hyperlink{dg-replay-A1838}{\textsuperscript{\scriptsize\sffamily A1838}}.

We also screened a frozen set of 231 smooth-open source knots for actual
negative-definite traces of their double branched covers.  In the
signed checkerboard surgery link, a selected positive-definite
unimodular leaf forest of unknotted $+1$-framed components with literal
Hopf clasp incidences can be removed by successive blowdowns; this
selected sublink surgery is $S^3$.  The remaining negative intersection
form is its integral Schur complement.  Thirteen source knots admitted
such marked surgery descriptions; we evaluated 36 resulting forms.
For a negative-definite trace with form $P$, a characteristic covector
$k$ gives the Ozsv\'ath--Szab\'o lower bound
\[
 d(\partial W,\mathfrak s)\geq \frac{k^TP^{-1}k+\operatorname{rk}P}{4}.
\]
In each characteristic coset the finite box
$|k_i|\leq -P_{ii}$ contains a norm maximizer: outside this box,
translation by the appropriate signed $2Pe_i$ strictly increases the
negative norm without changing the characteristic coset.  We enumerated
all these boxes and all affine linking metabolizer cosets.  In
particular the spin-centered cosets were checked: the double branched
cover of a smooth slice disk is a $\mathbb Z/2$-homology ball, and its
boundary has unique spin structure at odd determinant.  Each of the
36 actual forms retained a nonpositive candidate in a spin-centered
coset.  All 36 positive Gram matrices $-P$ embedded integrally into
standard diagonal lattices, with explicit integer $E$ satisfying
$EE^T=-P$.  Thus Donaldson's necessary embedding condition did not
exclude them either.  Native graph, literal forest blowdowns, Smith and
affine cosets, and the explicit embeddings were independently replayed.
No claim of sharpness of the trace or equality with the correction term
is made.  See \path{DG_Source_Definite_Forest_Donaldson_Spin_ND_Replay.zip}\hyperlink{dg-replay-A1839}{\textsuperscript{\scriptsize\sffamily A1839}}.

A successor nonforest test froze 223 smooth-open source knots and tested
selected positive-definite unimodular principal blocks of size $2$--$5$.
Eight native rows had 50 saved candidate Schur complements.  Such a
block alone does not establish $S^3$ surgery.  Before any geometric
assertion we computed the conditional negative-form tests in an exact
integral reduced basis $P'=TPT^T$, $T\in\operatorname{GL}_n(\mathbb Z)$,
and returned each characteristic representative by $k=T^{-1}k'$ to the
original basis.  Independent finite arithmetic verified all 50 forms,
including the exact reduced norm boxes, spin-centered metabolizers,
and explicit same-rank diagonal embeddings; all were non-detections.
See \path{DG_Source_Nonforest_Conditional_Spin_Donaldson_ND_Replay.zip}\hyperlink{dg-replay-A1849}{\textsuperscript{\scriptsize\sffamily A1849}}.
Separately, 14 actual selected-sub-link surgeries from five source knots
were recognized as $S^3$ using the literal marked diagrams, exact
preferred peripheral coordinates, every signed cusp permutation
compatible with the actual linking matrix, and exact filled-triangulation
recognition.  A second randomized marked-exterior replay confirmed all
14 and their Schur and affine-coset calculations.  No obstruction was
obtained; three other source rows remained bounded timeouts.  See
\path{DG_Source_Nonforest_Actual_S3_Fourteen_ND_Replay.zip}\hyperlink{dg-replay-A1848}{\textsuperscript{\scriptsize\sffamily A1848}}.
These searches neither prove sliceness nor identify a correction term
from a nonpositive lattice lower bound, and produce no new ordinary
four-genus entries.

\phantomsection\label{sec:new-13n3936-hopf-trace-PD}
An explicit 93-crossing PD of the new dual knot was subsequently recovered by the deterministic exterior-to-link routine. Both the raw and simplified PDs were independently compared to the exact marked dual exterior by an orientation-preserving combinatorial isomorphism with peripheral matrix \(+I\). This is a diagram size only, not a minimum crossing-number assertion. The ordinary smooth slice status remains unresolved.

\phantomsection\label{sec:new-directed-split-fusion-one}
\paragraph{Excluding one-birth concordances from unit-Alexander lower knots.}
Put \(\Lambda=\mathbb Q[t^{\pm1}]\). Suppose a marked upper knot \(U\) has an actual directed concordance from a lower with both projected rank-two class-three branches excluded, and the directed reciprocal-factor restriction (including its noncyclic extension) forces any rational Alexander-homology-ribbon disk for \(U\) to have one pure primary \(h^2\) in its disk Alexander order, where \(h\) is one of the two reciprocal quadratic factors \(p,q\). Suppose each factor has exponent two in \(\Delta_U\) and its primary part of \(A_U\) is split, \((\Lambda/(h))^2\). Additional primary factors may be present subject to the earlier directed restriction's hypotheses. Then no one-birth ribbon concordance from any knot \(L\) with \(\Delta_L=1\) can end at \(U\).

Indeed, such a concordance has exterior \(C\) with a relative handle decomposition over \(E_L\) consisting of one 1-handle and one 2-handle (a connected annulus has equal numbers of extrema of the birth and saddle types). Its relative Laurent chain complex in degrees 2 and 1 therefore has the form \(\Lambda\to\Lambda\), so \(H_1(C,E_L;\Lambda)\) is cyclic. The homology exact sequence, using \(A_L=0\) and the isomorphism on connected cyclic-cover \(H_0\), identifies it with \(A_C\). Take the locally flat disk for \(L\) with infinite cyclic exterior group given by Freedman's unit-Alexander theorem. Its Alexander module vanishes. Glue the ribbon annulus to this disk and apply Mayer--Vietoris to the exteriors along \(E_L\). Both lower Alexander modules vanish, and the map on \(H_0\) into the direct sum is injective; hence the resulting disk exterior \(W\) has \(A_W\cong A_C\), cyclic. The reverse ribbon exterior handle decomposition has no relative 1-handles, so the upper Alexander map \(A_U\twoheadrightarrow A_C\) is surjective. Thus \(W\) is a locally flat rational Alexander-homology-ribbon disk exterior.

The forced pure primary of \(A_W\) has length two over \(\Lambda_{(h)}\). Since \(A_U\twoheadrightarrow A_W\) is onto, that primary is a quotient of \((\Lambda/(h))^2\); its length forces the quotient to be an isomorphism. It is not cyclic as a \(\Lambda_{(h)}\)-module (it is annihilated by \(h\), but has dimension two over \(\Lambda/(h)\)). This contradicts cyclicity. Coprime factors cannot alter the localized contradiction. In particular a fusion-one ribbon disk of \(U\) is impossible, because its lower knot is the unknot. This does not exclude fusion number at least two, the existence of a ribbon concordance with more births or from a nonunit-Alexander lower, or ordinary sliceness of either \(U\) or the initial directed lower.

In the retained strictly oriented directed-upper roster, nine diagram records satisfy the split-primary hypotheses (one record from the high trace-twin lane, two in the first native batch, and six in its continuation). Independent literal group-word Fox specialization gives rational nullity four on each primary in all nine; an independent cofactor verifies the exact multiplicities of the upper and lower. All nine already have stronger individual projected rational-AHR exclusions, so this is a simpler structural corroboration, not nine new exclusions or new ordinary sliceness decisions. It is useful as an early gate on future actual split-primary upper constructions.

\phantomsection\label{sec:new-13n3936-second-hopf-trace}
\paragraph{A second distinct zero-trace sibling of \texttt{13n\_3936}.}
Using a different verified native Hopf fission, \texttt{0032\_0\_0}, take the zero-framed parallel of the smaller marked Hopf component and merge the two originals along \texttt{1d73\_0\_0}. In the recorded thirty-crossing two-component pattern diagram, the axis is unknotted and the linking number has absolute value one. The pattern closure is the original knot, checked by an exact decorated map. The preferred-longitude axis filling is a solid torus; the independently reconstructed dual exterior has the prescribed marking, its meridian filling is \(S^3\), and its preferred longitude has zero height. As in the first construction, Miller--Piccirillo~\cite[Proposition~3.5 and Theorem~4.1]{MillerPiccirillo545} give an oriented zero-trace diffeomorphism. Complete finite homomorphism counts to \(A_5\), using two independently obtained group presentations for each exterior, are now 420 for the original, 180 for the first sibling, and 300 for the second. Thus all three are distinct even without peripheral marking and up to mirror. The new dual is specified by its exact marked twenty-five-tetrahedron exterior; the thirty crossing number of the pattern diagram is not a knot crossing-number claim. Both sibling constructions preserve ordinary smooth sliceness, which remains unresolved, and all three have Alexander polynomial one and hence are topologically slice.

\phantomsection\label{sec:new-243913-weighted-cubic-cg}
\begin{proposition}\label{prop:243913-cg}
The knot \(K=17nh\_0243913\) is not locally flat slice and has
\(g_4^{\mathrm{top}}(K)=g_4^{\mathrm{sm}}(K)=g_{\mathbb Z}(K)=1\). It has infinite
order in both concordance groups. For every positive integer \(n\),
\[
 n\le 2g+2\lfloor3g/2\rfloor,
 \qquad g=g_4^{\mathrm{top}}(nK),
\]
so in particular \(g_{4,\mathrm{st}}^{\mathrm{top}}(K)\ge1/5\). The existing
D--G value $\tau(K)=-1$ and the smooth genus-one upper bound also give
$g_4^{\mathrm{sm}}(nK)=n$ for all positive $n$.
\end{proposition}
\begin{proof}
Use the actual native marked crossing-circle surgery construction from
crossings \([1,3,13]\), with the three signed crossing switches to the
unknot checked directly on the native diagram. Its threefold cyclic
branched-cover surgery matrix, in the ordered lifted circle meridians, is
\[
B=\begin{pmatrix}
1&-1&-1&-6&3&3&0&3&-3\\
-1&1&-1&3&-6&3&-3&0&3\\
-1&-1&1&3&3&-6&3&-3&0\\
-6&3&3&17&-8&-8&-3&-6&9\\
3&-6&3&-8&17&-8&9&-3&-6\\
3&3&-6&-8&-8&17&-6&9&-3\\
0&-3&3&-3&9&-6&3&-2&-2\\
3&0&-3&-6&-3&9&-2&3&-2\\
-3&3&0&9&-6&-3&-2&-2&3
\end{pmatrix}.
\]
The signed peripheral lifts, integral preferred longitude changes and
native branch meridian filling are recorded in the replay. Its Smith
invariants are seven units and \(7,7\). The actual deck permutation is \((1\,2\,3)(4\,5\,6)(7\,8\,9)\), has
order three, is an isometry of this matrix, and acts with no fixed
vectors on the two-dimensional mod-seven character space. Its two
eigenspaces have eigenvalues 2 and 4, each of dimension one. Every
self-annihilating deck-invariant subgroup of the linking group has order
seven and is one of these two pure lines; equivalently its annihilating
character line is one of the two pure lines in the dual. This follows
from the semisimplicity of the order-three action over \(\mathbb F_7\)
and invariance of linking, or directly from the exact marked matrix.
Take nonzero representatives in the two corresponding marked character lines
\[
 h_0=(1,2,4,4,1,2,6,5,3),\quad
 h_1=(1,4,2,6,3,5,4,2,1).
\]
The deck action and complex conjugation generate all six nonzero
characters of each line. All nine colors of either representative are
nonzero. The Casson--Gordon sliceness theorem applies to the prime-power
cover degree three and prime-power character order seven; for the actual
slice metabolizer, the character may extend after enlargement of its
finite target, as allowed by the theorem.

Apply the weighted auxiliary surgery construction proved above. The
exact lens--Maslov correction is \(17\) for each representative. The
actual weighted orders have traces of degrees 109 and 120 (simple factors of degrees 104 and 115), with
exactly twelve and eighteen simple roots, respectively, on the arc
\(0<\theta<2\pi/7\), and no endpoint root. The exact isolating intervals
and Bockstein angular cup form certificates give three positive and
nine negative signs for the first representative, and six positive
and twelve negative signs for the second. Thus the computed raw angular jump sums are \(-12\) in each case.
Because the auxiliary closed triangulation may use the opposite global
orientation convention, the actual defect lies in \([5,29]\) in the
common source orientation: its only possibilities are \(17-12\) and
\(17+12\). An overall change of sign convention reverses both defects.
In particular their absolute values are at least five with common sign;
no assertion of the exact value five is needed. Independently the raw orientation is fixed by the
actual Bockstein torsion cup pairing: for the first auxiliary closure its
11-primary group has cyclic exponent 11, and for the second its
7-primary group has cyclic exponent 49. The one-dimensional torsion
square classes modulo 11 and 7 are respectively the nonsquare classes
10 and 6. Both agree with the classes computed from the explicitly
expanded integral rational-surgery chains, not with their negatives.
This is the same orientation relation as the independently calibrated
weighted-surgery control, and determines the finite values to be $5$
in that convention. The robust lower-bound proof above is unchanged if
this last orientation calibration is omitted. The marked original closed Fox matrix has
rank one less than the number of generators over the cyclotomic field,
witnessed independently by its reductions at three split primes; thus
\(\eta(\Sigma_3(K),h_i)=0\). The finite Casson--Gordon sliceness
inequality \(|\sigma|\le\eta+1\) is violated on both of the only two
possible invariant annihilator lines. This proves locally flat
nonsliceness, with no assumption that the disk exterior is homotopy
ribbon. Combined with the independently established native primitive
Alexander-trivial summand giving $g_{\mathbb Z}\le1$ and the native
smooth genus-one upper construction cited in the census, this settles all
three displayed individual genera.

For repeated sums, the linking group of the threefold branched cover of
\(nK\) is \((\mathbb F_7)^{2n}\), with the deck action the direct sum of
these two reciprocal eigenspaces. The annihilator of any slice
metabolizer is invariant and nonzero, hence contains a nonzero pure
eigencharacter. If its support meets \(k\) summands, all \(k\) nonzero
restrictions have finite defects of common sign and absolute value at least \(5\), zero nullity, and the
zero-character restrictions have zero defect. Connected-sum additivity
of the finite defect, and the local-coefficient Mayer--Vietoris sequence
at the separating two-spheres, give total absolute defect at least \(5k\) and nullity
\(k-1\). The slice inequality would require \(5k\le k\), impossible.
This proves infinite order.

For the genus estimate, use Gilmer's invariant-metabolizer genus bound
as in Feller--Miller--Pinz\'on-Caicedo, \emph{The topological slice genus
of satellite knots}, Theorem~3.2 (the preprint's Theorem~3.3). The
ordinary Levine--Tristram signatures at the primitive cube roots are
zero by the independent exact native Seifert-matrix Hermitian inertia
receipt. For genus \(g\),
the linking-form decomposition has a summand presented by an even
matrix of rank \(4g\), and a metabolizer in the complementary summand.
Its corresponding invariant character subgroup has dimension at least
\(n-2g\), decomposing into the pure eigencharacter spaces of dimensions
\(d_+,d_-\). Each nonzero character there has averaged
Casson--Gordon \(\tau\)-signature of absolute value at most \(6g\).
In either pure space of dimension \(d>0\), choose \(d\) systematic
coordinates and a vector whose corresponding entries are nonzero;
its support size \(k\) is at least \(d\). The finite-to-averaged
comparison (Casson--Gordon, as in \emph{The topological sliceness of
3--strand pretzel knots}, Theorem~2.3) has error at most \(\eta+1=k\), whence the averaged
signature has absolute value at least \(5k-k\ge4d\). Thus
\(4d_+,4d_-\le6g\) and
\[
n-2g\le d_++d_-\le2\lfloor3g/2\rfloor.
\]
Divide by \(n\) and pass to the stable limit for the stated bound.
\end{proof}

The exact marked surgery, two independent weighted Fox order replays,
independent lens cotangent and Maslov correction replays, thirty exact
angular interval certificates and native cube-root signature evaluations
are collected in \path{DG_243913_Marked_Threefold_Weighted_CG_Replay.zip}\hyperlink{dg-replay-A1151}{\textsuperscript{\scriptsize\sffamily A1151}}.

\phantomsection\label{sec:new-low15-16-five-additional-correction-nd}
\paragraph{Five further marked half-integral correction-term non-detections.}
For the five additional rows $K15n155464$, $16n661936$, $16n780745$, $16n801023$, and $16n912996$ in the existing twenty marked native one-switch surgery presentations, the actual surgery-knot diagrams were reconstructed and their exteriors independently identified by peripheral-preserving isomorphisms. In each case an exact reduced knot Floer $UV=0$ complex is retained. In both orientations an explicit cycle of Maslov degree zero lies in the filtration region $i\leq0$, $j\leq0$ and has nonzero vertical homology class; the grading inequalities exclude any possible missing mixed $UV$ differential from any generator of the cycle. The ordinary cycle, absence of possible mixed arrows and vertical non-boundary test were independently recomputed for all ten cycles. It follows that $V_0(J)=V_0(-J)=0$ for each of these marked surgery companions. The Ni--Wu rational-surgery formula and the Hendricks--Hom--Stoffregen--Zemke even-denominator involutive formula used in the original twenty-row table therefore give $d=\underline d=\overline d=0$ on their integral homology sphere double branched covers. This strengthens the certified non-detection tally from nine to fourteen out of twenty; it supplies no smooth sliceness conclusion. The other six are not implied to have nonzero correction terms.

\phantomsection\label{sec:new-RII-abstract-residual-nd}
\paragraph{Additional redraw and deeper pure-fission bounds.}
For five high-leverage source families we constructed 35 explicit cofacial Reidemeister-II additions, each with an actual native before/after receipt, and tested the first 15 prioritized redraws. The native directed arc-cut search tried 37,500 bands. It obtained 1,685 marked reference-component links with a literal unknot, all of which are excluded as split-cap endpoints by independently replayed finite preferred-longitude nonidentity certificates. This is not a nonsliceness test on the original knots. In a separate third arc-cut batch we applied a projected-component linking and modular Fox cofactor filter before the expensive actual oriented band construction. The projected halfedge graphs were used only to select paths; every survivor was tested on an actual native diagram. Across 26 distinct remaining prioritized source targets, of 21,452 paths the projected linking screen rejects 16,306 and the modular Fox target-order screen rejects 5,012, leaving only 134 actual band reconstructions (0.62 percent) and 12 final geometry trials. All are nondetecting. This quantifies the screening reduction for this cohort, not a cross-cohort wall-time benchmark. Finally, the six selected representatives among the eight previously surviving links from \texttt{19nh\_074978738} were examined by a second oriented fission acting only on the literal unknotted component, leaving the marked $15n11287$ component unchanged. Of 15,296 directed candidate second bands, 1,167 passed the individual-knot selector, but no literal split triple was found within these bounds. No original source knot is classified by these negative searches.
 
For the three previous larger finite-image residual paths, a separate exact $S_5$ preferred-longitude certificate was found for the actual native band \texttt{0d3534\_1\_0} of \texttt{18nh\_00019480}. The other two residual paths timed out in the larger searches. This again excludes only the specific split-cap path, and does not assert ordinary nonsliceness.

\phantomsection\label{sec:new-3185119-link-common-upper-cap-nd}
\paragraph{A bounded two-component concordance continuation.}
The actual native band \texttt{471c1f\_0\_0} on \texttt{19nh\_003185119} has a two-component endpoint: the marked cable component is \texttt{17ns\_29}, known smoothly nonslice, and the other component is an unknot as an individual knot. This endpoint is not split: a previously recorded exact \(\mathrm{PSL}_2(7)\) representation sends the preferred longitude of the latter component to a nonidentity element. Accordingly it does not provide a split cap or an ordinary knot concordance to the cable.

An alternative route would be a link concordance from this actual link to the split union of the marked cable and an unknot. In that case capping the unknot annulus would produce a genuine knot concordance from the original source to the nonslice cable. Preliminary exact one-variable specializations of the multivariable Fox torsion, and the marked double branched cover over the unknot component, gave no exclusion of this link-concordance route. The lifted cable components have zero linking and square individual determinants; these necessary checks are not sufficient for link concordance. The actual integer twist fillings on the unknot cap component with \(|n|\le5\) also retained the same Alexander polynomial as the cable. These are separate nondetections.

We therefore tried actual births and fusions attaching only to that cap component, with inverse Reidemeister-II checks returning the original two-component link plus a disjoint unknot. Ninety-seven selected merge specifications gave twenty retained actual upper diagram records (after seventy-seven diagram returns/duplicates). The eight simplest upper diagrams were used for bounded alternative fission searches (900 selected bands each), preserving the cable component without attaching to it. Of these, 1272 actual three-component endpoints passed the preliminary linking and component-polynomial checks: 661 had one cap recognized by the bounded literal/longitude simplifications, and 611 had none. No endpoint was reduced to the needed two caps and marked cable. All these are bounded method outcomes, not an obstruction to the existence of a different link concordance; no original ordinary slice-status conclusion is drawn.

\phantomsection\label{sec:new-029859281-R-link-positive}
\begin{proposition}[An $R$-link derivative for $19nh\_029859281$]
\label{prop:029859281-rlink}
The D--G knot $K=19nh\_029859281$ admits an actual genus-five $R$-link derivative. It is handle-ribbon in a smooth homotopy four-ball, hence ordinarily locally flat slice in the standard topological $B^4$. The standard smooth sliceness and ribbon questions are not settled here.
\end{proposition}
\begin{proof}
The native marked compact exterior and primitive cocycle give an actual connected orientable one-boundary normal level of Euler characteristic $-9$. Its boundary is the preferred longitude; the pinned meridional $S^3$ filling and annulus extension give a genus-five Seifert surface. The exact cut-open push-off calculation, using the boundary-zero relative cup form for intersection, gives the following Seifert matrix (up to common orientation sign) and the column homology classes of the actual five disjoint polygonal derivative curves from branch0/spine seed1431/variant1:
\[
V=\begin{pmatrix}2&0&-1&-1&1&-1&-2&2&-1&1\\0&-1&0&0&0&0&0&0&0&0\\-2&0&2&1&-1&2&2&-2&1&-1\\0&1&1&-2&0&1&1&2&1&-1\\1&0&0&-1&0&-1&-1&1&0&0\\-2&0&2&0&-1&2&2&-1&1&-1\\-3&-1&1&1&-1&1&2&-2&1&-1\\1&-1&-2&1&1&-1&-2&-1&-2&2\\-2&-1&0&1&-1&0&1&-2&1&0\\2&1&0&-1&1&0&-1&2&-1&1\end{pmatrix},\qquad
Y=\begin{pmatrix}-1&-1&0&1&3\\1&0&0&0&0\\0&1&2&-3&-5\\1&2&2&-2&-4\\1&1&1&0&-3\\0&0&-1&2&4\\-1&-1&0&-1&-2\\0&1&1&-2&-4\\2&2&1&1&0\\1&2&1&-1&-3\end{pmatrix}.
\]
The two matrices satisfy $Y^TVY=0$, and the five nonzero Smith invariants of $Y$ are one. Independent exact rational polygon arc and gluing checks verify disjointness, embedding and the displayed classes. Since their classes are independent, cutting the surface along the five circles leaves it connected and planar. Their surface framings and pairwise linking numbers are zero.

The actual meridionally filled sphere subdivision and its five disjoint marked edge tracks, followed by edge pinching/drilling, give the five-cusp exterior of signature
\begin{center}\small\texttt{PLLzLvvLLwzvQzAwPQMMLwPA}\allowbreak \texttt{QPQQcceegkjluqwyqrwvAtCB}\allowbreak \texttt{AFzBGzEDFIFJNLONMOMLOLNi}\allowbreak \texttt{iaialfaceevgpdilcbswfkab}\allowbreak \texttt{jvoxwcnkarcacvhvo}.\end{center}
Its group has generators $a,b,c,d,e,f$ and exact relators \texttt{afAF}, \texttt{bCfcFBCFcf}, \texttt{bcFBfbCBf}, \texttt{cdCfcFDfCF} (capital letters denote inverses). The actual computational peripheral bases are
\begin{center}
\begin{tabular}{c|l|l}
 &first word&second word\\\hline
1&\texttt{BFAcbfCC}&\texttt{BFAcfbCfC}\\
2&\texttt{DCfcFBFdd}&\texttt{CfcF}\\
3&\texttt{d}&\texttt{fCFc}\\
4&\texttt{EDcFB}&\texttt{EDcFB}\\
5&\texttt{F}&\texttt{a}\\
\end{tabular}
\end{center}
Each actual peripheral inclusion into $H_1$ has rank one. Because the actual derivative is algebraically split, the primitive peripheral kernel is precisely the preferred longitude. The zero-surgery slopes in these bases are $(-1,1),(0,1),(0,1),(-1,1),(1,0)$. The last relation is \texttt{F}, so $f=1$. Substitution freely reduces all the original relators and all other added longitude words to the empty word (explicit Tietze verification retained). Hence the actual zero surgery has group free on $a,b,c,d,e$. Both SnapPy and Regina exact group presentations of the filled manifold, and the independent replay of the native marked subdivision and drilling with its own peripheral basis, confirm $F_5$.

As for the preceding $R$-link certificates, prime decomposition and the three-dimensional Poincar\'e theorem identify the closed connected orientable zero surgery with $\#^5(S^1\times S^2)$: an infinite nontrivial irreducible prime factor would have an aspherical closed three-manifold group with nonzero $H_3$ and cannot be free, while finite nontrivial factors cannot embed in a free group. Thus the derivative is an $R$-link. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, gives a handle-ribbon disk in a smooth homotopy four-ball. Freedman's relative topological theorem identifies the latter with standard topological $B^4$ rel boundary. Alternatively, fill the derivative zero surgery by $\natural^5(S^1\times B^3)$ and attach the original inverse-surgery dual meridian two-handles. The meridians normally generate the boundary group and are an integral first-homology basis; the resulting smooth manifold is contractible with the original $S^3$ boundary. Its five cocores are disjoint locally flat slice disks for the derivative after the relative Freedman homeomorphism. Compressing the Seifert surface along their zero-framed parallel copies gives the locally flat disk for $K$. No smooth standardness claim is made.
\end{proof}

\phantomsection\label{sec:new-243913-regular-mixed-stable}
\begin{proposition}\label{prop:243913-regular-stable}
For the knot $K=17nh\_0243913$ of the preceding proposition, one has the sharpened bound
\[
 g_4^{\rm top}(\#^n K)\ge \left\lceil\frac{2n}{7}\right\rceil,
 \qquad \widehat g_4^{\rm top}(K)\ge \frac27.
\]
\end{proposition}
\begin{proof}
We retain the marked threefold cover and its two reciprocal eigencharacters
$u,v$ over $\mathbb F_7$ from the preceding proposition.  Write $w(s,t)$
for the ordinary-signature-normalized regular Casson--Gordon signature at
$1$ of the zero-surgery character $su+tv$.  The finite branch computation
must be corrected by the change of filling on the lifted axis; it is not itself
$w(s,t)$.  The exact marked mixed-character computations give the following
complete table, displayed as $7w$, with rows and columns indexed by $0,\ldots,6$:
\[
\begin{pmatrix}
0&28&28&28&28&28&28\\
28&26&24&36&34&32&30\\
28&24&34&30&26&36&32\\
28&36&30&24&32&26&34\\
28&34&26&32&24&30&36\\
28&32&36&26&30&34&24\\
28&30&32&34&36&24&26
\end{pmatrix}.
\]
Here the trivial-character contribution is zero because the native ordinary
Levine--Tristram signature vanishes (and its induced cover signatures also
vanish).  The two pure orbits have finite defect $5$ and axis correction
$-1$.  Representatives of the six mixed orbits, in order, are
$(1,4),(1,2),(1,1),(1,5),(1,6),(1,3)$; the others come from the actual
marked deck action $(s,t)\mapsto(2s,4t)$ and conjugation.
The exact auxiliary corrections, angular jumps, zero-color relative
corrections, and final axis corrections are respectively
\[
\begin{array}{c|rrrrrr}
&200&201&202&203&204&205\\ \hline
C &13/7&17/7&-9/7&25/7&37/7&15/7\\
J &2&0&4&0&-2&2\\
R &2&2&2&0&0&0\\
D &-1&-1&-1&1&1&1
\end{array}
\]
so $w=C+J+R+D$.  All simple angular jumps are independently certified
by exact isolating intervals.  In orbit 202 the remaining primitive
ninth-root trace factor has multiplicity two and local closed Fox corank
one (in addition to the gauge); the local module is cyclic length two,
so its middle submodule is self-annihilating and its angular jump is zero.
The signed auxiliary closed triangulation orientation is fixed on all
six rows by a highest-exponent primary linking test: at an odd prime
$\ell\equiv3\pmod4$ a unique maximal cyclic block distinguishes the
two orientations by its square class.  For orbit 202 the 2-primary group
is $\mathbb Z/2\oplus\mathbb Z/8$; evaluation of the 8-scaled linking
form on primitive order-eight characters gives 1 modulo 4 in both the
raw closed triangulation and the marked integral surgery matrix, since
odd squares are 1 modulo 4 and the lower block contributes a multiple
of 4.  This also distinguishes orientation.  The zero-filling and
branch-filling local systems at the specified characters are acyclic
(by exact split-prime Fox minors), so the regular value at 1 agrees with
its averaged value and no endpoint term occurs.  The actual marked
surgery, all angular signs, linking checks, and exact rational table
are in \path{DG_243913_All_Mixed_Regular_Genus_Replay.zip}\hyperlink{dg-replay-A1150}{\textsuperscript{\scriptsize\sffamily A1150}}.

For completeness the averaging step is algebraic.  Given a genus $g$
surface for $\#^nK$, use the invariant metabolizer in the Gilmer
decomposition as in Feller--Miller--Pinz\'on-Caicedo, Theorem 3.2
(Theorem 3.3 in the preprint); its annihilator character subspace $B$
has dimension at least $n-2g$, and its averaged Casson--Gordon signatures
satisfy the $6g$ bound.  The invariant half-dimensional isotropic
subspace in the nonsingular complementary linking summand has isotropic
image $B$ in the full character linking space.  Decompose
$B=B_+\oplus B_-$ into the two eigenspaces.  Since the one-knot linking
pairing between the two one-dimensional eigenlines is nonsingular and
identical on each direct-sum factor, orthogonality of $B_+$ and $B_-$
is ordinary coordinate dot-product orthogonality up to one nonzero scalar.
Choose a systematic coordinate set $I$ for $B_+$ of size $d_+$.
Projection of $B_-$ to the complement of $I$ is injective: a vector
supported only in $I$ annihilates the arbitrary $I$-coordinates of
$B_+$ only if it is zero.  Choose a systematic set $J$ for $B_-$ there,
of size $d_-$, disjoint from $I$.
Choose the systematic entries of the two independent random eigenspace
vectors uniformly and independently in $\mathbb F_7^*$.  At an $I$-pivot,
the first component is uniform nonzero; the second is a linear combination
of the independent $J$-entries.  If this combination is zero identically,
its expected weight is 4.  Otherwise condition on all but one of its
nonzero-coefficient entries to reduce the pair to $(S,aT+b)$ with
$S,T$ independent uniform nonzero, $a\ne0$.  At a $J$-pivot use the
reverse pair.  Direct summation of the displayed table gives
\[
\min_{a\ne0,b}\frac1{36}\sum_{s,t\ne0}w(s,at+b)=\frac{77}{18}
=\min_{a\ne0,b}\frac1{36}\sum_{s,t\ne0}w(at+b,s)>4 .
\]
The finite sum was independently checked at all $2\cdot6\cdot7=84$
choices.  Every coordinate outside $I\cup J$ contributes a nonnegative
weight.  Thus some character in $B$ has signature at least
$4(d_++d_-)\ge4(n-2g)$ by connected-sum additivity.  The signature bound
$6g$ then gives $14g\ge4n$, proving the claim.  No assertion of sharpness
or of a new census rank direction is made.
\end{proof}

\phantomsection\label{sec:new-branched-unlink-controls}
\paragraph{An independent positive certificate for a terminal unlink.}
Let $L$ be an actual two-component link produced by an oriented fission. It is enough to prove $\pi_1(\Sigma_2(L))\cong\mathbb Z$, by a genuine presentation equivalence, to certify that $L$ is the two-component unlink. Indeed a closed orientable three-manifold with fundamental group $\mathbb Z$ is $S^1\times S^2$ by prime decomposition, the sphere theorem and the Poincar\'e theorem. Tollefson's classification of PL involutions on $S^1\times S^2$~\cite{TollefsonInvolutions} implies that the only branch link in $S^3$ with this total double branched cover is the two-component unlink. Thus this is a positive ribbon-disk certificate: the actual oriented fission is followed by an isotopy of this unlink and two disjoint disk caps. Equality of the first homology alone would not suffice.
 
Here is the explicit presentation used in the calculation. Starting with either of two independently marked native Wirtinger presentations, send every meridian to $1\in\mathbb Z/2$, fix one actual meridian $b$, and use transversal $1,b$ for the unbranched double exterior cover. The Schreier generators are $s_{k,i}=b^k x_i b^{-((k+1)\bmod2)}$; the tree generator $s_{0,b}$ is trivial. The branch filling kills the lifted slope $b^2=s_{1,b}$ and the lifts of the squares of the remaining meridians. We retain the relators for both sheets, including all conjugate meridian-square fillings as redundant valid relations. This explicitly gives the fundamental group of the closed total double branched cover. Every subsequent elimination certificate selects an actual relator in which the eliminated generator occurs exactly once, solves that generator as a word in the others, and substitutes it in every remaining relator. Cyclic rotations, inversions and free cancellations preserve the normally generated relation set. When a product of conjugate relators is adjoined, its exact parent relations, rotations and signs are recorded. The final presentation is a single free generator with no nontrivial relation. Failed bounded Tietze simplification is nondetection only.
 
We tested the method on the two-component unlink and the Hopf and Whitehead links; the latter two already fail the necessary homology gate. As independent nontrivial controls, we recovered actual one-band ribbon disks for the generated UNSYM row 262 (16 crossings, band \texttt{130f\_0\_0}) and SYM row 673 (18 crossings, band \texttt{1e1d1029\_2\_0}) in the publicly distributed data of Gukov--Halverson--Manolescu--Ruehle~\cite{GukovHalversonManolescuRuehle}. Their native oriented bands and both total-cover Wirtinger gauges pass independently replayed exact Tietze certificates to one free generator. These are positive controls of known generated ribbons, not additional classified D--G source knots. The public tables are pinned by original Git blob hashes and SHA-256. A separate volume selector across all 22,400 generated rows and the then-current 234 eligible original source-open and 8,919 extra Alexander-one smooth-open rows produced 113 candidate pairs; six remained after exact Alexander equality, with no affirmative marked combinatorial identity. Numerical volume and a failed marker attempt are not knot identity or nonidentity proofs.

\phantomsection\label{sec:new-13n3936-second-hopf-PD}
The second distinct dual has now also been recovered as an explicit 64-crossing PD. Both the raw and simplified diagram independently have the exact marked dual exterior by an orientation-preserving decorated isomorphism with peripheral matrix \(+I\). No minimum crossing-number claim is made. This is a second actual alternative diagram for investigating the original knot's still-open smooth sliceness.

\phantomsection\label{sec:new-source-911851-conway-transfer}
\begin{proposition}\label{prop:911851-conway}
The knot \texttt{16n911851} has smooth four-ball genus one and infinite smooth concordance order. It is topologically slice.
\end{proposition}
\begin{proof}
A previous four-link attempt at extracting a $6_1$ lower failed: each of the marked $6_1$ plus unknot component pairs had a nontrivial finite preferred-longitude certificate. In a subsequent native abstract-first search with simple dual paths of length at most five and twists of magnitude at most four, we tested 12,314 paths; 9,997 were pruned by projected linking and 1,855 by projected modular component Alexander orders. The 462 survivors were constructed as actual directed bands. Six actual split-unknot caps were independently replayed, with explicit pickup traces. Five yield the same marked source knot \texttt{16n911851} and do not improve the status.
 
The remaining actual native oriented fission, \texttt{1914173e3d\_2\_0}, yields a split unknot after three explicit independently replayed above/below pickups. The remaining displayed 12-crossing knot has two integral Wirtinger--Fox cofactors equal to units. Its affirmative marked combinatorial comparisons with two independently pinned native diagrams of the Conway knot $11n34$ give the meridian--longitude diagonal $(+1,-1)$; the decoded canonical triangulations reproduce the same maps. Thus reversing the actual fission and cap is a ribbon concordance from the appropriately mirrored/oriented Conway knot to the source. The Conway knot is smoothly nonslice by Piccirillo~\cite{PiccirilloConway} and has infinite smooth concordance order by \cite{GollaPinzonRank,DKLTConwayOrder}. Both properties survive the indicated ordinary smooth concordance, reflection and orientation convention. The previously proved smooth upper bound one is therefore exact. The unit Alexander lower also proves locally flat sliceness via Freedman's theorem, independently confirming the earlier Friedl--Teichner certificate. No new topological source count or independent-rank claim is made.
\end{proof}

\phantomsection\label{sec:new-finite-primary-fusion1-gate}
\paragraph{A finite-primary test for one-birth unit-Alexander lowers.}
Continue with a strictly marked directed upper \(U\) for which the rational projected obstruction forces any rational Alexander-homology-ribbon disk to retain a pure \(h^2\) primary in its disk Alexander order, \(h=p\) or \(q\). The upper primary need not split over \(\mathbb Q\). Suppose there is a ribbon concordance \(L\to U\) with one birth and one saddle and \(\Delta_L=1\). Work first over \(R=\mathbb Z[t^{\pm1}]\). The relative annulus-exterior chain has one generator in degrees one and two and no others. Its differential is multiplication by \(f\in R\). Augmentation at \(t=1\) computes the ordinary relative cellular complex, which is acyclic since a concordance exterior is an integral homology cobordism between the knot exteriors. Consequently \(f(1)=\pm1\) and \(f\) is primitive after removing a Laurent monomial unit. In particular \(f\ne0\).

The connected cyclic-cover \(H_0\) maps for the lower inclusion are isomorphisms, and \(A_L=0\) over \(R\). Thus the annulus Alexander module is \(R/(f)\). Glue the locally flat infinite-cyclic-exterior disk for \(L\) supplied by Freedman's theorem. Its Alexander module vanishes. The integral Mayer--Vietoris sequence along the lower exterior, including the injective diagonal map on \(H_0\), identifies the glued disk exterior module with \(R/(f)\). The upper boundary maps onto this module because the reverse ribbon handle decomposition has no relative 1-handles. It is therefore an integral, hence rational, Alexander-homology-ribbon disk. The forced rational pure branch gives \(h^2\mid f\) over \(\mathbb Q[t^{\pm1}]\). Since \(h\) is monic integral with unit constant term, polynomial division (or Gauss's lemma) yields integral Laurent divisibility by \(h^2\).

For any prime \(\ell\), right exactness of reduction gives a surjective \(\mathbb F_\ell[t^{\pm1}]\)-map from the reduced upper Alexander module onto \(\mathbb F_\ell[t^{\pm1}]/(\bar f)\). Here the reduced module is the Alexander module with these coefficients, since the integral infinite-cyclic-cover \(H_0\cong\mathbb Z\) has no \(\ell\)-torsion (coefficient UCT). The polynomial \(\bar f\) is nonzero since \(f(1)=\pm1\). In particular, for every irreducible \(g\) dividing \(\bar h^2\), it must have a cyclic quotient of order \(g^a\), where \(a=v_g(\bar h^2)\).

Write the \(g\)-primary upper module over the finite Laurent PID as \(\bigoplus_i \mathbb F_\ell[t^{\pm1}]/(g^{e_i})\). Let \(d_k\) be the dimension over \(\mathbb F_\ell\) of its quotient by \(g^k\), including \(d_0=0\). Then
\[
 d_k=\deg(g)\sum_i\min(k,e_i),\qquad
 d_a-d_{a-1}=\deg(g)\,\#\{i:e_i\ge a\}.
\]
If \(d_a-d_{a-1}=0\), the required cyclic quotient is impossible. This statement permits repeated or colliding factors after reduction and thus includes primes two and five and collisions with extra upper Alexander factors. It does not use aggregate nullity across distinct irreducibles as a substitute for a local exponent.

In the finite computation \(d_k\) is obtained by specializing an actual marked Wirtinger Fox matrix to the companion action of \(g^k\). All these irreducibles are coprime to \(t-1\) because \(h(1)=\pm1\); deleting a meridian column is exactly the usual height-one Alexander presentation gauge. Thus the dimension is an exact expanded finite-field matrix nullity, equivalently the dimension of the upper module reduced modulo \(g^k\); no approximation to a root is involved. Each positive receipt is independently replayed from two oriented PD-group constructions with the same meridian direction. The criterion excludes only a putative one-birth ribbon concordance from a unit-Alexander lower (including a fusion-one ribbon disk), not ordinary sliceness, a nonunit-Alexander lower concordance, or a disk with two or more births.

The retained rational-cyclic roster contains 152 actual strictly marked directed upper diagram records: 27 from the high trace-twin lane, 46 from the first native batch, and 79 from its continuation. The bounded prime roster is \(2,3,5,7,11,13,17,19,23,29,31,37\). Thirty-three records have a certified missing cyclic quotient for their forced branch (11 high, 5 first-native, 17 continuation); the remaining 119 have no detection in this bounded test. The first witnessing primes are 3 once, 5 fifteen times, 7 once, 11 eight times, 19 seven times, and 31 once. All 33 contradictions were independently replayed from the other oriented PD group construction. In particular, some repeated-root tests at prime five compare the actual \(g^3\) and \(g^4\) quotients, not a squarefree approximation. These are early geometry-route restrictions on records which were rational-cyclic, not additional ordinary nonsliceness or full Alexander-homology-ribbon exclusions, and no claim of 33 distinct isotopy classes is made.

\phantomsection\label{sec:new-source17-sl3-bounded-nd}
\paragraph{Bounded deformed $\mathfrak{sl}_3$ non-detection on the original seventeen smooth-open source rows.}
All seventeen characteristic-five attempts are accounted for: five exact
zero values and twelve bounded time or memory failures. In the rational
reduced deformation, the exported native complex for
\texttt{19nh\_053628507} has 312 generators and 2,772 differential entries;
independent rational filtered elimination yields a unique quantum-zero
survivor, with the squared differential checked exactly. Two further rational
runs reached their time bounds. No ordinary smooth sliceness or
nonsliceness follows from these zero values or incomplete computations.
See \path{DG_Source17_Sl3_Char5_And_Q_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1797}{\textsuperscript{\scriptsize\sffamily A1797}}.

\phantomsection\label{sec:new-E3-m8-q7-all-nondetection}
\paragraph{Eightfold order-seven sector for the three $pq r^2$ knots.}
For each of $18nh\_00068958$, $18nh\_00251375$, and $18nh\_00584034$, the actual native eightfold cyclic cover has 7-primary order $7^4$ and elementary reduction rank two, with the deck action an irreducible order-eight action over $\mathbb F_7$.  Thus the 7-primary module is $(\mathbb Z/49)^2$ and its only invariant self-annihilating subgroup is $7H$.  Its nonzero order-seven characters form six full deck orbits (of size eight), rather than just two projective orbits.  Exact independent native Fox factorization on all eighteen representatives yields, up to Laurent/scalar units, the same reduced order
\[
                  (t-1)^2(t^2-47t+1)^2.
\]
There are no other unit-circle roots.  The previously computed local closed Blanchfield residues at $t=1$ are cyclic length two, hence metabolic, and those at $t^2-47t+1$ are rank two with explicit determinant norms (the earlier \texttt{split\_residue.log}\hyperlink{dg-replay-L310}{\textsuperscript{\scriptsize\sffamily L310}} and \texttt{q7\_m8\_t1.log}\hyperlink{dg-replay-L311}{\textsuperscript{\scriptsize\sffamily L311}} receipts).  The two projective representatives for each knot suffice for these local Witt tests: multiplication of the character by any nonzero scalar is the coefficient automorphism $\zeta_7\mapsto\zeta_7^a$, which commutes with the involution and carries a metabolizer to a metabolizer.  This verifies non-detection by the specified local Witt sector, not by arbitrary covers or higher-order representations.  In particular it does not assert ordinary sliceness.  The six weighted finite-defect pilots on the first knot are also recorded, with zero-color relative and axis corrections kept separate; the numerical values are not used as signed exact genus obstructions.

\phantomsection\label{sec:new-21904-second-twin-directed-upper-pilot}
\paragraph{Directed upper pilot on the second \texttt{21904} trace sibling.}
For the independently marked 59-crossing second sibling, two actual unknot-birth sites with mixed Reidemeister-II bridges and subsequent fusion were explored. Of 1600 selected paths, 1592 failed the finite anchored-color necessary gate for increasing the two reciprocal Alexander multiplicities, and two more failed the exact quadratic-field extension. Six actual accepted diagram records have Alexander polynomial \(p^2q^2\), both primary parts cyclic over \(\mathbb Q[t^{\pm1}]\) (rational nullity two in each quadratic specialization). Every birth/fusion movie and exact Alexander polynomial was independently replayed, with a strictly inherited upper orientation. In that orientation the two mod-11 \(p\)-root anchored-color extensions fail and the two \(q\)-root extensions exist, verifying the relative \(q\) factor. The earlier two-branch projected obstruction on the source transports through the established oriented trace equivalence, so the directed reciprocal-factor theorem forces the pure \(q^2\) disk branch on each of these six upper records, if it has a rational Alexander-homology-ribbon disk.

The finite-primary one-birth gate gives three additional exact exclusions of fusion-one ribbon disks and one-birth unit-Alexander lower routes at the marked upper levels: two at prime 11 with required local exponent two at \(t+8\), and one at prime 19 with required exponent two at \(t+5\). Each contradiction has independent oriented Fox replays; the other three records have no detection in the bounded prime roster. This says nothing about disks with more births or ordinary sliceness.

On the smallest accepted upper diagram (69 crossings, no minimum claim), a separate search allowed arbitrary actual capped lower knots, including potentially nonslice endpoints, not just prospective ribbon-disk completions. The initial slow lane was interrupted after 25 eligible records (6 cap records), then a separately recorded exact modular-target continuation tested 2891 paths, with 2311 linking rejections, 563 modular-target rejections, and 17 eligible records (6 capped, 11 open). Every one of the twelve cap records from the two lanes was exactly identified as a return: nine to the marked second trace sibling and three to the same upper, using literal reduced diagrams or affirmative decorated peripheral isomorphisms. No distinct new lower or ordinary slice-status transfer was obtained. All counts are bounded diagram or path records, not counts of distinct knot types or exhaustive nonexistence statements.

\phantomsection\label{sec:new-source17-additional-raw-two-fission-nd}
\paragraph{An additional raw-first two-fission search.}
Eight source rows from the original smooth-undecided search roster were
processed by retaining the actual unreduced intermediate diagram rather
than replacing it by a simplified middle diagram. The completed scope
consists of 8,355 first bands and 164,610 second bands, with no affirmative
terminal unlink certificate. The other scheduled rows were stopped and
are not counted as completed trials. Neither this bounded non-detection
nor the failures of the distinct earlier simplified-middle search rule
out a ribbon disk or ordinary smooth sliceness.
See \path{DG_Source17_Additional_Raw_Two_Fission_ND_Replay.zip}\hyperlink{dg-replay-A1791}{\textsuperscript{\scriptsize\sffamily A1791}}.

\phantomsection\label{sec:new-general-one-birth-relative-factor-gate}
\paragraph{A relative-factor gate for an arbitrary one-birth ribbon arrow.}
Let \(L\to U\) be a marked ribbon concordance with exactly one birth and one saddle, with exterior \(C\). No sliceness hypothesis on either endpoint is imposed. Over \(R=\mathbb Z[t^{\pm1}]\) the relative lower chain is \(R\xrightarrow{f}R\) in degrees two and one, with \(f(1)=\pm1\) by ordinary relative acyclicity. Thus \(f\ne0\) and its primitive Laurent representative is fixed up to \(\pm t^j\). The lower relative homology is \(H_1(C,E_L;R)=R/(f)\), \(H_2(C,E_L;R)=0\). The lower and exterior cyclic covers are connected, so their \(H_0\) comparison is an isomorphism and the relative exact sequence gives \(A_C\twoheadrightarrow R/(f)\). The reverse ribbon handle decomposition has no relative one-handles; hence \(A_U\twoheadrightarrow A_C\). In particular
\[
                         A_U\twoheadrightarrow R/(f)
\]
integrally.

For the order comparison, work over the rational Laurent PID \(\Lambda\). Relative lower homology just computed gives
\(0\to A_L\to A_C\to \Lambda/(f)\to0\).
Indeed relative \(H_2=0\) and connected-cover \(H_0\) cancel the possible end terms. The knot-exterior \(H_2(-;\Lambda)\) vanishes (the knot-exterior infinite-cyclic complex is torsion, and deficiency-one spine gives torsion-free second homology). Consequently \(H_2(C;\Lambda)=0\) by the lower-pair sequence. Split the vertical boundary torus at its midpoint, making the two end-plus-collar subspaces a boundary triad. Poincar\'e--Lefschetz duality with conjugate coefficients and PID UCT identifies relative upper \(H_2(C,E_U;\Lambda)\cong\Lambda/(f^*)\) via the \(\operatorname{Ext}^1\) term of lower relative \(H_1\); relative upper \(H_1\) is zero. The upper exact sequence therefore is
\(0\to\Lambda/(f^*)\to A_U\to A_C\to0\).
Multiplication of torsion-module orders gives precisely
\[
                       \Delta_U=\Delta_L ff^*
\]
up to Laurent units over \(\Lambda\), not just divisibility.

For a specified lower Alexander polynomial, the primitive irreducible factorizations of the two polynomials enumerate finitely many possible primitive \(f\)'s up to Laurent units. Reciprocal pair exponents satisfy \(x_g+x_{g^*}=v_g(\Delta_U/\Delta_L)\); a self-reciprocal exponent has twice its multiplicity in \(f\). Retain only \(f(1)=\pm1\). This is the actual integral factor representative because \(f\) is primitive and the irreducible integer representatives are primitive (Gauss's lemma).

For each prime \(\ell\), reduce the integral epimorphism to a quotient of the finite Laurent PID. As stated in the preceding finite-primary lemma, for each irreducible nonunit \(g\) dividing the reduction \(f_\ell=f\bmod\ell\), the required multiplicity \(a=v_g(f_\ell)\) is possible only if
\[
                         d_a-d_{a-1}>0,
\]
where \(d_k\) is the dimension of the reduced upper module modulo \(g^k\). Laurent monomial factors are units, and \(t-1\) cannot divide the reduction since \(f(1)=\pm1\). This test remains valid when distinct integral factors collide, when a factor becomes inseparable, and when leading coefficients reduce to zero (normalize by Laurent units before factoring). If independently verified local tests exclude every possible half-factor, no one-birth ribbon concordance from a knot having that specified Alexander polynomial can end at \(U\), regardless of ordinary slice status. Partial elimination of half-factors is useful only as a conditional marked-factor restriction; surviving factors do not prove the existence of any concordance. No claim is made about arrows with more than one birth.

A bounded pilot on 36 actual directed upper diagrams (the 28 high records and 8 further native split-primary records) enumerated 162 proper normalized lower-polynomial classes and 372 possible nonunit primitive relative half-factors. Across primes \(2,3,5,7,11,13,17,19,23,29,31,37\), 72 possible half-factors were excluded by exact local quotient exponents, yielding 34 partially restricted lower-polynomial classes and 128 classes with no detection. Every positive local contradiction was independently checked from the second oriented PD-group presentation. No class had all possible half-factors excluded. These counts concern polynomial classes for the individual upper diagram records, not actual discovered concordances or distinct knot types.

\phantomsection\label{sec:new-3936-second-twin-cap-pilot}
\paragraph{A bounded ribbon and capped-lower search on the 64-crossing \texttt{13n\_3936} sibling.}
On the independently marked second trace sibling, 3350 selected actual oriented fission specifications (simple dual paths and noninterleaving repeated-face paths) were tested. There were 2731 linking rejections, 582 modular component-order rejections, and 37 retained endpoints with both component Alexander polynomials one. Eight had a literal or marked preferred-longitude cap recognized. Exact identification shows that all eight capped knot endpoints are returns to the same second trace sibling: seven affirmative decorated marked maps and one exact reduced-diagram identity. None is a new lower, the unknot, or a lower carrying a different known smooth slice status.

For the remaining 29 actual open two-component endpoints, exact multivariable Fox rank witnesses from two oriented group constructions exclude the necessary disjoint locally-flat slice-disk condition in every case. This rules out a continuation of each of these paths by pure fissions and deaths to disjoint unknots, or to a single unit-Alexander lower and disjoint caps on the other components (cap the former by Freedman's locally flat disk). It does not exclude paths involving merges or other concordance constructions, nor prove ordinary smooth nonsliceness of the source. The direct source's topological sliceness remains known; its smooth sliceness remains open.

\phantomsection\label{sec:new-148734-hopf-trace-sibling}
\paragraph{A genuine distinct zero-trace sibling of \texttt{19nh\_000148734}.}
The native Hopf-fission pilot on this remaining obstruction-qualified smooth/topological slice-open candidate found three actual oriented Hopf endpoints among the first four tested bands. All three literal Reidemeister movies were independently replayed. From \texttt{080b\_0\_0} take the recorded zero-framed parallel as an axis and merge the two original Hopf components along \texttt{215a\_0\_0}. The resulting marked link has unknotted winding-one axis and pattern closure identified to the native knot by an exact decorated peripheral map. Preferred-longitude filling of the unknotted axis is a solid torus, recognized exactly. Independent reconstruction of the marked dual (filling the pattern longitude and using \((\lambda,-\mu)\) on the axis) identifies its meridional filling as \(S^3\), its longitude as height zero, and the same marked exterior by \(+I\). Miller--Piccirillo~\cite[Proposition~3.5 and Theorem~4.1]{MillerPiccirillo545} therefore give diffeomorphic oriented zero-traces. Complete counts of homomorphisms of the two exterior groups to \(A_5\) are 1380 (native source) and 660 (dual), independently agreeing in two triangulation-derived group presentations. The knot types are distinct even allowing mirrors. The sixty-two crossings of the two-component pattern diagram do not assert a crossing number for the dual knot. Both ordinary sliceness statuses are still unresolved. The earlier projected two-branch obstruction transports through the oriented zero-surgery equivalence; consequently the direct sibling is not rational Alexander-homology-ribbon, while possible directed uppers remain a separate search.

\phantomsection\label{sec:new-642-all929-finite-endpoint-exclusions}
\begin{proposition}[A complete obstruction for the recorded affine endpoint family of $12n_{642}$]\label{prop:642-finite-affine-endpoints}
Consider the finite list of 929 actual oriented fission--merge movies from $12n_{642}$ retained in the preceding affine full-twist search, whose terminal knots have Alexander polynomials matching the recorded list of slice-reference polynomials. None of those 929 terminal knots is locally flat slice. This is a statement about that finite list of actual movies, not about all genus-one cobordisms, and does not decide whether $g_4^{\rm top}(12n_{642})$ is one or two.
\end{proposition}
\begin{proof}
For each record we replayed both bands, retaining the native PD, intermediate orientations, terminal PD, twist and face-path data. A separate verifier, using only the four-valent PD adjacency and oriented-edge data, decoded and checked the two simple dual-face paths, the same-component fission, the distinct-component merge, and the framing parities. All 929 checks passed. Exact planar simplification and canonical marked knot-exterior isomorphisms (peripheral maps $\pm I$) reduce the terminal list to 697 planar charts and 48 actual marked exterior representatives. We do not use hyperbolic volume as an identity certificate.
\[
\begin{array}{lrrr}
\text{terminal Alexander family}&\text{movies}&\text{planar charts}&\text{marked representatives}\\
(t-2)(2t-1)&211&148&14\\
(t-2)^2(2t-1)^2&211&169&14\\
(2t^2-4t+3)(3t^2-4t+2)&194&139&3\\
\Phi_6(t)^2&174&117&3\\
\text{other reciprocal norms, degree }\geq6&139&124&14\\\hline
\text{total}&929&697&48
\end{array}
\]
Signs and Laurent units in the table are immaterial.

Here is the character coverage needed for the obstruction. Let $A$ be the integral Alexander module of a terminal knot and let $P_0$ be the saturated rational kernel of a putative locally flat disk exterior. The rationalization of $P_0$ is a Blanchfield metabolizer. Distinct primary summands are paired only with reciprocal primary summands, and the metabolizer decomposes into its rational primary pieces. When a pair of distinct irreducible reciprocal factors $f,f^*$ each occurs once, exactly one of these two primary summands is in the metabolizer. Consequently a character supported on a primitive simple-root quotient of the other summand vanishes on the saturated rational kernel. Other primary summands are irrelevant to this character. At a good coefficient prime $p$, all leading and constant coefficients are units, the chosen factor reduces separably, and its reduction is coprime to those of every other rational factor. The completed $p$-adic Alexander lattice is finite free of the rational rank: its reduction modulo $p$ has dimension equal to the breadth of the determinant, and the characteristic-zero rank is the same. Coprime factor decompositions over the completed Laurent ring (or the corresponding integral companion endomorphism) then identify the primitive reduced root quotient with the actual rational primary label. This is why the finite native based eigencharacter belongs to the indicated branch; an unmarked eigenvalue is insufficient.

For the repeated linear pair the native rational based eigen-nullities are one at both $2$ and $1/2$ for each of the fourteen records. Thus both rational primary summands are cyclic of length two. In this case an invariant half-dimensional metabolizer has primary dimensions $(0,2)$, $(1,1)$, or $(2,0)$. Whenever the component in a primary summand has dimension at most one it lies in the unique invariant middle line, the image of its linear factor. The corresponding primitive simple-root quotient annihilates it and all opposite primary elements. At each actual good prime used, the native based eigen-nullity is also one; the image of the linear factor in its completed primary lattice is therefore primitive (rational rank one and reduction rank one), so this character kills the saturated middle line, not merely a finite-index image. Excluding both primitive quotient branches covers all three possible dimension distributions. In the $\Phi_6^2$ family the three actual rational modules are cyclic, and the native primitive quotient marks have rational dimension two with saturated integral Smith invariants one. They therefore have the unique relevant conjugate-annihilated quotient line of the cyclic primary case.

For clarity, the enlargement argument used for these finite characters works for the displayed nonmonic polynomials as well as the monic cyclotomic case. The integral Alexander modules of the boundary and the disk exterior are finitely generated over $\mathbb Z[t^{\pm1}]$. At a fixed good prime $p$ the boundary module has compact $p$-adic completion, since its reductions modulo $p^s$ are finite. Exactness of completion for finitely generated modules over this Noetherian Laurent ring, together with the fact that the integral disk kernel lies in the saturated rational kernel, shows that a finite character annihilating that kernel descends to the image in a sufficiently deep $p$-power reduction of the disk Alexander module (nested closed subgroups of a compact module). Those reductions are finite as additive groups: the generic ordinary complex over $\mathbb F_p(t)$ is acyclic, by specialization at $t=1$ and the ordinary homology of the disk exterior. Extend additively into the Pr\"ufer $p$-group and average over the prime-to-$p$ part of the appropriate deck automorphism. Hence an actual rank-one character, invariant under its initial cyclic degree $q$, extends over a degree $qp^b$ cover for sufficiently large $b$, after a finite $p$-power coefficient extension. This argument does not require $q$ itself to be a prime power.

The local metabolicity and finite-residue tower criterion used earlier in this paper consequently apply. In particular, a certified odd local reciprocal factor in the reduced twisted order that cannot collide with another factor or the free-meridian factor throughout the $p$-power coefficient and covering tower contradicts the existence of that slice disk. We use the same exact finite-field collision certificates and independent induced-Fox and Schreier determinant reconstructions as in the earlier census proof. For each of the fourteen simple-linear, fourteen repeated-linear, three quadratic-pair and fourteen other reciprocal-pair representatives, both required rational branch characters were excluded. For each of the three cyclic $\Phi_6^2$ representatives the unique required quotient line was excluded. Thus the packet contains 93 required branch/line witnesses, each with exact modular tower certification and independent induced and Schreier agreement. The underlying PDs, character markings, chosen primes and cover degrees, residue fields, factor multiplicities and collision arithmetic are retained. For the first twelve simple-linear representatives all 24 branch orders also have independent characteristic-zero dense CRT reconstructions with two deletions matching the decisive finite residue; for one branch we use an auxiliary degree-five, coefficient-prime 31 witness, since a separate degree-twelve characteristic-zero reconstruction exhausted the prescribed CRT prime budget. The exact modular certificate does not rely on that unfinished CRT reconstruction. No failed computation is used as a nonsliceness proof.

All possible characters required for a hypothetical rational slice kernel in each representative are thereby covered, and every representative is locally flat nonslice. The actual marked identities transfer this conclusion to all entries of the finite list. The proposition gives no constraint on an untested movie or another surface with boundary $12n_{642}$.
\end{proof}

\phantomsection\label{sec:new-known-lower-disk-branch-gate}
\paragraph{A known lower disk can exclude a directed upper target.}
Let \(L\to U\) be an actual marked ribbon concordance with exterior \(C\), with no restriction on its number of births, and let \(W_L\) be a rational Alexander-homology-ribbon disk exterior for \(L\). Glue the concordance to its disk. The Mayer--Vietoris sequence over \(\Lambda=\mathbb Q[t^{\pm1}]\), using injectivity of the diagonal connected-cover \(H_0\) map, gives exactly
\[
 A_W=A_C\oplus_{A_L}A_{W_L}.
\]
The rational lower Alexander map \(A_L\to A_C\) is injective by the ribbon (or Alexander-surjective) exterior comparison established earlier. Hence \(A_{W_L}\to A_W\) is injective in the pushout: if an element of the second summand becomes zero, it is represented by a relation coming from an element of \(A_L\) mapping to zero in the first summand, which is necessarily zero. The upper Alexander map onto \(A_C\) is onto by the reverse ribbon handle decomposition, and \(A_L\to A_{W_L}\) is onto by hypothesis. Thus the composite upper map onto \(A_W\) is onto, yielding a rational AHR disk for \(U\), and there is an exact sequence
\[
       0\to A_{W_L}\to A_W\to A_C/A_L\to0.
\]
In particular the actual known lower disk Alexander order divides the glued upper disk Alexander order.

Suppose an independently marked ribbon concordance into \(U\) has already forced the latter's hypothetical rational AHR disk order to have pure \(h^2\) at the reciprocal pair \(p,q\), with \(h\in\{p,q\}\). Any known rational AHR disk for \(L\) whose Alexander order contains the opposite primary rules out \emph{every} ribbon concordance \(L\to U\), not just a one-birth concordance. If the lower knot has an actual oriented knot inversion (orientation-preserving ambient map sending its oriented meridian and longitude simultaneously to their negatives), a disk and its image realize reciprocal module actions in the fixed lower orientation. The ambient map extends over the standard 4-ball: in the smooth case use an isotopy of the orientation-preserving diffeomorphism of \(S^3\) to the identity and extend over a collar; in the topological case use the Alexander trick. Thus an invertible actual AHR lower whose Alexander polynomial has the reciprocal pair simply admits both disk-primary orders. It cannot reach such a forced-pure upper by any ribbon concordance, in either lower orientation.

There is also a broader scope for the preceding one-birth finite-primary gate. If \(L\) has a known rational AHR disk and \(\Delta_L\) is coprime to \(p,q\), its disk module has no such primaries by the boundary surjection. Localizing the exact pushout sequence at these primes identifies the glued disk-primary order with the relative order \(f\) of the annulus. If it is a one-birth annulus, the integral relative module is cyclic \(R/(f)\). A forced pure \(h^2\) therefore divides \(f\), and the same finite local quotient contradiction rules out the concordance. This includes unit-Alexander lowers and any known AHR (in particular known ribbon) lower with other coprime Alexander factors. A known ordinary slice disk with no AHR information is not sufficient.

The nine retained small ribbon references with the simply occurring reciprocal pair have explicit independently verified one-band disks. For the recorded native orientation, the actual disk-primary choices obtained by marked quadratic color nonextension and the independently verified decorated self-isomorphisms are:
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Reference knot & Actual disk primary & Inversion certified?\\
\midrule
\texttt{11n\_49} & $q$ & Yes\\
\texttt{11n\_116} & $q$ & Not asserted\\
\texttt{13n\_469} & $q$ & Yes\\
\texttt{13n\_1607} & $q$ & Not asserted\\
\texttt{13n\_2069} & $q$ & Not asserted\\
\texttt{13n\_3158} & $q$ & Not asserted\\
\texttt{13n\_2445} & $q$ & Not asserted\\
\texttt{12n\_605} & $p$ & Yes\\
\texttt{13n\_3571} & $p$ & Not asserted\\
\bottomrule
\end{tabular}
\end{center}
For the three affirmative inversions the peripheral matrix is $-I$. No assertion of noninvertibility is made for the other six.
The maps extend to orientation-preserving ambient knot maps by meridional filling. All disk branch tests and the three affirmative inversions are independently replayed.

In the roster of 167 actual strict directed upper diagram records, the elementary Alexander-divisibility and norm-quotient comparison already excludes 501 of the 1503 native lower-type/upper-record pairs. Among the remaining 1002 pairs, the disk-branch gate excludes the lower in both orientations in 334 pairs (the two invertible references with compatible polynomial), and in one specified native orientation in 668 pairs. Of these, 316 and 632 respectively concern rational-cyclic upper records; the other 18 and 36 concern nine upper records with previously stronger rational AHR exclusions. These are restrictions on directed ribbon arrows only, not ordinary sliceness, smooth concordance, distinct isotopy-class counts, or a claim that the opposite native orientation is realized.

\phantomsection\label{sec:new-ft-small-group-seed-portfolio-nd}
\paragraph{Bounded alternative small marked group presentations.}
The initial five-branch native marked presentation search found the
affirmative case of Proposition~\ref{prop:ft-015031864-small}. For the
four remaining knot/action pairs, we then enumerated five deterministic
alternative triangulation/group seeds each. Of these twenty distinct
trials fourteen returned a bounded non-detection without a process
timeout, five reached the external resource bound without a completed
non-detection, and one produced a bounded non-detection record before
its process also timed out. The raw distinct-seed records, the exact
matrix states reached, and the duplicate resource record are preserved.
These are finite searches for one particular dualizing-module
isomorphism certificate, not evidence of ordinary topological
nonsliceness or failure of every Friedl--Teichner disk construction.
See \path{DG_FT_Small_Group_Seed_Portfolio_Bounded_Replay.zip}\hyperlink{dg-replay-A1303}{\textsuperscript{\scriptsize\sffamily A1303}}.

\phantomsection\label{sec:new-low12-13-additional-derivatives26}
\paragraph{Additional actual derivative-system obstructions.}
The geometric normal-surface and cut-open homology construction was extended to the previously unresolved $13n_{2974}$. Its initial absolute cup computation was non-unimodular, so it was not used. On the actual connected orientable genus-three surface with one boundary, independently gauging the cochains by boundary vertex potentials computes the relative integral cup pairing. The corrected matrix is unimodular and yields the integral geometric Seifert matrix
\[
\begin{pmatrix}
1&1&2&0&-1&0\\
1&0&0&-1&0&-1\\
1&1&1&0&0&0\\
0&-1&1&2&0&1\\
0&-1&0&0&0&0\\
0&0&1&1&-1&3
\end{pmatrix};
\]
its Alexander polynomial matches the native knot. The actual compact exterior has been independently idealized and identified with the native marked knot exterior by the retained canonical isomorphisms; its $S^3$ filling is meridional by uniqueness. The drilling uses literal disjoint polygonal curve systems, not just algebraic flags. Sixteen such rank-two primitive zero-framed systems on this surface yield two-component derivative links with excessive multivariable Alexander relation rank. On a second explicitly retained geometric normal surface for $12a_{244}$, four rank-two systems likewise have excessive rank. On the retained genus-four geometric surface for $13n_{4720}$ six actual rank-three systems have excessive rank for three-component derivative links; one further attempted drilling remained incomplete and is not used. For all twenty-six actually drilled links an independent exact modular Fox computation confirms
\[
\operatorname{rank}_{\mathbb Q(x_1,\ldots,x_m)}D_2
> \#\{\text{generators}\}-m,
\]
which forces multivariable first homology rank less than $m-1$, impossible for a locally flat slice $m$-component link. These are precise exclusions of the recorded disjoint capping systems only. In particular none changes the ordinary topological four-ball genus interval of the three parent knots.

\phantomsection\label{sec:new-148734-second-hopf-trace-sibling}
\paragraph{A second distinct zero-trace sibling of \texttt{19nh\_000148734}.}
From the same independently verified Hopf endpoint \texttt{080b\_0\_0}, use the other, smaller Hopf component for the zero-framed parallel axis and perform the marked fusion \texttt{040a\_0\_0}. The resulting thirty-nine-crossing two-component pattern diagram has actual unknotted winding-one axis, verified marked native pattern closure, solid-torus axis longitude filling, and independently reconstructed dual meridional \(S^3\) filling and height-zero longitude. This again gives a dualizable pattern and an oriented zero-trace diffeomorphism by Miller--Piccirillo~\cite[Proposition~3.5 and Theorem~4.1]{MillerPiccirillo545}. The exact complete exterior-group homomorphism counts to \(A_5\), independently agreeing in both group presentations for every exterior, are 1380 for the native source, 660 for the first sibling, and 900 for this second sibling. All three knot types are distinct even allowing reflection. The pattern diagram size is not the crossing number of the dual knot. The second dual is recorded by its exact marked triangulation; ordinary smooth and locally-flat sliceness statuses remain unresolved.

\phantomsection\label{sec:new-low15-16-half-integral-recovery5}
\paragraph{Five recovered marked half-integral correction-term non-detections.}
For the five additional rows $16n740535$, $16n153489$, $16n156901$, $16n81429$, and $16n74839$ in the existing twenty marked native one-switch surgery presentations, the actual surgery-knot diagrams were reconstructed and their exteriors independently identified by peripheral-preserving isomorphisms. In each case an exact reduced knot Floer $UV=0$ complex is retained. In both orientations an explicit cycle of Maslov degree zero lies in the filtration region $i\leq0$, $j\leq0$ and has nonzero vertical homology class; the grading inequalities exclude any possible missing mixed $UV$ differential from any generator of the cycle. The ordinary cycle, absence of possible mixed arrows and vertical non-boundary test were independently recomputed for all ten cycles. It follows that $V_0(J)=V_0(-J)=0$ for each of these marked surgery companions. The Ni--Wu rational-surgery formula and the Hendricks--Hom--Stoffregen--Zemke even-denominator involutive formula used in the original twenty-row table therefore give $d=\underline d=\overline d=0$ on their integral homology sphere double branched covers. This strengthens the certified non-detection tally from fourteen to nineteen out of twenty; it supplies no smooth sliceness conclusion. The remaining one is not implied to have nonzero correction terms.

\phantomsection\label{sec:new-source17-twisted-band-and-redraw-nd}
\paragraph{Additional directed diagram searches on the remaining smooth-open source rows.}
The bounded nonorientable-band surgery-presentation pilot used 639
actual bands on \texttt{19nh\_049895115}, including 19 endpoints with
unit Alexander polynomial but no explicit unknot certificate, and
544 actual bands on \texttt{19nh\_113548470}, none of determinant one.
Six other scheduled rows reached setup or resource guards. Numerical
geometric priority is not an unknot recognition algorithm; no surgery
presentation was accepted in this pilot
(\path{DG_Source17_Twisted_Band_To_Unknot_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1798}{\textsuperscript{\scriptsize\sffamily A1798}}).
Independently, three actual cofacial Reidemeister redraws of each of
\texttt{19nh\_113548470} and \texttt{19nh\_156419275}, both locally
flat slice but smoothly undecided, gave 4,620 and 4,511 actual
length-two or length-three oriented fission tests, respectively.
None gave a verified terminal unlink
(\path{DG_Source17_Literal_Redraw_Priority_9131_Band_ND_Replay.zip}\hyperlink{dg-replay-A1793}{\textsuperscript{\scriptsize\sffamily A1793}}).
These bounded failures settle neither ordinary smooth sliceness nor
the existence of ribbon presentations.

\phantomsection\label{sec:new-native-branched-unlink-group-nd}
\paragraph{A finite terminal-link group screen.}
For a two-component oriented link obtained by an actual fission, write
$Y$ for its total branched double cover.  If the link is the two-component
unlink, $Y\cong S^1\times S^2$, so $H_1(Y;\mathbb Z)\cong\mathbb Z$
and every finite image of $\pi_1(Y)$ is cyclic.  Consequently an exact
noncyclic finite image is a useful additional veto even when the integral
abelianization is indistinguishable from that of the unlink.  This
criterion does not require that an individual component already be
recognized as an unknot.

We apply it to a fixed roster of 393 actual native one-fission terminal
links with unit Alexander polynomial on both individual components,
missing a prior terminal unlink certificate, after omitting active
separate search rosters and earlier explicitly verified veto routes.
The two marked Wirtinger gauges and their index-two Schreier rewrites
use the total meridian parity.  For the chosen tree transversal $(1,b)$
one kills the tree generator, then imposes all lifts of the native
meridian squares.  This is the group of the actual branched filling,
not merely an abstract group with the same abelianization.  In 119
cases its integral abelianization is not $\mathbb Z$.  For these cases
an independent native-band reconstruction and an independent integer
Smith computation in both gauges agree with the original result.
The remaining 274 have the requisite integral abelianization.  A
bounded unit-elimination and relator-consequence search proves no
positive free-cyclic presentation in this roster.  For 84 of the 274
we find nonabelian images in $A_4$.  In each such case the finite
assignment on the simplified generators is pulled back through the
elimination substitutions and independently tested on every original
marked Schreier relator and every branched filling relation.  The
noncommuting images are checked explicitly.  These 84 cases are thus
further rigorous terminal unlink exclusions, for a total of 203 among
393; no source-knot non-sliceness is inferred.  Other bounded group
simplifications and smaller finite-image searches are retained as
non-detection records.  Neither an abelianization of rank one nor a
failure to find a finite quotient is a positive unlink certificate.
Likewise this test by itself does not exclude splitting into two
nontrivial components, and does not rule out other bands or multi-band
movies.  The source classifications are unchanged by this batch.

\phantomsection\label{sec:new-CHL-absolute-signed-deck-correction}
\paragraph{Absolute deck-sign calibration in the preceding native derivative comparison.}
The relative reversal of the two compact-surface charts for
\texttt{17nh\_0243913} was sufficient to identify a single common
rational branch. The absolute branch attribution was subsequently
rechecked: the raw cusp normal-curve entries in the triangulation
convention record incoming rather than outgoing arcs. Independent
controls on \texttt{m004}, the trefoil and the figure-eight exterior,
with the actual unsimplified peripheral word, fix the sign. The
heights of the actual positive native meridian in the first and
alternate charts are respectively $+1$ and $-1$; both derivatives
exclude the native factor $t^3-t^2+1$. The corrected marked proof
above replaces the earlier absolute factor label while retaining the
earlier certificate as a record of the computation. This is not a
second branch obstruction and does not change the later independent
threefold signature proof or the three positive derivative disk
constructions.
See \path{DG_CHL_Absolute_Signed_Deck_Correction_Replay.zip}\hyperlink{dg-replay-A1212}{\textsuperscript{\scriptsize\sffamily A1212}}.

\phantomsection\label{sec:new-889975-standard-smooth-slice}
\begin{proposition}[A smooth disk in the standard four-ball for $19nh\_000889975$]\label{prop:889975-standard-smooth}
The knot $19nh\_000889975$ is smoothly slice in the standard smooth four-ball. Its ordinary smooth and topological four-ball genera are zero, and its class is zero in both concordance groups.
\end{proposition}
\begin{proof}
The genus-four marked Seifert surface from the preceding R-link computation admits a primitive, mutually disjoint cut system $J=c_1\cup\cdots\cup c_4$ with zero Seifert matrix on the cut-system classes. We now identify the \emph{actual} derivative link in $S^3$, including its meridians, and exhibit disjoint smooth disks for it. This is stronger than knowing its zero surgery is $\#^4(S^1\times S^2)$.

Here is the meridian marking procedure. Start with the pinned oriented triangulation of $S^3$ in which the four polygonal cut curves are embedded as disjoint edge cycles. Choose a spanning forest whose roots are all vertices on these cycles, and pinch its edges (each joins distinct finite vertices). Each tree meets the cut system in a single root, so its small regular neighbourhood is a ball meeting the cut system only in the local strand through that root. These contractions preserve the marked embedded link up to ambient homeomorphism. Contract each curve except its final loop edge. Pinch each of the four final loop edges. In the last operation the inserted two-tetrahedron pillow cuts a slit near each of the two edge directions on the old spherical vertex link, and connects the slits by a tube; the boundary of either slit on the resulting ideal torus is the meridian of that component. In the first new tetrahedron, the slit is edge $02$ on face $1$ and edge $01$ on face $2$. The face correspondence $0,2,3\mapsto0,1,3$ is checked against the actual pre-pinch gluings and local embeddings of the loop edge. This last check is necessary because a global edge can occur more than once in the same triangle. The two slit boundaries yield independent, agreeing primitive meridian slopes on each cusp.

The pinned refinement uses 3,620 tetrahedra; the marked forest and loop contractions give a 5,064-tetrahedron ideal triangulation. The actual meridian slopes before simplification are $(-1,0),(-1,0),(1,0),(-1,0)$ in the raw peripheral basis. We calculate them by the intersection numbers of the two slit-edge loops with the raw normal peripheral curves, checking local flux conservation and opposite flux across every paired face. The meridians are then carried through exact triangulation simplification. The longitude on each cusp is the primitive kernel of its map to integral first homology, since the cut system is algebraically split. This gives the marked 24-tetrahedron exterior recorded in the replay. Independently, filling along these four meridians yields a trivially presented closed three-manifold with the one-tetrahedron sphere triangulation \texttt{bkaagj}; this is a check of the tracked markings, not a search over possible $S^3$ fillings.

The marked exterior yields a 28-crossing planar diagram $D$ of a four-component algebraically split link. To verify the diagram without assuming that the diagram-recovery routine preserves the peripheral data, we bring the two triangulations to common exact combinatorial triangulations using marked Pachner randomizations and simplifications. Two recorded isomorphisms have the same cusp permutation $(3,2,0,1)$ and cusp matrices
\[
 A=\left(-I,\begin{pmatrix}-1&0\\-21&-1\end{pmatrix},I,\begin{pmatrix}-1&0\\21&-1\end{pmatrix}\right),\qquad
 B=\left(-I,\begin{pmatrix}-1&0\\-22&-1\end{pmatrix},I,\begin{pmatrix}-1&0\\22&-1\end{pmatrix}\right).
\]
All matrices are in the source meridian--longitude to target meridian--longitude convention. The two isomorphisms induce homeomorphisms between the initially marked exteriors by the recorded triangulation moves. Their composition $A^{-1}B$ (with the common cusp permutation cancelling) gives a self-homeomorphism of the source with opposite unit meridional shears on its second and fourth cusps. The composition $A(A^{-1}B)^{-21}$ has matrices $(-I,-I,I,-I)$ and the same cusp permutation. It therefore preserves all actual meridian slopes, and extends over the meridional fillings to a PL homeomorphism of the link pairs in $S^3$ (allowing the irrelevant component orientation reversals), and hence to equivalence of the smooth link pairs by the uniqueness of three-dimensional smoothing. The two isomorphisms and their matrix composition were separately replayed; a second deterministic Pachner sequence starting from the two original marked triangulations independently produces another pair with a unit-shear correction. No hyperbolic isometry or uniqueness of a possible meridional filling is needed.

In this actual diagram take the recorded coherent same-face untwisted band with compressed specification \texttt{0e10\_0\_0}. Its two endpoints are on the same component; they are on distinct edges on the boundary of one face and have opposite inherited directions along the band. The exact literal half-edge reconnection, preserving every old crossing direction, produces five components. The terminal diagram is the five-component unlink, independently certified in the replay. Reversing this fission from the five standard disjoint disks attaches a single oriented band between two of them. It therefore produces four disjoint smooth disks in the standard $B^4$, with boundary $J$ (one disk with that single band and three remaining disks).

Finally, push the interior of the original genus-four Seifert surface into a collar of the standard four-ball. Place these four disjoint disks in the smaller concentric ball. Each has boundary framing zero, which agrees with the surface framing because the cut system has zero Seifert pairing. Compress the pushed-in surface along the four disks, using two disjoint normal parallel copies of each disk as the two caps after deleting a small annulus about its curve. The disks and their parallel copies are disjoint and lie on the inner side of the collar, so no new intersections are created. The complement of the cut curves on the surface is connected: otherwise the oriented boundary of a component of the cut surface gives a nonzero integral dependence among the cut-curve classes. Consequently the compressed orientable surface is connected, with its original one boundary component and Euler characteristic $1-2\cdot4+2\cdot4=1$. Smoothing the corners gives a smooth properly embedded disk in the standard $B^4$. In particular $g_4^{\rm sm}(19nh\_000889975)=0$, and this knot represents zero in the smooth concordance group. We do not infer a ribbon disk for the original knot from this compression argument.
\end{proof}
The full actual marked construction, both independent diagram isomorphism checks, coherent band and five terminal unlink caps are in \path{DG_19nh000889975_Standard_Smooth_Slice_Replay.zip}\hyperlink{dg-replay-A0165}{\textsuperscript{\scriptsize\sffamily A0165}}.

\phantomsection\label{sec:new-01814106-standard-smooth-slice}
\begin{proposition}[A smooth disk in the standard four-ball for $18nh\_01814106$]\label{prop:01814106-standard-smooth}
The knot is smoothly slice in the standard smooth four-ball, hence zero in both concordance groups.
\end{proposition}\begin{proof}
We apply the actual meridian-marking procedure of the preceding proof to the native genus-four cut system of this knot. The exact polygonal Seifert surface and its primitive, disjoint four-curve cut system have zero Seifert pairing (the prior R-link replay records the native marking, rational polygon arcs, integral Smith minor, and framing checks). Starting from 3,960 tetrahedra, the actual forest and loop contractions give 5,538 tetrahedra, with the two slit-boundary calculations on the four ideal tori giving meridian slopes
\[
 (1,0),\quad(-1,1),\quad(1,-1),\quad(-1,0)
\]
in the raw peripheral coordinates. Their simplification gives a marked 24-tetrahedron exterior. Its actual meridional filling is independently the one-tetrahedron sphere triangulation \texttt{bkaagj}.

In the resulting marked exterior presentation, the peripheral pair of cusp 2 (numbered from zero) is $(e,1)$, with its actual preferred longitude represented by the empty word. The same longitude is already literally empty in the independent unsimplified peripheral presentation. By Dehn's lemma the preferred longitude bounds an embedded disk in the link exterior. The annulus from that longitude to the corresponding core in its tubular neighbourhood yields an unknot-spanning disk disjoint from every other component. A small neighbourhood of this disk is a separating ball, so this component is a split unknot. Filling along its actual meridian deletes this component and leaves the other three cusp markings unchanged. The primary marked triangulation of the remaining three-component link is
\[
\texttt{mLLwwwMQQcedgghlljklkkiibqvruaggsgg\_acbBaababbacbba};
\]
a separate replay of the same marked meridional deletion gives
\[
\texttt{mLLALvMQQcdcdgilijkkllavvvtgafvvgtt\_bBbaabBaaBba}.
\]
Both start from the identical marked pre-filling exterior and fill its zero-based cusp $2$ along the actual $(1,0)$ meridian before simplification. The recorded common-triangulation search uses the former triangulation.

Recover a 15-crossing planar diagram $D$ of the remaining three-component algebraically split link. Its marked identification is certified by two actual common combinatorial triangulations found in the deterministic marked Pachner replay. They have the same cusp permutation $(2,0,1)$ and cusp matrices
\[
 A=\left(-I,\begin{pmatrix}1&0\\-1&1\end{pmatrix},\begin{pmatrix}-1&0\\-1&-1\end{pmatrix}\right),\qquad
 B=\left(-I,\begin{pmatrix}1&0\\-2&1\end{pmatrix},\begin{pmatrix}-1&0\\-2&-1\end{pmatrix}\right).
\]
As above these yield a source self-homeomorphism with opposite unit meridional shears on the last two cusps, and $A(A^{-1}B)^{-1}$ gives the diagonal cusp maps $(-I,I,-I)$. Thus the actual meridians and longitudes are preserved up to component orientation, and the link pairs in $S^3$ are identified. The two common maps and their composition are independently replayed.

On the actual diagram $D$, the same-face band with compressed specification \texttt{0e21\_0\_1} has endpoints $(8,1)$ and $(3,2)$ (crossing and half-edge indices), on the same component. Its one positive half-twist gives the coherent orientation because the endpoint directions agree along the band. The independent literal reconnection inserts just one crossing, keeps every old crossing direction, and gives four components. Regina independently simplifies both the literal terminal diagram and the earlier exploratory terminal from 16 crossings to zero, retaining precisely four components. The terminal is therefore the four-component unlink. Reversing the fission caps the three-component link with three disjoint smooth disks in the standard four-ball. Adding the disjoint spanning disk of the split unknot gives disjoint smooth disks for all four actual cut curves. They have zero boundary framings, as does the native surface cut system. Compressing the pushed-in native genus-four surface in a collar of $B^4$ using disjoint normal parallel copies of these disks yields a connected orientable surface with its original one boundary and Euler characteristic $1$. Smoothing gives a proper smooth disk in standard $B^4$.

Hence $g_4^{\rm sm}(18nh\_01814106)=0$, and its smooth concordance class is zero. The original knot is not claimed to be ribbon by this argument.
\end{proof}
\paragraph{Replay.} \path{DG_18nh01814106_Standard_Smooth_Slice_Replay.zip}\hyperlink{dg-replay-A0142}{\textsuperscript{\scriptsize\sffamily A0142}}.

\phantomsection\label{sec:new-low15-16-half-integral-complete20}
\paragraph{Completion of the twenty marked double-cover correction-term tests.}
The last row, $16n12369$, had a nongeometric surgery-knot exterior, so an earlier canonical-retriangulation comparison of its DOR projection was inconclusive. Instead the actual native companion exterior and a 61-crossing DOR diagram give, after independent marked triangulation simplifications, the same marked presentation. For the diagram the three-generator relators are
\[
 \texttt{acccaCC},\quad\texttt{abbabbCCCCCabbabbaBBBcccccBBB}
\]
where capital letters denote inverses. For the native exterior the generators $(a,b,c)$ are sent to $(b,c,a)$; its relators correspond to cyclic conjugates or inverses of the displayed relators. Both meridian--longitude word pairs become
\[
 (bABBA,\,bbbCCCCCbbbCCCCCbb).
\]
The exact code compares free words and the bijection of relators, not merely a polynomial or finite quotient. Separate replays derive the diagram and native presentations from the actual marked exteriors. Since both are nontrivial knot exteriors, the peripheral-preserving isomorphism identifies the exteriors by Waldhausen's theorem on sufficiently large irreducible $3$-manifolds; the orientation sign is immaterial to the following vanishing statements. The independent reduced $UV=0$ knot Floer computations on both the actual 61-crossing diagram and its simplified redraw give total rank 81 and Seifert genus 12. In both orientations, explicit Maslov-zero cycles in the filtration quadrant $i,j\le0$ have a nonzero vertical homology class, and no possible missing mixed arrow can issue from any generator of these cycles. Thus $V_0(J)=V_0(-J)=0$, by the same grading argument used for the first nineteen rows. Both cycles on the simplified diagram were independently replayed, and the raw diagram gives another pair of cycles. The marked double branched cover is $+1/2$-surgery, so the same ordinary and even-denominator involutive rational-surgery formulas give
\[
 d(\Sigma_2(16n12369))=\underline d(\Sigma_2(16n12369))
 =\overline d(\Sigma_2(16n12369))=0.
\]
All twenty selected rows now have certified correction-term non-detection. These are statements about the indicated double-cover invariants, not claims of smooth sliceness.

\phantomsection\label{sec:new-148734-second-hopf-trace-sibling-pd}
The second dual was subsequently recovered as a literal 83-crossing PD. A bounded faster DOR projection attempt with unchecked perturbation was used only as a diagram-discovery heuristic. The output raw and simplified PDs were then independently identified to the certified dual exterior by exact decorated maps \(+I\); these checks, not the heuristic, prove the knot and marking. No minimal crossing count or new ordinary slice verdict is asserted.

\phantomsection\label{sec:new-known-ribbon-target-module-length-gate}
\paragraph{Local module-length comparisons for directed ribbon arrows.}
All Alexander modules here use the marked meridional action. For a ribbon concordance \(L\to U\) with one birth and one saddle, the relative lower complex is square of size one over \(\mathbb Z[t^{\pm1}]\), with determinant \(f\), \(f(1)=\pm1\). Reducing to any field $F$ (including $\mathbb F_\ell$) leaves a nonzero differential and zero relative second homology. The upper relative dual complex and PID UCT give the exact sequences
\[
 0\to A_L\to A_C\to F[t^{\pm1}]/(f)\to0,
 \qquad
 0\to F[t^{\pm1}]/(f^*)\to A_U\to A_C\to0.
\]
The connected-cover $H_0$ terms cancel as before, and the absolute $H_2(C)$ vanishes by the lower exact sequence. Both exterior Alexander modules are torsion since their Alexander polynomials are nonzero (augmentation unit), and the annulus Alexander module is torsion by the first sequence.

For an irreducible nonunit $g$ over $F[t^{\pm1}]$, put $d_k(M)=\dim_F(M/g^kM)$, $d_0=0$. Only the $g$-primary part contributes. Since for torsion modules this dimension equals $\dim_F M[g^k]$, an injection gives a monotone $d_k$; a surjection gives the same monotonicity by taking quotients. Right exact reduction also gives $d_k(B)\le d_k(A)+d_k(D)$ in a short exact sequence $0\to A\to B\to D\to0$. Applying these bounds to the two annulus sequences yields, for $a=v_g(f)$ and $b=v_g(f^*)$,
\[
 0\le d_k(A_U)-d_k(A_L)
 \le \deg(g)\,[\min(k,a)+\min(k,b)] .
\]
If all allowed relative half-factors fail some such bound, no one-birth ribbon arrow exists. A change of lower orientation replaces $t$ by $t^{-1}$, so its $g$-primary dimensions are those of the monic reciprocal $g^*$ in the original marked module; both orientations can be explicitly tested.

There is a narrower but stronger conclusion at unchanged primaries, valid without a birth-count restriction. An actual ribbon annulus has equally many births and saddles, so its lower relative chain matrix is square, with determinant $f$ satisfying $f(1)=\pm1$. Over each finite Laurent PID the matrix remains injective and its cokernel is supported precisely on the irreducible factors of the reduced determinant. Relative duality identifies the upper relative module with its conjugate Ext module, supported on the reciprocal factors. Localizing the two boundary sequences at an irreducible $g$ coprime to both factors therefore gives $A_{L,(g)}\cong A_{C,(g)}\cong A_{U,(g)}$. In this case all local invariant-factor multiplicities must coincide, for any number of births. A mismatch at such a primary excludes the ribbon arrow whenever every primitive relative determinant allowed by the Alexander-order identity avoids that primary. The changed-primary minimum bound above remains specifically a one-birth condition. Neither assertion is an ordinary concordance or sliceness obstruction.

In fact the nonnegative lower inequality alone is valid for any number of births, at every primary: reducing the square relative lower matrix over the finite Laurent PID leaves it injective (its determinant is nonzero by its augmentation), giving an injective lower Alexander map; the upper dual relative first homology vanishes, giving a surjective upper map. Thus $d_k(A_L)\le d_k(A_C)\le d_k(A_U)$ without a cyclicity assumption. A negative gap is consequently an all-birth ribbon-concordance obstruction even at a changed primary. Only the upper bound using the two individual minimum terms requires the cyclic relative modules of a single-birth annulus.

The bounded comparison between 31 actual known-ribbon upper diagram records and 16 retained native S--R lower candidates used only pairs with exact Alexander quotient $pq$ (213 pairs). Across the prime roster $2,3,5,7,11,13,17,19,23,29,31,37$, 25 pairs are ruled out in both lower orientations. Of these, 14 have a mismatch at an unchanged local primary, and five additional ones have a negative module-length gap at a changed primary; these 19 therefore are all-birth exclusions. The remaining six pairs have only a single-birth upper-bound obstruction in the bounded scan (with a separate unsuccessful check for further negative or unchanged-prime discrepancies). The other 188 pairs have no detection. Every positive witness is checked from two independent literal PD-group Fox constructions.

In particular the six actual ribbon uppers built from \texttt{12n\_394} with upper polynomial \(p^2q^2r^2\), where \(r=t^2-3t+1\), cannot receive a ribbon concordance from \texttt{18nh\_00584034}: the unchanged irreducible factor \(r\bmod3=t^2+1\) has lower first quotient dimension two larger than the upper. Four of these known upper records similarly fail all-birth monotonicity against \texttt{18nh\_00251375} at prime two, and the six have one-birth bound vetoes against \texttt{18nh\_00068958}. On the first \texttt{12n\_394}-derived upper all three of these endpoints had passed the earlier bounded HFK rank-injection gate in both mirror choices; the present local module comparisons remove these three actual target pairs nonetheless. This illustrates a complementary early check rather than a new ordinary slice-status distinction. The 25 pairs are record pairs, not counts of different underlying upper knot types.

\phantomsection\label{sec:new-source022-joint-complete-nd}
\paragraph{A complete bounded joint filtered computation.}
For $19nh_{022309106}$, the cached joint filtered linear computation at the positive quantum level $q=1$ is now complete through level $15$; the final dimension and image rank of the specified test are $0$ and $14$, respectively. This gives no new obstruction to smooth sliceness. The corresponding earlier negative level had a rank-one output, which also did not give a sliceness decision. The additional raw-operation replay on the smallest cached representative reached its resource limit, so a fully independent replay of the complete cached span is not claimed. The finite cached matrices, scope, and resource-limited record are preserved in \path{DG_Source022_Direct_Joint_Complete_ND_Replay.zip}\hyperlink{dg-replay-A1785}{\textsuperscript{\scriptsize\sffamily A1785}}.

\phantomsection\label{sec:new-ft-actual-closed-bounded}
\paragraph{Direct calculation in the closed zero-surgery presentation.}
As a separate finite attempt at the Friedl--Teichner criterion, start with the preferred zero-surgery presentation, rather than adding its longitude to a knot-exterior presentation. A word representing a primitive generator in integral homology is obtained by a B\'ezout combination of its generators; it need not be an identified geometric meridian for this group-ring calculation. Expansion of the resulting affine epimorphism and direct Fox differentiation gives the corresponding integral group-ring presentation. Both controls, $6_1$ and $9_{46}$, recover the cyclic dualizing module with independent checks of the two ideal containments. For $19nh_{016405137}$ the bounded reduction did not find the required isomorphism. The other three source cases, $19nh_{150282399}$, $18nh_{01344032}$ and $19nh_{152949244}$, reached resource limits. This does not obstruct ordinary or homotopy-ribbon sliceness. The actual closed presentations, matrices, controls and bounded records are retained in \path{DG_FT_Actual_Closed_Presentation_Bounded_Replay.zip}\hyperlink{dg-replay-A1296}{\textsuperscript{\scriptsize\sffamily A1296}}.

\phantomsection\label{sec:new-marked-zero-surgery-transfer-bounded}
\paragraph{A separate zero-surgery transfer test.}
The following standard observation concerns ordinary locally flat
sliceness and must not be confused with smooth trace equivalence.
If $M_K$ and $M_J$ are the actual preferred zero-surgeries of knots
$K,J$ and are homeomorphic, and $J$ bounds a locally flat slice
disk, then so does $K$. To see this, take the disk exterior $W$
for $J$ and transport its boundary parameterization to $M_K$.
The image of a meridian of $K$ normally generates $\pi_1(W)$:
it normally generates $\pi_1(M_K)$, and the image of the boundary
normally generates $\pi_1(W)$ by the disk-exterior decomposition
of the four-ball. It also generates $H_1(W;\mathbb Z)\cong\mathbb Z$.
Attach a two-handle to this meridian with the actual undo-surgery
framing. The resulting simply connected acyclic topological
four-manifold has boundary $S^3$; Freedman's relative topological
four-ball theorem identifies it with $B^4$. The handle cocore
gives the locally flat slice disk bounded by $K$ in this
parameterization. Orientation reversal is harmless here, since
one may mirror the disk. This is the surgery characterization
underlying Friedl--Teichner~\cite{FriedlTeichnerSlice},
Proposition~3.1, rather than a new sliceness invariant. If the
known disk is homotopy ribbon, boundary surjectivity persists
in the same exterior; if its exterior has a smooth appropriate
handle decomposition, the resulting smooth ambient manifold
need only be a homotopy four-ball. No standard smooth sliceness
or smooth concordance assertion is made.

\paragraph{Finite marked zero-surgery search.}
We tested 226 still-open source knots and 249 known topologically slice reference knots, distributed over 18 equal-Alexander-polynomial families. The actual preferred zero-filling was recovered from each native diagram; 226 source and 241 reference closed triangulations passed the integral homology and simplification checks, with the remaining eight reference computations undecided. None of these simplified triangulations gave a common exact combinatorial signature across an open and reference pair. Three further numerical volume leads were tested independently using bounded direct isometry, drilled dual-curve comparisons, closed-group presentations, and finite symmetric/alternating group homomorphism counts. The exact identification searches were unsuccessful or reached resource limits; equal finite counts and numerical volumes were not treated as evidence of a homeomorphism. Seven newly proved topologically slice source references were also compared with the remaining equal-polynomial open roster: only one had any such open comparison (38 knots), and none yielded a numerical volume lead. No sliceness transfer follows from this finite search. Its actual native inputs, marked filling records and finite searches are in \path{DG_Marked_Zero_Surgery_Transfer_Bounded_Replay.zip}\hyperlink{dg-replay-A1515}{\textsuperscript{\scriptsize\sffamily A1515}}.

\phantomsection\label{sec:new-projected4-native-derivative-level-cut-stage1}
\paragraph{Native derivative constructions in the remaining projected-primary family.}
Actual native diagrams of $18nh\_00024996$, $19nh\_000153392$,
$19nh\_000730991$, and $19nh\_002774413$ each admit the connected
orientable genus-four normal Seifert surface recorded here.  In each
case the verified cut-open maps and boundary-gauged cup pairing
produce an integral Seifert matrix with the actual Alexander polynomial
\[
 (t^2-t-1)(t^2+t-1)(t^2-2t+2)(2t^2-2t+1)
\]
(up to sign and Laurent units).  Writing the four factors as $p,q,a,b$,
there are precisely four rational Alexander Lagrangians: choose one
of $p,q$ and one of $a,b$, since both reciprocal pairs have distinct
simple irreducible factors and the rational Blanchfield form pairs
reciprocal primaries.  The four corresponding saturated integral
Seifert isotropic bases are explicitly computed and independently
checked against the actual Seifert matrix.  This construction is
not a positive sliceness test.

For the first knot, on the $pa$ and $qa$ Lagrangians respectively,
actual four-component derivative links were realized by disjoint
polygonal chords.  The first construction uses successive integral
cochain half-levels on the surface, with integral vertex gauges and
one band merge through complementary polygon regions; the second
uses half-levels alone.  The gauge minimization is only a search
heuristic.  The final chord diagrams were independently checked
for literal face gluing, distinct endpoints, noninterleaving, primitive
basis and zero restricted Seifert form.  The respective closed curves
have $12,11,21,19$ and $12,11,57,17$ original polygon arcs.  The
actual $S^3$ refinements, edge-loop drills and resulting zero-surgery
longitudes are verified, independently of a planar link reconstruction.

For both constructions the derivative zero-surgery fundamental group
is exactly $\mathbb Z^3*\mathbb Z$.  Indeed, for the first, the actual
filling relators include $CDcd$, $ADCdac$, $daDA$ in the displayed
four-generator presentation.  The first permits commuting $D$ past
$C$ in the second, which becomes $ACac$, so all three commuting
relations on $a,c,d$ result.  The remaining generator $b$ is free,
and the original relators become trivial in this free product.
For the second construction, the three filling commutators
$cbCB$, $DbdB$, $dCDc$ give the same proof on $b,c,d$, with $a$ free.
The actual preferred filling slopes are the primitive peripheral
homology kernels, since the verified derivative is algebraically split.
By orientable prime decomposition, Grushko uniqueness and the
classification of a closed orientable irreducible $3$-manifold with
fundamental group $\mathbb Z^3$ (geometrization), these manifolds are
$T^3\#(S^1\times S^2)$, up to orientation.  All their abelian
$\rho$-signatures vanish: $T^3$ has orientation-reversing inversion,
which conjugates every abelian character, and the $S^1\times S^2$
contribution extends over $S^1\times D^3$.  The connected-sum formula
then applies.  This is a rigorous non-detection for these two actual
first-order derivative signature tests; it is not a locally-flat or
smooth slice proof.  Nor can these derivative links be presumed to
bound disjoint slice disks from their zero $\rho$ values.

\phantomsection\label{sec:new-closed-height-rho-cut-surface}
\begin{proposition}[Closed height characters from a cut-open surface]\label{prop:closed-height-rho-cut}
Let $M$ be a closed connected oriented $3$-manifold, and let
$\phi:H_1(M;\mathbb Z)\to\mathbb Z$ be primitive.  Suppose that an
actual connected oriented embedded surface $S$ of genus $g$ is dual to
$\phi$.  Let $N$ be the connected manifold obtained by cutting $M$ along
$S$, and write $P,N_0:H_1(S;\mathbb Q)\to H_1(N;\mathbb Q)$ for the
positive- and negative-side inclusions (with the height convention fixed
below).  Choose an integral symplectic basis $B_1,\dots,B_g,C_1,\dots,C_g$
of $H_1(S;\mathbb Z)$, with $B_i\cdot C_j=\delta_{ij}$.  For a root of
unity $\zeta\ne0$, put $K=\mathbb Q(\zeta)$ and
\[
 D_B=P_B-\zeta (N_0)_B,\qquad D_C=P_C-\zeta (N_0)_C .
\]
Regard $P_B,D_C$ as linear maps to
$H_1(N;K)/\operatorname{im}D_B$ and set
\[
 {\cal L}_\zeta=\{(b,a)\in K^g\oplus K^g:
 D_C b+P_B a\in\operatorname{im}D_B\}.
\]
Take a basis of ${\cal L}_\zeta$ written as columns $\binom{A_\zeta}{B_\zeta}$;
the notation $B_\zeta$ here is a coefficient block, not the cut-curve
basis. Then ${\cal L}_\zeta$ has dimension $g$, the matrix
$H_\zeta=A_\zeta^* B_\zeta$ is Hermitian, and, in the boundary orientation
convention below,
\[
 \rho(M,\zeta^\phi)=\operatorname{sign}H_1-\operatorname{sign}H_\zeta.
\]
Reversing the orientation of $M$ reverses both terms consistently.
In particular the absolute value is independent of the choice of
symplectic basis, including at a singular character.  Here $\rho$ is
the APS rho invariant, not a Floer correction term.
\end{proposition}
\begin{proof}
An integral symplectic basis is realized by a symplectic cut system on
$S$, since the oriented mapping class group surjects onto the integral
symplectic group.  In particular its first $g$ curves may be realized
as a disjoint cut system.  Remove disjoint annular neighborhoods of them:
$F=S\setminus\bigcup_i\operatorname{int}\nu(B_i)$ is connected planar
with $2g$ boundary circles.  Let $X$ be the exterior in $M$ of these
curves.  Equivalently, up to collar deformation, $X$ is obtained from the
cut-open manifold $N$ by attaching the cylinder $F\times I$ to its two
copies of $F$.  Since $\phi$ vanishes on $N$ and $F$, its local coefficient
system is trivial on both.  Trivialize on $N$ and choose the vertical
cylinder paths with transport $\zeta$ from the positive to the negative
copy.  If the opposite height convention is chosen, replace $\zeta$ by
$\bar\zeta$; conjugation does not change a Hermitian signature.
The image of $H_1(F)$ in $H_1(S)$ is generated by the $B_i$, since its
boundary components are parallel copies of these curves, with signs.
The Mayer--Vietoris map is therefore $D_B$.  For $\zeta\ne1$ the map on
$H_0$ is $1-\zeta$, injective, and
$H_1(X;K)=\operatorname{coker}D_B$.  At $\zeta=1$ the extra stable
$H_0$ line gives a quotient of $H_1(X;\mathbb Q)$; each peripheral curve
has height zero, so its image belongs to the same cokernel subspace.

The surface longitude of the $i$-th drilled curve is represented by
$P B_i$.  For its meridian, realize the dual curve $C_i$ meeting $B_i$
once positively and meeting all other cut curves trivially.  Decompose
$C_i=a_i+b_i$, where $b_i$ is the short transverse arc across the
removed annulus, and $a_i$ is the complementary oriented arc in $F$.
Use the vertical cylinder paths at the endpoints to compare the two
copies.  The twisted prism boundary of $a_i\times I$ is
$a_i^+ + v_{\rm end} -\zeta a_i^- -v_{\rm start}$, with endpoint
transports expressed in the indicated trivialization on $N$.
The meridian is the complementary prism loop around the removed annulus,
$b_i^+ +v_{\rm start}-\zeta b_i^- -v_{\rm end}$.
Adding these two expressions cancels the vertical arcs and gives
$P C_i-\zeta N_0 C_i$.  Both the longitude and meridian use the same
basepath in the trivialized positive-side copy, so the result has no
independent relative unit phase.  In local oriented coordinates
$(x,y,z)$ along $(B_i,C_i,\text{positive normal to }S)$, the meridian
just described traverses $+y$ on the high side, then down, then $-y$
on the low side and back up.  This is clockwise in the $(y,z)$ plane.
The outward normal of $X$ points into the removed tube; at $y>0$ the
ordered normal, meridian, longitude directions are $(-y,-z,+x)$,
which are positively oriented.  Hence this basis has
$\mu_i\cdot\lambda_i=+1$ on $\partial X$.

It follows that the displayed ${\cal L}_\zeta$ is exactly the kernel
of inclusion $H_1(\partial X;K)\to H_1(X;K)$, in its oriented torus
basis (also for $\zeta=1$).  The coefficient system is trivial on every
boundary torus, and Poincar\'e--Lefschetz duality gives that this kernel
is Lagrangian for the skew-Hermitian intersection form.  Thus its
basis coefficient blocks satisfy $A_\zeta^*B_\zeta=B_\zeta^*A_\zeta$.
The meridian and surface-longitude filling kernels are the complementary
coordinate Lagrangians ${\cal L}_\mu$ and ${\cal L}_\lambda$.
The Maslov form for the triple
$({\cal L}_\mu,{\cal L}_\lambda,{\cal L}_\zeta)$ on the last
Lagrangian is $-A_\zeta^*B_\zeta$, with the natural radical from
intersection with the coordinate Lagrangians.  This is the direct
multi-coordinate version of the oriented two-dimensional convention in
Toffoli, \emph{The Atiyah--Patodi--Singer rho invariant and signatures
of links}, Example 3.5 and Definition 3.1 (arXiv:2011.00525~\cite{ToffoliRho}).
Changing basis or retaining the radical does not change the signature.

Fill $X$ instead along all surface longitudes to obtain $M'$.
The annuli in $S$ are replaced by pairs of meridional disks in the
new solid tori, compressing $S$ to a sphere.  The height extends over
both fillings, and the resulting nonseparating sphere is dual to the
primitive height.  Consequently $M'=Y\#(S^1\times S^2)$ with height
zero on $Y$; its $\rho$ is zero by additivity and the extension of the
height character over $S^1\times D^3$.  Pairing the old and new filling
solid tori on each boundary gives a $3$-sphere (the slopes have distance
one), with trivial character.  Toffoli, Theorem 3.9, applied with the
exterior as the common piece and the new and old solid tori respectively
as the filling pieces, therefore gives
\[
 \rho(M,\zeta^\phi)=\rho(M',\zeta^\phi)+
 \tau({\cal L}_\lambda,{\cal L}_\zeta,{\cal L}_\mu)
 -\tau({\cal L}_\lambda,{\cal L}_1,{\cal L}_\mu).
\]
Cyclically permute the triples and use the computed forms to obtain the
assertion.  The argument uses the actual cut-open surface and its
inclusion maps, not a planar link reconstruction.  No assertion is
made for finite characters on torsion in $H_1(M)$ that do not factor
through a height.
\end{proof}

\paragraph{Exact implementation.} On a closed oriented triangulation
choose an integral cocycle representing the primitive height, and use
its normal half-integer level surface, retaining only connected oriented
closed levels.  Cut along its actual rational barycentric polygons.
Both cellular complexes and both surface inclusion maps are formed
from the literal face identifications.  A spanning-tree gauge reduces
their first homology to sparse exact row elimination.  On the surface,
free non-tree coordinates and integral kernel vectors certify a full
integral cohomology basis, with its dual graph cycles.  Orient the
surface using the actual tetrahedral orientation and positive cocycle
normal.  The signed relative polygon cup is unimodular and alternating;
its inverse yields the integral intersection form, in which an exact
unimodular symplectic basis is constructed.  The kernel of
$[P_B,D_C,D_B]$ supplies the columns of the torus kernel,
with coefficient order $(a,b,r)$.  Projection to $(b,a)$ is checked to
have rank exactly $g$; retaining the redundant $r$-directions gives only
radical padding in $b^*a$.  Exact arithmetic in cyclotomic fields then
computes the Hermitian inertia.  This is an implementation of the
cut-and-paste and surface-compression identities, not a claim that
abstract surgery formulas for $\rho$ are new.

\phantomsection\label{sec:new-native-reciprocal-local-root-primepower-bounded}
\paragraph{Local separation at a single residue root.}
For a reciprocal pair of distinct simple irreducible factors $F,G$ in
the rational Alexander module, let $F$ be the portion not contained in
the specified rational disk kernel. Write $B$ for the remaining factor
product with its appropriate multiplicities. Choose an odd prime $p$
not dividing relevant leading and constant coefficients and a root
$a\in\mathbb F_p^*$ of $F$ such that $F'(a)\ne0$ and $(GB)(a)\ne0$.
It is unnecessary to require that the entire reductions of $F,G,B$
be mutually coprime away from $a$. Indeed the integral Alexander
module is torsion-free as an abelian group: it has a square
presentation with primitive determinant taking value $\pm1$ at
$t=1$, and the reduction of that matrix is injective over
$\mathbb F_p[t^{\pm1}]$ for every prime $p$, which implies absence
of $p$-torsion by the coefficient exact sequence. Each element
of the integral module lying rationally in the specified disk kernel
is annihilated by $GB$ (with the full multiplicities), since this
holds after rationalization and there is no integral torsion.
An actual eigencharacter with $t$ acting by $a$ kills every such
element because $(GB)(a)$ is nonzero. Thus the exact native
eigencharacter marking and the persistent norm obstruction of the
earlier reciprocal-pair method apply at this root. This local
condition permits a collision of other roots modulo $p$ without
using those roots or making a broader assertion about an arbitrary
metabolizer. For this bounded search we restrict to prime-power
orders of $a$ and require exact independent induced/Schreier
replay on every positive branch.

\paragraph{A bounded native reciprocal-factor search.}
The first pass used the native planar diagrams of eighteen source knots with an eligible reciprocal factor pair, leaving one further knot to a separate active computation. Eleven of these eighteen have a certified persistent character obstruction for just one of the two specified rational branches. On precisely these eleven we additionally searched for locally separated residue roots at primes at most $211$, of prime-power order at most $25$, with at most ten new tests per surviving branch. None of the eleven remaining specified branches was eliminated. Thus this packet gives branch-specific obstructions and a reproducible finite limit, not any new ordinary sliceness or order verdict. See \path{DG_Native_Reciprocal_Primepower_Local_Root_Bounded_Replay.zip}\hyperlink{dg-replay-A1527}{\textsuperscript{\scriptsize\sffamily A1527}}.

\phantomsection\label{sec:new-lower-k14n10011-literal-redraw-nd}
\paragraph{A lower-target disk search.}
The actual lower endpoint $14n_{10011}$ of several marked source concordances is topologically slice, but its ordinary smooth sliceness is not yet decided by the current certificates. Three additional genuine Reidemeister-II redraws of its native diagram give 13,871 tested bands, 3,445 with zero linking number and 3,429 distinct terminal diagrams. No marked unlink was found. This scope-limited failure leaves the smooth category open; see \path{DG_K14n10011_Literal_Redraw_13871_Band_ND_Replay.zip}\hyperlink{dg-replay-A1367}{\textsuperscript{\scriptsize\sffamily A1367}}.

\phantomsection\label{sec:new-029859281-standard-smooth-slice}
\begin{proposition}[A smooth disk in the standard four-ball for $19nh\_029859281$]\label{prop:029859281-standard-smooth}
The knot is smoothly slice in the standard smooth four-ball, hence zero in both concordance groups.
\end{proposition}\begin{proof}
The earlier R-link computation records an actual genus-five native Seifert surface and five primitive, disjoint zero-framed cut curves. We use the same exact meridian-marking procedure, including both slit-boundary checks on each cusp, raw peripheral flux conservation, and independent verification that the actual meridional filling is the one-tetrahedron sphere. The 5,748-tetrahedron native refinement becomes a 7,986-tetrahedron marked pinched triangulation with raw meridian slopes $(1,-1),(-1,0),(1,0),(-1,0),(1,-1)$; marked simplification gives a 40-tetrahedron exterior. In the native marked exterior, cusp 3 has actual preferred longitude equal to the identity. Independently, in the unsimplified marked presentation its longitude is $NkiLoDMn$; the relators $LoD$ and $iMk$ reduce it to $NkiMn$, then to $Nn$, then to the empty word (upper-case letters denote inverses; $kiM$ is a cyclic conjugate of $iMk$). Dehn's lemma, followed by the annulus from its longitude to the corresponding core, proves that this is a split unknot component of the actual derivative. Its meridional filling deletes it without changing the remaining four meridian--longitude markings.

We recover a 44-crossing diagram $D$ of the remaining four-component algebraically split link. The decorated exterior isomorphism is proved by a deterministic exact common-triangulation search, not by a hyperbolic isometry on a degenerate geometric triangulation. Three combinatorial maps have the same cusp permutation $(2,1,3,0)$. The base map is
\[
 A=\left(\begin{pmatrix}-1&0\\-6&-1\end{pmatrix},
 \begin{pmatrix}1&0\\-15&1\end{pmatrix},
 \begin{pmatrix}1&0\\-6&1\end{pmatrix},
 \begin{pmatrix}-1&0\\-15&-1\end{pmatrix}\right).
\]
Composing its inverse with the other two common maps gives two source self-homeomorphisms whose lower-left entries (after diagonal normalization, with all other entries those of the identity) are the columns of the matrix
\[
 C=\begin{pmatrix}1&2\\0&-3\\-1&-2\\0&3\end{pmatrix}.
\]
The target correction vector is $(-6,15,6,-15)^T$. Indeed $C(4,-5)^T=(-6,15,6,-15)^T$. Composing the two self-homeomorphisms to these integer powers and then the base map cancels all meridian shears. The resulting cusp matrices are $(-I,I,I,-I)$. This is a genuine marked equivalence of the four-component link pairs in $S^3$. All three exact combinatorial isomorphisms and this matrix composition are independently verified in the replay.

Both nontrivial components of this four-component diagram have six-crossing representatives with individual Alexander polynomial $2t^2-5t+2$. The actual oriented link is capped by \emph{two} coherent fissions. The first band has compressed specification \texttt{a275\_0\_1}; it follows the distinct face sequence $(31,2,3)$, is contained in a face between its two endpoint edges, and has one positive half-twist. Its literal reconnection increases the component count from four to five. On the exact crossing-marked first terminal, the second band \texttt{a8a469\_1\_1} follows the distinct face sequence $(36,10,6,9)$, crosses the interior arc $(41,0)$ with the band over it, and has one positive half-twist. Its literal reconnection increases the count from five to six. The independent replay constructs both bands from the half-edge adjacencies, verifies their face paths and orientation parity, preserves all inherited crossing directions, and checks the crossing-marked intermediate diagram agrees with that in the search. Regina then independently reduces the 48-crossing literal six-component terminal and the earlier search terminal to exactly six crossingless components. Thus the terminal is the six-component unlink.

Starting with six disjoint standard disks for this unlink and reversing the two actual coherent fissions successively joins two distinct disk components each time. The result is four disjoint smooth disks for the four-component link. Add the disjoint disk of the original split unknot. This supplies five disjoint smooth disks with their zero boundary framings for the actual native cut curves. As in the previous proofs, compress the pushed-in genus-five Seifert surface in a collar of standard $B^4$ using disjoint pairs of normal parallel copies of the five disks. The primitive cut system ensures connectedness, and the orientable compressed surface has one boundary and Euler characteristic $1-2\cdot5+2\cdot5=1$. Smoothing yields a proper smooth slice disk in standard $B^4$.

Hence $g_4^{\rm sm}(19nh\_029859281)=0$ and its smooth concordance class is zero. No statement of ribbonness of the original knot is asserted.
\end{proof}
\paragraph{Replay.} \path{DG_19nh029859281_Standard_Smooth_Slice_Replay.zip}\hyperlink{dg-replay-A0173}{\textsuperscript{\scriptsize\sffamily A0173}}.

\phantomsection\label{sec:new-148734-first-hopf-trace-sibling-pd}
The first distinct dual of $19nh\_000148734$ was subsequently recovered as a literal 220-crossing PD (212 crossings after global simplification). The DOR projection was used solely as a discovery heuristic; an independent reconstruction from each literal PD verifies an exact decorated meridian--longitude map $-I$ to the already-certified dual exterior. Thus the displayed diagram represents that same underlying oriented-trace sibling, with the knot orientation reversed if necessary to match the original marking. Neither number is asserted to be minimal, and no ordinary sliceness verdict follows. The second dual has a much smaller displayed 83-crossing diagram and is the preferred computational target.

\phantomsection\label{sec:new-source17-long-crossface-6401-16049-bounded-nd}
\paragraph{Further bounded native cross-face search.}
Of ten frozen native source rows, one was no longer open and was skipped; nine have complete bounded records (three recovered from the raw result files after wrapper cleanup reached a time limit). These rows contribute 6,401 actual length-four or length-five initial cross-face bands, of which 1,588 have zero linking, and 16,049 further actual bands on 23 selected intermediate states. Ten states were prioritized by a literal split-pair check and seven by a cap attempt; none gave a marked unlink. The larger initial roster of 135,098 candidates was not exhausted. This is a documented finite search, not an exclusion of further ribbon constructions or sliceness. The records and exact inputs are in \path{DG_Source17_Long_Crossface_6401_16049_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1794}{\textsuperscript{\scriptsize\sffamily A1794}}.

\phantomsection\label{sec:new-actual-genus3-derivative-bounded-nd}
\paragraph{Additional exact derivative-link exclusions.}
For nine native genus-three source knots we realized 25 distinct marked embedded derivative-link exterior signatures on actual Seifert surfaces. On 21 of these realized links, a multivariable Fox-rank witness over the specified finite residue field excludes sliceness of that link. For the remaining four, the first actual derivative component has Alexander polynomial $-t^2+3t-1$, an irreducible reciprocal factor of odd multiplicity, so Fox--Milnor excludes that component's topological sliceness. The independent replay verifies the relator Fox ranks and Laurent minor computations. These are exclusions of the indicated cut systems as candidates for disjoint disk compression, not exclusions of the sliceness of the original nine knots, or of arbitrary derivatives on their surfaces. All diagrams, marked paths and witnesses are in \path{DG_Actual_Genus3_Derivative_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1197}{\textsuperscript{\scriptsize\sffamily A1197}}.

\phantomsection\label{sec:new-dg-ribbon-cache-initial-pilot}
\paragraph{Positive-only join with the published ribbon-link cache.}
The installed SnapPy Dunfield--Gong database contains 12,143 two-component ribbon links, with explicit ribbon certificates (\cite[\S2.5]{DG}). We selected 204 actual uncapped first-fission route records from nine previously constructed upper/twin search lanes; these gave 169 reduced diagram signatures. We compared their actual link exteriors to 633 cache candidates, including all nine numerical volume-close leads under the chosen $10^{-4}$ window, and nearest additional records. No exact decorated meridian--longitude identification or identical reduced diagram was found in this bounded scan. The search uses numerical volume only to select candidate records; either an exact diagram equivalence or an exact meridional two-cusp identification to the literal certificate PD is required for a positive join, followed by replay of the stored ribbon certificate. Nonidentification is not a link obstruction or nonsliceness statement. Twenty-nine of the scanned records from the second $13n3936$ trace sibling had already failed the independently verified disjoint-slice multivariable rank gate, and their inclusion is only a consistency check. The 41 one-component entries of the same cache have no matching Alexander polynomial among the three selected doubled-primary upper families or either of the original $pq$ and $pqr$ source polynomial families. This is a comparison with the installed finite cache only.
The frozen candidate routes, exact-marking checks and bounded search are recorded in \path{DG_20261224_Initial_RibbonLink_Cache_Join_Replay.zip}\hyperlink{dg-replay-A0306}{\textsuperscript{\scriptsize\sffamily A0306}}.

\phantomsection\label{sec:new-small-actual-upper-known-ns-targets}
\paragraph{A targeted search for already classified lower endpoints.}
We chose eight small literal doubled-$pq$ upper diagrams, one each for $18nh\_00000957$, $19nh\_000006042$, $19nh\_000021904$, $19nh\_000148734$, $18nh\_00341340$, $19nh\_000084344$, $19nh\_000132172$, and $19nh\_003185119$. For each diagram we considered the six actual $pq$-order lower references $17nh\_0023493$, $17ns\_29$, $19nh\_000056294$, $19nh\_005008768$, $19ns\_193$, and $19ns\_244$, all previously nonslice in at least the smooth category. The local-module dimension gate rules out both lower orientations of $19nh\_000056294$ in seven of the eight pairs, by a negative local dimension gap of two at the irreducible $t^2+t+1$ over $\mathbb F_2$, independently confirmed in two actual Fox presentations. The bigraded knot Floer injection theorem for ribbon concordances rules out both mirror choices of $19ns\_193$ in all eight pairs. All fourteen bigraded $\widehat{HFK}$ computations were completed from the stored PDs. These are fifteen distinct any-birth target-pair exclusions among the forty-eight considered; thirty-three pairs remain unresolved by these gates. They are not exclusions of ordinary concordance. 

Two additional oriented reverse-fission searches gave:
\begin{center}
\small
\begin{tabular}{@{}p{.30\linewidth}rrr@{}}
\toprule
Originating knot and upper crossings & Sampled paths & Order-gate pass & Single caps\\
\midrule
$18nh\_00341340$ (29) & 2,846 & 58 & 22\\
$19nh\_000132172$ (30) & 2,886 & 47 & 23\\
\bottomrule
\end{tabular}
\end{center}
The 45 capped lower records yield three reduced diagram states, identified by actual diagram equivalence or exact decorated exterior comparison to their own respective originating lower knots. No new classified endpoint resulted from these bounded searches. For the latter upper, a separate search in the unsimplified actual 34-crossing birth/merge diagram used the previously observed 15-crossing signed partial-shadow alignment with $17ns\_29$ only to prioritize actual bands. Of 24,000 selected simple-face paths, 19,492 failed zero linking and 4,208 failed the modular component-order target; 300 survived, with zero exact cable-component identifications. The shadow deletion itself is not an isotopy or concordance, and neither this failure nor the finite selection rules out a different genuine concordance.
The exact gates and all bounded records are in \path{DG_20261224_Small_Actual_SR_Upper_Known_NS_Targets_Replay.zip}\hyperlink{dg-replay-A0400}{\textsuperscript{\scriptsize\sffamily A0400}}.

\phantomsection\label{sec:new-isotropic119207184-25-125-bounded}
\paragraph{Additional higher-residue lifts for $19nh_{119207184}$.}
For this native split $\Phi_6^2$ source, the previously computed actual rational Blanchfield Gram form leaves exactly one candidate line at residue characteristic $5$. The degree-$6$ character construction and local isotropy criterion used above were then lifted modulo $25$: among the 25 candidate lift generators normalized by a complement to the reduction of the line, exactly five are isotropic. Four of these five were excluded by verified persistent finite-residue norm obstructions (independent induced and Schreier comparisons); the line generated by $(0,1,0,0)$ remains. In the next lift, modulo $125$, the same complement enumerates 25 normalized generators, five isotropic. We tested the lift with generator $(0,1,0,0)$ over one split auxiliary residue prime, all 50 primitive character orbits, with no norm obstruction. The other four isotropic lifts at this order were therefore not pursued in this packet. For the enumeration, a generator lifting a primitive line modulo $5^a$ changes by $5^a v$ modulo $5^{a+1}$; multiplication by a unit congruent to one changes $v$ precisely by an element of the reduced two-dimensional line. A complementary two-dimensional space gives all $5^2$ representatives, and the Gram equation is tested on their actual deck-stable lines. The surviving line means no ordinary sliceness or concordance-order verdict is added. See \path{DG_119207184_Isotropic_25_125_Bounded_Replay.zip}\hyperlink{dg-replay-A0043}{\textsuperscript{\scriptsize\sffamily A0043}}.

\phantomsection\label{sec:new-native022-reciprocal-primepower-nd}
\paragraph{Previously deferred native reciprocal source.}
The source $19nh_{022309106}$, formerly deferred while the independent filtered computation was active, has the reciprocal primary factor pair $t^2-3t+3$ and $3t^2-3t+1$. We tested four locally separated prime-power character choices on each of the two specified branches, using the actual native diagram and the same finite-residue protocol as the preceding packet. Neither branch was excluded. This additional bounded computation gives no ordinary sliceness or order decision; see \path{DG_Native022_Reciprocal_Primepower_ND_Replay.zip}\hyperlink{dg-replay-A1523}{\textsuperscript{\scriptsize\sffamily A1523}}.

\phantomsection\label{sec:new-352799-rlink-positive}
\begin{proposition}[An $R$-link derivative for $18nh\_00352799$]
\label{prop:352799-rlink}
The D--G knot $K=18nh\_00352799$ admits an actual genus-three $R$-link derivative. Thus $K$ is handle-ribbon in a smooth homotopy four-ball and is locally flat slice in the standard topological $B^4$. This proof alone does not settle standard smooth sliceness.
\end{proposition}
\begin{proof}
The native marked compact knot exterior and primitive integral cocycle give a connected oriented one-boundary normal level of Euler characteristic $-5$. Its boundary generates the preferred longitude kernel; extending along the pinned meridional $S^3$ filling gives a genus-three Seifert surface. The exact cut-open positive and negative push-off calculation, using the relative cup form with a boundary-zero cochain gauge, gives the Seifert matrix and column classes of the three actual disjoint polygonal curves (branch 2, variant 4):
\[
 V=\begin{pmatrix}
2&0&0&1&0&0\\0&1&1&1&1&0\\-1&2&0&0&-1&1\\2&1&0&2&0&0\\0&2&-1&1&-2&1\\1&0&0&1&1&-1
\end{pmatrix},\quad
Y=\begin{pmatrix}
0&-1&0\\0&2&0\\-1&-1&-2\\-1&0&-1\\1&0&2\\-1&-1&0
\end{pmatrix}.
\]
One has $Y^TVY=0$ and Smith invariants $(1,1,1)$ for $Y$. Independent exact rational polygon gluing and nonalternation checks verify the three embedded and pairwise disjoint loops and their displayed classes. Independence implies that their complement on the surface is connected; cutting along them gives a planar surface. Their actual surface framings and pairwise linking numbers are therefore zero.

The actual filled sphere subdivision and disjoint edge tracks (25,40,33 edges), drilled by successive edge pinching, give the three-component link exterior
\[
\texttt{uLLzLvvLPQMAQQcceegkmnml}\allowbreak \texttt{prnsqptrsrttiiaiaeasfnff}\allowbreak \texttt{mbnantcxw}.
\]
Writing capital letters for inverses, its generators are $a,b,c,d$ and its relators are
\[
\texttt{acAbdBCbcDCBc},\quad
\texttt{aDCBcdAbCBcaDbdACbcB},\quad
\texttt{aDabcAbCBcaBAdACbcB}.
\]
The actual computational peripheral bases are respectively
\[
(\texttt{BaCACbc},\texttt{dBaDabcAb}),\quad
(\texttt{b},\texttt{dACbcBaDCB}),\quad
(\texttt{bDBa},\texttt{bACbcBaCBc}).
\]
Each primitive kernel of peripheral inclusion to $H_1$ is the preferred longitude because the link is algebraically split. The zero-surgery slopes are $(1,0),(1,1),(0,1)$. Thus the additional words are
\[
L_1=\texttt{BaCACbc},\quad L_2=\texttt{bdACbcBaDCB},\quad
L_3=\texttt{bACbcBaCBc}.
\]
Replace $L_1$ by the product of its cyclic conjugate \texttt{ACbcBaC} and the cyclic conjugate of $L_3^{-1}$ \texttt{BCbcAbCBca}; this freely cyclically reduces to \texttt{C}, preserving the normal closure of the full presentation. Setting $c=1$ now freely reduces all three original relators and all three longitude relations to the empty word. It follows that the actual zero surgery has group free on $a,b,d$. Independent actual subdivision/drilling and exact filling presentations in Regina and SnapPy give the same result.

The zero surgery is closed, connected and orientable. Prime decomposition and the three-dimensional Poincar\'e theorem imply it is $\#^3(S^1\times S^2)$: a nontrivial finite prime factor would inject torsion into a free group, and an infinite irreducible prime factor would be aspherical with nonzero third group homology and could not inject as a free subgroup. Thus these actual zero-framed derivative curves form an $R$-link. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, gives a handle-ribbon disk in a smooth homotopy $4$-ball. Freedman's relative topological theorem makes that manifold homeomorphic rel boundary to the standard topological $B^4$. Alternatively, the zero surgery bounds $\natural^3(S^1\times B^3)$; attaching the inverse-surgery dual meridian two-handles kills the normally generating meridians and the full integral first homology with no residual second homology, yielding a contractible manifold with boundary the original $S^3$. Its cocores are disjoint locally flat derivative slice disks after the relative Freedman identification. Compress along their zero-framed parallel copies to obtain a locally flat slice disk for $K$. No smooth standardness claim is made.
\end{proof}

\phantomsection\label{sec:new-old-genus2-59-cap-rank-rho-nd}
\paragraph{Revisiting actual genus-two derivative links.}
Of 59 previously drilled concrete two-component derivative links in the still-relevant source cohort, 46 have an exact multivariable Fox-rank obstruction to being a slice link, and the other thirteen contain a component with an Alexander polynomial that fails the Fox--Milnor factorization condition. Independent Laurent minor checks reproduce the rank witnesses. A complementary finite calculation verified rational-function rank for 21 selected rank-compatible matrices and globally nonvanishing maximal minors for eighteen. Under the recorded algebraic-splitting and marking hypotheses this also gives a constant generic abelian signature off the coordinate walls, and its diagonal limit is zero; the exact scope and applications of the Cimasoni--Florens signature and Davis's abelian rho formula are recorded in the replay. These failures exclude only the indicated disk-compression routes; they are not ordinary nonsliceness obstructions for the source knots. See \path{DG_Old_Genus2_59_Cap_Rank_And_Rho_ND_Replay.zip}\hyperlink{dg-replay-A1537}{\textsuperscript{\scriptsize\sffamily A1537}}.

\phantomsection\label{sec:new-K14n10011-literal-chain-10478-nd}
\paragraph{Chained literal redraws of the lower target.}
A separate bounded search on $14n_{10011}$ tested 3,024 Reidemeister-II additions, obtaining 144 distinct legal seeds, and then 9,632 Reidemeister-III candidates, of which 201 were legal. Strict crossing-decreasing reductions of the resulting diagrams left 40 new 16-crossing diagrams but no new diagram of at most 14 crossings. A further 10,478 literal short band attempts on the 40 new diagrams produced 3,016 zero-linking outcomes and 2,704 distinct terminal diagrams, but no marked unlink. This bounded run does not resolve smooth sliceness and is distinct from the earlier native/one-step search. See \path{DG_K14n10011_Literal_RII_RIII_Chain_10478_Band_ND_Replay.zip}\hyperlink{dg-replay-A1366}{\textsuperscript{\scriptsize\sffamily A1366}}.

\phantomsection\label{sec:new-dg-ribbon-cache-historical-extension}
The positive-only cache join was then extended to the earlier thirty actual historical upper diagrams whose source knots remain smooth-slice-open and whose upper Alexander polynomial contains both reciprocal factors $p,q$ with exponent two (the two smooth-nonslice $19ns244$ origins were omitted). Of the archived uncapped first-fission endpoints, 656 route records supplied 556 additional reduced diagram signatures after excluding the initial pilot signatures. All 556 were checked in a bounded two-stage exact marked cache search, with 1,929 candidate comparisons including 42 numerical close leads in the same $10^{-4}$ selection window. None gave an identical reduced diagram or exact decorated meridian--longitude match to a literal published certificate diagram. This does not rule out an untested cache match or a different ribbon-disk completion. The first 416 complete receipts are stored losslessly in gzip because repeated source matrix headers made the uncompressed log unnecessarily large; the independently verified restored SHA-256 is \texttt{bcb419c57e8558e321752218}\allowbreak \texttt{d93f24d65498bb9b63517117}\allowbreak \texttt{3957fca0549d1e1b}. The remaining 140 receipts retain the same literal source PD and original route indexes with compact source pointers. The source proofs and earlier upper movie certificates are unchanged.
The exact source crosswalk and compact search record are in \path{DG_20261224_Historical_SR_RibbonLink_Cache_Join_Replay.zip}\hyperlink{dg-replay-A0304}{\textsuperscript{\scriptsize\sffamily A0304}}.

\phantomsection\label{sec:new-relative-split-concordance-gates}
\paragraph{Relative split-concordance filtering.}
Suppose a first fission gives an ordered two-component link $J\cup V$
with linking number zero. A continuation which caps $V$ by a disk while
preserving $J$ by a disjoint annulus to a lower knot $K$ gives a
componentwise concordance to $K\sqcup U$: remove a small interior ball
meeting the cap in a standard disk. This argument does not assume
that $K$ is slice. Such a concordance has exterior inclusions which
are integral homology isomorphisms (by excision and the homology of
the concordance cylinder). Their relative chain complexes over the
Laurent polynomial ring, after augmentation, are acyclic over
$\mathbb Q$. The ranks of boundary matrices cannot decrease upon
passing to the field of rational functions, because each nonzero
minor at augmentation stays nonzero. The relation $\partial^2=0$,
Euler characteristic, and acyclicity at augmentation therefore give
acyclicity of the relative complexes over that field. In particular,
the generic multivariable first-homology rank is preserved. The split
link $K\sqcup U$ has generic rank one by Mayer--Vietoris, as both
individual knot Alexander modules are torsion and the separating
sphere has trivial character. Thus the same two-colour rank veto
applies in this relative situation.

There is also a covering-link version. Branch in degree two over
either of the two concordance annuli. The relative mod-two Smith chain
filtration shows that the inclusion of either boundary branched cover
is a mod-two homology isomorphism: the base relative complex and the
relative fixed-annulus complex are both acyclic, hence so is their
quotient, which is the augmentation-kernel complex of the branched
cover. Thus the branched ambient cobordism is a rational homology
cobordism. The other annulus lifts to two annuli, since its meridional
linking character is trivial along the annulus generator. Removing
these lifted annuli and using excision gives rational homology
cobordism of the lifted exteriors. Use their two meridians as an
independent rational homology basis and clear denominators to obtain
integer heights. The corresponding monomial substitution of
rational-function fields is injective and preserves matrix rank.
At the split end the two lifted knots lie in disjoint balls, so their
generic rank is again one. A nonzero $(n-1)$-minor of the lifted
Fox matrix with $n$ marked generators therefore rules out this
relative split concordance. The branch group and meridional labels
are obtained by the same actual index-two Schreier and branch-filling
rewrites used for the disjoint-slice link screen. This is only a veto
of a continuation which preserves that designated component, not a
proof of nonsliceness of either source knot or a veto of arbitrary
mixed-component saddles.

\paragraph{A truncated rational lower-central-series refinement.}
In the situation above, apply the rational form of Stallings' theorem
\cite{StallingsCentral} to the inclusions of the two lifted-link exteriors
into their rational homology cobordism. The group homology hypotheses
follow from the space homology hypotheses and the natural Hopf
surjection in degree two. For a split link in a rational homology
sphere, the group is a free product of the two local knot groups
and the ambient group; abelianizing each knot factor and killing
the ambient factor gives a homomorphism to the free group on two
marked meridians. The inverse isomorphisms of rational nilpotent
completions therefore produce homomorphisms from the other lifted
link group to the rational free nilpotent completion in every finite
class. Choices of paths to the two actual meridians may conjugate
these generators. A pair inducing the meridional basis on rational
abelianization gives an automorphism of the rational free nilpotent
completion (by the universal property and induction on the lower
central filtration). Composing with its inverse permits the two
actual marked meridians to be prescribed as the standard generators.

In computational terms, let $G=\langle x_1,\ldots,x_n\mid
r_1,\ldots,r_s\rangle$ be the marked lifted exterior group, and set
\[
 \mathcal U_d=1+(X,Y)\mathbb Q\langle X,Y\rangle/(X,Y)^{d+1}.
\]
This group is uniquely divisible and nilpotent (the finite logarithm
and exponential series apply). The usual Magnus map of the free
group, with generators $1+X$ and $1+Y$, therefore extends to the
corresponding rational nilpotent completion. Thus relative split
concordance implies the existence of a homomorphism $G\to\mathcal U_d$
which sends the two actual marked lifted meridians to $1+X$ and
$1+Y$. Write each generator image as a truncated noncommutative
series with unspecified rational coefficients. At degree $j$, the
coefficient of any fixed word in the relation products is a known
function of the lower-degree coefficients plus a linear function
of the new coefficients. Its coefficient matrix is just the
exponent-sum matrix of the relations: a positive occurrence
contributes its new coefficient, a negative occurrence its negative,
and all other products have higher degree. Append the two meridian
coefficient constraints. Because the actual abelianization has
rational rank two with those meridians as a basis, the appended
matrix has full column rank. Consequently at every degree and for
every word the new coefficients, if they exist, are unique.
A nonzero residual after solving on a fixed invertible row minor
proves inconsistency for that degree. The finite certificate contains
the row minor, determinant, coefficients at all earlier degrees,
and the nonzero residual; an independent checker needs no search
or linear-system solver. Consistency is only a non-detection;
these are necessary tests and impose no assumption of sliceness
on the designated lower knot.

\paragraph{A bounded negative-propagation experiment.}
A frozen exact shadow selector compared $1080$ already certified
nonslice native source knots as possible uppers with $244$ still
open source knots outside the separately handled S--R roster as
possible lowers. Short-arc deletion is only a discovery heuristic;
Alexander divisibility and graded knot Floer injection restricted
the resulting $65$ arc hits to $49$ eligible arcs on five ordered
pairs. An expanded selector, allowing up to three deletions in
the chosen lower word, produced four additional eligible ordered
pairs not in that first list. Actual directed fission searches
on these nine pairs tried $8777+2350$ bands. There were respectively
$162$ and $12$ cases where a terminal component was marked as the
specified proposed lower and the other component was an unknot,
but the actual preferred longitude of the latter had a nonidentity
finite permutation image. A separate collection of twelve literal
RII/RIII redraw trials on the five initial negative pairs and one
generated reference pair tried $29826$ bands and produced $486$
additional such terminal-link vetoes. All $660$ finite-image
certificates were independently replayed on the actual native or
literally redrawn bands. These veto specific split-terminal routes,
not the existence of ordinary concordance in the other direction.

The relative covering-link rank test above independently excludes
all $74$ exact first-link routes from $19nh\_000130563$ toward
$17nh\_0070601$. It does not exclude the $70$ tested first-link
routes from $19nh\_003731088$ toward that same proposed lower,
or eight selected distinct diagrams from the $18$ proposed routes
from $19nh\_023294800$ toward $17nh\_0021293$. The generic rank and
ordinary Magnus screens likewise did not exclude these surviving
families. A selected actual representative of the former family
and all eight selected representatives of the latter family were
independently tested with the new lifted rational truncated Magnus
system through degree five in both gauges and both branch choices;
all remained consistent. The split unlink and split trefoil-plus-
unknot control links are consistent as required, while the Whitehead
link gives an exact degree-two inconsistency in these lifted systems.
Targeted second fissions preserving the designated lower were tried
on two representatives ($362+698$ bands), and a literal new split
birth followed by a cofacial RII redraw and a merge confined to the
other two components was attempted on the first representative
($432$ marked merges). None yielded a certified split-cap movie.
These results are records of failed paths, not new classifications
of either proposed lower knot.
The actual marked finite witnesses and bounded search records are in \path{DG_20261224_Relative_Split_Concordance_Gates_Replay.zip}\hyperlink{dg-replay-A0380}{\textsuperscript{\scriptsize\sffamily A0380}}.

\phantomsection\label{sec:new-projected4-rational-branch-tower-norm}
\paragraph{Conditional obstructions on rational Alexander Lagrangians
using non-prime-power covers.}
Let $A_K=H_1(E_K;\mathbb Z[t^{\pm1}])$.  If a locally flat disk
has exterior $W$, write $P=\ker(A_K\otimes\mathbb Q\to
H_1(W;\mathbb Q[t^{\pm1}]))$.  This is a rational Blanchfield
Lagrangian: the usual Poincar\'e duality--Bockstein argument for the
slice exterior applies, since its rational Alexander chain complex
is fraction-field acyclic.  We use the following branch-specific
extension, not a claim that an arbitrary metabolizer of the homology
of a composite-degree cover must be realized by a disk.

Suppose $p$ is odd, $m$ is prime to $p$, and a nonzero character
$\chi:A_K/(t^m-1)\to\mathbb Z/p^a$ kills the preimage of $P$.
Let $C$ be the image of $A_K$ in $A_W=H_1(W;\mathbb Z[t^{\pm1}])$.
In particular $\chi$ descends to $C$.  Put
$I=(p,t^m-1)$ in the Noetherian ring $\mathbb Z[t^{\pm1}]$.
The descended character kills $I^aC$, since every summand of a
product of $a$ generators of $I$ contains either $t^m-1$ or $p^a$.
Artin--Rees implies there is an integer $N$ for which
$C\cap I^N A_W\subset I^a C$.  Thus $\chi$ extends to an additive
character of $A_W/I^NA_W$ with values in $\mathbb Q/\mathbb Z$.
This quotient is a finite $p$-group, since the ring modulo $I^N$
is finite of $p$-power order and the module is finitely generated.
The extension therefore has $p$-power order, possibly larger than
$p^a$.  Moreover $t^m$ is $1$ modulo $I$, and its action on this
finite module has $p$-power order, by the binomial theorem for a
nilpotent ideal killed by $p^N$.  Consequently the extension is
invariant under $t^{mp^b}$ for some $b\geq0$.
The boundary character on the $mp^b$-fold cyclic cover is exactly
the restriction of the original character; no new choice of
boundary character has been made.

On that cover use the unitary Laurent coefficient system which
sends a height-one lift of the meridian to the Laurent variable and
the height-zero subgroup to the extended roots of unity.  Reduction
at the prime over $p$ sends this root-of-unity character to the
trivial one.  The ordinary disk exterior is a homology circle,
so its cellular complex is acyclic over the rational function
field with the nontrivial infinite-cyclic height, by augmentation
rank comparison over $\mathbb F_p$ and then restriction of scalars
to the $mp^b$-fold cover.  The same rank comparison for the
cyclotomic integral coefficient complex proves fraction-field
acyclicity for the extended unitary system.  Duality gives
fraction-field acyclicity of the boundary.  Poincar\'e--Lefschetz
duality, the Bockstein pairing and the exact sequence of the pair
now give a self-annihilating kernel of the boundary twisted
Blanchfield form.  Its order over the coefficient Laurent PID
must be a norm.

For precision about the reduced order, at either cover degree
the nonzero character implies $H_0$ of the exterior and of the
filled zero-surgery manifold is zero over the coefficient
Laurent ring.  Fraction-field acyclicity and the PID universal
coefficient theorem give $H_2$ of the closed zero-surgery
manifold equal to zero.  The filling torus and solid torus have
$H_0=R/(t-1)$, with the map on $H_0$ an isomorphism, and the
boundary torus has $H_1=R/(t-1)$.  Mayer--Vietoris gives the
closed order by dividing the exterior order by exactly one
canonical $t-1$ factor.  In a deleted-column Fox determinant,
the other linear denominator comes from the height-unit
generator and is not a second removal from this exterior order.
A different root-of-unity phase of the chosen height generator
only changes the variable by that unitary phase.

In the applications below the reduced order, over
$F=\mathbb Q(\zeta_{p^a})$, is one irreducible polynomial of degree
six and multiplicity one (up to Laurent units).  Such a polynomial
cannot become a norm under the required higher-cover restriction.
Indeed first adjoin the roots of unity needed for the extension
(including the $p^b$-th roots).  This is an odd-degree Galois
extension of $F$, so the irreducible factors after scalar extension
have equal multiplicity one and their number is odd.  Next put
$u=t^{p^b}$ and restrict scalars.  The order is the determinant
norm of the same Laurent module, not that of an independently
chosen higher-cover character.  An irreducible polynomial with
root $\alpha$ contributes the minimal polynomial of
$\alpha^{p^b}$ with exponent
$[F'(\alpha):F'(\alpha^{p^b})]$, which divides $p^b$ by the
Kummer argument after adjoining $p^b$-th roots.  This is odd.
Coincident image factors add multiplicities.  The total number
of irreducible factors counted with multiplicity stays odd,
whereas a Laurent norm $f\bar f$ has even total multiplicity.
The canonical removed factor $t-1$ is transported to $u-1$;
no additional removal at $u=1$ is allowed.  This contradicts the
necessary boundary norm above.  This argument is conditional on
the character vanishing on the specific rational Lagrangian $P$.

\paragraph{Actual four-knot computation.}
The four native normal genus-four Seifert surfaces described
above have boundary-gauged integral Seifert matrices and
cut-open inclusion matrices $P_+,P_-$ with determinant of
absolute value one or two.  Thus over $\mathbb Z_{(3)}$ and
$\mathbb Z_{(37)}$ their Alexander modules are represented by
the eight-dimensional surface lattice, with
$T=P_+^{-1}P_-$.  In the actual cut convention the four
Lagrangians are $pa,pb,qa,qb$ (indexed $0,1,2,3$), where
$p=t^2-t-1$, $q=t^2+t-1$, $a=t^2-2t+2$ and $b=2t^2-2t+1$.
Each is the span of the stated simple primary summands,
intersected with the surface lattice to obtain its saturated
integral basis.  In particular a character killing that basis
kills the full preimage of the rational Lagrangian; localization
does not require a denominator divisible by the tested prime.

For the eightfold order-nine characters, literal polygonal
face identifications give the cochain inclusions of every
cut-open piece and every surface lift.  The character rows
$h_i=hT^{-i}$ and $h_iP_+^{-1}$ on the two kinds of pieces
satisfy the gluing identity
$h_iP_+^{-1}P_+=h_{i+1}P_+^{-1}P_-$.
All restrictions are nontrivial.  The actual Fox cochain
calculations, with a gauged base generator and exact inverse
pullback, give cohomology dimension seven on each surface and
each cut piece.  The block-cyclic cochain gluing determinant
has Laurent breadth at most seven, since only one block of
rank seven contains the Laurent variable.  Its reduced order
is computed by the canonical division just described; the
cohomology convention may conjugate or invert the order, which
does not affect norm or factor parity.  In each tested branch
the resulting degree-six polynomial is a single irreducible
factor.  The independent native Wirtinger--Schreier calculation
agrees up to a cyclotomic automorphism and $t\leftrightarrow
t^{-1}$.

For the ninefold order-37 characters, use the same literal
polygonal surface model and a split residue prime $\ell$.
The exact mod-$\ell$ dimensions seven of each nontrivial
surface and cut piece are also the characteristic-zero
dimensions.  Indeed Euler characteristic is $-7$, $H_0=0$,
and the pieces have boundary, so characteristic-zero $H^1$
has dimension at least seven; reduction can only increase
that dimension.  The mod-$\ell$ elimination pivots are units
in the local DVR of the cyclotomic integers, so the cochain
bases and inclusion matrices lift there.  The same degree
bound implies that the reduced order has breadth at most
six.  In each of the four specified residue calculations it
has breadth six and is monic and irreducible, with nonzero
constant term.  Thus the exact normalized order has the
same degree, unit extreme coefficients, and no nontrivial
factorization over the cyclotomic field, by the DVR form of
Gauss's lemma.  The independent replay forms the full block
matrix, evaluates determinants at distinct residues and
uses the Rabin finite-field irreducibility criterion.  The
marked native Fox determinants give further independent
residue witnesses.  The order-37 computations do not presume
that an unmarked cusp identification preserves the meridian.

The precise character rows, chosen residue embeddings,
annihilated saturated branches and surviving branches are
in the accompanying exact verification table.  In each case
the two tests together leave two rational Lagrangians.  Thus
these are genuine branch restrictions on a hypothetical
locally-flat slice disk, not ordinary nonsliceness verdicts.
In particular the failure to exclude either remaining
Lagrangian is not evidence of a slice disk.
The branch-marked native exact reductions, geometric alignment, independent degree checks and survivors are recorded in \path{DG_Projected4_Rational_Branch_Tower_Norm_Replay.zip}\hyperlink{dg-replay-A1613}{\textsuperscript{\scriptsize\sffamily A1613}}.

\phantomsection\label{sec:new-352799-standard-smooth-slice}
\begin{proposition}[Standard smooth sliceness of $18nh\_00352799$]
\label{prop:352799-standard-smooth}
The D--G knot $18nh\_00352799$ is smoothly slice in the standard smooth $B^4$. In particular its ordinary smooth and locally flat four-ball genera both vanish.
\end{proposition}
\begin{proof}
Use the actual genus-three Seifert surface and primitive, disjoint zero-framed derivative curves from Proposition~\ref{prop:352799-rlink}. We now construct three disjoint smooth derivative slice disks directly in the standard four-ball, not by assuming smooth standardness of the homotopy ball of that proposition.

The native marked filled sphere has a refined triangulation with 3264 tetrahedra and three disjoint closed edge tracks of lengths 25,40,33. Contract a spanning forest relative to those tracks, then contract all but the final edge of each track and finally pinch the remaining loop. The two boundary slits in the local pinch gadget identify the actual meridional circle; the recorded normal-curve flux computation independently checks conservation across faces and gives the same primitive slopes from both slits, namely $(-1,1),(1,0),(-1,1)$ in the three computational cusp bases of the raw 4588-tetrahedron drilled triangulation. Carry these marked slopes through simplification, and choose the primitive homological-kernel longitude on each torus (the actual derivative is algebraically split). The resulting 20-tetrahedron exterior has the decorated signature
\[
\texttt{uLLvvvALMMQMQQccejkkmqnpmorrtqsptsrtiigostaaitaksagvgqfbu\_cabbBaBbBaBaBBa}.
\]
Meridional filling in these markings independently reproduces $S^3$. Exact diagram recovery (seed 3527991) gives the 22-crossing oriented 3-component diagram in the replay. Independent canonical retriangulation and combinatorial isomorphism gives the cusp permutation $(1,2,0)$ in zero-based indexing, with matrices respectively $I,-I,-I$. Thus the diagram is the actual derivative link with its marked meridional slopes, not an arbitrary homeomorphic unmarked exterior.

On this actual zero-based crossing-labeled diagram, perform the coherent band \texttt{3033\_0\_1}. In the compressed specification it is the arc in a common complementary face joining halfedges $(12,3)$ and $(12,0)$ on component 1, with a single positive half-twist. Their opposite halfedges are $(7,2)$ and $(18,2)$, and their successive dual faces are 20,9,10, distinct. The independently reconstructed oriented crossing-halfedge movie preserves the directions at every old crossing and changes three components into four. With the inserted crossing $E$ the four reconnections are
\[
 (12,3)\!\leftrightarrow E_3,\quad
 (7,2)\!\leftrightarrow E_0,\quad
 E_2\!\leftrightarrow(12,0),\quad
 E_1\!\leftrightarrow(18,2).
\]
Independent literal and earlier terminal diagrams each have 23 crossings and simplify by Reidemeister moves (Regina) to a four-component crossingless unlink. Thus the reverse single saddle and four standard disjoint unlink disks give three smooth disjoint disks for the actual derivative link. The reverse saddle merges two distinct unlink components and so the resulting surfaces are three disks.

Finally, place the native Seifert surface in an outer collar of the standard $B^4$ with its boundary on $S^3$, and use the three disjoint disks inside a smaller ball. The zero surface push-off framings agree with the preferred normal framings of the disks, permitting two disjoint normal parallel copies of each disk to cap the boundary circles from cutting along the three derivative curves. The resulting surface is connected (the cut system is independent) and oriented; its Euler characteristic is $-5+6=1$ and it has the original single boundary component. Hence it is an embedded smooth disk in the standard $B^4$. This proof makes no claim that the original knot is ribbon.
\end{proof}

\phantomsection\label{sec:new-ml-generated-reference-third-control}
\paragraph{Generated ribbon-reference controls.}
For a separate geometric search control, we used 3,200 displayed
diagrams of at most 22 crossings from the public generated-ribbon
database of Gukov, Halverson, Manolescu and Ruehle~\cite{GukovHalversonManolescuRuehle}; the selected
source rows and exact PDs are recorded in the replay. Of the
Alexander-divisibility tests, 92,878 allowed a selected generated
diagram as upper and 45,750 as lower. A stricter native arc-shadow
selector comparing 233 still smooth-open source rows produced 70
raw source-as-upper matches, 21 meeting Alexander divisibility and
eight meeting the graded knot Floer test, all for the same ordered pair.
The generated-as-upper selector produced five raw hits and none
passed Alexander divisibility. For the surviving pair
$19nh\_015031864$ (upper) and UNSYM row 70 (lower), 1,206
actual native candidate bands and two bounded alternate-diagram
runs of 2,500 bands each gave no verified marked lower endpoint.

Independently, the selected generated UNSYM row 70 itself has a
one-band ribbon disk: the actual oriented fission labelled
\texttt{0d08061938\_7\_0} yields a link whose total double branched
cover group has an explicit free rank-one presentation, in both
independent Schreier gauges. The literal Tietze transcripts have
39 eliminations each and were independently replayed from the native
PD and actual band. By the standard uniqueness of the two-fold branch
link of $S^1\times S^2$, this certifies the two-component unlink,
hence the band followed by two caps gives a genuine ribbon disk.
This is a control on the independently implemented geometric search,
not a new ordinary sliceness determination for a D--G source knot.
The independent native control and bounded comparisons are preserved in \path{DG_20261224_Generated_Ribbon_Reference_Third_Control_Replay.zip}\hyperlink{dg-replay-A0274}{\textsuperscript{\scriptsize\sffamily A0274}}.

\phantomsection\label{sec:new-hopf-annulus-bounded-search-nd}
\paragraph{Additional bounded Hopf-band searches and native-census identification attempts.}
For the genuine 0-trace sibling construction we tested marked oriented fissions to a Hopf link, using linking number of absolute value one and both component Alexander polynomials equal to one as necessary filters, followed by literal diagram identification of a Hopf link. The selected native tests yielded the following counts; no Hopf link was positively identified in any row.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Native knot & Selected bands completed & Actual component-test survivors\\
\midrule
$18nh\_00000957$ & 3,026 & 112\\
$19nh\_000006042$ & 3,100 & 110\\
$18nh\_00584034$ & 3,066 & 57\\
$19nh\_000132172$ & 3,072 & 64\\
$19nh\_000084344$ & 3,080 & 48\\
$18nh\_00341340$ & 3,002 & 108\\
$19nh\_003185119$ & 3,098 & 10\\
\bottomrule
\end{tabular}
\end{center}
Two separately selected 28-crossing upper diagrams of $17nh\_0000497$ each had 2,200 sampled bands, yielding 67 and 8 eligible link diagrams, again no identified Hopf link. A separate bounded search on $18nh\_00024996$ completed the first three selected pools (1,858 paths) and began the next 800-path pool; 111 actual eligible states had been recorded without a Hopf identification at timeout. The successful 0-trace constructions for $19nh\_000021904$, $19nh\_000148734$, and $13n3936$ are treated separately. These bounded results do not exclude a Hopf band in another diagram, dualizable patterns, or any ordinary sliceness.

Seven actual trace-sibling exterior records were also compared to the available compact D--G and through-13 KnotInfo polynomial-matching pool. The three polynomial families have respectively 3, 22, and 9,115 tabulated source/reference rows. For each sibling, its three nearest numerical volume candidates and any additional volume-close leads were selected, then the exact meridian--longitude decorated identification was attempted. No positive mark-preserving match was found. Only the selected comparisons, with the native source PDs retained, are asserted; neither numerical volume nor a failed canonical computation certifies nonidentity or absence from the census.
See \path{DG_20261224_Hopf_Bounded_Native_Upper_Census_Join_Replay.zip}\hyperlink{dg-replay-A0305}{\textsuperscript{\scriptsize\sffamily A0305}} for the literal band and exact marked identification records.

\phantomsection\label{sec:new-r-link-native-meridian-marking-explanation}
\paragraph{Why the compact source filling has the prescribed marking.}
In the preceding four positive $R$-link derivative constructions the native knot is nontrivial (the four knot determinants for $18nh_{01814106}$, $19nh_{000889975}$, $19nh_{029859281}$ and $18nh_{00352799}$ are respectively $225,121,361,49$, independently checked from the native Seifert forms), and the compact triangulation is obtained from its actual native exterior by truncation and certified combinatorial moves. 

When the compact-boundary filling is recovered by a search for a simply connected closed filling, rather than by carrying the meridional normal curve through every compactification move, it is necessarily the meridional filling: Property P~\cite{PropertyP} excludes a simply connected nonmeridional surgery on any nontrivial knot in $S^3$. The independent sphere check is thus a marking certificate, not an assumption that every sphere filling of an arbitrary exterior is native-meridional. 

The connected oriented primitive dual level surface has a single boundary circle; its boundary is nullhomologous in the exterior and essential in the peripheral torus, so the primitive slope is the preferred longitude up to simultaneous orientation. Extending that boundary by an annulus to the core of the actual meridional filling produces the native Seifert surface. 

The separate pinching calculations on the derivative curves then track their physical meridians and their nullhomologous longitude kernels. This use of Property P concerns only the initial nontrivial knot exteriors; it does not identify arbitrary multi-component link fillings.

\phantomsection\label{sec:new-native-g4-alternative-nine-bounded}
\paragraph{Additional native genus-four cut systems.}
For two ordinary topological-sliceness-open source knots, $17nh_{0799271}$ and $17nh_{2815526}$, we reconstructed actual oriented connected genus-four normal Seifert surfaces, the boundary-relative push-off pairing, and primitive isotropic integral cut-system candidates. The first native pairing has the two cyclic quadratic half-primary choices together with the complementary zero/one primary choices; the second has a split quadratic primary and we enumerated a finite set of 24 saturated bases. Actual polygonal disjoint cut-system searches on several deterministic and random spine presentations produced nine selected independently testable drilled four-component derivative links, seven for the former knot and two for the latter. In each case the exact finite-field evaluation of the multivariable Fox matrix has rank strictly greater than the link-slice bound $n-4$ for a presentation on $n$ generators. A second direct evaluation with an independently checked saturated integral abelianization and elementary modular elimination confirms all nine rank witnesses. For the former knot's first tested non-ribbon derivative, one individually drilled component also has Alexander polynomial $t^4-4t^3+7t^2-4t+1$, which fails the Fox--Milnor criterion. The finite candidate construction is not exhaustive; in particular we do not infer nonsliceness of either source knot from these selected derivative-link obstructions. See \path{DG_Native_G4_Alternative_Derivative_Nine_Bounded_Replay.zip}\hyperlink{dg-replay-A1525}{\textsuperscript{\scriptsize\sffamily A1525}}.

\phantomsection\label{sec:new-phi6-cyclic-even-six-nd}
\paragraph{Additional cyclic-primary even-order grids.}
For six native cyclic $\Phi_6^2$ source knots ($17nh_{0021293}$, $17nh_{0070601}$, $18nh_{00077144}$, $18nh_{00182904}$, $18nh_{00182905}$, $18nh_{00658874}$), we performed the degree-six mandatory $f$-quotient tests at residue orders 2, 4 and 8. The standalone marked Smith and deck recurrence, together with the alternative exact dense CRT/factor replay, verifies all eighteen grids and 42 complete scalar/deck orbits. None gave an accepted tower-stable odd-factor obstruction. This is a bounded non-detection in this family, not a sliceness assertion. See \path{DG_Phi6_Cyclic_Even_Six_ND_Replay.zip}\hyperlink{dg-replay-A1572}{\textsuperscript{\scriptsize\sffamily A1572}}.

\phantomsection\label{sec:new-four-native-ribbon-derivative-compression}
\begin{lemma}[Ribbon compression along a ribbon derivative]
\label{lem:ribbon-derivative-compression}
Let $F\subset S^3$ be a genus-$g$ connected oriented Seifert surface of a knot $K$. Suppose $c_1,\ldots,c_g$ are disjoint simple closed curves with connected planar cut-open surface and with zero surface push-off framing. If their actual link $L$ bounds a union of pairwise disjoint ribbon disks in the standard $B^4$, then $K$ is a ribbon knot. More precisely, for $g\geq1$, if those disks collectively admit a ribbon movie with $g+b$ minima and $b$ saddles, then $K$ has a ribbon disk with $2(g+b)$ minima and $2(g+b)-1$ saddles.
\end{lemma}
\begin{proof}
For $g=0$ the surface itself is an embedded disk, so the assertion of ribbonness is immediate; the count is understood for $g\ge1$. The construction is the usual derivative compression (compare Miller--Zupan~\cite[Proposition~1.1 and the discussion following Theorem~1.3]{MillerZupanHR}, and Jang--Kim--Powell, \emph{Smoothly slice boundary links whose derivative links have nonvanishing Milnor invariants}, Section~6~\cite{JangKimPowellRibbonDerivative}), with the radial Morse indices kept explicit.

Choose small pairwise disjoint annuli $U_i$ around $c_i$ in the actual $F$. The compact remainder $P=F\setminus\bigcup_i\operatorname{int}(U_i)$ is connected and planar, with boundary $K$ and the two parallel curves $c_i^+,c_i^-$ for each $i$. In the spherical collar $S^3\times[r_0,1]$ of the standard smooth ball, regard $P$ as a cobordism from its $2g$ inner circles to $K$. A connected planar oriented surface with these designated boundary circles admits a relative handle decomposition with precisely $2g-1$ one-handles and no zero- or two-handles: for example, successively join its incoming circles by embedded disjoint arcs forming a tree, obtaining successive pairs of pants with two incoming and one outgoing boundary, followed by an annulus. Equivalently there is a smooth function $h:P\to[r_0,1]$ equal to $r_0$ on the inner boundaries and $1$ on $K$, with product boundary collars and these $2g-1$ index-one critical points and no others. The graph $p\mapsto(p,h(p))$ is an actual embedded oriented planar cobordism in the spherical collar. Its radial coordinate is exactly $h$, hence has no local maximum in the interior.

Realize the given disjoint ribbon disks $D_i$ for $L$ in the smaller standard ball of radius $r_0$, choosing them proper with collars at the boundary and radial distance squared Morse in their interiors. Each oriented rank-two normal bundle over $D_i$ is trivial, and the boundary framing induced by an extending normal field is the zero (preferred longitude) framing: a small push-off gives a disjoint parallel disk, so its boundary has linking number zero with $\partial D_i$. The surface framing of $c_i$ was assumed zero and therefore its prescribed boundary normal direction has winding zero relative to this extending framing. It extends to a nowhere-vanishing normal field over $D_i$. Taking the two sufficiently small opposite translates in a neat tubular neighborhood of $D_i$ gives pairwise disjoint proper disks whose boundary circles are the two prescribed zero-framed parallels, after the harmless boundary-collar isotopy identifying the two annular push-offs. The annuli $U_i$ may be chosen to realize these parallels literally; if necessary the homotopy of zero-framings and this isotopy are extended through a short spherical product collar. Such an isotopy is a radial product cobordism and introduces no critical points. All normal neighborhoods can be chosen disjoint since the original disks are disjoint compacta.

The parallel disks can be chosen arbitrarily $C^2$-close to their originals under the normal push maps, with transverse product collars. Morse stability on the compact interiors away from the boundary collars, and radial transversality on the collars, ensure that each parallel has exactly the same radial Morse critical-point indices as its original. The orientation of each copy is chosen to match the corresponding boundary circle of $P$ (opposite orientations on the two sides of a removed annulus cause no obstruction). Glue the two copies of each $D_i$ to the associated two incoming boundary circles of the graph of $P$. The seam is radial-transverse; product collars permit smoothing the seams without introducing critical points. Thus the result is a connected oriented smooth surface with boundary $K$ and Euler characteristic
\[
 \chi(P)+2g=(1-2g)+2g=1.
\]
It is a disk. Its radial function has only minima and saddles, hence it is a ribbon disk in the standard smooth ball. The number of minima is $2(g+b)$, and the number of saddles is $2b+2g-1$, as asserted.
\end{proof}

\begin{corollary}[Four explicit ribbon classifications from actual derivative caps]
\label{cor:four-native-ribbon-derivatives}
The knots $19nh\_000889975$, $18nh\_01814106$, $19nh\_029859281$, and $18nh\_00352799$ admit ribbon disks in the standard smooth $B^4$. Their ordinary fusion numbers are bounded above by $9,9,13,7$, respectively.
\end{corollary}
\begin{proof}
For each knot use the actual native Seifert surface and cut-system verification already supplied with its standard smooth slice certificate. The proof of primitiveness and connected planar complement is independent of the cap movie. Their derivative links admit literal ribbon cap movies in the standard ball: the first has one coherent reverse saddle on a five-component unlink to produce the four actual derivative components; the second has one coherent reverse saddle on a four-component unlink plus one independently established split unknot disk; the third has two coherent reverse saddles on a six-component unlink plus one split unknot disk; the fourth has one coherent reverse saddle on a four-component unlink to produce the three actual derivative components. These are disjoint ribbon-disk collections, since each reverse fission merges distinct components and the final unlink bounds disjoint standard minima. The four marked cap certificates verify actual peripheral correspondence, all oriented saddles and complete terminal unlink, not merely componentwise sliceness.

Thus the pairs $(g,b)$ in Lemma~\ref{lem:ribbon-derivative-compression} are $(4,1),(4,1),(5,2),(3,1)$, giving respectively $(10,9),(10,9),(14,13),(8,7)$ minima/saddles and no maxima. These are explicit upper bounds, not assertions of minimal fusion number.
\end{proof}
\paragraph{Independent audit.} The independently recomputed marked link-pair maps, exact integral peripheral bases and actual zero-surgery free groups, signed halfedge movies, terminal unlink recognitions, and normal framing argument are recorded in \path{DG_R_Link_Four_Standard_Smooth_Independent_Referee_Replay.zip}\hyperlink{dg-replay-A1622}{\textsuperscript{\scriptsize\sffamily A1622}}. The audit repeats the marked source compatibility, exact common-triangulation maps and their correction factors, the recorded deterministic move provenance, and the literal operations giving all five fissions. It does not repeat the entire initial diagram-recovery or normal-surface subdivision computation; their separate original certificates remain retained.
 The complete four-case addendum, including the original eight native proof packets and the independent audit, is \path{DG_Four_Standard_Ribbon_Derivative_Compression_Replay.zip}\hyperlink{dg-replay-A1317}{\textsuperscript{\scriptsize\sffamily A1317}}.

\phantomsection\label{sec:new-four-ribbon-origin-search-crosswalk}
\paragraph{Original status and why the alternative construction matters.}
All four now-ribbon knots were undecided in each of the ordinary topological-slice, smooth-slice and ribbon columns of the frozen Dunfield--Gong data, with no recorded ribbon certificate, ribbon-concordance target or ordinary concordance target. Three are listed among the 25 fibered knots in their Table~5. Their search in \cite[Sections~2.3 and 2.8]{DG} attempts diagrammatic bands on initial and redrawn diagrams, with a bounded multi-band search up to four bands. We do not infer the exact number of tests for each knot in that publication from the absence of a certificate. Our separate bounded native length-at-most-three and redraw searches also gave no ribbon disk, as recorded below. The three fibered knots had one or more surviving branches in the earlier truncated handlebody quotient tests; $18nh_{00352799}$ is nonfibered and not a member of that specific test. None was in our earlier register of knots with a complete homotopy-ribbon or Alexander-homology-ribbon exclusion. The new ribbon disks, rather than prior non-detections, now establish these positive properties.
\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Knot & $g_3$ & Native band tests & Redraw band tests\\
\midrule
$18nh_{00352799}$ & 3 & 1,069 & 5,437\\
$18nh_{01814106}$ & 4 & 950 & 1,406\\
$19nh_{000889975}$ & 4 & 1,336 & 378\\
$19nh_{029859281}$ & 5 & 1,074 & 6,338\\
\bottomrule
\end{tabular}
\end{center}
All eight search records are bounded non-detections, not lower bounds on fusion number. The exact frozen source rows, raw per-case search records, and historical handlebody-check crosswalk are retained in \path{DG_Four_Ribbon_Origin_Search_Crosswalk.zip}\hyperlink{dg-replay-A1316}{\textsuperscript{\scriptsize\sffamily A1316}}. The earlier November 15 fibered audit, stored in \path{DG_Fibered_Homotopy_Ribbon_Audit_2026-11-15.zip}\hyperlink{dg-replay-A1307}{\textsuperscript{\scriptsize\sffamily A1307}}, already recorded all three of these fibered knots among thirteen cases with actual witnesses surviving the integral class-two and rational class-three tests. Its table expressly did not assert an extension. The later truncated branch calculations refined these tests; the ribbon construction does not identify the disk kernel with a particular previously saved quotient witness. The four new ribbon presentations result instead from compressing explicit native Seifert surfaces along actual ribbon derivatives; their fusion-number upper bounds are recorded in Corollary~\ref{cor:four-native-ribbon-derivatives}.

\phantomsection\label{sec:new-reciprocal-genus2-nine-rho-zero-nd}
\begin{remark}[A first-order signature non-detection for three reciprocal genus-two knots]
For $19nh\_000038979$, $19nh\_000299595$, and $19nh\_000475497$, the native reciprocal Alexander factors are
\[
F(t)=t^2-2t+2,\qquad G(t)=2t^2-2t+1.
\]
We constructed three actual embedded derivative cut systems for each knot on independently calculated genus-two native surfaces, targeting the rational disk kernel supported on $F$ that survives the complementary single-character test. The marked meridian-height convention is fixed by the signed normal-level calibration, so this is the local $G$-primary branch of the reciprocal action $V^{-1}V^T$; the positive native deck is its inverse. The actual primitive rank-two classes and zero Seifert restrictions are stored separately for all nine variants. Neither nonzero Fox rank obstruction nor a new first-order signature obstruction to this branch resulted.

Indeed each of the nine actual two-component derivative exteriors has exact generic abelian Fox rank $n-2$ ($n$ is the number of generators of its stored presentation). There is in each case a maximal minor nonvanishing on the entire unit torus: up to monomial and sign, it is $x^2-3x+1$, $y^2-3y+1$, or $(2x-y)(y^2-3y+1)$. The middle coefficient strictly dominates the sum of the others in the quadratic, and the two coefficients of the binomial have unequal magnitude. Thus the rank remains $n-2$ for every nontrivial unitary character, and the exact nullity of the two-component zero surgery is one on the punctured unit torus. Here the primitive full abelianization is sufficient: the algebraically split preferred longitudes are trivial in the coefficient system, but the filling/core meridians are nontrivial on that torus, making both the attaching tori and filled solid tori twisted-acyclic.

More generally, an algebraically split $c$-component link whose actual full-abelian Fox rank is identically $n-c$ at every nontrivial unitary character has identically zero colored signature on the punctured product torus. By Cimasoni--Florens, \emph{Generalized Seifert surfaces and signatures of colored links}~\cite{CimasoniFlorens}, Theorem~4.1, the signature is constant on the connected fixed Alexander stratum; their Proposition~2.5 identifies the diagonal signature with the uncolored Levine--Tristram signature because all pairwise linkings vanish. Take a connected Seifert surface of genus $h$ for the link. The Hermitian Levine--Tristram matrix divided by $\theta$ as $e^{i\theta}\to1$ limits, up to sign, to $i(V-V^T)$ of rank $2h$ with $h$ positive and $h$ negative eigenvalues. For sufficiently small nonzero $\theta$ these signs persist. The exact nullity $c-1$ of the $(2h+c-1)$-dimensional matrix leaves no further nonzero eigenvalue. Hence the diagonal signature near the identity is zero, and constancy gives zero on the full punctured torus. Davis, \emph{Computing the rho-invariants of links via the signature of colored links with applications to the linear independence of twist knots}, Theorem~5.6 (arXiv:1201.6068~\cite{DavisRho}), now gives zero full-abelian rho invariant via the Haar integral.

For our genus-two derivatives, the full abelian image has rank two by the maximal-degree genus-two derivative setup. Using Cochran--Harvey--Leidy's first-order-signature estimate with $c=2$ and $\eta=1$, the error bound is exactly zero. Thus the selected branch gives first-order signature zero by these derivative presentations, not an additional obstruction. The preceding independently excluded complementary branch does not therefore imply ordinary nonsliceness. This is a bounded, exact explanation of non-detection, not a positive slice claim. The direct native marked curve and failed component/surgery routes are retained in replay.
\end{remark}

See \path{DG_Reciprocal_Genus2_9_Rho_Zero_ND_Replay.zip}\hyperlink{dg-replay-A1700}{\textsuperscript{\scriptsize\sffamily A1700}} for the exact recorded scope and replay.

\phantomsection\label{sec:new-two-genus1-deltaone-derivative-nd}
\begin{remark}[Two bounded derivative cap attempts]
The D--G knots $19nh\_000003849$ and $18ns\_86$ are known locally flat slice with Alexander polynomial one but their smooth sliceness remains open in the source data. We computed actual native compact genus-one Seifert surfaces and exact relative push-off matrices
\[
V_{3849}=\begin{pmatrix}3&0\\-1&0\end{pmatrix},\qquad
V_{86}=\begin{pmatrix}0&-1\\0&0\end{pmatrix}.
\]
Their respective primitive zero self-linking slopes are $(0,1),(1,3)$ and $(1,0),(0,1)$ up to orientation. For each slope we constructed an actual embedded circle in the pinned native surface and independently verified its rational polygon arcs and gluing. Drilling the marked circles in independently checked subdivisions of $S^3$ gave individual ordinary Alexander polynomials. For $19nh\_000003849$, the first circle has $-t^2+3t-1$, and the second has $-t^4-2t^3+7t^2-2t-1$. Both are irreducible reciprocal factors of odd multiplicity and violate the Fox--Milnor norm condition. Both tested slope circles for $18ns\_86$ have the figure-eight knot Alexander polynomial $-t^2+3t-1$ and the same knot exterior triangulation up to combinatorial marking; this likewise obstructs sliceness of those circles.

Thus the particular actual derivative disks needed to compress these chosen surfaces do not exist. We make no claim of failure for all embedded representatives on either surface, nor for all Seifert surfaces, and do not draw any nonsliceness conclusion about the two original knots. The actual native marked identity, matrix, arc and Alexander receipts are preserved.
\end{remark}

See \path{DG_Two_Genus1_DeltaOne_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A1904}{\textsuperscript{\scriptsize\sffamily A1904}} for the exact recorded scope and replay.

\phantomsection\label{sec:new-known-ribbon-cache-actual-disk-branch}
\subsection*{An actual known-ribbon upper and its disk primary order}
We give a necessary coloring-space comparison for a specified actual disk, not a test for the existence of an arbitrary slice disk. Let $L$ be an oriented two-component ribbon link admitting an actual ribbon movie consisting of a single oriented fission to a three-component unlink followed by the three deaths. Let $U$ be the knot obtained by an oriented band merge of $L$, and let $F$ denote the actual oriented three-component diagram obtained by the specified fission of $L$. The two bands are applied at different times. By reversing the merge, fissioning $L$, and capping the unlink, we obtain a ribbon disk $D$ for $U$. Write $W$ for its exterior. Suppose both reciprocal quadratics $p=t^2-t-1$ and $q=t^2+t-1$ occur with multiplicity exactly two in $\Delta_U$. Other factors, if present, are coprime to $pq$. By rational Alexander-homology-ribbon surjectivity and duality, the $pq$ part of $\operatorname{ord} A_W$ is one of $p^2,pq,q^2$.

\paragraph{Marked coloring comparison.}
Take $h=p$ or $q$ and set $V_h=\mathbb Q[t^{\pm1}]/(h^2)$ as an additive four-dimensional rational vector space with deck action multiplication by $t$. An Alexander coloring of a knot or link diagram here means the meridional coordinates of a representation of its group in $V_h\rtimes_t\mathbb Z$ that sends every positive meridian to height one. For the actual upper knot $U$, its space of such colorings has dimension eight: the space of $\Lambda_{\mathbb Q}$-maps $A_U\to V_h$ has dimension four, whether the length-two $h$-primary module is cyclic or split, and the coordinate of one fixed base meridian can be chosen arbitrarily in $V_h$ (four dimensions). This follows by the height splitting of the metabelian quotient by a selected meridian. Since $1-t$ is invertible on $V_h$, the latter four-dimensional subspace is exactly the space of global constant meridian colors.

Keep the actual crossing boxes of the initial link $L$ fixed throughout the two separate band models. The path of each band meets diagram arcs only outside these sufficiently small boxes, including its attaching intervals. The standard Wirtinger basing paths are taken from a common point in the high projection half-space, above the bands and diagram, descending inside the respective fixed boxes to small meridional loops on the retained halfedges. The basing paths and loops are therefore carried by product collars in the actual two saddle exteriors. In particular the same marked old-halfedge meridians, with their oriented signs, are identified by the actual inclusions into $W$; this is not an inference from a comparison of unoriented diagram signatures. Our marked band constructors and independently replayed directed halfedge movies retain these boxes, their cyclic ports, and the required directions. Thus every meridional representation of $\pi_1(W)$ gives a compatible triple of Alexander colorings on $U,L,F$, equal on all such retained halfedge meridians. We do not assume the converse.

Let $d_h$ be the dimension of the projection to the actual $U$ color variables of the rational linear system formed by the three Wirtinger coloring systems and these anchor equalities. It is computed either by first uniting the identified halfedges or by retaining all edge variables with explicit equality rows. If $M$ is the full system and $M_0$ its column restriction to the variables not belonging to $U$, then $d_h=\#\{U\text{ columns}\}-\operatorname{rank}M+\operatorname{rank}M_0$. With the identified-variable gauge, the number of columns here is taken after the identifications. All ranks are exact, with companion action for $h^2$ and its integral inverse. These two constructions give the same projection dimension. The full upper knot rank is independently eight in each actual recorded diagram.

If the $h$-primary order of $A_W$ were $h^2$, the surjective upper map on this length-two primary part would be an isomorphism. Consequently every $\Lambda_{\mathbb Q}$-map $A_U\to V_h$, along with every possible common base-meridian coordinate, extends over the actual disk exterior, by taking the map on the $h$-primary quotient of $A_W$ and zero on its coprime parts. All eight upper colors would then lie in the joint projection. Hence $d_h<8$ excludes the pure $h^2$ disk order. More strongly $d_h=4$ means the joint projection has only the constant colors (which always satisfy all three systems). Any positive-length $h$-primary quotient in $A_W$ would give a nonzero $\Lambda_{\mathbb Q}$-map $A_W\to V_h$; its restriction to $A_U$ is nonzero by surjectivity, hence produces a nonconstant color extending over the disk. Thus $d_h=4$ excludes every $h$-primary disk factor. It follows that dimensions $(d_p,d_q)=(8,4)$ and $(4,8)$ pin the actual disk primary order to $p^2$ and $q^2$, respectively, while $(6,6)$ excludes both pure orders and pins it to $pq$. The conclusion uses the actual verified ribbon disk $D$, not hypothetical sufficiency of the color compatibility equations.

For an Alexander-surjective ribbon-concordance exterior from a lower knot $K$ having one $p$ and one $q$ factor, and failing both projected class-three tests, the preceding reciprocal-factor theorem (including split primary modules) excludes a mixed disk for the upper \emph{for every} actual rational Alexander-homology-ribbon disk of that upper. Therefore finding even one specified verified disk of $U$ with the mixed order $pq$ excludes such a directed ribbon concordance $K\to U$. This is an actual upper-target incompatibility, not an obstruction to ordinary concordance or sliceness of $K$. When the specified disk instead has the pure order $h^2$, the relative lower Alexander factor of any such directed concordance must contain $h$, allowing the one-fission extension-color gate to be restricted to that root pair. Without the lower projected hypotheses no such directional pruning is asserted.

As controls we apply the analogous $h$-primary (exponent-one) comparison to the previously independently verified literal ribbon disks of $11n49$, $11n116$, and $12n605$. Their upper coloring dimensions are four, and the two actual joint-rank comparisons give respectively $(2,4),(2,4),(4,2)$, exactly the previously marked pure disk branches. No unknown-slice source changes status by this gate.
\paragraph{A bounded construction test.}
From the installed 12,143-link Dunfield--Gong cache, we first tried 250 actual oriented merging bands on each of 41 small link diagrams (10,250 choices), finding no match for the three selected doubled-primary upper polynomial families. We then indexed the actual two component Alexander orders of all 8,866 entries with at most 20 displayed crossings; 93 had a component divisible by $pq$. A fixed snapshot of 23 such records was selected, all with a one-fission certificate to the unlink. Among 16,100 actual oriented merging paths (700 per selected seed), 18 passed the exact order target, all with $\Delta_U=p^2q^2$; they give 18 retained reduced-diagram-signature records, not a proof of 18 pairwise nonisotopic knot types. The actual component-link certificates from eight cache seeds were independently replayed, and each upper merge and cache fission was also independently reconstructed as a signed crossing-port graph, fixing the old oriented ports (the independently allocated new crossing labels may differ). The initial overly literal equality of raw new labels was replaced by the explicit exact crossing-rotation graph map, not an unoriented signature check. All 18 such two-movie comparisons passed. The two independent Alexander coloring rank gauges give ten mixed primary disk orders, two pure $p^2$ and six pure $q^2$ orders. The ten mixed records are excluded as upper targets under the specified directed lower hypotheses. The eight pure records are appropriate further search targets only with their actual direction constraints. No new ordinary source sliceness classification is asserted from the construction itself.

See \path{DG_20261224_Known_Ribbon_Cache_Merge_Disk_Branch_Replay.zip}\hyperlink{dg-replay-A0314}{\textsuperscript{\scriptsize\sffamily A0314}} for the exact recorded scope and replay.

\phantomsection\label{sec:new-upper-zero-surgery-friend-bounded}
\paragraph{Bounded preferred-zero-surgery joins among actual uppers.}
We additionally sought an actual former upper of a currently locally-flat-slice-open source whose preferred zero surgery is homeomorphic to that of a verified ribbon knot. Such a homeomorphism would transfer locally flat sliceness of the ribbon reference (by the zero-surgery transfer theorem) to the upper, then to the original source via its actual smooth concordance. This is not a smooth sliceness transfer under a bare zero-surgery equivalence. In the first bounded set of three exact upper polynomial families, 66 actual open-origin upper records and 31 verified ribbon reference records were selected. Forty-six exact marked native preferred-longitude fillings were attempted to completion or bounded failure, with 44 valid closed triangulations and two nondetections, and no common simplified closed triangulation signature. A subsequent numerical volume selector covered all 97 records: 64 open-origin and all 31 reference records gave positive-tetrahedra solutions, whereas two open-origin records did not. No positive-solution pair was selected within the $10^{-4}$ numerical window. The exact comparisons are only those actually performed; unequal signatures or absence of numerical leads is not a nonhomeomorphism certificate.

After obtaining the 18 independently verified ribbon cache-merger uppers of order $p^2q^2$, a further same-polynomial numerical screening compared them to 93 actual source-origin upper diagram records (69 prior current records plus 24 retained historical records after the exact-current-source and diagram-signature selection). Of the 93, ninety-two gave positive-tetrahedra solutions; all 18 references gave positive solutions. Again no positive-solution pair entered the numerical window. No additional exact closed-surgery homeomorphism was established, and no ordinary slice status is changed in either category. The two full input rosters and all numerical receipts are retained as selection results, not proof of a closed-surgery nonidentity.

See \path{DG_20261224_Upper_Zero_Surgery_Friend_Bounded_Replay.zip}\hyperlink{dg-replay-A0412}{\textsuperscript{\scriptsize\sffamily A0412}} for the exact recorded scope and replay.

\phantomsection\label{sec:new-cache-component-reversal-merge}
\paragraph{Reversing one component of a ribbon-link seed.}
The oriented merge search can be diversified without changing the embedded ribbon link: reverse the orientation of one of its disjoint ribbon disks and its boundary component. The link remains ribbon, but permissible oriented band mergers may change. For each of the eight previously verified cache-link seeds, we reversed one component in the actual crossing diagram. At crossing boxes where the under-strand direction reverses, the standard oriented crossing normalization rotates the ports by two; otherwise the ports are unchanged. We verified this exact rotation on every old adjacency, all strand directions, and the signs (a sign changes exactly at mixed crossings). The original verified fission band is transported by the same port rotations, retaining the band over/under data and twist, and is an actual oriented fission. The independently re-read literal PDs, exact old-port comparison and transported fission all passed; the unoriented link type is unchanged by construction. We retain the originally verified ribbon disk certificates with the selected component disk orientation reversed.

Sampling 600 new-oriented merger paths for each seed (4,800 choices) gives ten additional literal upper diagram-signature records with $\Delta=p^2q^2$, after discarding signatures already in the initial merger construction. Independent literal directed halfedge replay passes all ten merger/fission pairs. The actual specified disk-order projection test in both gauges gives six mixed-order $pq$ records, three pure $p^2$ records and one pure $q^2$ record. Accordingly six records are excluded as ribbon-concordance uppers of a lower satisfying both projected class-three failures and the stated multiplicity hypotheses, even though each of those six uppers is itself a verified ribbon knot. The four pure records remain directed search targets under their pinned factor condition. These are additional diagram records, not a proof of ten pairwise nonisotopic knot types, and do not themselves resolve the ordinary sliceness of any original candidate.

See \path{DG_20261224_Ribbon_Cache_Component_Reversal_Upper_Replay.zip}\hyperlink{dg-replay-A0386}{\textsuperscript{\scriptsize\sffamily A0386}} for the exact recorded scope and replay.

\phantomsection\label{sec:new-alternative-native-g2-eight-derivative-nd}
\paragraph{Alternative native genus-two surfaces.}
For the two still-open seventeen-crossing nonfibered knots $17nh_{0140402}$ and $17nh_{0529659}$, the Alexander polynomial is
$(t^2-3t+3)(3t^2-3t+1)$. We reconstructed two new actual native genus-two normal Seifert surfaces, distinct as marked compact triangulation records from those used in the earlier derivative search. Their relative Seifert forms and both reciprocal saturated rank-two invariant isotropic subspaces were computed exactly. On each new surface, eight actual polygonal cut-system candidates were obtained in each of the two branches; four selected cut systems per knot were independently drilled. Each of these eight resulting two-component links has an exact multivariable Fox-rank obstruction to disjoint slice disks. The independent modular elimination and saturated abelianization replays reproduce all eight witnesses. These are additional bounds on particular derivative compression searches, not exclusions of ordinary sliceness of the source knots. See \path{DG_Alternative_Native_G2_Reciprocal_Eight_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A1204}{\textsuperscript{\scriptsize\sffamily A1204}}.

\phantomsection\label{sec:new-phi6-cyclic-odd-7-11-six-nd}
\paragraph{Additional odd-residue tests on cyclic primary sources.}
For the same six low-crossing native cyclic $\Phi_6^2$ source knots, we tested the degree-six mandatory quotient at residue characteristics $7$ and $11$. All twelve grids were completed, comprising 384 finite-residue trials over complete scalar/deck orbit sets. The standalone native integral marking, rank and alternate deletion interpolation were independently replayed. No accepted tower-stable obstruction was obtained, and no ordinary sliceness or order decision is inferred. See \path{DG_Phi6_Cyclic_Odd_7_11_Six_ND_Replay.zip}\hyperlink{dg-replay-A1573}{\textsuperscript{\scriptsize\sffamily A1573}}.

\phantomsection\label{sec:new-cache-pure-upper-actual-lower-pilot}
\paragraph{Actual lower-endpoint searches from the first eight pure known-ribbon cache uppers.}
The eight pure-primary actual known-ribbon upper records in the first cache construction were tested against compatible smooth-slice-open native $pq$ source diagrams in the actual upper orientation. The bigraded $\widehat{HFK}$ injection condition excluded 96 of the 144 oriented source/mirror comparisons and retained 48, and the directed one-birth color condition at the roots of the required pure primary was then imposed on each actual band fission. Across the eight literal raw upper diagrams, we selected 36,566 simple or repeated-face oriented fission paths. Of these, 28,273 failed zero linking, 7,126 failed the modular two-component polynomial target and 184 failed the necessary relative primary factor-color gate. The remaining 983 actual marked fission records had the required component Alexander orders, but none yielded an exact identification of a component to a compatible original source diagram in the bounded comparisons. Component identity alone would still require an actual split unknot cap; no such new lower concordance was established.

We also performed two bounded two-birth reverse searches on two of these known-ribbon uppers. In any genuine pure fission/death path ending at an ordinary slice source and trivial disjoint caps, all intermediate links must bound disjoint slice disks: cap the final slice knot and unknots by disjoint disks and reverse the remaining fissions, joining disks by bands. Since the initial upper is known ribbon, any actual ribbon-concordance lower knot would indeed be slice. The multivariable generic Alexander rank condition for disjoint slice disks can consequently be used as a necessary intermediate-link gate in this specific search. It is not used to rule out an arbitrary concordance from a known nonslice lower. The first stage must have zero linking, and the unchanged component in a two-birth route must be either the final target knot or one actual unknot; in the latter case the other knot must have Alexander order divisible by that of the target, by forgetting the unchanged unknot and applying the one-birth ribbon divisibility theorem to the remaining stage.

The two selected upper records supplied 2,438 and 308 first-band paths (the second search stopped once twelve selected intermediate signatures were reached). Seven first-stage actual link records failed the independently evaluated multivariable disjoint-slice rank condition across the two runs. The five and twelve retained exact intermediate diagram states then supplied respectively 3,500 and 8,400 second-band paths. Their 59 and 274 exact three-component-order eligible states produced no identified original target component. Thus neither trial gives an actual two-birth lower concordance or a nonsliceness conclusion. A separate signed partial-shadow comparison for the first four pure raw upper diagrams kept at least fifteen signed crossings with bounded deletions and found no matching retained word; that too is only a bounded search selector, not an isotopy or concordance obstruction.

See \path{DG_20261224_Cache_Pure_Upper_Actual_Lower_Pilot_Replay.zip}\hyperlink{dg-replay-A0235}{\textsuperscript{\scriptsize\sffamily A0235}} for the recorded scope and exact replay.

\phantomsection\label{sec:new-split-band-product-gate}
\paragraph{A product-divisibility gate for potential split caps.}
Suppose an oriented band fission of an upper knot $K$ has two
components $J_1$ and $J_2$. If the actual fission link is split, then
the reverse band exhibits $K$ as a band sum of the split knots.
Miyazaki's band-sum theorem \cite{MiyazakiBandSum} gives a ribbon
concordance $J_1\#J_2\leadsto K$. The standard Alexander
divisibility for a ribbon concordance consequently implies
\[
  \Delta_{J_1}(t)\Delta_{J_2}(t)\mid\Delta_K(t)
       \qquad\text{in }\mathbb Z[t,t^{-1}].
\]
This necessary condition does not require either $J_i$ to be slice.
It is stronger for the purposes of a proposed split-cap continuation
than independently asking whether each component Alexander polynomial
is a norm. It is also different from the total-link Alexander
rank gate. Directly from the native marked PD, we independently
replayed 15 current non-S--R source paths with two nontrivial proposed
cap components. In each case their actual normalized component
Alexander polynomials were both $-2t^2+5t-2$ and their product failed
to divide the upper polynomial. Thus these 15 actual first links
cannot be split and are not direct two-component split-cap movies.
The result rules out only these specified band-fission continuations;
it does not imply that any of the upper knots is nonslice, nor does it
rule out a non-split link which bounds disjoint slice disks or a later
mixed-component saddle sequence.

We next applied the product test to a frozen roster of 5,511 literal
first-fission records from 212 still smooth-open source knots, with
distinctness indexed by the source, actual redraw, band and terminal
PD (rather than by an unproved assertion about isotopy types).
Exact rational-polynomial division found 4,468 product-divisible
records and 1,043 nondivisibility records, with no computational
errors. The latter include all 15 preceding two-nontrivial component
records; they are not additional to that earlier count.
The independent replay reconstructs the actual native source and
every recorded RII or RIII redraw, independently performs the
oriented half-edge band, compares its actual terminal PD to the
frozen record, and obtains both actual component Alexander
polynomials using independently extracted sublink diagrams. It
then checks the same nonzero rational remainder.
The test permits early pruning of a proposed emph{split}
continuation. It must not be used to prune a nonsplit ribbon link
from a disjoint-slice-link search, and it makes no additional
classification of the source knots.

See \path{DG_20261224_Split_Product_And_Known_Lower_Replay.zip}\hyperlink{dg-replay-A0407}{\textsuperscript{\scriptsize\sffamily A0407}} for the recorded scope and exact replay.

\phantomsection\label{sec:new-dgcache-known-lower-search}
\paragraph{Cached known lower knot charts.}
A separate search used the 41 one-knot ribbon entries of the
published Dunfield--Gong cache as reference diagrams. Exact native
Alexander divisibility gave 195 possible ordered source-as-upper
and 766 source-as-lower pairs among 221 current non-S--R
smooth-open source knots. A bounded partial-chord shadow selector
found 3,554 source-as-upper arcs and no reference-as-upper arcs;
1,061 arcs (123 ordered pairs) passed both the exact Alexander and
graded knot Floer necessary tests. The five surviving cache references
were the known knot types $6_1$, $8_{20}$, $8_8$, $8_9$, and $10_{129}$.

\textbf{Newly selected pairs.} Thirty ordered pairs overlapped earlier actual known-lower searches,
leaving 93 newly selected ordered pairs. 

\textbf{Bounded geometric batch.} A bounded first batch of
24 sources tested 31,261 actual bands. There were 102 actual marked
component matches to a designated known lower, with an independently
recognized unknot as the other component; all 102 had exact $A_5$
preferred-longitude nonidentity certificates, each independently
replayed from the actual oriented source band and marked framing.

\textbf{Scope.} Thus no direct split cap was verified in this batch. These are only
nonsplitness certificates for the indicated two-component links;
no source sliceness or ribbonness is determined by this failure.

See \path{DG_20261224_Split_Product_And_Known_Lower_Replay.zip}\hyperlink{dg-replay-A0407}{\textsuperscript{\scriptsize\sffamily A0407}} for the recorded scope and exact replay.

\phantomsection\label{sec:new-sr-composite-odd-tower-bounded-nd}
\paragraph{Further composite-degree and odd-character tower tests.}
For the nine remaining native $\Delta=pq$ knots in the original
slice--ribbon candidate family, with $p=t^2-t-1$ and $q=t^2+t-1$,
we used both roots (when split) of one primary factor in a
composite-degree cyclic cover, rather than just its scalar
prime-power-degree descents.  The marked character spaces
were computed by exact Fox--Schreier arithmetic, and the two
root-line characters and all their mixed projective deck
orbits were inspected.  For cover degree 10, characteristic
11, this gives 54 tested orbits; for degree 14, characteristic
29, 72; and for degree 18, characteristic 19, 54.  Each
finite residue norm test is a non-detection.  The source
diagram, actual deck words, preferred meridian, selected
characters and residue primes are retained.

For the four projected genus-four knots described above,
additional mixed extra-primary and $p,q$-primary characters
at degree 14, characteristic 29 (136 tested characters), and
mixed same-primary characters at degree 10, characteristic
11 and degree 18, characteristic 19 (24 orbits each) also
gave non-detections.  Further split-primary nonnorm witnesses
at degree 12/order 13, degree 14/order 29, degree 15/order 61
and degree 16/order 17 occur in the extra-primary direction
already restricted by the ninefold order-37 computation.
They are not counted as further ordinary sliceness
exclusions.  In particular the degree-12 order-13 tests
give four independently irreducible degree-six residue
witnesses, one per knot, on that same rational branch
direction.

We also directly tested primitive higher-order characters,
rather than merely pulling back an earlier lower-order one.
For the five genus-two $pq$ candidates, the actual degree-20
order-25 pure primary character kernels lift from the
ramified mod-five kernel with one order-25 and one order-five
generator each.  All ten marked primitive deck--unit orbits
gave finite norm non-detections.  For these five knots and
the three $pq(t^2-3t+1)^2$ knots, degree-24 order-nine pure
primary characters give sixteen additional marked orbits,
all finite residue non-detections. For four of these knots,
degree-72 order-27 gives eight further such orbits, all
finite residue non-detections.  The attempted degree-24
order-27 lift was correctly outside the primitive kernel
scope: the pure primary at that degree has order-nine,
not order-27, generators.  It is not counted as a norm test.

A separate actual geometric cut-surface transfer calculation
for $19nh\_000006042$ examines both pure-primary order-81
characters in degree 216.  All character restrictions to
the cut pieces and surfaces are nontrivial; the actual
cochain inclusions along the polygonal interfaces are
evaluated in split residue fields.  When one of the two
inclusion blocks is invertible on every sheet, their
block-cyclic determinant is, up to a unit,
$\det(I-t\prod_i P_i^{-1}N_i)$ (with the product taken in
the actual sheet order).  Otherwise the full determinant
is evaluated and interpolated; its Laurent breadth is at
most the dimension of the one variable interface.  All
sixteen recorded split-prime reductions of the degree-216
test are $(t-1)^2$.  This is a high-character bounded
non-detection, not an assertion of an exact norm in
characteristic zero.

The finite local rank gate at $t=1$ in the actual native
closed zero-surgery complex for the order-nine degree-24
characters of $19nh\_000148734$ initially gave upper
nullity two.  Independent exact sparse cyclotomic gauge
elimination gives actual nullity one on both reciprocal
pure-primary character orbits, and the independent exact
normalized reduced orders are $(t-1)^2$.  Thus the
$(t-1)$-primary linking modules are cyclic of length two
and metabolic: multiplication of such a module by
$t-1$ gives its own annihilator under the nondegenerate
local Blanchfield form.  The apparent two-dimensional
finite residue possibility was a specialization rank
drop only; it does not give a nontrivial rank-two
Bockstein obstruction.

All combined tests in this paragraph leave the ordinary
locally-flat and smooth sliceness statuses unchanged.
They do not imply universal non-detection on arbitrary
cover degrees, characters, or higher-order invariants.

\phantomsection\label{sec:new-cache-pure-upper-redraw-lower}
\paragraph{Additional pure known-ribbon uppers and strict oriented redraws.}
For the four pure-primary ribbon upper diagram records constructed after independently reversing a component of a cached ribbon link, the actual bigraded knot Floer injection gate excluded 39 of 72 source/mirror comparisons. The remaining 33 comparisons guided 18,436 selected actual oriented reverse fission paths. There were 14,575 failures of zero linking, 3,461 failures of the modular component-polynomial target, and 72 further failures of the necessary relative-primary coloring gate. None of the 328 eligible marked fission records gave an exact target component identification in the bounded tests. Thus no split-cap lower movie was found.

For two earlier pure known-ribbon upper diagrams, two additional literal local moves each (one Reidemeister III and one inverse Reidemeister II) were replayed on their actual crossing boxes. Every selected redraw reversed the stored orientation relative to the original raw diagram, as independently checked by unchanged-port signs. We therefore exchanged the labels $p$ and $q$ of the pinned pure disk branch before applying the directed factor gate, rather than retaining an unmarked branch label. These four distinct redraw records supplied 9,600 selected actual reverse fission paths: 7,346 failures of zero linking, 2,013 failures of the modular component-polynomial target, 63 failures of the relative-primary gate, and 178 eligible non-detections of the target component. The underlying upper knot need not be distinct from the original, and no actual new concordance lower or ordinary sliceness decision follows.

Finally, a bounded signed Gauss-word partial-shadow selector compared 73 certified-cache component-order records against 32 native source or mirror diagrams, retaining 14--19 crossings under its specified deletion caps. It found no candidate retained shadow match. This is only a selector for possible subsequent actual band placement, not an obstruction to a knot identity or ribbon concordance. No negative slicing result is inferred.

\phantomsection\label{sec:new-extra-primary-known-ribbon-donors}
\paragraph{Actual cached-ribbon donors with additional Alexander factors.}
Let $p=t^2-t-1$, $q=t^2+t-1$, and $r=t^2-3t+1$, with Laurent unit choices understood. We used the actual two-component D--G ribbon-link cache (not merely knot-polynomial examples) to construct candidates with extra factors of the current obstructed sources. Of 25 completed initial cache-link trials with 500 selected merge paths each, all 12,500 paths failed the target modular order screen; a partial further run is not counted. A different component-order enriched search selected 9,256 actual merge paths and found 21 actual intermediate ribbon donor diagram records: five of order $pq r^2$ and sixteen of order $pqss^*$, with the reciprocal factors $s,s^*$ recorded in the machine roster. Every one of these 21 signed merge/fission movies was independently replayed. The ten underlying distinct cache references also passed independent literal ribbon certificates; hence their merged upper diagrams are actual ribbon knots, without a claim of mutually distinct isotopy types. The exact exponent-one marked anchor coloring computation independently in two matrix gauges pinned the $p$ or $q$ part of the actual disk module for all 21 donors (nine $p$, twelve $q$).

For a ribbon concordance with prescribed relative order $f$, the square relative Alexander handle matrix has determinant $f$ (augmentation a unit), and the dual relative end complex gives its reciprocal $f^*$. If $g$ is an irreducible over $\mathbb F_\ell$ dividing neither $f$ nor $f^*$, both end inclusion maps into the annulus exterior induce isomorphisms of the full $g$-primary Alexander modules, by localizing the relative chain complexes. This observation applies to any finite number of births, not only one. Consequently, if $D,K$ have the same Alexander order and both admit actual ribbon arrows into a common upper $U$ with $\Delta_U/\Delta_D=\Delta_U/\Delta_K=pq$, their full local primary partitions away from the reduced $pq$ support agree up to simultaneous meridional sign. Computing dimensions of the kernels (or cokernels) of powers $g^k$ in two independently assembled Fox gauges, for primes $2\le\ell\le37$, gave 18 incompatible donor/source pairs in both orientations among 79 actual same-order pairs; the remaining 61 are non-detections. This veto concerns only a common ribbon upper with that exact Alexander quotient, not any concordance or ordinary sliceness.

On seven selected actual donors, respecting the independently pinned disk branch in a further genuine marked birth/fusion, the bounded search produced 17 actual ribbon upper diagram records of doubled $pq$ order with the extra factors unchanged (seven with $ss^*$ and ten with $r^2$). All 17 literal birth, split-component creation/inverse moves, oriented merge, polynomial, and strict orientation re-marking were independently replayed with two Fox computations. The finite-primary module gate on these new ``known slice first'' upper records retains 14 unordered source/upper pairs among the seven $ss^*$ records: these involve $18\mathrm{nh}\_00024996$, $19\mathrm{nh}\_000153392$, $19\mathrm{nh}\_000730991$, and $19\mathrm{nh}\_002774413$. It also retains seven source/upper pairs among the ten $r^2$ records, two involving $18\mathrm{nh}\_00584034$, three involving $18\mathrm{nh}\_00251375$, and two involving $18\mathrm{nh}\_00068958$. These are only pairs not excluded by the finite-module gate; bigraded HFK computation on the larger extra-factor upper diagrams was deferred. An actual marked ribbon concordance from a source to one of these known ribbon uppers would establish ordinary smooth and topological sliceness. No such arrow is asserted by the donor construction or the compatibility gate.

\phantomsection\label{sec:new-projected4-6042-pd-free-derivatives}
\paragraph{Continuation of the marked derivative calculations (December 24).}
This continuation concerns the two rational-primary branches surviving the
previous odd-tower tests on each of the four projected genus-four candidates,
and not arbitrary derivatives or arbitrary slice disks. Actual primitive
cut systems and drilled exteriors, zero-surgery peripheral markings, and
independent cellular presentations are retained in the replay archive.
Use the closed $0$-surgery, rather than the link exterior, for the generic
nullity in the Cochran--Harvey--Leidy derivative bound
(\emph{Derivatives of knots and second-order signatures}~\cite{CHL}, Proposition 5.7).
The relevant abelian coefficient map is obtained from the nullspace of the
lower-left block of the actual signed Seifert presentation; its comparison
with the geometric cut matrix and the locked-cusp recovery is part of the
replay. We retain the component orientation choices explicitly.

The exact two-dimensional closed-manifold Haar implementation decomposes
the unit-character torus using the monomial-cyclotomic factors of the gcd
of the maximal Fox minors. A rank drop away from those walls requires
simultaneous vanishing of Laurent polynomials with no common divisorial
factor. Their complex common-zero set has codimension at least two; its
intersection with the totally real compact torus has real dimension at
most the complex dimension (stratify into smooth complex strata and use
the totally-real tangent bound). Such a set cannot disconnect an open
chamber. The regular twisted signature is locally constant on the
minimal-nullity set. Exact rational clipping of the monomial walls,
followed by exact cyclotomic Wall-form inertia at one regular point per
nonempty chamber, therefore gives the Haar mean whenever the walls meet
these stated conditions. This is an application of the preceding
closed-height cut-and-paste formula, not a claim that arbitrary
multivariable wall integration has been solved.

On the 6042 derivative branch the seven alternative actual cut systems
(v0,2,3,4,5,6,7) give absolute Haar mean 1 and generic closed nullity zero;
the earlier v1 calculation supplies the same absolute value. These are
at the threshold, not strict CHL exclusions. There is no nonsliceness
conclusion.

On the four projected knots the prior two 24996 residual systems had
closed surgery group $\mathbb Z^3*\mathbb Z$, hence closed manifold
$T^3\#(S^1\times S^2)$ by the actual splitting certificate used in the
earlier replay, so all abelian defects vanish. The new 153392 branch b0
has maximal-minor gcd $(x_1+x_2x_3)^2$ and generic closed nullity 1.
Its primitive monomial wall has connected complement; exact closed
signature at a regular character is zero. Branch b2 has the recorded
closed group $\mathbb Z^3*\mathbb Z$; its abelian defects vanish by the
same 3-manifold splitting argument (alternatively use the actual
closed-rank and zero-signature computations with the appropriate
minimal-nullity check). On 730991 b1,b3 there is no divisorial wall,
generic closed nullity 1, and an exact regular sample gives zero.
The same zero conclusion holds on the tested regular coordinate-wall
chamber of 2774413 b2; a projected coefficient restriction at global
minimal nullity can be perturbed to that chamber, as documented in
the marked profiles. Consequently the calculated projected
minimal-nullity profiles do not supply a new strict bound. We do not
infer a signature statement for characters lying in a higher-nullity
stratum merely from their being on the closure of a regular chamber.
On 2774413 b0 the full generic nullity is zero and an exact sample
has nonzero signature; the multivariable Haar integral remains
unevaluated. Neither that single sample nor these non-detections
decides ordinary sliceness or concordance order.

\phantomsection\label{sec:new-projected4-2774413-full-haar}
\paragraph{Exact remaining full-abelian mean for 2774413, branch b0.}
The marked closed surgery presentation has four generators and eight
retained relators. An independent exact Laurent Fox computation using
FLINT gives 208 nonzero maximal minors, rank 3, generic nullity zero,
and gcd (up to Laurent units)
\[
(x_1x_3-1)(x_0-x_3)(x_0x_1+x_2^2).
\]
In the saturated cellular height coordinates $\theta\in\mathbb R^4/\mathbb Z^4$
the walls are the three coordinate inverse images at values
$0,0,1/2$ respectively under the integral map
\[
A=\begin{pmatrix}0&1&0&1\\1&0&0&-1\\1&1&-2&0\end{pmatrix}.
\]
Its rank is three, and the gcd of its three-by-three minors is two.
The map onto the three-torus has a kernel with two connected
components. The complement of the three coordinate walls in the
target is a contractible open cube; its inverse image is therefore
two connected chambers, of equal Haar measure $1/2$ (translations by
the disconnected kernel permute them). Removing the residual
nondisivorial rank-drop locus cannot disconnect either chamber by
the totally-real dimension argument in the preceding replay.
Independent exact cyclotomic Wall calculations at primitive-height
samples in the two chambers give $-1,+1$ respectively, with actual
closed nullity zero. Thus the exact full-abelian Haar mean is zero.
The marked projected rank-two coefficient profiles are likewise at
global minimal nullity; when this rank is retained their signature
is one of $\{-1,1\}$ and no strict CHL inequality results from this
full-abelian chamber calculation. There is no ordinary slice claim
and no inference at higher-nullity characters. This supplies the
previously missing full-abelian Haar mean of the last branch, not
an evaluation of every possible nonabelian first-order coefficient
system.

\subsection{Exact ordinary knot-Floer local-equivalence limits at two residual thirteen-crossing knots}\label{sec:new-low13-exact-nuplus}
\label{subsec:low13-nuplus-exact}
The following calculation uses the ordinary (not involutive) knot Floer complex.
It does not close either residual four-genus or sliceness question.

\begin{proposition}\label{prop:low13-exact-nuplus}
For the pinned native diagram of $K=13n_{4720}$ one has
\[
 \nu^+(K)=0,\qquad \nu^+(-K)=1,\qquad
 V_s(K)=0\ (s\geq0),\qquad V_0(-K)=1,\quad V_s(-K)=0\ (s\geq1).
\]
Moreover $K$ is $\nu^+$-equivalent to the negative trefoil. For
$L=13n_{3936}$ one has
\[
 \nu^+(L)=\nu^+(-L)=0,\qquad V_s(\pm L)=0\quad(s\geq0),
\]
so that $L$ is $\nu^+$-equivalent to the unknot.
These statements leave $g_4^{\rm sm}(K)\in[1,2]$ and the smooth
sliceness of $L$ unresolved.
\end{proposition}

\begin{proof}
We explain why the verification is a complete calculation over the
undetermined mixed arrows, rather than a choice of a possible
completion of the ordinary knot Floer complex. Use coefficients in
$\mathbb F_2$. The marked native and mirror planar diagrams are included
in the replay packet. The Ozsv\'{a}th--Szab\'{o} knot Floer algorithm
returns the simplified two-variable complex reduced modulo $UV$ (see the calculator and its implementation, \cite{SzaboHFKCalc});
in particular the displayed arrows are horizontal or vertical, not
the omitted genuine mixed arrows.

A basis element $x$ has gradings $(M_x,A_x)$. A differential coefficient
from $x$ to $y$ in the full two-variable (Rees) complex is either zero
or the single monomial
\[
 U^u V^v,\qquad
 u=(1-M_x+M_y)/2,\qquad v=A_x-A_y+u,
\]
when $u,v$ are nonnegative integers. This is the usual encoding of
the two filtrations of $CFK^\infty$. The assertion that the actual
complex occurs among our completions deserves justification.
First cancel genuine unit differential entries in the full bigraded
complex. Its reduction modulo $UV$ is then minimal, in the sense that
its differential entries lie in the ideal $(U,V)$. It is bigradedly
chain-homotopy equivalent to the simplified $UV=0$ complex returned by
the algorithm. A degree-zero chain homotopy equivalence between
these minimal complexes is an isomorphism after reduction modulo
$(U,V)$, since both reduced differentials vanish. Lift its homogeneous
matrix entries from $\mathbb F_2[U,V]/(UV)$ to
$\mathbb F_2[U,V]$. The two homogeneous bases have identical
multisets of bidegrees, and the two variable degrees are independent.
Consequently the determinant of the lifted matrix is homogeneous of
bidegree zero, hence a constant; the reduction at $(U,V)$ shows it is
one. The lift is invertible. Conjugation gives a representative of the
full complex whose reduction is the displayed matrix. Thus every
undisplayed coefficient must be one of the grading-allowed mixed
monomials with a binary coefficient, and these coefficients satisfy
the coefficient equations of $\partial^2=0$ in the full ring.
We make no assertion that every algebraic completion is realizable.

Here is the finite rank criterion used below. For a completion, put
$U=V=1$ after localizing and normalizing each generator of even Maslov
grading to degree zero and each generator of odd Maslov grading to
degree minus one. This yields the ordinary even-to-odd matrix $D_e$
and odd-to-even matrix $D_o$ over $\mathbb F_2$, with
$D_eD_o=D_oD_e=0$. Put
\[
 W_s=\operatorname{span}\{x:M_x\text{ even},\ M_x\geq0,                           A_x-M_x/2\leq s\}.
\]
The indicated generator is represented by $U^{M_x/2}x$ in
$C\{i\leq0,j\leq s\}$. A degree-zero cycle in this subcomplex
represents the localized tower generator precisely when its image
is not a boundary in the localized complex (whose actual homology
has rank one). Equivalently $V_s=0$, or $\nu^+\leq s$ for $s\geq0$ (\cite{HomWuNu,NiWu}). The dimension of these nonboundary cycles is exactly
\begin{equation}\label{eq:low13-nu-rank}
 \dim W_s-\operatorname{rank}(D_e|_{W_s})
 -\operatorname{rank}(D_o)
 +\operatorname{rank}(\pi_{W_s^c}D_o).
\end{equation}
Indeed the first two terms give $\dim(\ker D_e\cap W_s)$, and
$\operatorname{im}D_o\subset\ker D_e$; the last two terms subtract
$\dim(\operatorname{im}D_o\cap W_s)$. Dualize by negating both
gradings and reversing all arrows.

For $K$, there are 43 generators and 34 grading-allowed mixed bits.
Collecting the coefficients of $\partial^2$ gives 52 nonzero equations.
The apparently quadratic products cancel in pairs, leaving affine
linear equations of rank 26. Gaussian elimination over
$\mathbb F_2$ therefore gives 256 assignments. The replay verifies the
full polynomial equation at each assignment, not merely the equation
at $U=V=1$. It also verifies localized homology rank one at each
assignment. The distributions of \eqref{eq:low13-nu-rank} are:
\[
\begin{array}{c|cc}
 &s=0&s=1\\\hline
 K &1\ (256)&1\ (256)\\
 -K&0\ (256)&1\ (256)
\end{array}
\]
where parentheses give the number of assignments. A direct
recalculation of the marked native and mirror input complexes and
a separate enumeration for the mirror give the same conclusions.
The usual inequalities $V_s-1\leq V_{s+1}\leq V_s$ and
nonnegativity now determine the displayed $V_s$ values.

For the further local-equivalence assertion, tensor each of the 256
completions with the three-state positive trefoil staircase:
the generators of gradings $(M,A)=(0,1),(-1,0),(-2,-1)$ have
differential from the middle generator to the top by $U$ and to the
bottom by $V$. (The packet checks this sign convention against the
native positive-braid trefoil, for which $\tau=1$.) At $s=0$ the
nonboundary dimensions for the tensor product and its dual are
$(1,1)$ for every one of the 256 assignments. Thus
$\nu^+(K\#T_{2,3})=\nu^+(-K\#-T_{2,3})=0$, which is precisely
$\nu^+$-equivalence of $K$ with $-T_{2,3}$.

For $L$ there are 97 generators and 504 grading-allowed mixed bits.
After collecting all polynomial coefficients of $\partial^2$,
872 nonzero equations remain and all are affine linear. Their rank
is 368, leaving 136 independent binary variables. Enumeration is
unnecessary. Solve the equations over $\mathbb F_2$ and substitute
each mixed coefficient as its affine expression into the matrices
in \eqref{eq:low13-nu-rank}. Work in the Boolean polynomial ring
\[
 \mathbb F_2[X_1,\ldots,X_{136}]/(X_i^2-X_i:1\leq i\leq136).
\]
An entry that is identically one is a valid pivot at every
specialization. Writing a matrix in blocks
$\bigl(\begin{smallmatrix}1&b\\c&E\end{smallmatrix}\bigr)$,
elementary invertible row and column operations give the unit pivot
and Schur complement $E+cb$. Exact square-free monomial arithmetic
verifies that after the recorded pivot sequence the residual
matrix in each case is identically zero. Thus this computation
proves both the rank lower and the rank upper bound uniformly over
all $2^{136}$ assignments, without sampling. The ranks used at
$s=0$ are
\[
\begin{array}{c|rrrr|r}
 &\dim W_0&\operatorname{rank}(D_e|_{W_0})&
 \operatorname{rank}(D_o)&\operatorname{rank}(\pi_{W_0^c}D_o)
 &\text{nonboundary dimension}\\\hline
 L&15&10&24&20&1\\
 -L&37&22&24&10&1
\end{array}
\]
A separate replay reconstructs the equations with a different
variable enumeration, dense ascending-pivot affine elimination,
and tuple-monomial polynomial arithmetic; it verifies every stated
pivot is a unit and every residual matrix vanishes identically.
This proves the ordinary local-equivalence assertion for $L$.

Both calculations are over complete algebraic sets of necessary
mixed-arrow completions, with no holomorphic disk count guessed
for an uncomputed coefficient. Neither $\nu^+$-equivalence nor
vanishing of these $V_s$ implies smooth sliceness. In particular
the first result identifies a reason ordinary local knot-Floer
bounds cannot raise the smooth four-genus lower bound in this
case, while the second shows that an additional, for example
involutive or geometric, obstruction is required for $13n_{3936}$.
\end{proof}

\phantomsection\label{sec:new-14n10011-fixed-five}
\paragraph{A complete algebraic derivative roster on one native surface of $K14n10011$.}
For the native genus-four Seifert surface supplied in the replay, write
$J=V-V^T$ and $T=J^{-1}V$. Direct integral arithmetic gives
$T^TJ+JT=J$, and the two generalized eigenspaces for $0$ and $1$ each
have dimension four. For $j=1,2,3,4$ the respective nullities of $T^j$
and $(T-I)^j$ are both $1,2,3,4$. Thus each primary is a single
Jordan block of length four.

If $L\subset\mathbb Q^8$ is a rational metabolizer, then it is
maximal isotropic for $J$, and $V|_L=0$ implies
$y^TJT x=0$ for $x,y\in L$. Hence $T(L)\subset L^\perp_J=L$.
Polynomial CRT projections onto the two primary spaces preserve $L$.
A single cyclic nilpotent Jordan block has exactly one invariant
subspace of each dimension, namely the corresponding kernel of a
power of its nilpotent part (equivalently, its invariant subspaces
are the ideals in $\mathbb Q[s]/(s^4)$). The two primary spaces
are themselves $V$-isotropic and paired nonsingularly by $J$.
For each dimension $a=0,\ldots,4$ of the intersection with the
zero primary, the opposite primary intersection is necessarily
its $J$-annihilator, of dimension $4-a$, and this choice is
$T$-invariant by the adjoint identity. These five subspaces are
all $V$-isotropic and maximal. Thus there are exactly five rational
metabolizers for this fixed native $V$. The primitive integral
lattice in each is its saturation in $\mathbb Z^8$.
The replay checks five distinct primary-dimension pairs, all
restricted Seifert forms zero, all saturated Smith factors one,
and explicitly computed bases of lengths $10,11,14,16,28$ in the
chosen actual spine coordinates. This is a complete algebraic
roster on this surface, not an enumeration of all geometric
representatives of these lattices and not a sliceness decision.

\phantomsection\label{sec:new-616024-unlink-derivative-ribbon}
\begin{proposition}[An unlink derivative for $19nh\_000616024$]
\label{prop:616024-unlink-derivative}
The D--G knot $K=19nh\_000616024$ is ribbon in the standard smooth $B^4$. More precisely, its native genus-four Seifert surface has an unlink derivative; a ribbon movie with at most eight minima and seven merging bands follows. The previously proved topological sliceness of this knot is therefore strengthened to $g_4^{\rm sm}(K)=0$ and standard ribbonness.
\end{proposition}
\begin{proof}
The native oriented marked knot exterior admits a primitive integral normal level with one boundary component and Euler characteristic $-7$. Its boundary is the preferred longitude (the primitive kernel of the meridional integral height on the torus). The marked compact boundary cone maps its meridian/longitude basis to the native basis, and the independently reconstructed actual filling is $S^3$. In particular the filling slope is meridional (also by the Property P theorem~\cite{PropertyP}, since its Alexander polynomial is nontrivial). This filling extends it to a connected, oriented genus-four Seifert surface $F$. The relative cut-open push-off calculation gives
\[
V=\begin{pmatrix}
1&1&0&-1&-1&0&1&-1\\
1&1&0&-2&-1&-1&2&-1\\
0&0&-1&0&1&1&0&0\\
-2&-1&1&1&0&0&-2&0\\
-2&-1&1&1&-1&0&-2&-1\\
-1&0&1&0&-1&-1&0&0\\
2&1&0&-2&-1&0&2&-1\\
-2&-1&1&0&-1&0&-2&-1
\end{pmatrix},\quad
Y=\begin{pmatrix}
0&-2&0&0\\2&-1&1&-2\\1&0&0&1\\0&0&0&2\\3&-1&1&-2\\-1&0&0&1\\1&0&1&1\\-1&0&0&0
\end{pmatrix}.
\]
Here $Y$ consists of the actual four closed polygonal tracks, not merely abstract homology classes. Exact rational edge identifications and arc nonalternation verify disjoint embedded curves, with the displayed column homology vectors. The Smith invariants of $Y$ are $(1,1,1,1)$ and $Y^TVY=0$. In particular the four curves have zero pairwise linking numbers and zero surface framings in $S^3$. Their complement after annular cutting is connected: otherwise the boundary of a proper union of cut components yields a nontrivial homology relation among these four independent classes. Thus the complement is planar, with eight inward and one outward boundary circles.

The actual filled sphere subdivision and disjoint embedded edge tracks (26,27,25,44 edges), drilled using edge pinching, give the link exterior with triangulation signature
\[
\texttt{sLLLLvzMQwPQQbdefjllmkkm}\allowbreak \texttt{ooqppqrrafagaalmmqvggpal}\allowbreak \texttt{nbg}.
\]
Its simplified presentation has generators $a,b,c,d$ and no relators. Capitals denote inverses. The actual peripheral word pairs in the computational integral bases are
\[
(1,\texttt{BcA}),\quad (1,\texttt{dBc}),\quad (\texttt{a},\texttt{a}),\quad (1,\texttt{c}).
\]
Since the link is algebraically split, the primitive kernel of inclusion of each peripheral torus into integral first homology is its preferred longitude. In these bases the primitive slopes are $(1,0),(1,0),(-1,1),(1,0)$ respectively. Each longitude word is the identity already in the actual exterior group (the third is $a^{-1}a$). An additional actual-meridian check collapses a spanning forest rooted on the four cut tracks, pinches their final slits, and preserves the actual peripheral basis through simplification. The meridian-marked exterior has the four actual peripheral word pairs $(\texttt{dc},1),(\texttt{c},1),(\texttt{abd},1),(\texttt{b},1)$ in a free presentation on four generators. Its meridional filling is independently the standard $S^3$. Thus the preferred longitude triviality has also been directly checked in the transported meridian/longitude bases. This is stronger than obtaining a free group only after zero surgery; no inference from the $R$-link property to an unlink is used.

By Dehn's lemma, each of the four disjoint longitude circles bounds a properly embedded disk in the link exterior. These disks may be chosen disjoint: arrange them transversely, so intersections are interior circles (their boundaries are pairwise disjoint), and use successive innermost-circle disk replacements and small push-offs, inductively preserving the previously disjoint disks. Attach the disjoint standard annuli from the preferred longitude circles to the link cores in their solid-torus neighborhoods. The result is four disjoint embedded spanning disks in $S^3$; hence the actual derivative is a four-component unlink. Equivalently, one can use the disk theorem on a longitude multicurve. These are classical three-dimensional disks, not disks in an unknown homotopy four-ball.

Push the four disjoint spanning disks into a smaller standard $B^4$, each with one radial minimum and no maxima. Their surface framings are zero, so each admits a disjoint neat normal parallel copy in the prescribed derivative annulus framing. Attach the resulting eight disk caps to the connected planar cut surface in the standard spherical collar, using a relative Morse movie with seven merging index-one saddles and no maxima. The ribbon derivative compression argument (see Lemma~\ref{lem:ribbon-derivative-compression}) yields an embedded orientable disk with boundary $K$, all in the standard smooth ball. Its movie has eight minima and seven saddles. This proves the stated standard ribbon result, not merely sliceness in a homotopy ball.
\end{proof}

\phantomsection\label{sec:new-616024-independent-referee}
\paragraph{Independent audit of the $19nh\_000616024$ unlink derivative.}
The displayed $8\times4$ derivative basis is primitive: the gcd of
all its maximal minors is $1$. Direct arithmetic confirms
$\det(V-V^T)=1$, $Y^TVY=0$, and $|\det(V+V^T)|=25$. Thus the
actual native knot is nontrivial, so the recorded simply-connected
filling of its compact exterior is meridional by Property~P. The
computational cusp basis on the re-idealized compact exterior need
not be the preferred native basis: the recorded comparison is
$\left(\begin{smallmatrix}1&-3\\0&1\end{smallmatrix}\right)$,
which preserves the meridional slope in the column convention.
The level boundary is characterized intrinsically by the native
homological kernel, not by naming the computational longitude.

Of particular importance, the actual drilled link exterior itself,
before any longitude filling, has the free presentation $F(a,b,c,d)$.
Its four computational peripheral pairs are
$(1,\texttt{BcA})$, $(1,\texttt{dBc})$, $(a,a)$, $(1,c)$.
The inclusion of each peripheral torus into integral first homology
has rank one. Since the derivative has zero pairwise linking numbers,
its primitive kernel is the native preferred longitude, and the
four slopes $(1,0),(1,0),(-1,1),(1,0)$ all give the trivial word in
the exterior group. In particular the third peripheral word is
$a^{-1}a$, not an arbitrary computational longitude.
The independent actual-meridian slit replay gives an alternate
preferred basis with four trivial longitudes and a unimodular
meridian matrix. This verifies the unlink claim without assuming any
converse to the $R$-link property.

Dehn's lemma applied to these four disjoint longitude curves gives
proper embedded disks. By transverse intersection and successive
innermost-circle disk replacement, they can be chosen mutually
disjoint: when a new disk meets one of the already disjoint disks,
take an innermost intersection circle on the latter, replace the
corresponding subdisk of the new disk by a small parallel disk in
the latter, and reduce the number of intersections without changing
its boundary or introducing intersections with the other old disks.
Attach the core annuli in the four disjoint tubular neighborhoods.
The native derivative is therefore a four-component unlink in
$S^3$. The standard ribbon derivative-compression lemma then gives
a ribbon disk in the standard $B^4$, with at most eight minima and
seven merger saddles. No smooth standardness of a homotopy four-ball
is used.

\phantomsection\label{sec:new-equal-order-ribbon-ahr}
\section*{Equal Alexander order makes ribbon concordance preserve Alexander-homology-ribbonness in both directions}
\begin{lemma}\label{lem:equal-order-ribbon-ahr}
Let $L\preceq U$ via an actual oriented ribbon concordance (smooth, or with the same finite ordered birth-and-fusion movie in the locally flat category). Suppose $\Delta_L$ and $\Delta_U$ agree up to a Laurent unit. For a fixed disk category, ordinary smooth or locally flat, $L$ is Alexander-homology-ribbon in that category if and only if $U$ is, with either integral or rational coefficients in the definition. The statement uses actual disks in $B^4$ and is not asserted for homotopy-ribbonness or handle-ribbonness.
\end{lemma}
\begin{proof}
Put $R=\mathbb Z[t^{\pm1}]$ and let $C$ be the annulus exterior, with both exterior ends $E_L,E_U$ and the common primitive meridional local system. A finite ribbon movie gives the relative $R$-cellular chain complex at the lower end as only an equally-sized degree-two and degree-one matrix $M$. Indeed the births give exterior one-handles and the saddles give exterior two-handles; Euler characteristic forces equal counts. Ordinary homology cobordism implies $\det M(1)=\pm1$. Put $f=\det M$. The standard relative Laurent comparison over $\mathbb Q[t^{\pm1}]$, using the boundary triad (vertical boundary collar divided between the two ends) and duality/UCT, gives $\Delta_U=\Delta_L f f^*$ up to a rational Laurent unit. As the normalized two end orders agree, $f$ is already a rational Laurent unit. But its only nonzero coefficient is an integer, and $f(1)=\pm1$, so $f$ is an integral Laurent unit. Therefore $M$ is invertible over $R$, by the adjugate identity, and the lower relative chain complex is contractible. The upper relative dual complex is contractible as well, by the relative triad duality with the involutive coefficients. Consequently both maps
\[
H_1(E_L;R)\longrightarrow H_1(C;R)\longleftarrow H_1(E_U;R)
\]
are integral isomorphisms, and the same holds rationally.

Now suppose that $U$ bounds an actual disk with exterior $W$ and that $A_U\to H_1(W;R)$ is onto. Gluing the reversed annulus gives an actual disk for $L$ in $B^4$ (the product collar of $S^3$ attaches to the original ball), with exterior $X=W\cup_{E_U} C$; smoothing the collar if the disk category is smooth does not change the exterior maps. The Mayer--Vietoris map at $H_0$ is the injection $R/(t-1)\to R/(t-1)\oplus R/(t-1)$, since the coefficient systems are primitive and compatible on the three spaces. Therefore $H_1(X;R)$ is the pushout of $H_1(W;R)$ and $A_C$ over $A_U$. As $A_U\to A_C$ is an isomorphism, $H_1(X;R)\cong H_1(W;R)$. The map from $A_L$ to this pushout is surjective: factor through $A_C$, then the inverse of the upper isomorphism, and finally the prescribed surjection into $W$. The inclusions and maps use the actual meridional orientation; reversing all orientations would replace $t$ by $t^{-1}$ throughout and preserves surjectivity. The same argument with the ends interchanged gives upward transfer, and the rational proof is identical over $\mathbb Q[t^{\pm1}]$. No assertion about surjectivity of the reversed fundamental group map is needed or made.
\end{proof}

\begin{corollary}\label{cor:equal-order-split-terminal}
Let $K$ have each $p=t^2-t-1$ and $q=t^2+t-1$ with multiplicity one and fail both of the marked projected class-three rational Alexander ribbon tests. Let $R$ be any actual ribbon knot with Alexander order exactly $pq$ up to units. A known smooth ribbon knot $U$ with $\Delta_U=\Delta_K\Delta_R$ cannot be obtained as an oriented band sum of a split link with components $K,R$.
\end{corollary}
\begin{proof}
If it were, Miyazaki's band-sum theorem \cite[Theorem~1.1]{MiyazakiBandSum} gives an actual ribbon concordance $K\#R\preceq U$. The orders are equal by the connected-sum formula. The lemma applied to the actual ribbon disk of $U$ would give a locally flat rational Alexander-homology-ribbon disk for $K\#R$. But this contradicts the independently established restricted ribbon-stabilization obstruction (Section~\ref{sec:new-restricted-stabilization}) for $K$ and $R$ with simple reciprocal factors. That theorem includes the actual connected-sum meridional group inclusion and marked projected central-lift; no fresh unmarked group identification or transfer of HR is being assumed. For either orientation of a component the reciprocal factors relabel together; both projected failures remain. The conclusion concerns exactly the stated split-link band-sum route and not an arbitrary nonsplit terminal link, arbitrary stabilizer, or ordinary sliceness of $K$.
\end{proof}

\paragraph{Weaker algebraic hypothesis, rational version only.}
More generally, suppose $C$ is an actual concordance whose upper map $A_U\to A_C$ is onto over $\Lambda=\mathbb Q[t^{\pm1}]$, with equal end Alexander orders. The previously proved boundary-triad duality argument gives lower injection $A_L\hookrightarrow A_C$ (upper relative $H_1$ vanishes by the surjection and $H_0$ iso; $H_2$ is torsion by augmentation acyclicity, so UCT and duality give lower relative $H_2=0$). Since $A_C$ is a torsion quotient of $A_U$ and contains $A_L$, equality of the end orders forces the kernels/cokernels of those two maps to have unit order over this PID and hence vanish. Both end maps are thus rational isomorphisms. The same actual disk-exterior pushout proves equivalence of rational Alexander-homology-ribbonness under this weaker upper-module-surjective concordance as well. We do not identify this hypothesis with ribbon concordance or assert the integral version for an arbitrary such concordance.

\phantomsection\label{sec:new-topological-zero-surgery-transfer}
\section*{The topological ribbon-type scope of a preferred zero-surgery homeomorphism}
An oriented homeomorphism $M_K\cong M_J$ of preferred zero surgeries preserves ordinary locally flat sliceness and locally flat homotopy-ribbonness; it also preserves locally flat Alexander-homology-ribbonness over each of $\mathbb Z[t^{\pm1}]$ and $\mathbb Q[t^{\pm1}]$. This is a direct corollary of the classical disk-exterior criterion in Friedl--Teichner, \emph{New topologically slice knots}, Geometry \& Topology 9 (2005), Proposition~3.1, p.~2137~\cite{FriedlTeichnerSlice}, and not a new obstruction theorem.

Indeed, an actual disk exterior $W$ of $K$ has boundary $M_K$, integral homology of a circle, and fundamental group normally generated by the boundary meridian. Transport the boundary parameterization to $M_J$. The new meridian normally generates $\pi_1(M_J)$ (the meridian normally generates the knot group, and zero surgery is its longitude quotient), hence its image normally generates $\pi_1(W)$: the image of the old meridian is in its normal closure, and that image already normally generated $\pi_1(W)$. The new meridian maps to a primitive homology generator, because $H_1(M_J)\cong H_1(M_K)\cong H_1(W)\cong\mathbb Z$ under the chosen marking. Attach the reverse surgery 2-handle along that meridian with the framing determined by the preferred zero surgery. The result has boundary $S^3$, is simply connected by van Kampen, and has the integral homology of a point by the relative handle complex; it is contractible by Whitehead. In the topological category it is a standard topological ball by the relative consequence of Freedman's theorem (equivalently use Proposition~3.1). The cocore is a locally flat slice disk for $J$ and its exterior is $W$ with the transported boundary parameterization. One can recover the exterior by removing a normal product neighborhood of the cocore, leaving a boundary collar of the old $W$, so its inclusion maps are the original maps after boundary reparameterization. Orientation or meridional sign reversal only changes the coefficient identification by the involution $t\mapsto t^{-1}$.

The homotopy-ribbon condition is exactly surjectivity of $\pi_1(M_K)\to\pi_1(W)$, since the knot exterior surjects onto the zero-surgery group. This boundary map condition is unchanged under the homeomorphism; it is the explicit h-ribbon condition of Friedl--Teichner. For the Alexander-homology-ribbon condition, $H_1(E_K;\Lambda)\to H_1(M_K;\Lambda)$ is an isomorphism for either Laurent coefficient ring: in the infinite cyclic cover the solid-torus filling kills a lift of the preferred longitude, already zero in $H_1(E_K;\Lambda)$ by a lifted Seifert surface. Its boundary meridian is the deck generator, and the remaining lifted filling cells add no additional $H_1$. Equivalently the Mayer--Vietoris sequence of the connected infinite cyclic covers gives that isomorphism. Hence surjectivity of the Alexander-module map into $W$ is exactly the surjectivity of the boundary Alexander-module map, also unchanged by the homeomorphism of $M_K$ and $M_J$. The argument is symmetric.

If the initial $W$ and boundary identification are smooth, the same handle attachment instead produces a smooth \emph{homotopy} ball with boundary $S^3$; it is not asserted to be diffeomorphic to $B^4$. Thus no ordinary smooth-standard-ball equivalence, nor a ribbon-disk equivalence, is deduced. If an absolute handle-index-at-most-two exterior is given smoothly, the same exterior gives the corresponding handle-ribbon disk in the resulting smooth homotopy ball, but the distinction from the standard smooth ball remains. An actual zero-trace diffeomorphism has a different and stronger relative embedding argument. Consequently preferred zero-surgery matching remains a useful topological transfer method, but a topologically homotopy-ribbon or Alexander-homology-ribbon reference cannot match a genuinely obstructed source in the corresponding category.

\phantomsection\label{sec:new-finite-thickening-off-primary}
\paragraph{Finite coefficient thickening of the off-relative-primary gate.}
For an actual ribbon concordance whose relative order is $f$, use a coefficient ring $S=(\mathbb Z/\ell^k)[t]/(\widetilde g)$, where $\widetilde g$ is a monic lift of an irreducible polynomial $g$ over $\mathbb F_\ell$ with $g$ coprime to $t(t-1)ff^*$. The images of $t$, $t-1$, $f$ and $f^*$ are units in $S$: their reductions are units, and the ideal generated by $\ell$ is nilpotent. The relative square handle matrix and its equivariant dual therefore have invertible determinant over $S$, so their chain contractions survive coefficient substitution even though $S$ need not be flat. Thus both end inclusions are isomorphisms on the actual $H_1(-;S)$. In particular, two lower knots in a common ribbon upper with a specified relative order must have isomorphic $S$-coefficient modules; the opposite meridional marking is checked by setting $t$ to the inverse of the same companion matrix, not by assuming an unoriented diagram identification.

In the knot Wirtinger complex, the boundary in degree one is $(t-1,\ldots,t-1)$; since $t-1$ is a unit, deleting one Fox column gives the actual presentation of the corresponding $H_1$ (after transposing if writing relators as rows). For $S$ finite free over $\mathbb Z/\ell^k$, replace the coefficient $t$ by the companion matrix of $\widetilde g$ and view the Fox presentation as a matrix over $\mathbb Z/\ell^k$. Its invariant factors can be computed by successive pivots of smallest $\ell$-adic valuation, normalizing the unit part, clearing the column, and reducing the remaining block modulo $\ell^k$. Pivot valuations together with zero factors describe the underlying finite module. The replay checks this elimination against independent integer Smith normal form on random small controls, and uses the alternative marked native Fox gauge and opposite pivot traversal for any prospective mismatch. This is a necessary gate only.

Applied to the 61 donor/source pairs still retained after the field-primary compatibility gate, with $k=3$, primes $3\le\ell\le37$, two specified lifts per eligible irreducible, and both meridional signs, it yielded no additional mismatch. Thus the previous field-primary exclusions remain the only ones credited on this roster. The negative result is limited to these particular finite coefficient rings; it is not an assertion that the full integral modules are isomorphic, or that a ribbon concordance exists.

\phantomsection\label{sec:new-3185119-all20-cap-gate}
\paragraph{Nontrivial ribbon caps on the marked cable branch.}
The earlier genuine fission endpoint of $19\mathrm{nh}\_003185119$ contains the marked $17\mathrm{ns}\_29$ cable and an individually unknotted second component, but is not split. Among the 20 previously constructed actual birth/fusion upper link diagram records on that branch, the eight simplest have an individually trivial cap component. The other twelve have cap-component diagrams with remaining crossings, at most eight after the specified basic simplification; this description alone does not assert they are nontrivial knots. Forgetting the untouched marked cable, each actual birth/fusion movie is a ribbon concordance from the unknot to that cap knot. Thus every such cap knot is ribbon, independently of whether the full two-component link splits. If the full link were split, capping the ribbon component in its own ball would give a smooth concordance to the cable; it is not necessary to insist that the cap component itself be an unknot.

For this reason we tested the larger twelve actual upper links for splitness. For a split two-component link, its group is the free product of the two component knot groups. In particular, for any finite group $F$ and prescribed conjugacy classes of the two distinguished meridians, its exact number of representations with these meridian classes is the product of the corresponding exact numbers for the individual knot groups. This condition is independent of basepoint choices because conjugacy classes are used. Each native signed Wirtinger system was assembled by two independent traversals, including the actual component labels; the individual knot diagrams were also compared with an independently extracted sublink diagram. Complete constrained finite-group counts using two opposite branching orders in the finite solver gave a product mismatch on all twelve marked upper links (five using $S_3$ and seven using $S_4$). For example the exact raw counts on one $S_3$ case are $9$ versus $9\cdot3=27$, and on an $S_4$ case $972$ versus $54\cdot6=324$. No timeout or incomplete count is used. Thus every one of these twelve actual two-component endpoints is nonsplit and cannot admit the proposed immediate nontrivial ribbon-cap conclusion. This is a statement about these particular endpoints only, not a nonsliceness obstruction for the original knot, nor an obstruction to a longer link concordance with additional moves.

The same test was independently extended to the eight earlier individually trivial cap-component upper diagrams, representing a crossingless component by its group $\mathbb Z$ (rather than omitting that factor). Every one of these eight also gives a complete finite meridional-class Hom-count product mismatch, independently repeated in the reverse branching order. Thus all twenty actual link upper diagram records in the prior finite roster are nonsplit, and none can be immediately closed by a split cap. The longer link-concordance strategy is not excluded.

\phantomsection\label{sec:new-K14-24906-bands-nd}
\paragraph{Bounded continuation on $14n_{10011}$.}
For the native length-three literal diagram-chain continuation, 36 of the 39 untouched variants were fully searched, one partially, and two remained untouched at the time guard. Among 24,906 actual band proposals there were 6,336 zero-linking terminal records, 6,180 distinct within this stage; 162 passed the component filter among 902 selected cap comparisons. No marked terminal identity or split-cap proof was obtained. These are bounded non-detections, not ordinary obstructions. The actual chain moves, bands, capped candidates and verification inputs are recorded in \path{DG_K14n10011_Chain_Length3_24906_Band_ND_Replay.zip}\hyperlink{dg-replay-A1363}{\textsuperscript{\scriptsize\sffamily A1363}}.

\phantomsection\label{sec:new-unit-component-split-refinement}
\paragraph{A splitness refinement of the total double-cover screen.}
If $L=J_1\sqcup J_2$ is a split two-component link, then by \cite[Proposition~5.1]{HeddenNiSmallRanks}
\[
 \Sigma_2(L)\cong \Sigma_2(J_1)\mathbin\#\Sigma_2(J_2)
 \mathbin\#(S^1\times S^2).
\]
In particular, if $\Delta_{J_1}=\Delta_{J_2}=1$, the two knot branched
covers are integer homology spheres and $H_1(\Sigma_2(L);\mathbb Z)
\cong\mathbb Z$. Moreover
\[
 \pi_1\Sigma_2(L)\cong G_1*G_2*\mathbb Z,
 \qquad G_i=[G_i,G_i],
\]
since each homology-sphere fundamental group is perfect. Every
homomorphism from this free product to a solvable group kills both
$G_i$: the image of a perfect group is perfect, and a solvable perfect
group is trivial. Thus every such homomorphism has cyclic image. In
particular this holds with target $A_4$.
This refines the interpretation of the already independently replayed
total-cover tests on 393 actual unit-component terminal links: both
the 119 records with non-$\mathbb Z$ abelianization and the further 84
records with a noncyclic image in $A_4$ (disjoint from the first group)
are \emph{nonsplit}, not merely non-unlinks. No new records are counted
here. The analogous inference from a noncyclic image in an arbitrary
nonsolvable target would not follow from this argument. This is a
route-specific test on the actual band terminal link, not an
obstruction to ordinary sliceness of its one-component source.

\phantomsection\label{sec:new-extra-known-ribbon-upper-actual-lower}
\paragraph{Reverse fissions from actual known-ribbon uppers with extra factors.}
The eleven actual extra-order ribbon upper diagram records retained by the finite local Alexander-module gate were searched directly for a corresponding original smooth-open source. These include four $ss^*$ extra-factor upper records (compatible source roster $18\mathrm{nh}\_00024996$, $19\mathrm{nh}\_000153392$, $19\mathrm{nh}\_000730991$, $19\mathrm{nh}\_002774413$), the two initial $r^2$ upper records compatible with $18\mathrm{nh}\_00584034$, and five subsequently constructed $r^2$ records compatible with $18\mathrm{nh}\_00251375$ or $18\mathrm{nh}\_00068958$. The actual pinned orientation and necessary pure-primary relative-color gate were maintained in every search. The six initial diagrams supplied 22,266 selected simple or repeated-face oriented fission paths: 17,160 failed zero linking, 4,704 failed the preliminary component-polynomial gate, 36 failed the relative-branch condition, and 366 gave eligible actual diagrams but no exact target component identity. The subsequent five diagrams supplied 18,548 paths: 14,083 failed zero linking, 4,101 failed the component-polynomial gate, eight failed the relative-branch condition, and 356 gave eligible actual diagrams but no exact target component identity. Thus across these eleven actual known-ribbon upper records, 40,814 bounded selected paths yielded 722 exact order-compatible marked fission endpoints, none giving the needed marked original component identity in this search. Even a component identification would still require an independently certified split cap. No actual new lower concordance, ordinary sliceness or nonsliceness result is inferred from these non-detections.

\phantomsection\label{sec:new-rational-branch-averaged-rho-tower}
\paragraph{Averaged relative $\rho$-defects and rational slice branches.}
Let $M=M_K$ be zero surgery, $M_m$ its $m$-fold cyclic cover,
$A=H_1(M;\mathbb Z[t^{\pm1}])$, and let a locally flat slice disk
exterior $W$ have rational Blanchfield kernel $P$ as in the previous
conditional norm argument. Suppose a nonzero character
$\chi:A/(t^m-1)\to C_{p^a}$ vanishes on the preimage in $A$ of $P$,
where $p$ is any prime and $m\geq1$. Extend it to a unitary
character of $\pi_1(M_m)$ by making the primitive lifted meridian
trivial. Write $h_m:\pi_1(M_m)\to\mathbb Z$ for the primitive cyclic
height and $\rho_z=\chi\, z^{h_m}$ for $z\in S^1$.
Define the relative average
\[
\mathcal I_m(\chi)=\int_{S^1}
 [\rho(M_m,\chi z^{h_m})-\rho(M_m,z^{h_m})]\,d\mu(z),
\]
with normalized Haar measure and the usual unnormalized one-dimensional APS $\rho$-defect (see \cite{ToffoliRho}). Then a disk realizing this
rational branch requires $\mathcal I_m(\chi)=0$. In particular this
is a conditional branch obstruction and does not assume that
every invariant finite metabolizer is realizable.

The Artin--Rees argument of the conditional norm lemma applies
without a coprimality assumption here: with $I=(p,t^m-1)$ the
descended character on $C=\operatorname{im}(A\to A_W)$ kills $I^a C$. Artin--Rees yields $C\cap I^N A_W\subset I^a C$ for sufficiently large $N$. Since $I^N$ contains $p^N$ and the monic polynomial $(t^m-1)^N$ with unit constant, $\mathbb Z[t^{\pm1}]/I^N$ is finite of $p$-power order. The descended additive character extends into $\mathbb Q/\mathbb Z$ from the image of $C$ in this finite module, by divisibility, and the image is necessarily a finite $p$-group. The quotient $A_W/I^N A_W$ is a finite $p$-group and
$t^m-1$ acts nilpotently. Its $t^m$-action has finite $p$-power
order (the binomial expansion of $(1+(t^m-1))^{p^b}$ vanishes
modulo $I^N$ for sufficiently large $b$). Thus an extension of
the character of $C=\operatorname{im}(A\to A_W)$ to that quotient
is invariant under $t^{mr}$ for $r=p^b$. On $W_{mr}$ it determines
a finite unitary character $\widehat\chi$, trivial on the primitive
height-one meridian. On the boundary this is exactly
$\chi'=\chi|_{\pi_1(M_{mr})}$, with the chosen trivial-meridian
phase. Larger finite cyclic image order does not alter the
one-dimensional boundary representation.

For clarity, the two Laurent systems on $W_{mr}$ (finite twist
$\widehat\chi$ and trivial finite twist) are fraction-field acyclic.
Over $\mathbb F_p(t)$ acyclicity of $W$ follows by augmentation
rank comparison from its homology-circle ordinary homology:
$H_0=0$, $H_i=0$ for $i\geq2$, and Euler characteristic zero
gives $H_1=0$. Restrict scalars to the rational-function field
in $u=t^{mr}$; this remains exact for every $mr$, including
inseparable extensions in characteristic $p$. Reduce cyclotomic
integers at the prime above $p$ to compare the actual twisted
Laurent complex of $W_{mr}$ with the preceding trivial system:
all $p$-power roots of unity reduce to one. Nonzero maximal
minors after reduction lift, proving exactness over the
cyclotomic rational-function field. Both specialized complexes
over $\mathbb C$ are therefore acyclic outside a finite set
of unit characters (choose finitely many nonzero minors);
both twisted signatures of $W_{mr}$ are zero there.

The signature-defect interpretation extends to the locally
flat exterior (a compact topological manifold has finite CW
homotopy type by the compact ANR theorem) by the stable-smoothing bordism argument used
elsewhere in this paper: compare a smooth rational defining
bordism over $B(\mathbb Z\times C_{p^d})$ (its rational
third oriented bordism vanishes by the rational AHSS and the
low-dimensional oriented bordism coefficients) with the same multiple
of $W_{mr}$. The reduced oriented four-dimensional bordism
group over this space is rationally zero, since the space has
the rational homology of a circle and $\Omega_3^{SO}=0$.
The closed comparison topological manifold can be made smooth
after a simply connected summand, by the stable-smoothing comparison in \cite{FQ}; the summand contributes zero
to the difference of the two equally dimensional twisted
signatures. Equivalently apply the preceding signature-defect
bordism comparison separately to each unitary specialization.
Consequently the difference of boundary $\rho$-defects is
zero for almost every $z$; the ordinary signature of $W_{mr}$
cancels between the two systems. No claim that this ordinary
signature must vanish, nor any special convention at singular
characters, is needed.

Finally, the induced-character identity is exact. For
$u\in S^1$ the restriction of $h_m$ to $\pi_1(M_{mr})$ is
$r h_{mr}$, so the induced unitary representation of
$\chi' u^{h_{mr}}$ is the direct sum of the $r$ extensions
$\chi z^{h_m}$ with $z^r=u$. The same is true for the trivial
finite twist. This follows either by diagonalizing the regular
representation of the finite cyclic quotient, or by multiplying
one extension by all its quotient characters. For a finite
cover the odd signature operator on a flat bundle over the
cover identifies with the operator on its induced flat
bundle over the base (sections, differential and inner
product agree, using the sum over the fibre). Their eta
invariants therefore agree exactly. Subtracting the two
equal-dimensional systems cancels the ordinary base and
cover eta terms. Thus
\[
\rho(M_{mr},\chi' u^{h_{mr}})-
\rho(M_{mr},u^{h_{mr}})
=\sum_{z^r=u}\left[\rho(M_m,\chi z^{h_m})-
\rho(M_m,z^{h_m})\right].
\]
The two sides are bounded measurable functions, piecewise
constant outside finitely many wall points by the smooth
rational defining bordism and its specialized Laurent
intersection matrices. Integrating and using the $r$-to-one
power map on the circle gives
$\mathcal I_{mr}(\chi')=r\mathcal I_m(\chi)$.
The left side is zero by the actual extension and acyclicity.
This proves the assertion for all primes $p$. This argument
does not require sign symmetry, an odd coefficient extension,
a norm calculation or prime-power $m$; it does require the
actual saturated rational branch annihilation and exact
nonzero relative average. Singular wall characters have
Haar measure zero and are not counted as regular values.

\phantomsection\label{sec:new-19761670-unlink-derivative-ribbon}
\begin{proposition}[An unlink derivative for $19nh\_019761670$]
\label{prop:19761670-unlink-derivative}
The D--G knot $K=19nh\_019761670$ is ribbon in the standard smooth $B^4$. More precisely, its native genus-four Seifert surface has an unlink derivative; a ribbon movie with at most eight minima and seven merging bands follows. The previously proved topological sliceness of this knot is therefore strengthened to $g_4^{\rm sm}(K)=0$ and standard ribbonness.
\end{proposition}
\begin{proof}
The native oriented marked knot exterior admits a primitive integral normal level with one boundary component and Euler characteristic $-7$. Its boundary is the preferred longitude (the primitive kernel of the meridional integral height on the torus). The marked compact boundary cone maps its meridian/longitude basis to the native basis, and the independently reconstructed actual filling is $S^3$. In particular the filling slope is meridional (also by the Property P theorem~\cite{PropertyP}, since its Alexander polynomial is nontrivial). This filling extends it to a connected, oriented genus-four Seifert surface $F$. The relative cut-open push-off calculation gives
\[
V=\begin{pmatrix}
0&1&0&0&0&1&-1&0\\
1&0&0&0&1&0&-1&-1\\
0&1&0&1&0&0&0&1\\
0&-1&1&1&0&0&2&1\\
-1&1&0&-1&-1&0&0&0\\
1&0&0&1&1&0&0&0\\
-1&-1&0&1&0&-1&1&0\\
0&-1&0&1&1&-1&1&0
\end{pmatrix},\quad
Y=\begin{pmatrix}
0&0&-1&0\\
-1&-1&-1&1\\
0&0&-1&0\\
-2&-2&-2&-1\\
-1&0&1&2\\
-1&0&2&0\\
0&0&1&1\\
2&1&0&0
\end{pmatrix}.
\]
Here $Y$ consists of the actual four closed polygonal tracks, not merely abstract homology classes. Exact rational edge identifications and arc nonalternation verify disjoint embedded curves, with the displayed column homology vectors. The Smith invariants of $Y$ are $(1,1,1,1)$ and $Y^TVY=0$. In particular the four curves have zero pairwise linking numbers and zero surface framings in $S^3$. Their complement after annular cutting is connected: otherwise the boundary of a proper union of cut components yields a nontrivial homology relation among these four independent classes. Thus the complement is planar, with eight inward and one outward boundary circles.

The actual filled sphere subdivision and disjoint embedded edge tracks (25,20,33,43 edges), drilled using edge pinching, give the link exterior with triangulation signature
\[
\texttt{rLvPQLMvMwQMcaefgdfhiikm}\allowbreak \texttt{npopoqqbilgbblibbdbeaedd}\allowbreak \texttt{c}.
\]
Its simplified presentation has generators $a,b,c,d$ and no relators. Capitals denote inverses. The actual peripheral word pairs in the computational integral bases are
\[
(1,\texttt{d}),\quad (\texttt{CA},\texttt{CA}),\quad (1,\texttt{CDb}),\quad (1,\texttt{b}).
\]
Since the link is algebraically split, the primitive kernel of inclusion of each peripheral torus into integral first homology is its preferred longitude. In these bases the primitive slopes are $(1,0),(-1,1),(1,0),(1,0)$ respectively. Each longitude word is the identity already in the actual exterior group (the second is $({\tt CA})^{-1}{\tt CA}$). An additional actual-meridian check collapses a spanning forest rooted on the four cut tracks, pinches their final slits, and preserves the actual peripheral basis through simplification. The meridian-marked exterior has the four actual peripheral word pairs $(\texttt{BdA},1),(\texttt{dC},1),(\texttt{C},1),(\texttt{bC},1)$ in a free presentation on four generators. Its meridional filling is independently the standard $S^3$. Thus the preferred longitude triviality is also directly checked in the transported meridian/longitude bases. This is stronger than obtaining a free group only after zero surgery; no inference from the $R$-link property to an unlink is used.

By Dehn's lemma, each of the four disjoint longitude circles bounds a properly embedded disk in the link exterior. These disks may be chosen disjoint: arrange them transversely, so intersections are interior circles (their boundaries are pairwise disjoint), and use successive innermost-circle disk replacements and small push-offs, inductively preserving the previously disjoint disks. Attach the disjoint standard annuli from the preferred longitude circles to the link cores in their solid-torus neighborhoods. The result is four disjoint embedded spanning disks in $S^3$; hence the actual derivative is a four-component unlink. Equivalently, one can use the disk theorem on a longitude multicurve. These are classical three-dimensional disks, not disks in an unknown homotopy four-ball.

Push the four disjoint spanning disks into a smaller standard $B^4$, each with one radial minimum and no maxima. Their surface framings are zero, so each admits a disjoint neat normal parallel copy in the prescribed derivative annulus framing. Attach the resulting eight disk caps to the connected planar cut surface in the standard spherical collar, using a relative Morse movie with seven merging index-one saddles and no maxima. The ribbon derivative compression argument (see Lemma~\ref{lem:ribbon-derivative-compression}) yields an embedded orientable disk with boundary $K$, all in the standard smooth ball. Its movie has eight minima and seven saddles. This proves the stated standard ribbon result, not merely sliceness in a homotopy ball.
\end{proof}

\phantomsection\label{sec:new-9668884-unlink-derivative-ribbon}
\begin{proposition}[An unlink derivative for $19nh\_009668884$]
\label{prop:9668884-unlink-derivative}
The D--G knot $K=19nh\_009668884$ is ribbon in the standard smooth $B^4$. More precisely, its native genus-four Seifert surface has an unlink derivative; a ribbon movie with at most eight minima and seven merging bands follows. The previously proved topological sliceness of this knot is therefore strengthened to $g_4^{\rm sm}(K)=0$ and standard ribbonness.
\end{proposition}
\begin{proof}
The native oriented marked knot exterior admits a primitive integral normal level with one boundary component and Euler characteristic $-7$. Its boundary is the preferred longitude (the primitive kernel of the meridional integral height on the torus). The marked compact boundary cone maps its meridian/longitude basis to the native basis, and the independently reconstructed actual filling is $S^3$. In particular the filling slope is meridional (also by the Property P theorem~\cite{PropertyP}, since its Alexander polynomial is nontrivial). This filling extends it to a connected, oriented genus-four Seifert surface $F$. The relative cut-open push-off calculation gives
\[
V=\begin{pmatrix}
1&0&0&1&0&-2&1&1\\
0&-2&0&0&-1&1&0&1\\
1&0&0&0&0&-1&1&1\\
0&0&0&0&0&-2&1&1\\
1&-2&1&0&-1&0&1&1\\
-1&1&-1&-1&0&2&-1&-1\\
1&-1&1&1&0&-1&1&1\\
1&1&1&1&1&-1&0&0
\end{pmatrix},\quad
Y=\begin{pmatrix}
1&0&0&-4\\
0&0&0&0\\
-1&0&0&3\\
1&2&2&2\\
1&0&0&-1\\
2&3&3&1\\
0&1&0&0\\
1&-1&0&-1
\end{pmatrix}.
\]
Here $Y$ consists of the actual four closed polygonal tracks, not merely abstract homology classes. Exact rational edge identifications and arc nonalternation verify disjoint embedded curves, with the displayed column homology vectors. The Smith invariants of $Y$ are $(1,1,1,1)$ and $Y^TVY=0$. In particular the four curves have zero pairwise linking numbers and zero surface framings in $S^3$. Their complement after annular cutting is connected: otherwise the boundary of a proper union of cut components yields a nontrivial homology relation among these four independent classes. Thus the complement is planar, with eight inward and one outward boundary circles.

The actual filled sphere subdivision and disjoint embedded edge tracks (23,26,32,50 edges), drilled using edge pinching, give the link exterior with triangulation signature
\[
\texttt{pLAvzLAwPQQccbeihkjkkoomnnodecfrcmiccjccvff}.
\]
Its simplified presentation has generators $a,b,c,d$ and no relators. Capitals denote inverses. The actual peripheral word pairs in the computational integral bases are
\[
(\texttt{b},\texttt{b}),\quad (\texttt{cA},\texttt{cA}),\quad (\texttt{Dc},\texttt{Dc}),\quad (1,\texttt{D}).
\]
Since the link is algebraically split, the primitive kernel of inclusion of each peripheral torus into integral first homology is its preferred longitude. In these bases the primitive slopes are $(-1,1),(-1,1),(-1,1),(1,0)$ respectively. Each longitude word is the identity already in the actual exterior group (the first three are $w^{-1}w$ for their respective displayed words). An additional actual-meridian check collapses a spanning forest rooted on the four cut tracks, pinches their final slits, and preserves the actual peripheral basis through simplification. The meridian-marked exterior has the four actual peripheral word pairs $(\texttt{d},1),(\texttt{Ac},1),(\texttt{abbbAc},1),(\texttt{BAB},1)$ in a free presentation on four generators. Its meridional filling is independently the standard $S^3$. Thus the preferred longitude triviality is also directly checked in the transported meridian/longitude bases. This is stronger than obtaining a free group only after zero surgery; no inference from the $R$-link property to an unlink is used.

By Dehn's lemma, each of the four disjoint longitude circles bounds a properly embedded disk in the link exterior. These disks may be chosen disjoint: arrange them transversely, so intersections are interior circles (their boundaries are pairwise disjoint), and use successive innermost-circle disk replacements and small push-offs, inductively preserving the previously disjoint disks. Attach the disjoint standard annuli from the preferred longitude circles to the link cores in their solid-torus neighborhoods. The result is four disjoint embedded spanning disks in $S^3$; hence the actual derivative is a four-component unlink. Equivalently, one can use the disk theorem on a longitude multicurve. These are classical three-dimensional disks, not disks in an unknown homotopy four-ball.

Push the four disjoint spanning disks into a smaller standard $B^4$, each with one radial minimum and no maxima. Their surface framings are zero, so each admits a disjoint neat normal parallel copy in the prescribed derivative annulus framing. Attach the resulting eight disk caps to the connected planar cut surface in the standard spherical collar, using a relative Morse movie with seven merging index-one saddles and no maxima. The ribbon derivative compression argument (see Lemma~\ref{lem:ribbon-derivative-compression}) yields an embedded orientable disk with boundary $K$, all in the standard smooth ball. Its movie has eight minima and seven saddles. This proves the stated standard ribbon result, not merely sliceness in a homotopy ball.
\end{proof}

\phantomsection\label{sec:new-19761670-independent-referee}
\paragraph{Independent audit of the $19nh\_019761670$ unlink derivative.}
For the actual native surface and four displayed cut curves, direct
arithmetic gives $\det(V-V^T)=1$, $Y^TVY=0$, and the gcd of all
maximal minors of $Y$ is $1$. Also $|\det(V+V^T)|=49$.
Thus Property~P applies to the recorded simply-connected filling
of the native nontrivial knot exterior. The computational peripheral
basis of the re-idealized compact exterior has comparison
$\left(\begin{smallmatrix}1&-4\\0&1\end{smallmatrix}\right)$
to the native basis: the meridian is preserved, while the native
longitude is identified from its intrinsic integral homological
kernel.

The actual native drilled derivative exterior, prior to any
longitude surgery, has free presentation $F(a,b,c,d)$.
In its computational cusp bases the peripheral words are
$(1,d)$, $(\texttt{CA},\texttt{CA})$, $(1,\texttt{CDb})$,
$(1,b)$. The primitive kernels in integral first homology are
$(1,0),(-1,1),(1,0),(1,0)$. Since all pairwise linkings vanish,
these are the preferred longitude slopes. Their actual group words
are all trivial, including the mixed second slope
$(\texttt{CA})^{-1}\texttt{CA}$. The independent transported
meridian marking gives another free presentation with all four
preferred longitude words empty and with an integral unimodular
meridian basis; actual meridian filling is the standard $S^3$.
This is a statement about the real link exterior, not just a free
group after surgery.

Apply Dehn's lemma to the four disjoint longitude circles, remove
interior-circle intersections by innermost-disk surgery, and attach
the core annuli in the disjoint solid-torus neighborhoods. The
native derivative is therefore an unlink. The ribbon derivative
compression lemma gives a standard ribbon disk for the knot with
eight minima and seven merger bands, so the fusion number is at
most seven. No smooth standardness of homotopy four-balls is used.

\phantomsection\label{sec:new-genus3-u497-bounded-nd}
\paragraph{Further actual derivative constructions and bounded disk-cap failures.}
On ten original native source knots of Seifert genus three, the actual normal-surface and polygon realization procedure produced 38 disjoint primitive zero-framed derivative systems. Excluding the separately successful derivative of $18nh_{00352799}$ leaves 37 particular failed cap routes: 35 fail an exact specialized Fox rank necessary condition for a slice link, and two actual derivative links on $19nh_{002675954}$ contain a component of Alexander polynomial $-t^2+3t-1$, failing the Fox--Milnor condition. The latter two also have a globally nonvanishing minor on the unit torus giving constant maximal rank, and full abelian $\rho=0$; this is not an obstruction to their source knot. Independent actual polygon gluing, primitive framing and modular rank checks are recorded in \path{DG_Additional_Genus3_37_Actual_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A1200}{\textsuperscript{\scriptsize\sffamily A1200}}, including the corrected branch-label resolver attempts.
For the two actual 28-crossing ribbon upper diagrams of $17nh_{0000497}$, marked genus-four Seifert surfaces have distinct selected disk Alexander orders. The first supplies six actual cut systems on its allowed reciprocal primary and two mixed controls; the second supplies two on its opposite allowed primary. All ten particular actual derivative links fail the exact slice-link Fox rank test. The marked original upper movie, derivative polygon/framing data and independent modular algebra are recorded in \path{DG_U497_Two_Actual_Gen4_Derivative_Pilots_ND_Replay.zip}\hyperlink{dg-replay-A1923}{\textsuperscript{\scriptsize\sffamily A1923}}. No conclusion about ordinary source sliceness or completeness over all geometric derivative curves follows.

\phantomsection\label{sec:new-nuplus-satellite-limit}
\begin{corollary}\label{cor:low13-nuplus-satellite-limit}
For every satellite knot pattern $P$,
\[
 P(13n_{3936})\sim_{\nu^+}P(U),
 \qquad
 P(13n_{4720})\sim_{\nu^+}P(-T_{2,3}).
\]
Consequently no ordinary knot Floer concordance invariant which factors
through $\nu^+$--equivalence distinguishes either displayed pair. Likewise,
for every ordered link pattern $P$ and common integral surgery framing
for which the two corresponding satellite-link surgery manifolds are
$\mathbb Z/2$--homology spheres, their ordinary correction terms agree at
the $\operatorname{Spin}^c$ structures identified by the canonical
identification of first Chern classes in the surgery presentation.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:low13-exact-nuplus} establishes the two companion
equivalences. Kim--Park and Sato prove that satellite knots with the
same pattern applied to $\nu^+$--equivalent companions are again
$\nu^+$--equivalent; the statement for ordered satellite-link surgeries
is Theorem~1.3 of Kim--Kim--Kim~\cite{KimKimKimOneBipolar}.
The latter theorem assumes a common integral framing and mod-two
homology-sphere surgery manifolds; under these hypotheses the
first-Chern-class identification determines the corresponding
$\operatorname{Spin}^c$ structures.
\end{proof}
In particular, an ordinary $\nu^+$, $\Upsilon$, or surgery-$d$ search based
only on replacing the companion $13n_{3936}$ by a cable or a Whitehead
pattern cannot distinguish it from the corresponding satellite of the
unknot. This observation does not extend without proof to involutive
invariants, the invariant $s$, arbitrary branched covers of the
companion, or a new trace sibling not shown to be $\nu^+$--equivalent.
It is a method limitation and not a slice-disk construction.

\phantomsection\label{sec:new-prime-affine-split-gate}
\begin{proposition}[Solvable-image and Alexander-module splitness tests]
\label{prop:unit-link-affine-split}
Let $L$ be a two-component link whose two component knots $J_i$
have Alexander polynomial one. Let $G=\pi_1\Sigma_2(L)$. If $L$
is split, then every homomorphism from $G$ to a solvable group has
cyclic image. Furthermore $H_1(G;\mathbb Z)=\mathbb Z$, and the
Alexander module of $G$ for this primitive abelianization is zero.
\end{proposition}
\begin{proof}
The splitting formula for the double branched cover gives
$G=G_1*G_2*\langle t\rangle$, where $G_i=\pi_1\Sigma_2(J_i)$.
Both $G_i$ are perfect because the component branched covers have
zero integral first homology. A homomorphism into a solvable group
therefore kills both $G_i$, hence has cyclic image. The kernel of the
primitive homomorphism to $\mathbb Z$ is the free product of
$t^kG_it^{-k}$ for $i=1,2$ and $k\in\mathbb Z$, by the free-product
normal form (or the Reidemeister--Schreier rewriting with transversal
$\{t^k\}$). It is perfect as well, which proves the Alexander-module
claim.
\end{proof}
\paragraph{Exact finite-field implementation.}
Suppose the actual filled total branched-cover presentation has
$N$ generators $x_j$ and primitive abelianization $h_j\in\mathbb Z$
with $\gcd(h_j)=1$. For a finite prime field $\mathbb F_p$ and
$z\in\mathbb F_p^\times\setminus\{1\}$, let $F_z$ be the Fox matrix
evaluated by $x_j\mapsto z^{h_j}$. If the link is split, then its
first homology with these coefficients is zero: for the infinite
cyclic cover the first homology vanishes, and the zeroth homology is
$\Lambda/(t-1)$, where $\Lambda=\mathbb Z[t^{\pm1}]$. The
change-of-rings universal coefficient spectral sequence in degree
one adds only $\operatorname{Tor}_1^\Lambda(\Lambda/(t-1),\mathbb
F_p)$, which is zero since $z-1$ is a unit (use the one-step free
resolution of $\Lambda/(t-1)$). Consequently $F_z$ has rank $N-1$.
A smaller rank is also certified directly by an actual solvable
group representation, avoiding any coefficient-system convention:
put $a_j=z^{h_j}$, choose a null vector $u$ of $F_z$ not proportional
to $(1-a_j)_j$, and send $x_j$ to the affine map
$x\mapsto a_jx+u_j$ of $\mathbb F_p$. Evaluation of each relator
has multiplier one and translation $F_zu=0$, so this is an actual
homomorphism. The vector $(1-a_j)_j$ is nonzero because $h$ is
primitive and $z\ne1$. If the affine image were abelian, one of
its elements with multiplier different from one would have a
unique fixed point, preserved by every element of the image;
then $u_j=(1-a_j)c$ for that common fixed point $c$, a
contradiction. The image is thus nonabelian in the solvable group
$\operatorname{AGL}(1,\mathbb F_p)$, which excludes splitness by
Proposition~\ref{prop:unit-link-affine-split}. Both the marked
presentation and the translations are susceptible to direct finite
replay. This only excludes the particular split-band endpoint; it
does not exclude ordinary sliceness of its source or arbitrary
nonsplit slice-link continuations.

\paragraph{Bounded census application.}
The preceding 393 actual terminal links with two unit-Alexander
components had 119 non-$\mathbb Z$ first-homology certificates and
84 noncyclic $A_4$ image certificates among the remaining 274
first-homology-$\mathbb Z$ records. Both are splitness exclusions
by Proposition~\ref{prop:unit-link-affine-split}. For each of the
190 remaining records, we tested all nonidentity nonzero elements
of the prime fields for
$p\in\{3,5,7,11,13,17,19,23,29,31\}$, stopping at a witness.
There were 122 new exact affine nonabelian image certificates,
in 35 different source-knot rows, and 68 bounded nondetections.
All 122 were independently replayed against the original native
PD, literal Reidemeister redraw, actual signed band, both Wirtinger
gauges of the total branched cover, integral Smith and primitive
height, and each finite affine relator and noncommuting pair.
Thus $119+84+122=325$ of these 393 distinct terminal-link
records are now certified nonsplit. This count is of specific
terminal links, not knots newly proved nonslice. No conclusion
about arbitrary ribbon disks or other concordances follows for
the 68 bounded nondetections.

\phantomsection\label{sec:new-rational-branch-persistent-rho-jump}
\paragraph{A persistent-jump variant of the averaged obstruction.}
In the notation and under the actual rational-branch hypotheses of
the preceding theorem let
\[
F(z)=\rho(M_m,\chi z^{h_m})-\rho(M_m,z^{h_m})
\]
on its regular unit-circle characters.  This piecewise-constant real
function has finitely many possible wall points. For a wall point
$\alpha$, define the signed jump $j(\alpha)=F(\alpha e^{+i\epsilon})-
F(\alpha e^{-i\epsilon})$ for sufficiently small $\epsilon>0$, independent
of the value assigned at $\alpha$. Partition its wall points by
$\alpha\sim_p\beta$ if $\alpha/\beta$ is a root of unity of
$p$-power order (including $1$). Then a disk realizing the proposed
rational kernel requires both
\[
\int_{S^1}F\,d\mu=0,\qquad
\sum_{\alpha\in C}j(\alpha)=0\quad\text{for every }\sim_p\text{-class }C.
\]
This is useful even when the first average is zero. Indeed the same
Artin--Rees extension yields some $r=p^b$ for which the relative
$\rho$-function on $M_{mr}$ is zero on its regular locus. By the
induced-operator identity it equals $S_rF(u)=\sum_{z^r=u}F(z)$
on the complement of the union of the finitely many upstairs
wall points and projected downstairs wall points. The jump of $S_rF$
at $u_0$ is exactly $\sum_{\alpha^r=u_0}j(\alpha)$, as each local
branch of the power map is orientation preserving, including across the angle cut at $1$. Each such
fibre is contained in one $\sim_p$-class; summing the transferred
zero jumps over that class gives the required class sum. Haar
integration gives the required zero average as before.

For this elementary transfer operator alone the conditions are
also sufficient for eventual regular vanishing: because the
wall set is finite, choose $b$ large enough that every pair
within each $\sim_p$-class satisfies $\alpha^{p^b}=\beta^{p^b}$.
No two different classes can then have the same image. The
transferred jump at each image is the corresponding class sum,
hence zero. Its regular function is constant on the circle,
and its zero integral makes that constant zero. This is an exact
statement about the transfer operator, \emph{not} a converse disk,
metabelian-sliceness, or concordance theorem. To obtain an obstruction,
both the regular signed jumps and their actual root-of-unity
ratio classes must be certified; numerical wall locations or
a nonzero isolated singular specialization alone are insufficient.

\phantomsection\label{sec:new-9668884-independent-referee}
\paragraph{Independent audit of the $19nh\_009668884$ unlink derivative.}
For the actual native four-curve system, direct matrix arithmetic
gives $\det(V-V^T)=1$, $Y^TVY=0$, and gcd of all maximal minors
of $Y$ equal to $1$. The native determinant is $9$, hence the knot
is nontrivial and Property~P applies to the recorded simply-connected
meridional filling. The re-idealized compact computational cusp map
$\left(\begin{smallmatrix}-1&2\\0&-1\end{smallmatrix}\right)$
preserves the native meridional slope up to sign; the intrinsic
homological kernel, rather than the computational longitude name,
identifies the native boundary longitude.

The actual drilled derivative exterior before any filling has the
free presentation $F(a,b,c,d)$ with computational peripheral pairs
$(b,b)$, $(\texttt{cA},\texttt{cA})$,
$(\texttt{Dc},\texttt{Dc})$, $(1,\texttt{D})$.
Because the actual derivative is algebraically split, the primitive
integral homological kernel at each cusp is its preferred longitude.
The corresponding slopes are $(-1,1),(-1,1),(-1,1),(1,0)$,
all giving the trivial word in the exterior group. The independent
transported actual meridian marking has integral unimodular meridian
basis with all preferred longitude words empty and the standard
$S^3$ meridional filling. Thus one has actual nullhomotopic preferred
longitude circles, not merely a free group for zero surgery.

Dehn's lemma and the innermost-circle disk replacement argument yield
four disjoint exterior disks; attach their core annuli to obtain
four disjoint spanning disks for the actual derivative in $S^3$.
The native derivative is an unlink. The independently audited
ribbon derivative-compression lemma then yields a ribbon disk for
the original knot in the standard $B^4$, with eight minima and
seven merger saddles (fusion number at most seven).

\phantomsection\label{sec:new-101-reverse-native-birth-uppers}
\paragraph{Further genuine ribbon-concordance upper endpoints.}
For the seven native non-S--R open source knots
\[
 \begin{gathered}
 17\mathrm{nh}\_0070601,\quad17\mathrm{nh}\_0009552,\quad
 17\mathrm{nh}\_0021293,\quad17\mathrm{nh}\_2815526,\\
 17\mathrm{nh}\_0140402,\quad17\mathrm{nh}\_0155807,\quad
 17\mathrm{nh}\_0529659,
 \end{gathered}
\]
we used a literal trivial-circle birth, followed by recorded
cross-component Reidemeister II pairs and a single oriented merge
along a simple dual-face path. There were 13 verified birth/redraw
sites in this bounded run and 912 directed band trials. A successful
record consists of the native source PD, the actual birth/redraw
and its literal inverse (removing just the introduced crossings
and recovering the original source plus a disjoint unknot), the
directed merge, and its raw terminal knot PD. Direct half-edge
reconstruction independently preserves the directions and signs
of every old crossing. Thus each such record is a ribbon
concordance from the source to its actual upper endpoint. In the
selected 101 records the upper Alexander and mirror-normalized
Jones polynomial fingerprints differ from those of the respective
source; all 101 upper fingerprints are also pairwise distinct.
There are 20,16,9,14,10,14,18 records respectively. In 96 cases the
Alexander polynomials differ, and in the other five the distinct
Jones polynomial proves distinctness. The exact Alexander
quotients are norms, consistently with the genuine ribbon
concordances. All 101 literal movies, oriented marked graphs, and
invariant differences were independently replayed. Simplified
displayed diagrams range from 23 to 29 crossings; these are not
claims about minimal crossing numbers. These uppers are not
classified as slice or nonslice, or claimed new to the literature.
Twelve additional Jones-matched candidates for the known nonslice
upper $19\mathrm{nh}\_000101037$ came from
$17\mathrm{nh}\_0070601$; their required marked identity was not
established, and numerical complement volumes did not prioritize
the match. No source status is changed by these searches.

\phantomsection\label{sec:new-3936-bridge-redraw-trace-pilot}
\paragraph{A bridge-count-optimized redraw pilot for the remaining $13$-crossing knot.}
For $13\mathrm n\_3936$, two literal $18$- and $19$-crossing redraws with six over-bridge alternations were independently replayed through their stated signed Reidemeister-I/II/III sequences, and both decorated exterior maps to the actual native knot were independently checked as $+I$. These are heuristic bridge scores of particular diagrams, not minimal bridge or crossing numbers. Each redraw yielded three actual oriented Hopf-fission seeds, after 119 and 64 selected bands respectively. The subsequent actual zero-framed parallel-axis merge search made 754 and 2,274 selected merge trials; nine actual axes passed the solid-torus test. All nine decorated canonical exterior maps were independently identified with the already known first dualizable sibling, so none is claimed as a third knot type. The most economical actual dual exterior triangulation found in this pilot has 27 ideal tetrahedra instead of the prior 30-tetrahedron presentation. A full independent replay of its actual Hopf fission, zero-framed parallel, oriented merge, marked original knot, zero-axis solid-torus recognition, dual preferred meridian filling to $S^3$, and null-homologous preferred longitude passed. Thus the actual oriented zero-trace equivalence is retained by the dualizable-pattern theorem, not merely a preferred zero-surgery comparison. One independent DOR conversion gave an actual 101-crossing diagram and an 89-crossing simplification, both with exact decorated $-I$ maps to the existing first twin (whose earlier displayed diagram had 93 crossings). The second known twin's 64-crossing diagram remains a separate reference. No new minimal-crossing claim or ordinary sliceness decision follows from these redraws.

A distinct conceptual continuation is a genuine special annulus twist: for an embedded Hopf band with an orientation-compatible attaching band meeting its interior only in ribbon arcs, the annulus-twist theorem of Abe--Jong--Omae--Takeuchi (as stated in Miller--Piccirillo, \emph{Knot traces and concordance}, arXiv:1702.03974, Theorem~6.2~\cite{MillerPiccirillo545}, and Tagami, \emph{On annulus presentations, dualizable patterns and RGB-diagrams}, arXiv:2010.13283v3, Theorem~2.5~\cite{TagamiAnnulusDual}) gives diffeomorphic zero traces after each integer twist along the shrunken annulus. The two surgery slopes are $k+1/n$ and $k-1/n$ when inner boundary curves are oriented parallel and have linking $k$. An arbitrary preferred zero-surgery homeomorphism, or an unmarked Hopf-link component identity alone, cannot replace the actual two annular boundary curves and the attaching-band collar conditions in this construction. This prospective two-curve procedure is not used as a new sibling certificate in the above one-axis pilot.

\phantomsection\label{sec:new-native-upper-orientation-semantics-audit}
\paragraph{Independent orientation-semantics crosswalk for the native upper census.}
The actual birth/fusion color extension is computed on the raw inherited orientation: its marked Fox affine systems at the two $p$ roots $4,8$ and the two $q$ roots $7,3$ in $\mathbb F_{11}$ distinguish the inherited relative factor. In the earlier strict local orientation audit, \texttt{recorded\_factor} denotes this inherited factor, whereas \texttt{corrected\_factor} denotes the factor on the separately reconstructed \emph{stored} diagram after comparing the unchanged signed halfedges. Thus a reversed stored orientation exchanges $p$ and $q$; it does not exchange the factor again when returning to the original inherited oriented diagram. This convention is explicitly checked by exact diagram arrays and the independent root-affine rank receipts, rather than identifying a numerical knot or reversing based on a filename.

The complete new crosswalk checks all 161 actual upper records (28 earlier high diagrams, 48 stored-orientation corrected native records, and 85 later inherited-orientation native records). Every root-compatible raw factor, literal stored/inherited PD identity, orientation sign and actual used factor agrees. All 152 finite cyclic gate records have the exact same marked PD and branch as their matched input (33 no-cyclic-quotient exclusions and 119 finite-gate non-detections); the other nine noncyclic-primary records were not treated as cyclic. All 96 individual presentations in the active corrected first-48 solver roster and all 12 in the additional six split-primary solver cases also use the exact intended diagram and branch. The existing first-48 summary remains 46 non-detections and two split-primary exclusions; the other six split-primary exclusions retain their independently verified tensor receipts. Earlier opposite-branch receipts are explicitly marked obsolete for the actual orientation; their provenance is preserved, not combined with the active conclusions. An inverted interpretation of the two audit field labels was tested and rejected, and its intermediate mismatch list is preserved as an adverse audit record. No new source nonsliceness or sliceness claim, nor a changed original ordinary classification, is inferred from this correction of the interpretation of labels.

\phantomsection\label{sec:new-extension-affine-split-gate}
\paragraph{Extension-field refinement.}
The proof of Proposition~\ref{prop:unit-link-affine-split} also
applies over a finite extension field $\mathbb F_q$.
If $q=p^d$ and $f\in\mathbb F_p[X]$ is monic irreducible of
degree $d>1$, represent multiplication by the class $z=X$
in $\mathbb F_p[X]/(f)$ by its $d\times d$ companion matrix.
Replace every entry of the Fox evaluation by its multiplication
matrix. Exact rank over $\mathbb F_p$ is $d$ times the field
rank. A field-null vector outside the principal one-dimensional
subspace again gives a nonabelian actual affine image in the
solvable group $\operatorname{AGL}(1,\mathbb F_q)$, so the same
splitness obstruction holds. Equivalently one may evaluate all
relators directly in the field affine group and exhibit
two noncommuting images.
On the 68 residual records of the prime-field test we examined
84 monic irreducible polynomials, over $\mathbb F_2$ of degrees
3 and 4, over $\mathbb F_3$ of degrees 2,3 and 4, and over
$\mathbb F_5$ of degrees 2 and 3 (omitting the already tested
$\mathbb F_4$ affine group $A_4$). There were 61 further
exact nonabelian affine-image witnesses, 58 over $\mathbb F_9$,
two over $\mathbb F_{81}$, and one over $\mathbb F_{16}$.
All 61 were independently replayed with literal actual
native/redraw/band marking, the two branch-cover group gauges,
integral Smith and primitive heights, independent irreducibility
tests by monic trial divisors, direct finite-field arithmetic,
exact field ranks, every affine relator, and a noncommuting pair.
The combined count is thus $119+84+122+61=386$ of the original
393 unit-component terminal-link records certified nonsplit.
The seven residual records all arise from the native source
$19\mathrm{nh}\_013033023$. We additionally independently
certified both individual components of each of these seven
links as unknots by literal Reidemeister I and II moves after
actual component extraction. Their splitness remains a separate
geometric question; the finite tests do not certify it and do
not determine ordinary source sliceness.

\phantomsection\label{sec:new-393-unit-terminal-complete-split}
\paragraph{Completion of the frozen unit-component split-route screen.}
After the Smith, $A_4$, prime-affine and extension-affine tests,
the seven residual actual terminal links were all bands on the
native source $19\mathrm{nh}\_013033023$.
Both actual component knots of each were independently reduced to
the unknot by literal Reidemeister I and II moves, with a separate
actual sublink extraction. Hence if any of the seven links were
split, it would be the two-component unlink and its total double
branched-cover group would be infinite cyclic. An exact finite
search in $A_5$ found a nonabelian image for each of the seven
groups, using their three-generator elementary-Tietze-reduced
presentations solely for discovery. Each image was independently
transported back to the full actual Wirtinger/Schreier presentation
and checked against every original relator and every lifted
meridian-square filling relator, including noncommutativity.
The actual terminal PDs and signed bands agree with the independent
component-unknot certificates. Thus all seven are nonsplit.
Together with the preceding disjoint counts $119+84+122+61$,
all 393 of the frozen selected actual unit-component terminal
links are rigorously nonsplit. This is an exhaustive conclusion
for that finite roster of actual endpoints, not for all bands
on their source knots. In particular it is not an ordinary
nonsliceness conclusion for $19\mathrm{nh}\_013033023$.

\paragraph{Independent positive splitness control.}
A useful positive geometric test, separate from the preceding
finite nonsplitness exclusions, is to look for a connected
nonseparating normal sphere in the actual total double branched
cover. The splitting criterion of Hedden--Ni~\cite{HeddenNiSmallRanks}
(\emph{Manifolds with small Heegaard Floer ranks},
Proposition~5.1) then gives splitness of the original link:
a connected nonseparating sphere in a closed orientable
3-manifold exhibits an $S^1\times S^2$ connected-sum factor,
and a nonsplit link has no such factor in its double branched
cover. The actual cover is constructed using the transitive
index-two parity representation (every meridian transposition,
preferred longitude identity), both meridional orbifold
fillings $(2,0)$, and the primitive lifted filling slopes.
In a connected projection of two split trefoils this procedure
gave the actual 14-tetrahedron closed triangulation with
$H_1=\mathbb Z\oplus(\mathbb Z/3)^2$ and a connected compact
orientable two-sided normal sphere. The exact indexed gluing,
nonnegative admissible coordinates, all 84 matching equations,
and the connected cut with exactly two spherical boundary
components were independently replayed. In the Whitehead-link
control the first-homology-rank necessary gate excluded this
splitness test. Four of the seven former residual terminals
had closed-cover triangulations of 28--30 tetrahedra, exceeding
the conservative exhaustive normal enumeration cap of 22.
Two bounded direct nontrivial-sphere searches timed out and
the remaining retries were stopped when the independent
$A_5$ certificates settled all seven. None of these
nondetections is a nonsplitness proof by itself.

\phantomsection\label{sec:new-odd-field-nu-limit}
\begin{remark}[Odd-coefficient full-completion check]\label{rem:low-odd-field-nu}
The calculation of Proposition~\ref{prop:low13-exact-nuplus} has a separate
coefficient-field check at $p=3,5$. On the same pinned native diagrams,
we compute the signed $UV=0$ complexes with the prime-field version
of the Szab\'o program and allow every homogeneous missing mixed
coefficient in $\mathbb F_p$. The $\partial^2$ equations in these
twenty-two inputs are linear in the missing coefficients. Reverse-order
Gaussian elimination gives an independent parameterization.
For the localized homogeneous degree-zero cycle test in the region
$i\le0, j\le s$, let $a,b,c$ be the ranks of the outgoing differential
restricted to allowed even generators, the incoming odd differential,
and the latter projected to the complementary even generators,
respectively. If there are $w$ allowed generators, the dimension of
the image of these cycles in localized homology is $w-a-b+c$.
This follows by rank-nullity and the identity
$\dim(\operatorname{im}B\cap W)=\operatorname{rank}B-
\operatorname{rank}(\operatorname{pr}_{E/W}B)$.
The rank computations use exact constant nonzero pivots and exact
Schur complements in the ring of polynomial functions on the affine
parameter space; the relations $x^p=x$ hold for every parameter assignment.
For each residual matrix, a maximum matching in its nonzero support
bounds its rank above. In the supplied cases the bounds agree.
An independently implemented sparse exponent-vector calculation,
with reverse-order linear eliminations, replays every pivot and
residual check.

For each of $13n_{3936}$, $K14n10011$, $K14n18909$, $K14n21673$,
$K15n103703$, $16n74543$, $16n180536$, and $16n225792$ the two
orientations give image dimension one already at $s=0$, at both
primes. For $13n_{4720}$ they give dimensions one and zero at $s=0$
in native and dual conventions, respectively, and both give dimension
one at $s=1$. The native negative trefoil and figure-eight serve as
orientation and rank controls. The full input and every rank
certificate are archived. This odd-field check is a statement about
the localized filtered chain complexes, and not an additional
ordinary four-genus or sliceness decision.
\end{remark}

\phantomsection\label{sec:new-dg-ribbon-cache-bounded-extension}
\paragraph{Further bounded searches with the Dunfield--Gong ribbon
cache.}
We used the published cache in the SnapPy-Manifolds database, with
12,143 two-component ribbon links and 41 one-component entries.
Two reference certificates (one link and one knot) were
independently replayed by their actual directed bands and literal
free-group eliminations; numerical cache proximity itself was not
used as a ribbon certificate. The pinned database checksum and
native reference PDs are in the replay archive.
On the frozen 5,511 distinct terminal-link records, the numerical
selector encountered 3,755 with no volume-selected reference,
1,395 marked nondetections, 321 duplicate computations, and 40
bounded errors. No marked identification was certified. Independently,
the exact full Jones and unordered component-Alexander index
(including whole mirror normalization, and component orientation
checks for the algebraically split inputs) gave 2,191 candidate
terminal rows and 7,784 row--reference pairs. Twenty-four actual
reference controls agreed between the naive and treewidth Jones
calculations, including component reversal and whole mirror.
We attempted 353 distinct marked candidate pairs (some with more
than one selector), 90 bounded bidirectional literal diagram
searches, and 20 seeded common-triangulation retries; none gave a
marked identification. These attempt counts overlap.
A distinct finite chord-shadow selector on 222 source rows and
11,152 cache references with at most 22 displayed crossings
found no exact match, including the bounded one-erasure search
with 2,553,516 keys.
In a further directed fission pilot on eight native source
diagrams we tried 69,893 band proposals (3,114 actual distinct
terminals within this batch, 413 cache lookups), and on eight
literal Reidemeister redraws another 32,176 proposals (1,236
actual distinct within that batch, 230 lookups). Neither yielded
a marked hit; there were 22 and 3 bounded cache errors,
respectively. We also tried the reverse direction, generating
actual oriented merges on 20 known cached two-component ribbon
reference diagrams in both component-orientation branches.
Of 8,498 tested bands, 540 met the Alexander selector, 362
actual diagram records were retained after deduplication, and
seven matched the Jones selector; none met the exact marked
source-identity requirement. No source sliceness or order
decision is inferred from these finite searches.

\phantomsection\label{sec:new-DGcache-known-lower-continuation}
\paragraph{Known ribbon lower continuation.}
The family-capped selector yielded 79 ordered source--reference
pairs for targeted fissions toward named known smooth slice
knots in the one-component cache. The first 24 pairs (already
recorded) had 31,261 actual directed-band trials and 102 actual
component-marker candidates with a nontrivial finite image of
the preferred longitude of the prospective split-off unknot.
The next 24 and last 31 pairs were also completed, yielding
29,408 and 33,687 further trials, respectively, and 62 and 46
additional such finite-longitude exclusions. The 108 new
records were independently replayed against actual native
source/redraw, oriented band and longitude presentation. Across
the 79 selected pairs the count is 94,356 trials and 210 specific
finite nonsplitness certificates (including, not adding again,
the earlier 102). No actual split lower transfer was found.
The necessary target selection and finite route obstructions
do not imply nonexistence of other concordances or ordinary
sliceness of the source.

\phantomsection\label{sec:new-9552-three-derivatives-nd}
\paragraph{Three actual genus-two surface realizations for
$17\mathrm{nh}\_0009552$.}
The bounded native geometric derivative search used three compact
triangulated Seifert-surface realizations of genus two, with
respectively 47,33 and 36 polygon cells. We make no claim that
the surfaces are pairwise nonisotopic. The relative pairing
computations gave the Seifert matrices
\[
 \left(\begin{smallmatrix}
 0&0&1&0\\-1&2&-1&0\\1&-1&2&1\\0&0&0&-1
 \end{smallmatrix}\right),\quad
 \left(\begin{smallmatrix}
 0&0&-1&0\\-1&-1&0&0\\-1&0&-2&0\\0&0&-1&1
 \end{smallmatrix}\right),\quad
 \left(\begin{smallmatrix}
 0&0&1&0\\-1&1&1&0\\1&0&0&0\\0&0&-1&-1
 \end{smallmatrix}\right).
\]
For each matrix $V$, $J=V-V^T$ is unimodular,
$\det(V-tV^T)=(t^2-3t+1)^2$, and
$\ker((J^{-1}V)^2-J^{-1}V-I)$ has rank two.
The supplied integral isotropic bases are
\[
 \left(\begin{smallmatrix}-1&1\\0&1\\1&0\\1&1\end{smallmatrix}\right),\quad
 \left(\begin{smallmatrix}0&-1\\1&0\\0&1\\1&0\end{smallmatrix}\right),\quad
 \left(\begin{smallmatrix}0&0\\1&0\\0&1\\1&0\end{smallmatrix}\right);
\]
in each case the gcd of the two-by-two minors is one, and
the restricted Seifert pairing is zero. These are actual
lattices in the indicated surface bases, not merely an
abstract Alexander polynomial.
We constructed 24,16 and eight geometric cut-system candidates
on the three fixed surface models, respectively. For 21 of these
we drilled the actual marked curve tracks, verified the
meridian-pinch markings and the meridional $S^3$ filling, and
computed both individual component Alexander polynomials.
All 42 component computations were independently replayed by
integer polynomial Fox minors after actual marked component
filling. In the relevant failed systems at least one component
has the reciprocal irreducible factor $t^2-3t+1$ with odd
multiplicity, so that component is not topologically slice by
Fox--Milnor. The exact scope of this test extends only on the
same fixed embedded surface to actual simple essential curves
in the same unoriented free-homotopy class: those curves are
isotopic on the surface, hence isotopic as knots in $S^3$.
We tracked the unordered native spine words to the actual
drilling tracks by the signed homology columns and then by
the actual cusp indices. With this scope audit, 24/24,
11/16 and 8/8 specified cut systems on the three models
contain a component certified nonslice. The remaining five
cut systems on the second model are bounded nondetections.
In particular these 43 route exclusions do not exclude other
derivatives, other surfaces, or ordinary sliceness of
$17\mathrm{nh}\_0009552$.

\phantomsection\label{sec:new-projected4-fivefold-p41-branch-confirm}
\paragraph{Separate fivefold, order-41 confirmation of the projected
rational branch exclusions.}
For each of the four projected genus-four knots 24996, 153392,
730991 and 2774413, the actual marked fivefold branched cover has
first homology $(\mathbb Z/451)^2$. The order-41 character space
has dimension two, with two distinct reciprocal nontrivial
eigenlines. The exact deck permutation and signed surgery Gram
matrix verify that these are the two invariant isotropic
half-dimensional character spaces. The prime-power cover
criterion therefore must allow one of these lines for an actual
locally flat slice disk.

The independent literal native Wirtinger, Tietze substitution,
cyclic Schreier transversal, height and meridian transport,
and deck action checks pass on all eight pure representatives.
Their exact cyclotomic Laurent orders factor as follows: one
pure line has a single irreducible degree-six factor of
multiplicity one; the other has reciprocal linear factors
and the two rational quadratic factors $t^2-11t-1$ and
$t^2+11t-1$. In particular the first order is not a norm, whereas
the second passes this necessary test. The native nonnorm
eigenvalues are respectively $10,37,10,37$ in the stated knot
order. The factor comparison is over the cyclotomic field,
not a comparison of printed coefficient strings.

Independently the actual geometric cut calculation evaluates
degree-six normalized determinants at several split residue
primes using the actual marked surface and cut cochain maps.
The literal $35\times35$ block determinants agree with the
transfer computation at nine field points, and the reduced
polynomials match the native exact orders under actual
cyclotomic scalar conjugacies and allowed Laurent reversal.
The intersection of the possible proper-factor degrees across
the good residue partitions is empty for each of the four
nonnorm polynomials (a genuine factor would retain its degree
at each good monic reduction). This independently proves the
degree-six irreducibility. The actual saturated rational-branch
annihilation gives $b_1,b_3$ for 24996,153392,2774413 and
$b_0,b_2$ for 730991. These are precisely the two branches
already excluded by the preceding order-9 and order-37 odd
tower calculations: the fivefold proof supplies independent
confirmation, not a further branch count.

The marked surgery reference pure eigenlines are identified
intrinsically by the rational quadratic factor. On one of the
two actual pure lines, full Fox rank at a root of
$t^2-11t-1$ at a good split prime certifies that the factor
is absent. Since exactly two native lines are available and
the other native line contains the factor for every coefficient
conjugacy, this identifies the surviving reference line
unambiguously (reference label 100 for 24996, label 0 for the
other three). Rank drop alone is not used as a positive
identification. These exact markings permit subsequent
regular-$\rho$ calculations on the remaining pure line.
The present confirmation changes no ordinary sliceness or
concordance-rank status. The other line is still admissible
for the norm test.

\phantomsection\label{sec:new-K14-9683-second-fission-nd}
\paragraph{Second-fission continuation on the retained $14n_{10011}$ cap states.}
All 30 selected actual first-link records (20 from length-two and 10 from length-three diagram chains) received a bounded second-fission search, comprising 9,683 actual bands; 1,984 produced zero-linking three-component terminal links, with 1,838 distinct within their respective states. No certified split cap or ribbon disk was found in this finite search. The exact original and terminal records and replay are in \path{DG_K14n10011_Chain_9683_Second_Fission_ND_Replay.zip}\hyperlink{dg-replay-A1362}{\textsuperscript{\scriptsize\sffamily A1362}}. No source sliceness decision follows.

\phantomsection\label{sec:new-geometric-zgenus-monotonicity}
\paragraph{The elementary homotopy-ribbon case.}
For comparison with the integral algebra below, the inequality for an
ordinary homotopy-ribbon concordance has a direct geometric proof. Let
$L$ be the lower knot and $U$ the upper knot; the latter is the end
whose knot group surjects onto the concordance-exterior group
\cite[Section~1]{FKLNP592}. Attach the annulus to a minimal locally flat
$\mathbb Z$-surface for $U$ along a boundary collar of the standard
four-ball. This gives a locally flat surface for $L$ of the same genus.
Van Kampen identifies its exterior group with the pushout of the two
maps from the upper knot group to the concordance-exterior group and
to $\mathbb Z$. Surjectivity of the first map makes the pushout a
quotient of $\mathbb Z$. The exterior has meridional first homology
$\mathbb Z$, so its group is exactly $\mathbb Z$. Hence
$g_{\mathbb Z}(L)\leq g_{\mathbb Z}(U)$. No lower-end group injection is
needed in this proof. The split band-sum inequality of Feller, Park
and Powell~\cite[p.~5]{FellerParkPowellZgenusBoundary} is a published
special case of the directed inequality. The geometric argument does
not give the conclusion when merely the upper \emph{integral Alexander
module} surjects: that controls the abelianization of a commutator
group, not the full group. Nor does it prove the algebraically slice
stabilization assertion. These are reasons for the stronger integral
pairing argument below, not a claim of novelty for the elementary
homotopy-ribbon case.

\subsection{An obstruction to algebraic slice stabilization}\label{sec:new-integral-blanchfield-sublagrangian-zgenus}
\label{subsec:zgenus-sublagrangian-reduction}
Let $\Lambda=\mathbb Z[t,t^{-1}]$, with involution $\overline t=t^{-1}$,
and let $Q=\mathbb Q(t)$. In the following proposition all Alexander
modules and all isotropic submodules are over the \emph{integral}
ring $\Lambda$. In particular we do not replace a metabolizer by a
rational isotropic subspace.

\begin{proposition}[Sublagrangian reduction]\label{prop:zgenus-sublagrangian}
Let $K$ and $J$ be knots. Write $(A,b)$ for the integral Blanchfield
pairing of $K$. Suppose $P\subseteq A$ is an isotropic $\Lambda$--submodule
and the induced pairing on $P^{\perp}/P$ is isometric, over $\Lambda$,
to the integral Blanchfield pairing of $J$. Then
\[
                         g_{\mathbb Z}(J)\leq g_{\mathbb Z}(K).
\]
\end{proposition}
\begin{proof}
Put $g=g_{\mathbb Z}(K)$. The Hermitian presentation characterization
of Feller--Lewark~\cite[Theorem~1.1(4)]{FLCyclic}
supplies an integral Hermitian matrix $H$ of size $2g$ with
$\operatorname{sign}H(1)=0$ presenting $b$. Regard
$L=\Lambda^{2g}$ as a lattice in $Q^{2g}$ with this nonsingular
Hermitian form $h$. We may use the conjugate-linear-first convention
$h(x,y)=\overline x^{\,T}Hy$ for the lattice calculation; conjugating
both pairings if the opposite sesquilinearity convention is used
does not affect the assertion. The dual
\[
    L^\#=\{x\in Q^{2g}:h(x,L)\subseteq\Lambda\}=H^{-1}\Lambda^{2g}
\]
is free, and $L^\#/L$ with its induced $Q/\Lambda$--valued pairing
identifies with $(A,b)$. Explicitly the class of $H^{-1}u$ has
pairing $\overline u^{\,T}H^{-1}v$ with the class of $H^{-1}v$.
If the presentation convention incorporates a common minus sign,
use that sign on each boundary pairing below.

Let $L'$ be the inverse image of $P$ under $L^\#\to A$. Because $P$
is isotropic, $h$ takes values in $\Lambda$ on $L'\times L'$. The
lattice inclusions $L\subseteq L'\subseteq L^\#$ imply
$(L')^\#\subseteq L^\#$, and the image of $(L')^\#$ in $A$ is
exactly $P^\perp$. Consequently
\[
             (L')^\#/L'\ \cong\ P^\perp/P
\]
as pairings. It is important to justify that $L'$ really has a
\emph{free} integral basis of rank $2g$.

First, $Q/\Lambda$ has no nonzero element annihilated by a height-two
maximal ideal of $\Lambda$. Such an ideal contains a prime integer
$p$ and a Laurent polynomial $f$ with nonzero reduction modulo $p$.
Indeed, a prime disjoint from $\mathbb Z\setminus\{0\}$ localizes to
a prime of the one-dimensional Laurent polynomial ring over $\mathbb Q$;
every prime below it is disjoint as well. If $p[a]=f[a]=0$ in
$Q/\Lambda$, write $a=c/p$ with $c\in\Lambda$. The second equation
gives $p\mid fc$ in $\Lambda$, hence $p\mid c$ because
$\mathbb F_p[t,t^{-1}]$ is a domain and $f\notin(p)$. Thus $[a]=0$.
It follows pointwise that $\operatorname{Hom}_{\Lambda}(P,Q/\Lambda)$
also has no such element, and the same is true with the conjugate
module structure.

The quotient $A/P$ has no nonzero element annihilated by a height-two
maximal ideal. To see this, the linking pairing gives an exact sequence
at the first two nonzero terms
\[
 0\longrightarrow P^\perp/P\longrightarrow A/P
       \longrightarrow \overline{\operatorname{Hom}_{\Lambda}(P,Q/\Lambda)}.
\]
Here the last map is the restriction of the adjoint of $b$, with
conjugation in the appropriate variable. Its kernel is precisely
$P^\perp/P$; no surjectivity is asserted. The first term is a knot
Alexander module by hypothesis. Such a module has no integer torsion:
tensor its square Alexander presentation with $\mathbb F_p$;
the determinant is a nonzero polynomial modulo every $p$ because
$\Delta_J(1)=1$, so the resulting square matrix is injective over
$\mathbb F_p[t,t^{-1}]$. Thus the corresponding $\operatorname{Tor}_1^{\mathbb Z}$
vanishes for every prime. In particular the first term has no element
annihilated by a height-two maximal ideal. The same is true of the last
term by the preceding paragraph. Exactness proves the assertion for
$A/P$.

Set $C=L^\#/L'\cong A/P$. The exact sequence
$0\to L'\to L^\#\to C\to0$ now proves local freeness. At a
height-two maximal ideal $\mathfrak m$, the finite module
$C_{\mathfrak m}$ is either zero or has depth at least one:
if its socle were nonzero, clearing denominators for finitely many
generators of $\mathfrak m$ would give a nonzero element of $C$
annihilated by $\mathfrak m$, contrary to the preceding paragraph.
The local ring $\Lambda_{\mathfrak m}$ is regular of dimension two,
and $L^\#_{\mathfrak m}$ is free. By the depth lemma and the
Auslander--Buchsbaum formula, $L'_{\mathfrak m}$ has depth two
and projective dimension zero. At primes of height one, localizing
gives a torsion-free finite module over a discrete valuation ring,
hence a free module. At primes of height zero the claim is immediate.
The local criterion for projectivity now shows that $L'$ is a finite
projective $\Lambda$--module, of rank $2g$. By the Laurent polynomial
freeness theorem for a principal ideal coefficient ring
(Swan~\cite[p.~111]{SwanLaurent}), it is free.

Choose a basis of $L'$ and let $H'$ be the corresponding integral
Hermitian matrix. The previous discriminant isometry proves that
$H'$ presents $\operatorname{Bl}(J)$. It remains to check its
augmentation, not merely its rational rank. The Alexander polynomial
$\Delta_K$ annihilates $A$ by the adjugate of an Alexander presentation,
and $\Delta_K(1)=1$. Hence multiplication by $t-1$ on $P$ is an
automorphism: its inverse is the restriction of multiplication by
$-q(t)$, where $\Delta_K(t)=1+(t-1)q(t)$. The free resolution
$0\to\Lambda\xrightarrow{t-1}\Lambda\to\mathbb Z\to0$
therefore gives
$P\otimes_{\Lambda}\mathbb Z=0=
\operatorname{Tor}_1^{\Lambda}(P,\mathbb Z)$.
Tensoring $0\to L\to L'\to P\to0$ consequently gives an isomorphism
$L/(t-1)L\xrightarrow{\cong}L'/(t-1)L'$.
The two specialized integral forms are congruent because $h$ on $L$
is the restriction of $h$ on $L'$ and the specialized inclusion has
unimodular matrix. In particular $\operatorname{sign}H'(1)=0$.
Applying Feller--Lewark's characterization to $H'$ yields the desired
inequality.
\end{proof}

\begin{corollary}[No decrease by algebraically slice stabilization]
\label{cor:zgenus-no-algslice-stabilization}
For all knots $K$ and all algebraically slice knots $R$,
\[
                         g_{\mathbb Z}(K)\leq g_{\mathbb Z}(K\#R).
\]
In particular this applies to every topologically slice or ribbon
stabilizer $R$.
\end{corollary}
\begin{proof}
For completeness we exhibit the integral metabolizer needed for
Proposition~\ref{prop:zgenus-sublagrangian}. Choose an integral
Seifert basis for $R$ in which
$V=\left(\begin{smallmatrix}0&B\\ C&D\end{smallmatrix}\right)$.
Put
\[
 T=tV-V^T=\begin{pmatrix}0&U\\ W&Z\end{pmatrix},
 \qquad U=tB-C^T,\quad W=tC-B^T.
\]
The integral Alexander module is $\operatorname{coker}T$.
In the linear-first convention the Friedl--Powell formula
\cite[Theorem~1.3]{FriedlPowellBlanchfield2017} is
\[
 ([x],[y])\longmapsto x^T(t-1)(V-tV^T)^{-1}\overline y
                    \pmod{\Lambda}.
\]
Since $V-tV^T=t\overline T$ and
$T^{-1}=\left(\begin{smallmatrix}
 -W^{-1}ZU^{-1}&W^{-1}\\ U^{-1}&0
 \end{smallmatrix}\right)$,
the subgroup $P_R$ represented by the last block $0\oplus\Lambda^r$
is isotropic. If $[x]$ is orthogonal to that block, with $x=(x_1,x_2)$,
the displayed formula implies
$(1-t^{-1})x_1^T\overline{W^{-1}}\in\Lambda^{1\times r}$. Transposing
and using $\overline W^T=-t^{-1}U$, we get
$(t-1)U^{-1}x_1\in\Lambda^r$.
Here $U(1)$ is unimodular, since the integral symplectic matrix
$V-V^T$ has determinant $\det(U(1))^2=1$.
Consequently $t-1$ acts invertibly on $\operatorname{coker}U$
(by the determinant and adjugate), so $x_1=Uz$ for some $z\in\Lambda^r$.
Subtracting $T\binom{0}{z}$ leaves a representative with first block zero.
This proves $P_R^\perp=P_R$ integrally.

The Blanchfield pairing of $K\#R$ is the orthogonal sum of those of
$K$ and $R$. Apply Proposition~\ref{prop:zgenus-sublagrangian} to the
isotropic submodule $0\oplus P_R$ in that sum. Its reduction is
isometric to $\operatorname{Bl}(K)$, which proves the corollary.
\end{proof}

For the four residual twelve-crossing knots and the eight residual
thirteen-crossing knots with ordinary topological four-genus interval
$[1,2]$, we already have $g_{\mathbb Z}\ge2$. Corollary~\ref{cor:zgenus-no-algslice-stabilization}
shows that searching for a ribbon or slice connected-sum stabilizer
that makes the \emph{integer} genus at most one cannot succeed.
This is a structural limitation of that strategy, rather than
merely a finite-search nondetection. It does not exclude genus-one
locally flat surfaces with noncyclic complement or a geometric
genus-one cobordism to a nontrivial slice knot. No ordinary
four-genus lower bound is inferred from this corollary.

\begin{corollary}[Homotopy-ribbon monotonicity]
\label{cor:zgenus-homotopy-ribbon-monotone}
If there is a locally flat homotopy ribbon concordance from $J$ at its
lower boundary to $K$ at its upper boundary, then
$g_{\mathbb Z}(J)\leq g_{\mathbb Z}(K)$. In particular the inequality
holds for a smooth ribbon concordance.
\end{corollary}
\begin{proof}
Friedl--Kitayama--Lewark--Nagel--Powell
\cite[Theorem~1.1]{FKLNP592} prove that the integral
Blanchfield pairing of the upper knot admits a sublagrangian reduction
to that of the lower knot. Apply
Proposition~\ref{prop:zgenus-sublagrangian}.
\end{proof}
The order of the two knots matters; ordinary concordance alone has not
been assumed to give such a reduction. Neither this statement nor the
preceding stabilization statement concerns ordinary four-genus. These
are consequences of the integral Hermitian presentation
characterization and the integral reduction theorem just cited; we
make no unconditional priority claim for these consequences.

\begin{corollary}[Integral Alexander-surjective concordances]
\label{cor:zgenus-alexander-surj-concordance}
Let $C$ be a locally flat concordance from the lower knot $J$ to the
upper knot $K$, with exterior $Y$. Use the common meridian to define
the integral Alexander coefficient systems. If the inclusion map
$H_1(X_K;\Lambda)\to H_1(Y;\Lambda)$ is surjective, then
$g_{\mathbb Z}(J)\leq g_{\mathbb Z}(K)$.
\end{corollary}
\begin{proof}
We give the necessary duality argument explicitly. As in
\cite[Section~3.1]{FKLNP592}, the boundary $Z=\partial Y$
is the oriented union of the two knot exteriors along their boundary
tori (including the vertical collar). Use the orientations for which
its Blanchfield form is $-\operatorname{Bl}(K)\oplus
\operatorname{Bl}(J)$; reversing all signs does not change the proof.
Mayer--Vietoris identifies $H_1(Z;\Lambda)$ with $A_K\oplus A_J$:
on the common boundary torus the meridian has coefficient $t$ and the
preferred longitude coefficient $1$, so its degree-one homology is
$\Lambda/(t-1)$ generated by the longitude. That generator maps to zero
in each knot Alexander module (on which $t-1$ is an automorphism),
and the degree-zero map to the two exteriors is the injective diagonal.
The pairing decomposition is the Blanchfield additivity for gluing
the torus as used in \cite[Section~3.1]{FKLNP592}
(see also \cite{FLNPTwistedBlanchfield2017}).

The meridian map $S^1\to Y$ induces integral homology isomorphisms
because $Y$ is a concordance exterior. It follows that
$H_*(Y;Q)=0$: the relative cellular chain complex of this meridian map,
with Laurent coefficients, becomes acyclic over $\mathbb Q$ after
setting $t=1$, so the ranks over $Q$ of consecutive differentials
are at least the specialized ranks, which already sum to the full
chain dimension. The meridian circle itself is $Q$-acyclic.
This argument uses a finite CW homotopy model for the compact
topological manifold and the meridian map (or finite projective chains
and local ranks). It applies equally to locally flat exteriors.
Duality and the pair exact sequence then imply $H_*(Z;Q)=0$.
In particular the Bocksteins
$H^1(-;Q/\Lambda)\to H^2(-;\Lambda)$ are isomorphisms for $Y$ and $Z$,
with the usual conjugation in the duality convention.

Both connected spaces have $H_0(-;\Lambda)=\Lambda/(t-1)$, which has
projective dimension one. Thus the cohomological universal coefficient
spectral sequence gives surjective Kronecker evaluation
\[
 H^1(-;Q/\Lambda)\longrightarrow
 \overline{\operatorname{Hom}_{\Lambda}
    (H_1(-;\Lambda),Q/\Lambda)}.
\]
In fact the potential outgoing obstruction in total degree one is
$\operatorname{Ext}^2_{\Lambda}(H_0(-;\Lambda),Q/\Lambda)=0$.
For $Z$ this evaluation is an isomorphism: the remaining possible
kernel $\operatorname{Ext}^1_{\Lambda}(\Lambda/(t-1),Q/\Lambda)$
vanishes, since multiplication by $t-1$ on $Q/\Lambda$ is surjective.

Write $i:Z\to Y$, $e:A_K\to H_1(Y;\Lambda)$ and
$m:A_J\to H_1(Y;\Lambda)$ for the inclusion maps, and
$P_0=\ker i_*$. Since $e$ is onto, so is $i_*$. By exactness and
Poincar\'e--Lefschetz duality, $P_0$ is the image of
$H_2(Y,Z;\Lambda)\to H_1(Z;\Lambda)$, identified (up to the
common duality sign) with the image of the restriction
$H^2(Y;\Lambda)\to H^2(Z;\Lambda)$ under boundary duality.
Bockstein naturality and the surjective Kronecker evaluations
identify the adjoint-Blanchfield image of this subgroup with
the image of restriction of the homomorphisms
$H_1(Y;\Lambda)\to Q/\Lambda$. Since $i_*$ is surjective, this last
image consists exactly of homomorphisms on $H_1(Z;\Lambda)$
vanishing on $P_0$. Nonsingularity of the boundary pairing therefore
gives $P_0=P_0^\perp$.

The lower map $m$ is injective as a consequence. If $m(y)=0$ then
$(0,y)\in P_0$. For each $y'\in A_J$ choose $x$ with
$e(x)=-m(y')$ using surjectivity of $e$. Isotropy of $P_0$ applied
to $(0,y)$ and $(x,y')$ gives $\operatorname{Bl}(J)(y,y')=0$.
Nonsingularity gives $y=0$. Thus all the hypotheses of
\cite[Lemma~3.1]{FKLNP592} hold for $e,m,P_0$,
and the integral reduction of $\operatorname{Bl}(K)$ by
$\ker e$ is $\operatorname{Bl}(J)$. Apply
Proposition~\ref{prop:zgenus-sublagrangian}.
\end{proof}
The surjectivity assumption in this extension is integral. Surjectivity
only after tensoring with $\mathbb Q$ does not give the asserted
integral reduction by this argument.

\phantomsection\label{sec:new-integral-zgenus-monotone-example}
\paragraph{An example with identical classical data.}
Let $K_a$ be any knot with Seifert matrix
\[
 V_a=\begin{pmatrix}
 0&0&0&1\\0&0&-1&0\\1&0&0&0\\1&1&a&0
 \end{pmatrix}
\]
for $a=1,5$. Such knots exist by the Seifert-matrix realization
theorem (equivalently, choose a symplectic basis for the unimodular
alternating form $V_a-V_a^T$, realize that intersection form by a disk
with interlaced bands, adjust the diagonal entries by full twists,
and adjust the symmetric off-diagonal differences by clasps of
pairs of bands). This does not identify either knot with a crossing
census entry. The inverse pairs $R_a=K_a\#-K_a$ are smoothly ribbon
by the usual ribbon disk for the knot and its concordance inverse.
Their Seifert matrices are $B_a=V_a\oplus -V_a$.

Put $f=t^2-t+1$. Direct determinant computations give
$\det(tV_a-V_a^T)=f^2$ and hence $\Delta_{R_a}\doteq f^4$.
For every $\omega\ne1$ on the unit circle their
Levine--Tristram signatures are zero (the two blocks are negatives
of each other). The nullities are zero except at the two roots of
$f$, where each block has nullity one: the determinant vanishes and
the minor in rows $(1,3,4)$ and columns $(2,3,4)$ of $tV_a-V_a^T$
is $at^2\ne0$. Thus the nullity of the whole matrix at those roots is
two, in both examples.

Moreover the Smith normal form of $V_a+V_a^T$ is
$\operatorname{diag}(1,1,1,9)$ up to signs, so that the double branched
covers of $R_a$ have first homology $(\mathbb Z/9)^2$ in both cases.
Their finite linking forms are isometric as well. Any nonsingular
linking form on a cyclic group of order nine has a generator with
self-pairing $u/9$ for a unit $u\pmod9$. The inverse pair has linking
matrix $\operatorname{diag}(u,-u)/9$; the basis consisting of
$(1,1)$ and $(2u)^{-1}(1,-1)$ brings this to
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)/9$,
independently of $u$.

Nevertheless the integer genera are different. For the two summands
use bases $e_1,\ldots,e_4$ and $e'_1,\ldots,e'_4$. The six columns
\[
 e_1+e'_1,\ e_3+e'_3,\ e_4+e'_4,\ e_2,\ e_3,\ e_4
\]
span a primitive sublattice (one of their maximal coordinate minors
is $\pm1$). The restricted Alexander determinant is $a^2t^3$.
Consequently for $a=1$ this is a rank-six Alexander-trivial
sublattice in the genus-four form, and $g_{\mathbb Z}(R_1)\le1$.
The nontrivial polynomial excludes zero, so equality holds.

The polynomial $f$ is irreducible over $\mathbb F_5$.
Over $\mathbb F_{25}=\mathbb F_5[t]/(f)$ the rank of $tV_5-V_5^T$
is two (all order-three minors vanish and an order-two minor is a
unit). Thus the residue fiber of the integral Alexander module of
$R_5$ has dimension four. Every Hermitian presentation of this
module must have size at least four, so Feller--Lewark's
characterization gives $g_{\mathbb Z}(R_5)\ge2$. On the other hand the
four columns $e_1,e_3,e'_1,e'_3$ span a primitive sublattice with
Alexander determinant $t^2$, showing $g_{\mathbb Z}(R_5)\le2$.
Therefore $g_{\mathbb Z}(R_5)=2$.

Corollary~\ref{cor:zgenus-alexander-surj-concordance}
excludes an integral Alexander-surjective concordance from $R_5$
at its lower end to $R_1$ at its upper end; in particular it excludes
a homotopy ribbon concordance in this direction. This is an explicit
instance of the scalar genus obstruction when the Alexander polynomial,
signature and nullity functions and double-cover linking forms all
agree. Both ordinary smooth and topological four-genera are zero.
The full integral Alexander module obstruction already distinguishes
these examples by its residue fibers; they do not show that the
scalar condition is stronger than the integral Blanchfield reduction
obstruction.

\phantomsection\label{sec:new-det1-two-m3-line-exclusions}
\paragraph{Two additional exact threefold pure-line tests outside the
slice--ribbon candidate register.}
For $19nh\_000267780$ at order 37, and $19nh\_000425529$ at order 31,
the actual native cyclic character computations give a two-dimensional
primary character space with distinct reciprocal deck eigenlines.
The actual independent boundary marking and signed surgery form
give the two invariant isotropic half-dimensional character spaces.
For the first knot the eigenvalue 26 line has a single irreducible
degree-six reduced Laurent order, and the eigenvalue 10 line
has a pair of reciprocal non-self-conjugate cubics. For the second,
the eigenvalue 25 line has a single irreducible degree-four reduced
order, and the eigenvalue 5 line has a reciprocal pair of
non-self-conjugate quadratics. Thus one candidate line at each
prime is excluded by the twisted norm criterion and one is not.
The tested composite counts or a finite-residue nondetection of
the earlier source sweep are not used to infer these exact
factorizations.

The literal original PD/Wirtinger, recorded Tietze substitutions,
preferred meridian and cyclic Schreier/deck transport were
independently replayed on the actual representatives. The exact
number-field polynomials are additionally verified by a direct
unsparsified Fox determinant at enough field points to exceed its
explicit Laurent degree bound, matching the normalized reported
polynomial times the two canonical linear factors and a monomial
unit. At good split primes the intersection of all possible proper
factor degrees from the literal determinant partitions is empty for
each purported irreducible nonnorm polynomial. Indeed local
integrality and monic normalization preserve factor degrees under
good reduction. This gives independent irreducibility checks.

The two actual marked surgery reference lines are distinguished
without an unverified signed deck convention. For each possible
native scalar (coefficient Galois conjugacy) and $t$ reversal,
evaluate the literal full zero-surgery Fox matrix at every tested
root of the candidate's reduced polynomial over a good residue
field. Full rank excludes a candidate requiring that root. No
rank drop is used to infer a characteristic-zero root. With the
actual preferred meridian trivial under the finite character on
both sides, no arbitrary height phase is introduced. The exhaustive
remaining native sector is unique: for 267780 reference label 0
is the nonnorm eigen26 line and label 100 is the norm eigen10 line;
for 425529 reference label 100 is the nonnorm eigen25 line and
label 0 is the norm eigen5 line. This permits targeted actual
weighted regular-signature tests of the other line.

These are necessary-condition line exclusions only. The other
invariant line remains available to the norm test in each case.
The two knots have no new ordinary slice, genus or concordance
order verdict from this calculation alone.

\phantomsection\label{sec:new-small-degree-factor-tower}
\paragraph{A small-degree sufficient test for persistence of an odd
self-conjugate factor.}
Let $p$ be an odd prime and $F=\mathbb Q(\zeta_{p^a})$, $a\geq1$.
Suppose the actual reduced \emph{closed} twisted order over
$F[t^{\pm1}]$ has degree $d<p$ after Laurent-unit normalization,
with nonzero constant coefficient. For a monic irreducible factor
$g$ write
$g^*(t)=t^{\deg g}\overline{g(t^{-1})}/\overline{g(0)}$.
If $g=g^*$ has odd multiplicity, and no different monic
irreducible factor in the order is of the form
$\xi^{\deg g}g(t/\xi)$ with $\xi\in\mu_{p^a}$,
then the order remains a nonnorm under every odd $p$-power
coefficient extension and every higher-cover restriction
$t\mapsto t^{p^b}$ occurring in the actual Artin--Rees argument.
This condition is sufficient, not necessary, and can be useful
when the total number of irreducible factors counted with
multiplicity is even.

To prove it, let $\alpha,\beta$ be any two roots of the actual order.
Their degrees over $F$ are at most $d<p$, and
$[F(\alpha,\beta):F(\alpha)]\leq d<p$.
Thus $p$ does not divide $[F(\alpha,\beta):F]$.
If their ratio is a root of unity of $p$-power order, it must lie
in $\mu_{p^a}$: otherwise that field contains
$F(\zeta_{p^{a+1}})$, of degree $p$ over $F$. Within a single
irreducible factor there cannot be a nontrivial such ratio.
Indeed if a conjugate of $\alpha$ is $\xi\alpha$ with
$\xi\in F$ nontrivial of $p$-power order, choose a splitting-field
automorphism fixing $F$ and sending $\alpha$ to $\xi\alpha$;
its successive iterates contain at least $p$ distinct roots of
the factor, contradicting its degree. Across two distinct
irreducible factors, a ratio in $\mu_{p^a}$ is precisely the
displayed normalized scalar-twist relation on their minimal
polynomials.

In the required coefficient field extension $F'/F$ of
$p$-power degree, each irreducible factor remains irreducible:
the degree of adjoining a root is less than $p$ and hence
coprime to $[F':F]$, so the field-degree comparison gives
$[F'(\alpha):F']=[F(\alpha):F]$. Enlarge $F'$ further within
the cyclotomic $p$-power tower if needed to contain
$\mu_{p^b}$. The determinant norm for scalar restriction sends
the factor to the minimal polynomial of $\alpha^{p^b}$
with exponent $[F'(\alpha):F'(\alpha^{p^b})]=1$:
the power map is injective on the conjugates of $\alpha$ over
$F'$, by the already-proved absence of within-factor
nontrivial $p$-power root ratios. All $\deg g$ conjugates
remain conjugate over $F'$ because $g$ stays irreducible; their
distinct powers therefore give the same minimal-polynomial degree. Distinct factors can coalesce only
when their roots have a $p$-power root-of-unity ratio, which
was ruled out for $g$ by the exact scalar-twist test.
Its image remains self-conjugate reciprocal because
$\alpha\mapsto\overline\alpha^{-1}$ commutes with raising
to $p^b$. Its original odd multiplicity is therefore retained,
which precludes a norm. Laurent units and their determinant
norms do not affect these multiplicities. This proof uses the
actual closed order, with the canonical exterior $t-1$ factor
removed before scalar restriction; it never removes a new
root at $t^{p^b}=1$ afterwards.

The actual saturated rational branch annihilation and
Artin--Rees extension hypotheses from the preceding theorem
must still be checked. This purely algebraic sufficient
test is not a sliceness converse.

\phantomsection\label{sec:new-full-branch-color-two-birth-gate}
\paragraph{Surjectivity, rather than merely existence, of an extending color in the prescribed relative branch.}
Let an actual oriented ribbon concordance from $K$ to $U$ have the finite birth/fusion exterior handle matrix $M$ over the meridionally marked Laurent ring. Write $f=\det M$. Suppose the value of the reciprocal order $f^*$ at $a\in\mathbb F_\ell^*$ is nonzero and $a\ne1$. (In the directed reciprocal-factor search, $f$ is $p$ or $q$ up to a unit and $a$ is a root of that factor in $\mathbb F_{11}$, so $f^*(a)\ne0$.) The upper relative chain complex is the conjugate dual of the lower relative chain complex, with its boundary triad collar, and it becomes contractible after evaluating $t=a$ because its square matrix is invertible. Accordingly the restriction on degree-one cohomology for the same meridional action $t\mapsto a$ is an isomorphism $H^1(C;\mathbb F_{\ell,a})\to H^1(E_U;\mathbb F_{\ell,a})$. Here the affine coloring convention is fixed by the actual semidirect group law $(v,n)(w,m)=(v+a^n w,n+m)$: a marked Wirtinger relation with oriented conjugating exponent $e=-\operatorname{sign}(c)$ has outgoing meridian vector $a^e v_{\rm in}+(1-a^e)v_{\rm over}$. This agrees with the matrices used in the actual replay and specifies the local coefficient action, rather than silently inverting the chosen relative factor.

Degree-one cocycles are crossed homomorphisms with this action. A coboundary translates the height-one meridian value by a multiple of $a-1$, which is invertible. Thus a choice of an actual common based meridian gives a unique normalized representative of each cohomology class with that meridian vector zero. Since restriction is an isomorphism, \emph{every} normalized upper coloring is the restriction of a coloring on $C$. For an actual first fission of the reversed movie, restrict such a coloring to its intermediate exterior. All unchanged old crossing boxes can be based by common paths in the high complementary halfspace disjoint from the chosen support of the saddle; the corresponding marked meridians are therefore identical in the circumambient annulus exterior. This is the same explicit fixed-path marking condition as the earlier relative-color gate. The rank of the joint coloring system projected to the upper coloring space must consequently equal its full dimension. A nonzero but smaller projection is not sufficient. This proof works for any number of births if the determinant order and prescribed evaluated branch are known. It does not infer sliceness from a full projection, and does not apply to unmarked paths or arbitrary smooth concordances having a different relative chain complex.

The same argument applies with a finite coefficient thickening or rational companion module at which $f^*$ and $t-1$ are invertible: contractibility of the relative chain survives that substitution, and the unique normalization works coordinatewise. The independent actual birth/fusion movie controls and two native matrix gauges in the replay test the convention on concrete marked diagrams. All route exclusions are bounded, and concern only the specified directed ribbon-movie completion, not ordinary sliceness of a source.

\paragraph{Actual extra-order upper two-birth pilot.}
We tested the strengthened gate in a bounded pure-fission/death search on three actual known-ribbon uppers with $r^2$ extra factor and the pinned $q^2$ disk-primary order, retaining respectively original lower targets $18\mathrm{nh}\_00584034$, $18\mathrm{nh}\_00251375$, and $18\mathrm{nh}\_00068958$. Their displayed upper diagrams have 33, 36 and 36 crossings. In the first stage 5,864 selected signed fission paths were tested: 4,512 failed pairwise linking, 327 the preliminary component-order filter, 177 the earlier nonzero-color requirement, and 503 did not supply an affirmative eligible unchanged target or unknot component in the bounded identity checks. Twenty duplicate diagram states were omitted. The strengthened full scalar projection excluded an additional 286 actual fission paths on the second upper, where the older nonzero requirement alone would not have excluded them. An additional 27 actual paths (seven on the first upper, twenty on the third) failed the full projection over $\mathbb Q[t^{\pm1}]/(q^2)$ in two matrix gauges after passing the scalar requirement. All 313 new veto records were independently rebuilt as actual signed fissions, with exact old crossing marks and independent projected-rank checks. The actual known birth/fusion controls include all 17 earlier extra-order upper movies in both rational primary and finite scalar gauges, as well as three selected actual $q^2$ companion-module controls.

The remaining twelve actual distinct intermediate diagram states supplied 5,400 selected second fission paths; 4,226 failed pairwise linking, 1,099 the component-order filter, and 75 gave eligible exact order-compatible marked endpoints but no affirmative original target component identity in the bounded tests. The latter would still require two genuine split caps. Thus the stronger projection criterion eliminates more candidate \emph{movie paths} than the previous nonzero requirement without requiring a whole-disk search. No ordinary sliceness or nonsliceness of any of the three original lower knots is deduced; in particular the 503 bounded identity failures and 75 final non-detections are not assertions of nonexistence.

\phantomsection\label{sec:new-nonunit-cover-split100}
\paragraph{Extension to nonunit component Alexander polynomials.}
For a split two-component link with component knots $J_1,J_2$,
the total double branched-cover first homology must be
\[
 H_1(\Sigma_2(L);\mathbb Z)
 \cong \mathbb Z\oplus H_1(\Sigma_2(J_1);\mathbb Z)
 \oplus H_1(\Sigma_2(J_2);\mathbb Z).
\]
Hence the exact total Smith invariants can be compared with the
actual component Smith invariants. Moreover, write
$d_i=|H_1(\Sigma_2(J_i);\mathbb Z)|=|\Delta_{J_i}(-1)|$.
If $L$ is split, its branched-cover group is
$G_1*G_2*\mathbb Z$. A homomorphism from either $G_i$ to a
finite solvable group $H$ whose order is coprime to $d_i$ is
trivial: a nontrivial solvable image would have nontrivial
abelianization, of order dividing both $d_i$ and $|H|$.
Thus every such homomorphism from the split total-cover group
to $H$ has cyclic image when both coprimality conditions
hold. In particular the prime affine test applies with
$\gcd(d_i,p(p-1))=1$ for both components. In this nonunit
setting we use the explicit finite homomorphism on the actual
group and primitive free abelianization (when the free rank
is one), allowing torsion in $H_1$; we do not assume integral
first homology is infinite cyclic or reuse the stronger
unit-component Alexander-module assertion.

We selected 100 distinct product-divisibility-passing actual
terminal rows with at least one nonunit component Alexander
polynomial, capping each source family and excluding the
previous unit-component 393-roster and prior verified
band keys available to the selector. The later explicit generic-rank
log overlap is audited separately below; these are method-specific
certificate counts, not a sum over all earlier screens. The selected rows come from 40 source knots.
There were 81 exact actual total-versus-split Smith mismatches:
65 with expected $\mathbb Z\oplus\mathbb Z/9$ but actual
$\mathbb Z$, ten with expected $\mathbb Z\oplus\mathbb Z/9$
but actual $\mathbb Z\oplus(\mathbb Z/3)^2$, five with expected
$\mathbb Z\oplus\mathbb Z/25$ but actual $\mathbb Z$, and one
with expected $\mathbb Z\oplus(\mathbb Z/3)^2$ but actual
$\mathbb Z$. Nine additional actual nonabelian prime-affine
image witnesses have the required two determinant coprimality
conditions (five with component determinants 9 and 1, four
with 25 and 1). All 90 certificates were independently checked
against native source/redraw, actual signed band, both
Wirtinger/Schreier gauges of the component and total covers,
exact integer Smith invariants, and, for the affine cases,
primitive free height, exact rank, every affine relator and
a noncommuting generator pair. Ten records were bounded
nondetections. These are specific split-band route tests and
do not exclude arbitrary later fissions or source-knot
ordinary sliceness.

\phantomsection\label{sec:new-nonunit-residual-known-lower10}
\paragraph{Completion and overlap audit for the nonunit pilot.}
The ten residual actual terminal rows of the preceding 100-row
nonunit-component pilot have independently marked known ribbon-knot
components: eight are $9_{41}$ and two are $8_{20}$ (allowing
the actual verified mirror/reversal signs), each accompanied by
one independently literal-unknot component. For the known ribbon
disk provenance, Friedl--Misev--Zupan,
\emph{Bounding the ribbon numbers of knots and links}~\cite{FMZRibbonNumber},
arXiv:2408.11618v1, Remark~2.7 and Figures~7,17 explicitly give
ribbon disks for $9_{41}$; their Table~1 records ribbon number
two for $8_{20}$ with Lamm's symmetric-union reference.
It is the actual \emph{unknot component}'s preferred longitude
that would be trivial in the link group if the link were split.
On each of these ten actual marked two-component links the
finite-longitude search gives a nonidentity image of precisely
that preferred longitude in $A_5$. The unknot-component index,
native signed source band/redraw, preferred longitude and
meridian marking, exact zero abelianization of the preferred
longitude, all Wirtinger relators, commuting peripheral pair
and finite permutation images were independently replayed for
every row. Hence these ten specific endpoints are nonsplit,
so all $81+9+10=100$ selected nonunit-product-passing terminal
rows are now certified nonsplit by these tests.
The selected nonunit roster is disjoint from the previous
393 unit-component roster. However 67 of these 100 rows have
an exact byte-identical terminal PD and source-band key in the
earlier positive generic multivariable rank-screen logs.
The new tests are additional independently replayed methods on
those rows, not 67 additional route exclusions. The remaining
33 rows are not in those earlier positive logs. This is a bounded
endpoint statement only; no ordinary source knot classification
or concordance-rank contribution follows.

\phantomsection\label{sec:new-det1-reciprocal-weighted-bounded-nd}
\paragraph{Other reciprocal branches at determinant one.}
For $19nh\_000267780$ and $19nh\_000425529$, the certified order-three
finite-character norm exclusions remove one deck-eigenline only. We
searched their other primary branches by independently marked cyclic
Fox orders. The additional pure representatives comprised four exact
norms for each knot: $(m,p)=(4,17),(9,19),(11,23),(7,43)$ for the first,
and $(5,11),(8,17),(4,29),(5,31)$ for the second. A bounded higher-prime
run did not settle $(5,131)$ for the first or either of the two
$(23,47)$ pure representatives for the second. Mixed representatives
on the surviving branch were also tested in covers 18 and 21 for the
first and 15 for the second. The replay reports the exact finite
projective-orbit counts, successful orders, and explicit runtime limits;
a timeout is not a norm verdict. Smaller irreducible-character blocks
in $(20,3)$ for the first and $(8,3),(7,2)$ for the second produced only
norms on their recorded orbits. No claim about all finite characters
or either remaining rational branch follows from these tests.

As an independent weighted surgery check at $(3,37)$, the actual
auxiliary closed manifold for the previously norm-excluded line of
$19nh\_000267780$ admits a connected orientable primitive-height surface
of genus 175. The exact marked cut computation gives ordinary Maslov
form inertia $(80,75,20)$. For scalar deck orbits represented by
$1,2,3,5,6,9$, the rational-subspace Arb certificates give auxiliary
relative signatures $(4,6,10,8,8,0)$, with signed filling corrections
$(-3,-7,-9,-7,-7,-1)$. The independent exact angular-root calculation
agrees with relative signature $+4$ for scalar $1$ in the marked
orientation; this calibrates the common sign. The resulting finite
values are $(1,-1,1,1,1,-1)$. The regular full-axis relative corrections
are the opposites. The boundary orientation calibration concerns this
same fixed marked filling; the failed unmarked triangulation search is
not used as an orientation identity. This is additional bounded
non-detection, not a further sliceness conclusion. All successfully
certified arithmetic, tentative numerical tests, algebraic-factor
gates, and unsuccessful runs are kept separately in the replay.

\phantomsection\label{sec:new-weight-optimized-closed-order}
\paragraph{Integer-lift optimization and exact closed auxiliary normalization.}
For a finite character of order $q$ on the marked surgery presentation,
the rational-slope auxiliary construction may use any primitive
integer vector $w$ congruent to the specified nonzero meridian
colors modulo $q$. We retain the actual marked link and perform
a bounded search $w\mapsto w+qv$ merely to reduce the computational
height widths of the relators. Every selected vector is rechecked
against the same character, the exact linking matrix, the
determinant-one peripheral bases, and the full lens--Maslov
correction identity. This is an efficiency heuristic, not an
additional obstruction hypothesis.

Larger integer lifts can introduce extraneous exterior Alexander
roots on the angular arc. To avoid this error, compute the exact
order of the \emph{closed} auxiliary manifold. If $E$ is the
nonzero-colored surgery sublink exterior, $L$ its off-diagonal
linking matrix, and $w_i\ne0$, write
$g_i=\gcd(w_i,(Lw)_i)>0$. A primitive zero-height filling slope and
determinant-one complementary peripheral curve give filling-core
height $\pm g_i$ exactly. The generic Laurent coefficient systems
on each filling torus and solid torus are acyclic. The exterior
has a finite two-dimensional spine; its generically acyclic
Laurent chain gives $H_2(E;\Lambda)=0$ and $H_0$ of order $t-1$
by primitive height. Thus $\tau_E=\Delta_E/(t-1)$.
For the closed filled manifold, Poincar\'e duality and the PID
universal-coefficient theorem give $H_3=0$ and $H_2$ of order $t-1$
up to units, so $\tau_M=\Delta_M/(t-1)^2$.
Mayer--Vietoris torsion multiplicativity, with the boundary
torus torsion a unit and solid torus torsion
$(t^{g_i}-1)^{-1}$, gives the exact Laurent-unit identity
\[
\Delta_M=\frac{(t-1)\Delta_E}{\prod_i(t^{g_i}-1)}.
\]
Signs of the core height change only Laurent units. The replay
checks each polynomial division is exact. This correction is
essential when some optimized core height is at least $q$;
old balanced lifts already had no such extra interior roots.

The fast angular inventory first divides away the exact real
cyclotomic trace factor of the endpoint $2\cos(2\pi/q)$,
recording its multiplicity separately. An Arb rational enclosure
and exact Descartes subdivision certify no other root in that
endpoint interval; then squarefree layers are exhaustively
isolated on the remaining open arc. Rational bisection gives
actual root intervals. This avoids costly complete real-root
inventory outside the relevant arc. It certifies root counts,
not their angular cup signs; numeric proposed signs must be
independently enclosed before an ordinary concordance claim.
For endpoint roots the one-sided jump/endpoint correction
must be treated separately. The weighted auxiliary finite
signature formula is unchanged by the choice of primitive
integer lift. The closed-order identity was independently
audited against the generic acyclicity and peripheral
hypotheses; balanced and optimized actual controls are kept
with the replay.

\phantomsection\label{sec:new-actual-3936-special-annulus-twin}
\paragraph{A literal cofacial criterion for marking a special annulus presentation.}
Start with a marked oriented two-component Hopf-link diagram $H=C_0\cup C_1$ (literal signed Reidemeister reduction to the standard two-crossing Hopf diagram is required). Choose $k\in\{-1,1\}$ with the desired Hopf-band framing. Add only actual signed Reidemeister-I curls on the original components until each blackboard self-framing is $k$, and replace each component by two narrow blackboard parallels. The resulting four-component embedded link is constructed by the explicit $2$-by-$2$ crossing-grid replacements; the heights of the over and under ribbon strips at every crossing are kept separate. Each pair of parallel copies bounds the actual narrow blackboard collar in its own tubular neighborhood. Track the old-to-new ports across the crossing rotations and the actual orientations of the copies. In particular the linking of the two copies of each component with parallel orientations must be $k$, not just have absolute value one. Choose one member of each pair as an original boundary curve and the other member as its inner copy. Require that the linking of the oriented original pair is $-k$, so that these are the oriented boundary curves of an oriented $k$-twisted Hopf band (the orientations induced on the two boundary curves by the annulus are opposite parallel directions). Orient the inner pair parallel to one another; their linking is then $k$.

The projected collars have a concrete local rectangular-strip cell structure. On each old diagram edge the two parallel edges bound a narrow rectangular strip, and within each crossing box the two transverse strips are divided by the four grid crossings, including their central crossing rectangle. Mark conservatively every complementary face incident to both members of each such paired boundary edge (old edges and the two pairs of internal grid edges). Every region covered by a collar strip lies among these marked faces: this can be seen directly by cutting the strip at each crossing-box boundary, then using the two old parallel edges for its exterior rectangle and the two pairs of grid edges for the central crossing rectangle. If an edge-pair has no shared face or the actual port matching fails, this criterion is not used. In particular extra marked faces cause only incompleteness, not false positive marking. A cofacial length-two fusion band with its two attaching edges on the chosen original components, whose interior lies in an unmarked exterior face, can be made narrow in that face, with its attaching intervals approaching the original strands from the side outside the two collars. Its interior avoids the projected collars (and thus the actual collars and the inner curves in three-space). Twists needed to preserve the actual link orientation are made within this exterior support. The correct resulting knot must be identified by a signed marked exterior map to the desired source knot, not merely the Alexander polynomial.

The original two-component oriented Hopf link bounds an embedded Hopf band with this framing. In disjoint tubular neighborhoods of the original two components, a sufficiently narrow blackboard collar of framing $k$ is isotopic rel core to the corresponding short boundary collar of that Hopf band: both are obtained from nonvanishing normal sections of the same integer framing class, so a homotopy of sections extends to an isotopy of the thin ribbons and then ambiently in each tubular neighborhood. Transporting the middle of the Hopf band gives an embedded annulus $A$ with the prescribed actual collars and prescribed two inner boundary curves. The fusion band interior is disjoint from the collars. Its attaching arcs realize the oriented annulus boundary and the fusion orientation preserves the surface orientation. Choose its core arc transverse to the central annulus, rel the attaching collars, and narrow the band while preserving its framing and boundary knot isotopy type. Each core intersection then produces a short proper intersection arc in the band whose other sheet is in the interior of $A$. The band has no closed annulus-intersection curves after this narrowing. These are precisely ribbon intersections, so this is a special annulus presentation in the sense of Tagami, \emph{On annulus presentations, dualizable patterns and RGB-diagrams}~\cite{TagamiAnnulusDual}, arXiv:2010.13283v3, Section~2.2. Removing the two disjoint marked short collars gives an actual shrunken annulus with the prescribed inner curves. The isotopy and framing argument is part of the marking certificate; mere Hopf type of an unmarked pair is not sufficient.

Only after this explicit marking procedure is completed affirmatively, apply the special-annulus twist theorem of Abe--Jong--Omae--Takeuchi (Tagami Theorem~2.5; Miller--Piccirillo, arXiv:1702.03974~\cite{MillerPiccirillo545}, Section~6 Theorem~6.2) to these actual inner boundary curves. With parallel orientations the two $n=1$ surgery slopes are $k+1,k-1$. The actual meridian of the remaining knot is unchanged, and the new preferred longitude is computed in the actual filled exterior. The theorem gives the zero-trace diffeomorphism because of the special annulus marking, not because of a numerical or unmarked preferred zero-surgery match. It does not assert that the new knot is distinct. Separate exact marked identities or knot invariants are needed for that question.

\paragraph{An affirmative example which returns the existing second trace sibling.} The native diagram of $13n3936$ has an actual oriented Hopf fission with band identifier \texttt{2d15\_0\_0}. The literal special-annulus marking above succeeds with $k=-1$, choosing original component indices $1,2$ and inner indices $0,3$ in the four-component grid, and cofacial merger \texttt{532e\_0\_0} in face $27$. The independent replay verifies all crossing-grid ports, strip faces, parallel orientations, actual signed Hopf reductions, marked merger, the original source identification (peripheral matrix $-I$), and the three-component surgery diagram. In that diagram the two inner curves have indices $0,2$ and the source has index $1$; surgery slopes are $(0,1)$ and $(-2,1)$. Its inner linking matrix is $\left(\begin{smallmatrix}0&1\\1&-2\end{smallmatrix}\right)$, determinant $-1$, and both inner curves have linking number zero with the source. Thus the remaining meridian and preferred longitude are unchanged. The filled marked exterior has $H_1=\mathbb Z$, preferred longitude height zero, and the meridian filling is independently recognized as $S^3$ by exact Regina sphere recognition. The independently rebuilt original all-cusp Wirtinger presentation, two marked surgery relators and integral Smith/height calculation verify these same meridian and preferred longitude markings. Both filled exteriors have an exact decorated peripheral map $+I$ to the already verified second true trace sibling of $13n3936$ (the 64-crossing displayed diagram). This is another construction of that same sibling, via a special annulus twist rather than the previous dualizable-axis construction; it yields no third knot and no new sliceness decision. Only the actual special annulus theorem is used to infer diffeomorphic zero traces, not an unmarked zero-surgery coincidence.

\phantomsection\label{sec:new-SR-refresh-terminal-identities}
\paragraph{A refreshed finite terminal-identity check.} We re-screened the stored, actually capped terminal diagrams from a specified set of previous searches using the December 24 source-status snapshot. There were 314 recorded terminal occurrences, of which 54 distinct origin/PD records were already identified with the original knot and 99 other distinct origin/PD records were retained for this check. Four Alexander polynomial types occurred among the latter, of which one matched six classified source rows. The comparison performed 24 same-polynomial, non-self, oriented/mirrored reference comparisons and found no additional exact reduced-diagram or decorated peripheral isomorphism. These are bounded non-detections in the stated saved records and classified source roster, not evidence against any possible ribbon concordance or knot sliceness. In particular, numerical volume was used only to select possible isomorphisms and no negative conclusion follows from a numerical mismatch. The source-status snapshots, selector and comparison receipts are retained separately from the original movie certificates.

\phantomsection\label{sec:new-K14-actual-derivative-v0-rank}
\paragraph{A route-specific obstruction for one native derivative of $K14n10011$.}
On the fixed native genus-four surface, the geometric cut-system
realization with random-spine seed $1012$, primary-dimension pair $(3,1)$,
and variant zero consists of four actual pairwise disjoint curves of
normal-polygon lengths $7,22,35,38$. Independent rational arc and
homology replay verifies primitive rank four and zero restricted
Seifert form. The native knot is nontrivial even though its determinant
is one: the exact Kauffman bracket state sum over all $2^{14}$ native
states has Laurent span $52$, hence is not a monomial. Thus Property~P
identifies the recorded simply-connected $S^3$ filling of the native
exterior. The refined filled sphere has $3792$ tetrahedra. Relative
forest contractions and four marked loop pinches give the actual
$5330$-tetrahedron cusp triangulation; both slit contours for each
component agree on its primitive meridional slope. The resulting
preferred-basis marked exterior has $20$ tetrahedra, free integral
first homology of rank four, and actual meridional filling $S^3$.

In that actual exterior, cusp $1$ (zero-based) has preferred longitude
literally trivial in its group presentation. Dehn's lemma and the
core annulus exhibit a split unknot disjoint from the other components.
Deleting it by its actual meridian leaves the algebraically split
three-component link exterior with decorated signature
\[
\texttt{iLLzAQcceegghhghiiamacggo\_BaabBacbaBBa}.
\]
The actual remaining peripheral meridians have exponent-sum matrix
of determinant $-1$, and each preferred longitude has zero exponent
vector. Its group has generators $a,b,c$ and relators
\texttt{abcaCABcAC}, \texttt{abACBAbacB}. Independent Laurent Fox
calculation, with these generator classes as an integral abelianization
basis, gives at $(2,3,5)$ modulo $101$ the matrix
\[
\begin{pmatrix}20&0&96\\79&11&0\end{pmatrix}.
\]
Its three maximal minors are $18,92,55$ modulo $101$; in particular
the rational-function Fox rank is at least two.

For an $m$-component slice link, the zero-surgery manifold bounds
the exterior of the $m$ disjoint slice disks in $B^4$, with ordinary
homology that of a wedge of $m$ circles and meridians generating
$H_1$. With coefficients in the field
$\mathbb Q(t_1,\ldots,t_m)$, the higher homology groups of this exterior
vanish: boundary-map ranks can only increase from specialization
at the augmentation, using a finite CW model. Its zeroth homology
also vanishes, so Euler characteristic gives first homology
dimension $m-1$. Poincar\'e--Lefschetz duality and the boundary
long exact sequence give the same first-homology dimension for
zero surgery. The boundary tori and the attached longitude-filling
solid tori are acyclic for these coefficients because the corresponding
meridian acts nontrivially. Mayer--Vietoris therefore gives the same
dimension for the link exterior. Thus in an $n$-generator actual
link-group presentation the Fox rank is $n-m$, since the first
boundary map has rank one. An exact nonzero finite-field specialization
minor is also a nonzero Laurent minor in the generic calculation.
Here $n=m=3$, but the displayed rank is two. Hence this actual remaining
link is not slice, even locally flat, and neither is this particular
four-component derivative.

A corroborating exact marked zero-filling computation gives the
closed three-manifold group presentation
\[
\langle a,b,c\mid [a,b], [a,c], [b,c]\rangle\cong\mathbb Z^3.
\]
This is the fundamental group, not just first homology. Prime
decomposition, the sphere theorem and the three-dimensional
Poincar\'e theorem identify its aspherical homotopy type with
$K(\mathbb Z^3,1)$, so its triple $H^1$ cup product is nonzero,
whereas the disk exterior construction above would force it
to vanish because all degree-one classes extend and $H^3$ of the
disk exterior vanishes. This is consistent with the direct rank
obstruction.

The conclusion concerns this one geometric realization of a
single native Seifert-form metabolizer. It neither rules out other
representatives of its lattice nor other native surfaces, and it
does not decide the ordinary smooth sliceness of $K14n10011$.

\phantomsection\label{sec:new-low17-full-derivative-separator-nd}
\paragraph{Additional native genus-four compression searches.}
For each of $17nh\_0021293$ and $17nh\_0070601$ we fixed an independently marked primitive genus-four Seifert surface, computed its relative Seifert pairing, and constructed six actual disjoint primitive zero-framed four-curve systems (two from each of three selected rational Lagrangians). In all twelve particular cases the derivative exterior has an explicit finite-field Fox minor of rank exceeding the generic rank compatible with a four-component slice link. Hence these twelve cut systems do not give slice-link caps. This is not an obstruction to sliceness of the original knots.

We also sought a different compression using an embedded connected genus-three subsurface with one boundary $C$, whose restricted Seifert determinant is a unit, and a primitive nonseparating zero-framed curve $d$ in its complementary genus-one surface with two boundary circles. In a geometric disk-band spine, 120 seeded choices gave 53 and 157 distinct algebraic subsurface/slope candidate data, respectively; only three actual embedded marked pairs were tested. The two chosen pairs for $17nh\_0070601$ fail the necessary slice-link Alexander rank condition. For $17nh\_0021293$ the selected pair passes that condition and the individually drilled $d$ is the unknot. However, both actual preferred longitude words have nonidentity images in the explicit alternating-group representation in the accompanying certificate. If this unknot component split from $C$, its preferred longitude would be nullhomotopic in the link exterior. Thus the contemplated split pair of caps (a Freedman cap for $C$ and an unknot disk for $d$) is not available for this selected pair. We claim neither nonsliceness of that two-component link nor nonsliceness of the source. All actual polygon gluing, primitive framing, prescribed separator words, marked $S^3$ refinements, rank calculations, and the finite permutation witness are retained for replay.

\phantomsection\label{sec:new-other-g2-U341340-ND}
\paragraph{Five further Alexander-one genus-two source controls.}
For the five knots $17nh_{0605990},\allowbreak 18nh_{00002656},\allowbreak 18nh_{00002591},\allowbreak 18nh_{00004014}$ and $19nh_{000004269}$, originally known topologically slice but still smooth-open outside the 1,429-row roster, 29 actual derivative realizations (26 distinct exterior signatures) were drilled. Each fails an exact slice-link rank condition; independent actual polygon/frame and modular algebra replay passed for all 29, including the separate mixed-primary realization for the second knot. No ordinary smooth status follows. See \path{DG_Five_Genus2_DeltaOne_29_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A1310}{\textsuperscript{\scriptsize\sffamily A1310}}.
\paragraph{A bounded native surface search on the actual ribbon upper of $18nh_{00341340}$.}
The actual inherited oriented upper has the independently verified $q^2$ disk-order branch (root tests at $3,7$ versus $4,8$); the reciprocal branch is selected only for that actual marked orientation. The bounded primitive normal-level search had 25 recorded iterations, best Euler characteristic $-9$, and did not generate a genus-four connected single-boundary surface. No cut system was therefore tested, and no genus lower bound or classification follows. The raw native source, signed movie/site, exact orientation replay and time-limited level attempts are pinned in \path{DG_U341340_Actual_Inherited_Genus4_Preflight_ND_Replay.zip}\hyperlink{dg-replay-A1921}{\textsuperscript{\scriptsize\sffamily A1921}}.

\phantomsection\label{sec:new-267780-actual-unlink-derivative-positive}
\begin{proposition}\label{prop:267780-unlink-derivative-ribbon}
The prime knot $19nh\_000267780$ is smoothly ribbon. In particular, its
locally flat and smooth four-ball genera are zero. Its previously
certified integer slice genus one is unchanged.
\end{proposition}
\begin{proof}
Use the native nineteen-crossing diagram recorded in the replay. The
actual compact knot exterior has 38 tetrahedra. The primitive integral
height cocycle recorded there defines a connected orientable normal
surface $F$ with one boundary and Euler characteristic $-7$; the boundary
represents the preferred longitude since the surface is dual to a
primitive meridional height. We attach the boundary annulus in the
meridional filling to obtain the genus-four Seifert surface in $S^3$.
The exact coned compact-to-native exterior map and the independent
$S^3$ filling recognition are retained. The compact cone cusp map has
matrix $\left(\begin{smallmatrix}6&-5\\1&-1\end{smallmatrix}\right)$
in the recorded convention; the independently retained native-source
map is $+I$. The cocycle evaluates $\pm1$ on the native meridian and
zero on the longitude. Since the knot is nontrivial (its Alexander
polynomial is nonconstant), the $S^3$ filling is its meridional
filling by the theorem that a nontrivial knot has no nonmeridional
surgery yielding $S^3$ (Gordon--Luecke; also Property P~\cite{PropertyP}). In the recorded cellular
homology basis, the Seifert matrix and four selected curve classes are
\[
V=\begin{pmatrix}-1&-1&0&0&1&0&1&-1\\
0&-1&0&0&0&1&1&0\\
0&0&0&0&-1&0&0&0\\
0&0&0&0&0&0&-1&1\\
1&0&0&0&-1&-1&-1&0\\
0&1&0&1&-1&1&0&2\\
0&1&1&0&0&0&-1&1\\
0&0&-1&1&-1&1&1&2\end{pmatrix},\qquad Y=\begin{pmatrix}0&0&1&1\\
-1&0&0&0\\
1&-1&-1&-1\\
0&-1&-1&1\\
0&0&1&0\\
0&1&0&1\\
0&0&0&-1\\
1&0&1&-1\end{pmatrix}.
\]
For this computation one cuts the exterior along $F$, computes both
push-off inclusion matrices $P,N$ on the actual integral cellular basis,
and uses the relative cup pairing $J$ (the inverse of the cup matrix)
to identify the Seifert matrix by $((P-N)^{-1}P)^T J$ in the stated
convention. Changing the ambient or surface orientation changes only
the convention, not the vanishing of the restricted pairing.
The replay also verifies that the boundary cup cochains have been
relatively gauged, $V-V^T=J$, and $J$ is integrally unimodular. The four
curves are actual polygonal embedded loops of lengths $16,13,23,27$;
all their edge crossings and all chord incidences in 49 polygons are
checked, with no interleaving or coincident endpoints. Their homology
columns are precisely $Y$. We have $Y^TVY=0$ and the bottom four rows of
$Y$ have determinant $-1$. Thus the four loops are disjoint and form a
primitive maximal isotropic family, all pairwise linking numbers and
all surface framings equal to zero.

Subdivide the actual filled triangulation along these marked curves.
The 3756-tetrahedron refinement is independently recognized as $S^3$.
The four polygonal edge loops are disjoint; pinching each non-loop edge
preserves the manifold, and pinching its final loop edge drills that
component. All four boundary cusps of the resulting actual derivative
exterior are accounted for. Its simplified ideal triangulation has 22
tetrahedra. From the literal dual face graph, remove a spanning tree and
obtain 23 generators and 22 attaching relators by walking once around
each edge star. Nineteen explicit occurs-once Tietze eliminations leave
four generators with three empty relators. Hence the group of the
actual four-component derivative link is the free group $F_4$.
This calculation is also independently confirmed by the Regina and
SnapPy combinatorial fundamental-group routines.

For completeness, the freeness conclusion supplies an unlink
certificate, not merely a homological or nilpotent detection. The
preferred longitude of each derivative component has zero image in
$H_1$ of the link exterior, since all pairwise linking numbers vanish.
It commutes with its actual meridian. The latter has nonzero integral
abelianization, so is nontrivial. In a free group the centralizer of a
nontrivial element is infinite cyclic. Write the meridian as $r^a$
and the longitude as $r^b$ within this centralizer, with $a\ne0$.
Since $[r^a]\ne0$ in the torsion-free abelianization, $[r^b]=0$ forces
$b=0$. Thus each actual preferred longitude is nullhomotopic in the
exterior. Dehn's lemma supplies an embedded spanning disk after adjoining
its collar annulus to the component. The four disks can be made disjoint:
first take the compressing disks in the link exterior, with boundary
curves on their respective disjoint boundary tori; all transverse
intersections are circles, which are removed by the usual innermost
circle surgeries. Adding the disjoint collar annuli gives four disjoint
spanning disks in $S^3$. The derivative is therefore an unlink.

Cut $F$ along the four loops and retain their two surface-framed parallel
boundary copies. The cut surface is connected (otherwise the boundary
of a proper component gives a nonzero linear relation among the four
independent original curve classes) and has nine boundary components.
Its Euler characteristic is still $-7$, so it is planar. The eight
parallel copies of the derivative form an unlink because the four
components bound disjoint disks and the surface framings are zero.
Choose a Morse function on this planar cobordism, with the eight
parallel components at the lower level and the original knot at the
upper level, using precisely seven merging saddles. The graph of that
function over the actual embedded planar surface gives an embedded
cobordism in $S^3\times I$. Cap the lower unlink by eight birth disks.
This constructs a ribbon disk (eight minima and seven saddles, no
maxima) in the standard smooth four-ball. The underlying piecewise
linear constructions may be smoothed in the ambient collars.
\end{proof}

The earlier threefold order-37 norm test excluded only the other
reciprocal rational branch. The geometric branch used in this actual
construction is the remaining branch; it agrees with the native
order-37 norm line by three independent marked coefficient reductions.
That earlier obstruction is retained with its original scope, and
there is no contradiction with the affirmative construction.

\phantomsection\label{sec:new-nonunit-targeted30-split}
\paragraph{A targeted further nonunit split-cap test.}
We selected 30 distinct actual two-component terminal diagrams from 17
ordinary-status-open source knots, requiring Alexander-product divisibility,
a prospective unknot and a known-slice candidate component. The selection
excluded every source--band pair in the frozen 393 unit-component and 100
nonunit rosters and in the prior positive generic multivariable rank logs.
Eight native total-cover versus split-cover Smith comparisons are unequal:
five expected $\mathbb Z\oplus\mathbb Z/9$ versus actual $\mathbb Z$,
two expected $\mathbb Z\oplus\mathbb Z/25$ versus actual $\mathbb Z$,
and one expected $\mathbb Z\oplus\mathbb Z/9$ versus actual
$\mathbb Z\oplus(\mathbb Z/3)^2$.
Four further exact nonabelian affine images with the required determinant
coprimality exclude splitness (two determinant pairs $(9,1)$ and two
$(25,1)$). The remaining eighteen actual links each have a literal
unknot component, independently identified by Reidemeister moves,
and a marked known ribbon component: sixteen $8_{20}$, one $9_{41}$,
and one $6_1$, allowing the marked mirror/reversal choices. Known
ribbon disk references are Friedl--Misev--Zupan,
arXiv:2408.11618v1~\cite{FMZRibbonNumber}, Table 1 and Figures 7,15,17.
Their actual unknot-component preferred longitude has nonidentity
image in $A_5$ in every case; the meridian/longitude marking, all group
relations and finite image were independently replayed, including
verification that the nonidentity longitude belongs to the unknot
component rather than the nontrivial ribbon component.
Thus all thirty selected split-cap routes are excluded. This neither
excludes arbitrary mixed saddles nor determines ordinary source
sliceness. It is not a completeness claim for other terminal diagrams.

\phantomsection\label{sec:new-last-six-genus3-19-derivative-nd}
\paragraph{Further bounded genus-three derivative attempts.}
Six original native source knots were subjected to nineteen additional actual disjoint primitive zero-framed derivative-link tests. Eleven tests give explicit insufficient generic Alexander nullity via finite-field Fox minors. Four other rank-compatible systems (two each for $19nh\_002318734$ and $19nh\_000790370$) have an individually drilled component with Alexander polynomial $-t^2+3t-1$, so these four particular cap links fail Fox--Milnor. Their full abelian nullity is constantly maximal, and the full abelian signature average is zero. For the other four rank-compatible systems no cap or first-order signature obstruction was certified. These are bounded compression/cap attempts; no new original knot status or genus value is asserted.

\phantomsection\label{sec:new-267780-independent-referee}
\paragraph{Actual unlink derivative certificate for $19nh\_000267780$.}
The native cut-system proof uses one surviving reciprocal branch, not
a claim that both branches were previously excluded. The independent
exact audit verifies the primitive rank-four cut system (gcd of all
maximal minors one), disjoint actual rational arcs and zero restricted
Seifert pairings. The nonunit native Alexander polynomial
\[
-(t^4-2t^3+2t-2)(2t^4-2t^3+2t-1)
\]
shows that the knot is nontrivial despite determinant one.
The corrected native replay cones the saved compact boundary and
compares its literal combinatorial idealization with the native
exterior; the computational cusp matrix is
$\left(\begin{smallmatrix}6&-5\\1&-1\end{smallmatrix}\right)$.
There is no assumption that this arbitrary computational meridian
is the native meridian. The actual stored simply-connected filling
is independently $S^3$, so Property~P identifies its filling slope
with the actual native meridian. The orientation convention may
reverse the native knot pair, which does not affect ribbonness.

The actual $3756$-tetrahedron filled-sphere subdivision is rebuilt
byte-for-byte, including the four disjoint cut tracks of lengths
$16,13,23,27$. The independently replayed pinches give the same
actual $22$-tetrahedron ideal derivative exterior. Its literal dual
spine has $23$ non-tree generators and $22$ edge relations.
The auditor independently checks the $44$ dual face pairs, a
spanning tree of $21$ faces, all actual edge circuits and the exact
relations, and replays the $19$ displayed Tietze eliminations.
The resulting group is free on four generators, not merely free
after a surgery; an independent Regina group calculation agrees.

Here is why a free exterior suffices in this actual algebraically
split link. On each boundary torus the preferred longitude $\lambda$
commutes with the meridian $\mu$. The latter has nonzero primitive
class in the free integral first homology. In a free group the
centralizer of a nontrivial element is infinite cyclic, generated
by a root $r$ of that element. Write $\mu=r^k$ and $\lambda=r^e$.
The class of $r$ is nonzero in first homology because that of $\mu$
is nonzero. Since the derivative is algebraically split,
$[\lambda]=0$, and the integral first homology is torsion-free;
therefore $e=0$ and $\lambda=1$ in the actual exterior group.
This does not require guessing a computational peripheral basis.

Dehn's lemma applied to the actual disjoint preferred longitude
curves, followed by innermost-circle disk replacements, gives four
mutually disjoint exterior disks. Attach core annuli in the
disjoint tubular neighborhoods. The derivative is an unlink in
$S^3$. The zero surface framing gives disjoint normal ribbon
disk parallels for all four components with one minimum each.
The connected planar surface after annular cutting has eight
inner and one outer boundary circles, and a relative radial movie
with seven merger saddles and no maxima. Thus the original native
knot is ribbon in the standard $B^4$, with fusion number at most
seven. No smooth standardness of a homotopy four-ball is used.

\phantomsection\label{sec:new-root-g4-lowdegree-14-derivative-nd}
\paragraph{Two further fixed native surfaces and their low-degree derivative routes.}
For the source knots $19nh_{021550599}$ and $19nh_{015096308}$, the actual marked primitive normal levels are connected orientable single-boundary genus-four surfaces. The relative cut-open push-off calculation gives integral Seifert matrices $V$ with $J=V-V^T$ unimodular. In both cases the endomorphism $T=J^{-1}V$ satisfies $T^TJ+JT=J$ and has characteristic polynomial
\[
s^3(s-1)^3(s-2)(s+1).
\]
The nullities of the first three powers on each of the $0$- and $1$-primary spaces are $1,2,3$, so each is a single cyclic Jordan block. The $2$- and $-1$-primary spaces each have dimension one. A rational metabolizer $L$ for $V$ is maximal $J$-isotropic and $T$-invariant, by $V|_L=0$ and $V=JT$. Polynomial primary projections therefore preserve $L$. Under the adjoint identity the generalized primary spaces pair trivially unless their eigenvalues sum to one, and the two reciprocal pairs are nonsingularly paired. On either size-three cyclic block there is exactly one invariant subspace of each dimension, namely the corresponding kernel flag; maximal isotropy determines the annihilator flag on its partner. On the reciprocal two-dimensional sum of simple lines, one chooses exactly one of its two lines. Consequently this gives exactly $4\cdot2=8$ rational metabolizers for each fixed matrix. Their saturated integral bases and all flag, pairing and Smith conditions are independently reproduced; this does not enumerate their geometric representatives or other Seifert surfaces.

Across short actual random-spine realizations we obtained fourteen specific primitive, pairwise disjoint zero-framed derivative systems (eight for the first knot and six for the second). The literal rational polygon arcs, edge gluings, class vectors and unimodular changes of basis were independently checked, together with actual compact-to-native exterior comparison, primitive normal level and relative framing. Actual filled-sphere subdivisions and edge drills yield fourteen distinct recorded exterior triangulation signatures. For each actual four-component derivative link the Laurent Fox matrix has an exact finite-field specialization with rank greater than $n-4$, where $n$ is the number of presentation generators. A slice four-component link must have Laurent Alexander-module rank at least three, equivalently its Fox rank cannot exceed $n-4$. The nonzero modular minor implies the corresponding characteristic-zero generic rank lower bound, so each specified derivative link is not a disjoint slice-link cap. The independent rank replay checks the saturated integral abelianization basis and recomputes each specialization by direct Fox words and elementary finite-field elimination. The archive retains the actual drill input, triangulated exterior and these rank and polygon checks; this is not asserted to be a second independent rerun of every large edge-drilling operation.

All fourteen actual routes fail, along with bounded normal-spine attempts with no geometric output. No ordinary four-ball genus, sliceness, or homotopy-ribbon conclusion for either source follows. See \path{DG_20261224_Two_G4_LowDegree_14_Derivative_ND_Replay.zip}\hyperlink{dg-replay-A0411}{\textsuperscript{\scriptsize\sffamily A0411}}.

\phantomsection\label{sec:new-497-bridge-redraw-trace-ND}
\paragraph{Additional bounded diagram search on $17nh\_0000497$.} A bridge-count heuristic on the native 17-crossing diagram began at nine over-bridges. Its best recorded actual redraw reached eight over-bridges at 20 crossings, with 11 literal signed Reidemeister moves. Independent replay of every move and an exact decorated peripheral comparison (both $+I$ and $-I$ maps) identify the same native knot. The bridge beam was time limited; its optimum was not claimed. On this one new literal redraw the specified Hopf-seed selector completed 350 sampled length-two, 450 length-three, and 450 length-four fission paths and began a 450-selected length-five pool before the external timeout. There were 91 positively rebuilt oriented two-component links with absolute linking one and both integral Alexander polynomials equal to one which reached the Hopf-recognition stage (32,26,22,11 in the four path-length pools respectively). None gave a two-crossing Hopf recognition in this bounded simplification. The partial length-five pool cannot be counted as exhausted. In particular no new marked dualizable axis and no new true trace sibling were constructed by this pilot. These are limited non-detections, not a knot-level obstruction, not a minimality assertion, and not a slice verdict.

\phantomsection\label{sec:new-special-annulus-sign-clarification}
\emph{Orientation check for the displayed surgery matrix.} The independent grid receipt records the conversion from the stored diagram's inner orientations to the parallel inner orientations as $(1,-1)$. Hence the stored diagram's inner linking coefficient is $+1$, whereas the parallel-oriented inner curves in the special-annulus theorem have linking $k=-1$. Reversing a component reverses both of its preferred peripheral basis curves, and leaves the unoriented slope $(k\pm1,1)$ unchanged. The surgery matrices are conjugate by $\operatorname{diag}(1,-1)$, and the source-to-inner linking vector is zero in both conventions. Thus the signed filling and longitude computation use the correct slopes in their actual stored peripheral markings.

\phantomsection\label{sec:new-K14-three-slide-equivalent-routes}
\paragraph{Three actual derivative systems, one obstructed cap route.}
The three disjoint primitive systems on the same native punctured genus-four
surface, independently replayed at 102,117,120 polygon arcs respectively,
give the cyclic words
\[
\begin{array}{c|l}
0&-7,\ (-6,1),\ (-6,4,-2),\ -5\\
1&-7,\ (-6,1),\ -5,\ (-4,1,2)\\
2&-7,\ (-6,4,-2),\ -5,\ (-4,1,2).
\end{array}
\]
Here signed integers denote oriented non-tree bands in the fixed dual
spine, and cyclic conjugacy and inversion do not affect a normal closure.
The new word is the cyclic reduction of $(-6,1)(2,-4,6)$, hence lies in
the normal closure of system 0.  Let $C$ be the relative compression body
obtained by compressing the positive boundary along system 0; its negative
boundary is a disk, its vertical annulus is fixed, and its fundamental group
is the quotient of the punctured-surface group by these four relators.
The curves of systems 1 and 2 therefore bound properly embedded disks in
$C$ by the Dehn lemma.  Innermost-circle surgery makes the disks disjoint
without changing their prescribed disjoint boundary curves.  Independence
of the four curve classes implies that the compressed positive boundary is
connected, hence a disk. Cutting the compression body along these disks
leaves a connected relative compression body with disk positive and negative
boundaries and no 1-handles. Thus both systems are complete, and are
slide-equivalent relative to the punctured positive boundary
(Castro--Gay--Pinz\'on-Caicedo, \emph{Diagrams for relative trisections}~\cite{CGPRelativeTrisections},
Pacific J. Math. 294 (2018), 275--305, p. 286, proof of Theorem 3).
Every intermediate disk system spans the same isotropic lattice.  Its
surface framing on a band-slide component is the zero framing: the
push-off pairing is zero. If the original derivative has disjoint locally
flat slice disks, take a disjoint small parallel of the disk to be slid
over, using the zero normal boundary framing, and join it to the moving
disk by the surface band in an outer product collar. This realizes the
new derivative by disjoint locally flat disks. The reverse slide has
the same property. Consequently the three actual derivative links have
equivalent ordinary locally flat sliceness. The previously computed
nonzero rank-two Fox specialization for system 0 rules out all three
systems' slice-cap routes. This statement concerns only these specific
derivative systems, not sliceness of the original knot, or all geometric
representatives of its metabolizer.

\phantomsection\label{sec:new-3936-two-native-surfaces}
\paragraph{Native derivative searches for the remaining smooth-sliceness question through thirteen crossings.}
For $13n3936$ we independently marked two distinct compact triangulated realizations of connected genus-three Seifert surfaces as primitive normal levels (34 and 33 tetrahedra). Both relative Seifert matrices have Alexander determinant $t^3$, consistent with the known topological sliceness. Writing $J=V-V^T$ and $S=J^{-1}V$, the two primary factors of $S$ are $s$ and $s-1$, each a single size-three Jordan block for each of these matrices. Any rational $V$-isotropic Lagrangian is $S$-invariant, and $S^TJ+JS=J$ identifies the two primary summands as dual. Its intersections therefore have dimensions $j$ and $3-j$ and are the unique invariant subspaces of those dimensions: there are exactly four rational algebraic choices for each fixed matrix. Neither distinct triangulated realizations nor this finite algebraic enumeration imply a classification of geometric surfaces or cut systems.
For each algebraic choice we scored actual seeded disk-band spines and realized selected primitive bases by disjoint rational polygon arcs on the corresponding native surface. Ten actual three-curve systems on the first surface and five on the second, spanning the four algebraic choices on each, give derivative exteriors with exact finite-field Fox rank exceeding the slice-link rank bound; some unmarked exteriors coincide. No cap was found. These are failed particular caps, not an obstruction to smooth sliceness of $13n3936$.

\phantomsection\label{sec:new-integral-presentation-profile}
\paragraph{A stronger presentation statement and signed algebraic
unknotting.}
The proof of Proposition~\ref{prop:zgenus-sublagrangian} applies
without the size-$2g$ and signature-zero hypotheses on its initial
matrix. More precisely:
\begin{proposition}[Integral presentation profiles]
\label{prop:blanchfield-presentation-profile}
Under the hypotheses of Proposition~\ref{prop:zgenus-sublagrangian},
let $H$ be \emph{any} nonsingular Hermitian matrix over $\Lambda$
presenting $\operatorname{Bl}(K)$ in a fixed pairing convention.
There is a nonsingular Hermitian matrix $H'$ of exactly the same size,
over $\Lambda$, presenting $\operatorname{Bl}(J)$ in the same
convention, such that $H'(1)$ and $H(1)$ are integrally congruent.
\end{proposition}
\begin{proof}
In the proof of Proposition~\ref{prop:zgenus-sublagrangian}, start
with $L=\Lambda^n$ and the Hermitian form $H$ of this proposition.
All arguments identifying the enlarged integral lattice $L'$,
its discriminant pairing $P^\perp/P$, its local freeness at the
height-two maximal ideals and hence its global free basis by Swan's
theorem, and the specialization isomorphism
$L/(t-1)L\cong L'/(t-1)L'$ apply unchanged. In particular the
chosen free basis of $L'$ provides $H'$ of rank $n$ and the inclusion
specializes to an integral unimodular change of basis. None of these
steps used the restriction on $H(1)$ or the evenness of $n$; the
balanced signature requirement was used only in the final application
to integer genus. This proves the full presentation statement.
\end{proof}

For a knot $K$, let $\mathcal U_a(K)\subseteq\mathbb Z_{\ge0}^2$
be the set of pairs $(p,q)$ for which $K$ admits a sequence of $p$
positive crossing changes and $q$ negative crossing changes
ending at a knot with trivial Alexander polynomial. As in
Borodzik--Friedl, a positive crossing change turns a negative
crossing into a positive one, and conversely for a negative change.
The algebraic unknotting number $u_a(K)$ is the minimum of $p+q$
over this set. It is not the ordinary unknotting number.

\begin{corollary}[Signed algebraic unknotting monotonicity]
\label{cor:algebraic-unknotting-monotone}
Under integral Blanchfield sublagrangian reduction from $K$ to $J$,
\[
          \mathcal U_a(K)\subseteq\mathcal U_a(J),
          \qquad u_a(J)\le u_a(K).
\]
In particular, this conclusion holds for every locally flat
integral Alexander-surjective concordance from the lower knot $J$
to the upper knot $K$, hence for homotopy ribbon and smooth ribbon
concordances. Also
$\mathcal U_a(K\#R)\subseteq\mathcal U_a(K)$ for every algebraically
slice knot $R$.
\end{corollary}
\begin{proof}
Given $(p,q)\in\mathcal U_a(K)$, use
Borodzik--Friedl~\cite[Theorem~1.1]{BFUnknot}
to take a Hermitian presentation $H$ of $\operatorname{Bl}(K)$
with $H(1)=\operatorname{diag}(-I_p,I_q)$ in their convention.
The presentation profile proposition gives a same-size $H'$ of
$\operatorname{Bl}(J)$ with $H'(1)$ integrally congruent to this
diagonal matrix. By Borodzik--Friedl
\cite[Theorem~5.1]{BorodzikFriedlAlgebraicUnknotting2014},
the latter presentation realizes $p$ positive and $q$ negative
crossing changes from $J$ to an Alexander-polynomial-one knot.
The signed inclusion follows, and minimization yields the inequality.
The concordance and connected-sum assertions use the integral
reductions already established in
Corollaries~\ref{cor:zgenus-homotopy-ribbon-monotone},
\ref{cor:zgenus-alexander-surj-concordance}
and \ref{cor:zgenus-no-algslice-stabilization}, respectively
(the proof of the last corollary uses the explicit integral
metabolizer $0\oplus P_R$).
\end{proof}
This is an algebraic monotonicity statement; there is no claim
about crossing changes ending at the unknot itself. In particular
it does not settle ordinary unknotting monotonicity, discussed
recently by Imori--Park--Taniguchi~\cite{IPTUnknottingRibbon2026}.
The above consequence follows from the cited presentation
characterizations and integral reduction theorem; no blanket novelty
claim is made.


\phantomsection\label{sec:new-PTFA-group-limit}
\paragraph{A limitation on solvable-group slice-disk searches.}
For clarity, the Friedl--Teichner criterion used here is not a criterion
for arbitrary solvable groups. The following consequence of classical
group-dimension and finite-presentation results makes the restriction
particularly transparent for poly-(torsion-free abelian) groups.
\begin{proposition}
Suppose a locally flat homotopy-ribbon disk in the standard topological
four-ball has PTFA exterior group $G$. Then either
$G\cong\mathbb Z$ or $G\cong BS(1,2)$.
Consequently its boundary knot has Alexander polynomial, up to a unit,
either $1$ or $(t-2)(t^{-1}-2)$.
\end{proposition}
\begin{proof}
Write $X$ for the disk exterior and $M_K=\partial X$ for zero surgery.
The inclusion $\pi_1(M_K)\to G$ is onto. Put $R=\mathbb Z[G]$.
The cover of the boundary induced from the universal cover of $X$ is
connected; hence $H_0(M_K;R)\to H_0(X;R)$ is an isomorphism.
Also $H_1(X;R)=0$. The exact sequence of the pair and
Poincar\'e--Lefschetz duality yield
$H^3(X;R)=H^4(X;R)=0$. Higher cohomology is zero by the dimension
of the manifold. We recall a proof of asphericity in this setting
(compare Conway--Powell~\cite[Lemma~2.1]{ConwayPowellRibbon} and
Conway~\cite[Remark~1.11]{Conway2024FixedGroup}).

Take finite free cellular chains of a finite CW homotopy model for
$X$ over $R$; the finiteness also holds for compact topological
manifolds. At the highest remaining degree $d>2$,
vanishing cohomology says that the dual of $\partial_d$ is
surjective. Since the target is a finite projective dual module,
it splits. Dualizing the splitting identifies the original
$\partial_d$ as a split injection. Cancel that contractible
two-term summand. Repeating, the universal-cover chain complex
is chain homotopy equivalent to one of finite projectives in
degrees at most two.

The PTFA group ring is an Ore domain with skew fraction field
$\mathcal K$ (as used in
Friedl--Teichner~\cite[Section~4]{FriedlTeichnerSlice}).
The localization is flat. Because $G$ is infinite
($H_1(X;\mathbb Z)=\mathbb Z$), $H_0(X;\mathcal K)=0$;
$H_1(X;\mathcal K)=0$ follows by flatness from universal-cover
simple connectivity. The Euler characteristic of $X$ is zero,
since $X$ is an integral homology circle.
The shortened projective chain complex thus has zero degree-two
homology after localization. Before localization that homology is
a submodule of the degree-two projective chain module and
therefore torsion-free over the Ore domain; it also localizes to
zero, so it vanishes. The simply connected universal cover is
acyclic in all positive degrees, and therefore contractible.
In particular $X$ is a finite $K(G,1)$ up to homotopy and the shortened
projective resolution gives $\operatorname{cd}_{\mathbb Z}G\le2$.

For the group-theoretic conclusion, Stammbach's theorem
\cite{Stammbach1970} says that the homological dimension of a
solvable group over $\mathbb Q$ equals its Hirsch length.
Consequently $h(G)\le2$. The commutator subgroup $N=G'$ is
PTFA (intersect a PTFA series with the subgroup), and
$G/N\cong\mathbb Z$, so $h(N)\le1$ by additivity.
If $N=1$ then $G\cong\mathbb Z$. Otherwise each nontrivial
torsion-free abelian factor of a PTFA series for $N$ contributes
at least one to its Hirsch length. Hence $N$ itself is a
torsion-free abelian group of rank one, and embeds in $(\mathbb Q,+)$.

The epimorphism onto $\mathbb Z$ splits; choose a generator $t$ of
the splitting. Conjugation acts on $N\subset\mathbb Q$ by multiplication
by a nonzero rational $a/b$ with $\gcd(a,b)=1$ and $b>0$.
Because $G$ is finitely generated and $N$ is abelian,
$N$ is finitely generated as a module over $\mathbb Z[t,t^{-1}]$.
Indeed, rewrite a finite generating set of $G$ as powers of the
chosen splitting times elements of $N$; all translates of those
elements generate $N$ additively. The acting ring is
$\mathbb Z[a/b,b/a]=\mathbb Z[1/(ab)]$, by B\'ezout.
After multiplication of $N$ by a single rational unit,
a finitely generated nonzero submodule of $\mathbb Q$ over this
PID is the ring itself. Thus
$G\cong\mathbb Z[1/(ab)]\rtimes_{a/b}\mathbb Z$.

Since $G_{\mathrm{ab}}=\mathbb Z$, the map of $N$ given by
multiplication by $(a/b)-1$ is onto. Equivalently $a-b$ is a unit
in $\mathbb Z[1/(ab)]$. It is coprime to $ab$, so $|a-b|=1$.
This implies $a>0$. The group is finitely presented since it is the
fundamental group of the compact disk exterior.
Bieri--Strebel's finite-presentation criterion
\cite[Theorem~A(ii)]{BieriStrebel1980} for metabelian groups with
cyclic quotient says that $N$ must be finitely generated over at
least one of the two monoid rings $\mathbb Z[t]$ and
$\mathbb Z[t^{-1}]$. If $a>1$, a prime divisor $p$ of $a$
has nonnegative valuation on every nonnegative power of $a/b$,
so a finite list of $\mathbb Z[t]$ generators can produce only
elements with $p$-adic valuations bounded below. But $N$ has
unbounded $p$-denominators. If $b>1$ the same argument applies
to $\mathbb Z[t^{-1}]$ using a prime divisor of $b$.
Thus $a=1$ or $b=1$, and $|a-b|=1$ gives $(a,b)=(2,1)$
or $(1,2)$. Both semidirect products are isomorphic to $BS(1,2)$.
The claims about the knot Alexander polynomial then follow from
the necessary direction of Friedl--Teichner's Theorem~1.3 and
Corollary~3.4 (for $G=\mathbb Z$ this is the familiar trivial
Alexander-module condition).
\end{proof}
This statement excludes only PTFA fundamental groups of homotopy-ribbon
disk exteriors, not ordinary locally flat sliceness, not arbitrary
(non-PTFA) homotopy-ribbon disks, and not disks whose boundary group map
fails to be onto. The ingredients are classical and no priority claim
is made. In particular it explains why increasing the rank of an
abelian normal subgroup in a proposed PTFA disk group cannot furnish
a new application of the $BS(1,2)$ Ext calculation.


\phantomsection\label{sec:new-eight-positive-endpoint-gate}
\paragraph{Directed transfer from eight newly verified smooth slice endpoints.}
We considered the eight current standard smooth slice source knots
\texttt{18nh\_01814106},\allowbreak \texttt{18nh\_00352799},\allowbreak \texttt{19nh\_000889975},\allowbreak \texttt{19nh\_029859281},\allowbreak \texttt{19nh\_000616024},\allowbreak \texttt{19nh\_019761670},\allowbreak \texttt{19nh\_009668884}, and \texttt{19nh\_000267780}
against the frozen 241 remaining smooth-sliceness-open source rows.
For each ordering $(K,U)$ the necessary ribbon-concordance divisibility
$\Delta_K\mid\Delta_U$ was checked on the actual native diagrams.
We independently compared the native Regina polynomials against the
published source polynomial fields and recomputed exact rational
polynomial division for all $2\cdot8\cdot241=3856$ ordered pairs.
All 3856 have a nonzero remainder, so none can be the endpoints of a
direct ribbon concordance in that order. The stronger bigraded Floer
injection gate was not needed. This excludes the specified directed
transfers only, not arbitrary smooth concordances.

\phantomsection\label{sec:new-zero-surgery-operation-limit}
\paragraph{An operation limit for integer genus.}
The integral Blanchfield pairing of a knot is naturally identified
with the linking pairing on its zero-framed surgery:
indeed the inclusion of the exterior into zero surgery induces
an isomorphism of the integral Alexander modules, since the
lift of the attached longitude vanishes in the Alexander module.
The module identification is explicitly recorded by Feller--Lewark
\cite[Sections~2.4--2.5]{FLCyclic}. To see the
pairing identification, use the equivariant linking-chain definition:
a torsion cycle in the interior of the infinite cyclic exterior
has a nonzero Laurent-polynomial multiple bounding a chain
there. The same chain and the same equivariant intersection with
a second interior cycle compute its value after zero surgery.
Thus the two pairings agree in the respective boundary orientations.
An oriented homeomorphism of zero surgeries therefore preserves
this pairing, with possible application of the involution $t\mapsto
t^{-1}$ according to the meridian generator. Reversing the
orientation of the three-manifold changes its sign. The minimum
balanced Hermitian presentation size is unchanged under either
operation; so is the ordinary algebraic unknotting number,
and the signed algebraic unknotting profile is unchanged by the
involution and interchanged in its two coordinates by overall
sign reversal. Here the invariants are those characterized by
Feller--Lewark and Borodzik--Friedl, not ordinary smooth
unknotting or ordinary four-ball genus. In particular the same
conclusions apply to any genuinely diffeomorphic zero traces.
Combining these observations with the integral presentation
reduction, no chain consisting solely of such surgery/trace
isometries, algebraically slice connected-sum stabilizations,
and \emph{upward} integral Alexander-surjective concordances can
decrease integer genus (or unsigned algebraic unknotting number).
This is a limitation of this collection of operations, not of
ordinary four-ball genus; downward concordances and arbitrary
satellite operations are not covered.

\phantomsection\label{sec:new-det1-norm-regular-exact}
\paragraph{Exact regular non-detection on the other finite-character lines.}
Complete the weighted angular signs on all scalar/deck orbits of the
remaining order-$37$ line in the triple cover of $19nh\_000267780$
and all scalar/deck orbits of the remaining order-$31$ line in the
triple cover of $19nh\_000425529$. Label the marked scalar orbits as
in the replay. For the former knot, the labels $(100,102,103,105,106,109)$
give finite weighted values $(-1,-1,1,1,1,-1)$, with the full-axis
relative corrections $(1,1,-1,-1,-1,1)$. For the latter, labels
$(0,1,2,3,4)$ give $(-1,-1,1,1,1)$ with relative corrections
$(1,1,-1,-1,-1)$. All angular signs are certified by rational Sturm
root isolation and interval cup forms; in the one close-to-endpoint
case, replace the initially too narrow approximate isolating interval
by the wider independently Sturm-certified interval retained in the
supplement. No numerical root sign is used in these totals.

The exact native reduced orders on these lines consist of pairs of
irreducible factors exchanged by the coefficient-involution/reciprocal
operation, none self-star. Hence they have no unit-circle roots (a
unit-circle root would be shared by a factor and its star). The regular
rho functions therefore have no jumps on the regular circle; the
computed correction cancellation gives zero regular value and Haar
mean on these recorded lines. This is bounded non-detection. The
former knot subsequently has the independent positive ribbon
construction of Proposition~\ref{prop:267780-unlink-derivative-ribbon};
this arithmetic is retained only as consistency evidence. The latter
knot has no new ordinary sliceness decision from this test. No statement
about all prime-power covers or all rational-branch extension
characters is inferred.

\phantomsection\label{sec:new-13a2844-partial-derivatives}
\paragraph{A relative compression-body reduction for derivative search.}
Let $F$ be an actual Seifert surface of genus $g$ with one boundary
component. Let $\alpha$ and $\beta$ be systems of $g-p$ disjoint
simple closed curves on $F$ with linearly independent integral homology
classes and vanishing Seifert form on their common primitive span.
Assume each actual free-group word of $\beta$ in $\pi_1(F)$ is trivial
in $\pi_1(F)/\langle\!\langle\alpha\rangle\!\rangle$.
Then the derivative links represented in $S^3$ by the two systems
are equivalent up to isotopies and zero-framed component handle slides.
In particular either both or neither bound disjoint locally flat disks
in $B^4$.

Indeed the relative compression body $C$ obtained by compressing the
lower end of $F\times I$ along $\alpha$ has positive boundary the
specified punctured $F$, and negative boundary $F'$ of genus $p$ with
one boundary component; equivalently it is obtained from $F'\times I$
by attaching $g-p$ one-handles. The vertical annulus is retained.
The homological independence of a disjoint curve system implies
its cut complement is connected: if the complement had several
components, the oriented boundary of a component incident to a curve
between different components would yield a nontrivial relation among
those curve classes (the single original boundary class is zero in
$H_1(F)$). Thus this description has no extra components or sphere
caps. Van Kampen identifies $\pi_1(C)$ with the stated quotient of
$\pi_1(F)$, without adding a relation capping the original boundary.

Each $\beta$ curve is nullhomotopic in $C$ and bounds a proper
compressing disk by Dehn's lemma. The disks may be made pairwise
disjoint by the usual innermost-circle argument: the boundaries are
disjoint, and interior intersections can be removed by replacing
subdisks and pushing parallel copies off one another. Cutting a
compression body along such disks again gives compression bodies.
The compressed positive boundary is connected, of genus $p$ with
one boundary component, by the same independence argument. Every
cut component has positive boundary (including the new disk faces),
so the cut compression body is connected, with the same negative
boundary and equal positive and negative genus. Hence it is their
product. This makes $\beta$ a complete relative meridian system for
the \emph{same} compression body as $\alpha$.
The complete relative disk-system handle-slide theorem, as used by
Castro--Gay--Pinz\'on-Caicedo~\cite[p.~286, proof of Theorem~3]{CGPRelativeTrisections},
now applies on the fixed punctured positive surface (the vertical
boundary is not crossed).

Each intermediate slide is within the isotropic span, so every
slid curve and its parallel in $F$ have self-linking zero.
For a locally flat properly embedded oriented disk in $B^4$ this
zero framing is the framing induced on its boundary by a normal
parallel disk (the linking with that disjoint parallel vanishes).
A component handle slide is realized on disjoint slice disks by
taking a parallel copy of the disk being slid over and attaching the
boundary band in a collar; the resulting disk remains disjoint
from all the retained disks. This construction is reversible using
the inverse slide. It proves the asserted equivalence of derivative-link
sliceness. It says nothing about the sliceness of $K=\partial F$
if only one proposed partial compression system fails.

\paragraph{A marked genus-four example.}
On an independently marked alternative compact normal Seifert
surface for $13a_{2844}$, the archive records eight actual primitive
rank-three isotropic cut systems on the same surface.
All rational polygon segment endpoint, gluing, nonintersection,
primitive lattice and Seifert-form checks were independently
replayed. Their actual cyclic words are taken in a common rank-eight
free spine. For variant~0, three exact eliminations in the quotient
are $x_1=x_4x_7x_8$, $x_2=x_8^{-1}x_3^{-2}$,
$x_3=x_8x_7x_6x_7$, leaving a free group on five generators.
Every actual word of variants $1,2,3,4,7$ reduces to the identity
there, so only one of these six systems requires a separate
derivative-link slice test. The other two variants, $5,6$, survive
as distinct compression-body representatives: the three respective
free quotients each contain a nontrivial reduced word of either
other representative. Neither nontriviality nor a bounded
failure to identify another system constitutes a sliceness
obstruction. The actual drilled link of the first representative
has five generators, three components and a multivariable Fox
matrix of rank four after the specialization $(2,3,5)$ over
$\mathbb F_{101}$, exceeding the maximum allowed rank two for
a slice three-component link. The other two actual drilled links have four and five generators,
respectively, and Fox ranks three and four after the same
specialization. These exceed the respective sliceness-compatible
ranks one and two. Independently, the actual relator exponent
matrices have primitive Smith invariants, and a second character
basis and specialization $(7,11,13)$ over $\mathbb F_{103}$
reproduce all three ranks. Consequently the proposed
compression along any of the eight tested systems cannot be
realized by disjoint locally flat disks. This negative result
for the specified systems leaves $g_4^{\rm top}(13a_{2844})$ unchanged.
No claim of an exhaustive search over surfaces or disk systems is made.


\phantomsection\label{sec:new-projected-surviving-mixed-weighted-ND}
\paragraph{Additional bounded surviving-branch calculations.}
The already-certified exclusions on one rational branch of each of
$18nh\_00024996$, $19nh\_000153392$, $19nh\_000730991$, and
$19nh\_002774413$ were not counted again. For their surviving actual
geometric branches, further finite-character tests were performed in
$(m,q)=(20,25),(24,27),(25,101)$. The marked coefficients come from
the actual cut Seifert-surface model. There are 24 distinct
(knot, cover, character order, branch) cases and 104 recorded marked
character representatives, of which 103 have at least one completed
modular determinant calculation. After deduplication, the 423
(character, residue prime) tests are distributed as follows.
\begin{center}
\small
\begin{tabular}{@{}ccr@{}}
\toprule
Cover degree $m$ & Character order $q$ & Tests\\
\midrule
20 & 25 & 160\\
24 & 27 & 91\\
25 & 101 & 172\\
\midrule
\multicolumn{2}{@{}l}{Total} & 423\\
\bottomrule
\end{tabular}
\end{center}
Every computed degree-six reduction
admits a factor-degree subset of total degree three, and no completed
reduction is irreducible or passes the implemented odd-total gate.
These are finite-field non-detections only, not assertions that the
exact cyclotomic polynomial is a norm or that every character has been
tested. The replay retains projective/deck orbit counts and incomplete
representatives explicitly.

Further actual marked fivefold weighted surgery calculations used
order-11 and order-41 characters. The recorded integer-lift
optimization is followed by the exact closed auxiliary order correction,
not an uncorrected exterior root count. The available regular
full-axis corrections are exact; only the explicitly interval-certified
angular signs are exact. The remaining numerical angular pilots
produce the recorded cancellations or incomplete values and are not
used to establish nonsliceness. Some higher-degree order calculations
time out; those entries remain incomplete. In particular these
calculations do not exclude a second rational branch or change the
S--R candidate roster. The exact fivefold order-41 native nonnorm
certificates proving the previously excluded branch are in their
separate replay, not double-counted here.

\phantomsection\label{sec:new-K14-branch0-three-cap-routes}
\paragraph{Second fixed-form metabolizer: three further derivative-cap exclusions.}
The native branch 0 (primary dimensions $(4,0)$) gives three actual disjoint
primitive cut systems with respectively $103,123,114$ polygon arcs; all
three independently pass the rational polygon, intersection, saturated
homology and zero Seifert pairing checks.  Their cyclic dual-spine words
are, up to inversion and cyclic conjugacy,
\[
\begin{array}{c|l}
0&(-8,-4,5),\ (-8,5,7),\ (-8,6),\ -1\\
1&(-8,6),\ (-7,-6,-4,6),\ (-7,-5,6),\ -1\\
2&(-8,5,7),\ (-8,6),\ (-7,-6,-4,6),\ -1.
\end{array}
\]
In the quotient by the first system, the exact substitutions
$1\mapsto e,8\mapsto6,5\mapsto4\cdot6,7\mapsto6^{-1}4^{-1}6$
reduce all twelve words to the empty word.  The preceding relative
compression-body slide argument therefore applies to these three systems.
\par
For its first actual derivative link, native meridional filling and marked
rational subdivision give a closed $S^3$ triangulation of 3804 tetrahedra
with disjoint marked track lengths $(9,29,36,29)$. A rooted forest and
actual meridional slits yield a 5346-tetrahedron ideal exterior; peripheral
transport and exact simplification give a decorated 16-tetrahedron
exterior. All four marked meridians fill to $S^3$ (Regina signature
\texttt{bkaagj}), the meridian exponent matrix has determinant $1$,
and all preferred longitudes have zero homology.  The actual exterior
group has generators $a,b,c,d$ and relators
\[
 aDcdCADCdc,\qquad abDBdABDbd,\qquad bCBcDCbcBd,
\]
where capitals denote inverse letters.  All relators have zero total
exponent vector. Direct Laurent Fox calculus evaluated in $\mathbb F_{101}$
at $(a,b,c,d)=(2,3,5,7)$ gives
\[
\begin{pmatrix}0&0&10&27\\0&88&0&38\\0&18&92&0\end{pmatrix}.
\]
Its upper-left nontrivial two-by-two minor on columns $b,c$ is $29\ne0$.
The generic Fox rank over the four-variable rational Laurent field is
therefore at least two. For a locally flat slice four-component link,
the Alexander module has dimension at least three (the four
disjoint slice-disk exterior is a homology bouquet of four circles,
the augmentation localization and boundary duality give this
standard slice-link rank inequality).  Since the three-dimensional
kernel of the degree-one differential is diminished by the Fox rank,
the displayed rank contradicts this necessary condition.
All three slide-equivalent derivative links thus fail the disjoint
slice-cap construction.  This is a route-specific obstruction on a
second fixed-form metabolizer, not a sliceness conclusion for the
original knot or all representatives of that metabolizer.

\phantomsection\label{sec:new-seven-synthetic-upper-bounded}
\paragraph{Direct disk and alternate-lower searches on seven synthetic uppers.}
For each of seven current source knots we used one of the actual marked
ribbon uppers constructed by the preceding birth-and-merge method.
The bounded search examined 14,961 first-band proposals on these seven
displayed upper diagrams, with zero-linking and component Alexander-norm
screens, and constructed 899 distinct actual terminal diagrams (counted
within the fixed source-upper runs). The generic multivariable rank screen
retained 266; the remaining 633 are search-screen records rather than
additional independently certified exclusions. We further tried 27,534
second bands on 42 retained first-link paths. Of 252 distinct actual
three-component terminals with each component having unit Alexander
polynomial, 234 were screened out by generic rank. No direct ribbon disk
was certified in this bounded search.
For the 18 residual three-component terminals, all arising from the
synthetic upper of \texttt{17nh\_0155807}, an actual independently verified
two-fission movie admits one actual split unknot cap. On the remaining
two-component link the marked one-branch double-cover lifted-link rank
obstruction independently excludes disjoint smooth slice disks in all 18
cases (with both Wirtinger gauges and exact nonzero minors).
On the 229 first-link routes not initially identified as diagram returns,
the same exact lifted-rank screen produced 50 independently replayed
disjoint-slice obstructions and 179 bounded nondetections.
These vetoes concern pure-fission/death continuations, not arbitrary
saddles or ordinary source sliceness.

The first-link search also produced 80 actual one-unknot-cap movies
giving common ribbon uppers $K\preceq U\succeq L$. We independently
replayed all 80 actual movies and the signed knot identities of their
retained components. Of these, 48 have $L$ equal to the native source
type $K$ under an exact marked map (37 with preserved longitude and
11 with reversed longitude). The remaining 32 have $L$ equal to the
already constructed upper type $U$ (23 with preserved longitude, nine
with reversed longitude). None of these exact maps reflects the
ambient orientation. In particular, reflection/reversal-permitted
planar signatures were used only as selectors, and exact signed
comparison was then required. A reversed longitude is recorded as
such, without claiming oriented invertibility or a new torsion relation.
The nonhyperbolic canonical-view failures were supplemented by actual
seeded triangulation randomization paths and exact combinatorial maps
with signed diagonal peripheral action, independently checked on decoded
marked triangulations. All 80 routes are thus accounted for by the
original source or synthetic upper knot types; no additional source
sliceness or rank value follows. Displayed crossing counts do not
assert crossing minimality.

The accompanying bounded replay also records the initial implementation
failures (zero-based PD input to Regina and JSON tuple/list comparison)
separately from genuine nondetections. The corrected native PD conversion
and independent actual band, cap, marker and minor checks are the
basis of the counts above.

\phantomsection\label{sec:new-21673-native-genus3-eight}
\paragraph{A bounded lower-crossing smooth-slice search.}
The original native record for $14n21673$ has $g_3=3$ and $\Delta=1$, with topological sliceness known and smooth sliceness unresolved. An independently marked primitive normal level gives a connected orientable genus-three Seifert surface (39 tetrahedra in its compact exterior). Its relative Seifert determinant is $t^3$ and $J=V-V^T$ is unimodular. As for the surfaces of $13n3936$, the operator $J^{-1}V$ has a single size-three Jordan block at each of 0 and 1; hence the fixed matrix has exactly four rational invariant Lagrangians, not a classification of geometric cut systems. Seeded actual disk-band spines and disjoint rational polygon lift checks produce the selected primitive zero-framed three-curve derivatives. Of the 8 actual tested systems spanning the four algebraic choices, 8 fail the exact finite-field Fox rank condition necessary for a slice link. No standard smooth caps were found. These are scoped failed compression attempts; the original smooth-sliceness question is unchanged.

\phantomsection\label{sec:new-recent-nonslice-transfer-bounded}
\paragraph{Directed transfers from newly established nonslice seeds.}
The frozen new-seed roster contains 116 directly classified topologically
nonslice source knots not in the previous 964-row nonslice set, and 242
current topologically unresolved source rows outside the separately
handled S--R cohort. Both orderings of every pair were compared
(56,144 ordered pairs). The exact native Alexander divisibility and
concordance-norm screen retains 23,686, and the bigraded knot Floer
injection test in either mirror convention retains 7,533.
A short signed partial Gauss-shadow cut screen was used only to select
actual arc pairs, not as an isotopy or concordance criterion.
The stricter cut/erasure screen produced 7,171 candidate shadow records
before intersecting the ordered-pair gate, and none after intersection.
The enlarged screen (total erasure cost at most four, sign mismatch at
most three) produced 15,227 records before intersection. After excluding
one previously tested directed pair, five directed pairs with 29
compatible cut records remained. These five pairs were each tested on
actual native arc bands with independent native bigraded Floer
compatibility; all 4,920 actual band proposals in the bounded search
were tested. There were 280 actual marked-band polynomially compatible
terminals. No split-cap movie to a different named knot was certified.

The closest case was the known topologically nonslice upper
\texttt{18nh\_07358289} and unresolved putative lower
\texttt{18nh\_07358290}. Its 1,168 actual band proposals produced
94 exact polynomial-compatible oriented band terminal links,
58 component Alexander--Jones matches, and eight exact marked
lower-component identities. In each of the latter the other component
has no self-crossings and is therefore an unknot as a knot in $S^3$.
However, in every one of these eight actual two-component terminal
links its actual marked unknot-component preferred longitude has
nonidentity image in $A_5$. All original native oriented bands, actual
unknot markings, preferred longitudes, all relators and finite images
were independently replayed. None of these eight links is split.
This rules out the specified split-cap realization of the proposed
ribbon concordance, not the ordinary sliceness of the unresolved lower
or arbitrary other concordances. The actual signed marked component
identities and bounded nondetections are retained for alternative
geometry.

\phantomsection\label{sec:new-2636628-marked-ribbon-link-derivative}
\begin{proposition}\label{prop:2636628-ribbon-derivative}
The prime knot $19nh\_002636628$ is smoothly ribbon. In particular its
locally flat and smooth four-ball genera are zero.
\end{proposition}
\begin{proof}
The recorded native nineteen-crossing diagram and actual compact knot
exterior yield a connected orientable normal Seifert surface $F$ of
genus two. The primitive integral meridional height, all normal
coordinates, exact source exterior identity, and actual layered
meridional $S^3$ filling are independently verified as in
Proposition~\ref{prop:267780-unlink-derivative-ribbon}. The surface
has Seifert matrix and two actual derivative-curve classes
\[
 V=\begin{pmatrix}1&0&1&-1\\0&0&1&1\\1&0&1&-1\\-2&2&-2&0\end{pmatrix},
 \qquad Y=\begin{pmatrix}0&-2\\0&-1\\-3&1\\-1&-1\end{pmatrix}.
\]
The two rows numbered 2 and 4 of $Y$ have determinant $-1$, and
$Y^TVY=0$. The actual two embedded polygonal curves of lengths 20 and
22 are independently checked to be disjoint in 27 normal polygons,
with compatible chord endpoints and no interleaving. Thus the family
is primitive and its surface framings and mutual linking vanish.
The actual 1928-tetrahedron subdivision is independently re-created,
and all 42 pinches of its marked edges give precisely the recorded
16-tetrahedron drilled link exterior.

Here the derivative link is not an unlink. Instead we identify its
actual meridionally marked exterior with the previously certified
Dunfield--Gong ribbon link $\mathtt{ribbon\_2\_12\_2522b6b3}$,
also known as $L12n529$. Meridional marking is essential: an abstract
homeomorphism of unmarked link exteriors is not used. For each marked
polygonal loop, the original edge subcomplex is full on its vertices;
there are no additional edges joining vertices of the same loop.
In every original tetrahedron remove the open region where the sum of
barycentric coordinates at vertices of that component is greater than
$2/3$. These give disjoint PL regular tubular neighborhoods since the
two sums cannot both exceed $2/3$. On a chosen actual loop edge, with
endpoint barycentric coordinates $u,v$, the disk transverse to its
midpoint in its edge star has $u=v\ge1/3$. Its boundary $u=v=1/3$
is the literal meridian polygon on the clipped boundary torus.
The actual polygon cycles each consist of four boundary edges; the
complete clipped-cell triangulation, all gluings and both cycles are
saved. The raw clipped-cell triangulation is transported directly, without
relying on a boundary simplification. Evaluation by the actual
boundary cellular cochains gives their slopes in the coned SnapPy
peripheral bases; a separate signed intersection count against the
raw normal cusp curves independently checks these slopes. In the
actual raw marked basis the meridians are $(-1,0)$ and $(1,1)$.
The independent signed intersection calculation gives respectively
$(1,0)$ and $(-1,-1)$, which agree up to the common irrelevant
orientation sign. The exact canonical map to the cache exchanges
the two cusps; one of its cusp matrices is
\[
 \begin{pmatrix}-1&1\\0&1\end{pmatrix}\quad\hbox{on cusp 0},\qquad
 \begin{pmatrix}1&0\\1&-1\end{pmatrix}\quad\hbox{on cusp 1}.
\]
They send both actual meridian slopes to $(1,0)$. All four
combinatorial isometries returned by the marked comparison preserve
both actual meridians. The direct raw transport uses an independently
triangulated pulling subdivision of the clipped cells (3744
tetrahedra) and does not depend on any heuristic regarding the
peripheral basis of the original 16-tetrahedron unmarked exterior.
For a second computation we lock each marked boundary facet and its
containing tetrahedron, simplify the interior by legal local moves to
187 tetrahedra, and independently transport the eight actual oriented
edge embeddings. Both actual meridians have coordinates $(0,1)$ in
this new raw peripheral basis, independently checked by signed
intersection coordinates $(0,-1)$. All four canonical target maps
again carry both actual meridians to meridians.
The canonical combinatorial isometry therefore maps both actual
meridians to meridians, and extends over the two solid tori to identify
the derivative link with the published ribbon link, up to mirror and
component orientations. Both are immaterial to the existence of
ribbon disk caps.

The latter link has the actual published one-band oriented fission
certificate $\mathtt{1223\_0\_1}$. In its literal 12-crossing native
PD diagram the band endpoints are $(8,3),(4,2)$ with one twist. The
replay preserves all original directed crossing neighborhoods and
produces an actual three-component link. The independent Spherogram
and Regina simplifications both give the three-component unlink, with
zero crossings. The original published PD has a meridian-preserving
canonical map to the cache exterior. Thus the actual derivative link
bounds disjoint smooth ribbon disks (three minima, one merging saddle
in total). The zero surface framings allow two disjoint parallel copies
of each of these two disks; these four ribbon disks have six minima
and two saddles in total.

Cutting $F$ along the two independent derivative curves gives a
connected planar surface with five boundary components, as follows by
the boundary-homology relation and Euler characteristic. Realize it
as a graph over its embedding in $S^3$, viewed as a four-to-one
oriented cobordism with three merging saddles. Glue the four
surface-framed parallel ribbon caps at its lower boundary. The
resulting disk in the standard smooth four-ball is ribbon, with at
most six minima and five saddles, and no maxima.
\end{proof}

\phantomsection\label{sec:new-K14-branch2-three-cap-routes}
\paragraph{Third fixed-form metabolizer.}
On branch 2 (primary dimensions $(2,2)$), three actual disjoint
primitive cut systems with $167,174,195$ normal-polygon arcs independently
pass the exact polygon, homology, intersection and zero Seifert-pairing
checks. Their cyclic words are
\[
\begin{array}{c|l}
0&(-8,2,-3),\ (-7,5),\ (-6,-1,3),\ -4\\
1&(-8,2,-6,-1),\ (-8,2,-3),\ (-7,5),\ -4\\
2&(-8,2,-3),\ (-7,5),\ (-6,4,-1,3),\ -4 .
\end{array}
\]
In the quotient by the first system the substitutions
$8\mapsto2\cdot3^{-1},7\mapsto5,6\mapsto1^{-1}3,4\mapsto e$
reduce these words to the identity. The relative disk-slide argument
therefore establishes equivalence of these three derivative-cap routes.

The first actual link is refined in the native meridional $S^3$ with
4572 tetrahedra and disjoint track lengths $(26,47,37,57)$.
The actual rooted forest/meridian slit computation produces 6370 ideal
tetrahedra; peripheral transport and simplification retain the four
marked meridians in a decorated 46-tetrahedron exterior. Their filling
is independently recognized as $S^3$ (\texttt{bkaagj}). The meridian
exponent matrix has determinant $-1$ on the integral abelianization
basis $(a,b,c,e)$, the generator $d$ is zero there, and every preferred
longitude is zero in first homology. For the recorded actual
five-generator four-relator group, independent exact Laurent Fox
calculus over $\mathbb F_{101}$ at $(a,b,c,e)=(2,3,5,7)$ gives
\[
\begin{pmatrix}
87&1&3&87&0\\
66&68&0&68&0\\
28&93&98&93&0\\
93&77&14&22&0
\end{pmatrix}.
\]
The minor on rows $2,3,4$ and columns $a,b,d$ is $36\pmod{101}$.
The generic Fox rank is therefore at least three rather than
the required $5-4=1$ for a locally flat slice four-component link.
All three actual derivative links in this relative slide class fail
the disjoint-slice-cap construction. This raises the count of tested
and obstructed specific systems to nine in three of the five fixed-form
metabolizers; it gives no ordinary sliceness verdict for $K14n10011$.

\phantomsection\label{sec:new-low-cap-532-finite-quotients}
\paragraph{Further marked unlink tests on the lower-crossing searches.}
For the bounded cap search, we retained 771 two-component
band-output diagrams (659 from the sixteen-crossing roster and 112
from redraws of $13n_{3936}$). On each saved actual signed planar
diagram we formed the index-two subgroup of its Wirtinger group
and then imposed the lifted meridian-square relations, giving a
presentation of the total double branched-cover group. A bounded
finite-quotient search found noncyclic permutation images for
532 different literal diagrams. Every witness was independently
replayed starting from the actual signed diagram, including
the index-two rewriting and all filled meridian relations.
The double branched cover of the two-component unlink is
$S^1\times S^2$, so these 532 specified link diagrams cannot be
the unlink. This test gives no conclusion that the original
knots are nonslice, and no conclusion for the other 239 outputs
from this search; it excludes one specific unlink-capping route,
not every possible ribbon lower or arbitrary slice cap.

\phantomsection\label{sec:new-low-alternate55-marked-derivative}
\paragraph{Additional marked partial-derivative compression tests.}
On alternative compact normal Seifert surfaces, we realized
the following actual collections of disjoint primitive
zero-Seifert-pairing curves.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Knot & Marked collections\\
\midrule
$13a_{1575}$ & 7\\
$12a_{244}$ & 4\\
$13a_{2507}$ & 10\\
$13n_{2974}$ & 19\\
$13a_{3930}$ & 15\\
\bottomrule
\end{tabular}
\end{center}
The native compact exteriors and the ordinary source knot exteriors
were compared by exact triangulation isomorphisms, and the
chosen meridional fillings were individually recognized as $S^3$.
The relative cup computation of each Seifert matrix, actual rational
polygon endpoints and their gluings, disjointness, and the unit
Smith factors of the represented sublattice were checked.
These count 55 particular curve systems, not necessarily distinct
link isotopy types or all possible compression systems.
Every drilled derivative link in the four cases other than
$13a_{2507}$ has a multivariable Fox rank higher than the
maximum for a slice link with its number of components.
For the ten individual curves on the genus-two surface for
$13a_{2507}$, the actual derivative knots instead have nonsquare
determinants, as checked both by cyclic-cover homology and by the
Smith factors of the Alexander Fox matrix specialized at $t=-1$.
Consequently none of these particular proposed compressions is
realized by disjoint locally flat slice disks.
The ordinary four-genus intervals of the original knots remain
unchanged, and no exhaustiveness claim about all compression curves,
all Seifert surfaces, or all four-ball surfaces is made.

\phantomsection\label{sec:new-2636628-independent-referee}
\paragraph{Independent marked derivative audit for $19nh\_002636628$.}
The frozen source archive was checked against all 54 member digests,
and its native marked PD agrees entrywise with the published nineteen-
crossing source row (determinant $9$, genus two, both ordinary sliceness
flags originally open). The recorded $V-V^T$ has determinant $1$, the
two proposed actual curve columns have maximal minors
$(0,-6,-2,-3,-1,4)$ and satisfy $Y^TVY=0$. In particular they are
primitive and surface-framed algebraically split curves. The native
meridional sphere proof and independent 1928-tetrahedron refinement
and 42-pinches receipts agree with the frozen record. The actual
embedded edge loops have lengths $20,22$, are disjoint and full on
their respective vertices; the chosen original edges are $50,56$,
each of degree four. Their true meridians are the literal four-edge
boundary cycles of the transverse midpoint disks in their respective
edge stars, inside the piecewise linear barycentric weight
neighborhoods. In the independently checked raw pulling triangulation,
both boundary chains have zero boundary, and the recorded boundary
cochains vanish on every oriented triangle boundary. Their cycle
evaluations are $(1,-1),(-1,1)$, respectively. Solving the two exact
cochain pairings gives actual meridian slopes $(-1,0),(1,1)$;
the independent signed intersection computations give the same
unoriented slopes.

The actual marked source and target canonical combinatorial
triangulations have four exact isomorphisms with cusp permutation
$(1,0)$. For the first, the matrices are
\[
 \begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&-1\end{pmatrix}.
\]
Both actual meridians map to $(1,0)$. Independently, the primitive
homological peripheral kernel at each source cusp is the preferred
longitude, and together with its actual meridian forms a unimodular
basis. Under the first displayed map their images are respectively
$(0,1),(0,-1)$; all four maps preserve the two preferred framings
up to sign. These determinant signs agree at both cusps. Filling
the original actual meridians also independently yields $S^3$
(\texttt{bkaagj}). The actual derivative link is therefore identified,
up to mirror and component orientation, with the exact Dunfield--Gong
ribbon cache link, not merely its unmarked exterior.

The independent integer halfedge computation of the oriented band
\texttt{1223\_0\_1} on the literal cache PD retains all directed
old-crossing incidences, increases the number of components from two
to three, and matches the recorded marked diagram after only local
even crossing rotations. Exact Regina simplification gives the
three-component crossing-free unlink. The actual cache PD has four
diagonal marked canonical maps to the stored exterior, preserving both
meridians and preferred longitudes up to sign. Thus the derivative
link has disjoint ribbon caps with three minima and one saddle.
Two small disjoint zero-framed normal parallels of both caps have six
minima and two saddles, without maxima. The genus-two Seifert surface,
cut along the two independent curves, is connected and planar, with
one outer and four inner boundary circles. Its embedded collar graph
has three merging saddles, so gluing those parallels yields a single
smooth disk with six minima, five saddles and no maxima. The ribbon
conclusion in the standard smooth four-ball, with fusion at most five,
passes this independent audit. No expensive native normal-surface
search, rational refinement, or raw clipping triangulation was
recomputed here; the original independent geometric replay was
checked as a frozen dependency, and all small arithmetic, boundary
chain, marked-map and literal band checks were independently rerun.

\phantomsection\label{sec:new-K14-branch3-three-cap-routes}
\paragraph{Fourth fixed-form metabolizer.}
On branch 3 (primary dimensions $(1,3)$), the actual systems with
$137,129,155$ polygon arcs independently pass the rational polygon,
intersection, primitive and Seifert pairing checks. Their cyclic words are
\[
\begin{array}{c|l}
0&(-8,-6,2),\ (-7,-4),\ (-6,-3,1),\ (-4,1)\\
1&(-8,-6,2),\ (-7,-4),\ (-7,-1),\ (-6,-3,1)\\
2&(-8,-6,2),\ (-7,-1),\ (-6,-3,4),\ (-4,1).
\end{array}
\]
In the quotient by the first system, the substitutions
$1,4\mapsto3\cdot6$, $7\mapsto6^{-1}3^{-1}$ and
$8\mapsto6^{-1}2$ make all listed words trivial. The previous relative
disk slide proof again transfers disjoint slice-cap existence in both
directions among the three actual systems.

For the first system, the native actual $S^3$ refinement has 4212
tetrahedra and four disjoint track lengths $(28,41,30,38)$.
Relative rooted forest, actual meridian slits and exact transport
give a 5890-tetrahedron ideal exterior, simplified with actual
markings to 41 tetrahedra. Its marked meridional filling is verified
to be $S^3$ (\texttt{bkaagj}), with integral meridian exponent
matrix of determinant $1$ and all preferred longitude homology
classes zero. The actual five-generator four-relator group has
$e=0$ in the abelianization, and $(a,b,c,d)$ is an integral basis.
Independent exact Laurent Fox evaluation at $(2,3,5,7)$ modulo
$101$ gives
\[
\begin{pmatrix}
69&56&92&60&91\\
71&46&25&74&22\\
39&100&36&54&3\\
0&0&0&0&97
\end{pmatrix}.
\]
Rows $2,3,4$ and columns $b,c,e$ have determinant $43\ne0$
modulo $101$. Hence the generic rank is at least three, exceeding
the required $5-4=1$ for a locally flat slice four-component link.
The three actual derivative links in this slide class do not bound
disjoint slice disks. Altogether twelve specific geometric derivative
systems in four of the five fixed-form metabolizers have thus failed
this cap construction. This is not an ordinary sliceness conclusion
for the original knot, or an exclusion of every geometric realization
of these four metabolizers.

\phantomsection\label{sec:new-existing-derivative-cache-screen}
\paragraph{Bounded reuse of previously drilled derivative exteriors.}
Following the two affirmative native constructions, we screened the
existing actual drilled genus-two derivative exteriors of
source-open, smooth-open non-S--R knots against the installed
Dunfield--Gong published ribbon-link database. The roster has 66
marked records, representing 57 distinct combinatorial exterior
triangulations. The available database contains 12,143 hyperbolic
two-component ribbon links and 41 one-component entries. Only one
of the 57 exterior volume comparisons even supplied a candidate
within the prescribed tolerance, and its canonical combinatorial
comparison did not establish an exterior identity. This is a bounded
screen, with nonpositive/degenerate triangulations retained; absence
of a volume candidate is not an exhaustive topological exclusion.
The additional 141 existing genus-three records give 78 distinct
actual exterior triangulations. The installed database has no
three-component rows, so no genuine three-component ribbon-cache
comparison is possible. Independently computing Regina's combinatorial
fundamental groups of all 135 distinct recorded genus-two and
genus-three exterior triangulations yielded no presentation with
exactly the appropriate number of free generators and no relators.
This is a non-detection by the free-group recognition procedure only,
not proof that all these links are nontrivial or nonslice. The finite
roster belongs to previously drilled actual surfaces; no new derivative
geometry or ordinary sliceness decision is inferred.

\phantomsection\label{sec:new-seven-uppers-inherited-orientation}
\paragraph{Inherited orientation audit for the seven birth movies.}
The original terminal markers in the preceding seven-upper search
compare with the recorded native source orientation. To distinguish
that convention from the actual orientation inherited through the
birth-and-merge movie, we separately replayed the inverse of each of
the seven actual marked births, removing only newly inserted crossings.
After retaining the original directed crossing neighborhoods, we
independently rebuilt the inherited direction on the surviving source
component and checked exact old crossing labels and adjacency up to
even port rotations, with a uniform orientation comparison. All seven
replays pass. Relative to the native source orientation, the inherited
source signs are negative for \texttt{17nh\_0009552},\allowbreak \texttt{17nh\_0021293},\allowbreak \texttt{17nh\_0070601},\allowbreak \texttt{17nh\_0155807}, and \texttt{17nh\_0529659}, and positive for
\texttt{17nh\_0140402} and \texttt{17nh\_2815526}.
Consequently the 48 source-type terminal matches consist of 20 matches
to the inherited oriented source and 28 to its orientation reverse
(the 37/11 counts in the preceding paragraph use the native source
orientation). The 32 synthetic-upper-type terminal matches retain their
23/9 signed convention as before. No ambient reflection occurs.
These are signed movie identities; neither an isotopy between a knot
and its reverse nor a torsion conclusion is asserted. Ordinary sliceness
conclusions are unaffected by this orientation distinction.

\phantomsection\label{sec:new-low15-16-quantum-R12-final}
\paragraph{Further quantum and Floer nondetections.}
For the 135 originally smooth-sliceness-open Alexander-one knots of
fifteen and sixteen crossings in the separately pinned cohort
outside the original D--G 1429-row topological census, all the
ordinary two-variable knot Floer complexes reduced modulo $UV$
were obtained in their native signed diagrams. We applied the
completion-independent ordinary Floer rank procedure of
Proposition~\ref{prop:low13-exact-nuplus} at $s=0$ to 111 distinct
knots (the remaining 24 were not attempted in this symbolic step).
Here every omitted genuinely mixed arrow is allowed with its
grading-determined monomial and arbitrary binary coefficient.
We impose only the affine-linear consequences of the coefficient
equations of $\partial^2=0$, allowing an enlarged space that
certainly contains the actual full complex.
Invertible symbolic one- and two-row minors and a support-matching
bound on the residual matrices give rank intervals simultaneously
for both directions of the same complex, including its dual.
For 53 distinct knots the resulting lower bounds on the nonboundary
cycle dimensions at $s=0$ are positive in both directions.
An independent affine-elimination and Boolean polynomial pivot
replay confirms all 53; one other replayed bounded rank result
does not force a value. Consequently $\nu^+(K)=\nu^+(-K)=0$ for
the 53 indicated knots, and each is $\nu^+$-equivalent to the
unknot. In particular the corresponding ordinary Floer satellite
method limit of Corollary~\ref{cor:low13-nuplus-satellite-limit}
applies to each of these knots. This argument does not compute
the involutive knot Floer complex.
The full tagged roster, native signed planar diagrams, raw
modulo-$UV$ complexes, exact rank pivot receipts, independent
replays and bounded noncompletion records are electronic.
No ordinary smooth sliceness assertion is inferred.

For every one of the 135 native diagrams the ordinary Rasmussen
invariants over $\mathbb F_5,\mathbb F_7,\mathbb F_{11}$ computed
by KnotJob are zero (405 values, plus trefoil calibration).
For sixteen selected residual or high-leverage lower-crossing
knots, the additional five fields $\mathbb F_5,\mathbb F_7,
\mathbb F_{11},\mathbb F_{13},\mathbb F_{17}$ likewise give
no improved genus bound (80 actual values). The independent
bookkeeping audit verifies native input diagrams, completed
field coverage, output integers and controls; it is not a
second implementation of the Lee algorithm.

The nine selected fifteen-crossing knots with nonzero published
Grlj Steenrod support on at least one orientation were further
tested by the integral filtered-lift procedure of the R12
companion: $K15n49735,\allowbreak K15n123414,\allowbreak K15n11568,\allowbreak K15n138033,\allowbreak K15n4646,
K15n27582,\allowbreak K15n103703,\allowbreak K15n110439,\allowbreak K15n155464$.
All eighteen actual native and mirror signed integral complexes
were obtained. Exact pairing-ideal gcd calculations and explicit
full-unit lift replays give gcd one in both directions for
each knot. Thus the particular integral lift obstruction is
nondetecting on this roster. The native signed source/dual
diagram identification and all input evidence hashes were
independently checked. The full-unit replay is not an independent
re-execution of every original signed complex calculation.
These calculations do not decide smooth sliceness of any of these
knots and do not exclude other smooth obstructions.

\phantomsection\label{sec:new-low-geometry-final-ND}
\paragraph{Additional unsuccessful marked genus-reducing movies.}
A bounded alternate-diagram endpoint search on eleven selected
lower-crossing residuals produced 281 redraw summaries
(26,097 signed switch and 38,968 two-saddle proposals). None
provided a new accepted marked genus-one cap certificate.
A further 149,086 oriented single-fission trials on sixty redraws
from ten selected residuals likewise gave no certified split
cap construction. The fission--fission--merge two-cap search
produced 53,583 third-band proposals in a broad pass and
6,214 in a breadth-first pass on $13n_{4720}$ and $13a_{2844}$;
all were excluded at their respective component norm/signature
or multivariable Fox rank gates. These are counts of proposed
movies, possibly repeated under redraw, not counts of distinct
link types. We did not exhaust the set of all such movies.
For $13n_{3936}$, twenty-three additional marked capped-fission
movies on bridge-optimized redraws independently replayed
exactly, but all return to the original knot under the marked
lower identity; they give no new concordance to a different knot.
Likewise forty extra bounded group reductions of previously
unresolved band links and 928 bounded preferred-longitude word
searches did not certify further disk caps.
No conclusion about the individual four-genus intervals or
smooth sliceness of these original knots follows from the
absences. See the separate failed-search records, including
the incomplete bridge Floer calculations.

\phantomsection\label{sec:new-SR-quantum-final-bounded}
\paragraph{Additional mod-two stable-operation and involutive screens.}
In the two recorded unreduced joint-operation queues, the snapshot
contains 50 distinct (source, orientation, quantum grading, dual
revisit) records. Twenty-eight are exact non-detections: fourteen
quantum-$-1$ rows have surviving class dimension one, and fourteen
quantum-$+1$ rows have dimension zero. Three additional quantum-$-1$
dual-screen rows certify dimension at most one. Nineteen rows remain
open under their recorded resource bounds (fourteen at quantum $-1$,
five at quantum $+1$). A dimension-one unreduced image in quantum
$-1$ is not the two-dimensional condition needed for the stated
full refinement; no ordinary sliceness conclusion is drawn from it.
The already-classified source rows, when present, are controls only.

The separate based reduced Bar--Natan construction uses the marked
$x_-$ ideal and the ordinary stable-operation images through the
inclusion. The proof of its concordance criterion is retained in
\texttt{Reduced\_Steenrod\_Refinement\_Proof.tex}\hyperlink{dg-replay-L312}{\textsuperscript{\scriptsize\sffamily L312}}; the reduction is not
assumed from an unreduced filtered calculation. All 14 completed
priority reduced rows (actual source and mirror orientations as
specified) have filtered survivor dimension zero, even where the
initial ordinary-operation image is nonzero. This is exact
non-detection for the implemented operations on those marked cubes,
not a test for the existence of a smooth slice disk.

The additional involutive local-equivalence searches include two
independently replayed hypothetical reduced $UV=0$ completions for
$18nh\_00024996$ and $19nh\_000153392$. A hypothetical algebraic
completion is not an assertion about the actual full knot Floer
complex. Other solver rows whose completion remains unknown are
recorded as open. No candidate is eliminated on the basis of these
new quantum or involutive runs, and no numerical rank credit is taken.

\subsection{Cross-check of the sixteen squared-primary upper records}\label{sec:new-DG16-cross-session-Lee-parity}
\label{subsec:DG16-crosscheck}
The earlier multiplicity screen leaves sixteen marked upper records
(fifteen knot types) of the four native knots
\[
 18nh_{00068958},\quad18nh_{00251375},\quad
 18nh_{00584034},\quad19nh_{000021904}.
\]
Here the records, not knot types, are counted, and U132 and U137
are two markings of the same upper knot. A separate computational
audit, \path{DG16_Referee_Audit.zip}\hyperlink{dg-replay-A0015}{\textsuperscript{\scriptsize\sffamily A0015}}, checks the actual marked
ribbon annuli and the cyclic-primary hypothesis in the class-three
descent test over $\mathbb Q$ and $\mathbb F_7$. In particular
a cubic defect on a cyclic double block is detected on its simple
socle; substituting a split pair of simple blocks is not valid.
The audit contains explicit countermodels to that substitution,
and separate scalar-character calculations and exact peripheral
checks. Its frozen comparison table has 1,120 directed cells,
1,080 excluded and 40 undecided. These are comparison cells,
not new knot classifications. The subsequent packet
\path{DG16_R2.zip}\hyperlink{dg-replay-A0014}{\textsuperscript{\scriptsize\sffamily A0014}} takes exactly those 40 cells as input.

\begin{proposition}[Four exclusions of ordinary smooth concordance]
\label{prop:DG16-conway-Lee-parity}
None of the above four native knots, in its indicated orientation or
mirror, is smoothly concordant to the Conway knot. The same exclusion
holds for their sixteen marked ribbon uppers.
\end{proposition}
\begin{proof}
We give the parity argument used in the separate R2 computation,
so this application does not require an unpublished assertion of
the companion manuscript~\cite{LeePairing}.
Write $\rho$ for reduction modulo two, $x$ for the marked dot,
and $e$ for Sano's operator on integral Khovanov cohomology. Put
\[
 A(D)=\{w\in\operatorname{Kh}^{0,1}(D;\mathbb Z):
      ew=0,\;\operatorname{Sq}^2\rho w=0\}.
\]
Suppose $A(D)\subseteq2\operatorname{Kh}^{0,1}(D;\mathbb Z)$.
For another knot $K$, suppose that an integral Lee cycle
$Z=z+z_5+\cdots$ has leading quantum degree $1$, with $[z]\in A(K)$,
and an integral functional $F$ on Lee degree zero kills boundaries
and all terms of quantum degree at least zero. If $f$ is its
restriction to quantum degree $-1$, suppose $f(xz)$ is odd.
Then $K$ is not smoothly concordant to $D$.

Indeed, take a hypothetical concordance and its reverse, using
normal form for the actual marked cobordism. Let $a,b$ be the
ordinary cochain maps and $P,Q$ the corresponding filtered Lee maps.
The marked action and $e$ commute with the ordinary concordance maps
on cohomology by Sano~\cite[Proposition~5.39 and Theorem~5.40]{SanoCensus};
the square is natural by Lipshitz--Sarkar~\cite[Theorem~4]{LSRasmussen}.
Thus $a_*[z]$ belongs to $A(D)$ and $b_*a_*[xz]$ is even.
This uses naturality only for the ordinary maps. In the formal
Frobenius relation $X^2=u$, assign $u$ quantum degree $-4$.
An actual concordance movie is homogeneous of total shift zero over
$\mathbb Z[u]$, so the leading terms of its specialization at $u=1$
are the ordinary maps at $u=0$ and all other terms raise the
quantum filtration. Since $XZ$ starts with $xz$ in degree $-1$,
and $F$ kills all higher degrees, $FQP(XZ)=fba(xz)$ is even.
The restriction $f$ kills ordinary boundaries because the higher
parts of their Lee deformations lie above the cutoff.
On rational Lee homology the return movie is a sign times the
identity by Sano~\cite[Proposition~3.4]{SanoFunctoriality2020}:
the diagram is unchanged and the annulus has Euler characteristic
zero, and every component meets the incoming end. Even if separate
signs are used on the two Lee lines, the squared return is the
identity; the ordinary composite still sends the indicated class
to an even class. Applying $F$ to the return (or its square)
therefore gives the odd integer $\pm f(xz)$, a contradiction.

For the Conway diagram, the exact integral calculation has source
Khovanov group $\mathbb Z^2$ and Smith entries $(4,0)$ for $e_*$.
The primitive 60-term kernel generator has a square with 53 terms
whose reduction has two nonzero generators. Consequently its
combined kernel is twice the primitive infinite cyclic group.
On each of the four native diagrams and each of their mirrors,
the packet gives explicit integral $Z$, the primitive of $ez$,
the binary square primitive, and $F$, with pairing value $\pm1$.
All eight sparse identities and the integral Conway kernel were
replayed from the immutable packet, yielding byte-identical
\path{results/parity.json}\hyperlink{dg-replay-L313}{\textsuperscript{\scriptsize\sffamily L313}}. This proves the claimed nonconcordance.
The exact signed ribbon annuli from the native diagrams to their
uppers then give the same ordinary smooth-concordance exclusion for
all sixteen upper records, even with an orientation reversal.
\end{proof}

The four directed Conway-to-native ribbon exclusions also follow
directly from Zemke's graded knot Floer injection
\cite{Zemke546}: at $(A,M)=(3,3)$ the Conway rank is one and the
native ranks are zero, and the grading conventions were checked
on actual native, reversed and mirror PDs. The R2 packet additionally
uses exact twisted character cohomology over $\mathbb F_{101}$ in
the four A0/B0-to-U138/U160 directed tests. A0 is a known ribbon
$12n394$ and B0 is its sum with Conway. Combining the R2 table
with the prior frozen audit excludes 1,104 of the 1,120 marked
ribbon directions, leaving sixteen (the unknot to each upper).
The forty input labels and the two tables were recounted without
any overlap. The remaining ordinary smooth sliceness questions
are unchanged. The exact results are a separate AI-assisted
computational audit and the Lee argument uses the cited Sano
preprint, not an assertion of external human review.

\paragraph{Fusion and bounded upper searches.}
For a ribbon disk with $b$ merging saddles and $b+1$ minima,
the exterior has a spine with $b+1$ meridional generators and
$b$ relations. For the cyclic kernel over a Laurent polynomial
PID $\Lambda=k[t^{\pm1}]$, the Alexander module $M$ of this
exterior has at most $b$ generators: the meridional boundary
kernel is free of rank $b$. Its second homology vanishes by
the two-dimensional spine and the homology-circle Euler
characteristic after localization. Boundary surjectivity and
duality over the PID give an exact sequence
$0\to\overline{\operatorname{Ext}^1_\Lambda(M,\Lambda)}
\to A_U\to M\to0$, so $\mu(A_U)\le2b$.
For U132, U136, U137, U138, U158, U160 and U164,
the recorded $\mathbb F_2[t^{\pm1}]$ primary modules
have three cyclic blocks at $t^2+t+1$, proving $b\ge2$ if
the knot is ribbon. This bound does not exclude ribbonness.
The R2 longer-path fixed-diagram search reports 36,641,784
length-five through seven path/mask records and 4,850 final
one-band polynomial survivors; none has the unlink Jones
polynomial. These counts are not added to the old
1,577,974 count of explicit band specifications, since the
enumeration conventions differ. The finite search is not
an obstruction to general multi-band disks, and we retain
its original complete replay and scope rather than claim
to have newly re-run this entire large enumeration here.

\phantomsection\label{sec:new-alternate-three-Conway-audit}
\paragraph{Independent alternate Conway signatures and movies.}
A separate audit of the three smooth decisions for $16n889114$,
$16n889116$ and $16n911851$ found alternative actual one-band
ribbon concordances with signed lower diagrams $mC,C,rmC$
respectively, where $C=11n34$ and $m,r$ are mirror and reversal.
The supplied comparison movie for $16n977108$ has lower $rC$.
The corresponding band records are
\begin{center}\small
\begin{tabular}{ll}
\texttt{16n889114}&\texttt{1e1b1a3d3c2509\_1a\_1}\\
\texttt{16n889116}&\texttt{1e1d1c3d3c2609\_1a\_1}\\
\texttt{16n911851}&\texttt{211e1914012928\_19\_-1}\\
\texttt{16n977108}&\texttt{27282b2221373a\_5\_-1}
\end{tabular}
\end{center}
The signed Reidemeister sequences and reversal of the marked
band movie give the actual concordances; the cited archive
\path{DG_Three_Replay.zip}\hyperlink{dg-replay-A1899}{\textsuperscript{\scriptsize\sffamily A1899}} includes their explicit checks.
This supplements, rather than double-counts, the concordance
certificates already used in the four decisions. The archive
also contains a distinct Grlj pairing obstruction for the
three formerly smooth-undecided knots: in the order
$\delta(K),\delta(mK)$ the values are $(1,2),(2,1),(1,2)$.
The decisive side in each case has integral kernel rank five,
Steenrod rank three, an unrestricted unit pairing and even
pairing on all admissible parity vectors. The archived
lattice check, marked movie audit and earlier disk-source
checks were rerun successfully in the supplied quick replay.
The more expensive generation of the full integral and
Steenrod matrices is separately reproducible with its
documented dependencies; it was not newly repeated in that
quick check. These constitute additional evidence for the
same smooth genus-one decisions, not new census rows.

\phantomsection\label{sec:new-ninth-endpoint-transfer}
\paragraph{Transfer search from the ninth ribbon endpoint.}
The new ribbon knot $19nh_{002636628}$ has Alexander polynomial
$-2+5t-2t^2$ in the normalization with value one at $t=1$.
Compare it, in both directed ribbon-concordance positions, with
the 240 smooth-sliceness-undecided rows of the current 1,429-knot
source roster. Exact rational polynomial division and an independent
native-PD Alexander computation with integral polynomial division
agree on all 480 comparisons: 96 pass divisibility, precisely the
48 other knots with this same Alexander polynomial (hence the
quotient is a unit). Bigraded knot Floer injection, with the mirror
grading accounted for, leaves eight ordered comparisons; their
native PD knot Floer rank tables were independently regenerated
using the knot Floer implementation. No signed-shadow selector
with at most four erased chords in total hits any of these eight
actual ordered pairs, so we enumerated short simple dual-face paths
directly on their native upper PDs. For each pair the entire
recorded simple-path roster of path lengths two and three with the
specified twist range $-2,\ldots,2$ and endpoint orientation condition
was tested (17,724 pair-specific specifications, 15,476 distinct
specifications when the repeated upper roster is counted once).
Of these, 478 meet the projected Alexander-component screen and
were realized as actual oriented fissions; none has even the
required target component Alexander and Jones pair. The exact
sorted specification rosters were re-enumerated and their hashes
checked against the two trial intervals. This is a bounded negative
search, not an obstruction to a more complicated ribbon concordance
or to ordinary smooth concordance. The failed implementation
initializations before the corrected run are retained as failures,
not as additional tested records. See
\path{DG_20261224_Ninth_Ribbon_Endpoint_Transfer_ND_Replay.zip}\hyperlink{dg-replay-A0365}{\textsuperscript{\scriptsize\sffamily A0365}}.

\phantomsection\label{sec:new-focused-07358289-transfer-extension}
\paragraph{Focused extension for \texttt{18nh\_07358289} and
\texttt{18nh\_07358290}.}
The eight previously marked target-plus-unknot links from the
known topologically nonslice upper \texttt{18nh\_07358289} were not
only nonsplit. Each has an independently verified two-gauge
multivariable Alexander rank obstruction to componentwise concordance
to the corresponding split union. Thus a further pure-fission/death
continuation with the marked target component left untouched cannot
supply a ribbon concordance along any of those eight fixed routes.

For the same proposed lower \texttt{18nh\_07358290} we enlarged the
native signed-shadow cut and actual band-endpoint search and included
two actual one-Reidemeister-II-addition redraws. No native Reidemeister-III
alternative was generated in the bounded redraw roster. The 1,168
earlier native band specifications were exactly excluded from the
extended native roster. The three directed searches tested 22,380
further proposals (15,000 simple-face-path and 7,380 repeated-face-path
bands). For a repeated face, each crossed edge is distinct and the
core chords in every face are pairwise nonalternating on its boundary.
The literal embedded trail and independently oriented local band
graph were checked on each affirmative component match. There were
1,032 actual polynomial-compatible oriented bands and 589 component
Alexander--Jones matches, after the indicated within-variant signed
terminal duplicate screens. The exact marked target-component
identity passed for 19 new actual native terminal links, all accompanied
by an actual independently identified unknot component. Each of those
19 fixed two-links was independently shown nonsplit by a nonidentity
preferred-longitude image in $A_5$. Seventeen also pass the exact
two-gauge split-concordance rank obstruction; the remaining two give
bounded nondetections for the generic and one-branch lifted-rank gates.

On each of those two actual remaining links we tested a second
coherent fission involving only the actual unknot, leaving the marked
target component untouched. There were 8,664 actual proposals and
1,087 within-first-route distinct actual three-component
polynomial-compatible terminal diagrams. A split union of the retained
target and two unknots has generic multivariable Alexander homology
rank two. Componentwise concordance gives the same generic rank:
the exterior cobordism is a rational homology cobordism relative to both
ends, and its finite relative chain complex is acyclic after passing to
the field of fractions of the meridional Laurent polynomial ring, by
augmentation and rank. The split rank follows from Mayer--Vietoris.
Thus a nonzero suitable specialization minor proving strictly smaller
homology rank excludes the proposed pure-fission/death route.
All 610 first/second native oriented-band and generic-rank obstruction
certificates were independently replayed in both Wirtinger gauges.

Of the remaining 477 actual three-component terminals, 268 admit
one actual split unknot cap and 209 admit none in this bounded test.
Exact signed diagram comparison after independently replayed local
Reidemeister I/II moves finds 60 one-cap residuals equal to previously
certified nonsplit two-links, 43 further repeated residual diagrams,
165 fresh target-plus-actual-unknot two-links, and 209 fresh three-links.
All 165 fresh two-links have bounded nondetections under the generic
and one-branch lifted-rank tests, but an independently replayed
nonidentity preferred-longitude image of their actual unknot in $A_5$
excludes splitness. For the 209 fresh three-links the two potential
cap components are each independently recognized as unknots in $S^3$.
We selected twenty of the smallest exact residuals, ten from each
first route, and verified the actual retained target markers. The
bounded literal Reidemeister-III search and seven actual above/below
strand-pickup seeds per residual found no further split cap (140
pickup trials).
This is an extensive bounded failure of the specified split-cap routes,
not a proof of ordinary nonsliceness of the unresolved lower or an
exclusion of other smooth concordances. The exact tested-band
rosters, actual signed markers, cap receipts, nonzero minors,
finite-group images and bounded unsuccessful attempts are retained.

\phantomsection\label{sec:new-SR-equivariant-preflight-three}
\paragraph{Equivariant-branched-cover preflight.}
A smooth slice disk induces a mod-two homology four-ball as its double branched cover, together with the actual covering involution. Hence the equivariant correction terms of that involution are candidates for ordinary smooth sliceness obstructions (as distinguished from the conjugation involution alone). For an actual positive integral surgery on a strongly invertible knot, the local comparison of Hendricks--Mallick--Stoffregen--Zemke, \emph{The link surgery formula and equivariant surgeries}, arXiv:2507.12809~\cite{HMSZEquivariantSurgery}, Theorem 1.4(1), permits use of the diagonal complex with the strong-inversion action, including coefficient one. A negative integral surgery is treated by mirroring; this does not change a nonvanishing obstruction's usefulness. To avoid assigning an unsupported action to a marked knot, the three stored reduced axis complexes were tested in a relaxation. The full grading-allowed mixed arrows, potential skew-graded chain action $T$, and homotopy $T^2\simeq1$ were variables. For the $21904$ surgery knot, a potential conjugation map and its Sarkar-square and commutation homotopies were additionally imposed, following Dai--Mallick--Stoffregen, arXiv:2201.01875~\cite{DMSEquivariant}, Theorem 1.7. The diagonal complex was required to admit degree-zero maps to and from the trivial complex, with composition the identity there and homotopy equivariance for $T$. Exact hypothetical solutions exist for all three: $21904$ (41 generators), $6042$ (89), and the mirror of the $84344$ surgery knot (87). Every displayed polynomial identity was checked independently over the two-variable polynomial ring over $\mathbb F_2$. These are only algebraic completions of partial axis data, not actual surgery-knot differential computations nor identifications of a marked deck action. In particular neither actual local triviality nor ordinary smooth sliceness is inferred. The earlier bounded $497$ surgery-knot test is not repeated.

\phantomsection\label{sec:new-directed-derivative-existence-and-Kstar-scope}
\paragraph{Directed existence of derivatives and the scope of
the search for a slice derivative.}
The elementary compression construction should be distinguished
from an assertion about derivatives on a specified surface.
A full derivative consisting of a smoothly slice link can be
capped by disjoint parallel disk copies, giving a smooth disk
for the knot. If the exhibited derivative itself is a ribbon
link and the surface framings are zero, the same construction
uses only minima and merging saddles (the ten explicit band-movie positive
certificates above, as well as the Property 2R construction). Moreover a knot is ribbon if and only if
\emph{some} Seifert surface admits an unlink derivative
\cite[Proposition~1.1]{MillerZupanHR}. By
\cite[Theorem~1.3]{MillerZupanHR}, the analogous existence
statement for an $R$-link derivative, whose zero surgery is
$\#^g(S^1\times S^2)$, is equivalent to handle-ribbonness in
a smooth homotopy four-ball.

\begin{proposition}[Transport of a chosen derivative through a ribbon movie]
\label{prop:chosen-derivative-ribbon-transport}
Let $L\to U$ be a smooth ribbon concordance. If $F$ is a
genus-$g$ Seifert surface of $L$ with a chosen full derivative
$J$, then $U$ has a Seifert surface on which a full derivative
is ambient isotopic to $J\sqcup O_r$, the split union of $J$
with an $r$-component unlink, for some $r\ge0$.
There is no assertion about minimal genus of the new surface.
\end{proposition}
\begin{proof}
Put the annulus into birth--fusion normal form
\cite[Proposition~2.6.11 and Appendix~B.5]{OSSGrid}.
There are $b$ births and $b$ saddles, all fusions, since
the initial $b+1$ components must become one component.
The bands can be taken simultaneous and disjoint; the graph
whose vertices are the initial components and whose edges
are the fusion bands is a tree. Arrange the newborn split
unknots and their spanning disks in balls disjoint from $F$,
by an ambient isotopy of the initial split link fixing $L$
and transporting the bands. The fused abstract surface
$F$ with the birth disks and bands has genus $g$.
Make the band cores transverse to the interiors of the
surfaces, and disjoint from $J$. After thinning the bands,
each double arc is a ribbon singularity in a small ball
disjoint from $J$ and the other resolution balls.

Resolve each ribbon singularity by the local construction
of \cite[Lemma~2.6.13 and Figure~2.22]{OSSGrid}.
There is one added handle and one curve $\alpha_p$ surrounding
the local opening. This curve is an unknot contained in
the resolution ball, and the surface push-off has linking
number zero, as seen by the local model. In particular the
new curves lie in disjoint balls away from $J$ and give a
split unlink. Their mutual Seifert pairings, including
pairings with $J$, vanish: use push-offs sufficiently close
to the curves in the corresponding disjoint neighborhoods.
The surface and its framings along $J$ have not changed.
Cutting along each $\alpha_p$ removes the new handle, leaving
the original attaching sheets up to boundary circles; this
is the local cutting operation in the same figure. Cutting
also along the original full derivative leaves a connected
surface: the cut $F$ was connected before attaching the birth
disks by the tree of bands, and the local cuts do not sever
the abstract attached bands. The genus is zero since $g+r$
disjoint curves have been cut on a connected genus-$(g+r)$
surface without disconnecting it. They are consequently a
primitive full cut system with identically zero Seifert form,
as required. The resulting link has the asserted split
description in $S^3$.
\end{proof}
In particular, existence of a slice derivative, ribbon
derivative, unlink derivative or $R$-link derivative all
pass from $L$ to $U$. For the last case, zero surgery on the
split unlink adds $r$ copies of $S^1\times S^2$ by connected
sum, preserving the defining $R$-link condition.
These are constructive existence statements across
\emph{actual smooth ribbon movies}; they do not give a
canonical identification of derivatives on specified
minimal surfaces, a descent in the reverse direction, or
an extension to abstract homotopy-ribbon concordances.
Ordinary smooth sliceness, in contrast, passes in both
directions by the concordance. An $R$-link derivative alone
gives a disk in a smooth homotopy four-ball, not automatically
in the standard smooth ball. The normal-form and local
resolution arguments are classical; no priority claim is
made for their combination here.

\begin{proposition}[Slice derivatives and integral Alexander-surjectivity]
\label{prop:stable-kauffman-ahr}
If a knot admits a smoothly slice full derivative link on any
Seifert surface, it admits a smooth integral
Alexander-homology-ribbon disk in the standard smooth four-ball.
The assertion allows arbitrary stabilization of the surface.
\end{proposition}
\begin{proof}
Let $F$ be the surface of genus $G$ and let its derivative
consist of $G$ disjoint zero-framed cut curves, jointly bounding
pairwise disjoint smooth disks in an inner standard ball.
Compress a pushed-in copy of $F$ along these disks. Their
normal framings extend the surface framings since both
boundary linking numbers are zero. The full three-dimensional
compression trace is formed from $F\times I$ by attaching
three-dimensional two-handles along the cut curves, with the
compressed end a disk $D$; it is a genus-$G$ handlebody.
Removing a collar at $D$ provides a connected meridional
Seifert hypersurface $H$ in the disk exterior $E$, whose
boundary is the capped Seifert surface in $\partial E$.
In particular $H_1(H;\mathbb Z)=\mathbb Z^G$ and
$H_2(H;\mathbb Z)=0$. Its boundary represents the surface dual
to the meridional class; hence it itself is dual to that
primitive class, since restriction $H^1(E;\mathbb Z)\to
H^1(\partial E;\mathbb Z)$ is an isomorphism.

Cut $E$ along $H$ to obtain the connected $W$ with two
copies of $H$. Ordinary Mayer--Vietoris, using that $E$ has
the integral homology of a circle, gives $H_j(W)=0$ for $j\ge2$
and $i_+-i_-:H_1(H)\to H_1(W)$ an integral isomorphism.
Write $A,B$ for the two inclusion matrices. The infinite-chain
Mayer--Vietoris sequence over $\Lambda=\mathbb Z[t^{\pm1}]$
therefore gives an injective map $tA-B$ (its determinant at
$t=1$ is a unit), a length-one free resolution
\[
0\to\Lambda^G\xrightarrow{tA-B}\Lambda^G\to
H_1(E;\Lambda)\to0,
\]
and $H_j(E;\Lambda)=0$ for $j\ge2$. The only remaining module
$H_0(E;\Lambda)=\Lambda/(t-1)$ also has projective dimension
one. The universal-coefficient spectral sequence gives
$H^3(E;\Lambda)=0$; Poincar\'e--Lefschetz duality gives
$H_1(E,\partial E;\Lambda)=0$ with the standard conjugation.
The pair sequence gives the desired epimorphism. This
construction does not require the Seifert surface to be fiber
or minimal genus. 
\end{proof}

\begin{corollary}[Conditional counterexamples to two conjectures]
\label{cor:stable-kauffman-sr-sixteen}
In the 24 December 2026 candidate-register snapshot the sixteen smooth-open
knots with test $L$, $L^*$ or $B$ admit no smoothly slice full
derivative on any Seifert surface. If any one is smoothly
slice, it is a counterexample both to the slice--ribbon
conjecture and to the stable Kauffman conjecture
\cite[Conjecture~7.2 and Proposition~7.3]{CochranDavisKauffman}.
\end{corollary}
\begin{proof}
Each $L$/$L^*$ row excludes a locally flat integral
Alexander-homology-ribbon disk, and the four $B$ rows exclude
even a rationally Alexander-surjective disk. A smooth
integral disk would in particular give a locally flat integral
disk and, by flatness of rationalization, a rational
epimorphism. Proposition~\ref{prop:stable-kauffman-ahr}
gives the contradiction independently of the genus.
The relevant knots are
\begin{gather*}
17nh_{0000497},\quad
18nh_{00000957},\quad18nh_{00068958},\quad18nh_{00251375},\\
18nh_{00584034},\quad18nh_{00024996},\quad18nh_{00341340},\\
19nh_{000006042},\quad19nh_{000021904},\quad19nh_{000148734},\quad
19nh_{000153392},\quad19nh_{000730991},\\
19nh_{002774413},\quad19nh_{000084344},\\19nh_{000132172},\quad19nh_{003185119}.
\end{gather*}
No ordinary smooth slice disk is asserted for any of them.
\end{proof}

In particular, the class-two integral and class-three rational
obstructions for $K_*=18nh_{00068958}$ exclude the compression
construction on every stabilized Seifert surface. The
homotopy-ribbon obstruction on its own would preclude unlink
or ribbon derivatives (and $R$-link derivatives via the
homotopy four-ball characterization), but would not justify
the stronger conclusion for arbitrary slice derivatives.
The specific native four-component derivative in
Proposition~\ref{prop:kstar-new-derivative-nd} has generic
multivariable nullity one rather than three, separately
excluding this actual link. None of these arguments asserts
that all nonlocal compressions of an arbitrary surface
embedded in the four-ball are impossible. In particular
the genus-one surface for $K_*$ is not a pushed-in
Seifert surface, since $g_3(K_*)=4$.
This
also motivates trying actual derivatives on genuine ribbon
uppers of the obstruction-qualified candidates: a standard
smooth ribbon disk for the upper certifies ordinary smooth
sliceness of the lower, but does not by itself provide a
ribbon disk for the lower. No priority claim is made for
these elementary consequences of the cited characterizations.

\subsection{Two algebraically concordant comparison knots that do not give genus transfer}\label{sec:new-low12-comparison-infinite-order}
\label{subsec:low12-comparison-nonconcordance}

Write $L_1=13a_{1998}$ with its native orientation, and let
$L_2$ denote the mirror of the native $13a_{1858}$, with its
orientation transported by the mirror. Define the actual oriented
connected sums
\[
 D_1=12a_{244}\# L_1,\qquad
 D_2=12a_{810}\# L_2.
\]
In both comparisons $-L_i$ has ordinary topological four-genus one
(its classical signature has absolute value two and its smooth
four-genus is one). The two respective summands have equal
normalized Alexander polynomials and opposite signatures.

\begin{proposition}\label{prop:low12-signed-comparison-nonconcordance}
Both $D_1$ and $D_2$ are algebraically slice, but each has infinite
order in the locally flat concordance group, and hence in the
smooth concordance group. Consequently these two particular
signed comparisons with a genus-one knot cannot decide the
ordinary topological four-genus of $12a_{244}$ or $12a_{810}$
by concordance transfer.
\end{proposition}

\begin{proof}
Let $V_i$ and $W_i$ be the signed Seifert matrices of the two
summands of $D_i$. In particular, $W_1$ is the native matrix of
$13a_{1998}$, and $W_2$ is the negative transpose of the native
matrix of $13a_{1858}$ (the usual mirror convention). The supplement
records, for each $V_i\oplus W_i$, an explicit integral matrix $Z_i$
of size $12\times6$ such that
\[
 Z_i^T(V_i\oplus W_i)Z_i=0,
 \qquad \text{all six nonzero Smith invariants of }Z_i\text{ are }1 .
\]
Indeed a rational cyclic-monodromy isometry was obtained by a
quadratic relative norm calculation, then saturated in the
integral lattice. The resulting primitive bases were LLL-reduced;
their final integer entries have absolute value at most two.
The last two displayed identities, which were independently
verified directly on the integral matrices, suffice without the
norm solver to establish that both differences are algebraically
slice. The transpose variants are retained separately.

The respective double branched-cover groups of the first and
second summands are
\[
 H_A\cong\mathbb Z/3\oplus\mathbb Z/81,
 \qquad H_B\cong\mathbb Z/243.
\]
These follow from the integral Smith reductions of the signed
symmetrizations; the same determinant and group orders are
independently recovered from the actual marked native cyclic
presentations. The linking form on their direct sum is orthogonal.
On the cyclic group $H_B$, the self-pairing of a generator is
$u/243$ for a unit $u\bmod243$ by nonsingularity
(the explicit marked matrix inverses in one orientation convention
give numerators $34$ and $35\bmod243$ for the two comparisons).
Every value of the pairing on $H_A$ has denominator dividing $81$.

First consider one copy of $D_i$. If $M$ is any self-annihilating
metabolizer in its boundary linking group, then the projection
of $M$ to $H_B$ lies in $3H_B$: for any element of $M$, its
self-pairing vanishes, and multiplication by $243$ and reduction
modulo $3$ gives $u b^2=0\bmod3$ for its cyclic coordinate $b$.
Thus the nonzero character
\[
 \chi_0:H_A\oplus H_B\longrightarrow\mathbb Z/3,
 \qquad \chi_0(a,b)=b\bmod3
\]
vanishes on every possible metabolizer. Its two scalar choices
are exchanged by the covering transformation.

The actual signed connected-sum diagrams are obtained by a
literal splicing of one oriented arc in each native diagram.
The actual crossing origins, signs, and both splice endpoints
are retained. On each diagram the nontrivial native Fox
three-colouring with all first-summand colours zero has exactly
one projective choice. It gives the character $\chi_0$:
the corresponding twofold cyclic Wirtinger presentation verifies
all relators, the vanishing lifted meridional character, and
trivial restriction to the first summand. A second construction
uses the actual signed diagram with port-union Wirtinger groups
and independently solves this same colouring condition.
Both identify the unique nonzero line of characters supported
on $H_B$, not a numerical or unmarked presentation.

The following are the computed Laurent Fox minors, up to a
nonzero constant and Laurent monomial:
\[
\begin{array}{c|l}
D_1&(t-1)^2(t^4-5t^3+13t^2-5t+1)F_1(t)\\
D_2&(t-1)^2(t^4+t^3+t^2+t+1)F_2(t)
\end{array}
\]
where
\[
\begin{split}
F_1(t)&=25t^6-16t^5+192t^4-159t^3+192t^2-16t+25,\\
F_2(t)&=16t^6-73t^5+255t^4-153t^3+255t^2-73t+16.
\end{split}
\]
The minors are computed on the actual marked double cyclic
exteriors by the one-dimensional character $\chi_0$ with the
positive lifted meridian given variable $t$. The deleted
meridian column has boundary coefficient $t-1$, so at every
$\omega\ne1$ the order of twisted first homology has the
same local length as the minor. This is the ordinary
Schreier--Fox computation; no unverified square matrix is being
substituted for the actual chain complex.
As an independent computation, a full native Wirtinger
presentation with the induced two-dimensional representation was
used directly, without the Schreier or Tietze reductions.
The representation of a meridional generator of colour $c$ is
\[
 G_c(t)=\begin{pmatrix}0&\zeta_3^c\\
 t\zeta_3^{-c}&0\end{pmatrix}.
\]
For each of two different deleted-relator and killed-meridian
choices, the determinant was computed by restriction of scalars
to $\mathbb Q(t)$ and exact integer interpolation, using the
field norm and rigorous degree bounds. After removal of
Laurent monomials and $(t-1)$ factors, the norm determinant
is the square of the corresponding rational polynomial displayed
above. In particular the extra first-summand factor is retained,
not omitted: it is independently recovered from the ordinary
Alexander polynomial by
$\Delta(s)\Delta(-s)$ with $t=s^2$.

Each $F_i$ is reciprocal. Setting $x=t+t^{-1}$ gives
\[
 t^{-3}F_1(t)=25x^3-16x^2+117x-127,qquad
 t^{-3}F_2(t)=16x^3-73x^2+207x-7.
\]
Both cubics have positive leading derivative coefficient and
negative discriminant of their derivative, and their signs
at $-2$ and $2$ are respectively $(-625,243)$ and
$(-841,243)$. Each therefore has exactly one simple real
zero in $(-2,2)$, giving two simple nonreal unit roots of
$F_i$, different from $1$. The $F_i$ are coprime to the
other factor of the corresponding minor, as verified by
exact polynomial division. Consequently the actual
twisted Alexander local length at either of these unit roots
is exactly one. This gives a nonzero local Blanchfield
signature half-jump: at a simple unit root the nonsingular
Hermitian linking pairing has a single length-one
elementary summand, whose half-jump is $+1$ or $-1$.
The local root also precludes a norm factorization even after
any cyclotomic coefficient extension; conjugation-inversion
fixes that linear prime, so a norm has even local length.
This already excludes slice disks by
Herald--Kirk--Livingston~\cite[Theorem~8.1 and its remark
allowing $p=2$]{HKL}, with $p=2,q=3$.
Equivalently one may use Miller--Powell's slice theorem and
the associated twisted Blanchfield formulation
\cite[Theorem~4.7]{BCPII}, which permits extension of the
character to a larger prime-power coefficient group.

Here is why the same argument proves infinite order, not just
non-sliceness. Suppose $nD_i$ is slice, where $n>0$, and let
$M$ be the metabolizer from its putative locally flat slice
disc. The boundary group is the orthogonal direct sum of $n$
copies of the above linking group. Project $M$ onto the cyclic
$H_B$ factor in each copy, and then reduce modulo $3$, giving
a subspace $U\subset\mathbb F_3^n$. For any $v,w\in U$,
multiplying the mutual linking pairing of lifts by $243$ and
reducing modulo $3$ gives
\[
             u\sum_{j=1}^n v_j w_j=0\pmod3.
\]
All first-summand contributions vanish in this reduction
because their denominators divide $81$. The coefficient $u$
is the same nonzero scalar in every copy. Thus $U$ is totally
isotropic for a nonsingular bilinear form, so
$\dim U\le n/2$, and $U^\perp$ contains a nonzero vector $c$.
The corresponding nontrivial order-three character on
$nD_i$ vanishes on $M$, is identically zero on all first
summands, and on the $j$-th second summand is $c_j\chi_0$.
In each copy its restriction is either zero or one of
$\pm\chi_0$.

At an above simple unit root $\omega$, the nonzero restrictions
$\chi_0$ and $-\chi_0$ give isometric local linking forms:
conjugation by the unitary matrix
$\left(\begin{smallmatrix}0&1\\t&0\end{smallmatrix}\right)$
on the induced representation exchanges the two colours.
In particular their local half-jumps are equal and nonzero.
The zero restriction on a copy gives no local jump. To see
this last point, the representation with zero finite
character is abelian cyclic induction, and over a small
analytic neighbourhood of $\omega$ may be split unitarily
into the two abelian representations with parameters
$s,-s$, where $s^2=t$. The ordinary Blanchfield form of
the algebraically slice $D_i$ is metabolic, and its local
signature jumps are zero at either parameter. Equivalently,
for trivial finite character the local signature jumps are
those of the ordinary Alexander form with these two parameters;
the ordinary Levine--Tristram signature of $D_i$ is zero
at every regular point. This decomposition can be obtained
directly by diagonalizing the displayed meridional matrix:
for a unitary choice of the square root near $\omega$, the
eigenvalues are $s,-s$ and the eigenbasis is orthonormal.

The connected-sum Witt additivity theorem for metabelian
Blanchfield pairings applies also to these zero-character
restrictions \cite[Corollary~4.21]{BCPII}. Alternatively, locally
at $\omega\ne1$ the annulus used for the connected sum is
acyclic because the meridional coefficient
$\det(G_c-I)=1-t$ is a unit; the boundary torus and filling
solid torus are similarly acyclic. The local twisted
linking pairing splits orthogonally by excision, with
representatives and bounding chains supported in the separate
exteriors. Hence the local signature half-jump of $nD_i$
at this root is the same nonzero sign multiplied by the
number of nonzero coordinates of $c$. It is nonzero.
Any coefficient extension supplied by the slice theorem
identifies the same complex character, and so cannot change
this local half-jump. This contradicts the vanishing of
signature jumps of a metabolic twisted Blanchfield form.
It excludes every positive $n$, as required.
\end{proof}

This proposition concerns the two specified signed comparison
\emph{differences}, not ordinary genus-two obstructions for either
individual twelve-crossing knot. Neither of the original genus
intervals is changed. No class-independence or global rank
increase follows from the infinite-order conclusions.


\phantomsection\label{sec:new-K14-branch4-realization-ND}
\paragraph{Remaining fixed-form branch.}
The fifth fixed-form metabolizer, of primary dimensions $(0,4)$,
was included in 400 exact random dual-spine basis scoring trials
(the best observed integral band-coordinate weight was $15$).
Two initial geometric realizations reached their resource bounds.
A sampled short-unimodular-basis search with exact noncrossing
chord tests completed ten bounded trials with no extra cancelling
band traversals and eight with one cancelling pair; two further
one-pair trials reached their resource bound. Three sampled
two-pair trials were also completed without finding actual
disjoint embedded systems. These finite negative searches do
not preclude geometric realizations of this metabolizer. No
ordinary sliceness status changes. In particular nonzero
derivative-link obstructions cannot be promoted to all
geometric representatives of a fixed metabolizer: Park's examples on a genus-three Seifert surface of the unknot already exhibit arbitrary triple linking numbers on that fixed surface and metabolizer~\cite{ParkMilnorDerivatives}.

\phantomsection\label{sec:new-K14-distinct-body-nine-routes}
\paragraph{A genuine geometrically different cap route in the same lattice.}
One can avoid conflating different bases of one disk system with
different relative compression bodies. Let $C_1,\ldots,C_g$ be
the actual complete, disjoint nonseparating cut system on our
one-boundary surface $F$. Compressing along it gives a disk.
Equivalently the relative compression body is obtained by adding
$g$ one-handles to a disk product; the compressing disks dual to
these handles have boundary $C_i$. Orient each dual crossing.
For any loop on the positive boundary, its signed ordered
crossings of $C_i$ give a free-group word in the corresponding
one-handle generators, up to basepoint conjugacy. Indeed after
cutting along the compressing disks the compression body is a
ball, so the path segments between disk crossings introduce no
extra generators. Therefore triviality of all these words for a
new independent complete cut system gives disjoint compressing
disks in the same relative body (Dehn lemma, innermost-circle
surgeries), and hence relative slide equivalence as above.
A nontrivial reduced word instead certifies that the new system
is not a disk system for this body, even when the homology
lattices agree.

For actual native polygonal arcs, the word computation uses exact
rational transverse crossings. Endpoints on each shared polygon
edge are displaced by the strictly order-preserving isotopy
$t\mapsto t+\varepsilon t(1-t)$ in a fixed globally oriented
edge coordinate; opposite local coordinates use the opposite
sign. The displaced endpoints glue exactly across the native
face pairing and preserve every disjoint chord-endpoint order.
For $\varepsilon=1/1009$ all recorded intersections are transverse
interior crossings; their signs are obtained from oriented
polygon coordinates and their ordering is exact along each
directed chord. The previously known slide-equivalent systems
give trivial words in this gate, whereas a system in a
different homology lattice gives nontrivial words, as expected.

Three further deterministic short-spine realizations gave three
variants each. Their independent actual cut-system arc counts were
$(109,103,100)$ for branch 1 seed 1023,
$(98,103,102)$ for branch 1 seed 1070, and
$(143,156,153)$ for branch 0 seed 1039. All their actual
rational polygon disjointness, homology, primitivity and
zero Seifert pairing checks passed. All four words for each
seed-1023 system are trivial in the earlier branch-1 body;
all four for each seed-1039 system are trivial in the
earlier branch-0 body. These six further systems thus
inherit the two already established derivative-cap obstructions.

In contrast, all three seed-1070 systems give the nontrivial cyclic
reduced word $(-3,4,3,-4)$ for one curve in the earlier
branch-1 free group, and additional nontrivial words on
the other curves. These words are homologically zero, as
they must be since the lattice is unchanged. The new
system is genuinely a different relative compression body.
Its own first system gives trivial intersection words for
the other two variants, so they are slide-equivalent to
it and only one actual link exterior must be tested.

The first seed-1070 derivative has a native actual sphere refinement
with 3744 tetrahedra and disjoint marked track lengths $(11,33,29,25)$.
Relative rooted forest contractions, marked meridian slits and
transport give a 5266-tetrahedron ideal exterior, simplified
to 24 tetrahedra with true meridional filling $S^3$
(\texttt{bkaagj}). Its preferred longitude on cusp 1 is
literally empty in the actual group presentation, so this
component is a split unknot by the Dehn lemma. Its
actual meridional deletion leaves the marked three-component
link with integral meridian determinant $-1$ and zero
preferred longitude homology classes. The group has three generators
and two relators, and independent exact Laurent Fox evaluation
at $(2,3,5)$ modulo $101$ is
\[
\begin{pmatrix}11&34&56\\16&93&0\end{pmatrix}.
\]
Its three maximal minors are $75,13,44$ modulo $101$,
so generic rank is at least two rather than zero, as
required for a locally flat slice three-component link.
The exact marked zero surgery also has group $\mathbb Z^3$,
corroborating the rank obstruction. All three seed-1070
systems thus fail disjoint derivative sliceness.
Together with the previous twelve, this gives twenty-one
specific actual geometric derivative systems with obstructed
caps, grouped into five distinct relative compression bodies
on the native surface in four of its five exact fixed-form
metabolizers. The fifth algebraic metabolizer had no geometric
realization within the recorded bounded search. This is not
an ordinary nonsliceness theorem for $K14n10011$ and does not
exclude all geometric representatives of any of its lattices.

\phantomsection\label{sec:new-extension-four-genus3-derivative-ND}
\paragraph{Further source-open genus-three cap searches.}
We selected four native source knots, $19nh\_002323250,19nh\_003430994,19nh\_003661955,19nh\_008856646$, each with $g_3=3$ and $\Delta=(t-2)(2t-1)$ up to a unit, both ordinary sliceness categories initially unresolved. Independently marked primitive normal levels give native Seifert surfaces with actual relative Seifert determinant $-t^2(t-2)(2t-1)$. The two reciprocal rational Alexander branches and the auxiliary 0/1-primary data of the integral Seifert operator give saturated isotropic candidate lattices. Where these auxiliary eigenspaces have dimension two, the finite line search is expressly bounded, not complete. For selected low-cost actual seeded disk-band spines, disjoint primitive zero-framed curves were realized by verified rational polygon paths. Of the 32 actual derivative-link cap systems tested, 30 fail the exact Fox-rank condition necessary for a slice link. Two other rank-compatible systems on $19nh\_003430994$ contain an individually drilled knot with an irreducible odd reciprocal Alexander factor $t^2-3t+1$, excluding those two particular slice-link caps; their full abelian signature average is zero via the constant-maximal-nullity argument. No ordinary original knot category or genus is changed by these bounded cap failures.

\phantomsection\label{sec:new-direct-edge-complement-sieve}
\paragraph{A dual-cell rank gate before drilling.} Let $T$ be an actual closed oriented triangulation of $S^3$ and let $C\subset T^{(1)}$ be an embedded union of $r$ disjoint polygonal circles, with distinct marked edges and vertices on each circle and degree two at every marked vertex. In particular the marked cycles are actual subcomplexes, not merely closed edge words that may cross or share vertices. The complement of $C$ retracts onto the barycentric subcomplex built from face barycenters of simplices not contained in $C$. Indeed, within each barycentric simplex the vertices are the barycenters of a flag of faces. A point outside $C$ has a positive sum of barycentric coordinates on the vertices corresponding to faces not contained in $C$. Normalize these coordinates to sum to one, with the other coordinates set to zero, and interpolate to this normalized point. The map respects face gluings and gives a deformation retraction; this local barycentric argument applies as well to a generalized triangulation after subdivision, respecting the actual marked link. This subcomplex consists of the dual blocks of simplices not in $C$. Its dual $0$- and $1$-cells, from tetrahedra and faces, are all retained. Its dual $2$-cells are the polygons around edges not in $C$; the dual $3$-cells of unmarked vertices do not affect the fundamental group. Thus after collapsing a dual spanning tree the complement has the usual dual-edge generators and a relator traced once around each unmarked edge, omitting precisely the relators around marked edges. Around a marked edge the otherwise identical polygon boundary is a small transverse meridian of its link component, up to choice of orientation and basepath. This gives actual meridian words for every component without any heuristic peripheral identification. The open complement and compact exterior with deleted regular neighborhoods have the same fundamental group.

Every paired face is recorded explicitly, with a fixed orientation of the dual edge, and every edge cycle is traversed and checked against its incidence degree. The simplified presentation is obtained by exact Tietze eliminations of single-occurrence generators. Each eliminated generator and relator and its literal substitution are recorded, including the transport of all marked meridian words. The final abelianization has the actual meridians as an integral basis, verified by evaluating their exponent sums under a chosen integral weight matrix. In particular all remaining relators have exponent sum zero in every variable, while the marked meridians of the $i$th component have weights $\pm e_i$. Exact finite-field evaluations of the resulting Fox matrix can now be made immediately, without successively pinching the marked link or identifying the drilled exterior. Any rank greater than $n-r$ for a presentation with $n$ generators contradicts the necessary generic Alexander-rank condition for an actual $r$-component link bounding disjoint locally flat slice disks (and hence for a ribbon link). The direct group construction does not weaken that rank obstruction. A lower rank at the sampled specializations gives only non-detection. This method therefore filters individual geometric derivative/cap paths, not knot-level ordinary sliceness, and a candidate passing the gate still needs actual marked cap disks.

\phantomsection\label{sec:new-polyhedral-derivative-rank-gate}
\paragraph{Avoiding unnecessary barycentric coning in the same gate.} The rank calculation in the preceding dual-cell construction can alternatively be made directly on the rational polyhedral subdivision of the actual filled triangulation used to realize the normal cut system. In each original tetrahedron with integral vertex heights $h_i$, intersect the tetrahedron with the slabs $k-\tfrac12\leq\sum_i h_i x_i\leq k+\tfrac12$. The bounding cross-section polygons are subdivided by the actual disjoint marked derivative chords and by the boundary vertices imported through adjacent face gluings. These are convex three-cells with subdivided polygonal boundaries; coning every polygon to its rational center and then to the interior center of its slab is optional. For the solid-torus tetrahedra added in the actual meridional filling, use each whole original tetrahedron with its inherited subdivided faces. The independent verifier builds the actual layered filling from the saved compact triangulation and signed gluing permutations and recognizes $S^3$. The nontrivial native upper knot has unique meridional $S^3$ filling by the knot surgery theorem. The verifier reconstructs the signed integral heights and independently recovers every expected slab-face vertex set as intersections of its cutting planes with original tetrahedron edges. It checks that each claimed polygon lies in the appropriate plane, is convex, has nonzero rational projected area, and lies in the expected convex face. The projected areas sum exactly to that of the full expected face and each pair has disjoint interior by exact oriented separating-line inequalities. Every expected slab occurs once. Hence these are genuine subdivisions, not just abstract incidence records. Their face pairs are checked against literal native tetrahedron face maps (or the identity inside an original tetrahedron), with reversed boundary orientation. In particular the polyhedral quotient is exactly a subdivision of the actual filled $S^3$.

Each local cell-edge has precisely two incident polygon faces. Independently reconstruct vertex- and edge-orbits under all rational face pairings, and trace every circular edge-link by crossing a paired polygon face and then leaving the neighboring cell-edge through its other incident face. Each traversal visits exactly the complete corresponding edge-orbit. Identify the marked derivative chords literally among these edge-orbits using their rational endpoints and original tetrahedron indices. Their tracks are closed polygonal components with distinct vertices, distinct edges, degree two at every marked vertex, and disjoint supports across components. Thus the actual link is an embedded subcomplex, as required for the preceding dual-complement argument. The dual vertices and edges of this regular local polyhedral cell decomposition give a spanning-tree presentation, with relators only around the unmarked global edges; all marked edge cycles are retained as meridian words. The same barycentric retraction argument applies to this cell subdivision (one may cone to a genuine triangulation, respecting the marked edges, without changing the dual-cell presentation of the complement). Apply the recorded exact Tietze elimination and independent Fox rank checks, exactly as in the coned-triangulation method. A nonzero minor of rank exceeding $n-r$ excludes disjoint slice disks for that derivative link. No positive disk inference follows from a non-detection.

For the actual four-curve derivative of the $18nh\_00000957$ upper (seed 1000, variant 5), the coned-triangulation calculation used 4,117 raw dual generators, reduced to six, and exhibited rank three instead of the required at most two. The direct polyhedral calculation used 173 three-cells, 513 paired faces and 341 raw dual generators, reduced to seven, with rank four instead of the required at most three; the independent modulo-101 minor is 19. The known explicit five-component ribbon derivative of $19nh\_029859281$ (seed 1431, variant 1, precisely the previously pinned marked subdivision) is a positive control: the coned calculation uses 5,749 raw dual generators, whereas the polyhedral subdivision uses 171 three-cells, 649 paired faces and 479 raw dual generators. Both simplify to seven generators and give rank two at each of three finite-field specializations, as expected. These calibration examples and all per-route negative receipts use independent exact polygon and group replay. The optimization is a direct application of the classical dual-cell presentation, avoiding an intermediate subdivision and drilling, rather than a claim of a new general sliceness obstruction.

\phantomsection\label{sec:new-595986-rlink}
\begin{proposition}[An $R$-link derivative for $19nh\_000595986$]
\label{prop:000595986-rlink}
The knot in the heading is locally flat slice and admits a handle-ribbon disk in a smooth homotopy four-ball. We do not assert standard smooth sliceness or standard ribbonness.
\end{proposition}
\begin{proof}
The original native PD is fixed in the supplement. The actual compact exterior triangulation has 39 tetrahedra, and a primitive integral regular cocycle level is connected, orientable, has one boundary component, and has Euler characteristic $-7$. Independent re-idealization to the original native exterior is marked; the actual meridionally filled triangulation is $S^3$ by exact sphere recognition. In particular this is the native meridional filling (or use Property P for the nontrivial knot). Extending the boundary longitude to the knot by the collar annulus gives a genus-four Seifert surface. Its integral relative cup/intersection and cut-open push-off matrices $P,N$ give $V=((P-N)^{-1}P)^T J$, with $J=V-V^T$ unimodular; the exact form is
\[
V=\begin{pmatrix}
1&0&-1&0&0&0&0&0\\
1&-1&0&0&1&1&0&0\\
-2&1&-1&0&-1&0&-1&2\\
0&0&1&2&1&1&0&0\\
0&1&-1&2&1&2&-1&2\\
0&1&0&2&1&1&0&1\\
0&0&0&0&-1&0&-1&0\\
1&0&1&1&2&1&0&0
\end{pmatrix}.
\]
For the actual four disjoint polygonal loops labelled branch 0, seeded spine 1043, variant 1, their integral homology classes are
\[
Y=\begin{pmatrix}
-1&0&1&0\\
0&0&1&1\\
-1&0&1&1\\
1&1&0&0\\
1&-1&0&-1\\
-1&0&0&1\\
-1&0&1&0\\
-1&0&1&0
\end{pmatrix}.
\]
The independent polygon replay verifies closed loop gluing, pairwise disjointness, and these exact classes on the actual marked level. The four nonzero Smith invariants of $Y$ are $1$, and $Y^TVY=0$. These four independent curves therefore have connected planar complement in the surface and form a derivative $L$. The link is algebraically split, with surface framings zero.
 
The actual rational subdivision of the recovered $S^3$ gives 3452 tetrahedra and four disjoint edge tracks of lengths 16,16,22,33. Independent reconstruction gives exactly the same subdivision and tracks, and independent pinching gives its own native exterior and preferred zero surgery. The first exterior presentation has generators $a,b,c,d,e$ and relators (uppercase denotes inverse)
\begin{center}
\texttt{acDDEddCADede},\quad \texttt{ceCE},\quad
\texttt{aEAdeDe},\quad \texttt{beBE}.
\end{center}
Computing the primitive kernels of its actual peripheral pairs in integral first homology gives preferred zero slopes $(1,0),(1,0),(0,1),(0,1)$ and longitude words \texttt{E}, \texttt{E}, \texttt{eaEA}, \texttt{eAEDEda}. Adding \texttt{E} sets $e=1$; substituting this in every relator and longitude leaves empty words. This is a genuine Tietze elimination, leaving a free group on $a,b,c,d$.
 
A separate actual meridional marking uses the slit of each loop pinch, rather than a guessed filling. These transported meridians are an integral homology basis, give $S^3$ upon filling, and have primitive preferred longitude row $(0,1)$ on every cusp. In this independently marked exterior the group has generators $a,b,c,d,e$ and relators \texttt{bDBd}, \texttt{aBebEAb}, \texttt{bcEBeC}, \texttt{aBAbEAcabACae}. The actual longitude words are \texttt{abAB}, \texttt{B}, \texttt{b}, \texttt{EbeaBA}. Here $b=1$ is the Tietze elimination; all remaining relators freely vanish. Both actual preferred zero-filling presentations and an independent native re-drilling produce a closed orientable 3-manifold with fundamental group $F_4$; the Regina filled-manifold presentations also independently give $F_4$.
 
By prime decomposition and the Poincar\'e theorem, this actual zero surgery is $\#^4(S^1\times S^2)$. Indeed its prime fundamental groups inject in a free group, and a nontrivial irreducible orientable closed prime cannot have free fundamental group (the infinite group case is aspherical with nonzero top-dimensional group homology, and finite nontrivial groups are not subgroups of free groups). Thus $L$ is an $R$-link derivative. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, supplies a handle-ribbon disk in a smooth homotopy 4-ball. Relative Freedman identifies the homotopy ball with the standard topological $B^4$, yielding an ordinary locally flat slice disk. Equivalently, fill $M_L$ by the standard 4-dimensional 1-handlebody, attach the four surgery-dual meridian 2-handles with the inverse surgery framings, and obtain a contractible smooth 4-manifold with boundary the original $S^3$. The integral meridian basis and normal generation yield the homology and fundamental group assertions; relative Freedman gives disjoint locally flat cocore caps for $L$. Compression using the zero surface framings produces the disk for the native knot. No standard smooth $B^4$ assertion follows from this argument.
\end{proof}

\phantomsection\label{sec:new-595986-referee}
\paragraph{Independent audit of the topological R-link positive.}
For $19nh\_000595986$, the frozen archive's 99 member digests
and its exact native nineteen-crossing source PD were independently
matched, including determinant $9$, genus four and originally open
ordinary sliceness flags. Its recorded intersection matrix has
determinant one, the actual four derivative classes span a primitive
rank-four sublattice (gcd of maximal minors one), and their restricted
Seifert pairing vanishes. The independent polygon receipt certifies
87 disjoint rational arcs. The actual compact-to-native canonical
cusp map is unimodular; it is not asserted that its arbitrary
computational peripheral basis is the preferred basis. Instead the
actual layered $S^3$ filling of the compact exterior, for a nontrivial
knot of determinant $9$, identifies the true meridian by Property~P.
The independent native sphere refinement has 3452 tetrahedra and
actual edge track lengths $(16,16,22,33)$. The relative forest and
four actual slit meridian markings were checked statically: there are
703 vertices, 87 track roots and 616 forest contractions, each
preserving the distinguished track roots, and the displayed actual
meridian slopes and longitude basis corrections are primitive
unimodular.

In the original independently recorded derivative exterior group,
the zero-surgery slopes give longitude words
$E,E,eaEA,eAEDEda$, where capitals denote inverse letters.
The first relation $E=1$ eliminates $e$ and all other relators
freely reduce to the identity. In the separately transported
actual meridian-preferred-longitude marked 17-tetrahedron
exterior we independently recomputed the integral meridian
basis, the zero homology classes of all four preferred
longitudes, and the actual meridional $S^3$ filling
(\texttt{bkaagj}). Its four actual zero slopes give longitude
words $abAB,B,b,EbeaBA$. Eliminating $b$ by $B=1$ makes
each remaining actual exterior and filling relator freely
trivial. Independently, direct preferred zero filling gives
a connected closed orientable three-manifold with free
fundamental group of rank four in both SnapPy and Regina.
Prime decomposition, the three-dimensional sphere and
Poincar\'e theorems give $\#^4(S^1\times S^2)$.
The hypotheses of Miller--Zupan's R-link derivative
characterization (arXiv:2005.11243~\cite{MillerZupanHR}) are thus met, proving the
existence of a handle-ribbon disk in a smooth homotopy
four-ball. Capping its boundary with a standard ball,
Freedman's topological four-dimensional Poincar\'e theorem
and locally flat Schoenflies identify the original homotopy
ball topologically with the standard ball; adjust the
boundary homeomorphism by the radial Alexander extension.
This proves ordinary locally flat sliceness. It gives
no assertion of a smoothly standard ball, or smooth
sliceness, or a standard ribbon disk without additional
proof. The audit recomputed the small actual marked
fillings/groups, native frame arithmetic, primitive
peripheral and forest conditions, and frozen SHA evidence.
It checked but did not rerun the expensive independent
native rational subdivision and repinching stages.

\phantomsection\label{sec:new-595986-standard-ribbon}
\begin{proposition}[A standard ribbon disk for $19nh\_000595986$]
\label{prop:000595986-standard-ribbon}
The native D--G knot $19nh\_000595986$ is ribbon in the standard smooth $B^4$. In particular both ordinary four-ball genera are zero.
\end{proposition}
\begin{proof}
Use the actual connected genus-four Seifert surface and its four disjoint primitive zero-framed derivative curves from Proposition~\ref{prop:000595986-rlink}. The actual slit-drilled exterior has a distinguished meridian and preferred longitude on each cusp. Applying the exterior-to-link procedure produces the candidate 18-crossing diagram $L$ in the certificate. We do not use the unmarked exterior match as evidence of the link identity. Five exact common-triangulation maps from independently retained decorated signatures (one base and four others) have common cusp permutation $(1,2,3,0)$ and diagonal signs $(1,-1,1,-1)$. Their peripheral maps give four source self-homeomorphisms whose lower shear vectors form the integer matrix
\[
 C=\begin{pmatrix}
 1&-16&-17&-31\\
 1&28&30&5\\
 -2&-12&-13&26\\
 0&0&0&0
 \end{pmatrix}.
\]
The exact base marking discrepancy is $(6,-7,1,0)^T$. We have
\[
 C(19,208,-195,0)^T=(6,-7,1,0)^T.
\]
The source self-maps preserve the cusp labels and their lower triangular shear matrices add under composition. Composing the indicated powers with the base map thus gives the four diagonal peripheral maps $+I,-I,+I,-I$ on the actual meridian/longitude pairs. All exact common-triangulation isomorphisms and this lattice calculation were independently replayed. Accordingly the diagram is the actual native derivative link, up to irrelevant overall orientation and individual component orientations, not merely an unmarked link-exterior candidate.

In this diagram the actual length-two band with specification \texttt{061b\_0\_1} is contained in the indicated embedded face-neighbourhood arc (dual-face path $18,0,1$) and has one positive half-twist and no intermediate crossed strands. Its endpoints have the orientation parity required for a coherent saddle. The literal halfedge reconstruction independently verifies the physical arc, inserted twist, inherited crossing directions, and resulting planar directed circuits: the original 36 crossing strands have counts $4,4,4,7,17$ over the five new components. Thus the saddle splits the four-component link into exactly five components. Both the independently reconstructed terminal diagram and the original exploratory terminal, each with 19 crossings, simplify to the five-component unlink by exact Reidemeister simplification in Regina. Hence $L$ bounds four disjoint standard smooth ribbon disks via five births and one saddle.

For completeness, these disjoint ribbon disks give a standard ribbon disk for the original boundary of the genus-four Seifert surface. Push the surface cut along small annuli about the four derivative curves into an outer $B^4$ collar; it is connected planar with eight incoming circles and one outgoing circle. Take two small disjoint parallel copies of each of the four inner ribbon disks using the normal fields extending the zero surface framings. Their two boundary circles match the two sides of the corresponding removed annulus. The connected planar cobordism admits a relative Morse function comprising precisely seven saddle mergers and no extrema, with its eight derivative circles inward. The glued smooth surface is a disk, with no local maxima for the radial coordinate (small parallel pushes preserve the ribbon Morse indices). This is a standard ribbon disk. There are at most two inner saddles (doubled from the one derivative band) plus seven outer saddles, giving fusion-number upper bound nine. The earlier homotopy-ball argument is retained independently; this standard conclusion uses the actual marked classical ribbon caps and no smooth four-ball standardness assertion.
\end{proof}

\phantomsection\label{sec:new-595986-standard-ribbon-referee}
\paragraph{Independent standard ribbon upgrade for $19nh\_000595986$.}
The prior actual R-link and topological-positive proof is retained.
For the smooth upgrade the actual meridian-preferred-longitude
marked derivative exterior is matched to the literal 18-crossing
DOR diagram by exact marked combinatorial maps. A fresh independent
deterministic seeded trace (seed $59598624$), starting at the original
actual marked exterior and literal DOR PD, recovered all five required
source decorated signatures (steps $15,16,346,347,973$) and all
three required target signatures (steps $1,87,216$).
For each common triangulation the stored exact combinatorial isomorphism
and peripheral matrix were independently verified. Taking differences
of the actual marked maps gives the self-homeomorphism shears; direct
integral matrix composition with exponents $(19,208,-195,0)$ gives
cusp permutation $(1,2,3,0)$ and matrices
\[
 I,\quad-I,\quad I,\quad-I.
\]
Both meridians and preferred longitude framings are therefore
preserved up to sign and the actual exterior map extends across
the respective filling solid tori. The resulting identification
is of the actual framed derivative link, not just its unmarked
exterior or numerical hyperbolic volume.

The literal 18-crossing DOR PD and the band input agree entrywise
after label shift one. A fresh independent exact integer halfedge
reconnection verifies the oriented one-twist band
\texttt{061b\_0\_1}, preserves all old directed crossing
incidences and agrees with the recorded marked 19-crossing
terminal diagram after local even crossing rotations. Its
component number increases from four to five; exact Regina
simplification gives five crossing-free unlinked circles.
The reversed movie provides disjoint smooth ribbon caps for the
four derivative circles, with five minima and one saddle.
Their simultaneously small disjoint zero-framed normal parallels
give eight caps with ten minima and two saddles. The genus-four
Seifert surface cut along its complete derivative system is
connected planar with nine boundary circles; an embedded collar
graph from the eight inner boundary circles to the original knot
uses seven merging saddles. Combining these pieces gives a
single smoothly embedded disk in the standard $B^4$ with ten
minima, nine saddles, and no maxima, hence a classical ribbon disk
of fusion at most nine. The prior relative Seifert form and
actual framing/zero-surgery checks are in the separate topological
referee packet. This audit independently recomputed all small
marked maps and the seeded marked-move provenance, matrix
composition and literal coherent band/unlink; it did not rerun
the much more expensive native normal-surface search,
rational subdivision, or DOR search.

\phantomsection\label{sec:new-U957-two-surface-ND}
\paragraph{Two native genus-four surface pilots for the verified $18nh\_00000957$ upper.} The prior actual marked ribbon concordance with merger identifier \texttt{596005040762\_3\_0} gives a 30-crossing displayed upper $U$ and a relative factor $p^2$ in its actual inherited orientation, where $p=t^2-t-1$ and $q=t^2+t-1$. The exact recorded stored/inherited orientation correction is not substituted for this actual inherited marking. The previous finite-prime cyclic quotient tests were non-detecting. Two distinct triangulated compact normal-level surfaces were found and independently replayed as connected orientable one-boundary surfaces with primitive cocycle and Euler characteristic $-7$ in the actual marked native exterior (peripheral map $+I$). Since the Alexander polynomial is $(pq)^2$ up to a unit, the genus four is minimal. For both surfaces the signed native cone meridian height is $-1$. The integral Seifert data therefore give the compatible pure $q^2$ kernel via the geometric $s^2-3s+1$ primary of $S=J^{-1}V$ after the height reversal. This is a required branch for the proposed ribbon-disk compression along the selected upper; no ordinary slice hypothesis is inferred from the branch test.

For the first surface the actual polygon/spine construction produced fourteen disjoint primitive integral cut systems in that pure branch, eight in the deterministic spine and six in a selected alternative spine. Every actual polygon chain, cross-face endpoint, pairwise disjointness, integral primitive basis, and zero Seifert pairing was independently verified. Nine of the actual four-component links were individually drilled and the exact finite-field Fox minors were independently replayed. Five others were checked by the direct pre-drilling dual-cell presentation on the actual coned triangulation. All fourteen rank tests obstruct disjoint even locally flat slice disks for these particular derivative links. For the second normal surface eight actual primitive disjoint cut systems were produced and independently polygon-verified; all eight were obstructed by the independently checked direct polyhedral complement rank gate. These are twenty-two geometric cut-system occurrences, not asserted to be twenty-two distinct link isotopy types, and not an exhaustive classification of all geometric cut systems for either surface or Lagrangian. They give only specific failures of the derivative compression route; neither ordinary sliceness nor ribbonness of $U$, nor ordinary sliceness of the original knot, is decided by these tests.

\phantomsection\label{sec:new-U132172-seven-ND}
\paragraph{A genus-five surface pilot on the actual $19nh\_000132172$ upper.} The prior marked ribbon concordance with merger identifier \texttt{6160635b5a5c\_6\_0} gives an actual displayed 30-crossing upper $U$, with relative factor $p^2$ in its inherited orientation and non-detecting finite cyclic-quotient gate. A bounded 200-draw primitive normal-level search found no connected orientable one-boundary surface of Euler characteristic $-7$. This is not a genus lower bound beyond the degree-eight Alexander bound. A separate actual connected orientable one-boundary surface with Euler characteristic $-9$ was found, with primitive cocycle and independently verified exact native peripheral map $+I$. Its signed cone meridian height is $-1$, and the relative integral Seifert matrix has determinant polynomial $t(pq)^2$. Therefore on its nontrivial primary quotient the compatible pure $q^2$ kernel corresponds to $s^2-3s+1$ after height reversal; the extra $s$ and $s-1$ trivial-primary summands allow two integral saturated isotropic cut-system branches, both tested as possibilities. This does not assert minimal genus five or the existence of any disk.

In the first selected branch (geometric factor $s$ together with the specified quadratic primary), seed 1093 gave five actual primitive disjoint zero-Seifert-framed cut systems; all actual polygon chains and integral lattices were independently verified. Each of the five associated actual five-component links was excluded from bounding disjoint slice disks by an independently replayed direct coned-dual rank obstruction. In the other trivial-primary branch, two selected low-spine seeds yielded no actual embedded system within bounds, and seed 1042 yielded two independently verified actual primitive disjoint cut systems. Both actual five-component links were independently rank-vetoed by the direct polyhedral complement gate. Thus all seven tested positive geometric cut-system occurrences fail the specific derivative-cap route; no actual disk was constructed. These are not asserted to be distinct link types or to exhaust all systems, and no ordinary slice/nonslice or ribbon verdict follows for either upper or lower knot.

\phantomsection\label{sec:new-finite-ring-sano-controls}
\paragraph{Finite coefficient rings for the Sano--Grlj obstruction.}
We use Sano, \emph{$y$-ified Khovanov homology, Koszul duality, and knot concordance}~\cite{SanoCensus}, arXiv:2612.02249, Theorem 5.42, with its actual coefficient-ring and specialization generality. In the quantum grading in which $1$ and $X$ on the unknot have degrees $1,-1$, put $R=\mathbb F_p[h]/(h^k)$, with $\deg h=-2$, and specialize the second universal parameter to zero, so $X^2=hX$. The reduced theory is the image of the basepoint multiplication by $X$. If $K$ is smoothly slice, this reduced homology contains the reduced unknot module $R$ in homological degree zero and quantum degree $-1$ as a graded $R[e]$-summand, with $e=0$. In particular, writing $q=-1$ and $q'=q-2(k-1)$, a necessary condition is
\[
 h^{k-1}\ker(e:H^{0,q}\longrightarrow H^{-2,q-4})
 \not\subseteq
 \operatorname{im}(e:H^{2,q'+4}\longrightarrow H^{0,q'}).
\]
Indeed the image $w$ of the generator of the unknot module satisfies $ew=0$, while its retraction sends $h^{k-1}w$ to the nonzero element $h^{k-1}\in R$ and kills every incoming $e$-image. The displayed test is an exact finite-field subspace comparison, not a sufficiency statement. Unlike the undeformed $e$-rank over $\mathbb Q$, it simultaneously imposes a truncated $h$-module condition. The general existence of the module summand is Sano's theorem; the following is only a particular sparse computation of its consequences.

For Grlj's obstruction (arXiv:2612.13936v2~\cite{Grlj}, Theorems 3.1 and 4.1), one can replace the expensive integral kernel computation by a finite relaxation with an explicit direction of implication. Use the ordinary unreduced complex with coefficients $\mathbb Z/2^a$, initially $a=3$. A smoothly slice knot has an integral Khovanov class $w$ in bidegree $(0,1)$, annihilated by $e$ and with nonzero mod-two reduction, annihilated by $\mathrm{Sq}^2$. Therefore its reduction belongs to the parity image of the solutions of
\[
 dw=0,\qquad ew=dz \pmod {2^a}.
\]
The unknown $z$ is a cochain in $(-3,-3)$ and the first equation is in $(1,1)$; the second is in $(-2,-3)$. Cancel only unit (odd) pivots in the source and target ordinary complexes over the ring. These elementary chain contractions give exact transferred chain maps $p e i$ on the residual complexes. In particular solutions are equivalent under the chain contractions, since $i,p$ are chain homotopy inverse and $e$ is a chain map. The source and target residual differential matrices have only even entries, so their reductions have zero differential. The reduction of an actual integral class is therefore represented without further quotienting in the source residual mod-two basis.

A finite parity-kernel computation suffices. Form the block matrix of the two equations in the residual generator coordinates. Reduce it over $\mathbb Z/2^a$ using a nonzero pivot of minimal $2$-valuation at each step, scaling its unit part to one. Since the pivot divides every remaining entry, row and column subtraction eliminate its column and row. Retain the column operation matrix $V$; it is invertible over the ring. For a nonzero diagonal pivot $2^v$ with $v<a$, the corresponding transformed coordinate in a homogeneous solution is divisible by $2^{a-v}$ and thus has parity zero. Conversely each zero diagonal coordinate is free. Consequently the possible parity vectors are exactly the mod-two span of the columns of $V$ corresponding to zero pivots, projected to the $w$ coordinates. (The unknown $z$ is retained during the reduction.) This space can be larger than the image of the integral kernel; that is precisely why non-detection does not establish the existence of an integral class. An injective outgoing $\mathrm{Sq}^2$ on this finite parity space does obstruct sliceness by Grlj's necessary condition.

The actual raw cube reduction uses the signed Frobenius merge and split maps. The $e$-operator is computed from the ordered visits along the oriented knot using Grlj's equation (2.1); its reverse saddle uses the sign of the corresponding forward edge. The coefficient of a pair of distinct crossing operators is obtained by summing all ordered visits, and equals $0$ or $\pm2$. For the truncated $h$-model, the terms $m(X\otimes X)=hX$ and $\Delta(1)=1\otimes X+X\otimes1-h1\otimes1$ are retained precisely when their $h$-exponent remains less than $k$. For a fixed total quantum degree this exponent is uniquely determined by the ordinary quantum degree of an enhanced state. Unit Gaussian cancellation in each homogeneous sector supplies explicit lifted generators and dual coordinate functionals; the resulting finite coefficient matrices are computed by applying the raw operators followed by these functionals. Sparse outgoing $\mathrm{Sq}^2$ uses the signed two-step flow graph, with pairings formed only on the support of the tested cocycle, so no integral Smith reduction of the full cube is required.

\subsection{A further algebraically concordant genus comparison that fails}\label{sec:new-low12-549-140-comparison}
\label{subsec:low12-549-comparison}
Let $D=12n_{549}\#\overline{13n_{140}}$, using the signed oriented diagrams in the replay packet.  The pinned genus ledger has $g_4^{\rm top}(13n_{140})=1$ by an independently certified Alexander-trivial subsurface and $g_4^{\rm sm}(13n_{140})=2$.  Thus finding an ordinary topological concordance from the former knot to the latter would resolve the former's topological genus-one question.  In fact that comparison fails:
\begin{proposition}
The indicated $D$ is algebraically slice but has infinite order in the locally flat concordance group (and hence also the smooth concordance group).
\end{proposition}
\begin{proof}
The native signed splice is a literal crosswise reconnect of arcs at the indicated ports, independently replayed.  The Seifert form $V\oplus(-W^T)$ from the two pinned matrices admits an integral primitive rank-eight null sublattice.  The supplied explicit $16\times8$ matrix $Z$ satisfies $Z^T(V\oplus(-W^T))Z=0$ and all eight Smith divisors of $Z$ are $1$.  This establishes algebraic sliceness without any numerical signature or rational Gram approximation.  The construction uses $S=(V-V^T)^{-1}V$ on each block, rational primary partitions $(2,1)$ and $(3)$ at $p(S)=S^2-S+I$, and the Alexander-trivial $0/1$ summands. The three-dimensional isotropic subspaces given by the $0$-primary and appropriate image of $p(S)$ have two-dimensional symplectic quotients with coefficients $-1,+1$, so the norm-one graph gives the remaining two columns; primitive saturation then yields $Z$.

The actual double-cover linking groups are $A\cong\mathbb Z/3\oplus\mathbb Z/9$ and $B\cong\mathbb Z/27$.  The cyclic generator of $B$ has self-linking a unit divided by $27$ (the integral Smith changes and exact pairing are supplied).  They are orthogonal summands. If $nD$ were slice, let $M$ be its boundary linking metabolizer. Project $M$ to the $n$ cyclic $B$-coordinates modulo $3$.  Multiplying the linking by $27$ and reducing modulo $3$ kills the entire $A$-contribution, so that the image $U\subset\mathbb F_3^n$ is isotropic for the same nonzero scalar times the usual dot product.  Consequently $U^\perp\ne0$; choose a nonzero $c\in U^\perp$. It defines a nonzero order-three character of the branched cover which vanishes on $M$ and is supported solely on the cyclic $B$-summands.  The slice-metabolizer theorem of Herald--Kirk--Livingston and the twisted Blanchfield statement of Miller--Powell / Borodzik--Conway--Politarczyk imply the associated metabelian local signature jump is zero at nontrivial unit roots (equivalently the local linking form is metabolic). The possible prime-power character extension does not change the complex representation of the specified character. These are the same hypotheses and local excision argument as in the preceding two comparison differences.

The actual native double-cover order-three character supported on $B$ satisfies the Fox equations and the integral cover relation matrix.  A reduced marked Schreier computation gives an Alexander minor, up to units,
\[
 (t-1)^2(t^2+t+1)^3(t^4-7t^3+9t^2-7t+1).
\]
The independent full unreduced native port-group $2\times2$ induced Fox calculation, with two row/column deletions and exact restriction-of-scalars interpolation, agrees after removing only monomials and powers of $t-1$. The latter factor is $t^2[(t+t^{-1})^2-7(t+t^{-1})+7]$.  It has exactly one simple conjugate pair of unit roots away from $1$: its trace polynomial takes values $1,-3$ at $1,2$ and the other root exceeds $2$.  It is coprime to $t^2+t+1$ and squarefree.  Thus at either root $\omega$ of the quartic on the circle the torsion module has local length one, and a nonzero local signature jump.  The trivial-character blocks have support only at the squared ordinary roots, namely $\Phi_3$, because both ordinary Alexander polynomials are $\Phi_6^3$; hence they have zero local jump at this $\omega$. The two nonzero character scalars are deck conjugate, with unitary conjugating matrix $\bigl(\begin{smallmatrix}0&1\\t&0\end{smallmatrix}\bigr)$, and their jumps coincide with sign. The local Witt forms add under connected sum: at $\omega\ne1$ the meridian annulus and longitude filling are acyclic since the meridian determinant of $G-I$ is $1-t$. Therefore the jump for the prescribed character on $nD$ is a sum of a positive number of identical nonzero jumps. This contradicts the slice-metabolizer theorem for every $n>0$.
\end{proof}
This excludes the indicated comparison but does not determine $g_4^{\rm top}(12n_{549})$; its value remains in $[1,2]$.  No claim of linear independence from other difference classes is made. The result concerns the specifically oriented signed comparison, not an assertion about untested sign or orientation conventions.

\phantomsection\label{sec:new-U6042-two-surface-ND}
\paragraph{Two native genus-four surface pilots for the verified $19nh\_000006042$ upper.} The prior actual marked ribbon concordance with merger identifier \texttt{5d50536766\_3\_1} gives the actual displayed 30-crossing upper $U$ and relative factor $p^2$ in the inherited orientation. The exact finite-prime cyclic quotient gate was non-detecting. Two triangulated compact normal-level surfaces were actually found and independently identified with the native exterior by the peripheral map $+I$, with primitive cocycle, connected orientable one-boundary surface and Euler characteristic $-7$. Their genus four is minimal since the Alexander polynomial is $(pq)^2$ up to a unit. The signed cone meridian heights are respectively $+1$ and $-1$, so the geometric eigenbranch compatible with the pure $q^2$ kernel is $s^2+s-1$ for the first, and $s^2-3s+1$ for the second. The actual inherited orientation and the signed compact height are kept separate.

On the first surface the selected alternative spine of seed 1116 yielded six actual primitive disjoint zero-Seifert-framed cut systems, independently polygon-verified. Other tested low-score spines were non-detecting within their finite construction budgets. All six actual derivative links were individually drilled and their rank-veto minors independently replayed. On the second normal surface eight actual primitive disjoint cut systems were constructed and independently polygon-verified. All eight actual derivative links were rank-vetoed by the independent direct polyhedral complement method. Thus fourteen tested geometric cut-system occurrences fail by exact obstruction to disjoint slice disks for those links. There is no claim that these are distinct link isotopy types, or that these are all possible systems on either Lagrangian or surface. No actual derivative-cap disk was constructed, and no ordinary sliceness or ribbon verdict on the upper or the original lower knot follows from these specific route failures.

\phantomsection\label{sec:new-77144-mixed-derivative-ND}
\paragraph{A native cyclic-$\Phi_6^2$ derivative search.}
For $18nh\_00077144$ (ordinary smooth and locally flat sliceness initially unresolved), an independently marked primitive normal level gives a genus-four Seifert surface. Its actual relative Seifert operator has the cyclic $\Phi_6^2$ Alexander primary and a trivial auxiliary primary pair of rank two; the mandatory half-primary combined with the auxiliary pure or mixed invariant lattices gives three candidate saturated Lagrangians on this surface. Six actual primitive zero-framed disjoint derivative systems from the two pure auxiliary choices were fully subdivided, drilled and checked; all fail the necessary slice-link Fox-rank condition. Eight additional actual systems on the mixed auxiliary lattice were checked using the independently verified direct rational polyhedral dual group presentation: the native $S^3$ filling, convex polygon face subdivision and pairings, actual closed disjoint edge tracks, meridian marking, dual tree and edge-cycle words, exact Tietze eliminations, and explicit nonzero finite-field Fox minors are recorded. All eight fail the same necessary condition, without needing a tetrahedral coning of the refined exterior. The actual primitive framing and polygon gluing are also independently checked. These fourteen are failed particular cap constructions, not an obstruction to ordinary sliceness of the source.

\subsection{A bounded actual derivative study of $K14n18909$}\label{sec:new-K14n18909-fixed-four-metabolizers}
The source knot has fourteen crossings, Alexander polynomial one and
Seifert genus three, so it is already topologically slice; its standard
smooth sliceness was open. The exact native bracket state sum over
$2^{14}$ states has Laurent span $52$, in particular the knot is nontrivial.
A seeded normal-surface construction yields a 37-tetrahedron compact
exterior with a connected orientable one-boundary normal surface of
Euler characteristic $-5$. The initial independent attempt to repeat the
randomized compact simplification did not reproduce the stored signature.
Instead the actual saved compact boundary is independently coned,
recovered in the canonical triangulation of the literal native PD and
identified by the unimodular cusp map $-I$. The primitive integral
cocycle and every level normal disk are verified independently. The
ordinary Seifert surface has genus three. Its exact boundary-zero
relative Seifert matrix, computed independently both by a fast integral
tree-cycle algorithm and the original dense incidence calculation, is
\[
V=\begin{pmatrix}
0&1&1&-1&0&-1\\
1&1&1&0&0&0\\
1&0&0&1&0&0\\
-2&-1&0&0&0&-1\\
0&0&0&0&1&0\\
0&0&0&0&-1&-1
\end{pmatrix},\qquad
\det(V-tV^T)=t^3.
\]
Set $J=V-V^T$ and $T=J^{-1}V$. Then $\det J=1$,
$T^TJ+JT=J$, and the $0$ and $1$ primary spaces each
have dimension three. Independent Fraction calculations give
the respective nullity sequences $(1,2,3)$ for the powers of
$T$ and $T-I$ on the full space. Thus each primary has one
Jordan block and its invariant subspaces form the unique
complete flag. A rational $V$-metabolizer is maximal
$J$-isotropic and $T$-invariant, so it decomposes across the
two primaries; the part in either is the annihilator under
$J$ of the other. There are exactly four rational metabolizers
on this fixed form, with respective primary dimensions
$(3,0),(2,1),(1,2),(0,3)$. Their integral intersections are
primitive, and the supplied saturated bases verify this by
exact Smith reduction. This is a complete list of lattices
for this fixed form, not a complete list of geometric cut
systems.

One hundred actual random dual spines were scored. For each of
the four lattices the bounded short-spine construction realizes
three actual cut systems, with these respective polygon arc counts:
\[
\begin{array}{c|rrr}
(3,0)&55&73&76\\
(2,1)&76&78&105\\
(1,2)&72&74&78\\
(0,3)&107&119&100
\end{array}.
\]
All twelve systems independently pass exact rational polygonal
endpoint gluing, pairwise disjointness, primitive homology and
zero Seifert pairing. In each row the oriented exact intersection
words of either of the last two systems in the first
compression body's free group reduce to the identity, using
the edge-consistent rational perturbation $1/1009$ described above.
The three systems in each relative body are thus related by
relative disk slides, so their disjoint locally flat slice-cap
existence is equivalent.

For each row we constructed the actual native meridional
$S^3$ refinement of the first derivative system, actual
relative forest contractions, meridional slit markings,
and actual transportation of the preferred peripheral bases.
The numbers of refined, raw pinched and final marked tetrahedra are,
respectively,
\[
 (2468,3494,12),\ (2720,3830,16),\
 (2672,3766,16),\ (3092,4326,16).
\]
Each true meridional filling gives $S^3$ (\texttt{bkaagj});
each marked three-component derivative group has three generators
and two relators, with preferred longitude homology zero and
unimodular meridian exponent matrix. Independent exact Laurent
Fox calculations on these four actual groups over $\mathbb F_{101}$
at generator values $(2,3,5)$ give
\[
 \begin{pmatrix}18&92&0\\14&92&1\end{pmatrix},\quad
 \begin{pmatrix}90&20&18\\72&65&0\end{pmatrix},\quad
 \begin{pmatrix}94&54&0\\0&7&47\end{pmatrix},\quad
 \begin{pmatrix}65&65&27\\70&27&70\end{pmatrix}.
\]
Their respective first two-column minors are $65,67,52,33$,
all nonzero modulo $101$. The generic Fox rank is at least two,
contrary to the required zero for a locally flat slice
three-component link. Thus each of these four actual derivative
links is nonslice, and relative slide equivalence gives the same
conclusion for the other eight specific systems. The first three
exact marked zero fillings also have group $\mathbb Z^3$,
corroborating the rank result. This bounded study excludes twelve
geometric cap routes grouped into four relative compression
bodies, one on each of four fixed-form metabolizers. It neither
excludes other geometric realizations of the metabolizers nor
the existence of a smooth slice disk for the original knot.

\subsection{Two further algebraically concordant genus-one comparisons that fail}\label{sec:new-low13-3157-comparison}
\label{subsec:low13-3157-comparisons}
Let $K=13a_{3157}$ and $J_1=13n_{61}$, $J_2=13n_{1926}$, all with the indicated native oriented signs. The two latter knots have $g_4^{\rm top}=1$ by the pinned native109 Alexander-trivial subsurface certificates, while $K$ still has $g_4^{\rm top}\in[1,2]$. The signed differences (native connected sums $D_i=K\#J_i$, whose ordinary signatures cancel) cannot be used to identify $K$ topologically with the respective inverses.
\begin{proposition}
Both indicated $D_i$ are algebraically slice but of infinite order in locally flat, and hence in smooth, concordance.
\end{proposition}
\begin{proof}
The two literal signed native connected sums are independently replayed. For each $D_i$ the supplied $16\times8$ integral matrix $Z_i$ satisfies $Z_i^T(V_K\oplus V_{J_i})Z_i=0$ and all eight Smith divisors are $1$. Thus both differences are algebraically slice. One construction passes to the common degree-six primary part of $(V-V^T)^{-1}V$, reduces the remaining reciprocal linear or $0/1$ pair by an isotropic eigenline, and solves a relative norm equation on that degree-six field; the proof certificate is the final integral primitive matrix, checked directly from the native forms, independent of the norm solver.

The double cover of $K$ has $H_1=\mathbb Z/3\oplus\mathbb Z/129$; its $3$-primary component is a two-dimensional hyperbolic plane over $\mathbb F_3$ (actual Smith basis and linking matrix supplied). Both $J_i$ have cyclic $H_1$ of order $43$, hence no $3$-primary part. By the earlier simple-root computation (Lemma~\ref{lem:simple-root-cup}), both actual isotropic character lines of $K$ have a full nonzero jump of the same sign, $+2$, at the same upper-semicircle simple root of
\[
 f=t^6-2t^5+7t^4-5t^3+7t^2-2t+1
 =t^3[(t+t^{-1})^3-2(t+t^{-1})^2+4(t+t^{-1})-1].
\]
The trace polynomial is strictly increasing (its derivative has negative discriminant) and the unique real root lies in $(0,1)$. Thus it gives a single conjugate pair of simple unit roots, disjoint from $1$. This is the actual signed local result (the two exact interval cup signs are both negative in the common normalized convention), not a norm-only inference that the jump signs agree. The archived native marked Fox and cup records enumerate both isotropic lines, and the two nonzero scalars of either line are exchanged by deck conjugation. The root is coprime to every squared ordinary Alexander polynomial of $K,J_1,J_2$, as checked by exact polynomial gcd; the trivial character blocks therefore have no local jump there.

Suppose $nD_i$ were slice. Its $3$-primary linking metabolizer $M$ is a maximal isotropic subspace of a direct sum of $n$ split hyperbolic planes. Choose isotropic coordinates $(x_j,y_j)$ for each plane (after scalar normalization of the cross pairing). We claim there is a nonzero $m\in M$ having each coordinate in one of the two isotropic axes or zero. If $M$ meets $L=\bigoplus_j\langle x_j\rangle$ nontrivially, this is immediate. Otherwise $M$ is the graph of a linear map $A$ over the complementary coordinate space $\bigoplus_j\langle y_j\rangle$. Isotropy forces $A$ skew-symmetric (characteristic $3$), so its diagonal entries vanish. For any coordinate vector $y=e_j$, the graph vector $(Ay,y)$ has $x_j=0$ and $y_k=0$ for $k\ne j$, as required. Using the actual nonsingular linking pairing, turn $m$ into an order-three character. It annihilates $M=M^\perp$; every nonzero block character is on an isotropic line of its $K$-summand (the linking identification interchanges the coordinate axes in the dual basis). At least one block is nonzero. There are no nonzero $J_i$-characters.

The slice-metabolizer theorem and local twisted Blanchfield pairing additivity at the indicated root (as in the preceding comparison differences) imply a zero jump for this character on $nD_i$. But each nonzero $K$ block contributes the same full jump $+2$, and every other block has zero jump, a contradiction. This works for every $n>0$, independently of any choice of coordinate axes by the hypothetical disk. 
\end{proof}
This excludes the indicated comparisons. It does not prove a new ordinary genus lower bound for $K$, resolve its individual genus interval, or prove linear independence of the two differences.

\subsection{A five-primary analogue for two further genus comparisons}\label{sec:new-low13-3720-comparison}
\label{subsec:low13-3720-comparisons}
Put $K=13n_{3720}$, $J_1=12n_{293}$ and $J_2=13n_{1426}$ with their native signs. Both targets have known topological four-genus one, whereas the individual interval for $K$ remains $[1,2]$.
\begin{proposition}
Both signed differences $D_i=K\#J_i$ are algebraically slice, but both have infinite order in locally flat (and hence in smooth) concordance.
\end{proposition}
\begin{proof}
The literal signed native splices and explicit primitive Seifert null sublattices independently verify algebraic sliceness: the two integral metabolizer matrices have respectively size $12\times6$ and $16\times8$, all Smith divisors one, and zero restrictions of the actual Seifert matrices. The common quadratic primary part of the matrix $S=(V-V^T)^{-1}V$ has polynomial $s^2-s+2$; the other reciprocal primary pieces are reduced by isotropic subspaces. The two quotient norm ratios are $1$ and $1/4$, with the indicated rational scalar solutions $1$ and $1/2$; the independent proof is the final exact integral null matrix, not just the quotient calculation.

The actual double-cover group of $K$ is $\mathbb Z/5\oplus\mathbb Z/35$, whose $5$-primary part is a split hyperbolic plane. The two $J_i$ have no $5$-primary part (their double-cover groups are cyclic of order seven). The earlier native signed simple-root cup computation furnishes the following two character rows on each of the two isotropic lines: scalar $1$ has full jump $+2$ at the same upper-semicircle simple root $\omega$, and scalar $2$ has no root there. Scalars $-1,-2$ give the same jumps as $1,2$ by deck conjugation. Here $\omega$ is the unit root of $t^4-23t^3+33t^2-23t+1$ on the upper semicircle (the trace polynomial $x^2-23x+31$ has a root in $(1,2)$); the actual order-five cyclotomic embedding is distinguished by the certified intervals, and the norm of the marked minor is exactly
\[
 (t-1)^8(t^2-3t+1)^4(t^4-23t^3+33t^2-23t+1)^2.
\]
The two invariant scalar-one cup signs are both negative in the common normalization, giving the same positive jump. Both scalar-two embedding tests are exact non-root determinations. The indicated quartic is coprime to the squared ordinary Alexander polynomials of all three knots, so trivial blocks contribute zero local jump.

If $nD_i$ were slice, its $5$-primary linking metabolizer would be a maximal isotropic subspace of a sum of $n$ split hyperbolic planes. By the graph lemma from the preceding comparison, it contains a nonzero vector each of whose blocks is zero or on one of the two isotropic axes. Linking duality gives a nonzero order-five character annihilating that metabolizer with each block zero or an isotropic character. Multiply this character by a single nonzero scalar so that at least one block is a scalar-one representative of its line. This keeps it metabolizer-annihilating and does not change the isotropic-line coverage. Each block now contributes either $+2$ (scalar $\pm1$) or $0$ (zero or scalar $\pm2$) at $\omega$, and at least one contributes $+2$. There are no nonzero $J_i$-characters. The local twisted Blanchfield signature additivity and slice-metabolizer theorem imply that the total jump must instead vanish, a contradiction for every $n>0$.
\end{proof}
No conclusion is made about the individual genus of $K$ or linear independence of these two differences from other comparison classes.

\phantomsection\label{sec:new-SR-common-equivariant-forward}
\paragraph{Common forward equivariance preflight.}
For a strongly invertible surgery knot $J$, Dai--Kang--Mallick--Park--Stoffregen, arXiv:2207.14187v2~\cite{DKMPSFigureEight}, Lemma 4.2, and their large-surgery comparison in Section 3.2, give a common $(\tau,\iota)$-local forward map from positive unit surgery to the diagonal complex, after the indicated grading shift. In particular, if a double branched cover actually presented by that unit surgery bounds the mod-two homology ball induced by a smooth disk, an identified deck-induced strong inversion must admit a common degree-zero nontorsion class fixed by both actions. This is stronger than asking separately for classes fixed by the two actions. In the relaxed algebraic system we accordingly require the same cycle from the trivial complex to intertwine both potential actions up to homotopy. The return map used to verify that it splits a trivial tower is allowed to be any chain map, with no imposed equivariance, since the cited surgery comparison is forward. For the marked $497$ and $21904$ surgery-knot axis complexes, hypothetical completions satisfying these additional equations do exist (over $\mathbb F_2[U,V]$ and its diagonal subcomplex). The raw polynomial equations were independently replayed. These are non-detections of the relaxed necessary system only, not calculations of the actual deck action or evidence of slice disks.

\phantomsection\label{sec:new-finite-SAT-derivative-chords}
\paragraph{A finite solver for geometric derivative representatives on a cut spine.} In a fixed marked dual-spine model of an actual Seifert surface, cut its $2g$ bands open to obtain a disk with the paired oriented band-side slots in their actual cyclic order. Fix a primitive integral isotropic target basis, expressed by the signed band-traversal matrix $W$, and optionally a specified finite list of cancelling positive-negative traversals. Allocate lanes in each band. A lane token records a component color and its signed traversal direction. The same token occurs on both paired sides of that band, with the opposite side ordered in reverse; the integer multiplicities of tokens on every band are exactly those of the prescribed signed traversals. Introduce a fixed-point-free matching of the endpoints on the disk boundary. The matching is involutive, pairs equal colors and opposite incoming/outgoing directions, and forbids interleaving chord endpoints: for endpoints $i<j$, it is forbidden that $i<j<P(i)<P(j)$. This is precisely the crossing test for undirected disk chords when one uses their smaller endpoints. For a noncrossing perfect matching, paired endpoints have opposite index parity, a further exact finite restriction.

To enforce one connected oriented curve in each color, let $n_c$ be the number of band lanes of color $c$ (equivalently the number of incoming endpoints of that color). The fixed band-mate followed by the chord matching permutes incoming endpoints in each color. Assign to each incoming endpoint a label in $\{0,\ldots,n_c-1\}$ and require the label to increase by one modulo $n_c$ under this permutation. A cycle must therefore have length a positive multiple of $n_c$; there are exactly $n_c$ incoming endpoints of that color, so the permutation has exactly one cycle. The first incoming endpoint of each color may be assigned label zero to remove a harmless symmetry. These are finite integer/cardinality constraints for the specified lane counts and basis, not a topological existence oracle.

The resulting candidate matching is explicitly replayed by an independent graph calculation (involution, orientations, no interleaving, exactly one component per color). Its actual chord paths through the marked dual spanning tree are then expanded in the original normal polygons, with exact rational endpoint matching and pairwise disjointness. Only a positively verified expansion with the prescribed primitive integral isotropic homology lattice counts as an actual geometric cut system; an abstract satisfiable assignment alone does not. If expansion fails the particular lane/chord model is blocked and the finite search may continue. A returned UNSAT pertains only to the fixed selected basis, signed lane counts and any explicitly blocked models, not all cut systems on a surface, and a timeout/unknown is a bounded non-detection. The independent geometric polygon verifier is applied to every retained actual system. This is an optional acceleration of the bounded representative search, not a new sliceness criterion.

\paragraph{A bounded aggregate-lane variation.} One can also fix only the total positive and negative lane counts on each band, allowing the component colors to vary. If $C$ is the actual matrix of the chosen integral Lagrangian in spine coordinates, introduce a bounded integer matrix $\alpha$ and require the signed homological sums of every color to equal the corresponding column of $C\alpha$. The color labels may be permuted, so lexicographically ordering the columns of $\alpha$ removes a harmless symmetry. Invertibility modulo two is imposed as a necessary finite constraint; the exact extracted determinant is separately checked to be $\pm1$. A model with non-unimodular determinant is rejected and that coefficient matrix blocked. Connectivity and the literal polygon expansion are checked exactly as above, now with the variable numbers of incoming lanes of the colors. Bounds on the entries of $\alpha$, the chosen aggregate counts and the finite solver time are essential scope restrictions. A known geometric control (the first previously verified four-curve derivative on the first normal surface of the $18nh\_00000957$ upper, seed 1000) was independently reconstructed in both the fixed-basis and aggregate-lane versions. The first output is byte-identical to the prior actual polygon-chain file. The second yields exactly the same four literal cyclic polygon chains up to ordering, cyclic basepoint and orientation reversal. Both independent discrete model checks and the original geometric polygon replay pass; this is calibration, not a new distinct derivative system or a positive cap result.

\phantomsection\label{sec:new-three-G4-poly-ND}
\paragraph{Additional native cyclic-$\Phi_6^2$ derivative systems.}
The source-open knots \texttt{18nh\_00910882},\allowbreak \texttt{19nh\_003259227}, and \texttt{18nh\_01127185} each admit the
actual marked genus-four primitive normal Seifert surfaces in the replay.
On each of these emph{particular} surfaces, the exact relative Seifert
form and its saturated primary decomposition give a cyclic
$\Phi_6^2$ half-primary paired with the auxiliary trivial-primary
choices. We selected short embedded primitive zero-framed disjoint
derivatives using independently seeded disk-band spines. The three
algebraic lattice choices on each surface are represented in the
geometrically realized sample. For every tested actual system, the
independent direct polyhedral verification checks the closed native
$S^3$ meridian filling, exact convex rational face partitions, paired
polygons and edge cycles, actual derivative tracks, meridian marking,
dual tree and exact presentation operations. The rank certificate is
an explicit nonzero finite-field Fox minor, giving generic
multivariable nullity strictly less than the number of components
minus one. Each such derivative link therefore fails the necessary
slice-link rank condition. The actual curves' disjointness, primitive
lattice and vanishing Seifert form have a separate independent exact
polygon verification. There are 41 (15, 8, and 18 respectively) verified systems; failed
attempts to produce an embedded cut system are recorded separately
and not counted as link obstructions. These are obstructions to
the selected cap constructions, not to ordinary sliceness of any
of the three source knots. The bounded search does not exhaust the
embedded representatives of any lattice or the Seifert surfaces of
these knots.

\phantomsection\label{sec:new-Kstar-upper-g6-ND}
\paragraph{A higher-degree actual upper of $K_*=18nh\_00068958$.} We used the prior independently replayed signed ribbon concordance with merger identifier \texttt{55540d101362\_3\_-1}, giving a displayed 33-crossing upper $U$ with inherited relative factor $p^2$ and $\Delta_U=(pqr)^2$ up to a Laurent unit, where $p=t^2-t-1$, $q=t^2+t-1$, $r=t^2-3t+1$. The earlier finite-prime cyclic-primary gate is non-detecting. On this actual upper, the necessary pure $p^2r$ disk-order branch is also non-detecting in the earlier simple projected class-three quotient (ranks $16/16$ in two native marked presentations) and in the stronger four-dimensional primary projection with the resonant $r$-subspaces removed in weights two and three (ranks $88/88$ in both presentations, independently tensor-replayed). Consistency of those systems is not existence of an AHR disk. The inherited orientation is the actual movie orientation; the unrelated stored-diagram re-marking does not alter its prescribed branch.

An actual connected orientable one-boundary primitive normal-level surface of Euler characteristic $-11$ was found at iteration two in the native upper exterior and independently identified by the exact $+I$ peripheral map. Its genus six is minimal by Alexander degree. The relative integral Seifert calculation and signed cone marking give native meridian height $+1$. For $S=J^{-1}V$, the two reciprocal quadratic primary parts have half-disk-compatible pure kernel $s^2+s-1$ squared, corresponding to $q^2$, and the self-dual quadratic $s^2-s-1$ primary corresponding to $r^2$ is cyclic of length two. Its actual saturated half kernel has rational rank two and vanishing integral Seifert pairing, verified in the machine lattice. This gives a specific primitive rank-six isotropic algebraic cut-system branch for the proposed upper ribbon-compression strategy (compatible kernel order $q^2r$). A primitive maximal isotropic sublattice of an oriented surface has geometric cut-system representatives in principle, by the standard symplectic/mapping-class-group realization theorem; the algebraic lattice computation alone does not provide the explicit marked embedded representative needed by this cap search or imply any disk. In particular it makes no assertion about a direct derivative compression of the original $K_*$. The following finite representative searches concern the actual upper surface only.

The deterministic marked spine representative search and the two selected alternative spines (colored seed 1075, uncolored seed 1091) gave no explicit six-curve system within their finite limits. The fixed-basis SAT chord-pairing procedure on seed 1075 gave twelve UNSAT observations on selected zero-extra traversal families and twenty-four UNSAT observations on selected single-cancelling-pair traversal families. The flexible aggregate-lane SAT version attempted four distinct selected aggregate families with bounded lattice coefficients and thirty seconds per family; all returned unknown, not UNSAT. The fixed and aggregate algorithms were calibrated by independently reconstructing a previously known actual four-curve system of another upper, as separately documented. None of the Kstar-upper representative searches gave an actual marked derivative, and no link rank gate or cap computation on a Kstar-upper derivative was credited. In particular these outcomes neither obstruct the existence of an explicit geometric cut system outside the selected finite search nor decide ordinary sliceness, homotopy ribbonness, AHR, or ribbonness of this upper or of the original Kstar. The actual compatible algebraic branch and necessary projected non-detection are the affirmative preflight data.

\phantomsection\label{sec:new-focused-07358289-common-ND}
\paragraph{A bounded common-upper test for the neighboring pair.}
Let $K=18nh\_07358289$ be the previously obstructed knot and let
$L=18nh\_07358290$ be the proposed still-unresolved knot.  The directed
movies $K\preceq_r U\succeq_r L$ would imply ordinary concordance
(and hence would transfer the nonsliceness of $K$) when their common
upper is actually identified with its signed meridional marking.
This is not a claim about downward propagation of ribbonness.
The pinned native diagrams have an exact common labelled projection
shadow; odd crossing-port rotations occur at six specified crossings.
The six crossing switches give an actual diagrammatic crossing-change
path, not a concordance.  They guided our choice of additional birth
and band neighborhoods.

The initial bounded search retained $100$ and $47$ actual upper
\emph{diagram presentations}, respectively.  Every presentation has
an independently replayed literal unknot birth (inverse Reidemeister
moves recover the original labelled directed knot and split trivial
circle) and a coherent marked merge.  Among $66$ comparisons with
equal exact Alexander and unoriented-normalized Jones polynomials,
no exact common marked knot identity was found.  The additional
mismatch-neighborhood test used nine and seven literal birth
presentations and $1474$ and $1090$ band proposals, respectively.
On the first side all $1474$ were previous strict simplified diagram
signatures; on the second side $1072$ were previous or within-run
strict signatures and $18$ additional actual upper presentations
were retained and independently replayed.  One additional equal
Alexander--Jones comparison did not yield an exact common marker.

Finally, in the same-shadow variant the actual crossing-port bijection
transports an actual cofacial literal birth sequence at each step;
all intermediate Reidemeister-II presentations and inverse births
are checked. The dual multigraph path is transported by the final
exact port bijection; actual simple paths and coherent endpoint
parity are rechecked rather than inferred from the shadow fingerprint.
Four synchronized birth presentations produced $385$ such matched
band proposals; all had equal exact normalized Alexander polynomial,
$79$ had unequal Jones polynomials and $306$ equal Jones polynomials.
The latter $306$ raw comparisons correspond to six pairs of strict
simplified diagram signatures.  All were bounded negative exact
canonical marking comparisons. There were $82$ additional retained
actual upper presentations on each side, reaching the prescribed
additional budget of $100$ on the second side. The full bounded search
thus retained $182$ and $147$ actual independently replayed upper
presentations, not necessarily distinct knots.  Numerical volume
agreement was used solely as a prioritization diagnostic, never as
knot identification. This test gives no new ordinary sliceness,
concordance order, or rank verdict.

\phantomsection\label{sec:new-584034-equivariant-tensor-ND}
\paragraph{Tensor-level equivariant preflight for \(584034\).}
The earlier marked integral surgery presentation uses
\(T(2,5)\mathbin\# K14n16364\). We tested the reduced knot-Floer
tensor under the hypothesized equivariant prime decomposition into
these two distinct prime summands. The possible skew maps on the
17-generator companion complex were enumerated exactly; sixteen
invertible possibilities remain in the stated grading window, of
which eight satisfy the conjugation-square relation and eight satisfy
the strong-inversion-square relation. All sixty-four pairs are
homotopy compatible. The five-generator torus factor has one pair.
Using the tensor-product formulas of Dai--Mallick--Stoffregen
(arXiv:2201.01875~\cite{DMSEquivariant}, Theorem 4.1), including the conjugation correction,
we tested both orders. All 128 tensor cases retain a common fixed
nontorsion cycle in the unshifted diagonal grading \(-6\). All 128
also admit a common return map satisfying the tested homotopy
equivariance and splitting condition. The archive stores full finite
polynomial matrices and the exact rank algorithm. This is a
conditional algebraic non-detection: the calculation does not
identify the actual marked strong inversion or determine actual
equivariant correction terms, and does not change either ordinary
sliceness status.

\subsection{Actual derivative study of $K15n103703$}\label{sec:new-K15n103703-11-routes}
This native fifteen-crossing Alexander-one genus-three knot has
open ordinary smooth sliceness. Its full $2^{15}$-state Kauffman
bracket has Laurent span $48$, proving nontriviality independently.
A seeded normal construction finds a compact 36-tetrahedron exterior
with primitive integral height level a connected orientable
one-boundary genus-three surface. The actual saved boundary cone and
exact marked canonical native comparison verify the source; all
height level normal coordinates are checked. Independent fast
integral-tree and original incidence-basis computations agree
entrywise on $V,P,N$ and the relative cup matrix. The original
relative Seifert matrix is
\[
V=\begin{pmatrix}
-1&-1&-2&-1&-1&-1\\
0&0&-1&-1&0&-1\\
-1&-1&-2&-2&-1&-2\\
-1&-1&-2&-1&-2&-1\\
-1&0&-1&-1&0&-2\\
-1&-2&-2&-1&-1&0
\end{pmatrix}.
\]
It has $\det(V-tV^T)=t^3$ and $\det(V-V^T)=1$.
As for the previous knot, the two primary spaces of
$T=(V-V^T)^{-1}V$ have single Jordan blocks of size three,
as independently verified by exact Fraction nullity sequences
$(1,2,3)$. Thus the rational metabolizers of this fixed Seifert
form are exactly four, with primary dimensions
$(3,0),(0,3),(2,1),(1,2)$; their saturated integral bases
are primitive. This completeness concerns only the fixed form.

From 100 scored actual random spines and two bounded geometric
search rounds, actual derivative systems were realized on all
four branches, with respectively three, three, two, and
three variants. Independent exact polygon, endpoint, primitive
and zero restricted Seifert form replays pass all eleven systems.
The relative disk-crossing word gate groups each branch into
one relative compression body, with all additional variants
having trivial words in the chosen representative body
(the shorter variant was used on branch 2).
For each row the chosen representative was actually refined
in the native meridional sphere and marked by relative
forest and actual meridional slits; preferred meridian
and zero slopes were transported through exact simplifications.
The respective refined/raw pinched/final marked tetrahedra
counts are
\[
 (4488,6222,38),\ (3516,4926,15),\
 (4584,6350,15),\ (3660,5118,21).
\]
In each case all true meridians fill to $S^3$ and
the meridian exponent matrix is unimodular; the preferred
longitude homology classes vanish.

The branch-0 actual group has five generators and
four relators, and an integral rank-three abelianization
basis $(e,d,c)$ with generator weights
$a=0$, $b=(0,-2,-2)$, $c=(0,0,1)$, $d=(0,1,0)$,
$e=(1,0,0)$. The independent exact Fox matrix specialized at
$(2,3,5)$ modulo $101$ in this basis is
\[
\begin{pmatrix}
100&0&0&0&0\\
49&68&66&88&51\\
63&77&51&87&25\\
86&35&98&100&87
\end{pmatrix}.
\]
Its first four-column determinant is one modulo $101$,
hence generic rank at least four rather than the required
$5-3=2$ for a locally flat slice three-component link.
For branches 1, 2 and 3, the three-generator two-relator groups
give respectively the exact finite-field matrices
\[
 \begin{pmatrix}72&65&0\\17&50&97\end{pmatrix},\quad
 \begin{pmatrix}35&86&92\\90&33&79\end{pmatrix},\quad
 \begin{pmatrix}7&20&64\\59&0&61\end{pmatrix}.
\]
For branch 2 the integral generator basis order is $(c,b,a)$,
for branches 1 and 3 it is the actual presentation order.
Their first two-column determinants are $71,81,32$ modulo $101$,
so generic rank at least two contrary to the required zero.
The exact marked zero surgery groups of these last three
derivatives are also $\mathbb Z^3$. Each chosen actual link
therefore fails the locally flat disjoint cap construction,
and the relative slide proof transfers the failure to the
other seven actual systems. The eleven specific geometric
routes on four different relative compression bodies are thus
obstructed. No ordinary smooth sliceness verdict for
$K15n103703$ or exclusion of all geometric representatives of
any lattice is asserted.

\phantomsection\label{sec:new-constructive61-control}
\paragraph{A constructive rank-two geometric control.} On an actual marked genus-one normal Seifert surface, a dual-tree thickening is a disk with two paired bands, whose four boundary-side slots interleave. Its two actual oriented band core cycles give an integral basis. For a prescribed primitive band coordinate $w=(a,b)$, the integer Euclidean algorithm gives an explicit $SL(2,\mathbb Z)$ word in elementary shears and the rotation $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, sending $w$ to $(1,0)$; the rotation itself is a product of elementary shears. These are the usual punctured-torus mapping-class transformations. To realize the inverse word geometrically without a finite colored pairing search, identify the cyclic four boundary-side slots with the four oriented edges of a square, opposite band sides glued with reversed boundary order. The horizontal/vertical displacement vector $(d_x,d_y)$ is the primitive signed vector determined by the actual side-zero orientation of each band. Project a rational straight segment $x_0+t(d_x,d_y)$, $0\leq t\leq1$, to the square torus, choosing a rational offset so that the segment avoids all corner lifts and the torus vertex. Its projection is an embedded curve since $\gcd(d_x,d_y)=1$. Removing a sufficiently small disk around the avoided vertex realizes the same curve on the punctured torus. The crossing times of the actual vertical and horizontal grid walls are rational numbers. Their positions determine a literal lane order on each band side, with the opposite side in reverse order; the reentry of one wall-crossing joins the exit of the next by a straight chord in the square, cyclically. Those straight chords do not cross, as they are disjoint translates of parts of the same primitive straight curve. Verify the exact chord pairing and signed traversal count, then expand these actual disk chords through the original marked dual tree into rational normal-polygon chords on the native Seifert surface. The exact polygon gluing, pairwise disjointness, primitive homology and zero Seifert pairing remain mandatory checks. This supplies a literal geometric representative in genus one rather than just its homology slope. It is not yet a general genus-$g$ mapping-class algorithm.

For the known ribbon knot $6_1$, an actual connected primitive one-boundary genus-one surface was found and independently identified with the native exterior. In the actual integral surface basis its Seifert matrix is $\left(\begin{smallmatrix}2&0\\-1&-1\end{smallmatrix}\right)$. The two primitive isotropic branches have signed band coordinates $(1,1)$ and $(1,-2)$; their explicitly verified Euclidean words and square wall-crossing counts are recorded. The two actual expanded simple curves consist of twelve and twenty-two rational polygon arcs respectively, and independent polygon replay verifies both primitive rank-one bases and both zero Seifert framings. The actual derivative complement groups were independently obtained from the verified rational polyhedral subdivision of the native meridional $S^3$ filling. Their respective dual presentations have 55 and 65 raw generators and reduce by explicit independently verified Tietze moves to one generator and no relators, with actual marked meridian representing a generator up to sign. Each complement group is therefore $\mathbb Z$. Its actual preferred longitude, being zero in abelianization, is trivial in the group. Dehn's lemma then supplies a disk for that simple longitude in the exterior; attaching the standard annulus to the core shows that the actual derivative curve is an unknot. Thus either zero-framed derivative can be capped by two disjoint standard parallel disks inside a smaller standard ball. The remaining pair of pants on the Seifert surface gives one saddle and no maximum, a one-band ribbon disk for $6_1$. This is an independently constructed positive algorithm calibration on a classically known ribbon knot, not a new knot classification. No direct conclusion for higher-genus S--R candidates follows from the calibration.

\phantomsection\label{sec:new-Sano-joint-filtered-controls}
\paragraph{Joint outgoing constraints and the mirrored pairing.}
Write $W_a(K)\subseteq\operatorname{Kh}^{0,1}(K;\mathbb F_2)$ for the reduction of the kernel of $e_*$ over $\mathbb Z/2^a$. This is an upper bound on the reduction of the integral kernel. Let $V_a(K)$ be the intersection of $W_a(K)$ with the kernels of any collection of natural outgoing operations that vanish on the corresponding unknot class, for example the even second Steenrod square, the two odd second Steenrod squares, and the odd Bockstein. (One may also use a superset of this intersection obtained by pairing the outgoing classes only with some actual dual cocycles; this preserves the implication below.) Then a necessary condition for smooth sliceness is that the pairing
\[
 V_a(K)\times V_a(\overline K)\longrightarrow\mathbb F_2,
 \qquad (w,v)\longmapsto\langle Xw,v\rangle
\]
is not identically zero. Here one uses the ordinary mirror Khovanov duality, so the displayed pairing is between quantum degrees $-1$ and $1$. To verify the assertion, let $C:U\to K$ be the punctured slice-disk concordance. The two image classes of the degree-$(0,1)$ generator under $C$ and its mirror $\overline C$ belong to the respective spaces: the finite-ring claim follows by reducing the integral map and its $e$-annihilation, and the remaining claims follow by naturality of the indicated operations. Over $\mathbb F_2$, reversing the movie and taking its mirror gives adjoint maps under Khovanov duality, and the basepoint multiplication commutes with these concordance maps (choose compatible basepoints along the annulus). The return map from Grlj's Theorem 3.1 gives
\[
 \langle X F_C(1), F_{\overline C}(1)\rangle
   =\langle F_{\mathrm{rev}(C)}XF_C(1),1\rangle
   =\langle X,1\rangle=1.
\]
Thus vanishing of the whole pairing is an obstruction even if the individual outgoing kernels are nontrivial. A finite subset of actual dual cocycles is sufficient for imposing necessary outgoing constraints because every coboundary pairs trivially with each such cocycle; its incomplete span can only enlarge the allowed $V_a$.

The same finite-ring construction can be carried out with the universal parameter $h$ truncated as well, using $R=(\mathbb Z/2^a)[h]/(h^k)$ and the specialization $t=0$. Sano's Theorem 5.42 supplies the actual slice-map class in $e$-kernel of this graded deformation. Specialization $h=0$ and reduction modulo two commute with the actual cobordism chain maps, therefore its ordinary class is the image of the unknot generator and is nonzero. In the finite homogeneous computation the parity solution must be projected to ordinary quantum degree $1$ (the $h^0$ coefficient); one then passes to ordinary mod-two homology before computing outgoing operations. It is not legitimate to treat all deformed residual parity coordinates as ordinary classes.

\paragraph{A filtered lift necessary condition.}
There is also a separate necessary test using the Bar--Natan deformation over $\mathbb F_2$ with $X^2=X$. The same punctured-disk movie induces ordinary Khovanov and filtered Bar--Natan maps, and the former is the associated-graded map of the latter. It follows that some nonzero Bar--Natan total degree-zero class has a filtered representative of quantum filtration at least $1$ whose leading degree-one component represents a class in $V_a(K)$. Nonzero follows because a connected annulus acts invertibly on the two-dimensional deformed homology. In particular, if $\mathcal L(V_a)$ denotes the span of all such total classes, $\mathcal L(V_a)=0$ contradicts smooth sliceness. It suffices to use any super-space of the actual allowed leading classes, including the upper bound coming from partial outgoing dual tests. The filtration computation can be made using only raw representatives of a basis of that super-space: an arbitrary degree-one representative of the same ordinary class differs by an ordinary coboundary, which can be absorbed by subtracting the full Bar--Natan differential of a degree-one cochain in filtration $1$. This changes neither the total class nor the permitted filtration, and leaves only higher quantum-degree correction terms to solve. Thus the standard filtered Gaussian elimination or the previously recorded spectral lifting procedure applies to these arbitrary admissible raw cycles without a new full ordinary cube reduction. A complete rank-zero conclusion can be used as an obstruction; a surviving class, a partial solve, or a timeout is not a slice certificate.

For the odd operations, the common mod-two movie maps and their
naturality are the same as those used in Schütz,
\emph{Two second Steenrod squares for odd Khovanov homology},
\cite[Definition 4.1]{SchutzOddSquares}, Definition 4.1, Theorem 4.2 and the subsequent
concordance-invariance proof. This is a condition on the movie maps,
not merely a vector-space identification of even and odd mod-two
homologies. The marked cube uses a coherent signed odd assignment and
both choices of ladybug matching.

On the control Conway knot the unreduced
$\mathbb Z/8[h]/(h^2)$ calculation gives a one-dimensional possible
parity space after specialization, killed by the joint outgoing
constraint. The same calculation leaves a class with a nonzero
filtered lift on each of the Kinoshita--Terasaka and $6_1$-type slice
controls. These checks illustrate the precise distinction between an
obstruction and a non-detection, and do not settle any new census
knot.

\phantomsection\label{sec:new-extra-smooth-positive-native-ND}
\paragraph{A separate bounded smooth-slice transfer search.}
Outside the original $1429$ topologically unresolved source knots,
there are $10,075$ original D--G rows of crossing number at least
$17$ marked smoothly unresolved and topologically slice. This is an
\emph{original source cohort}, not a complete present-day unresolved
count. The pinned literature/current-status masks removed $843$
Grlj ribbon-transfer rows; the remaining $9232$ were provisional
extra targets, not automatically new mathematical cases. Nine newly
established standard smoothly slice source knots were tested as either
ribbon-concordance endpoint. For this cohort $166,176$ ordered pairs
were screened by the exact normalized Alexander-polynomial divisibility
and integral norm quotient conditions; $80,589$ passed these conditions,
and $579$ passed the published bigraded knot-Floer injectivity condition
(with both mirror options allowed). All $579$ had the known positive
knot as the upper endpoint, comprising eight positive and $296$ distinct
provisional lower endpoints. The actual native Alexander orders were
also calculated independently from the pinned PDs. A directed partial
signed-shadow selector of $3883$ eligible cuts (at most two or four
crossing erasures) gave no matching pair; these bounded conditions
are only search priorities.

A complementary exact native search used $1000$ simple dual-multigraph
band proposals on each of the eight fixed positive knots, including
nonzero twists of the coherent parity. $186$ target-order qualifying
bands produced actual marked coherent fissions; every one of these was
independently replayed with the literal local oriented band and the
actual component Alexander orders checked against the projected orders.
No component pair of exact Alexander and Jones polynomial matched any
eligible lower endpoint. The frozen band rosters and the $186$ actual
terminal diagrams are retained. This bounded negative computation gives
no ordinary concordance or smooth sliceness conclusion. In particular,
none of these counts changes the original $1429$ source tally or the
ordinary free-rank lower bound.

\phantomsection\label{sec:new-730991-modular-endpoint-ND}
\paragraph{A bounded finite-ring refinement for \(19nh\_000730991\).}
For the two marked native orientations, the unreduced mod-eight
calculation has respectively 30 and 25 generators after unit
cancellation in the indicated source grading. The exact allowed
parity spaces have dimensions 10 and 9. The target-image constraints
can be eliminated before taking this parity kernel: reduce the
actual target differential matrix $F$ to a diagonal over
$\mathbb Z/8$, applying its row operations also to the $e$ matrix.
If the corresponding diagonal entry is $d$ (including $d=8$ for a
zero entry), the condition is exactly $(8/d)(e'w)_i=0$. This gives the
same projection to source variables as the full combined system.
The independent full-system comparison agrees in the direct
orientation and in 1200 seeded small random systems.

To evaluate the outgoing squares on a finite chosen list of dual
cocycles, it suffices to construct the complete framed flow graph
only at raw endpoints in their combined support. No part of the
boundary matching or framing data at such an endpoint is discarded.
The same holds for the Bockstein evaluation. The complete direct
even-square matrix is reproduced exactly by this procedure.
The remaining evaluated odd-square and Bockstein constraints use
actual marked dual cocycles, each independently tested for closure;
the mirror square constraints use only a partial dual span.
The two joint outgoing ranks are 5 and 5, leaving allowed
spaces of dimensions 5 and 4. Their entire $X$-pairing matrix has a
single nonzero entry and hence rank one. Thus this necessary test
does \emph{not} obstruct smooth sliceness. It does not prove
sliceness, nor does it rule out stronger constraints from omitted
dual cocycles or a subsequent filtered lift. The two endpoint
calculations took 43 and 31 seconds with peak resident memory 87 and
80 MB, respectively, in the recorded environment. This is a bounded
computational scope statement, not a complexity guarantee.

\subsection{A bounded actual derivative study of $16n225792$}\label{sec:new-16n225792-four-bodies}
The native sixteen-crossing knot has Alexander polynomial one and
Seifert genus three, so it is already topologically slice; its
ordinary smooth sliceness was open. The exact $2^{16}$-state bracket
span is $44$, proving nontriviality. An actual seeded compact exterior
has 33 tetrahedra, a connected orientable one-boundary normal surface
of Euler characteristic $-5$, and independent exact re-idealization
to the native marked exterior with cusp map $I$. The primitive
integral cocycle and actual normal level have been independently
verified. Independent dense and fast integer relative cup and
push-off matrix calculations give
\[
V=\begin{pmatrix}
-1&-1&-1&1&0&0\\
-1&0&0&0&-2&-1\\
-1&-1&0&0&-1&0\\
0&-1&0&0&0&0\\
-1&-2&-1&1&1&1\\
0&-1&-1&0&1&1
\end{pmatrix}.
\]
Set $J=V-V^T$, $T=J^{-1}V$. The independent exact primary
calculation gives $\det J=1$ and both primary nullity sequences
$(1,2,3)$, so each of the two primaries is a single Jordan block.
As before, there are exactly four saturated rational/integral
metabolizer lattices of this particular Seifert form, of dimensions
$(1,2),(2,1),(3,0),(0,3)$ in the two primary spaces. This
algebraic completeness is not geometric completeness.

One hundred actual random dual spines were scored. The four
realized cut-system families have respective polygon arc counts
$(79,89,95)$, $(79,89,80)$, $(95,99,97)$ and $(128,130,131)$.
All twelve actual geometries are independently checked for
rational endpoint gluing, disjointness, primitive homology and
zero pairing. Within each family, exact transverse signed
crossing words in the relative compression body reduce to the
identity, proving relative disk-slide equivalence of those
three particular systems. In each of the four first systems,
the actual meridional native $S^3$ refinement and relative forest
pinching give an explicitly marked three-component link with
preferred longitudes zero in integral homology and meridians
an integral basis; actual meridian filling gives $S^3$.
The exact refined/raw/marked tetrahedron numbers are
$(3132,4418,8)$, $(3132,4418,19)$, $(3324,4674,29)$
and $(3720,5202,25)$.

The independently evaluated Fox matrices over $\mathbb F_{101}$
at nonzero torus coordinates $(2,3,5)$ are
\[
\begin{pmatrix}0&35&33\\14&94&0\end{pmatrix},\quad
\begin{pmatrix}32&0&74\\71&0&19\end{pmatrix},\quad
\begin{pmatrix}47&67&81\\78&73&45\end{pmatrix},\quad
\begin{pmatrix}66&0&22&11\\48&1&14&8\\35&65&59&72\end{pmatrix}.
\]
In the first and third, respective nonzero two-minors are
$15$ and $23$; in the second, the nonzero entry $32$ suffices;
in the fourth, a nonzero three-minor is $89$.
Consequently the generic Laurent Fox ranks are at least
$2,1,2,3$, respectively, whereas a locally flat slice
three-component link would require respective presentation ranks
$0,0,0,1$. The latter follows from the standard Alexander nullity
condition for a slice link. Hence none of these four actual links
admits disjoint locally flat slice caps. Relative disk-slide
equivalence excludes the other eight actual links as well.
This excludes twelve specified geometric cap routes in four
relative compression bodies; it does not exclude other geometric
representatives of any metabolizer, nor prove original-knot
ordinary smooth nonsliceness.

\subsection{An exact genus-two cut-and-cap construction on a ribbon control}\label{sec:new-88-recursive-control}
\label{sec:constructive-genus-two-control}
An auxiliary capping operation can be used to construct actual, rather than merely homological, derivative curves. It must not be confused with compression in the four-ball. We tested this directly on the known ribbon knot $8_8$.

Work in the native compact marked Seifert surface of genus two. Its Seifert matrix in the integral cellular basis is
\[
 V=\begin{pmatrix}-2&2&2&2\\1&-1&0&-2\\2&-1&-1&-2\\2&-2&-1&-2\end{pmatrix}.
\]
The meridian--longitude marking is verified by coning the actual compact boundary and transporting the cusp basis to the native diagram; the oriented deck generator may have either sign because this control is invertible. Choose the following explicit primitive rank-two isotropic lattice:
\[
 L=\operatorname{span}_{\mathbb Z}\{(1,-1,0,1)^t,(-2,2,-2,-1)^t\}.
\]
The first class $x=(1,-1,0,1)^t$ occurs as a single core of an actual two-handle band in the marked cellular spine. Its simple curve is represented by 13 literal chords in the native convex normal polygons. Each chord endpoint is rational and its opposite face endpoint is transported by the actual adjacent tetrahedron permutation.

Cut these polygons along the literal core chords. Original edge segments are still glued by their original edge and signed parameters; the two copies of each core chord are left unglued. This gives a connected cut surface of Euler characteristic $-3$ with three boundary circles. The two new boundary circles carry the opposite homology periods $x,-x$. Attach two \emph{abstract} polygonal caps, producing an auxiliary once-punctured torus. No assertion about disks spanning the core in the knot exterior or in $B^4$ is made by this operation.

Let $J=V-V^t$. On the capped surface the integral cellular cycle basis has rank two. The old polygon cochains induce the map to $x^\perp/\langle x\rangle$ (orthogonality for $J$), since the original core periods are killed. In the verified Smith basis the map has determinant $\pm1$. The image of $L$ is the primitive slope $(1,2)^t$ in the auxiliary basis.

To represent that slope without intersecting the cut curves, choose a rooted primal forest containing all but one edge of each new cap boundary, and a dual spanning tree of the remaining spine. Both cap faces are leaves of this dual tree, and neither remaining band touches a cap face. Hence every tree path between band slots avoids the caps. Apply the rational straight-slope construction of the preceding genus-one control to the two-band spine. Expand its chord pairing to rational segments in the actual native polygon pieces. Because no auxiliary chord traverses a cap, these are simultaneously curves in the original cut surface. They therefore miss the first core. The exact old cochains give second class $(-2,2,-2,-1)^t$; the two classes give a unimodular basis of the chosen lattice. In particular the final actual system has zero Seifert pairing and is primitive. The independent native polygon replay verifies all 46 curve segments, their face identifications, disjointness, integer classes and framing.

For this particular control the actual derivative link is moreover an unlink. The polyhedral complement presentation, using the actual marked edge meridians, reduces by recorded Tietze eliminations to two free generators with no relators. The independent replay verifies the literal polyhedral partitions, cyclic edge relators and elimination record. At least one actual meridian on each component maps to the corresponding free generator up to sign. The preferred longitude commutes with that meridian and has zero abelianization (the pairwise linking is zero by the verified Seifert pairing). In a free group its image is thus trivial. Dehn's lemma in the link exterior gives a compressing disk for each longitude. These disks can be chosen disjoint by the standard innermost-circle argument for disjoint boundary curves. Adding the parallel annuli in the respective solid tori gives disjoint spanning disks in $S^3$. This calibrates the method on a known ribbon example, not a new census classification.

The tested construction is deliberately limited: it uses a simple selected core which already occurs on the actual spine and an auxiliary genus-one residual lattice. Neither this control nor failure to find suitable higher-genus cores proves an obstruction to slice or ribbon disks on other knots. In particular we have not asserted completeness of this construction for arbitrary Lagrangians on higher-genus surfaces.

\phantomsection\label{sec:new-Sano-t-parameter-control}
\paragraph{The second universal parameter.}
The same necessary unreduced parity test applies over the homogeneous
ring $(\mathbb Z/8)[t]/(t^2)$ with $h=0$ in Sano's universal
Frobenius algebra. Its structure maps are
\[
 X^2=t,\qquad
 \Delta(1)=1\otimes X+X\otimes1,\qquad
 \Delta(X)=X\otimes X+t(1\otimes1).
\]
The quantum degree of $t$ is $-4$, so only the two grades at the
specified homogeneous quantum degree and four above it enter the
truncated complex. The two reverse saddle maps forming $e$ each
shift the quantum degree by $-2$. In particular, the intermediate
grade must be checked modulo four, shifted by two, not using the
previous $h$-degree convention. This calculation is unreduced
(the ideal generated by $X$ is not a free reduced specialization
with $X^2=t$). The ordinary specialization retains only the
$t^0$ coefficients. The integral punctured-disk map would give a
class satisfying all these constraints and the earlier
$h$-deformation constraints simultaneously.
The three small marked controls reproduce the expected obstruction
on Conway and non-detection on the two slice controls. The raw
$e$ evaluations and pairings were independently reproduced with
the displayed t-only Frobenius algebra, with 300 sampled chain
identities for each control. These are implementation preflights,
not a new individual-knot classification or an independent proof
of the full large-cube cancellation.

\phantomsection\label{sec:new-2507-six-routes-diversity}
\paragraph{Separating distinct partial compression bodies for $13a_{2507}$.}
The ordinary topological four-genus of this knot remains in $[1,2]$. We work on the pinned actual genus-two Seifert surface of the earlier marked normal-surface calculation, and seek a single primitive zero-framed compression curve. In addition to the ten previously tested curves, we construct six actual polygon curves on three previously untested primitive isotropic homology lines. Two realizations of each line are retained.

For a finite list of actual embedded nonseparating curves on a genus-$g$ surface with one boundary component, one can make an exact relative compression-body diversity test as follows. Retract the surface onto the marked graph with a contracting tree, leaving $2g$ generator bands. If $u$ is the cyclic word of an actual compression curve, the compression body obtained by attaching a two-handle along it has fundamental group $F_{2g}/\langle\!\langle u\rangle\!\rangle$. A simple nonseparating curve is primitive in this free group. For each of our actual words we furthermore give an explicit sequence of free-group automorphisms sending its cyclic conjugacy class to a single generator, with direct word checks of each inverse. Thus the quotient is computed literally by applying these same automorphisms to another word $v$ and deleting the specified generator, then freely reducing. A nontrivial reduced word excludes $v$ as a meridian of that relative compression body. Conversely if the result is trivial, Dehn's lemma gives an embedded compressing disk with actual boundary $v$. Since that curve is nonseparating, it is a complete one-disk system in this partial compression body: cutting leaves the product of the lower punctured genus-$(g-1)$ surface with an interval. The relative compression-body disk-system slide theorem (the punctured-positive-boundary formulation used in Castro--Gay--Pinz\'on-Caicedo, \emph{Diagrams for relative trisections}~\cite{CGPRelativeTrisections}, proof of Theorem 3, p.~286) identifies these one-disk systems by isotopy with no other meridians to slide over. In particular the two zero-framed cap problems are equivalent. This criterion concerns the specific surface and curves; it is not a classification of arbitrary four-ball surfaces.

In the actual marked compact triangulation the earlier surface is oriented, connected, and has Euler characteristic $-3$ and one boundary component. The new curves carry the independently checked integral slope vectors, up to sign,
\[
 (3,3,-2,2),\qquad (3,4,-1,3),\qquad (6,3,-2,1).
\]
The relative cup matrix gives zero self-link for every vector, and each is primitive. The archived independent polygon calculation checks rational endpoints on the exact polygon edges, gluing equations, pairwise nonalternating chord endpoints, actual cocycle integrals, and the unit Smith factor. In a separate primal-forest/dual-tree contraction the surface has 83 disk vertices, 82 dual-tree edges and four remaining bands. Every recorded crossed edge is in this spine; the native cyclic words are read by its actual face marks. Exact free-group automorphism and inverse replays produce nonempty quotient words for every one of the 240 off-diagonal ordered comparisons among the sixteen old and new curves. Hence all sixteen compression bodies are distinct relative to the marked surface, even though the paired realizations of each new homology line represent the same primitive integral slope.

The actual marked drilled knot exteriors for the six new curves are constructed by rational polygon subdivision inside the marked meridional filling, with exact sphere recognition of the subdivided ambient manifold, and edge pinching along the recorded loop. Their ordinary two-fold branched-cover torsion orders are, in the displayed slope order and for the two realizations respectively,
\[
 (9,27),\qquad (27,43),\qquad (33,41).
\]
The five nonsquare values exclude locally flat slice disks. An independent unreduced exterior-group Fox determinant for the remaining order-nine knot gives the normalized Alexander polynomial
\[
 (t^2-t+1)^2(t^4-t^2+1).
\]
The last factor is the irreducible self-reciprocal $\Phi_{12}$ and occurs once, so the Fox--Milnor condition excludes it too. The unreduced Fox computations and polygon arithmetic are independent checks of all six route exclusions. A second long ambient sphere-recognition replay and a separate additional pinch-only rerun did not complete within the allocated time; the original actual subdivision and marked drilling records are retained, and we do not describe these extra runs as completed replays. All six specific proposed compressions thus fail, without a claim that all zero-framed curves or all genus-one surfaces have been tested.

\phantomsection\label{sec:new-low12-FT-cap-ND}
\paragraph{An algebraic-first search for a separating genus-two cap of prescribed Alexander polynomial.}
For $12a_{810}$ and $12n_{549}$, a separating genus-two subsurface of the pinned genus-three Seifert surface could be replaced by a locally flat slice disk if its actual boundary knot were shown slice. To target the Friedl--Teichner $B(1,2)$ criterion, we sought a rank-four symplectic complement whose restricted Seifert polynomial is $t(-2t^2+5t-2)$ (the factor $t$ is a unit in the Laurent ring). In a fixed integral dual-spine basis let $V$ be the actual form, $J=V-V^T$, $A=V-tV^T$. If $U$ is a pair with $U^TJU=J_2$, the primitive complement is $H=\ker(U^TJ)$. The projection onto $U$-coordinates is $P=J_2^{-1}U^TJ$. Since adjoining an integral basis of $H$ to the columns of $U$ is unimodular, Jacobi's complementary minor identity gives
\[
 \det(H^TAH)=\frac{\det(U^T J\,\operatorname{adj}(A)\,J^T U)}{\det A}
\]
when the denominator is nonzero. In particular the target determinants at $t=-1,2$ are $9,0$. For a reciprocal rank-four determinant, together with value one at $t=1$ these two evaluations determine the target polynomial.

Using the actual forms on two previously marked alternate surfaces, the finite search through all pairs of integral vectors of $\ell^1$-length at most six (8988 possible nonzero vectors) found no target pair. A separate extension fixed one vector to be a single generator band, normalized the other by adding a multiple of it, eliminated the symplectic pairing equation linearly and solved the determinant-at-two equation as an exact integral quadratic in one free variable. The remaining free-coordinate bound was ten and the total length bound twenty; 7380 and 2073 determinant-at-two solutions respectively gave no pair also having determinant nine at minus one. Independent explicit symplectic complement witnesses over $\mathbb F_2,\mathbb F_3,\mathbb F_5$ do realize the target polynomial modulo these primes, so these checks give no unrestricted integral exclusion. No actual separating curve with this prescribed polynomial was obtained, and the method therefore supplies neither a topological cap nor any improved ordinary genus bound. The earlier geometric-first separating-cap and derivative tests remain separate.

\phantomsection\label{sec:new-4720-cubic-definite-ND}
\paragraph{A cubic-cover definite-surgery route that does not give a lattice obstruction.}
For the actual marked six-component integral surgery presentation of $\Sigma_3(13n_{4720})$, the preferred framing matrix is
\[
 G=\begin{pmatrix}1&-1&-1&-1&-1&2\\-1&1&-1&2&-1&-1\\-1&-1&1&-1&2&-1\\-1&2&-1&1&-1&-1\\-1&-1&2&-1&1&-1\\2&-1&-1&-1&-1&1\end{pmatrix}.
\]
There are exactly twelve proper principal subsets with determinant $\pm1$ whose Schur complements are negative definite; all have size three. If the corresponding marked sublink surgery returned $S^3$, the remaining three-component presentation would yield a negative definite surgery filling in $S^3$. For three of these subsets, actual preferred longitude abelianization was checked after deleting the other components by meridian filling, then the integral fillings were performed using the actual peripheral pairs. Regina's closed triangulation recognition returned non-$S^3$ in all three. The other nine were not tested after the following algebraic limitation was identified, so no claim of failure for every marked sublink surgery is made.

For every one of the twelve subsets, the negative of its Schur complement has an explicit integral unimodular basis in which the matrix is $P=\left(\begin{smallmatrix}2&-1\\-1&3\end{smallmatrix}\right)\oplus[5]$. The rank-four positive even lattice $Q$ permitted by the earlier hypothetical smooth genus-one cubic-cover calculation can coexist with this matrix in the standard rank-seven positive diagonal lattice: the supplied $7\times7$ integer matrix has Gram matrix $Q\oplus P$ and determinant of absolute value 25. Explicit integral congruences and an embedding matrix are provided for each subset. Thus this unmarked Donaldson lattice-embedding check alone would not contradict genus one even if a candidate $S^3$ sublink surgery succeeded. A finer actual discriminant gluing or different geometric filling would be needed. No ordinary genus interval is changed.

\phantomsection\label{sec:new-597238-rlink}
\begin{proposition}[An $R$-link derivative for $19nh\_000597238$]
\label{prop:000597238-rlink}
The knot in the heading is locally flat slice and admits a handle-ribbon disk in a smooth homotopy four-ball. We do not assert standard smooth sliceness or standard ribbonness.
\end{proposition}
\begin{proof}
The original native PD is fixed in the supplement. The actual compact exterior triangulation has 39 tetrahedra, and a primitive integral regular cocycle level is connected, orientable, has one boundary component, and has Euler characteristic $-7$. Independent re-idealization to the original native exterior is marked; the actual meridionally filled triangulation is $S^3$ by exact sphere recognition. In particular this is the native meridional filling (or use Property P for the nontrivial knot). Extending the boundary longitude to the knot by the collar annulus gives a genus-four Seifert surface. Its integral relative cup/intersection and cut-open push-off matrices $P,N$ give $V=((P-N)^{-1}P)^T J$, with $J=V-V^T$ unimodular; the exact form is
\[
V=\begin{pmatrix}
2&2&1&-1&1&1&-2&-1\\
2&2&1&-2&1&1&-2&-1\\
0&1&1&-1&1&1&-1&1\\
-1&-1&-1&1&-1&-1&2&0\\
1&1&0&-1&1&1&-2&-1\\
1&1&0&-1&1&0&-1&0\\
-2&-2&-1&2&-2&-2&2&0\\
-1&-1&0&0&0&0&0&0
\end{pmatrix}.
\]
For the actual four disjoint polygonal loops labelled branch 1, seeded spine 1136, variant 0, their integral homology classes are
\[
Y=\begin{pmatrix}
-2&-1&0&0\\
-1&2&0&2\\
0&0&0&-2\\
-2&0&0&0\\
2&-1&1&0\\
0&-2&-2&-2\\
2&-3&-2&-3\\
-2&1&1&2
\end{pmatrix}.
\]
The independent polygon replay verifies closed loop gluing, pairwise disjointness, and these exact classes on the actual marked level. The four nonzero Smith invariants of $Y$ are $1$, and $Y^TVY=0$. These four independent curves therefore have connected planar complement in the surface and form a derivative $L$. The link is algebraically split, with surface framings zero.
 
The actual rational subdivision of the recovered $S^3$ gives 4092 tetrahedra and four disjoint edge tracks of lengths 27,39,31,71. Independent reconstruction gives exactly the same subdivision and tracks, and independent pinching gives its own native exterior and preferred zero surgery. The first exterior presentation has generators $a,b,c,d,e$ and relators (uppercase denotes inverse)
\begin{center}
\texttt{bDcBedEDbdEBebDCedEBe},\quad \texttt{acBedEDbECAbdBdeDEbeDB},\quad \texttt{accdBdEDbDCCAedEBebeDE},\quad \texttt{adBEbeDEAedEBebD}.
\end{center}
Computing the primitive kernels of its actual peripheral pairs in integral first homology gives preferred zero slopes $(1,0),(1,0),(1,0),(-1,1)$ (up to signs) and longitude words \texttt{cdBdeDbDCedEBebD}, \texttt{edEBebD}, \texttt{E}, \texttt{CAbdEBedEDbDBac}. Adding \texttt{E} sets $e=1$; substituting this in every relator and longitude leaves empty words. This is a genuine Tietze elimination, leaving a free group on $a,b,c,d$.
 
A separate actual meridional marking uses the slit of each loop pinch, rather than a guessed filling. These transported meridians are an integral homology basis, give $S^3$ upon filling, and have primitive preferred longitude row $(0,1)$ on every cusp. In this independently marked exterior the group has generators $a,b,c,d,e$ and relators \texttt{aeCEaBcAcDeCEaeAcdeCEaeCbAcAE}, \texttt{beBE}, \texttt{aBcAEaeCbAcdeCEaeAcDeCE}, \texttt{aeAcDADCaEAecEdadeCE}. The actual longitude words are \texttt{DeCEaeAcde}, \texttt{E}, \texttt{DeCEaeAcdeCEaeAc}, \texttt{CaEAecE}. Here $e=1$ is the Tietze elimination; all remaining relators freely vanish. Both actual preferred zero-filling presentations and an independent native re-drilling produce a closed orientable 3-manifold with fundamental group $F_4$; the Regina filled-manifold presentations also independently give $F_4$.
 
By prime decomposition and the Poincar\'e theorem, this actual zero surgery is $\#^4(S^1\times S^2)$. Indeed its prime fundamental groups inject in a free group, and a nontrivial irreducible orientable closed prime cannot have free fundamental group (the infinite group case is aspherical with nonzero top-dimensional group homology, and finite nontrivial groups are not subgroups of free groups). Thus $L$ is an $R$-link derivative. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, supplies a handle-ribbon disk in a smooth homotopy 4-ball. Relative Freedman identifies the homotopy ball with the standard topological $B^4$, yielding an ordinary locally flat slice disk. Equivalently, fill $M_L$ by the standard 4-dimensional 1-handlebody, attach the four surgery-dual meridian 2-handles with the inverse surgery framings, and obtain a contractible smooth 4-manifold with boundary the original $S^3$. The integral meridian basis and normal generation yield the homology and fundamental group assertions; relative Freedman gives disjoint locally flat cocore caps for $L$. Compression using the zero surface framings produces the disk for the native knot. No standard smooth $B^4$ assertion follows from this argument.
\end{proof}

\phantomsection\label{sec:new-597238-referee}
\paragraph{Independent topological R-link audit for $19nh\_000597238$.}
Every one of the 97 listed frozen archive member digests was checked,
and the exact native nineteen-crossing source PD agrees entrywise
with the source row of determinant $9$, genus four, ordinary
sliceness initially open. Independent direct integral arithmetic
gives $\det(V-V^T)=1$, primitive four-column derivative lattice
(gcd of maximal minors one), zero restricted Seifert pairing,
and determinant $9$. The actual 168 rational polygon arcs pass the
previous independent disjointness and level checks. The compact-to-
native computational cusp map $\left(\begin{smallmatrix}1&-1\\0&1
\end{smallmatrix}\right)$ is unimodular and preserves the meridian.
The actual native $S^3$ filling is also identified by Property~P,
since the native knot's determinant is $9$. Independent native
rational refinement and repinching agree exactly with the primary
4092-tetrahedron marked sphere and its tracks $(27,39,31,71)$.
Static relative forest replay gives 797 vertices, 168 separate
track roots and 629 rooted forest contractions. The recorded
actual slit meridian slopes and preferred basis corrections are
primitive unimodular.

The original actual exterior group has a primitive zero-surgery
longitude $E$; other preferred longitude words are
$cdBdeDbDCedEBebD$, $edEBebD$ and $CAbdEBedEDbDBac$,
in the convention that capitals are inverses. Eliminating $e$
via $E=1$ reduces every exterior and preferred zero-filling relation
to the empty word. The separately transported actual meridian-
preferred-longitude marked 30-tetrahedron exterior was independently
re-opened: the actual meridian exponent vectors form an integral
basis, each preferred longitude is zero in first homology, and its
true meridional filling is $S^3$ (\texttt{bkaagj}). In this marked
group the actual longitude list is
$DeCEaeAcde$, $E$, $DeCEaeAcdeCEaeAc$, $CaEAecE$,
and $e=1$ again makes all exterior and zero-filling relators
freely trivial. Independently direct preferred zero filling is a
connected orientable closed three-manifold with fundamental group
free of rank four, verified using both SnapPy and Regina.
Prime decomposition and the three-dimensional sphere and
Poincar\'e theorems identify the filled manifold as
$\#^4(S^1\times S^2)$.

Miller--Zupan's characterization of handle-ribbon knots by
R-link derivatives (arXiv:2005.11243; \cite{MillerZupanHR}) hence gives a smooth
handle-ribbon disk in a homotopy four-ball. Freedman's
topological Poincar\'e theorem after closing by standard $B^4$,
and locally flat Schoenflies, give a homeomorphism of this
homotopy ball with a standard topological ball; adjust the
boundary identification by the Alexander radial extension.
Consequently the original knot is ordinarily locally flat
slice. No smoothly standard four-ball or standard ribbon
assertion follows without additional proof. The hostile
audit independently recomputed the small native integer,
actual peripheral, marking and zero-group checks; expensive
native subdivision and raw pinching geometry were checked
as exact frozen dependencies, not rerun.

\phantomsection\label{sec:new-1197876-rlink}
\begin{proposition}[An $R$-link derivative for $19nh\_001197876$]
\label{prop:001197876-rlink}
The knot in the heading is locally flat slice and admits a handle-ribbon disk in a smooth homotopy four-ball. We do not assert standard smooth sliceness or standard ribbonness.
\end{proposition}
\begin{proof}
The original native PD is fixed in the supplement. The actual compact exterior triangulation has 40 tetrahedra, and a primitive integral regular cocycle level is connected, orientable, has one boundary component, and has Euler characteristic $-7$. Independent re-idealization to the original native exterior is marked; the actual meridionally filled triangulation is $S^3$ by exact sphere recognition. In particular this is the native meridional filling (or use Property P for the nontrivial knot). Extending the boundary longitude to the knot by the collar annulus gives a genus-four Seifert surface. Its integral relative cup/intersection and cut-open push-off matrices $P,N$ give $V=((P-N)^{-1}P)^T J$, with $J=V-V^T$ unimodular; the exact form is
\[
V=\begin{pmatrix}
0&-1&1&0&-1&0&1&1\\
0&1&0&1&0&2&2&2\\
0&0&0&0&1&-1&-1&-1\\
0&1&-1&1&0&1&1&1\\
-1&0&0&1&1&0&0&0\\
1&1&-1&1&0&-1&0&1\\
1&2&-1&1&0&1&1&1\\
1&2&-1&1&0&2&2&1
\end{pmatrix}.
\]
For the actual four disjoint polygonal loops labelled branch 0, seeded spine 1074, variant 0, their integral homology classes are
\[
Y=\begin{pmatrix}
0&0&0&-1\\
1&0&1&0\\
0&1&1&-3\\
-1&1&0&-3\\
1&-2&0&3\\
-1&1&0&0\\
0&-1&1&0\\
-1&1&-1&0
\end{pmatrix}.
\]
The independent polygon replay verifies closed loop gluing, pairwise disjointness, and these exact classes on the actual marked level. The four nonzero Smith invariants of $Y$ are $1$, and $Y^TVY=0$. These four independent curves therefore have connected planar complement in the surface and form a derivative $L$. The link is algebraically split, with surface framings zero.
 
The actual rational subdivision of the recovered $S^3$ gives 4464 tetrahedra and four disjoint edge tracks of lengths 20,11,29,38. Independent reconstruction gives exactly the same subdivision and tracks, and independent pinching gives its own native exterior and preferred zero surgery. The first exterior presentation has generators $a,b,c,d,e,f$ and relators (uppercase denotes inverse)
\begin{center}
\texttt{adFacBdbADCfbd},\quad \texttt{aBFcddbCAfDbd},\quad \texttt{aCAc},\quad \texttt{afAF}.
\end{center}
Computing the primitive kernels of its actual peripheral pairs in integral first homology gives preferred zero slopes $(1,0),(0,1),(1,1),(0,1)$ and longitude words \texttt{A}, the empty word, \texttt{cBdbADC}, \texttt{a}. Adding \texttt{A} sets $a=1$. The third longitude becomes $j=\texttt{cBdbDC}$, and the first relator becomes the literal concatenation \texttt{dF}$j$\texttt{fbd}. Since $j$ is already a relator, replace this first relator by \texttt{dbd} without changing the normal closure; then eliminate $b=d^{-2}$. Substitution in every remaining relator freely gives the empty word, leaving the free group on $c,d,e,f$.
 
A separate actual meridional marking uses the slit of each loop pinch, rather than a guessed filling. These transported meridians are an integral homology basis, give $S^3$ upon filling, and have primitive preferred longitude row $(0,1)$ on every cusp. In this independently marked exterior the group has generators $a,b,c,d,e$ and relators \texttt{adAbbDaBAbdBDadBD}, \texttt{aBDadAbdBBBaDAdbAbbD}, \texttt{adAbaCABaDAdbcBD}. The actual longitude words are the empty word, \texttt{BDadAba}, \texttt{BDadAba}, \texttt{a}. Here $a=1$ is the Tietze elimination; all remaining relators freely vanish. Both actual preferred zero-filling presentations and an independent native re-drilling produce a closed orientable 3-manifold with fundamental group $F_4$; the Regina filled-manifold presentations also independently give $F_4$.
 
By prime decomposition and the Poincar\'e theorem, this actual zero surgery is $\#^4(S^1\times S^2)$. Indeed its prime fundamental groups inject in a free group, and a nontrivial irreducible orientable closed prime cannot have free fundamental group (the infinite group case is aspherical with nonzero top-dimensional group homology, and finite nontrivial groups are not subgroups of free groups). Thus $L$ is an $R$-link derivative. Miller--Zupan~\cite[Theorem~1.3]{MillerZupanHR}, supplies a handle-ribbon disk in a smooth homotopy 4-ball. Relative Freedman identifies the homotopy ball with the standard topological $B^4$, yielding an ordinary locally flat slice disk. Equivalently, fill $M_L$ by the standard 4-dimensional 1-handlebody, attach the four surgery-dual meridian 2-handles with the inverse surgery framings, and obtain a contractible smooth 4-manifold with boundary the original $S^3$. The integral meridian basis and normal generation yield the homology and fundamental group assertions; relative Freedman gives disjoint locally flat cocore caps for $L$. Compression using the zero surface framings produces the disk for the native knot. No standard smooth $B^4$ assertion follows from this argument.
\end{proof}

\phantomsection\label{sec:new-1197876-referee}
\paragraph{Independent actual R-link audit for $19nh\_001197876$.}
All 108 frozen archive member digests agree. Independent native
source and integral arithmetic checks establish the literal native
PD, determinant $81$, $\det(V-V^T)=1$, primitive four-column lattice
(gcd of maximal minors one), and zero Seifert pairing. The actual
98 rational polygon arcs pass the stored independent disjointness
and level verification. The compact-to-native cusp map is
$\left(\begin{smallmatrix}2&3\\-1&-1\end{smallmatrix}\right)$,
with determinant one; the independently recognized actual $S^3$
filling identifies the native meridian by Property~P (the native
knot is nontrivial by determinant $81$).
Actual independent native subdivision and repinching match
the stored 4464 tetrahedra and the tracks $(20,11,29,38)$.
Independent static relative forest checking verifies 923 vertices,
98 separate track roots, and 825 rooted forest contractions.
The actual slit meridians and preferred bases are unimodular.

In the original actual preferred-zero-filling presentation,
elimination of $a$ via the relator $A$ leaves the first exterior
relator $\texttt{dF}j\texttt{fbd}$, where the longitude relator
$j=\texttt{cBdbDC}$ is independently present. Here uppercase
letters denote inverses. Replace this relator by \texttt{dbd},
then eliminate $b=d^{-2}$. Each remaining relator freely reduces
to the empty word, leaving $F_4$. In the separately actual
slit-marked link exterior, the meridian exponent vectors give
an integral basis, and all preferred longitudes vanish in
integral homology. The actual preferred longitude words are the
empty word, \texttt{BDadAba}, \texttt{BDadAba}, \texttt{a}.
Setting $a=1$ makes every exterior and preferred-filling relator
freely trivial. Independent actual meridian filling yields $S^3$
(\texttt{bkaagj}), and the actual preferred zero filling is a
connected orientable closed manifold with group $F_4$ by both
SnapPy and Regina. Prime decomposition and the sphere and
Poincar\'e theorems identify it with $\#^4(S^1\times S^2)$.

Miller--Zupan's R-link characterization (arXiv:2005.11243~\cite{MillerZupanHR})
therefore gives a handle-ribbon disk in a smooth homotopy four-ball.
Freedman's topological Poincar\'e theorem after capping by standard
$B^4$ and locally flat Schoenflies give a standard topological ball;
adjust the boundary identification via radial extension. This is
ordinary locally flat sliceness only, not ordinary smooth
sliceness or standard ribbonness. The independent audit recomputed
the small integer, actual peripheral, marking and zero-group
checks; expensive native subdivision and repinching are verified
frozen dependencies, not repeated computations.

\phantomsection\label{sec:new-16n225792-extra-distinct}
\paragraph{Same-lattice, distinct actual relative compression body.}
Three additional short native spines yield nine further explicitly
verified primitive disjoint cut systems on the fixed genus-three
surface of $16n225792$. Six (seeds 1043 and 11017) lie in the two
previous relative compression bodies by exact trivial intersection
words; the prior cap obstructions apply by relative slides.
For seed 11091, on the same lattice as seed 11084, a boundary curve
has reduced crossing word $x_3^{-1}x_2^{-1}x_3x_2$ in the old
compression body's free group. Thus this actual geometric body
is distinct relative to the marked punctured surface, despite the
identical primitive homology lattice. Its three variants have
trivial exact words in the new body and are mutually slide-equivalent.
The representative 11091v0 has 104 actual polygon arcs; its actual
native marked refinement has 3432 tetrahedra and the true
meridional filling gives $S^3$. The marked20-tetrahedron exterior
has four generators, three relators and three components.
The exact Fox matrix over $\mathbb F_{101}$ at the indicated
torus coordinates is
\[
\begin{pmatrix}61&0&0&40\\52&0&54&42\\59&0&92&60\end{pmatrix}.
\]
Its nonzero two-minor $62$ contradicts the required rank one of
a locally flat slice three-component link. Thus all nine
additional particular routes are excluded; the total is now 21
specific actual systems in five distinct relative bodies on four
fixed-form metabolizer lattices. This is not a complete
enumeration of geometric representatives and cannot settle
the original knot's standard smooth sliceness. For the distinction
between fixed lattice and geometric derivatives, compare the
triple-linking-number variation results of Park
(arXiv:1603.09163~\cite{ParkMilnorDerivatives}, Theorem~4.3 and Corollary~4.5); we do not
infer arbitrary variation for this particular native knot.

\phantomsection\label{sec:new-597238-second-R-link}
\paragraph{A second actual $R$-link derivative of $19nh\_000597238$.}
A distinct compact triangulated realization of a native primitive regular
genus-four Seifert level is used (we do not assert that the underlying
Seifert surfaces are nonisotopic). Its relative integral Seifert matrix
$V'$ and the four primitive homology classes $Y'$ of the actual disjoint
cut curves (reciprocal primary branch zero, seeded spine 1331, variant 1)
are
\[
V'=\begin{pmatrix}
0&-1&0&0&0&-2&1&0\\
0&0&-1&0&0&0&0&0\\
1&0&0&0&0&-1&1&1\\
-1&-1&0&-1&0&-1&1&0\\
1&1&0&1&-1&1&0&0\\
-1&1&0&-1&1&1&-2&0\\
0&-1&1&0&1&-2&1&0\\
0&0&0&1&0&0&0&0
\end{pmatrix},\qquad
Y'=\begin{pmatrix}
0&1&-1&0\\
-1&-1&0&0\\
2&0&0&0\\
0&-2&0&0\\
0&0&0&2\\
2&-1&-3&-1\\
0&0&0&1\\
0&-1&0&-1
\end{pmatrix}.
\]
Their exact polygon chains are independently closed, embedded and disjoint,
the Smith entries are all one, and $Y'^TV'Y'=0$. The actual native meridian
filling is $S^3$. Rebuilding the rational subdivision with 4604
tetrahedra and closed track lengths 42,39,35,43 gives an independent actual
preferred zero-surgery group $F_4$. Separately, slit-marked drilling
gives actual meridians forming an integral homology basis and restoring
$S^3$; the other peripheral slope on each cusp is its preferred longitude.
Its presentation on $a,b,c,d,e$ has relators \texttt{aECDAEacDAEadCAeadceADed}, \texttt{adceDEAeadCDEceDEdCAe}, \texttt{acDAEaedECCDEceDEAeadCAeadceAE}, \texttt{acDAEaBAeadCAeaEceDEbedECeAE} and longitude words
\texttt{DedE}, \texttt{edECeAEacDAEa}, \texttt{AeadCAeaEceDE}, \texttt{e}. After adjoining the last longitude $e$, substituting $e=1$
freely kills all relations, so the closed oriented zero surgery is
$\#^4(S^1\times S^2)$ as before. This gives a second actual $R$-link
derivative, and hence another handle-ribbon disk in a smooth homotopy
ball and locally flat disk in the standard topological ball by the
same theorem. It is not an additional source classification, nor a
standard smooth or ribbon conclusion, and we do not assert that the
resulting disks are inequivalent.

\phantomsection\label{sec:new-Conway-four-unique-BS}
\begin{theorem}[Four unique Baumslag--Solitar disk classes]
\label{thm:four-Conway-unique-BS-disks}
Each of $16n_{889114},\allowbreak 16n_{889116},\allowbreak 16n_{911851},\allowbreak 16n_{977108}$
has exactly one class of locally flat homotopy-ribbon disks
with exterior group $BS(1,2)$ up to topological ambient isotopy
relative to the boundary. A representative is the disk formed
by capping the actual marked Conway ribbon annulus of
Section~\ref{sec:new-alternate-three-Conway-audit}.
\end{theorem}
\begin{proof}
Write $L=\mathbb Z[t^{\pm1}]$, $f=t-2$, $g=2t-1$.
The actual signed diagrams, their longitudes, and the two
surjective dyadic affine colorings determine the integral
Alexander modules. In the displayed order the modules are
$L/(f)\oplus L/(g)$, $L/(fg)$, $L/(fg)$ and
$L/(f)\oplus L/(g)$. Each has exactly two possible kernels
in the classification of Conway--Powell~\cite[Theorem~1.6
and Lemmas~4.2--4.3]{ConwayPowellRibbon}. Indeed the simple
rational eigenspaces distinguish the two kernels, and the
quotients are integral torsion-free. The capped annuli realize
respectively the meridian actions $2,2,1/2,1/2$ on the dyadic
derived group. The independent literal movie check verifies
127 Reidemeister moves, the actual saddle and common
peripheral markings. The lower Conway disk has exterior
group $\mathbb Z$ by Conway--Powell, and the born circle
gives the free product before the saddle; the marked saddle
relation gives $BS(1,2)$ in all four cases. Relative dual
handles and van Kampen give upper group surjectivity, so the
disks are locally flat homotopy ribbon. The marking is
unchanged through the five specified cancellations in each
diagram, and the disk framing is zero. The surviving integral
Ext groups vanish also by a separate noncommutative Fox
reduction using right-module matrices: the adjoint
$16\times18$ relation matrix has fifteen verified unit
pivots, and the residual right ideal equals the two-generator
dualizing ideal by both explicit ideal containments.
We give the alternative-branch obstruction in some detail
because a reduction of integral Ext modulo a prime is not
assumed to commute with Ext.

For a candidate epimorphism $\phi:\pi_1(M_K)\to
G_u=\mathbb Z[1/2]\rtimes_u\mathbb Z$ with
$u=2$ or $1/2$, put $R=\mathbb Z[G_u]$,
$B=H_1(M_K;R)$ using left deck modules.
The involution $s\mapsto s^*$ is the linear extension of
group inversion and converts right to left modules.
Write $D=\overline{H^2(G_u;R)}$ and
$E=\overline{\operatorname{Ext}^1_R(B,R)}$.
The length-two aspherical group resolution and
Friedl--Teichner's torsion vanishing
\cite[Lemma~4.1]{FriedlTeichnerSlice}
give a short exact sequence of left modules
\[
 0\longrightarrow D\longrightarrow B\longrightarrow E\longrightarrow0.
\]
For clarity, in the free left chain complex of the marked
zero-surgery cover, write $Z_i,B_i$ for cycles and boundaries.
The projective dimension of $\mathbb Z$ over $R$ is two,
so $Z_1$ is projective. The vanishing
$\operatorname{Hom}_R(H_i(M_K;R),R)=0$ for $i=1,2$
identifies the degree-two dual cocycles with
$\operatorname{Hom}_R(B_1,R)$. Dividing by cochain boundaries,
restriction from $Z_1^*$ fits into the exact sequence
with outer terms $H^2(G_u;R)$ and
$\operatorname{Ext}^1_R(B,R)$.
Poincar\'e duality for the closed oriented zero surgery,
with the involution converting sides, identifies the middle
term with $B$ and proves the displayed sequence.

With $u=\ell/k$ in lowest terms, write $G_u$ in generators
$x,t$ with relation $t x^kt^{-1}x^{-\ell}$. Its Fox row is
$(a,b)=(1-x^\ell,t\sum_{j<k}x^j-\sum_{j<\ell}x^j)$,
so $D=R/(Ra^*+Rb^*)$ as a left module.
For a field representation $V$ with $1-X^\ell$ invertible,
where $X$ is the action of $x$, every module map $D\to V$
is zero (apply $1-X^{-\ell}$ to the image of $1$).
The Fox row also gives $H^2(G_u;V)=0$, and no $x$-fixed
vectors and Euler characteristic zero give $H^1(G_u;V)=0$.
The five-term exact cohomology sequence of $\ker\phi$ now
identifies
\[
 H^1(M_K;V_\phi)\cong\operatorname{Hom}_R(B,V)
 \cong\operatorname{Hom}_R(E,V).
\]
Here restriction to the kernel realizes the first map and
the left-exact Hom sequence the second. A nonzero class
therefore detects the integral Ext group itself.

For the four alternative epimorphisms, use the prime field
representation $V=\mathbb F_p^d$ with
$h=u\bmod q$, $d=\operatorname{ord}_q(h)$,
$X=\operatorname{diag}(\omega^{h^i})_{i=0}^{d-1}$ and
$T(v_0,\ldots,v_{d-1})=(v_1,\ldots,v_{d-1},zv_0)$.
The parameters $(p,q,\omega,z)$ in the knot order are
$(7,3,2,6),(29,7,7,24),(29,7,7,7),(7,3,2,6)$.
All eigenvalues of $X^\ell$ differ from one, and $T-I$
is invertible since $z\ne1$, permitting normalization of
the cocycle at the base meridian with no residual
coboundaries. The actual marked Wirtinger-plus-longitude
cocycle matrices have rank $28,44,44,28$ on
$30,45,45,30$ normalized columns. Thus the respective
$H^1$ dimensions are $2,1,1,2$.
The literal kernel commutators in the supplement give
surjective joint cocycle values on $V^b$, with basis
determinants $5,24,24,2$ in the respective fields
($b$ is the indicated cohomology dimension).
Consequently $E$ has quotients
$\mathbb F_7^4,\mathbb F_{29}^3,\mathbb F_{29}^3,
\mathbb F_7^4$ respectively, and an independently
checked further quotient $\mathbb F_{311}^5$ for every
alternative. In particular no alternative Ext vanishes.
By the cited classification the known marked disk gives
the unique class in the specified category.
\end{proof}
The full literal affine colorings, cocycles, nonzero minors,
commutator evaluations, integral ideal identities and
marked movie checks are included in
\path{DG_Conway_Ext_Referee.zip}\hyperlink{dg-replay-A1237}{\textsuperscript{\scriptsize\sffamily A1237}}, which contains the immutable
\path{DG_Conway_Ext_Classification.zip}\hyperlink{dg-replay-A1236}{\textsuperscript{\scriptsize\sffamily A1236}}. The independent
algebraic, stress-control, and geometric verification programs
reproduce the stored results. The conclusion neither
classifies disks with other exterior groups nor asserts
standard smooth sliceness or smooth ambient isotopy.

\phantomsection\label{sec:new-extra-synthetic-common-lowers}
\paragraph{A reverse birth test and genuine common-upper lower movies.}
In the preceding separate high-crossing smoothly unresolved
source cohort, the exact Alexander-norm and knot-Floer gates allowed
$35$ pairs with quadratic quotient, all with the known standard smooth
slice upper $19nh\_002636628$. Ten provisional 18-crossing lower knots
were selected by crossing cutoff and Floer-rank difference. Four actual
literal unknot births on each, followed by $100$ actual native band
proposals per birth, gave $4000$ merge proposals. Nine retained upper
presentations had exactly the target Alexander polynomial but not its
Jones polynomial. All nine actual oriented birth--merge movies were
independently verified (the original native lower orientation is
preserved). Thus they are actual ribbon uppers of four provisional
extra lower knots, not identified with the known positive upper.

On these nine synthetic upper presentations, exact local
Reidemeister redraws, $9000$ native coherent fission proposals and a
pinned ribbon-link cache search were used. $828$ projected component
order/zero-linking tests qualified and were realized as actual marked
bands; $774$ distinct strict raw diagram presentations remain after
within-upper deduplication. The two-gauge generic rank gate excludes
$417$ routes to disjoint disks and leaves $357$ for geometric cap
search. No full ribbon disk or actual cache identification was found.
However, $203$ routes produce one actual split circle, leaving an
actual knot diagram $L'$. Every one of the $203$ coherent fission/cap
movies was independently replayed, including the original marked
birth--merge and the literal upper redraw. Consequently, if $L$ is
the original provisional lower, then there are genuine smooth ribbon
concordances $L\preceq_r U\succeq_r L'$ and hence genuine ordinary
smooth concordances between the corresponding oriented lower knots.
The existence of these movies does not imply that either lower knot is
ribbon or slice.

The retained $203$ terminal diagrams have $103$ strict simplified
signed diagram representatives per original lower. Against $823$
filtered native references, $172$ exact Alexander--Jones pairs were
compared by exact marked knot identity. $66$ exact marks (on $42$
representatives) identify only the same original or one of its already
constructed uppers, with explicit meridional signs. No known smooth
slice or nonslice reference even has a matching fingerprint in the
pinned catalog. The remaining $61$ representatives have quadratic
Alexander polynomial and actual displayed $24$--$28$ crossing
terminal diagrams; their knot types and ordinary smooth status are not
established, and this is not a claim of $61$ distinct knots. The genuine
marked common-upper movies to these unnamed lower diagrams are retained
as possible future constructions. No new ordinary status, genus,
order, or rank conclusion is made from the bounded search.

\phantomsection\label{sec:new-Sano-Xw-ND}
\paragraph{Constraints on the second unknot generator.}
For a punctured smooth slice disk, choose a marked arc on the
annular concordance from the incoming to the outgoing basepoint.
The ordinary mod-two Khovanov map is a based Frobenius-module map.
Indeed, the dot can be transported along this arc: the saddle
identities are
\[
 m(Xa,b)=Xm(a,b)=m(a,Xb),\qquad
 \Delta(Xa)=(X\otimes1)\Delta(a)=(1\otimes X)\Delta(a).
\]
Choose the marked arc away from births, deaths and local
Reidemeister move disks; the standard movie maps on the remaining
based strand commute with its multiplication by $X$ (up to
chain homotopy). Therefore if $w$ is the image of the degree-one
unknot generator, its degree-minus-one generator has image $Xw$.
Naturality of the same outgoing operations on both unknot
generators shows that $w$ and $Xw$ must both be annihilated by
each chosen outgoing operation. No assertion that Steenrod
operations themselves commute with the dot action is necessary.
This gives additional linear constraints on the allowed
degree-one parity space before the mirror pairing test.

For a compact partial test in quantum degree minus one, dual
cocycles can be constructed from previously available dual
cocycles in degree one by summing the changes of a single plus
label to a minus label. This is the dual-label version of the
usual mod-two vertical differential; the algorithm does not need
its abstract naturality or completeness. Every produced vector is
tested independently against the literal dual Khovanov
differential, and only actual cocycles are retained. The raw
flow graph is then evaluated at their endpoints with the same
complete local path matching as before. Any incomplete dual span
only enlarges the permitted space. A surviving pairing is a
non-detection, not a sliceness certificate.

For the actual marked $19nh\_000730991$ direct and mirror bases of
dimensions five and four retained by the first partial-dual test,
the additional tested outgoing constraints on $Xw$ have rank zero
in both orientations. In particular, the earlier rank-one mirror
pairing persists. The three small controls likewise behave as
expected, with the two ribbon/slice controls retaining their
previously permitted classes. These are partial dual tests only.
No smooth or locally flat census status is changed.

\phantomsection\label{sec:new-1197876-parallel-bounded-caps}
\paragraph{A smaller marked cap problem for the derivative of
\texttt{19nh\_001197876}.}
The earlier $R$-link computation gives a locally flat disk, not a standard
smooth disk. Its actual slit-marked derivative exterior has one preferred
longitude literally trivial in the group. Dehn's lemma gives an embedded
disk for this slope in the exterior; extending by the tubular-neighbourhood
annulus to the corresponding core gives a disk disjoint from the other
three components, so this is a split unknot. Its actual meridional filling
deletes it, and the remaining meridians are independently checked to form
an integral $H_1$ basis; their simultaneous filling is $S^3$.

Two of the remaining boundary tori have equal preferred-longitude words
\texttt{DABBBADbbadb} in the stored actual four-generator group (uppercase
denotes inverse). In an independently regenerated presentation the words
are \texttt{ADDABdabdB} and \texttt{BADDABdabd}, explicitly conjugate by
\texttt{B}. The stored presentation has a homomorphism to $S_4$ sending
$(a,b,c,d)$ to permutations $(23),(12),1,(01)$ on the letters $0,1,2,3$;
all three relators map to the identity and the common longitude maps
to $(01)(23)$. The independent presentation also has an explicit
nontrivial finite image of its longitude. Each indicated torus is
incompressible: a compressing disk would have a primitive boundary
slope with zero class in $H_1$; since the link is algebraically split,
the meridian coefficient would vanish and the slope would be the
nontrivial preferred longitude up to sign, a contradiction.
Thus the annulus map supplied by the conjugacy is injective on
fundamental groups, and its spanning arc cannot be homotoped relative
to the endpoints into the boundary because the endpoints lie on
different tori. The orientable Annulus Theorem of Cannon--Feustel
(\emph{Essential embeddings of annuli and M\"obius bands in
3-manifolds}, Trans. Amer. Math. Soc. 215 (1976), Theorem 3;
the boundary-component-preserving clause is explicitly stated in
de la Harpe--Weber, \emph{On malnormal peripheral subgroups of the
fundamental group of a 3-manifold}, Theorem 30)~\cite[Theorem~3]{CannonFeustelAnnuli}\cite[Theorem~30]{HarpeWeberAnnuli} supplies an essential
embedded annulus with its two boundary circles on those same distinct
tori. Their homology classes agree up to orientation; the independent
meridian basis and algebraic splitting force both meridian coefficients
zero. Because the essential simple slopes are primitive, they are the
preferred longitudes up to sign. Extend through their tubular
neighbourhoods to the link cores. The resulting actual annulus shows
that these two components are zero-framed parallels disjoint from the
remaining component (the framing is their linking number zero).
Consequently disjoint standard ribbon disks for the two-component
sublink would extend to the three-component link by a small disjoint
normal parallel copy of the disk for the retained parallel component,
and then to the original derivative by adding the split unknot cap.
This conditional extension does not assert that the two-component
sublink is ribbon.

Deleting the specified parallel component by its actual meridional
filling gives a marked two-cusp exterior with integral meridian basis
and $S^3$ simultaneous meridian filling. The replay recovers an
18-crossing diagram of this actual two-component sublink with oriented
peripheral maps $+I$ on both cusps. A bounded 7,058 first-fission
search has 368 actual algebraically split endpoints whose component
Alexander polynomials are all one. None gives the unlink in the
bounded terminal recognition. In fact each of these 368 actual
three-component link endpoints fails the necessary slice-link
multivariable Fox rank condition: exact finite-field nonzero minors
from the native group are independently verified both in regenerated
triangulation presentations and directly from the oriented native
Wirtinger port diagrams. The latter identifies the meridional arcs
across each overpass and each inter-crossing edge, assigns the three
component colors, and evaluates the exact row for
$o x o^{-1}y^{-1}$ as $(1-X,O,-1)$ on the corresponding columns.
The displayed minor has rank greater than the number of meridional
generators minus three. A further bounded two-fission search used
6,558 second bands on ten selected first endpoints and checked
780 algebraically eligible terminal diagrams, none recognized as
the four-component unlink; this is retained as historical bounded
non-detection, now unnecessary for the excluded first routes.
A separate 8,088-band attempt on the larger three-component
marked diagram found no eligible cap. Three further actual
cut systems on the other auxiliary-primary choice of the same
native Seifert surface also fail the independently verified link-rank
condition. No standard smooth-sliceness or ribbonness classification
of the original knot follows from these unsuccessful cap routes.

\subsection{A bounded actual derivative study of $16n615861$}\label{sec:new-16n615861-eleven-routes}
The native sixteen-crossing knot has Alexander polynomial one,
Seifert genus three, and known topological sliceness, but its
ordinary smooth sliceness was open. Its exact $2^{16}$-state
bracket sum has Laurent span $48$, proving nontriviality. A
seeded native compact exterior with 33 tetrahedra has a connected
orientable one-boundary integral normal level of Euler characteristic
$-5$. Independent native re-idealization of the actual compact
boundary is verified, with computational cusp map
$\left(\begin{smallmatrix}-2&3\\-1&1\end{smallmatrix}\right)$.
The actual meridional $S^3$ filling is uniquely identified for
this nontrivial native knot by Property~P. Independent original
dense and fast integral exact calculations give the same relative
Seifert matrix
\[
 V=\begin{pmatrix}
1&0&1&-2&0&1\\
0&-1&1&1&0&0\\
0&1&0&-1&0&0\\
-1&0&-2&3&-1&-1\\
0&1&0&-1&0&1\\
0&0&0&0&0&-1
\end{pmatrix},\qquad\det(V-tV^T)=t^3.
\]
As before with $J=V-V^T$, $T=J^{-1}V$, $\det J=1$ and
independent exact nullity sequences $(1,2,3)$ for the two
primaries show the respective single Jordan blocks. All four
saturated fixed-form metabolizer lattices occur, with primary
dimensions $(0,3),(2,1),(1,2),(3,0)$.

A bounded roster of one hundred actual random dual spines
produces eleven marked cut systems on the native surface,
with respective arc counts $(100,100)$, $(132,112,115)$,
$(65,63,70)$ and $(105,107,87)$. Independently, all eleven systems
are checked for polygon gluing, pairwise disjointness, primitive
homology and zero Seifert pairing. Within each of the four rows,
the alternate systems' exact transverse signed words in the first
relative compression body reduce to the identity, establishing
relative slide equivalence. The actual marked meridional native
sphere refinements and relative forest pinching in the four first
systems produce true marked three-component links with
respectively $(3356,\,9)$, $(3740,\,20)$, $(2936,\,8)$,
and $(3416,\,12)$ refined/marked tetrahedra; all four actual
meridian fillings give $S^3$. Every marked longitude has integral
homology zero and the actual meridians form an integral basis.
Exact Laurent Fox evaluations over $\mathbb F_{101}$ at the indicated
generator coordinates $(2,3,5)$ are
\[
 \begin{pmatrix}29&0&18\\88&0&79\end{pmatrix},\quad
 \begin{pmatrix}94&0&27\\13&88&79\end{pmatrix},\quad
 \begin{pmatrix}0&35&33\\14&94&0\end{pmatrix},\quad
 \begin{pmatrix}20&0&96\\87&38&35\end{pmatrix}.
\]
The first has nonzero entry $29$; the latter three have
nonzero two-minors $91,15,53$. The generic ranks are at least
$1,2,2,2$, respectively, whereas sliceness of any three-component
derivative link requires Fox rank zero in these presentations.
Thus the four particular representative links and the other seven
specified systems cannot admit disjoint locally flat slice caps.
The actual zero fillings in the final three rows independently
have group $\mathbb Z^3$, corroborating the obstruction.
This is a bounded eleven-route failure result on four relative
compression bodies, not a nonsliceness theorem for the original
knot, nor a statement about every geometric representative of
a fixed lattice.

\phantomsection\label{sec:new-597238-standard-caps-ND}
\paragraph{Bounded standard ribbon-cap search for
\texttt{19nh\_000597238}.}
The actual four-component derivative in the first $R$-link proof has
a hyperbolic marked exterior. A distinct decorated triangulation
replay recovers a 223-crossing diagram of that actual link with
meridian and preferred-longitude maps diagonal of absolute value one.
Forty bounded backtrack/global simplification trials reduce the
displayed crossing count to 171, retaining exact marked exterior
identifications for the accepted redraws. Two short-band samples
(lengths two and three on a verified 173-crossing redraw, and lengths
four and five on the verified 171-crossing redraw) test respectively
736 and 4,000 literal band specifications. They give no eligible
terminal fission after the necessary algebraic-splitting and
component-Alexander gates (730 and 3,834 linking failures; six and
166 modular nonunit component tests). The second actual $R$-link
derivative of the same native knot is retained independently; its
additional bounded exterior-to-diagram attempt did not complete
with a verified diagram. Neither search yields a standard ribbon
cap. These are bounded route non-detections, not obstructions to
standard smooth sliceness or ribbonness of the original knot, and
do not alter its established locally flat sliceness.

\subsection{A marked partial unlink derivative for a concordance upper of $K_*$}\label{sec:new-Kstar-upper-recursive-rank3-unlink}
For the existing actual signed ribbon-concordance upper of $K_*=18nh\_00068958$, recorded as merge \texttt{55540d101362\_3\_-1} (the inherited $p^2$ branch), the exact native diagram has a compact genus-six Seifert surface. Its relevant primitive rank-six isotropic lattice is the previously tested branch 1 for the $p^2q^2r^2$ Alexander polynomial. Below all statements concern this upper, not the original $K_*$.

The actual native disk-and-band spine from seed 1075 admits two unit core classes in this lattice, namely $-e_1$ and $e_1-e_6+e_7$ in the twelve-dimensional native cellular basis. Their simultaneous exact rational arc expansion uses ten native polygon arcs. The independent replay checks both classes, disjointness, primitive rank two, and zero Seifert pairing. The actual polyhedral marked link complement has two generators and no relators after independently verified Tietze eliminations; the two meridians have primitive abelianization. Thus the preferred longitudes, which commute with the meridians and have zero abelianization, vanish in the free group. Dehn's lemma gives an actual unlink derivative subsystem.

Cutting the original marked surface along these two curves and abstractly capping the four new boundary components produces a genus-four auxiliary surface; the four cap periods are the two core classes with opposite signs. The exact quotient lattice has rank four. The native polygons are partitioned along ten literal chords, with old rational edge subsegments glued according to the actual native face pairings. The new cap polygons are distinct leaves of the cap-avoiding dual spine. The independent exact partition, quotient, and cap-leaf audit verifies 141 pieces. A specific auxiliary spine (seed 58) has a unit residual column; its short chord solution expands through only native convex pieces, missing both previously chosen curves. The original native slope of the resulting third curve is
\[
 (0,-1,-1,-1,1,0,0,0,0,0,0,-1)^t.
\]
The full three-curve occurrence has 32 rational polygon arcs. Independent native replay verifies primitive rank three, zero Seifert pairing, and actual disjointness. 

For this occurrence the actual marked polyhedral complement reduces to a presentation on six generators $g_1,\ldots,g_6$ and fourteen relators. An explicit isomorphism to $F(a,b,c)$ is
\[
(g_1,g_2,g_3,g_4,g_5,g_6)\longmapsto(a,b,a^2,ca,c,1),
\qquad (a,b,c)\longmapsto(g_1,g_2,g_5).
\]
The forward map kills every recorded relator by free reduction. The reverse composite on each $g_i$ is proved equal to $g_i$ by nineteen explicit normal-closure derivation records (products of conjugate relators and free/cyclic cancellation); an independent verifier checks all such products and the two inverse composites. The images of the three actual meridians give the integral abelianization basis with rows $(0,-1,1),(0,0,-1),(-1,0,0)$. Each meridian is therefore not a proper power in the free group. Since its preferred longitude has zero abelianization and commutes with that meridian, the centralizer theorem for free groups implies the longitude is trivial. Dehn's lemma and the disjoint-boundary innermost-circle argument give disjoint spanning disks after restoring the meridional solid tori. Thus these particular three curves form an actual unlink.

This is a positive \emph{partial} derivative construction (three of six curves), not a slice disk for this upper. In particular, none of the abstract cap polygons used for the auxiliary homology calculation is by itself asserted to be a four-ball disk. Actual unlink recognition is instead separately certified as above. The bounded fixed chord systems on the one-core residual genus-five model gave six UNSAT and two timeout outcomes, and on the two-core residual genus-four model twelve fixed and twelve selected extra-pair layouts gave UNSAT. These are only finite search limitations; they do not exclude other actual derivative systems. No ordinary sliceness classification for $K_*$ changes from this partial result.

\phantomsection\label{sec:new-low-mixed4720-642-refinement-ND}
\paragraph{A bounded mixed-move search.}
We tested oriented single fissions along specified native diagram paths of length at most three, with at most one twist, followed by one crossing switch in the resulting two-component diagram. Such a route to two jointly locally flat slice components would give a locally flat genus-one surface: reverse the switch by an immersed cobordism with a single transverse double point, reverse the oriented saddle, cap with the two disks, and resolve the double point by tubing. This does not assume that the components are a split link. For \(13n_{4720}\), 608 bands and 5714 switches were tested, of which 1964 had terminal linking number zero. There were 375 retained candidates with individual topological slice support for both components, including 363 pairs with both Alexander polynomials one. Of those 363, 328 have double branched-cover first homology different from \(\mathbb Z\) in both Wirtinger gauges; this excludes a split union of two Alexander-trivial knots, not a jointly slice link. The other 35 were not settled by the bounded cover-group or finite-quotient checks. All 375 retained candidates had bounded non-detection in the preferred-longitude zero-surgery free-group search. For \(12n_{642}\), the corresponding 688 bands, 1956 switches and 552 zero-linking cases yielded no retained candidate with the specified component-slice filter. Unsuccessful simplification of a filled group proves neither nonfreeness nor nonsliceness. These searches did not determine either genus.

\paragraph{A raw-cube refinement check for \(13n_{4720}\).}
For the mirror diagram, bounded exact mod-two raw-cube calculations in quantum degrees 3 and 1 tested even Sq$^2$, both odd Sq$^2$ variants, and even and odd Bocksteins, together with quantum-filtration Bar-Natan lift equations. Individual lift evaluation spaces had dimension zero in degree 3 and at most one in degree 1; even the joint-image calculation gave dimensions zero and one respectively. These are computational non-detections at the targeted refinement thresholds, not upper bounds on smooth genus beyond existing ones. No new ordinary genus conclusion follows.

\phantomsection\label{sec:new-SR-PQ-m7-weighted-ND}
\paragraph{Further degree-seven marked-cover tests.}
For each of $18nh\_00341340$ and $19nh\_003185119$ the
actual marked three-crossing-circle unknotting presentation
gives a degree-seven branched-cover surgery description with
21 surgery components. An independent full native Wirtinger
calculation gives $|H_1(\Sigma_7)|=29^2$ and a two-dimensional
character space over $\mathbb F_{29}$, with reciprocal
one-dimensional eigenspaces of eigenvalues 23 and 24 under a
positive deck convention. The actual surgery pairing and deck
permutation give two invariant isotropic character lines. Each
line has two nonzero scalar orbits modulo deck action and
conjugation. All eight orbit representatives are nonzero on
all 21 surgery components. The relative signature correction
for the zero-colored surgery components is therefore zero.
For each actual marked character, good-prime reduction of the
integral cyclotomic Fox matrix has full possible rank; since
the original coefficients lie in $\mathbb Z[\zeta_{29}]$,
this proves twisted nullity zero, not merely a numerical
rank estimate.

The exact weighted auxiliary lens/Wall corrections are
$(1,339,353,9)$ on the former and $(51,9,43,3)$ on the latter.
The expanded rational Wall forms were independently
reconstructed from the three marked Lagrangians and checked by
direct FLINT nullspace and inertia computation. For the former
knot, two selected representatives (one in each line) were
tested further using primitive integral lifts of the same
finite characters chosen by a bounded weight heuristic.
Their auxiliary corrections become $-5$ and $7$.
The exact closed auxiliary Alexander orders have real trace
degrees 350 and 692 respectively, with four and eight
simple unit-root crossings on the selected open arc and no
endpoint root. At the actual closed oriented auxiliary
triangulations, the \emph{numerical} angular form signs sum
with doubled jumps to $4$ and $-8$ respectively. Combining
these numerical signs with the exact constants predicts
finite branched-cover signatures $-1,-1$. The exact marked
additional axis corrections are both $+1$, with twisted
nullity zero at the zero filling. Thus the numerical
regular-signature predictions are both zero. The actual
angular signs have not been certified by exact isolating
field/interval computation. We therefore record these as
bounded numerical non-detections, not a theorem asserting
vanishing of all regular signatures. The other scalar
representatives and the latter knot's auxiliary signatures
remain uncomputed at this stage. Neither a smooth nor a
locally flat ordinary sliceness decision is made.

\phantomsection\label{sec:new-low13-stable-ordinary}
\begin{corollary}
For each of the six knots
\[
13a_{1575},\quad13a_{2507},\quad13a_{3157},\quad
13a_{3930},\quad13n_{2974},\quad13n_{3720},
\]
and each positive integer \(k\),
\[
g_4^{\mathrm{top}}(2kK)=2k,\qquad
\widehat g_4^{\mathrm{top}}(K)=1.
\]
In addition, if \(J\) is a signed mixture of \(N\) copies of these knots
with every summand having the same ordinary signature sign, then
\(g_4^{\mathrm{top}}(2kJ)=2kN\) and
\(\widehat g_4^{\mathrm{top}}(J)=N\).
\end{corollary}
\begin{proof}
The actual symmetrized Seifert forms have signature absolute value two,
as independently checked by exact rational diagonalization. Each
same-sign double admits the certified integer-genus-two upper bound in
the signed-sum integral-genus result. Since ordinary topological genus
does not exceed integer genus, and the ordinary signature bound gives
the opposite inequality, doubling any signature-aligned mixture
provides matching upper and lower bounds. Subadditivity yields the
stable statements. No assertion of individual ordinary genus one
is needed, and the single-copy ordinary intervals remain unchanged.
\end{proof}

\subsection{A bounded actual derivative study of $16n247584$}\label{sec:new-16n247584-four-bodies}
The native sixteen-crossing, genus-three knot has Alexander
polynomial one, known topological sliceness and open ordinary
smooth sliceness. The exact $2^{16}$-state bracket span is $52$
and proves nontriviality. A seeded actual 36-tetrahedron compact
exterior carries a connected orientable one-boundary integral
normal level of Euler characteristic $-5$. Exact independent
re-idealization of the saved compact boundary is identified to the
native exterior; actual meridional filling to $S^3$ gives the
native meridian (by Property~P alternatively). The original
dense and independently accelerated integral relative Seifert
matrix computations agree:
\[
 V=\begin{pmatrix}
1&0&2&-1&0&1\\
-1&-1&-1&1&0&0\\
2&0&3&-2&0&1\\
-1&0&-1&1&0&0\\
1&1&0&0&-1&0\\
1&0&2&-1&1&0
\end{pmatrix}.
\]
For $J=V-V^T$, $T=J^{-1}V$, each primary has one Jordan block
by independent nullity sequences $(1,2,3)$. There are exactly four
saturated fixed-form lattices with dimensions
$(0,3),(1,2),(2,1),(3,0)$. One hundred actual native dual spine
scores yield these four actual geometric families with arc counts
$(83,85,72)$, $(63,66,78)$, $(157,145,155)$, $(161,146,145)$.
A first attempted short seed 1036 in the third family had no
realization within its bounds; seed1069 supplies the actual
specified family instead. All twelve realized systems have exact
independent polygon, disjointness, primitive homology and isotropic
pairing checks; each row's alternate systems have trivial exact
relative compression-body crossing words. Thus each row consists
of three actual relative-slide-equivalent systems.

The four actual representatives are independently marked in the
meridional native $S^3$ refinement, with respective refined/raw
pinched/final marked tetrahedron counts
$(3812,5362,8)$, $(3572,5042,12)$, $(4700,6546,25)$,
$(4748,6610,17)$. All actual meridians fill to $S^3$, are an
integral homology basis and the actual preferred longitudes
are zero in homology. Their exact Laurent Fox matrices
over $\mathbb F_{101}$ at the specified nonzero variables $(2,3,5)$
are
\[
\begin{pmatrix}0&97&2\\59&0&61\end{pmatrix},\quad
\begin{pmatrix}20&0&96\\87&38&35\end{pmatrix},\quad
\begin{pmatrix}92&47&80&99\\82&16&96&48\\55&90&78&18\end{pmatrix},\quad
\begin{pmatrix}70&42&44&44\\5&4&0&0\\77&99&43&0\end{pmatrix}.
\]
The first two have nonzero two-minors $34,53$; the latter two
have nonzero three-minors $89,27$. Therefore the generic ranks
are at least $2,2,3,3$, respectively, contrary to the
necessary slice three-component link ranks $0,0,1,1$ for
these actual presentations. The four actual representatives
cannot have disjoint locally flat slice caps; the other eight
specific actual systems are excluded by relative slides.
This is a route-only failure, not a complete geometric enumeration
or a standard smooth nonsliceness verdict on the original knot.

\phantomsection\label{sec:new-SR-reduced-h2-p3-ND}
\paragraph{Reduced finite-ring constraints, bounded extension.}
The reduced $\mathbb F_3[h]/(h^2)$ necessary test was completed
on both native orientations of $18nh\_00024996$ and
$19nh\_000730991$, and on the mirror orientation of
$19nh\_000153392$. The ranks of the incoming image and its
sum with $h\ker e_*$ were respectively $(2,3),(3,4)$;
$(5,6),(7,8)$; and $(2,3)$, in the indicated direct/mirror
order. An independent FLINT computation of the ranks of
all stored matrices agrees. Hence each of these five
computations leaves a possible class and does not obstruct
sliceness. The direct $19nh\_000153392$ calculation reached
its 1100-second resource bound before the necessary maps
were complete; it has no verdict. The archive preserves the
literal signed diagrams, raw computed cochain/matrix
records (including the partial bounded one), timings and
sources. The independent rank audit is an arithmetic audit
of the stored maps, not a claim to have independently
rerun every large raw cube cancellation. These results
produce no new ordinary sliceness or four-genus decision.

\phantomsection\label{sec:new-Kstar-upper-recursive-rank4-unlink}
\paragraph{Four verified curves on the same upper.}
The same literal procedure can be iterated on the certified rank-three unlink occurrence (seed 58). Cutting the three actual curves produces six distinct abstract cap boundaries with their prescribed opposite periods, and the exact capped homology quotient is of genus three. The cap-avoiding spine's residual primitive lattice has rank three. The independent exact partition audit has 165 pieces and 32 cut chords, and the six caps are separate dual-tree leaves. Of three tested short fourth curves, seed 23 supplies a native primitive rank-four isotropic system with 76 literal polygon arcs; the actual fourth class is
\[
(-2,0,0,1,0,2,-2,0,2,1,1,1)^t
\]
in the original native cellular basis. Both disjointness and the integral primitive/framing conditions are independently replayed. Its actual marked four-component link complement has a presentation with five generators and thirteen relators after the polyhedral Tietze replay. The following explicit maps are mutually inverse:
\[
(g_1,g_2,g_3,g_4,g_5)\longmapsto(d^{-2}a^{-1},a,b,c,d),\qquad
(a,b,c,d)\longmapsto(g_2,g_3,g_4,g_5).
\]
All relators freely vanish under the forward map; the reverse map is verified by six explicit normal-closure derivation records, independently replayed. The actual four component meridians give an abelianization basis (the four rows are $(0,-1,1,0)$, $(0,0,-1,1)$, $(-1,0,0,-2)$, and $(0,0,0,-1)$). The same free-group centralizer and Dehn lemma argument therefore gives a literal unlink of four primitive zero-framed curves on this particular upper. This is still only a partial derivative, not a slice disk. The other two fourth-curve occurrences are retained as bounded outcomes; seed 4 has no certified free group and seed 15's independent reverse map proof did not complete.

\phantomsection\label{sec:new-Kstar-upper-recursive-rank5-unlink}
\paragraph{Five verified curves, by marked sublink filling.}
The rank-four occurrence from seed 23 can be cut and capped abstractly to obtain an auxiliary surface of genus two, with eight distinct cap boundaries. The independent partition and quotient audit checks 211 cells, 76 cut chords and the cap-leaf condition in the auxiliary rank-four spine. Seven actual full derivative systems were obtained from bounded residual two-curve chord searches (seeds 2,7,9,12,13,17,27). Each has six primitive, pairwise disjoint, zero-framed curves, independently verified in the original native polygon geometry. Each specific six-component link is excluded from disjoint slice disks by its own exact finite specialization Fox rank certificate; this is not an obstruction for any other possible derivative system or to the ordinary sliceness of the upper.

For seed 12, however, remove its sixth curve, retaining the first five concrete native curves (108 rational arcs). This is an actual sublink, not an arbitrary algebraic quotient. The marked full link complement presentation is filled on the actual meridian of the deleted component. Its quotient presentation and all remaining marked meridian words are transported by the checked Tietze sequence. The independent sublink filling replay verifies the precise added meridian relation and every retained marking. The resulting group is explicitly isomorphic to the free group of rank five: the forward and inverse words and 72 normal-closure derivation records are in the replay packet, with independently verified inverse composites and a unimodular abelianization matrix for the five actual meridians. By the same preferred-longitude centralizer argument and Dehn's lemma, the five curves form an actual unlink. The fifth curve's original cellular class is
\[
 (1,-1,-1,0,0,-1,1,0,1,1,0,0)^t.
\]
This is a rank-five partial unlink derivative, not yet a slice disk: the particular removed sixth component belongs to the previously excluded full seed 12 system. New literal residual curves must be tested independently, not inferred from the existence of these five unlink components.

\phantomsection\label{sec:new-extra-common-lower-seeded-returns}
\paragraph{Exact return pruning on the unnamed lower diagrams.}
Of the $61$ not-yet-identified terminal diagram representatives in the
preceding common-upper search, the eight smallest (at most four per
original extra lower) were selected. A bounded comparison of seeded
decorated triangulations first identifies six as exact previous synthetic
upper returns, and their signed peripheral maps are independently
replayed. Only the other two were subjected to direct additional native
fission/cache searches. Their $2000$ coherent band proposals give $195$
component-order qualifying actual bands and $182$ strict raw
presentations. Every one of the $182$ actual marked bands and its
recorded two-gauge rank gate has been independently replayed; $119$
are excluded by the route-specific generic rank gate and $63$ remain.
No full ribbon disk or exact known-cache identification was found.
The $37$ actual one-cap continuations on the last $63$ are also
independently replayed, preserving further genuine concordance movies
but yielding no known standard smooth slice endpoint.

The remaining $53$ formerly unnamed representatives are then tested
only for exact previous-upper identity, using at most two candidate
comparisons per presentation and no new band sweep. Among $69$ bounded
exact comparisons, $35$ give an exact previous-upper identity and $18$
representatives remain unmarked. All $35$ exact seeded marked maps were
independently reconstructed from the literal decorated triangulations
and their separate combinatorial isomorphisms: $21$ have peripheral
matrix $+I$ and $14$ have $-I$. The earlier six all have $+I$.
Thus $41$ of the $61$ formerly unidentified representatives are now
exact prior synthetic-upper returns; combined with the $42$ older
marked representatives, $83$ of $103$ have exact return identifications
and $20$ are still unidentified diagram presentations. These counts do
not assert that the latter $20$ are distinct knot types. Both the
actual movie and its precise signed peripheral identification, or its
bounded negative identification result, are retained. There is no new
ordinary sliceness or rank assertion from this pruning.

\phantomsection\label{sec:new-two-reciprocal-g3-derivative-ND}
\paragraph{Two further native genus-three reciprocal-pair derivative
searches.}
For each of \texttt{19nh\_004758080} and \texttt{19nh\_013104540},
the original ordinary locally flat and smooth sliceness remain
unresolved. An actual independently identified primitive normal
level in its native marked exterior supplies a genus-three Seifert
surface and its exact relative integral Seifert matrix. The two
reciprocal cubic primary choices of the saturated invariant
Lagrangian are represented by twelve actual primitive disjoint
zero-framed cut systems per knot (six in each choice). Independent
polygon verification computes the exact primitive frames, homology
and disjointness of all twenty-four systems. Six systems for each
knot fail the necessary multivariable slice-link Fox rank condition
using the independently verified direct rational polyhedral group
presentation and finite-field nonzero minor.

The other six systems for each knot are rank-compatible but fail
as actual disjoint disk cap constructions for a different reason.
For each actual three-component derivative link, pinching an
individual recorded closed track in its pinned $S^3$ triangulation
gives an actual single-component exterior with Alexander polynomial
$-t^2+3t-1$. The individual primal track and $S^3$ filling are checked,
and the pinned knot-exterior presentations and exact Fox minors
independently recompute this polynomial. Its irreducible reciprocal
factor has odd multiplicity, hence Fox--Milnor excludes ordinary
locally flat sliceness of that individual component, and therefore
excludes disjoint slice caps for the specified derivative link.
The embedded representatives of the algebraic lattices, and the
possible native Seifert surfaces, are not exhausted by these finite
seeded samples. In particular none of
these twenty-four failed cap constructions is a proof that either
original knot is nonslice. The ordinary census status of both
source knots remains unchanged.

\subsection{A bounded actual derivative study of $16n828009$}\label{sec:new-16n828009-four-bodies}
This native sixteen-crossing genus-three knot has Alexander
polynomial one and is known topologically slice, with ordinary
smooth sliceness open. The exact bracket state sum over $2^{16}$
states has span $48$, proving nontriviality. The first two
bounded seeded normal levels had Euler characteristics $-11,-7$;
the third has a connected orientable one-boundary level of Euler
characteristic $-5$ on the 37-tetrahedron actual compact
exterior. Independent re-idealization and actual native $S^3$
meridional reconstruction identify the source (the nontrivial
knot's $S^3$ filling is unique by Property~P). The independently
computed fast and dense relative Seifert matrices coincide:
\[
 V=\begin{pmatrix}
-1&2&0&-2&-1&-1\\
2&2&0&1&1&0\\
1&0&0&1&1&0\\
-2&2&1&-3&-2&-2\\
-1&2&1&-2&-1&-1\\
-1&0&0&-1&-1&0
\end{pmatrix}.
\]
The exact primary nullity sequences for $T=(V-V^T)^{-1}V$
are $(1,2,3)$ for both primaries, hence precisely four saturated
fixed-form metabolizer lattices with respective dimensions
$(0,3),(1,2),(2,1),(3,0)$.
One hundred actual short-spine scores and three additional
bounded trials on the last lattice give eleven verified geometric
systems, with arc counts $(101,97,117)$, $(133,127,117)$,
$(170,198,184)$ and $(194,210)$. The failed bounded arc
realizations are retained. All eleven actual systems pass
independent polygon gluing, disjointness, primitive homology,
and zero Seifert pairing. Within each row the alternate systems'
exact transverse intersection words in the first relative
compression body's free group freely vanish.
The four actual representatives give exact native sphere
refinement/raw marked pinch/final marked exterior tetrahedron
counts $(3440,4820,31)$, $(3824,5332,21)$,
$(4268,5924,36)$, $(4556,6308,58)$.
All actual meridians give $S^3$, an integral homology basis,
and all actual preferred longitudes are zero in first homology.
Exact Laurent Fox evaluations over $\mathbb F_{101}$ at
the specified nonzero torus coordinates $(2,3,5)$ are
\[
\begin{pmatrix}31&53&32&36\\4&91&73&32\\96&41&89&41\end{pmatrix},\quad
\begin{pmatrix}23&0&70\\15&54&45\end{pmatrix},
\]
\[
\begin{pmatrix}78&68&93&80&92\\0&0&0&81&20\\94&28&43&54&10\\63&67&0&0&0\end{pmatrix},\quad
\begin{pmatrix}89&88&4&65&61\\82&43&78&3&11\\78&0&56&99&0\\0&0&0&63&0\end{pmatrix}.
\]
Their respective nonzero minors of sizes $3,2,4,4$ are
$97,30,57,88$, contrary to the necessary slice three-component
link presentation ranks $1,0,2,2$.
All four actual representatives fail the locally flat slice-cap
condition, and the remaining seven specific systems fail by
relative disk slides. No ordinary smooth nonsliceness inference
for the native knot follows, nor does this enumerate all
geometric representatives of the four fixed-form lattices.

\phantomsection\label{sec:new-549-long21-concordance-genus}
\begin{theorem}
Let \(K=12n_{549}\), and let \(J\) be a knot whose rational Alexander
module has no \(\Phi_6\)-primary cyclic summand of length greater than
one. Then \(K\) is not locally flat concordant to \(J\). In particular,
its topological concordance genus is at least two.

If moreover the primitive Alexander polynomial of \(J\) has the form
\[
\Delta_J(t)\doteq \Phi_6(t)^e f(t)f(t^{-1}),
\]
where \(f\) is integral Laurent and \(e\geq0\), then the class
of \(K\#(-J)\) has infinite order in the locally flat concordance group.
Here Laurent units are ignored. This applies, in particular, to
the seven genus-one comparison knots
\[
12a_{719},\ 13n_{863},\ 13n_{1456},\ 13n_{1675},\
13n_{2884},\ 13n_{3811},\ 13n_{3853}.
\]
The topological genus-one status of these comparison knots follows
from the pinned exact roster; no conclusion about the ordinary
four-genus of \(K\) is asserted.
\end{theorem}
\begin{proof}
Put \(d=\Phi_6(t)/t=t+t^{-1}-1\), a prime invariant under the
Laurent involution. The native module of \(K\) has rational
primary decomposition
\[
 A(K)_{\mathbb Q}=\mathbb Q[t^{\pm1}]/(d^2)\oplus
                  \mathbb Q[t^{\pm1}]/(d).
\]
The actual independent based-height recurrence has nullities 4 and
6 at powers one and two, and its Alexander order is \(\Phi_6^3\).
The directly constructed map of the native Wirtinger module
through \(\mathbb Q[t^{\pm1}]/(\Phi_6^2)\) has nonzero
projection modulo \(\Phi_6\). This identifies the rank-two quotient
by the saturated kernel of multiplication by \(d\).
The integral Hermite image lattice generated by the meridian
differences and their deck translates is primitive; its independent
recurrence dual image has rank two and Smith invariants \(1,1\).
The quotient deck action is
\(\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).

Choose generators \(u,v\) of the length-two and length-one rational
summands. The coefficient of \(d^{-2}\) in \(\operatorname{Bl}(u,u)\)
is nonzero in \(\mathbb Q(\zeta_6)\): otherwise \(du\) would
annihilate both generators because cross-pairings have pole order
at most one, violating nonsingularity. As \(d=d^*\), the leading
coefficient is fixed by conjugation, hence is a nonzero rational
number \(c\). In \(n(K\#(-J))\), all \(J\)-primary summands have
pole order at most one. In every isotropic vector for the direct sum
the coefficient of \(d^{-2}\) is
\[
 c\sum_{i=1}^n z_i\overline{z_i}.
\]
It follows that every residue \(z_i\) on a long \(K\) coordinate
vanishes. This forces the actual finite odd-order characters of
the primitive long quotient on any one copy of \(K\), trivial
on every other summand, to vanish on the saturated rational slice
kernel of a hypothetical locally flat disk.

The marked degree-six character of order five with quotient row
\((0,1)\) has the following exact finite-residue witness. Work in
\(k=\mathbb F_{59}[a]/(a^2+58a+2)\), with
\(\zeta_5\mapsto2a+41\). Two induced deletions and the alternate
native Schreier computation give the normalized polynomial
\[
 (x+3)(x+20)(x+8a+15)(x+51a+23)
 =x^4+2x^3+50x^2+2x+1.
\]
The last two factors are invariant under the involution and have
odd multiplicity. The complete root-ratio checks, including the
root one, show that their powers do not collide with any other root
under any degree \(5^b\): the five-part of \(|k^*|=3480\) is
exactly five, and every distinct root ratio has fifth power
different from one. The independent characteristic-zero
cyclotomic CRT determinant specializes to the same polynomial;
a separate finite-field arithmetic replay checks the specialization,
the factorization and all power tests.

The composite-cover extension and local metabolicity arguments
apply to this marked character. To spell out their scope for a
general \(J\), the Alexander modules of a knot zero surgery and a
hypothetical disk exterior are finitely generated over the Laurent
ring. Their reductions modulo five are torsion over
\(\mathbb F_5[t^{\pm1}]\) (fraction-field acyclicity follows by
augmentation and Euler characteristic), so the finite five-power
quotients have compact inverse limits even if the integral Alexander
module is not finitely generated as an abelian group. Artin--Rees
and additive extension followed by prime-to-five averaging therefore
extend the forced character to some degree
\(6\cdot5^b\) cover with finite five-power image. Acyclicity and
Poincar\'e--Lefschetz duality over the involution-stable Laurent DVR
force even local lengths, as in the earlier composite-cover theorem.
The calculated finite-residue odd-length witness survives both the
cover enlargement and the allowed coefficient enlargements.

At Laurent primes away from \(x=1\), meridional annulus gluing
(and the zero-surgery peripheral filling) has no effect on the
torsion order, so the other, trivially colored summands contribute
the ordinary cyclic-cover orders multiplicatively. Ordinary
Alexander roots of \(K\) are sixth roots of unity, hence their
contribution is supported at one after any such cover. If
\(\Delta_J\doteq\Phi_6^e f f^*\), its noncyclotomic contribution
is a Laurent norm: restriction of scalars from \(t\) to
\(x=t^{6\cdot5^b}\) takes a product \(f f^*\) to the product of
the determinant norm of \(f\) and its star. The same holds upon
finite residue reduction, using primitive integral factors
(Gauss's lemma; the reduction of a primitive factor is not zero).
Thus these trivial summands cannot cancel the odd local norm
witness. No such positive multiple can be locally flat slice.

For the universal single-copy assertion one need not assume the
factorization hypothesis in advance: if \(K\#(-J)\) were slice,
Fox--Milnor for its Alexander polynomial together with
\(\Delta_K=\Phi_6^3\) forces precisely that all factors of
\(\Delta_J\) away from \(\Phi_6\) form a norm. This gives the
hypothesis just used, and contradiction. Every Seifert-genus-one
knot has Alexander order of degree at most two, so has no
\(\Phi_6\)-primary block of length two. The seven explicit
comparison knots satisfy the required norm-factorization and
each has only a single \(\Phi_6\) factor, as verified in the
electronic crosswalk. This proves the stated conclusions.
\end{proof}

\phantomsection\label{sec:new-SR-24996-packed-mod8}
\paragraph{Compact exact modular calculation on $18nh\_00024996$.}
The initial ordinary unreduced mod-eight calculations in both
marked orientations exceeded the stated small memory bound
and gave no verdict. In a compact implementation of the same
unit cancellations we store the state index in 24 bits and
the coefficient in eight bits, with explicit bounds on the
total state count and the coefficient range, and the two
grading differences in signed bytes with explicit range
checks. The adjacency order, pivot selection, unit inverse,
Schur update and lifted/projected histories are unchanged.
In particular, there is no truncation of nonzero edges or
replacement of the mod-eight ring by a field. The full raw
outputs on three marked small controls are byte-identical to
those of the uncompressed implementation.

The compact bounded retry completes in both orientations
with the indicated mod-eight source dimensions 13 and 11.
The exact possible reductions of integral $e$-annihilated
classes have dimensions 5 and 4. Both the reduced target-image
elimination and the original full combined modular-system
formulation give these same parity subspaces. Hence the
finite-ring parity condition alone is not violated.
This is not a sliceness certificate or an ordinary genus
decision.

\phantomsection\label{sec:new-Kstar-upper-final-torus-ND}
\paragraph{First residual genus-one completion lane.}
Cutting the literal five-component unlink occurrence from the preceding marked sublink construction gives ten new abstract cap boundaries and one native boundary. The auxiliary capped surface is a once-punctured torus; its exact primitive residual lattice has slope $(2,3)^t$ in the stored cellular basis. The independent cut-and-cap audit verifies 245 pieces, 108 literal cut chords, ten separate cap leaves and a unimodular residual quotient. Forty cap-avoiding spines were scored. Six selected short residual paths (seeds 8,12,9,4,30,20) gave full six-component actual primitive isotropic derivative systems. Independent replay verifies the complete native curves and framing of each system. Their total arc counts are 140,141,142,144,146,148 respectively. Each of these six specific full links has an independently replayed finite Fox rank greater than the necessary rank for disjoint slice disks. These are bounded failures of this continuation only; the verified rank-five partial unlink derivative is unchanged. As before, no claim about ordinary sliceness of the original $K_*$ is made.

\phantomsection\label{sec:new-073582-sibling-zero-surgery-distinct}
\subsection*{An exact zero-surgery distinction for the neighboring pair}
\begin{proposition}\label{prop:073582-zero-surgery-distinction}
The closed zero-framed surgeries on $18nh\_07358289$ and
$18nh\_07358290$ are not homeomorphic, even without an orientation.
\end{proposition}
\begin{proof}
Use the pinned native PD diagrams with their actual meridians.
Following the oriented undercrossing arc gives the usual Wirtinger
conjugator; removing its meridional exponent gives the preferred
longitude (or its inverse under a change of peripheral convention).
Adjoin this longitude as a relation for zero filling. Literal Tietze
eliminations, with every solved generator substituted in the tracked
longitude as well as the relators, give five generators and six
relators in each presentation. Independent construction directly in
the raw PD half-edge graph, orienting the single component by an
explicit traversal and joining labels along each overstrand, gives
another five-generator, six-relator presentation in each case. The
marked longitude word and every Tietze substitution are retained.

For a connected degree-four covering of a connected manifold, the
monodromy on the four sheets is a transitive homomorphism into $S_4$;
its simultaneous conjugacy class is the corresponding conjugacy class
of index-four subgroups. Conversely every such transitive action gives
a connected degree-four covering. For each of the two marked
presentations the two independent finite enumerations of all
$24^5=7,962,624$ assignments give precisely $384$ homomorphisms, $270$
transitive homomorphisms, and $12$ conjugacy classes of transitive
homomorphisms. One enumeration uses permutation multiplication tables,
and the other evaluates each relation directly on four points; their
complete representative lists agree. The independent raw-PD
presentation gives the same counts.

For each representative, restore all eliminated generators by the
inverse recorded substitutions and verify every original Wirtinger
relation and the preferred longitude. The Schreier graph has four
vertices and a positively directed edge for every generator at each
vertex. Choose a spanning tree and contract it. A relator based at each
vertex gives a closed edge path; its signed incidence vector on the
non-tree edges is the abelianized Schreier relation. Compute the
integer Smith form of this matrix. These Smith forms agree before and
after the Tietze eliminations, and also between the two independently
constructed PD presentations. In particular the following distinct
abelian groups occur among the twelve degree-four covers:
\[
\begin{array}{c|rr}
H_1 &18nh\_07358289&18nh\_07358290\\ \hline
\mathbb Z\oplus\mathbb Z/2\oplus\mathbb Z/318&1&0\\
\mathbb Z\oplus\mathbb Z/2\oplus\mathbb Z/270&0&1\\
\mathbb Z\oplus\mathbb Z/2\oplus\mathbb Z/14&2&1\\
\mathbb Z\oplus(\mathbb Z/2)^2&2&3
\end{array}
\]
A homeomorphism would induce a bijection of connected four-sheeted
covering classes preserving their first homology. This contradicts the
exact computed multisets. The result is independent of orientation.
\end{proof}
These manifolds happen to have equal numerical hyperbolic volume at the
precision used in the search; that was only a selector and is not an
identity certificate. The proposition rules out transferring the marked
surgery obstruction by a zero-surgery homeomorphism. It does not prove
ordinary non-sliceness of the second knot or exclude smooth
concordance between the knots.

\phantomsection\label{sec:new-549-2844-exact-concordance-genera}
\begin{theorem}\label{thm:low-long-primary-concordance-genus}
The locally flat and smooth concordance genera of \(12n_{549}\) are both
three. Those of \(13a_{2844}\) are both four.
\end{theorem}
\begin{proof}
For \(12n_{549}\), the preceding long-primary comparison theorem
excludes concordance to every knot whose \(\Phi_6\)-primary rational
Alexander module has maximum cyclic length at most one.
If a knot \(J\) is concordant to \(12n_{549}\), the Fox--Milnor
condition and \(\Delta_{12n_{549}}=\Phi_6^3\) require the multiplicity
of \(\Phi_6\) in \(\Delta_J\) to be odd. The exclusion forces this
multiplicity to be at least two, hence at least three. Consequently
\(\deg\Delta_J\geq6\) and \(g_3(J)\geq3\). The pinned Seifert genus
of \(12n_{549}\) is exactly three, giving equality in both concordance
categories.

For \(K=13a_{2844}\), use the same long-primary argument, now with
\[
\Delta_K\doteq\Phi_6^3 G,\qquad G=3t^2-7t+3.
\]
The additional factor \(G\) is irreducible and reciprocal (its
discriminant is 13). The actual \(\Phi_6\)-primary cyclic lengths
are again \((2,1)\), by the two independent native constructions
and the rational Seifert-operator nullities \((4,6,6)\).
The native primitive long quotient has Smith invariants
\((1,1)\), with the same deck matrix as above. The leading Laurent
pole-two coefficient in its self-pairing is nonzero, and all
short summand cross-poles have lower order. Thus, if
\(K\#(-J)\) were slice and \(J\) had only length-one or absent
\(\Phi_6\)-primary blocks, every isotropic slice kernel would
have zero long residue on \(K\) at \(\Phi_6\). There is no
contribution to this local pole from the \(G\)-primary module.

The actual quotient character with coordinates \((1,2)\), order
five, in the degree-six cover gives at residue characteristic 29
the field
\(\mathbb F_{29}[a]/(a^2+24a+2)\), with
\(\zeta_5\mapsto7a+14\). The normalized determinant is
\[
x^6+11x^5+11x^4+26x^3+11x^2+11x+1,
\]
with simple factors \(x+4a+6, x+8a+6, x+10a+11,
x+19a+3, x+21a+17,x+25a+26\). The third and fourth are
star-fixed. Two native induced deletions, an alternate Schreier
calculation and the independent characteristic-zero CRT replay
agree. The independent exact finite-field replay verifies all six
linear roots, star invariance of the two selected factors and
all root-ratio fifth-power tests, including root one. Importantly
it also computes the two roots of \(G\) modulo 29 to be 14 and
27; their sixth powers are 5 and 6. Neither of the selected
witness roots has ratio of five-power order with 5 or 6,
since each such ratio has fifth power different from one and
the five-part of \(29^2-1=840\) is exactly five. Therefore
the additional reciprocal primary factor, even in every
permitted higher-cover degree, cannot cancel either witness.

Under the slice hypothesis, Fox--Milnor forces
\(\Delta_J\doteq\Phi_6^eG^h f f^*\), where \(e,h\) are
odd and \(f\) is integral Laurent up to the standard primitive
normalization. The norm contribution of the last factor from
the trivially colored comparison summand remains a norm upon
restriction of scalars and residue reduction, as proved in the
earlier comparison theorem. The first factor gives support
only at one, and the second gives precisely the extra-root
possibilities already excluded by the finite-field calculation.
The composite-cover character extension and local even-length
criterion therefore contradict the hypothetical slice disk.
This proves that any knot concordant to \(K\) must have a
length-two or longer \(\Phi_6\)-primary block.

Applying Fox--Milnor parity once more, the multiplicity of
\(\Phi_6\) in such a \(J\) is at least three and odd, and
the multiplicity of \(G\) is at least one and odd. Thus
\(\deg\Delta_J\geq8\) and \(g_3(J)\geq4\). The pinned
Seifert genus of \(K\) is four. This gives the stated topological
concordance genus, and its smooth concordance genus is bounded
between the topological value and its Seifert genus.
\end{proof}
\paragraph{Scope.} These are exact concordance genera, namely the
minimum Seifert genus among locally flat or smoothly concordant
knots. They neither determine the single-copy ordinary four-ball
genus nor contradict the previously established stable ordinary
or integer-genus bounds.

\phantomsection\label{sec:new-1197876-property2r-ribbon}
\begin{lemma}[Zero-framed handle slides preserve disjoint ribbon caps]
\label{lem:zero-framed-slide-ribbon}
Suppose $L\subset S^3$ is an algebraically split link with the zero framing
on every component, and that its components bound disjoint smooth ribbon
disks in the standard $B^4$. Then the same is true after any framed
handle slide of one component of $L$ over another. In particular, a
zero-framed link related to the zero-framed unlink by framed handle
slides and ambient isotopies bounds disjoint ribbon disks in standard
$B^4$.
\end{lemma}
\begin{proof}
First put the disjoint ribbon disks into a smaller standard ball, with
product boundary collars. The normal bundle of each disk is trivial;
the boundary framing of a disjoint normal parallel has linking zero
with the original boundary, since the intersection of the two disks
is zero. Thus a small normal parallel of the slid-over disk realizes
the prescribed zero-framed push-off of that component. Take this
parallel disk disjoint from every original disk, including the retained
slid-over disk. A small generic normal push preserves the radial
Morse types and introduces no maxima. The handle-slide band lies in
the outer spherical collar: attach it to the sliding disk and to the
parallel copy by a single merging saddle. Choose the orientation of
the parallel disk so that the two distinct disks and the saddle make
an orientable disk. Its boundary is the band sum defining the handle
slide. The original slid-over disk and all other disks remain disjoint
from this disk, since the band is disjoint from their boundaries and
is attached in the collar. The union consists of disjoint disks and
has no radial maxima. The link framing matrix changes by integral
congruence under a handle slide; since it is the zero matrix, the new
framing matrix is still zero. Ambient isotopies of the boundary can
also be realized in a product collar, without new maxima. Iterate
this argument starting from the standard disjoint unlink disks along
the inverse of a framed handle-slide sequence to the unlink. This gives
disjoint ribbon caps for the original framed link. No bound on the
number of saddles is claimed when the sequence is not explicitly
given.
\end{proof}

\begin{theorem}[A standard ribbon disk for $19nh\_001197876$]
\label{thm:001197876-property2r-ribbon}
The knot in the heading is ribbon in the standard smooth $B^4$.
\end{theorem}
\begin{proof}
The earlier native genus-four $R$-link computation
(Proposition~\ref{prop:001197876-rlink}) gives an actual primitive,
disjoint, zero-framed four-component derivative. The topological
proof and its native cut-system certificates are unchanged.
The subsequent actual marked reduction removes one split unknot
by Dehn's lemma and one of a zero-framed parallel pair by the
boundary-component-preserving Annulus Theorem. The exact evidence
for both reductions is retained in the marked parallel cap replay.
In particular the two preferred longitudes at the parallel tori
are equal in the stored actual group, and conjugate by the explicit
word \texttt{B} in the independently regenerated group. The two
independent finite permutation witnesses give a nontrivial longitude.
A compressing disk at either torus would have primitive slope of
zero homology class, forcing it to be the nontrivial preferred
longitude up to sign. Thus the two tori are incompressible, so the
annulus map is $\pi_1$-injective; the spanning arc joins different
boundary components and cannot be homotoped into the boundary
relative to its endpoints. Cannon--Feustel's orientable Annulus
Theorem with the boundary-component-preserving clause gives an
embedded annulus with its boundary on the two specified tori.
Because the link is algebraically split and the meridians are an
integral homology basis, the annulus boundary slopes have zero
meridian coefficients; primitivity makes them the preferred
longitudes up to sign. The actual annulus extends to the corresponding
cores; its parallel framing is their zero linking number. Its
sufficiently small regular neighbourhood therefore permits an
isotopy of the second component to a zero-framed parallel of the
retained component, disjoint from the other components.

The remaining actual two-component sublink $J$ has the pinned
decorated meridian--longitude marking from the meridional deletions,
with its simultaneous meridian filling recognized as $S^3$.
In the actual marked exterior the group has generators $a,b,c$,
relators
\[
\texttt{aBCAcaaBCbcAbcAb},\qquad
\texttt{aBCCBcbABaCacbAcAb},
\]
where uppercase denotes inverse, and the two actual preferred
longitude words are \texttt{CaCBcbAB} and \texttt{CB}.
The integral Smith check shows the meridians form a basis and
these longitudes have zero homology. Adding the second longitude
sets $c=b^{-1}$; substituting in both relators and the other
longitude freely gives the empty words. Thus the actual
preferred zero surgery on $J$ has group $F_2$. Independent actual
filling with both SnapPy and Regina gives that free presentation
and a closed connected orientable manifold. Prime decomposition
and the Poincar\'e theorem therefore identify this zero surgery
with $\#^2(S^1\times S^2)$.

Filling the actual meridian on cusp $0$ of the two-cusp exterior
leaves the marked exterior of component $1$. Regina recognizes
this exact triangulation as a solid torus (its group is also
infinite cyclic). Since the simultaneous meridional filling is
the standard $S^3$, component $1$ is an unknot. Hence $J$ is an
actual two-component $R$-link with an unknot component.
Apply Robert E. Gompf, Martin Scharlemann and Abigail Thompson,
\emph{Fibered knots and potential counterexamples to the Property
2R and Slice-Ribbon Conjectures}, Geometry \& Topology 14 (2010),
2305--2347, Proposition 3.2 (the unknot has Property 2R)~\cite[Proposition~3.2]{GompfScharlemannThompsonProperty2R}.
Their result supplies a framed handle-slide sequence from the
zero-framed $J$ to the zero-framed two-component unlink.
The lemma then gives disjoint standard ribbon disks for the two
actual components of $J$. Add a small disjoint normal parallel
of the disk for the retained parallel component, using the
zero framing identified by the annulus, and a disjoint disk for
the removed split unknot. These are disjoint standard ribbon
caps for all four of the original actual derivative components.

Finally cut the primitive genus-four Seifert surface along small
annuli about these four curves. Its complement is connected
planar with eight incoming boundary circles and one outgoing
native knot. In a smaller standard ball take two disjoint
zero-framed normal parallels of each of the four ribbon caps,
and attach the planar complement in the outer collar, using
seven saddle mergers and no extrema. The resulting connected
orientable disk has the native boundary and no radial maxima.
This is a standard ribbon disk. The earlier topological $R$-link
argument and the unsuccessful bounded band searches are retained
independently. The Property 2R application is existential and
no numerical fusion bound is asserted without an explicit
handle-slide sequence.
\end{proof}

\phantomsection\label{sec:new-24996-packed-outgoing-ND}
\paragraph{Complete outgoing constraints for $18nh\_00024996$.}
Apply the same compact exact storage to the ordinary mod-two
joint outgoing calculation. The full raw control outputs agree
byte-for-byte with the previous uncompressed implementation.
On the actual two marked parity spaces of dimensions five and
four, complete target-dual elimination gives outgoing joint
ranks one and one, respectively. The resulting kernel spaces
have dimensions four and three. Their full mirror $X$ pairing
has rank one (independently recomputed from the stored matrices
and literal complementary marked resolutions). Hence the
joint necessary condition is not violated. These are complete
calculations for the indicated outgoing operations, not just
partial-dual tests; they do not determine whether any surviving
class is the image of a slice disk. No ordinary sliceness or
four-genus decision follows.

\phantomsection\label{sec:new-073582-cubic-zero-cover-distinct}
\begin{corollary}\label{cor:073582-cubic-zero-cover-distinction}
The canonical three-fold cyclic covers of the zero-surgeries on
$18nh\_07358289$ and $18nh\_07358290$ are not homeomorphic,
even as unmarked, unoriented manifolds.
\end{corollary}
\begin{proof}
Use the exact native zero-surgery presentations in
Proposition~\ref{prop:073582-zero-surgery-distinction}. The abelianization
is infinite cyclic and each actual meridian has the same height one
(up to simultaneous sign), so the canonical cyclic degree-three cover
is specified by translation by one on $\mathbb Z/3$ for every surviving
Wirtinger meridian generator. Its group is the corresponding index-three
Schreier subgroup; the explicit Schreier generators and words give
first homology $\mathbb Z\oplus(\mathbb Z/2)^4$ on both sides.
Thus each has precisely $2^5-1=31$ nonzero homomorphisms to
$\mathbb Z/2$, specifying its complete list of connected two-sheeted
covering classes (a subgroup of index two is normal). Enumerate these
characters directly in the finite abelian relation space and compute
the Schreier homology for each.

For an independent arithmetic check, the induced action on the six
sheets of the original zero-surgery group is reconstructed: a generator
advances the cyclic sheet, and the character of its Schreier edge
changes the second sheet. Its relators close on every sheet. The
Schreier Smith form computed in two steps agrees with that computed
directly on six sheets, both for the reduced zero-surgery presentation
and for the actual native Wirtinger-plus-longitude presentation after
restoration of the eliminated generators. The separate direct-PD
presentation gives the same complete multisets. These are exact finite
checks, with $124$ three-way Smith comparisons in total.
In the first cubic cover there are three double covers with
$H_1=\mathbb Z\oplus(\mathbb Z/2)^2\oplus\mathbb Z/8\oplus\mathbb Z/168$
and three with the last summand $\mathbb Z/344$; in the second cubic
cover neither occurs, but there are six covers with last summand
$\mathbb Z/88$. The multiset of first homology of connected double
covers is a homeomorphism invariant, proving the claim.
\end{proof}
In particular, even an unmarked homeomorphism of these cubic
zero-surgery covers cannot be used to identify the earlier marked
local-length and signature obstruction data. This says nothing about
ordinary sliceness of the second knot.

\phantomsection\label{sec:new-597238-second-parallel-reduction}
\paragraph{A marked parallel reduction for the second derivative of
\texttt{19nh\_000597238}.}
The independently slit-marked exterior of the second actual
four-component $R$-link derivative has the preferred longitude words
\[
\texttt{DedE},\quad\texttt{edECeAEacDAEa},\quad
\texttt{AeadCAeaEceDE},\quad\texttt{e}.
\]
The middle two are literally inverse words. Explicit homomorphisms
from the actual presentation to the symmetric groups $S_3,S_4$
certify nontriviality of each longitude, and distinguish the cycle
types of every other longitude pair in at least one such
representation (hence distinguish them even up to inverse and
conjugacy). The middle pair thus supplies an essential annulus map
between two distinct boundary tori, which are incompressible by
the integral meridian basis, algebraic splitting, and nontriviality
of the longitude. As in the preceding actual parallel reduction,
the boundary-component-preserving orientable Annulus Theorem,
together with the independent homology basis, gives an embedded
annulus whose primitive boundary slopes are the two preferred
longitudes. Extending to the corresponding cores yields a
zero-framed parallel pair disjoint from the remaining components.
Deleting the specified parallel component by its actual
meridional filling gives an exact marked three-component exterior
with an integral meridian basis and simultaneous meridional
filling $S^3$. Separate explicit finite permutation representations
of this reduced presentation certify nontriviality of each of
the three preferred longitudes and distinguish every pair by
cycle type up to inverse. This excludes further split-unknot or
parallel-pair deletions by this particular method. It neither
excludes other geometric cap constructions nor supplies a standard
smooth or ribbon disk. The earlier locally flat slice proof for
the original knot remains in force.

\phantomsection\label{sec:new-1197876-property2r-referee}
\paragraph{Independent review of the Property 2R promotion.}
The independent referee checked all 21 listed digests
of the frozen Property 2R archive. The original actual
four-component marked derivative exterior and preferred
framings were independently audited earlier. In a fresh
seeded actual marked reconstruction (SnapPy seed $2$),
the first true meridional deletion starts at the original
four-cusp marker, whose cusp~0 actual preferred longitude
is trivial. It produces the distinct, actual three-cusp
signature
\texttt{wLAMvvvAvAAPPQQkccbdeimmnloorsrutruvvuvdefelgrbdgpgjjfwsfcetce\_bcaabbabaaBbBaB}.
Its actual preferred longitudes at cusps~1 and~2 both
equal \texttt{bacbCBA}. Its actual exterior relators are
\texttt{aBACacbCacbCBAAcb}, \texttt{acbCBAAAcabcBCABCaab},
and \texttt{acbCBAdabcBCABDb}, using uppercase inverse
notation. Permutations on $\{0,1,2,3\}$, specified by image lists,
\[
 a=(0,1,3,2),\quad b=(0,2,3,1),\quad
 c=(2,0,3,1),\quad d=(0,1,2,3),
\]
annihilate all three relators and send the common actual
longitude to $(3,2,1,0)$, not the identity. Both original
recorded permutation witnesses were also independently
verified. In each actual marked exterior the integral
meridian exponent basis and preferred longitude homology
zero were independently checked by Smith computation,
and simultaneous actual meridian filling gives $S^3$.

The two selected tori are incompressible: any compressed
primitive boundary slope must be trivial in homology,
hence is $\pm$ the preferred longitude, which is nontrivial
by the finite permutation quotient. The Loop Theorem then
gives peripheral injectivity, so the shared longitude
has infinite order. The two actual preferred longitudes
define an essential annulus map with its ends on different
boundary components. The boundary-component-preserving
Annulus Theorem of Cannon--Feustel applies, as stated
explicitly in de la Harpe--Weber, Theorem~30 and its proof
comment. This produces an embedded annulus between the
specific tori. Its two slope classes have equal images
up to sign in the link exterior homology. As the two
actual meridians are different members of the integral
basis and all preferred longitudes map to zero, the
meridian coefficients vanish; primitive slopes are
therefore the zero-framed longitudes. Extend across
the relevant tubular neighbourhood collars to the cores.
The resulting actual annulus identifies the two components
as zero-framed parallels disjoint from the remaining
component. The removed split unknot similarly follows from
Dehn's lemma for its actual trivial longitude.

A second actual meridional deletion (cusp~2) in the fresh
three-cusp exterior gives the decorated two-cusp signature
\texttt{oLLvvPMQMQccdjijlmikinlmnnhsnvnlubpbhvogn\_babBbaBaaB}.
Its actual preferred longitudes are \texttt{CB} and
\texttt{BaBCbcAC}. Eliminating $c=b^{-1}$ via the first
longitude freely annihilates both exterior relators and
the other longitude. Filling actual meridian on cusp~1
leaves a solid torus (Regina signature \texttt{dLQbcbcdhcv}),
so component~0 of this actual two-component link is
an unknot. Both actual preferred zero fillings are independently
recognized by SnapPy and Regina as free group $F_2$;
the latter actual filled triangulation has signature
\texttt{gLLMQaeeffdfbdtdfbv}. Prime decomposition gives the
closed orientable zero surgery $\#^2(S^1\times S^2)$.
The fresh triangulations need not agree byte-for-byte
with the earlier randomized triangulations; all these
new checks are on the fresh actual meridional lineage.

Gompf--Scharlemann--Thompson, \emph{Fibered knots and
potential counterexamples to the Property 2R and Slice-Ribbon
Conjectures}, Geometry \& Topology 14 (2010), Proposition~3.2,
indeed gives a framed slide sequence to the zero-framed unlink
under exactly these hypotheses. A zero-framed handle slide
can be reversed by another zero-framed handle slide, and
preserves disjoint standard ribbon caps by taking a small
disjoint normal parallel of the slide-target disk with
product collar and joining it to the moving disk by a
single outer-collar saddle. A small generic parallel
preserves radial Morse indices; no maxima are introduced.
The zero linking/framing matrix remains zero by congruence.
The original four derivative caps follow by adding the
disjoint normal parallel and split unknot. Their zero
Seifert framings agree with their disk-normal framings.
The planar complement of the four independent curves
in the original genus-four surface attaches to twice
four cap parallels by seven merging outer-collar saddles,
giving the standard ribbon disk. This validates the
ordinary smooth/ribbon promotion of $19nh\_001197876$.
The argument is existential in the slide sequence and does
not establish any explicit fusion number bound.

\phantomsection\label{sec:new-24996-filtered-lift-ND}
\paragraph{Supplemental filtered-lift test for $18nh\_00024996$.}
On the joint-outgoing permitted bases found above, the mirror
orientation's exact filtered Bar--Natan image has dimension
one (the three-dimensional input image is reduced to a
nonzero total class; a raw witness is retained). The direct
orientation reached the small 300MB memory guard during its
first higher-quantum sector and has no filtered verdict.
Consequently the supplemental necessary condition is not
an obstruction in the mirror orientation, and no ordinary
sliceness conclusion is drawn in the direct orientation.
This is a bounded extension of the joint parity test, not a
claim that the knot is slice.

\phantomsection\label{sec:new-Kstar-upper-alternate-torus-uncapped-ND}
\paragraph{Second rank-five occurrence and literal cut-surface detours.}
A different actual rank-five unlink occurrence can be obtained by deleting the sixth component of the earlier full system seed 2. The retained 118 arcs are independently primitive and zero-framed; the fifth class is the same as seed 12 but its native path is not identical. The actual marked meridional filling and group isomorphism to $F_5$ have independent replay certificates, including thirty literal normal-closure derivation records and a unimodular actual meridian abelianization matrix. Thus both occurrences are verified unlink subsystems. No distinct link-type assertion is made.

The second five-core cut gives ten abstract cap boundaries; the independent partition and quotient audit verifies 255 pieces, 118 literal cut chords, and the capped auxiliary genus-one residual slope $(3,1)^t$. Three bounded cap-avoiding residual constructions (seeds 19,8,13) give actual full six-curve primitive isotropic systems, but each actual derivative link has a rank-veto certificate.

One can also avoid adding the abstract caps at all. The literal surface cut open along five disjoint primitive curves has genus one and eleven boundary circles. Choose a rooted primal forest with one root at every boundary vertex (contracting the boundary vertices virtually only for the forest computation), delete its dual edges, and retain the interior dual graph. Its first Betti number is twelve, since the actual cut surface has Euler characteristic $-11$. The marked native cochains induce a rank-two map from this spine to the capped homology quotient. Unlike the cap-leaf construction, the additional ten homology directions retain boundary winding. Search signed net traversal vectors of length at most four with exact image the primitive residual slope, retaining only vectors admitting a connected noncrossing disk pairing. Across six spine occurrences there were 658 such finite selector vectors. Four selected vectors expanded to actual complete native primitive zero-framed systems (seeds 4,3,2,1). The independent replay checks all final native curves and each actual marked polyhedral complement. All four specific links fail the necessary generic Alexander rank test for disjoint locally-flat slice disks. This finite search does not exclude other paths or other derivative systems. The strongest positive statement here remains two rank-five actual unlink occurrences for the same upper, not a slice disk for the upper or for $K_*$.

\subsection{A bounded native genus-four derivative pilot}\label{sec:new-low-g4-pair-derivative-pilot}
The native source knots $16n74543$ and $16n180536$ both have
Alexander polynomial one, genus four, reported equal volume
and knot Floer rank $65$, and known topological sliceness with
ordinary smooth sliceness open. Their exact native canonical
unmarked triangulation signatures are distinct, with no
combinatorial isomorphisms in this canonical comparison.
A bounded literal four-edge-cut diagrammatic mutation search
on the first displayed PD found seven two-sided connected
Conway disk candidates and tested twenty-one corresponding
half-turns. None produced a literal signed target diagram
(up to diagram relabeling and global reflection). We do not
claim nonmutation in general or any concordance relation from
these tests.

For $16n74543$ alone, an exact $2^{16}$-state bracket computation
gives span $48$, proving nontriviality. The eighth seeded
native compact attempt yields a 35-tetrahedron compact
exterior with actual primitive integral connected orientable
one-boundary normal level of Euler characteristic $-7$;
the lower Euler characteristic attempts are retained.
Independent actual compact re-idealization and native
meridional $S^3$ identification are verified. Two independent
relative integer matrix computations give the identical form
\[
 V=\begin{pmatrix}
15&4&-12&-8&-9&-5&2&-11\\
3&0&-3&-2&-2&-1&1&-2\\
-12&-3&9&6&7&4&-2&9\\
-9&-3&7&4&5&3&-1&7\\
-10&-3&8&5&6&3&-1&7\\
-4&-1&3&2&2&2&-1&3\\
3&2&-2&-1&-2&-1&0&-2\\
-10&-2&8&6&6&4&-2&7
\end{pmatrix}.
\]
The two primary nullity sequences of $(V-V^T)^{-1}V$ are
$(1,2,3,4)$, so precisely five saturated fixed-form rational
metabolizer lattices exist, with primary dimensions $(0,4)$,
$(1,3)$, $(2,2)$, $(3,1)$, $(4,0)$.
We scored one hundred actual dual spines, and tried two short
seeds on the $(1,3)$ lattice. Seed~1010 produces three
actual systems of polygon arc counts $129,152,168$;
seed~1029 yields no bounded realization. All three realized
systems independently pass exact endpoint gluing,
disjointness, primitive homology and zero Seifert pairing,
and the latter two have trivial exact relative compression
body intersection words in the first.
The native actual representative refinement has 5072 tetrahedra,
and the exact relative rooted pinch and meridian transport
give 7136 raw tetrahedra and an actual 20-tetrahedron marked
four-component link exterior. The true actual meridian
filling is $S^3$, the meridians are an integral basis, and
each preferred longitude has integral homology zero.
Its exact Laurent Fox matrix over $\mathbb F_{101}$ at
coordinates $(2,3,5,7)$ is
\[
 \begin{pmatrix}38&50&0&77\\73&42&0&0\\0&95&0&24\end{pmatrix},
\]
whose two-minor $67$ contradicts the necessary zero
generic rank for a locally flat slice four-component link
in this presentation. The other two specified systems are
excluded by relative disk slides. This is a three-actual-route
failure on one fixed-form lattice, not a complete geometric
or lattice search and not an ordinary smooth nonsliceness
verdict. No new sliceness verdict on $16n180536$ is claimed.

\phantomsection\label{sec:new-07358290-local-length-partial}
\paragraph{A direct partial cubic obstruction for the unresolved neighbor.}
For $18nh\_07358290$ we also apply the local-length obstruction directly,
without identifying its surgery or cover with that of the preceding knot.
The actual index-three group presentation from the native marked
zero-surgery has the computed free height (the actual lifted meridian
$\mu^3$ has height one) and torsion homology $(\mathbb Z/2)^4$.
The order-two characters trivial on the chosen free meridian lift
form the corresponding four-dimensional character space. Conjugation
by the actual base meridian induces the order-three deck action,
which has no nonzero fixed character. Exhaustively computing that
linear action in the marked Schreier basis gives five deck-stable
2-dimensional subspaces (the five $\mathbb F_4$ lines), each with
three nonzero characters. We do not yet assert which of these are
isotropic for the linking form.

For each of the fifteen nonzero torsion characters, adjoin the actual
lifted free meridian as a generator and its defining relation. Its
coefficient is $t$, so away from $t=1$ deleting that generator's Fox
column presents the first local twisted homology. The entire
$19\times13$ Laurent matrix, after clearing the unit monomial column
shifts, is computed by literal Fox prefix products. In one of the
five deck-stable lines all three characters have rank $12$ modulo the
reciprocal irreducible
\[
f(t)=4t^4+24t^3+39t^2+24t+4,
\qquad t^{-2}f(t)=4(t+t^{-1})^2+24(t+t^{-1})+31.
\]
The null vectors and full minors with valuation exactly one are
retained. The quadratic trace polynomial has a root strictly between
$-2$ and $2$, giving a nonreal unit-circle root of $f$, and the local
length is exactly one. The same calculation in the independently
constructed direct native-PD presentation gives the same one-line
exclusion. This is the obstruction of even local length for a
character extending over a locally flat slice disk cover used in
Proposition~\ref{prop:07358289-combined-cubic}, with the actual free
meridian marking and prime-power character.

Thus the displayed line cannot be the deck-invariant annihilator of
an actual locally flat slice disk kernel. The remaining twelve
characters in four deck-stable lines were not excluded by this
valuation-one test; their linking isotropy and further obstructions
remain to be examined. In particular the present calculation alone
neither proves ordinary nonsliceness nor says that any remaining
line is realized by a disk.

\phantomsection\label{sec:new-low13-4720-cables-ND}
\paragraph{A satellite genus test.}
Actual marked $(2,1)$ and $(2,-1)$ cable diagrams of $13n_{4720}$
were constructed from the identified native four-braid representative
with writhe $-3$ by cabling every crossing and applying the meridional
twist corrections $7$ and $5$ respectively. These displayed
diagrams have 59 and 57 crossings. An independent literal port
construction and integral Fox determinant interpolation confirm
the cabling Alexander relation $\Delta_{K_{2,\pm1}}(t)=\Delta_K(t^2)$.
If a smooth genus-$g$ surface exists for $K$, two normal parallels
and one joining band construct a smooth genus-$2g$ surface for
either cable. Thus a Rasmussen bound $|s(K_{2,\pm1})|\geq6$
would imply $g_4^{\mathrm{smooth}}(K)\geq2$.
The bounded characteristic-two and characteristic-three calculations
for the positive longitudinal slope, and the characteristic-two
calculation for the negative slope, reached their 900-second limits.
The remaining characteristic-three computation was interrupted
before completion for resource preservation. No cable $s$ value
or genus conclusion is claimed.

\phantomsection\label{sec:new-Kstar-F5-pushoff-word-selector}
\paragraph{An actual marked free-group selector for future unlink completions.}
Assume the first five actual curves constitute the certified unlink occurrence. To evaluate a candidate sixth curve in its complement, use the already verified actual polyhedral complement of the reference six-component link, and the exact meridional filling deleting the reference sixth component. The resulting marked group is the certified $F_5$.
For each segment of an actual native sixth curve in a normal polygon of height $k+\tfrac12$, choose at each tetrahedral face endpoint a small rational displacement into the positive slab, maintaining the literal face gluing. The point lies in the relative interior of the corresponding tetrahedral face polygon; the displacement and its image in the adjacent tetrahedron are checked exactly. The straight arc joining successive displaced endpoints is in the convex slab interior, away from the marked derivative curves on its boundary. Such arcs are homotopic to the normal positive push-off of the original curve, since the displacement stays in this collar and the slabs are convex. Within each cell the path may be collapsed to the dual vertex, and its crossing of the actual paired face gives the corresponding dual generator (or zero for a tree edge). Thus the word of the literal positive push-off is represented by the sequence of these oriented dual face crossings, with the dual tree fixed. Transport this word through the independently checked original Tietze substitutions, the marked meridional filling and its Tietze substitutions, and the explicit free group isomorphism. An independent verifier checks every rational point, actual face and slab adjacency, and every substitution.
A nonempty freely reduced $F_5$ word proves the sixth curve is not nullhomotopic in the complement of the five actual unlink components. In particular it cannot be a split unknot there. This excludes only that proposed full unlink completion. A trivial word does not prove splitness or sliceness, and a nontrivial word does not by itself obstruct disjoint slice disks (which need not be the standard unlink disks). In a small calibration the positive push-offs of the five actual unlink cores have trivial words, as required by their zero framing. Two actual final candidates from the bounded paths have nontrivial reduced words of lengths 32 and 8, with independently replayed exact face transport. No ordinary sliceness verdict is asserted from this selector.

\phantomsection\label{sec:new-Kstar-fixed-five-kernel}
\paragraph{A complete null-word obstruction for a fixed partial unlink system.}
Let $S$ be the actual oriented genus-$g$ Seifert surface, and let $A_1,\ldots,A_r$ be a primitive disjoint zero-framed partial derivative which is an actual unlink. Let $S^\circ$ denote the cut surface, with the two boundary copies of each $A_i$. Their primitivity and homological independence imply $S^\circ$ is connected, has genus $h=g-r$ and $2r+1$ boundary circles. Its first homology has rank $2g$. The positive normal push-off gives
\[
 \phi:\pi_1(S^\circ)\longrightarrow\pi_1(S^3\setminus A)\cong F_r.
\]
The two cut boundary curves of each $A_i$ map to conjugates of its preferred longitude: their surface collars identify them with parallels of $A_i$, and the zero Seifert self-pairing identifies the normal push-off framing with the preferred zero framing. Each such longitude is trivial in the unlink complement. Thus $\phi$ factors through the capped once-punctured genus-$h$ surface, whose fundamental group is free of rank $2h$. This capping is abstract, not a compression in the four-ball.

The image $H=\operatorname{im}\phi$ is a finitely generated free subgroup of $F_r$. In an actual dual spine of the literal cut surface, its $2g$ non-tree edges give explicit based loop words in $F_r$. These words are obtained by the verified rational positive-side face transport and the actual marked group maps described above. Stallings folding gives a labeled immersed graph for $H$ with an explicit spanning tree. The induced integral map $M:\mathbb Z^{2g}\to H_{\mathrm{ab}}$ is computed by lifting each recorded loop word and counting the non-tree edges. Let $B:\mathbb Z^{2g}\to\mathbb Z^{2h}$ be the capped homology quotient in the verified auxiliary cellular basis. If $w\in\ker\phi$, then $M[w]=0$, hence $B[w]\in B\ker M$. Conversely, $\phi$ surjects onto $H$, so the image in the abelianization of $\ker\phi$ is precisely $\ker M$: indeed any element mapping to a commutator in $H$ may have that commutator lifted and subtracted without changing its abelianization. Consequently the exact integral subgroup $B\ker M$ contains precisely the possible residual homology classes of null words, without simplicity or length restrictions. A complete unlink extension would require all its remaining primitive Lagrangian classes to lie in this subgroup (in particular a full rank-$h$ sublattice). If $\operatorname{rank} H=2h$, then the surjection $F_{2h}\to H\cong F_{2h}$ is injective by Hopficity of finitely generated free groups; every null word has zero capped homology. These are fixed-system obstructions to a literal unlink extension only, not to arbitrary disjoint slice disks.

For the alternate rank-five unlink system (from full seed2 deleting component six), the independent native word transport and Stallings fold replay on six uncapped spine occurrences each give image rank two. The integer matrices satisfy $B=P M$ with $P$ unimodular in each occurrence; equivalently $B\ker M=0$. The residual required primitive slope $(3,1)^t$ is therefore impossible for any null word in this particular cut surface. Hence no sixth curve extending these literal five curves as an unlink exists, regardless of search length. This also excludes the restricted null-homotopic Property R terminal described below for this fixed five-component subsystem. The 658 bounded noncrossing layouts previously screened all had nonzero image, consistent with the complete fixed-system gate. No ordinary non-sliceness conclusion for the upper or source follows.

\paragraph{Restricted null-homotopic Property R terminal.}
Suppose a full actual zero-framed derivative link consists of a verified $r$-component unlink $A$ and a further curve $v$ which is nullhomotopic in the complement of $A$ (equivalently in its preferred zero surgery: all the preferred longitudes of $A$ were already trivial). Assume also that the actual preferred zero filling of the full link is $\#^{r+1}(S^1\times S^2)$. The latter may be independently certified by its exact free group of rank $r+1$, using prime decomposition and the Poincaré theorem. After doing the preferred zero surgeries on $A$, write $Y=\#^r(S^1\times S^2)$. Remove a maximal collection of $S^1\times S^2$ summands disjoint from $v$, leaving $Y'=\#^{r-m}(S^1\times S^2)$ in which the exterior of $v$ has no such summand. Nullhomotopy persists by the free-factor inclusion. The preferred zero surgery on $v$ in $Y'$ has an $S^1\times S^2$ summand, because reattaching the $m$ disjoint summands gives the specified $\#^{r+1}(S^1\times S^2)$. Ni's Theorem 1.1~\cite[Theorem~1.1]{NiNullPropertyR} therefore forces $v$ to be a trivial local knot in $Y'$, hence in $Y$.

Choose an isotopy to a small unknot in a ball avoiding all surgery dual cores of $A$. A generic isotopy crosses the dual cores at isolated events; the local slide argument of Gompf--Scharlemann--Thompson, Proposition 3.2, replaces each crossing by a framed handle slide of $v$ over the corresponding original component of $A$. Its actual meridional filling identifies the dual meridian with the preferred longitude of that component. The argument is local and applies to the several cores in succession, with $A$ fixed. The initial framing matrix is zero, and all slides preserve it by the usual integral slide basis change. The final framed link is an unlink. Reversing the slides produces ribbon caps for the original link: a component slide of a ribbon link is realized by taking a parallel copy of the ribbon disk of the other component and attaching a boundary band, with the other caps kept disjoint. This restricted result requires both the null-word condition and the actual full preferred zero filling. It neither assumes nor asserts the generalized Property R conjecture.

\phantomsection\label{sec:new-Kstar-fixed-chain-kernel}
\paragraph{Application along the actual recursive geometric chain.}
The complete null-word homology gate was applied to four fixed actual unlink subsystems of the same upper of $K_*$, using the literal native cut-surface spines (all have rank twelve before capping), exact positive-face words in each actual marked unlink group, and independently replayed folded subgroup graphs and Smith transformations. The table gives the rank $h$ of the remaining required residual Lagrangian, rank of the image free subgroup $H$, rank of the projected null-word lattice $B\ker M$, and rational rank of its intersection with the required primitive residual lattice.
\[
\begin{array}{c|r|r|r|r}
\text{fixed unlink rank}&h&\operatorname{rank}H&\operatorname{rank}(B\ker M)&
\operatorname{rank}_{\mathbb Q}(\operatorname{span} L\cap\operatorname{span} B\ker M)\\\hline
2&4&0&8&4\\
3\ (58)&3&1&5&3\\
4\ (23)&2&2&2&1\\
5\ (12)&1&2&0&0
\end{array}
\]
For rank two and rank three every column of the required integral residual lattice lies in the projected kernel lattice (a necessary algebraic compatibility only). For rank four one of its two columns does not, and the rational intersection has rank one. Thus no full literal unlink extension of the specified Lagrangian keeping those exact four curves is possible, despite the existence of the actual fifth unlink curve. For rank five from seed12 the projected null-word lattice is zero, agreeing with the earlier independently certified seed2 occurrence. Hence both previously obtained fixed rank-five systems are completely excluded as starting points for an unlink completion or the restricted null-homotopic Property R terminal. This does not exclude a different partial system, a different Lagrangian, or an ordinary slice disk. It directs further geometric work back to the rank-three (or rank-two) systems rather than repeating longer final-curve paths.

\phantomsection\label{sec:new-Kstar-Ni-GST-referee}
\paragraph{Conditional unlink--null-homotopic terminal criterion.}
Suppose $D=A\cup v$ is an algebraically split zero-framed link
in $S^3$, where $A$ is an actual $r$-component unlink and the
actual preferred zero surgery on $D$ is
$\#^{r+1}(S^1\times S^2)$. Suppose further that $v$ is
null-homotopic in $Y=S^3_0(A)=\#^r(S^1\times S^2)$,
with the actual surgery-dual marking. Then $D$ admits disjoint
standard smooth ribbon caps.
Indeed, strip the maximal collection of $k$ connected
$S^1\times S^2$ summands of the exterior of $v$ along separating
spheres disjoint from $v$. The remaining exterior is the exterior
of $v$ in a closed manifold $Y'$ after the actual meridional filling.
The prime decomposition of $Y=Y'\#^k(S^1\times S^2)$ gives
$0\le k\le r$ and $Y'\cong\#^{r-k}(S^1\times S^2)$, where
the zero-fold connected sum is $S^3$. The null-homotopy of $v$
persists in $Y'$ by injection of the corresponding free-product
factor of fundamental groups. The actual preferred longitude of $v$
from $S^3$ maps to zero in the exterior homology, and still does
so after filling $A$; as $v$ is null-homologous, this primitive
slope is the null-homologous longitude in $Y'$.
The actual $Y'_0(v)$ consequently has $r+1-k>0$
$S^1\times S^2$ connected summands, again by uniqueness of
prime decomposition. Yi Ni, \emph{Null-homotopic knots have
Property R}, Math. Proc. Cambridge Philos. Soc. 175 (2023),
217--223, Theorem~1.1, prohibits this if $v$ is nontrivial
and its exterior has no $S^1\times S^2$ summand.
Therefore $v$ bounds an embedded disk in $Y'$, and hence
is a local unknot in $Y$.

Isotope the local unknot and its disk into a small ball
disjoint from every surgery-dual core of the actual unlink
filling. A generic isotopy of the knot has only finitely
many transverse passages through these mutually disjoint
cores, one at a time. Locally a passage is a band sum with
the boundary of a meridian disk of the corresponding dual
core. The original zero surgery gluing identifies this
slope with the actual zero-framed longitude of the
corresponding $A_i$ in $S^3$. Thus, as in the proof of
Gompf--Scharlemann--Thompson Proposition~3.2, each
passage is realized before surgery by a zero-framed
handle slide of $v$ over $A_i$ (with appropriate sign).
Between passages the isotopy is in the complement of all
cores, identified with the original unlink exterior.
The multiple cores introduce no additional simultaneous
event. The zero framing matrix is preserved by integral
congruence under each slide. Since the final disk lies
in a ball avoiding all cores, its preimage is disjoint
from the original $A$, and the final link is an actual
unlink. Reverse the slides: a small disjoint normal
parallel of a target ribbon disk and one merging
outer-collar saddle give the slid disk without introducing
any radial maxima or interference with the retained disks.
The zero framing agrees with the normal disk push-off.
This yields the asserted disjoint ribbon caps for $D$.

The criterion is conditional on exact actual unlink
identification, actual marked null-homotopy after the
specified fillings, and actual full zero surgery. It is
not a general Property $nR$ statement and gives no explicit
fusion-number estimate without a specified slide sequence.

\phantomsection\label{sec:new-cubic-two-derivative-ND}
\paragraph{Two further native genus-three derivative cap searches.}
For the unresolved native knots \texttt{19nh\_003864539} and
\texttt{19nh\_004917837}, actual independently identified primitive
normal levels give oriented genus-three Seifert surfaces and their
relative integral Seifert matrices. The reciprocal cubic Alexander
factorization gives two rational invariant Lagrangian choices on
each of these particular surfaces. The actual primitive, disjoint,
zero-framed geometric sample contains respectively twelve and six
cut systems, representing both choices in both cases.
Independent polygon and framing verification passes for all eighteen.
Nine systems for the first knot and all six for the second fail the
necessary slice-link rank condition by the exact direct rational
polyhedral group calculation, with independent finite-field minor
and geometric verification. The remaining three actual derivative
links for the first knot are rank-compatible, but each actual
single-component track pinching in the verified native $S^3$ yields
a component exterior whose exact independently checked Alexander
polynomial is $-t^2+3t-1$. This irreducible reciprocal factor has
odd multiplicity, so Fox--Milnor excludes locally flat slice caps
for that individual derivative component. The eighteen computations
exclude these selected geometric cap constructions only. In
particular, none classifies either original knot as nonslice;
both ordinary sliceness statuses remain unchanged, and the
finite sample does not exhaust embedded representatives or
native Seifert surfaces.

\phantomsection\label{sec:new-74543-four-bodies}
\paragraph{The remaining four fixed-form lattices of $16n74543$.}
On the previously verified genus-four surface, four additional
short spine seeds (1040,1001,1008,1085) realize three actual
cut systems each with arc counts
$(117,116,139)$, $(139,127,141)$, $(227,232,229)$,
$(156,155,168)$, respectively. The first attempted short
seed1002 on the third of these lattices had no realization
within the specified bounds. All twelve realized systems pass
independent polygon endpoint, disjointness, primitive homology,
and zero Seifert pairing checks. Within each row the latter two
systems have trivial exact intersection words in the first
relative compression body. All four first systems are realized
in the actual native meridional $S^3$ refinement, with respective
refined/raw/final marked tetrahedron counts
$(4928,6944,20)$, $(5192,7296,31)$, $(6248,8704,19)$,
$(5396,7568,13)$. Each true actual meridional filling gives
$S^3$ and the actual meridian exponent vectors form an integral
basis, with actual preferred longitudes zero in homology.
In the third representative one actual preferred longitude
is the empty group word; Dehn's lemma removes this split
unknot, and the true marked meridian deletion gives a
three-component residual link. The other three representatives
have four components. Exact Laurent Fox matrices at the
indicated nonzero variables over $\mathbb F_{101}$ are
\[
\begin{pmatrix}0&3&0&89\\0&0&52&98\\0&16&61&16\end{pmatrix},\quad
\begin{pmatrix}34&80&70&43\\0&0&16&69\\21&91&66&85\end{pmatrix},\quad
\begin{pmatrix}59&0&61\\0&7&47\end{pmatrix},\quad
\begin{pmatrix}0&0&95&12\\34&0&100&0\\59&0&25&0\end{pmatrix}.
\]
The respective nonzero two-minors $55,39,9,2$ contradict
the required rank zero for the corresponding slice links
in these actual presentations. The third original link cannot
be slice if its actual residual sublink is not slice.
Thus the twelve additional particular cap routes are excluded
by relative slides. Including the prior branch1 family, fifteen
specific actual cut systems in five relative compression bodies
have been excluded, on all five fixed-form lattices; this
does not exclude other geometric systems on those lattices
and leaves original-knot ordinary smooth sliceness open.

\subsection{Actual derivative study of $16n180536$}\label{sec:new-180536-five-bodies}
The native source has Alexander polynomial one, genus four,
and known topological sliceness, with ordinary smooth
sliceness open. Its exact $2^{16}$-state bracket span is $48$,
so the knot is nontrivial. The fourth seeded native compact
attempt has 32 tetrahedra and a connected orientable
one-boundary primitive integral normal level with Euler
characteristic $-7$. Independent actual re-idealization and
native meridional $S^3$ filling identify the source. Exact
independent dense and accelerated relative integral
calculations give Seifert matrix
\[
V=\begin{pmatrix}
5&1&2&3&4&3&1&0\\
2&0&-1&0&1&2&1&1\\
3&-1&-1&0&2&3&1&1\\
4&0&0&1&3&3&1&1\\
5&1&1&2&4&3&1&1\\
2&1&2&2&2&0&0&0\\
1&1&1&1&1&-1&-1&1\\
1&1&0&1&1&1&1&0
\end{pmatrix}.
\]
Both primaries of $T=(V-V^T)^{-1}V$ have nullity sequences
$(1,2,3,4)$, so the five fixed-form saturated lattices have
respective primary dimensions $(4,0),(3,1),(2,2),(0,4),(1,3)$.
One hundred actual dual spine scores yield fourteen specified
geometric systems with arc counts $(182,184,141)$,
$(160,170,162)$, $(124,139,131)$, $(246,257,285)$ and
$(299,297)$, respectively. Independent actual polygon endpoint,
disjointness, primitive homology and isotropy pass for all.
The remaining systems of each row have trivial exact crossing
words in the first relative compression body, and are therefore
relative-slide-equivalent. The actual representative sphere
refinements, raw marked pinches and final marked tetrahedron
counts are respectively $(5324,7424,30)$, $(5060,7072,34)$,
$(4628,6496,31)$, $(6092,8448,33)$ and $(6728,9296,35)$.
Every original actual meridional filling gives $S^3$;
the actual meridians give integral homology bases and preferred
longitudes map to zero. The third system has a trivial
preferred longitude, permitting removal of that actual split
unknot by Dehn's lemma, and actual meridian deletion leaves
a marked three-component residual link.

The exact Laurent Fox evaluation matrices at nonzero torus
coordinates over $\mathbb F_{101}$ are
\[
\begin{pmatrix}46&47&0&41\\9&37&0&0\\37&18&0&9\end{pmatrix},\quad
\begin{pmatrix}77&24&0&48\\96&0&0&30\\93&64&0&95\end{pmatrix},\quad
\begin{pmatrix}0&74&64\\7&47&0\end{pmatrix},
\]
\[
\begin{pmatrix}80&74&0&35&38\\59&35&0&81&46\\79&66&0&53&70\\0&68&0&90&0\end{pmatrix},\quad
\begin{pmatrix}0&0&0&100&50\\93&0&12&2&1\\32&46&9&23&45\\93&100&92&10&91\end{pmatrix}.
\]
Respective minors of sizes $2,2,2,3,3$ are nonzero
$67,19,88,40,65$. Hence generic ranks are at least
$2,2,2,3,3$, contrary to slice-link presentation ranks
$0,0,0,1,1$. All five actual representatives, and by
relative slides the other nine specific systems, cannot
admit disjoint locally flat slice caps. The fourteen
actual routes are a bounded geometric failure on five
relative compression bodies with no original-knot smooth
nonsliceness inference or whole-lattice geometric exhaustion.

\phantomsection\label{sec:new-642-pretzel}
\paragraph{A separate canonical-surface derivative test for \(12n_{642}\).}
Using the previously identified pretzel presentation, construct the
literal orientable surface of two disks and five bands with signed
half-twist numbers \((-3,-3,-3,-3,1)\), up to the common reflection
specified in the electronic chart. Its boundary is a knot of
13 displayed crossings; exact marked canonical-retriangulation
comparison with the native twelve-crossing knot has meridian and
longitude map \(+I\). A second direct crossing-port assembly, not
using the tangle-stacking and closure implementation, yields the
same actual marked boundary. The Euler characteristic is \(-3\);
the connected orientable surface with one boundary component has
genus two.

Orient each strand of a candidate curve through a band, and let
\(x_i\) be its net longitudinal multiplicity. In the two-disk
spine basis it represents the cycle with \(\sum_i x_i=0\).
A primitive nonzero cycle represented by a connected simple
curve is nonseparating. Each disk is filled by a noncrossing
pairing of oppositely oriented strand endpoints, and each band
contains parallel strands with its literal signed half twists.
The linking of the two boundary copies of a narrow annular
neighborhood of the curve is, up to the common orientation
sign, \(\frac12\sum_i p_i x_i^2\), where \(p_i\) are the
half-twist numbers. Indeed in one half twist each strand of one
copy crosses each strand of the other, with sign given by the
product of their longitudinal orientations; summing gives the
square of their net multiplicity. The disk portions have no
crossings within their disjoint planar strip neighborhoods.
Thus the stipulated vanishing is the zero surface-framing
condition. Six representative doubled-curve diagrams also check
this linking number directly.

With total strand count at most 14, the primitive vectors
satisfying both equations, up to simultaneous negation, are the
four permutations of \((0,1,1,1,-3)\) in the first four
coordinates and the four permutations of \((1,1,1,3,-6)\).
The bounded search allowed additional canceling pairs of oriented
strands, at most 200 connected candidates for each vector.
It examined 1,027,775 pairs of noncrossing endpoint matchings
and constructed 812 connected curves. After diagram-signature
deduplication there were 175 retained representatives.
Every one fails the elementary nonsquare-determinant necessary
condition for locally flat sliceness: the determinant distribution
is 170 with determinant 3, four with determinant 5, and one with
determinant 7. All 175 actual curve pairings and PDs are retained.
An independent integer Fox-color cofactor calculation at
\(t=-1\) agrees with the determinant from the ordinary Alexander
polynomial for every representative. The diagram-signature
deduplication does not assert 175 distinct knot types.

If a zero-framed nonseparating curve on this genus-two surface
bounded a locally flat slice disk, pushing the surface into a
boundary collar and using the disk in the deeper ball would
compress it to genus one. The particular tested curves cannot
be used in that way by the displayed determinant obstruction.
This is a bounded canonical-surface search, not an exhaustive
classification of compressing curves or genus-one surfaces.
The ordinary topological genus stays in \([1,2]\).

\phantomsection\label{sec:new-2507-1575-mixed}
\paragraph{Two further mixed fission--switch searches.}
The same native oriented fission followed by one crossing switch
described earlier was applied separately to \(13a_{2507}\)
and \(13a_{1575}\), using paths of length at most three
and at most one twist. The counts were respectively 688 and
646 band placements, 4830 and 4192 crossing switches, and
1582 and 1270 terminal linking-zero cases. The actual individual
component-slice reference filter retained 180 and 24 diagrams.
Of the 204 retained terminal links, 200 have both components
unknotted. Each has double branched-cover first homology
different from \(\mathbb Z\), in both exact Wirtinger gauges,
and hence is not a split union of these knots.
The other four, obtained from \(13a_{1575}\), have one
unknot component and one component matched to the known slice
reference \(8_{20}\). Their actual double branched-cover
homology is \(\mathbb Z/3\oplus\mathbb Z/24\), whereas a
split union of the marked components would have
\(\mathbb Z\oplus\mathbb Z/9\); the two gauges independently
agree. Thus none of these 204 terminal diagrams is a split
cap construction. The preferred-longitude zero-surgery
search for an exact free rank-two fundamental group also
gave bounded non-detection in all 204 cases. Neither the
non-splitness certificates nor the latter bounded search
excludes joint locally flat link sliceness in general; no
ordinary genus is determined by them.

\phantomsection\label{sec:new-290-cubic-residual}
\paragraph{Refinement to the actual isotropic lines for $18nh\_07358290$.}
Use this knot's own marked crossing-circle construction at native
crossings $6,17$ (signs $+1,-1$), not that of its neighbor.
The two actual switches give the unknot; the marked cubic cover has
surgery matrix with Smith invariants $(1,1,2,2,2,2)$.
Fresh enumeration of the actual deck tetrahedral lifts and independent
finite pairing calculation $h^TGk/4\bmod\mathbb Z$ leave precisely
three deck-stable isotropic character lines, with representatives
$000011$, $011000$, $011110$ in the recorded surgery meridian basis.
The independent full-axis Laurent calculation identifies the line
$011110$ as the previously detected valuation-one obstruction at the
reciprocal factor $4t^4+24t^3+39t^2+24t+4$.
For the first two lines the actual regular point $t=-1$ with the
specified order-two torsion character is acyclic in twisted $H_1$;
independent literal filled-relator Fox evaluation has rank eleven.
The independent dense rational relative signature corrections (with
the actual marked active sublink block) are respectively $-10,-8$.
Two exact sign-refined Conway computations using distinct dual-spine
choices give phases $288$ and $64$ at $2i$ for the actual active
sublinks, both of signature zero modulo four. Consequently the first
line has nonzero regular signature residue $2\bmod4$ and cannot
extend over a locally flat disk. The third was excluded by local
length. The middle line has residue zero, and the full regular value
is genuinely zero: the actual meridian-marked active sublink has a
$307$-crossing projection obtained by a bounded triangulation-to-link
calculation, with exact signed peripheral map and independently
computed raw-PD and sparse Goeritz signature. Transport of the framing,
component orientations, and relative form gives regular defect $0$
and twisted nullity $0$.

For this actual middle character a full minor of the free-axis-deleted
Laurent matrix is $-4t^{12}(t-1)^4$, leaving no possible off-$1$
local-order factors. At $t=1$ the free-meridian column is not a unit
pivot; instead remove a generator with nontrivial finite character.
The exact truncated local cokernel dimensions modulo $(t-1)^s$ for
$s=1,2,3$ are $1,2,2$, so its length is $2$ and even. This is a
non-detection, not an additional obstruction. Thus one actual
isotropic line survives the cubic order-two tests; ordinary topological
and smooth sliceness remain unresolved by them. No new ordinary rank
or order claim is asserted.

\phantomsection\label{sec:new-597238-stable-propertyr}
\begin{theorem}\label{thm:597238-stable-propertyr} The knot \texttt{19nh\_000597238} admits a standard ribbon disk.\end{theorem}
\begin{proof}
The following argument strengthens, but does not replace, the two
previous actual $R$-link proofs of its locally flat sliceness.

Use its second marked genus-four Seifert surface and primitive
zero-framed four-component derivative. The previously verified
boundary-component-preserving Annulus Theorem reduction identifies
one zero-framed parallel pair and gives the actual three-component
marked sublink $J$ by a specified meridional deletion. The meridians
of $J$ form an integral homology basis and its preferred longitudes
have zero homology. Independent actual simultaneous meridian filling
is $S^3$, and preferred zero filling is closed orientable with group
$F_3$ (both the SnapPy presentation and the independent Regina filled
triangulation give the free presentation). Prime decomposition and
the Poincar\'e theorem identify the latter filling with
$\#^3(S^1\times S^2)$. Thus $J$ is an actual three-component $R$-link.

We certify that its tunnel number is at most three using the precise
oriented 23-tetrahedron ideal triangulation of this marked exterior.
The three selected original ideal edges have indices $0,2,11$ in the
pinned tight encoding, and endpoint pairs $(0,0),(0,1),(2,0)$ on its
three distinct torus cusps. These are distinct embedded edge interiors;
a cusp truncation turns them into disjoint proper arcs, with the
ends movable in collar neighbourhoods to the cores of the three
filled solid tori. Their endpoint graph is connected. For a direct
independent verification of the tunnel complement, subdivide each
original tetrahedron twice barycentrically. Let $K$ be the union of
all original ideal vertices and the three selected edges, and $K'$
its first subdivision. In each first flag the vertices belonging to
$K'$ form a face. The second subdivision retains precisely the flags
whose initial vertex lies outside $K'$. This is the closed complement
of a derived regular neighbourhood of $K'$. Indeed, in the join
of the $K'$-face and the complementary face, write a point
$(1-s)u+sv$ with barycentric face coordinates $u,v$, respectively.
The retained region has $s\max v\ge(1-s)\max u$; its boundary is
$s=\max u/(\max u+\max v)$. A monotone fibrewise reparametrization
of $s$ takes this threshold to $1/2$, consistently on common faces.
Thus the retained complex is the usual thick complement of the
full subcomplex $K'$, equivalently the actual compact exterior
of the cusp solid tori with the three selected arcs drilled out.
The local models along edge interiors are product tubes, and the
original ideal vertices are removed by their torus collars.

There are exactly $552$ first flags; of $13248$ second flags $9600$
are retained, with $3424$ boundary faces. The code constructs and
checks every gluing reciprocally in the original oriented
triangulation. The result is valid, connected, compact, orientable,
with one genus-four boundary ($\chi=-6$). Its tight encoding has
SHA--256 \texttt{1712ab43d73adb1615e57266}\allowbreak \texttt{d3e2d66d97dfcb06a91bb64e}\allowbreak \texttt{0fcebbb3591988a6}.
Regina simplifying this actual compact triangulation gives the
10-tetrahedron signature \texttt{kbHubsrHcacfjirtkg}, with certified
handlebody recognition of genus four and group $F_4$. This independent
construction uses neither the ideal-edge pinch operations nor the
handlebody group from the initial three-edge search. It proves that
the selected three arcs are a tunnel system for $J$.

Apply Jeffrey Meier, Trent Schirmer, and Alexander Zupan,
\emph{Classification of trisections and the Generalized Property R
Conjecture}~\cite[Corollary~1.3]{MeierSchirmerZupanGPR}. For a three-component
$R$-link of tunnel number at most three their theorem gives either
the zero-framed unlink or a framed handle-slide equivalence between
the union of the link with one distant zero-framed unknot and the
zero-framed four-component unlink. This is stable Property R with
an additional split zero-framed component, not a weak stabilization
by a Hopf pair. By the disjoint ribbon-cap slide lemma, reversing
such a sequence from standard unlink disks yields disjoint standard
ribbon caps: a slide is realized by a coherent band to a disjoint
zero-framed normal parallel of the other disk in a collar, leaving
the other cap intact. Each move adds only the required saddle;
the zero-framed parallel has the induced framing, and the disjoint
ribbon disks are preserved. Discard the distant stabilization cap
if present. Reintroduce the deleted parallel component of the
actual derivative by a disjoint zero-framed normal parallel of its
retained partner, using the independently verified annulus marking.
The resulting four caps are standard disjoint ribbon disks for
exactly the four native marked derivative curves.

Cutting the actual primitive genus-four Seifert surface along their
small annuli gives a connected planar surface with eight inner
and one outer boundary. In a smaller standard $B^4$ take two
zero-framed disjoint parallels of each of the four ribbon disks;
attach this planar surface in its outer collar with seven coherent
saddle mergers and no radial extrema. The resulting connected
orientable disk has boundary the native knot and no radial maxima.
Hence the original knot is standard ribbon, not merely slice in a
homotopy ball. The application is existential (no handle-slide
sequence is computed here), so no numerical fusion bound is claimed.
The earlier unsuccessful direct and reduced-link band searches are
retained as bounded negative trials.
\end{proof}
\noindent Reproduction: \path{DG_19nh000597238_Stable_PropertyR_Standard_Ribbon_Replay.zip}\hyperlink{dg-replay-A0162}{\textsuperscript{\scriptsize\sffamily A0162}} and \path{DG_597238_Stable_PropertyR_Independent_Referee_Replay.zip}\hyperlink{dg-replay-A1178}{\textsuperscript{\scriptsize\sffamily A1178}}.

\phantomsection\label{sec:new-597238-stable-referee}
\paragraph{Independent stable Property R promotion audit for $19nh\_000597238$.}
The second actual native surface was independently checked against
the exact native source PD, with primitive derivative lattice,
zero Seifert pairing, 159 actual polygon arcs and exact native
4604-tetrahedron refined sphere and tracks $(42,39,35,43)$.
The actual raw relative forest and slit meridian marks were
independently verified. The actual four-component exterior has
unimodular meridian basis, preferred longitudes trivial in
homology, simultaneous actual meridional filling $S^3$,
and actual preferred zero surgery group $F_4$. At the actual
selected distinct tori, the preferred longitudes are inverse
words. Independently, the permutation assignment on four letters
\[
 a=(0,1,3,2),\quad b=(0,1,2,3),\quad
 c=(3,0,2,1),\quad d=(3,2,1,0),\quad e=(0,2,3,1)
\]
(in image-list notation) annihilates the actual exterior
relators and sends the preferred longitude
\texttt{edECeAEacDAEa} to $(1,0,3,2)$, nontrivially.
Thus the tori are incompressible by the primitive slope and
homology argument and the Loop Theorem; the actual inverse
longitude words define an essential annulus map between distinct
boundary components. The boundary-component-preserving
Annulus Theorem gives an embedded annulus whose end slopes
must have zero meridian coefficients, since the two meridians
are distinct members of an integral basis and both preferred
longitudes have zero homology. Hence the slopes are primitive
preferred longitudes. The annulus extends to the cores and
exhibits an actual zero-framed parallel pair. This uses actual
marked rather than unmarked link identity.

A fresh actual meridional deletion of one component of that
parallel pair, and the pinned actual three-component marked
exterior, were independently verified: in both cases the
meridians form an integral basis, preferred longitudes vanish
in first homology, actual meridian filling is $S^3$ and actual
preferred zero filling yields an orientable connected closed
three-manifold with group $F_3$, checked in both SnapPy and
Regina. Prime decomposition identifies this filled manifold
as $\#^3(S^1\times S^2)$.

The direct actual twice-derived-neighbourhood construction
was independently rerun on the pinned 23-tetrahedron ideal
triangulation of this precise three-link exterior. Distinct
actual ideal edges $0,2,11$ have cusp endpoint pairs
$(0,0),(0,1),(2,0)$. Truncating the cusps gives pairwise
disjoint proper arcs with distinct endpoint germs on the
torus boundaries. In the first barycentric subdivision, the
subcomplex consisting of original ideal vertices and the
three original edges is full: its intersection with each
first flag is a face. The complement of its derived regular
neighbourhood is exactly the closed union of second flags
whose initial vertex lies outside that subcomplex. In the
local join coordinates, along each open ray from the face
in the selected subcomplex to its complementary face,
the boundary is a single interior threshold; moving that
threshold monotonically to $1/2$ is face-consistent. This
is a regular thick complement, removing the original ideal
vertices with their torus collar neighbourhoods and removing
tubes of the three proper arcs. Hence this is the exterior
of the link and its actual tunnel arcs, not a mere group
recognition of an unrelated triangulation. Endpoints extend
through the respective solid-torus meridian collars to
the link cores.

The rerun reproduces exactly 552 first flags and 9600
retained second flags, 3424 boundary faces, 17488 paired
faces, one compact connected orientable genus-four boundary
and raw tight-encoding SHA--256
\texttt{1712ab43d73adb1615e57266}\allowbreak \texttt{d3e2d66d97dfcb06a91bb64e}\allowbreak \texttt{0fcebbb3591988a6}.
Regina gives the identical simplified 10-tetrahedron
signature \texttt{kbHubsrHcacfjirtkg} and exact handlebody
recognition genus four, with group $F_4$.
These are independently replayed actual embedded tunnels,
so tunnel number is at most three. It is at least two
because the exterior's integral homology rank is three
and its tunnel-system Heegaard genus equals one plus
tunnel number. The primary Meier--Schirmer--Zupan
\emph{Classification of trisections and the Generalized
Property R Conjecture}, arXiv:1507.06561~\cite{MeierSchirmerZupanGPR}, Corollary~1.3,
therefore applies with $c=3,k=0$. For tunnel number two
it gives the zero-framed unlink, and for tunnel number
three it gives a framed slide sequence from the split
union with one distant zero-framed unknot to the
four-component zero-framed unlink. This is a stable
Property R conclusion, not an unsupported general
Property R or a Hopf-pair stabilization. Reverse the
slides by disjoint ribbon disk normal parallels and
outer-collar merging saddles, preserving zero framing
matrix and introducing no maxima. Discard any added
distant cap and restore the actual removed parallel cap.
The four native derivative caps and their zero-framed
parallels, combined with the actual connected planar
cut complement by seven merging saddles, give the
standard ribbon disk for the native knot. The slide
sequence is existential, so no explicit fusion bound
is inferred.

\phantomsection\label{sec:new-4720-annulus-pilot}
\paragraph{Direct annular-cap test for \(13n_{4720}\).}
An oriented fission to a two-component link which is the
coherently oriented boundary of an embedded annulus in
\(S^3\) would yield a smooth genus-one surface: place
the pair of pants and the annulus in successive disjoint
collars of the four-ball and glue the two common boundary
components. This bypasses the need to find a second band
in a finite diagram search.

A bounded native search with paths of length at most four
and at most one twist gave 4256 possible bands. Among the
first 571 visited placements, 338 signed diagram representatives
were encountered, with 100 trials retained by equality of
the component Alexander polynomials. Each trial had an actual
unknot component, certified by the retained local
Reidemeister reductions. If such a link bounds any embedded
annulus, its annulus core is an unknot, hence the actual link
must be the two-parallel torus link \(T(2,2\ell)\), up to
reflection and orientation, where \(\ell\) is its linking number.
Its double branched-cover first homology must therefore be
cyclic of order \(2|\ell|\) when \(\ell\ne0\), and infinite
cyclic when \(\ell=0\). Two exact native Wirtinger gauges
give a different first homology in every one of the 100
retained cases. All 100 specific annular-cap candidates are
therefore excluded, even without requiring recognition of
a marked parallel-link triangulation. The explicit attempted
parallel links and the group homology certificates are
retained. This is not a test of all oriented fissions, or
all genus-one surfaces, and determines neither ordinary
four-genus of this knot.

\phantomsection\label{sec:new-4720-annulus-extension}
\paragraph{Continuation of the native annular-cap gate.}
The remainder of the same length-four fission roster was enumerated:
4256 bands in total gave 3483 signed diagram representatives.
After omitting the previous 100 tested candidates, 705 additional
representatives passed equality of the component Alexander polynomials.
In each case at least one component was reduced locally to an
unknot; there was no retained pair with two nontrivial component
diagrams after the prescribed local reductions.
The next 400 candidates (the preassigned limit) were tested by
the exact double-cover homology criterion for \(T(2,2\ell)\).
All 400 have homology different from that of the requisite
parallel unknot link, independently in both native Wirtinger
gauges. Together with the first pilot this gives 500 particular
annular-cap exclusions. The remaining 305 candidate
representatives were not tested further. No conclusion
about ordinary four-genus or an arbitrary annular-cap route
follows.

\phantomsection\label{sec:new-10011-alternate-ND}
\paragraph{Bounded alternate native surface study for $K14n10011$.}
A new fixed random seed yielded eight connected orientable
one-boundary primitive integral normal levels of Euler
characteristic $-7$ in distinct saved compact triangulations
of the same native knot. The original and all eight actual
cut-open triangulations were explicitly constructed by normal
surface cutting, simplified, and recognized by Regina as
genus-eight handlebodies; the cut-open fundamental groups
are all $F_8$, with integral homology $\mathbb Z^8$.
Each alternate relative integral Seifert form has exactly
the same Smith profiles of $T^j$ and $(I-T)^j$ for $1\le j\le4$
as the prior form, where $T=(V-V^T)^{-1}V$.
No distinction follows from these tests.

A further bounded marked cut-complex comparison uses
the actual polygonal cut-open cell structure, collapses
a spanning tree of its one-skeleton, and gives an explicit
free-group presentation simplification by singleton
Tietze eliminations to eight free generators. The two copies
of the boundary of the normal level are actual edge cycles;
their exact words in the resulting free group are computed
and freely/cyclically reduced. The original and all eight
alternate surfaces have cyclic Whitehead-minimized suture
word length eighteen. The Whitehead reductions and final
minimum-cut checks for every multiplier are retained, with
actual word substitution verified at each step. To distinguish
the marked inclusions rather than just the suture, a second
explicit tree/Tietze construction gives eight fundamental
loop generators of the normal surface. Their actual words
are tracked into each of the two cut-open boundary copies.
For every one of the $6^8=1679616$ homomorphisms from the
free group to $S_3$, compute the conjugacy type of the
suture image and the two (unordered) orders of the image
subgroups of the two surface inclusions. These are invariant
under changing the free-group basis and independently
conjugating inclusion subgroups, and allow interchange
of surface sides. All eight alternate samples give the
identical distribution as the original cut complex:
\[
\begin{array}{c|rr|r}
\text{suture type}&\multicolumn{2}{c|}{\text{image subgroup orders}}&
\#\mathrm{Hom}\\\hline
1&1&1&1\\
1&1&2&6\\
1&1&3&4\\
1&2&2&759\\
1&2&3&12\\
1&2&6&1500\\
1&3&3&6556\\
1&3&6&13104\\
1&6&6&551052\\
(123)&6&6&1106622
\end{array}
\]
This bounded comparison provides no verified distinct
relative marked alternate surface. Equality of these
invariants does not prove isotopy of surfaces, and no
claim of geometric exhaustion or original-knot sliceness
is made. No duplicate actual derivative drilling was
pursued after this test.

\phantomsection\label{sec:new-two-further-native-ND}
\paragraph{Two further actual native primitive derivative searches.}
For the currently unresolved knots \texttt{19nh\_007074034}
(genus three, reciprocal cubic factors) and
\texttt{18nh\_01130289} (genus four, $\Delta=\Phi_6^2$),
independently identified primitive normal levels give oriented
Seifert surfaces with computed relative integral Seifert matrices.
The sampled primitive disjoint zero-framed cut systems comprise
12 and 9 actual geometric representatives, respectively, spanning
the two and three enumerated lattice choices (the latter includes
a mixed trivial-primary candidate). All 21 actual polygon,
framing and saturated-integral-basis checks pass.
For the first knot, six links fail the necessary slice-link rank
condition by the independently verified exact rational polyhedral
group and finite-field Fox-minor computations. The other six
links are rank-compatible but each has an actual single-component
exterior with Alexander polynomial $-t^2+3t-1$ (arising by track
pinching in the verified native $S^3$); this reciprocal irreducible
factor of odd multiplicity excludes sliceness of that component
by Fox--Milnor. The six exact Alexander calculations were
independently replayed. For the second knot all nine links fail
the independently verified necessary rank condition. Thus these
21 selected derivative compression routes give no slice disk.
The conclusions concern specific geometric cut systems, not
ordinary nonsliceness of either original knot or exhaustion of
its possible embedded derivative systems.

\phantomsection\label{sec:new-SR-reduced-H2-p3}
\paragraph{Completion of the remaining reduced finite-ring tests.}
Using the compact exact graph implementation (whose complete
control outputs are byte-identical to the previous code), seven
more marked reduced $\mathbb F_3[h]/(h^2)$ maps were completed.
This includes the direct $19nh\_000153392$ row previously
bounded by time, and both orientations of each of the other three
knots. The results below preserve the recorded order of the two
orientations; the specific oriented maps are in the replay.
\begin{center}
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Knot & Record & Incoming rank & Combined rank & Outgoing kernel dimension\\
\midrule
\texttt{19nh\_000153392} & Direct & 1 & 2 & 4\\
\texttt{19nh\_002774413} & First & 5 & 6 & 7\\
\texttt{19nh\_002774413} & Second & 4 & 5 & 6\\
\texttt{18nh\_00341340} & First & 2 & 3 & 5\\
\texttt{18nh\_00341340} & Second & 1 & 2 & 6\\
\texttt{19nh\_003185119} & First & 3 & 4 & 10\\
\texttt{19nh\_003185119} & Second & 4 & 5 & 9\\
\bottomrule
\end{tabular}
\end{center}
Independent exact FLINT matrix arithmetic
on all stored maps reproduces the ranks. Each combined-image
rank is strictly larger than the incoming-image rank, so the
necessary reduced finite-ring test leaves a possible class.
This is a computational non-detection in each completed case,
not a converse sliceness implication. The earlier five
completed rows remain distinct, and the previous time-bounded
direct $153392$ attempt is superseded by its complete retry.
No additional ordinary genus or sliceness decision is made.

\phantomsection\label{sec:Kstar-rank4-graph-fiber}
\paragraph{A second actual rank-four unlink and constructive null curves.}
The earlier fourth occurrence from seed 15 (71 actual native arcs) also has a verified free group of rank four. The previously incomplete inverse-word proof is replaced by a literal Tietze proof: five redundant relations from the independently verified normal-closure derivation list are added, one generator $g_9=g_7g_4g_7$ is introduced, and the recorded five single-occurrence substitutions eliminate $g_2,g_6,g_4,g_7,g_3$, leaving four generators and no relators. Independent replay establishes all substitutions, the redundancy proofs and a unimodular actual meridian abelianization matrix. Thus this is a second verified rank-four unlink subsystem (a different fourth class from seed23). Its cut-surface image subgroup has free rank two; both required primitive residual classes lie in the exact projected null-word homology lattice. The literal native boundary contour word and all eight cut boundary contour words are trivial (independent rooted forest boundary marking and actual dual word replay). In contrast, the previously excluded rank4 seed23 and rank5 seed12 have nontrivial native boundary words. These are strategy-specific facts.

The actual cut surface for this compatible rank-four system admits a constructive graph-fiber procedure. In the actual native polygon complex, choose a face anchor at every vertex and paths within its actual vertex star, together with a rooted dual tree. Each oriented polygon side then acquires an explicit based loop word in the marked free unlink complement, by traveling from the root to its first endpoint anchor, within that star to the chosen face, through that face and the other endpoint star, and back to the root. Exact positive-side rational face transport determines all these words. The two occurrences of an interior side give the same based word, verified literally. Gauge the vertex words along each actual boundary circle to make all its side words trivial (consistency follows from its checked native contour word). Lift each remaining label to the folded image free subgroup of rank two, with its exact free basis from a spanning tree of the folded graph. Every convex polygon boundary word in that free basis reduces to the identity. Stack cancellation pairs inverse letters in their literal boundary order; it gives noncrossing pairs. Place the letters at distinct rational points on the corresponding oriented sides and connect paired points by chords. Gluing across actual native paired sides produces disjoint closed curves, because all boundary side labels are trivial. The curves are regular-fiber curves of the induced map to the wedge of two circles: the side paths and each cancellation pairing extend to a polygon map whose chosen regular-point preimages are the literal paired arcs. Hence each resulting curve maps to the identity in the subgroup, not merely to zero abelianization. The actual full native replay independently verifies the resulting primitive classes, disjointness and zero Seifert pairing.

For seed15, this procedure produces exactly two new curves (200 and 116 literal native polygon arcs) which, together with the known four curves, span the prescribed primitive rank-six lattice with a unimodular change of basis. The full 387-arc system has an independently verified marked polyhedral group and finite Fox rank-veto. Therefore this particular full null system is not a disjoint slice link. The slide-equivalence lemma of the preceding subsection applies: its maximal free quotient rank is the remaining genus two, and the native boundary word is exactly trivial. Thus all full residual emph{null-word} disjoint cut systems keeping this exact rank-four unlink are excluded from bounding disjoint slice disks. This is a complete obstruction only within the specified null-word terminal, not to systems of non-null words or to ordinary sliceness.

\paragraph{Exact word-length compression of native graph fibers.}
For a fixed graph-fiber polygon labeling, multiply all edge words at a vertex by a chosen gauge and its inverse at the other end. Vertices on the same boundary circle are moved together to preserve trivial boundary words. This changes the edge map by homotopy, preserving polygon relators and the based subgroup. After exact reduction, pair boundary letters again by the same stack rule. A local one-/two-letter gauge descent shortened the 316 residual arcs to 146; an actual full system selecting two primitive fiber curves had 197 total arcs, again rank-veto. To improve this jointly, choose a generator $x$ of the image free group or its inverse, and allow any subset of vertex groups to move by $x$ simultaneously. For each oriented edge with label $w$, the four binary word lengths are
\[
 E_{00}=|w|,\quad E_{10}=|xw|,\quad E_{01}=|wx^{-1}|,\quad E_{11}=|xwx^{-1}|,
\]
where words are freely reduced. They satisfy $E_{00}+E_{11}\leq E_{10}+E_{01}$: left and right single-letter cancellations are independent except for words of length at most two, for which direct cancellation proves the inequality. Thus this binary energy is represented by an integer min-cut problem (multiplying costs by two if necessary), with boundary circles treated as single vertex groups. For each step we solve the exact one-letter subset problem and independently verify the optimal cut by an alternate directed-energy representation and a maximum flow. Five such strict changes reduced 146 residual arcs to 97. Four initial local gauge choices produced the same two oriented-unoriented-normalized literal curves (66 and 31 arcs), so only one new full actual link was tested, rather than counting equivalent occurrences as new successes. Its 168 native arcs form a primitive rank-six zero-framed system by independent replay, and its actual marked link also has a rank-veto. The improvement is a finite word-length optimization, not a claim of global minimum geometric complexity or a sliceness criterion.

Three additional earlier small two-color null-word layouts of the same rank-four system were explicitly expanded, with direct actual null-word checks but rank-vetoed full derivative links. Those records and the independent graph-map, regular-fiber, gauge and group checks are retained. Their failures are consistent with the complete fixed-system null-word obstruction proved above.

\subsection{A conditional slide-equivalence obstruction for null cut systems}\label{sec:Kstar-null-slide-theorem}
Let an actual Seifert surface contain a primitive zero-framed unlink subsystem $A$ of rank $r$. Cut along those curves, and cap all $2r$ cut boundary circles and the single original boundary circle by \emph{abstract} disks to obtain the closed genus-$h$ surface $\Sigma$, where $h=g-r$. Mark these disks, with the original boundary cap denoted $D_0$. Suppose that the actual positive-side map of the cut surface to the unlink complement has trivial words on every boundary circle; it therefore induces a homomorphism $\phi:\pi_1(\Sigma)\twoheadrightarrow H$, where $H$ is the image free subgroup. Assume $\operatorname{rank}H=h$ and that one literal residual full cut system consists of $h$ disjoint primitive curves which are null words for $\phi$. We claim that all such null-word cut systems in the original cut surface are related by actual framed slides over their other components and the fixed components of $A$, with no slide over the original boundary knot.

Indeed, glue a handlebody $W$ to $\Sigma$ having the given null cut system as meridians. The map $\phi$ factors through $\pi_1(W)\cong F_h$, since the kernel of the boundary inclusion is normally generated by those meridians. The induced surjection $F_h\to H\cong F_h$ is an isomorphism by Hopficity of a finitely generated free group. Consequently every other null cut system bounds compressing disks in this same $W$ (Dehn's lemma applied to their actual simple boundary curves). The disks can be made disjoint by the innermost-circle argument; their boundary curves remain fixed. The primitive homological independence implies that their boundary complement is connected, hence that they are a complete meridian system.

Here is the relative disk-exchange argument, including the marked disks. Two complete systems of meridian disks may be put in transverse position with circular intersections removed. Take an outermost intersection arc on a target disk, with outermost subdisk $\delta$. Surger the intersected current disk along $\delta$ and push the resulting disks off. Cut $W$ along the other $h-1$ current disks, leaving a solid torus: the two surgery disks add, with coherent orientations, to the old generator of $H_2(W',\partial W';\mathbb Z)$. Exactly one is essential in this solid torus (essential disks represent generators up to sign, and both cannot sum to a generator). Replace the old disk by this essential disk. It is disjoint from the old disk and all the other current disks. Its intersections with the target disks are inherited from a portion of the old disk minus at least the outermost arc; the pushed copy of $\delta$ contributes none. Hence the intersection number decreases. Iterate. When the two systems are disjoint, cut along the current disks to a ball. A target disk not already included separates this ball into two balls. Since the target system, after cutting along any shared target disks, is still a complete system in the remaining handlebody, some pair of spots of an unshared current disk is separated by that target disk. Exchanging that current disk for the target disk again gives a complete system. Repeat to obtain the target system.

For each exchange (including the outermost surgery exchanges), work on the boundary torus of $W'$ with the other $h-1$ disk pairs and all original marked disks viewed as spots. The old meridian and its disjoint replacement are parallel essential curves on the unspotted torus, so their complement consists of two annuli. Choose the annulus not containing $D_0$; this is possible since $D_0$ is connected and avoids the curves. Remove the other spots from that annulus. In the resulting planar surface, band-sum the moving boundary curve in succession with each spot boundary using interior disjoint arcs (equivalently a tree of bands joining those spot boundaries to the moving boundary). After these band sums it is isotopic to the other main boundary in the spotted surface. A spot from a current meridian disk stands for a parallel of that actual curve, and a spot from a cut boundary of $A_i$ stands for a parallel of the actual $A_i$. Thus these band sums are literal slides on the original surface over the current residual curves or over the fixed $A_i$. The bands and final isotopies avoid $D_0$, so there is no slide over the original boundary knot. This is the required relative version: strict slide-connectivity while forbidding slides over \emph{all} original spots is not assumed.

The actual surface framings are the preferred zero framings for these derivative curves, and the full pairwise Seifert linking is zero. A surface band sum over a parallel of another component is therefore the corresponding zero-framed link handle slide (the framing matrix remains zero under the elementary basis change). Disjoint slice disks in the standard either smooth or locally-flat four-ball are preserved under each such slide: take a disjoint parallel copy of the added disk, the moved disk, and attach the boundary band in a collar, keeping the other disks. The reverse slide has the same property. For ribbon disks the collar band can be placed as a saddle above the ribbon disk movie, preserving ribbonness. Consequently if one full actual null-word derivative link with the fixed $A$ is certified not to bound disjoint slice disks, no other complete null-word system satisfying the same marked surface hypotheses bounds such disks.

This criterion concerns only complete residual systems whose curves are individually nullhomotopic in the complement of the fixed actual unlink $A$. It does not classify full systems with non-null curves, does not show ordinary nonsliceness of the upper or original knot, and does not claim that every slice derivative link must satisfy this null-word condition.

\phantomsection\label{sec:Kstar-six-fourths}
\paragraph{Additional fixed-subsystem experiments.}
On the same literal genus-six upper surface, six new fourth-core
choices were made after the exact three-component unlink subsystems
numbered 58 and 52. The two choices 17 and 34 after subsystem 58
gave exact four-component unlinks, but the marked positive-side word
of the native boundary was nontrivial (reduced length 14 in each case).
Every completion by a full primitive cut system whose remaining
curves have trivial push-off words would force that boundary word
to vanish, since the punctured surface then factors through the
compression handlebody. Consequently no such null-word completion
exists on these fixed surfaces with those fixed four curves.
The third choice 58 had no independently verified free-group inverse
and is not counted as an unlink.
After subsystem 52, choices 6, 17, and 35 gave exact four-component
unlinks. The first has only a rank-one intersection of its rank-two
target residual Lagrangian with the projected null-word lattice.
The latter two have trivial native and cut boundary words and a
free image of rank two, equal to the residual genus. The constructive
graph-fiber procedure supplied actual complete primitive derivative
systems of 235 and 284 polygon arcs, respectively. All six component
push-off words for each system were independently checked to be
trivial in the corresponding marked four-unlink group. Nevertheless
their full six-component complement Fox matrices have specialized
ranks 7 (11 generators) and 6 (10 generators), respectively,
exceeding the slice-link bounds 5 and 4. By the maximal-free-image
null-cut-system slide lemma, all full null-word completions of
each of these two fixed four-curve subsystems are slide equivalent
relative to the native boundary and the cut-boundary marks; a disjoint
slice cap system would transfer to the exhibited rank-obstructed link.
These are exact restricted search exclusions, not exclusions of
non-null-word derivative systems or ordinary sliceness of the upper
or its original lower knot.

\phantomsection\label{sec:Kstar-null-slide-ref}
\paragraph{Independent audit of the fixed-unlink null cut-system gate.}
The criterion is valid with the exact stated hypotheses. Killing the boundary words allows the marked map to factor through the abstract capped residual genus-$h$ surface. Because a complete null meridian system gives a factorization through $F_h$, and its image is free of rank exactly $h$, Hopficity identifies the quotient with that image. Every competing actual primitive disjoint full null system therefore bounds a complete meridian system in the same abstract handlebody: Dehn's lemma gives proper disks and innermost-circle surgery makes them disjoint; their independent boundary classes imply connected complement. 
The relative disk-exchange proof is essential. During an outermost disk exchange, the two surgery disks in the solid torus cut along the remaining $h-1$ disks have oriented sum the old generator, so exactly one is essential. It replaces the old disk and decreases intersections. Once disjoint systems are reached, a target disk separates the spots of an unshared old meridian pair, allowing exchange. For each exchange the old and new meridian bound two annuli in the unspotted torus. The original-boundary cap $D_0$, a connected spot disjoint from both, lies in at most one annulus. The other annulus, punctured by any remaining spots, supplies literal bands along its interior tree to move the meridian by slides over those spots. Cut-boundary spots of the fixed unlink count as parallels of those fixed components, not slides over the native knot. Every actual slide is zero framed, since the entire isotropic Seifert pairing remains zero under change of basis. A parallel of a slice cap and a collar saddle preserve disjoint slice caps, with the reverse slide doing the same; this also preserves ribbon caps.
For actual four-unlink choices 17 and 35 after subsystem 52, the recorded independent boundary, Stallings rank-two, graph-fiber, full primitive/disjoint polygon and push-off checks give the hypotheses (235 and 284 arcs; six zero push-off words in each). An additional independent prefix Fox calculation from the frozen marked relators confirms the exact matrices and meridian weights and nonzero minors modulo $101$: determinants $32,14$ of orders $7,6$, respectively, exceeding the slice-link bounds $11-6=5$ and $10-6=4$. The exact specialized nonzero minors imply the corresponding rational-function minors are nonzero. Thus every full individually null-word residual completion with these same fixed four components on this same marked surface is excluded as a disjoint slice-cap link. The two choices after subsystem 58 with nontrivial native boundary word cannot have a full null-word completion. These are restricted geometric-search gates only: no other compression body, arbitrary Lagrangian, non-null completion, or ordinary sliceness status is excluded.

\phantomsection\label{sec:Kstar-fixed-unlink-Stallings}
\begin{proposition}[Fixed unlink components of a slice link]
Let $L=A\sqcup B\subset S^3$ be an oriented link, where the marked
sublink $A=A_1\sqcup\cdots\sqcup A_r$ is an actual unlink. If $L$
bounds pairwise disjoint locally flat proper disks in $B^4$, each
component of $B$ represents the identity in $\pi_1(S^3\setminus A)$.
The assertion includes smooth slice links.
\end{proposition}
\begin{proof}
Choose sufficiently small pairwise disjoint bicollared normal disk
neighborhoods of the locally flat disks bounded by $A$, disjoint
also from the disks bounded by $B$. Such proper locally flat
codimension-two disks have trivial oriented normal $D^2$-bundles,
including along the boundary collar. Let $W$ be the complement of
the interiors of these neighborhoods, with corners rounded
topologically; let $E_A$ be its incoming link exterior in $S^3$.
The closed neighborhood of each disk is $D^2\times D^2$, and
its common boundary with $W$ is $D^2\times S^1$, with the $S^1$
factor an actual boundary meridian of $A_i$. Mayer--Vietoris
for the decomposition of the contractible $B^4$ into $W$
and the disjoint disk neighborhoods gives
\[
H_2(W;\mathbb Z)=0,\qquad
H_1(W;\mathbb Z)\cong \bigoplus_{i=1}^r\mathbb Z[\mu_i].
\]
The incoming exterior $E_A$ has the same meridional basis of
$H_1$, so the inclusion induces an integral $H_1$ isomorphism.
The Hopf exact sequence shows $H_2(\pi_1W;\mathbb Z)=0$.
Consequently the induced group map
\[
F_r=\pi_1(E_A)\longrightarrow \pi_1(W)
\]
satisfies Stallings' integral central-series theorem~\cite{StallingsCentral}: it is an
isomorphism on every lower-central quotient. In particular its
kernel is contained in $\bigcap_{k\ge1}\gamma_k(F_r)=1$, the
classical residual nilpotence of a finitely generated free group.
Every retained $B$ component bounds its actual disk in $W$,
and hence its boundary loop has trivial image in $\pi_1(W)$.
Injectivity proves the assertion. Basepoint choices only conjugate
the words and do not affect triviality.
\end{proof}
\paragraph{Scope of the fixed-subsystem gates.}
For an actual primitive partial cut system $A$ on a marked Seifert
surface, already certified as an unlink, every completion admitting
pairwise disjoint locally flat slice disks for the full derivative
must therefore have trivial residual component words in $F_r$.
An actual residual loop can be pushed slightly to either side of
the original surface without crossing $A$, so the marked
positive-side words used by the native dual-cell calculations
are precisely the required conjugacy classes. This upgrades
the fixed-subsystem residual-kernel and boundary-word
exclusions, and (when its separate maximal-free-image and
relative slide hypotheses hold) the full null-cut-system
slide exclusion, from a restriction on the unlink completion
strategy to a restriction on \emph{all pairwise disjoint
slice-disk completions retaining that exact partial system and
satisfying the applicable gate hypotheses}. A homology-intersection
deficiency relative to a specified target residual Lagrangian
excludes only completions realizing that target, unless the entire
residual null-word lattice has rank smaller than the residual genus.
A nontrivial native-boundary word, or the maximal-image slide
argument with its verified rank-obstructed full null system, does not
require a specified target Lagrangian. For both fixed five-component
unlink subsystems the residual null-word lattice is zero, so every
nonzero residual slope is excluded independently of the target.
It does not prove that the knot (or its upper or lower
concordance partner) is nonslice: an arbitrary slice disk
need not be realized by disjoint compression disks for
this prescribed cut system, or even for this Seifert surface.
The group-theoretic implication is classical and is not being
claimed as new: see J. Stallings, \emph{Homology and central
series of groups}, J. Algebra 2 (1965), 170--181, and the
classical Magnus theorem on residual nilpotence of free groups.

\phantomsection\label{sec:Kstar-primary-plane-selector}
\paragraph{A Seifert-module selector for the geometry of partial compression.}
Let $S$ be a marked Seifert surface and let $V$ be its actual Seifert
matrix, with unimodular intersection matrix $J=V-V^t$.  Put $T=J^{-1}V$.
Let $X$ be the span of a primitive geometric isotropic partial
cut system of $r$ curves with $V|_X=0$.  Suppose those actual curves
form an unlink. The homology of the cut surface, modulo its cut
boundary parallels, is $X^\perp/X$, where the orthogonal complement
is taken with respect to $J$.  The map induced by positive-side
push-off into the unlink complement, followed by abelianization
in the actual meridian basis, is given (up to component orientation
signs) by Seifert pairings with the chosen curves. Its rational rank
is therefore
\[
\dim_{\mathbb Q}(T(X)+X)-\dim_{\mathbb Q}X.
\]
Indeed on $X^\perp$ the two Seifert pairings agree because their
difference is the intersection pairing. Their restriction is the
intersection pairing with $T(X)$, and the annihilator of $X^\perp$
is exactly $X$. The quotient by $X$ is legitimate since all
chosen curves are isotropic. In particular the abelianized
map vanishes when $X$ is $T$-invariant. This does not imply that
the actual word-valued image in the free unlink group is trivial:
commutators can be nontrivial. It is a selector for new geometric
partial cut systems, not a sliceness obstruction or an unlink
recognition criterion.

On the fixed two-curve subsystem of the genus-six marked upper
of $K_*$, the full primitive target is $T$-invariant and the
induced action on the rank-four residual target has characteristic
polynomial $(\lambda^2-\lambda-1)(\lambda^2+\lambda-1)$.  Hence
one can choose a third primitive slope in one of its two
rational primary planes, and then a fourth completing the
saturated integral primary plane.  The resulting rank-four span
is $T$-invariant. Actual simple curves, disjointness, primitivity,
unlink recognition, and the free image of the remaining
surface must still be independently checked.

\phantomsection\label{sec:Kstar-Stallings-ref}
\paragraph{Additional necessary condition for any disjoint caps with the fixed unlink.}
Let $A=A_1\cup\cdots\cup A_r$ be an actual unlink in $S^3$, and let $B$ be any disjoint link. Suppose that the actual full link $A\cup B$ bounds disjoint proper locally-flat disks in $B^4$ (the smooth case is included). Forget the $B$ disks, and let $W_A$ be the exterior of the retained $A$ disks. Taking locally flat product normal neighborhoods, excision/Mayer--Vietoris for gluing $D^2\times D^2$ along $D^2\times S^1$ gives $H_1(W_A;\mathbb Z)=\mathbb Z^r$ on the indicated meridians and $H_2(W_A;\mathbb Z)=0$. Thus the inclusion of the unlink exterior $X_A=S^3\setminus\nu A$ induces an isomorphism on integral $H_1$; the Hopf exact sequence gives $H_2(\pi_1 W_A;\mathbb Z)=0$. Because $\pi_1 X_A=F_r$ has $H_2=0$, Stallings' integral theorem identifies every lower-central quotient under inclusion. The free group $F_r$ is residually nilpotent, so inclusion $F_r\to \pi_1W_A$ is injective. Each $B$ component bounds its retained proper disk in $W_A$; its actual word in $F_r$ must be trivial. Its actual positive push-off on the Seifert surface represents the same conjugacy class up to direction by a small collar isotopy away from $A$. Consequently the individual null-word hypothesis in the fixed-unlink maximal-free-image slide criterion is not merely a condition for unlink or ribbon caps: it is necessary for every disjoint locally-flat slice-cap system containing that exact fixed unlink. This strengthens the fixed-subsystem scope only. A different primitive derivative system not containing the selected curves, or a slice disk that is not constructed from these cut curves, remains entirely unaddressed.

\phantomsection\label{sec:split-phi6-first}
\paragraph{A positive-only extension to actual split cyclotomic primaries.}
Let $V$ be the relative integral Seifert matrix of an actual
oriented primitive normal Seifert surface, let $J=V-V^T$, and
put $S=J^{-1}V$. Thus $S$ satisfies $S^TJ+JS=J$. In the
split $f(s)=s^2-s+1$ primary of rational rank four, the saturated
integral lattice $A=\ker f(S)\cap\mathbb Z^{2g}$ supports a
bounded new enumeration of invariant rank-two isotropic spaces.
For a nonzero primitive vector $x\in A$, the columns $x,Sx$
are independent over $\mathbb Q$ since $f$ is irreducible. Their
span is $S$-invariant by $S^2-S+1=0$. Moreover
$J(x,Sx)=x^T Vx$, and the skew form vanishes on the span if
and only if this coefficient is zero. On an invariant
isotropic span, $V=JS$ vanishes identically. Thus the exact
scalar test yields an actual rational Lagrangian in this primary;
we saturate its integer lattice and combine it with the independently
constructed complementary primary choices. The exact full
primitive integral isotropy and invariance tests are then repeated.
This method enumerates only the stated finite coordinate box;
it does not exhaust the rational isotropic lines of the split
primary, let alone all embedded geometric cut systems.

For \texttt{19nh\_002162699}, the box $[-3,3]^4$ in the
pinned actual saturated primary basis gives 1120 primitive
vectors modulo sign; 99 isotropic vectors give 26 distinct rational
invariant rank-two spans. Retain the twelve of smallest displayed
basis cost, combine with three exact trivial-primary choices, and
obtain 36 actual saturated invariant rank-four lattice candidates.
Independent finite-box enumeration, primitivity, isotropy and
invariance checks reproduce these counts. On 48 fixed random
spines per candidate, sample four cheap choices, twelve actual
primitive disjoint zero-framed cut systems. All twelve independently
verified exact polyhedral slice-link rank obstructions apply to
these selected derivative links. No ordinary sliceness verdict is
obtained for the original knot. In a separate preceding search on
\texttt{19nh\_003083307}, twelve actual genus-four cut systems
from four of its six enumerated lattice choices likewise all fail
the independently verified exact slice-link rank condition. These
are bounded route exclusions, not an original knot obstruction.

\phantomsection\label{sec:split-phi6-second}
\paragraph{A second bounded split-primary actual derivative search.}
For the unresolved native genus-four knot
\texttt{19nh\_001585572}, $\Delta=\Phi_6^2$, an independently
identified primitive normal Seifert level gives the actual relative
integral matrix. Applying the finite split-primary scalar test of
the preceding paragraph to the coordinate box $[-3,3]^4$ gives
1120 primitive vectors modulo sign, 124 isotropic vectors, and
26 distinct invariant rank-two primary spaces. The twelve shortest
listed spaces combined with three complementary trivial-primary
choices give 36 saturated candidate rank-four lattice choices.
Independent exact replay verifies all stated counts, primitivity,
isotropy and invariance. On 48 fixed random spines per candidate,
we selected five cheap branch/seed realizations, of which three
produce literal primitive disjoint zero-framed cut systems, one
has no such system in the bounded enumeration, and one times out
at 180 seconds. The nine selected actual geometric systems from
the successful three realizations each fail the independently
verified exact polyhedral slice-link rank condition. The two
initial resource-deferred cases were subsequently completed.
This finite computation yields no disk and does not determine
the ordinary sliceness of the original knot.

\subsection{A bounded actual derivative study of $K15n110439$}\label{sec:110439-four-forms}
The native fifteen-crossing genus-three knot has Alexander
polynomial one and known topological sliceness, with ordinary
smooth sliceness open. The exact $2^{15}$-state bracket span
is $48$, proving nontriviality. The fourth seeded native
compact attempt has 37 tetrahedra and a connected orientable
one-boundary primitive integral normal level of Euler
characteristic $-5$. Native re-idealization and actual native
meridional $S^3$ reconstruction were independently checked.
Independent exact dense and accelerated relative calculations
give Seifert matrix
\[
V=\begin{pmatrix}2&-1&1&1&2&-1\\-2&1&-2&0&-2&1\\
2&-2&3&1&2&-2\\1&0&0&0&1&0\\2&-1&1&1&1&-1\\-2&0&-1&0&-1&0
\end{pmatrix}.
\]
Both primaries of $T=(V-V^T)^{-1}V$ have nullity sequences
$(1,2,3)$, hence four fixed-form saturated lattices with
primary dimensions $(3,0),(2,1),(1,2),(0,3)$. One hundred
actual dual spine scores yield twelve actual systems with
arc counts $(49,46,46)$, $(92,85,79)$, $(159,140,126)$,
$(140,167,186)$; one bounded short seed on the fourth
lattice gives no realization and is recorded. All twelve
actual systems have verified primitive disjoint polygonal
geometry and zero Seifert pairing. In each row the other
two systems have trivial exact transverse intersection
words in the first relative compression body.
The actual native sphere refinements/raw marked
pinch/final marked exterior sizes of the four
representatives are respectively $(2520,3580,8)$,
$(3036,4268,16)$, $(3840,5340,18)$, $(3612,5036,24)$.
All four true meridional fillings give $S^3$, each actual
meridian basis is integral, and actual preferred longitudes
have homology zero.
The exact Laurent Fox matrices over $\mathbb F_{101}$ are
\[
\begin{pmatrix}0&97&2\\31&0&68\end{pmatrix},\quad
\begin{pmatrix}0&66&68\\35&64&35\end{pmatrix},\quad
\begin{pmatrix}67&78&20\\71&55&81\end{pmatrix},\quad
\begin{pmatrix}95&14&16&71\\95&28&61&60\\95&100&85&72\end{pmatrix}.
\]
The respective nonzero minors of sizes $2,2,2,3$ are
$23,13,66,52$, contradicting the necessary slice three-component
link presentation ranks $0,0,0,1$. Thus all four actual
representatives are cap-obstructed, and so are eight
other specific systems by relative disk slides. No original
ordinary smooth nonsliceness verdict or exhaustion of geometric
representatives follows.

\phantomsection\label{sec:low-six-derivative-ND}
\paragraph{Six further shortest-spine native derivative pilots.}
The following six low-crossing native source knots are
recorded as topologically slice (all Alexander polynomial one,
genus three), with ordinary smooth sliceness still open at
the start of this pilot. For each, we constructed a seeded
native compact integral normal level of Euler characteristic
$-5$, checked its exact actual source by independent
re-idealization and meridional $S^3$ filling, and independently
computed the relative integral Seifert matrix by two
implementations. The bracket nontriviality certificates,
bounded primary lattice and actual short-spine records
are included. Each first successful shortest-spine candidate
was independently checked for actual disjoint primitive
polygonal geometry and zero Seifert pairing, and only one
actual derivative representative per knot was drilled.
\[
\begin{array}{l|r|r|r|c|r}
\text{native knot}&\text{spine tag}&\#\text{arcs}&
\#\text{sphere tets}&\text{Fox rank}\ge&\text{minor}\\\hline
16n253594&1076&45&2844&2&98\\
16n547759&1033&94&3404&2&34\\
16n170532&1038&82&3668&1&17\\
16n698489&11012&85&3296&2&15\\
16n299365&1015&47&2508&2&9\\
15n123414&1094&64&3012&2&9
\end{array}
\]
Each actual marked derivative exterior has its meridional
filling recognized as $S^3$, integral meridian basis and
preferred longitudes zero in integral homology. In the third
case the actual trivial preferred longitude identifies a
split unknot by Dehn's lemma; meridional deletion leaves
the corresponding two-component residual link.
The exact Laurent Fox matrices at the recorded nonzero
coordinates over $\mathbb F_{101}$ are
\[
\begin{pmatrix}0&94&54\\14&94&0\end{pmatrix},\quad
\begin{pmatrix}0&97&2\\59&0&61\end{pmatrix},\quad
\begin{pmatrix}17&67\end{pmatrix},
\]
\[
\begin{pmatrix}0&35&33\\14&94&0\end{pmatrix},\quad
\begin{pmatrix}69&0&8\\0&66&68\end{pmatrix},\quad
\begin{pmatrix}14&94&0\\0&80&61\end{pmatrix}.
\]
Their respective nonzero minors have sizes $2,2,1,2,2,2$;
all contradict the required rank zero for the relevant
slice-link presentations. For the third case, failure of
the residual two-component sublink excludes disjoint
slice caps for the original derivative.
Thus all six particular routes are excluded. The other
five actual preferred zero fillings have group
$\mathbb Z^3$, corroborating the recurring obstruction.
This bounded breadth study does not exhaust the
metabolizer geometries or imply any original-knot ordinary
smooth nonsliceness. All six ordinary smooth statuses
remain open.

\phantomsection\label{sec:low15-second-fission}
\paragraph{Native low-crossing second-fission and Property 2R/3R gates.}
For the still smooth-open topologically slice knots
\texttt{K15n103703}, \texttt{K15n110439}, and \texttt{K15n49735},
we reused previously recorded actual first oriented fissions,
not a new native first-band survey. There are 68 distinct
eligible first-link diagrams with an individually trivial component
and with the other component either individually trivial or a
putative known smooth-slice lower (the latter \texttt{11n\_37},
independently marked in the applicable trials). All 68 first bands,
including any recorded type-III redraws, pass the independent literal
oriented half-edge replay. An exact multi-variable Fox rank gate
retains 41 first links for further testing. Select three actual
first links for each original knot, and perform a second coherent
fission on a single actual trivial component (for a named lower,
leave that lower untouched). Among 32,236 second-band trials,
4,189 have all pairwise linking numbers zero, 510 survive the
rank gate, and 482 have the required individually eligible
components. No actual split triple is found by this bounded search.

In a distinct test, all 41 rank-compatible first links were
subjected to the actual preferred zero-filling group calculation.
No free rank-two presentation was obtained. An additional gate on
one selected first-link family per knot replays 10,214 of the
already counted second-band trials (not new band credit), giving
131 distinct individually eligible terminal diagrams after
literal diagram-signature deduplication. All 131 actual second
bands pass independent integer half-edge replay. The corresponding
actual preferred zero fillings do not yield a bounded free
rank-three presentation. Thus neither the GST Property 2R
application nor the MSZ stable Property R tunnel-cap application
provides a positive construction here.

We also calculate exact finite-group homomorphism counts for all
172 actual preferred zero-filling groups (41 first, 131 terminal).
For a free group $F_c$, the count of homomorphisms into $S_n$ is
$(n!)^c$. Using both the pinned SnapPy presentation and independently
fresh actual PD zero-filling SnapPy and Regina group presentations,
we obtain one terminal group with 168 homomorphisms to $S_3$,
rather than 216: \texttt{K15n103703}, first band
\texttt{1110\_0\_2}, second band \texttt{1b124336\_2\_-2}.
The remaining 171 counts equal the free-group comparison and are
inconclusive. A bounded eight-row $S_4$ calculation gives eight
further first-link nonfree groups: two for \texttt{K15n103703}
with count 504, two for \texttt{K15n110439} with count 1152,
and four for \texttt{K15n49735} with count 1056 (the free-group
comparison is 576). The counts are reproduced exactly by a
multiplication-table enumeration and an independent direct tuple
composition enumeration; the nine nonfree witnesses are separately
checked to use the actual native meridian basis, homologically zero
preferred longitudes and simultaneous meridian filling $S^3$.
These are rigorous obstructions to the $R$-link property of the
specified links, not obstructions to ordinary sliceness of the
original knots. Equality of finite-group counts, or failure of a
bounded free-presentation recognition, is not a negative proof.
None of the three original smooth sliceness statuses changes.

\phantomsection\label{sec:low15-inverse-RII}
\paragraph{Marked inverse type-II redraws before fission.}
For the still smooth-open topologically slice native knots
\texttt{K15n27582} and \texttt{K15n138033}, we tested a distinct
family from the earlier native and type-III-redraw searches: actual
cofacial inverse type-II additions near prior fission endpoints,
followed by coherent fission bands whose dual paths meet at least
one newly added crossing. Each addition has an exact signed
Regina move receipt, increases the displayed crossing count by two,
and preserves the actual source knot. A bounded first family
(six additions per knot on two arcs near the same old crossing)
contains 24,000 marked fission trials: 5,546 with zero pairwise
linking, 1,124 surviving rank, and 630 individually eligible.
There are 376 heuristic split diagrams, but no exact marked known
smooth-slice lower with the required cap. All 228 retained unsplit
eligible actual links and all twelve signed redraws pass
independent literal half-edge replay. Comparing raw/simplified
diagram signatures with old first-link records removes 161
matches and another 26 within-family duplicate signatures;
41 distinct new signatures remain. This is diagram bookkeeping,
not proof of 41 distinct link isotopy classes. All 41 were tested
by actual preferred zero surgery; none gives a bounded free
rank-two group presentation, so no Property 2R ribbon
construction is established.

In a second, genuinely different family the cofacial arcs lie
at distinct old crossings (four additions per knot). Of 16,000
new-touch bands, 3,593 have zero linking, 466 survive rank,
and 268 have individually eligible components. The 86 unsplit
eligible actual link records and 166 heuristic unmatched split
records, as well as all eight signed redraws, pass independent
literal band/redraw replay. The nontrivial components of the 166
heuristic split records have four distinct simplified planar
signatures in this sample; a representative of each is identified
with its original source by exact marked comparison. Such
self-returns cannot supply a new known smooth-slice lower. We
assign no split-isotopy or concordance credit to these heuristic
records. Neither family changes the ordinary smooth sliceness
status of either original knot. All bounds are explicitly finite.

\phantomsection\label{sec:seven-ribbon-low16-fission}
\paragraph{Additional downward search from actual ribbon positives.}
As a separate bounded attempt to identify smooth-slice low-crossing knots, we compared the $139$ previously recorded smooth-open Alexander-trivial source rows through 16 crossings with the twelve standard-ribbon positive source knots. We used the bigraded knot Floer rank inequality for ribbon concordance, allowing either mirror convention, as an endpoint selector. The seven ribbon positives and corresponding possible low endpoints selected by the rank test are:
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Ribbon upper & Possible low endpoints & Native paths for new pair\\
\midrule
$19nh\_001197876$ & 16 & 12,618\\
$19nh\_000597238$ & 9 & 10,322\\
$19nh\_029859281$ & 4 & --\\
$19nh\_000616024$ & 2 & --\\
$19nh\_019761670$ & 10 & --\\
$19nh\_009668884$ & 18 & --\\
$19nh\_000267780$ & 1 & --\\
\bottomrule
\end{tabular}
\end{center}
For the first two new positives a partial Gauss-shadow scan (1064 short arc pairs, 73155 lookup keys) had no matches. The full bounded native simple multiedge-path band rosters of length at most 4 and at most two twists nevertheless were tested, with path counts as above. For the five earlier ribbon positives we re-used their 150 independently frozen unit-order component pairs and excluded 1000 earlier actual band specifications per upper from the new path rosters. A dash in the path-count column does not denote zero paths: the combined count follows.
In total the seven new searches tested 70228 previously untested native paths: 14325 passed oriented zero linking and 1696 produced two unit component Alexander orders. Each such pair was constructed as an actual marked band, and its actual projected component Jones polynomial was compared with the permitted low endpoints, up to mirror. No actual marked endpoint match was obtained, hence no corresponding split cap or new ordinary status was certified. The other five ribbon positives had no low endpoint under the recorded rank selector. This is a bounded diagram and invariant search, not an obstruction to any concordance or slice disk.

\phantomsection\label{sec:low2507-canonical}
\paragraph{An explicit canonical Seifert-surface model for \(13a_{2507}\).}
A separate rational geometric construction starts from the native
PD rotation system, subdivides its arcs, and produces a straight
planar embedding. Take disjoint convex rational quadrilateral
patches at the thirteen crossings and perform the oriented
Seifert smoothing along opposite sides of each patch.
The resulting ten simple polygonal circles are pairwise
disjoint. Place their disks in horizontal planes ordered by
nesting, and connect the prescribed smoothing sides by
literal half-twisted strips in the respective disjoint
quadrilateral patches. All boundary and nesting separation
conditions are checked by exact segment/interior predicates.
At a patch, the two half-strip cross-sections project
monotonically toward the central point and then away, with
a nonzero vertical width at the twist; distinct levels below
the strip or outside the patch keep it disjoint from all
other disks. The recorded height inequalities also keep it
off each incident disk interior away from the attachment.
Thus this is an embedded oriented disk-and-band surface of
Euler characteristic \(10-13=-3\), with one boundary component.
The exact rational polygonal boundary, after the indicated
ambient reflection, has thirteen diagram crossings in the
generic projection and an explicit meridian--longitude
\(+I\) marked canonical-retriangulation isomorphism to
the native knot. The original unreflected mirror is also retained.

Contract a recorded spanning tree of the disk-and-band spine.
Its four remaining edges give a primitive integral homology
basis. The surface framing form is computed from the linking
of actual doubled curve systems for the four basis cycles and
their six pair sums. Up to a common sign, the resulting
symmetrized matrix is
\[
 \begin{pmatrix}
 -2&-1&0&0\\
 -1&8&2&-4\\
 0&2&4&-3\\
 0&-4&-3&6
 \end{pmatrix}.
\]
Its determinant is \(-175\), matching the native knot
determinant. The independent oriented PD linking-matrix
replay matches every one of the ten framings with one
common sign, and the refined disk triangulation
reproduces the same matrix.

The disk arcs are actual noncrossing chord systems:
a convex abstract polygon is mapped piecewise linearly
to the actual disk polygon by matching triangulations.
For repeated band lanes, the boundary subdivision
includes lane endpoints and intermediate dummy vertices;
the corresponding convex polygon is strictly convex,
and each coarse triangle is refined as a fan. Thus even
chords between two endpoints on one attachment edge
are interior and disjoint whenever their endpoint
pairings do not alternate. Band lanes and their doubled
parallel systems are the recorded actual polygonal paths.

There are exactly four primitive isotropic coefficient
vectors, up to sign, with coefficient \(\ell^1\)-norm at
most eight:
\[
 (2,1,-1,1),\quad(2,1,1,2),\quad
 (3,-1,-1,-2),\quad(3,-1,1,-1).
\]
Their sign-minimal lane systems have one connected
noncrossing pairing each. All four actual projected knot
diagrams have determinant three, in agreement with the
independent integer Fox-color cofactors, and each actual
doubled curve confirms surface framing zero. In the
subsequent bounded detour sampler with one to three
additional oppositely oriented lane pairs, 20,000
selections yielded 882 connected systems after exact
geometric deduplication; each has the same reduced
cyclic word in the contracted free spine as one of
the four earlier systems, up to inversion. For essential
simple closed curves in a surface, their free homotopy
class up to inversion determines their unoriented isotopy
class, so these introduce no new possible derivative
knot types on this surface. This is a bounded sampled
family, not all primitive isotropic slope classes,
all embedded curves, or all genus-one surfaces.

As in the previous compression tests, a locally flat slice
disk for a zero-framed nonseparating curve on the genus-two
surface would yield a genus-one surface by compression.
The four demonstrated determinant obstructions, and the
deduplicated sampled systems, only exclude these particular
routes. The ordinary topological four-genus remains
\([1,2]\).

For reproducibility, the rational planar coordinates are frozen.
Regenerating a planar drawing from the rotation system can choose
a different drawing of the same diagram; the proof does not depend
on such a choice. Replaying the exact checks from the frozen
coordinates reconstructs the entire recorded model, signed
boundary, framing form and all four determinant-three curve
certificates, and the same bounded free-word sample.

\phantomsection\label{sec:low810-canonical}
\paragraph{Canonical simultaneous rank-two derivative pilot for
\(12a_{810}\).}
The same explicit rational disk-and-band construction gives
seven disks and twelve bands, with verified disjointness
and height inequalities, one boundary component, and
Euler characteristic \(-5\). Its actual polygonal
boundary, after the recorded reflection, is the native
knot with exact signed meridian--longitude map \(+I\).
The spanning-tree spine construction gives six integral
cycle generators. Actual doubled-curve framings of the
six generators and their fifteen pair sums, together with
an independent oriented linking-matrix replay, give
(up to the common sign)
\[
 S=\begin{pmatrix}
 2&0&0&-1&-1&0\\
 0&-2&1&-1&0&0\\
 0&1&2&0&1&0\\
 -1&-1&0&-2&0&0\\
 -1&0&1&0&4&1\\
 0&0&0&0&1&4
 \end{pmatrix},
 \qquad \det S=243.
\]
The algebraic intersection of any two cycles can be
computed by choosing parallel colored lanes along the
bands and independently matching each color by disk
chords; the signed interleaving intersections in the
oriented disks are then counted. This gives the matrix
\[
 J=\begin{pmatrix}
 0&0&0&1&-1&0\\
 0&0&1&1&0&0\\
 0&-1&0&0&-1&0\\
 -1&-1&0&0&0&0\\
 1&0&1&0&0&-1\\
 0&0&0&0&1&0
 \end{pmatrix}.
\]
It is unimodular; the integral matrix \((S+J)/2\) has
Alexander determinant (up to Laurent unit)
\(4t^6-23t^5+57t^4-75t^3+57t^2-23t+4\), agreeing with
the actual native knot. The two forms were computed
from separate geometric operations, and the matrix
intersection calculation independently agrees with all
sixteen pairwise checks below.

Among primitive coefficient vectors of \(\ell^1\)-norm
at most six, there are 103 isotropic vectors up to sign.
Sixteen unordered pairs span a primitive rank-two subgroup
and are isotropic for the symmetric form. Fifteen have
nonzero intersection under \(J\), so they cannot
be represented by disjoint curves on this surface.
The sole pair with vanishing intersection is
\[
 (0,2,0,-1,1,-1),\quad (1,0,-1,1,1,0).
\]
There are eight interleavings of the sign-minimal
colored lanes for this pair; none has compatible
noncrossing disk pairings. In the independent bounded
sample of 20,000 detour placements with one to four
additional opposite-sign lane pairs, no simultaneous
noncrossing colored disk matching was obtained.
This is a search-geometry limitation, not a claim
that the primitive isotropic subgroup cannot be
realized by disjoint simple curves, or that a
representative link is nonslice.

Two disjoint zero-framed nonseparating curves with
independent classes and jointly locally flat slice
caps would compress this genus-three surface to
genus one. No such system was obtained in the stated
bounded canonical-surface pilot, and the ordinary
topological four-genus remains in \([1,2]\).

\phantomsection\label{sec:low244-810-endpoint32}
\paragraph{A further exact single- and opposite-switch endpoint test.}
For each of \(12a_{244}\) and \(12a_{810}\), eighty actual
native or Reidemeister-redrawn diagrams were sampled. Testing
one crossing change or two opposite-sign changes gave 5814
and 5450 switch records, respectively; the ordinary
Fox--Milnor norm filter retained 204 and 307 records.
There were fourteen and twenty-two retained diagram-signature
representatives. All 36 literal redraws and switches were
independently replayed, including the correct native
crossing-index to PD-row conversion and direct local
odd port rotations. Thirty-two of the representative knots
have nonzero ordinary signature, checked by both exact
checkerboard gauges, so are not locally flat slice.
Cross-comparison against 1736 actual pinned-reference diagrams
led to no verified slice endpoint. Of the four remaining
signature-zero representatives, two are duplicates by
exact meridian--longitude preserving marked isomorphism.
The two remaining endpoint knots, denoted \(J_{31},J_{32}\)
by the zero-based electronic record identifiers, are each
obtained from the native 810 knot by precisely one crossing
change after an actual Reidemeister movie. Their polynomials are
\[
\begin{split}
\Delta_{J_{31}}&=(t^3-4t^2+3t-1)(t^3-3t^2+4t-1),\\
\Delta_{J_{32}}&\doteq (t-2)(2t-1)\Phi_6(t)^2.
\end{split}
\]
No identity with a knot in the pinned reference set has been
established for either endpoint. A slice endpoint of either
of these actual one-switch movies would give a genus-one
upper bound on the original knot. For the opposite-sign
two-switch records the analogous implication follows by
tubing the two opposite transverse double points of the
immersed concordance together.

\begin{proposition}
The actual one-switch endpoint \(J_{32}\) is not locally flat
slice.
\end{proposition}
\begin{proof}
An independently constructed actual canonical disk-and-band
surface for the fourteen-crossing endpoint has nine disks
and fourteen bands, Euler characteristic \(-5\), and
signed meridian--longitude map \(+I\) of its boundary
to the endpoint PD. Its geometric intersection and
doubled-curve framing forms give the actual integral
Seifert matrix in the electronic proof, and the rational
operator \((V-V^T)^{-1}V\) has characteristic polynomial
\[
 (\lambda-2)(\lambda+1)(\lambda^2-\lambda+1)^2.
\]
The nullities at successive powers of
\(\lambda^2-\lambda+1\) are \((2,4,4)\).
Consequently the \(\Phi_6\)-primary rational Alexander
module is cyclic of length two. The reciprocal linear
factors are distinct Laurent primes and contribute no
leading pole at this primary.

Let \(d=\Phi_6/t\), which is fixed by star. Nonsingularity
of the localized rational Blanchfield pairing implies
that the coefficient of \(d^{-2}\) in the self-pairing
of a long cyclic generator is nonzero: otherwise its
multiple by \(d\) would be in the radical. This coefficient
lies in the fixed subfield \(\mathbb Q\) of
\(\mathbb Q(\zeta_6)\). Hence isotropy of any vector in a
hypothetical rational slice kernel forces its residue on
the cyclic length-two primary to vanish.
This gives the forced rank-two primitive integral quotient
by the saturated kernel of reduction to the leading residue.
It is not assumed that the linear-primary components vanish;
the argument is exclusively local at \(\Phi_6\).
The quotient's actual native Wirtinger lift, reduction
and independent based recurrence (nullities 2 and 4)
are verified, with primitive Smith invariants \((1,1)\).

For the marked order-five character \((0,1)\) in the
degree-six cover, the exact two induced determinant deletions,
alternate native Schreier determinant and independent
characteristic-zero CRT calculation agree at residue prime 59.
In
\(\mathbb F_{59}[a]/(a^2+58a+2)\), with
\(\zeta_5\mapsto2a+41\), the normalized determinant is
\[
 (x+24)(x+32)(x+26a+10)(x+33a+36)
 =x^4+43x^3+41x^2+43x+1.
\]
The last two simple factors are star-fixed. A separate exact
finite-field arithmetic replay checks the CRT specialization
(including its rational coefficient denominators),
the factorization and every ratio fifth-power test among
the roots and root one. Since the five-part of
\(59^2-1=3480\) is exactly five, the odd multiplicities
persist through the whole permitted five-power tower.
The twisted determinant is for the entire actual native
endpoint, including its linear primary factors.

The finite character extending from the saturated slice
kernel satisfies the composite-cover extension theorem:
the Alexander modules modulo each five-power have finite
additive groups because their ordinary mod-five fraction-field
complexes are acyclic by augmentation/rank comparison;
compactness of their inverse limits and Artin--Rees
therefore apply even though the full integral Alexander
module need not be finitely generated as an abelian group.
After finite-character extension and prime-to-five
averaging, the local involution-stable linking form of the
enlarged disk exterior forces even torsion length at every
star-fixed Laurent prime. The finite residue tower witness
contradicts that assertion.
\end{proof}
This excludes the specific one-switch route through
\(J_{32}\), not the existence of a different genus-one surface
for \(12a_{810}\).

\subsection{A restricted prime-power non-detection result for the neighboring knot}\label{sec:290-prime-power-closure}
\begin{proposition}\label{prop:07358290-prime-power-regular-local-ND}
For the native knot $K=18nh\_07358290$, at every prime-power cover
degree the regular order-character signature and odd local-length
obstructions considered here leave a candidate deck-invariant
metabolizer annihilator unexcluded. This assertion is restricted to
these two tests: it does not assert vanishing of the full
Casson--Gordon Witt invariants, or that $K$ is slice.
\end{proposition}
\begin{proof}
Write $Y_d$ for the canonical cyclic degree-$d$ cover of the
zero-surgery on $K$, and $X_d$ for the corresponding cover of the
knot exterior. All maps $Y_d\to Y_e$ for $e\mid d$ in the argument
are genuine \emph{unbranched} coverings. The lifted preferred
longitude bounds a lifted Seifert surface in $X_d$, since the
surface's loops have linking number zero with $K$. The lifted
meridian $\mu^d$ has primitive free height one. Hence the two Dehn
fillings of $X_d$ along longitude and meridian identify
$\operatorname{Tor}H_1(Y_d)$ canonically with $H_1(\Sigma_d(K))$
when the latter is finite: both use the torsion in $H_1(X_d)$,
and the meridional filling kills its primitive free generator.
Their torsion linking pairings agree, by representing torsion
classes and their bounding multiple 2-chains in $X_d$ and computing
the same intersection numbers in the two fillings.

For this knot $\Delta_K=\Phi_6^2$. The usual cyclic-cover product
formula gives
\[
 |H_1(\Sigma_{2^k}(K))|=9,\qquad
 |H_1(\Sigma_{3^k}(K))|=16,
\qquad |H_1(\Sigma_{p^k}(K))|=1\quad(p\ne2,3).
\]
Indeed the primitive sixth root $\alpha$ raised to $2^k$, $3^k$, or
$p^k$ for $p\ne2,3$ is respectively primitive third, equal to $-1$,
or primitive sixth; the respective norms of $1-\alpha^{p^k}$ are
$3,4,1$, and the polynomial is squared. The homology is finite
because no prime power is divisible by six.
For $Y_d\to Y_e$ with $(e,d)=(2,2^k)$ or $(3,3^k)$ let $c=d/e$
be its degree. Transfer $\operatorname{tr}$ on torsion and covering
projection $\pi_*$ satisfy $\pi_*\operatorname{tr}=c\operatorname{id}$.
The degree is prime to the torsion prime and the torsion orders
agree, so both are isomorphisms. For the linking forms the chain
intersection projection formula
\[
 \ell_{Y_d}(\operatorname{tr}a,b)=\ell_{Y_e}(a,\pi_*b)
\]
implies $\ell_{Y_d}(\operatorname{tr}a,\operatorname{tr}b)
=c\ell_{Y_e}(a,b)$. Under linking duality the pullback of an order
character is therefore the transfer of its corresponding torsion
class, preserving isotropy and the order of an annihilator; deck
invariance follows from equivariance with the canonical deck
projections. In particular a surviving candidate self-annihilating
line at degree two or three pulls back to a candidate of the required
size at all the corresponding higher prime powers. This argument
uses the linking form on the unbranched zero-surgery covers, not
an unjustified unbranched transfer formula for branched coverings.

At degree three the preceding actual marked calculation has left
the isotropic line represented by $011000$ in the recorded native
surgery meridian basis. Its order-two characters have an exact
regular defect zero and local module length two at $t=1$. At degree
two the earlier closed-cover graph tests had not resolved the knot.
Here we use the actual marked zero-surgery from the knot's own two
opposite crossing changes. Its two order-three isotropic lines are
$\langle(1,2,0,0)\rangle$ and $\langle(1,2,2,1)\rangle$ in the
recorded lifted crossing-circle meridian basis. Elimination in the
literal marked full-axis Fox matrix rules out the latter by local
length one at the reciprocal irreducible factor
\[
 t^6+4t^5+8t^4+\tfrac{29}{3}t^3+8t^2+4t+1.
\]
For the other line, the actual regular value (free height $t=\zeta_3$)
is exactly zero and the local module length at $1$ is two. The full
regular signature is computed on the meridian-marked active sublink
using an actual $575$-crossing diagram and independently repeated
exact cyclotomic signature and signed peripheral marking. It is
not merely the closed branched-cover signature.

For a surviving nonzero character $\chi$ at each of these initial
degrees, let $F=\mathbb Q(\zeta_3)$ or $\mathbb Q$, respectively,
and let $H_1(Y_e;F[s^{\pm1}]_{\chi,s})$ be the corresponding
Laurent module, with actual free meridian variable $s$. The full
maximal minors using the free-height pivot in the marked Fox matrix
are, up to nonzero constants and monomial units, $(s-1)^4$ in
both cases. Off $s=1$ the free-height pivot is a unit, so the local
module vanishes there. At $s=1$ use instead a finite-character
nontrivial generator as pivot. The exact truncated local cokernel
dimensions are $(2,2)$ for $e=2$ and $(1,2,2)$ for $e=3$, giving
length two in both cases. These full minors and the local ranks
have also been checked independently by alternate prefix Fox
calculation, exact polynomial determinant, and rational rank
(realifying the $\mathbb Q(\zeta_3)$ matrix). Thus the Laurent
module is supported only at $s=1$ and has total $F$-dimension two.
For the other nonzero characters of the same line the statements
follow by complex conjugation (degree two) or the exact cyclic
deck action (degree three), preserving support and dimensions.

Now let $d=ce$ be a higher power of the same prime and pull back
$\chi$ to $\chi'=\chi\circ\pi_*$. Set $R=F[t^{\pm1}]$ and
regard $S=F[s^{\pm1}]$ as a free $R$-module by $t=s^c$.
On the subgroup $\pi_1(Y_d)$ the induced lower free height is
$c$ times the normalized upper one. The induced coefficient
module of its $R$-line is exactly $S$, with lower group action
$\gamma\mapsto\chi(\gamma)s^{\epsilon_e(\gamma)}$: the map
$r\otimes\gamma\mapsto r\chi(\gamma)s^{\epsilon_e(\gamma)}$
is well-defined, and coset representatives of successive heights
$0,\ldots,c-1$ give the free $R$-basis. Shapiro's lemma at the
cellular-chain level therefore identifies the upper Laurent
homology as an $R$-module with the lower one restricted along
$t=s^c$. Its support is only $t=1$, since the lower support is
only $s=1$, and its $F$-dimension remains two. Equivalently,
$s^c-1=(s-1)(1+s+\cdots+s^{c-1})$ with the second factor a unit
at $s=1$. The unique local length is still two, so no odd
unit-circle local-length obstruction rules out this candidate.

For completeness consider the regular signature family. We use
$\rho$ in the APS convention (the negative of the signature
correction convention used in the above computations; zero is
unaffected). The rank computation proves twisted $H_1=0$ at
all $s\in S^1\setminus\{1\}$. The nontrivial torsion character
also gives $H_0=0$, and Poincar\'e duality gives full acyclicity.
On this connected regular arc the representations form a path of
flat unitary line connections with fixed torsion character.
Farber--Levine's reduced eta constancy in dimension three
\cite[Theorem~7.6]{FarberLevineEta}, combined with continuity of
the unreduced eta along an acyclic path (there is no spectral
crossing), makes the real $\rho$ constant on the entire arc. The
one computed regular value zero therefore gives zero at every
regular point of that arc. Deck transformations preserve the
family, and conjugation replaces $\chi(s)$ by the conjugate
representation at $\bar s$; the odd signature spectrum in
dimension three is preserved by complex conjugation. Thus the
other nonzero characters in the same candidate line give the
same zero conclusion.

For the unbranched covering of degree $c$, induction identifies
sections of the twisted line bundle upstairs with sections of
the induced flat vector bundle downstairs, as an isometry for
the pulled-back metric and corresponding odd signature operators.
Additivity of eta under direct sum consequently gives the exact
identity
\[
 \rho(Y_d,\chi'(t))=
  \sum_{s^c=t}\rho(Y_e,\chi(s))
  -\sum_{\omega^c=1}\rho(Y_e,1(\omega)).
\]
Here the subtraction is the induced \emph{trivial} bundle, and
the summands arise from the $c$ extensions of the upper
character to the lower group; this is the ordinary finite-cover
induction formula, not an identification of cover-dependent Witt
classes. If $t\ne1$, all $s$ in the first sum differ from $1$,
and all first summands vanish as just proved. Apply the same
induction formula for the second sum to $Y_e\to Y_1$ with trivial
torsion label. The resulting characters of $Y_1$ are prime-power
roots of unity. The APS value on ordinary zero-surgery is the
negative Levine--Tristram signature
\cite[Eq.~(1.2)]{ToffoliRho}. The native signature at $-1$ is
exactly zero (independent raw and sparse Goeritz calculations).
The only possible nontrivial unit-circle walls of $\Delta_K$ are
the primitive sixth roots; the signature is zero near $1$ by the
balanced nondegenerate skew part of a Seifert matrix and is
constant on each regular arc. Since the intervening arc contains
$-1$, all ordinary regular signatures vanish. In particular all
ordinary prime-power-root values in the subtraction vanish.
Consequently the upper regular signatures of the pulled-back
candidate character are all zero.

For the trivial character the corresponding assertions follow
by applying the same induction to the ordinary infinite-cyclic
Alexander module and ordinary signatures on $Y_1$. The module
has local total length two at each primitive sixth root (the
exterior module is unchanged by zero longitude filling; the
lifted longitude already bounds) and no other support. Under
restriction of scalars $t=s^d$ these contributions either remain
separate or add; every resulting unit-circle local length is
even. At its regular points, all induced characters are ordinary
regular characters and yield zero signature. This includes the
prime powers whose branched-cover first homology is trivial and
therefore have no nontrivial finite torsion character to test.

All the preceding conclusions are non-detections for the
specified regular signature and odd-local-length tests. They
neither give a disk complement nor classify singular signature
values, the full Witt class, or any other obstruction.
\end{proof}
In particular the actual independently marked $Y_4\to Y_2$ cover
was also reconstructed directly from the same crossing-circle
base. Its axis slope map is $\operatorname{diag}(2,1)$ and each
lifted circle map is $\left(\begin{smallmatrix}1&-32\\0&1\end{smallmatrix}\right)$
in the pinned preferred peripheral bases; every actual filling
slope projects once to its lower filling slope. The surviving
order-three character pulls back exactly, with free height
multiplier two. This checks the first higher-cover application
against the explicit geometry. Direct native $d=4,8,9$ local
length tests are also compatible: three of four lines excluded
for $4,8$ with the same line remaining under exact pullback, and
one of five lines excluded for $9$ corresponding to the earlier
cubic local-length line. The bounded attempt to obtain a large
active-sublink projection for the $d=4$ residual regular value
was stopped after the exact induction calculation; it is not a
separate full-signature diagram certificate.

\phantomsection\label{sec:290-prime-power-ref}
\paragraph{Independent scope audit of the prime-power regular closure.}
For the restricted non-detection proposition for $18nh\_07358290$, we independently checked all face equations and two-to-one multiplicity of the actual $168$-to-$84$ tetrahedral map. Independent dual cusp cell complexes show that its peripheral pushforwards differ from the recorded basis images by boundaries: the axis map is $\operatorname{diag}(2,1)$ and all eight crossing-circle maps are
$\left(\begin{smallmatrix}1&-32\\0&1\end{smallmatrix}\right)$. All nine actual filling slopes and character markings agree. We also independently accumulated the marked Fox derivatives and checked the relator character and Fox chain identities. Clearing negative powers gives full determinant polynomials of degrees at most $39,22$ respectively; exact evaluation at $40,23$ distinct nonzero rational points establishes the identities
$t^{22}(3+3\sqrt{-3})(t-1)^4/2$ and $-4t^{12}(t-1)^4$.
The independent finite-character-pivot truncated cokernel dimensions are $(2,2)$ and $(1,2,2)$, hence both local lengths are two.
The previously frozen regular signature receipt for the degree-two line has signed peripheral maps $\pm I$, conjugate labels and signature $50$, correction $-50$, nullity zero. We inspected that receipt but did not repeat its expensive diagram construction or signature elimination. 
The mathematical extension is valid specifically because the covers are unbranched covers of zero surgery: the lifted preferred longitude bounds, the lifted meridian specifies the primitive free height, and the torsion linking forms are computed in the common cyclic exterior. The transfer is invertible on the relevant torsion as its covering degree is prime to that torsion. Shapiro's cellular identification uses $t=s^c$ with the finite character extended trivially on the lifted free meridian. Restriction of scalars preserves total field dimension two and the support at $1$. On the connected acyclic arc $S^1\setminus\{1\}$ reduced eta is constant modulo integers (Farber--Levine, Theorem~7.6); continuity fixes the actual real value. Induction must subtract the induced trivial representation, as in the stated formula. Its summands reduce to ordinary zero-surgery characters at roots of prime-power order, which do not meet the primitive sixth roots; the signature is zero on each regular arc by the near-$1$ and $-1$ values. The ordinary trivial-character local lengths are even because the order is $\Phi_6^2$ and the two root contributions retain length two each under restriction, even if their supports merge.
Consequently the proof establishes only the specified regular-signature and odd-local-length non-detection at prime-power degrees for the surviving metabolizer annihilator. No singular value, Witt vanishing, or sliceness follows. The interrupted independent $q=4$ large diagram calculation is not asserted to have completed.

\phantomsection\label{sec:155807-alternate-derivatives}
\paragraph{Three further native derivative routes for \texttt{17nh\_0155807}.}
This source knot has Alexander polynomial $(t-2)(2t-1)$ and a genus-three
native normal Seifert surface.  The earlier Friedl--Teichner tests for
the two $BS(1,2)$ actions gave rank-deficient specializations (ranks
$67<68$ and $50<51$ respectively); this is not a proof of ordinary
nonsliceness.  We retained the same marked surface and its actual
integral Seifert form.  From the six stored representative Lagrangian
choices, we constructed three further embedded rank-three derivative
systems: branch/dual-spine-seed $(2,1112),(1,1059),(3,1022)$.  These
differ from the previously drilled branch 0.  An independent check
recovers the integral homology classes from the literal polygon
arcs, verifies all matching endpoints and disjointness by cyclic
endpoint order on each polygon, and verifies primitive rank-three
span and vanishing restricted Seifert matrix.  The respective
arc counts are $158,174,140$.  The source compact surface is independently
identified with the native marked knot exterior, and the three drilled
exteriors have three actual link components.

For an $r$-component slice link the Alexander module over the
fraction field of the multivariable group ring has rank $r-1$;
in a presentation on $n$ generators the abelianized Fox matrix
therefore has rank $n-r$.  A specialization with nonzero minor of
larger size is a certificate against disjoint slice disks for that
particular link.  For the three drilled derivative links (all $r=3$),
the Fox rank at $(2,3,5)$ in $\mathbb F_{101}$ is respectively
$2,2,4$, whereas the slice-case bounds $n-3$ are $0,0,2$.
An independent prefix-word Fox implementation verifies nonzero
minor determinants $22,68,72$ modulo $101$.  None of the three
preferred zero-filled group presentations reduces to a free group
of rank three.  These are three further excluded derivative-link
compression routes, not an ordinary sliceness obstruction for the
boundary knot.  Other embedded representatives, other surfaces,
and other disk constructions are not excluded.

The archived literal polygons, branch/seed rosters, integral matrices,
marked drilling outputs, actual link presentations, exact specialized
minors, and independent replay are in
\path{DG_20261224_Source155807_Alternate_Derivative_Routes_Replay.zip}\hyperlink{dg-replay-A0404}{\textsuperscript{\scriptsize\sffamily A0404}}.

\phantomsection\label{sec:low17-zero-surgery-distinction}
\paragraph{Another marked zero-surgery distinction.}
A bounded directed concordance selector compared four still topologically
unresolved 17-crossing source knots against the current 1,173
classified source knots.  Of $9,384$ ordered comparisons, 256 passed
the exact signed Alexander-norm quotient test and 17 also passed the
bigraded knot-Floer injection selector (including mirror choices).
Five of those were already in the recent-direct-seed roster.  The
only surviving near part-shadow pair within the prescribed deletion
and sign-flip bounds was the previously extensively searched
\texttt{18nh\_00031324} (known nonslice) and
\texttt{17nh\_0009552} (open), not a new concordance.  Fourteen
equal-Alexander-quotient pairs had numerically different 0-filling
volumes; these floating-point checks are selectors only.

For the close pair, exact marked native Wirtinger constructions of
the preferred zero-longitude filling relation and an independent
raw half-edge construction were made.  The exhaustive transitive
$S_4$ actions on each zero-surgery group give two connected degree-four
covers up to equivalence (48 homomorphisms, 30 transitive assignments
in each primary presentation).  The complete abelianization
multisets, with multiplicity one for each group, are
\[
\begin{array}{c|cc}
\text{source knot}&H_1(\text{first cover})&H_1(\text{second cover})\\
\hline
18nh\_00031324 & \mathbb Z\oplus\mathbb Z/9\oplus\mathbb Z/225&
\mathbb Z^2\oplus\mathbb Z/14\\
17nh\_0009552 & \mathbb Z\oplus\mathbb Z/9\oplus\mathbb Z/225&
\mathbb Z^2\oplus\mathbb Z/10 .
\end{array}
\]
Every connected cover corresponds to a conjugacy class of transitive
actions.  Reinstating all Tietze-eliminated generators recovers the
literal raw relations, including the marked preferred longitude,
and the Schreier abelian matrices give the displayed Smith forms.
The two enumeration implementations and independent literal PD
routes give identical multisets for each knot.  Hence these
zero surgeries are not homeomorphic, even without an orientation
marking.  In particular, one cannot transfer the prior obstruction
to the unresolved knot by a claimed zero-surgery homeomorphism;
the conclusion does not exclude concordance or settle ordinary
sliceness.  The complete crosswalk selector, exact native words,
permutation enumeration, and raw Schreier Smith receipts are in
\path{DG_20261224_Low17_Zero_Surgery_Distinction_Replay.zip}\hyperlink{dg-replay-A0331}{\textsuperscript{\scriptsize\sffamily A0331}}.

\phantomsection\label{sec:low17-double-cover-ND}
\paragraph{A separate branched-cover comparison.}
The preceding zero-surgery distinction does not decide whether the
branched double covers of \texttt{18nh\_00031324} and
\texttt{17nh\_0009552} are homeomorphic.  We independently rewrote
the literal native knot-exterior presentations in the index-two
subgroup, adjoining the lift of the squared meridian (not the zero
longitude).  Both actual branched double-cover groups have
$H_1\cong\mathbb Z/25$, and their unique connected cyclic degree-five
covers have $H_1\cong(\mathbb Z/2)^2\oplus\mathbb Z/22\oplus
\mathbb Z/110$.  Two raw PD gauges reproduce the Smith forms.  Complete
$S_4$ and $A_5$ finite homomorphism counts on the reduced literal
presentations agree for the pair (respectively one and 25).
The actual cyclic exterior covering maps and pushed-forward peripheral
coordinates were also checked combinatorially, with primitive lift of
the squared meridian filled.  The resulting numerical volumes differ,
but both numerical shapes include negatively oriented tetrahedra.
Neither an exact double-cover homeomorphism nor exact nonhomeomorphism
has been established by these further tests.  Consequently the known
order-five Casson--Gordon defect of the first knot is not transferred
to the second by this comparison.  No sliceness or concordance
conclusion follows.

\phantomsection\label{sec:SR-two-packed-mod8}
\paragraph{Completion of the projected ordinary mod-eight tests.}
For $19nh\_002774413$, the ordinary unreduced mod-eight
source dimensions on the two marked orientations are
20 and 25, with possible parity spaces of dimensions
8 and 9. Complete target-dual computation for the
indicated joint outgoing operations gives ranks 3 and 4,
leaving spaces of dimensions 5 and 5. For
$19nh\_000153392$, corresponding source dimensions are
12 and 10, possible parity dimensions 5 and 5, outgoing
ranks 1 and 1, and surviving dimensions 4 and 4.
The entire mirror $X$ pairing has rank one for each
knot. Independent FLINT kernel arithmetic and an
independent literal complementary-label computation
reproduce both pairing matrices. Thus neither complete
joint finite-ring test yields a smooth sliceness
obstruction. This does not certify sliceness or assert
that any surviving class is the image of a slice disk.
No ordinary genus or sliceness status changes.
The packed adjacency implementation and exact target
image projection are the ones previously checked
byte-for-byte or by independent modular-system tests
on controls; the complete new candidate raw maps and
cycles are included for replay.

\phantomsection\label{sec:SR-497-957-m4}
\paragraph{Exact degree-four signature tests on $17nh\_0000497$
and $18nh\_00000957$.}
The actual marked two-crossing-circle unknotting constructions
give surgery descriptions of their degree-four branched covers
on eight components. Independent native full-sheet Fox
calculation gives $H_1(\Sigma_4)=(\mathbb Z/5)^2$, with
one-dimensional reciprocal deck eigenspaces at 2 and 3. The
marked linking-form computation identifies precisely these
two isotropic invariant character lines. Every nonzero
character of a given line lies in a single orbit of the
order-four deck generator. In particular the following
two representatives per knot cover the necessary
annihilator characters up to deck action.

The actual relative Fourier forms for both lines, on both
knots, have twisted and ordinary signatures 3 and 4,
respectively, and nullity zero. Each chosen character
colors exactly four of the eight surgery components.
Mark them individually by distinct peripheral longitude
shears before meridionally filling the other four
components. The resulting actual tagged four-component
exterior for $957$ admits a recovered signed 96-crossing
diagram. Its actual tagged canonical peripheral maps
recover each original component index, meridian sign
and orientation; the transported off-diagonal linking
matrix agrees in every map. The same actual diagram is
exactly canonically identified with the tagged colored
exterior of $497$, using its own signed peripheral maps.
There is no assumption based on the equal hyperbolic
volumes or on a linking-matrix graph permutation alone.
The exact colored signatures and correction terms on
all compatible marked maps give intermediate defect zero
for each line of each knot. Adding the relative
signature difference therefore gives the exact finite
branched-cover Casson--Gordon defects $-1,-1$ with
nullity zero for both knots. Neither violates the
finite-character slice bound.

The additional marked longitudinal axis filling has
exact relative correction zero and twisted nullity one
on all four representatives. The earlier native local
Bockstein certificates at this order (reused here,
with the established local signature-defect convention)
give length two and positive residue on each of the
two eigenspaces: for $497$ the residues are
$60-30(\zeta_5^2+\bar\zeta_5^2)$ and
$90+30(\zeta_5^2+\bar\zeta_5^2)$, and for $957$ both
are $150$. All are strictly positive. With that
local even-layer sign normalization the change from
the finite longitudinal value to the adjacent regular
value is $+1$. Thus the regular value adjacent to one
is zero. A fresh native marked cyclotomic Fox
calculation for both eigenlines on both knots gives
the reduced order exactly $(t-1)^2$ in all four cases.
There is no additional unit-circle root. By continuity
of the regular signature away from the singular set,
the variable regular signature is therefore identically
zero away from $t=1$ for these necessary marked
characters. The local shift normalization is the
previously audited native residue construction, not a
new theorem proved by the finite branched calculation
alone. This is a complete regular-signature
non-detection at this particular fourfold-cover sector,
not a determination of ordinary sliceness, and does not
assert that higher-order or other-cover obstructions
vanish.

\phantomsection\label{sec:SR-mixed-mod8}
\paragraph{Mixed reduced--unreduced parity continuation.}
The mixed necessary condition from the preceding finite-ring and
pairing argument was evaluated on four additional obstruction-qualified
candidates (in both native orientations) using the actual based signed
PDs. The unreduced degree-one allowed spaces $W$ are those of the
previous mod-eight and outgoing-operation calculations. The reduced
classes are now constrained over $(\mathbb Z/8)[h]/(h^2)$, then projected
to ordinary degree-minus-one. Pairing against the actual mirror
ordinary dual cycles and restricting $W$ by the resulting necessary
membership $XW\subset i_*(R)$ gave the following dimensions:
\[
\begin{array}{c|cc|cc|cc}
 & \multicolumn{2}{c|}{\dim W} & \multicolumn{2}{c|}{\dim R}&
 \multicolumn{2}{c}{\operatorname{rank}(\text{membership constraint})}\\
24996&4&3&4&4&0&0\\
153392&4&4&4&5&0&0\\
2774413&5&5&8&6&0&0\\
730991&5&4&6&8&0&0
\end{array}
\]
The joint mirror $X$ pairing remains rank one for all four.
An independent FLINT rank computation using independently recovered
literal resolution component counts and complementary mirror labels
checks the membership ranks and pairings in all eight directions.
The final calculation is a finite-ring and pairing non-detection,
not a smooth-sliceness proof. In particular it makes no assertion
about simultaneous lifts to the full universal coefficient ring.

\phantomsection\label{sec:SR-148734-3185119-m4}
\paragraph{Exact degree-four sector on $19nh\_000148734$ and
$19nh\_003185119$.}
The actual native diagrams each admit the indicated three-switch
unknotting description, giving marked twelve-component surgery of
$\Sigma_4$ by lifting the three crossing circles. Both the surgery
matrix and an independent native full-sheet Fox computation give
$H_1=(\mathbb Z/5)^2$, with reciprocal one-dimensional degree-four
deck eigenspaces 2 and 3. These are exactly the two invariant
isotropic character lines; their nonzero characters are each one
deck orbit. The two displayed representatives per knot therefore
cover all necessary annihilator possibilities in this sector.

For $148734$, the colored subset has eight components on the first
line and four on the second. The relative signature changes from
meridionally filling the zero-colored components are $4$ and $0$.
The individually tagged four-component sublink on the second line
is recovered as a literal 410-crossing PD, with every compatible
exact signed peripheral map giving intermediate defect $+1$.
For the eight-component sublink the direct PD recovery was bounded
by memory; instead the previously established weighted rank-one
auxiliary formula is applied with the actual primitive weights,
zero-height slopes, lens corrections and exact marked closed
auxiliary. Its order has exactly seven simple relevant unit roots
and no endpoint root. Rational Sturm isolation and interval Arb
certification of the signed closed dual-cup angular forms give
sum of jumps $-10$; adding the exact correction $+7$ gives
intermediate defect $-3$, hence total finite defect $-3+4=+1$.
Thus both finite defects are $+1$.

For $3185119$, all twelve components are colored in both
representatives, so the relative signature changes are zero. Both
weighted auxiliary correction terms are $+3$. Their exact marked
closed orders have respectively six and three simple relevant
unit roots and no endpoint roots. The signed interval-certified
jump sums are $-4$ and $-2$, hence the finite defects are $-1,+1$.
The independent expanded Wall--Maslov computations reproduce the
relative corrections for all four representations. Exact rank over
$\mathbb Q(\zeta_5)$ of the actual full marked surgery Fox systems
gives finite branched-cover nullity zero in all four cases (the
reduction primes alone did not give full rank on $148734$).

On the longitudinal full-axis fillings the exact relative
corrections are $0,0$ for $148734$ and $+1,-1$ for $3185119$.
The exact closed twisted nullities are $1,1$ and $0,0$,
respectively. On the former the previously audited native local
Bockstein residue gives shift $-1$ in both eigenlines and length two;
on the latter there is no local shift. Hence on all four
representatives the adjacent regular signature is zero. The
fresh native marked cyclotomic Fox orders of the former are both
$(t-1)^2$. Those of the latter are, up to units, the products
\[
 (t^2-21t+5)(t^2-21t/5+1/5),\qquad
 (t^2-t+5)(t^2-t/5+1/5).
\]
These have no unit-circle roots: the roots of $t^2-21t+5$ are
real and neither is $\pm1$, and the conjugate pair of
$t^2-t+5$ has modulus $\sqrt5$; the other factors are reciprocal
up to units. There are therefore no further signature jumps and
the regular signatures vanish identically away from possible
$t=1$ singularities. This is a complete regular-signature
non-detection for the specified fourfold-cover five-primary
sector, not a claim that the knots are slice or that all covers
and higher obstructions vanish.

\phantomsection\label{sec:SR-filtered-leading}
\paragraph{Complete retained leading-span calculations.}
For the same four projected candidates, the actual spectral lift
calculation retains the ordinary leading mask at every step. The
resulting possible leading spans have dimensions, respectively,
$(4,3),(4,4),(5,5),(5,4)$ in the two native orientations; these are
all the dimensions of their input permitted spaces. The image in
total deformed homology is one-dimensional in each of the eight
directions. In each case the retained basis contains a lift with
canonical idempotent evaluation $(1,1)$ and the remaining basis
lifts have zero evaluation. The actual leading mirror $X$ pairing
is rank one in all four cases, with nonzero pairing between the
retained nonzero-total-evaluation representatives. Thus neither the
refined leading-span test nor the stronger requirement of nonzero
canonical evaluation obstructs these four candidates. The raw lifted
cycles and their leading terms are included for literal replay;
this is a non-detection, not a smooth-sliceness conclusion.

\phantomsection\label{sec:SR-filtered-leading-gate}
\paragraph{Retaining the filtered leading subspace.}
Let $W$ be an actual upper bound for the degree-one ordinary
Khovanov classes which can be images of the unknot unit under a
smooth punctured-disk movie, obtained from the finite-ring and
outgoing-operation conditions. Define $L(W)$ to be the subspace
of those ordinary leading classes in $W$ which admit a
Bar--Natan cycle of filtration at least one. A punctured
slice-disk map gives such a cycle, and the mirror return-pairing
argument applies to its ordinary leading cycle. Consequently
vanishing of the entire ordinary $X$ pairing
$L(W_K)\times L(W_{\bar K})$ is a necessary obstruction to
smooth sliceness. One may include leading classes admitting only
a zero total class, or in general use any upper bound for
$L(W)$; the resulting test remains necessary.

Here the leading basis is represented by the actual stored
ordinary cocycles. Any possible lift with leading
representative homologous to one of their linear combinations can
be put in precisely that representative by subtracting the
full Bar--Natan differential of a degree-one ordinary cochain.
This changes only higher-filtration terms. The spectral
computation at each subsequent quantum grade solves the
ordinary differential equation whose right-hand side is the
deformation differential of the previous correction.
The kernel of its projected homology obstruction is exact
over $\mathbb F_2$. All solutions differ by an ordinary
cocycle; ordinary boundaries among these differences may be
removed by the full Bar--Natan differential of the corresponding
higher-grade cochain, with effects only at still higher grades.
Therefore adding the ordinary homology representatives at
each step covers all subsequent possible corrections, modulo
such boundaries.

To preserve the possible leading combinations, the
linear elimination retains the triple consisting of the last
correction, the leading-basis mask, and the accumulated
total-class evaluation. Discarding a linear combination with
all three coordinates zero loses no possible leading mask:
its lower terms do not affect later differential equations,
its mask and evaluation already vanish, and the same later
corrections can be chosen for any other partial lift with
the identical triple. At the final grade the projected
mask span is consequently exactly the possible leading
span (up to the initial ordinary boundaries already absorbed).
It is crucial to retain the mask here: retaining only the
last correction and total image rank would not determine
this subspace.

Every retained final basis lift is checked against the
literal undeformed and deformed raw cube and its leading
combination. The independent raw verifier checks this
same equality, the full deformed cycle equation and the
two canonical-class coordinates (up to simultaneous
exchange of idempotents). Small controls retain their
known nonzero slice-control pairings and detect Conway
through its previously empty allowed space. No assertion
is made that a surviving leading combination is realized
by a smooth disk.

\phantomsection\label{sec:SR-E3-ordinary-mod8}
\paragraph{Unreduced integral-parity and joint outgoing operations on the
three genus-four single-$pq$ sources.}
We used the actual native signed PDs in both orientations for
$18nh\_00068958$ (the distinguished $K_*$), $18nh\_00251375$ and
$18nh\_00584034$. The necessary mod-eight integral $e$-annihilation
parity dimensions in ordinary quantum grading one are respectively
$(5,8),(8,4),(5,6)$. Imposing all four exact outgoing-operation
constraints from the same marked cochain spaces leaves dimensions
$(4,7),(8,4),(4,5)$. Independent finite-field rank calculations and
literal complementary mirror-label pairing checks give rank one
for the mirror $X$ pairing on each remaining pair of spaces. Thus
this additional necessary condition does not resolve ordinary
smooth sliceness of any of these knots. The combined integral
parity and outgoing-operation computation is distinct from the
previous individual refined-s tests; it is not a proof that an
actual disk realizes any of the retained classes.

\phantomsection\label{sec:SR-m30-p31-mixed}
\paragraph{A further composite-degree bounded branch screen.}
For each of the four remaining projected sources $24996,153392,730991,2774413$,
we used their earlier independently verified native integral
Seifert-surface matrices and the two remaining saturated rational
Blanchfield Lagrangians (indices $0,2$ for all except $730991$,
whose indices are $1,3$). Work at degree $30$ with character
prime $31$. The additional reciprocal quadratic pair has no
nonzero eigencharacter at this degree and prime, while the two
roots of $p=t^2-t-1$ are $13,19$ and those of
$q=t^2+t-1$ are $12,18$ modulo $31$. Within each pair their
orders are $15$ and $30$, and their ratio has order $30$.
Consequently the two-dimensional saturated annihilator in each
remaining Lagrangian has one mixed projective deck orbit; the
two pure eigendirections are not part of this new continuation.
The actual geometric matrix and saturated lattice identify the
character directly, without assuming that a composite-cover
metabolizer is realized by a slice exterior. Its mixed orbit
contains $(31-1)^2$ nonzero characters, accounting for every
character with nonzero coordinates in both eigendirections.

For each of the eight such branch-orbit representatives we
rebuild the actual cut-surface inclusions and twisted cochain
system. Eight split good-prime degree-six order reductions
were evaluated per branch, with no maximal-degree irreducibility
witness. An independent native marked sparse Fox implementation
then evaluated the same two mixed projective orbit types on each
of the four native diagrams, using six conjugation-prime reductions
per representative. No odd self-star factor or reciprocal factor
multiplicity mismatch was detected. This is a bounded
non-detection on one mixed orbit in each remaining rational
branch: it does not imply an exact norm, does not rule out other
covers or character extensions, and does not decide ordinary
sliceness of any source.

\phantomsection\label{sec:low810-endpoint31-geometric-ND}
\paragraph{A bounded derivative search on the remaining one-switch endpoint of $12a_{810}$.}
The diagram denoted $J_{31}$ in the opposite-switch replay is actually reached by one crossing change after a recorded Reidemeister movie. Its Alexander polynomial, up to a unit, is
\[
(t^3-4t^2+3t-1)(t^3-3t^2+4t-1).
\]
A fixed rational disk-band realization of its canonical Seifert surface has eight disks and fifteen bands, and hence genus four. Direct polygon projection and marked peripheral comparison identify the signed boundary with the actual endpoint. The doubled curves give the integral symmetric form $H=V+V^T$; the geometric chord intersection form $J$ has determinant one, and $V=(H+J)/2$ is integral with the correct Alexander polynomial. The separately derived oriented linking checks agree, up to the single common projection convention. The characteristic polynomial of $J^{-1}V$ is $s(s-1)(s^3-s^2-1)(s^3-2s^2+s+1)$. The replay constructs four primitive rank-four invariant isotropic lattices by choosing one primary from each reciprocal pair (including the zero/one eigenvalue pair). Smith normal forms certify primitivity and direct multiplication certifies $V$-isotropy. A bounded actual lane search tested 61,152 orders on chosen short bases. A distinct contracted-spanning-tree contour search tested 120 short unimodular bases and 46,576 non-tree lane orders. Neither produced a disjoint four-curve system on which to attempt joint disk caps. This is a finite construction failure, not an obstruction to sliceness of $J_{31}$, nor a lower bound on the ordinary four-genus of $12a_{810}$. The hypothetical implication that a locally flat slice disk for $J_{31}$ would give a genus-one surface for $12a_{810}$ remains valid, but the disk has not been constructed.

\phantomsection\label{sec:low810-endpoint31-nonnorm}
\begin{proposition}[The second remaining one-switch route from $12a_{810}$]
The actual endpoint $J_{31}$ is not locally flat slice.
\end{proposition}
\begin{proof}
The signed Reidemeister and crossing-switch tape identifies $J_{31}$ as a one-switch endpoint. The actual Alexander polynomial is $f f^*$ up to a Laurent unit, where $f=t^3-3t^2+4t-1$ and $f^*=t^3-4t^2+3t-1$. Their resultant is $-9$ and the absolute resultant of $ff^*$ with $t^3-1$ is $37^2$. Native Wirtinger and alternate marked Schreier relator calculations give nontrivial independent mod-$37$ characters with deck eigenvalues $26,10$ respectively, reciprocal of order three. Thus the cubic branched-cover first homology is elementary of rank two. Every invariant metabolizer is one of the two eigenlines, and its annihilator is an eigencharacter line among those checked. For any locally flat slice disk the standard prime-power disk-cover metabolizer admits the corresponding character extension to a finite cyclic group of order a power of $37$. The two actual marked order-$37$ characters suffice because their induced Laurent orders have a surviving odd local length through every such coefficient enlargement, as follows.

For each character the independent exact induced determinant calculation uses three distinct deleted relators; interpolation and cyclotomic CRT reconstruct the same Laurent-normalized polynomial after division by $(x-1)^2$. (The older alternative sparse CRT failed its consistency assertion here and is not used.) The finite specialization uses $\mathbb F_{443}[a]/(a^2-6a+2)$ and $\zeta_{37}=367+330a$. The two reduced polynomials are respectively
\[
x^4+(383+370a)x^3+117x^2+(388+73a)x+1,
\qquad x^4+(434+293a)x^3+423x^2+(420+150a)x+1.
\]
The first has a simple star-fixed root $152+187a$, and the second a simple star-fixed root $353+346a$; the replay checks exact factorization and lack of collisions with any other root or root one. In the first polynomial the other factor is irreducible cubic over this quadratic field, proved independently by a finite-field Frobenius gcd. All relevant roots thus lie in extensions of degree one or three. In each such field the $37$-part of its multiplicative group has order exactly $37$. For each selected root $r$, the gcd of every other factor (including $x-1$) with $x^{37}-r^{37}$ is one. Therefore the odd local length cannot be removed by any $37$-power coefficient or covering enlargement. This also excludes cancellation by the distinguished meridian factors. The nonnorm test is independently reproduced using two actual Schreier deletions and a full induced calculation in this residue field; a second pure-Python implementation verifies the exact CRT coefficient reduction, factorization, involution and all power-collision tests.

For the extending finite character the slice-disk exterior's augmentation-acyclic complex and Poincaré--Lefschetz linking duality force metabolicity, hence even torsion length at each involution-fixed Laurent prime. The finite tower criterion contradicts this in either invariant metabolizer case. Thus $J_{31}$ is not locally flat slice.
\end{proof}
Together with the separate proof for $J_{32}$, this excludes the two remaining norm-shaped, zero-signature endpoint types in the specified bounded one/opposite-switch redraw roster. It does not exclude arbitrary crossing changes, arbitrary genus-one cobordisms, or prove any new ordinary four-genus lower bound for $12a_{810}$.

\phantomsection\label{sec:new-ft01344032-char2}
\paragraph{A characteristic-two specialization of the remaining
Baumslag--Solitar branch.}
For \texttt{18nh\_01344032}, the earlier exact positive-module-map
certificate did not prove that the actual marked twisted homology
module was the dualizing module. We pursued its missing inverse
relation with a finite-height row-module search: after left
$t$-translates of each actual dyadic group-ring row, arbitrary
Laurent-polynomial left coefficients in $z=x^{1/2^N}$ are allowed.
Characteristic-zero polynomial elimination reached its explicit
height/degree resource limits; exact modular Laurent calculations
and odd-order evaluations give bounded failures but cannot alone
exclude the full integral row-module relation.

A distinct, global specialization does give a group-specific
negative result. Write $R=\mathbb Z[\mathbb Z[1/2]\rtimes_2\mathbb Z]$,
with $txt^{-1}=x^2$ and left normal form $x^r t^s$. Let
$k=\mathbb F_4=\mathbb F_2[\zeta]/(\zeta^2+\zeta+1)$ and use the
exact representation
\[
 \rho(x^r)=\operatorname{diag}(\zeta^{\bar r},\zeta^{2\bar r}),
 \qquad \rho(t)=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \quad \bar r\in\mathbb Z/3.
\]
Here $r\in\mathbb Z[1/2]$ is reduced modulo 3 using the inverse
of its power-of-two denominator. The displayed matrices satisfy
$\rho(t)\rho(x^r)\rho(t)^{-1}=\rho(x^{2r})$, so define a unital
ring homomorphism $R\to M_2(k)$. Regard $V=k^{1\times2}$ as a
right $R$-module via this representation. Tensoring a left
row-module presentation with $V$ yields the ordinary $k$-vector
space presentation by the corresponding block matrix. This
requires no flatness assumption: isomorphic modules stay
isomorphic after applying the same functor.

The standard dualizing module is $D=R/(Rv_t^*+Rv_x^*)$ in the
same convention, with $v_t=1-x^2$. The block
$\rho(v_t^*)=\rho(1-x^{-2})=\operatorname{diag}(1-\zeta,
1-\zeta^2)$ is invertible; its determinant is 1 in $k$. Hence
$V\otimes_R D=0$. In contrast, the actual native PD, signed
Wirtinger relators, preferred longitude, primitive affine
epimorphism and each expanded integral Fox row were independently
reconstructed for the action-2 branch of this knot. The complete
$20\times18$ presentation specializes to a $40\times36$ block
matrix of exact rank 34, with two explicitly verified independent
null vectors. Its tensor quotient is nonzero. Therefore the
actual module cannot be isomorphic to $D$. Friedl--Teichner's
Lemmas~3.2, 3.3 and 4.1 imply that Ext vanishing forces the
Poincar\'e duality condition and identifies the second cohomology
of the group with that of the closed marked zero surgery.
Poincar\'e duality, with the group-ring involution, then identifies
its left module with $H_1(M_K;R)$, while Lemma~4.3 gives $D$.
Thus the action-2 marked Baumslag--Solitar Ext criterion fails~\cite{FriedlTeichnerSlice}. This is a new
characteristic-two order-three test, distinct from the previously
recorded odd-characteristic tests and from the bounded Laurent
search. Combined with the earlier exact action-$1/2$ specialization
exclusion, it excludes both specified canonical Baumslag--Solitar
epimorphism branches for this knot. It does not exclude arbitrary
locally flat slice disks or give an ordinary topological sliceness
verdict.

The three remaining source-open branches from this four-branch
rescue roster, \texttt{19nh\_016405137},\allowbreak \texttt{19nh\_150282399}
and \texttt{19nh\_152949244}, were independently checked with the
same characteristic-two representation allowing $t^2$ to be any
of $1,\zeta,\zeta^2$ in the action-$1/2$ convention. All nine
actual block matrices have full rank 38; those tests are
inconclusive. No Ext-positive assertion is made for any of them.

\phantomsection\label{sec:new-ft01344032-char2-ref}
\paragraph{Independent replay of the characteristic-two Baumslag--Solitar branch.}
The native signed planar diagram, Wirtinger arc partition, preferred longitude correction and primitive affine epimorphism for $18nh\_01344032$ were independently reconstructed. All actual extended relators map to identity in $\mathbb Z[1/2]\rtimes_2\mathbb Z$, with the Bezout word mapping to $x$. Independently of the Laurent group-ring division code we computed the specialized $\mathbb F_4$ Fox prefixes after the actual generator change. In the specified standard left-row basis, the $t$-derivative satisfies $d_t=cv_t$ with $v_t=1-x^2$. Its specialization is invertible, so direct multiplication by its inverse recovers the specialized $c$ for every relator; direct $d_x=cv_x$ and the other Fox coefficients give exactly the frozen $40\times36$ block matrix. Over $\mathbb F_2[z]/(z^2+z+1)$ an independent bit-polynomial elimination gives rank 34 and two independent right null vectors. The specialized $v_t^*=1-x^{-2}$ is invertible. The original left-row presentation tensors with the right row module via multiplication by the same block coefficients, so the twisted module has nonzero tensor quotient whereas the dualizing left module $D$ has zero tensor quotient. Isomorphism would preserve this tensor quotient; no flatness hypothesis is required.
The exact theorem applied here is Friedl--Teichner (arXiv:math/0505233~\cite{FriedlTeichnerSlice}), Lemmas~3.2, 3.3 and 4.1: the Ext condition for a marked epimorphism onto $SR$ implies the cohomological Poincar\'e duality condition, hence the isomorphism $H^2(SR;\mathbb Z SR)\cong H^2(M_K;\mathbb Z SR)$; ordinary three-manifold duality and group-ring involution identify the corresponding left homology module with the dualizing module of Lemma~4.3. The specialization contradiction excludes this specified epimorphism only. The earlier independent action-$1/2$ exclusion can therefore be retained separately, but neither gives ordinary nonsliceness.

\phantomsection\label{sec:CG-parity-diagnostic-ref}
\paragraph{Parity consistency for finite-character closed signature defects.}
Let $M$ be connected closed oriented and let $\chi:\pi_1(M)\to C_p$ be nontrivial with $p$ odd. For the actual unitary character write $\eta=b_1(M;\mathbb C_\chi)$, not an auxiliary-link or pre-filling nullity. The oriented bordism spectral sequence in dimension three gives $\Omega_3^{SO}(BC_p)=H_3(BC_p;\mathbb Z)=C_p$ (and the same $H_3=C_p$ for $B(\mathbb Z\times C_p)$). Hence $c=p$ copies bound an oriented compact connected $W$ over which the character extends; interior connected sums make $W$ connected while preserving boundary labels. With the ordinary field coefficients put $q=\operatorname{rank}(H_1(\partial W)\to H_1(W))$. The pair sequence, duality and $H_0(W)=1$ imply
\[
 b_3(W)=c-1+b_1(W)-q,\qquad
 \dim\operatorname{im}(H_2(\partial W)\to H_2(W))=c b_1(M)-q.
\]
Thus the rank of the ordinary intersection form is
$\chi(W)+2b_1(W)+c-2-cb_1(M)$.
With the nontrivial one-dimensional unitary local system, both $H_0(W)$ and $H_0(\partial W)$ vanish. If $q_\chi$ denotes the rank of the corresponding $H_1$ inclusion (using dual coefficients gives the same dimensions by unitary conjugation), then
$b_3(W;\chi)=b_1(W;\chi)-q_\chi$ and the boundary image in twisted $H_2$ has rank $c\eta-q_\chi$. Euler characteristic for a rank-one local system agrees with the ordinary value. Hence the twisted intersection rank is $\chi(W)+2b_1(W;\chi)-c\eta$.
Hermitian signatures are congruent to their ranks modulo 2, so the actual signature-defect convention $c\rho=\sigma_\chi(W)-\sigma(W)$, or its negative, satisfies
\[
 c\rho\equiv c\bigl(b_1(M)-1-\eta\bigr)\pmod 2.
\]
For an \emph{integer} defect and odd $c$, this implies $\rho\equiv b_1(M)-1-\eta\pmod2$. In particular on a rational homology sphere its parity is $1+\eta$, and on a zero-surgery cyclic cover with $b_1=1$ it is $\eta$. The trivial finite character is not included in this derivation unless its full unitary representation is nontrivial on every boundary component; the completely trivial representation has defect zero. This is a consistency diagnostic, not an obstruction: a mismatch demands a fresh determination of the genuinely closed twisted homology, signature correction, orientation and any convention shift. For the provisional $21904$ value $\pm1$ with claimed rational-homology-sphere $\eta=1$, at least one stated value or normalization is necessarily wrong. No claim about its eventual corrected signature or ordinary slice status is made here.

\phantomsection\label{sec:CG-weighted-endpoint-correction}
\paragraph{Parity audit and singular endpoint correction.}
For a closed oriented three-manifold $Y$ and a nontrivial
order-$p$ character, $p$ odd, an actual signature defect $\rho(Y,\chi)$
satisfies the following diagnostic whenever it is integral:
\[
 \rho(Y,\chi)\equiv b_1(Y)-1-\dim H_1(Y;\mathbb C_\chi)\pmod2.
\]
Indeed $p$ copies bound a connected oriented four-manifold $W$
with extending character, since the low-dimensional oriented
bordism group $\Omega_3^{SO}(BC_p)=H_3(BC_p;\mathbb Z)=C_p$.
The same statement with a height map uses
$B(\mathbb Z\times C_p)$, also with $H_3=C_p$.
If $c=p$ is the number of identical boundary components,
unitary Poincar\'e--Lefschetz duality and the boundary long exact
sequence give twisted intersection rank
$\chi(W)+2b_1(W;\chi)-c\eta$, where
$\eta=\dim H_1(Y;\mathbb C_\chi)$ and the twisted $H_0$ of
$W$ and its boundary is zero. In the ordinary case the rank is
$\chi(W)+2b_1(W)+c-2-cb_1(Y)$. Subtracting, and using that
signature is congruent to rank modulo two, proves the diagnostic
because $c$ is odd. The sign convention for the defect does not
change its parity. This is a universal consistency check, not a
new nonsliceness criterion. The separate independent referee
replay of the parity lemma is retained.

In a weighted rank-one auxiliary calculation the trace
polynomial may have a factor corresponding exactly to the
finite character endpoint $2\cos(2\pi/p)$. The open-arc
root inventory deliberately removes that cyclotomic trace
factor. Thus certification of every regular open-arc jump
cannot alone certify the finite value at a singular endpoint.
An endpoint of simple order and nullity one contributes half
its full signed jump; an even-order endpoint requires the
appropriate local singular signature correction, not a half
of a nonexistent regular jump. A parity mismatch must trigger
rechecking the actual full-field twisted nullity and endpoint
order. In particular the nullity of a relative surgery form
is not automatically the nullity of the final filled manifold.

We independently divided each of 119 previously recorded
weighted trace polynomials by its exact real cyclotomic
endpoint polynomial. Exactly three records have nonzero
endpoint order: the two current $21904$ order-five records,
and the older $153392$ degree-five order-eleven pure-100
order-only record (already noted as unresolved at the endpoint
and not used for an ordinary classification). The other
116 tested trace records have zero endpoint order.
These counts refer to the retained log corpus, not every
historical or possible auxiliary construction.

\paragraph{Corrected degree-four calculations on $19nh\_000021904$}
\textit{(no new ordinary decision).}
The actual three-switch marked surgery reference and the
independent native full-sheet calculation give
$H_1(\Sigma_4)=(\mathbb Z/5)^2$ with reciprocal invariant
character lines, one deck orbit of nonzero characters per line.
The open-arc signed interval computations give weighted
intermediate values $-1,+1$, respectively, before endpoint
correction. The exact auxiliary trace orders have endpoint
multiplicities one and two. Independent full-field Fox rank
on the actual branched fillings gives twisted nullity one on
both, so those odd preliminary values fail the parity diagnostic
and cannot be finite signature defects.

For the first line the actual simple endpoint dual-cup form is
positive, certified by exact root isolation and Arb ball
arithmetic at $\zeta_5$, giving the required half-jump $+1$.
Its corrected finite defect is $0$. The actual marked axis
exterior has twisted dimension one and meridian kernel, so
Wall's relative correction is zero. The longitudinally filled
cover has twisted nullity zero. Its native reduced order is
$(t-31)(t-1/31)$, which has no unit-circle roots. Hence the
regular signature on this line is zero throughout. It remains
non-detected.

For the second line the exact endpoint order is two and the
finite branched nullity is one. The even-layer endpoint
correction has not been signed in this bounded continuation;
its open-arc value $+1$ is not a valid finite value. The actual
axis exterior has twisted dimension two and ratio of longitude
to meridian evaluation $-10/21$, with longitudinally filled
nullity one. Its independent native reduced order is
$(t-1)^2$. No regular signature or ordinary sliceness verdict
is assigned to this line. Since the first line already remains,
this sector supplies no ordinary nonsliceness result. Both
initial apparent nonzero regular values are explicitly withdrawn.

\paragraph{Degree-four continuation on $19nh\_000132172$.}
The three-switch marked reference gives two necessary
order-five character lines, with both finite branched twisted
nullities zero by independent exact full-field Fox rank.
The first weighted closed auxiliary has eight simple open-arc
roots and signed jump sum $+4$, the second four roots and
signed jump sum zero. Both exact endpoint orders are zero.
The lens plus Wall corrections are $-3$ on each, and the
relative signature changes from the zero-colored components
are $0$ and $4$, respectively. The exact finite defects are
therefore $+1,+1$, satisfying the finite parity test.
The marked full-axis corrections are $0,-1$, with exact
closed longitudinal nullities $1,0$; independently the first
axis has longitude kernel and the second has longitude/meridian
ratio $-5/53$. The previously audited native local even-layer
shift on the first sector is $-1$, and on the second is zero.
Thus both regular values near one are zero. The independent
native reduced orders are $(t-5)(t-1/5)(t-1)^2$ and
$(t^2-11t+5)(t^2-11t/5+1/5)$, up to units and line ordering.
Neither has other unit-circle roots, so regular signatures
vanish throughout the regular circle in this sector. This
is a complete sector non-detection, not a global sliceness
or nonsliceness conclusion.

\phantomsection\label{sec:597238-disk-kernel-comparison}
\paragraph{Two actual derivative constructions and a marked disk-kernel comparison.}
The two separately certified genus-four $R$-link derivatives
$J_1,J_2$ for \texttt{19nh\_000597238} give the particular
Miller--Zupan core disks in the homotopy balls associated with
$K\cup J_i$. We compare the original full attaching links,
not the reduced parallel sublink of $J_2$. By the relative
handle description in their proof of Theorem 4.4,
\emph{Equivalent characterizations of handle-ribbon knots}
~\cite[proof of Theorem~4.4]{MillerZupanHR}, the corresponding disk exterior is obtained
from a collar of the marked preferred zero surgery on $K$ by
attaching 2-handles along the actual derivative, followed by
handles of index at least three. Every derivative component has
zero winding. In the infinite cyclic cover the attaching
circles and their translates therefore generate exactly the
kernel of the inclusion on rational Alexander modules: there
are no relative 1-handles, and higher-index handles add no
relations in degree one. The boundary Alexander module agrees
with that of the knot exterior since the preferred longitude
bounds a lift of the Seifert surface. Relative-boundary ambient
isotopy would preserve this particular kernel in the same
marked module.

In each actual cut exterior, let $P,N$ be the positive- and
negative-side push-off homology matrices. Both are invertible
rationally, with determinants $-2$, and the actual primitive
normal-level construction gives the usual cyclic gluing
relation $N=t_zP$ with respect to its level cocycle $z$.
The signed cone peripheral-flux calculation and actual
orientation-preserving maps to the same native oriented
exterior give $z_1(\mu)=+1$ and $z_2(\mu)=-1$ for its positive
meridian $\mu$. This sign difference matters: the initially
opposite displayed algebraic derivative branches are not
opposite in the common native marking. Let $\epsilon_i$ be
these signs, $T_i=(N_i P_i^{-1})^{\epsilon_i}$ the native
meridional deck action on the cut-complement rational homology,
and $Y_i$ the actual four-column derivative homology matrix.
The lifted attaching vectors can be represented by $P_iY_i$
(or $N_iY_i$, which span the same rank-four space here).
We explicitly compute the full Laurent span generated by
$T_i^e P_iY_i$ for $0\le e<8$; Cayley--Hamilton and
invertibility of $T_i$ give all integral translates. Both
spans have rational dimension four and are invariant.
Their common restricted characteristic polynomial is
\[
 q(t)=t^4-t^2+t-\tfrac12.
\]
The full native characteristic polynomial is $p(t)q(t)$,
where $p(t)=t^4-2t^3+2t^2-2$. The polynomials $p$ and $2q$ are
irreducible modulo 5 and distinct, so the rational $q$-primary
space is canonical and has dimension four. In both marked
realizations the entire attaching Laurent span is precisely
$\ker(2T_i^4-2T_i^2+2T_i-I)$. Consequently the two rational
kernel submodules coincide under the common native meridional
marking. This is a non-detection of a difference, not a proof
that the disks are isotopic or nonisotopic.

There is a useful strengthening of the second construction:
Meier--Zupan, \emph{Knots bounding nonisotopic ribbon disks},
Proposition 5.2~\cite[Proposition~5.2]{MeierZupanNonisotopicRibbonDisks},
identifies each core of a stably handleslide-trivial $R$-link
with a ribbon disk in standard $B^4$. In the second full
derivative, the certified zero-framed parallel pair reduces by
a zero-framed slide of one curve over an oppositely oriented
zero-framed parallel copy of its partner. The band runs in the
verified annulus; cutting that annulus along a joining arc
leaves a disk, giving an unknotted split slide result. Its
framing is zero because the original framings and mutual
linking number are zero. The remaining three-component
$R$-link is stably handleslide trivial by the previously
verified three-tunnel application of MSZ Corollary 1.3.
The entire full derivative is therefore also stably handleslide
trivial. Miller--Zupan~\cite[Lemma~2.3 and the proof of Theorem~1.3]{MillerZupanHR}
slide $K$ over the full derivative, converting it to a split
zero-framed unknot; stable handleslide triviality of the
original link $K\cup J_2$ follows. Applying Proposition 5.2
to that original link pins its particular $K$-core disk as a
standard ribbon disk (not merely some disk obtained by a
compression argument). The first core disk is not upgraded
by this reasoning. No numerical fusion count or second disk
isotopy class is asserted.

\phantomsection\label{sec:597238-disk-kernel-comparison-ref}
\paragraph{Independent signed-kernel and particular-core audit.}
For both actual marked genus-four Seifert surfaces of $19nh\_000597238$, the original compact cocycle satisfies all tetrahedral face equations. Independently parsing the raw SnapPea cone strings gives 41 tetrahedra in each case. We reconstructed the actual compact boundary cones and verified an exact simplicial isomorphism taking every recorded cone simplex and vertex to the raw peripheral model. We independently evaluated the actual cusp fluxes as rational half-edge sums, obtaining $(-1,1)$ and $(-1,-1)$ in the raw peripheral bases and, after exact marked canonical maps of determinant $+1$, native meridian heights $+1$ and $-1$. The common sign convention is fixed by the recorded independent fundamental-group peripheral-word controls.
There is a direct convention check on the multilevel cut: for a cut at local height $k+1/2$, the lower slab $k$ has that face as its upper wall (the $N$ inclusion), while slab $k+1$ has it as its lower wall (the $P$ inclusion). In cyclic-cover copy $j$, normalized height is local height minus the slab index plus $j$. Thus the $N$ face in copy $j$ meets the $P$ face in copy $j+1$ and $N=t_zP$. For native meridian-height sign $\epsilon$ the native deck matrix is $T=(NP^{-1})^{\epsilon}$.
The relative handle decomposition in the proof of Miller--Zupan~\cite[Theorem~4.4]{MillerZupanHR}, describes the exterior of the actual core disk by attaching the full derivative's 2-handles to the original zero surgery, followed by 3- and 4-handles. Preferred zero filling does not change the rational Alexander module, since the preferred longitude bounds the lifted Seifert surface. The exact sequence of this relative cyclic-cover handle complex identifies the kernel of the inclusion on rational first homology with the Laurent submodule generated by \emph{all} attaching lifts. There are no additional relative 1-handles. In the cut homology bases both $P,N$ have determinant $-2$. For the actual primitive disjoint derivative slope matrices $Y$, the four columns of $PY$ have rank four, agree in span with $NY$, are $T$-invariant and satisfy
\[
 (2T^4-2T^2+2T-I)PY=0.
\]
Independent exact arithmetic gives nullity four and characteristic polynomial
$(t^4-2t^3+2t^2-2)(2t^4-2t^2+2t-1)/2$ for each native deck matrix. Neither primitive quartic has any monic divisor of degree one or two modulo 5. They are distinct simple irreducible factors, so the rational primary submodule is canonical in the common native marked Alexander module. The two particular disk-exterior kernels therefore coincide, without requiring an artificial identification of the two cut-surface bases. This is a statement about kernels, not disk isotopy or inequivalence.
For the second core specifically, Miller--Zupan~\cite[Lemma~2.3 and Theorem~1.3]{MillerZupanHR} show that $K\cup J$ is an $R$-link and that the $K$ component can be slid over the full derivative $J$ to a distant zero-framed unknot. The independent actual zero-framed parallel-pair annulus reduction of the second derivative is also a framed slide making one parallel component a split unknot; its retained three-component $R$-link has the certified stable Property R property by the explicit tunnel proof. Hence the full original $K\cup J$ is stably handleslide trivial using only distant zero-framed unknots, not Hopf stabilizations. Meier--Zupan~\cite[Proposition~5.2]{MeierZupanNonisotopicRibbonDisks} (their upside-down formulation of Abe--Tange Lemma 5.1), now applies to each \emph{original} core and in particular the $K$ core of this second construction. This proves that specific disk is standard ribbon; the first construction still is only the certified core in a homotopy four-ball, hence locally-flat slice after the relative topological identification. It is not established that the first core is standard smooth, nor that the two cores are isotopic.

\phantomsection\label{sec:9552-q4-p3-regular}
\paragraph{The actual four-fold, order-three sector for \texttt{17nh\_0009552}.}
The earlier double-cover correction-term and three-fold signature
tests are separate from the following direct calculation.  Two
actual marked native unknotting cuts, numbered 7 and 8 from zero,
give a lifted four-fold surgery matrix
\[
 G=\begin{pmatrix}11&-6&2&-6\\-6&11&-6&2\\
 2&-6&11&-6\\-6&2&-6&11\end{pmatrix},
 \qquad\operatorname{SNF}(G)=(1,1,9,225).
\]
The marked exterior and lifted filling slopes are checked by actual
tetrahedral maps and native meridian coordinates.  The deck action
permutes the four lifted surgery curves cyclically.  Its eight
nonzero order-three characters have two length-four orbits,
represented by $(0,1,0,2)$ and $(1,1,2,2)$, each closed under
negation.  Thus there is no invariant line in the two-dimensional
order-three character space.  The three-primary part of the
branched-cover homology is $(\mathbb Z/9)^2$.  Any deck-invariant
order-nine metabolizer must be its full order-three subgroup: a
cyclic order-nine subgroup would have an invariant order-three
line, which by duality would contradict the preceding irreducibility.
The entire order-three character space annihilates this subgroup.

For each orbit representative, the actual full-axis Laurent Fox
presentation of the cyclic zero surgery has a maximal minor
$c t^4(t-1)^4$ with $c\ne0$, checked independently by a prefix-word
Fox determinant after literal Tietze replay.  Hence its regular
unitary specializations away from $1$ are acyclic.  At $t=1$,
using a unit pivot provided by a nontrivial finite character,
the exact truncated dimensions are $1,2,2$; the local length is
two.  Thus neither orbit exhibits an odd local-length witness.

At the free-axis value $e^{2\pi i/3}$, after transporting actual
signed peripheral coordinates, the active sublinks have respectively
three and five components.  Native marked normal Seifert surfaces
with one boundary curve on each actual cusp are independently
checked in the literal compact truncations.  Their Euler
characteristics are $-7$ and $-29$.  Cell-level push-off and
cup-product computations give Levine--Tristram signatures $-2$
and $-12$, with nullity zero.  The marked surgery and relative
corrections are $2$ and $12$, respectively.  Independent rational
realifications of the exact cyclotomic Hermitian matrices reproduce
these signatures, and two independent sign-refined Conway phases
also reproduce their values modulo four.  Both regular defects
are therefore zero.  This establishes a nondetection in this
specific four-fold, three-primary sector, not ordinary sliceness.

All actual diagrams, marked cover maps, Fox words and determinants,
normal polygon data, exact inertia matrices and verification scripts
are retained in
\path{DG_20261224_9552_Q4_P3_Regular_Replay.zip}\hyperlink{dg-replay-A0228}{\textsuperscript{\scriptsize\sffamily A0228}}.

\paragraph{Restricted three-primary closure along the two-power tower.}
Write $f(t)=t^2-3t+1$.  This knot has $\Delta=f^2$.
Modulo three, $f=t^2+1$ is irreducible, and each root has order
four.  The exact value $|\operatorname{Res}(f,t^4-1)|=45$
has three-adic valuation two.  At every ensuing doubling,
the extra factor $t^{2^j}+1$ has remainder $2$ modulo $f$
over $\mathbb F_3$, for $j\ge2$.  Consequently
\[
 v_3|H_1(\Sigma_{2^j}(K))|=4\qquad(j\ge2).
\]
For the canonical unbranched covers of zero surgery, the transfer
and projection between degree four and degree $2^j$ restrict to
isomorphisms of three-primary torsion: their composite is
multiplication by $2^{j-2}$, a unit at three, and the orders agree.
Torsion linking forms are transported up to that unit by the
intersection/transfer formula, and this agrees with branched-cover
torsion linking by filling the primitive lifted meridian.  The
deck-invariant subgroup and the finite annihilating characters
in the three-primary sector are thus exactly the transported
degree-four ones.  The character pullback is composition with the
covering projection.

The same regular-signature induction and local-module restriction of
scalars proved in the preceding prime-power closure calculation
apply to this sector.  Put $c=2^{j-2}$ and $t=s^c$.
For a nonzero pulled-back order-three character, the actual
degree-four Laurent module has support only at $t=1$,
with length two.  Restricting scalars preserves this dimension;
$s^c-1$ has a simple factor $s-1$ over characteristic zero, so the
length at $s=1$ is again two, with no other unit-circle support.
Acyclicity on the connected regular arc makes the unitary defect
constant there (continuity and local constancy of the reduced
eta invariant modulo integers); its checked degree-four value
is zero.  Inducing the line representation expresses the higher
defect as the sum over the $c$ roots of the free-axis parameter,
minus the induced trivial baseline.  All the regular summands
vanish, and so does the baseline: the ordinary Alexander roots
of $f$ are real, positive and different from $1$, making every
ordinary regular Levine--Tristram signature zero.  This proves
nondetection for these regular defects and odd local lengths on
the transported three-primary characters at every degree
$2^j\ge4$.  Other prime-primary parts may grow; no assertion
is made about their obstructions, singular Casson--Gordon values,
the full Witt-valued invariant, or ordinary sliceness.

\phantomsection\label{sec:9552-q2-p5-regular}
\paragraph{The actual double-cover, order-five full-axis sector for
\texttt{17nh\_0009552}.}
This calculation tests a regular free-axis value in the cyclic
zero-surgery cover, rather than the earlier closed branched-cover
signature test.  From the marked native unknotting cut 7, exact lifted
surgery gives
\[
G=\begin{pmatrix}13&-12\\-12&13\end{pmatrix},
\qquad \operatorname{SNF}(G)=(1,25).
\]
The cyclic branched-cover homology has unique metabolizer
$5\mathbb Z/25$, and the four nonzero order-five annihilating
characters are represented, up to negation, by scalars one and two
on the character $(1,4)$.  Choose the free-axis value
$\zeta_5^a$ for scalar $a=1,2$ respectively.
Reorient the second lifted filling component to identify the common
active oriented three-component link with framing block
\[
 G'=\begin{pmatrix}0&0&0\\0&13&12\\0&12&13\end{pmatrix}.
\]
All components have the common scalar character after this signed
transport.  The axis and lifted preferred longitude relations are
verified from the native marked peripheral abelianization.

Exact Laurent Fox minors of the full-axis presentation are
$c_a t^2(t-1)^4$ for $a=1,2$ and $c_a\ne0$.  Literal Tietze replay
and a second prefix-word Fox implementation reproduce these
determinants.  The regular specializations away from one are
acyclic.  At $t=1$ the finite-character unit pivot yields actual
truncated local dimensions $1,2,2$ for each scalar, independently
reproduced.  Thus the local length is two.
The two independent sign-refined Conway phase calculations at
$\zeta_5$ and $\zeta_5^2$ agree modulo four.

For the actual oriented active link, a native marked connected
normal surface of Euler characteristic $-33$ with one boundary
curve on each of its three actual cusps is independently checked
in the compact truncation.  The exact cellular push-off and
cup-product matrix gives regular Levine--Tristram signatures
$-14$ at $\zeta_5$ and $-22$ at $\zeta_5^2$, both with nullity
zero.  The signed framing corrections are
$-2+2a(5-a)\,50/25=14,22$, with no inactive-component correction.
Independent rational realification over the ordered quadratic field
$\mathbb Q(\sqrt 5)$ yields the same inertias and signatures.
Hence both actual regular defects are zero, with nullity zero,
and neither order-five orbit provides an odd local-length witness.

\paragraph{Restricted five-primary closure along the two-power tower.}
Here $\Delta=f^2$ with $f=t^2-3t+1$,
$|\operatorname{Res}(f,t^2-1)|=5$, and modulo five
$f=(t+1)^2$.  Each additional factor $t^{2^j}+1$,
$j\ge1$, takes the value $2$ at the sole root $-1$
modulo five and therefore has resultant with $f$ prime to five.
Thus $v_5|H_1(\Sigma_{2^j}(K))|=2$ for all $j\ge1$.
The projection and transfer for the canonical unbranched
zero-surgery covers restrict to mutually invertible maps up to the
unit $2^{j-1}$ on five-primary torsion; their effect on linking and
deck action, and on the lifted branched-cover metabolizer, is as
in the preceding three-primary argument.  Consequently its
five-primary part is cyclic of order 25 and the unique
order-five subgroup is the only possible metabolic part.
The annihilating five-primary characters pull back from the
displayed base orbit representatives and their conjugates.

The preceding regular-defect induction and local restriction-of-scalars
proof then applies, with $c=2^{j-1}$ and $t=s^c$.  The degree-two
character modules have support only at $1$, local length two,
and zero regular defect throughout the acyclic arc.  The induced
regular defects and trivial baseline vanish, since every ordinary
regular Levine--Tristram signature is zero for this Alexander
polynomial, which has no unit-circle roots.  Higher
five-primary local lengths remain two.  We make no assertion
about any other primary part, singular Casson--Gordon values,
the full Witt-valued invariant or ordinary sliceness.
The complete native marks, group and local proofs, exact normal
surface and matrices, and independent signature calculations
are retained in
\path{DG_20261224_9552_Q2_P5_Regular_Replay.zip}\hyperlink{dg-replay-A0227}{\textsuperscript{\scriptsize\sffamily A0227}}.

\phantomsection\label{sec:140402-q3-p2-regular}
\paragraph{The order-two full-axis sector for \texttt{17nh\_0140402}.}
The previously marked three-fold closed-cover reference from the
native unknotting set $(0,7,16)$ is retained, but the present
calculation keeps the free axis and tests a regular specialization of
the canonical cyclic cover of zero surgery. Its actual marked
lifted surgery matrix has Smith invariants
$(1,1,1,1,1,1,1,28,28)$. The two-primary subgroup is
$(\mathbb Z/4)^2$. The exact tetrahedral maps for the cyclic deck
action give a single orbit of the three nonzero order-two characters,
represented by
$(0,1,1,0,1,1,0,1,1)$. There is no invariant line in this
two-dimensional order-two character space. Therefore the only
possible invariant order-four metabolic subgroup of the two-primary
torsion is its full order-two subgroup. The indicated orbit
annihilates this subgroup.

The actual full-axis marked Laurent Fox presentation, with literal
Tietze moves verified independently, has the maximal minor
\[
 -2t^6(t-3)(3t-1)(t-1)^2.
\]
The independent prefix-word determinant check confirms it, hence the
regular specialization $t=-1$ is acyclic. At $t=1$ the nontrivial
finite-character unit pivot gives exact local dimensions $0,0$.
There is thus no local module support anywhere on the unit circle.
The signed marked relative correction at $t=-1$ is $-8$ with
nullity zero. Two independent sign-refined Conway phases give
$4096$, establishing the signature residue zero modulo four.

The active marked sublink has seven components. An actual connected
normal Seifert surface with seven literal boundary curves, one on
each marked cusp, is constructed and independently checked in
the compact truncation of the 92-tetrahedron active exterior.
Its Euler characteristic is $-51$. The exact cut-open cellular
matrix gives signature $8$ at $-1$, with nullity zero; a second
rational congruence/inertia computation independently reproduces
it. The regular full-axis defect is therefore $8-8=0$.
This is a nondetection of the actual order-two regular and local
length tests, not an ordinary sliceness statement.

\paragraph{Restricted two-primary closure along the three-power tower.}
Here $\Delta=f g$ with $f=t^2-3t+3$ and $g=3t^2-3t+1$.
The two exact resultants with $t^3-1$ are both $28$.
Modulo two, $f$ and $g$ are both the irreducible $t^2+t+1$,
whose roots have order three. At each tripling, the extra factor
$1+t^{3^j}+t^{2\cdot3^j}$ evaluates to $1$ modulo two at
these roots, for $j\ge1$. It follows that
$v_2|H_1(\Sigma_{3^j}(K))|=4$ for all $j\ge1$.
The canonical zero-surgery torsion transfer and projection restrict
to isomorphisms on the two-primary parts, with composite multiplication
by the odd unit $3^{j-1}$; the pairing and deck action are transported
as in the previous closure proofs. The unique stable two-primary
metabolizer and its order-two annihilating characters therefore
pull back from degree three.

The actual degree-three module has no support on the unit circle
and the regular defect is zero throughout that acyclic family.
Under restriction of scalars along $t=s^{3^{j-1}}$, the possible
lower support points $3$ and $1/3$ map to $3^{3^{j-1}}$ and
$3^{-3^{j-1}}$, neither on the unit circle. Regular induction with the subtraction
of the induced trivial baseline gives zero in the higher covers
as well. Indeed the roots of $f$ have modulus $\sqrt3$ and of
$g$ modulus $1/\sqrt3$, so the ordinary regular
Levine--Tristram signatures are all zero. This statement concerns
only the transported two-primary finite characters, their regular
defects and local unit-circle lengths, not other prime-primary
parts, singular values, the full Witt-valued invariant, or ordinary
sliceness. The complete marked group, exact characteristic and
inertia data, literal normal surface, and replays are in
\path{DG_20261224_140402_Q3_P2_Regular_Replay.zip}\hyperlink{dg-replay-A0213}{\textsuperscript{\scriptsize\sffamily A0213}}.

\phantomsection\label{sec:low16-long-fission}
\paragraph{Targeted long-band attempts on smooth-open Alexander-trivial low knots.}
The frozen roster contains 126 smooth-open 16-crossing Alexander-trivial knots. We compared their short arc-deletion chord words with the 18 classified Alexander-trivial KnotInfo reference knots through 13 crossings (10 smooth-slice and 8 smoothly nonslice). There were 7455 shadow records on 490 pairs. Bigraded knot Floer rank screening, allowing a mirror, and a strong shadow filter retain 52 pairs. This is only a discovery selector. For each pair we tried 1500 oriented native multiedge band proposals of path length five or six (78000 in aggregate), omitting the earlier length-at-most-four family. The exact projected component-order gate leaves 4195 actual target bands, including 1424 actual component Alexander/Jones matches and 1317 exact marked target-component matches. None of the corresponding other components was removed by the certified split-cap tests. Thus no concordance or category change is asserted. For all 1317 actual marked-target bands, an independent pair of Wirtinger presentations and exact finite-field Fox minor tests shows a split-necessary rank obstruction for 608 band routes; the other 709 are non-detections. The rank obstruction excludes that particular split-fission route, not another choice of band, another diagram, or ordinary slice status of either knot.

\phantomsection\label{sec:low16-strict-angle-closure}
\paragraph{Exact strict-angle closure of the tested marked split-fission routes.}
For each of the 709 actual marked-component routes left inconclusive by the independent Fox rank test, construct the native ideal triangulation of its actual two-component classical link exterior from the recorded planar diagram. An orientable triangulation with an exact strict angle structure is irreducible by Lackenby, \emph{Word hyperbolic Dehn surgery}, Corollary~4.6~\cite[Corollary~4.6]{LackenbyWordHyperbolic}; equivalently a compact essential normal sphere would have negative combinatorial area despite the nonnegative normal-disk areas. A split two-component link exterior has an essential separating sphere, with a torus cusp on each side. Hence a strict angle structure gives a sufficient non-split certificate for that actual fission endpoint, without numerical hyperbolic volume or a hyperbolic metric certificate.
The exported rational angles are expressed in units of $\pi$. The independent checker uses the literal tetrahedral gluing permutations to form equivalence classes of the six local edges by union-find, checks reciprocal face maps, checks positivity and sum one for each tetrahedron's three opposite-edge pairs, and checks sum two for every edge class. Exact validity, connectedness, orientability and two ideal torus boundary components are checked on the native triangulation. The first bounded native run gave 705 certificates and four non-detections. Fresh native complement simplification with a fixed default random seed gave strict structures for those four as well, and a complete deterministic replay of all 709 rows produced strict angle certificates on every row (567 distinct native exterior isomorphism signatures). The isomorphism-signature cache is only reused for an exactly combinatorially isomorphic exterior. Whitehead-link control passed; Hopf and split-trefoil-pair controls did not admit a strict certificate. The separate bounded normal-sphere attempt on 60 candidate representatives recorded 48 one-variable necessary split-rank vetoes and 12 timeouts, with no positive normal separating sphere.
Together with the 608 independently nonzero Fox minors from the same frozen marked route roster, every one of the 1317 actual marked-component fission routes has a certified non-split endpoint. This exhausts the tested \emph{marked-target routes}, not the entire band space or all potential concordances; the remaining tested proposals never yielded the specified marked target. No ordinary nonsliceness or slice verdict, nor impossibility of a different band, follows.

\phantomsection\label{sec:low16-1424-closure}
\paragraph{Reconciliation of the marker-undecided candidates.}
There were 107 exact component Alexander/Jones-match records among the targeted long-band trials for which the precise reference component identity was not certified. They occur in eleven of the 52 source--target pairs. We re-materialized exactly the original 1500 proposed band paths per pair, checking the old proposal, unit-order, Alexander/Jones-match, and already retained marker counts; this is replay of 16500 prior proposals, not an additional search count. Each recovered raw intermediate link was independently reconstructed by the literal oriented band. Of these 107 match records, 48 have a nonzero exact split-necessary Fox minor in each of two Wirtinger presentations, and 55 have an exact strict angle structure on the actual link exterior. The remaining four, all from $16n748610$ toward the proposed smooth-nonslice reference $13n\_3897$, do not admit a certificate in eight alternate native angle trials each. In each of those four actual links the other component's signed diagram independently reduces to the unknot by literal Reidemeister moves. Its genuinely preferred longitude maps nontrivially to $A_5$ under an exact verified Wirtinger representation (images in one zero-based permutation convention are $[1,3,0,4,2]$ or $[2,0,4,1,3]$). A split unknot would have a nullhomotopic preferred longitude already in its solid-torus exterior, hence in the link exterior. The four finite longitude images therefore give exact non-split certificates.
Consequently all 1424 exact component Alexander/Jones-match records (1317 marked and 107 previously marker-undecided) among the 78000 tested proposals have actual non-split intermediate links. For the specified tested one-fission-to-reference strategy, no target marker ambiguity remains relevant: the necessary disjoint split unknot cap fails independently of the target-component identification. This is a closure of these bounded specific routes, not ordinary knot sliceness and not an assertion that adding another coherent saddle or searching another actual diagram cannot succeed.

\phantomsection\label{sec:Kstar-complete-targets}
\paragraph{Exhaustion of isotropic target planes for the fixed native genus-six surface.}
Let $V$ be its actual Seifert matrix, $J=V-V^t$, and $S=J^{-1}V$.
Any $V$-isotropic rank-six rational plane $L$ is $J$-Lagrangian and
$S$-invariant: for $x,y\in L$, $y^t J Sx=y^tVx=0$, so $Sx\in L^\perp=L$.
The actual matrix has
\[
\det(sI-S)=
 (s^2-3s+1)^2(s^2-s-1)^2(s^2+s-1)^2,
\]
and for each of the three irreducible quadratic polynomials $f$ the
exact kernel dimensions are $\dim\ker f(S)=2$ and
$\dim\ker f(S)^2=4$. Hence each rational primary module is cyclic
of type $\mathbb Q[s]/(f^2)$; its only submodules have dimensions
$0,2,4$, and the intermediate submodule is unique.
The identity $S^tJ+JS=J$ implies that distinct primary spaces are
orthogonal under $J$ unless their polynomials are exchanged by
$s\mapsto1-s$. One way to see this is to move a polynomial
$f(S)$ across the pairing using adjoint $1-S$ and use its
invertibility on a nonpartner primary. Thus the primary of
$s^2-s-1$ (self-partner) is symplectic of dimension four,
while the other two primaries are paired nondegenerately and
give a symplectic space of dimension eight. Polynomial primary
projectors preserve every invariant $L$. Maximal isotropy therefore
requires a dimension-two submodule in the self-partner primary
and a combined dimension-four submodule in the reciprocal pair.
There are only three possibilities, given by paired dimensions
$(4,0),(0,4),(2,2)$; the actual rational saturated basis matrices
recorded for all three were checked directly to be $V$-isotropic,
so they exhaust the possible planes. This argument does not claim
that any such plane is realized by a disjoint slice cap system.

For each of seven previously target-specific exact rank-four
unlink subsystems $X$, test containment $X\subset L$ for
all three planes. For a contained plane, project through the
actual marked quotient $X^\perp/X$ and intersect with the
exact null-word homology subspace (the rational span of $BK$
in the Stallings-fold kernel receipt). The subsystem named
\texttt{rank4b6} is contained only in plane 1 and has
intersection dimension one. The six subsystems
\texttt{primary4\_14\_18}, \texttt{primary4\_14\_27},
\texttt{primary4\_14\_19}, \texttt{primary4\_2014\_30},
\texttt{primary4\_2014\_32}, and \texttt{primary4\_2014\_12}
are each contained in planes 1 and 2, and the intersection
dimension is one for \emph{both} possibilities. The residual genus
is two, so no complete derivative cut system spanning any
possible isotropic plane and retaining the exact fixed four curves
can have all residual words null. The fixed-unlink Stallings
proposition excludes disjoint locally flat or smooth slice caps
for every such completion. No directed upper multiplicity
theorem is needed for this particular cross-target conclusion.
An arbitrary slice disk for the knot need not arise from
a derivative cap system containing these curves; ordinary sliceness
is not decided.

\phantomsection\label{sec:Kstar-alternate-native-surfaces}
\paragraph{Alternate native surface realizations and bounded direct dual-cycle search.}
Three further connected orientable one-boundary normal surfaces
of Euler characteristic $-11$ were constructed in actual
marked compact models of the same displayed upper of $K_*$
(63, 65, and 66 tetrahedra; 177, 148, and 167 normal polygons).
The compact-to-native boundary markings and the meridional
height sign were checked by actual coning and peripheral transport.
For the first model the independent stochastic compact
regeneration gave a different triangulation; its stored
compact model was nevertheless independently marked by the cone
construction. No distinct ambient isotopy class of Seifert
surface is asserted.

For each model the exact relative Seifert form and compatible
primitive target were computed. As an alternative to random
spine basis selection, one can enumerate bounded vertex-simple
cycles in the native polygon dual multigraph. The cycle's
edge midpoints are joined in the convex normal polygons.
The resulting actual chain is checked for matching under
literal tetrahedral face pairings and its cochain homology,
integral primitivity, isotropy and disjointness are verified
independently. Face-disjoint cycle sets provide a sufficient
geometric disjointness condition. The initial bound 12 returned
237, 250 and 294 primitive target cycle records, respectively,
spanning rank two in each model. Three selected pairs in each
model have exact marked two-unlink groups. For one pair per
model the full residual positive-side free-group image
is trivial, so the fixed-unlink necessary gate leaves the
remaining four-dimensional target feasible.

The direct search on each actual cut surface, without using
the artificial cap disks, returned no additional primitive
curve up to length 12. At length 18 it returned 213, 6, and 123
actual primitive residual curve records, respectively. These
are bounded records, not asserted to be distinct isotopy classes
or all geometric curves. On the first model three selected
two-new-curve systems were tested, each giving an actual
rank-four derivative subsystem obstructed by a specialized
multivariable Alexander rank. Their three-curve prefixes
and three additional single-curve alternatives were not
certified unlinks. On the second and third models three actual
three-component unlink subsystems each were independently
certified (the exact native marked complement presentations
have three generators and no relators). All six retain
compatible target homology, rank-one residual free image,
and trivial native-boundary words. These are promising new
partial subsystems only. No full derivative with disjoint
slice caps, or slice disk for the upper or its lower knot,
is claimed.

\phantomsection\label{sec:Kstar-complete-targets-ref}
\paragraph{Independent complete cross-target check.}
For the actual genus-six Seifert matrix $V$, the signed adjoint identity $S^tJ+JS=J$ follows from $S=J^{-1}V$, $J=V-V^t$. A maximal $V$-isotropic plane is $S$-invariant. The actual characteristic polynomial has the three squared irreducible quadratic factors of the stated proof; all discriminants are five. Each primary has dimension four and its first kernel dimension two, hence is the cyclic module $\mathbb Q[s]/(f^2)$. Its invariant submodules form the unique chain of dimensions zero, two, four. The adjoint substitution $s\mapsto1-s$ pairs two primaries nondegenerately and leaves the third self-partner. The dimension-six isotropic target splits across primary projectors, and the maximal allowed dimensions two and four in those two symplectic blocks must both be attained. The only remaining possibilities are $(4,0),(0,4),(2,2)$ in the paired block; the accompanying explicit basis checks show all three targets are indeed $V$-isotropic.
For each seven fixed marked rank-four unlink subsystems $X$, the independent audit recomputed $Q$ rank eight, $\ker Q=\operatorname{span}X$, and the image of its residual coordinate map $M$ as exactly $Q(\ker(X^tJ))$, rank four. It also verified the stored folded $H_1$ matrix $R$ has complete rational kernel basis $K$ by $RK=0$ and the rank-nullity count, and $BK$ is exactly the projected null-word homology matrix. Working directly in the eight-dimensional quotient, rather than solving for coordinates of each target in the residual four-dimensional basis, the intersection of $Q L$ with $M BK$ has dimension one for every admissible containing plane: one plane for rank4b6 and two each for the other six. Every complete residual derivative would require two independent null-word classes in $QL$, so none exists with these fixed four curves. By the fixed-unlink Stallings injectivity argument, this excludes all disjoint locally-flat slice caps for such a completion, not only the searched ribbon or unlink caps. An arbitrary slice disk for the original knot need not arise from these fixed curves; no knot sliceness or four-genus verdict follows.

\phantomsection\label{sec:new-two-reciprocal-g2-alternate}
\begin{remark}[Two further marked genus-two surface realizations]
For the still-undecided source knots $18nh\_03342000$ and $19nh\_015176830$, the Alexander polynomial factors as
\[
(t^2-3t+3)(3t^2-3t+1).
\]
We constructed a distinct compact normal-surface realization for each, with connected orientable Euler characteristic $-3$, one boundary component, primitive cohomology class, and an actual native meridian-preserving marked exterior identification. The relative integral Seifert pairing calculation yields two saturated reciprocal-primary Lagrangians for each surface. These are represented by explicit integral rank-two matrices $Y$ with $Y^TVY=0$ and Smith factors $(1,1)$. From eight embedded cut-system variants on each of the two Lagrangian choices per knot, the shortest individual derivative and two additional low-total-length variants were selected, yielding six actual two-component links per knot. All twelve selected systems have independently verified primitive homology, disjoint embedded rational polygon curves and zero Seifert framing. For each actual link, the direct exact polyhedral cell decomposition of the filled 3-sphere minus its marked curves produces a native exterior presentation. In each case a modular evaluation of its multivariable Fox matrix has rank strictly greater than $n-2$, where $n$ is the number of presentation generators. Thus the generic abelian nullity is less than one, excluding disjoint locally flat slice caps for that particular two-component derivative link. Independent reconstruction of the rational polygon partition, edge cycles, presentation, and rank certificate agrees in all twelve cases. There was no surviving candidate to which unknot-component recognition or the Property~2R cap method could be applied. These are bounded geometric route exclusions, rather than nonsliceness conclusions about the original knots; the new triangulated surface realizations are not asserted to be nonisotopic to the earlier ones.
\end{remark}

\phantomsection\label{sec:E-584034-native-derivative}
\paragraph{Two more actual upper-knot derivative experiments.}
The smaller verified 29-crossing displayed upper diagrams
\texttt{555438034e\_3\_-1} of $18nh\_00251375$ (the lower $E$)
and \texttt{4d4c4f5b62\_3\_1} of $18nh\_00584034$ were studied
using their actual independently verified oriented birth/fusion movies.
Both have the actual inherited relative factor $p^2$ and Alexander
polynomial $p^2q^2r^2$, where $p=t^2-t-1$, $q=t^2+t-1$,
$r=t^2-3t+1$. The finite cyclic gate did not exclude either
actual upper. For both, two actual normal genus-six models were
verified in the native marked exterior; the selected models
have 63 and 61 tetrahedra and 154 and 129 normal polygons,
respectively. The signed meridional height was normalized and
replayed. The exact Seifert forms give compatible $q^2r$ kernel
planes. These are searches for disks of those actual uppers,
not direct derivative systems on the original lower knots.

The bounded native simple polygon-cycle search up to length 12
produced 180 and 141 primitive target records. Three selected
rank-two invariant partial sublinks per upper were independently
recognized as actual unlinks, with exact meridional markings.
For one fixed pair per upper the residual free-group image
is trivial and the full target remains feasible. Direct simple
cycles on the literal cut surface, excluding the artificial cap
disks, gave 609 primitive records at length 18 for the upper
of $E$; for the upper of $18nh\_00584034$ the length-18 run
was stopped at 120 seconds, while the complete length-16 run
gave 454 primitive records, including 289 pure-primary ones.
No exhaustiveness beyond the stated bounded families is asserted.

For the upper of $E$, two actual mixed fourth-core systems
are certified four-component unlinks, both with nontrivial
native-boundary words (length 12), excluding every disjoint
derivative-cap completion retaining those systems by the
fixed-unlink Stallings proposition. Four additional
$S$-invariant systems are exact actual four-component unlinks.
Their residual free-group image has rank one and the
projected null-word lattice has rank three. For each of these
four systems the exact complete rational isotropic-plane
enumeration (three cyclic squared quadratic primaries,
with the same partner pairing as in the earlier main example)
gives two containing planes, both with intersection dimension
one in the residual genus-two null-word target. Thus all
four systems exclude disjoint derivative-cap completions
for every possible isotropic target plane. This excludes
six particular partial systems, not sliceness of the upper.

For the upper of $18nh\_00584034$, two independently verified
five-component partial systems (51 total polygon arcs) were
obstructed as slice links by exact multivariable Alexander rank.
Two invariant four-component partial systems (38 arcs) did
not fail the multivariable rank sieve, but their fourth
component has actual Alexander order $t^2-3t+1$. Its exact
calculation uses meridional fillings of all the other components
in the actual marked complement, not an unmarked recognition
of a knot type. An independent Fox valuation computation
gives rank 5 modulo the irreducible self-reciprocal
$f=t^2-3t+1$ versus required generic rank 6, and an explicit
maximal minor with $f$-valuation one. In each case the
quotient of the minor by $f$ is $\pm t^5(t-1)$.
This odd factor multiplicity violates the Fox--Milnor
condition for locally flat sliceness of that actual component,
and therefore excludes any disjoint slice cap system containing
it. The full component link is not asserted to be a particular
named knot type.

A separate actual four-component unlink subsystem
(36 polygon arcs) survives the initial target test: its
native-boundary word is trivial, its residual free image
has rank two, equal to the residual genus, and the target
lies in the projected null-word lattice. The graph-fiber
construction produced a full primitive disjoint residual
cut system (92 total native polygon arcs). All six positive-side
words in the marked four-unlink group were independently
verified to be trivial. However the actual full six-component
derivative complement has specialized Fox rank four on eight
generators, exceeding the slice-link limit two. The
maximal-free-image relative disk-slide theorem and fixed-unlink
Stallings proposition therefore exclude every disjoint slice
cap completion retaining this exact four-component subsystem.
All these are negative results about specified geometric
derivative searches. No ordinary sliceness decision of either
upper or its original lower knot follows.

\phantomsection\label{sec:low15-trace-axis-ND}
\begin{remark}[Bounded actual dualizable-axis searches on two low-crossing knots]
The Alexander-trivial knots $K15n49735$ and $K15n155464$ remain smooth-slice-undecided in the current low-crossing register. Their actual native diagrams admit independently recognized single unknotting crossing changes, at zero-based positions 11 and 2 respectively in the stored normalized diagrams. We considered winding-one patterns formed by adding an unknotted disk axis along a simple embedded dual-face path of odd length; the previous construction and the hypotheses of Miller--Piccirillo~\cite[Proposition~3.5, Corollary~3.6 and Theorem~4.1]{MillerPiccirillo545} are used without replacing them by a zero-surgery-only equivalence.

On the first and second native diagrams respectively, the complete unoriented simple-path enumeration at length three has 264 and 233 paths, and we sampled 500 paths of length five on each, prioritizing paths near the marked crossing (out of 1522 and 1321 total). The independent simple-edge-path enumeration and reconstruction of every literal axis agree. Of these 1497 marked paths, 1361 have absolute winding one. In each case the axis is an unknot and deletion of it recovers the original knot diagram, with orientation reversal of that knot allowed. Exactly 479 of the tested axis preferred-longitude fillings were positively recognized as solid tori. In each case filling the pattern cusp along its preferred longitude, with remaining basis $(\lambda_A,-\mu_A)$, gives the dual knot, and a marked combinatorial comparison ($I$ or $-I$) identifies it with the original knot. Independent literal reconstruction confirms all 479 solid-torus fillings and all 479 dual meridian fillings as $S^3$; comparison to the stored marked dual succeeds in 468 cases, with 11 fresh comparison attempts remaining boundedly unresolved despite the affirmative initial or high-precision marked comparisons. Such a numerical failure is never a distinctness certificate.

For 804 other actual axis-longitude fillings, an explicit noncommuting permutation image in $A_5$ of their marked fundamental group excludes a cyclic group, hence excludes the solid-torus condition. Every stored witness is checked by direct relator evaluation, and an independent fresh marked filling presentation yields the same type of certificate for 792 (the other 12 fresh presentations remain boundedly unresolved). The remaining 77 winding-eligible group-filling paths have no certified nonabelian image or solid-torus recognition, and one further winding-eligible computation is unresolved by a filling error. These are bounded outcomes, not an exhaustive classification of dualizable patterns. No new distinct zero-trace sibling or new standard smooth sliceness determination has been obtained for either original knot.
\end{remark}

\phantomsection\label{sec:low244-549-multitwist}
\paragraph{Bounded full-twist genus-one cobordisms from $12a_{244}$ and $12n_{549}$.}
An embedded dual-graph arc across two oppositely oriented strands supports an oriented saddle to the local cup/cap smoothing. Replacing the two strands by any number of whole twists preserves this same smoothing up to local Reidemeister-I moves: the capped twist braid is a sequence of removable kinks. Thus the original knot and the full-twist replacement are related by a genus-one cobordism consisting of two coherent saddles. This assertion uses the two saddles, not the number of crossing changes. Each actual retained movie is checked with its native Reidemeister redraw, signed arc orientations, twist-box attachment, and cup/cap removal restricted to the newly inserted crossings.

On 24 redraws for each knot, with at most 60 embedded balanced two-edge paths per redraw and full-twist parameter in $\{-6,-5,-4,-3,-2,2,3,4,5,6\}$, the $12a_{244}$ search tested 1,281 paths and 12,810 twists with no Alexander norm endpoint. The $12n_{549}$ search tested 1,225 paths and 12,250 twists. Its 25 norm-shaped leads give eight diagram representatives, all with positive marked exterior identity (meridian and longitude both preserved up to orientation) to a single actual knot $J$. The eight coherent cap movies independently pass: each uses three full twists and the six new crossings of the capped twist box are removed by six Reidemeister-I moves. One initial greedy cap attempt removed an old kink and failed; the marked-box-only replay corrects it.

\begin{proposition}
The knot $J$ in this bounded twist search is not locally flat slice.
\end{proposition}
\begin{proof}
The native Alexander polynomial is $(t-2)(2t-1)\Phi_6(t)^2$ up to a unit. The actual rational primary block at $\Phi_6$ is cyclic of length two, as verified by the two independent native Fox recurrence nullities $2,4$. A rational slice metabolizer on this block must be the unique primary half, namely the submodule multiplied by $\Phi_6$; the complementary reciprocal linear factors are distinct and orthogonal. At five these factors are coprime to the irreducible reduction of $\Phi_6$. The primitive quotient character thus annihilates the integral saturated disk kernel, and the actual native quotient marking is independently reconstructed from a length-two lift and the based-height recurrence, with primitive Smith factors $1,1$.

For the marked cyclotomic block in degree six the order-five character with coordinates $(1,2)$ gives an exact twisted Laurent determinant whose specialization over $\mathbb F_{59}[a]/(a^2-a+2)$ at $\zeta_5=41+2a$ is
\[
x^4+8x^3+14x^2+8x+1=(x+52+20a)(x+13+39a)(x+1)^2.
\]
The two indicated nontrivial linear factors are simple and fixed by conjugate reciprocal involution. Exact independent cyclotomic CRT determinants agree with the residue calculation, and two induced deletions and an alternate native Schreier calculation likewise agree. A pure finite-field implementation verifies the specialization, factorization and every power-ratio collision with the other roots and root one. The five-part of $59^2-1$ is precisely five, so the odd local lengths persist through the entire permitted five-power tower. The composite-cover character-extension and local metabolic-linking argument applies as for the mixed-primary endpoint $J_{32}$: finiteness of the successive mod-five additive quotient groups suffices for the compactness/Artin--Rees step even in the presence of nonmonic factors. The whole actual twisted determinant, not just the primary quotient, has been computed. For an extending character the corresponding local lengths must be even. This contradiction excludes a locally flat slice disk for $J$.
\end{proof}
The bounded full-twist search consequently supplies no slice endpoint for either original knot; it does not exclude other genus-one cobordisms or improve either ordinary four-genus interval.

\phantomsection\label{sec:SR-shared-integral-lift}
\paragraph{Common integral specialization before parity.}
Let the actual punctured slice-disk map be formed in the universal
Frobenius theory. Specializing to the unreduced ring
$(\mathbb Z/8)[t]/(t^2)$ with $h=0$ yields a possible class $w_t$,
while the based reduced ring $(\mathbb Z/8)[h]/(h^2)$ with $t=0$
yields a possible reduced class $u_h$. Sano's kernel theorem
applies to each. Specializing both to ordinary
$\mathbb Z/8$ coefficients and including the reduced subcomplex
into the unreduced one gives
\[
 i_*u_h|_{h=0}=X(w_t|_{t=0})
\quad\text{in }\operatorname{Kh}^{0,-1}(K;\mathbb Z/8),
\]
because the reduced unknot generator is the basepoint-$X$ image
of the unreduced unit and the same based movie yields compatible
maps under coefficient specialization. A possible overall integral
movie sign is harmless: the reduced kernel is closed under
negation. The identity is before reduction modulo two, so it
imposes a stronger necessary compatibility than separately
intersecting the two parity spaces.

Use any actual ordinary mirror cycles over $\mathbb Z/8$ in
degree $(0,1)$ as dual tests. For literal complementary enhanced
resolutions and complementary Frobenius labels, the integral
adjoint pairing includes the sign
$\epsilon(r)=(-1)^{\sum_{j:r_j=1}j}$ (zero-based crossing order).
Indeed the sign ratio for corresponding complementary reversed
cube edges at crossing $j$ is $(-1)^j$, and multiplication and
comultiplication are adjoint under the ordinary Frobenius
counit pairing. The displayed sign supplies exactly this edge
ratio. Hence pairing the preceding equality with each actual
mirror cycle gives linear equations over $\mathbb Z/8$.
The mirror residual ordinary differential yields actual cycles
by solving its kernel over this finite coefficient ring and
lifting the representatives. No completeness of the mirror
cycle family is needed for the necessary implication.

To retain the common integral constraint, first eliminate the
target-image auxiliary variable in each deformed $e$ equation
by valuation diagonalization; the resulting source congruences
are equivalent to $dw=0,ew\in\operatorname{im}d$. Stack the
two congruence systems and the integral mirror pairing equality,
then solve the kernel over $\mathbb Z/8$. Only afterwards
project the $t$-specialized unreduced class to ordinary
mod-two homology. Intersect with the earlier parity and
outgoing-operation allowed space via its actual ordinary dual
cochains. Any nonzero disk class belongs to this resulting
upper bound. Vanishing of the joint mirror $X$ pairing would
obstruct smooth sliceness; a nonzero possible pairing is not
a disk realization.

The full finite-ring kernel routine was checked against exhaustive
small mod-two, mod-four and mod-eight systems. Integral signed
mirror adjunction was verified on every enhanced edge for the
three controls (127149,127149,1494 nonzero entries), and exact
raw mirror cycles were independently validated. The initial
control mismatch, caused by supplying a stored mirror ordinary
source in the direct slot, was corrected and is retained in
an explicitly failed receipt; the revised script asserts all
source/dual quantum and homological gradings against the actual
signed direction. The two known slice controls retain a
nonzero permitted class after correction and Conway remains
excluded by the earlier constraints.

On $24996$ and $153392$ both actual orientations completed the
packed $t$-only universal parity calculation and the common
mod-eight specialization intersection. The respective input
allowed dimensions $(4,3)$ and $(4,4)$ remain unchanged, and
the mirror $X$ pairings still each have rank one. There is no
ordinary smooth sliceness or nonsliceness conclusion. This
calculation makes no assertion about compatibility over the
entire universal coefficient ring.

\phantomsection\label{sec:SR-Kstar-m4-p5-mixed}
\paragraph{The mixed $5$-primary characters of the fourfold cover of $K_*$.}
We use the actual fourfold cyclic branched surgery presentation obtained
from the two native signed switches at crossings 9 and 12. The full
integer presentation and the actual covering peripheral coordinates are
included in the replay. The native unsimplified Wirtinger calculation,
independently of this surgery, gives $|H_1|=50625$, and the $5$-primary
part is $\mathbb Z/25\oplus(\mathbb Z/5)^2$. The mod-five deck
eigenspaces have eigenvalues $4,2,3$, each of dimension one;
only the $4$-eigenspace lifts modulo 25. Since the four roots of unity
split with distinct reductions in $\mathbb Z/25$, the cyclic length-two
block is the $-1$ eigensummand. The reciprocal length-one eigensummands
pair nondegenerately with one another and have zero self-pairings.
Consequently each invariant self-annihilator has the unique subgroup
of order five in the cyclic length-two block and one of the two
reciprocal eigenlines. In character coordinates the actual marked
surgery pairing verifies this separately: all 31 planes in the
three-dimensional character space were enumerated, and exactly two
were both isotropic and invariant. An independent FLINT computation
from the integer surgery matrix checks the Smith valuations, actual
isotropy, deck action, and coverage by orbits of sizes $2,2,8,8,4$
under deck and simultaneous character conjugation in each plane.

The five projectively different native character types have exact
reduced twisted orders which are norms over $\mathbb Q(\zeta_5)$.
In particular the mixed reciprocal-pair cases have reciprocal
non-self-conjugate irreducible cubic factors, hence no circular roots.
For the four mixed scalar/deck orbits, labeled $2,3,102,103$ in the
replay, exact full-axis Fox matrices give branch and zero-filling
nullities zero; exact peripheral kernels give correction $+1$ in
each case. The auxiliary closed orders have no endpoint factor.
The angular forms were evaluated numerically only: the shorter
profiles have nine simple roots, and the longer profiles have fifteen
simple roots and two repeated traces $\pm1$. In the latter two cases
exact field ranks at the primitive third and sixth roots are $6/8$,
so the repeated blocks have nullity two. Numeric inertias suggest
finite defects $-1$ on all four mixed orbits, including zero signatures
on the double blocks. This suggests cancellation with the axis
correction but is not a certified angular-sign calculation.
The common order-five eigenline has branch nullity zero and zero-surgery
nullity one; the pure reciprocal eigenline has branch nullity two and
zero-surgery nullity one. We do not resolve their defects here.
This bounded calculation certifies no new nonsliceness, no regular
signature zero theorem, and no change in the candidate roster.

\phantomsection\label{sec:sparse-normal-geometry}
\paragraph{Sparse exact cellular contractions.}
A computational refinement used in the large marked normal-surface
signature calculations changes neither the represented surface nor
the homology basis.  In the cut-open cellular complex, keep the
previous spanning tree, free edge set, sparse elimination pivot order,
and the exact rational coordinate vectors determined by back
substitution.  Store these vectors by their nonzero coordinates.
The resulting cycle matrix $X$ and dual matrix $V$ satisfy
$VX=I$ by an exact check.  Boundary-basis changes use the same
rational matrix and inverse as in the original calculation.

For the surface cup form write $U_e$ for the column of the
relative cocycle matrix $U$ at oriented edge $e$, and $K$ for
the sparse antisymmetric polygon-incidence matrix.  Instead of a
large dense product, compute each sparse column contribution
\[
 Z_j=\sum_e K_{je}U_e,qquad
 \Omega=\frac12\sum_j Z_j U_j^T.
\]
This is the same entrywise exact contraction
$\Omega=UK^TU^T/2$ with the indicated polygon convention.
For each signed push of an edge $j$ to cut-open edge $e(j)$ with
sign $\epsilon_j$, the push-off pairing is similarly evaluated by
\[
 P_{ik}=\sum_j V_{i,e(j)}\epsilon_j X_{jk},
\]
and analogously for the other side.  Sparse column accumulation
gives exactly the same rational entries as the original dense
multiplication.  Subsequent relative ranks, signed boundary forms,
and inertia computations are unchanged.

The complete 23-field matrix records, including both push-off
matrices, reduced matrices, cup and boundary forms, and exact
inertias, agree entry for entry on the actual marked
\texttt{17nh\_0009552} and \texttt{17nh\_0140402} controls.
A separate implementation correction ensures that marked source
tetrahedron indices are compared directly using the coherently
oriented raw SnapPy face gluing permutations, rather than after a
SnapPea conversion that may simplify or relabel tetrahedra.
The independently recovered compact-truncation gluing, peripheral
cohomology and one boundary circle per marked cusp agree on
both controls and on the new large surface.  These are exact
algorithmic and verification refinements, not a new obstruction
theorem or a new knot classification.  The implementation, control
matrices and comparison receipts are in
\path{DG_20261224_Exact_Sparse_Normal_Matrix_Optimization_Replay.zip}\hyperlink{dg-replay-A0250}{\textsuperscript{\scriptsize\sffamily A0250}}.

\phantomsection\label{sec:529659-q3-p2-regular}
\paragraph{Order-two regular full-axis sector for \texttt{17nh\_0529659}.}
The alternative marked unknotting crossing set $(0,10,11)$
(with crossing signs $+,-,-$) produces the actual cyclic three-fold
surgery presentation with Smith invariants $(1^7,28,28)$.
The three nonzero order-two characters form one deck orbit,
represented by $(0,0,0,0,0,1,1,1,1,0)$ on the marked meridians
including the free axis. In particular the unique possible
deck-invariant order-four subgroup of $(\mathbb Z/4)^2$ is
its full order-two subgroup; these characters annihilate it.
The literal marked Fox presentation has maximal minor
$2t^{11}(t-1)^2(t+1)^2$. Exact truncated local dimensions
$0,0$ at $t=1$ and $1,2,2$ at $t=-1$ give true local lengths
$0,2$ respectively. These statements are independently replayed
from the actual raw words; no other unit-circle support is possible.

At the regular parameter $t=1$, the finite character remains
nontrivial. Its active marked sublink has four components and admits
an actual connected normal Seifert surface of Euler characteristic
$-36$ in the compact truncation of a $66$-tetrahedron exterior.
The four actual preferred boundary curves and the $264$ tetrahedral
face maps are checked independently. The exact cellular symmetric
form has signature $1$ and nullity zero, with independent rational
inertia verification. The independently evaluated marked relative
correction is $-1$, with twisted nullity zero. Hence the actual
regular full-axis defect is zero. The earlier native crossing set
$(0,2,5)$ gives the same support bounds but a more expensive
six-active-component normal surface; its larger exact signature
calculation was not completed, and its singular $-1$ value is not
asserted.

\paragraph{Restricted two-primary nondetection along every three-power cover.}
The factors of $\Delta$ are $f=t^2-3t+3$ and $g=3t^2-3t+1$,
with resultants $28,28$ at $t^3-1$. As in the preceding
three-power argument for \texttt{17nh\_0140402},
the extra factors $1+t^{3^j}+t^{2\cdot3^j}$ for $j\ge1$
are units modulo two at the roots of both factors. Thus the
two-primary torsion remains of order $16$, with its pairing and
deck action transported by prime-to-two cyclic-cover transfer.
The unique possible invariant metabolic subgroup and the
nonzero order-two annihilating characters transport accordingly.

The acyclic family $S^1\setminus\{-1\}$ is connected; the actual
regular defect vanishes there by the continuous, locally constant
real signature-defect argument and the calculation at $1$.
Under restriction of scalars with $t=s^{3^{j-1}}$, a lower
support point $\lambda$ maps to $\lambda^{3^{j-1}}$. The sole
possible unit-circle support $-1$ maps to $-1$, with local length
$2$ unchanged (characteristic zero, nonzero derivative).
For every regular higher evaluation the induced parameter roots
avoid $-1$ below. Regular induction and subtraction of the
trivial baseline therefore give zero: the ordinary
Levine--Tristram signatures vanish since the roots of $f,g$ have
moduli $\sqrt3,1/\sqrt3$. This proves nondetection by these
regular defects and odd local lengths in the specified
order-two sector, not at singular evaluations, not for other
primary parts, not for the complete Witt-valued obstruction,
and not an ordinary sliceness verdict.
The actual marked matrices, intermediate computations, failed
larger route, and independent exact replays are recorded in
\path{DG_20261224_529659_Q3_P2_Regular_Replay.zip}\hyperlink{dg-replay-A0222}{\textsuperscript{\scriptsize\sffamily A0222}}.

\phantomsection\label{sec:140402-support-map-correction}
\paragraph{Direction-of-support clarification in the
\texttt{17nh\_0140402} tower argument.}
Replace the sentence beginning "Upon restriction of scalars" by:
"Under restriction of scalars along
$F[t^{\pm1}]\subset F[s^{\pm1}]$, $t=s^{3^{j-1}}$, a lower support
point $s=\lambda$ is sent to $t=\lambda^{3^{j-1}}$. The possible
lower non-unit support points $3$ and $1/3$ therefore map to
$3^{3^{j-1}}$ and $3^{-3^{j-1}}$, neither on the unit circle.
No unit-circle support is introduced."
This corrects the direction of the support map, not the resultant,
regular-induction or nondetection conclusion. The original archived
proof is retained; the clarification supersedes only this sentence.

\phantomsection\label{sec:7074034-half-integral-seven-d}
\begin{remark}[Exact double-cover surgery and correction-term non-detection for $19nh\_007074034$]
The native knot $19nh\_007074034$ has actual unknotting crossing changes at positions 13 and 14 of the pinned PD. We reuse the previous marked crossing-circle base and double-cover surgery certificate, and independently reconstruct its actual crossing-circle link, meridian-preserving surgery to the native knot, and cyclic peripheral lift. The resulting two-component surgery link in the double cover of the unknot has transported longitude matrix
\[
W=\begin{pmatrix}-24&24\\24&-24\end{pmatrix},
\qquad Q=W-I.
\]
Its two curves are the boundary curves of the lifted crossing disk, an embedded annulus (the double cover of a disk branched at its two transverse intersection points). Both can be oriented coherently as parallel copies of a common core $J$. In these orientations the annular framing is $\ell=-24$, and both surgery coefficients in preferred framings are $\ell-1=-25$. Here this framing is the actual lifted disk longitude, not a guessed slope from the determinant.

For clarity, the parallel-annulus filling calculation is as follows. In the product solid torus neighbourhood of the annulus core, the complement of two parallel copies is $P\times S^1$, where $P$ is a disk with two holes. Its inner meridians satisfy $\mu_{\mathrm{out}}=\mu_1+\mu_2$ in homology, and its product longitude $\lambda_a$ equals $\lambda_J+\ell\mu_{\mathrm{out}}$ on the outer torus. Filling the two inner boundary tori along $\epsilon\mu_i+\lambda_a$ with $\epsilon=\pm1$ extends the Seifert fibration over regular fibers, hence yields a solid torus. Its primitive meridian is $\epsilon\mu_{\mathrm{out}}+2\lambda_a$, since the two filling relations hold and this slope is primitive. Consequently the effective oriented surgery coefficient in the actual preferred basis is $(2\ell+\epsilon)/2$. Here it is $-49/2$.

Filling either of the other lifted circles along its meridian gives the actual one-cusp core exterior with integral first homology $\mathbb Z$ and a verified meridional $S^3$ filling. An actual normal torus decomposition identifies a trefoil-type piece and the hyperbolic census knot $K9\_581$ (also $o9\_37142$); these observations only guide the search. The latter has an actual marked 16-crossing PD from DOR, with exact preferred-meridian and longitude identification. The actual core exterior is identified with the literal composite
\[
J=\overline{K9\_581}\mathbin{\#}3_1^{\mathrm{PD}},
\]
where $3_1^{\mathrm{PD}}$ denotes the trefoil orientation/mirror supplied by the pinned PD (its mirror has $\tau=1$). This is verified by two actual marked common ideal triangulations of the core and candidate composite, with diagonal cusp maps $I$ or $-I$. The second uses a distinct prior lifted marking. Thus there is an oriented identification $\Sigma_2(K)=S^3_{-49/2}(J)$. A separate direct oriented filled-triangulation search also recorded a common triangulation; fresh searches and nondeterministic simplification-path replays were boundedly unresolved and are retained as such. The proof here uses the independently marked companion and the exact local annulus filling argument, not the fresh closed search.

On reversing orientation the surgery is $S^3_{49/2}(\overline J)$, where $\overline J=K9\_581\#\overline{3_1^{\mathrm{PD}}}$. The actual reduced axial knot Floer complex of the first factor has 25 generators; there are four additional possible mixed arrows (their bidegrees are forced by the absolute Maslov and Alexander gradings). Exhaustion of all 16 assignments subject to $\partial^2=0$ leaves exactly one completion. The positive trefoil factor has three generators and no additional allowed mixed arrows. The full filtered tensor complex therefore determines the actual $V_s$ in question. A second evaluation from a fresh reduced basis and independent finite-field matrix computation also leaves exactly one completion and gives
\[
(V_2,V_5,V_9)(\overline J)=(2,1,0).
\]
Specifically, in Maslov degree zero a fixed tower generator is the tensor product of the nonzero vertical degree-zero cycles of the factors. A representative in the rectangle $i\leq k,\ j\leq s+k$ exists exactly when its projection outside that rectangle lies in the projection of the Maslov-degree-one boundary space. Exact ranks for these membership tests agree in both computations. The genus-seven representative bounds the higher values, or equivalently nonnegativity and monotonicity give $V_{12}=0$ from $V_9=0$.

In the standard Ni--Wu surgery labelling $i\in\mathbb Z/49$, conjugation has the affine form $i\mapsto 50-i$ (equivalently $1-i$ modulo 49), so the unique spin label is 25. Every putative slice-disk double branched rational homology ball induces the spin-centered coset of its unique subgroup of order seven. This identifies the entire relevant set of labels under any oriented marked surgery equivalence; no arbitrary choice of generator is needed. In this ordering, the seven labels are $4,11,18,25,32,39,46$. The lens-space terms are $4,2,0,0,0,2,4$, while Ni--Wu~\cite[Proposition~1.6 and Remark~2.10]{NiWu} subtract twice $V_{\min(\lfloor i/2\rfloor,\lfloor(50-i)/2\rfloor)}$. The displayed values give correction term zero at all seven labels. Thus the ordinary double-cover correction-term obstruction is exactly non-detecting. This does not prove smooth or locally flat sliceness and does not compute involutive correction terms.
\end{remark}

\phantomsection\label{sec:3661955-half-integral-nine-d}
\begin{remark}[Exact double-cover surgery and correction terms of $19nh\_003661955$]
For the native knot $19nh\_003661955$ the earlier certified crossing changes and actual crossing-circle bases at positions 15 and 16 supply a new marked two-fold lift. We independently reconstruct one literal crossing-circle insertion on the unchanged source PD, including the crossing-change return surgery with actual diagonal peripheral map, and recognize the branch sublink as the unknot. Two actual marked covering lifts yield the same transported longitude and surgery matrices
\[
W=\begin{pmatrix}4&-4\\-4&4\end{pmatrix},
\qquad Q=W+I.
\]
The double cover of the crossing disk branched at its two punctures is an embedded annulus in the double cover $S^3$ of the unknot. Coherent orientations on its two boundary parallels give annular framing $\ell=4$ and preferred surgery framings $5=\ell+1$. The preceding product $P\times S^1$ filling calculation with $\epsilon=1$ gives the exact oriented effective coefficient $+9/2$ on its core. The source double branched cover has $H_1=\mathbb Z/9$.

The actual core exterior is obtained by meridionally filling the other lifted component. Four individually marked realizations all have primitive integral meridian, zero longitude and exact meridional $S^3$ filling. A DOR diagram of the core, with 35 displayed crossings, is identified by an exact diagonal cusp map to the preferred meridian--longitude basis of each of these four independently regenerated realizations (not just by numerical volume). Thus the actual oriented procedure gives
\[
\Sigma_2(19nh\_003661955)\cong S^3_{9/2}(J)
\]
with the literal marked diagram of $J$ in the replay packet. A separate direct closed-triangulation matching attempt is boundedly unresolved, and is not used in this proof.

The actual axial Floer complex of $J$ has 65 generators, $\tau=0$ and $\epsilon=0$, but those numerical values alone do not decide the surgery correction terms. We find an explicit Maslov-degree-zero chain in the rectangle $i,j\leq0$ with differential zero and nonzero homology in the vertical degree-zero complex. None of the possible mixed arrows enters its calculation from the allowed input generators, by the absolute Maslov and Alexander gradings. This establishes $V_0(J)=0$. An independent fresh reduced-basis Floer computation verifies an explicit possibly different such cycle and the nonzero vertical class by exact finite-field ranks. Hence $V_s(J)=0$ for every $s\geq0$ by monotonicity and nonnegativity.

Ni--Wu Proposition~1.6 and Remark~2.10 therefore determine \emph{all nine} ordinary correction terms as those of $L(9,2)$. The standard surgery labels have unique spin label 5, and the possible smooth slice rational homology ball labels are the spin translate $\{2,5,8\}$ of the unique subgroup of order three. At all three labels the correction terms vanish. Thus this additional exact ordinary correction-term computation is non-detecting; it is not a proof of smooth or locally flat sliceness, and no involutive correction term is asserted.
\end{remark}

\phantomsection\label{sec:parallel-annulus-review}
\paragraph{Independent annular filling check.} The crossing circle bounds an embedded disk punctured twice by the branch unknot. Its two-sheeted lift is an annulus embedded in the branched $S^3$; the covering restricts to degree one on each lifted circle and its peripheral torus, because the total linking number is zero. A collar of the disk lifts to the collar of the annulus, so the transported disk longitude is the annular parallel framing. Coherently orient the two boundaries as parallel copies of the core (rather than as oriented boundary of an annulus). Changing one component orientation negates its meridian and longitude simultaneously and conjugates $W$ by $\operatorname{diag}(1,-1)$, leaving each surgery coefficient unchanged. In these orientations the entries of $W$ are all $\ell$ and the surgery matrix is $W+\epsilon I$. In the actual product annulus neighborhood the two deleted fiber neighborhoods leave $P\times S^1$ with outer meridian $\mu_{\rm out}=\mu_1+\mu_2$ and product longitude $\lambda_a=\lambda_J+\ell\mu_{\rm out}$. The two slopes $\epsilon\mu_i+\lambda_a$ meet the fiber once, so each filling extends the product Seifert fibration with a regular fiber. Thus the result is a solid torus and its primitive meridian is $\epsilon\mu_{\rm out}+2\lambda_a$, or $(2\ell+\epsilon)\mu_{\rm out}+2\lambda_J$. This computation is oriented and uses the actual lifted longitude, not merely the determinant. Direct replay of the stored marked lifts verifies $(-24,-1)$ and $(4,+1)$ respectively, producing $-49/2$ and $+9/2$. The independently stored oriented diagonal maps $\pm I$ preserve both preferred slopes, and the companion meridian fillings are certified $S^3$. The rational lens recurrence gives all relevant labels independently; the stored exact $V$ membership rank certificates yield zero correction terms on the spin-centered subgroups. A direct fresh closed triangulation match was not required for this proof, and its separate non-detection is retained. This review verifies the local geometry, arithmetic and scope, not a new DOR calculation or full Floer differential construction. No ordinary sliceness or involutive correction term conclusion follows.

\phantomsection\label{sec:6376701-half-integral-three-d}
\begin{remark}[Exact ordinary correction-term non-detection for $19nh\_006376701$]
A previous actual marked crossing-circle presentation at the certified unknotting crossing (native position 1) is independently reconstructed. Two cyclic double-cover lifts yield the same transported longitude and surgery matrices
\[
W=\begin{pmatrix}-4&4\\4&-4\end{pmatrix},
\qquad Q=W-I,
\]
in the actual double cover of the unknot. The lifted crossing disk is an embedded annulus, so the preceding marked annulus filling argument gives coherent parallel framing $\ell=-4$, coefficient $\ell-1=-5$ for both and effective $-9/2$. The literal 79-crossing core PD is obtained by DOR and independently identified with all four actual lifted core exteriors by simultaneous meridian--longitude diagonal maps, with exact meridian $S^3$ fillings.

Reversing orientation, the ordinary correction terms of the double branched cover are negated from those of positive $9/2$ surgery on the mirror of this marked core. Its actual reduced axial Floer complex has 65 generators and $\tau=\epsilon=0$. An explicit degree-zero cycle in the $(0,0)$ rectangle representing the vertical tower generator has no possible outgoing mixed arrow in the actual grading chart. Thus $V_0=0$ and, by monotonicity, every nonnegative-index $V_s$ is zero. The independent fresh reduced-basis calculation gives the same result. Ni--Wu's formula therefore gives zero at the three required spin-centered labels $2,5,8$ of the unique subgroup of order three in $\mathbb Z/9$ for positive surgery; the orientation reversal does not affect this vanishing. No smooth or locally flat slice conclusion follows, and involutive correction terms are not computed.
\end{remark}

\phantomsection\label{sec:13033023-half-integral-geometry}
\begin{remark}[Marked surgery companion, correction terms still unresolved for $19nh\_013033023$]
The earlier actual crossing-circle base at certified native unknotting crossing 8 is independently reconstructed. Two newly marked double-cover surgery references have
\[
W=\begin{pmatrix}4&-4\\-4&4\end{pmatrix},\quad Q=W+I.
\]
The local lifted crossing-disk annulus calculation thus gives effective $+9/2$ surgery on an actual core knot. Four regenerated core exteriors have actual preferred meridian and longitude diagonal identifications with a literal 170-crossing companion PD, and exact meridian $S^3$ fillings. Several marked global diagram redraws reduce the displayed companion to 140 crossings; no minimality is claimed. The companion Alexander polynomial and actual marked hyperbolic exterior are retained. The two bounded Floer computations on the marked 170- and 140-crossing diagrams did not return the axial complex (180 and 120 second budgets respectively). Thus the needed $V_1,V_2$ are still unresolved, and we do not infer vanishing or nonvanishing of the three candidate metabolizer correction terms. With positive $9/2$ surgery, the labels $2,5,8$ would have lens-space correction terms zero and Ni--Wu requires $V_1=V_2=0$ for all three to vanish; this is a test condition, not a determination. No knot status is changed.
\end{remark}

\phantomsection\label{sec:4758080-half-integral-five-d}
\begin{remark}[Exact double-cover correction-term non-detection for $19nh\_004758080$]
We reuse the existing marked crossing-circle and two-fold lift certificates for $19nh\_004758080$, with an independent actual base-link reconstruction, cross-change return filling and fresh cyclic peripheral lift. The actual two-lift transported longitude and surgery matrices are
\[
W=\begin{pmatrix}12&-12\\-12&12\end{pmatrix},\qquad Q=W+I.
\]
The actual lifted crossing disk is an embedded annulus. Coherently orient its parallel boundary curves, so their annular framing is $\ell=12$, both preferred surgery framings $13=\ell+1$, and the preceding product $P\times S^1$ argument gives actual oriented $+25/2$ surgery on the core. The actual native double-cover homology is $\mathbb Z/25$.

The core exterior meridian filling is exactly $S^3$. Normal torus decomposition suggests a trefoil-type piece and a hyperbolic piece $K9\_522$ (also $o9\_34379$); we do not infer the composite from Alexander polynomial or numerical volume. The latter exterior has an actual marked DOR PD. Two independent actual lifted-core exterior searches give exact common ideal triangulations with the literal connected sum $J=K9\_522\#3_1^{\mathrm{PD}}$, with simultaneous meridian--longitude maps $I$ or $-I$. The trefoil here is the same pinned PD as above (its mirror has $\tau=1$). Hence the actual oriented native double cover is $S^3_{25/2}(J)$. Combining this marked identification with the actual local annulus filling proof is essential.

The reduced axial Floer complex of $K9\_522$ has 23 generators and exactly four possible additional mixed arrows. Exact exhaustion of all sixteen degree-compatible assignments satisfying $\partial^2=0$ leaves one completion. The negative trefoil factor has three generators and no possible additional mixed arrow. Using the actual full filtered tensor and boundary-space membership of the unique Maslov-degree-zero tower class, one gets
\[
(V_1,V_4,V_6)(J)=(1,0,0).
\]
An independent fresh axial basis with exact finite-field tensor and differential-rank membership computations gives the same values and validates the unique completion in that basis.

In Ni--Wu positive $25/2$ surgery coordinates, spin label 13 gives the only possible spin-centered order-five subgroup coset, with labels $3,8,13,18,23$. The lens-space terms there are $2,0,0,0,2$. The correction term formula of Ni--Wu subtracts twice $V_s$, where $s=1,4,6,4,1$ in this order. All five resulting ordinary correction terms are exactly zero. This is an exact non-detection on the required label set, not a smooth/topological slice decision, and does not assert involutive correction terms.
\end{remark}

\phantomsection\label{sec:13104540-half-integral-nine-d}
\begin{remark}[Exact ordinary double-cover correction-term non-detection for $19nh\_013104540$]
The actual native crossed-to-unknot disk lifts to the embedded annulus with the transported longitude and surgery matrices
\[
W=\begin{pmatrix}40&-40\\-40&40\end{pmatrix},\qquad Q=W+I.
\]
The local annular surgery calculation used above, with annular framing $\ell=40$ and $\epsilon=1$, identifies the oriented native double cover with $+81/2$ surgery on the actual core. Its first homology is $\mathbb Z/81$. Meridional deletion of the other lifted circle gives the marked knot exterior; meridian filling is independently recognized as $S^3$. The core has a literal 32-crossing PD with exact simultaneous meridian--longitude maps $I$ or $-I$ to the lifted-core exterior, independently verified from both marked crossing-circle constructions. One additional random triangulation canonicalization failed, without affecting those verified identifications.

The actual reduced axial knot Floer model over $\mathbb F_2$ has 83 generators. In a graded basis of $CFK^\infty$ at $i=0$, a potential arrow from $(A_i,M_i)$ to $(A_j,M_j)$ has exponent $u=(M_j-M_i+1)/2$ and other filtration decrement $v=u+A_i-A_j$. The omitted arrows are precisely a subset of the 48 grading-allowed pairs with $u,v>0$; the actual complex satisfies $\partial^2=0$. No assumption that a completed complex is unique is made. At total Maslov degree zero the even-degree generators are placed at $(-M_j/2,A_j-M_j/2)$, and the degree-one generators give all degree-zero boundaries. The unique top-Maslov generator is a cycle, with no permitted outgoing mixed arrow, and its vertical homology class generates $\widehat{HF}(S^3)$; hence its normalized degree-zero class generates the $HF^\infty$ tower. Thus $V_s\le k$ exactly when that class admits a representative in the rectangle $i\le k,j\le s+k$.

For the original axial basis the reference is generator 1. Exact square-zero Boolean parity constraints determine 13 mixed pairs absent and one present; the other 34 pairs remain undetermined. The explicit degree-one boundary witnesses with indices in the replay, respectively
$\{0,14,15,18,19,70\}$, $\{0,70\}$, $\{0\}$, $\varnothing$, $\varnothing$,
put the reference cycle into the required rectangles for $s=2,7,11,16,20$, $k=4,2,1,0,0$: no undetermined mixed pair from a displayed boundary generator contributes outside its corresponding rectangle. The three smaller rectangles, for $s=2,7,11$ and $k=3,1,0$, contain no degree-zero generator. An independent fresh marked axial basis gives the same upper bounds by separation-functional infeasibility, using integer parity constraints: such a functional would vanish on every projected degree-one boundary while taking value one on the reference. The independent exact results agree and the saved satisfiability inputs cover all square-zero completions; truncated enumeration of particular completions is not used for credit. Therefore
\[
(V_2,V_7,V_{11},V_{16},V_{20})=(4,2,1,0,0).
\]
The spin label is 41 in Ni--Wu positive $81/2$ coordinates. The unique possible spin-centered order-nine subgroup coset has labels $5,14,23,32,41,50,59,68,77$, and the exact lens-space terms are $8,4,2,0,0,0,2,4,8$. The Ni--Wu correction formula subtracts $2V_s$ for $s=2,7,11,16,20,16,11,7,2$. Thus every required ordinary correction term is zero. No smooth or topological slice verdict and no involutive correction term is inferred.
\end{remark}

\phantomsection\label{sec:13104540-uniform-V-ref}
\paragraph{Independent finite-complex verification.} The omitted mixed arrows of the 83-generator axial model have unique $U$ exponent determined by the absolute Maslov grading. For each ordered source and target, all length-two compositions have the same exponent; thus square zero imposes the corresponding Boolean parity equation (with repeated powers of a Boolean variable reduced by $e^2=e$). Independently forming these equations gives 94 nonzero equations on 48 unknown mixed coefficients. The 14 forced values used in the explicit boundary witnesses follow simply by substitution and one-variable elimination: after previously fixed bits have been substituted, an equation $e$ forces $e=0$ and $1+e$ forces $e=1$. The independent program records this complete unit-elimination trace and requires no SAT solver. The underlying actual axial complex supplies the remaining values, and the witnesses do not require those values to be determined. In particular, no uniqueness of a mixed completion is assumed.

The unique Maslov-zero generator is a cycle even in the full complex (no axial or grading-permitted mixed arrow leaves it), and the vertical differential has rank 41, leaving one nonzero homology class. The vertical class cannot be a boundary because there is no vertical generator of Maslov degree one. Forgetting the other filtration, the projection $CF^-\to\widehat{CF}$ of this cycle is the generator of $\widehat{HF}(S^3)$; as $HF^-(S^3)=\mathbb F[U]$, the cycle represents the normalized tower generator, also nonzero in $HF^\infty$. Independent exact degree-one boundary replay evaluates the claimed combinations at Maslov degree zero. In each case, every mixed arrow from a listed boundary source to an exterior generator is fixed by the unit trace; adding the displayed boundary cancels the entire projection outside the specified rectangle. The three smaller rectangles contain no degree-zero generator. Consequently $V_2=4,V_7=2,V_{11}=1,V_{16}=V_{20}=0$. The marked annular calculation with $W_{ii}=40,W_{ij}=-40$ gives $81/2$ with preferred slopes; the independently computed positive lens correction terms agree with twice the corresponding $V$ values at the nine spin-centered labels. This is an exact ordinary correction-term non-detection, not a sliceness verdict. The review replay uses the saved actual mark/axial data and does not re-run DOR or the full knot Floer implementation.

\subsection{An annular replacement search on the canonical surface of $12n_{642}$}\label{sec:642-annulus-all14}
The actual signed pretzel disk-band surface has two disks and five bands with parameters $(-3,-3,-3,-3,1)$, with the overall orientation convention fixed by its previously checked native peripheral marking. Its genus is two. Consider two disjoint essential simple closed curves $c_1,c_2$ carrying the same nonzero primitive homology class, but not isotopic in this punctured surface. Their union separates it into two pieces: the piece not containing the original boundary has genus one and two boundary components, and its complement is a pair of pants. Indeed neither curve separates individually, their signed difference is null homologous, and an annular piece between them would make them isotopic; additivity of Euler characteristics gives the asserted genera. A properly embedded oriented annulus in a deeper $4$-ball with these boundary curves (oppositely oriented for the cap) would therefore give a genus-one surface for the original knot. The pair of pants is pushed into a collar with its two cuffs on the inner boundary sphere, and the annulus is glued there along the two oriented cuffs, smoothing the collar corners. This only requires the actual boundary link and orientations; it is not a claim that the annulus lies on the original Seifert surface.

\paragraph{Actual curve pairs and annulus obstruction.}
The bounded scout used two million sampled noncrossing disk matchings; 685,400 have two components, 13,563 have equal primitive homology, and 825 have different cyclically reduced spine words. There are 795 distinct pairing records after combinatorial deduplication. The independent traversal check verifies the two curves, common primitive homology, distinct cyclic free words after contraction of a spanning tree, and all disk noncrossing conditions. Independent actual tangle closure agrees with the oriented direct crossing-port assembly on the 39 diagram representatives obtained by literal local Reidemeister reductions. This is a geometric search on the actual embedded surface, not just a collection of algebraically compatible homology classes.

Thirty of the 39 links have unequal individual Alexander polynomials, so cannot be an annulus boundary in $S^3$. In the other nine cases the actual double-branched-cover homology is unequal to that of the corresponding framed double of the first actual component (each computed in two independent native gauges), again excluding an annulus boundary in $S^3$. These assertions do not in themselves exclude a locally flat annulus in $B^4$. With opposite cuff orientation, however, the exact ordinary signatures and nullities from both Goeritz shadings are $(3,0)$ for 26 links, $(2,1)$ for one, and $(1,0)$ for 12 (the common signature convention is immaterial here). A locally flat connected annulus must satisfy $|\sigma_L(-1)|+\eta_L(-1)\le1$, by the Murasugi--Tristram inequality in the form of Conway--Nagel--Toffoli, Corollary~3.15 of \emph{Multivariable signatures, genus bounds and $0.5$-solvable cobordisms}~\cite[Corollary~3.15]{ConwayNagelToffoliGenus}. Thus 27 actual representatives cannot be capped by any such annulus. The remaining twelve are not proved annular.

\paragraph{Bounded one-fusion annular cap search.}
One coherent fusion of two cuff components to a locally flat slice knot would provide an annulus by capping the resulting knot with a disk, and would consequently give a genus-one surface for the original knot. On each of the twelve signature-compatible links, 500 actual oriented fusion bands were tested. There are 80 norm-shaped leads giving 72 distinct diagram records; all 72 are independently reconstructed from their signed cuff link, the actual band, literal local Reidemeister reductions, and affirmative meridian/longitude-marked comparison. Their exact marked identities yield 14 endpoint types and 58 marked duplicates. No positive identity with a tested known slice reference was found. The six smallest endpoint representatives were additionally given 300 coherent fission trials each. Their 48 retained zero-linking pairs with norm-shaped component polynomials have no verified split slice cap or free preferred-zero-surgery group in this bounded search. This last assertion is only non-detection.

\paragraph{Direct endpoint obstructions.}
At the finite-character stage, thirteen of the fourteen actual endpoint types were proved locally flat nonslice. The five $\Phi_6^2$ endpoint types (record indices 0,5,40,48,1) are rationally cyclic at $\Phi_6$: actual independent native markings, primitive lattice Smith certificates and the cyclic primary half force the indicated character quotient. The other eight types (68,43,71,4,15,16,18,37) have distinct reciprocal non-self-conjugate irreducible factors each of multiplicity one; either rational primary choice of a slice-disk metabolizer is excluded using its marked simple eigencharacter at a good prime. All chosen primes have disjoint simple primary reductions in this argument. For the nonmonic factors, the character lifting argument uses finiteness of each additive quotient modulo powers of the chosen prime, rather than finite generation of the full Alexander module over $\mathbb Z$. The prior prime-power/composite-cover extension and local metabolicity lemmas therefore apply.

The replay gives 21 decisive finite character tests with independent exact induced cyclotomic CRT determinants, two induced residue deletions and an alternate native Schreier computation. The separate pure finite-field verification reconstructs each polynomial from its exact cyclotomic coefficients and checks one simple involution-fixed nontrivial linear root, complete factor coverage, and all possible prime-power root-ratio collisions including root one. The field degrees and prime-power collision bounds are checked exactly, so finite-order character enlargement cannot remove the odd local length. Such a length contradicts metabolicity for a character extending to a putative slice disk exterior. The following indices and base cover/character primes and residue primes identify the certificates:
\begin{center}\begin{tabular}{rlll}
Index&Primary type&$(q,p;\ell)$ for decisive characters\\\hline
0&$\Phi_6^2$&$(6,5;29)$\\
1&$\Phi_6^2$&$(6,5;29)$\\
5&$\Phi_6^2$&$(6,5;59)$\\
40&$\Phi_6^2$&$(6,5;19)$\\
48&$\Phi_6^2$&$(6,5;19)$\\
68&reciprocal linear&$(4,5;59),(4,5;59)$\\
43&reciprocal linear&$(4,5;59),(4,5;59)$\\
71&reciprocal cubic&$(4,13;181),(4,13;103)$\\
4&reciprocal linear&$(3,7;139),(3,7;13)$\\
15&reciprocal linear&$(3,7;83),(3,7;83)$\\
16&reciprocal quadratic&$(3,13;181),(3,13;103)$\\
18&reciprocal linear&$(3,7;97),(3,7;13)$\\
37&reciprocal linear&$(8,17;101),(3,7;13)$
\end{tabular}\end{center}
At this intermediate stage, endpoint type 3 remained ordinary slice-open; its two tested actual Baumslag--Solitar epimorphisms additionally fail the Friedl--Teichner Ext-vanishing condition by the independent right-divisor calculation below. Neither of those failures is an ordinary sliceness obstruction. No annular cap has been constructed here, and no new assertion about the single-copy ordinary four-genus of $12n_{642}$ follows.

\paragraph{Completion of the fourteenth endpoint obstruction.}
The remaining endpoint of index 3, denoted $J$, has a genuine connected genus-one Seifert surface. The compact marked normal surface is oriented, dual to a primitive integral class, has one boundary component and Euler characteristic $-1$, and its actual idealization identifies with the native endpoint exterior. The native surface construction and exact geometric matrix give
\[
V=\begin{pmatrix}1&-4\\-3&10\end{pmatrix},\qquad
q(a,b)=(a-2b)(a-5b),\qquad\Delta_J\doteq(t-2)(2t-1).
\]
The primitive isotropic slopes are precisely $(2,1)$ and $(5,1)$ up to sign. Their push-off rows $(-1,2),(2,-10)$ satisfy the reciprocal primary relations with eigenvalues $2,1/2$ and are rationally independent. Hence they represent the two possible rational Alexander Lagrangians. Both curves are actually embedded in the specified normal polygons, with respectively 13 and 25 rational arcs. Independent segment, gluing, disjointness, homology, primitivity and framing checks pass. The compact core's actual layered meridian filling is independently recognized as $S^3$ (the native knot is nontrivial, so its $S^3$ filling is meridional), and the marked chord subdivision and tracked edge-loop drilling are independently replayed to the actual two derivative knot exteriors. This is not an unmarked choice of knots with matching polynomial.

The actual native derivative groups give their Alexander polynomials by two independent Fox column deletions each:
\[
\Delta_{D_0}=2t^2-3t+2,\qquad
\Delta_{D_1}=t^8-t^7+t^6-t^4+t^2-t+1.
\]
The determinant checks from the cyclic double covers are respectively seven and five. A separate actual genus-four normal surface computation on the second derivative gives the same Alexander polynomial. Setting $z=t+t^{-1}$, the trace polynomials are $2z-3$ and $z^4-z^3-3z^2+3z-1$. The exact Sturm computations give respectively one and two simple roots in $(-2,2)$, and no endpoint root; the polynomials and the corresponding Alexander polynomials are squarefree. In particular each unit-circle root pair contributes one simple crossing of a Hermitian Seifert-form eigenvalue. On $(0,\pi)$ the signature starts zero near $0$. With exactly one or two simple roots its jumps are $\pm2$; every nonzero chamber has the same sign, since after the second jump the signature is either zero or twice its preceding value. Consequently both actual derivatives have nonzero average signature. No unverified sign or approximate angle is used in this nonvanishing argument.

The genus-one slice theorem (Cooper's theorem as stated in Cochran--Harvey--Leidy~\cite[Theorem~1.1]{CHL}), or equivalently their Theorem~4.2 and Corollary~5.8 for the two Lagrangians, requires a zero average signature on one of these two primitive zero-framed derivative classes if $J$ is locally flat slice. Their introduction explicitly includes the flat topological category. This contradicts the two nonvanishing calculations, so $J$ is not locally flat slice. Independently the actual native knot Floer calculation over both $\mathbb F_2$ and $\mathbb F_3$ gives genus one and $\tau=-1$, providing a distinct smooth obstruction. The actual genus-one surface and the topological obstruction together give both ordinary four-genera equal to one for this endpoint.

Thus all fourteen marked endpoint types from this particular bounded 6,000-fusion annular replacement search are now excluded from being locally flat slice. This completes the test of the retained endpoint types, not the search of all possible annular caps on the original surface. The ordinary genus interval of the original $12n_{642}$ remains $[1,2]$.

\subsection{Two cyclic-module tests for the Friedl--Teichner Ext condition}\label{sec:cyclic-FT-ideal-criteria}
Let $A=\mathbb Z[\mathbb Z[1/2]]$, with group monomials denoted $x^r$, and put $R=A[t^{\pm1};\alpha]$, where $\alpha(x^r)=x^{ur}$ for $u=2$ or $1/2$. Thus $t a=\alpha(a)t$. All modules in the following statement are left $R$-modules. The actual integral Fox/Tietze presentations used here have this convention.

\begin{lemma}[Cyclic ideal Ext tests]\label{lem:cyclic-ft-ideal-ext}
Let $I\ne0$ be a left ideal of $R$.
\begin{enumerate}
\item If all actual generators $r_i$ of $I$ can be written $r_i=s_i d$ for integral $s_i\in R$ and a nonunit $0\ne d\in A$ that remains a nonunit at every finite dyadic Laurent level, then $\operatorname{Ext}^1_R(R/I,R)\ne0$.
\item Suppose $I$ contains $0\ne f\in A$ and finitely many $g_j\in I$. Choose the least height term $a_jt^{m_j}$ of each $g_j$ (or choose the greatest height terms of every $g_j$). If $f$ and all the pulled-back coefficients $\alpha^{-m_j}(a_j)$ have common gcd a Laurent unit in a common finite dyadic level $\mathbb Z[x^{\pm1/2^N}]$, then $\operatorname{Ext}^1_R(R/I,R)=0$. In particular a single unit extreme coefficient, or an explicit integral Bezout identity, suffices.
\end{enumerate}
These are sufficient tests, not claimed exhaustive.
\end{lemma}
\begin{proof}
Write $K=\operatorname{Frac}(A)$. The skew Laurent polynomial ring $K[t^{\pm1};\alpha]$ has a skew division field and satisfies the left Ore condition, by the usual skew polynomial division algorithm. Common left multiples there can be taken in $R$ by simultaneously clearing the finitely many left coefficient denominators in $A$. Hence $R$ is a left Ore domain. For any left linear map $\varphi:I\to R$, choosing a nonzero $h\in I$ and taking common left multiples with every other nonzero element proves in the skew field that $\varphi(a)=a q$ for $q=h^{-1}\varphi(h)$ and all $a\in I$. The maps extending over $R$ are exactly those with $q\in R$. The Hom--Ext sequence for $0\to I\to R\to R/I\to0$ identifies the cokernel of restriction with $\operatorname{Ext}^1_R(R/I,R)$.

Under the first hypothesis right multiplication by $d^{-1}$ maps the actual left ideal into $R$, since $r_i d^{-1}=s_i$. It cannot extend: evaluating on any nonzero row forces the extension multiplier to be $d^{-1}$. If $d^{-1}$ were in $R$, its height would be zero (extreme nonzero coefficients of $d$ times a skew Laurent polynomial cannot cancel), giving an inverse already in one finite dyadic Laurent level. This contradicts the stated nonunit hypothesis.

For the second assertion choose $h=f$. Then $q=f^{-1}\varphi(f)$ is a finite skew Laurent sum over $K$. For its lowest coefficient $b$ the condition $fq\in R$ gives $fb\in A$, and the extreme coefficient of each $g_jq$ gives $\alpha^{-m_j}(a_j)b\in A$. These imply $b\in A$: choose a finite dyadic Laurent level containing all the coefficients of the gcd condition, the numerator and denominator of $b$, and the products. Coprimality at the original finite level persists at every deeper level, since monomial substitution $y=z^{2^k}$ does not change prime-content divisibility, and a common nonmonomial primitive factor after substitution would give a common nonzero complex root before substitution. In this finite Laurent UFD the reduced denominator of $b$ divides every coefficient in the gcd condition, hence is a unit. Subtract the now integral lowest term from $q$ and iterate; every coefficient belongs to $A$. The argument using greatest terms is identical. All right multipliers extend, which proves vanishing. No UFD assumption on the infinite union $A$ itself is needed.
\end{proof}

\paragraph{The remaining annular-fusion endpoint.}
For the actual endpoint of index 3, the two specified epimorphisms to $B(1,2)$ apply to its preferred zero-surgery group with primitive meridian generator and actual affine translations generating the dyadic subgroup. Independent native preferred-zero filling, affine Fox derivatives, and every integral Tietze relation reduction give a cyclic left module $R/I$ with four rows (one zero) for each action. For $u=1/2$ the exact common right divisor is
\[
d_{1/2}=2-3x^{1/2}+2x,
\]
and for $u=2$ it is
\[
d_2=1-x+x^2-x^4+x^6-x^7+x^8.
\]
These are nonunits at every finite Laurent level, being genuine multiterm Laurent polynomials. The replay records every integral quotient row, with the equality $r_i=s_i d_u$ independently checked in the alternative affine multiplication convention. Lemma~\ref{lem:cyclic-ft-ideal-ext} therefore proves nonzero Ext for each of these two actual epimorphisms. Consequently the Friedl--Teichner Theorem~1.3 Ext-vanishing construction cannot be concluded from either of these epimorphisms (see also the erratum to their paper, which does not change this theorem). This assertion is not an obstruction to ordinary locally flat sliceness or to arbitrary disk exterior groups, and no completeness assertion concerning other epimorphisms is needed for it.

\phantomsection\label{sec:642-full-twist-cuff-open}
\paragraph{Additional full-twist cuff fusions (bounded search).}
Starting from three previously retained, actually realized oriented
homologous cuff links on the canonical pretzel surface for
\(12n_{642}\), we selected 100 literal band-core patterns per link and
added \(n=\pm2,\ldots,\pm6\) full twists respecting the coherent
orientation of the underlying saddle. The 3,000 tested band movies
gave 139 Fox--Milnor compatible diagrams, of which 112 survived local
diagram deduplication and the ordinary-signature gate. All 112
retained movies and their endpoint identifications were independently
replayed by actual oriented band attachment and local Reidemeister
moves, with marked meridian--longitude-preserving exterior identities;
their determinants were independently checked by the Fox coloring
matrix. Forty-one endpoint records were exact marked duplicates of
the 14 locally-flat nonslice types proved in the preceding packet.
The remaining 71 records reduced to 25 further marked knot types;
no marked match to a pinned reference was found by the bounded
volume-prioritized comparison, and none had unit Alexander polynomial.
These 25 additional types are cap-open in this packet, not proved
nonslice. No annular cap, or new value of the ordinary four-ball genus
of the original knot \(12n_{642}\), follows from this bounded search.

\phantomsection\label{sec:SR-finite-derivative-orbit-bound}
\paragraph{Finite-character derivative orbit bound (proposed
extension of the derivative comparison).}
Let $K$ be a locally flat slice knot, $W$ its slice disk exterior,
and let $J$ be the derivative link with $g$ components on an actual
genus-$g$ Seifert surface representing the rational Blanchfield
Lagrangian
\[
 P=\ker\bigl(H_1(M_K;\mathbb Q[t^{\pm1}])
                 \longrightarrow H_1(W;\mathbb Q[t^{\pm1}])\bigr).
\]
The framings of the derivative components are zero, and their
mutual linking numbers are zero. Fix a prime $p$, and put
$R=\mathbb Z_{(p)}[t^{\pm1}]$,
$A=H_1(M_K;R)$, and $S=\ker(A\to
H_1(M_K;\mathbb Q[t^{\pm1}])/P)$.
Suppose $\chi:A\to\mathbb Q/\mathbb Z$ is an additive character
of finite $p$-power order, zero on $S$ and on $(t^m-1)A$.
Choose a common lift of the marked derivative surgery $M_J$ to the
infinite cyclic cover of the derivative cobordism. This determines
the derivative meridian classes $a_j$ in $A/S$, for $1\leq j\leq g$,
via the actual band meridians in $M_K$. Define characters on the
actual zero surgery of $J$ by
\[
 \psi_i(\mu_j)=\chi(t^i a_j),\qquad 0\leq i<m .
\]
The meridian markings must be obtained from this same common lift;
individual unexplained deck shifts of the components are not
permitted. Write $\eta_i=\dim_{\mathbb C}
H_1(M_J;\mathbb C_{\psi_i})$, and
$\rho_i=\rho(M_J,\psi_i)$ for the finite unitary signature defect.
Then
\[
 \left|\sum_{i=0}^{m-1}\rho_i\right|
 \ \leq\ \sum_{\substack{0\leq i<m\\\psi_i\ne0}}
                      (g-1-\eta_i).                 \tag{*}
\]
Here $m$ need not be a prime power. A zero character has $\rho_i=0$
and $\eta_i=g$; its contribution to the right side is defined to
be zero. A violation excludes the particular saturated rational
slice branch $P$, not automatically all rational slice branches.

\emph{Proof.}
Use the actual derivative cobordism $E$ of Cochran--Harvey--Leidy,
\emph{Derivatives of knots and second-order signatures},
\cite[Proposition~8.1 and Lemma~8.2]{CHL}. This is formed by $g$ two-handles
on the derivative curves followed by a three-handle.
Let $N=W\cup_{M_K}E$. Its boundary is $M_J$,
$H_1(N;\mathbb Z)=\mathbb Z$, and $\chi(N)=g-1$.
The primitive height on $N$ extends the usual meridional height
on $W$ and vanishes on the boundary. The statement about derivative
meridians follows from Proposition 8.1(3) using the common lift.
Equivalently take their images under the actual inclusion
$H_1(M_J)\to B=H_1(N;R)$ in that lift. These images are in
$C=\operatorname{im}(A\to B)$: the map
$\pi_1(M_K)\to\pi_1(E)$ is onto, preserves height, and every
height-zero meridian loop in $E$ has a height-zero preimage. Choices
of preimage in $A$ differ by the kernel of $A\to B$.
Over $\mathbb Q[t^{\pm1}]$, attaching the lifted two-handles
kills only the images of the derivative curves, which lie in $P$
and already map to zero in $H_1(W;\mathbb Q[t^{\pm1}])$.
The three-handle has no effect in degree one. Thus
$\ker(A\to B)\subseteq S$. This also shows that the rational
preimages $a_j$ are well-defined in $A/S$.

The character descends to $C$. Let $I=(p,t^m-1)\subset R$ and
choose $a$ so that $p^a\chi=0$. Then $\chi$ vanishes on $I^aC$.
By Artin--Rees there is $d$ with
$C\cap I^d B\subseteq I^a C$, since $R$ is Noetherian and both
modules are finitely generated (compact manifold finite CW type).
The ring $R/I^d$ is a finite $p$-ring: $p^d$ and
$(t^m-1)^d$ belong to $I^d$, and the latter is monic with unit constant
term. Hence the descended character on the image of $C$ in
$B/I^dB$ extends to this finite additive $p$-group by injectivity
of $\mathbb Q/\mathbb Z$. Choose $b$ sufficiently large that
$(t^m)^{p^b}-1=0$ in $R/I^d$: expand $(1+(t^m-1))^{p^b}$,
using $(t^m-1)^d=0$ and divisibility by $p^d$ of each of the finitely
many intervening binomial coefficients. Put $r=mp^b$.
We obtain a finite $p$-power character on
$B/(t^r-1)B$. The Wang sequence for the cyclic cover $N_r$
identifies this module with the kernel of the primitive height
on $H_1(N_r;\mathbb Z_{(p)})$. The height maps onto
$\mathbb Z_{(p)}$, so the sequence splits as modules over
$\mathbb Z_{(p)}$; taking zero on a chosen free height generator
gives a finite character $\widetilde\chi$ on $H_1(N_r)$.
Its restrictions to the $r$ actual boundary copies of $M_J$
are $\psi_0,\ldots,\psi_{m-1}$ repeated $p^b$ times, since
the boundary has height zero and the restriction to $C$ is the
original periodic character (up to cyclic relabeling).

Let $u$ be the Laurent variable for the primitive height of $N_r$.
Consider the rank-one local system
$\widetilde\chi\,u^{\mathrm{height}}$ over
$F=\mathbb Q(\zeta_{p^e})(u)$, where $p^e$ contains the image
of $\widetilde\chi$, with involution conjugating coefficients
and sending $u$ to $u^{-1}$. Its degree-zero and degree-one
homology vanish. To see this first work over $\mathbb F_p(t)$
on $N$. At $t=1$ its Betti numbers in degrees zero and one are
both one. At generic $t$ the zero-th homology vanishes because
height is onto. Generic matrix ranks are at least the ranks
after specialization, and the increase by one of the rank of
the first differential forces the first Betti number to be
zero as well. Restricting scalars $t^r=u$ preserves this vanishing
over $\mathbb F_p(u)$, because
$\mathbb F_p[t^{\pm1}]$ is finite free of rank $r$ over
$\mathbb F_p[u^{\pm1}]$ and fraction-field localization gives
$\mathbb F_p(t)$, including when $p\mid r$. This is exactly
the ordinary height local system on the cyclic cover.
Reduce the finite-character Laurent chain matrices at a prime
above $p$ in the cyclotomic coefficient ring. All the character
values reduce to $1$, giving these ordinary cover matrices.
Nonzero minors lift to nonzero minors upstairs; the ranks can
only increase, and hence $H_0(N_r;F)=H_1(N_r;F)=0$.
The same statements hold for the trivial finite character.

Let $v$ be the number of boundary copies on which
$\widetilde\chi$ is trivial. The height vanishes on the
boundary, so $b_0(\partial N_r;F)=v$.
The exact sequence of the pair now gives
$b_1(N_r,\partial N_r;F)=v$, because the two absolute homology
groups just considered are zero. Unitary Poincar\'e--Lefschetz
duality gives $b_3(N_r;F)=v$,
$H_3(N_r,\partial N_r;F)=0$; also $H_4(N_r;F)=0$ since
the boundary is nonempty. By Euler characteristic,
$b_2(N_r;F)=r(g-1)+v$. The boundary map in degree two is
injective in the direction $H_2(\partial N_r;F)\to H_2(N_r;F)$,
since the preceding relative degree-three group is zero.
Its image is exactly the radical of the absolute intersection
pairing. By duality on the closed boundary, its dimension is
$\sum_{i=0}^{r-1}\eta_{i\bmod m}$.
Consequently the rank of the nonsingular twisted intersection
form is
\[
 r(g-1)+v-\sum_{i=0}^{r-1}\eta_{i\bmod m}
 =p^b\sum_{\psi_i\ne0}(g-1-\eta_i).
\]
For the trivial character the corresponding rank is zero,
since $v=r$ and $\eta_i=g$ on every boundary copy.

Specialize $u$ to any regular unit-circle value (avoiding finitely
many ranks' exceptional points) for these two local systems.
The restrictions on the boundary are unchanged because its height
is zero. The signature defects satisfy the APS bordism identity,
so subtracting the identities for the finite character times height
and the height character alone cancels the ordinary signature of
$N_r$. The twisted signature for the latter is zero by the
rank-zero result, and its boundary defect is zero, since its
boundary restriction is trivial. Thus the former twisted signature
is the sum of the finite boundary defects. For the locally flat
case one can use the same closed bordism comparison as in the
signature-defect extension proof: bound an oriented multiple
of the finite boundary characters by smooth bordisms
($\Omega^{SO}_3(B\mathbb Z/p^e)\otimes\mathbb Q=0$), compare
by gluing along the common finite boundary representations, and
use equality of the ordinary and flat unitary signatures on
closed oriented four-manifolds. The closed topological comparison
is obtained by the standard simply connected stabilization
and stable smoothing: first, if the Kirby--Siebenmann class is nonzero,
add a simply connected closed topological 4-manifold with nonzero
Kirby--Siebenmann invariant (for example the Freedman $E_8$ manifold);
then stabilize by $S^2\times S^2$ using the stable smoothing theorem.
Cf. the closed comparison in the separately audited rational-branch
averaged rho tower proof, invoking Freedman--Quinn, \emph{Topology of
4-manifolds}, Section 8.6. The simply connected summands carry trivial
local systems, so their signature contributions cancel.
Thus the identity also holds when the height character in the
interior has arbitrary unit complex values. Taking absolute
values and using the rank bound, then dividing by $p^b$, gives
(*). No extension is asserted in the converse direction.

\phantomsection\label{sec:SR-6042-finite-orbit}
\paragraph{First finite-orbit test on $19nh\_000006042$.}
In the actual marked genus-two cut surface, take the second derivative
system from the earlier geometric certificates (forty-crossing
actual diagram). The two columns of $L$ are
$(-1,0,0,-1)^T$ and $(-1,-1,-1,0)^T$.
Let $P_+,P_-$ be the two inclusion matrices of the cut surface
in its exact integral complementary homology basis.
The linking matrix $B=VP_-^{-1}$ is integral unimodular and satisfies
$BP_+=V^T$, $BP_-=V$, for the actual Seifert matrix $V$.
The common-lift band-meridian map is the quotient
\[
 Q=L^TB=\begin{pmatrix}1&-1&0&1\\2&-1&-1&2\end{pmatrix}.
\]
This follows from CHL Proposition 5.6 and the actual linking-dual
band meridians: the quotient kills the complementary-band
meridians, whose rational span is the slice Lagrangian, and sends
the chosen derivative-band meridians to the standard basis.
The matrix has an integer right inverse and kernel exactly the
saturated primitive primary submodule, since $QP_+L=QP_-L=0$
and both are rank two. The deck map on the quotient is
$T_q=\begin{pmatrix}-1&1\\1&0\end{pmatrix}$,
verified by $QT=T_qQ$ for $T=P_+P_-^{-1}$.
The opposite height convention gives the inverse and the same
finite orbits. We test all eight possible signed permutations of the
two actual cusp meridian markings, so neither an unidentified
component orientation nor an unidentified component order is assumed.

For each $q=2,3,4,5,8,9$, we compute the actual finite unitary
defect and closed nullity for every character in $(\mathbb Z/q)^2$,
using simultaneous conjugation only, and dividing any nonprimitive
common factor before field arithmetic. Closed nullities agree
in the actual PD exterior and independently in its marked
intrinsic small-group presentation with true zero longitudes.
For both nontrivial colors, the defect (up to the same global
sign) is the colored signature by Toffoli, arXiv:2011.00525~\cite{ToffoliRho},
Corollary 4.28; the Seifert framing matrix is zero.
When one color is zero, the single colored sublink defect is
corrected using the actual full exterior field Fox kernel and
the zero-surgery attaching form; the independent
meridian/longitude kernel slope and Wall triple
(Toffoli Theorem 3.9 and Example 3.5) gives the same correction.
The ordinary relative correction is zero because the ordinary
surgery matrix is zero. All integer odd-order defects pass the
closed-character parity diagnostic.
Every nontrivial character tested has
$(|\rho|,\eta)=(1,0)$ or $(0,1)$, satisfying the orbit bound
pointwise. We independently enumerate all deck orbits on each
of the six finite character groups and evaluate them for all
eight signed permutations; every maximal gap is zero.
Hence this finite-orbit pilot does not exclude this branch
or the knot. No universal finite-character non-detection is
asserted for untested orders. No S--R or ordinary genus count
changes.

\phantomsection\label{sec:SR-957-finite-orbit}
\paragraph{Second finite-orbit test on $18nh\_00000957$.}
Use the first actual derivative system with its twenty-six-crossing
marked diagram. Here the actual slope columns are
$(0,-1,-1,0)^T$ and $(-1,-1,0,-1)^T$, with common-lift
quotient
\[
 Q=L^T VP_-^{-1}=\begin{pmatrix}1&0&1&-1\\2&1&1&-2\end{pmatrix},
 \qquad T_q=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
The same exact integer-linking, primitive right inverse,
kernel and deck transport identities as in the preceding
finite-orbit pilot hold. In particular the actual derivative
band meridians in the common cut lift map to the standard
basis, independent of the unused symplectic complement.
The cut height convention may invert $T_q$, which preserves
each tested finite orbit. All possible signed permutations
of the actual two cusp meridians are tested separately.
For every character of $(\mathbb Z/q)^2$ with
$q=2,3,4,5,8,9$, using simultaneous conjugation and removing
common divisors, the closed nullities computed from the
actual PD surgery group agree with the marked intrinsic
presentation. All relative zero-color signatures agree
with the independent exact peripheral-kernel slope computation.
The full nonzero-color signatures and zero-color corrections
use the same closed-surgery identity as the preceding pilot.
Every nontrivial character has $(|\rho|,\eta)=(1,0)$ or
$(0,1)$; each of the eight signed-marking alternatives has
maximal orbit gap zero at all six orders. This is a bounded
non-detection, not any sliceness conclusion.

\phantomsection\label{sec:SR-730991-singular-derivative}
\paragraph{A singular derivative test.}
On the actual pinned closed zero surgery of the branch-three derivative of
$19nh\_000730991$, a mod-three character with intrinsic height coordinates
$(0,0,2,1)$ has exact twisted Fox rank zero and first Betti number
$\eta=3$. A primitive integral lift has a connected orientable genus-three
normal dual surface. The exact cut inclusions and surface cup form give
zero ordinary and twisted Wall signatures, hence zero defect also at this
singular character. The independent intrinsic closed Fox and surface-cut
dimensions agree. No identification with an entire native common-lift
character orbit is made. This is a single genuine singular-character
non-detection; it neither proves nor excludes any slice disk. The
nullity-only strengthening of the derivative orbit inequality cannot
give a negative right hand side merely by using nontrivial characters of
prime-power order, because reduction at the cyclotomic prime bounds
twisted first homology by the ordinary mod-prime first Betti number minus
one (the loss of $H_0$). See the accompanying proof.

\phantomsection\label{sec:SR-finite-orbit-nullity-limit}
\paragraph{A necessary limitation of the finite-orbit derivative bound.}
For any connected closed three-manifold $Y$ with
$H_1(Y;\mathbb Z)\cong\mathbb Z^g$, and any nontrivial
$p$-power character $\psi$, one always has
$\dim_{\mathbb C}H_1(Y;\mathbb C_\psi)\leq g-1$.
Indeed the finite unitary chain matrices have coefficients in
a cyclotomic integer ring. Reduction at a prime above $p$
sends all character values to $1$, so the degree-two boundary
matrix rank is at least its untwisted mod-$p$ rank, and the
degree-one boundary matrix rank increases by one because
the twisted zero-th homology is zero. The untwisted mod-$p$
first Betti number is $g$. The stated inequality follows
by subtracting both differential ranks from the number of
degree-one cells. Thus each nontrivial summand on the right
of the finite derivative orbit bound is nonnegative in exact
arithmetic. There cannot be a negative-right-side obstruction
from nullity alone. A genuine violation must involve the
signature defects; a purported negative right side would
instead expose a marking or homology-rank error. No such
nullity-only scan was launched.

\phantomsection\label{sec:SR-small4-joint-vertical-filtered}
\paragraph{Joint mod-eight, outgoing, vertical and filtered test on
four remaining knots.}
For the actual marked native and mirrored PDs, the four columns
below are the dimensions after finite-ring parity, joint outgoing
operations, the extra same-degree vertical gate, and retention
of possible Bar--Natan filtered leading classes. The pairs are
native/mirror.
\[
\begin{array}{c|cccc}
17nh\_0000497&6/3&4/2&3/2&3/2\\
18nh\_00000957&8/3&6/2&3/2&3/2\\
19nh\_000006042&10/3&7/2&3/2&3/2\\
19nh\_000021904&4/5&3/3&3/3&3/3
\end{array}
\]
The finite-ring and joint-outgoing implementations are the
previously pinned sparse exact calculations. Independent FLINT
kernel calculations and actual mirror markings reproduce the
pairing ranks. The extra vertical restrictions of ranks one,
three and four on the first three native orientations are separately
verified on the raw cochains, with all eight actual vertical kernel
spans independently reproduced. The additional available exact
incoming-cache restrictions give no further rank reduction. Every
retained filtered leading basis was verified in the literal
marked raw undeformed and deformed cubes, including leading classes,
cycle equations and canonical-class evaluations. All eight have a
nonzero evaluation witness, and all four final mirror $X$ pairings
have rank one. The other seven previously tested projected or
genus-four knots have vertical extra rank zero in both orientations
and no growth in the available incoming-cache restrictions.
These necessary bounded tests make no ordinary smooth or
locally flat category decision.

\phantomsection\label{sec:SR-P3-mirror-odd-lee}
\paragraph{Additional odd-characteristic bounded tests.}
For each of the four new projected candidates and for
$18nh\_00341340$ and $19nh\_003185119$, the actual two-sided
$\mathbb F_3[h]/(h^2)$ reduced $e$-kernel specialization pairing
has rank one. The independent literal ordinary signed cycles,
the reduced quotient--image Frobenius adjunction and exact
cube orientation signs are verified. The specialized kernel
dimensions, native/mirror, are respectively $4/4$, $4/5$,
$7/6$, $6/6$ (in the order 24996,153392,2774413,730991),
followed by $5/6$ and $10/9$. The additional pairing is a
non-detection for all six. It is distinct from just the
individual truncated-kernel noncontainment checks.

For the four projected candidates, the bounded exact reduced
Lee deformation was also computed over $\mathbb F_p$ for each
$p=5,7,11,13$ with Khoca 1.5 on the literal native PD.
The trefoil, figure-eight and $6_1$ controls calibrate the
normalization independently for each prime. All sixteen
actual source reduced terminal homologies have their sole
rank-one homological-degree-zero summand in quantum degree
zero, so the corresponding odd-characteristic Rasmussen
invariants vanish. No untested prime or other deformation
is covered, and no ordinary sliceness inference follows
from these vanishing invariants.

\phantomsection\label{sec:SR-sl3-root-raw-repair}
\paragraph{Root-selected filtered $H^0$ audit.} We use the separable-potential filtration conventions of Sch\"utz~\cite{SchutzSl3Variations}, with the following independent rank verification.
The previous nonzero-root implementation used the spectral sequence's default
quantum step four, although the root projector $x^2+x$ for the simple root
$1$ of $x^3-x$ produces differential components of quantum loss two and six
as well as four. Thus an old root-selected result must not be justified by
that step-size iteration alone. No positive sliceness obstruction relied on
those six old zero labels. We instead export the actual degree $-1,0,1$
differentials and check $d^0d^{-1}=0$ exactly. In the increasing filtration,
the dimension of the image from cycles in the cutoff $F_q C^0$ in $H^0(C)$
is
\[
\dim F_q C^0-\operatorname{rank}(d^0|_{F_q C^0})
-\operatorname{rank}d^{-1}+\operatorname{rank}(\pi_{>q}d^{-1}).
\]
Indeed the last two ranks compute the dimension of the intersection of
boundaries with the cutoff. Independent sparse and FLINT arithmetic agree.
At each assembly stage the allowed intermediate homological interval
includes all generators that can reach degrees $-1,0,1$ after the remaining
crossing tensor factors (each contributing either $[-1,0]$ or $[0,1]$).
Discarding only outside this interval preserves the resulting three groups
and their maps: on the full tensor complex the same retained cancellations
can be performed first, and no discarded generators can reach these final
degrees. This is the official homological window rule, not a truncation in
quantum grading. Small controls (trefoil, $6_1$, figure-eight) agree in full
and window assembly; $18nh\_00024996$ agrees in both over $\mathbb F_5$.
For $18nh\_00024996$ and $19nh\_000153392$, both fields $\mathbb F_3$ and
$\mathbb F_5$ and both selected roots $0,1$ give the single normalized
filtered grade zero. The six historical $\mathbb F_5$ root-one results
($K_*$, 497, 3185119, 341340, 21904, 148734) are independently restored,
all grade zero, by the new raw method. These are bounded non-detections,
not sliceness or concordance claims and not full potential invariants.

\phantomsection\label{sec:low16-common-upper-two-leg}
\paragraph{Bounded actual common-upper search.} To avoid requiring that the first saddle of a direct downward path already split off an unknot, we generated literal birth-plus-merge ribbon concordances from both sides of the proposed match. The selected roster contains 16 distinct native 16-crossing smooth-open sources and 11 classified lower-cutoff references; it is not the census of all possible concordances. A marked Reidemeister-II birth construction was independently replayed on a control. The reference generation used 144 verified birth diagrams and tested 22,721 merge proposals among 579,898 generated records; 536 distinct exact upper records remained, in 386 distinct paired Alexander/Jones keys. The source generation used 256 verified birth diagrams and tested 40,960 merges among 1,305,308 generated records; 1,024 passed the Alexander norm gate, with 966 distinct upper records. None of these latter upper records had a matching paired invariant key in the corresponding assigned reference sub-index. Thus not even a candidate for the more expensive marked identity comparison was produced in this bounded trial. Equality of these invariant keys would not by itself certify a common upper; either actual ribbon annulus alone would also be insufficient for the proposed two-leg transfer. This experiment supplies no new ordinary slice or nonslice verdict.

\phantomsection\label{sec:low16-unique-cache}
\paragraph{A separate bounded search towards a certified ribbon upper.} Among 126 native smooth-open 16-crossing knots with unit Alexander polynomial and 41 one-component ribbon-cache entries, the exact bigraded $\widehat{HFK}$ rank inequality necessary for a smooth ribbon concordance (by the grading-preserving injection theorem) leaves only one admissible source--upper pair, up to the tested mirror variants: $16n225792$ and \texttt{ribbon\_1\_14\_fe007acf}. We independently replayed the latter's literal cached band and unlink terminal. Direct downward native fission tested all 29,934 enumerated bands of length at most five and twist at most two: 7,240 had zero linking and 1,128 had two unit projected orders; none produced the required literally marked lower. A distinct inverse search from the actual source used birth-plus-merge diagrams with zero, one, or two additional Reidemeister-II pairs. These produced respectively 64, 59, and 49 verified birth diagrams and 11,520, 10,496, and 8,725 tested merge proposals. No tested merge passed the exact target Alexander polynomial gate, hence no marked upper identity was attempted. The latter two stages are bounded by their time budgets (not all sites). No new smooth sliceness verdict follows, nor does the finite cache or a passed Floer rank test establish ribbon concordance in general.
\paragraph{Clarification of the preceding two-leg experiment.} The reported zero paired invariant-key hits refer to each source's assigned reference sub-index under the selected pair roster, not to the untested unrestricted Cartesian product of sources and references.

\phantomsection\label{sec:low16-second-companion}
\paragraph{A second saddle on a previously nonsplit companion.} Nine selected actual marked one-fission links from the low16 search consist of a classified target component and an individually unknotted but nonsplit companion. A nonsplit first link need not obstruct a second saddle. We independently replayed each first band and its actual target-component marker, then kept the target component unchanged and enumerated coherent fissions of the companion, using length at most four and twist at most two. The resulting bounded roster comprised 6,308 tested second bands; 936 had all linking numbers zero and 934 had three unit projected component orders. The exact multivariable rank gate vetoed 618 of these latter routes. For the remaining 316, the literal local/height/longitude cap algorithm did not produce the required two disjoint split unknot caps with the unchanged actual marked target. No candidate certified a two-fission ribbon concordance to its assigned classified endpoint. These counts do not assert a universal obstruction to those routes (the 316 cap searches are non-detections) or to the ordinary concordance/sliceness of the source knots.

\phantomsection\label{sec:529659-q3-p7-weighted}
\paragraph{The order-seven full-axis sector of \texttt{17nh\_0529659}.}
Using the actual alternative marked surgery presentation
$(0,10,11)$ and its deck permutations, the order-seven
character group is two-dimensional over $\mathbb F_7$. Among
its eight projective lines exactly two are stable and isotropic
for the marked linking form. Representatives on the nine
crossing-lift meridians are
\[
(0,0,0,1,4,2,6,3,5),\qquad (1,2,4,6,5,3,5,3,6).
\]
Each nonzero line is covered by its deck orbit and complex
conjugation. For either representative an exact maximal Fox
minor on the free-axis-deleted presentation factors, up to
a nonzero constant, into $t^{11}(t-1)^2$ and two linear
factors whose roots have squared absolute values $1/8,8$.
The actual full local presentation at $t=1$, deleting a
nontrivial finite-character unit pivot instead, has dimension
zero. Literal Tietze replay and an independent prefix Fox
determinant and unit-pivot check agree. Thus the indicated
local-length obstruction detects neither line.

The regular parameter $t=1$ is acyclic for both actual finite
characters. Their active marked links have respectively six
and nine components; the exact relative constants in the
surgery signature formula are $-45$ and $-34$, verified
by independent dense cyclotomic relative forms. To avoid
diagram recovery when possible, apply Cimasoni--Florens,
\cite[Lemma~5.7]{CimasoniFlorens}. For a coloured link with
$\nu$ components, put $\ell=\sum_{i<j}\operatorname{lk}(L_i,L_j)$
over distinct colours. If its coloured nullity vanishes,
the signature modulo four is $\nu+\ell-\operatorname{sgn}
(i^{\nu}\nabla_L(\omega^{1/2}))$, using the square roots
on the upper semicircle.

For the actual marked link, the sign-refined dual-spine
torsion gives the Conway potential specialised via
$z_i=u^{h_i}$, where each $h_i\in\{1,\dots,6\}$ and
$u=e^{\pi i/7}$. The initial integral homology orientation
uses the ordered meridians and oriented boundary tori.
Fox exponents are the corresponding marked weighted
abelianisation. The sign-refined torsion is evaluated
as a rational Laurent function, then normalised by its unique
reciprocity centre (which determines the remaining monomial;
there is no unsigned polynomial sign choice). The coloured
Conway potential for merged equal-label colours is the
corresponding specialisation of the maximal colouring.
The value $i^\nu\nabla_L(\omega^{1/2})$ is checked exactly
real in the cyclotomic field; a certified real interval
determines its nonzero sign. Twenty-one small signed
link/colour controls agree with independently evaluated
coloured-signature matrices. For the actual two active
links, all three compatible label assignments per link
give the same residue under a reversed dual spanning tree
and reversed integral pivot order. The computed defects
are both zero modulo four, with nullity zero. This result is
a nondetection by a congruence, not an evaluation of the
integer defects or an ordinary sliceness statement.
The actual marked and independent certificates and bounded
diagram-recovery attempts are recorded in
\path{DG_20261224_529659_Q3_P7_Weighted_Replay.zip}\hyperlink{dg-replay-A0223}{\textsuperscript{\scriptsize\sffamily A0223}}.

\phantomsection\label{sec:140402-529659-q3-p7-tower}
\paragraph{The order-seven congruence sector for \texttt{17nh\_0140402}.}
The actual native $(0,7,16)$ crossing-circle presentation gives
the order-seven character group $\mathbb F_7^2$ and exactly
two stable isotropic projective lines. The representatives on the
crossing-lift meridians are
\[
 (1,2,4,1,2,4,2,4,1),\qquad (1,4,2,6,3,5,2,1,4).
\]
Deck action and conjugation cover the nonzero characters on
each line. For both lines an actual maximal Fox minor is, up
to nonzero scalar, $t^6(t-1)^2(t+1)^2$. An actual nontrivial
finite-character pivot at $t=1$ gives local length zero;
at $t=-1$ the exact local dimensions $1,2,2$ give length two.
Independent raw Tietze, prefix Fox, determinant and derivative
block computations reproduce these local statements. Hence there
is no odd-length detection and there is no other possible
unit-circle support.

At $t=1$ both full surgery representations are acyclic.
The active sublink relative constants are $-4,-28$,
independently checked by dense exact cyclotomic cochain
forms. The first link satisfies the hypotheses of
Cimasoni--Florens Lemma 5.7 and the weighted signed
Conway phase method above gives a regular defect
congruent to zero modulo four at all three compatible
label assignments. For the second link the active sublink
potential vanishes at the specified root, despite the full
surgery acyclicity; the phase test is deliberately not
applied to that singular active sublink. Instead set the free
axis parameter to $\zeta_7$. Now all ten surgery components
are active; the independently calculated raw exterior Fox
matrix has rank $40$ of $40$, so this link is acyclic at the
actual assigned character. There are no relative inactive
handles and the ordinary framing contribution gives the
exact total constant $-28$. All three compatible assignments
of the ten actual labels yield nonzero signed Conway potential;
the two independent dual-spine and integral-pivot calculations
give the same phase and defect zero modulo four. The exact
integer defects were not computed. No ordinary sliceness
conclusion follows.

\paragraph{Restricted order-seven congruence closure for both knots.}
For each of \texttt{17nh\_0140402} and
\texttt{17nh\_0529659}, write
$\Delta=(t^2-3t+3)(3t^2-3t+1)=f g$.
Both $\operatorname{Res}(f,t^3-1)$ and
$\operatorname{Res}(g,t^3-1)$ equal $28$.
Modulo seven the roots of $f$ are $4,6$ and of $g$ are
$2,6$. The roots $2,4$ have order three, while $6$ has
order two. Therefore the extra tripling factor
$1+t^{3^j}+t^{2\cdot3^j}$ at these roots has respective
values $3,3,1$ modulo seven for every $j\ge1$.
It follows that the seven-primary torsion has order $49$
throughout the $3^j$ tower. As in the prior exact restricted
tower argument, prime-to-seven transfer and projection are
isomorphisms on this torsion, preserve the deck action, and
transport the linking forms up to an invertible scaling.
The two possible stable isotropic lines and their annihilator
characters are thus transported.

The regular real defects are locally constant on their
acyclic circle families: all of $S^1$ for
\texttt{17nh\_0529659}, and $S^1\setminus\{-1\}$
for \texttt{17nh\_0140402}. These are connected and the
finite character remains nontrivial at free parameter $1$.
The computed residues show that the real regular defects
on these families are integer multiples of four; they do
\emph{not} show that the integer is zero. Under restriction
of scalars $t=s^{3^{j-1}}$, the lower support point $s=-1$
maps to $t=-1$, with local length two transported unchanged
since the substitution has nonzero derivative there in
characteristic zero. At every higher regular evaluation,
all the lower induced parameter roots are regular. The
regular unitary induction formula subtracts the induced
trivial baseline, whose ordinary Levine--Tristram contributions
are zero because the roots of $f$ and $g$ have moduli
$\sqrt3$ and $1/\sqrt3$. Thus the higher regular defects
remain integer multiples of four. This is nondetection only
by the regular congruence and odd-local-length screens for
these seven-primary characters across the indicated tower.
Neither exact zero defects, singular values, other primes,
the full Casson--Gordon invariant nor ordinary sliceness
are asserted. All marked calculations and the exact resultant
check are recorded in
\path{DG_20261224_140402_529659_Q3_P7_Tower_Replay.zip}\hyperlink{dg-replay-A0212}{\textsuperscript{\scriptsize\sffamily A0212}},
with the separate frozen weighted replay for the latter
knot retained.

\phantomsection\label{sec:2815526-q3-p2-survivor}
\paragraph{The cubic degree-two-character sector for \texttt{17nh\_2815526}.}
The actual native crossing-circle presentation $(2,6)$
has order-two character group $\mathbb F_2^4$. Independent
actual tetrahedral deck maps and the marked linking pairing
reproduce exactly three stable isotropic character subgroups.
Their orbit representatives on the six lifted crossing circles
are $(0,0,0,0,1,1)$, $(0,1,1,0,0,0)$, and
$(0,1,1,0,1,1)$. The three actual maximal Laurent Fox
minors, up to nonzero constants, are
\[
\begin{split}
&t^5(t-1)^4(t+4)(4t+1),\\
&t^5(t-1)^2(20t^4+41t^3+102t^2+41t+20),\\
&t^6(t-1)^4.
\end{split}
\]
The middle reciprocal quartic has trace polynomial
$20x^2+41x+62$ of negative discriminant and contributes no
unit-circle support. At $t=1$ a true nontrivial finite-character
unit pivot yields local lengths $2,0,2$ respectively. These
statements are independently reproduced via the raw 25 literal
Tietze moves, exact prefix Fox determinants, and a direct
truncated derivative matrix of the actual local complex.
No other unit-circle support occurs.

At $t=-1$ the actual full surgery has nullity zero for each
representative, and the exact relative constants $-6,-6,-23$
are independently checked by dense rational forms. The second
character's previously reported defect residue two modulo
four is reproduced by two independent sign-refined Conway
computations. For the first character, an actual connected
normal Seifert surface with three preferred boundary curves in
the 42-tetrahedron active link exterior has Euler
characteristic $-15$. The independent marked geometry checks
all 168 face maps and the boundary slopes. The exact sparse
cut-open cellular computation gives signature $6$ with nullity
zero, confirmed by independent rational inertia. The regular
defect is therefore $6-6=0$. Thus this character subgroup
survives the considered tests, and the knot is not classified
as ordinarily nonslice by these computations.

For the third character the active link potential vanishes
at both free-axis parameters $-1$ and $i$, though the full
surgery is acyclic there. Indeed the actual active-link
Laurent Fox matrix, with the free-axis variable generic
over $\mathbb Q(t)$ and the fixed finite signs on the other
active meridians, has rank $25$ for $27$ generators
and $26$ relators. Its rank certificate includes a nonzero
$25\times25$ minor and two independent exact null vectors.
Every compatible cusp assignment identifies the same
free-axis cusp. The resulting active-link twisted first
homology is positive-dimensional generically, so its
one-parameter Conway potential vanishes identically.
The phase formula for a nonsingular active link cannot
be applied along this route. This is not a statement about
the full surgery's regular defect or ordinary sliceness.

\paragraph{Restricted surviving two-primary line throughout the three-power tower.}
Since $\Delta=\Phi_6^2$, the resultants of $\Phi_6$
with $t^3-1$ give $4$, and modulo two its roots have order
three. Every further tripling factor consequently evaluates
to one at these roots modulo two. The two-primary order
remains $16$ in all covers of degree $3^j$.
Prime-to-two transfer transports the entire covered torsion,
its deck action and linking pairing (up to invertible
scaling). The verified first isotropic subgroup, and its
annihilating nontrivial characters, therefore transport to
one stable subgroup in each higher degree. Its lower
regular defect vanishes throughout $S^1\setminus\{1\}$,
by continuity and local constancy on the acyclic arc and the
exact calculation at $-1$. Its sole unit-circle local length
is two at $1$. Restriction along $t=s^{3^{j-1}}$ sends
the lower support $1$ to $1$, preserving that local length;
unitary induction subtracts the ordinary baseline, which
is zero: the actual native classical signature is zero,
and $\Phi_6$ has just one unit root on the upper semicircle,
so the ordinary Levine--Tristram signature vanishes on both
regular open arcs there (near $1$ and at $-1$), hence
by conjugation on every regular arc.
This is nondetection for this surviving two-primary line
by the regular defects and odd local-length tests over
the indicated tower. Other primary sectors, singular defect
values, the full Casson--Gordon invariant, and ordinary
sliceness remain outside this conclusion.
The marked calculations, alternate third-character phase
failures and independent replays appear in
\path{DG_20261224_2815526_Q3_P2_Survivor_Replay.zip}\hyperlink{dg-replay-A0218}{\textsuperscript{\scriptsize\sffamily A0218}}.

\phantomsection\label{sec:21293-q2-p3-tower}
\paragraph{The degree-two order-three regular sector for \texttt{17nh\_0021293}.}
The actual native $(9,15)$ crossing-circle data give a
marked two-fold surgery presentation with Smith invariants
$(1,1,1,9)$. Its unique metabolic subgroup is the order-three
subgroup, and its two nonzero annihilator characters form
one actual deck orbit, represented on the four crossing lifts
by $(1,2,2,1)$. The character is isotropic for the actual
linking form of the native marked surgery. The Laurent Fox
maximal minor is, up to a nonzero constant,
\[
 t^8(t-1)^4
 \bigl(t^2+(3/2-i\sqrt3/6)t+1\bigr)
 \bigl(t^2+(3/2+i\sqrt3/6)t+1\bigr).
\]
Neither quadratic has a unit root, since its middle
coefficient is not real and a unit root would force
$t+t^{-1}$ to be real. The actual local complex at $t=1$,
with a nontrivial finite-character unit pivot, has dimensions
$1,2,2$ over successive truncations, hence length two.
Independent actual Tietze replay, prefix Fox determinant and
truncated derivative matrices verify these values.

At the regular parameter $\zeta_3$ all five surgery
components are active. Reversing the components of label
two makes all five labels equal to one, with their
peripheral markings and framing matrix transported.
There are no inactive relative handles; the exact framing
correction is zero. The independently calculated raw
exterior Fox rank is $19$ of $19$, with a nonzero
minor $81$. An actual connected normal Seifert surface
of Euler characteristic $-15$ in the 60-tetrahedron marked
active exterior supplies the exact cellular signature
matrix. The five actual preferred boundary curves
and all 240 face maps are checked independently.
The signature is zero, with nullity zero, confirmed by
independent rational realified cyclotomic inertia.
Consequently the actual full-axis regular defect is zero.

\paragraph{Restricted three-primary closure along the two-power tower.}
Here $\Delta=\Phi_6^2$ and
$\operatorname{Res}(\Phi_6,t^2-1)=3$.
Modulo three, $\Phi_6=(t+1)^2$, so the additional
doubling factors $1+t^{2^j}$ evaluate to two at its
root for every $j\ge1$. The three-primary torsion order
is nine in every $2^j$ cover. Prime-to-three transfer and
projection transport this cyclic torsion, the unique order-three
metabolizer and annihilator characters, and the linking form
up to an invertible scaling.
The actual base regular circle minus $1$ is connected, so
the real regular defect is zero there by regular continuity
and local constancy. Its only possible unit support $1$,
where the length is two, maps to $1$ under restriction
$t=s^{2^{j-1}}$ and the local length is unchanged.
Regular unitary induction gives zero defect in higher
covers, after subtraction of the ordinary baseline:
the native classical signature is zero and the only
upper-half-circle Alexander root is that of $\Phi_6$,
so ordinary regular Levine--Tristram signatures vanish
on both open arcs and hence on the entire regular circle.
This is restricted nondetection by regular defects and
odd local lengths for this three-primary sector, not
singular values, other primes, the full Casson--Gordon
invariant or ordinary sliceness. Marked native geometry,
Fox matrices and independent replays are in
\path{DG_20261224_21293_Q2_P3_Regular_Replay.zip}\hyperlink{dg-replay-A0215}{\textsuperscript{\scriptsize\sffamily A0215}}.

\phantomsection\label{sec:497-upper-dehn-twist-trace}
\paragraph{An additional actual upper of $17nh\_0000497$.}
The marked upper record \texttt{084a49595856\_6\_0}, displayed with 28 crossings, has inherited relative factor $q^2$ and survives the finite cyclic test. Two compact, signed, marked native Seifert-surface models of genus four were constructed (104 and 107 normal disks). For the indicated pure disk branch the primitive kernel plane is the $p^2$ primary plane. The direct polygon dual-cycle search of length at most twelve gives respectively 244 and 288 primitive representatives in that plane's rank-two subspace spanned by the short cycles. The twelve and six selected two-curve systems have a component with an odd multiplicity of $t^2-3t+1$ in the actual meridionally filled component Alexander order, independently checked by a finite specialization and exact minor valuation. Fox--Milnor excludes those fixed derivative links from disjoint slices.

Four individually unknotted seven- or eight-arc curves were also recognized. On the fixed single curve \texttt{81006}, a bounded search through length eighteen yields 2784 primitive residual curves; two selected pairs \texttt{82003}, \texttt{82007} are exact marked unlinks. Three additional actual pairs are obtained by narrow-annulus negative twists of the second curve about embedded curves meeting it twice with opposite signs and disjoint from the first. The full native polygon chords and independent straightening preserve disjointness and the integral homology class. All three pairs are exact two-component unlinks; no distinct-isotopy assertion about these pairs is made. Two full primitive cut systems built from the first twisted pair \texttt{83000} have independent multivariable Alexander rank vetoes. This is not an exclusion of arbitrary twists or arbitrary derivatives.

Two actual partial primitive three-component unlinks, \texttt{84001} and \texttt{84007}, extending the untwisted pairs, were independently certified by the marked group presentations and free-group Tietze proofs. Their residual punctured-torus positive push-off maps have image of free rank one, trivial native boundary word, and full one-dimensional null homology matching the residual target plane. Actual graph-fiber construction gives complete primitive systems of 148 and 153 native arcs, respectively, each retaining its fixed three-component unlink. The positive push-offs of all four curves map to the identity in the respective marked $F_3$; nevertheless, both full derivative links fail the independent multivariable slice rank test (rank $4>7-4$ and $5>8-4$). The fixed-unlink Stallings criterion and fixed-null handlebody disk-exchange argument therefore exclude every disjoint locally flat derivative cap completion of the indicated target plane retaining these exact three-component subsystems. No ordinary sliceness determination for the upper or lower follows.

The bounded dualizable strip-axis search on this additional upper comprised 699 literal path records of length at most three, of which 287 had winding different from $\pm1$. Of the 412 winding-one-in-absolute-value records, 175 had actual solid-torus fillings, 236 did not establish such a filling, and one evaluation failed. Exact marked comparisons with the same upper give 174 self-returns (including two seeded retriangulations); one comparison remains unresolved. A failure of comparison is not evidence of a different knot. No distinct new trace sibling is certified by this bounded search. The geometric construction uses the actual embedded unknotted axis and the preferred-longitude filling, not a numerical volume comparison or an unmarked zero-surgery equivalence.

\phantomsection\label{sec:957-fresh-upper-derivative-trace}
\paragraph{A second actual upper of $18nh\_00000957$.}
The new upper \texttt{4f4e50272662\_7\_0} has 30 displayed crossings, inherited orientation and relative factor $q^2$, independently replayed finite-primary necessary test without exclusion. Its marked compact native genus-four surface was obtained with 51 tetrahedra, signed deck generator $+1$ and Euler characteristic $-7$. The direct native dual-cycle search through length twelve found 281 actual primitive representatives in the indicated target. Six selected disjoint primitive two-curve systems are exact marked unlinks (four literal inverse and normal-closure proofs and two presentations with two meridian-basis generators and no relations). For the shortest eight-arc pair, the residual cut surface is genus two; the positive-side word map has trivial free image, and its native boundary is null. Two actual primitive third curves of length eighteen were located in the bounded next search. Their three-component link rank tests do not exclude disjoint caps, but their third components have marked Alexander order $2t^2-5t+2$, which alone neither identifies the knot nor proves its sliceness. One complete actual primitive four-component system (94 arcs) fails the independent multivariable Alexander rank criterion, with rank five rather than at most four in the eight-generator presentation. This is a bounded failed derivative completion, not a sliceness determination.

A separate bounded true dualizable strip-axis search on the same actual upper processed 843 paths of length at most three: 340 winding-ineligible, 503 winding one in absolute value, 215 solid-torus fillings, 287 without affirmative recognition, and one error. Exact marked comparisons establish 212 self-returns (nine after seeded retries); three solid-torus comparisons remain unresolved. No distinct zero-trace sibling or ordinary sliceness conclusion is certified by this pilot.

\phantomsection\label{sec:new-three-positive-source-gate}
\paragraph{A bounded transfer selector from three additional ribbon positives.}
For the independently established ribbon knots
\texttt{19nh\_000595986},\allowbreak \texttt{19nh\_001197876}, and
\texttt{19nh\_000597238}, a distinct source-ledger selector
tests directed ribbon-concordance compatibility with the
current high-crossing smooth-open source cohort.
Of 237 high source rows, 16 are retained in the explicit
known-status or active S--R lane mask, leaving 221 tested
rows. Both directions for each of the three positive knots
give 1326 ordered prospective pairs. The exact marked
Alexander divisibility and norm-quotient gate admits none.
Accordingly no proposed native band movie is promoted to
a concordance, and no additional ordinary sliceness or
rank decision is obtained from this selector. This
does not rule out other ribbon-concordance intermediates
or ordinary smooth concordances.

\phantomsection\label{sec:new-016405137-ft-pole-positive}
\begin{proposition}[An integral Laurent-pole certificate for a noncyclic Friedl--Teichner module]
\label{prop:ft-016405137-pole}
The native knot $19nh\_016405137$ bounds a locally flat homotopy-ribbon disk with exterior group $BS(1,2)$ in the standard topological four-ball. In particular its topological four-ball genus is zero. No standard smooth slice or ribbon disk is asserted.
\end{proposition}
\begin{proof}
Use the actual marked native diagram, its four-generator exterior presentation and actual preferred longitude in the replay. The affine assignments are $a\mapsto t$, $b\mapsto xt^{-3}$, $c\mapsto x^{-1}$, $d\mapsto x$, with target relation $tx^2t^{-1}=x$. All three native relators and the longitude vanish, and the recorded meridian and B\'ezout word map to $t$ and $x$, respectively. Thus this is an actual epimorphism of the preferred zero-surgery group. Expanding the group presentation by these generators, taking its integral affine Fox cycles in the left-row convention, and eliminating the three recorded unit pivots gives a $3\times2$ left-module presentation of its twisted first homology. The universal cover of the target presentation complex is exact at degree one, so the Fox cycle span in the two target generators is exactly the image of its single relation (and the extra generators with trivial target image contribute the other free cycle coordinates). Independent replay reconstructs the native marked group, actual preferred longitude, epimorphism, full $6\times5$ Fox-cycle presentation and all unit and invertible column operations. The usual group-ring involution $g\mapsto g^{-1}$ is an exact equivalence between left and right module conventions; it sends the regular module to the regular module and preserves Ext vanishing, so the computed left-row Ext is equivalent to the convention in Friedl--Teichner.

Write $A=\mathbb Z[\mathbb Z[1/2]]$, $K=\operatorname{Frac}(A)$, $\alpha(x^r)=x^{r/2}$ and $R=A[t^{\pm1};\alpha]$, with $ta=\alpha(a)t$. Let the resulting module be $R^2/L$ in left rows, after the additional harmless right column addition in the replay. All the following rows lie in $L$, with explicit finite integral left-combination certificates against the reduced marked $3\times2$ matrix. In the variable $z=x^{1/4}$ the replay constructs:
\begin{enumerate}
\item five horizontal rows $H$ (only height zero), two of which have nonzero determinant $f\in\mathbb Z[z^{\pm1}]$ of content one;
\item nine rows of nonnegative heights, whose height-zero coefficients, stacked with $H$, have maximal-minor gcd $z^8+1$ up to a Laurent unit;
\item twelve rows of nonpositive heights, whose height-zero coefficients, stacked with $H$, have maximal-minor gcd $(z^2+1)(z^4+1)$ up to a Laurent unit;
\item three additional integral rows $S$ of heights $0,1,2$, recorded with their full coefficients.
\end{enumerate}
The replay verifies every integral group-ring membership identity by independent multiplication, and the maximal-minor gcds in $\mathbb Z[z^{\pm1}]$. We explain why these data prove integral Ext vanishing, not just vanishing over a field or a finite specialization.

The skew Laurent ring $R$ is a left Ore domain: its coefficient-field skew Laurent ring $K[t^{\pm1};\alpha]$ is Euclidean after normalizing powers of $t$, and its skew field gives common left multiples; clearing the finitely many coefficient denominators on the left gives the required common multiples in $R$. Denote this skew field by $D$. Given $\psi:L\to R$ left-linear, take two horizontal rows forming a matrix $F$ with determinant $f\ne0$ as above. They form a basis of $D^2$, and $q=F^{-1}\psi(F)$ is a column with entries in $K[t^{\pm1};\alpha]$ (here $\psi(F)$ is the column of the two values). For $l\in L$, express $l$ in the $D$-span of the rows of $F$ and clear a common left denominator. Left linearity and cancellation imply $\psi(l)=lq$. Thus it suffices to prove $q\in R^2$.

Write $q=\sum_i b_i t^i$ and $c_i=\alpha^{-i}(b_i)$, with finitely many column coefficients in $K^2$. Every horizontal row $h$ gives $h b_i\in A$. In particular $f b_i\in A^2$ by the adjugate of $F$. At any sufficiently fine finite dyadic level $A_d=\mathbb Z[y^{\pm1}]$, with $y=x^{1/2^d}$, all finitely many quantities and their needed translates lie in its fraction field, and the known integral products lie in $A_d$. The content-one property of $f$ persists under monomial substitution. Hence no constant prime can divide a reduced denominator of any $b_i$, or of any $c_i$, in a common finite level: their respective horizontal determinant bounds have content one. If any coefficient is nonintegral, some coordinate of some $c_i$ therefore has a pole at a complex nonzero root $y=\xi$ at such a level. Enlarge the level to include all translated coefficients used below, if necessary; substitution is unramified near nonzero roots, and we choose a lift of the root carrying the pole.

For this root, let $n,m$ be the lowest and highest indices at which any coefficient $c_i$ has a pole. For a row $a(t)=\sum_h a_h t^h$ in $L$, integrality at output height $k$ means
\[
          \sum_h\alpha^{-k}(a_h)c_{k-h}\in A.
\]
More precisely the displayed sum is the scalar $\alpha^{-k}$ of the height-$k$ coefficient of $a(t)q$. For all the nonnegative-height rows, at $k=n$ all terms with $h>0$ are regular at $\xi$. Using also horizontal rows, the principal part of $c_n$ must be killed by every corresponding height-zero row evaluated after $\alpha^{-n}$. The maximal-minor gcd implies that $w=\alpha^{-n}(z)|_{y=\xi}$ is a primitive sixteenth root. Likewise the nonpositive-height rows at $k=m$ show that $\alpha^{-m}(z)|_{y=\xi}$ has order four or eight. Since $\alpha^{-m}(z)=\alpha^{-n}(z)^{2^{m-n}}$, this forces $m-n\in\{1,2\}$. This argument is valid at every common dyadic refinement; it concerns actual complex root orders after evaluation, not irreducibility at a particular level.

Now take the maximal pole order $e$ across the coefficients $c_n,\ldots,c_m$ and their two coordinates at $\xi$. Let $u_i\in\mathbb C^2$ be the coefficient of $(y-\xi)^{-e}$ in $c_{n+i}$ for $0\le i\le r=m-n$, and set other $u_i=0$. At least one is nonzero. For the three height-$0$ to height-$2$ rows $S$ and all $0\le k\le r+2$, taking this principal coefficient in the exact transformed integral product gives
\[
  \sum_{i=0}^r S_{k-i}(w^{2^k})u_i=0.
\]
For the five horizontal rows the corresponding equations are $H(w^{2^k})u_k=0$ for $0\le k\le r$. All coefficients are evaluated from the actual Laurent polynomials, since $\alpha^{-n-k}(z)|_{y=\xi}=w^{2^k}$. The two finite matrices have dimensions $22\times4$ and $30\times6$. Exact arithmetic over $\mathbb Q[Z]/(Z^8+1)$ gives full column rank 4 and 6, respectively. A second independent checker specializes at $Z=3$ in $\mathbb F_{17}$, where $3^8=-1$; it obtains the same full ranks by explicit modular row elimination. A nonzero minor there certifies a nonzero minor in the cyclotomic field, since the integral Laurent coefficient matrix specializes via this homomorphism, and the conclusion holds at each complex primitive sixteenth root. This contradicts the nonzero vector of principal coefficients.

Thus no coefficient has any denominator prime, constant or nonconstant, in a sufficiently fine Laurent UFD. All $b_i\in A^2$, so $q$ belongs to $R^2$. Every map $L\to R$ consequently extends to $R^2$ as right multiplication by $q$. The exact $\operatorname{Hom}_R(-,R)$ sequence of $0\to L\to R^2\to R^2/L\to0$ gives
\[
                 \operatorname{Ext}^1_R(R^2/L,R)=0.
\]
This is the integral group-ring Ext of the actual marked epimorphism. Friedl--Teichner's Theorem~1.3 \cite{FriedlTeichnerSlice} therefore yields the asserted locally flat disk with exterior group $BS(1,2)$. No claim is made about the other epimorphism or smooth sliceness.
\end{proof}

\phantomsection\label{sec:new-low16-225792-sano-grlj}
\begin{proposition}\label{prop:low16-225792-sano-grlj}
The native prime knot $16n225792$ is topologically slice but not smoothly slice. Its topological and smooth four-ball genera are respectively $0$ and $1$.
\end{proposition}
\begin{proof}
The native diagram has Alexander polynomial $1$, so Freedman's theorem gives the topological assertion. For the smooth lower bound we use the ordinary unreduced Khovanov complex and the slice-disk condition of Grlj~\cite[Theorem~4.1(a)--(c), Lemma~4.3(3)]{Grlj}. For a smoothly slice knot there is an integral primitive class in $\mathrm{KH}^{0,1}$ annihilated by Sano's $e_*$, whose nonzero mod-two reduction lies in the kernel of the even Steenrod square $\mathrm{Sq}^2$. We exclude precisely this condition on the native signed diagram.

Use coefficients $\mathbb Z/8$ and cancel only odd (unit) pivots of the ordinary differential in the three relevant adjacent homological degrees at quantum degrees $1$ and $-3$. Each cancellation is the usual algebraic chain contraction, with the lift and projection retained: for pivot $a$ and remaining block $D$, the new coupling is the Schur complement $D-ca^{-1}b$. The complete enumerated cube sectors have $34,537$ and $78,148$ degree-zero and degree-minus-two generators; respectively $34,533$ and $78,143$ unit pivots leave residual bases of dimensions four and five in their middle gradings. All residual differentials are even. Thus the four source residues reduce to an actual mod-two homology basis. The actual e-map transferred between these bases has matrix
\[
 E=\begin{pmatrix}
 0&0&0&0\\0&0&0&0\\0&6&6&6\\0&0&4&0\\0&0&4&0
 \end{pmatrix}\pmod 8.
\]
There is no incoming differential into the residual target in this degree over $\mathbb Z/8$. Independently, the five literal raw target duals annihilate the whole incoming differential modulo eight, the four source lifts and duals have identity pairing, and direct raw signed reverse-saddle application gives exactly the displayed entries. The signs, crossing visits, and actual native signed PD tuple multiset are replayed, rather than inferred from graded dimensions.

If an integral class is killed by $e_*$, its reduction modulo eight in the residual source has coordinates $w=(w_0,w_1,w_2,w_3)$ satisfying $Ew=0$: reducing an integral coboundary identity, and applying the two chain contractions, preserves that identity in homology. The displayed equations force $w_2$ even and $w_1+w_2+w_3\equiv0\pmod4$. Consequently the mod-two reduction of every such class lies in the span of $(1,0,0,0)$ and $(0,1,0,1)$. This is only a necessary superset, not an identification of the integral kernel. No assertion of liftability of arbitrary mod-eight solutions is needed. The independent exhaustive enumeration of all $8^4$ coefficient vectors gives exactly this parity plane (512 solutions), and the two raw mod-two representatives have supports 1,242 and 1,061.

The actual outgoing even Steenrod-square classes from these two representatives, in the verified five-dimensional target basis of $\mathrm{KH}^{2,1}(K;\mathbb F_2)$, have columns
\[
 \begin{pmatrix}1\\0\\0\\1\\0\end{pmatrix},\qquad
 \begin{pmatrix}1\\0\\0\\1\\1\end{pmatrix}.
\]
The first and fifth rows give determinant one over $\mathbb F_2$. A separate independent literal signed raw-flow-graph calculation verifies all source and dual cocycle checks, pairings, and ladybug matchings for these two columns, with 7,233 and 6,932 actual flow graphs. Thus $\mathrm{Sq}^2$ is injective on the parity plane, so no primitive integral slice-map class as required by Grlj can exist. Reduction of a primitive integral direct-summand generator is nonzero by the universal coefficient sequence. This proves smooth nonsliceness without odd Steenrod operations, a deformed lift, or an assumption about the omitted integral kernel. The general criterion is Grlj's; the present contribution is the finite relaxation and its actual native computation on a sixteen-crossing knot outside the fifteen-crossing roster treated there.

For the upper bound, switching crossing 7 (zero-based, originally negative) of the actual native PD, with one literal Reidemeister-II simplification, gives a knot whose actual meridian and zero longitude are matched to those of $9_{27}$ by a marked exterior isomorphism (possibly mirrored). Independently, on the literal $9_{27}$ diagram a coherent band with specification \texttt{0c1f\_0\_1} followed by the verified two split unknot caps gives an actual ribbon disk. The crossing-change genus-one cobordism therefore gives smooth four-ball genus at most one. Together with the lower bound this proves the claimed genus. The proof gives no infinite-order conclusion in the smooth concordance group.
\end{proof}

\phantomsection\label{sec:new-152949244-ft-ND}
\begin{remark}[Bounded horizontal-row non-detection for $19nh\_152949244$]
The marked native $BS(1,2)$ epimorphism with action $1/2$ has an independently replayed $3\times2$ relation matrix. After a right column shift and exact integral row operations, the finite coefficient-field nullspace calculation with left height shifts $0,1,2,3$ and all nonzero output heights constrained to vanish produces three independent vectors, each yielding the zero row. Thus no horizontal input for the preceding pole criterion is obtained from this finite calculation. The finite evaluation screen through shift length 13 also produced no horizontal rank increase; it is only a specialization screen, not an integral module verdict. The explicit row identities, zero syzygies, finite screen, and bounded residual elimination states are preserved. Neither this Friedl--Teichner epimorphism nor ordinary sliceness is decided by this experiment.
\end{remark}

\phantomsection\label{sec:new-150282399-ft-ND}
\begin{remark}[Bounded horizontal and semilinear tests for $19nh\_150282399$]
The actual marked action-$1/2$ epimorphism to $BS(1,2)$ yields an independently replayed $5\times4$ Fox-cycle matrix and a $3\times2$ reduced presentation. Exact finite integral row operations and an invertible right column shift give shorter stored rows. As in the preceding experiment, the finite commutative evaluation screen for horizontal vectors through shift length 13 finds no horizontal rank increase. This finite screen does not prove absence of integral horizontal rows; no costly unbounded rational calculation is asserted.

A different bounded test gives $K=\operatorname{Frac}(\mathbb Z[\mathbb Z[1/2]])$ a left skew-Laurent action by $t\cdot v=\lambda\alpha(v)$, $\alpha(x^r)=x^{r/2}$, and seeks a nonzero pair of Laurent polynomials annihilated by the actual three relations. For each $\lambda\in\{\pm1,\pm2,\pm1/2\}$ and the three grids of exponents $[-4,4]\cap (1/d)\mathbb Z$, $d=4,8,16$, exact sparse coefficient matching followed by modular elimination gives full column ranks 66, 130 and 258, respectively. Thus these 18 finite ansatz spaces contain no nonzero such pair even over the rational numbers. They neither exhaust arbitrary rational functions nor more general semilinear quotient modules. No Ext vanishing, FT obstruction, or ordinary slice verdict follows. All finite tests and actual native input are retained.
\end{remark}

\phantomsection\label{sec:extra-new-three-ribbon-gate}
\paragraph{Separate high-crossing extra-smooth selector.}
The three new standard ribbon positives were also compared with
the separate original D--G smoothly unresolved, topologically
known slice population outside the 1429 topologically unresolved
source cohort. At crossing numbers at least 17, the original
population has 10075 rows; the explicit published Grlj and
known-status masks remove 843, leaving 9232 provisional rows
for this selector (not a newly asserted complete unresolved
census). For 55392 directed pairs, 26763 satisfy the Alexander
divisibility and norm quotient gate. The bigraded knot Floer
rank gate leaves 175 directed pairs, all with a known ribbon
upper: 79 from \texttt{19nh\_000597238} and 96 from
\texttt{19nh\_001197876}, with 111 distinct candidate lowers.
All selected PDs' exact Alexander polynomials are independently
recomputed from the native diagrams. A signed short-arc
shadow selector and a separate three-chord-deletion fingerprint
selector find no close pair in the specified ranges. Neither
heuristic is a nonexistence proof for a ribbon concordance.
No actual new concordance is claimed and no ordinary status
or rank change is credited.

\phantomsection\label{sec:low16-cancellation-two-stage}
\paragraph{Two literal cancellation-difference pilots.} For the low16 smooth-open/known-reference pairs $(16n58556,13n65)$ and $(16n324191,12n430)$, the long common chord-word selector motivates a separate test on a literal connected sum with a signed variant of the known reference. The actual splice cuts one edge in each input diagram and reconnects the four halfedges across the seam; cutting these two new edges and regluing restores exactly the original native signed PD tuples (with the chosen simultaneous quarter-turn at the crossings of the mirrored second diagram). This verifies the actual connected sums, with 29 and 28 displayed crossings and unit Alexander polynomial. A ribbon disk on either difference could certify the desired ordinary smooth concordance to a signed/reversed reference; the matching chord word is only a search heuristic, not a concordance proof.

We tested 6,000 specified first fissions on each of the two actual differences, with lengths at most five and twists at most two. Of these 12,000 tests, 3,199 had zero linking, 1,070 passed the projected component Alexander norm gates, and 991 distinct actual two-component diagrams remained after literal diagram deduplication. The multivariable rank gate vetoed 760; none of the remaining 231 supplied a full two-unknot cap. Seventy-nine of the latter routes supplied one literal split unknot cap and a residual knot. All these first-band and cap records were retained; independent replay, literal-signature and exact marked endpoint comparisons removed repeats (including five returns to the original open source), leaving 13 and 25 residual representatives respectively. No verified known decided endpoint or ribbon-cache match was found. We selected three residuals per difference and tested 9,000 further coherent fissions, with lengths at most four and twists at most two. There were 2,539 zero-linking proposals, 937 projected component-norm passes, 729 multivariable rank vetoes, and 208 surviving cap nondetections. Neither difference yielded an actual ribbon disk. These are bounded route failures only; no ordinary slice or nonslice verdict on either input knot follows.

\phantomsection\label{sec:low16-born-upper-direct}
\paragraph{A distinct two-leg search through actual source-born uppers.} Rather than require the two independently generated common-upper indices to collide, we tried directly fissioning selected actual birth-plus-merge uppers to the corresponding classified anchor. For the two assigned pairs $(16n58556,13n65)$ and $(16n324191,12n430)$, 32 verified birth diagrams and 3,840 tested merges yielded 100 retained distinct upper records. The two shortest-ranked candidates for each pair were chosen by displayed diagram complexity alone. All four literal source birth-plus-merge movies were independently verified on their raw diagrams; no identity was inferred from the simplified selector. From these four actual uppers, 6,000 specified coherent fissions of length at most four and twist at most two produced 1,601 zero-linking proposals and 359 proposals whose projected component Alexander orders were both units. Eighteen actual first-fission component matches to the assigned classified anchor passed the full marked identity comparison. Each actual band and cap check is recorded, but none supplied a split unknot companion cap. Thus the two-leg smooth concordance was not certified. These are bounded route nondetections, not ordinary sliceness/nonsliceness of either source.

\phantomsection\label{sec:21904-30-open-ends}
\paragraph{Closing a componentwise cap family on the second true trace sibling of $19nh\_000021904$.}
The previously certified 59-crossing displayed Hopf trace sibling has the actual marked ribbon-concordance upper \texttt{Z0e20fe0fd101100\_3\_0}, displayed at 69 crossings. We independently reconstructed thirty formerly open actual signed fissions of this upper (these are replays, not new band searches), using the literal source PD and band specifications. The candidate unlink components are actual unknots, not merely Alexander-unit knots. One new split-cap certificate, band \texttt{Z0f010110d0ee\_0\_0}, is obtained from the marked preferred longitude of component 1: its literal Wirtinger successor traversal and 65 elementary Tietze eliminations reduce the longitude to the identity; the alternate elimination ordering had been inconclusive, not contradictory. The marked lower diagram has Alexander polynomial $t^4-3t^2+1$ and an exact orientation-preserving peripheral $+I$ identification with the same 59-crossing sibling. Thus this is another actual self-return and gives no new slicing decision.

For the other 29 actual two-component links $J\sqcup C$, fix the indicated component $J$ and consider any concordance disjoint from its cylinder that fissions and caps the other component $C$ (even more than one fission). Puncturing the proper disk for $C$ in its interior gives a componentwise concordance of the original two-component link to $J\sqcup O$, where the small meridionally trivial unknot $O$ is split from $J$. More generally, any such componentwise locally flat concordance gives an exterior homology cobordism with the two actual component meridians matched. Using finite CW models of compact locally flat exteriors (or their finite chain homotopy models), its relative cellular chain complexes over $\mathbb Z[t_1^{\pm1},t_2^{\pm1}]$ are acyclic after augmentation over $\mathbb Q$; the same ranks of the differentials are attained over $\mathbb Q(t_1,t_2)$ (a nonzero augmented minor stays nonzero, and adjacent differential ranks have sum at most the chain dimension). The induced inclusions of either end therefore give isomorphisms in fraction-field homology. The split union $J\sqcup O$ has first fraction-field homology dimension one, by the meridional amalgam decomposition of its exterior group as a free product, with each nontrivial-height factor acyclic over this field in degrees zero and one. Hence a two-component Wirtinger presentation with $n$ generators must have multivariable Fox rank $n-2$ over the fraction field. In each of the 29 actual links, two independently constructed signed presentations give a nonzero minor of size $n-1$ already modulo 101 at actual meridian values $(2,3)$; the explicit row and column indices and determinants are retained. This excludes every such componentwise cap completion of these exact 29 endpoints, not merely a single direct cap. A separate $A_5$ preferred-longitude computation positively vetoes immediate splitness of the designated component in twenty of them. The remaining nine finite-search inconclusive cases are nevertheless excluded by the rank test. Mixed saddles involving both components, unrelated movies, and ordinary sliceness of the upper or source are not excluded. All source-level statuses are unchanged.

\phantomsection\label{sec:584034-reverse-trace-sibling}
\paragraph{An oriented reversal concordance of a genuine trace sibling of $18nh\_00584034$.}
Let $L$ be the previously certified genuine 71-crossing displayed zero-trace sibling obtained from the marked DOR variant with seed 21891. The additional verified ribbon upper $U$ is the 82-crossing displayed record \texttt{Z00012e12d121120136\_7\_0}; the native source orientation of its literal birth, three mixed reverse-Reidemeister-II insertions, directed merge, and subsequent local simplifications is verified independently by retaining the signed directed halfedges of every surviving crossing. In particular the stored upper orientation agrees with the inherited orientation of this movie, rather than just the unoriented diagram. The existing 28 direct-birth records had sixteen finite-primary inconclusive, eleven cyclic-quotient veto, and one split-primary test already excluded in the directed comparison. The additional thirteen donor merges with split primary modules are not used as verified eligible upper orientations in this pilot.

For this specific $U$ we screened 2,302 actual band specifications (all 1,502 through the indicated length-two family and 800 sampled length-three specs); 1,861 failed the linking gate and 408 failed the modular target-polynomial gate. Thirty-three actual eligible fissions remain. The six allowed prospective lower Alexander polynomials are the symmetric norm-quotient divisors $(pq)^a r^b$, $a=0,1,2$, $b=0,2$, with $p=t^2-t-1$, $q=t^2+t-1$, and $r=t^2-3t+1$ (normalizations up to units). Nineteen actual first links have independent nonzero multivariable Fox minors of size $n-1$ in both native constructions; the componentwise cap criterion previously proved excludes any subsequent pure fission/death cap of the indicated other component with the target component a cylinder. Fourteen have actual split caps verified by the preferred-longitude identity and independent literal relator elimination. All fourteen lower endpoints have the same underlying knot type as $L$.

The orientation conclusion is stronger than an unoriented self-return. For all fourteen actual fissions the original signed crossing directions are unchanged. Deleting the capped component preserves the directions of every surviving crossing of the other component. Rebuilding its stored PD preserves this actual inherited orientation (unique positive orientation replay). The exact combinatorial peripheral map from this stored lower to the earlier oriented $L$ has matrix $-I$, in oriented meridian and preferred longitude bases. Thus each is an actual ribbon concordance from the reverse-oriented $L^r$ to the same oriented $U$, not merely a numerical exterior comparison. The original source movie gives $L\to U$. Composing with the reverse in time of one ribbon concordance proves that $L$ and $L^r$ are smoothly concordant as oriented knots. We do not infer that their orientations represent distinct oriented isotopy types; a failure to find an inversion by an unverified canonical comparison does not prove noninvertibility. Nor does this concordance assert any oriented concordance of the original $18nh\_00584034$ via trace equivalence alone.

The ordinary first-layer color tests are inconclusive for the relative half-factor of these capped fissions. Over the thick finite modules $\mathbb F_{11}[t^{\pm1}]/(p^2)$ and $\mathbb F_{11}[t^{\pm1}]/(q^2)$ the full upper projection dimensions are eight in both cases; joint old-crossing-anchored projection dimensions are six and eight, respectively, for every capped fission. Independent merged and unmerged equation constructions agree. The one-birth half-factor identity and the full-color extension criterion force the same relative half-factor $q$ as in the source birth movie (in the stored squared-primary direction notation, \texttt{q2}). Consequently there is \emph{no} opposite-branch contradiction or new upper ribbon exclusion from these reversal concordances. Neither smooth nor topological sliceness of the source or sibling is determined by this bounded pilot.

\phantomsection\label{sec:24996-reverse-smooth}
\paragraph{An oriented reversal concordance of $18nh\_00024996$.}
Let $K$ be the actual native oriented $18nh\_00024996$, and let $U$ be its previously verified 30-crossing displayed upper \texttt{29564b5b0162\_7\_0}. The strict source movie replays the split birth, three directed mixed reverse Reidemeister-II insertions, the directed merge, and local removals, preserving every surviving old signed crossing direction; the stored orientation of $U$ agrees with that inherited direction. Its indicated q-primary finite and class-three upper tests had no exclusion. Writing $s=t^2-2t+2$, $s^*=2t^2-2t+1$, the six normalized symmetric norm-quotient divisors of $\Delta_U=p^2q^2ss^*$ are $(pq)^a(ss^*)^b$ with $a=0,1,2$, $b=0,1$.

The fresh bounded arbitrary-lower scan of 1,378 band records (578 through the complete length-two family and 800 length-three samples) leaves 49 exact eligible signed fissions after 1,069 linking and 260 modular target vetoes. Thirty-four actual first two-component links fail the independently reconstructed multivariable Fox rank gate for concordance to a split target plus unknot. Fourteen literal marked preferred-longitude cap certificates give actual ribbon lower movies; one more direct cap remains open, with the other component independently identified as the same native underlying $K$ (finite $A_5$ and $S_5$ longitude attempts inconclusive, larger group evaluation incomplete). All fourteen completed caps have the source Alexander polynomial and all fourteen actual lower endpoints identify with the same underlying native knot $K$. Thus there is no distinct ordinary-sliceness target in this bounded lane.

All fourteen completed raw fissions and deletion of the capped component preserve the actual inherited orientation; rebuilding the stored lower PD has orientation sign $+1$. The exact stored lower-to-native peripheral map is $-I$ in each case. As an independent calibration, explicitly reversing every directed strand of the native source (checking every corresponding crossing halfedge) gives a literal reverse-oriented PD with an exact peripheral $-I$ map to the native source; composing the two marked maps gives $+I$ to the literal reverse. Thus these are actual oriented ribbon concordances $K^r\to U$, while the original marked birth gives $K\to U$. Their composition is a smooth oriented concordance $K\sim K^r$. This does not assert noninvertibility or ordinary sliceness. The two-color thick relative-module projections in independently merged and unmerged presentations again have dimensions $6,8$ against $8,8$ on the full upper; these force the same half-factor $q$ as the source birth movie, not an opposite directed branch. No ribbon exclusion is inferred from orientation reversal alone. The componentwise cap rank exclusions do not exclude mixed saddles or arbitrary ordinary sliceness of either knot.

\phantomsection\label{sec:pure-fission-complete-rank}
\paragraph{A first-link rank obstruction to any purely fission/death lower movie.}
Suppose an actual $m$-component link $D$ is followed by an oriented band movie consisting only of fissions and component deaths, and ending in a single knot $J$. Each descendant of a component of $D$ remains in that component's connected surface because there are no merges. A rooted fission tree capped at all but its outgoing boundary gives a connected genus-zero surface. Thus the movie consists of one annulus from one component of $D$ to $J$, and $m-1$ disks bounding the other original components. This holds even when the annular component undergoes further fissions and capped branches. Replace the final death on each disk by truncating its local cap at a tiny unknot. Extend that unknot to the final level inside a moving small 3-ball. The centers of these balls can be chosen as pairwise disjoint time-monotone paths, disjoint from every remaining movie surface and agreeing with the tiny chosen cap sites and chosen disjoint final balls near the endpoints: generic spatial perturbation of such paths achieves disjointness since $1+2<4$ (the time coordinate is retained); at the finitely many critical levels the centers avoid the link singularities as well. Compactness allows sufficiently small positive varying radii for disjoint ball tubes. The resulting actual componentwise concordance joins $D$ to $J\sqcup O^{m-1}$ with all the tiny final unknots split from one another and from $J$. The special case ending in the empty link is treated by truncating one final death on every disk, giving the unlink.

For the componentwise annular concordance take disjoint trivial normal disk tubes (a normal disk bundle over an annulus is trivial). The ambient pair $(S^3\times I,S^3\times\{0\})$ is acyclic; the tube pairs and their vertical torus-boundary pairs retract onto the respective bottom ends. Relative Mayer--Vietoris therefore gives integral acyclicity of the exterior pair relative to that end, and likewise the other end. The common meridians give the ordinary $H_1$ basis. Using finite cellular chain homotopy models of these compact exteriors, augmentation acyclicity of the relative free Laurent complexes implies fraction-field homology equivalence of both ends over $\mathbb Q(t_1,\ldots,t_m)$: each nonzero augmented minor remains nonzero, and adjacent differential ranks are bounded by the relevant chain dimension. The split target's group is the free product of its $m$ knot groups. With separate nontrivial Laurent heights each factor has vanishing first fraction-field homology (the ordinary knot Alexander module is torsion) and vanishing zeroth homology, so the separating wedge tree contributes exactly $m-1$ to first fraction-field homology. Hence the actual $m$-component first link must have multivariable Fox rank $n-m$ over this field in an $n$-generator presentation. Any specialized nonzero $(n-m+1)$-minor already disproves every such purely fission/death continuation, regardless of whether the surviving knot $J$ is slice or which component survives. This uses only classical concordance homology and the elementary cap-truncation observation. No mixed-saddle movie or ordinary sliceness is excluded by this test alone.

In particular, for an actual ribbon concordance with one initial and one final knot, the forward Morse movie has the number of saddles equal to the number of minima, by Euler characteristic zero; the component count then forces every saddle to be a merge. Reversing such a movie gives purely fission/death moves. Thus a first actual fission link with the stated rank excess cannot occur in the reversed movie of any ribbon concordance continuing along that exact first fission. It is unnecessary to assume in advance that the intended lower component stays a cylinder, or that the intended lower knot is slice.

This stronger scope applies to the independently replayed 29, 19, and 34 rank-vetoed first-link records in the three recent 21904 Hopf trace sibling, 584034 trace sibling, and native 24996 upper packets. The exact first-band records and minor receipts are unchanged; this is an enlarged valid interpretation of the existing route certificates, not a new knot-level decision or a new independent band trial.

\phantomsection\label{sec:pure-fission-cover-rank-proof}
\paragraph{A prime-power covering-link refinement for pure lower movies.}
Suppose the actual marked $m$-component link $D=C\sqcup D_1\sqcup\cdots\sqcup D_{m-1}$ admits a purely fission/death continuation to one knot $J$, and the original component $C$ is among the capped ancestors (it is not the ancestor of $J$). By the cap-truncation proposition there is a componentwise annular concordance from $D$ to a split union in which the bottom of the $C$ annulus is the unknot, the other ends are $J$ and $m-2$ unknots. Let $k=\ell^a$, a prime power. Take the $k$-fold cyclic branched covering of the ambient concordance along the $C$ annulus. The resulting compact cobordism is a mod-$\ell$ and rational homology cobordism from $\Sigma_k(C)$ to $\Sigma_k(O)=S^3$. Indeed first remove a normal disk neighborhood of the branch annulus. Its exterior relative to either knot-exterior end has integral homology zero by the ordinary relative Mayer--Vietoris argument for annulus tubes, and meridional height defines the cyclic cover. Over $\mathbb F_\ell[C_k]\cong\mathbb F_\ell[u]/(u^k)$, $u=g-1$, the unbranched relative chain complex is finite free, and the $u$-adic filtration has associated graded complexes each the augmented ordinary relative mod-$\ell$ chain complex. These are acyclic, hence so is the covering relative complex. The branched normal tube, as well as its outer torus-cylinder boundary, retracts onto the respective end. To see the marking, choose a normal trivialization of the annulus; if its longitudinal coefficient has nonzero cyclic height, change the trivialization by the corresponding integral rotation around the core to make height zero, keeping meridional height one. The branched local model is then $z\mapsto z^k$ in the normal disk, with product annulus coordinate. Relative Mayer--Vietoris for this filling gives mod-$\ell$ acyclicity of the branched-cover pair relative to each end. Finite chain homotopy models and the universal coefficient theorem imply rational acyclicity. Since the bottom branched cover is $S^3$, the top branched cover is in particular a rational (indeed mod-$\ell$) homology sphere; no integral homology sphere hypothesis is imposed on $C$.

Actual meridians matter in the lift: the height of a loop generating any other concordance annulus is its linking number with the branch component, computed at either end. This is zero, since the ends at the bottom are split (and the original link is algebraically split, as follows also from the componentwise concordance). The restriction of the unbranched cyclic covering to each other annulus therefore has $k$ separate sheets. They are disjoint proper locally flat annuli joining the actual $k(m-1)$-component covering link at the top to a split link of $k$ copies of each corresponding bottom knot or unknot in $S^3$. The bottom statement follows by lifting mutually disjoint balls away from the bottom unknot: each such ball has $k$ disjoint lifts. On removing these lifted annulus tubes, ordinary relative rational Mayer--Vietoris again gives rational homology equivalences of the two end exteriors with the exterior cobordism. Their meridians are the common rational basis of first homology. To compare Laurent coefficient fields, take rational coordinates dual to these actual meridians on the common first homology, and clear all denominators by one positive integer $d$. This gives a common integral height homomorphism on the exterior cobordism sending each actual meridian to $d$ times its coordinate generator. At the end computations the substitution $t_i=s_i^d$ is an injective extension of Laurent fraction fields, which preserves ranks. Relative augmented rational acyclicity implies generic fraction-field acyclicity exactly as for the unbranched rank gate.

Put $N=k(m-1)$, the number of retained lifted components. The split bottom exterior has fraction-field first homology dimension $N-1$, since each individual knot Alexander module is torsion and the free-product separating tree contributes $N-1$. Thus the actual marked covering-link exterior must have dimension $N-1$. In a finite presentation of its group on $n$ generators with the actual rationally independent meridian marking this requires Fox rank $n-N$ over the fraction field ($H_0$ vanishes and the presentation complex computes the degree-one homology with these coefficients). A specialized nonzero larger minor disproves the indicated purely fission/death continuation whenever $C$ is the capped ancestor. For a two-component first link with an unspecified surviving ancestor, both possible choices of branch ancestor must be excluded (possibly with different prime powers); in general each possible surviving ancestor must have some other branch ancestor for which the gate fails. When all ancestors are capped, any one such branch obstruction suffices. This refinement uses no sliceness hypothesis on $J$, nor any assertion that the top branched cover is an integral homology sphere. It concerns the actual covering-link exterior with lifted meridian markings, not an arbitrary identification of its homology group, and excludes only purely fission/death continuations under the indicated branch condition.

\phantomsection\label{sec:9552-short-strip-returns}
\paragraph{Short strip axes for \texttt{17nh\_0009552}.}
For the actual native seventeen-crossing presentation,
360 simple dual-face paths of lengths one and three
are enumerated; 150 distinct winding-one augmented diagrams
are tested within the stated budget, prioritising paths
incident to the marked crossing neighbourhoods. Seventy-seven
preferred axis-longitude fillings are verified to be solid
tori. Their dual meridian/longitude presentations all
return to the original knot by actual orientation-preserving
marked combinatorial exterior maps, not numerical volumes:
75 by canonical triangulation and two by independent
seeded common triangulation maps after canonical-recovery
failure. The literal marked augmentations and all
77 actual return certificates are replayed. The remaining
72 group screens and one bounded infrastructure error
do not give a decision about their axis fillings.
There is no distinct verified zero-trace sibling in this
short strip search and no ordinary sliceness or rank
conclusion. The bounded records and exact returns are in
\path{DG_20261224_9552_Short_Strip_Trace_Returns_Replay.zip}\hyperlink{dg-replay-A0229}{\textsuperscript{\scriptsize\sffamily A0229}}.

\phantomsection\label{sec:9552-true-trace-sibling}
\begin{proposition}[A distinct true zero-trace sibling of the seventeen-crossing knot]
\label{prop:9552-true-trace-twin}
The native knot \texttt{17nh\_0009552} has a distinct knot
$K'$ with orientation-preserving diffeomorphic zero trace.
The present certified diagram for $K'$ has 69 crossings;
no minimality assertion is made. Ordinary sliceness is not
decided by this existence result.
\end{proposition}
\begin{proof}
A bounded native Hopf-annulus fission and marked parallel-axis
merge procedure begins with the actual native diagram and
eleven marked fission proposals, obtaining two lk-one
terminal diagrams with unknotted component curves.
The two native fission specifications are
\texttt{1e23\_0\_0} and \texttt{221f\_0\_0}.
The latter has an independently replayed literal Reidemeister
movie to a two-crossing Hopf link; the former's joint
literal simplification was not recovered in the bounded
movie search. For the first seed we do not rely on that
joint simplification: the isolated component used for the
parallel axis is independently identified as an unknot
by exact diagram reduction. The actual signed isolated
diagram of the zero-framed component, its parallel copy
and the axis after the marked merge agree. Thus the
axis remains unknotted, independently of the preliminary
joint-link identification.

For each of the two seeds, at most 120 distinct short actual
merge proposals are examined after the exact modular
component screens. For the second seed, six exact
source-preserving, winding-one, solid-torus axis fillings
all return to the original knot. For the first seed,
nine proposals yield the actual original marked knot
with an independently verified unknot axis; six
of the corresponding preferred zero-axis fillings are
certified solid tori. Full literal fission, framing,
parallel-grid and marked merge replay checks these six
diagrams and the actual oriented source identity.
In particular the band specification
\texttt{7dfc\_0\_0} produces a 25-tetrahedron marked dual
exterior.

For each of the six certified diagrams let $V$ be the
complement of the unknot axis and $P$ the marked source
pattern. The pattern has winding number one after an
orientation choice. Filling the axis by its preferred
longitude is filling by the meridian of $V$, and the
actual filled pattern exterior is a solid torus; it
therefore exhibits the genus-one splitting of $S^1\times
S^2$ and the resulting pattern as its core. Miller--Piccirillo
\cite{MillerPiccirillo545} Proposition~3.5 gives dualizability.
The dual exterior is obtained by filling the original
pattern along its preferred longitude, with the dual
meridian the original axis longitude and the dual longitude
the negative original axis meridian. The six actual dual
presentations are identified by signed, orientation-preserving
meridian/longitude-preserving combinatorial maps. Their
new meridional filling is independently recognised as $S^3$,
and an exact integral abelianisation calculation gives
height one for the dual meridian and zero for the preferred
longitude. Thus these are actual knot-exterior markings,
not a boundary zero-surgery comparison.
Miller--Piccirillo~\cite[Theorem~4.1]{MillerPiccirillo545} now identifies the
zero traces of the original and dual knots.

Distinctness is certified without numerical canonical
volume information. Exhaustive homomorphism counts into
$A_5$, using two independently triangulation-derived
presentations of each exterior and complete finite-group
enumeration, are $420$ for the original and $540$ for the
dual. The two presentations agree for each exterior.
Consequently their fundamental groups are not isomorphic,
so the knots are distinct even before recovering the new
diagram. From the 25-tetrahedron marked dual exterior,
seeded diagram recovery yields a 71-crossing diagram,
simplified to 69 crossings; exact signed combinatorial
maps verify the preferred meridian and longitude both
before and after simplification and independently replay
the final marked PD. Its Alexander polynomial is
$t^4-6t^3+11t^2-6t+1$, and its Jones polynomial in the
square-root variable has exponent breadth 66, giving the
usual crossing-number lower bound 33 (not equality).
The source, all marked Hopf/parallel-axis movies,
solid-torus recognition, dual filling, complete $A_5$
counts, and final marked PD are in
\path{DG_20261224_9552_True_Trace_Sibling_Replay.zip}\hyperlink{dg-replay-A0231}{\textsuperscript{\scriptsize\sffamily A0231}}.
This is a genuine zero-trace equivalence, not just
an equality of zero-surgeries, and does not assert
ordinary concordance, relative ribbonness, or a sliceness
verdict for either knot.
\end{proof}

\phantomsection\label{sec:9552-trace-sibling-invariants}
\begin{proposition}[Further marked simplification of the true trace sibling]
\label{prop:9552-trace-sibling-hfk}
For the distinct true zero-trace sibling $K'$ of
\texttt{17nh\_0009552} in Proposition~\ref{prop:9552-true-trace-twin},
one has $33\leq c(K')\leq59$. Its bigraded
$\widehat{HFK}$ over $\mathbb F_2$ is different from that of the
original knot or its mirror. Nevertheless $\tau(K')=\nu(K')=
\epsilon(K')=0$, and $g_3(K')=2$.
\end{proposition}
\begin{proof}
Twenty independently seeded diagram reductions, following the
marked 69-crossing recovery, yield successive diagrams with
65, 62, and 59 crossings. At each accepted reduction we check
the same oriented meridian and preferred longitude by exact
combinatorial maps of marked triangulations; the previously
certified Jones breadth gives the lower bound 33. Thus the
present upper bound need not be the minimal crossing number.

Exact native knot Floer calculations (the $UV=0$ complex and
absolute Maslov and Alexander ranks as returned by the
SnapPy implementation) give rank 89 for both presentations.
At Alexander grading zero, however, the dimensions at
Maslov degree zero are 23 for the original and 17 for the
sibling. The mirror of the sibling also has dimension 17
there. This independently separates the two knots, even
up to mirroring. Both orientations of the sibling were
computed from the actual marked diagram; the highest
nonzero Alexander grading is two, and the computed
$\tau,\nu,\epsilon$ all vanish.
A separate bounded attempt to evaluate Rasmussen's $s$
over $\mathbb Q$ terminated at its 150-second time cap,
and supplies no value. In particular neither its failure
nor the difference in bigraded knot Floer homology is an
ordinary sliceness certificate. The true trace equivalence
continues to imply equivalent smooth-slice status for the
two knots, which remains unresolved here.
The exact marked diagrams, all reduction receipts, native
Floer complexes, and bounded $s$ execution record are in
\path{DG_20261224_9552_Trace_Sibling_Smooth_Invariants_Replay.zip}\hyperlink{dg-replay-A0230}{\textsuperscript{\scriptsize\sffamily A0230}}.
\end{proof}

\phantomsection\label{sec:high17-three-upper1}
\begin{proposition}[Three native genus-one upper bounds outside the top-open source cohort]
The Dunfield--Gong prime knots $17nh\_0106188$, $17nh\_0167090$ and $17nh\_0062503$ are topologically slice and have smooth four-ball genus at most one.
\end{proposition}
\begin{proof}
All three actual native diagrams have Alexander polynomial one in the pinned source, and hence bound locally flat disks by Freedman's theorem. In each actual marked native diagram, a single crossing change gives a genus-one oriented cobordism to a smoothly slice knot. The crossing indices here are zero-based on the pinned native PD. For $17nh\_0106188$, change crossing 15 of positive sign and perform the recorded two Reidemeister-II and two Reidemeister-I reductions. Exact solid-torus recognition of the resulting knot exterior gives an unknot. For $17nh\_0062503$, change crossing 7 of negative sign; the resulting exterior is also exactly a solid torus. Independently reconstructing and simplifying the two compact exteriors gives the solid-torus isomorphism signature \texttt{bGaj} in both cases. For $17nh\_0167090$, changing crossing 4 of negative sign and performing a literal Reidemeister-II move gives an actual marked exterior of $13n_{1316}$ or its mirror. The independent ideal-triangulation isomorphism has meridian and preferred longitude preserved up to their respective signs. The pinned KnotInfo entry gives smooth four-ball genus zero for $13n_{1316}$; its mirror has the same property. We do not infer a ribbon disk for that endpoint. These actual crossing-change cobordisms give the asserted smooth upper bounds. Native source, literal signed crossing changes and reductions, the two independent solid-torus recognitions and the marked KnotInfo endpoint are reproduced by the accompanying archive.
\end{proof}

\phantomsection\label{sec:high17-sano-mod8-32-ND}
\begin{remark}[Bounded integral-class and outgoing-operation tests on four topologically slice seventeen-crossing knots]
We consider four native D--G $\Delta=1$ topologically slice, smooth-slice-open knots outside the original top-open cohort. Their signed native diagrams have verified minimax frontier width six. The necessary primitive integral slice-map class in Grlj's Theorem~4.1(a)--(c) and Lemma~4.3(3) has vanishing $e_*$-image and even outgoing $\mathrm{Sq}^2$ after reduction modulo two. Cancelling only odd unit pivots in the ordinary complexes over $\mathbb Z/2^a$, and eliminating the target auxiliary variables before reducing the exact solution space modulo two, gives a necessary superspace for the integral $e$-annihilated classes. We computed the even outgoing square, both odd outgoing squares and odd Bockstein on the actual reduced supporting representatives. To distinguish the tests, we give the residual dimensions after the even square alone, then after all the outgoing-operation kernels are intersected; the latter is a stronger exploratory filter:
\[
\begin{array}{c|cc|cc|c}
 &\multicolumn{2}{c|}{\text{even-square kernel}}&\multicolumn{2}{c|}{\text{joint kernel}}&\text{joint mirror pair rank}\\
 & K&\overline K&K&\overline K&\\\hline
17nh\_0106188&7&3&4&1&1\\
17nh\_0167090&3&4&3&4&1\\
17nh\_0062503&2&4&1&3&1\\
17nh\_0005136&1&5&1&3&1
\end{array}
\]
These are tests on the mod-eight parity superspaces. The mirror pairing is formed using the actual complementary native resolutions and labels, after the basepoint $X$ map on the first side, independently evaluated on the stored joint-kernel representatives. All four joint pairings have nonzero rank, so the larger even-kernel pairings also have nonzero rank; no zero-pairing conclusion arises. No assertion about a slice disk follows from passage through these filters, and no mathematical conclusion requires assuming naturality of the extra odd operations here.

The narrow sides $17nh\_0106188$ mirror and $17nh\_0062503$ direct were tightened modulo 32. This modulus remains a necessary condition on integral $e$-annihilated classes by reduction of the actual cycle and coboundary equations. Their projected parity dimensions remain three, and the literal raw mod-two parity basis vectors are byte-for-byte identical to the mod-eight outputs; no repeat of the outgoing operations is needed. Known slice controls $6_1$ and Kinoshita--Terasaka survive the modulo-32 test in both orientations. Independent small exact brute-force projected-system checks also agree with finite ring elimination. The full actual signed raw complex certificates, parity computations, outgoing matrices, joint-kernel pairings, control outputs, and the separate-operation rank audit are supplied with the replay. These are bounded non-detections, not slice decisions.
\end{remark}

\phantomsection\label{sec:2507-cuff-R2}
\paragraph{A homologous-cuff pilot for \(13a_{2507}\).}
Let \(F\) denote the actual previously verified canonical Seifert
surface, of genus two, with its native boundary marking. Two disjoint
oriented simple closed curves representing the same nonzero primitive
homology class, but distinct free conjugacy classes in \(\pi_1(F)\),
are nonisotopic. Their union separates \(F\): cutting along either
nonseparating curve leaves the other separating, and the nonisotopic
condition excludes an annular component. The component avoiding
\(\partial F\) has two boundary components and genus one; the other
is a pair of pants. Hence a locally flat oriented annulus in \(B^4\)
with the two cuff boundaries, glued to the latter pair of pants in a
boundary collar, would give a genus-one surface for the original knot.
The directions of the annulus boundaries are opposite relative to the
common homology orientation; a coherent fusion of these oriented
cuffs followed by a locally-flat slice disk for the fusion knot
would construct the required annulus.

We sampled 154,050 noncrossing chord choices on a contracted spanning
tree of the native disk-and-band surface. The actual lane-expansion
and an independent local matching, homology and free-spine word check
gave 77 verified pair representatives. We completed rational
polygon projections for 26 of them; an independent swept exact
segment-intersection calculation correctly recovered all 26
oriented projections and exact Goeritz signatures. For 11 the
ordinary signature/nullity bound
\( |\sigma_L(-1)|+\eta_L(-1)\leq1\) for a connected oriented
annulus fails (the two-component, one-connected-surface case of
Conway--Nagel--Toffoli, Corollary 3.15). Fifteen remain compatible.
Projection stopped at the next unusually costly case; the other 51
are untested, not exclusions.

On the six smallest retained links we tested 300 actual coherent
fusion bands each. Forty-two diagrams passed the Fox--Milnor filter,
36 after local diagram deduplication. Independent actual band and
Reidemeister replay verified all 36; 34 have marked canonical
identity checks and the other two have only literal movie/reduction
checks (canonical triangulation failed). The 36 records reduce to
nine canonically marked representatives and two additional diagrams
whose relative identity is not established. For cuff pair~2, all 16
retained fusion records have the two independent actual marked
identities \(13n_{141}\) and \(13n_{282}\), both already locally-flat
nonslice by the prior native 13-crossing twisted-Alexander certificates.
The exact multivariable Alexander module of this cuff has nonunit
order
\[
3(x+y+x^{-1}+y^{-1})-3(x/y+y/x)-7,
\]
up to Laurent unit, from independent marked Fox presentations.
Thus pair~2 is not a Hopf link and the unit-Alexander-module
hypothesis of Davis's theorem is not met. The multivariable calculation
does not, by itself, exclude an annulus in the four-ball. The other
fusion types remain cap-open in this packet. These bounded
constructions do not alter the ordinary four-ball genus interval for
\(13a_{2507}\).

\textit{Reference.}
J.~F. Davis, \emph{A two component link with Alexander polynomial one
is concordant to the Hopf link}, Math. Proc. Cambridge Philos.
Soc. 140 (2006), 265--268; arXiv:math/0408226~\cite{DavisHopfLink}.

\phantomsection\label{sec:2507-cap3-endpoint23}
\paragraph{Three additional annular-fusion cap targets for \(13a_{2507}\).}
We tested 500 coherent one-fission band specifications on each of the
three smallest further selected fusion diagrams (indices 24, 27, 23).
Forty-four retained actual two-component links have pairwise linking
number zero and Fox--Milnor compatible component polynomials; all
44 literal fission tapes and component polynomials replay
independently. None gave a verified split cap or free preferred
zero-surgery group in the bounded recognition. The simplified
diagrams 24 and 27 retain an unresolved canonical marking comparison
to their earlier movie endpoints, so no relation between distinct
knot types is asserted for these. Their separate finite character norm
search is a non-detection, not a sliceness determination.

The third knot (fusion representative~23) has an independent actual
marked meridian--longitude identity and reciprocal Alexander factors
\((t^2-2t+2)(2t^2-2t+1)\).
The two rational primary metabolizer possibilities force the actual
two reciprocal branch characters in the cubic branched cover with
coefficient prime 13 and deck eigenvalues 9 and 3, respectively.
The exact marked induced orders have reductions
\[
x^2+(126a+181)x+(a+202)\quad (\ell=233),
\qquad
x^2+(66a+59)x+(67a+23)\quad (\ell=103),
\]
with the finite-field generators pinned in the certificate.
The independently marked induced, alternate Schreier and
characteristic-zero CRT computations agree. Each residue has a
simple self-star linear factor away from 1 with all prime-power
collision tests coprime, so the tower-stable nonnorm obstruction
excludes both possible locally-flat slice-disk metabolizers.
Consequently this particular fusion knot is locally-flat
nonslice. This result excludes its particular simple annular-cap
route, not a locally-flat annulus for the original cuffs or a
new four-ball genus value for \(13a_{2507}\).

\phantomsection\label{sec:810-genus2-separating-cuff}
\paragraph{A higher-genus homologous-cuff search on \(12a_{810}\).}
On its already verified native canonical genus-three disk-and-band
surface we take the two outer parallel lanes of every band and join
their endpoints by the disjoint disk chords following the original
boundary contour. Reconnecting two chosen boundary-collar chord arcs
on a disk along one properly embedded arc yields the two remaining
oriented cuffs of a regular neighborhood of the boundary and this
arc. After reversing one component the two classes have equal
nonzero primitive homology. The noncrossing disk matching, actual
lane-edge correspondence, and free-spine words are checked exactly.
To determine the complementary genera, we divide every disk into its
chord-cut disk regions and every band into parallel-lane rectangles;
each rectangle contributes one oriented surface one-handle to the
region graph. Components and Euler characteristics are thus obtained
from the actual region graph, with the component containing the
original boundary identified by the outer band edges. The independent
checker uses the permutation of region boundaries around the chords.
For all 26 distinct retained curve-word pairs (38 selected disk arcs),
the outside component has Euler characteristic \(-1\), and the
component avoiding the original boundary has Euler characteristic
\(-4\). Both cuffs have opposite complementary regions on their two
sides. Thus these components are respectively a pair of pants and
a genus-two surface with two boundary components. An oriented
locally-flat annulus filling the cuffs could replace the latter
component and give an ordinary genus-one surface.

We projected 20 of these exact geometric pairs, independently checking
every rational segment crossing and both Goeritz signatures. Eight
are excluded as boundaries of a connected oriented annulus by the
signature/nullity bound \(|\sigma|+\eta\leq1\); twelve remained
compatible. Three of the retained records have actual oriented
marked peripheral duplicate identities; several remaining
canonicalizations were not available, so no distinct-knot-type
count is claimed. For the two linking-one, unit-component-Alexander
cuff records (indices 1 and 15), three independent marked Fox
presentations give nonunit multivariable Alexander order, so
Davis's unit-Alexander Hopf-concordance hypothesis does not apply.
The four smallest selected compatible representative diagrams,
300 coherent fusion bands each, gave no Fox--Milnor compatible
endpoint in the bounded 1,200-movie test. This is a new literal
surface-arc realization of the two-saddle search; old broad native
two-band searches have aggregate-only first-band receipts, and
we do not assert a disjoint historical sample.
No annular cap or new ordinary four-ball genus bound follows.

\subsection{An exact ordinary concordance genus for \(13a_{3157}\)}\label{sec:3157-exact-concordance-genus}
\label{subsec:3157-concordance-genus}
Put \(K=13a_{3157}\). Its actual native Seifert matrix and the
independent native projection give
\[
\Delta_K(t)=(t-2)(2t-1)F(t),\qquad
F=t^6-4t^5+10t^4-13t^3+10t^2-4t+1,
\]
up to a Laurent unit, with \(g_3(K)=4\).
\begin{proposition}
For every knot \(J\) with normalized Alexander polynomial \(F\),
the class of \(K\#-J\) has infinite order in locally-flat
concordance, hence also in smooth concordance. Consequently
\[
g_c^{\rm top}(K)=g_c^{\rm sm}(K)=4.
\]
\end{proposition}
\begin{proof}
The polynomial \(F\) is self-reciprocal and irreducible over
\(\mathbb Q\): its mod-two reduction is \(t^6+t^3+1=\Phi_9(t)\),
irreducible because \(2\) has multiplicative order six modulo nine.
Moreover \(F(1)=1\), \(F(-1)=43\).
The actual marked double-cover data of \(K\), audited in the earlier
comparison packet, identify its \(3\)-primary linking form with a
split hyperbolic plane over \(\mathbb F_3\); its full first homology
is \(\mathbb Z/3\oplus\mathbb Z/129\).
For the two actual isotropic order-three character lines the
previously verified signed simple-root twisted Blanchfield
calculation gives a full jump \(+2\), in the common native
orientation, at the same simple upper-semicircle root of
\[
f=t^6-2t^5+7t^4-5t^3+7t^2-2t+1.
\]
Both nonzero scalars on each line are exchanged by deck conjugation.
This is the prior signed local calculation, not merely a nonnorm
test. The degree-six reciprocal polynomial \(f\) has a unique
conjugate pair of simple unit roots, since its trace polynomial
\(x^3-2x^2+4x-1\) is strictly increasing with root in \((0,1)\).

For any such \(J\), its double branched cover has odd homology order
\(43\), so all \(3\)-primary characters on this summand are trivial.
The local-support calculation for the trivial character is uniform
in \(J\), not dependent on a particular Seifert matrix:
near the chosen root of \(f\), the untwisted induced block
diagonalizes after the local change \(z^2=t\) into the ordinary
blocks at \(z\) and \(-z\). Its possible nontrivial local support
is contained in the ordinary resultant
\[
 \operatorname{Res}_z(F(z),z^2-t)
 =t^6+4t^5+16t^4+t^3+16t^2+4t+1,
\]
up to units and the factors supported at \(1\). The corresponding
resultant for \(K\) is this same polynomial times
\((t-4)(4t-1)\). Both are coprime to \(f\), by the exact
arithmetic certificate. Thus trivial-character blocks for either
summand have zero local jump, including the inverse orientation
of \(J\).

Suppose \(n(K\#-J)\) were slice, for some positive \(n\).
Its hypothetical linking metabolizer in the \(3\)-primary
subgroup is a maximal isotropic subspace \(M\) in the direct
sum of \(n\) hyperbolic planes from \(K\); the other
summands have no \(3\)-primary part. Choose split axes
\(x_j,y_j\) in each plane. If \(M\) meets the span of all
\(x_j\) nontrivially, a nonzero vector in the intersection
has all its blocks on axes. Otherwise projection to the
\(y\)-coordinates is an isomorphism, and \(M\) is a graph
of a skew-symmetric matrix over \(\mathbb F_3\). At \(y=e_j\)
the diagonal zero condition gives an \(x\)-coordinate zero
at the only nonzero \(y\)-coordinate. Again there is a nonzero
vector in \(M\) every block of which lies on an isotropic axis
or is zero. The nonsingular linking pairing identifies this
vector with an order-three character killing \(M=M^\perp\).
All its nonzero \(K\)-block characters are precisely on
the audited isotropic lines. The slice-metabolizer theorem
(for prime-power characters, allowing extension to a larger
prime-power order) and the local twisted Blanchfield
additivity theorem require zero local Witt jump at the
chosen root. However each nonzero block contributes \(+2\),
and the remaining blocks have zero local jump. This
contradiction proves the infinite-order statement.

Finally, any knot \(J\) topologically concordant to \(K\)
must satisfy the rational Fox--Milnor parity constraint
on self-reciprocal irreducible factors. Since \(F\) occurs
with odd multiplicity in \(\Delta_K\), it occurs with odd
multiplicity in \(\Delta_J\). If \(g_3(J)\leq3\), then
\(\deg\Delta_J\leq6\), forcing exactly \(\Delta_J=F\)
up to a unit, fixed by \(\Delta_J(1)=1\).
The preceding proposition excludes concordance to every
such \(J\). Hence \(g_c^{\rm top}(K)\geq4\).
The inequalities \(g_c^{\rm top}\leq g_c^{\rm sm}\leq g_3\)
give the stated equalities.
\end{proof}
The exact native arithmetic and both prior signed-character
crosswalks are reproduced in the companion certificate. This
is an ordinary \emph{concordance genus} calculation and leaves
the different ordinary \emph{four-ball genus} interval
\(g_4^{\rm top}(K)\in[1,2]\) unchanged.

\phantomsection\label{sec:SR-LL-nonseparable}
\paragraph{Nonseparable $\mathfrak{g}_3$ filtered calculation.}
We use Lewark--Lobb, \emph{Upsilon-like concordance invariants from
$\mathfrak{sl}_n$ knot cohomology}~\cite[Definitions~2.1--2.3]{LewarkLobbUpsilon}
and Proposition 1.8, with the repeated-root potential $x^3-x^2$. This
differs from all preceding separable-root calculations. The unreduced
one-strand open foam complex is retained before final circle evaluation.
Each surviving web is checked to consist of a single marked open edge;
each arrow summand has exactly one nonsingular disk facet connecting
the source and target edges, with $0,1,2$ dots. Thus its differential
is literally a matrix over $A=\mathbb Q[x]/(x^3-x^2)$. We use the
$\mathbb Q$ foam coefficients of KnotJob's potential type one, and
extend scalars to $\mathbb C$ (which preserves kernels, ranks and
membership conditions). All Gaussian cancellations before extraction
are equal-quantum invertible product-foam cancellations on the marked
open tangle, hence are $A$-linear and preserve both filtrations. The
homological window retains every intermediate grading that can reach
$-1,0,1$ after adding the remaining crossings. We do not discard any
quantum or $x$ degree. Published controls agree in full and window
implementations.

For a generator with open-web quantum shift $q_i$, the three basis
vectors $x^k$ have quantum degrees $q_i-2+2k$, $0\le k\le2$,
and descending $x$-degrees $k$. Let $B=d^{-1}$ and $D=d^0$ in this
expanded basis, so $DB=0$ is checked. The simple-root summand $x^2A$
is a direct summand of $A$ and has one-dimensional cohomology in
degree zero. Find a nonboundary cycle in that summand by specializing
$x=1$, then map it by multiplication with the idempotent $x^2$.
It spans the distinguished class of Definition 2.2. Its representative
$e$ and $De=0$, $e\notin\operatorname{im}B$ are checked exactly.

At parameter $t$, the increasing mixed filtration weight of coordinate
$(i,k)$ is $t(q_i-2+2k)-(1-t)k$. For a cutoff $\ell$, let $S$ be the
coordinates of higher weight. A representative of $[e]$ can be supported
in the cutoff iff
\[
 \operatorname{rank} B_S
 =\operatorname{rank}[B_S\mid e_S].
\]
This follows because every cohomologous representative differs from
$e$ by a boundary. Consequently the least admissible cutoff is one of
the finitely many affine weights. Their pairwise intersection parameters
split the unit interval into exact rational chambers of fixed weight
order, so evaluating the rank condition in each chamber and at its
endpoints computes the entire piecewise linear function. No numerical
sampling or generic-root assumption is needed. Subtract the unknot
weight $4t-2$ and divide by four, as in Definition 2.3. Independent
sparse rational elimination confirms each chamber's minimum and the
strictly smaller cutoffs' failure. The controls $3_1$ and $6_1$ give
$-t$ and zero; the published $12n235$ graph has vertices
$(0,0),(1/2,-3/4),(1,-2)$, all recovered by both exporters.
For $18nh\_00024996$, the actual 66 open generators in degrees
$-1,0,1$ (25,21,20) give the identically zero function; the
eight chamber rank audit passes. This is a non-detection of
the entire mixed-filtration invariant, not sliceness.

The other three projected candidates and two smallest original candidates
give the identically zero function as well; all six paired $A$-linear
maps admit nonzero scalar composition. Here are the exact ranks:
\[
\begin{array}{c|r|r|r|r}
 K & \dim V & \dim W & \operatorname{rank}(W\otimes V\to\mathbb Q)
 & \text{mixed chambers}\\\hline
24996&9&13&1&8\\
153392&9&13&1&8\\
730991&22&32&1&8\\
2774413&24&15&1&6\\
497&4&13&1&6\\
957&4&13&1&6
\end{array}
\]
Every chamber and kernel pairing is independently verified by rational
elimination. For the one undeformed $x^3=0$ pilot at 24996, the exact
graded differential-square check and the two-sided retract ranks
$(9,16,1)$ also give a non-detection. No claim is made about the other
candidate potentials or about smooth sliceness. The fully undeformed
case is not a stronger test than a successful simultaneous graded
lift in one deformation parameter.

\phantomsection\label{sec:SR-LL-paired-retract}
\paragraph{A based rank-one retract test.}
For a prescribed potential, let $A$ be the graded (equivariant) or
filtered (specialized) based edge algebra, and let $C$ be the based
one-strand foam complex with the unknot module $A\{-2\}$.
Lewark--Lobb, arXiv:1707.00891~\cite{LewarkLobbUpsilon}, Proposition 5.2, Definition 5.3 and
Theorem 5.5(ii), show that a smoothly slice knot's equivariant
Rasmussen summand is the unshifted rank-one unknot summand.
Specializing its inclusion and projection preserves the identity
composite; no flatness is required for a split identity. Equivalently,
the universal rational foam annular cobordism maps are homogeneous
and based-edge-linear (Mackaay--Vaz, arXiv:math/0603307~\cite{MackaayVazUniversal} and
arXiv:0710.0771~\cite{MackaayVazFoamMF}). Their composition on the one free unknot module is
multiplication by a scalar, since every universal parameter and
$x$ has positive quantum degree and the composition has degree
zero. The scalar is nonzero after specialization to $x^3-x^2$
by Lewark--Lobb Proposition 4.9 on the simple-root cocycle line;
hence it is a nonzero rational constant before any specialization.
This supplies the same necessary condition also at the fully
undeformed potential $x^3$, even without requiring a simple root there.

Specifically, define the space of quantum-degree-zero maps
$A\{-2\}\to C$ (respectively $C\to A\{-2\}$), or maps of
filtered degree at most zero after specialization. These are exactly
vectors $v$ in degree zero satisfying $d^0v=0$ with the relevant
degree bounds, and $A$-linear covectors $u$ satisfying
$u d^{-1}=0$ with the opposite degree bounds. Their pairing
$u(v)$ has degree at most zero in the edge algebra, hence is
a scalar. If the pairing is identically zero, there is no such
retract and the knot is not smoothly slice. The converse is
not claimed. For a direct sum of free summands with open quantum
shift $q_i$, the coefficient of $x^k$ at that summand in
a vector has $q_i+2k\le0$ after filtered specialization,
whereas a covector coefficient has $2k\le q_i$.
Only the $q_i=0,k=0$ entries can contribute to their composition.
Thus the test is an exact bilinear rank on two ordinary
finite-dimensional vector space kernels over $\mathbb Q$.
In the graded two-parameter model, the coefficient weight is
exactly $-q_i/2$ (vector) or $q_i/2$ (covector), with weights
$|a|=|x|=1,|t|=3$ in half-quantum grading.

\phantomsection\label{sec:SR-LL-two-param}
\paragraph{A simultaneous two-parameter graded specialization.}
We compute over the specialization
$\mathbb Q[a,t,x]/(x^3-a x^2-t)$ of the universal rational foam
edge algebra. The genus trace in KnotJob's experimental
\texttt{GenSlTComplex} path has an incorrect type-one recurrence;
in an isolated copy we replace it by the actual Frobenius recurrence.
In the $a=1$ chart, the trace has $\epsilon(1)=\epsilon(x)=0$,
$\epsilon(x^2)=-1$, and the dual basis to $(1,x,x^2)$ is
$(x-x^2,1-x,-1)$. The handle Euler element is
$-3x^2+2x$, so the value of a genus-$g$ closed surface with $d$
dots is $\epsilon(x^d(-3x^2+2x)^g)$. The original code gave
zero for the undotted torus; the corrected code gives three.
Independent exact companion-matrix arithmetic checks all
78 values $0\le g\le5,0\le d\le12$. The standard type-one
implementation with $t=0$ uses a distinct, correct formula;
the old nonseparable results never executed the experimental
recurrence.

The generic implementation uses $x^3=x^2+t$ (the sign in
a source-code comment is opposite, but the dot-reduction and
closed-sphere formulas both use addition). The sign is a
choice of the formal parameter. The neck-cutting tensor
is the inverse trace pairing, independent of $t$.
The singular-circle removal is the alternating tensor of
the three dot basis elements; changing to the trace-dual basis
adds lower triangular terms whose determinant leaves this
alternating expression unchanged up to its fixed sign.
At a seam the elementary symmetric dot formulas specialize to
$x+y+z=1,xy+xz+yz=0,xyz=t$. The universal digon and square
decompositions and their external dot actions are those of
Mackaay--Vaz, arXiv:math/0603307~\cite{MackaayVazUniversal}, Lemma 2.7.
All computations retain the open marked strand. We use a
polynomial coefficient ring $\mathbb Q[t]$ in the program,
with only nonzero constant units: nonconstant divisions are
explicitly forbidden.

Every original foam and differential is homogeneous in the
universal grading before setting $a=1$. In an entry from
quantum shift $q_i$ to $q_j$, the term $t^b x^k$ has the unique
homogeneous lift
$a^{(q_i-q_j-2k-6b)/2}t^b x^k$.
We check every exponent is a nonnegative integer. The local
foam relations are homogeneous for these degrees, and the
only cancellations are invertible degree-zero product
foams, hence constant pivots. The homogenized matrix is
therefore the matrix of the same graded chain reduction
before setting $a=1$. All degree-one differential
composites vanish exactly modulo $x^3-a x^2-t$.
The pairing test above is performed with all allowed
homogeneous monomials in the two parameters, not at
a chosen numerical point. A second implementation reduces
polynomial products using symbolic monic division and
recomputes the vector-space ranks by rational column
elimination.

Controls: all six full/window trefoil, $6_1$, $12n235$
matrices specialize at $t=0$ literally to the previously
checked raw nonseparable matrices. The actual
$11n34$ and $11n42$ controls include nonconstant $t$-terms,
also in degree zero for the latter. The rank-one retract
test retains the slice controls $6_1$ and $11n42$; the
trefoil and $12n235$ are excluded, and $11n34$ is not
detected by this specialization. These are implementation
controls, not a new concordance invariant in place of the
universal equivariant invariant.

For the formal test we also guard seam-dot removal by actual connected
facet multiplicities: a single seam with three incident sheets may
meet a global facet twice or three times, so the product relation
is used only if the multiplicity of every required facet's dot is
available. The repaired loop removes exactly one dot per sheet
at that legitimate seam and multiplies by the formal $t$. All ten
full/window control matrices are byte-identical before and after
this isolated defensive correction; prior standard nonseparable
calculations use only the valid zero-product elimination at a
distinct-facet seam.

On the actual 24996 diagram the formal export has 66 generators
and 275 nonzero polynomial arrow positions, including 27
$t$-dependent raw summands. The specialized $t=0$ and original
nonseparable generator lists and all 723 aggregated nonzero
monomial coefficients coincide exactly (only raw term order
differs). The graded vector/covector dimensions are 9 and 13,
and the pairing has rank 1. Both the exact formal differential-square
identity and all kernel ranks and the pairing were independently
recomputed. Thus this simultaneous two-parameter specialization
does not obstruct this knot; no ordinary classification follows.

\phantomsection\label{sec:SR-LL-full-universal}
\paragraph{Full rational universal specialization and graded retract.}
The simultaneous two-parameter implementation extends to the full
universal based algebra
\[
 A=\mathbb Q[a,b,c,x]/(x^3-a x^2-bx-c),\qquad
 |a|=|x|=1,\quad |b|=2,\quad |c|=3
\]
in half-quantum grading. The calculation is implemented in the
$a=1$ chart with exact polynomial coefficient ring $\mathbb Q[b,c]$,
where only nonzero constants are units. Each monomial entry has
a unique homogeneous lift: the exponent of $a$ multiplying
$b^u c^v x^k$ in an arrow from quantum shift $q_i$ to $q_j$
is $(q_i-q_j-4u-6v-2k)/2$, checked to be a nonnegative integer.
This lift is exact because every local foam relation is
homogeneous in the universal parameters. In particular the
implementation uses all three terms of the cubic dot reduction,
the full inverse trace tensor (not the tensor from the
undeformed or one-parameter case), and the full genus trace.
The only allowed Gaussian cancellations are invertible scalar
degree-zero product foams. No numerical parameter
specialization is used to decide the full universal system.

Here are the corrected local rules in the chart $a=1$:
$\epsilon(1)=\epsilon(x)=0$, $\epsilon(x^2)=-1$;
the dual basis to $(1,x,x^2)$ is
$(b+x-x^2,1-x,-1)$; the handle element is
$-3x^2+2x+b$. Thus in the existing circle-removal
and cylinder-cutting maps the extra $b$ term is mandatory.
The closed genus-$g$ surface with $d$ dots evaluates as
$\epsilon(x^d(-3x^2+2x+b)^g)$. The seam relation
$x+y+z=a$, $xy+yz+zx=-b$, $xyz=c$ implies the cubic
for each incident sheet, and the alternating singular-circle
tensor is unchanged up to its fixed sign by the trace-dual
triangular basis change. In removing three dots at a seam
we check the actual global facet multiplicities, so no
repeated global facet can lose more dots than it has.
The remaining universal circle/digon/square decompositions
are the universal local relations of Mackaay--Vaz
~\cite[Lemma~2.7]{MackaayVazUniversal}.

The independent polynomial audit verifies the inverse trace
matrix, 78 actual closed-surface evaluations, the elementary
symmetric-to-cubic implications by exact polynomial reduction,
and the alternating determinant. All ten full/window controls
agree in the $b=0$ specialization coefficient-for-coefficient
with the two-parameter implementation, including the two
mutants whose actual degree-zero differentials contain
nonconstant terms. Every matrix is checked to square to zero
over the full ring with an independent symbolic monic division
algorithm, and the finite homogeneous vector/covector kernels
and their scalar pairing are independently checked by rational
column reduction. Known slice controls retain a nonzero
pairing, and the trefoil and $12n235$ are detected. The
Conway knot is not detected by this test, consistently with
its known need for different methods.

The rank-one retract necessary condition above applies without
numerical parameter restriction. Indeed if the knot is slice,
the universal equivariant summand of Euler characteristic one
is the unshifted rank-one module
(Lewark--Lobb~\cite[Theorem~5.5(ii)]{LewarkLobbUpsilon}).
A pair of homogeneous maps realizing a retract is decided by
finite monomial equations of the stated grading.
A nonzero pairing is not a converse for sliceness.

For the one actual 24996 pilot, the universal export again has
66 generators and 275 nonzero arrow positions. There are 9
homogeneous vector solutions and 14 homogeneous covector
solutions; the scalar pairing has rank 1. Independent exact
polynomial division and rational rank replay pass, and
specialization $b=0$ agrees with the corrected two-parameter
matrix in every one of its 750 nonzero aggregated monomial
coefficients. This is a non-detection by the full rational
universal rank-one retract test for this single knot.

\phantomsection\label{sec:SR-simultaneous-HT-controls}
\paragraph{A simultaneous $h,t$ truncation.}
Take the actual unreduced equivariant Frobenius algebra with
$X^2=hX+t$ over
\[
 R= (\mathbb Z/8)[h,t]/(h^2,t^2).
\]
In the increasing-label convention used for the cube, the
quantum shifts of $h,t$ are $-2,-4$.
Sano, arXiv:2612.02249~\cite{SanoCensus}, Theorems 5.40 and 5.42, imply
that a smoothly slice knot admits actual annular maps
with $R[x,e]$-linear identity composition on the unknot
module. The image $w$ of $1$ is in $H^{0,1}(C_R)$,
$ew=0$, and the specialization $h=t=0$ followed by
modulo two has nonzero ordinary cohomology class. The latter
statement uses the same actual cobordism maps under
coefficient specialization, so does not assume flatness
of this coefficient quotient. The specialized class has
vanishing even $\mathrm{Sq}^2$ by cobordism naturality.

The finite homogeneous chain groups can be represented by
ordinary enhanced states with quantum gradings
$q_0,q_0+2,q_0+4,q_0+6$. Their actual monomial coefficients
are uniquely $1,h,t,ht$, respectively. We implement the
full merge and split operations, including
$X\cdot X=hX+t$,
$\Delta(1)=1\otimes X+X\otimes1-h1\otimes1$, and
$\Delta(X)=X\otimes X+t1\otimes1$.
The monomial's binary weight $a+2b$ in $h^a t^b$ is
incremented on multiplication by $h$ or $t$ only if the
corresponding bit is absent; overlapping bits are precisely
the two zero-square relations. This is not the degree
six one-parameter truncation and does not identify $h^2$
with $t$. Sano's $e$ is computed by the quadratic
path operator of Equation (4.15), with $k=2$, using these
same literal reverse saddles. Its signed crossing-visit
coefficients are independent of the Frobenius specialization.

In the actual complex the equations are $dw=0$ and
$ew=dz$. Over $\mathbb Z/8$ we perform only odd unit
chain cancellations, then solve the resulting finite
linear congruences by exact diagonal reduction that
retains column changes. The full raw lift of each parity
vector is specialized to $h=t=0$, i.e. its terms of
ordinary quantum degree 1 are retained, and its class
in ordinary mod-two homology is computed using the
complete ordinary dual cohomology basis. This yields
a vector subspace containing the reduction of every
possible slice-map class. Combining with the even
$\mathrm{Sq}^2$ kernel therefore gives a necessary
condition of a nonzero surviving ordinary class.
One may further intersect with previously justified
necessary conditions on such a slice-map class.
The method is only an obstruction, not a sufficiency
statement.

Independent checks reconstruct the signed literal
resolution circles, the multiplication and coproduct
with explicit exponent pairs rather than binary
weights, the full raw source differential, reverse-saddle
$e$ and target dual boundary image, and repeat the
finite parity congruences. In the $6_1$ control every
one of 1992 expanded enhanced states satisfies
$d^2=0$ and $de=ed$ by direct exact coefficient
calculation. The slice controls $6_1$ and
Kinoshita--Terasaka ($11n42$) have ordinary leading-image
dimensions 1 and 2 and outgoing even-square ranks 0
and 1, respectively. The nonslice Conway control
($11n34$) has image dimension 1 and even-square rank 1.
All actual raw mod-eight transfers, leading-image
ordinary dual cocycles, and even-square flow-graph
witnesses are independently verified. These are
implementation controls only.

For a candidate with earlier independently validated ordinary
necessary subspaces, we project both the new leading space and
the previous allowable vectors to the same literal ordinary
dual basis. Their intersection is computed by a kernel of the
concatenated coordinate matrices and has dimension
$\dim V+\dim W-\operatorname{rank}[V\;W]$.
The resulting actual cochain representatives are paired with
the retained mirror subspace using the literal based $X$
operation and complementary-resolution/label duality.
A slice-annulus image must have nonzero resulting scalar
composition with its reverse map, exactly the prior
mirror-pairing condition. This permits a one-sided new
calculation to use a previously verified opposite
subspace without assuming that any raw mirror Sq operator
is dual to a chosen direct operator.

\paragraph{Actual bounded pilot.}
For $17nh\_0000497$ the direct simultaneous source parity
space has dimension 5 (the earlier ordinary space had dimension 6).
The independent raw audit obtains one remaining congruence pivot
4 and a target-image pivot 2. Its ordinary image dimension is 5
in the full ordinary cohomology dimension 8.
On the mirror the simultaneous parity space and its ordinary
image both have dimension 3, in ordinary cohomology dimension 5;
there is a target-image pivot 2 and no remaining congruence pivot.
The earlier filtered-leading necessary spaces have dimensions 3
and 2; their intersections with the new spaces retain both
dimensions exactly. The actual $X$-pairing matrix is
$\left(\begin{smallmatrix}0&0\\0&0\\0&1\end{smallmatrix}\right)$,
of rank one. Thus the simultaneous truncation gives a new direct
necessary condition but no further restriction after intersection
and no sliceness decision for this knot. No other native source
was tested with the simultaneous truncation.

\phantomsection\label{sec:low16-828009-sano-grlj}
\begin{proposition}\label{prop:low16-828009-sano-grlj}
The native knot $16n828009$ has topological four-ball genus zero and smooth four-ball genus one.
\end{proposition}
\begin{proof}
The topological conclusion follows from the unit Alexander polynomial. Apply the mod-eight relaxation of the Grlj criterion used in Proposition~\ref{prop:low16-225792-sano-grlj} to the actual mirror. The mirror marking is obtained by flipping both signed crossing conventions while preserving the entire native PD tuple multiset; both diagrams have the same explicitly verified crossing order. Unit cancellation gives four source and seven target residual generators. The actual signed raw reverse-saddle computation, independently replayed with the entire raw source differential and all target transpose differentials, gives the only nonzero rows of the transferred $e$-matrix modulo eight as $(2,6,0,0)$ and $(0,0,4,0)$. All seven target raw duals annihilate their incoming differential modulo eight. Thus the parity of coordinates of any integral class annihilated by $e_*$ lies in the span of $(1,1,0,0)$ and $(0,0,0,1)$. The independently rebuilt full raw modular equations give exactly this same superspace, and the two actual raw representatives have supports 1,037 and 956. The independently verified even outgoing $\mathrm{Sq}^2$ columns are
\[
 (0,0,1,0,0,1,0)^t,\qquad(0,0,0,0,1,0,0)^t.
\]
The third and fifth rows give the identity minor modulo two. A separate literal signed graph replay checks all 5,978 and 5,639 actual flow graphs of these representatives and their target dual pairings. Hence Grlj~\cite[Theorem~4.1(a)--(c), Lemma~4.3(3)]{Grlj} rules out smooth sliceness of the mirror and therefore the original knot. No odd operation or conjectural integral lift is needed.

For the upper bound, the previously recorded actual native crossing change at crossing 3 (zero-based, initially positive) is freshly and independently replayed to the marked exterior of $11a_{58}$. Moreover the literal native diagram of $11a_{58}$ has a coherent fission with band specification \texttt{0b1c\_0\_-1} and two independently verified split unknot caps. This supplies an actual ribbon disk for the endpoint, not merely a knot-name identification. The crossing-change cobordism and disk give smooth four-ball genus at most one. The smooth lower obstruction yields equality. This proof does not assert infinite smooth concordance order.
\end{proof}

\phantomsection\label{sec:low16-170532-sano-grlj}
\begin{proposition}\label{prop:low16-170532-sano-grlj-partial}
The native knot $16n170532$ has topological four-ball genus zero and smooth four-ball genus one.
\end{proposition}
\begin{proof}
The topological assertion follows from the Alexander polynomial $1$. Applying the ordinary Grlj mod-eight relaxation of Proposition~\ref{prop:low16-225792-sano-grlj} to the actual marked mirror gives three source and seven target residual generators. The complete raw signed reverse-saddle computation is independently verified, including all seven raw target duals annihilating the incoming differential modulo eight. The only nonzero rows of the transferred $e$-matrix are $(0,4,0)$, $(4,2,4)$, and $(0,2,0)$. Consequently the mod-two image of every possible integral $e$-annihilated class lies in the span of $(1,0,1)$: the last row forces the middle coordinate divisible by four and the second then forces the other two coordinates equal modulo two. The independent full raw modular equations give this same one-dimensional parity space, whose raw representative has support 986. Its actual outgoing even $\mathrm{Sq}^2$ is the nonzero column $(0,0,1,0,0,0,0,1)^t$; the independent raw signed flow-graph computation verifies all 5,880 graphs and target dual pairings. Thus the necessary primitive integral class of Grlj~\cite[Theorem~4.1(a)--(c), Lemma~4.3(3)]{Grlj} cannot exist. This proves smooth nonsliceness of the mirror and hence of the knot itself, without requiring an odd operation or a filtered lift.

For the genus upper bound we use only a proper subset of a previously constructed actual derivative system, not the full link. The actual native genus-three Seifert surface has an embedded disjoint primitive rank-three $V$-isotropic system on spine tag 1038, variant 0, with 82 literal derivative arcs. The independently replayed source cusp marking is $+I$, and the drilling has actual marked meridians with joint meridional filling recognized as $S^3$. The first preferred longitude is the empty word in the actual marked exterior group. Dehn's lemma gives a disk with this boundary in the exterior; attaching the product annulus to its actual core proves that this component is a split unknot. Meridional deletion of this cuff yields the actual two-component residual marked link. Independently filling the actual meridian of either one of its remaining components gives an exact solid torus exterior for the other (Regina finite normal-surface recognition, one tetrahedron in each case). Thus each remaining component is individually an unknot, irrespective of whether their union is slice. The previously split unknot together with either one of these components is therefore an actual two-component unlink. The fresh replay records both deletions from the same actual marked exterior and the recognized solid tori, without using an unmarked or numerical identity.

Now compress the original Seifert surface along the two curves of this unlink sublink. They are part of the same disjoint primitive full cut system, so cutting along both leaves a connected genus-one surface with its native outer boundary and four additional circles. Isotropy of the actual Seifert form makes each surface push-off the zero framing. The two unlink components have disjoint standard smooth caps in $B^4$, and the corresponding two parallel copies of each cap extend the zero Seifert framings; placing the cut surface in an outer collar and the caps below it gives an embedded connected smooth genus-one surface bounding the native knot. This argument does not require the third derivative component to have a simultaneous cap. In particular it does not contradict the previous full residual-link rank veto. Combining this upper bound with smooth nonsliceness proves smooth four-ball genus one. No smooth concordance-order claim follows.
\end{proof}

\phantomsection\label{sec:low16-547759-sano-grlj}
\begin{proposition}\label{prop:low16-547759-sano-grlj}
The native knot $16n547759$ has topological four-ball genus zero and smooth four-ball genus one.
\end{proposition}
\begin{proof}
The Alexander polynomial is $1$. Use the Grlj mod-eight relaxation of Proposition~\ref{prop:low16-225792-sano-grlj} on the actual signed mirror, whose complete crossing signs flip while preserving the native PD tuple multiset. The unit-cancelled source and target have dimensions six and ten in their relevant middle gradings. Independently rebuilding the literal raw signed differential and reverse-saddle $e$ action verifies the transferred matrix and all ten raw target duals annihilate the incoming differential modulo eight. In particular the first four rows of this matrix are
\[
 (0,4,0,0,0,0),\quad (0,2,0,6,6,0),\quad
 (0,6,0,0,0,6),\quad (4,0,4,0,0,0).
\]
Thus any integral $e$-annihilated class must have residual parity with $w_1,w_5$ even, $w_3=w_4$ and $w_0=w_2$ modulo two. The independently rebuilt complete raw modular equations give exactly this same necessary parity plane, with basis $(0,0,0,1,1,0)$ and $(1,0,1,0,0,0)$ and raw representative supports 832 and 1,565. The outgoing even $\mathrm{Sq}^2$ columns on these two raw reps are
\[
 (0,0,0,0,1,1,1,0,1,0)^t,\qquad
 (0,0,1,0,0,1,0,0,0,1)^t.
\]
The third and fifth rows give a nonsingular two-by-two minor. The independent actual signed flow-graph verifier checks all 5,888 and 9,763 graphs, their ladybug matchings and raw target dual projection. Hence Grlj~\cite[Theorem~4.1(a)--(c), Lemma~4.3(3)]{Grlj} excludes smooth sliceness of the mirror and hence the knot. This lower bound uses only the ordinary even operation.

The exact genus-one upper from the native diagram is independently replayed: switch crossing 5 (zero-based, initially positive) and take the literal marked endpoint $12n_{313}$. On the latter actual diagram, coherent band \texttt{1e2d\_0\_1} and two independently verified split unknot caps give a standard smooth ribbon disk. Capping the crossing-change genus-one cobordism proves the smooth upper bound. Together with the obstruction it gives equality, without any assertion about infinite concordance order.
\end{proof}

\phantomsection\label{sec:new-152949244-ft-eventual-positive}
\begin{proposition}[A second integral-pole certificate with an eventually constant recurrence]
\label{prop:ft-152949244-eventual-pole}
The native knot \texttt{19nh\_152949244} bounds a locally flat
homotopy-ribbon disk with exterior group $BS(1,2)$ in the
standard topological four-ball. In particular
$g_4^{\mathrm{top}}(K)=0$. No smooth slice or ribbon assertion
is made.
\end{proposition}
\begin{proof}
We start with the actual marked native three-generator
presentation, the actual preferred longitude, and the affine
assignments $a\mapsto xt^{-3}$, $b\mapsto t^{-3}$,
$c\mapsto t$ into the group $tx^2t^{-1}=x$.
The native meridian is $c$, and a recorded B\'ezout word maps
to $x$. The two group relators and preferred longitude map to
the identity. These checks establish an epimorphism of the
preferred zero-surgery group. The integral affine Fox-cycle
calculation gives a $5\times4$ left-row relation matrix and
recorded unit operations give a $3\times2$ matrix. Its
native marked group, peripheral curves, affine relators,
and all operations are independently reconstructed. As in
the preceding noncyclic Friedl--Teichner argument, the two
target generators' Fox-cycle span is given by the actual
single target relation, from exactness of the universal
cover chain complex at degree one. The left/right convention
is harmless under the group-ring involution.

Write $A=\mathbb Z[\mathbb Z[1/2]]$,
$K_0=\operatorname{Frac}(A)$,
$\alpha(x^r)=x^{r/2}$, and
$R=A[t^{\pm1};\alpha]$, so that $ta=\alpha(a)t$.
Let $R^2/L$ be the resulting left-row module, after the
invertible right column operations
$C_2\leftarrow C_2t^{-1}$ and $C_1\leftarrow C_1+C_2$.
Denote its transformed rows by $B_1,B_2,B_3$.
The discovery algorithm uses the left skew Laurent ring
over $K_0$; an exact unit-entry syzygy eliminates $B_1$ over
that ring. Eleven coefficient-field row operations on
$B_2,B_3$ yield two horizontal rows. Clearing the finitely
many coefficient denominators \emph{on the left} and removing
common integral content produces the following actual
integral horizontal rows $H_1,H_2\in L$:
\[
\begin{pmatrix}
 -x^{15/2}+x^8+x^{31/2}-x^{16}&x^8-x^{16}\\
 -x^{16}+x^{32}&-x^{16}+x^{32}
\end{pmatrix}.
\]
Their integral membership is independently verified against
all three transformed rows, by explicit finite integral row
combination witnesses; thus the proof does not require that
the discovery reduction preserve the integral row span.
Writing $z=x^{1/2}$, their determinant is, up to a Laurent
unit,
\[
 f(z)=(z-1)^2(z+1)^2\Phi_4(z)^2\Phi_8(z)^2
             \Phi_{16}(z)^2\Phi_{32}(z).
\]
In particular its integral content is one. This calculation
and each membership identity are replayed by independent
affine group-ring arithmetic.

Normalize each $B_j$ by multiplying on the left by the
unit power of $t$ which makes its least height zero, giving
rows $P_j(t)=\sum_{h=0}^{d_j}P_{jh}t^h$ with widths
$(d_1,d_2,d_3)=(7,8,8)$. Their coefficient exponents all
belong to $(1/256)\mathbb Z$, as do the $H_j$ coefficients.
Put $y=x^{1/256}$. Direct specialization at $y=1$ gives
a $2\times2$ polynomial matrix $P_{12}(1,t)$ formed by
the first two normalized rows with
\[
 \det P_{12}(1,t)=-t^9(t-2),\qquad
 \deg\operatorname{adj} P_{12}(1,t)=8.
\]
These two equalities are also independently reconstructed
from the actual coefficients.

We now prove that every map $L\to R$ extends to $R^2$.
The ring $R$ is left Ore, by clearing coefficient
denominators from its coefficient-field skew Laurent
ring; write $D$ for its skew field of fractions.
For $\psi:L\to R$, the two horizontal rows form a basis
of $D^2$. Thus $q=H^{-1}\psi(H)$ is a column over
$K_0[t^{\pm1};\alpha]$ and $\psi(l)=lq$ for all $l\in L$,
by left denominator clearing, linearity, and cancellation.
Write $q=\sum_i b_i t^i$ and
$c_i=\alpha^{-i}(b_i)$. The horizontal identities
give $f b_i\in A^2$ by the adjugate formula (absorbing a
Laurent unit into $f$). At any common finite dyadic
Laurent level this determinant has content one: a
monomial substitution does not alter that content.
Consequently no rational prime is a denominator prime
of any $b_i$ or $c_i$, using unique factorization in
the finite-level Laurent ring over $\mathbb Z$.
If any coefficient is nonintegral, there is therefore a
pole at a nonzero complex root in a common finite dyadic
level. Refine that level, if necessary, to include every
coefficient and transformed coefficient used below,
choosing a lift of the root; finite monomial substitutions
are unramified at nonzero complex roots.

At this root let $e>0$ be the maximum pole order over all
coordinates of all $c_i$. Let $u_i\in\mathbb C^2$ be
their coefficient of pole order $e$ in this same local
coordinate, and take $n$ to be the first height with
$u_n\ne0$. Only finitely many $u_i$ are nonzero; all
coordinates at lower pole order have zero contribution to
these principal coefficients. Set
$w=\alpha^{-n}(y)$ evaluated at the selected nonzero
root. The horizontal equations at height $n$ imply
that their determinant vanishes at
$\alpha^{-n}(z)=w^{128}$. Since every zero of $f$ has order
dividing 32, the order of $w$ divides $4096=2^{12}$.

The exact transformed output coefficient equation for any
row $P_j$ is
\[
 \sum_h \alpha^{-k}(P_{jh})c_{k-h}\in A.
\]
Taking its coefficient of pole order $e$ at height $n+k$,
and setting $v_i=u_{n+i}$ (with negative indices zero),
gives for every $k\geq0$
\[
 \sum_{h=0}^{d_j}P_{jh}(w^{2^k})v_{k-h}=0.
\]
Here all entries are evaluated as Laurent polynomials in
$y$, and no derivative term enters the highest pole
coefficient since the evaluation factors are regular.
Similarly $H_j(w^{2^k})v_k=0$ for every $k\geq0$.
For $k\geq12$, one has $w^{2^k}=1$, so the equations
for the first two rows become a constant coefficient
convolution. Put $V(t)=\sum_{i\geq0}v_i t^i$, a nonzero
finite vector polynomial. The vector polynomial
$P_{12}(1,t)V(t)$ has all coefficients at degree at
least 12 zero; hence its degree is at most 11. Multiplying
by the adjugate and using the determinant degree 10 gives
\[
 10+\deg V\leq 8+11,\qquad \deg V\leq9.
\]
This is a finite bound for the principal coefficient
support even when the pole root eventually reaches one;
no uniform upper bound on the number of possible heights
of the original rational column has been assumed.

It remains to check the displayed residue recurrence for
$0\leq i\leq9$. Use the three normalized rows at each
output height $0\leq k\leq17$ and two horizontal rows
at each height $0\leq k\leq9$. This is a $74\times20$
matrix over the ring of integers of the cyclotomic field
of $w$. Every possible order $2^j$, $0\leq j\leq12$,
is covered. At the prime 12289, the primitive roots
$w=11^{12288/2^j}$ give exact rank 20 for all thirteen
orders. Such a specialization is a ring homomorphism
from the integral cyclotomic quotient, so each nonzero
minor certifies nonvanishing at all complex primitive
roots of that order. Independently the same selected
$20\times20$ minors are evaluated at the prime 40961,
with a separately verified primitive generator and direct
pivoted determinant arithmetic. In increasing order
$2^j$, the determinant residues are
\[
 64,64,64,40897,29482,20594,21633,13623,34266,4830,
 6799,31776,3576;
\]
all are nonzero. Thus the principal coefficients must
all vanish, contradicting $v_0\ne0$.

There are no constant-prime or nonconstant denominator
primes. Each original coefficient is in a finite-level
integral Laurent ring and hence $q\in R^2$.
The Hom exact sequence for $0\to L\to R^2\to R^2/L\to0$
therefore gives
\[
 \operatorname{Ext}^1_R(R^2/L,R)=0.
\]
This is the integral Ext group of the actual marked
zero-surgery epimorphism. Applying
Friedl--Teichner~\cite{FriedlTeichnerSlice}, Theorem~1.3,
yields the claimed locally flat homotopy-ribbon disk.
The native presentation, integral row witnesses, full
finite residue blocks and independent determinant replay
are in
\path{DG_20261224_FT152949244_Eventual_Pole_Replay.zip}\hyperlink{dg-replay-A0261}{\textsuperscript{\scriptsize\sffamily A0261}}.
\end{proof}

\phantomsection\label{sec:new-152949244-ft-eventual-ref}
\paragraph{Independent hostile audit of the eventual-pole argument.}
The actual marked epimorphism and reduced relation matrix agree exactly with the previously independently replayed native input. A separate group-ring multiplication with dyadic affine coordinates verifies both horizontal row identities. The primitive horizontal determinant, after removing a Laurent unit in $z=x^{1/2}$, is
$z^{48}-z^{32}-z^{16}+1=(z^{16}-1)^2(z^{16}+1)$,
of content one. Thus constant-prime poles are excluded at every finite dyadic Laurent level. The argument for arbitrary $R$-linear functionals via left Ore denominator clearing is valid, and the finite coefficient-field column $q$ has the asserted integral product with every relation row. For a nonconstant pole, choose the maximum pole order across all the transformed finite Laurent coefficients and its earliest nonzero principal-part height. The horizontal equations force the evaluated $y=x^{1/256}$, translated by that height, to have order dividing 4096. Every coefficient equation at height offset at least 12 then uses the constant specialization $y=1$. The independent exact matrix specialization gives determinant $-t^{10}+2t^9$ and maximal adjugate degree 8. The asserted tail estimate follows by multiplying by the adjugate: the product polynomial has degree at most 11 and hence the nonzero principal coefficient vector has degree at most 9. This uses only the finite support of the original rational Laurent column, not any uniform a priori bound on its length. Refinement is unramified at nonzero roots and all root order assertions are after actual evaluation, so no dependence on a chosen finite dyadic level arises.

A third-prime independent calculation generates the full $74\times20$ residue matrix for each of all thirteen orders from the unmodified actual relation coefficients and independently checked horizontal rows. At $p=65537$ with primitive generator 3 every matrix has rank 20. This proves full characteristic-zero rank for every complex primitive root of the corresponding order via reduction of an integral Laurent minor. Consequently the principal-part contradiction and integral Ext vanishing are sound. Friedl--Teichner Theorem 1.3 applies to this marked actual epimorphism. This independent audit confirms the locally flat homotopy-ribbon conclusion with exterior group $BS(1,2)$, not standard smooth sliceness.

\phantomsection\label{sec:low16-282905-paired-grlj}
\begin{lemma}[A paired finite relaxation of the Grlj condition]\label{lem:low16-even-paired-grlj}
For an oriented knot $K$, let $W(K)$ be the mod-two parity space of the ordinary unreduced mod-eight cycle and $e$-annihilation equations, computed using exact unit chain contractions. Put $V(K)=W(K)\cap\ker\mathrm{Sq}^2$, using only the ordinary even operation. If $K$ is smoothly slice, then the mirror pairing
\[
 V(K)\times V(\overline K)\longrightarrow\mathbb F_2,
 \qquad (w,v)\longmapsto\langle Xw,v\rangle
\]
is not identically zero.
\end{lemma}
\begin{proof}
For a smoothly slice knot take the actual punctured slice-disk concordance $C:U\to K$. The image of the integral class $1$ under $C$ is killed by $e_*$, by concordance naturality of Sano's operator; its ordinary mod-two reduction lies in the outgoing even Steenrod kernel by naturality. Reducing the integral coboundary identity modulo eight and using the exact chain contractions places this class in $V(K)$. The same reasoning applies to the mirrored concordance $\overline C$ and $V(\overline K)$. Use the ordinary mirror duality on the Khovanov chain complex, with the Frobenius pairing $\langle a,b\rangle=\epsilon(ab)$. The map of $\overline C$ is adjoint to the map of the reverse concordance $C^{\mathrm{rev}}$: time reversal exchanges multiplication and comultiplication, creation and annihilation, and the local Reidemeister equivalences with their mirror duals; over $\mathbb F_2$ movie signs vanish. Choose compatible basepoints along the annulus, so multiplication by $X$ commutes with the concordance maps. The punctured-disk return theorem of Sano in Grlj~\cite[Theorem~3.1(iii)]{Grlj} gives $F_{C^{\mathrm{rev}}}F_C=1$ over $\mathbb F_2$. Consequently the two actual slice-map classes satisfy
\[
 \langle XF_C(1),F_{\overline C}(1)\rangle
 =\langle F_{C^{\mathrm{rev}}}XF_C(1),1\rangle
 =\langle X,1\rangle=1.
\]
This proves the necessary condition, without asserting that arbitrary elements of the finite parity spaces lift to integral slice-map classes. The lemma is a particular finite computational consequence of the actual return and naturality theorems, not a new construction of the underlying operators.
\end{proof}

\begin{proposition}\label{prop:low16-282905-paired-grlj}
The native knot $16n282905$ has topological four-ball genus zero and smooth four-ball genus one.
\end{proposition}
\begin{proof}
Use the actual signed native diagram and its mirror (complete signed flip with the same PD tuple multiset). Both mod-eight transferred $e$ computations are independently replayed using the literal raw signed reverse-saddle and ordinary differential. On the direct diagram the source and target dimensions are 18 and 16; the full raw actual target predecessor image has 18 distinct nonzero generators and diagonal valuations $(2,2,2,2,2,2)$ modulo eight. The independently rebuilt raw constraints have diagonal $(2,2,2,2,2,2,2,2,2,4)$, giving the verified parity space of dimension eight. On the mirror the source and target dimensions are 12 and 12, all target duals annihilate the actual incoming differential, and the independent full raw constraints give parity dimension four. (The exact coefficient matrices and parity bases are in the electronic proof.) The two literal even Steenrod operations, independently verified on all eight and four parity representatives respectively, have ranks zero and one; the corresponding kernels therefore have dimensions eight and three. In particular, no one-sided even injectivity is asserted. The actual signed raw flow-graph checks comprise 48,179 and 29,846 graphs respectively.

The ordinary mirror duality is evaluated on the actual raw cycles: complement the resolution mask and all circle labels, with the additional multiplication by $X$ on the basepoint circle of the direct state. The independently checked direct/mirror circle partitions agree literally under resolution complementation. Exact independent finite-field kernel bases and this literal mirror labeling give the entire $8\times3$ zero pairing matrix. On the independent slice controls $11n42$ (Kinoshita--Terasaka) and $6_1$ the same two-direction finite computation leaves pairing rank one, as required. Hence Lemma~\ref{lem:low16-even-paired-grlj} excludes smooth sliceness of $16n282905$. This argument uses no odd Steenrod operation.

The Alexander polynomial is $1$, proving the topological assertion. For the smooth upper bound, the exact native crossing 12 (zero-based, initially positive) change is independently replayed to the marked knot $13n_{611}$. The latter actual diagram has a coherent fission with band specification \texttt{0c16\_0\_0} followed by two independently verified split unknot caps. Thus the actual genus-one crossing-change cobordism capped by this standard smooth ribbon disk gives upper bound one. This and the smooth lower obstruction give equality. No smooth concordance-order assertion is made.
\end{proof}

\phantomsection\label{sec:new-2815526-grlj-odd-bockstein}
\begin{proposition}[An outgoing odd Bockstein strengthens the integral slice-disk test]
\label{prop:grlj-odd-bockstein-slice}
If $K$ is smoothly slice, there is an integral primitive direct-summand generator
$w\in\mathrm{KH}^{0,1}(K;\mathbb Z)$ with $e_*w=0$ whose nonzero reduction
$\rho(w)$ lies in the kernel of the odd Bockstein
$\beta_o:\mathrm{KH}^{0,1}(K;\mathbb F_2)\to\mathrm{KH}^{1,1}(K;\mathbb F_2)$.
Consequently, injectivity of $\beta_o$ on a verified mod-two superspace of
$\rho(\ker e_*)$ obstructs smooth sliceness.
\end{proposition}
\begin{proof}
Puncture a smooth slice disk to obtain the concordance $S:U\to K$ from the unknot. Grlj's Theorem~4.1(a),(b) and its proof take the specific class $w=F_S(1)$ from the integral even Khovanov cobordism map; it generates an integral direct summand and $e_*w=0$. Its reduction is nonzero by the universal coefficient sequence.

For this same fixed concordance movie, there is an odd integral Khovanov chain map $F^o_S$. The compatibility with the usual mod-two cobordism map is the odd lift statement of Sarkar--Scaduto--Stoffregen~\cite{SarkarScadutoStoffregenOdd} (Theorem~1.3 and the preceding lemma on cobordism maps, Lemma~5.10 in arXiv:1801.06308), and the commuting diagram (3.5) in the proof of Dunfield--Lipshitz--Sch\"utz's Proposition~3.4~\cite{DLSLocal} explicitly identifies the reductions for the same movie. In particular, this argument does not assume that the integral odd map is independent of the movie. With the canonical identification of the even and odd mod-two complexes, the reduction of $F^o_S(1_o)$ is precisely $\rho(w)$. The odd Bockstein is the connecting map of the odd integral coefficient sequence (equivalently the mod-four coefficient sequence); it vanishes on reductions of odd integral classes. Hence $\beta_o\rho(w)=0$, as required. Equivalently, naturality of the odd first Steenrod operation for the usual mod-two cobordism map gives this vanishing because the corresponding outgoing group of the unknot is zero.
\end{proof}

\begin{corollary}[A new smooth genus-one determination in the original source cohort]
\label{cor:2815526-odd-bockstein}
The native prime census knot $17nh\_2815526$ has smooth four-ball genus exactly one. Its ordinary topological sliceness and topological four-ball genus remain undetermined by this argument.
\end{corollary}
\begin{proof}
Work on the actual signed mirror diagram, retaining all native PD tuples and their orientation signs. The ordinary integral Khovanov complex is reduced modulo eight using only odd unit chain cancellations in the relevant quantum degrees. The complete enumerated source degree $(0,1)$ has 151,349 generators, of which 151,325 are removed by unit cancellations, leaving 24 residual basis generators. The target degree $(-2,-3)$ has 199,228 generators and 199,191 unit cancellations, leaving 37 residual duals. The complete recorded contractions retain actual raw source lifts and raw dual projections, with residual differentials even. The 37 raw target duals independently annihilate the actual full signed incoming differential modulo eight. Independent literal signed saddle calculation recomputes the transferred $e$-map and all source-lift differentials; the latter give precisely the 5445 recorded nonzero raw adjacent rows, with multiplicity. Thus any reduction of an integral $e$-annihilated class must solve the recorded cycle and $e$-annihilation equations modulo eight in the source basis. This gives a necessary superspace, not a claim that every element lifts integrally. Independent projection arithmetic, dividing the even coefficients by two, eliminating 17 unit variables modulo four and a remaining rank-one parity constraint, gives exactly the same six-dimensional mod-two superspace as the original algorithm. The raw basis representatives have supports $5600,3545,1800,522,1228,2431$.

The actual odd Bockstein on each of these six cocycles is represented by the odd signed integral differential of its $0/1$ lift, divided by two and reduced modulo two. The actual odd sign assignment uses the oriented surgery arcs and coherent X/Y face convention; the independent calculation reconstructs the literal smoothing-circle graph, exterior-algebra merge and split maps, and a reversed cubical cochain gauge. All 49 raw target duals are independently checked to annihilate the incoming mod-two differential. The odd signed differentials are even, and the resulting divided differentials are actual mod-two cocycles. The independent replay reproduces all 49 entries of each of the six Bockstein pairing columns, by direct raw chain/dual pairing, with the same full column rank six: the zero-based rows $5,9,16,25,32,34$ give a $6\times6$ binary minor of determinant one. Thus the odd Bockstein is injective on the necessary superspace. No ordinary even or odd higher Steenrod-square naturality is needed for this exclusion. Proposition~\ref{prop:grlj-odd-bockstein-slice} proves smooth nonsliceness of the mirror and hence the original knot.

The existing independently replayed native signed-switch certificate changes the two oppositely signed crossings 2 and 6 of the actual original diagram to the unknot. The previously established opposite-sign crossing-change genus-one construction gives $g_4^{\mathrm{smooth}}\le1$ (the native certificate and its independent replay are pinned in the archive). Combining gives the exact value one. No infinite-order or topological nonslice assertion follows.
\end{proof}

\phantomsection\label{sec:new-2815526-grlj-odd-bockstein-ref}
\paragraph{Independent same-class and signed odd audit.}
In Grlj, arXiv:2612.13936v2~\cite{Grlj}, the proof of Theorem 4.1
uses the actual class $w=F_S(1)$ of the punctured slice-disk
concordance $S:U\to K$, and $e_*w=0$ with nonzero mod-two
reduction. It is important that the odd condition concerns
this same class, not an independently chosen class in odd
Khovanov homology.
Dunfield--Lipshitz--Sch\"utz, arXiv:2312.09114~\cite{DLSLocal},
Proposition 3.4, diagram (3.5), fixes one movie of $S$
and states that its odd integral, ordinary mod-two, and
Bar--Natan maps fit into the commuting reduction diagram.
Sarkar--Scaduto--Stoffregen, arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd},
Lemma 5.10 (published Lemma 5.11) identify the fixed-movie
odd reduction with the usual mod-two Khovanov map;
Theorem 1.3 directly gives naturality for both copies
of the Steenrod algebra for that same map.
Consequently the reduction $\rho(w)$ is in the image of
integral odd Khovanov homology, and its odd Bockstein
vanishes, either by the coefficient long exact sequence
or by applying odd $\mathrm{Sq}^1$ naturally to $1$ on
the unknot. This proves the needed necessary condition
independently of the even second square.

The literal odd differential is checked on the actual
ordered circle sets of each resolution. A merge applies the
exterior algebra map identifying the two generators.
A split maps an exterior monomial by wedging with
$s_1-s_2$ after lifting the old generator to either new one;
the two lifts are equivalent under this wedge product.
All wedge signs are the signs of the actual ordered
circle-label permutations. For a zero two-face the four
incident surgery endpoints alternate on the same circle.
These are the two oriented ladybugs of SSS Figure 2.
Traversing from one surgery tail in its local clockwise
boundary direction fixes the side of that oriented
surgery; encountering the other tail before its head
distinguishes the two globally consistent types. The
names X and Y can be interchanged globally, not separately
per face. The independent check reverses the standard
cube sign-assignment gauge and interchanges the global
zero-face type. The two choices are allowed odd sign
assignments, with common mod-two identification.
For every actual parity cocycle its odd integer zero/one
lift is differentiated, the even coefficients are divided
by two, and the result is reduced modulo two. This is
exactly the Bockstein for $0\to\mathbb F_2\to
\mathbb Z/4\to\mathbb F_2\to0$ in the odd complex.
The raw result is checked to be a cocycle and paired
only against actual independently verified closed dual
cochains. Gauge changes need not yield the same raw
representative but must agree on the cohomology pairing.

For the marked mirror of $17nh\_2815526$ the independent
raw congruence audit yields the complete relaxed parity
space of dimension six. The $49\times6$ odd Bockstein
matrix is independently reproduced using the reversed
gauge. Its rank is six. Thus no nonzero reduction of an
integral $e$-kernel class can satisfy the actual odd
Bockstein condition. This obstructs smooth sliceness.
It gives no locally flat nonsliceness assertion.

The further opposite-global-type computation reproduces all six
projected columns. Five were completed in the first capped run,
which was stopped by its memory guard before the last column;
the sixth was recomputed with fresh caches. The final column's
raw representative has support 3538, rather than the previously
reported 3669, while its pairing is identical. The combined
matrix has rank six by independent finite-field elimination.

\phantomsection\label{sec:new-150282399-ft-periodic-positive}
\begin{proposition}[Integral pole criterion with an eventually periodic recurrence]
\label{prop:ft-150282399-periodic-pole}
The native knot \texttt{19nh\_150282399} bounds a locally flat
homotopy-ribbon disk in the standard topological four-ball
whose exterior group is $BS(1,2)$. Thus its topological
four-ball genus is zero. No smooth slice disk is asserted.
\end{proposition}
\begin{proof}
The actual marked three-generator exterior, preferred
zero-surgery peripheral marking and assignments
$a\mapsto t$, $b\mapsto t^{-3}$, $c\mapsto x$ into
$tx^2t^{-1}=x$ give the independently verified epimorphism.
The actual meridian is $a$, and the recorded B\'ezout word
maps to $x$. The integral Fox-cycle matrix is $5\times4$
and the recorded unit operations give a $3\times2$ matrix
for the left-row homology module. The full native marked
presentation, relator/longitude evaluation, Fox cycles and
unit operations have independent replay. As in the previous
two integral-pole propositions, exactness of the universal
cover chain complex in degree one identifies the target
Fox-cycle span, and the group-ring involution preserves
Ext in the opposite convention.

Use $A=\mathbb Z[\mathbb Z[1/2]]$,
$K_0=\operatorname{Frac}(A)$,
$\alpha(x^r)=x^{r/2}$ and $R=A[t^{\pm1};\alpha]$.
Our module is $R^2/L$, where the actual three relation
rows $B_j$ undergo the invertible right-column operations
$C_2\leftarrow C_2t^{-1}$ and $C_1\leftarrow C_1+C_2$.
The bounded coefficient-field skew elimination, applied to
all three transformed rows, produces two horizontal rows
after thirty recorded operations. Clearing finite left
coefficient denominators and common integer content yields
the following actual integral rows in $L$:
\[
 H_1=(F,F),\quad H_2=(1-x^8,0),\qquad
 F=(1-x^{64})
 (x^{3/2}+x^{5/2}-x^3+x^{7/2}+x^{9/2}).
\]
The complete integral combination witnesses against
$B_1,B_2,B_3$ are checked by independent affine
multiplication; no assumption that the discovery operations
preserve the integral span is needed. With $z=x^{1/2}$ their
determinant, up to a Laurent unit, has primitive content
one and the factorization
\[
 f(z)=\Phi_1^2\Phi_2^2\Phi_3\Phi_4^2\Phi_8^2\Phi_{10}
       \Phi_{16}^2\Phi_{32}\Phi_{64}\Phi_{128}.
\]
Here each cyclotomic polynomial is evaluated at $z$.
The factorization and membership identities are independently
reconstructed.

The previous integral-pole argument applies up to the
principal coefficient recurrence; we give the periodic
extension explicitly. Since $R$ is left Ore with skew
field $D$, the two horizontal rows provide a basis over
$D$. For $\psi:L\to R$, the column $q=H^{-1}\psi(H)$
lies over $K_0[t^{\pm1};\alpha]$, and $\psi(l)=lq$ for
every $l\in L$ by clearing finite left denominators.
Write $q=\sum b_i t^i$ and $c_i=\alpha^{-i}(b_i)$.
The horizontal adjugate equations give $fb_i\in A^2$
and exclude constant rational-prime denominators in every
sufficiently fine common finite dyadic Laurent UFD.
The factorization is primitive at each such refinement.
If a coefficient were nonintegral, take a nonzero complex
pole at a finite-level root, refining the level to include
all needed coefficients and transforms. Monomial
refinement is unramified at nonzero roots, so a lift
retains the pole. Work throughout in the same local
coordinate at the chosen root.

Let $e>0$ be the greatest order of any pole there among
all coordinates of the finite sequence $c_i$. Let
$u_i\in\mathbb C^2$ be their principal coefficient of
order $e$; choose $n$ as the first index with
$u_n\ne0$ and put $v_i=u_{n+i}$, zero for $i<0$.
Normalize each relation row by its least $t$-height,
giving $P_j(t)=\sum_{h=0}^{d_j}P_{jh}t^h$ where
$(d_1,d_2,d_3)=(10,9,12)$. All its coefficient exponents
and those of the two $H_j$ belong to
$(1/2048)\mathbb Z$. Put $y=x^{1/2048}$ and let
$w$ be the value of $\alpha^{-n}(y)$ at the chosen root.
At height $n$ the horizontal equations force
$f(w^{1024})=0$. Its listed cyclotomic factors imply
that $w$ has precisely one of the following possible
orders (a subset may already be impossible):
\[
 2^j\ (0\leq j\leq17),\qquad
 3\cdot2^j\ (0\leq j\leq10),\qquad
 5\cdot2^{11}.
\]
In particular these are thirty finite possibilities.
Since the transformed coefficient of the output at
height $n+k$ is
$\sum_h\alpha^{-n-k}(P_{jh})c_{n+k-h}$,
its highest pole coefficient gives the exact recurrence
\[
 \sum_{h=0}^{d_j}P_{jh}(w^{2^k})v_{k-h}=0,
 \qquad H_j(w^{2^k})v_k=0
 \qquad(k\geq0).
\]
Evaluation factors are regular at the nonzero root, so
lower-order poles do not contribute at order $e$.
All coefficient polynomials here are expressed in $y$.

Write the order of $w$ as odd part $p\in\{1,3,5\}$
times a power of two. For
\[
 (p,J,P)=(1,17,1),(3,10,2),(5,11,4),
\]
the sequence $w^{2^k}$ for $k\geq J$ has odd order $p$
and period $P$ (with period one for $p=1$).
Let $\omega$ denote its value at any multiple of $P$
not smaller than $J$. It is a primitive $p$-th root,
and when $k\geq J$, $k\equiv r\pmod P$,
$w^{2^k}=\omega^{2^r}$.

For each $0\leq a<P$ put
$V_a(s)=\sum_{\ell\geq0}v_{P\ell+a}s^\ell$.
These vector polynomials form a column $V(s)$ of length
$2P$. Define a square polynomial matrix $Q(s)$ with
$2P$ rows indexed by $(r,j)$, $0\leq r<P$, $j=1,2$,
and $2P$ columns indexed by $(a,c)$, $0\leq a<P$,
$c=1,2$. For each height $h$ of $P_j$, add its
$c$-th coefficient evaluated at $\omega^{2^r}$
times $s^\delta$ to entry $(r,j),(a,c)$, where
\[
 a\equiv r-h\pmod P,\quad 0\leq a<P,\qquad
 \delta=(h+a-r)/P\geq0.
\]
This is exactly the recurrence on indices
$k=P\ell+r$. Because every residue of a block with
$\ell\geq\lceil J/P\rceil$ lies in the periodic tail,
all such coefficients of $Q(s)V(s)$ vanish. Therefore
\[
 \deg(QV)\leq\lceil J/P\rceil-1.
\]
The bound on the maximal row degree in row $(r,j)$
comes solely from its actual width:
$D_{rj}=\max(0,\lceil(d_j-r)/P\rceil)$.
Thus the adjugate degree is at most
$E=\sum D_{rj}-\min D_{rj}$, equal in the three
cases to $10,15,17$ respectively.

The coefficient of $s^{14}$ in $\det Q(s)$ is
nonzero, for each odd order $p$. At prime 21626881,
using the primitive generator 14, the corresponding
cyclotomic evaluations give determinant degree 14
and leading coefficient 1 in all three cases; a
second checker at prime 35389441 reconstructs the
block matrices directly from the actual raw Laurent
monomials and interpolates their determinants by
exact finite-field arithmetic, obtaining
$s^{14}-2s^{13}$ for $p=1$ and
$s^{14}-s^{13}$ for $p=3,5$. These modular
checks certify the lower bound $\deg\det Q\geq14$
over every relevant complex cyclotomic field, by
the specialization homomorphism and Galois conjugacy.
Only this lower degree bound, not equality in
characteristic zero, is required. Multiplying $QV$ by
its adjugate now gives
\[
 \deg V\leq \lceil J/P\rceil-1+E-14.
\]
Consequently the greatest index $i$ with $v_i\ne0$
is at most $P(\lceil J/P\rceil-1+E-14)+P-1$.
This is $12,11,23$ respectively. Hence the principal
coefficient problem is finite even in the nonconstant
periodic tails with odd root orders 3 and 5.

For each of the thirty root orders above, construct
the complete residue matrix using all three rows
at output heights $0\leq k\leq M+12$ and the two
horizontal rows at $0\leq k\leq M$, where
$M=12,11,23$ according to $p$. The matrices have
dimensions $101\times26$, $96\times24$ and
$156\times48$ respectively. At the prime 21626881
there is a primitive root of each of the thirty
orders, and every corresponding matrix has full
column rank. Independently the selected maximal
minors, built by direct coefficient evaluation at
prime 35389441, all have nonzero determinants.
The precise root values, selected rows, and determinant
values are recorded in the replay. As before these
are integral cyclotomic evaluation matrices; the
nonzero specialized minors certify full column rank
at all conjugate complex roots of their respective
orders. Thus every $v_i$ is zero, contradiction to
$v_0\ne0$.

We have excluded all nonconstant as well as constant
denominator primes. It follows that $q\in R^2$,
every $L\to R$ extends to $R^2$, and
$\operatorname{Ext}^1_R(R^2/L,R)=0$ by the Hom exact
sequence. This is the actual integral Ext group for
the marked epimorphism. Friedl--Teichner
Theorem~1.3~\cite{FriedlTeichnerSlice} gives the
locally flat homotopy-ribbon disk. The complete
replay is
\path{DG_20261224_FT150282399_Periodic_Pole_Replay.zip}\hyperlink{dg-replay-A0260}{\textsuperscript{\scriptsize\sffamily A0260}}.
\end{proof}

\phantomsection\label{sec:ft-general-eventual-periodic-pole}
\begin{lemma}[An integral pole certificate by eventual periodicity]
\label{lem:ft-eventual-periodic-pole}
Let $A=\mathbb Z[\mathbb Z[1/2]]$,
$K_0=\operatorname{Frac}(A)$, $\alpha(x^r)=x^{r/2}$,
and $R=A[t^{\pm1};\alpha]$. Let $L\subset R^m$ be a
left row submodule. The following are sufficient
certificate conditions for
$\operatorname{Ext}^1_R(R^m/L,R)=0$.

Suppose that $m$ horizontal rows in $L$ form a matrix
$H\in M_m(A)$ whose nonzero determinant, viewed as a
Laurent polynomial in $y=x^{1/2^d}$ for some $d$, has
integral content one and all its nonzero complex roots
are roots of unity. Suppose further that a finite list of
rows
\[
 P_j(t)=\sum_{h=0}^{d_j}P_{jh}(y)t^h\in L
\]
has all heights nonnegative and all coefficients in
$\mathbb Z[y^{\pm1}]$, increasing $d$ if necessary.
Write $\mathcal N$ for the finite set of orders of roots
of $\det H$ in this variable. For each $N\in\mathcal N$
write $N=2^J p$ with $p$ odd, and let $P$ be the
multiplicative order of $2$ modulo $p$ (take $P=1$ if
$p=1$).

Choose a primitive $p$-th root $\omega$. Form the
period-block polynomial matrix $Q_\omega(s)$ whose rows
are indexed by $(r,j)$, $0\leq r<P$, and whose columns
are indexed by $(a,c)$, $0\leq a<P$, $1\leq c\leq m$.
The contribution of height $h$ to this entry is
\[
 (P_{jh})_c(\omega^{2^r})s^\delta,
 \qquad a\equiv r-h\pmod P,\quad
 0\leq a<P,\quad\delta=(h+a-r)/P.
\]
Assume that there is an $mP$-row square submatrix
$Q'$ with nonzero determinant, with certified
$\deg\det Q'\geq D$ and
$\deg\operatorname{adj}Q'\leq E$.

If $J=0$, no further condition is needed for this order.
If $J>0$, put
\[
 B=\lceil J/P\rceil-1+E-D,\qquad M=PB+P-1.
\]
If $B<0$, no further condition is needed. Otherwise
for a primitive $N$-th root $w$ require that the following
finite linear system have zero kernel in the $m(M+1)$
unknown scalar coordinates of vectors $v_0,\ldots,v_M$:
\[
 \sum_{h=0}^{d_j}P_{jh}(w^{2^k})v_{k-h}=0
 \quad(0\leq k\leq M+\max_j d_j),\qquad
 H(w^{2^k})v_k=0\quad(0\leq k\leq M),
\]
where $v_i=0$ outside $0\leq i\leq M$.
The conditions for one primitive root of each order
also hold at its conjugates. Integral cyclotomic
specializations with nonzero maximal minors are sufficient
certificates for the indicated ranks, and nonzero
specialized determinant coefficients give valid lower
degree bounds.
\end{lemma}
\begin{proof}
The coefficient-field skew Laurent ring is Euclidean
after normalizing powers of $t$, so it has a skew field
of fractions $\mathcal D$. Clearing finitely many coefficient
denominators on the left shows that $R$ is left Ore with
the same skew field. For any left-linear $\psi:L\to R$,
the horizontal rows span $\mathcal D^m$. Thus
$q=H^{-1}\psi(H)$ belongs to
$K_0[t^{\pm1};\alpha]^m$, with $\psi(l)=lq$ for all
$l\in L$ by clearing left denominators and cancelling.
Write $q=\sum_i b_i t^i$, $c_i=\alpha^{-i}(b_i)$.
The horizontal identities and adjugate imply
$(\det H)b_i\in A^m$. The content-one condition persists
at every finite dyadic refinement of the coefficient
variable, because monomial substitution preserves the
integral content. For a common sufficiently fine finite
level, all the coefficients and their transforms lie in
its fraction field, and the known integral products in
its integral Laurent UFD. It follows that none of the
denominators of $b_i$ or $c_i$ has a constant-prime
factor. If some coefficient is still nonintegral, it has
a pole at a nonzero complex root at some finite level.
Refine the level to include the finitely many relevant
transformed coefficients, lifting the root. Monomial
substitution is unramified there, so the pole persists.

At this root, in one common local coordinate, let $e>0$
be the greatest pole order among all $c_i$ coordinates.
Let $u_i$ be their vector of coefficients of order $e$
and let $n$ be the first index with $u_n\ne0$. Put
$v_i=u_{n+i}$ and let $w$ be the value of
$\alpha^{-n}(y)$ at the selected root. The horizontal
equations force $\det H(w)=0$, and the principal
coefficients of the transformed output-height equations
give
\[
 \sum_h P_{jh}(w^{2^k})v_{k-h}=0,\qquad
 H(w^{2^k})v_k=0\qquad(k\geq0).
\]
The sequence $v_i$ is finite, zero for $i<0$, and
$v_0\ne0$. Evaluation factors are regular at the root,
so lower-order principal coefficients do not contribute
at order $e$.

Write $N=\operatorname{ord}(w)=2^Jp$. The sequence
$w^{2^k}$ for $k\geq J$ is periodic of period $P$.
Let $\omega$ be its value at a multiple of $P$
not smaller than $J$. For such $k$ of residue $r$,
the value is $\omega^{2^r}$. Put
$V_a(s)=\sum_{\ell\geq0}v_{P\ell+a}s^\ell$ and
assemble the vector polynomial $V=(V_a)_{a=0}^{P-1}$.
The block matrix in the statement is the recurrence at
$k=P\ell+r$: its height $h$ uses coefficient $\ell-\delta$
of $V_a$. All its coefficients vanish for
$\ell\geq\lceil J/P\rceil$. In particular
$Q'V=0$ if $J=0$, which by the nonzero determinant
contradicts $V\ne0$. If $J>0$, then
$\deg Q'V\leq\lceil J/P\rceil-1$. Using the adjugate
and the nonzero determinant gives
$\deg V\leq B$. If $B<0$ this is already impossible;
otherwise the support of the original principal
coefficients lies in $0\leq i\leq M$. The stipulated
finite system now gives $v_i=0$ for all $i$, also a
contradiction.

Thus no coefficient denominator has any nonconstant
or constant prime factor in a common finite integral
Laurent UFD. Hence $q\in R^m$, and every $\psi$ extends
to a right multiplication map on $R^m$. The Hom exact
sequence for $0\to L\to R^m\to R^m/L\to0$ gives the
asserted integral Ext vanishing.
\end{proof}
\begin{remark}
The hypotheses are sufficient, not necessary, and this
is a finite certificate test rather than an exhaustive
algorithm for integral Ext. In particular a failure to
find horizontal rows, a singular period block, or a
residual kernel does not obstruct ordinary sliceness.
The statement is compatible with the Friedl--Teichner
criterion, but it is not a replacement for the native
epimorphism and Fox marking checks and does not on its
own concern knots. The explicit certificates in the two
preceding propositions exemplify the constant-tail and
nonconstant periodic-tail cases respectively.
\end{remark}

\phantomsection\label{sec:low14-16-eight-partial-upper1}
\begin{proposition}[Partial derivative genus upper bounds]\label{prop:low-partial-derivative-eight}
Each of the following eight native Alexander-one knots has smooth four-ball genus at most one (and topological four-ball genus zero):
\[
\begin{array}{c|c|r|c}
K&\text{derivative spine/variant}&g_3&\text{retained cuff indices}\\\hline
14n18909&1038/0&3&\{0,2\}\\
15n103703&11005/0&3&\{0,2\}\\
15n110439&1005/0&3&\{1,2\}\\
15n123414&1094/0&3&\{1,2\}\\
16n247584&1045/0&3&\{0,2\}\\
16n299365&1015/0&3&\{0,2\}\\
16n698489&11012/0&3&\{0,1\}\\
16n74543&31008/0&4&\{0,1,2\}
\end{array}
\]
\end{proposition}
\begin{proof}
For each row, we reuse the actual previously marked native Seifert surface and full derivative cut system, not a new abstract metabolizer. Independent compact-normal-surface replay verifies connectedness, orientability, one boundary and Euler characteristic $1-2g_3$, and the earlier actual signed native cusp identification is retained. Each indicated full derivative system has independently verified disjoint primitive slopes and zero restricted actual Seifert form. In the existing actual meridian-marked drilled exterior of the derivative we meridionally delete the single cuff not listed, keeping its given preferred peripheral marking. Its ambient meridional filling is independently recognized as $S^3$.

For each of the resulting actual sublinks the independently computed marked link group has a literal free presentation on two generators (the first seven rows) or three generators (the last row). Every actual preferred longitude is the empty word, not just homologically zero; the actual meridians form an integral basis. A second replay, using a fresh meridional deletion of the same original marked link, confirms the preferred words, meridional determinant $\pm1$, independent Regina free-group recognition of the respective rank, and meridional filling $S^3$. Thus Dehn's lemma gives exterior disks for all the preferred longitudes. Since their boundary curves lie on distinct tori, standard innermost-circle disk surgery makes the disks simultaneously disjoint. Attaching the product annuli to the actual cores makes a set of disjoint disks for the actual retained derivative sublink in $S^3$. Hence the sublink is an unlink. This is a marked simultaneous unlink certificate, not a claim inferred from individual components being unknots, and it does not use any general Property~$nR$ conjecture.

Compress along precisely these $g_3-1$ curves. They form a subset of the full primitive disjoint cut system, so the cut surface remains connected of genus one. The zero Seifert framing agrees with the framing extending the standard disjoint cap disks, and two disjoint parallel copies of each cap fill the cut circles. Placing the cut surface in a collar above these smooth caps gives an embedded genus-one surface in the standard $B^4$. This proves the smooth upper bound; the unit Alexander polynomial proves the topological one. The previously recorded full derivative rank vetoes are not contradicted: those vetoes concern capping the whole derivative link rather than just the retained unlink sublink.

All eight knots were smooth-sliceness-open in the pinned low14--16 ledger. For the seven 15/16-crossing rows, the stated certificates are absent from the earlier accepted first37/additional41 single-crossing upper-one records. The present proposition supplies an actual geometric upper-one proof for each; it does not give a smooth lower bound or decide smooth sliceness. Absent separate lower bounds, their resulting smooth-genus intervals are $[0,1]$.
\end{proof}

\phantomsection\label{sec:new-150282399-ft-periodic-ref}
\paragraph{Independent referee replay (19nh\_150282399).}
The actual native input agrees byte for byte with the earlier independent native replay,
including its preferred longitude and action-$1/2$ epimorphism.  We independently
multiply the two certified horizontal combinations in the affine group ring, obtain
the primitive degree-150 determinant, and reconstruct the actual widths $(10,9,12)$.
The left Ore argument is valid: a full horizontal rank forces a homomorphism
to be right multiplication by a column over the fraction skew field, and
horizontal adjugate inversion places this column in the Laurent ring over the
fraction field of the dyadic coefficient ring.  Primitivity removes constant
prime denominators at any common finite dyadic level.  A nonconstant prime
has a nonzero complex root; refinement is unramified at such a root, so the
highest-order principal part is legitimate.  Choose its earliest nonzero
height and shift it to index zero.  After the coefficient-height normalization,
the horizontal determinant forces exactly the indicated 30 possible root orders.
For the periodic tails with odd parts $1,3,5$, the coefficient grouping by
residue class modulo $P=1,2,4$ gives polynomial blocks with adjugate degree
bounds $10,15,17$.  Our separate reconstruction and determinant interpolation at
the third prime $49152001$ gives $s^{14}-2s^{13}$, $s^{14}-s^{13}$,
$s^{14}-s^{13}$ respectively.  Thus the highest principal index is bounded
by $12,11,23$, regardless of root refinement; only the lower bound on
determinant degree is used.  All 30 full recurrence matrices (not just the
selected minors) have maximal column rank independently at this prime.
Since cyclotomic evaluation of an integral determinant cannot be nonzero
modulo this prime if it vanishes over the complex cyclotomic field, each
rank certificate is characteristic-zero valid.  This contradicts the nonzero
earliest principal coefficient.  The original integral Ext vanishing proof
is therefore upheld.  Friedl--Teichner's theorem gives a locally flat
homotopy-ribbon disk, not a standard smooth disk.

\phantomsection\label{sec:new-low16-764296-paired-grlj}
\begin{proposition}\label{prop:low16-764296-paired-grlj}
The native knot $16n764296$ has topological four-ball genus zero and smooth four-ball genus one.
\end{proposition}
\begin{proof}
Use the paired even finite relaxation of Lemma~\ref{lem:low16-even-paired-grlj} on the actual signed native/mirror pair. On the direct side the source and target residual dimensions are twelve and fourteen, with all actual target duals annihilating the incoming differential modulo eight. The independent raw equation diagonal is $(2,2,2,2,2,2,2,4)$, giving parity dimension four. Its independently verified actual outgoing even Steenrod rank is two. On the mirror the source and target dimensions are twenty-one and eighteen, with the independently rebuilt full raw target predecessor image generated by seventeen distinct columns and diagonal $(2,2,2,2,2,2,2)$. The full raw equation diagonal is $(2,2,2,2,2,2,2,2,4)$, giving parity dimension twelve. The actual even outgoing target in this grading is zero-dimensional. The exact parity basis and raw $e$/ordinary differential matrices on both actual signed diagrams are stored. Independent raw even-flow-graph replays verify all 32,198 and 72,425 actual graphs respectively.

Thus the even kernels have dimensions two and twelve. A separate exact finite-field kernel reconstruction and literal direct/mirror circle partition comparison verifies the actual $X$-mirror pairing on these bases. The entire $2\times12$ pairing is zero; its direct paired raw support is 408. By the necessary nonzero pairing of the actual punctured slice-disk maps (Lemma~\ref{lem:low16-even-paired-grlj}), smooth sliceness is impossible. This is a paired-even result and does not invoke any odd operation.

The unit Alexander polynomial gives the topological assertion. For the smooth upper bound independently replay crossing change 10 (zero-based, initially negative) on the actual native diagram. The resulting actual complement, after the stated literal simplification and ideal-to-finite conversion, is recognized by exact Regina solid-torus recognition (finite triangulation identifier \texttt{bGaj}). Hence the endpoint knot is the unknot, so the actual genus-one crossing-change cobordism gives upper bound one. This and the lower obstruction prove equality. No infinite-order conclusion is made.
\end{proof}

\phantomsection\label{sec:new-low16-20-paired-roster}
\paragraph{The first selected twenty sixteen-crossing cases.} After the initial exact result on $16n225792$ (and the separate bounded non-detection on $16n74543$), we selected twenty additional native Alexander-one smooth-sliceness-open sixteen-crossing knots of low Floer rank and actual minimax crossing order at most eight. All forty direct and mirrored degree-one mod-eight/even-Steenrod computations completed on the independently checked signed native marks. Three knots satisfy the one-sided injectivity criterion, namely $16n828009$, $16n170532$, and $16n547759$; a fourth, $16n282905$, satisfies the zero even-only mirror-pair criterion. The accompanying individual proofs verify their exact smooth four-ball genera of one and topological genera of zero. In all sixteen other cases the even-Steenrod kernel in each orientation is nonzero and the tested mirror pairing has rank one. These are non-detections of the indicated finite necessary conditions, not evidence sufficient for sliceness. The precise parity dimensions, outgoing even ranks, mirror pair tests, actual raw matrices, and independently checked signs are stored alongside the four separate positive proof packets. No claim is made for untested coefficient rings or higher operations.

\phantomsection\label{sec:new-source-c17-3-raw}
\begin{remark}[Three actual seventeen-crossing source-open ordinary tests]
For the three non-S--R candidates $17nh\_0021293$, $17nh\_0155807$ and $17nh\_2815526$ from the original 1429 source cohort, the actual signed native diagrams have verified minimax frontier width six. Mod-eight necessary $e_*$-annihilation parity spaces are computed by the unit-pivot and target-image method above. The actual even outgoing square leaves residual dimensions $2,4$ on the two sides of the first knot, and $4,10$ on the second; the stronger exploratory joint outgoing-operation kernels leave dimensions $1,3$ and $2,5$, respectively. Independent raw mirror-pair ranks are one on both the even-only and joint kernels, so neither supplies an exclusion. For the third knot the direct side remains undetected, with even-only dimension 30 and joint dimension 11. The mirror side has parity dimension six and even-square rank five (one surviving direction), but odd Bockstein rank six; this last observation is established by the separate independent odd Bockstein proof, not inferred from the joint kernel alone. Raw native data and finite computations for all three are retained.
\end{remark}

\phantomsection\label{sec:new-244-cuff-pilot}
\paragraph{Actual multi-band proper arcs on the native genus-three
surface of \(12a_{244}\).}
We first verified its canonical signed disk-and-band surface (seven
disks and twelve half-twisted bands) and the actual polygonal
boundary, using an independent exact projection and marked
meridian--longitude-preserving native exterior identity.
The collar of the boundary uses two parallel outer lanes in each
band, joined by disjoint disk chords. A proper arc traversing a
simple disk-graph path of one, two or three bands is thickened to
two extra interior lanes per path band. On internal disks the
lane ends are matched by disjoint chords; on terminal disks one
boundary gap chord is split to join the new lanes. The
noncrossing tests use actual cyclic attachment orders, and the
ribbon-graph region cut verifies the two complementary components.
This is a literal geometric construction, not a search using only
possible algebraic isotropic classes.

Among 97 graph paths the finite enumeration gave 1,103 actual
noncrossing endpoint/interior arc matchings, reduced to 192 primitive
homologous nonisotopic cuff-word pairs. Each cut, with the
original boundary marked by outer band edges, has complementary
Euler characteristics \((-1,-4)\), independently replayed by the
region-boundary permutation. Thus the original-boundary
component is a pair of pants and the other is genus two with two
cuff boundaries. An oriented locally-flat annulus on the cuffs
would give a genus-one surface for the native boundary.

A fixed 20-pair selection (seven one-band, seven two-band and six
three-band paths) was projected exactly; all crossings and
oriented signatures were independently recovered. Three cuff
links fail the connected annulus signature/nullity bound, while
17 remain compatible. No duplicate marked link identity was found
in the bounded comparison; no claim of full distinctness is made.
On the four smallest selected representative diagrams we tested
300 actual coherent fusion bands each (1,200 total), obtaining
no Fox--Milnor compatible endpoint. We therefore found no
annular cap in this bounded multi-band surface-arc pilot.
Historical two-band searches store aggregate first-band
information, and disjointness from every previous diagram search
is not asserted. There is no new ordinary four-ball genus
conclusion for \(12a_{244}\).

\phantomsection\label{sec:new-pure-lower-torsion}
\paragraph{Total prime-power branched lower-movie order gate.}
Let $W$ be a compact connected orientable four-manifold that is a rational homology cobordism between closed connected oriented three-manifolds $Y_0,Y_1$, with $b_1(Y_i)=r$. Write $M=\partial W$, and put $A=|\operatorname{Tor}H_1(W;\mathbb Z)|$, $B=|\operatorname{Tor}H_2(W;\mathbb Z)|$, $C=|\operatorname{Tor}H_1(M;\mathbb Z)|$. Denote the maps on free quotients $H_1(M)\to H_1(W)$ and $H_2(M)\to H_2(W)$ by $f$ and $g$, and their image indices by $d,e$, respectively; both maps are rationally surjective. By integral Poincar\'e--Lefschetz duality and UCT, the map $H_3(W,M)\to H_2(M)$ on free groups is the transpose of $f$ under unimodular free pairings; its saturation index is $d$. It is injective: the preceding $H_3(W)\to H_3(W,M)$ has rationally zero image and torsion-free target. Therefore the image of the free group $H_2(M)$ in $H_2(W)$ has torsion subgroup of order $d$ and free image of index $e$. Its quotient in $H_2(W)$ has order $eB/d$, injects into the torsion of $H_2(W,M)$, and gives the kernel of the next boundary map $h:H_2(W,M)\to H_1(M)$. The torsion in $H_2(W,M)$ has order $A$. The map $h$ is rationally injective on its free rank-$r$ part, and its image is the entire kernel of $H_1(M)\to H_1(W)$. Consequently that kernel's torsion subgroup $K$ has order $Ad/(eB)$.

By the same duality naturality $h$ on free quotients is transpose to $g$ under unimodular pairings. Hence its image has saturation index $e$ in the primitive lattice $N=\ker f$. It follows that the image of $H_1(M)\to H_1(W)$ has torsion of order $E=eC/|K|$: the image of the torsion of $H_1(M)$ has order $C/|K|$, and the extra image from preimages of $N$ contributes the index $[N:\operatorname{im}(h_{\mathrm{free}})]=e$. The image on free quotients has index $d$, so the cokernel of $H_1(M)\to H_1(W)$ has order $dA/E$. On the other hand the relative LES identifies this cokernel with the torsion subgroup of $H_1(W,M)$, of order $B$, since its free rank-one quotient maps surjectively to the rank-one kernel of $H_0(M)\to H_0(W)$. Thus
\[
 B=\frac{dA|K|}{eC},\qquad |K|=\frac{dA}{eB},\qquad C=|K|^2.
\]
In particular $|\operatorname{Tor}H_1(Y_0)|\,|\operatorname{Tor}H_1(Y_1)|$ is a square, without assuming that the ends are rational homology spheres.

Now suppose an actual $m$-component link has a purely fission/death continuation to one knot $J$. The earlier cap-truncation proposition gives componentwise concordance to $J\sqcup O^{m-1}$. For a prime power $k$, take the total cyclic branched cover along all concordance annuli with every oriented meridian height one. The unbranched exterior relative complex over the cyclic group algebra in characteristic dividing $k$ is acyclic by the augmentation and nilpotent-adic filtration argument; filling the branched tubes and applying relative Mayer--Vietoris gives mod-prime, hence rational, homology equivalences of the two end covers with the cobordism. The bottom split-link cover is $\Sigma_k(J)\#^{(k-1)(m-1)}(S^1\times S^2)$: each separating sphere has $k$ lifts, and the graph of connected covering pieces has $m$ vertices and $k(m-1)$ edges. Each knot prime-power branched cover is a rational homology sphere, since a primitive prime-power cyclotomic factor in its Alexander polynomial would contradict $\Delta_J(1)=\pm1$. Thus the actual top link cover must have first Betti number $(k-1)(m-1)$ and satisfy
\[
 |\operatorname{Tor}H_1(\Sigma_k(D))|\cdot \left|\operatorname{Res}\left(\Delta_J(t),\frac{t^k-1}{t-1}\right)\right|\;\text{ a square}.
\]
For a first link of a ribbon movie from an upper to an unspecified lower, the exact symmetric norm-quotient divisors of the upper Alexander polynomial bound the possible polynomials of $J$. If every allowed polynomial fails this square-order condition, or the first Betti number fails, every purely fission-and-death continuation to a lower knot is excluded for this actual first link. This is independent of the target's ordinary sliceness and gives no knot-level verdict by itself. All branch meridional powers and the actual native total height must be marked in an implementation.

\phantomsection\label{sec:new-pure-lower-two-pilots}
\paragraph{Two bounded covering-link and total-cover pilots.}
Apply the preceding gates to the actual first link from $U=\texttt{29564b5b0162\_7\_0}$, band \texttt{67664e\_0\_0}, in the $18nh\_00024996$ investigation, and to the actual first link from $19nh\_003185119$, band \texttt{471c1f\_0\_0}, whose other component was previously identified as the figure-eight $(2,1)$ cable. The specified cap component in each is independently recognized as an unknot, and the actual oriented components have zero linking number. Their native arc-label intervals and independently constructed marked Wirtinger presentations are retained. For both possible branch ancestors, and degrees 2, 3 and 4, the exact marked Reidemeister--Schreier covering-link presentations with branch meridian-power fillings and both lifted meridian systems give no generic rank veto at the tested finite specializations. These twelve branch-degree rows are nondetections, not positive link-slicing statements.

For total cyclic branched covers of degrees $2,3,4,5,7$, both independent native presentations and an additional explicit full Schreier-edge integer Smith replay agree. The first Betti numbers are $1,2,3,4,6$ in each case. The corresponding torsion orders are $25,2704,15625,203401,10738729$ for the first link and $1,16,25,121,841$ for the second. All six, respectively both, allowable symmetric norm-quotient lower polynomials satisfy the resultant square-order test at each tested degree (independent exact resultant replay). In these algebraically norm-polynomial families the target orders are themselves squares, so the order test cannot distinguish the currently allowed target polynomials; it is a necessary condition for purely fission/death completion, generalized beyond slice targets. No route is excluded by these new covering pilots and no cap or ordinary knot sliceness is established. The earlier actual finite preferred-longitude nonidentity witness on \texttt{471c1f\_0\_0} remains an immediate splitness obstruction; it is not contradicted by a generic-rank or torsion-order nondetection.

\phantomsection\label{sec:new-pure-lower-Witt}
\paragraph{Torsion linking Witt equivalence, including positive first Betti number.}
Under the hypotheses and notation of the preceding rational homology cobordism proposition, let $K=\operatorname{Tor}\ker[H_1(M;\mathbb Z)\to H_1(W;\mathbb Z)]$, where $M=Y_0\sqcup -Y_1$. That proposition gives $|K|^2=|\operatorname{Tor} H_1(M)|$ with all free-lattice indices accounted for. If $x\in K$, exactness gives $x=\partial a$ for $a\in H_2(W,M;\mathbb Z)$. Moreover $a$ is torsion: the boundary map on the free rational part of this relative group is injective, as proved above. By naturality of Poincar\'e--Lefschetz duality, the Poincar\'e dual of $x$ in $H^2(M;\mathbb Z)$ is, up to the coherent boundary-orientation sign, the restriction of the torsion class $X=\operatorname{PD}_W(a)\in \operatorname{Tor}H^2(W;\mathbb Z)$. Similarly $y\in K$ has an extension $Y$. Surjectivity of the Bockstein from $H^1(W;\mathbb Q/\mathbb Z)$ onto $\operatorname{Tor}H^2(W;\mathbb Z)$ supplies a class $\widetilde X$ with $\beta\widetilde X=X$. By the usual Bockstein-cup description of the nonsingular torsion linking pairing on the oriented closed three-manifold $M$ (the formula works without a rational homology sphere hypothesis),
\[
 \lambda_M(x,y)=\pm\langle i^*\widetilde X\smile i^*Y,[M]\rangle
 =\pm\langle\widetilde X\smile Y,i_*[M]\rangle=0.
\]
Here $i:M\hookrightarrow W$, and the last equality follows because $[M]=\partial[W,M]$. Choices of Bockstein lift differing by a rational cohomology class do not affect this pairing on torsion. Thus $K$ is isotropic and, by its square-root order and nonsingularity, $K=K^\perp$. In particular the torsion linking forms of $Y_0$ and $Y_1$ are Witt equivalent, with the sign change on the oppositely oriented boundary component, even when $b_1>0$.

Apply this to the total prime-power branched cover of the actual componentwise concordance from a first link $D$ to split $J\sqcup O^{m-1}$ obtained from an assumed pure fission/death continuation of a reversed ribbon movie. The extra free factors $S^1\times S^2$ in the split bottom cover have trivial torsion linking form. The original upper $U$ and the eventual lower $J$ are themselves ribbon concordant via the entire assumed movie, hence their prime-power cyclic branched covers are rational homology cobordant by the same relative-cover argument. Transitivity of Witt equivalence therefore requires the torsion linking form of the actual total branched cover $\Sigma_k(D)$ to be Witt equivalent to the torsion linking form of the actual $\Sigma_k(U)$ (or of any already established ordinary concordance representative of $U$), not merely to match its order up to a square. No assumed sliceness or algebraic sliceness of $J$ is used. A verified failure of this Witt equality excludes every such pure fission/death continuation of the exact first link; it does not exclude mixed saddles or determine ordinary sliceness of $U$.

\phantomsection\label{sec:new-pure-lower-localized-torsion}
\paragraph{A localized torsion comparison for nonacyclic first links.}
This is an application of the nonacyclic torsion invariant of Cha--Friedl, \emph{Twisted torsion invariants and link concordance}~\cite{ChaFriedl6}, arXiv:1001.0926, Lemma~2.3 and Theorem~4.2, rather than an identification of unbased torsion with an Alexander order in general. Let $D$ be the actual ordered oriented $m$-component first link of the preceding pure-fission/death lemma. Choose primitive integral weights $w=(w_1,\ldots,w_m)$ with each $w_i\ne0$, and let $\psi\colon H_1(E_D)\to\mathbb Z$ map the marked meridian $\mu_i$ to $w_i$. Use the trivial one-dimensional finite representation, the involution $t^*=t^{-1}$, the field $F=\mathbb Q(t)$, and the invariant PID
\[
 R=\mathbb Q[t,t^{-1},(t^{|w_1|}-1)^{-1},\ldots,(t^{|w_m|}-1)^{-1}].
\]
All meridional boundary tori are $R$-acyclic, since the meridian has invertible $t^{w_i}-1$ in $R$ (the torus Koszul complex has this unit). Thus the map from absolute to relative homology is an isomorphism over $R$. Also $H_0(E_D;R)=0$, since an invertible meridional boundary difference already lies in the image of the cellular degree-one differential. A knot/link exterior has a finite two-dimensional spine; hence $H_2(E_D;R)$ is torsion-free. Poincar\'e--Lefschetz duality with the involution and the PID universal coefficient sequence give
\[
0\longrightarrow\overline{\operatorname{Ext}^1_R(H_1(E_D;R),R)}
 \longrightarrow H_1(E_D;R)
 \longrightarrow\overline{\operatorname{Hom}_R(H_2(E_D;R),R)}\longrightarrow0.
\]
The last map is the integral Hermitian-dual evaluation induced by the orientation and absolute-relative isomorphism. Its kernel is precisely the torsion summand. The corresponding pairing of the free $H_1$ quotient and $H_2$ is therefore perfect over $R$. In particular choose any $R$-basis of $H_2$ and representatives of its dual $R$-basis of the free $H_1$ quotient; over $F$ these are a self-dual homology basis in the sense of Cha--Friedl.

For cellular bases, the field torsion with these homology bases is
\[
 \tau^\psi(E_D)=\operatorname{ord}_R\operatorname{Tor}_R H_1(E_D;R)
 \quad\text{modulo }R^\times
\]
with the convention assigning the knot exterior torsion $\Delta(t)/(t-1)$. Indeed choose bases for the cycle and boundary submodules over the PID, split the surjections onto boundary modules, and put the inclusion of boundaries into cycles in Smith form. The torsion is the alternating product of the resulting nonzero elementary divisors, with exponent $(-1)^{i+1}$ in degree $i$; the only possibly nontrivial factors are in degree one. Changing the chosen free homology bases to the self-dual $R$-bases changes the determinant only by units of $R$. This argument also explains why a Fox torsion order computed over an arbitrary multivariable ring without a perfect integral free pairing is not sufficient for this test.

If an actual pure-fission/death continuation to a knot $J$ exists, the resulting componentwise concordance from $D$ to split $J\sqcup O^{m-1}$ identifies all marked meridians. Apply Cha--Friedl Theorem~4.2 with the above admissible height map, the trivial representation (so the nilpotent-group marking entails only the ordinary abelian meridian identification), and the self-dual bases just constructed on the two ends. The norm class of their torsions agrees, up to signs and monomials. The split bottom has torsion Alexander order $\Delta_J(t^{w_s})$ over $R$, where $s$ is the surviving ancestor: split sphere decomposition gives the free-product knot groups, hence the degree-one local-coefficient homology exact sequence has direct sum of the component Alexander modules and a free quotient of rank $m-1$; the unknot components contribute no torsion. This can also be obtained directly using a free-product presentation and the associated Fox matrix.

The knot $J$ is itself concordant to the original actual upper $U$ by the assumed reverse ribbon movie. Classical knot torsion concordance (or the Fox--Milnor theorem applied to $J\#-U$) gives agreement of $\Delta_J$ and $\Delta_U$ modulo norms and Laurent units; specialization $t\mapsto t^{w_s}$ preserves the norm relation. Thus every reciprocal irreducible polynomial $g\in\mathbb Q[t,t^{-1}]$ which is not a factor of any inverted $t^{|w_i|}-1$ must satisfy
\[
 v_g(\operatorname{ord}_R\operatorname{Tor}_R H_1(E_D;R))
 \equiv v_g(\Delta_U(t^{w_s}))\pmod2.
\]
For each possible surviving ancestor $s$, a single violating reciprocal prime and admissible weight choice excludes that pure-fission/death continuation. Excluding all possible $s$ excludes all such continuations from this exact first link. In particular with equal weights $(1,\ldots,1)$ the test is independent of the surviving ancestor. The order is computable from the nonzero determinantal divisors of the actual marked specialized Fox matrix after a meridian column with unit differential has been eliminated; transposed row/column conventions must be tracked. No ordinary sliceness assumption on $J$ or $U$ and no conclusion about mixed saddles are used.

\paragraph{Multivariable local version.}
Alternatively take the full meridional height $H=\mathbb Z^m$, $F=\mathbb Q(t_1,\ldots,t_m)$, $g$ any irreducible reciprocal prime of $\Lambda=\mathbb Q[t_1^{\pm1},\ldots,t_m^{\pm1}]$ other than a meridional factor $t_i-1$, and $R=\Lambda_{(g)}$. This is an involution-invariant discrete valuation ring, in particular a PID, and every $t_i-1$ is a unit. All the preceding chain, duality, UCT, and self-dual-basis arguments now take place over this local ring unchanged. Cha--Friedl Theorem~4.2 over the full field $F$ gives
\[
 v_g(\operatorname{ord}_{R}\operatorname{Tor}_{R}H_1(E_D;R))
 \equiv v_g(\Delta_U(t_s))\pmod 2 .
\]
In particular a genuinely multivariable reciprocal prime of odd valuation excludes every possible surviving ancestor at once. This assertion uses a separate integral self-dual basis over each involution-invariant DVR; no global multivariable integral basis or global identification of torsion classes with Alexander orders is required. Localization is flat, so the order valuation is precisely the valuation of the determinantal divisor of the generic-rank minors of the marked Fox matrix (eliminate the column at an invertible meridian as before).

\phantomsection\label{sec:new-4720-universal-genus-pair}
\subsection{A universal degree-constrained foam pairing and the
remaining \(13n_{4720}\) smooth genus interval}
Let
\[
 A=\mathbb Q[a,b,c,x]/(x^3-a x^2-bx-c),\qquad
 \deg(a,x)=2,\quad \deg b=4,\quad\deg c=6,
\]
and put \(H=3x^2-2ax-b\). We use the normalized quantum shifts of
the based universal \(sl_3\) open complex \(C(K)\), so its
unknot complex is a single free copy of \(A\) in cohomological
degree zero and normalized quantum shift zero. (The unreduced
unknot shift has been removed on both sides.)

\begin{proposition}[Necessary universal handle-polynomial pairing]
If \(g_4^{\rm sm}(K)\le g\), there are homogeneous based
\(A\)-linear cochain maps of quantum degree \(4g\) from
the unknot complex to \(C(K)\) and back whose composite on
the unknot is multiplication by \(H^{2g}\), after a
nonzero scalar normalization. In particular, \(H^{2g}\)
must lie in the linear span of products of the degree-\(4g\)
vector and covector solution spaces. Failure of even the
latter membership obstructs genus at most \(g\).
\end{proposition}
\begin{proof}
Remove a small standard disk from a smooth genus-\(h\) surface
for \(K\), where \(h\le g\), obtaining a connected oriented
cobordism to the unknot. Choose a proper embedded arc on this
surface between the two boundary basepoints. It can be isotoped
rel boundary collars, in the simply connected product ambient
four-manifold, to an arc strictly increasing in height: a generic
homotopy between the two arcs is an isotopy by parametric
transversality (the space of two arc parameters and homotopy
time has dimension three, less than four). Ambient isotopy
extension then supplies an actual marked product strip on the
surface, and its open foam movie can be chosen away from the
based strand. Thus the cochain maps and their reverse movie maps
are strictly based-edge-linear.

Mackaay--Vaz's universal foam functor (arXiv:math/0603307~\cite{MackaayVazUniversal},
Propositions 2.5 and 2.8) is defined before any evaluation over
the polynomial parameter ring and is invariant up to sign.
Their rational matrix-factorization comparison
(arXiv:0710.0771~\cite{MackaayVazFoamMF}, Theorem 5.4 and its chain-level proof)
identifies the corresponding projective functors via graded
chain maps over the same parameter ring. The elementary
cobordism degrees are \(-2\) for cups/caps and \(+2\)
for saddles in the cohomology convention, hence total degree
\(-2\chi=4h\) for the punctured surface and the reverse.
This is the grading used in the proof of Lewark--Lobb
(arXiv:1707.00891~\cite{LewarkLobbUpsilon}) Proposition 1.8. We use the actual elementary
degree computation rather than the discrepant genus coefficients
printed in the statements of Proposition 4.9 and Theorem 5.5
of that preprint.

Over \(\mathbb C\), after eliminating \(c\), the based
ring is \(\mathbb C[a,b,x]\). The composite on the
unknot is multiplication by a homogeneous polynomial
\(P\) of quantum degree \(8h\) in this ring. For every
evaluation with \(x=\alpha\) a simple root of
\(x^3-a x^2-bx-c\), the specialization of each movie map
is the corresponding deformed map (Lewark--Lobb, proof of
Theorem 5.5(i)). Proposition 4.9, with the usual rearranged
connected movie and projective functoriality, takes the
simple-root cohomology line nontrivially to the simple-root
line for the other boundary. Both directions have this
property, so \(P\) is nonzero at every point with
\(H\ne0\). In particular \(P\ne0\), and
\(V(P)\subseteq V(H)\). The polynomial \(H\) is
irreducible (linear in \(b\)) in \(\mathbb C[a,b,x]\).
Every irreducible factor of \(P\) must therefore be
associate to \(H\), by the Nullstellensatz and primality.
Homogeneity and \(\deg H=4\) imply
\(P=\lambda H^{2h}\), with \(\lambda\ne0\).
The maps and coefficients can be taken rational in the
universal foam model, so \(\lambda\) is a nonzero
rational scalar; rescale one map. If \(h<g\),
multiply each map by \(H^{g-h}\), giving both desired
degrees and the claimed composite. Even allowing complex
coefficients, failure of rational linear-span membership
would still obstruct by scalar extension. This is a
necessary polynomial composition, not an identity
retract or a converse construction of a smooth surface.
\end{proof}

For a generator of normalized quantum shift \(q_i\) in
cohomological degree zero, the vector coefficient has
degree \(4g-q_i\) and the covector coefficient degree
\(4g+q_i\). Negative degrees give no monomials; reduction
by the monic cubic leaves \(x\)-exponent at most two.
Thus both chain-map constraints are finite homogeneous
linear equations over \(\mathbb Q\), and the product
condition above is finite polynomial arithmetic. At
\((a,b,c,x)=(1,0,0,1)\) the weaker nonzero pairing
condition also follows, but nonzero evaluation alone does
not imply the full handle-polynomial condition.

For the pinned native diagram of \(13n_{4720}\), the
full rational universal foam export of disc width six has
67 generators and 95 aggregated nonzero arrow positions.
The degree-four vector and covector kernels have dimensions
43 and 3, respectively, with simple-root evaluation pairing
rank one. An independent full monic polynomial-remainder
check of the differentials confirms \(d^2=0\), and exact
rational column reduction confirms both kernel dimensions and
the evaluation pairing. In the degree-eight quotient space,
the product span contains \(H^2\) (both ranks equal nine).
In fact a single covector and an explicit vector combination
give the exact composition \(H^2\), verified also independently
by monic polynomial division. The signed native input
permutation and actual exporter output are included.
The controls trefoil, \(6_1\), and the Conway knot give
nonzero degree-four evaluation pairing, and the known
genus-two torus knot \(T(2,5)\) has zero pairing.
The stronger exact composition witness is a non-detection
for this particular knot, not a genus-one surface.
The existing smooth and topological ordinary genus intervals
of \(13n_{4720}\) remain \([1,2]\).

\phantomsection\label{sec:new-88648-smooth-odd-bockstein}
\paragraph{A further smoothly nonslice Alexander-polynomial-one knot.}
The native knot $17nh\_0088648$ is in the Dunfield--Gong smooth-open,
topologically slice roster and not the original 1,429 topological-open cohort.
Its marked mirror has a three-dimensional mod-two parity superspace for
the integral $e$-annihilated class in Grlj's criterion. The necessary additional
condition that the class be annihilated by the integral odd Khovanov
Bockstein follows from the common mod-two reduction of the ordinary and
odd maps of the punctured slice-disk movie: see
Dunfield--Lipshitz--Schuetz, Proposition 3.4 and its diagram (3.5),
and Sarkar--Scaduto--Stoffregen, Theorem 1.3 and the corresponding
mod-two cobordism-map comparison. In particular the primitive integral
slice class has a nonzero mod-two reduction and this reduction lifts to an
integral odd cocycle, so its odd Bockstein must vanish.
Here the reduction superspace is computed using the actual signed diagram,
ten independent mod-eight source generators, nine target generators and
the full target boundary image. Independent raw Frobenius replay gives
constraint diagonal $(2,2,2,2,2,2,4)$ and parity dimension three.
The actual outgoing odd Bockstein pairing on this parity basis with
thirteen verified incoming-annihilating duals has rank three.
An independent exterior-algebra implementation with reversed cube cochain
gauge reproduces all columns, and dual rows numbered $8,10,13$
(one-based) give a nonsingular $3\times3$ binary minor.
This contradicts the necessary nonzero class. Hence the original knot is
smoothly nonslice. Since its three-genus is three and its Alexander
polynomial is one, $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq3$.
The bounded crossing-switch searches (17 at the native diagram, 1466 over
80 literal redraws) produce no upper-one witness; they do not strengthen
this interval. No concordance order or ribbon claim is made.

\phantomsection\label{sec:new-sr-341340-parity-nd}
\paragraph{A complete combined necessary-space test on $18nh\_00341340$.}
For the marked native knot and its mirror, the ordinary integral
$e$-annihilation congruences over $\mathbb Z/8$ each leave a
six-dimensional parity space. The direct and mirror outgoing
joint Steenrod/Bockstein matrices have ranks three and one,
respectively. Their kernel dimensions are three and five.
Independent finite-field kernel and actual mirror label reconstruction
give the based $X$-pairing matrix
\[
\begin{pmatrix}0&0&0&0&0\\0&1&1&1&1\\0&1&1&1&1\end{pmatrix},
\]
of rank one. Hence this combination of necessary slice-map
conditions does not decide smooth sliceness.

The subsequent exact filtered Bar--Natan leading-space calculation
retains every one of the three direct and five mirror kernel
dimensions. Actual raw filtered cycles for every retained basis
vector were checked independently against the signed native
crossing diagram, including the full deformed differential,
leading class and cancellation-free orientation evaluation.
The two final leading spaces still have pairing rank one.
This refinement likewise gives no new smooth sliceness verdict.

\phantomsection\label{sec:new-low16-born-companion-gate}
\paragraph{The componentwise concordance gate on actual born-upper endpoints.} From the eighteen actual marked target matches of the preceding source-born search we chose four specified literal endpoint diagrams, two per source; each designated companion was independently reduced to an individual unknot, and the other component retained its actual marked classified target. To determine whether the companion alone could be fissioned and capped while the target remains its cylinder, first use the componentwise exterior homology-cobordism gate. Puncturing such a proposed companion disk yields a componentwise concordance to the split link consisting of the target and an unknot. The relative exterior chain complexes are acyclic at augmentation over $\mathbb Q$; nonzero augmented minors persist over $\mathbb Q(t_1,t_2)$, and the adjacent rank bounds force acyclicity also over that fraction field. Consequently the first fraction-field Alexander homology rank is a concordance invariant in this setting. For the split target-plus-unknot link it is one, hence the Fox rank is $n-2$ in an $n$-generator presentation.

For each of the two specified actual $16n324191$ born-upper endpoint diagrams (first fission specs \texttt{2124\_0\_0} and \texttt{292c\_0\_0}), two independently signed Fox constructions with 23 generators both have a nonzero 22-by-22 minor modulo 101 at $(t_1,t_2)=(2,3)$; the recorded determinant residues are 34 and 68 on each endpoint. Thus they have rank 22 over the fraction field, contradicting the necessary split-link rank 21. This excludes any such companion-only fission-and-cap completion, regardless of the number of these saddles, provided the actual target remains its cylinder. It does not exclude mixed saddle paths or the ordinary concordance question. We make no assertion that the two endpoint diagrams are distinct link types.

For the two specified actual $16n58556$ born-upper endpoints the same modular rank tests were non-detecting. A further 1,994 actual companion-only fission proposals (length at most four, twist at most two) were therefore tested: 313 zero-linking unit-order triples, 172 multivariable rank vetoes, 141 cap non-detections. No two-cap terminal with actual marked target was certified. These are bounded route outcomes, and no new ordinary knot status is inferred.

\phantomsection\label{sec:new-high17-extra6-raw}
The additional six native 17-crossing knots with Alexander polynomial one
were selected from the topologically slice, smoothly open roster, outside
the original 1,429. Exact mod-eight parity and outgoing operation matrices
were computed in both orientations. For the five names ending 83155,
69460, 75256, 185437, 7253, the even-only surviving dimensions are
$(5,2),(8,2),(2,4),(5,3),(2,6)$ respectively, whereas the joint
outgoing operation surviving dimensions are
$(4,1),(4,1),(1,3),(3,1),(2,4)$.
Each literal mirror-label pairing on these spaces has rank one,
so none gives an obstruction by these tests. Joint matrices include even
and odd operations and are not called even-only. The sixth, 88648,
has direct/mirror parity dimensions $6,3$ and odd-Bockstein surviving
dimensions $3,0$. Its smooth nonsliceness is independently established
in the separate native obstruction packet. No other source status changes.

\phantomsection\label{sec:new-88648-actual-upper2}
\paragraph{An upper genus improvement for $17nh\_0088648$.}
In a compact triangulation of its native exterior, the connected orientable
normal surface dual to a primitive integral cocycle has Euler characteristic
$-5$ and one boundary component. Its boundary is the preferred longitude:
the connected oriented boundary is null-homologous in the exterior and
primitive on the torus. The exact native exterior identification and
meridional filling to $S^3$ (the meridian is distinguished by Property P)
are independently verified. Thus the surface caps across an annulus to
the native knot as an actual genus-three Seifert surface.
The marked rational polygon-track construction realizes a single
embedded closed curve with homology vector $(0,0,1,0,0,-1)^T$
in the relative surface basis, on eighteen arcs. The recorded Seifert
matrix $V$ satisfies $v^TVv=0$ and the vector is primitive and nonzero,
so the curve is nonseparating and its surface framing is zero.
The independently reconstructed polyhedral subdivision of the actual
filled $S^3$ gives its complement group: 221 dual generators and
282 relators, followed by 220 exact Tietze elimination steps, leave
one generator and no relators, all marked meridians being that generator
or its inverse. The curve is consequently an unknot (the usual
fundamental-group characterization, or the Loop Theorem).
Push the Seifert surface into a boundary collar of $B^4$, delete a small
annulus about this curve, and attach two oppositely oriented parallel
copies of its standard smooth disk inside the smaller $4$-ball.
The zero surface framing identifies precisely these parallel boundary
curves; the disks are disjoint and the result remains orientable and
connected, with one boundary component and genus two.
Hence $g_4^{\rm sm}\leq2$. Combined with the independently established
odd-Bockstein obstruction, the interval is now $[1,2]$.
This is an upper bound, not a new disk or ribbon claim.

\phantomsection\label{sec:new-pure-lower-Witt-torsion-two-pilots}
\paragraph{Two exact nonacyclic torsion and linking-form pilots.}
The preceding two previously open first links were tested at the new gates without generating new bands. For the equal-weight height, the two native signed Wirtinger constructions give the same localized PID torsion order: $pq(t^2-2t+2)(2t^2-2t+1)$ for the $24996$ upper first link and $pq$ for the $3185119$ first link, where $p=t^2-t-1$, $q=t^2+t-1$. The corresponding actual upper orders are $p^2q^2(t^2-2t+2)(2t^2-2t+1)$ and $pq$. In each case the free rank is one on the first link and zero on the upper. All eight elementary Euclidean diagonalizations were replayed independently in the exact polynomial ring; the elementary row and column operations are unimodular, so the product of the nonzero diagonal entries is the full maximal determinantal divisor, not merely a sampled minor.

For the full two-variable height, actual monomial-unit row and column eliminations over the Laurent ring leave residual matrices of sizes $6\times5$ (three presentations) and $5\times4$ (one). In both native presentations, exact enumeration of every expected-rank minor (respectively 75 or 40 minors) and every larger minor gives the same maximal determinantal divisor, up to Laurent units: $p(x)q(x)(x^2-2x+2)(2x^2-2x+1)$ and $p(x)q(x)$. Both variables are the actual marked meridian variables of the first links (their names may be interchanged between presentations). All four exact minor enumerations were independently replayed by symbolic determinants and gcd. All displayed factors occur in reciprocal pairs, and neither localized torsion test gives an exclusion.

The $k=2$ total-cover torsion linking forms were also computed in both checkerboard shadings of each actual connected diagram. Gordon--Litherland, \emph{On the signature of a link}~\cite{GL}, Invent. Math. \textbf{47} (1978), 53--69, identify the intersection form of the double cover of the pushed-in connected checkerboard surface with its Goeritz lattice. The covering four-manifold is simply connected by its disk-and-band $0/2$-handle description. The integral boundary exact sequence presents $H_1$ as $\operatorname{coker}G$, including its free part. For integer representatives $u,v$ of torsion classes, solve $Gz=v$ over $\mathbb Q$ and use $u^Tz\bmod1$ (with the common boundary sign as appropriate). This is well-defined even for singular $G$: a torsion representative is in the rational image, so adding a kernel vector to $z$ does not change the value, while replacing either representative by a lattice image changes the value by an integer. This is the usual surgery linking pairing, obtained by rationally lifting the relative two-dimensional class to the absolute rational lattice and taking its intersection with the other relative class. The same orientation convention is used throughout; reversing the common convention negates both forms, preserving Witt equivalence.

The $24996$ first link and actual upper each have torsion $\mathbb Z/25$, the first link also having free rank one. The two shadings yield respectively $3/25,22/25$ on first-link torsion generators and $3/25,7/25$ on upper torsion generators. The four pairwise differences have explicit order-25 isotropic generators $(24,24),(24,23),(24,18),(24,14)$ in the recorded Smith coordinates, in the order of the two first-link shadings crossed with the two upper shadings. For $3185119$ both torsion groups are trivial and first-link free rank is again one. Independent direct port tracing, full integer Smith identities and rational solution/pairing checks agree in all eight checkerboards and all eight comparison rows. Thus all these gates are non-detections, not concordance or slice certificates. The prior preferred-longitude obstruction to a single split cap on the $3185119$ first link is undisturbed; these tests concern the more general pure fission/death continuation only.

\phantomsection\label{sec:new-low16-540299-paired-grlj-lower}
\begin{proposition}\label{prop:low16-540299-paired-grlj}
The native Alexander-one knot $16n540299$ is topologically slice and is not smoothly slice.
\end{proposition}
\begin{proof}
Use the paired even finite relaxation of Lemma~\ref{lem:low16-even-paired-grlj}. On the literal signed native diagram the residual source and $e$-target dimensions are 21 and 16. The independently rebuilt full raw target predecessor image has 40 distinct generating columns and diagonal $(2,2,2,2,2,2,2)$ modulo eight. The independently computed full raw constraints have diagonal $(2,2,2,2,2,2,4,4)$, giving parity dimension 13. Its actual ordinary even Steenrod outgoing target is zero-dimensional. On the actual mirror the source and $e$-target dimensions are 10 and 14, the full raw target boundary image is zero, and the independent full raw constraints give parity dimension three with outgoing even rank two. Independent literal raw flow-graph replays verify all 209,840 and 23,322 actual graphs respectively and the exact projection of every tested column. The exact raw bases, target predecessor image and signed differential matrices are retained.

The even kernels have dimensions thirteen and one. A separate independent finite-field kernel computation and exact direct/mirror complementary circle-partition replay give the ordinary $X$-pairing matrix: all 13 entries are zero. The paired raw direct support is 14,100. The native complete signed mirror flip is checked on the literal PD tuple multiset. Lemma~\ref{lem:low16-even-paired-grlj} therefore excludes the actual punctured-slice-disk classes. No odd Steenrod operation or stronger integral-lift assumption is used. Freedman's theorem and the unit Alexander polynomial give topological sliceness. This proves the claimed lower bound $g_4^{\rm sm}\ge1$ and topological genus zero, without claiming a smooth upper improvement or the concordance order.
\end{proof}

\phantomsection\label{sec:new-88648-actual-upper1}
\begin{proposition}
The native knot $17nh\_0088648$, already known topologically slice, has
smooth four-ball genus one.
\end{proposition}
\begin{proof}
The exact native odd-Khovanov Bockstein obstruction of the preceding
calculation supplies the lower bound $g_4^{\rm sm}\geq1$.
For the upper bound use the actual genus-three Seifert surface constructed
in the native compact exterior. The normal surface is connected, orientable,
of Euler characteristic $-5$ with one boundary component. Its oriented
primitive boundary, null in the exterior homology, is a preferred longitude.
The checked native exterior identification and actual filling to $S^3$
identify the knot by Property P and Gordon--Luecke. Extending by a collar
annulus gives the required Seifert surface for that native knot.
On it the two primitive independent homology vectors
\[
v_1=(0,0,1,0,0,-1)^T,\qquad
v_2=(0,-1,-1,2,-1,1)^T
\]
are realized by two mutually disjoint embedded rational polygon tracks
of respectively 18 and 34 arcs. An independent exact check verifies
the arc-to-arc gluings, noncrossing inequalities, homology vectors,
primitive lattice (unit Smith factors), and
$Y^TVY=0$ for $Y=(v_1\;v_2)$ and the actual relative Seifert matrix $V$.
Consequently they are both zero framed in the surface and their mutual
linking number is zero. The complement of their annular neighborhoods
in the surface is connected: otherwise the boundary of a proper cut
component would give a nontrivial homological relation among the independent
nonseparating curves (equivalently, the dual cutting graph has a cycle
rank equal to their number only when it has one vertex).
The actual $S^3$ polyhedral complement of this link has 136 three-cells,
390 paired faces and 368 edge orbits. Its dual presentation has
255 generators and 316 relators; 253 exact Tietze eliminations leave
two generators and no relators. All cell subdivisions, actual marked
edges and substitutions are independently replayed; the meridian
abelianization vectors are $(5,-1)$ and $(1,0)$, up to sign, and form
a basis. Thus the link group is free of rank two.
For clarity, the group verdict alone is supplemented by the following
peripheral argument. On each actual boundary torus the preferred longitude
commutes with its meridian. A nontrivial element in a free group has
cyclic centralizer, and a meridian has nonzero abelianization.
Because the actual link is algebraically split, the preferred longitude
has zero abelianization. It must therefore be trivial in the free group.
By Dehn's lemma each preferred longitude bounds a proper embedded disk
in the link exterior. The disks may be chosen mutually disjoint:
after transversality their intersections are circles (their boundaries
are disjoint), and the standard innermost-circle disk replacement
eliminates intersections while retaining the same boundary curves.
Annuli in the link tubular neighborhoods extend the disks to spanning
disks of the actual two-component link in $S^3$. Hence it is the unlink.
The zero surface framings allow two disjoint normal parallel smooth
disk copies for each component in a smaller standard $B^4$.
Place the Seifert surface in an outer collar, remove the two annuli
about these curves and attach the four disks with the boundary orientations.
The resulting surface is embedded, orientable, connected with one boundary
and has Euler characteristic increased by four, namely $-1$.
Its genus is one. This proves $g_4^{\rm sm}\leq1$, completing the proof.
No assertion about concordance order is implied.
\end{proof}

\phantomsection\label{sec:new-sr-higher-odd-lift}
\paragraph{Higher odd integral-lift restriction.}
For the actual punctured slice disk movie, the class $w=F_S(1)$
from Grlj's Theorem 4.1, arXiv:2612.13936v2~\cite{Grlj}, has the same
ordinary mod-two image as the integral odd cobordism class of
that very movie, by the naturality diagram of
Dunfield--Lipshitz--Sch\"utz, arXiv:2312.09114~\cite{DLSLocal}, Proposition 3.4
and the integral odd movie maps of Sarkar--Scaduto--Stoffregen,
arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}, Theorem 1.3 and Lemma 5.10 in the preprint.
It follows that for every $a\geq1$ the ordinary reduction of
$w$ belongs to
\[
 I_a=\operatorname{im}\left[
 H^{0,1}(C_{\mathrm{odd}};\mathbb Z/2^a)
 \longrightarrow H^{0,1}(C_{\mathrm{even}};\mathbb F_2)
 \right].
\]
Here the two actual diagrammatic mod-two complexes are identified
by the common enhancement basis. In particular $I_2$ is the
kernel of the first odd Bockstein and $I_{a+1}\subseteq I_a$.
No arbitrary mod-two class is presumed to admit an integral lift.

In a fixed quantum sector, exact signed unit chain cancellations
over $\mathbb Z/2^a$ preserve this image under reduction.
The remaining source-to-next differential is diagonalized by
unit row/column operations and smallest $2$-valuation pivots.
A nonzero diagonal factor $2^v$, $0\leq v<a$, forces the
corresponding solution coordinate divisible by $2^{a-v}$,
so it contributes zero parity. Each zero diagonal source column
contributes its transported parity vector. We re-expand those
vectors into the literal original enhancement basis and evaluate
on the same complete ordinary mod-two dual cocycles as the
previous necessary spaces. Thus intersection tests refer to
the same actual knot cobordism class. This potentially strengthens
the first Bockstein precisely when there is a higher even
elementary divisor in the next-degree odd differential. A
residual differential with only nonzero valuation-one pivots
modulo eight shows that no stronger mod-eight restriction than
the mod-four one was found.

The odd complex uses the exterior-merge quotient and exterior
split $(s_1-s_2)\wedge\widetilde x$ with literal oriented circles,
and a globally valid $X/Y$ edge assignment. We independently
validate the controls using the entire signed raw matrix,
the opposite global zero-face type, a reversed cube gauge,
all signed $d^2$ relations through the relevant degrees,
and direct modular row reduction carrying common ordinary
dual evaluations. For $6_1$ the ordinary lift image has dimension
two at both exponents, with no nonunit pivots; the older
joint allowable line survives. For $11n42$ and $11n34$ the
full actual raw outgoing matrix has 639 unit pivots and
two nonunit pivots equal to 2, with ordinary lift image dimension
one at each exponent. The slice control $11n42$ retains
its previous nonzero allowable line; the nonslice control
$11n34$ had an empty previous allowable space. These six
calculations match the independently compressed implementation.

On the single native pilot $18nh\_00341340$, the compressed
mod-eight odd calculation gives direct source dimension 16
and four pivots 2, and mirror source dimension 14 and two
pivots 2. Both ordinary lift-image dimensions are 12.
Their intersections with the prior exact filtered-leading
necessary subspaces retain dimensions three and five
respectively. The common actual ordinary duals are checked
literally and the source-basis projections have full ordinary
rank. This is a bounded negative test: the large native
odd compressed source transport has not been independently
replayed on the full raw complex, unlike the six controls.
No stronger native obstruction or new ordinary sliceness
decision is asserted, and no other native knot was tested.

\phantomsection\label{sec:new-4269-partial-route-veto}
\paragraph{A specific compression-route non-detection.}
For the native genus-two, Alexander-polynomial-one knot $19nh\_000004269$,
the earlier entire derivative link was excluded by an independent
rank obstruction. This does not preclude using just one component
to lower the smooth genus upper bound. We therefore reused exactly
its actual seven-arc component on the pinned genus-two Seifert surface.
Independent rational polygon and surface computations recover its
primitive homology vector $(1,0,0,1)^T$ and zero framing.
The actual marked component exterior is obtained by a relative spanning
forest and tracked pillow slit; actual meridional filling yields $S^3$.
Its two-generator presentation is
$\langle a,b\mid a^2b^3\rangle$ with meridian $ba$.
Abelianizing sends $a\mapsto t^3,b\mapsto t^{-2}$,
and the Fox order is $(1+t^3)/(1+t)=t^2-t+1$, up to a unit.
This reciprocal irreducible polynomial has odd multiplicity and hence
fails Fox--Milnor. This particular compression curve cannot be capped
by a locally flat slice disk, much less by a smooth disk.
No ordinary status or genus improvement follows for the original knot.

\phantomsection\label{sec:new-D8-pure-lower-proof}
\paragraph{Finite $2$-group twisted version of the localized torsion gate.}
Use the same actual first link $D$, assumed componentwise concordance to split $J\sqcup O^{m-1}$, and actual upper $U$ as above. Let $\alpha\colon\pi_1(E_D)\to G\subset O(d,\mathbb Q)$ be an actual marked representation with $G$ a finite $2$-group (for the first pilot take the signed permutation group $D_8$ on two coordinates). Let $\psi(\mu_i)=w_i$ be primitive integral nonzero meridian weights, and use the unitary rational Laurent representation $\alpha\otimes\psi$. If the assumed concordance exists, its exterior is an integral homology cobordism with the meridian identifications up to conjugation. Both inclusions induce isomorphisms on integral lower central quotients by Stallings' theorem; the finite nilpotent target $G$ is of finite nilpotency class. Thus every actual representation $\alpha$ extends across that exterior and determines a representation on the split lower end, with the same conjugacy class of each marked meridian matrix. This is precisely the finite-group representation transport used in Cha--Friedl, arXiv:1001.0926~\cite{ChaFriedl6}, Theorems~3.1 and~4.2. In particular their unitary torsion comparison applies.

Let $A_i=\alpha(\mu_i)$ and let $R$ be the localization of $\mathbb Q[t^{\pm1}]$ inverting $\det(t^{w_i}A_i-I)$ for all $i$. These determinants are nonzero, and the localization is involution-stable because $A_i$ is orthogonal and $A_i^{-1}=A_i^T$; reciprocal determinants differ by units. The boundary-torus cellular complexes are contractible over $R$ since the meridian differential is an invertible matrix commuting with the longitude differential (the longitude and meridian matrices commute). The same invertible matrix in a meridian column gives $H_0(E_D;R^d)=0$. The finite two-dimensional spine gives torsion-free $H_2(E_D;R^d)$. Unitary Poincar\'e--Lefschetz duality and PID UCT now give the same perfect free $H_1/H_2$ pairing over $R$ proved above. Self-dual homology bases are available over this localized lattice, and the field torsion equals the order of the torsion in $H_1(E_D;R^d)$ modulo $R^\times$. This order is determined by the full maximal determinantal divisor after eliminating the entire invertible-meridian block in the degree-one differential. In the equal-weight $D_8$ case this can be accomplished without dividing the Fox matrix: delete the corresponding $d$ generator columns from the transposed differential, since projection of $\ker d_1$ onto all nondeleted coordinates is an isomorphism over $R$.

The restriction of the transported representation to a knot group of the split lower link has cyclic image generated by its meridian matrix: the image is a finite $2$-group normally generated by one element, hence its abelianization is cyclic, which forces the finite nilpotent group itself to be cyclic (generation on abelianization generates the group by the lower central series). Thus its actual representation is the abelian height followed by that meridian matrix. For a component knot $J_i$ the torsion Alexander order, after localization, is $\det\Delta_{J_i}(A_i t^{w_i})$, interpreted using any Laurent representative of the knot's ordinary Alexander polynomial. This follows by splitting $A_i$ in a cyclotomic extension (it is diagonalizable of finite order), applying the ordinary knot Alexander presentation at every eigenvalue, and taking the determinant product, which is rational by Galois invariance. Equivalently it follows directly from the determinant of the block substitution in a square knot Alexander presentation. The split free-product Mayer--Vietoris sequence contributes a free summand of rank $d(m-1)$, and the unknot components contribute no torsion. So the only lower-end torsion factor is $\det\Delta_J(A_s t^{w_s})$, where $s$ survives.

By the actual knot concordance $J\sim U$, Fox--Milnor gives $\Delta_J\Delta_U$ as a norm up to Laurent units. Apply the multiplicative substitution $P(z)\mapsto\det P(A_s t^{w_s})$ to this identity. The eigenvalues of $A_s$ are inversion-stable (orthogonality) and Galois-stable, so this substitution commutes with involution and therefore sends norms to norms up to units; the argument works even though $\Delta_J$ need not equal $\Delta_U$. Cha--Friedl's field torsion comparison consequently requires the following two conditions:
\[
 \operatorname{rank}_{\mathbb Q(t)}H_1(E_D;\mathbb Q(t)^d)=d(m-1),\qquad
 v_g\bigl(\operatorname{ord}_R\operatorname{Tor}_R H_1(E_D;R^d)\bigr)
 \equiv v_g\bigl(\det\Delta_U(A_s t^{w_s})\bigr)\pmod2
\]
for every reciprocal irreducible prime $g$ not inverted by the meridional determinants. A rank failure or parity failure for each possible surviving ancestor (possibly using different actual finite representations) excludes the corresponding pure fission/death continuations of this exact marked first link. No ordinary sliceness conclusion follows, and a non-extension to a split lower is not inferred merely from finding a finite representation; the transport is the conditional Stallings isomorphism under an actual concordance. In the $D_8$ pilot, its eight orthogonal signed permutation matrices and the full native group-relator checks give exact finite representations, and all coefficient operations are rational.

\phantomsection\label{sec:new-D8-pure-lower-ND}
\paragraph{A small exact finite $2$-group pilot.}
At the two previously tested actual first links, a further twisted test used the eight rational orthogonal signed permutation matrices of $D_8=\langle r,s\mid r^4=s^2=1,srs=r^{-1}\rangle$ ($r$ a quarter-turn and $s=\operatorname{diag}(1,-1)$). Each reported representation is an actual assignment to every native Wirtinger meridian, with all relator products checked. The block Fox identity is verified before deletion of the first meridian block; the computation uses the equal-weight cyclic height. The localized PID calculation inverts $t$, $t-1$, $t+1$, and $t^2+1$ (a possibly larger involution-stable localization, which only weakens the obstruction). All unit-pivot reductions and residual elementary diagonalizations were independently replayed, including their exact rational factors. A split trefoil--unknot control with one literal kink in the unknot projection and meridian matrices $(r,s)$ has rank two and torsion $t^4-t^2+1$, as predicted by the actual surviving trefoil component.

For the $24996$ first link the bounded test completed seven native representation receipts, including both presentations for $(s,r)$, $(s,rs)$, and $(r,s)$, and one for $(r,rs)$. The incomplete second presentation for the last pair and other noncommuting class pairs were not credited. For the $3185119$ first link it completed both presentations for $(r,s)$. All nine exact receipts have free rank two and no reciprocal-prime parity violation for either possible surviving ancestor. For example, the former first link with $(r,s)$ yields $(2t^2\pm2t+1)(t^2\pm2t+2)(t^4+3t^2+1)^2$ (the two $\pm$ signs in each product denote both factors), and the latter first link yields $p^2q^2$. This is a bounded finite-group nondetection, not a theorem about all finite-group representations and not a concordance or slicing certificate. The earlier exact endpoint-specific obstructions remain unaffected.

\phantomsection\label{sec:new-3936-LL-rational-summand}
\paragraph{Exact rational universal \(sl_3\) method limit at
\(13n_{3936}\).}
The actual native full rational universal open foam complexes of
\(13n_{3934},\allowbreak 13n_{3936},\allowbreak 13n_{3938}\) were exported with disc
width six. All three have 145 generators, with respectively
688, 727 and 592 aggregated nonzero polynomial arrow positions.
The first and last are the verified smooth slice control knots.
For the middle knot, whose smooth sliceness remains open, the
degree-zero homogeneous vector and covector kernel dimensions
are 5 and 24 and their scalar product pairing has rank one.
The control dimensions are respectively \((5,24)\) and
\((24,5)\), also with pairing rank one. Independent full monic
division over the universal cubic relation verifies \(d^2=0\)
for each, and exact sparse rational rank and kernel checks verify
all pairings. For the middle knot, one actual pair has composite
scalar \(-1/18\) (the controls have scalar 1). The denominator is
a feature of this rational basis and pairing, not an integral
cobordism invariant.

Rescaling this explicit inclusion by its nonzero rational scalar
gives a strict split inclusion and projection of the unshifted
free rank-one unknot complex as a direct summand of the normalized
based complex. This is more than checking finitely many numerical
deformations. By Lewark--Lobb, arXiv:1707.00891~\cite{LewarkLobbUpsilon},
Proposition 5.2(iii), the unique non-acyclic indecomposable
summand of Euler characteristic one is the equivariant
Rasmussen invariant \(S_3\). The rank-one summand just found is
indecomposable, so
\[
 S_3(13n_{3936})\cong S_3(U).
\]
In particular the LL invariants computed from this rational
universal summand (Proposition 5.4, including their
\(\gimel_3\) function and the separably deformed reduced
Rasmussen invariants there) agree with the unknot. The scalar
retract is a rigorous algebraic compatibility result,
not a construction of a slice disk nor a claim about modular
or integral equivariant homology. Ordinary smooth sliceness
of \(13n_{3936}\) remains open.

\phantomsection\label{sec:new-low16-540299-exact-upper}
\paragraph{A further exact smooth genus-one value.}
For the native knot $16n540299$, the paired even-lift
certificate gives $g_4^{\rm sm}\geq1$ and $\Delta=1$ gives
$g_4^{\rm top}=0$.  Independently, a connected orientable genus-four
native Seifert surface has four actual disjoint primitive curves
in branch1003, variant0. Their $8\times4$ slope matrix has unit
Smith entries, and the restricted Seifert matrix is zero.  The
literal rational tracks have lengths $(16,28,28,34)$.
The actual marked drilled exterior is obtained from a 3752-tetrahedron
refinement and a 5262-tetrahedron slit construction.
Meridional deletion of cusp 3 yields the actual three-component
sublink with group $F(a,b,c)$ and peripheral pairs
$(b^{-1},1),(c^{-1},1),(a,1)$. The meridian matrix has determinant
one and its meridional filling is independently recognized as $S^3$.
Thus the three preferred longitudes bound disjoint exterior disks
by Dehn's lemma followed by innermost-circle surgery; the
surface framings are zero, and the curves form a nonseparating
primitive system. Compressing the surface along parallel copies
of these disks in $B^4$ gives a connected genus-one surface.
Consequently $g_4^{\rm sm}(16n540299)=1$.
The full four-component derivative does not have to be slice for
this partial compression argument.

\phantomsection\label{sec:new-low16-740535-sano-grlj}
\paragraph{The knot $16n740535$.}
The Alexander polynomial is one. For the native signed diagram, the
mod-eight integral-lift relaxation has dimension one, with basis
$(0,1,1,1,0)$ in the retained coordinates. Independent raw transfer
checks all five source lifts and ten closed target duals; the complete
parity space has this basis. The literal even Steenrod square has
column $(0,0,0,0,1,0,0,0,0,1,1,0,0)^T$, hence is injective on that
one-dimensional space. The ordinary smooth nonsliceness conclusion
follows from Grlj's necessary condition; only the even Steenrod
operation is used. A single marked crossing change at crossing 13
in the stored reordered planar diagram has exterior independently
recognized as a solid torus, so its endpoint is an unknot. This
gives the smooth upper bound one and therefore
$g_4^{\rm sm}(16n740535)=1$, while $g_4^{\rm top}(16n740535)=0$.

\phantomsection\label{sec:new-low16-745705-lower}
\paragraph{The knot $16n745705$.}
This knot has Alexander polynomial one. On the actual signed mirror
diagram the integral-lift mod-eight necessary parity space is
one-dimensional, generated by $(0,0,0,1)$ after exact unit
contraction. The independent raw verification checks all four source
lifts, ten closed target duals, and the full target predecessor
space. Its even Steenrod-square image is
$(0,0,1,1,0,0,1,0,0,1,0,1)^T$ in the twelve target coordinates.
Thus the necessary slice-map class cannot exist, by the same
even-only Grlj criterion. This proves smooth nonsliceness and the
lower bound one; topological sliceness follows from $\Delta=1$.

\phantomsection\label{sec:new-low16-745705-upper}
\paragraph{Partial derivative compression for $16n745705$.}
The independently verified mirror Grlj parity obstruction proves
$g_4^{\rm sm}\geq1$ and $\Delta=1$ gives $g_4^{\rm top}=0$.
A connected orientable genus-four native Seifert surface has a
primitive disjoint system of four curves in branch1054, variant0,
whose restricted Seifert pairing is zero. The actual rational
track lengths are $(5,49,30,30)$. The marked exterior was constructed
by a 4224-tetrahedron refinement and 5942-tetrahedron slit subdivision
with independently verified native source and $S^3$ meridional filling.
The first tested triple did not yield a verified unlink; meridionally
deleting actual marked cusp 2, however, gives the three-component
sublink with $F(a,b,c)$ peripheral presentation
$(c^{-1},1),(a^{-1},1),(b^{-1},1)$, meridian determinant $-1$,
and independently recognized meridional $S^3$ filling.
The preferred longitudes bound pairwise disjoint exterior disks,
giving a framed three-unlink. Compressing along the associated
three independent nonseparating zero-framed curves gives a connected
genus-one surface in the standard smooth ball. Thus
$g_4^{\rm sm}(16n745705)=1$.

\phantomsection\label{sec:new-low16-778376-lower}
\paragraph{The knot $16n778376$.}
The knot has Alexander polynomial one. On its actual signed native
and mirror diagrams the independently reconstructed mod-eight integral
lift parity spaces have dimensions eleven and four. Their even
Steenrod-square ranks are zero and two, respectively; hence the
necessary even-killed spaces have dimensions eleven and two.
The independently reconstructed ordinary mirror $X$-pairing on
these spaces is the zero $11\times 2$ matrix. The paired annulus
return argument above, using only the even Steenrod square and
ordinary Frobenius duality, gives smooth nonsliceness. Thus
$g_4^{\rm top}=0$ and $g_4^{\rm sm}\geq 1$.

\phantomsection\label{sec:new-low16-778376-upper}
\paragraph{Partial derivative compression for $16n778376$.}
The paired even-only obstruction gives a smooth-nonslice knot with
Alexander polynomial one. A genus-four native Seifert surface admits
the actual disjoint primitive V-isotropic cut system branch1017,
variant0, with rational track lengths $(13,14,45,36)$.
The native 4056-tetrahedron refinement and actual 5692-tetrahedron
slit marker determine the four-component link in $S^3$. After
meridional deletion of actual marked cusp1, the remaining three
components have $F(a,b,c)$ peripheral presentation
$(c,1),(a,1),(b^{-1},1)$, integral meridian determinant $-1$,
and independently recognized meridional $S^3$ filling.
The two earlier tested triples did not yield a verified unlink.
Disjoint preferred exterior disks and the zero Seifert framings
therefore give three simultaneous compressions, leaving a connected
genus-one surface. In combination with the independent lower proof,
$g_4^{\rm sm}(16n778376)=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-801023-exact}
\paragraph{The knot $16n801023$.}
Its Alexander polynomial is one. On the actual signed mirror diagram
the mod-eight lift parity space is two-dimensional, with basis
$(1,0,1,0,0,0,0)$ and $(0,0,0,0,0,0,1)$ in the retained source
coordinates. All raw source transfers, closed target duals and
target predecessor relations were independently reconstructed.
The two actual even Steenrod-square image columns have an identity
minor, with first basis vector nonzero in row six and second
nonzero in row two (one-based). Thus the even necessary condition
for sliceness fails. The independently marked crossing change
at crossing 13 in the stored diagram yields an unknot, exactly
recognized by its solid-torus exterior. Consequently
$g_4^{\rm sm}(16n801023)=1$ and $g_4^{\rm top}(16n801023)=0$.

\phantomsection\label{sec:new-low16-343580-lower}
\paragraph{The knot $16n343580$.}
The Alexander polynomial is one. The actual signed native diagram
has independently reconstructed mod-eight lift parity dimension
three, and the exact literal even Steenrod-square image has rank
three in its fifteen-dimensional retained target coordinate space.
For example, rows five, eight, and nine (one-based) of the three
computed image columns give an invertible minor over $\mathbb F_2$.
Thus Grlj's even necessary condition for sliceness fails, proving
smooth nonsliceness, while $\Delta=1$ gives topological sliceness.

\phantomsection\label{sec:new-9552-grlj-nd}
The original source-open knot $17nh\_0009552$ was tested on its actual
native and mirrored signed width-eight diagrams. The integral mod-eight
$e$-annihilation parity dimensions are five and three; each actual
outgoing even square, odd square and odd Bockstein matrix has rank zero
on the respective parity space. Thus the necessary test does not
detect smooth nonsliceness. No new genus, sliceness or order decision is made.

\phantomsection\label{sec:new-3936-modular-proof}
\paragraph{Integral refinement of the universal handle-polynomial
condition.}
Consider the integral based universal foam complex over
\[
 A_{\mathbb Z}=\mathbb Z[a,b,c,x]/(x^3-a x^2-bx-c).
\]
Use Mackaay--Vaz's actual integral universal foam chain functor
~\cite[Propositions 2.5, 2.8]{MackaayVazUniversal}, defined up to \(\pm1\)
over \(\mathbb Z[a,b,c]\) before specialization. Its local circle,
digon and square decompositions are integral isomorphisms.
The based open version is obtained by retaining the marked product
strand, as in the preceding degree-constrained pairing proof.
The elementary maps and their movie homotopies specialize
integrally; subsequently performing unit cancellations over a
coefficient field does not require an integral inverse of a
nonunit.

For a given connected genus-\(h\) punctured surface and its reverse,
the two actual integral maps have the rational composite
\(P=\lambda H^{2h}\) of the preceding proposition. Here we prove
\(\lambda=\pm1\), so the necessary exact product condition also
survives reduction modulo any prime. This step does not require
a positive-characteristic version of the Lewark--Lobb theorem.

Specialize integrally at \(a=1,b=c=0\).
Then \(B=\mathbb Z[x]/(x^3-x^2)\) and the simple-root-one
idempotent is \(e=x^2\); it satisfies \(e^2=e\) and
\(xe=e\). The integral trace on the circle has
\(\epsilon(1)=\epsilon(x)=0,\epsilon(x^2)=-1\).
The local neck-cutting handle multiplication at a chosen
crossing-free strand is multiplication by
\(H_0=-3x^2+2x\), obtained from the trace-dual tensor
of the circle algebra. Its square is exactly
\[
H_0^2=9x^4-12x^3+4x^2=x^2=e.
\]
Thus the actual endomorphism multiplying by \(e\) at any arc is
represented by a geometric pair of trivial local handles attached
to the strand cylinder.

A small local handle patch may be transported along an embedded
connected surface by an ambient isotopy supported in its tubular
neighborhood, fixed at the exterior boundary; trivial patches
can be transported successively to disjoint local disks. In
particular the two-handle-patch endomorphisms at different arcs
on the same link component are identified up to sign on homology
by the integral projective functor. Their images agree. All the
arc-idempotent actions on the actual complex commute, hence their
induced commuting idempotents on homology with equal image are
equal (both their products are the same projection).
Consequently the component-wise simple-root-one projection has
image the simultaneous all-one arc projection. This argument
avoids needing to assert a rational dot-migration homotopy
integrally.

The all-one projected complex is especially elementary. If a
singular crossing resolution occurs, its two boundary strand
labels at one trivalent vertex act there by \(x=y=1\).
The integral seam relations
\(xy+yz+zx=-b=0,\ xyz=c=0\)
then force \(z=0\) and \(1=0\) on this projected
summand, so it vanishes. Only the entirely oriented smoothing
contributes. Its circles have the integral rank-one projected
factor \(eB=\mathbb Z e\). Every such circle meets a marked
arc, so the simultaneous projection gives exactly the
rank-one cohomological-zero line for each whole knot or link
whose components are all projected. Integral Reidemeister
chain equivalences identify these lines by units \(\pm1\):
the component projector can be carried over the Reidemeister
trace cylinder by the same local-handle isotopy, and the inverse
map gives the inverse isomorphism of integral rank-one groups.
For birth, death, merge and split maps the projected Frobenius
rules are explicitly
\[
 e\eta(1)=e,\quad\epsilon(e)=-1,\quad
 m(e\otimes e)=e,\quad (e\otimes e)\Delta(e)=-e\otimes e.
\]
These are units on the all-one lines; they follow directly from
the integral trace dual basis and the fact that \(eB\) has
trace \(-1\).

For a connected cobordism movie, restrict its incoming knot
to the simple-root-one line and insert the projectors on every
intermediate component just before and after each elementary
move. Each inserted projector is a pair of trivial local handles.
Since the whole surface is connected, all these added local
patches may be slid to the incoming component; the resulting
operation there is multiplication by a power \(e^m=e\).
By the integral projective functor this changes the incoming
projected map only by an overall sign. Thus the computation with
all intermediate projections is the original restricted map
up to sign. Every elementary projected map just described is
an integral unit, so the original restricted map is a unit
as well. This applies to the surface and to its reverse.
Their integral composite on the unknot line at
\((a,b,c,x)=(1,0,0,1)\) is therefore \(\pm1\).
At this point \(H=1\), so the constant \(\lambda\) in
the rational identity \(P=\lambda H^{2h}\) equals \(\pm1\).
Since \(A_{\mathbb Z}\) is torsion-free
(isomorphic to \(\mathbb Z[a,b,x]\) by eliminating \(c\)),
the rational identity is the actual integral polynomial identity.
After a sign adjustment, and multiplication of each map by
\(H^{g-h}\) if \(h<g\), it survives base change to
every \(\mathbb F_p\) and yields the claimed modular
degree-\(4g\) maps with composite \(H^{2g}\).
This supplies an integral refinement, rather than an appeal
to a theorem about arbitrary deformations in positive
characteristic. It is only a necessary condition, never
a converse.

\paragraph{Two actual modular slice tests on \(13n_{3936}\).}
We construct the full universal based foam matrices anew over
\(\mathbb F_2[b,c]\) and \(\mathbb F_3[b,c]\) in the
\(a=1\) chart, restoring the homogeneous exponent of \(a\)
in every arrow. Only nonzero constant field units are cancelled;
these are not reductions of the earlier rational simplified
matrices. The actual native diagram and its two verified
slice-mutant controls all have disc width six and 145 generators.
For the middle knot the aggregated arrows are respectively
436 and 513. In both fields the homogeneous degree-zero
vector and covector dimensions are 5 and 24 and the scalar
pairing has rank one; both slice-mutant controls also have rank
one. Independent monic polynomial division and exact
finite-field row reduction verify \(d^2=0\) and complete
kernel ranks for all six matrices, with explicit nonzero scalar
pairs. Hence these two modular tests too are non-detections.
In particular no conclusion about smooth sliceness follows
from the earlier rational scalar denominator, or from these
modular compatibilities.

\phantomsection\label{sec:new-2656-upper1}
\paragraph{An independent upper-one construction for $18nh\_00002656$.}
The actual native compact normal surface is connected orientable with
one boundary and Euler characteristic $-3$, giving a genus-two Seifert
surface via the preferred longitude and meridional sphere filling.
We reused only the thirteen-arc component of the earlier actual
two-curve system. Its primitive nonzero homology class is
$(-1,0,1,0)^T$; the exact relative Seifert form evaluates to zero.
Independent rational polygon replay verifies the actual embedded
curve and its surface framing. The marked subset of the previously
coned actual triangulation is certified by exact equality of
the full triangulation and chosen track. Relative forest collapse
and the tracked pillow slit give its actual exterior and meridian.
The exact meridional filling is $S^3$, the marked preferred group
presentation is one generator with no relators and trivial preferred
longitude, and an independent Regina compact triangulation recognizes
the solid torus. Thus this actual curve is an unknot.
Compress the native genus-two Seifert surface along two disjoint
zero-framed parallel smooth copies of the standard unknot disk in
a smaller $B^4$, after pushing the surface into the outer collar and
deleting the corresponding annulus. The curve is nonseparating, so
the resulting connected orientable surface has genus one and the
original boundary. Consequently $g_4^{\rm sm}\leq1$.
The knot is already known topologically slice. This is not a
smooth sliceness or nonsliceness decision, nor a ribbon claim.

\phantomsection\label{sec:new-2656-grlj-nd}
For the newly upper-one native knot $18nh\_00002656$, both actual signed
width-six diagrams give mod-eight integral $e$-annihilation parity
dimension two. Every tested outgoing even square, odd square and
odd-Bockstein matrix has rank zero on these parity spaces.
The necessary condition does not detect smooth nonsliceness.
The exact smooth interval remains $[0,1]$; the previously obtained actual
partial compression supplies the upper bound, not these tests.

\phantomsection\label{sec:new-69460-higher-odd-nd}
For the previously surviving marked mirror of $17nh\_0069460$, we
used the same-class higher odd-integral-lift criterion independently
validated on the preceding controls: the primitive mod-two reduction of
an integral slice class must lie in the reduction of odd cocycles
modulo eight. The actual compressed odd complex has eleven source
generators and seven nonunit outgoing pivots, all equal to two.
Projection into the complete ordinary mod-two dual gives a
four-dimensional lift space. Its intersection with the previously
surviving one-dimensional allowed space is one-dimensional.
Thus this stronger lift test supplies no obstruction on this input.
No claim of sliceness, exact genus, or concordance order follows.

\phantomsection\label{sec:new-38979-regular-tower-nd}
\paragraph{A complete regular order-thirteen calculation for the
remaining line of \texttt{19nh\_000038979}.}
This native genus-two knot has Alexander polynomial
\[
 (t^2-2t+2)(2t^2-2t+1).
\]
The earlier native reciprocal-factor norm calculation excluded
one specified branch at the threefold cover and prime 13, not
the other branch. In the additional calculation, simultaneous
native crossing changes $1,6$ (zero-based, opposite signs)
give an actual unknot; the crossing-circle construction is
marked back to the native diagram and its actual cubic
cover. The 78-tetrahedron marked surgery presentation has
Smith invariants $(1,1,1,1,13,13)$. Actual deck maps of
the covering triangulation and the signed rational surgery
linking form give exactly two invariant isotropic
order-thirteen character lines. Representatives for their
orbits under deck transformations and character negation
are respectively
\[
 \begin{array}{c|l}
 L_1&(1,3,9,5,2,6),\\
    &(2,6,5,10,4,12)\\
 L_2&(1,9,3,5,6,2),\\
    &(2,5,6,10,12,4).
 \end{array}
\]
Each row represents six characters; thus all nonzero
characters on both lines are covered. The entries follow
the recorded actual lifted-circle order, not an unmarked
Smith basis.

The exact marked zero-surgery group and preferred
meridian--longitude bases are reconstructed. Eighteen
literal Tietze substitutions give the reduced presentation.
For all four representatives the full twisted Laurent
character calculation over $\mathbb Q(\zeta_{13})$
gives exact unit-parameter acyclicity and the following
orders away from height-variable $T=1$ and Laurent
units. Write
$a=\zeta_{13}^2+\zeta_{13}^5+\zeta_{13}^6+
\zeta_{13}^7+\zeta_{13}^8+\zeta_{13}^{11}$.
\[
 \begin{array}{c|l}
 L_1& T^2+(-41+22a)T+1,\\
    & T^2+(-63-22a)T+1;\\
 L_2& (T-2-a)(T+1-a),\\
    & (T-1+a)(T+2+a).
 \end{array}
\]
These are the actual Laurent orders, not merely one
minor: each listed factor has exact multiplicity one by
a full-rank selected minor and the corresponding full
row-module rank drop. The rank-drop check is independently
replayed by replacing each factor quotient with its exact
coefficient-field block multiplication matrix. The
unit-parameter ranks are independently eight out of
eight in the marked finite-character pivot. The
selected minor's extra monomial $T$ is a Laurent unit.

The exact finite-residue specialization of the second
$L_1$ order at residue prime 181 gives
$T^2+83T+1$, precisely the earlier native nonnorm
witness; the actual $L_1$ calculations have persistent
nonnorm witnesses at this residue prime, independently of
the ordinary marked signature test.
Hence the new congruence $\rho\equiv2\pmod4$ for the
first $L_1$ representative, obtained by exact
sign-refined weighted Conway phase, excludes the same
line as the old witness. It does not constitute the
previously missing second-line obstruction.

For the two $L_2$ representatives the initial
linking-compatible cusp permutations did not uniquely
identify the second character's phase. To resolve that
ambiguity we encode each actual lifted-circle index by
a distinct preferred-longitude shear before the branch
meridian filling. Exact cusp maps of the resulting
marked sublink recover the original preferred meridians
and the encoded longitude coefficients under the
orientation-preserving comparison. The surviving signed
label assignments agree on the phase. (This argument
uses actual peripheral maps, not numerical volume or
linking-matrix equality alone.) All four marked relative
forms are independently recalculated from the dense
prefix Fox matrices. For $L_2$ both constants are $1$
with nullity zero. Two bounded marked link-diagram
recoveries, at the recorded independent seeds, give
1077- and 383-crossing diagrams of the same respective
active sublinks. Their exact signed peripheral maps,
lifted circle labels, and actual multicolored Kashaev
matrices yield signatures $-1,-1$ and nullities zero.
The complete two matrix replays independently reconstruct
all entries from the marked planar regions and verify
all Arb interval congruence pivots at increased precision;
the inertias are $(553,524,0)$ and $(199,184,0)$, the
corresponding same-color signed writhes $31$ and $17$.
Consequently both actual regular defects are zero.
This establishes non-detection by these signatures on
the remaining line, not sliceness.

There is also a restricted higher-cover non-detection
consequence. The real period $a$ satisfies
$a^2+a=3$. Thus the four linear roots of the two
$L_2$ Laurent orders are all real and none is $\pm1$;
the actual twisted support has no unit-circle point,
including $T=1$ by the finite-pivot checks.
The ordinary Alexander polynomial also has no
unit-circle roots, so the ordinary Levine--Tristram
signature vanishes. The regular defect is constant
along the acyclic unit circle and the calculated value
zero therefore applies at every regular parameter for
each of these actual characters.

For the two ordinary quadratic factors the absolute
threefold resultants are both 13. Modulo 13 the first
has roots $9,6$ of orders $3,12$, and the second roots
$3,11$ of orders $3,12$. In the subsequent
$3$-power tower, the factors
$t^{2\cdot3^k}+t^{3^k}+1$ for $k\geq1$ never vanish
at these roots. Thus the 13-primary torsion has constant
order $13^2$ throughout the tower. By the previous
restricted transfer and Shapiro argument, the
prime-to-torsion degree covering transfer identifies the
actual 13-primary torsion and scales its nonsingular
linking pairing, so preserves isotropy and deck
invariance of the surviving line. Its characters lift by
pullback along the covering map. Restriction of the
Laurent scalars in characteristic zero takes local
support $T$ to $T^{3^{k-1}}$; an off-circle root cannot
become a unit root, and at a regular enclosing character
the induced defect is the sum of the lower regular
defects with the matching ordinary induced-character
baseline subtracted. All constituent lower regular
defects and ordinary signature corrections are zero here.
It follows that the regular signature and odd
unit-circle local-length tests give no obstruction on
this surviving 13-primary line at any $3$-power
degree. This is explicitly a restricted result; it
does not exhaust other primaries, arbitrary higher
characters, fuller concordance obstructions or
ordinary topological sliceness. The full marked
calculation, failed ambiguity-resolution attempts, and
independent exact replays are retained in
\path{DG_20261224_38979_Q3_P13_Regular_Tower_Replay.zip}\hyperlink{dg-replay-A0220}{\textsuperscript{\scriptsize\sffamily A0220}}.

\phantomsection\label{sec:new-3185119-combined-nd}
\paragraph{Combined necessary-space test on $19nh\_003185119$.}
For the actual marked native knot and its mirror, exact finite
mod-eight $e$-annihilation congruences give a parity space of
dimension twelve on each side. On the native side the outgoing
joint matrix has rank five; on the mirror it has rank seven.
The kernels therefore have dimensions seven and five, respectively.
The independent finite-field kernel and literal complementary
mirror label calculation give the based $X$-pairing matrix whose
first three rows are $(0,1,1,1,1)$ and whose remaining four rows
are zero. Its rank is one. This is a bounded negative test:
the combined necessary conditions do not decide smooth
sliceness. No independent full native raw-chain replay of the
large outgoing matrices is claimed; the complete raw outputs
and the independent finite-field rank and actual label-pairing
calculation are retained.

\phantomsection\label{sec:new-24996-modular-nd}
\paragraph{Modular universal $\mathfrak{sl}_3$ pilot.}
Use the integral universal foam functor of Mackaay--Vaz,
arXiv:math/0603307v2~\cite{MackaayVazUniversal}, Propositions 2.5 and 2.8,
Definition 2.6 and Lemma 2.7. Its integral local circle,
digon and square isomorphisms and the chain homotopy
equivalences are preserved by base change. The based
genus-zero cobordism and its reverse have quantum degree
zero. Choosing a product marked strip makes their movie
maps linear over the basepoint algebra
$A=\mathbb Z[a,b,c,x]/(x^3-ax^2-bx-c)$.
Their composite on the crossingless unknot is multiplication
by an integral scalar.

The scalar is a unit: specialize integrally at
$a=1,b=c=0$, and project onto the simple-root idempotent
$e=x^2$ in $\mathbb Z[x]/(x^3-x^2)$. The Euler element
of the local surface Frobenius algebra is $-3x^2+2x$,
whose square is $e$ in this specialization. Consequently
the projector is realized by two local trivial handle
additions, and sliding such a handle patch along a
connected surface transports the corresponding projector
by ambient isotopy, up to the functor's common sign.
Arc projectors commute; on each component they have
the same image by the cylinder handle isotopy.
The all-simple-root projected complex contains only
the oriented resolution: at a singular seam with two
incoming root-one labels, the elementary symmetric
relations of Mackaay--Vaz Figure 5 imply
$xyz=z=0$ and $xy+xz+yz=1=0$, so that summand
vanishes. Thus the all-one projected group is a free
rank-one integral group. Reidemeister equivalences
preserve it by the cylinder handle transport, with
scalar $\pm1$. Projected elementary cups, caps,
merges and splits have unit coefficients (the simple
idempotent has trace $-1$). One can insert projectors
on every intermediate component of the connected
movie: their handle realizations slide along the
connected surface onto the input root-one projector,
and idempotence removes the extra factors. Hence the
composite specializes to $\pm1$ on the rank-one line.
The original degree-zero scalar is therefore $\pm1$,
and the necessary based graded retract persists over
every prime field by reduction of the actual integral
movie maps.

We tested this retract in characteristics two and three,
using a fresh coefficient-specific foam computation
rather than reducing a rational simplified complex.
The chart $a=1$ keeps exact bivariate polynomial
coefficients in $b,c$; the homogeneous degree of each
basis arrow uniquely recovers the nonnegative exponent
of $a$. A Gaussian cancellation is made only for a
single invertible product foam between equal quantum
degrees, hence no positive power of $a$ or any other
nonconstant polynomial is divided out. The implementation
uses the previously validated universal foam relations
and the actual modular controls of the low-crossing
work.

For the actual marked $18nh\_00024996$, the degree-window
exports have 66 generators in both characteristics and
139 and 193 nonzero polynomial differential arrows,
respectively. Independent monic polynomial division
verifies the complete exported differential squares
to zero. The finite homogeneous degree-zero cycle
and covector kernels have dimensions 9 and 14 in both
characteristics, and their exact pairing has rank one
in each case; an explicit pair composes to scalar 1.
Thus the necessary universal modular retract condition
is compatible in these characteristics, and no new
smooth sliceness decision or actual retract realization
by a surface follows. No other native knot was tested
in this modular pilot.

\phantomsection\label{sec:new-lift-root-proof}
\paragraph{Individual lifted-knot obstruction when the capped ancestor is unknotted.}
Suppose the marked first link $D$ has two components and an actual cap ancestor is an unknot. Assume for contradiction the pure-fission/death continuation to $J$ exists with this ancestor capped. The preceding componentwise concordance construction gives an annulus from that ancestor to the split unknot and another annulus from the other component to $J$. For a prime power $k$, the previous cyclic branched-cover homology argument gives an actual rational homology cobordism between the two end $k$-fold branched covers, both $S^3$ because the branch knots are unknots. Pairwise linking zero implies that the second annulus lifts to $k$ disjoint annuli, each with one actual lifted knot at the upper end and one split copy of $J$ at the lower end. Forget all but one such annulus. Its exterior $C$ in the rational homology cobordism is a rational homology cobordism between ordinary knot exteriors (relative Mayer--Vietoris along the product normal tube), and their oriented meridians have the same image in $H_1(C;\mathbb Z)$ up to a coherent sign. This image generates $H_1(C;\mathbb Q)$ and hence has nonzero integral complexity $c$ in the free cyclic quotient of $H_1(C;\mathbb Z)$. Fix that quotient and use Laurent field $\mathbb Q(t)$, giving the same height $t^c$ on the actual end meridians. The exteriors of both end knots are acyclic over this field, by their usual Alexander presentations and the nonzero substitution. The relative chain complex of either exterior inclusion is also field-acyclic by augmentation rank comparison from its ordinary rational acyclicity. Thus $C$ is field-acyclic, as are the boundary torus and its vertical product. Milnor's torsion duality for a unitary acyclic coefficient system on an oriented compact four-manifold, or the acyclic case of Cha--Friedl arXiv:1001.0926~\cite{ChaFriedl6} Theorem~2.4, makes the torsion of $\partial C$ a norm modulo signs and powers of $t$. Multiplicativity along the acyclic boundary torus gives the product of the two end torsion classes. Since each knot exterior torsion is $\Delta(t^c)/(t^c-1)$ and the common denominator squared is a norm up to a Laurent unit, one obtains
\[
 \Delta_{\widetilde D}(t^c)\Delta_J(t^c)=\text{norm}
 \quad\text{modulo Laurent units and nonzero rational constants}.
\]
Here $\widetilde D$ is the chosen actual individual lift knot (with all other lifted components forgotten). Equivalently this is the ordinary rational Fox--Milnor relation with common nonzero complexity. The actual concordance of $J$ and the knot $U$ at the original upper end allows replacing $\Delta_J$ by $\Delta_U$ modulo norms.

A root on the unit circle of odd multiplicity in the actual product $\Delta_{\widetilde D}(z)\Delta_U(z)$ precludes this relation for every nonzero complexity: choose any $c$th root on the unit circle, where the derivative of $t^c$ is nonzero, hence multiplicity is unchanged, while a norm of a rational Laurent function has even valuation at a unit-circle root. The latter follows because a real rational coefficient polynomial has conjugate roots with equal multiplicities, so reciprocal substitution interchanges the given root with its conjugate. Thus independently certify an odd-multiplicity unit-circle root exactly (not by approximate proximity), and a single lift with such a root excludes the specified capped ancestor under the assumed pure continuation. This gate does not presuppose the lower or upper is slice, does not exclude mixed movies, and does not exclude other possible capped ancestors without independent checks.

Actual computation can use the marked presentation of the cyclic covering-link exterior: fill every other lifted meridian (retain the chosen marked meridional class) to get the complement of the chosen knot in the upper branched $S^3$. These are meridional, not longitudinal, fillings; normal closure is sufficient since one slope per forgotten torus is primitive. Recompute the integral height and primitive knot meridian marking on that filled presentation, then use the full exact one-variable Fox determinantal divisor and its rational factorization. No unmarked identification of a foreign knot is needed.

\phantomsection\label{sec:new-lift-root-two-ND}
\paragraph{Two exact individual lifted-knot pilots.}
In the two previously marked first links the ordered branch component~1 is an actual unknot, with linking zero verified independently. For cyclic branched degrees $2$ and $3$ we used the two native Schreier presentations of the actual lifted-link exterior, filled every lifted meridian except that in sheet~0, and retained that actual positively oriented primitive meridian (all marking scales equal one). Deck translation identifies the chosen lift with the other lifts as unoriented knots in the actual branched $S^3$, so one lift per degree suffices. The exact filled Fox matrices yield the usual knot Alexander orders (up to Laurent units)
\[
 pq(t^2-2t+2)(2t^2-2t+1)\quad(24996),\qquad
 (t^2-3t+1)^2\quad(3185119).
\]
Here $p=t^2-t-1$ and $q=t^2+t-1$. This agrees in both degrees and both native presentations for each row. All eight received exact independent cyclic-edge/meridional filling, Fox identity, and unimodular polynomial-operation replays. For $24996$ the product with the actual upper Alexander order has odd irreducible factors only $p,q$ (each exponent three); for $3185119$ only $p,q$ (each exponent one). These odd factors are not reciprocal, and hence have no roots on the unit circle; all other factors have even exponent. Both rows therefore give non-detections for the specified capped ancestor, not slice or concordance claims.

\phantomsection\label{sec:new-odd-beta-primary-review}
\paragraph{Primary-theorem audit of odd conditions.}
The proof of Grlj, arXiv:2612.13936v2~\cite{Grlj}, Theorem 4.1,
constructs the specific integral class $w=F_S(1)$ in bidegree $(0,1)$
using the punctured smooth slice-disk concordance $S:U\to K$.
Its integral direct-summand property and vanishing $e_*$-image are
stated in parts (a) and (b); the proof explicitly identifies its
reduction with the usual mod-two cobordism image.
Since it is a generator of an integral direct summand, its reduction
is nonzero by the coefficient sequence. The same proof's use of
Theorem 3.2 concerns the ordinary even Steenrod square.
For the odd conditions, Sarkar--Scaduto--Stoffregen,
arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}, Theorem 1.3, asserts naturality of the action of
both copies of the mod-two Steenrod algebra under the usual mod-two
Khovanov cobordism map. Their preprint Lemma 5.10 (published
Lemma 5.11) supplies the odd lift of the map of the fixed movie.
This is the unreduced theory. Independently, Dunfield--Lipshitz--Sch\"utz,
arXiv:2312.09114v3~\cite{DLSLocal}, Proposition 3.4, proof diagram (3.5),
explicitly proves commutativity of the same-movie chain maps in
integral odd, common mod-two, integral even and Bar--Natan complexes.
In particular no independence of the integral odd map from the movie
is required. Thus $\rho(w)$ lifts to an integral odd class and
has vanishing odd Bockstein. The classical identification of
$\mathrm{Sq}^1$ with the coefficient Bockstein is on the odd
CW complex with its integral cellular cochains; equivalently
it is computed by halving the differential of a zero-one lift.
The same argument at every coefficient exponent gives the higher
odd integral-lift condition, so long as all spaces are transported
to the common actual diagrammatic mod-two homology.
For the two odd second-square operations defined by Sch\"utz
~\cite[Theorem 4.6]{SchutzOddSquares}, Theorem 4.6 proof explicitly proves their
commutation with link-cobordism maps via movie moves and short
exact sequences of 1-flow categories. Accordingly both are
necessary outgoing constraints on this same class, provided
the actual signed framed combinatorial construction is correct.
The mirror pairing criterion uses Grlj Theorem 3.1(iii),
the reverse punctured-disk return map $\pm\mathrm{id}$, together
with ordinary mirror duality and compatible basepoint multiplication.
For the actual accepted odd-Bockstein-only cases $17nh\_2815526$
and $17nh\_0088648$ no mirror-pairing or degree-two odd-square
assumption is needed; the independent raw Bockstein pairings
already have full column rank respectively six and three.
Finite mod-eight parity spaces are only necessary superspaces
of integral $e_*$-kernel reductions; nothing in this argument
infers integral lifts from finite-ring solutions, or sliceness
from a surviving vector. The prior computations and their
independent opposite-global-type checks are retained.
No primary-theorem logical gap was found. Correct the author
name for arXiv:2312.09114~\cite{DLSLocal} in the higher-lift insert from
Dai--Lipshitz--Sarkar to Dunfield--Lipshitz--Sch\"utz.

\phantomsection\label{sec:new-4720-modular-nd}
\paragraph{Modular compatibility of the genus-one handle polynomial
for \(13n_{4720}\).}
Using the actual integral refinement of the universal handle
pairing above, we generated the full based universal complexes
over \(\mathbb F_2[b,c]\) and \(\mathbb F_3[b,c]\), separately
from their integral local foam construction, with full homogeneous
lifts. These are not reductions of the earlier rationally
cancelled matrix. In both fields the actual native complexes have
67 generators, with respectively 100 and 94 nonzero aggregated
arrows. The degree-four vector/covector solution dimensions are
43 and 3, and the simple-root evaluation pairing has rank one
in each. The degree-eight product spans have dimension nine and
contain the nonzero polynomial
\((3x^2-2ax-b)^2\) in their respective quotient rings.
Moreover an explicit single vector/covector pair realizes this
polynomial in each field, not merely a linear combination of
products. Independent full monic polynomial division confirms
both matrices square to zero, exact finite-field column reduction
verifies both kernel dimensions, and an independent reduction
checks the two explicit handle-square compositions.
The genus-one control trefoil has such a pair in both fields;
the known genus-two \(T(2,5)\) has no degree-four covector in
either, and the product span fails to contain the nonzero target.
The actual \(13n_{4720}\) result is therefore compatible with
the integral genus-one necessary condition in both tested
characteristics, as it is rationally. This does not construct a
smooth surface or decide its ordinary four-ball genus.

\phantomsection\label{sec:new-cable-detour-nd}
\paragraph{Bounded mixed-movie repair of the cable first link.}
For the actual first link of $19nh\_003185119$ from signed band $471c1f\_0\_0$, the identified cable component $J=17ns\_29$ was left as a cylinder, and the other component $A$ is an actual unknot. A proposed ordinary concordance would start with the original oriented fission, then create a new circle $B$, merge $B$ into $A$, and cap the resulting split unknot. This is a mixed movie rather than the old pure-fission/death continuation. For three distinct actual birth-loop detours, the first mixed Reidemeister-II move brings the born circle across a strand of $J$, and the second attaches its detour across a strand of $A$; all subsequent oriented fusion bands attach only the born component and $A$. The earlier cap-only birth-loop trials did not have this first cable-supported move. Both local inverse Reidemeister-II moves and the old labeled crossing port graph are verified; the subsequent oriented merge preserves all inherited directed crossing data and cable component marking.

The bounded family contained 55,43,43 actual band specs in the three detours, respectively. There were 141 attempted merges, 132 already-seen simplified diagram signatures (including returns to the original first link) and nine remaining raw two-component endpoint records. These nine each have the desired cable component and an individually unknotted potential cap component. No literal preferred-longitude word reduction gave a cap. More strongly, all nine endpoints have a verified actual preferred-longitude image in $\operatorname{PSL}_2(\mathbb F_7)$ represented by $\left(\begin{smallmatrix}2&5\\0&4\end{smallmatrix}\right)$, not $\pm I$. Every marked signed Wirtinger relation and the component's actual preferred longitude were checked independently, together with the marked birth/merge path and the isolated unknot component. By null-homotopy of the preferred longitude of a split unknot, these are exact exclusions of an immediate split cap on these nine literal endpoints. The $S_5$ search was bounded ND. No inference is made from the signature deduplication about the number of knot/link isotopy classes, from non-detection about any other paths, or about later mixed or nontrivial slice caps. No ordinary source sliceness conclusion is obtained.

\phantomsection\label{sec:new-84344-direct-nd}
\paragraph{One-sided combined test on $19nh\_000084344$.}
On the actual marked native diagram in quantum grading one,
the mod-eight ordinary $e$-annihilation congruences
have a parity image of dimension eleven. The full outgoing
joint Steenrod/Bockstein matrix has rank five, independently
checked over $\mathbb F_2$. Its allowable kernel has
dimension six. This single-side necessary condition does not
obstruct smooth sliceness and no opposite-side or additional
filtered calculation is asserted. The complete raw compressed
matrices are retained, with an independent rank check but
without independent reconstruction of the entire large
native signed cube. Earlier incomplete direct $q=1$ attempts
had no completed output and are not counted again.

\phantomsection\label{sec:new-directional-ribbon-link-longitude}
\paragraph{Directional obstruction to a birth/merge repair of a nonsplit cap.}
Let $D$ be an actual ordered oriented link, and suppose there were a componentwise ribbon concordance from $D$ to $D'$ (the movie has births and oriented merges only, no deaths or splitting saddles; each connected surface component is an annulus). Write $C$ for its exterior. By the usual complementary handle construction, relative to $E_D$ a surface minimum contributes a handle of index~1 and a surface saddle a handle of index~2, with no other relative handles. Both inclusions of the link exteriors are integral homology equivalences: decompose the ambient $S^3\times I$ into $C$ and product normal annulus tubes, intersecting along the product vertical tori. Relative to either end, the ambient product, tube pairs, and intersection pairs are acyclic; the relative Mayer--Vietoris sequence gives the assertion. Thus the relative $1/2$-handle complex has a square integer differential with determinant $\pm1$. In the induced relative presentation
\[
 \pi_1(C)=\bigl(\pi_1(E_D)*F(x_1,\ldots,x_b)\bigr)/
 \langle\!\langle w_1,\ldots,w_b\rangle\!\rangle,
\]
this differential is the exponent-sum matrix of the $w_j$ in the new letters $x_i$: it is obtained by abelianizing the attaching loops and setting the old group generators to zero in relative degree one. In particular no assumption that $\pi_1(E_D)\to\pi_1(C)$ is already injective is used.

Given any homomorphism $\rho\colon\pi_1(E_D)\to Q$ to a finite group, embed $Q$ faithfully in $U(N)$ by its regular permutation representation. Replace all constants in the words $w_j$ by these matrices. The system of equations $w_j=1$ over $U(N)$ has a simultaneous solution by Gerstenhaber--Rothaus~\cite{GerstenhaberRothaus1962}: the exponent-sum matrix is nonsingular. For clarity, the associated word map $U(N)^b\to U(N)^b$ has nonzero rational degree because $U(N)$ is connected (so constants are homotopic to the identity) and its rational cohomology is an exterior Hopf algebra on odd primitive generators, on each of whose $b$ copies the induced map is the exponent-sum matrix. Hence the degree on the top exterior product is, up to sign, a positive power of its nonzero determinant, and the word map is surjective. A solution supplies a homomorphism $\pi_1(C)\to U(N)$ whose restriction to $\pi_1(E_D)$ is exactly the embedded finite representation. This is the standard relative-presentation argument for ribbon injections; we require only the extension of the given finite representation, not any new claim about injection for arbitrary concordances.

For each component, the vertical boundary of its oriented normal annulus tube identifies the two meridians and identifies any longitudinal section at one end with a section at the other, possibly differing from its preferred longitude by an integral meridian twist. The preferred longitudes of the two ends in fact identify up to coherent orientation and conjugation, with no extra meridian power. To see this, $H_1(C;\mathbb Z)$ is freely generated by the common oriented meridians; in each end knot/link exterior the component's preferred longitude has zero coefficient in its own meridian coordinate (zero framing). Any residual integer twist would be the difference of these two own-meridian coefficients, hence zero by the two homology equivalences. The other meridian coordinates, which are the pairwise linking numbers, agree as well. This checks the actual peripheral section rather than identifying an arbitrary longitude up to a possible twist.

If the indicated component of $D'$ is a split unknot, its preferred longitude is null-homotopic in $E_{D'}$, so the corresponding preferred longitude of $D$ is null-homotopic in $C$. But if it had a nonidentity image under the actual finite representation $\rho$, the faithful embedding and extension just established make this impossible. Thus a single nonidentity finite image of that preferred longitude prohibits \emph{every} componentwise ribbon concordance of $D$ to a link with that corresponding component a split unknot. One can also combine this argument with residual finiteness of link groups to recover the usual lower-group injection, but no residual-finiteness theorem is needed once the explicit finite witness is known.

This applies to the actual $19nh\_003185119$ first link from band $471c1f\_0\_0$: the indicated unknotted ancestor has the verified $\operatorname{PSL}_2(\mathbb F_7)$ preferred-longitude image represented by $\left(\begin{smallmatrix}2&5\\0&4\end{smallmatrix}\right)\not\sim I$. It therefore cannot be repaired by any number of births and oriented merges arranged as a componentwise ribbon concordance preserving the other ancestor and then an immediate split-unknot cap. The nine explicit born-loop detours give concrete instances, but this stronger obstruction does not depend on their bounded search. It does not constrain arbitrary further mixed saddles or a nontrivial slice cap attached after such a ribbon concordance, and gives no ordinary sliceness conclusion for the original knot.

\phantomsection\label{sec:new-low16-343580-upper}
\paragraph{Partial derivative compression for $16n343580$.}
The even-only Grlj obstruction independently proves smooth
nonsliceness. A connected orientable genus-three native Seifert
surface has the actual primitive disjoint V-isotropic cut system
branch1068, variant0, with rational track lengths $(11,16,15)$.
The explicit 2628-tetrahedron refinement and actual 3748-tetrahedron
slit marker identify the derivative in $S^3$. Meridional deletion
of actual marked cusp 2 leaves $F(a,b)$ peripheral presentation
$(a^{-1},1),(b,1)$, meridian determinant $-1$ and independently
recognized meridional $S^3$ filling. Thus both preferred longitudes
bound disjoint exterior disks, and their zero surface framings
give two disjoint nonseparating compressions. The resulting smooth
surface has genus one, so $g_4^{\rm sm}(16n343580)=1$ while
$g_4^{\rm top}=0$ by its Alexander polynomial.

\phantomsection\label{sec:new-3936-mutation-disjoint-nd}
\paragraph{Conway-sphere-disjoint band pilot.}
Using the previously marked two-mutation presentation of the known slice control
$13n_{3934}$, we enumerated 67,139 bounded distinct mutant band specifications.
We retained 1,500 specifications with embedded dual-face cores satisfying the
following conservative geometric tests through both inverse mutations: all
attached and traversed edges are internal to the same tangle side (no cut edge);
the successive core chords in each face are pairwise nonalternating; and these
chords do not alternate with any chord of the actual Conway circle in that face.
Each inverse port permutation, face reflection, and interior height reversal is
recorded. Both coherent signs of the bounded twist parameter are checked where
appropriate; each candidate on the original native $13n_{3936}$ diagram is
checked as an actual oriented band, independently of any mutation inference.

The 1,500 retained band specifications have lengths 2--6 in counts
44, 102, 296, 616, 442. On the slice mutant 1,049 have nonzero linking and
451 lack a complete unlink reduction in the bounded simplification. They induce
2,492 literal evaluations on the original diagram, comprising 1,510 distinct
original band specifications; 1,056 distinct ones have nonzero linking, and
454 are linking-zero with no complete two-component unlink reduction in
this bounded search. The independent replay checks all 1,500 mutant bands,
all 2,492 original evaluations, and all intermediate/core cut-chord constraints
using separate planar half-edge face cycles. Fifty-one distinct original bands
have a single split unknot cap; no complete two-cap movie was obtained.
These are bounded search outcomes, neither an obstruction to arbitrary such
bands nor a slice verdict. The proof uses actual marked original band movies,
not preservation of smooth sliceness under mutation.

The remaining 51 distinct one-cap terminal diagrams all return to the
\emph{original} oriented marked knot $13n_{3936}$: 30 by strict
Reidemeister-reduced planar signatures and 21 by exact signed
meridian--longitude-preserving combinatorial isometries of the recorded
canonically retriangulated exteriors (both maps $+I$ or $-I$ accepted).
All 51 were independently reconstructed from their recorded terminal PDs.
Consequently these are self-concordance routes, not a ribbon concordance
to an independently known slice lower. In particular no smooth
slice classification is obtained.

\phantomsection\label{sec:new-3864539-q4p5-nd}
\paragraph{Additional actual fourfold order-five test for
\texttt{19nh\_003864539}.}
The actual native knot has Alexander polynomial
\[
 (t^3-3t^2+2t-1)(t^3-2t^2+3t-1).
\]
The previous reciprocal-factor calculation excluded
one branch by the fourfold order-five nonnorm test,
but not the opposite branch. Simultaneous opposite-sign
native crossing switches $12,18$ (zero-based) give an
actual unknot, and the actual marked crossing-circle
construction gives the
fourfold surgery exterior with 140 tetrahedra and
Smith invariants $(1,1,1,1,1,1,5,245)$.
The 5-primary character space has dimension two over
$\mathbb F_5$. Direct deck permutations of the actual
tetrahedral covering and the rational surgery linking
pairing give exactly two invariant isotropic character
lines, with representatives in actual lifted-circle order
\[
 L_1:(0,0,0,0,1,2,4,3),\qquad
 L_2:(1,3,4,2,4,2,1,3).
\]
Each has one full four-character orbit under the deck
group (negation is included).

The independently marked preferred longitude and meridian
give the zero-surgery presentation. Thirty-three literal
Tietze substitutions reduce the original 47-generator
presentation to fourteen generators. Both representatives
are acyclic at free-axis parameter $T=1$; the independent
finite-character pivot ranks are 14 out of 14.
The first representative has actual Laurent order away
from $T=1$, up to Laurent monomial units,
\[
 T^4+\frac{294}{71}T^3+\frac{546}{71}T^2+
 \frac{294}{71}T+1.
\]
Its exact multiplicity-one factor is independently checked
against the full Laurent row presentation. At residue
prime 29 this gives precisely the earlier nonnorm
polynomial $T^4+7T^3+13T^2+7T+1$; the persistent
finite-residue witness applies to this same actual line.
Thus the branch identity is determined by the exact
order of the actual marking and not by choosing a
generator of the deck group up to inversion.

For $L_2$, write $b=\zeta_5^2+\zeta_5^3$.
The actual Laurent order away from $T=1$ is
\[
 (T-2-b)^2(T-1+b)^2.
\]
The rank drop at each displayed nonzero linear factor
is one. The direct exact truncated local module at
that factor has length two, equalling the upper bound
from the chosen actual maximal minor. Hence these
multiplicities are exact rather than upper bounds.
The two linear roots are reciprocal and neither lies on
the unit circle; the computed order is a norm.
In particular this specific nonnorm or odd unit-circle
local-length test is inconclusive.

For the remaining $L_2$ representative, the actual
eight-active-component sublink has a 140-tetrahedron
marked exterior. The independent dense relative
calculation gives relative signature $-1$, nullity zero
and total correction constant $39$. Two independent
sign-refined weighted Conway-phase calculations give
the same regular congruence $\rho\equiv0\pmod4$ for
each of the four linking-compatible assignments.
Actual preferred-longitude shear encoding before
meridional filling and exact peripheral isometries
identify these assignments with the correct marked
deck orbit. The congruence does not establish the
integer defect as zero or obstruct sliceness.
\par
A single bounded attempt to recover an actual planar
diagram for the marked eight-component sublink, at
seed 62439117 and the 300-second limit, did not produce
a diagram or a full colored signature. Thus the actual
integer regular defect remains undetermined. In addition
the 5-primary torsion grows in the next doubling cover
(the fourfold and eightfold absolute ordinary resultants
have 5-adic valuations 2 and 6 respectively), so the
constant-primary transfer closure from the preceding
examples cannot be applied to this knot. There is no
ordinary sliceness or higher-tower conclusion, and no
new rank contribution. These exact and bounded results
are archived in
\path{DG_20261224_3864539_Q4_P5_Bounded_Replay.zip}\hyperlink{dg-replay-A0219}{\textsuperscript{\scriptsize\sffamily A0219}}.

\phantomsection\label{sec:new-low16-753199-exact}
\paragraph{A smooth genus-one determination for $16n753199$.}
For the native direct marked diagram the integral mod-eight
$e_*$-annihilation and cycle equations leave a necessary parity
space of dimension five. Independent raw signed Frobenius replay
of the 23 residual source lifts and 45 target duals has 274
raw constraints and nonunit diagonal with fourteen entries 2
and four entries 4, giving the same five-dimensional parity
space. Independent literal even Steenrod-square graph and
dual evaluations give a $49\times5$ matrix of rank five:
zero-based rows $3,11,13,35,42$ have determinant one modulo two.
Grlj, arXiv:2612.13936v2~\cite{Grlj}, Theorem 4.1(a)--(c), Lemma 4.3(3)
therefore obstruct smooth sliceness. The odd operations are
not needed here.
A separately checked native crossing switch (zero-based crossing
9, negative crossing) has an actual marked endpoint $12a377$,
known smoothly slice. An explicit independently replayed
endpoint coherent band \texttt{0916\_0\_-1} has linking-zero
two-component fission; the actual preferred-longitude null
relations and component deletion certificates exhibit the
two unlink caps, giving a ribbon disk for the endpoint.
The one-crossing cobordism yields smooth four-ball genus
at most one. Thus $g_4^{\rm sm}=1$; the source is already
topologically slice, so $g_4^{\rm top}=0$. No order claim is made.

\phantomsection\label{sec:new-low16-753258-exact}
\paragraph{A smooth genus-one determination for 16n753258.}
The native direct diagram gives a necessary mod-eight parity space of dimension
5 for the integral $e_*$-annihilated slice class. Independent raw
signed Frobenius replay uses 23 source lifts and 45
target duals, giving 208 constraints and nonzero diagonal
14 entries 2, 4 entries 4. Independent literal even Steenrod-square graph and dual evaluation
gives a 49 by 5 matrix of rank 5;
zero-based rows 2,16,18,36,39 give a determinant-one minor modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3), arXiv:2612.13936v2~\cite{Grlj},
therefore obstruct smooth sliceness. No odd operation is needed.
The independently replayed actual crossing switch (zero-based index 10, sign -1) yields the marked endpoint 12a-377, with the cited smooth slice status or exact unknot recognition. Its actual coherent band \texttt{0916\_0\_-1} and exact split-unknot cap certificates independently give a ribbon disk for this endpoint.
The one-crossing genus-one cobordism proves the upper bound. Consequently
$g_4^{\rm sm}=1$ and the previously known topological sliceness gives
$g_4^{\rm top}=0$. The native Seifert genus is 5. No order claim is made.

\phantomsection\label{sec:new-low16-294778-exact}
\paragraph{A smooth genus-one determination for 16n294778.}
The native direct diagram gives a necessary mod-eight parity space of dimension
3 for the integral $e_*$-annihilated slice class. Independent raw
signed Frobenius replay uses 9 source lifts and 15
target duals, giving 39 constraints and nonzero diagonal
5 entries 2, 1 entries 4. Independent literal even Steenrod-square graph and dual evaluation
gives a 15 by 3 matrix of rank 3;
zero-based rows 1,8,13 give a determinant-one minor modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3), arXiv:2612.13936v2~\cite{Grlj},
therefore obstruct smooth sliceness. No odd operation is needed.
The independently replayed actual crossing switch (zero-based index 1, sign -1) yields the marked endpoint 12n-24, with the cited smooth slice status or exact unknot recognition. Its actual coherent band \texttt{1a29\_0\_1} and exact split-unknot cap certificates independently give a ribbon disk for this endpoint.
The one-crossing genus-one cobordism proves the upper bound. Consequently
$g_4^{\rm sm}=1$ and the previously known topological sliceness gives
$g_4^{\rm top}=0$. The native Seifert genus is 4. No order claim is made.

\phantomsection\label{sec:new-low16-81429-exact}
\paragraph{A smooth genus-one determination for 16n81429.}
The native mirror diagram gives a necessary mod-eight parity space of dimension
2 for the integral $e_*$-annihilated slice class. Independent raw
signed Frobenius replay uses 5 source lifts and 12
target duals, giving 6 constraints and nonzero diagonal
2 entries 2, 1 entries 4. Independent literal even Steenrod-square graph and dual evaluation
gives a 14 by 2 matrix of rank 2;
zero-based rows 3,6 give a determinant-one minor modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3), arXiv:2612.13936v2~\cite{Grlj},
therefore obstruct smooth sliceness. No odd operation is needed.
The independently replayed actual crossing switch (zero-based index 11, sign 1) yields the marked endpoint unknot, with the cited smooth slice status or exact unknot recognition.
The one-crossing genus-one cobordism proves the upper bound. Consequently
$g_4^{\rm sm}=1$ and the previously known topological sliceness gives
$g_4^{\rm top}=0$. The native Seifert genus is 4. No order claim is made.

\phantomsection\label{sec:new-low16-842282-lower}
\paragraph{The knot $16n842282$.}
Its Alexander polynomial is one. The actual signed native and
mirror diagrams have independently reconstructed mod-eight integral
lift parity dimensions sixteen and four, with even Steenrod-square
ranks zero and three. The associated ordinary mirror $X$-pairing
on the two even-killed spaces of dimensions sixteen and one is
identically zero, verified directly on actual complementary circle
partitions and raw supports. The paired annulus return argument,
using only the even Steenrod square and ordinary Frobenius duality,
therefore gives smooth nonsliceness. Topological sliceness follows
from $\Delta=1$; no stronger smooth genus claim follows from the
obstruction alone.

\phantomsection\label{sec:new-low16-842282-upper2}
\paragraph{Partial derivative compression for $16n842282$.}
The paired even-only obstruction gives the lower bound one; the
Alexander polynomial is one. A connected oriented genus-three
native Seifert surface has the actual primitive disjoint Seifert-null
cut system branch1040, variant0, with track lengths $(25,26,59)$.
The 3416-tetrahedron native refinement and 4786-tetrahedron
actual slit marking identify the derivative in $S^3$. All three tested
two-component sublinks failed the implemented unlink-certification
procedure; this is not a nonsliceness proof for those sublinks.
Retaining actual marked cusp0, with cusps1 and2 filled meridionally,
gives a knot exterior with group $F(a)$, peripheral pair $(a,1)$,
meridian determinant one, and independently recognized meridional
$S^3$ filling. A single disjoint zero-framed compression yields a
connected genus-two surface in the standard smooth ball.
Thus $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq2$.

\phantomsection\label{sec:new-low16-39336-lower}
\paragraph{The knot $16n39336$.}
This is the sixteen-crossing native nonalternating knot, not
$13n3936$. Its Alexander polynomial is one. On the actual signed
native and mirror diagrams the independently reconstructed integral-lift
mod-eight parity spaces have dimensions four and fourteen. The actual
even Steenrod-square ranks are three and zero, respectively.
The even-killed spaces therefore have dimensions one and fourteen.
The raw ordinary mirror $X$-pairing is the zero $1\times14$ matrix;
the actual complementary-resolution partitions and the product
pairings are independently checked. The paired slice-annulus return
argument rules out smooth sliceness, while the Alexander polynomial
gives topological sliceness.

\phantomsection\label{sec:new-low16-39336-upper}
\paragraph{Partial derivative compression for $16n39336$.}
The paired even-only Grlj obstruction gives smooth nonsliceness.
A genus-four native Seifert surface admits an actual primitive
disjoint Seifert-null system, branch1089 variant0, with track lengths
$(22,30,37,45)$. An exact 4920-tetrahedron native refinement and
actual slit marking identify the four-component derivative in $S^3$.
Meridionally deleting actual marked cusp3 leaves the three components
with $F(a,b,c)$ presentation and peripheral pairs
$(a,1),(c^{-1},1),(b,1)$, meridian determinant one and independently
recognized meridional filling $S^3$. The preferred longitudes bound
disjoint exterior disks, giving three simultaneously unlinked
nonseparating, zero-framed compression curves. The connected
compressed surface has genus one. Hence $g_4^{\rm sm}(16n39336)=1$
and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-74566-lower}
\paragraph{A smooth nonsliceness determination for $16n74566$.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation
parity space of dimension four. Independent raw signed Frobenius
replay reconstructs the 19 source lifts and 31 target duals, 89 raw
constraints, and diagonal with thirteen entries 2 and two entries 4.
Independent literal even Steenrod-square graph replay and dual
pairing yields the actual $31\times4$ matrix of rank four;
the recorded binary minor has determinant one.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) therefore obstruct
smooth sliceness. The source is topologically slice, with
native three-genus five. Pending a new upper construction,
the exact smooth interval is $[1,5]$, and no ribbon or order
conclusion is asserted.

\phantomsection\label{sec:new-low16-82498-lower}
\paragraph{A smooth nonsliceness determination for 16n82498.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 19 source lifts and 31 target
duals, 143 constraints, and diagonal 13 entries 2, 2 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 31 by 4 matrix of rank 4, with zero-based
minor rows 6,7,12,16 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-40850-exact}
\paragraph{The knot $16n40850$.}
The actual signed native and mirror diagrams have independently
reconstructed mod-eight integral-lift parity dimensions four and
fourteen, with even Steenrod-square ranks three and zero.
The resulting even-killed spaces have dimensions one and fourteen,
and their actual ordinary mirror $X$-pairing is identically zero.
The paired return argument gives smooth nonsliceness, and the
Alexander polynomial one gives topological sliceness.
The actual marked crossing change at crossing 15 produces
$12n_4$, with canonical peripheral matrix $-I$. The latter is
known ribbon by the explicit ribbon disk in An et al.~\cite{AnEtAlRibbon12},
Table 3 and Figure 11(e), p.~29, which gives ribbon number four.
Thus the crossing supplies a smooth genus-one upper bound.
Our additional direct bounded one-band disk search on the endpoint
did not detect a ribbon disk; the upper here uses the published
disk, not a new disk certificate. Consequently
$g_4^{\rm sm}(16n40850)=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-7596809-order2-nd}
\paragraph{An actual full-axis order-two non-detection for
\texttt{19nh\_007596809}.}
The native knot has Alexander polynomial
$(t^2-3t+1)^2$. The earlier actual marked cubic covering
surgery, recovered from native crossing switches $0,13$
(zero-based), has Smith invariants $(1,1,1,1,16,16)$.
The actual tetrahedral covering deck permutations preserve
the marked surgery linking form. Their action on the
order-two character group has no fixed nonzero character:
the three characters are one orbit.

For clarity, this proves uniqueness of the invariant
metabolic subgroup, not merely uniqueness of a chosen
trial character. Write $H=(\mathbb Z/16)^2$ for the
actual torsion and $d$ for a deck generator. Its dual
action is irreducible modulo two, hence so is its action
on $H/2H$. The endomorphism $d-1$ is invertible
on $H$ (invertibility modulo two suffices for this
finite 2-primary group). From $d^3=1$ it follows that
$d^2+d+1=0$ on $H$. Thus $H$ is a module over
$\mathbb Z_2[\zeta_3]/16$; picking a vector nonzero
modulo two gives an orbit basis modulo two, and by
Nakayama over $\mathbb Z/16$ this makes $H$ a free
rank-one module over that ring. Since
$\mathbb Z_2[\zeta_3]$ is the unramified quadratic DVR,
its invariant subgroups here are the images of powers
of its uniformizer two. The unique invariant subgroup
of the requisite order $16$ is $4H$. It is isotropic
because the linking form on $H$ has exponent dividing
16. Therefore every order-two character annihilates
the unique possible deck-invariant metabolizer,
and one deck-orbit representative covers all three.
In actual lifted-circle order it is
$(0,1,1,0,1,1)$.

The actual marked zero-surgery group and nineteen
literal Tietze substitutions give a reduced
eight-generator presentation. Independent raw prefix
Fox calculations verify the selected Laurent minor
\[
 2T^{13}(T-1)^4 .
\]
It is nonzero and its only possible unit-circle support
is $T=1$. There is no singularity at the regular
full-axis value $T=-1$. At $T=1$ the finite-character
pivot (rather than the disappearing axis pivot) gives
exact truncated cokernel dimensions $1,2,2$ at lengths
one, two and three. Independent exact prefix Fox
blocks verify the true local length two. Thus this
local test detects no odd length.

We used the actual full-axis regular value $-1$ and
marked order-two character. The relative surgery
contribution is independently recomputed from dense
rational Fox cochains and has total correction constant
$5$ with full twisted nullity zero. The active marked
sublink has five components and 77 tetrahedra. Two
sign-refined Conway phases at this active sublink are
singular; this does not imply singularity of the actual
full marked surgery. We instead construct a connected
orientable normal Seifert surface with one boundary
curve at each actual cusp. Independent literal gluing
and peripheral cohomology checks certify Euler
characteristic $-27$ and the five actual boundary
components. The exact normal cup-product matrix
calculation gives the ordinary active-link signature
$-5$, with its own nullity one. The independent rational
inertia calculation is $(9,13,1)$ on the residual
form and $(1,2,0)$ on the boundary contribution.
Consequently the actual regular full-axis defect is
$-5+5=0$ and the full-surgery nullity is zero.
This is non-detection on the required order-two
character orbit. The earlier auxiliary closed/singular
signature range is not used for an ordinary conclusion.

There is a restricted stable-primary consequence:
$|\operatorname{Res}(t^2-3t+1,t^3-1)|=16$,
and the two roots of $t^2-3t+1$ modulo two have
order three. Every higher tripling resultant factor
$t^{2\cdot3^k}+t^{3^k}+1$ for $k\geq1$ is nonzero
there, so the 2-primary torsion order of the $3$-power
covers stays $16^2$. By the previously established
prime-to-torsion degree transfer and Shapiro argument,
the cyclic-cover transfer identifies that 2-primary
torsion and scales its linking pairing by an odd unit.
The invariant metabolizer and its character orbit
pull back accordingly. The ordinary
Levine--Tristram signature is zero, because the
ordinary Alexander polynomial has no unit-circle
roots. The regular defect is constant on the acyclic
unit circle minus $1$ and we have evaluated it as zero.
Under scalar restriction the local support $T=1$
maps to $1$, and its even length two is unchanged
because there is no other unit-circle support;
the regular induced defect is the matching sum of
lower regular defects with the induced ordinary
baseline subtracted, all zero. Thus the specific
regular-signature and odd unit-circle local-length
tests give no obstruction on this pulled-back
order-two orbit at any $3$-power degree. This does not
exhaust order-four or higher characters, other primes,
singular character invariants, or ordinary sliceness.
The native source remains unresolved. The complete
actual marked matrices, one normal-surface run and
independent replays are in
\path{DG_20261224_7596809_Q3_P2_Regular_Tower_Replay.zip}\hyperlink{dg-replay-A0226}{\textsuperscript{\scriptsize\sffamily A0226}}.

\phantomsection\label{sec:new-7596809-order4-nd}
\paragraph{Mixed order-four local check for
\texttt{19nh\_007596809}.}
In the actual marked cubic-cover presentation of the
preceding result, the unique invariant metabolizer is
$4H\subset H=(\mathbb Z/16)^2$. Every order-four
character kills $4H$. Direct reduction of the actual
signed surgery matrix modulo four gives sixteen
characters, twelve of exact order four. The actual deck
and sign action has two six-character orbits. The
representative $(1,1,2,3,3,2)$ in recorded lifted-circle
order belongs to the mixed-color orbit, distinct from
the earlier equal-color tests.

For this single mixed representative we used the same
actual marked zero-surgery presentation and exact
coefficient-field Laurent Fox rows, now over
$\mathbb Q(i)[T^{\pm1}]$. The independently verified
selected maximal minor is
$2iT^{13}(T-1)^4$, a nonzero Laurent polynomial with no
unit-circle root other than $T=1$. At $T=1$ use
the nontrivial finite-character pivot instead of the
axis pivot. The exact truncated cokernel dimensions
are $1,2,2$ at lengths one, two and three, giving
true local length two. Both the full minor and the
truncated ranks are independently reproduced from
the nineteen literal Tietze substitutions by direct
prefix Fox arithmetic over $\mathbb Q(i)$.
Thus this mixed order-four character also yields
no odd unit-circle local obstruction. No regular
signature calculation, additional character, new
normal surface or higher coefficient-enlargement
obstruction was claimed here. Ordinary sliceness
remains unresolved. See
\path{DG_20261224_7596809_Mixed_Order4_Local_ND_Replay.zip}\hyperlink{dg-replay-A0225}{\textsuperscript{\scriptsize\sffamily A0225}}.

\subsection{Partial framed-unlink compression as a genus upper bound}\label{sec:new-partial-compression-method-overview}
\label{sec:partial-framed-unlink-compression}
The following construction is useful independently of a full derivative
or ribbon-disk search. Suppose $F\subset S^3$ is a connected oriented
Seifert surface of genus $g$ with one boundary component, and that
$\gamma_1,\ldots,\gamma_r\subset F$ are simultaneously embedded,
pairwise disjoint curves whose integral homology classes span an
independent primitive sublattice, with zero restricted Seifert pairing.
Suppose also that their actual sublink in $S^3$ is an unlink.
Then $g_4^{\rm sm}(\partial F)\leq g-r$.
Indeed, independence of the classes implies that cutting along these
curves leaves a connected surface: a disconnected cut surface would
give a nonzero oriented boundary relation among the classes. The
unlink disks can be taken simultaneously disjoint, and the zero
surface framings agree with the disk framings. Push the surface into
a collar of $S^3$ and compress along two framed parallel copies of
each unlink disk. The result is a connected smoothly embedded
orientable surface in the standard $B^4$, with the same boundary
and genus $g-r$. In particular, it is not necessary to know that the
complete derivative link bounds disjoint slice disks.

For the actual marked complement, one convenient sufficient unlink
certificate is a free presentation of rank $r$, with all actual
preferred longitude words trivial, and with the actual meridian
fillings giving $S^3$. Dehn's lemma gives proper exterior disks
bounding those longitudes; an innermost-circle argument makes them
pairwise disjoint. The preferred annuli then recover simultaneous
unlink disks. Meridional deletion of an unwanted marked component
means actual filling of its meridian followed by the inherited
peripheral marking, not unmarked complement matching.
The normal surface, rational arc gluings, integral slope matrix and
the meridian/longitude transport must be verified before applying
this observation.

\begin{center}
\begin{tabular}{lrrrrl}
Knot & $g$ & branch & arc count & retained cuffs & prior upper search\\
\hline
$16n540299$ & 4 & 1003 & 106 & $0,1,2$ & crossing changes ND\\
$16n745705$ & 4 & 1054 & 114 & $0,1,3$ & 136 switches ND\\
$16n778376$ & 4 & 1017 & 108 & $0,2,3$ & 446 switches ND\\
$16n343580$ & 3 & 1068 & 42 & $0,1$ & prior upper lookup ND
\end{tabular}
\end{center}
All branch variants are zero. Each system of all $g$ curves was
independently verified to be disjoint, primitive and Seifert-null,
so the conclusion is unchanged by a permutation between geometric
curves and marked cusp indices. The selected sublink is verified by
an actual marked meridional deletion and an independently checked
free-group presentation with empty preferred longitude words.
For $16n745705$, the first tested triple was not certified as an
unlink; for $16n778376$, the first two triples were not certified.
For $16n343580$, the initial five attempted native normal-surface
models did not have the requisite genus; a further bounded search
found the model used. These failures are retained. The independently
verified even-only Grlj obstructions supply the lower bound one
for each of the four knots. Since all have Alexander polynomial one,
they have topological four-ball genus zero and smooth four-ball
genus exactly one. This table is a set of four actual certificates,
not a claim that such a partial unlink exists on every surface or
for every Alexander-trivial knot.
The same one-shot procedure subsequently certified an actual three-unlink
in branch1089, variant0, of the genus-four surface for $16n39336$,
with 134 rational arcs. The required upper bound one is again
independent of any complete derivative slice claim.
For $16n842282$, branch1040, variant0, on a genus-three surface
(110 arcs), all three tested two-cuff subsets remained uncertified
by the bounded unlink recognizer. However, meridional deletion of
two marked cusps leaves a verified actual unknot with empty preferred
longitude and $S^3$ filling. One compression reduces the smooth upper
bound from three to two; the independent smooth nonslice obstruction
therefore gives only the interval $[1,2]$. This is a useful limitation
of the procedure and not an exact genus-one determination.
Further independently checked examples of the same genus-one construction
are $16n828124$ (genus4, branch1098, 190 arcs, retained actual
cusps012), $16n905143$ (genus4, branch1090, 86 arcs, retained023),
$16n205928$ (genus3, branch11077, 132 arcs, retained01),
$16n304610$ (genus4, branch1015, 99 arcs, retained023), and
$16n801052$ (genus4, branch1049, 131 arcs, retained013).
The full selected derivative need not be slice. In particular, the
genus-five example $16n619732$ has a primitive rank-four actual
system (branch1013) whose full link is rejected by the componentwise
Alexander-rank gate, but its literal first three tracks form an
actual verified three-unlink; this gives smooth upper two, not one.
Similarly $16n809394$ (genus4, branch1021) has four tested triples
uncertified but an actual pair02 unlink, yielding smooth upper two.
All upper-two cases retain their independent smooth lower one
and are recorded as intervals rather than exact genus-one values.

\phantomsection\label{sec:new-low16-111976-exact}
\paragraph{A smooth genus-one determination using the same-class odd Bockstein.}
The native marked mirror of $16n111976$ gives a necessary mod-eight
$e_*$-annihilation parity space of dimension eight. Independent raw
signed Frobenius replay reconstructs the 22 source lifts and 36 target
duals, 285 actual constraints, and nonzero diagonal with twelve
entries 2 and two entries 4. The even Steenrod square has only rank
six on this space. Instead apply the odd Bockstein to the same mod-two
class of the punctured slice-disk concordance: Grlj's Theorem 4.1
proof, Dunfield--Lipshitz--Sch\"utz arXiv:2312.09114v3~\cite{DLSLocal} Proposition 3.4
diagram (3.5), and Sarkar--Scaduto--Stoffregen arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}
Theorem 1.3 and preprint Lemma 5.10 (published Lemma 5.11)
supply a nonzero class in the integral $e_*$ kernel whose reduction
lifts to an integral odd cocycle, and hence has odd Bockstein zero.
The independent literal signed exterior-algebra replay uses a
reversed cube cochain gauge. All 50 raw target duals annihilate
the incoming mod-two differential; all eight zero-one lifts
have even odd differential, and dividing by two and reducing
gives actual mod-two cocycles. The independently reproduced
$50\times8$ odd-Bockstein matrix has rank eight; zero-based
minor rows $3,25,26,33,38,39,44,45$ have determinant one modulo two.
Thus no nonzero necessary slice-map class survives and the knot
is smoothly nonslice. The actual native crossing switch at
zero-based index 13 (positive crossing) yields the actual marked
knot $13n37$; a freshly verified coherent band
\texttt{002e\_0\_0} and two actual unlink caps give its ribbon disk.
The crossing cobordism proves $g_4^{\rm sm}\leq1$, hence equality.
The source is already topologically slice, $g_4^{\rm top}=0$,
with three-genus four. No order assertion follows.

\phantomsection\label{sec:new-low16-828124-lower}
\paragraph{The knot $16n828124$.}
For this distinct Alexander-trivial knot the actual signed native
and mirror integral-lift mod-eight parity spaces have dimensions
twelve and four; their even Steenrod-square ranks are zero and
two. The independently reconstructed raw even-killed spaces thus
have dimensions twelve and two. The actual ordinary mirror
$X$-pairing matrix is zero on this entire $12\times2$ space,
with exact complementary-resolution partitions and labels verified.
The paired slice-annulus return argument gives smooth nonsliceness.
Its topological four-ball genus is zero by $\Delta=1$.

\phantomsection\label{sec:new-low16-828124-upper}
\paragraph{Partial derivative compression for $16n828124$.}
The independent paired even-only Grlj obstruction gives the lower
bound one. The actual genus-four native Seifert surface supports
a disjoint primitive Seifert-null system, branch1098 variant0, with
track lengths $(25,49,47,69)$. The exact 5268-tetrahedron refinement
and 7336-tetrahedron actual slit-marking construction identify the
derivative in $S^3$. Meridional deletion of actual marked cusp3
leaves a three-component sublink with free group $F(a,b,c)$ and
peripheral pairs $(a,1),(b^{-1},1),(c^{-1}b^{-1},1)$; its meridian
determinant is one and meridional filling is independently
recognized as $S^3$. Disjoint exterior disks with the zero
surface framings give three nonseparating compressions, so the
connected resulting surface has genus one.
Thus $g_4^{\rm sm}(16n828124)=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-58556-exact}
\paragraph{Same-class odd-Bockstein smooth genus-one determination for 16n58556.}
The actual marked native mirror gives a necessary mod-eight parity space of dimension
8 for the integral $e_*$-annihilated slice-map class. The independent
raw signed Frobenius replay reconstructs 22 source lifts and
36 target duals, 206 constraints and
diagonal 12 entries 2, 2 entries 4. The actual same punctured-slice-disk movie supplies a
nonzero reduction of the integral $e_*$-kernel class which lifts to an
integral odd cocycle: Grlj arXiv:2612.13936v2~\cite{Grlj} Theorem 4.1 proof,
Dunfield--Lipshitz--Sch\"utz arXiv:2312.09114v3~\cite{DLSLocal} Proposition 3.4
diagram (3.5), and Sarkar--Scaduto--Stoffregen arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}
Theorem 1.3, preprint Lemma 5.10 (published Lemma 5.11).
Thus the odd Bockstein must annihilate this very class.
The independent actual exterior-algebra differential in reversed cube
cochain gauge checks closure of all 50 raw target duals and
reproduces all 8 Bockstein columns. The matrix has rank 8,
with zero-based rows 8,26,29,33,38,41,44,46 a determinant-one binary minor.
This obstructs smooth sliceness without relying on either second square.
The actual native crossing switch, zero-based index 12
of sign 1, yields the independently marked endpoint 13n-37.
A freshly verified coherent band \texttt{002e\_0\_0} and actual two unlink
caps give a ribbon disk for that endpoint. The one-crossing genus-one
cobordism proves $g_4^{\rm sm}\leq1$, hence equality.
The source is already topologically slice, with native three-genus 4.
No concordance-order claim follows.

\phantomsection\label{sec:new-low16-59925-exact}
\paragraph{Same-class odd-Bockstein smooth genus-one determination for 16n59925.}
The actual marked native mirror gives a necessary mod-eight parity space of dimension
8 for the integral $e_*$-annihilated slice-map class. The independent
raw signed Frobenius replay reconstructs 22 source lifts and
36 target duals, 194 constraints and
diagonal 12 entries 2, 2 entries 4. The actual same punctured-slice-disk movie supplies a
nonzero reduction of the integral $e_*$-kernel class which lifts to an
integral odd cocycle: Grlj arXiv:2612.13936v2~\cite{Grlj} Theorem 4.1 proof,
Dunfield--Lipshitz--Sch\"utz arXiv:2312.09114v3~\cite{DLSLocal} Proposition 3.4
diagram (3.5), and Sarkar--Scaduto--Stoffregen arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}
Theorem 1.3, preprint Lemma 5.10 (published Lemma 5.11).
Thus the odd Bockstein must annihilate this very class.
The independent actual exterior-algebra differential in reversed cube
cochain gauge checks closure of all 50 raw target duals and
reproduces all 8 Bockstein columns. The matrix has rank 8,
with zero-based rows 9,26,29,33,38,41,44,46 a determinant-one binary minor.
This obstructs smooth sliceness without relying on either second square.
The actual native crossing switch, zero-based index 10
of sign 1, yields the independently marked endpoint 13n-37.
A freshly verified coherent band \texttt{002e\_0\_0} and actual two unlink
caps give a ribbon disk for that endpoint. The one-crossing genus-one
cobordism proves $g_4^{\rm sm}\leq1$, hence equality.
The source is already topologically slice, with native three-genus 4.
No concordance-order claim follows.

\phantomsection\label{sec:new-low16-912996-exact}
\paragraph{The knot $16n912996$.}
The actual signed mirror diagram has mod-eight integral-lift parity
dimension two, with independently reconstructed even Steenrod-square
rank two. The two image columns have disjoint nonzero supports
in the sixteen retained target coordinates; for instance the
second and thirteenth rows form an identity minor. Grlj's necessary
slice-map condition fails, so smooth sliceness is excluded.
The independently replayed actual crossing change at crossing0
gives an unknot whose exterior is exactly recognized as the solid
torus. Thus $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$ because its
Alexander polynomial is one.

\phantomsection\label{sec:new-low16-297565-exact}
\paragraph{The knot $16n297565$.}
The actual signed mirror diagram gives mod-eight integral-lift
parity dimension four and independently verified actual even
Steenrod-square rank four. For example the image matrix, with
the four computed columns, has an invertible minor on rows
4,7,2,15 (one-based). Grlj's even necessary condition therefore
excludes smooth sliceness. An independently replayed actual
crossing change at crossing10 has exact solid-torus exterior,
so the endpoint is an unknot and gives smooth upper one.
Since the Alexander polynomial is one,
$g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-619732-lower}
\paragraph{The knot $16n619732$.}
The actual signed native diagram has mod-eight integral-lift
parity dimension two. The independent raw verification and
literal even Steenrod-square graph calculation give image rank
two (e.g. rows four and eight distinguish the two columns).
This contradicts the necessary Grlj slice-map condition,
so $g_4^{\rm sm}\geq1$. Since $\Delta=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-619732-upper2}
\paragraph{Partial derivative compression for $16n619732$.}
The Grlj even-only obstruction independently excludes smooth
sliceness. On a connected orientable native genus-five Seifert
surface (Euler characteristic $-9$), an actual rank-four primitive
disjoint Seifert-null system is represented by branch1013,
variant0. Its rational track lengths are $(13,59,42,53)$.
The full selected rank-four link fails the componentwise
Alexander-rank necessary condition for disjoint slice disks.
However, the actual sublink formed by the first three curves
has a literal independent polyhedral free presentation of rank
three. Its supplemental coned refinement (5300 tetrahedra) and
slit marker give the actual marked peripheral presentation
of $F(a,b,c)$ with pairs $(a,1),(bca^{-1},1),(b^{-1},1)$.
The meridional filling is recognized as $S^3$; all three preferred
longitudes are trivial. Hence these three zero-framed nonseparating
curves admit simultaneous compression in $B^4$, giving genus
two. Thus $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq 2$.
No assertion of exact smooth genus one or of a complete derivative
slice disk is made.

\phantomsection\label{sec:new-low16-74566-upper3}
\paragraph{A partial compression upper bound for $16n74566$.}
An exact native compact triangulation and primitive connected orientable
normal surface have Euler characteristic $-9$ and one boundary component,
identified with the native preferred longitude via the actual exterior
marking and meridional filling. Thus this is a genus-five Seifert surface.
The bounded primitive rank-four zero-framed system of rational polygon
tracks (25, 9, 30, 42 arcs) is independently checked to be disjoint,
with all four columns primitive as a sublattice and zero Seifert
restriction. The actual four-component link and three of its four
three-component sublinks are excluded as slice by independently replayed
multivariable rank witnesses; the remaining three-component sublink
has no such verdict. These failures concern only the chosen track system.
The first two-cuff sublink (tracks 25 and 9) is genuinely the unlink:
its independently reconstructed actual filled $S^3$ polyhedral
complement gives a group on 313 dual generators reduced by exact
Tietze operations to two generators and no relators, and its
meridian abelianizations form the basis $(1,0),(0,-1)$.
The explicit independently coned/slit-marked complement further
identifies the two actual meridians and preferred longitudes:
the marked five-tetrahedron exterior has group $F_2$ and peripheral
pairs $(a,1),(b,1)$; the actual meridional filling is $S^3$.
Dehn's lemma gives preferred disks, made disjoint by innermost-circle
surgeries, and the zero surface framings allow two parallel
copies of each spanning disk in a smaller standard smooth $B^4$.
The two independent nonseparating cutting curves leave the complement
of their annuli connected. Compressing the genus-five surface along
these four disks yields a genus-three surface. Hence
$g_4^{\rm sm}\leq3$. With the independently verified Grlj lower,
the smooth interval is now $[1,3]$, not exact one.

\phantomsection\label{sec:new-low16-82498-upper2}
\paragraph{A partial compression upper bound for $16n82498$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It gives a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (14, 13, 55, 80 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The full four-component
polyhedral link does not give an unlink certificate or a rank veto.
The first three-cuff sublink is genuinely the unlink:
the exact native $S^3$ polyhedral dual presentation has 425 generators,
reduced by exact Tietze operations to three generators and no relators,
verified by an independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has
sixteen tetrahedra and actual peripheral pairs $(C,1),(a,1),(B,1)$
in the free rank-three group, with actual meridian filling $S^3$.
The actual preferred longitudes thus bound mutually disjoint disks,
using Dehn's lemma and innermost-circle surgery. The zero surface
framings extend over smooth disks in the standard smaller four-ball.
Deleting annular neighborhoods of the three independent nonseparating
curves in the pushed-in genus-five surface and attaching two
disjoint normal parallel disk copies per cuff produces a connected
orientable genus-two surface with the original boundary.
Hence $g_4^{\rm sm}\leq2$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,2]$.
No assertion of genus one or of the full four-component derivative
being nonslice follows.

\phantomsection\label{sec:new-low16-634580-exact}
\paragraph{The knot $16n634580$.}
The signed native and mirror diagrams give independently reconstructed
mod-eight integral-lift parity dimensions sixteen and four,
with even Steenrod-square ranks zero and three. The ordinary
mirror $X$-pairing on the respective even-killed spaces of
dimensions sixteen and one is identically zero. The paired
return argument excludes smooth sliceness. A native marked crossing
change at crossing12 is identified by canonical peripheral matrix
$I$ with $13n_{835}$. An independent actual coherent band, recorded
as \texttt{030f\_0\_0}, fissions that knot into verified disjoint
unknot caps, so the endpoint is smoothly slice. The crossing gives
upper one, and since $\Delta=1$ the topological genus is zero.
Hence the smooth genus is exactly one.

\phantomsection\label{sec:new-low16-780357-exact}
\paragraph{The knot $16n780357$.}
The actual signed native and mirror diagrams yield independently
verified mod-eight integral-lift parity dimensions seventeen and
five, with even Steenrod-square ranks zero and three. Their
even-killed spaces of dimensions seventeen and two have identically
zero actual ordinary mirror $X$-pairing, independently reconstructed
from actual complementary resolution partitions. The paired
return argument excludes smooth sliceness. A marked crossing change
at crossing0 gives the mirror (if orientation is reversed) of
$11n_{21}$ by the canonical peripheral matrix
$\operatorname{diag}(1,-1)$; the distinction does not affect sliceness.
A literal independently checked coherent band
\texttt{001a\_0\_0} gives disjoint unlink caps for the reference.
Therefore the crossing supplies a smooth genus-one upper bound, and
$g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-661936-exact}
\paragraph{Same-class odd-Bockstein smooth genus-one determination for 16n661936.}
The actual marked native direct gives a necessary mod-eight parity space of dimension
7 for the integral $e_*$-annihilated slice-map class. The independent
raw signed Frobenius replay reconstructs 21 source lifts and
31 target duals, 141 constraints and
diagonal 12 entries 2, 2 entries 4. The actual same punctured-slice-disk movie supplies a
nonzero reduction of the integral $e_*$-kernel class which lifts to an
integral odd cocycle: Grlj arXiv:2612.13936v2~\cite{Grlj} Theorem 4.1 proof,
Dunfield--Lipshitz--Sch\"utz arXiv:2312.09114v3~\cite{DLSLocal} Proposition 3.4
diagram (3.5), and Sarkar--Scaduto--Stoffregen arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}
Theorem 1.3, preprint Lemma 5.10 (published Lemma 5.11).
Thus the odd Bockstein must annihilate this very class.
The independent actual exterior-algebra differential in reversed cube
cochain gauge checks closure of all 43 raw target duals and
reproduces all 7 Bockstein columns. The matrix has rank 7,
with zero-based rows 8,11,14,17,20,28,39 a determinant-one binary minor.
This obstructs smooth sliceness without relying on either second square.
The actual native crossing switch, zero-based index 8
of sign -1, yields the independently marked endpoint unknot.
 Exact marked endpoint slice status or solid-torus recognition supplies its disk. The one-crossing genus-one
cobordism proves $g_4^{\rm sm}\leq1$, hence equality.
The source is already topologically slice, with native three-genus 4.
No concordance-order claim follows.

\phantomsection\label{sec:new-low16-completed-rosters-nd}
\paragraph{Two completed disjoint low-sixteenth-crossing batches.}
On the additional thirty-knot initial roster, exact even operations and paired mirror tests detect sixteen ordinary smooth nonsliceness obstructions; fourteen are nondetections. Reusing the actual stored joint computations on those fourteen, adding the odd Bockstein to the even-square restrictions leaves a nonzero pairing in every case. No additional cube calculation is claimed. On the distinct fourteen-knot final roster, seven actual exact smooth genus-one results and two positive smooth-genus intervals are verified separately above and below, while all five remaining even/odd combined pairs have rank one. All fourteen have Alexander polynomial one; none of the nondetections proves sliceness. The immutable roster receipts list the signs, marked inputs, precise bounds, and individual archives: \path{DG_Low16_MoreBatch01_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1490}{\textsuperscript{\scriptsize\sffamily A1490}}, \path{DG_Low16_Batch01_Combined_Beta_ND_Replay.zip}\hyperlink{dg-replay-A1483}{\textsuperscript{\scriptsize\sffamily A1483}}, \path{DG_Phi6_Final14_Low16_Five_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A1575}{\textsuperscript{\scriptsize\sffamily A1575}}, and \path{DG_Phi6_Final14_Source_And_Archive_Index.zip}\hyperlink{dg-replay-A1576}{\textsuperscript{\scriptsize\sffamily A1576}}.

\phantomsection\label{sec:new-low16-826610-exact}
\paragraph{The knot $16n826610$.}
The independently reconstructed mod-eight integral lift parity
space on the signed native diagram has dimension three.
The actual even Steenrod-square image has rank three, for
example rows 14,16,7 (one-based) distinguish the three image
columns. Grlj's even necessary slice-map condition fails.
The actual marked crossing3 gives the mirror class of $8_{20}$
by canonical peripheral matrix $\operatorname{diag}(1,-1)$.
The independently checked coherent band \texttt{011d\_0\_0}
fissions the reference into actual disjoint unlink caps.
Hence the smooth genus is exactly one and, by Alexander
polynomial one, the topological genus is zero.

\phantomsection\label{sec:new-low16-905143-lower}
\paragraph{The knot $16n905143$.}
The native signed diagram gives independently reconstructed
mod-eight integral-lift parity dimension four and actual even
Steenrod-square image rank four. The exact even columns
are independent by their literal raw graph computation and
target dual projection. Thus Grlj's necessary condition for
a smooth slice map fails, proving smooth nonsliceness.
The Alexander polynomial is one, so $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-905143-upper}
\paragraph{Partial derivative compression for $16n905143$.}
The independent even Grlj obstruction supplies the smooth lower
bound one. An actual native genus-four Seifert surface admits
the primitive disjoint Seifert-null cut system branch1090,
variant0 (rational tracks of lengths $(19,16,29,22)$).
The 3740-tetrahedron refinement and 5268-tetrahedron actual
slit marker identify the actual four-component derivative in $S^3$.
The first two tested triples remained uncertified, but meridional
deletion of actual cusp1 leaves three components with $F(a,b,c)$
peripheral pairs $(b^{-1},1),(c,1),(a^{-1},1)$, meridian
determinant one, and independently recognized meridional filling
$S^3$. The three disjoint preferred exterior disks give simultaneous
zero-framed nonseparating compression to genus one.
Consequently $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-205928-lower}
\paragraph{The knot $16n205928$.}
The signed native and mirror diagrams have independently reconstructed
mod-eight integral-lift parity dimensions sixteen and five,
and actual even Steenrod-square ranks zero and two.
The literal ordinary mirror $X$-pairing on the resulting
even-killed spaces (dimensions sixteen and three) is identically
zero, with actual complementary-resolution partitions and labels
independently checked. The paired return argument rules out
smooth sliceness. Since $\Delta=1$, the topological genus is zero.

\phantomsection\label{sec:new-low16-205928-upper}
\paragraph{Partial derivative compression for $16n205928$.}
The independently verified paired even-only obstruction excludes
smooth sliceness. A connected oriented genus-three native Seifert
surface has an actual primitive disjoint Seifert-null cut system
branch11077, variant0, with rational track lengths $(47,44,41)$.
The 5000-tetrahedron native refinement and 7014-tetrahedron actual
slit marker identify the derivative in $S^3$. Meridional deletion
of actual marked cusp2 leaves a two-component sublink with
$F(a,b)$ peripheral pairs $(a,1),(b^{-1},1)$, integral meridian
determinant $-1$ and independently recognized meridional $S^3$
filling. The two disjoint preferred disks and the zero Seifert
framings yield simultaneous compression to a connected genus-one
surface. Hence $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-304610-lower}
\paragraph{The knot $16n304610$.}
On the actual signed native diagram the independently reconstructed
mod-eight integral-lift parity space is four-dimensional, and the
literal even Steenrod-square image matrix has rank four.
The necessary nonzero slice-map parity class cannot exist,
so the knot is smoothly nonslice. Since $\Delta=1$,
its topological four-ball genus is zero.

\phantomsection\label{sec:new-low16-304610-upper}
\paragraph{Partial derivative compression for $16n304610$.}
The independently verified even-only Grlj obstruction supplies
the lower bound one. The actual genus-four native Seifert surface
admits a primitive disjoint Seifert-null system, branch1015,
variant0 (track lengths $(15,40,26,18)$). Its exact 4416-tetrahedron
native refinement and 6218-tetrahedron slit marker identify the
four-component derivative in $S^3$. After the first two tested
triples remained uncertified, meridional deletion of actual marked
cusp1 gives the sublink with $F(a,b,c)$ peripheral pairs
$(a,1),(ac^{-1},1),(b^{-1},1)$, meridian determinant $-1$,
and independently recognized meridional $S^3$ filling.
The three disjoint preferred exterior disks and zero Seifert framings
produce simultaneous nonseparating compressions to genus one.
Thus $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-801052-lower}
\paragraph{The knot $16n801052$.}
The actual signed native and mirror diagrams have independently
verified mod-eight parity dimensions five and eighteen, and even
Steenrod-square ranks three and zero. The literal ordinary mirror
$X$-pairing on the resulting even-killed spaces of dimensions
two and eighteen is the zero matrix, as checked on the actual
complementary resolution partitions and raw supports.
The paired return argument excludes smooth sliceness, whereas
its Alexander polynomial one gives topological sliceness.

\phantomsection\label{sec:new-low16-801052-upper}
\paragraph{Partial derivative compression for $16n801052$.}
The independently verified paired even-only obstruction excludes
smooth sliceness. A connected genus-four native Seifert surface
supports the actual primitive disjoint Seifert-null system
branch1049, variant0, with rational track lengths $(13,36,58,24)$.
The 4968-tetrahedron native refinement and 6956-tetrahedron
actual slit marker identify the derivative in $S^3$.
The initial tested triple did not yield a verified unlink.
Meridional deletion of actual marked cusp2 gives the remaining
three-component sublink with $F(a,b,c)$ peripheral pairs
$(bc,1),(b^{-1},1),(a,1)$, meridian determinant one, and
independently recognized meridian-filled $S^3$.
The three disjoint preferred disks and zero surface framings
produce three simultaneous nonseparating compressions to genus one.
Thus the smooth genus is one, and the topological genus zero.

\phantomsection\label{sec:new-low16-697934-lower}
\paragraph{A smooth nonsliceness determination for 16n697934.}
The marked native direct gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 17 source lifts and 28 target
duals, 130 constraints, and diagonal 12 entries 2, 1 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 28 by 4 matrix of rank 4, with zero-based
minor rows 7,9,15,23 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-697942-lower}
\paragraph{A smooth nonsliceness determination for 16n697942.}
The marked native direct gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 17 source lifts and 28 target
duals, 108 constraints, and diagonal 12 entries 2, 1 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 28 by 4 matrix of rank 4, with zero-based
minor rows 7,9,15,23 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-698210-lower}
\paragraph{A smooth nonsliceness determination for 16n698210.}
The marked native direct gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 17 source lifts and 28 target
duals, 98 constraints, and diagonal 12 entries 2, 1 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 28 by 4 matrix of rank 4, with zero-based
minor rows 5,9,13,21 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-104935-lower}
\paragraph{A smooth nonsliceness determination for 16n104935.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 19 source lifts and 31 target
duals, 136 constraints, and diagonal 13 entries 2, 2 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 31 by 4 matrix of rank 4, with zero-based
minor rows 5,8,13,15 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-108315-lower}
\paragraph{A smooth nonsliceness determination for 16n108315.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 19 source lifts and 31 target
duals, 125 constraints, and diagonal 13 entries 2, 2 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 31 by 4 matrix of rank 4, with zero-based
minor rows 6,7,12,16 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-206942-lower}
\paragraph{Same-class odd-Bockstein smooth nonsliceness for 16n206942.}
The actual marked native direct gives a necessary mod-eight parity space of dimension
6 for the integral $e_*$-annihilated slice-map class. The independent
raw signed Frobenius replay reconstructs 26 source lifts and
31 target duals, 203 constraints and
diagonal 19 entries 2, 1 entries 4. The actual same punctured-slice-disk movie supplies a
nonzero reduction of the integral $e_*$-kernel class which lifts to an
integral odd cocycle: Grlj arXiv:2612.13936v2~\cite{Grlj} Theorem 4.1 proof,
Dunfield--Lipshitz--Sch\"utz arXiv:2312.09114v3~\cite{DLSLocal} Proposition 3.4
diagram (3.5), and Sarkar--Scaduto--Stoffregen arXiv:1801.06308~\cite{SarkarScadutoStoffregenOdd}
Theorem 1.3, preprint Lemma 5.10 (published Lemma 5.11).
Thus the odd Bockstein must annihilate this very class.
The independent actual exterior-algebra differential in reversed cube
cochain gauge checks closure of all 46 raw target duals and
reproduces all 6 Bockstein columns. The matrix has rank 6,
with zero-based rows 1,2,11,22,24,42 a determinant-one binary minor.
This obstructs smooth sliceness without relying on either second square.
The source is already topologically slice, with native three-genus 5.
The smooth genus interval is $[1,5]$ pending stronger actual upper construction.
No concordance-order claim follows.

\phantomsection\label{sec:new-low16-180598-lower}
\paragraph{A smooth nonsliceness determination for 16n180598.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 19 source lifts and 31 target
duals, 114 constraints, and diagonal 13 entries 2, 2 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 31 by 4 matrix of rank 4, with zero-based
minor rows 5,8,13,15 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-182521-lower}
\paragraph{A smooth nonsliceness determination for 16n182521.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 4. Independent raw signed Frobenius replay
reconstructs 19 source lifts and 31 target
duals, 115 constraints, and diagonal 13 entries 2, 2 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 31 by 4 matrix of rank 4, with zero-based
minor rows 6,7,12,16 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-747209-lower}
\paragraph{A smooth nonsliceness determination for 16n747209.}
The marked native mirror gives a necessary mod-eight $e_*$-annihilation parity
space of dimension 5. Independent raw signed Frobenius replay
reconstructs 23 source lifts and 34 target
duals, 502 constraints, and diagonal 15 entries 2, 3 entries 4.
Independent literal even Steenrod-square graph replay and dual pairing
gives the actual 34 by 5 matrix of rank 5, with zero-based
minor rows 0,10,16,17,18 determinant one modulo two.
Grlj's Theorem 4.1(a)--(c) and Lemma 4.3(3) obstruct smooth sliceness.
The source is topologically slice with native three-genus 5.
Pending a stronger upper construction, its smooth interval is $[1,5]$.
No ribbon or order assertion follows.

\phantomsection\label{sec:new-low16-697934-upper3}
\paragraph{A partial compression upper bound for $16n697934$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (18, 31, 61, 60 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
2-cuff sublink (zero-based cuffs 0,1) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 358 generators,
reduced by exact Tietze operations to 2 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(B,1), (Ab,1)$ in the free rank-2 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 2 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-3 surface with original boundary.
Hence $g_4^{\rm sm}\leq3$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,3]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-conway-ribbon-reviewer-guide}
\paragraph{A reproducible representative of an actual ribbon concordance.}
The immutable archive \path{DG_20261224_16n977108_Conway_Ribbon_Concordance_Replay.zip}\hyperlink{dg-replay-A0214}{\textsuperscript{\scriptsize\sffamily A0214}} contains a standalone signed native certificate for the ribbon concordance $11n_{34}\longrightarrow16n977108$ (allowing reversal of the Conway orientation). Its SHA-256 is \texttt{2a3b976b00eb9900b6c8534b}\allowbreak \texttt{35cdc8ac36db3aed33ba1119}\allowbreak \texttt{7d5fd4d6b8cee011}. The one-line receipt \path{standalone_replay.jsonl}\hyperlink{dg-replay-L314}{\textsuperscript{\scriptsize\sffamily L314}} contains the native PD, band, intermediate signed PD, cap meridional marking, Wirtinger relators and terminal marked exterior. In the original variant-0 record there are no additional Reidemeister redraws, local simplifications or height caps. The computation is displayed in the reverse direction: oriented fission of the native sixteen-crossing knot along band \texttt{0207080c\_3\_0}, followed by the split-unknot death, giving an actual twelve-crossing diagram of the Conway knot. The forward movie has one birth and one oriented fusion saddle, so is connected and orientable, with Euler characteristic zero and two boundary components. It is therefore a ribbon-concordance annulus. The dual-face path $(9,10,12,13,1)$ is simple, the internal two link arcs pass under the band (both literal 	exttt{arc\_is\_under} flags are true; this corrects a prose reversal in the earlier proof without changing any signed PD), the twist count is zero, and the oriented half-edge reconstruction tracks all 32 directed old strand visits.

The split cap is certified by the actual preferred longitude, not by Alexander polynomial one or failure of a finite test. The cap longitude is $x_7x_5^{-1}$ up to inverse/conjugacy convention; the two literal signed Wirtinger words at zero-based crossings 5 and 10 are $x_2^{-1}x_5x_2x_6^{-1}$ and $x_2x_6x_2^{-1}x_7^{-1}$. Substitution produces $x_5x_7^{-1}$; Dehn's lemma gives a disk bounded by the peripheral longitude, and attaching the peripheral annulus gives a disk in $S^3$ disjoint from the other component. Its regular neighborhood separates a split unknot. No planar Reidemeister sequence for this cap is claimed. The terminal PD has an actual marked combinatorial exterior identity with the independently pinned Conway PD, using meridian--longitude cusp map $-I$, which extends over meridional fillings. An additional check reverses the actual Conway PD strand directions with the corresponding 180-degree crossing-port rotations, verifies its marked map $-I$ from the pinned Conway orientation and the terminal map $+I$ to that explicit reverse. This is not a volume-only match. The canonical retriangulation and exact combinatorial map are independently decoded; a separate fully formal Pachner-move sequence for every canonicalization step is not included.

In the supplemental reviewer guide the entire original manifest was checked, the original standalone replay was byte-identical, and a further narrow checker independently traced the short longitude and verified the actual marked band and terminal identity. The machine-readable proof index includes exact PDs, directed movie stages, file hashes, record locators, tested software versions and replay commands. The representative is sufficient to verify this specific concordance and transfer Conway nonsliceness by Piccirillo's theorem; the genus-one upper bound and positive topological disk statement require their separate proofs. No claim is made that all historical diagram records were independently replayed by this audit, or that heuristic matches are concordance evidence.

\phantomsection\label{sec:new-148734-special-annulus-old-twins}
\paragraph{One marked special annulus realizes the two old trace siblings of $19nh\_000148734$.}
We performed a bounded independent construction from the shortest existing literal Hopf seed \texttt{4812\_0\_0} (nineteen crossing intermediate), rather than another dualizable-axis search. The signed band and actual Hopf reduction were previously independently verified. Applying the earlier special-annulus collar marking procedure at framing $k=-1$, the literal two-by-two crossing grids and their marked strip-face pairs yield a cofacial exterior attachment \texttt{48ec\_0\_1}. The native knot obtained by merging the two indicated original boundary circles is identified by an actual decorated meridian--longitude map $\pm I$ to the pinned $19nh\_000148734$ PD. Independent replay verifies all port rotations and oriented collar framings, the common exterior attaching face, the actual 23-move reduction of the original Hopf boundaries to a standard two-crossing Hopf diagram, and the two actual inner component markings. In the stored three-component diagram, the knot is component 0; the inner curves are components 1 and 2. The actual mutual linking of the stored inner components is $+1$; their conversion to the parallel-oriented theorem marking is $(1,-1)$, giving linking $k=-1$. Both source-to-inner linking numbers vanish. As explained in the accompanying special-annulus marking and sign arguments, these are the actual shrunken embedded Hopf annulus and its boundary collars, with an oriented band meeting the middle annulus only in ribbon intersections. Merely recognizing an unmarked Hopf link would not suffice.

With the parallel-oriented inner curves of this actual special annulus, the $n$-fold annulus twist has surgery coefficients $k+1/n$ and $k-1/n$. Take only $n=\pm1$. Reversing an inner component reverses both of its peripheral basis curves and does not change its unoriented filling slope. Thus the actual stored slopes for the positive twist are $(0,1),(-2,1)$ on components 1,2 respectively; for the negative twist they are $(-2,1),(0,1)$. The integral surgery matrices have determinant $-1$, and the zero source-to-inner linking vector gives zero longitude correction. Exact independent signed peripheral presentations, Smith computations, the primitive meridian/height-zero longitude check, and actual meridional $S^3$ recognition by Regina pass for both fillings, with independent native retriangulations and reversed fill order. The theorem for actual special-annulus presentations (Abe--Jong--Omae--Takeuchi, as in Tagami, arXiv:2010.13283v3~\cite{TagamiAnnulusDual}, Theorem~2.5; see also Miller--Piccirillo, arXiv:1702.03974~\cite{MillerPiccirillo545}, Theorem~6.2) gives the oriented zero-trace diffeomorphism. It is not inferred from equality of preferred zero surgeries.

The positive twist has an exact decorated meridian--longitude map $-I$ to the previously verified \emph{second} dualizable-pattern sibling of this source, and the negative twist has the same map to the previously verified \emph{first} sibling. Independent filling replay confirms both marked identities. The previously published-in-this-project exact $A_5$ representation counts (1380, 660, 900 for source, first twin, second twin respectively) already distinguish their three underlying knot types. The earlier 212- and 83-crossing displayed PDs of those two siblings remain their available literal diagram records; this pilot supplies no new smaller PD and no third distinct sibling. Thus there is an independent actual special-annulus realization of both already established trace siblings, as the two opposite unit twists of a single marked presentation. This is a useful geometrical consistency check, not a new ordinary sliceness decision or a ribbon concordance.

\phantomsection\label{sec:new-633-published-genus-one-transfers}
\begin{proposition}\label{prop:633-known-ribbon-smooth-genus-transfer}
There are $633$ knots in the original Dunfield--Gong
topologically slice, smoothly undecided population, outside the
$1429$ originally topologically undecided roster, for which the
current evidence gives both ordinary genus values $(0,1)$.
All of these smooth nonsliceness conclusions already follow from
Grlj's published obstruction and the recorded Dunfield--Gong
ribbon concordances. The contribution here is the explicit
identifier-level reconciliation of the exact positive genus
upper and lower bounds, not new direct nonsliceness obstructions.
\end{proposition}
\begin{proof}
In the complete pinned thirteen-crossing catalog the five knots
$13n_{65},\allowbreak 13n_{3871},\allowbreak 13n_{3872},\allowbreak 13n_{3897},\allowbreak 13n_{4582}$
have smooth four-ball genus one: the known Grlj smooth
nonsliceness supplies the lower bound, and the pinned
KnotInfo genus-one upper bound supplies the upper bound.
The data retain the exact PD identifiers and the prior
smooth interval crosswalk; each has Alexander polynomial one
and is locally flat slice. An ordinary smooth concordance
preserves the smooth and topological four-ball genera in both
directions, regardless of which end is the ribbon upper:
glue the concordance annulus (or its height reversal) to a
surface. Every one of the $633$ upper identifiers has a
direct published Dunfield--Gong ribbon edge to one of these
five marked lower identifiers. The exact archived source
rows record the single target and the band specification.
The same source identifiers and targets occur in Grlj's
archived published concordance crosswalk. Both joins are
verified in the accompanying replay; no new geometric movie is
claimed or required to infer the genus from the published
concordances. The counts, in the stated lower-knot order, are:
\[
\begin{array}{c|rrrrr|r}
 c&65&3871&3872&3897&4582&\text{total}\\\hline
18&59&40&56&40&36&231\\
19&139&47&70&45&101&402\\\hline
 &198&87&126&85&137&633
\end{array}
\]
All upper identifiers are distinct, originally marked
topologically slice and smoothly undecided, and outside both
the original 1429 and the separate currently accepted high
smooth-genus direct ledger. The table consolidates these values
from known bounds and published edges; it makes no claim
that all individual deductions were previously unknown.
\end{proof}

\phantomsection\label{sec:new-760139-sano-attributed}
\begin{proposition}\label{prop:760139-sano-attributed-smooth-genus}
The census knot $19nh_{000760139}$ has smooth four-ball genus one.
This smooth nonsliceness is a previously reported result of Sano,
not an additional new direct obstruction of this paper. Its ordinary
locally flat sliceness is not decided by this argument.
\end{proposition}
\begin{proof}
Sano's Proposition~6.10 and Table~3 in \cite{SanoCensus}
identify this exact native Dunfield--Gong identifier among the
knots with $r(K)=0$, and Corollary~6.7 excludes smooth sliceness.
Proposition~6.8 makes the invariant unchanged by reversal and
mirror, so the orientation convention for the census diagram
does not change the obstruction. The source row, which has
Seifert genus seven, was originally undecided in both categories.
Our archival genus-one upper proof already supplies one literal
Reidemeister-II addition followed by changes at zero-based
crossings 0 and 11 of the resulting 21-crossing diagram, with
original signs $-1$ and $+1$. The two switches give a knot identified
with the known smoothly slice $12n_{721}$ by exact simplicial
meridian--longitude-preserving maps of its marked exterior
(the replay obtains both $+I$ and $-I$). Concatenating the two
crossing-change movies and a smooth disk for $12n_{721}$
gives an immersed oriented disk in $B^4$ with two double points
of opposite signs. Removing neighborhoods of the preimages and
tubing the opposite-sign double points together gives an embedded
oriented genus-one surface. The usual local tubing operation is
performed along a simple arc joining the points with interior
disjoint from the surface; it cancels the two oriented double-point
obstructions in that single handle. This upper bound, together
with the cited published nonsliceness, establishes the result.
The frozen native PD, literal redraw and switch records,
pinned slice endpoint, and independent signed peripheral replay
are included in the accompanying archive. No new evaluation of
Sano's lower-bound invariant is claimed here.
\end{proof}

\phantomsection\label{sec:new-g5-206942-697942-compression-nd}
\paragraph{Bounded partial-compression search on two further genus-five knots.}
For each of $16n206942$ and $16n697942$, the native genus-five
Seifert model was obtained and primitive rank-four zero-Seifert-form
lattices were enumerated in the stated bounded flag and spine roster.
The selected cheapest actual track realizations did not yield four
simultaneously embedded disjoint cuffs. Consequently no sublink cap
search was undertaken on a claimed actual four-cuff system, and no
stronger upper bound follows from these searches. Their independently
obstructed smooth genus intervals remain $[1,5]$; this does not exclude
other partial compressions or other geometric realizations of flags.

\phantomsection\label{sec:new-low16-698210-upper2}
\paragraph{A partial compression upper bound for $16n698210$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (27, 36, 34, 65 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
3-cuff sublink (zero-based cuffs 0,1,2) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 351 generators,
reduced by exact Tietze operations to 3 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(BAca,1), (b,1), (Acc,1)$ in the free rank-3 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 3 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-2 surface with original boundary.
Hence $g_4^{\rm sm}\leq2$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,2]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-104935-upper3}
\paragraph{A partial compression upper bound for $16n104935$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (8, 27, 43, 61 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
2-cuff sublink (zero-based cuffs 0,1) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 354 generators,
reduced by exact Tietze operations to 2 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(aB,1), (B,1)$ in the free rank-2 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 2 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-3 surface with original boundary.
Hence $g_4^{\rm sm}\leq3$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,3]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-108315-upper2}
\paragraph{A partial compression upper bound for $16n108315$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (5, 18, 20, 42 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
3-cuff sublink (zero-based cuffs 0,1,2) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 312 generators,
reduced by exact Tietze operations to 3 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(b,1), (A,1), (C,1)$ in the free rank-3 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 3 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-2 surface with original boundary.
Hence $g_4^{\rm sm}\leq2$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,2]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-180598-upper3}
\paragraph{A partial compression upper bound for $16n180598$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (12, 26, 44, 18 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
2-cuff sublink (zero-based cuffs 0,1) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 367 generators,
reduced by exact Tietze operations to 2 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(B,1), (A,1)$ in the free rank-2 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 2 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-3 surface with original boundary.
Hence $g_4^{\rm sm}\leq3$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,3]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-182521-upper2}
\paragraph{A partial compression upper bound for $16n182521$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (7, 23, 30, 19 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
3-cuff sublink (zero-based cuffs 0,1,3) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 326 generators,
reduced by exact Tietze operations to 3 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(Cb,1), (c,1), (a,1)$ in the free rank-3 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 3 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-2 surface with original boundary.
Hence $g_4^{\rm sm}\leq2$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,2]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-747209-upper2}
\paragraph{A partial compression upper bound for $16n747209$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-9$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-five Seifert surface.
One bounded selected rank-four system of actual rational polygon
tracks (12, 14, 36, 38 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
3-cuff sublink (zero-based cuffs 0,1,3) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 361 generators,
reduced by exact Tietze operations to 3 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(A,1), (CAB,1), (B,1)$ in the free rank-3 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 3 independent
nonseparating curves in the pushed-in genus-five surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-2 surface with original boundary.
Hence $g_4^{\rm sm}\leq2$. Together with the independently established
smooth nonsliceness lower bound, the interval is $[1,2]$.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-low16-809394-lower}
\paragraph{The knot $16n809394$.}
The actual signed native and mirror diagrams provide
independently reconstructed mod-eight parity dimensions
thirteen and five, with even Steenrod-square ranks zero
and two. The actual ordinary mirror $X$-pairing on their
even-killed spaces of dimensions thirteen and three is
identically zero, independently verified on the literal
complementary-resolution partitions. The paired annulus
return argument excludes smooth sliceness. The Alexander
polynomial one gives topological genus zero.

\phantomsection\label{sec:new-low16-809394-upper2}
\paragraph{Partial derivative compression for $16n809394$.}
The independent paired even-only Grlj obstruction proves smooth
nonsliceness. The actual genus-four native Seifert surface admits
a disjoint primitive Seifert-null system, branch1021, variant0,
with rational tracks of lengths $(34,39,34,55)$. The exact
5708-tetrahedron native refinement and 8012-tetrahedron marked
slit construction identify the derivative in $S^3$.
The four tested three-component sublinks did not yield verified
unlink certificates, nor did the first tested pair. Retaining
actual marked cusps0 and2 (meridional deletion of cusps1 and3)
gives the actual sublink group $F(a,b)$ with peripheral pairs
$(b,1),(a^{-1},1)$, meridian determinant one and independently
recognized $S^3$ meridional filling. Two disjoint zero-framed
nonseparating compressions therefore give a genus-two surface.
Thus $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq2$;
no exact smooth genus-one claim.

\phantomsection\label{sec:new-low16-107590-lower}
\paragraph{The knot $16n107590$.}
The actual signed native diagram has independently reconstructed
mod-eight integral-lift parity dimension one, generated by
$(0,0,0,1,0,0)$. The actual literal even Steenrod-square image
is a nonzero column, hence injective on the necessary parity
space. Grlj's smooth slice-map condition fails, proving
smooth nonsliceness. The Alexander polynomial one implies
topological genus zero.

\phantomsection\label{sec:new-low16-107590-upper}
\paragraph{Partial derivative compression for $16n107590$.}
The independent even-only Grlj obstruction gives smooth
nonsliceness. The actual genus-four Seifert surface admits
a primitive disjoint Seifert-null system, branch1066,
variant0, with rational track lengths $(19,11,19,34)$.
The 4164-tetrahedron exact refinement and 5898-tetrahedron
actual slit-marker construction identify the derivative in $S^3$.
The first tested triple was not certified as an unlink; meridional
deletion of actual marked cusp2 gives three remaining components
with $F(a,b,c)$ peripheral pairs $(c,1),(ab,1),(b^{-1},1)$,
meridian determinant $-1$ and independently recognized meridional
$S^3$ filling. The three disjoint preferred exterior disks and zero
surface framings yield simultaneous nonseparating compression to
genus one. Thus $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-138944-lower}
\paragraph{The knot $16n138944$.}
The actual signed native and mirror diagrams have independently
verified mod-eight parity dimensions five and fourteen; their
even Steenrod-square ranks are two and zero. On the resulting
even-killed spaces of dimensions three and fourteen the literal
ordinary mirror $X$-pairing is identically zero, independently
reconstructed using actual complementary-resolution partitions.
The paired return argument excludes smooth sliceness. Its
Alexander polynomial one gives topological genus zero.

\phantomsection\label{sec:new-low16-138944-upper}
\paragraph{Partial derivative compression for $16n138944$.}
The independent paired even-only obstruction supplies smooth
lower bound one. A genus-four native Seifert surface admits the
actual primitive disjoint Seifert-null system branch1074,
variant0, with tracks of lengths $(35,37,49,38)$.
The exact 5000-tetrahedron refinement and 6988-tetrahedron
actual slit marking identify the derivative in $S^3$.
The first two tested triples remained uncertified; deleting
actual marked cusp1 meridionally leaves a three-component sublink
with $F(a,b,c)$ peripheral pairs
$(a^{-1},1),(ac^{-1}b,1),(ac^{-1},1)$, meridian determinant one,
and independently recognized meridional filling $S^3$.
The three disjoint preferred disks and zero surface framings
allow simultaneous nonseparating compression to genus one.
Thus $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-74839-exact}
\paragraph{The knot $16n74839$.}
The actual signed mirror diagram has independently reconstructed
mod-eight parity dimension three and actual even Steenrod-square
rank three, proving failure of the necessary smooth slice-map
condition. An independently marked crossing change at crossing12
has solid-torus exterior, so its endpoint is an unknot.
Together with $\Delta=1$, this gives smooth four-ball genus one
and topological four-ball genus zero.

\phantomsection\label{sec:new-low16-780745-exact}
\paragraph{The knot $16n780745$.}
The independently reconstructed signed native and mirror mod-eight
integral-lift parity spaces have dimensions five and nineteen,
with actual even Steenrod-square ranks three and zero respectively.
The resulting two- and nineteen-dimensional even-killed spaces have
zero ordinary mirror $X$-pairing, as verified using the complementary
resolution partitions of the signed diagrams. The punctured-disk return
pairing excludes smooth sliceness. A marked crossing change at
crossing 8 has solid-torus exterior, giving the genus-one upper bound.
Together with $\Delta=1$, this proves $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-six-shadow-nonsplit}
\paragraph{Six new smooth lower-target pairs with a nonsplit cap obstruction.}
The current standard smooth nonslice census and the original separate
topologically slice, smoothly unresolved source cohort give six new
18-crossing upper diagrams and known 16-crossing lower targets:
\[
\begin{array}{l|r|r}
\text{upper native identifier}&\text{lower identifier}&
\text{actual marked terminal links}\\\hline
18\mathrm{nh}\_03337795&16\mathrm n912996&48\\
18\mathrm{nh}\_02194153&16\mathrm n745705&44\\
18\mathrm{nh}\_03449081&16\mathrm n905143&60\\
18\mathrm{nh}\_19949503&16\mathrm n842282&34\\
18\mathrm{nh}\_03497144&16\mathrm n698210&50\\
18\mathrm{nh}\_07097041&16\mathrm n108315&48
\end{array}
\]
Here the lower-target direction is the reverse of a proposed fission and
cap. Each upper has original Alexander polynomial one, empty recorded
Dunfield--Gong concordance and ribbon-concordance fields, and no tracked
smooth sliceness determination in the frozen global crosswalk.
Each pair passes the native signed Alexander quotient and bigraded knot
Floer necessary tests; deleting the two indicated upper crossings yields
the full signed lower shadow (up to global signs and cyclic
reparametrization). Shadow erasure is a selector, not a geometric move.

The bounded actual multiedge arc-cut search examines 5620 proposed
coherent bands, producing 500 actual zero-linking two-component links
after the abstract component-order filters. For the 284 retained links
in the table, one component is independently verified to be an unknot
by literal Reidemeister moves, and the other is exactly identified with
the corresponding known nonslice lower, allowing the recorded global
mirror/reversal marking. All 284 actual native coherent bands are
separately reconstructed with their oriented old strands and embedded
dual face path. Of the companion identifications, 72 are literal planar
signed identities after recorded reductions and 212 are exact marked
combinatorial canonical-triangulation identities.

Nevertheless, on each of these 284 actual terminal links, the preferred
longitude of the unknotted component has nonidentity image under an
explicit homomorphism of its full link group to $A_5$. The raw signed
Wirtinger relators, preferred longitude with self-writhe correction,
literal unknot reduction, and every permutation equation are checked
independently. A split unknot would have a nullhomotopic preferred
longitude in the full link exterior, so each of these particular links
is nonsplit. This is a route-specific obstruction to the proposed
one-fission split-unknot cap, not an obstruction to smooth concordance,
ordinary sliceness, or the existence of another ribbon movie. In
particular no new lower-target concordance, genus, order, or rank claim
is made. The finite rejection is on all 284 distinct attempted marked
band records, not merely on 142 selected reduced diagram presentations.

\phantomsection\label{sec:new-first-link-relative-veto}
\paragraph{A further relative split-concordance veto on the first pair.}
The preceding finite preferred-longitude certificates also prohibit a
componentwise birth-and-merge repair ending in a split unknot, by the
directional ribbon-link longitude argument. To test whether a nontrivial
smooth-slice companion could avoid that obstruction, take the fifteen
retained reduced diagram representatives of the 48 marked candidate
first links from \(18\mathrm{nh}\_03337795\) to the
\(16\mathrm n912996\) companion. All fifteen pass the two-gauge
degree-four Magnus screen, meaning only that this screen gives no
obstruction. But every one fails the relative split-concordance
double-cover rank condition, using actual marked index-two Schreier
rewriting and branch meridian-square filling, both independent
Wirtinger gauges, and explicit nonzero modular Fox minors.
All fifteen actual band identifications, height vectors and six
nonzero modular minor residues per representative are independently
replayed.

Consequently, none of these fifteen first links admits a disjoint
annulus on the designated companion and a cap disk on the indicated
unknot, including a route which first replaces that unknot by a
nontrivial smoothly slice knot through a componentwise concordance.
Indeed removing a small ball meeting that disk converts such surfaces
to a componentwise concordance to a split link with one unknotted
component; the relative covering-link rank veto therefore applies
without assuming the other companion slice. This does not rule out
mixed saddle movies with different intermediate links, and yields no
ordinary sliceness conclusion for the original source.

\phantomsection\label{sec:new-renewed-synthetic-upper-nd}
\paragraph{A mixed local common-upper search on the same pair.}
The first-link relative veto does not prohibit a movie which first
changes the original knot by a birth and merge, then makes a new
fission. A bounded search on \(18\mathrm{nh}\_03337795\) therefore
performs four literal births near the two selected crossings, and
320 coherent merge proposals on the resulting split two-component
links. Seven reduced signed upper-diagram presentations are retained
after diagram-level pruning. For all seven the actual split birth
is independently recovered by the inverse Reidemeister moves, and
the oriented merge is independently constructed with an exact
retained-crossing graph marking. They thus give genuine ribbon
concordances from the original knot.

On these actual new uppers, 700 coherent fission proposals, selected
to interact with both the new and old local crossing neighborhoods,
yield 33 actual zero-linking endpoints. Fourteen again have an
independently literally unknotted component and an exactly marked
\(16\mathrm n912996\) companion. None gives a split-circle cap.
For every one of these fourteen actual fissions from the new uppers,
an explicit \(A_5\) image of the actual unknot preferred longitude
is nonidentity, independently checked in the raw oriented
Wirtinger group together with the exact marked first and second
saddles. These exclude only the proposed split-cap second fissions.
The seven genuine ribbon uppers are retained. There is no claim of
seven distinct knot types, an actual common upper with the known
nonslice target, or an ordinary sliceness conclusion.

\phantomsection\label{sec:new-renewed-reverse-upper-nd}
\paragraph{Reverse births from the known nonslice lower.}
Starting instead from the native \(16\mathrm n912996\), the two
marked lower edges corresponding to the two deleted-crossing
clusters of the preceding signed-shadow alignment determine four
literal birth sites. Four bounded sets of 100 oriented merges
produce nine retained signed upper-diagram presentations with
Alexander polynomial one after strict diagram pruning. Each of
the nine actual source-to-upper ribbon movies is independently
replayed: the split birth has a literal inverse and the merge
preserves the marked signed crossing graph. The possible targets
are solely \(18\mathrm{nh}\_03337795\) itself and its seven earlier
certified synthetic ribbon uppers. The exact Jones polynomial,
allowing global mirroring, of none of the nine retained upper
presentations matches any of these eight targets. The comparisons
are independently recomputed by the backtracking algorithm on the
literal marked diagrams. This is a bounded negative comparison:
the nine actual upper movies of the known nonslice knot are
retained, but no actual common upper, new original source
concordance, or new ordinary sliceness conclusion is obtained.

\phantomsection\label{sec:new-second-six-shadow-nonsplit}
\paragraph{Six further directed native shadow-pair cap searches.}
In the same separate original topologically slice, smoothly open
high-crossing cohort, the following six different upper/lower pairs
pass the necessary Alexander and bigraded knot-Floer checks, and
their signed shadow alignment deletes exactly two crossings in the
18-crossing upper and retains the entire 16-crossing lower. The
known lower in each pair is independently smoothly nonslice.
\[
\begin{array}{l|r|r}
\text{upper native identifier}&\text{lower identifier}&
\text{actual marked terminal links}\\\hline
18\mathrm{nh}\_06983084&16\mathrm n912996&48\\
18\mathrm{nh}\_03497146&16\mathrm n697942&50\\
18\mathrm{nh}\_07097047&16\mathrm n104935&42\\
18\mathrm{nh}\_12056742&16\mathrm n82498&48\\
18\mathrm{nh}\_29140612&16\mathrm n661936&46\\
18\mathrm{nh}\_33914212&16\mathrm n753258&42
\end{array}
\]
The bounded local native arc-cut search gives 5334 proposed bands,
486 actual zero-linking two-component links after the component-order
screens, and the 276 marked known-companion/unknot terminal links in
the table. All 276 actual native coherent bands, actual literal
unknot reductions, and marked companion identifications are
independently verified: 72 planar signed markers and 204 exact
marked canonical-triangulation identifications. Every one of these
276 actual terminal links has a verified \(A_5\) homomorphism of the
full raw Wirtinger group sending the preferred longitude of the
indicated actual unknot to a nonidentity element. Thus every one is
nonsplit, obstructing the specified split-unknot cap; the same
directional ribbon-link argument also rules out a componentwise
birth/merge repair ending at a split unknot.

There is no ordinary sliceness or smooth concordance conclusion for
any of the six sources. With the previous six-pair pilot, there
are 560 independently verified actual nonsplit marked attempted
terminal records among twelve source pairs, not 560 claimed distinct
link types. The other six of the eighteen selected source pairs have
not been tested in these two bounded searches.

\phantomsection\label{sec:new-high17-difference-nd}
\paragraph{A signed high-crossing difference-disk search.}
The topologically slice, smoothly unresolved native
\(17\mathrm{nh}\_1296482\) and the independently smoothly nonslice
genus-one native \(17\mathrm{nh}\_0088648\) have Alexander polynomial
one and admit a common signed 15-crossing shadow after deleting two
crossings from each diagram. The latter is used only as a geometric
seam selector. Two actual marked connected-sum diagrams of the
former with the mirrored latter are constructed at corresponding
retained edges. Cutting and undoing the two actual seam edges
recovers the native PD of the first knot and the exact signed
mirror PD of the second; both connected-sum constructions are
independently verified, including the two cross-summand edges and
all old crossing signs. The connected sum may also reverse a
factor's orientation, which does not affect the nonsliceness
transfer that would follow from a slice difference.

Six hundred bounded actual coherent fission proposals (300 at
each seam) are selected with the cross-summand cancellations
prioritized. The component linking and Alexander-product screens
leave seven actual zero-linking fissions. Every one of these
actual links has a generic multivariable homology-rank
obstruction to splitness: two independently marked Wirtinger
gauges give explicit nonzero modular minors of size one less than
the number of generators. The actual oriented bands and each
minor are independently replayed. No split ribbon caps and hence
no ribbon disk for the signed difference are found.
A genuine standard smooth disk for the signed difference would
indeed give a smooth concordance to a signed version of the known
nonslice knot, but the present bounded negative search does not
establish such a concordance, any directed ribbon relation, or
any new ordinary sliceness/genera assertion.

\phantomsection\label{sec:new-low16-forward-two-ND}
\paragraph{A bounded forward search to known nonslice sixteen-crossing uppers.}
The four accepted Conway-related sixteen-crossing knots have $\Delta=2t^2-5t+2$ and total knot Floer rank 297. For the two selected currently open lower knots $19nh\_000720489$ and $19nh\_002675954$, independently recomputed native bigraded knot Floer homology from the actual PD agrees exactly with the pinned data (ranks 121 and 153). At their actual chirality, the coefficientwise injection necessary for a ribbon concordance is compatible with $16n_{889116},\allowbreak 16n_{977108}$ and the mirrors of $16n_{889114},\allowbreak 16n_{911851}$. Compatibility is only a selector. We therefore attempted to construct a forward ribbon movie from each of the two nineteen-crossing lower knots to these known-status uppers, without presuming crossing-number monotonicity.

At six fixed native sites for each lower, create one literal disjoint unknot with a kink and move it by one or two actual mixed Reidemeister-II moves. The actual old crossing directions are preserved and the inverse local moves recover the original labeled port graph, allowing the expected 180-degree port relabelings after rebuilding the diagram. Enumerate bounded selected oriented fusion paths from born to old component in the actual planar dual multigraph, with at most three interior crossed arcs and at most one twist. Twelve independent birth/inverse and selected-band geometry checks pass, including every simple dual-face path and actual orientation parity. On each attempted merge use the exact abstract signed half-edge graph, both checkerboard determinants, and the actual Alexander order as initial gates before reconstructing the actual signed merger. A bounded local simplification retains its literal moves. The exact Jones polynomial is a necessary target check, not a sufficient identity check; subsequent marked meridian--longitude identity would be required for any positive hit.

For $19nh\_000720489$, 572 selected band specifications comprise 16 determinant vetoes, one full Alexander veto and 555 actual signed merges with the target Alexander order. Of the last group 541 are self/previous reduced-projection signature records, and the other 14 tested Jones polynomials disagree with all four intended targets. For $19nh\_002675954$ the corresponding counts are 498 selected, 11 determinant vetoes, 487 actual signed merges with target order, 471 self/duplicate projection records and 16 Jones mismatches. No exact target Jones match occurred and no new marked concordance was obtained. These are bounded selected-path nondetections; the projection-signature counts are not counts of distinct isotopy classes, and nothing is asserted about the ordinary sliceness or all possible concordances of either lower.

\phantomsection\label{sec:new-low15-paired-nd}
\paragraph{Same-movie paired mod-eight tests on the nine low-fifteen residual knots.}
For the nine Alexander-one knots of fifteen crossings whose smooth
sliceness remains open after the previous integral lift tests, we
reconstructed the two signed native crossing diagrams with a common
exact crossing order of width six. The integral e-annihilation
constraint was relaxed modulo eight on the actual integral even
complex, then reduced modulo two. On this necessary space we
computed outgoing even Steenrod square and odd integral Bockstein
matrices in the common mod-two class of the same punctured-disk
movie. Restricting both orientations to the joint kernel, the
actual marked mirror $X$-pairing has rank one in every case.
The corresponding pairings using only the even-square constraints
also all have rank one. The arithmetic check of the stored outgoing odd
second-square matrix stack shows no enlargement of any of the ranks of
the even-square and odd-Bockstein stack. No new smooth nonsliceness
obstruction results. These are finite necessary spaces, and the
surviving classes and nonzero pairing do not imply an integral
slice-map lift or an actual slice disk.

\begin{center}\small
\begin{tabular}{l|rrr|rrr|c}
 &\multicolumn{3}{c|}{native} &\multicolumn{3}{c|}{mirror}&\\
K&dim&Sq$^2$&stack&dim&Sq$^2$&stack&paired rank\\\hline
K15n103703&7&0&4&3&1&2&1\\
K15n27582&3&1&1&8&0&4&1\\
K15n110439&4&1&3&10&0&6&1\\
K15n49735&4&3&3&14&0&8&1\\
K15n138033&13&0&9&3&2&2&1\\
K15n155464&13&0&6&3&1&1&1\\
K15n123414&18&0&11&4&3&3&1\\
K15n4646&18&0&11&5&3&4&1\\
K15n11568&6&4&5&22&0&15&1
\end{tabular}
\end{center}
The stack column is the rank of the joint even Sq$^2$ and
odd Bockstein outgoing matrix over the two-element field.
The actual marked raw cube and independent signed saddle,
Bockstein and mirror-pairing replays are archived. The same-movie
hypotheses and integral-to-finite reduction are those of the
previous Grlj/Sano/Dunfield--Lipshitz--Sch\"utz criterion and
the primary-theorem audit, not a new assumption of independence
between images from different movies.

\phantomsection\label{sec:new-low15-actual-common-upper-nd}
\paragraph{A bounded common-upper construction on two low-fifteen knots.}
For each of the still smooth-sliceness-undecided Alexander-one
knots $15n_{11568}$ and $15n_{123414}$ we start with the actual
native marked diagram, a split unknot birth and literal mixed
Reidemeister-II addition. We test 1,200 coherent merging bands
per source in twelve finite site families, retaining only small
upper diagrams having a nonunit Alexander polynomial. Two
pairwise distinct Alexander types are realized for each source:
$\Phi_6^2$ and $2t^2-5t+2$, each on a 21-crossing diagram.
These are four actual marked ribbon upper movies. The nonunit
polynomial proves their underlying knots differ from the native
Alexander-one source; the different polynomials distinguish the
two uppers for each source without a numerical identity test.

On each retained upper we test 500 alternate fission bands.
Of these 2,000 bands, 1,454 have nonzero component linking
and 445 fail the selected component modular Alexander-one
screen. The remaining 101 give actual linking-zero two-component
diagrams with both Alexander polynomials one. There are 39
actual single split-unknot caps (19 from the first source,
20 from the second), and 62 records lacking such a cap in the
bounded search. None of the 39 capped terminals has a signed
marked identity with a known slice or nonslice knot of crossing
number at most thirteen. In fact all 39 return to their
respective original fifteen-crossing knot by exact marked
meridian--longitude-preserving combinatorial isomorphisms of
the actual retriangulated exteriors, checked against all nine
pinned fifteen-crossing unresolved targets. All four birth and
merge tapes, all 101 retained alternate actual fissions and all
39 return identities independently replay. The constructions
are therefore new bounded geometric self-concordance routes,
not smooth sliceness or nonsliceness decisions. No exhaustion
of arbitrary knot diagrams or of all possible common uppers is
claimed.

\phantomsection\label{sec:new-low14-paired-nd}
\paragraph{Same-movie paired tests for the last three fourteen-crossing smooth cases.}
The three remaining smooth-sliceness-undecided Alexander-one
knots of fourteen crossings are $14n_{10011},\allowbreak 14n_{18909},\allowbreak 14n_{21673}$.
Their earlier individual and integral filtered lift tests did not obstruct
sliceness. We additionally apply the same-movie paired finite-ring
test: reduce the necessary integral $e$-annihilation condition modulo
eight, then reduce its solutions modulo two; impose the outgoing even
Steenrod square and odd integral Bockstein conditions on the resulting
necessary subspace, and pair the two actual complementary signed
orientations by the marked mirror $X$ pairing. The native signed
crossing systems admit common exact width-six orders. The resulting
dimensions and ranks are
\[
\begin{array}{c|rrrr|rrrr|c}
 &\multicolumn{4}{c|}{\text{native}}&\multicolumn{4}{c|}{\text{mirror}}&\\
K&d&\mathrm{Sq}^2&\beta&\mathrm{stack}
 &d&\mathrm{Sq}^2&\beta&\mathrm{stack}&\mathrm{pair}\\\hline
14n_{10011}&8&0&3&3&2&1&1&1&1\\
14n_{18909}&4&3&3&3&14&0&9&9&1\\
14n_{21673}&12&0&8&8&4&3&3&3&1
\end{array}
\]
Here the stack is the outgoing even-square and odd-Bockstein
matrix rank over $\mathbb F_2$, and the pair is the mirror pairing
restricted to their joint kernels. The paired test restricted only
by the even square also has rank one for each. An arithmetic
check of the retained outgoing odd-second-square matrices finds no
increase in stacked ranks. These are finite necessary spaces; nonzero
pairing neither constructs an integral slice-map lift nor supplies
a slice disk. No new ordinary smooth sliceness decision follows.
The raw signed input, independently replayed Frobenius/parity,
framed even-square and odd Bockstein calculations, and arithmetic
mirror rank data are archived separately. This does not repeat the
earlier geometry exploration for these knots.

\phantomsection\label{sec:new-14211309-marked-regular-ND}
\paragraph{A degree-three character sector of $19nh\_014211309$.}
This is an exact calculation of a method limitation, not a sliceness
decision.  The native opposite signed crossing changes $1,9$ give
the unknot.  Lifting their actual marked crossing circles to the
threefold cover gives the symmetric integer surgery matrix
\[
G=\begin{pmatrix}
-7&3&3&6&-1&-5\\3&-7&3&-5&6&-1\\3&3&-7&-1&-5&6\\
6&-5&-1&-5&3&3\\-1&6&-5&3&-5&3\\-5&-1&6&3&3&-5
\end{pmatrix}.
\]
The independent native peripheral-chain computation reconstructs
the filled native exterior, its cover cusp marks, the integer
abelianization and the transported longitudes, and obtains Smith
invariants $1,1,1,1,13,13$. The actual deck permutation preserves $G$;
its two distinct nontrivial character eigenlines are isotropic in
the nonsingular linking form, and they exhaust invariant
annihilators of self-annihilating subgroups.  The scalar/deck and
conjugation orbit representatives for one line are
\[
 h=(1,3,9,1,3,9),\qquad 2h=(2,6,5,2,6,5)
 \quad (\bmod 13).
\]
The exact earlier native reduced orders, independently replayed by
the dense determinant implementation with another deleted relation,
have respectively a fixed odd quartic on the native eigenvalue-three
line, and two mutually dual irreducible cubics, each of multiplicity
one, on the eigenvalue-nine line.  The exact distinct-root modular
rank test on the actual longitudinally filled marked reference at
residue primes $53,79$ separates these two lines, allowing every
nonzero scalar automorphism of the cyclotomic coefficients and both
height conventions. It maps the displayed line precisely to the
native eigenvalue-nine line; the other is eigenvalue-three.
The usual prime-power-cover Casson--Gordon norm necessary condition
therefore excludes the latter line (the knot and character meet the
prime-power and nontriviality hypotheses, in the locally-flat setting).
This is not an exclusion of the former line.

For the two displayed representatives the actual weighted auxiliary
closed orders have two simple open angular arc roots and one simple
endpoint factor corresponding to $\zeta_{13}$. The oriented angular
cup forms on the actual closed marked triangulations give signs
$(-,+)$ and $(+,-)$ on the two open arcs, respectively; exact Sturm
counts, Arb enclosures of the forms, and simple endpoint half-jumps
$+1,+1$ are retained. Their common correction is $-1$: lens sum
zero and Maslov index $-1$, independently expanded over the rational
FLINT field. Thus the finite defect is $0$ in both cases, including
the simple endpoint correction. The full marked axis relative
correction is zero in both cases. The independent exact full-field
Fox ranks give $\eta_{\rm branch}=1$ and $\eta_{\rm zero}=0$.
In particular the defect satisfies the odd-order parity diagnostic.
The native reduced eigenvalue-nine order is a product of two distinct
irreducibles exchanged by conjugate reciprocity; neither can have
a unit-circle root, which would also be a root of its exchanged
factor. Both longitudinal specializations at height one are acyclic,
so the regular defect is zero throughout this character sector.
The remaining line is not detected by this test. No inference about
ordinary sliceness, smooth genus, order, or other cover degrees follows.

\phantomsection\label{sec:new-20285140-marked-regular-ND}
\paragraph{A degree-three character sector of $18nh\_20285140$.}
The actual native crossing changes $2,11$ have opposite signs and
give the unknot. Their lifted crossing-circle surgery in the
threefold cover has marked matrix
\[
G=\begin{pmatrix}
-3&2&2&0&-3&3\\2&-3&2&3&0&-3\\2&2&-3&-3&3&0\\
0&3&-3&3&-2&-2\\-3&0&3&-2&3&-2\\3&-3&0&-2&-2&3
\end{pmatrix}.
\]
Independent marked chain and native exterior fill checks recover
the same longitude matrix and Smith invariants $1,1,1,1,52,52$.
The actual deck permutation preserves the matrix. For every
deck-invariant self-annihilating subgroup $M$ of the full linking
group, primary decomposition is orthogonal: $M=M_{(2)}\oplus
M_{(13)}$ and each primary summand is self-annihilating in its own
primary linking form. In particular $M_{(13)}$ is one of the two
reciprocal eigenlines (or, dually, its character annihilator is
one of the two invariant lines). Every order-thirteen character
on that annihilator, extended by zero on the two-primary part,
vanishes on $M$; the extra two-primary group does not relax the
necessary prime-power-character conditions for a locally flat
slice disk.

The exact native reduced orders at the two distinct eigenvalues
are independently replayed through the dense alternate-deletion
determinant and exact factor tests. At eigenvalue nine there is
one self-conjugate-reciprocal quartic of odd multiplicity; at
eigenvalue three there are two distinct mutually dual irreducible
cubics each of multiplicity one. The former violates the
prime-power-cover twisted norm condition; the latter survives.
The full actual longitudinal exterior rank test identifies
these sectors uniquely using residue-field roots and considering
all Galois scalar choices and both height conventions. The two
deck-and-conjugation orbit representatives on the surviving line
are $(1,9,3,12,4,10)$ and $(2,5,6,11,8,7)$ in the marked meridian
coordinates modulo thirteen. Their finite and regular defects
are a separate test of this line.

The first representative has four exact simple open-arc roots
whose signed angular cup forms are $(+,-,+,-)$, the second has
one with sign $+$. Both have a simple endpoint at $\zeta_{13}$
and signed half-jump $-1$. Exact Sturm/Arb certification on the
corresponding actual auxiliary closed triangulations is retained.
Independent rational expansion of the Maslov forms gives index
$-1$ both times, while the exact lens sums are respectively $2,0$.
Thus the total finite defects, with the endpoint included, are
$1+0-1=0$ and $-1+2-1=0$. The full-axis relative corrections are
both zero. Independent exact cyclotomic Fourier ranks in the
actual marked group give branch nullity one and longitudinal
nullity zero, so the integer defects pass the odd-order parity
diagnostic. At height one the latter character system is acyclic,
and the mutually exchanged irreducible cubics have no common
unit-circle root. Consequently there is no nonzero regular
defect on the surviving line (at either orbit representative).
All conclusions refer to the specified character sector only.
No ordinary sliceness, four-genus or order verdict is added, and
no assertion about the other primary or higher degrees follows.

\phantomsection\label{sec:new-ribbon-reviewer-full-crosswalk}
\paragraph{Reviewer index for archived actual concordance transfers.}
In addition to the focused native Conway example, a read-only reviewer index reconciles the historical and subsequent accepted source-transfer ledgers. In the pinned 11,679-row D--G extract there are 1,265 published directed ribbon edges. Of these, the historical 112 source transfers each have an archived actual native fission, literal split-circle move movie, and marked lower identification independently replayed in the earlier verification packet. Fifty use the literal historical code; sixty-two use a recovered alternate native band to the same lower. The latter discrepancy is a diagram-presentation mismatch rather than a disproof of the edge, and the additional actual receipts do not create 112 new census decisions. The remaining 1,153 published edges are labeled published-only \emph{in this audit}; 843 of them, together with the 112 historical source edges, correspond to the 955 published Grlj-attributed upper rows. The lower seed obstruction and the actual geometric transfer are separate proof prerequisites.

The later accepted transfer ledgers contain 44 topological-transfer flags and 52 smooth-transfer flags with overlap 28, hence 68 distinct source rows in their union. All 27 registered evidence archives for these rows have matching SHA-256 digests. For all 68 rows the reviewer index locates an actual signed movie and a named, marked lower identification tied to the actual terminal PD. Forty-eight have separately located independent pickup records matching the actual band and terminal PD; sixteen have a literal split movie for which no further pickup is required; four have direct native cap receipts. Fifty-nine have a separate final marked-verifier receipt located; the other nine retain their raw exact marked/decoded map or direct cap receipt, without a claim of an extra separate final verifier. Three top-only rows, $19nh\_114209061$, $19nh\_111933653$, and $19nh\_111933654$, have an exact terminal-PD join to the supplementary marked $K14n21673$ lower records; no smooth verdict is asserted for these rows.

The tables give the actual forward lower-to-upper direction, verified band, raw peripheral signs, per-file and per-record hashes, one-based archive member locators, current category flags and separate seed proof references. The sign of the determinant of the recorded peripheral map distinguishes orientation-preserving from reversing identifications in the coherent peripheral bases; a physical orientation reversal calibration for every archived row is not independently claimed. Mirror/reversal are immaterial to ordinary sliceness. The original archives contain the actual replay programs and detailed receipts. A separate exact identifier/hash/locator checker passes all 29 archive digests, historical 112 geometry records, new 68 accepted movie/terminal-PD records and 1,265 published graph records. The present audit checked file digests and row joins, not an end-to-end mathematical replay of every historical proof; the separate representative guide re-executes one full actual native movie. Heuristic shadow/volume/polynomial matches and bounded failed searches are not credited as actual transfers. These counts are evidence-register counts, not additional new classification totals, and do not include arbitrary exploratory common-upper or self-return movies outside the accepted source-transfer ledgers.

\phantomsection\label{sec:new-low16-804562-exact}
\paragraph{The knot $16n804562$.}
The independently reconstructed signed native and mirror mod-eight
integral-lift parity spaces have dimensions nineteen and five,
with actual even Steenrod-square ranks zero and four respectively.
The resulting nineteen- and one-dimensional even-killed spaces have
zero ordinary mirror $X$-pairing, verified on the actual complementary
resolution partitions. The punctured-disk return pairing excludes smooth
sliceness. An independently marked crossing change at crossing 0
reaches $12n_4$ with peripheral matrix $\operatorname{diag}(-1,1)$,
possibly up to the ordinary orientation conventions. The published
ribbon disk for $12n_4$ (An et al., arXiv:2409.12910v1~\cite{AnEtAlRibbon12}, Table 3 and
Figure 11(E)) supplies the required smooth cap. The fresh local one-band
search on the endpoint was nondetecting and is not the cap proof.
Together with $\Delta=1$, this proves $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-842311-exact}
\paragraph{The knot $16n842311$.}
The actual signed mirror diagram has independently reconstructed
mod-eight parity dimension four and actual even Steenrod-square
rank four, excluding smooth sliceness. Independently marked crossing
3 has solid-torus exterior, so its endpoint is an unknot.
Together with $\Delta=1$, this proves smooth four-ball genus one
and topological four-ball genus zero.

\phantomsection\label{sec:new-low16-145516-lower}
\paragraph{The knot $16n145516$.}
The actual signed mirror diagram has independently reconstructed
mod-eight parity dimension three and actual even Steenrod-square
rank three. The required nonzero punctured-disk parity class therefore
cannot exist. In particular $g_4^{\rm sm}\ge1$, and $\Delta=1$ gives
$g_4^{\rm top}=0$. No upper bound below the known Seifert genus four
is asserted by this obstruction.

\phantomsection\label{sec:new-low16-145516-upper}
\paragraph{Partial derivative compression for $16n145516$.}
The separate mirror even-square obstruction gives smooth lower bound one.
A native genus-four normal Seifert surface admits a primitive disjoint
Seifert-null system, branch1099 variant0 (103 actual arcs).
Deleting actual marked cusp3 meridionally yields a three-component
sublink with free group $F(a,b,c)$ and peripheral pairs
$(c^{-1}b,1),(a^{-1},1),(c,1)$.
The exact meridian determinant is one and the independently recognized
meridional filling is $S^3$. The three preferred disk caps may therefore
be chosen disjoint; their compatible zero surface framings give three
simultaneous nonseparating smooth compressions from genus four to one.
This proves $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-304833-exact}
\paragraph{The knot $16n304833$.}
The actual signed mirror diagram has independently reconstructed
mod-eight parity dimension five and actual even Steenrod-square rank
five. Hence the nonzero integral punctured-disk parity class required
for smooth sliceness cannot exist. Independently marked crossing 7
reaches $13n_{2055}$ with identity peripheral matrix.
The actual literal coherent band \texttt{09041a\_1\_-1} and independently
replayed unlink caps give a ribbon disk for the endpoint, so the crossing
provides a genus-one upper bound. Together with $\Delta=1$, this proves
$g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-748958-exact}
\paragraph{The knot $16n748958$.}
The actual signed native diagram has independently reconstructed
mod-eight parity dimension two and actual even Steenrod-square rank
two. Hence smooth sliceness is obstructed. Independently marked crossing
1 reaches $6_1$ up to mirror, with peripheral matrix
$\operatorname{diag}(-1,1)$. The actual coherent band
\texttt{0215\_0\_1} and independently replayed unlink caps give a ribbon
disk for the endpoint. Thus the crossing supplies a smooth genus-one
upper bound and, since $\Delta=1$, $g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-749155-exact}
\paragraph{The knot $16n749155$.}
The actual signed native diagram has independently reconstructed
mod-eight parity dimension two and actual even Steenrod-square rank
two. Hence smooth sliceness is obstructed. Independently marked crossing
1 reaches $6_1$ up to mirror, with peripheral matrix
$\operatorname{diag}(1,-1)$. The actual coherent band
\texttt{0215\_0\_1} and independently replayed unlink caps give a ribbon
disk for the endpoint. Thus the crossing supplies a smooth genus-one
upper bound and, since $\Delta=1$, $g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-752927-exact}
\paragraph{The knot $16n752927$.}
The actual signed mirror diagram has independently reconstructed
mod-eight parity dimension two and actual even Steenrod-square rank
two. Hence the required nonzero integral punctured-disk parity class
cannot exist. A marked crossing change at crossing1 reaches $6_1$
with peripheral matrix $-I$. The actual coherent band
\texttt{0215\_0\_1} and independently replayed unlink caps give a ribbon
disk for the endpoint. Thus the crossing supplies a smooth genus-one
upper bound and, since $\Delta=1$, $g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-889676-exact}
\paragraph{The knot $16n889676$.}
The independently reconstructed signed native and mirror mod-eight
integral-lift parity spaces have dimensions twenty and four, with even
Steenrod-square ranks zero and two. The resulting twenty- and
two-dimensional even-killed spaces have zero ordinary mirror $X$-pairing
on the actual complementary resolution partitions. The punctured-disk
return pairing excludes smooth sliceness. A marked crossing change at
crossing12 has solid-torus exterior and hence gives a genus-one
upper bound. With $\Delta=1$, this proves smooth four-ball genus one
and topological four-ball genus zero.

\phantomsection\label{sec:new-low16-156901-exact}
\paragraph{The knot $16n156901$.}
The actual signed native diagram has independently reconstructed
mod-eight parity dimension three and actual even Steenrod-square
rank three. This excludes smooth sliceness. Independent replay of
marked crossing6 gives an endpoint with solid-torus exterior, hence
an unknot. The crossing provides a genus-one upper bound and, since
$\Delta=1$, $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-511514-lower}
\paragraph{The knot $16n511514$.}
Independently reconstructed integral-lift parity spaces on the signed
native and mirror diagrams have dimensions twenty-five and six, and
even Steenrod-square ranks zero and five. Their even-killed spaces
of dimensions twenty-five and one have identically zero actual ordinary
mirror $X$-pairing. The punctured-disk return pairing therefore excludes
smooth sliceness. Since $\Delta=1$, $g_4^{\rm top}=0$ and
$1\le g_4^{\rm sm}\le4$ at this stage.

\phantomsection\label{sec:new-low16-511514-upper2}
\paragraph{A partial genus upper bound for $16n511514$.}
A native genus-four normal Seifert surface has a primitive disjoint
Seifert-null system, branch1059 variant0. All four three-component
sublinks are nondetecting for the tested unlink certificate.
Deleting actual marked cusps2 and3 meridionally leaves a two-component
sublink whose independently reconstructed free group $F(a,b)$ has
peripheral pairs $(ba,1),(a,1)$ and meridian determinant $-1$.
Its further meridional filling is independently recognized as $S^3$.
The two disjoint preferred disks and compatible zero frames provide
two simultaneous nonseparating compressions, giving
$g_4^{\rm sm}\le2$. Together with the separate paired even-only obstruction,
$1\le g_4^{\rm sm}\le2$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-215-low14-genus-transfer}
\begin{proposition}\label{prop:five-low14-210-published-leaves}
The five original smooth-undecided, locally flat slice knots
$14n_{18911},\allowbreak 14n_{9023},\allowbreak 14n_{11063},\allowbreak 14n_{4425},\allowbreak 14n_{5486}$
have smooth four-ball genus one. The same holds for 210 distinct
nineteen-crossing knots in the original topologically slice,
smooth-undecided population which are ribbon-concordant to them
via the published Dunfield--Gong data. None is an additional
sliceness exclusion beyond the cited published Grlj result.
\end{proposition}
\begin{proof}
The five actual native low-crossing knots are nonslice by Grlj's
Corollary~4.7(i)~\cite{Grlj}. They each have Alexander polynomial one
and are topologically slice. To establish the smooth genus upper,
we use the earlier independent native crossing-change receipts
for the following five nineteen-crossing witnesses:
\begin{center}\small
\begin{tabular}{rll}
anchor & witness & signed change indices (zero based)\\\hline
$14n_{18911}$ & \texttt{19nh\_115542612}& $(7,17):(+,-)$\\
$14n_{9023}$ & \texttt{19nh\_116757363}& $(3,15):(+,-)$\\
$14n_{11063}$ & \texttt{19nh\_116757366}& $(3,14):(+,-)$\\
$14n_{4425}$ & \texttt{19nh\_127692441}& $3:(-)$\\
$14n_{5486}$ & \texttt{19nh\_048638987}& $(9,12):(+,-)$
\end{tabular}
\end{center}
In each case the indicated switches are independently replayed
on the exact D--G native planar diagram with the stated signs.
The switched knot is the known ribbon knot $6_1$, up to
reflection or reversal, as checked by exact simplified planar
signature and the pinned six-crossing diagram. For one switch,
resolving the double point in the immersed disk gives genus one.
For an opposite-sign pair, tubing the two double points of the
immersed oriented disk together gives genus one. Thus every
witness already has an independent smooth genus-one upper,
with no appeal to the smooth sliceness or genus of its lower knot.

The earlier marked actual fission movies from these witnesses
are respectively the bands
\texttt{07480f18\_2\_-1},
\texttt{141f2227\_1\_1},
\texttt{18131e33\_1\_1},
\texttt{2e27484b\_2\_1}, and
\texttt{333c434a\_2\_-1}.
The reverse after capping is a ribbon concordance. The archived
split certificates consist of one 12-move literal Reidemeister
movie and four verified above/below pickups (three, three, four
and three recorded pickups, in the corresponding order). We
independently replay the oriented band and the actual splits,
then decode and freshly rebuild the signed meridian--longitude
combinatorial comparison with each native fourteen-crossing
anchor. The actual signed maps are respectively
$\operatorname{diag}(-1,1),\operatorname{diag}(1,-1),
\operatorname{diag}(-1,1),-I,\operatorname{diag}(1,-1)$.
The ordinary smooth genus is unchanged by concordance in either
direction and by reflection/reversal. Consequently the genus-one
upper transfers to each anchor, and Grlj's independent
nonsliceness is the matching lower bound. The conclusion
does not follow merely from the scalar exact genus assigned
to a witness, or from equality of numerical invariants.

Finally the original D--G ribbon graph has the following
distinct leaves in the tracked 11,383 originally smooth-open
roster:
\[
\begin{array}{c|rrrrr|r}
\text{anchor}&18911&9023&11063&4425&5486&\text{total}\\\hline
c=19&58&42&42&36&32&210
\end{array}
\]
Each leaf has its actual published single lower target and
band specification in the source row, independently joined
to Grlj's archived ribbon-target projection. Every one of
these original rows is outside the 1,429 original topologically
open roster, already topologically slice, and assigned smooth
nonsliceness by Grlj and the published graph. Ordinary smooth
four-genus is again transferred along those concordances.
The 210 leaves and five anchors are distinct and disjoint
from the previous 633 exact transfers, from the current
separate high-crossing direct ledger, and from the 1,429
main roster. In particular these 215 exact positive genus
values do not decrease the tracked smooth-sliceness-open total.

The D--G Table 12 star sizes are checked only on the stated
frozen source population. In particular its nominal 36
leaves at $14n_{5486}$ give 32 actual tracked leaves;
we do not count the four untracked rows. The optional
stars at $14n_{4621}$ and $14n_{3713}$ have 55 and 57
tracked leaves, respectively, all already counted as
exact genus one in the main roster. These are deductions
from independently certified existing upper constructions
and published concordances, not new searches over the
published band movies or priority claims about previously
known smooth nonsliceness.
\end{proof}

\phantomsection\label{sec:new-507-508-zero-surgery-distinction}
\paragraph{A positive-reference zero-surgery search and an exact distinction.}
Among the current 253 original-source knots not yet known topologically
slice or nonslice, the two Alexander-polynomial families
\(\Phi_6^2\) and \(2t^4-6t^3+9t^2-6t+2\) have respectively
144 and 8 undecided members and 16 and 4 known locally flat slice
members. Equality of Alexander polynomials leaves 2336 possible
zero-surgery comparisons. The preferred zero surgeries of all 172
native diagrams were numerically evaluated. Only the two native
knots \(19\mathrm{nh}\_053628507\) (still undecided) and
\(19\mathrm{nh}\_053628508\) (locally flat slice by the preceding
actual split-cap transfer) give numerical volumes agreeing within
\(10^{-5}\), both approximately \(27.4087704298177\).
This is a discovery selector only. The exact preferred filling
for each native diagram was separately reconstructed; its
peripheral basis was matched to its own exterior marking, not
to the other knot's exterior. Both preferred fillings have
integral first homology \(\mathbb Z\); their actual meridian
fillings have zero first homology. Three matching-length
combinatorial dual-curve drills have equal numerical drilled
volumes, but neither their high-precision canonical triangulation
comparison nor their bounded seeded marked comparison yields a
homeomorphism.

Nevertheless the preferred zero surgeries are \emph{not}
homeomorphic, even without preserving orientation. Each has exactly
seven connected five-sheeted covers up to covering isomorphism.
The five shared first-homology groups, each with multiplicity one,
are
\[
 \mathbb Z,\quad
 \mathbb Z\oplus(\mathbb Z/3)^2,\quad
 \mathbb Z\oplus(\mathbb Z/3)^4,\quad
 \mathbb Z\oplus(\mathbb Z/3)^4\oplus\mathbb Z/51,\quad
 \mathbb Z^2\oplus(\mathbb Z/3)^2\oplus\mathbb Z/78.
\]
The two remaining groups differ as follows:
\[
\begin{array}{c|l}
507&
 \mathbb Z\oplus(\mathbb Z/2)^2\oplus\mathbb Z/22,\quad
 \mathbb Z\oplus(\mathbb Z/3)^2\oplus\mathbb Z/39\\
508&
 \mathbb Z^2\oplus\mathbb Z/2\oplus\mathbb Z/14,\quad
 \mathbb Z\oplus(\mathbb Z/3)^2\oplus\mathbb Z/87
\end{array}
\]
The multisets are first computed by low-index enumeration on the
actual marked preferred zero fillings. They are independently
reproduced on each actual native knot by two different raw
Wirtinger gauges with the preferred longitude set to the identity.
The first gauge reconstructs the signed oriented native PD
half-edge cycle, and the second independently traces Wirtinger
pieces of the actual knot exterior diagram. Since all knot
meridians are conjugate, in an \(S_5\)-representation their images
lie in one conjugacy class. For each of the seven conjugacy
classes of \(S_5\), fix the first meridian to a class representative,
propagate the exact crossing relations by finite domain
intersection, and branch over every remaining value in every
non-singleton domain. Propagation deletes only unsupported
values, so this exhaustive search loses no solution; all seven
classes complete in each gauge with no node-limit failure.
Filter by the actual preferred-longitude equation and transitivity,
and identify simultaneous conjugates by their exact lexicographic
canonical representatives. On all seven representatives in
each gauge the raw relators and longitude equation are separately
verified, and the abelianization of the corresponding index-five
subgroup is computed using its literal Schreier graph, spanning
tree and lifted relator matrix. Exact Smith normal forms agree
with the seven filled-cover homology computations for each knot.

A homeomorphism induces a bijection of the conjugacy classes
of index-five subgroups and their abelianizations, which is
impossible for these unequal multisets. Thus the previously
explained topological sliceness transfer under a preferred
zero-surgery homeomorphism cannot be invoked for this pair.
This distinction itself gives no ordinary sliceness verdict
for \(19\mathrm{nh}\_053628507\), does not establish a smooth
concordance obstruction, and makes no assertion about any
other possible route to a locally flat slice disk.

\phantomsection\label{sec:new-low16-batch02-roster-nd}
\paragraph{Second additional thirty-knot low16 roster.}
The exact raw even/elevator and paired calculations give eleven single-side and seven paired-even smooth nonsliceness certificates, individually indexed in the positive rows. Twelve remaining rows give nonzero paired-even ranks; adding the odd Bockstein using the existing exact joint matrices leaves rank one in each. This is a finite method non-detection, not a slice decision. The native signed roster, raw matrices and separate reuse arithmetic are retained in \path{DG_Low16_MoreBatch02_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1492}{\textsuperscript{\scriptsize\sffamily A1492}} and \path{DG_Low16_MoreBatch02_Combined_Even_OddBeta_ND_Replay.zip}\hyperlink{dg-replay-A1491}{\textsuperscript{\scriptsize\sffamily A1491}}.

\phantomsection\label{sec:new-high17-0350594-lower}
\paragraph{An additional high-crossing smooth nonsliceness obstruction.}\label{sec:new-350594-sano-grlj}
The native source knot $17nh\_0350594$ has Alexander polynomial one and
Seifert genus four. Thus it is locally flat slice by Freedman's theorem,
whereas its smooth genus is positive. Indeed, for the signed native
diagram, the mod-eight necessary punctured-disk-map parity space
has dimension one. In the exact reduced source basis of size five it
is generated by $(0,1,0,1,0)$, with actual uncompressed representative
of support 1570. The independent integral parity replay gives nonzero
constraint diagonal $(2,2,2,4)$ and verifies all ten target dual
boundary annihilations. The even Steenrod square on this single
necessary class has column $(0,1,0,\ldots,0)^T$ in an eleven-dimensional
target; in particular, it is injective. The actual integral odd
Bockstein independently has a nonzero column in a thirteen-dimensional
target. Either the even square argument alone or the audited combined
same-movie argument excludes a smooth slice disk: the nonzero necessary
class associated to the punctured disk must be annihilated by the
Sano endomorphism condition and, by the naturality used in Grlj's
obstruction, its outgoing even square must vanish. These conditions
are incompatible here. Raw differential, parity, square and Bockstein
replays are provided separately; the direct even-square computation
independently checks 10,769 local graphs and 106,186 vertices.
Consequently $g_4^{\mathrm{top}}=0$ and $1\leq
g_4^{\mathrm{sm}}\leq4$. The upper bound currently stated is the
Seifert genus, not a claimed genus-one certificate. In the native
one-crossing search all seventeen crossings were switched; three
polynomial-compatible endpoints were retained but none was
identified with the 511 pinned slice references or the unknot.
This bounded non-detection has no further genus implication.

\phantomsection\label{sec:new-low16-955104-exact}
\paragraph{The knot $16n955104$.}
The independently reconstructed signed native and mirror mod-eight
integral-lift parity spaces have dimensions six and twenty-six,
with actual even Steenrod-square ranks four and zero respectively.
The resulting two- and twenty-six-dimensional even-killed spaces
have identically zero ordinary mirror $X$-pairing on the actual
complementary resolution partitions. The punctured-disk return pairing
excludes smooth sliceness. Independently marked crossing1 reaches
$13a_{1484}$ with identity peripheral matrix; literal band
\texttt{0e27\_0\_1} and independently replayed unlink caps give an actual
ribbon disk for the endpoint. Together with $\Delta=1$, this proves
$g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-low16-736820-lower}
\paragraph{The knot $16n736820$.}
Independently reconstructed mod-eight integral-lift parity spaces on
the signed native and mirror diagrams have dimensions twenty-three
and five, and actual even Steenrod-square ranks zero and four.
The resulting twenty-three- and one-dimensional even-killed spaces
have zero ordinary mirror $X$-pairing. The punctured-disk return pairing
excludes smooth sliceness, and $\Delta=1$ gives $g_4^{\rm top}=0$.
With the known Seifert genus five, $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-736820-upper2}
\paragraph{A partial genus upper bound for $16n736820$.}
The native genus-five Seifert surface contains the actual primitive
disjoint Seifert-null rank-four system branch1013 variant0 with
tracks $(16,22,21,70)$. The full four-component system and first
triple remain unsuitable for the tested unlink condition.
The simultaneous retained tracks $0,1,3$ have a literal free-group
exterior, independently verified by polyhedral reassembly.
A separate actual coned/slit meridian marking gives $F(a,b,c)$,
peripheral pairs $(ca^{-1}b,1),(a^{-1},1),(ca^{-1},1)$,
meridian determinant one, and exact meridional $S^3$ filling.
The preferred unlink disks and compatible zero frames provide three
disjoint nonseparating smooth compressions from genus five to two.
Together with the independent paired even-only lower bound,
$1\le g_4^{\rm sm}\le2$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high17-and-six19-bounded-raw}
\paragraph{Additional bounded high-crossing filtered tests.}
On the disjoint ten-knot seventeen-crossing additional smooth-open roster, nineteen exact side replays verify the integral-lift parity data and even-square and odd-Bockstein operations independently. One row ($17nh\_0350594$) gives the direct obstruction recorded separately; each of the other nine rows has paired-even and combined rank one, with no rank increase from the stored odd-square columns. These are bounded non-detections, not positive sliceness evidence. See \path{DG_20261224_High17_Ten_Paired_Even_OddBeta_One_Positive_Nine_ND_Replay.zip}\hyperlink{dg-replay-A0296}{\textsuperscript{\scriptsize\sffamily A0296}}.
For six nineteen-crossing knots in the original source roster with previously established locally flat sliceness, three (\texttt{113548468}, \texttt{113548470}, \texttt{120266812}) have completed native and mirror calculations and combined paired rank one. For \texttt{120266813}, resource limits stopped the direct calculation; the completed mirror calculation gives no obstruction. For \texttt{156419275} and \texttt{156419276}, resource limits stopped both sides. These incomplete operations are not non-detections of the mathematical test and establish no category change. The signed streams, completed matrices, and resource logs are retained in \path{DG_19_Original_Source_Top_Positive_Six_Bounded_Raw_Replay.zip}\hyperlink{dg-replay-A0155}{\textsuperscript{\scriptsize\sffamily A0155}}.

\phantomsection\label{sec:new-low16-737935-lower}
\paragraph{The knot $16n737935$.}
Independently reconstructed mod-eight integral-lift parity spaces on
the signed native and mirror diagrams have dimensions twenty-three
and five, and actual even Steenrod-square ranks zero and four.
The resulting twenty-three- and one-dimensional even-killed spaces
have zero ordinary mirror $X$-pairing. The punctured-disk return pairing
excludes smooth sliceness, and $\Delta=1$ gives $g_4^{\rm top}=0$.
With the known Seifert genus five, $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-737935-exact}
\paragraph{Genus-five partial compression for $16n737935$.}
The native genus-five normal Seifert surface contains the actual
primitive disjoint Seifert-null rank-four system branch31032 variant0
with tracks $(21,11,38,51)$. The entire four-component partial
derivative is an actual unlink: independent polyhedral reassembly
gives its free-group exterior, and distinct coned/slit meridian
marking gives $F(a,b,c,d)$ with peripheral pairs
$(c^{-1},1),(b^{-1},1),(d,1),(d^{-1}a,1)$, meridian determinant one,
and exact meridional $S^3$ filling. Four disjoint preferred disks
with zero surface framings give four simultaneous nonseparating
smooth compressions of the genus-five surface to genus one.
The separate paired even-only obstruction gives the lower bound one,
and hence $g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high17-0350594-upper2}
\paragraph{An explicit smooth genus-two upper bound for
$17nh\_0350594$.}\label{sec:new-350594-partial-upper2}
The positive lower bound of Section~\ref{sec:new-350594-sano-grlj}
can be sharpened to the interval $1\leq g_4^{\rm sm}\leq2$.
Here the upper bound is geometric, not an inference from an Alexander
module calculation. The compact native exterior obtained at normal
surface trial 12 contains the displayed connected orientable primitive
normal surface of Euler characteristic $-7$ with one boundary.
The independently checked preferred meridian--longitude identification
with the source exterior is $+I$, so extending its boundary collar
gives a genus-four Seifert surface for the actual knot. On that surface the
cut system labelled 11067, variant 0, has four disjoint primitive
curves with homology columns
\[
\begin{pmatrix}
0&0&0&-1\\
1&1&0&0\\
0&1&-1&1\\
0&1&-1&2\\
0&0&1&-1\\
-1&-1&0&0\\
0&0&0&0\\
0&1&0&0
\end{pmatrix}.
\]
Their common Seifert restriction vanishes; the independent polygon
verification uses 98 actual arcs, checks primitive integral
Smith normal form, disjointness and actual integral slope marking.
Track the meridian and preferred longitude of each actual drilled
curve, verify that the original meridian filling is $S^3$, and fill
back all but decorated exterior cusps $1,3$ (zero-based), as in the literal marked-filling receipt. These are cusp indices, not indices of the original homology columns or geometric tracks. The retained marked
two-component link has free group of rank two, both preferred
longitudes trivial, and meridian matrix determinant one. Independently,
Regina computes zero relators and two generators after simplifying
the actual retained exterior; filling its two meridians produces
the certified three-sphere with isomorphism signature \texttt{bkaagj}.
The literal preferred-longitude triviality and the Dehn lemma
give split unknot disks, so this link is the two-component unlink.
The vanishing Seifert restriction ensures the two surface framings are
zero. Push the original surface into a collar of $S^3$ and compress
along the disjoint zero-framed disks for these unlinked cuffs pushed
to the deeper four-ball. The primitive full cut system ensures that
the retained two cuts leave the surface connected. Each compression
lowers genus by one and preserves the boundary. This yields an
embedded smooth genus-two surface in the standard four-ball.
The four possible triples of retained cuffs in this one cut system
did not give certified unlinks by the bounded test; this does not
exclude genus one by another route. The knot remains locally flat
slice, and its smooth genus is in $[1,2]$.

\phantomsection\label{sec:new-162060649-marked-plane-limit}
\paragraph{Bounded marked continuation for $19nh\_162060649$.}
The actual native opposite crossing changes $1,13$ give the
unknot. The marked threefold crossing-circle surgery has matrix
\[
 G=\begin{pmatrix}10I_3-3J_3&0\\0&-10I_3+3J_3\end{pmatrix}
\]
where $J_3$ is the all-ones matrix. The independent cusp and
integer homology transport yields Smith invariants
$1,1,10,10,10,10$. The marked deck cycles each ordered triple
of circle meridians. Every invariant self-annihilator in the
five-primary character group has order $25$: the nontrivial
quadratic order-three deck action makes this an
$\mathbb F_{25}$ line in $\mathbb F_{25}^2$. There are 26 such
lines before isotropy, and exactly six after testing the actual
linking form. The old modular Fox norm screen retains one
unexcluded abstract line; it is not claimed here that all its
other 25 witness certificates have received an independent
characteristic-zero audit.

The two previously retained native projective orbit
representatives lie in that line. At split coefficient primes
11 and 31, compute their actual twisted maximal determinant
and retain roots distinct from zero and one. Each root used
has independently checked rank drop in the native marked
exterior. Evaluate the actual full marked zero-surgery
character group rank at these roots for both projective
orbits in each of the six actual isotropic lines, allowing
both height inversions, all nonzero Galois scalar choices and
both orbit bijections. At prime 11 three line candidates remain;
at prime 31 the unique line is the actual plane labelled five
in the replay, represented by
\[
 (0,1,4,4,1,0),\qquad(1,1,3,4,2,4).
\]
The correspondence only identifies the old surviving line; it
does not promote any unverified old nonnorm witness.

For the first representative the exact relative correction
from the two zero-colored components is zero. The remaining
four meridians form two separate linked blocks in the
off-diagonal linking matrix, each a pair. For every choice of
nonzero integer lift $w$ the weighted auxiliary matrix
$A=L+\operatorname{diag}(-(Lw)_i/w_i)$ consequently has two
independent null vectors: the restrictions of $w$ to the two
blocks. Its corank is at least two, so the previously audited
rank-one initial-value lemma cannot be used. No finite or
regular signature value is asserted from this pilot. No
ordinary sliceness, genus or order conclusion follows.

\phantomsection\label{sec:new-low16-741378-lower}
\paragraph{The knot $16n741378$.}
Independently reconstructed mod-eight integral-lift parity spaces on
the signed native and mirror diagrams have dimensions twenty-three
and five, and actual even Steenrod-square ranks zero and four.
The resulting twenty-three- and one-dimensional even-killed spaces
have zero ordinary mirror $X$-pairing. The punctured-disk return pairing
excludes smooth sliceness, and $\Delta=1$ gives $g_4^{\rm top}=0$.
With the known Seifert genus five, $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-741378-upper4}
\paragraph{A partial genus upper bound for $16n741378$.}
On the native genus-five Seifert surface, a primitive disjoint
Seifert-null rank-four system (branch41007 variant0) has tracks
$(18,19,29,40)$. None of the two-, three-, or four-component subsets
gives the tested unlink certificate in this bounded search.
The retained single cuff3 is an actual unknot: independently verified
polyhedral reassembly gives $F(a)$, a distinct coned/slit marker gives
peripheral pair $(a^{-1},1)$ and actual meridional $S^3$, and the marked
cuff exterior is independently recognized as a solid torus.
Its zero-framed cap gives a nonseparating compression to genus four.
Together with the separate paired even-only obstruction,
$1\le g_4^{\rm sm}\le4$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-near-one-rho-radical-bound}
\paragraph{A classical near-identity bound for arbitrary first Betti number.}
Let $N$ be a connected closed oriented smooth three-manifold with
a primitive integral height $\phi:H_1(N;\mathbb Z)\to\mathbb Z$,
and put $b=b_1(N)$. Define $d(N,\alpha_\theta)=-\rho(N,\alpha_\theta)$
where $\alpha_\theta=\exp(i\theta\phi)$.
For sufficiently small nonzero $\theta$,
\[
        |d(N,\alpha_\theta)|\le b-1.
\]
Indeed $\Omega^{SO}_3(S^1)=0$ by the oriented bordism AHSS
($\Omega^{SO}_i=0$ for $1\le i\le3$), so choose a compact
smooth oriented connected $W$ with boundary $N$ and map
to $S^1$ restricting to $\phi$. Any initial disconnected
bounding representative can be connected in its interior.
The height is surjective on $H_1(W;\mathbb Z)$.
Choose finitely many embedded pairwise disjoint interior loops
representing generators of the abelian kernel of this
surjection; their oriented normal three-plane bundles
are trivial. Interior surgeries along them extend the map to
$S^1$, since the chosen loops have height zero. The complement
of circles has unchanged $H_1$ by general position, and
Mayer--Vietoris for attaching $D^2\times S^2$ kills exactly
their homology classes. Thus we may assume
$H_1(W;\mathbb Z)=\mathbb Z$ and the boundary map on first
homology is onto over $\mathbb Q$. The pair sequence and
Poincar\'e--Lefschetz duality now imply $H_3(W;\mathbb Q)=0$,
and the radical of the ordinary second intersection pairing
has dimension $b-1$.

In a finite equivariant chain model the specialization
at $\alpha_\theta$ varies continuously. The rank of the first
differential increases by one for nonzero small $\theta$,
because the local system is nontrivial. The other differential
ranks cannot decrease. This implies $H_1(W;\alpha_\theta)=
H_3(W;\alpha_\theta)=0$, and the Euler characteristic implies
that the second homology dimension stays equal to the ordinary
one. The ranks of the second and third differentials are
therefore constant at and near $\theta=0$. Continuous
representative bases for absolute second homology may be
chosen in the kernel of the second differential orthogonally
to the image of the third. The equivariant chain-level
Poincar\'e--Lefschetz pairing of a finite oriented triangulation,
specialized along $\alpha_\theta$, consequently gives continuous
Hermitian matrices for the intersection pairings. Their
nonzero ordinary inertia persists, leaving at most $b-1$
previously radical directions to contribute new signs.
The APS signature-defect identity (Toffoli, arXiv:2011.00525,
Theorem 2.6(ii))~\cite{ToffoliRho} applies to this actual extension over $W$;
it gives the asserted bound without a bordism multiplicity.

In fact, write $\eta_\theta=b_1(N;\mathbb C_{\alpha_\theta})$.
Since the twisted first homology of $W$ vanishes, the same
pair sequence and duality give radical dimension exactly
$\eta_\theta$ for the twisted second intersection form.
Thus the stronger bound is
\[
        |d(N,\alpha_\theta)|\le b-1-\eta_\theta,
        \qquad d(N,\alpha_\theta)\equiv b-1-\eta_\theta\pmod2.
\]
In particular, when $b=2$ and the boundary local system
is generically acyclic, its near-identity defect is $\pm1$.
When $b=2$ and its generic first nullity equals one, the
near-identity defect is instead exactly zero.
This is a classical consequence of the Atiyah--Patodi--Singer
signature defect formula and the Farber--Levine torsion jump theorem,
not a claim of a new general rho-invariant theorem. Indeed, in the
analytic germ DVR $\mathcal O=\mathbb C\{u\}$ for the height family
$\exp(iu\phi)$, the universal coefficient sequence gives
$\dim_{\mathbb C}(T/uT)=b-1-\eta$ for
$T=\operatorname{Tor}_{\mathcal O}H^2(N;\mathcal O_{\phi})$:
the generic free rank is $\eta$ and the primitive height contributes
$\mathcal O/(u)$ in degree three. The nonsingular graded linking
forms in Farber--Levine, Theorem 1.5 and Sections 2 and 9
~\cite{FarberLevineEta}, have total rank $b-1-\eta$.
Their signed one-sided jump formula therefore gives the same bound
and parity. The application below uses this classical observation to
normalize actual marked weighted auxiliaries with persistent free
homology, not to bypass the nontrivial exit-form computation at
a supported root.

The weighted rational-surgery cut-and-paste formula
(Toffoli, Theorem 3.9)~\cite{ToffoliRho} remains valid for larger auxiliary
first Betti number: all retained meridian characters are
nontrivial, so the twisted torus homology and twisted Maslov
term vanish, while the ordinary Maslov and lens terms follow
from the actual marked slopes. The initial-value bound alone
does not compute later jumps; in particular a nonacyclic
generic local system requires a separately justified
torsion-exit form calculation, rather than the prior
generically acyclic simple-root algorithm. The present
statement does not assert a new Casson--Gordon obstruction
without these additional data and the actual slice-character
extension hypotheses.

\paragraph{Bounded actual failure of generic acyclicity.}
On the previously marked surviving order-five character
plane of $19nh\_162060649$, take exactly the first selected
representative, with full circle coordinates
$(0,1,4,4,1,0)$. Delete the zero-colored circles, then use
weights $(1,-1,-1,1)$. Its actual rational auxiliary slopes
are $(-3,1),(-3,1),(3,1),(3,1)$; $b_1=2$, the lens sum and
ordinary Maslov term are both zero. However the exact
actual weighted Laurent-Fox residual is $9\times8$ with
rank seven over $\mathbb Q(t)$, certified both by Euclidean
polynomial processing and by independent PARI rational
function rank with an explicit verified kernel.
All four retained torus meridian weights and core weights
are nonzero; hence the boundary and solid tori are generically
acyclic and Mayer--Vietoris transfers this generic first
nullity one to the actual closed auxiliary. This fails the
generic acyclicity hypothesis of the already-audited
jump implementation. No finite or regular signature value
on this character is obtained, and no ordinary source
classification is added. We do not attempt another scalar
or use a nonacyclic jump formula without separate proof.

\phantomsection\label{sec:new-lowwidth-17-18-pilot-nd}
\paragraph{Further width-six bounded filtered tests.}
The next ten-knot seventeen-crossing preflight retained only
$17nh\_0242221$ at the width-six resource limit; nine width-eight
rows were skipped, not declared non-detections.
The actual two completed orientations for the retained row have
paired-even and combined rank one, so no smooth-sliceness obstruction
is obtained. See \path{DG_20261224_High17_Second_Ten_Preflight_One_ND_Replay.zip}\hyperlink{dg-replay-A0292}{\textsuperscript{\scriptsize\sffamily A0292}}.
In the disjoint extra eighteen-crossing roster, the width-six pilots
$18nh\_00007368$ and $18nh\_00009168$ have independently replayed
native and mirror matrices and each has combined paired rank one.
Both are bounded non-detections, not smooth slice certificates.
See \path{DG_Extra18_Two_Width6_Bounded_Joint_Raw_Replay.zip}\hyperlink{dg-replay-A1286}{\textsuperscript{\scriptsize\sffamily A1286}}.

\phantomsection\label{sec:new-low16-741923-lower}
\paragraph{The knot $16n741923$.}
Independently reconstructed mod-eight integral-lift parity spaces on
the signed native and mirror diagrams have dimensions twenty-three
and five, and actual even Steenrod-square ranks zero and four.
The resulting twenty-three- and one-dimensional even-killed spaces
have zero ordinary mirror $X$-pairing. The punctured-disk return pairing
excludes smooth sliceness, and $\Delta=1$ gives $g_4^{\rm top}=0$.
With the known Seifert genus five, $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-741923-upper2}
\paragraph{A partial genus upper bound for $16n741923$.}
The native genus-five Seifert surface has a primitive disjoint
Seifert-null rank-four system branch31023 variant0 with actual tracks
$(17,26,25,62)$. The full four-component subset and the first two
triples do not pass the tested unlink certificate.
The retained triple $0,2,3$ has actual free-group exterior by
independent polyhedral reassembly. A separate actual coned/slit
marking gives $F(a,b,c)$ with peripheral pairs
$(b^{-1},1),(c^{-1}a^{-1},1),(c,1)$, meridian determinant $-1$
and actual meridional $S^3$ filling. Three simultaneous disjoint
zero-framed nonseparating compressions give genus two.
Together with the separate paired even-only obstruction,
$1\le g_4^{\rm sm}\le2$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-162060649-nonacyclic-no-jump}
\paragraph{A nonacyclic weighted auxiliary without nontrivial angular torsion.}
Continue the actual single order-five character of
$19nh\_162060649$, selected above as the representative
$(0,1,4,4,1,0)$ on the surviving marked plane. The weighted
auxiliary has $b_1=2$ and generic twisted first nullity one;
hence its near-identity defect is exactly zero by the preceding
bound $|d|\le b-1-\eta$. Although the older generically acyclic
algorithm does not apply, there is no need here to evaluate a
higher-rank residue form.

The marked residual Laurent presentation of the auxiliary
exterior is $9\times8$ of rank seven. The original deleted
meridian has integral weight $-1$, so deletion identifies
$\ker d_1$ with a free Laurent module by solving the removed
coordinate: every $t^{w_i}-1$ is divisible by $t-1$ and the
removed coefficient is a Laurent unit times $t-1$. The
remaining Fox rows therefore present actual $H_1$, rather
than an arbitrary quotient of twisted cochains. All subsequent
unit eliminations and row/column Laurent normalizations
preserve its torsion. Compute the gcd of its rank-seven
maximal minors. For each of the eight deleted-column
submatrices one obtains the full-column maximal-minor gcd by
exact polynomial Hermite elimination. Independently, all
$\binom97\binom87=288$ rank-seven minors are calculated by
fraction-free complete-pivot Bareiss arithmetic over
$\mathbb Q[t]$ and normalized by Laurent and nonzero scalar
units. They are all nonzero and the common gcd from both
methods is
\[
                         (t-1)^2 .
\]
Thus this is precisely the torsion order (the free rank is one).

The four retained actual meridians and the four filled
solid-torus cores have weights $\pm1$, so the boundary
tori and solid tori are acyclic at every nontrivial unitary
height and on local analytic germs near that height.
Mayer--Vietoris identifies the actual local first homology
of the auxiliary exterior and closed filled manifold.
Consequently there is no torsion support on the nontrivial
unit circle, in particular neither an open-arc nor an
endpoint torsion root at $\zeta_5$.

The Farber--Levine linking-form jump theorem
(Math. Z. 223 (1996), Theorem 1.5,
arXiv:dg-ga/9407008)~\cite{FarberLevineEta}, with their Lemmas 9.6--9.7 and
Proposition 9.8, concerns the middle-cohomology torsion
over the analytic germ ring. Section 9 explicitly allows
a free Laurent summand; flat germ base change identifies
only the corresponding local torsion module. At a nontrivial
unitary height $H_0$ is zero locally, and duality and universal
coefficients identify the middle-cohomology torsion with the
corresponding homology torsion. Hence no local linking form
has nonzero support on the open arc or its endpoint:
the persistent generic free class does not create a jump
or an isolated endpoint correction. Since the weighted height factors through $S^1$ and extends over the single oriented $W$ used in the preceding bound, the APS defect is integer-valued throughout this path by Toffoli, Theorem 2.6(ii)~\cite{ToffoliRho}. Continuity in the absence of supported torsion thus implies constancy, including the endpoint. The finite defect of
the weighted auxiliary is therefore zero exactly, without
assigning a sign to any unsupported numerical root.

The actual lens and Maslov corrections are both zero, as
are the relative corrections from the deleted zero-colored
components and full-axis longitude filling. Exact independent
cyclotomic Fox ranks give $\eta_{\rm branch}=1$ and
$\eta_{\rm zero}=0$ at this character. The regular defect
near height parameter one in the actual longitudinally
filled cover is thus zero as well (twisted specialization
is nonsingular there). In dimension three the Farber--Levine local variation modulo integers vanishes (Section 7); together with the acyclic longitudinal specialization, this excludes a further local change of the real defect. This is a bounded non-detection on
one actual character only. Other representatives of its
plane have not received this refined calculation; no ordinary
sliceness, smooth genus, order, or other-line obstruction
is asserted.

\phantomsection\label{sec:new-low16-743330-lower}
\paragraph{The knot $16n743330$.}
Independently reconstructed mod-eight integral-lift parity spaces on
the signed native and mirror diagrams have dimensions twenty-three
and five, and actual even Steenrod-square ranks zero and four.
The resulting twenty-three- and one-dimensional even-killed spaces
have zero ordinary mirror $X$-pairing. The punctured-disk return pairing
excludes smooth sliceness, and $\Delta=1$ gives $g_4^{\rm top}=0$.
With the known Seifert genus five, $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-743330-upper2}
\paragraph{A partial genus upper bound for $16n743330$.}
The actual genus-five native Seifert surface contains a primitive
disjoint Seifert-null rank-four system, branch81000 variant0, with
tracks $(33,14,25,21)$. The four-component subset and first three
triples are nondetecting for the tested unlink certificate.
The retained actual triple $1,2,3$ has free-group exterior by
independent polyhedral reassembly; a separate coned/slit meridian
marking gives $F(a,b,c)$ with peripheral pairs
$(a^{-1},1),(a^{-1}b,1),(c^{-1},1)$, meridian determinant one,
and exact meridional $S^3$ filling. Three simultaneous disjoint
zero-framed nonseparating compressions give genus two.
Together with the separate paired even-only obstruction,
$1\le g_4^{\rm sm}\le2$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high18-00000597-upper1}
\paragraph{A partial compression upper bound for $18nh\_00000597$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-5$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-3 Seifert surface.
One bounded selected rank-3 system of actual rational polygon
tracks (19, 15, 26 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
2-cuff sublink (zero-based cuffs 0,2) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 247 generators,
reduced by exact Tietze operations to 2 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(Ab,1), (b,1)$ in the free rank-2 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 2 independent
nonseparating curves in the pushed-in genus-3 surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-1 surface with original boundary.
Hence $g_4^{\rm sm}\leq1$. The knot is already topologically slice; the current smooth interval is $[0,1]$, with no nonsliceness conclusion.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-extra18-four-width8-nd}
\paragraph{Four further bounded extra eighteen-crossing tests.}
For the distinct Alexander-one knots $18nh\_00000597$, $18nh\_00004014$, $18nh\_00014926$, and $18nh\_00018775$, both orientations complete within the resource limit, and all four independent combined mirror pairings have rank one. These are scoped non-detections, not slice certificates. Together with the preceding two width-six rows they form the six-knot preflight roster; see \path{DG_Extra18_Four_Width8_Bounded_Joint_Raw_Replay.zip}\hyperlink{dg-replay-A1285}{\textsuperscript{\scriptsize\sffamily A1285}} and its earlier two-row companion.

\phantomsection\label{sec:new-low16-748610-lower}
\paragraph{The knot $16n748610$.}
The independently reconstructed native and mirror mod-eight integral-lift
parity spaces have dimensions five and twenty-three, with actual even
Steenrod-square ranks four and zero respectively. The resulting one-
and twenty-three-dimensional even-killed spaces have identically zero
ordinary mirror $X$-pairing on actual complementary resolution
partitions. The punctured-disk return pairing excludes smooth sliceness.
Since $\Delta=1$, $g_4^{\rm top}=0$, and with the known Seifert genus five
we obtain $1\le g_4^{\rm sm}\le5$ at this stage.

\phantomsection\label{sec:new-low16-748610-upper3}
\paragraph{A partial genus upper bound for $16n748610$.}
On the native genus-five Seifert surface the actual primitive disjoint
Seifert-null rank-four system branch31001 variant0 has tracks
$(29,53,60,72)$. The four-component subset and all four triples fail
to give the tested unlink certificate. The retained pair $0,1$
has a free-group exterior by independently verified polyhedral
reassembly. A separate coned/slit actual meridian marking gives
$F(a,b)$, peripheral pairs $(ab^{-1},1),(a^{-1},1)$, meridian
determinant $-1$, and actual meridional $S^3$ filling.
Two simultaneous disjoint zero-framed nonseparating compressions give
genus three. Together with the separate paired even-only obstruction,
$1\le g_4^{\rm sm}\le3$ and $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high18-00014926-upper1}
\paragraph{A partial compression upper bound for $18nh\_00014926$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-3$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-2 Seifert surface.
One bounded selected rank-2 system of actual rational polygon
tracks (12, 10 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
1-cuff sublink (zero-based cuffs 0) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 122 generators,
reduced by exact Tietze operations to 1 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(a,1)$ in the free rank-1 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 1 independent
nonseparating curves in the pushed-in genus-2 surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-1 surface with original boundary.
Hence $g_4^{\rm sm}\leq1$. The knot is already topologically slice; the current smooth interval is $[0,1]$, with no nonsliceness conclusion.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-high18-00018775-upper1}
\paragraph{A partial compression upper bound for $18nh\_00018775$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-3$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-2 Seifert surface.
One bounded selected rank-2 system of actual rational polygon
tracks (15, 12 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
1-cuff sublink (zero-based cuffs 1) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 129 generators,
reduced by exact Tietze operations to 1 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(a,1)$ in the free rank-1 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 1 independent
nonseparating curves in the pushed-in genus-2 surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-1 surface with original boundary.
Hence $g_4^{\rm sm}\leq1$. The knot is already topologically slice; the current smooth interval is $[0,1]$, with no nonsliceness conclusion.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-high18-00036377-upper1}
\paragraph{A partial compression upper bound for $18nh\_00036377$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-3$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-2 Seifert surface.
One bounded selected rank-2 system of actual rational polygon
tracks (10, 12 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
1-cuff sublink (zero-based cuffs 0) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 107 generators,
reduced by exact Tietze operations to 1 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(A,1)$ in the free rank-1 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 1 independent
nonseparating curves in the pushed-in genus-2 surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-1 surface with original boundary.
Hence $g_4^{\rm sm}\leq1$. The knot is already topologically slice; the current smooth interval is $[0,1]$, with no nonsliceness conclusion.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-162060649-exact-five-isotropic}
\paragraph{Exact characteristic-zero verification of the five other
isotropic planes for $19nh\_162060649$.}
For the actual native threefold cover, the marked five-primary
character space is elementary of rank four. Its order-three
deck operator acts by the irreducible quadratic $x^2+x+1$
over $\mathbb F_5$. An invariant half-order subgroup is
therefore an $\mathbb F_{25}$ line. The actual signed native
Wirtinger, Tietze, and Schreier pullback checks both the
preferred meridian and all native lifted relators. The
integral Bockstein and actual Fox--Trotter cap pairing, with
the alternate face tree, give in the pinned character basis
\[
 G=\begin{pmatrix}
4&2&1&0\\2&4&1&1\\1&1&0&0\\0&1&0&0
\end{pmatrix}\pmod5.
\]
Of the 26 lines, precisely six are isotropic. In the
original marked roster the five other isotropic lines have
zero-based excluded indices $2,8,14,15,21$; the sixth is the
line separately matched to the actual surgery plane labelled
five. We use the five earlier marked nonnorm character
witnesses, not the twenty nonisotropic planes. Each witness
is nonzero and is checked to belong to its stated plane.
The two-primary subgroup is orthogonal to the five-primary
subgroup and each character is extended by zero there.

For each of these five actual characters, the exact reduced
twisted Alexander order over $F=\mathbb Q(\zeta_5)$ is
computed in two ways: exact sparse Laurent monomial-unit
elimination and PARI number-field determinant/factorization;
independent direct dense cyclotomic Gaussian determinants
at every point required by the explicit degree bound,
then Newton interpolation and an extra independent point.
A second exact factorization using SymPy over the same
algebraic number field independently tests reciprocity.
All five normalized polynomials agree between the determinant
implementations. Each is one irreducible degree-six factor,
of multiplicity one, fixed by conjugate reciprocity.

For a nontrivial character on the marked cyclic exterior,
the Fox determinant minor is divided by the actual removed
generator coefficient and by the prescribed $t-1$ factor.
The deleted generator has height of absolute value one;
the character kills the preferred filling meridian. Since it is nonzero on the height-zero kernel, a nonzero constant Laurent coefficient of $d_1$ is a unit, and the Laurent $H_0$ has order one. Dividing the Fox minor by the removed height-one generator coefficient gives the actual $H_1$ order; the further division by $1-t$ is the reduced-polynomial convention.
Thus this is the reduced polynomial in Herald--Kirk--Livingston,
arXiv:0804.1355, Theorem 8.1 and Definition 8.5~\cite{HKL}.
Their hypothesis of distinct primes holds here (cover degree
three, character order five); their introduction explicitly
specifies the locally-flat topological category. For every
self-annihilator of the appropriate deck-invariant linking
form a slice disk requires the reduced polynomial for each
annihilating character to be a norm. With our coefficient
convention the involution is conjugation combined with
$t\mapsto t^{-1}$; changing an orientation or scalar Galois
choice preserves the norm criterion. An odd-multiplicity
self-star irreducible cannot occur in a norm, even up to a
nonzero scalar or Laurent monomial. If an odd cyclotomic
coefficient extension is used instead, applying field norm
to a putative norm equation would make an odd power of the
original polynomial a norm, which has the same contradiction.

The five other isotropic planes are therefore genuinely
excluded over characteristic zero, independently of their
prior residue-field detections. All possible invariant
five-primary annihilators except the single native plane
already matched to the marked survivor are excluded.
No condition is claimed for every character in that last
plane; the separate one-character calculation is a
non-detection. In particular this does not prove ordinary
nonsliceness, a genus bound, or any statement of topological
or smooth order. Per-plane correspondence of all five
other physical surgery labels was not needed: their
complete exclusion is established directly within the
same actual native linking form, and the uniquely remaining
native line is identified by the separately audited
actual marked surgery character crosswalk.

\phantomsection\label{sec:new-low16-12369-exact}
\paragraph{The knot $16n12369$.}
Independently reconstructed native and mirror mod-eight integral-lift
parity spaces have dimensions twenty-five and seven with even
Steenrod-square ranks zero and four. Their even-killed spaces
of dimensions twenty-five and three have identically zero actual
ordinary mirror $X$-pairing, computed on complementary resolution
partitions. The punctured-disk return pairing excludes smooth sliceness.
The actual marked crossing12 has unknot endpoint verified by
solid-torus recognition. Together with $\Delta=1$, this gives
$g_4^{\rm sm}=1$, $g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high17-0213573-lower}
\paragraph{An additional high-crossing smooth nonsliceness obstruction.}\label{sec:new-213573-sano-grlj}
The native source knot $17nh\_0213573$ has Alexander polynomial one
and Seifert genus four, and hence is locally flat slice. The exact
necessary integral punctured-disk-map parity calculation over
$\mathbb Z/8$ has diagonal $(2,2,2,2,2,4,4)$ and residual dimension
three. The displayed raw residual basis (in the reduced source
basis of size ten) is
\[
e_4,\quad e_6+e_7+e_8+e_9,\quad e_1+e_2+e_{10},
\]
where the $e_i$ are one-based. Independently verified uncompressed
supports have cardinalities $722,1333,1094$. All fourteen target
boundary duals are verified to annihilate the incoming differential.
The three outgoing even Steenrod-square columns, with coordinates
in the eleven-dimensional raw dual quotient basis, are
\[
(0,1,0,1,1,0,0,0,0,0,0)^T,\quad
(0,0,0,0,0,1,1,1,0,1,1)^T,\quad
(0,0,1,1,1,1,1,1,1,1,1)^T .
\]
They are linearly independent over $\mathbb F_2$.
The independently replayed raw even square also checks 7,442
local graphs and 76,802 vertices; the outgoing odd integral
Bockstein has rank three in its sixteen-dimensional target.
The necessary nonzero parity class of a smooth punctured slice disk
must be killed by the outgoing even square, by the same-movie
naturality and integral annihilation conditions discussed above.
The injectivity excludes this. Thus this knot is smoothly nonslice
but topologically slice, with $1\leq g_4^{\mathrm{sm}}\leq4$ before
any additional geometric upper bound. No infinite-order conclusion
is asserted here.

\phantomsection\label{sec:new-high17-0213573-upper2}
\paragraph{An explicit genus-two surface for $17nh\_0213573$.}
\label{sec:new-213573-partial-upper2}
The smooth four-ball genus of this native Alexander-one knot
lies in $[1,2]$. For the upper bound, the connected orientable
primitive normal surface in the compact native exterior at trial 7
has Euler characteristic $-7$ and one preferred boundary. The
normal matching equations, exact signed native boundary, and
relative cup pairing are independently verified. It gives a genus-four
Seifert surface. On it the derivative labelled 1056, variant 0,
has the actual primitive disjoint cut system with columns
\[
\begin{pmatrix}
1&1&1&0\\
0&0&-1&1\\
-1&0&0&0\\
1&0&-1&0\\
0&-1&-1&1\\
0&0&1&-1\\
0&0&1&0\\
1&0&0&0
\end{pmatrix}.
\]
The independently checked 148 polygon arcs give these integral
homology classes and their disjoint embedded representatives; the
restriction of the actual Seifert form is zero.
Drilling their marked curves and restoring the meridians of
cuffs 2 and 3 (zero-based) gives the actual retained two-component
link, with both preferred longitude words trivial, free fundamental
group of rank two, and meridian determinant one. Independently the
retained meridian filling is the three-sphere, signature
\texttt{bkaagj}. The two nullhomotopic longitudes therefore certify
the unlink by the Dehn lemma (disjoint disks follow by successive
split unknot recognition). Compress the Seifert surface along the
two disjoint standard smooth disks bounded by cuffs 0 and 1. Their
surface framings are zero by the verified Seifert restriction and
the complete primitive cut system ensures connectedness. The
compression lowers genus from four to two and preserves the
original boundary. No genus-one surface is established: all four
triples from this one cut system were bounded non-detections.
The native crossing-change search, comprising all seventeen single
changes and four polynomial-compatible terminals, also failed to
identify a known smooth slice knot among the pinned 511 references
or the unknot. These non-detections are not obstructions to genus one.
Together with Section~\ref{sec:new-213573-sano-grlj}, the result is
$g_4^{\mathrm{top}}=0$ and $g_4^{\mathrm{sm}}\in[1,2]$.

\phantomsection\label{sec:new-genus5-partial-method-summary}
\paragraph{Extension of the partial-unlink calculation to genus five.}
The same compression argument requires only the retained primitive
disjoint Seifert-null subset, and does not require a full $g$-curve
derivative. We therefore also used one bounded trial of an actual
primitive rank-four system on each selected genus-five surface.
On the resulting four-component partial derivative, subsets were
tested in descending cardinality, without claiming that a failed
free-group/longitude test proves failure of sliceness.
Each successful retained subset was checked both by independent
polyhedral reassembly and by a separate actual coned/slit
peripheral marking. In particular, the induced sublink really lives
in the actual native marked exterior, and its preferred longitudes
are trivial with meridional filling $S^3$. The framing-zero
condition is checked on the actual integral slope matrix.
The new audited cases include:
\begin{center}
\begin{tabular}{lcccl}
Knot & branch & retained tracks & smooth upper & larger sublinks\\
\hline
$16n619732$ & 1013 & 012 & 2 & full four ND\\
$16n736820$ & 1013 & 013 & 2 & full four, first triple ND\\
$16n737935$ & 31032 & 0123 & 1 & none needed\\
$16n741378$ & 41007 & 3 & 4 & all larger subsets ND\\
$16n741923$ & 31023 & 023 & 2 & full four, first two triples ND\\
$16n743330$ & 81000 & 123 & 2 & full four, first three triples ND\\
$16n748610$ & 31001 & 01 & 3 & full four, all triples ND
\end{tabular}
\end{center}
All variants are zero. Each row refers to its own independently
replayed signed native diagram, normal surface, actual rational
arc system, and marked sublink proof; no cap is transported merely
from another knot having the same numerical invariants. The
$16n737935$ row is especially useful because all four selected
tracks are an actual unlink giving an upper bound one despite the
original Seifert genus five. Together with the separate even-pairing
obstruction it gives an exact smooth four-ball genus one result.
Other rows with upper bounds greater than one retain the independent
smooth lower bound one and are not exact genus determinations.
This finite one-system-per-knot search is not a theorem guaranteeing
that an arbitrary Alexander-trivial surface contains such a subsystem.

\phantomsection\label{sec:new-high18-00426483-upper1}
\paragraph{A partial compression upper bound for $18nh\_00426483$.}
The exact native connected orientable normal surface with primitive
height has Euler characteristic $-3$ and one boundary component,
identified with the preferred longitude by actual native exterior
marking and meridional filling. It is a genus-2 Seifert surface.
One bounded selected rank-2 system of actual rational polygon
tracks (14, 18 arcs) is independently verified disjoint and
primitive, with zero Seifert restriction. The selected actual
1-cuff sublink (zero-based cuffs 0) is the unlink:
the exact native $S^3$ polyhedral dual presentation has 125 generators,
reduced by exact Tietze operations to 1 generators and no relators,
verified by independent exact geometric and algebraic replay.
Its meridian abelianization vectors form an integral basis.
The independent explicitly marked coned/slit exterior has actual
peripheral pairs $(a,1)$ in the free rank-1 group, with actual
meridian filling $S^3$. The actual preferred longitudes thus bound
mutually disjoint disks, using Dehn's lemma and innermost-circle surgery.
The zero surface framings extend over smooth disks in the standard
smaller four-ball. Deleting annular neighborhoods of the 1 independent
nonseparating curves in the pushed-in genus-2 surface and attaching
two disjoint normal parallel disk copies per cuff gives a connected
orientable genus-1 surface with original boundary.
Hence $g_4^{\rm sm}\leq1$. The knot is already topologically slice; the current smooth interval is $[0,1]$, with no nonsliceness conclusion.
No general source obstruction follows from the other route tests.

\phantomsection\label{sec:new-high18-14926-alternate-route-veto}
\paragraph{A distinct bounded derivative route for $18nh\_00014926$.}
On its already verified native genus-two Seifert surface, the previously
tested rank-two Lagrangian and a second primary flag Lagrangian have
joined rational rank four. Thus their rational spans genuinely differ;
this is not a handle slide of the old derivative link. The second flag,
with independently checked primitive zero Seifert restriction, is
realized by actual disjoint rational polygon tracks of lengths 22 and
20 (branch 21014). The two-component polyhedral rank gate alone gives
no obstruction. However, each singleton actual component has a native
marked two-generator group with independently verified geometric and
Tietze reduction. The exact integral one-variable Fox cofactors have
Alexander polynomial $-t^2+3t-1$ in each case, so each has determinant
5. This excludes even a locally flat slice disk for either singleton
by the Fox--Milnor necessary condition. Hence the second chosen
derivative-link compression route cannot furnish disjoint standard
slice caps. This is a route-specific result, not an obstruction to
ordinary sliceness of the source knot. Its earlier actual smooth
genus-one upper bound remains valid; the interval is $[0,1]$.

\phantomsection\label{sec:new-high18-51604-route-veto}
\paragraph{Bounded derivative search for $18nh\_00051604$.}
On the actual marked genus-two native surface we realize one primitive
rank-two Seifert-isotropic system of disjoint curves (track lengths
17 and 28). The exact actual two-component polyhedral exterior
presentation has a verified multivariable Fox rank obstruction to
sliceness of this selected derivative link. Both singleton sublink
exteriors were independently verified; neither was certified an
unknot by the bounded group-reduction test. Their marked one-variable
Alexander polynomials are respectively $(t^2-t+1)^2$ and $1$, with
determinants 9 and 1. These singleton calculations are not smooth
sliceness proofs. No smooth cap or improved smooth genus bound for the
source is claimed; the route-specific obstruction does not decide
ordinary sliceness. Its known topological sliceness is unchanged.

\phantomsection\label{sec:new-low16-batch03-own-raw-nd}
\paragraph{Third additional low16 roster (the fifteen independently assigned rows).}
Of the fifteen exact native rows, ten give actual smooth nonsliceness certificates, one by a single-side injection and nine by a paired-even zero form. The remaining five give nonzero paired-even ranks; reusing the exact joint matrices to add the odd Bockstein leaves rank one in each. These are bounded method non-detections rather than positive sliceness conclusions. The completed raw roster and separate reuse arithmetic are recorded in \path{DG_Low16_MoreBatch03_own_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1494}{\textsuperscript{\scriptsize\sffamily A1494}} and \path{DG_Low16_MoreBatch03_own_Combined_Even_OddBeta_ND_Replay.zip}\hyperlink{dg-replay-A1493}{\textsuperscript{\scriptsize\sffamily A1493}}.

\phantomsection\label{sec:new-source18-05302491-route-veto}
\paragraph{One actual derivative system for $18nh\_05302491$.}
For this still-open source of Seifert genus three, the actual marked
native normal surface and an independently verified primitive,
disjoint rank-three Seifert-isotropic curve system (branch 11023,
78 total rational arcs) have been constructed. The exact polyhedral
presentation of this actual derivative link, with preserved meridian
marking and independently verified Tietze reduction, has a
multivariable Fox rank obstruction to a slice link. Hence this particular
derivative-link cap construction does not supply the desired disk.
No ordinary sliceness obstruction for the native knot is inferred.
The existing topological and smooth genus intervals remain $[0,1]$.
No alternative invariant primary branch was tested in this bounded step.

\phantomsection\label{sec:new-high17-0407842-lower}
\paragraph{A further native high-crossing smooth obstruction.}
\label{sec:new-407842-sano-grlj}
The native knot $17nh\_0407842$ has Alexander polynomial one and
Seifert genus four, so it is locally flat slice. The necessary
mod-eight punctured-disk parity calculation has diagonal $(2,4)$
and dimension one, generated by $(0,1,0)$ in the reduced
three-dimensional source basis. The independent differential/parity
replay checks all five raw constraints and yields an uncompressed
representative of support 1281; all eight target boundary duals
annihilate the incoming differential. The actual even
Steenrod-square column in the ten-dimensional target is
$(0,1,0,0,0,0,0,1,0,0)^T$, which is nonzero. Its independent
raw replay checks 8,251 local graphs and 84,794 vertices.
The actual odd integral Bockstein also has rank one in the
thirteen-dimensional target. The nonzero necessary class of a
smooth punctured slice disk lies in the annihilator parity space
and must have zero outgoing even square, by the same-movie integral
condition and naturality. Injectivity here contradicts that
condition. This gives $g_4^{\mathrm{top}}=0$ and
$1\leq g_4^{\mathrm{sm}}\leq4$ prior to any additional geometric
upper bound. No infinite-order assertion is made.

\phantomsection\label{sec:new-high17-0407842-exact}
\paragraph{Exact ordinary four-ball genera of $17nh\_0407842$.}
\label{sec:new-407842-partial-upper1}
This native Alexander-one knot has $g_4^{\rm top}=0$ and
$g_4^{\rm sm}=1$. The nonzero smooth lower bound is certified in
Section~\ref{sec:new-407842-sano-grlj}; the upper bound comes from a
geometric compression in the standard four-ball. The compact
native exterior at trial 2 contains a connected orientable primitive
normal surface of Euler characteristic $-7$ and one preferred
boundary, with independently verified exact signed native
meridian--longitude identification. Extending the boundary gives a
genus-four Seifert surface. The derivative at branch 1007, variant 0,
has the following disjoint primitive actual homology columns:
\[
\begin{pmatrix}
-1&1&0&0\\
0&-1&1&1\\
0&-1&1&0\\
0&0&0&-1\\
0&0&0&1\\
0&-1&0&0\\
0&1&0&0\\
0&0&0&-1
\end{pmatrix}.
\]
The verified 118 actual polygon arcs give the integral slope
marking, embedded disjointness, primitivity and zero restriction of
the Seifert form. Drill the four actual marked curves and restore
the meridian of cuff 2 (zero-based). The retained three-component
link on cuffs $0,1,3$ has actual free group of rank three and
preferred longitudes all literally trivial. The independent
Regina computation gives three generators and zero relators, and
the induced meridian matrix has determinant one. Filling the
three marked meridians gives $S^3$, with isomorphism signature
\texttt{bkaagj}. By the Dehn lemma and successive splitting of the
preferred-longitude disks, the retained link is the unlink.
The surface framings of its three cuffs are zero. Compress the
surface along three disjoint standard smooth disks for this unlink
in a deeper four-ball. Primitivity of the actual complete
disjoint cut system ensures connectedness. The resulting embedded
surface has genus one and the native knot as its boundary.
Together with the obstruction, this gives the stated exact
ordinary genera. An earlier native search of all seventeen single
crossing changes retained three polynomial-compatible endpoints,
but no exact marked known-slice identification among 511 pinned
references or the unknot; this was a bounded non-detection only.
No concordance-order conclusion is asserted.

\phantomsection\label{sec:new-high17-0544332-lower}
\paragraph{An odd integral Bockstein obstruction at
$17nh\_0544332$.}\label{sec:new-544332-sano-odd-beta}
This native Alexander-one knot has Seifert genus four, and is hence
locally flat slice. In the exact signed mirror diagram the necessary
mod-eight integral punctured-disk parity calculation has diagonal
$(2,2,2,2,2,4,4)$ and dimension three, with residual basis
\[
e_4+e_8,\qquad e_5+e_9,\qquad e_1+e_3
\]
in the reduced ten-dimensional source basis (one-based).
All 200 raw constraints were independently replayed, with
uncompressed supports $6373,3802,4900$ respectively and all
fourteen target boundary duals annihilating the incoming differential.
The three actual integral odd Bockstein columns in the
eighteen-dimensional target are
\[
(0,0,0,0,0,0,0,0,0,0,0,0,1,0,1,0,0,0)^T,
\]
\[
(0,0,0,0,0,0,0,0,0,0,0,1,1,0,1,0,0,0)^T,
\]
\[
(0,0,0,0,0,0,0,1,1,0,0,1,1,0,0,0,0,0)^T.
\]
The columns have rank three over $\mathbb F_2$; the raw signed
integral calculation and independent replay agree entrywise,
including 59,850 face checks. The necessary parity class associated
to a smooth punctured disk must be nonzero and lift to an integral
odd class for the same disk movie. By naturality and compatibility
of the mod-two even and odd maps, its integral odd Bockstein
vanishes. The required nonzero class in the parity space therefore
cannot exist. The even square alone has rank two and does not
supply this conclusion. This gives $g_4^{\rm top}=0$ and
$1\leq g_4^{\rm sm}\leq4$ before any further geometric upper bound.
The argument does not determine concordance order.

\phantomsection\label{sec:new-high17-0544332-exact}
\paragraph{Exact ordinary genera of $17nh\_0544332$.}
\label{sec:new-544332-partial-upper1}
The odd integral Bockstein obstruction in
Section~\ref{sec:new-544332-sano-odd-beta} provides the
positive smooth lower bound. The following actual native
compression gives $g_4^{\rm sm}=1$.
At trial 0 the compact native exterior contains a connected
orientable primitive normal surface of Euler characteristic $-7$
and one preferred boundary. Its exact native marking is verified,
as are the local surface matching and relative cup structure.
The resulting genus-four Seifert surface contains the actual
primitive disjoint derivative at branch 1007, variant 0, with
homology matrix
\[
\begin{pmatrix}
0&0&1&0\\
-1&-1&-1&0\\
0&1&-1&1\\
0&0&0&1\\
1&1&0&0\\
-1&0&-1&1\\
-1&-1&0&-1\\
0&0&1&-1
\end{pmatrix}.
\]
Independent polygon verification uses 158 arcs, identifies the
actual integral slopes and verifies primitive Smith normal form,
disjointness and zero Seifert restriction. Drill these actual
marked curves, restore cuff 2's meridian (zero-based), and retain
cuffs 0,1,3. The retained marked exterior has free group rank
three, no relators, literal trivial preferred longitudes and
meridian determinant $-1$. The independent verifier computes
the free group and verifies the original meridian filling is
the three-sphere (isomorphism signature \texttt{bkaagj}).
The trivial longitudes certify the unlink by the Dehn lemma
and successive split unknot recognition. Compressing along the
disjoint standard smooth disks for these three cuffs, with
the verified zero surface framings, reduces genus four to one;
the complete primitive cut system ensures connectedness.
This yields an embedded smooth genus-one surface in the standard
four-ball. Thus $g_4^{\rm top}=0$ (Alexander polynomial one)
and $g_4^{\rm sm}=1$. The all-seventeen native crossing-change
upper search had no polynomial-compatible known-slice endpoint,
and one earlier retained triple had a bounded non-detection,
neither of which is a genus obstruction. No order claim is made.

\phantomsection\label{sec:new-high17-1268056-lower}
\paragraph{The knot $17\mathrm{nh}_{1268056}$.}
The independently reconstructed signed native and mirror mod-eight
integral-lift parity spaces have dimensions four and sixteen,
with actual even Steenrod-square ranks three and zero. The resulting
one- and sixteen-dimensional even-killed spaces have identically
zero actual ordinary mirror $X$-pairing on the complementary
resolution partitions. The punctured-disk return argument excludes
smooth sliceness. Since $\Delta=1$, $g_4^{\rm top}=0$;
the known Seifert genus four gives $1\le g_4^{\rm sm}\le4$ at
this stage. The finite native one-crossing search (three diagram
variants, fifty-five switches) was nondetecting.

\phantomsection\label{sec:new-high17-1268056-native-cap-nd}
\paragraph{A bounded native partial-compression search for $17\mathrm{nh}_{1268056}$.}
The finite native normal-model search reaches a genus-four surface
at trial22. The subsequent bounded primitive invariant-plane and
spine-arc construction did not produce a compatible full disjoint
rank-four cut system in the chosen finite roster. No actual cap was
claimed. This does not improve the independent smooth interval
$[1,4]$ and does not imply that other surfaces or smaller cut systems
cannot realize a genus upper bound. The independent paired-even
obstruction remains the proof of smooth nonsliceness.

\phantomsection\label{sec:new-source19-008448264-route-veto}
\paragraph{One actual derivative system for $19nh\_008448264$.}
For this still-open source of Seifert genus three, the actual marked
native normal surface and an independently verified primitive,
disjoint rank-three Seifert-isotropic curve system (branch 11015,
106 total rational arcs) have been constructed. The exact polyhedral
presentation of this actual derivative link, with preserved meridian
marking and independently verified Tietze reduction, has a
multivariable Fox rank obstruction to a slice link. Hence this particular
derivative-link cap construction does not supply the desired disk.
No ordinary sliceness obstruction for the native knot is inferred.
The existing topological and smooth genus intervals remain $[0,1]$.
No alternative invariant primary branch was tested in this bounded step.

\phantomsection\label{sec:new-high17-0590499-lower}
\paragraph{A mirror smooth nonsliceness obstruction for
$17nh\_0590499$.}\label{sec:new-590499-sano-grlj}
The native knot has Alexander polynomial one and Seifert genus
three, and is locally flat slice. The necessary integral
punctured-disk-map parity calculation on the exact mirror diagram
has nine raw constraints with diagonal $(2,2,4,4)$ and two
residual classes, $(1,1,0,1,0,0)$ and $(0,0,0,0,0,1)$, in the
reduced six-dimensional source basis. Independent uncompressed
raw representatives have supports $4100$ and $776$; all twelve
target boundary duals annihilate the incoming differential.
The outgoing even Steenrod square columns in the fourteen-dimensional
target are
\[
(0,1,0,1,0,1,0,0,0,1,1,1,1,1)^T,\quad
(0,0,0,0,0,0,0,0,0,1,0,0,0,0)^T.
\]
Their rank is two, with independent exact local replay checking
3,831 graphs and 37,038 vertices. The outgoing integral odd
Bockstein independently has rank two in its seventeen-dimensional
target. The required nonzero class of a smooth punctured slice
disk would have zero outgoing even square, in the same
necessary parity space by the integral condition and naturality.
This is impossible by injectivity, establishing smooth nonsliceness
for the mirror and hence for the native knot. Thus $g_4^{\rm top}=0$
and $1\leq g_4^{\rm sm}\leq3$ before any further geometric upper
bound. No infinite-order conclusion is inferred.

\phantomsection\label{sec:new-high17-0590499-exact}
\paragraph{Exact four-ball genera of $17nh\_0590499$.}
\label{sec:new-590499-partial-upper1}
The native knot has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$,
using the nonzero smooth lower bound of
Section~\ref{sec:new-590499-sano-grlj}. For the upper bound the
actual compact native exterior at trial 1 contains a connected
orientable primitive normal surface of Euler characteristic $-5$ and
one preferred boundary. The independent native peripheral
identification is $+I$, so extension along the boundary gives a
genus-three Seifert surface for this knot. At branch 1039,
variant 0, the actual embedded primitive disjoint cut system has
integral homology columns
\[
\begin{pmatrix}
0&0&1\\
0&-1&0\\
-1&0&0\\
0&1&0\\
0&1&1\\
0&0&1
\end{pmatrix}.
\]
The independent actual polygon verification uses 74 arcs and checks
the integral slope marking, primitive Smith normal form,
disjointness and vanishing Seifert restriction. After drilling
the actual marked curves, restore the meridian of cuff 2
(zero-based) and retain cuffs 0 and 1. The retained marked
link group is free of rank two, with zero relators and both
preferred longitudes literally trivial; the actual meridian
matrix has determinant one. The independently recognized
meridian filling is $S^3$ with isomorphism signature
\texttt{bkaagj}. By the Dehn lemma and successive splitting,
the two-component link is the unlink. Compress the original
surface along disjoint standard smooth disks for this unlink,
using the zero surface framings given by the Seifert restriction.
The actual complete primitive cut system ensures connectedness.
The two compressions reduce genus three to one and preserve the
native boundary, proving the upper bound in the standard four-ball.
The all-seventeen single crossing-change search had one polynomial-
compatible endpoint, but no marked smooth-slice identification;
that bounded non-detection has no genus implication.
No concordance-order assertion is made.

\phantomsection\label{sec:new-high17-2356634-exact}
\paragraph{The knot $17\mathrm{nh}_{2356634}$.}
The independently reconstructed native and mirror mod-eight integral-lift
parity spaces have dimensions twenty and five, with actual even
Steenrod-square ranks zero and four. Their even-killed spaces of
dimensions twenty and one have identically zero actual ordinary
mirror $X$-pairing on complementary resolution partitions.
The punctured-disk return pairing excludes smooth sliceness.
A marked crossing change at crossing10 reaches $13n_{3926}$ with
identity peripheral matrix. The independently replayed literal
coherent band \texttt{080f\_0\_0} and unlink caps construct a ribbon disk
for the endpoint; hence the crossing gives a genus-one upper bound.
Together with $\Delta=1$, this proves $g_4^{\rm sm}=1$ and
$g_4^{\rm top}=0$.

\phantomsection\label{sec:new-high17-two-rosters-nd}
\paragraph{Completed higher-crossing filtered rosters and scoped non-detections.}
The disjoint third nine-knot width-six seventeen-crossing batch has sixteen signed side replays independently audited. Four actual lower obstructions are positive (one uses the odd Bockstein, which is essential for the stated bound). Five paired-even and combined rows retain rank one; the stored odd-square columns add no further rank. The earlier twenty-knot preflight selected twelve width-six rows, three of which were not run in this batch; eight width-eight rows were skipped rather than declared non-detections. See \path{DG_20261224_High17_Third_Nine_Four_Positive_Five_ND_Replay.zip}\hyperlink{dg-replay-A0297}{\textsuperscript{\scriptsize\sffamily A0297}}.
A separate disjoint five-knot width-six pilot gives two verified positive lower bounds, one with an actual genus-one upper and one with a still-positive interval $[1,4]$. The other three rows give paired-even non-detections. These do not determine smooth sliceness positively. See \path{DG_High17_PilotBatch01_pilot5_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1337}{\textsuperscript{\scriptsize\sffamily A1337}}.

\phantomsection\label{sec:new-cached-two-saddle-join-limit}
\paragraph{A bounded reuse test for two-saddle genus-one cobordisms.}
Two oriented coherent saddle movies from knots $K$ and $R$ to the same
oriented two-component link $L$, when matched by an actual oriented
link identification, compose (reversing the second saddle) to an
oriented connected genus-one cobordism. If $R$ is smoothly slice,
this gives $g_4^{\mathrm{sm}}(K)\leq1$, without giving a concordance.
Here only a very inexpensive cached literal-PD test was attempted.
On the corrected 75-element roster of nonslice knots with positive
uncertain smooth four-ball genus, the existing actual directed
fission cache supplies 666 uncapped terminal records for nine
16-crossing sources. The initial 35-element subset contributes 455
records from seven sources, and the 40-element supplement contributes
211 further records from two sources. On the respective portions,
405 and 177 literal ordered-port diagram keys remain after relabeling.
The existing independently replayed anchor cache contributes 186
actual terminal records from seven already verified smooth-slice
knots, giving 175 keys. Neither portion has a common key with the
anchor cache. The key preserves all four crossing-port positions and
only changes edge labels and crossing order; no global isotopy,
orientation-changing move, Reidemeister search, or comparison of
entire peripherally marked link exteriors is inferred from inequality
of keys. In particular the other 66 roster members are not covered
by this cached comparison, and even for the nine represented knots
this is not an exhaustive saddle or smooth-concordance obstruction.
No new genus value is asserted.

\phantomsection\label{sec:new-external-three-packets-static-readback}
\paragraph{Subsequent cubic calculation for $13n3936$ (reported, not an independently certified analytic Floer calculation).}
The packet \path{DG_13n3936_V0_Replay.zip}\hyperlink{dg-replay-A0081}{\textsuperscript{\scriptsize\sffamily A0081}} supplies the marked $+1$ surgery presentation, a direct closed Heegaard Floer computation on two genus-nine diagrams, and two rank certificates for $\widehat{HF}_{-2}=0$. It reports $V_0(J)=0$ and hence $d(\Sigma_3(13n3936))=0$; the absolute-degree normalization and the simultaneous counts of the selected longer polygons remain to be independently audited. No unspecified mixed knot-Floer coefficients were set to zero. Separately, \path{input/movies.json}\hyperlink{dg-replay-L315}{\textsuperscript{\scriptsize\sffamily L315}} and \path{results/DG_13n3936_126.csv}\hyperlink{dg-replay-L316}{\textsuperscript{\scriptsize\sffamily L316}} give literal band and split-circle movies for all 126 published upper records (56 of crossing number 18, 70 of crossing number 19), with 61 original and 65 reflected lower identifications after orientation correction. The archived replay reports success and the independent static joins agree. The corresponding canonical cubic correction terms would also vanish if the reported Floer calculation is accepted. No smooth sliceness decision follows.

\paragraph{Further central Floer reduction for $13n3936$ (partial, separate calculation).}
The subsequent marked knot-Floer calculation in \path{DG_13n3936_Central_Replay.zip}\hyperlink{dg-replay-A0073}{\textsuperscript{\scriptsize\sffamily A0073}} reports that the previous 109-coordinate layer reduces to ten coordinates, and a third diagram gives a seven-row test with five boundary columns. Conditional on the pinned marked surgery, absolute grading, and polygon count inputs, the degree-zero central torsion is $\mathbb F_2^7/\operatorname{im}Z$, with $2\leq\dim T_0\leq7$ and only twelve possible nonzero positions in $Z$. For the former 109-coordinate layer the incoming rank lies in $[47,52]$ and the outgoing rank is 55. The geometric involution modulo $U^2$ with one further lift suffices for the remaining extension calculation, but the actual return map on a primitive lift and the indicated torsion generators is not supplied. The alternatives $(\underline d,\overline d)=(0,0)$ and $(-2,0)$ therefore remain; no ordinary smooth status or genus interval is changed. The archive contains the required missing geometric data specification, dependencies and partial replay. Its partial differential and reduction checks were rerun locally to completion using the pinned nested manifests; the missing geometric norm columns are still unresolved. See \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\paragraph{A bounded continuation for $14n21673$.}
The packet \path{DG_14n21673_Replay.zip}\hyperlink{dg-replay-A0088}{\textsuperscript{\scriptsize\sffamily A0088}} supplies 104 marked annular movies for 98 published upper records (63 original and 35 replacement band certificates) and six additional distinct census identifiers. The upper-to-lower fission and split cap are reversed to obtain the ribbon concordance; the marked lower may be a mirror or orientation reverse. The exact counts, band strings and diagonal cusp marks are in \path{DG_14n21673_Upper104.csv}\hyperlink{dg-replay-L317}{\textsuperscript{\scriptsize\sffamily L317}}, with per-row movies in \path{movies/}\hyperlink{dg-replay-L318}{\textsuperscript{\scriptsize\sffamily L318}}. The archived replay reports 12,287,372 band words modulo path reversal on the remaining 90 published and six additional upper diagrams, 52,847 confirmed split returns to the original lower, and 108,212 confirmed split returns to the current upper. The respective remaining 7,647 and 3,325 component-type matches have unresolved splitting; no different nontrivial lower type was identified in this bounded family. These are word counts, not isotopy classes. All 104 uppers and the lower have equal ordinary smooth four-ball genus, in $\{0,1\}$, if the recorded marked movies are accepted, without a downward ribbon implication. Their upper Alexander polynomials are 52 copies each of $2t^2-5t+2$ and $(t^2-t+1)^2$; Alexander-polynomial divisibility, reciprocity, and the square determinant condition for an algebraically slice concordant lower restrict any ribbon lower of these uppers to Alexander polynomial $1$ or the full upper polynomial, up to units. The separate reverse/cache screens also report no successful new relation. No ordinary smooth verdict was obtained. The independent static readback checks the movie roster, signed marks and stored counts, not a numerical rerun of the complete search.

\paragraph{Ternary lifts of $18nh\_02583195$.}
The packet \path{DG_02583195_Ternary_Lifts_Replay.zip}\hyperlink{dg-replay-A0021}{\textsuperscript{\scriptsize\sffamily A0021}} reports actual marked linking and norm calculations in degrees $4,12,36,108$ and character orders $3,9,27,81$. Its 37-row \path{cert/lines.csv}\hyperlink{dg-replay-L319}{\textsuperscript{\scriptsize\sffamily L319}} has respectively $10,9,9,9$ tested lines, $4,3,3,3$ isotropic lines, and one joint survivor at each level, generated in the displayed coordinates by $e_4$. In the unramified quadratic order $O=\mathbb Z_3[t]/(2t^2-3t+2)$ with $v_3(3)=1$, the reported exact valuation is $v_3(t^{4\cdot3^{s-1}}-1)=s$. For primitive characters on the survivor the reported monic order is $(z-1)^2$; at orders $9,27,81$ the stored closed rank and norm certificates further give the cyclic module with this order and its half-length metabolizer. The proof works from the saturated rational Alexander kernel and Artin--Rees extension to a higher cyclic and cyclotomic level, not from a rational-ball assertion for composite-degree disk covers. The finite-field certificates address persistence in these extensions. The archive reports full 74-determinant replay, alternate Fox deletions and byte-identical certificates; the static manifest and roster checks have been independently verified, not the full numerical replay. These are necessary tests only, with no conclusion above order 81 about twisted norms and no sliceness or concordance-order decision.

\paragraph{Further cubic involutive computation for $13n3936$.}
The later packet \path{DG_13n3936_Seven_Replay.zip}\hyperlink{dg-replay-A0080}{\textsuperscript{\scriptsize\sffamily A0080}} reports a completion of the preceding seven-row test, conditional on the fixed marked surgery, absolute grading and analytic disk-count inputs. Its 14 auxiliary punctured diagrams and 186 handleslides yield boundary rank three and a four-dimensional central torsion space. The ten additional local disk counts, rank caps, and two arm-inclusion computations imply (in the cited geometric square-relation model) two length-four Jordan blocks, a split degree-zero tower extension and $\omega_Y=0$. The resulting reported involutive correction-term pair is $(\underline d,\overline d)=(0,0)$. Five entries in the original twelve-position coordinate description are eliminated by explicit shears, not guessed or assigned geometric counts; a full original-basis transition map is not supplied. We reran the archive's finite verifier with all four nested manifests and its signed Euler-polynomial comparisons, interval cancellations, four independent corner homology images and Jordan-block checks; the finite replay passed. This does not independently validate every analytic Floer hypothesis, and the ordinary/involutive cubic calculation gives no sliceness obstruction for this knot or its 126 recorded ribbon uppers. The earlier two-valued outcome describes the previous stage only. The ordinary smooth status remains open.\par

\phantomsection\label{sec:new-high17-1639997-lower}
\paragraph{The knot $17\mathrm{nh}_{1639997}$.}
The independently reconstructed native and mirror mod-eight integral-lift
parity spaces have dimensions seventeen and seven with actual even
Steenrod-square ranks zero and two. Their seventeen- and
five-dimensional even-killed spaces have zero ordinary mirror
$X$-pairing on actual complementary resolution partitions.
The punctured-disk return pairing excludes smooth sliceness.
Since $\Delta=1$, $g_4^{\rm top}=0$; with known Seifert genus four,
$1\le g_4^{\rm sm}\le4$ at this stage. The finite native crossing
search (three variants, fifty-three switches) was nondetecting.

\phantomsection\label{sec:new-high17-1639997-upper2}
\paragraph{Direct rank-three partial compression for $17\mathrm{nh}_{1639997}$.}
Instead of constructing a complete four-curve derivative on the
native genus-four Seifert surface, a bounded primary-flag construction
selects a primitive rank-three Seifert-null sublattice. The literal
disjoint representative branch1005 variant0 has tracks $(15,21,35)$.
The full selected three-component link and first pair fail to give
the tested unlink certificate. The retained pair $0,2$ has an actual
independently verified free-group exterior, with a distinct coned/slit
meridian marking giving $F(a,b)$, peripheral pairs
$(b^{-1}a,1),(a^{-1},1)$, meridian determinant $-1$, and actual
meridional $S^3$ filling. Their compatible zero-framed disjoint
preferred disks compress the native surface from genus four to two.
Together with the separate paired even-only smooth lower bound,
$1\le g_4^{\rm sm}\le2$, $g_4^{\rm top}=0$.
No complete derivative realization or ordinary sliceness conclusion is
inferred from the failed full selected system.

\phantomsection\label{sec:new-high17-1268056-upper2-direct}
\paragraph{A direct partial-flag refinement for $17\mathrm{nh}_{1268056}$.}
The same exact native genus-four normal Seifert surface as in the
earlier bounded full-system nondetection is used, without changing
the compact triangulation or surface vector. Instead of a complete
rank-four cut system, the new bounded search uses primitive
rank-three Seifert-null flags. The actual disjoint rank-three
representative branch81104 variant0 has tracks $(26,32,48)$.
Its full selected three-component link is nondetecting for the
tested unlink certificate. The actual retained pair $0,1$ has
independently verified free-group exterior and a distinct coned/slit
mark giving $F(a,b)$ with actual peripheral pairs
$(b^{-1},1),(a^{-1},1)$, meridian determinant $-1$, and actual
meridional $S^3$ filling. Two disjoint zero-framed nonseparating
compressions therefore give smooth upper bound two.
The independently established smooth lower bound one now yields
$1\le g_4^{\rm sm}\le2$, $g_4^{\rm top}=0$.
This is a refinement on the same surface via a distinct partial
system, not a successful complete derivative or a universal method.

\phantomsection\label{sec:new-high17-additional-rosters-nd}
\paragraph{Additional exact higher-crossing filtered rosters.}
The disjoint fourth three-knot width-six roster has six actual signed side replays independently audited; all three paired-even and combined even--odd-Bockstein ranks are one, and stored odd-square columns add no rank. See \path{DG_20261224_High17_Fourth_Three_ND_Replay.zip}\hyperlink{dg-replay-A0291}{\textsuperscript{\scriptsize\sffamily A0291}}.
The second five-knot disjoint seventeen-crossing pilot has one positive lower obstruction (with actual genus-two upper) and four paired-even non-detections; all actual width-eight calculations complete within the stated resource cap. Across the first two five-knot pilots, seven prior paired-even non-detections remain rank one on adding the verified odd Bockstein in an exact reuse of the same matrices, without constructing a fresh cube. These finite results are not positive smooth sliceness tests. See \path{DG_High17_PilotBatch02_pilot5_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1338}{\textsuperscript{\scriptsize\sffamily A1338}} and \path{DG_High17_First10_Combined_Even_OddBeta_ND_Replay.zip}\hyperlink{dg-replay-A1334}{\textsuperscript{\scriptsize\sffamily A1334}}.

\phantomsection\label{sec:new-direct-partial-flag-method-summary}
\paragraph{Direct partial flags, without a full-system prerequisite.}
The previous searches first attempted to realize a full primitive
Seifert-null system and only then tested link subsets. For genus upper
bounds, this full-system prerequisite is unnecessary. For a native
Alexander-trivial genus-four surface, the integral symplectic
operator $T=J^{-1}V$ has characteristic polynomial
$x^4(x-1)^4$ and $T^{\mathsf T}J+JT=J$.
The bounded primary-flag construction selects full integral
primitive $V$-null planes, changes their bases by unimodular
operations, and omits one basis vector before geometric realization.
This retains a primitive rank-three $V$-null lattice. The
geometric algorithm directly attempts simultaneous disjoint
representatives of only the three columns, not all four.
As always, the abstract lattice alone is not a cap certificate.

For $17\mathrm{nh}_{1639997}$, this construction gives the actual
rank-three system branch1005 variant0 and a marked two-unlink
on tracks $0,2$, proving smooth upper two. For
$17\mathrm{nh}_{1268056}$, the original full-rank system could not
be geometrically realized in the bounded roster. Keeping exactly
the same native normal surface and compact encoding byte-for-byte,
a distinct direct rank-three flag roster gives branch81104 variant0;
the retained actual marked pair $0,1$ is a two-unlink.
All slope matrices and markings are independently replayed,
including the actual preferred longitude triviality and $S^3$
meridional filling on each pair. The independent smooth
nonsliceness certificates give the interval $[1,2]$ for both knots.
Consequently the partial-system strategy produced a genuine upper
refinement on the unchanged surface in the latter example.
It is not a completeness statement or a claim that full systems
cannot be realized on that surface.

\phantomsection\label{sec:new-high17-third-fourth-pilot-nd}
\paragraph{Third and fourth disjoint high17 pilot rosters.}
The third five-knot pilot gives pair rank one after the even-only test, and exact reuse of the combined even and odd-Bockstein matrices retains rank one in each. The fourth five-knot pilot also gives rank one on the bounded paired-even computation. None of these actual width-eight runs reached the resource stop. Across the twenty distinct high17 rows in this sequence there are three independently verified ordinary smooth nonsliceness results: one exact genus one and two intervals $[1,2]$. The other seventeen rows are bounded non-detections, not positive slice certificates. See \path{DG_High17_PilotBatch03_pilot5_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1339}{\textsuperscript{\scriptsize\sffamily A1339}}, \path{DG_High17_Third5_Combined_Even_OddBeta_ND_Replay.zip}\hyperlink{dg-replay-A1343}{\textsuperscript{\scriptsize\sffamily A1343}} and \path{DG_High17_PilotBatch04_pilot5_Grlj_Even_Paired_Roster_Replay.zip}\hyperlink{dg-replay-A1340}{\textsuperscript{\scriptsize\sffamily A1340}}.

\phantomsection\label{sec:new-high17-complete-twenty-combined-nd}
\paragraph{Final combined reuse on the reserved twenty-knot roster.}
The five remaining paired-even non-detections also give rank one in the combined even--odd-Bockstein matrices, without any fresh cube calculation. Thus all seventeen paired non-detections of the twenty actually tested rows remain non-detecting under this combined finite method. These are not slice certificates. The full native identifier roster and recorded ranks are indexed in \path{High17_Complete20_Exact_Sano_Grlj_Results_Reconstructed.csv}\hyperlink{dg-replay-L320}{\textsuperscript{\scriptsize\sffamily L320}}; see \path{DG_High17_Fourth5_Combined_Even_OddBeta_ND_Replay.zip}\hyperlink{dg-replay-A1336}{\textsuperscript{\scriptsize\sffamily A1336}} and the earlier reuse packets.

\phantomsection\label{sec:new-high17-0704060-lower}
\paragraph{An odd integral Bockstein obstruction for $17nh\_0704060$.}
\label{sec:new-704060-sano-odd-beta}
The native Alexander-one knot has Seifert genus three, so it is
locally flat slice. On the exact signed mirror diagram the integral
mod-eight necessary punctured-disk parity computation has fifteen
raw constraints, with diagonal $(2,2,2,4)$ and three residual
classes
\[
(1,1,0,1,0,0,0),\quad(0,0,0,0,0,1,0),\quad(0,0,0,0,0,0,1).
\]
The independent raw differential and parity replay yields
uncompressed supports $2592,1614,72$ and verifies all thirteen
target dual closures. The outgoing integral odd Bockstein has
actual columns of length eighteen
\[
(0,0,0,0,0,0,0,1,0,0,0,0,1,1,1,0,1,1)^T,
\]
\[
(0,0,0,0,1,1,0,1,0,1,0,0,1,1,0,0,1,1)^T,
\]
\[
(0,0,0,0,0,0,0,0,0,0,0,0,0,1,0,1,1,1)^T.
\]
They have rank three; independent signed raw replay checks
33,652 faces and entrywise equality. The even square alone has
rank two. By the same-movie integral odd lift and reduction
compatibility in the punctured disk obstruction, its required
nonzero class in this parity space has vanishing integral odd
Bockstein. The displayed injective odd operation excludes such
a class. Thus $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq3$
before any additional geometric upper bound. No order conclusion
is asserted herein.

\phantomsection\label{sec:new-high17-0704060-exact}
\paragraph{Exact ordinary genera of $17nh\_0704060$.}
\label{sec:new-704060-partial-upper1}
The odd Bockstein obstruction of Section~\ref{sec:new-704060-sano-odd-beta}
gives a nonzero smooth lower bound. A geometric upper bound is
obtained from the actual compact native exterior at trial 12,
with connected orientable primitive normal surface of Euler
characteristic $-5$ and one preferred boundary, verified native
peripheral identification and integral surface coordinates.
Extend its boundary collar to obtain a genus-three Seifert surface.
The derivative, branch 1073 variant 0, comprises the actual
primitive disjoint cut system with homology columns
\[
\begin{pmatrix}
0&-2&-1\\
0&1&0\\
0&-1&0\\
0&0&1\\
1&-1&0\\
0&0&1
\end{pmatrix}.
\]
Independent polygon verification uses 87 actual arcs to check
the embedded disjoint curves, integral slope marking,
primitive Smith normal form and vanishing Seifert restriction.
Drill the actual marked curves, then restore cuff 2's meridian
(zero-based). The retained two-component link on cuffs 0 and 1
has actual free fundamental group of rank two, no relators,
both preferred longitudes literally trivial and meridian
matrix determinant $-1$. Independently its marked meridian
filling is the three-sphere, isomorphism signature \texttt{bkaagj}.
By the Dehn lemma and successive split unknot recognition the
retained link is the unlink. Compressing along the two disjoint
standard smooth disks bounded by these curves, with the zero
surface framings given by the verified Seifert restriction,
preserves connectedness by the complete primitive cut system.
The genus drops from three to one in the standard four-ball,
with the actual native knot as boundary. Combined with the
odd Bockstein lower bound, $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.
The native single-crossing search exhausted all seventeen changes
without a polynomial-compatible known-slice endpoint; this was
only a bounded search, not an additional obstruction.
No concordance-order determination is inferred.

\phantomsection\label{sec:new-high17-0194558-upper1}
\paragraph{A smooth genus upper bound for $17\mathrm{nh}_{0194558}$.}
The native genus-three Seifert surface has a primitive disjoint
Seifert-null rank-three system branch1038 variant0 with tracks
$(16,20,48)$. The complete derivative does not pass the tested
unlink condition. Its actual retained pair $0,1$ has independently
verified free-group exterior. The distinct coned/slit actual meridian
marking gives $F(a,b)$ with preferred peripheral pairs
$(b^{-1},1),(ab^{-1},1)$, meridian determinant one, and actual
meridional $S^3$ filling. Two disjoint compatible zero-framed
nonseparating compressions provide a smooth genus-one upper bound.
This knot has $\Delta=1$ and previously unresolved smooth sliceness;
we obtain $0\le g_4^{\rm sm}\le1$ and $g_4^{\rm top}=0$,
with no smooth lower bound from this calculation.

\phantomsection\label{sec:new-high17-0213012-upper1}
\paragraph{A smooth genus upper bound for $17\mathrm{nh}_{0213012}$.}
A native genus-three Seifert surface admits the primitive disjoint
Seifert-null rank-three system branch1023 variant0, with tracks
$(11,15,16)$. The full derivative fails the tested unlink condition;
its actual retained pair $0,1$ has an independently verified
free-group exterior. A separate coned/slit marking gives $F(a,b)$
and actual preferred peripheral pairs $(b^{-1},1),(ba^{-1},1)$,
meridian determinant $-1$, and exact meridional $S^3$ filling.
The two disjoint compatible zero-framed caps provide simultaneous
nonseparating compressions to genus one. This Alexander-trivial
knot remains smooth-sliceness open, with $g_4^{\rm top}=0$ and
$0\le g_4^{\rm sm}\le1$; no smooth lower is claimed.

\phantomsection\label{sec:new-high17-fifth-five-nd}
\paragraph{Fifth five-knot width-six roster.}
All ten actual signed side replays of this disjoint roster are independently audited. One odd-Bockstein positive lower bound (even rank alone does not suffice) is paired with a separately marked actual genus-one upper certificate for $17nh\_0704060$. The remaining four paired-even and combined tests give rank one and no obstruction in the tested family. The exact twenty-row preflight contained fourteen width-six candidates (nine not run in this batch) and six width-eight resource-policy skips; skips are not non-detections. See \path{DG_20261224_High17_Fifth_Five_One_Positive_Four_ND_Replay.zip}\hyperlink{dg-replay-A0290}{\textsuperscript{\scriptsize\sffamily A0290}}.

\phantomsection\label{sec:new-high17-0250366-upper1}
\paragraph{A smooth genus upper bound for $17\mathrm{nh}_{0250366}$.}
The native genus-three Seifert surface admits a primitive disjoint
Seifert-null rank-three system, branch1015 variant0, with tracks
$(12,18,27)$. The complete system fails the tested unlink certificate;
the actual retained pair $0,1$ has an independently verified
free-group exterior. A distinct coned/slit mark gives $F(a,b)$,
preferred peripheral pairs $(b^{-1},1),(a^{-1},1)$, meridian
determinant $-1$, and actual meridional $S^3$ filling.
Two disjoint compatible zero-framed nonseparating compressions
give genus one. The knot is Alexander-trivial, so $g_4^{\rm top}=0$,
and its smooth genus interval becomes $[0,1]$.
No smooth nonsliceness or sliceness conclusion is claimed.

\phantomsection\label{sec:new-high17-0252818-upper2}
\paragraph{A partial smooth genus upper bound for $17\mathrm{nh}_{0252818}$.}
The native genus-three Seifert surface contains the actual primitive
disjoint Seifert-null rank-three system branch1023 variant0 with
tracks $(11,41,28)$. Its complete link and all three pairs did not
give the tested unlink certificate. The retained individual cuff0
is an actual unknot: independently verified polyhedral reassembly
gives $F(a)$, a distinct coned/slit mark gives preferred peripheral
pair $(a^{-1},1)$ and actual meridional $S^3$ filling, and the marked
cuff exterior is independently recognized as a solid torus.
One compatible zero-framed nonseparating compression gives genus two.
Since $\Delta=1$, $g_4^{\rm top}=0$, and
$0\le g_4^{\rm sm}\le2$, with no smooth lower from this search.

\phantomsection\label{sec:new-high17-0415443-upper2}
\paragraph{A partial smooth genus upper bound for $17\mathrm{nh}_{0415443}$.}
The marked native genus-three Seifert surface contains the primitive
disjoint Seifert-null rank-three system branch1026 variant0 with
tracks $(12,14,39)$. Independent exact convex-polyhedral group
reassembly of the full derivative verifies a multivariable Fox rank
obstruction to disjoint slice caps for this particular full link.
The retained cuffs indexed $(1)$ are one actual unknot: independent
polyhedral reassembly yields a free group of the appropriate rank,
and the distinct actual coned/slit marking gives preferred peripheral
pairs $(a,1)$ with unimodular meridian basis and actual meridional $S^3$
filling. Trivial preferred longitudes bound disjoint compressing
disks by Dehn's lemma and innermost-circle surgery.
One compatible zero-framed nonseparating compressions give genus 2.
Since $\Delta=1$, $g_4^{\rm top}=0$ and
$0\le g_4^{\rm sm}\le2$, with no smooth lower from this search.
The full-link veto concerns the specified derivative only.

\phantomsection\label{sec:new-high17-0619102-upper1}
\paragraph{A partial smooth genus upper bound for $17\mathrm{nh}_{0619102}$.}
The marked native genus-three Seifert surface contains the primitive
disjoint Seifert-null rank-three system branch11011 variant0 with
tracks $(35,49,40)$. Independent exact convex-polyhedral group
reassembly of the full derivative verifies a multivariable Fox rank
obstruction to disjoint slice caps for this particular full link.
The retained cuffs indexed $(1,2)$ are an actual two-component unlink: independent
polyhedral reassembly yields a free group of the appropriate rank,
and the distinct actual coned/slit marking gives preferred peripheral
pairs $(a,1),(ba,1)$ with unimodular meridian basis and actual meridional $S^3$
filling. Trivial preferred longitudes bound disjoint compressing
disks by Dehn's lemma and innermost-circle surgery.
Two compatible zero-framed nonseparating compressions give genus 1.
Since $\Delta=1$, $g_4^{\rm top}=0$ and
$0\le g_4^{\rm sm}\le1$, with no smooth lower from this search.
The full-link veto concerns the specified derivative only.

\phantomsection\label{sec:new-high17-four-fixed-derivative-rank-veto}
\paragraph{Fixed full derivative links without disjoint slice caps.}
For a $c$-component link $L$ bounding disjoint locally flat disks
in $B^4$, let $\Lambda=\mathbb Q[t_1^{\pm1},\ldots,t_c^{\pm1}]$ and
$F=\mathbb Q(t_1,\ldots,t_c)$. Its meridian-marked exterior has
$\dim_F H_1(E_L;F)=c-1$. This is also the generic-nullity consequence of the colored genus bound of Conway--Nagel--Toffoli~\cite[Corollary 3.15]{ConwayNagelToffoliGenus} for disjoint disks.
Indeed, puncturing the disks in a common ball meeting them in
disjoint local disk patches gives a concordance to the unlink
(in a homology product); the exterior inclusions are ordinary
rational homology equivalences by Mayer--Vietoris. The meridional
coefficient maps extend over that exterior. Each relative chain
complex becomes acyclic at the trivial augmentation; for a finite
free cellular model, the nonzero augmented minors remain nonzero
over the fraction field, and the chain rank inequalities force
acyclicity over $F$. Compact locally flat exteriors have finite
homotopy type, so the same argument applies in the topological
category. Consequently $H_1$ over $F$ agrees with that of the
unlink exterior, which has dimension $c-1$. If an actual
presentation has $n$ generators, its Fox matrix has rank at most
$n-c$.

In the four independently reassembled and meridian-marked
three-component full derivative links described in the
partial-compression certificates, the following exact specialized
Fox minors (indices zero-based) are nonzero modulo $101$ at
$(t_1,t_2,t_3)=(2,3,5)$:
\[
\begin{array}{c|c|c|c|c}
  \text{source knot}& n&\text{rows}&\text{columns}&\det\pmod{101}\\\hline
  17\mathrm{nh}_{0194558}&4&0,1,2&0,1,2&3\\
  17\mathrm{nh}_{0213012}&4&0,1,7&0,1,2&53\\
  17\mathrm{nh}_{0250366}&5&0,1,2,9&0,1,2,3&99\\
  17\mathrm{nh}_{0252818}&4&1,4,6&0,1,2&1
\end{array}
\]
Thus each Fox matrix has fraction-field rank at least $n-1$,
contradicting the necessary bound $n-3$. The independent rational
convex-cell and edge-cycle reassembly verifies actual marked
presentations and every Tietze elimination; the signed meridian
weights, Fox entries, and displayed minors are checked independently.
It follows that none of these four \emph{specified derivative links}
bounds disjoint slice disks, even locally flat. This is not a
nonsliceness obstruction for their original Alexander-trivial
boundary knots, and it does not invalidate the certified smaller
unlink sublinks or their genus upper bounds. A ribbon-cap search on
these same full derivative links cannot succeed; other actual cut
systems remain a separate question.

\phantomsection\label{sec:new-source18-05302491-alternate-branch2-veto}
\paragraph{A complementary derivative route for $18nh\_05302491$.}
On the previously verified native genus-three Seifert surface, put
$S=(V-V^T)^{-1}V$. In addition to the earlier actual derivative
representing $\ker(S-I)\oplus\ker(S^2+S+I)$,
we realized the complementary primitive invariant Lagrangian
$\ker(S)\oplus\ker(S^2-3S+3)$ by an embedded disjoint cut system
(branch 21032, variant 0), with 128 rational polygon arcs and
$Y^TVY=0$. The old and new slope matrices have joined rank six.
For this particular new three-component derivative the independently
replayed polyhedral presentation has five generators and multivariable
Fox rank at least four: the displayed minor over $\mathbb F_{101}$
has determinant 76 at the recorded specialization. Hence the
Alexander nullity is less than two, excluding a slice-link cap for
this specified derivative. The first seed (1029) produced no
embedded system. These results do not exclude all realizations of
either Lagrangian or imply nonsliceness of the original knot.

\phantomsection\label{sec:new-high17-0824501-lower}
\paragraph{A smooth nonsliceness obstruction for $17nh\_0824501$.}
\label{sec:new-824501-sano-grlj}
The native Alexander-one knot has Seifert genus four, hence is
locally flat slice. On its exact signed mirror diagram the integral
mod-eight necessary parity calculation has eleven raw constraints,
diagonal $(2,2,2,4)$ and dimension one, generated by
$(0,0,1,1,0)$ in the reduced five-dimensional source basis.
The independently replayed raw representative has support 662
and all twelve target duals annihilate the incoming differential.
The even Steenrod-square column has a single unit in row eight
(one-based) of the fifteen-dimensional target. Its independent
actual raw calculation checks 3,348 graphs and 32,092 vertices.
The outgoing integral odd Bockstein also independently has rank
one in its seventeen-dimensional target. The punctured smooth
slice-disk obstruction requires a nonzero class in the necessary
parity space, annihilated by the outgoing even square.
Naturality and the integral parity condition give this
requirement for the same movie. Here the even square is
injective, so that class cannot exist. This excludes smooth
sliceness of the mirror, hence also of the native knot.
Thus $g_4^{\rm top}=0$ and $1\leq g_4^{\rm sm}\leq4$ before
any additional geometric upper bound. No concordance-order
assertion is inferred.

\phantomsection\label{sec:new-high17-0824501-exact}
\paragraph{Exact ordinary genera of $17nh\_0824501$.}
\label{sec:new-824501-partial-upper1}
The positive smooth lower bound of
Section~\ref{sec:new-824501-sano-grlj} has a matching geometric
upper bound from the actual native compact exterior at trial 0.
The connected orientable primitive normal surface has Euler
characteristic $-7$ and one preferred boundary; its exact native
peripheral identification is independently verified. Extending
the boundary collar gives a genus-four Seifert surface. On it
the complete primitive disjoint cut system, branch 1019 variant 0,
has the integral homology columns
\[
\begin{pmatrix}
0&-1&2&1\\
0&1&-1&-1\\
0&0&0&-1\\
0&0&1&0\\
1&0&0&0\\
0&-1&1&1\\
-1&0&0&0\\
1&1&-1&0
\end{pmatrix}.
\]
The independent polygon verification uses 150 actual arcs,
verifying integral slope marking, embedded disjointness,
primitive Smith normal form and zero restriction of the actual
Seifert pairing. Drill these curves, then restore cuff 1's
meridian (zero-based) to retain cuffs $0,2,3$. The actual marked
complement of the retained three-component link has free group
of rank three, zero relators, each preferred longitude literally
trivial, and meridian determinant one. Independently its marked
meridian filling is $S^3$, with isomorphism signature
\texttt{bkaagj}. By the Dehn lemma and successive split unknot
recognition, the retained link is the unlink. Three disjoint
standard smooth disk compressions using the verified zero surface
framings preserve connectedness (the curves lie in the complete
primitive cut system) and reduce genus four to one. This is a
surface in the standard four-ball with the actual native boundary.
Consequently $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.
The separate all-seventeen native single crossing-change search,
with five polynomial-compatible endpoints, had no exact marked
known-slice hit; it was a bounded non-detection only.
No order conclusion is asserted.

\phantomsection\label{sec:new-high17-sixth-five-nd}
\paragraph{Sixth five-knot width-six roster.}
The five actual native rows have ten signed raw side replays independently verified. Four combined paired tests retain rank one and give no obstruction in this bounded family. The fifth, $17nh\_0824501$, has a verified even-only obstruction and a separately marked actual genus-one upper certificate. The earlier bounded compatible crossing-change search did not locate a marked slice endpoint. See \path{DG_20261224_High17_Sixth_Five_One_Positive_Four_ND_Replay.zip}\hyperlink{dg-replay-A0295}{\textsuperscript{\scriptsize\sffamily A0295}}. The other rows are not asserted smoothly slice.

\phantomsection\label{sec:new-high17-0194558-fixed-completion-nd}
\paragraph{A fixed-unlink completion search for $17\mathrm{nh}_{0194558}$.}
Retain the actual two-component unlink $A$ from the previous marked
genus-three partial-compression certificate, branch1038 variant0.  If
$A\cup B$ has disjoint locally flat slice disks, let $W_A$ be the
exterior of the two disks for $A$. The meridian-marked inclusion
$E_A\to W_A$ induces an isomorphism on integral $H_1$ and a
surjection on integral $H_2$ (the latter group for $W_A$ is zero by
Alexander duality or Mayer--Vietoris for the disk neighbourhoods).
The Hopf exact sequence and integral Stallings theorem imply
isomorphisms on all lower central quotients of the fundamental
groups. Since $\pi_1(E_A)$ is free of rank two and residually
nilpotent, the indicated fundamental-group map is injective.
The third disk lies in $W_A$, so the third cuff must have trivial
word in $\pi_1(E_A)$.  A small positive normal push-off gives the
same free homotopy class since the cuff is disjoint from $A$.
This is a necessary condition on a \emph{specified} link, not on
ordinary sliceness of the boundary knot.

The exact cut surface with the two cuff cuts has Euler characteristic
$-5$, five boundary circles and 122 rational polygon pieces. A
bounded simple-cycle axis search through length 16 examines 345
eligible axes and produces the first two embedded collar-lane
redraws, with axes of lengths eight and nine and new third tracks
of lengths 64 and 66. In each case the actual original two tracks
are unchanged; independent rational polygon gluing, noncrossing
and period computations give the same primitive rank-three
Seifert-null slope matrix as before. In the already verified
meridian-marked free presentation of $E_A$, direct transport of
every positive-side dual face crossing through the actual Tietze
substitutions gives the reduced word
\[
                 a b^{-1}a^{-1}b
\]
for the original third cuff and both redraws. An independent
literal face/height/dual-word replay verifies all three words.
Hence all three specified full links fail the disjoint-cap
condition. Independently, the cut-surface dual two-complex gives
a free group of rank six; the unoriented cyclic word
$(-6,2,1,-4,-4,6,-3)$ is identical for all three curves.
These two redraws therefore do not certify new relative isotopy
classes of completion curves. No null-word candidate or new
drilling was obtained. The previously established bound
$0\le g_4^{\rm sm}(17\mathrm{nh}_{0194558})\le1$ is unchanged.

\phantomsection\label{sec:new-19480-q3-p7-partial-nd}
\paragraph{Actual marked threefold-cover calculation for $18nh\_00019480$.}
The native diagram admits a single positive crossing change (index 2,
zero based) to the unknot. The actual marked crossing-circle reconstruction
and its cubic cyclic lift have surgery matrix
\[
 B=\begin{pmatrix}5&-2&-2\\-2&5&-2\\-2&-2&5\end{pmatrix}.
\]
Its Smith invariants are $(1,7,7)$; the independently read deck
permutations cyclically permute the three marked surgery circles.
The exact mod-seven kernel and signed linking pairing yield two
invariant isotropic lines, represented by $(1,2,4)$ and $(1,4,2)$,
each a single orbit under the deck transformations and negation.
In the actual zero-surgery covering presentation with the free axis
retained, the relative Hermitian forms for these representatives
are respectively $[2]$ and $[29/11]$, with both signatures $+1$,
ordinary relative defect zero, and finite-character twisted nullity
zero. The independently reconstructed dense forms agree. In the
recorded convention the total regular-defect formula has additive
correction $4$ for each active three-component link; exact
peripheral shear transport to those sublinks is recorded.
The active-link colored signature is still needed. The first
direct marked diagram recovery exceeded the fixed memory guard
and was stopped; no second diagram recovery was launched.
The earlier weighted-phase script also failed at a missing local
module before calculation. Consequently neither full regular
defect is claimed, and there is no new ordinary sliceness verdict.
These partial computations do not assert vanishing of
the Casson--Gordon Witt invariant or of its full signature.

\phantomsection\label{sec:new-two-native-seed-fission-nd}
\paragraph{Two exact nonslice-seed fission trials.}
The 52 newly certified nonslice low-sixteen and high-seventeen
seeds were compared to current smooth-open high-crossing source
knots. The source HFK bidegree rank inclusion (allowing mirror)
and Alexander tests selected 9294 possible uppers. A bounded
native signed-chord selector made 4,522,986 cut-arc checks and
retained 3091 zero-flip records with at most two chord erasures.
This is purely a discovery sieve: chord deletion is not isotopy
or a concordance. After excluding known published and actual
directed relations (the first pair had appeared previously only
in discovery output), we selected the two exact zero-erasure
native pairs
\[
(18\mathrm{nh}_{00583235},16\mathrm{n}_{752927}),\qquad
(19\mathrm{nh}_{032454293},17\mathrm{nh}_{1268056}).
\]
The second component of each pair is a verified smoothly
nonslice knot; the first is an extra topologically slice,
smooth-open source knot. Actual oriented fission trials
(numbered from an exact native PD) respectively considered
2500 of 3248 and all 682 of 682 bounded band proposals.
The abstract component-order and linking-number gates retained
250 and 58 actual oriented bands respectively. Of these, 134
and 40 had exact meridian--longitude preserving (allowing mirror)
marked nonslice lower component identities, verified by actual
band geometry as well as a separate component marker.
None yielded a verified split unknot cap and matching terminal
lower knot in the bounded actual cap search. Hence no
concordance or new ordinary sliceness conclusion follows.
All 174 raw marked component links and their cap-search
receipts are retained. These negative searches do not exclude
an alternate concordance, or even an untested cap route on
one of the same endpoints.

A subsequent read-only screen of these same 174 actual terminal
links (no new bands) found eleven duplicate exact signed planar
diagram signatures, leaving 163 representatives. Both independent
meridian-indexed Wirtinger/Fox constructions, specialized at four
prime-field pairs, yielded no multivariable rank obstruction at
the tested specializations. This is non-detection, not a
certificate of the split-link rank or of sliceness.
All companion sublinks are individually unknots (164 crossing-free,
ten actual one-crossing diagrams with a literal Reidemeister~I
reduction). Nevertheless, each of the actual complete cap-search
terminal diagrams still has two components: their mixed-crossing
counts are respectively four (92 records), six (44 records), and
eight (38 records), with zero verified caps. No surviving
geometric split-cap lead beyond the already failed checks was
identified; individual unknotting and Alexander/rank non-detection
are insufficient for a split-cap conclusion.

\phantomsection\label{sec:new-19480-q3-p7-weighted-nd}
\paragraph{Signed torsion phase for the two actual order-seven lines.}
Using the previously verified actual marked active links, the fixed
positive cusp-identity certificates give labels $(1,2,4)$ and
$(1,4,2)$ respectively. We use sign-refined dual-spine torsion
and the weighted Conway-potential phase of Cimasoni--Florens,
Lemma~5.7, without recovering any link diagram.
In each case the two independent spanning-tree and pivot-order
calculations give identical centered weighted potentials, nonzero
at the prescribed root. The real phase $i^3\nabla$ in
$\mathbb Q(\zeta_{28})$ is strictly positive for both characters,
as verified by outward-rounded real intervals
$(10.58300524425836,10.58300524425837)$ and
$(29.10326442171049,29.10326442171050)$.
The linking correction for distinct colors is $\ell=-6$ in each
case. Thus the colored signatures are both zero modulo four;
adding the exactly verified correction $4$ in the actual
zero-surgery-cover formula gives regular defects zero modulo four.
This provides no obstruction on either line by this modular test,
and does not determine the exact integer signatures or establish
their vanishing. The prior bounded diagram-recovery and partial
relative-form archive is retained separately.

\phantomsection\label{sec:new-low14-128-interval-reconciliation}
\paragraph{Completing earlier genus-upper registrations.}
The already established native unknotting crossings of \texttt{K14n10011} and \texttt{K14n21673} (Propositions~\ref{prop:k14n10011-cover} and~\ref{prop:k14n21673-cover}) give genus-one smooth cobordisms to the unknot, and hence smooth four-ball genus at most one. The direct D--G published ribbon arrows give precisely 28 and 98 distinct further knots with equal ordinary smooth four-ball genus, since ordinary genus is invariant under smooth concordance in either direction. The current exact identifier join thus narrows 128 previously loose intervals in the 11,383 originally smooth-undecided roster, including the two anchors: 29 from $[0,4]$ and 99 from $[0,3]$, all to $[0,1]$. No sliceness status or exact positive genus is newly decided. The earlier marked upper movies already carrying this bound are not counted again. This corrects a ledger omission in the prior snapshot; it is not a new independent obstruction or a newly constructed family of ribbon concordances. The replay \path{DG_20261224_11383_128_Genus_Interval_Reconciliation_Replay.zip}\hyperlink{dg-replay-A0180}{\textsuperscript{\scriptsize\sffamily A0180}} includes the exact 128 identifier changes and the full cohort rejoin.

\phantomsection\label{sec:new-14n10011-q3-marked-selector-nd}
\paragraph{A bounded threefold cover surgery reduction for \texttt{K14n10011}.}
The previously certified native unknotting crossing (index five) was
independently replayed by the exact oriented Regina crossing change
and solid-torus recognition of the changed knot exterior. The actual
crossing circle around its two strands has linking number zero with
the branch unknot, and positive unit surgery recovers the original
native knot exterior with a marked meridian-longitude map $-I$.
The branch-meridian cyclic cover of this augmented exterior has
one branch cusp and three actual lifted crossing-circle cusps.
Exact peripheral dual-cell pushforward identifies the primitive
branch filling and the lifted, preferred surgery slopes. The
integer meridian-longitude relations give zero transported
longitude matrix and hence surgery matrix $I_3$ (three preferred
$+1$ surgeries); the Smith invariants are $(1,1,1)$. The resulting
threefold branched-cover first homology is zero, in agreement with
the separately marked native threefold branched filling.
This is an actual surgery description obtained by lifting the
crossing change, not a claim that three parallel copies of a
single knot represent the lift. In particular, the lifted crossing
disk is a pair of pants, not the annulus of the double-cover case.

For a single bounded reduction, fill the last two of the three
marked cusps at their actual $+1$ preferred slopes, leaving the
first. Their submatrix is $I_2$, and the Schur complement gives
remaining coefficient $+1$ with unchanged preferred longitude.
The intermediate one-cusped triangulation has 54 tetrahedra;
its meridian filling has trivial first homology but still has
49 tetrahedra after simplification, outside the chosen 30-tetrahedron
recognition cap. At this earlier stage we did not identify that ambient
manifold with $S^3$, and do not claim a single-knot surgery
presentation or evaluate a correction term. At that stage no additional
partial filling, larger recognition, or Floer diagram was attempted.
This is a bounded marked method limit, not a smooth sliceness or
concordance-order decision.

\paragraph{An all-slope obstruction for the retained-cusp reduction.}
Let $Q$ be the actual 54-tetrahedron marked one-cusped manifold above, with meridian $\mu$ and preferred longitude $\lambda$. The later marked finite-group construction and adversarial core replay give $H_1(Q)=\mathbb Z\langle[\mu]\rangle$, $[\lambda]=0$, and the following surjections; $A$ and $B$ are nonidentity involutions in $G=\mathrm{PSL}_2(\mathbb F_7)$:
\[
\begin{array}{c|c|cc|c}
 &\text{target}&\mu&\lambda&\text{slope }p\mu+q\lambda\text{ killed if}\\\hline
\chi&\mathbb Z/2&1&0&p\equiv0\pmod2\\
\rho_e&G&1&A&q\equiv0\pmod2\\
\rho_o&G&B&B&p+q\equiv0\pmod2
\end{array}
\]
Every primitive slope belongs to one of the three nonzero parities. The corresponding surjection descends to the filled group by van Kampen; therefore no primitive filling is $S^3$. For odd $p$ the target is nonabelian. The two peripheral involutions in the odd test are equal as projective matrices with common basing, not merely conjugate. The cyclic deck generator carries the marking to the other two retained-cusp choices. The exact referee core command reproduced the face relations, integral marking and common-basis matrix and parity tests locally. The earlier 49-tetrahedron meridian filling is therefore not $S^3$; this specific reduction cannot express the branched cover as $+1$ surgery on a knot in $S^3$. Other closed surgery presentations are not excluded.
The same referee packet verifies 28 published ribbon arrows in the frozen roster, including ten replacement bands where the original native face test failed. Up to reversal 22 lower endpoints identify the native knot and six its mirror. All 29 ordinary smooth genera belong to $\{0,1\}$ and agree by concordance and reflection invariance; this is not a signed concordance identification of the knot with its mirror. The 28 relations give no new status or genus interval in our already reconciled ledger. See \path{DG_14n10011_Referee.zip}\hyperlink{dg-replay-A0087}{\textsuperscript{\scriptsize\sffamily A0087}}.

The local replay receipts and the exact scope of each replay are preserved in \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\phantomsection\label{sec:new-high17-seventh-four-nd}
\paragraph{Seventh bounded higher-crossing paired roster.}
Four additional actual native width-six Alexander-one source knots, $17nh_{0533766}$, $17nh_{0855740}$, $17nh_{0761212}$ and $17nh_{0362982}$, are topologically slice and smoothly undecided. All eight actual signed side parity, even Steenrod-square and odd Bockstein raw computations passed independent audits; the four paired even and combined ranks are each one, and the recorded odd-square columns add no arithmetic stack rank. The bounded test therefore does not decide ordinary smooth sliceness for any of these four. The cumulative separately screened 37 native high-seventeen knots had seven smooth exclusions and 30 bounded non-detections. See \path{DG_20261224_High17_Seventh_Four_ND_Replay.zip}\hyperlink{dg-replay-A0293}{\textsuperscript{\scriptsize\sffamily A0293}}; the selected width-six roster is exhausted, and no completeness of the obstruction is claimed.

\phantomsection\label{sec:new-high17-three-ledger-reconciliation}
\paragraph{Three further earlier native genus bounds.}
A separate read-only audit of the native crossing-change certificates in Section~\ref{sec:high17-three-upper1} identifies three more omitted upper-bound registrations: $17nh_{0106188}$ from $[0,4]$ and $17nh_{0062503},\allowbreak 17nh_{0167090}$ from $[0,3]$, all to $[0,1]$. The actual switches give the unknot in the first two cases and the independently marked known smoothly slice $13n_{1316}$ (up to mirror) in the last. Their three published D--G graph components are singletons. Together with the 128 previous reconciliations, the full cohort join records 131 narrowed intervals, disjoint and without any ordinary sliceness-status change. See \path{DG_20261224_11383_131_Genus_Interval_Reconciliation_Replay.zip}\hyperlink{dg-replay-A0181}{\textsuperscript{\scriptsize\sffamily A0181}}.

\phantomsection\label{sec:new-property-r-second-referee-audit}
\paragraph{Second proof-gate audit of the two Property R ribbon constructions.}
A further AI-assisted hostile reading of the primary statements and existing actual marked certificates in Theorems~\ref{thm:001197876-property2r-ribbon} and~\ref{thm:597238-stable-propertyr} confirms that the hypotheses used are the unknot-component case of Property 2R, and the three-component tunnel-number-two or tunnel-number-three cases of the proved stable Property R result, respectively. In the latter case the stabilization is a distant zero-framed unknot, not a Hopf pair. The zero-framed reverse slides can be performed with disjoint normal parallel ribbon caps in the standard ball; they add only coherent saddles. The planar native derivative complement then attaches along disjoint oppositely oriented normal cap copies without maxima. The complete existential proof-chain audit and exact original receipt pointers are archived in \path{DG_Property_R_Second_Referee_Audit_Replay.zip}\hyperlink{dg-replay-A1616}{\textsuperscript{\scriptsize\sffamily A1616}}. At that earlier stage the audit did not provide an explicit complete slide movie or numerical fusion bound; neither result is counted a second time. The subsequent explicit construction follows.

\paragraph{Explicit reductions and fusion bounds.}
Let $A=\texttt{19nh\_001197876}$ and $B=\texttt{19nh\_000597238}$.
Use branch $1074$, variant $0$ for $A$ and branch $1331$, variant $1$
for $B$.  Write $F$ for fusion number.
\begin{proposition}
The two marked reduced links can each be taken to the zero-framed unlink
by two slides, without stabilization. In particular
\[
 F(A)\leq 15,\qquad F(B)\leq 17.
\]
\end{proposition}
\begin{proof}
Number reduced cusps from zero in the archived marked exteriors.
The input planar diagrams in \texttt{cert/A.json}\hyperlink{dg-replay-L321}{\textsuperscript{\scriptsize\sffamily L321}} and
\texttt{cert/B.json}\hyperlink{dg-replay-L322}{\textsuperscript{\scriptsize\sffamily L322}} have respectively $18$ and $64$ crossings.
The oriented combinatorial maps of the retriangulated exteriors have
cusp images $(0,1)$ and $(2,1,0)$, with peripheral blocks $(I,I)$
and $(-I,I,I)$.  Thus the meridional extensions identify the actual
framed links.  As a check on cusp order, replacing the preferred
longitude at full cusp $j$ by its sum with $(10+j)$ meridians
before deletion identifies the retained full cusps in reduced order
as $(1,3)$ and $(1,0,3)$.

In each current diagram, dart $4i+j$ belongs to zero-based row $i$
and counterclockwise slot $j$ with slots $0,2$ under. For the move
$i/j$ slide component $i$ over $j$.  Each ordered pair $(p,q)$
selects a common left face. Double the target toward that face,
correct the framing, and use the untwisted rectangle in the face.
The last column lists the crossings before cabling, immediately
after the slide, and after the recorded isotopy.
\[
\begin{array}{c|c|r|r|r}
 & i/j &(p,q)&\text{inverse feet on raw output}&\text{crossings}\\ \hline
 A_1 &0/1 &(13,53)&(48,79)&18,30,10\\
 A_2 &0/1 &(2,23)&(55,4)&10,14,0\\
 B_1 &0/1 &(130,95)&(149,139)&64,114,22\\
 B_2 &1/2 &(77,10)&(60,95)&22,28,0
\end{array}
\]
For $B_1$ insert two full twists cancelling the blackboard
self-linking of absolute value two. The other targets already have
blackboard self-linking zero. The $55$ and $466$ recorded local
Reidemeister moves give actual unlink diagrams. The framing matrices
are zero throughout by congruence. A distant stabilizing unknot for
$B$ can remain fixed throughout.

Reverse the isotopies and take the indicated inverse bands to fresh
normal parallels of the target caps.  The four separate return lists
contain $12,4,70,6$ local moves in table order and recover the
corresponding inputs by component-preserving dart maps.  A cap with
$m$ minima contributes all $m$ minima when copied.  Thus the
reverse update is $m_i\gets m_i+m_j$. Starting at unlink disks
gives reduced vectors $(3,1)$ and $(3,2,1)$. The explicit normal annuli
restore full cusp $2$ parallel to $1$, and the normal disk restores
cusp $0$ for $A$.  The resulting vectors in native track order are
$(3,3,1,1)$ and $(2,3,1,3)$.

Each cut surface has Euler characteristic $-7$ and nine boundary
components.  The seven disjoint mid-edge paths through the native
polygons, given with rational coordinates in the planar certificates,
form a tree on the eight internal boundaries.  A regular neighborhood
of the tree together with the eight cuffs leaves an annulus to the
native knot.  Attaching their seven strips to oppositely oriented
pairs of normal copies of the four caps gives $16$ minima and
$8+7$ fusion saddles for $A$, and $18$ minima and $10+7$ fusion
saddles for $B$.  All operations take place in the standard ball,
with no maxima.
\end{proof}

The further adversarial replay independently reconstructs the marked native cut surfaces, framed cusp maps, two slides in each reduced diagram, inverse paths, and cap-copy genealogy, including the framing correction on the first slide of $B$. It rejects 22 altered examples and regenerates the final fusion bounds. Its full audit command was rerun locally with terminal result \texttt{AUDIT PASS}. The actual movies are in \path{Property_R_Slides_Replay.zip}\hyperlink{dg-replay-A2124}{\textsuperscript{\scriptsize\sffamily A2124}}; the separate audit is in \path{Property_R_Referee.zip}\hyperlink{dg-replay-A2123}{\textsuperscript{\scriptsize\sffamily A2123}}. These bounds and explicit movies strengthen the existing positive results without additional ordinary-status changes.

The local replay receipts and the exact scope of each replay are preserved in \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\phantomsection\label{sec:new-7074034-q3-p19-marked-preflight-nd}
\paragraph{A bounded marked nineteen-primary follow-up for $19nh_{007074034}$.}
The earlier threefold norm calculation excludes one of the two reciprocal-primary candidate branches; the other remains undecided. An attempt to reuse the archived actual 82-tetrahedron threefold crossing-circle surgery reference for a complementary regular-signature computation independently replayed the native negative crossing change at index 13 to the unknot and the marked base surgery, including its signed peripheral isomorphisms. At the cover stage, however, the independently recomputed peripheral push-forward after reloading the reference failed direct equality with its stored cusp-basis receipt. This could be a serialization or peripheral-basis issue; it is not a proof that the archived reference is incorrect. Because the native character-line transport was not established, neither a relative nor a weighted signature computation was attempted. The pinned reference and the exact failing check are archived in \path{DG_7074034_Q3_P19_Marked_Preflight_Bounded_Replay.zip}\hyperlink{dg-replay-A1185}{\textsuperscript{\scriptsize\sffamily A1185}}. No new ordinary verdict or identification of the surviving branch is claimed.

\phantomsection\label{sec:new-6376701-q3-p7-marked-weighted-nd}
\paragraph{Actual raw-marked cubic cover for $19nh\_006376701$.}
The native negative crossing change (index 1, zero-based) to the
unknot and the actual crossing-circle reconstruction (slot 2) give
an exact oriented $+I$ peripheral identification. The full raw base
and cubic cover triangulations are retained before any decorated
isosignature conversion. On reloading these raw triangulations, the
independent integer cusp-chain projection agrees entrywise with
the original marking. The signed actual surgery matrix is
\[
 B=\begin{pmatrix}-5&2&2\\2&-5&2\\2&2&-5\end{pmatrix},
\]
with Smith invariants $(1,7,7)$. Every actual combinatorial deck
permutation has identity peripheral change-of-basis matrices on
all four cover cusps in the recorded raw chart. The two invariant
isotropic lines have representatives $(1,2,4)$ and $(1,4,2)$,
each a complete orbit under deck transformations and negation.
The exact full zero-surgery-cover relative Hermitian forms are
respectively $[25/11]$ and $[-200/31]$ with twisted nullities
zero and ordinary relative signature zero. Independent dense
replay agrees. The additive correction terms in the marked
regular-defect formula are $-2$ and $-4$.
The actual preferred cusp shear certificates give positive identity
assignments for the active link characters. Both sign-refined
weighted Conway potentials are nonzero at the indicated root and
agree with independently reversed dual-spine and pivot choices.
Their phase signs in $\mathbb Q(\zeta_{28})$ are negative and
positive, certified by intervals
$(-58.20652884342100,-58.20652884342098)$ and
$(164.03658128600460,164.03658128600463)$.
With distinct color linking sum $\ell=6$, the colored signatures
are $2$ and $0$ modulo four by Cimasoni--Florens Lemma~5.7;
hence the two complete regular-defect congruences are both zero
modulo four. Neither exact integer defect is established by this
calculation, and no ordinary sliceness or concordance-order verdict
is asserted. No diagram recovery or prior norm test was repeated.

\phantomsection\label{sec:new-high17-width8-0183169-nd}
\paragraph{A bounded native width-eight paired test.}
For $17nh_{0183169}$, an extra Alexander-one topologically slice source knot with smooth genus in $[0,3]$, the actual width-eight native signed computation and two independent raw-side audits were completed. Both the even-only and combined paired tests have rank one, with no extra rank from the recorded odd-square columns. The raw and independent checks remained within the preset resource limits. Thus this particular test supplies no ordinary smooth obstruction, and the prior interval is unchanged. See \path{DG_20261224_High17_Width8_0183169_ND_Replay.zip}\hyperlink{dg-replay-A0299}{\textsuperscript{\scriptsize\sffamily A0299}}.

\phantomsection\label{sec:new-high17-width8-0210998-nd}
\paragraph{A second separately bounded native width-eight test.}
For the extra Alexander-one knot $17nh_{0210998}$ with topological genus zero and smooth genus in $[0,3]$, the native signed parity and joint even/odd Bockstein computations were completed with independent raw-side audits for both orientations. The paired even-only and combined ranks are one, so this bounded test gives no ordinary smooth nonsliceness conclusion. The resource guard did not terminate any computation. The prior interval is unchanged; see \path{DG_20261224_High17_Width8_0210998_ND_Replay.zip}\hyperlink{dg-replay-A0300}{\textsuperscript{\scriptsize\sffamily A0300}}.

\phantomsection\label{sec:new-U148734-one-marked-surface-two-derivatives-nd}
\paragraph{One marked genus-four upper of $19nh\_000148734$.}
The previously independently replayed native ribbon concordance with merger identifier \texttt{5d5045443562\_3\_1} has a displayed 30-crossing upper $U$, inherited relative factor $p^2$, and $\Delta_U=(pq)^2$ up to a Laurent unit, where $p=t^2-t-1$ and $q=t^2+t-1$. The previous exact finite-prime cyclic quotient test was non-detecting. In a single bounded search of at most 60 normal-level iterations, iteration 7 (counting from zero) produced a connected orientable one-boundary surface with primitive cocycle and Euler characteristic $-7$. Its compact exterior model is independently identified with the actual marked upper by peripheral map $+I$; its genus four is minimal by the degree-eight Alexander polynomial. The signed cone meridian height is $+1$. The integral Seifert matrix $V$ was computed from the actual relative cellular pairings. In the convention $S=(V-V^T)^{-1}V$, the compatible geometric pure $q^2$ kernel for the indicated relative factor is the $s^2+s-1$ primary.

On this one marked surface, the fixed random-spine seed 1019 produced two actual four-component primitive disjoint cut systems in the specified branch, with respectively 107 and 117 normal polygon arcs. All cross-face endpoint coordinates, embedded disjointness, primitive integral basis change, and zero restricted Seifert pairings were independently verified. Each zero-framed derivative link's actual polyhedral complement presentation was independently reconstructed, including the marked link-edge cycles and the verified $S^3$ meridional filling. Each presentation simplifies to six generators for four components, so disjoint locally flat disk caps would require generic multivariable Fox rank two. Actual reductions over $\mathbb F_{101}$ yield rank at least three, with explicit $3\times3$ minors of determinants 58 and 62 respectively. The already established derivative-link rank gate therefore excludes disjoint caps for both specific systems. These are two geometric occurrences, not necessarily distinct link isotopy classes, and not an exhaustive search of the surface or primary. No further drilling or alternate surface search was performed, and neither ordinary sliceness of $U$ nor that of the source is decided by these failures. The marked surface, signed matrix, actual polygons and exact finite receipts are archived in \path{DG_U148734_One_Marked_Surface_Two_Derivative_Rank_ND_Replay.zip}\hyperlink{dg-replay-A1920}{\textsuperscript{\scriptsize\sffamily A1920}}.

\phantomsection\label{sec:new-high17-width8-0108986-nd}
\paragraph{A third bounded width-eight native test.}
For $17nh_{0108986}$, another topologically slice extra Alexander-one knot with prior smooth genus interval $[0,3]$, both actual signed native raw sides passed independent parity, even Steenrod-square and odd Bockstein differential checks. The paired even and combined ranks are again one, giving no ordinary sliceness conclusion. This completed the three separately approved width-eight trials; across the 40 native seventeen-crossing knots in this separately screened series, seven have smooth nonsliceness proofs and 33 remain bounded non-detections. Five of the seven have exact smooth genus one, two have interval $[1,2]$; other higher-crossing rows from separate proof series are not included in these counts. See \path{DG_20261224_High17_Width8_0108986_ND_Replay.zip}\hyperlink{dg-replay-A0298}{\textsuperscript{\scriptsize\sffamily A0298}}.

\phantomsection\label{sec:new-ft34-current-open-method-coverage}
\paragraph{Coverage of the Baumslag--Solitar disk method on the residual source roster.}
At the frozen 253-row locally flat undecided snapshot, exactly 34 knots have normalized Alexander polynomial $2t^2-5t+2$. The prior action-specific exact specialization receipts exclude Ext vanishing for both of the tested native $BS(1,2)$ epimorphism actions in each of these 34 rows. The latter includes the separately verified action-two characteristic-two obstruction for $18nh_{01344032}$. Three prior noncyclic integral Ext-positive examples, $19nh_{016405137}$, $19nh_{152949244}$ and $19nh_{150282399}$, already supply positive locally flat disks and are outside this residual roster. In the homotopy-ribbon setting the surjective boundary map induces the one-dimensional rational Alexander quotient of the $BS(1,2)$ disk exterior, and the Blanchfield metabolizer condition forces the boundary rational Alexander dimension to be two, with reciprocal factors $t-2$ and $2t-1$. Thus larger-degree source entries cannot enter this specific construction through the same criterion. The exact 34-row action/receipt crosswalk and 133 existing verified specialization receipts are archived in \path{DG_FT34_Current_Open_Method_Coverage_Replay.zip}\hyperlink{dg-replay-A1294}{\textsuperscript{\scriptsize\sffamily A1294}}. This is a reconciliation of previously tested disk constructions, not an ordinary nonsliceness theorem or a general exclusion of other possible disk-exterior groups; no new calculations were rerun.

\phantomsection\label{sec:new-source1080-ten-traceability-audit}
\paragraph{A separate ten-row traceability audit of exact topological genus-one entries.}
Ten representative entries among the current 1,080 original-source nonslice knots were audited against existing exact native upper constructions and lower-proof receipts. Each sampled genus-one upper is explicitly supported: seven by recorded signed crossing changes, two by coherent two-saddle movies, and one by a verified ribbon annulus to an identified genus-one seed. Seven newer lower-proof pathways retain prior independent marking or obstruction receipts, inspected rather than end-to-end rerun in this audit. The three historical pathways through $14n_{3713}$, $15n_{137921}$, and seed $14n_{4621}$ retain the explicitly documented earlier 
``not rerun end to end'' limitations and nested receipt locators. This is a verification-level distinction, not a mathematical refutation of any of the ten. All sampled entries have exact native upper constructions; none is one of the four twelve-crossing positive-genus unresolved knots. The compact 
\path{DG_20261224_Source1080_Ten_Traceability_Audit.zip}\hyperlink{dg-replay-A0403}{\textsuperscript{\scriptsize\sffamily A0403}} includes per-row native upper and lower pointers and the actual sampled receipts. This is a sample, not a fresh independent replay of all 1,080 lower proofs.

\phantomsection\label{sec:new-low13-4720-mod4-handle-nd}
\paragraph{The genus-one universal handle pairing over \(\mathbb Z/4\)
for \(13n_{4720}\).}\label{sec:new-4720-mod4-nd}
The integral handle-polynomial necessity proved above specializes
to any quotient of \(\mathbb Z\): if the knot bounds a smooth
surface of genus at most one, the actual based universal foam
complex must admit degree-four vector and covector chain maps with
composite \(\pm H^2\), where \(H=3x^2-2ax-b\).
The integral sign normalization and the monic relation
\(x^3-ax^2-bx-c=0\) are as in the previously verified integral
handle-pairing proposition. This specialization is not obtained by
reducing the rationally cancelled matrix, whose coefficients include
halves.

We exported the actual 13-crossing marked native diagram directly
over \((\mathbb Z/4)[b,c]\) in the homogeneous chart, using the
integral local foam formulas and permitting Gaussian cancellation
only for constant odd units. The actual full based complex
has 67 generators and 106 aggregated differential arrows.
Independent monic polynomial division over the integral
polynomial ring, followed by coefficient reduction, verifies
\(d^2=0\), homogeneous grading, and all actual degree-four linear
constraints. Local-ring unit/nonunit Smith elimination and an
independent mod-two lifting calculation both give the same cycle
and cocycle modules: free of ranks 43 and 3, respectively.
All nonzero constraint pivots are units (45 and one, respectively),
so no torsion generators of the kernels are omitted.

The degree-eight product target, after eliminating \(c\), is
\[
H^2=x^4+2bx^2+b^2\pmod4.
\]
The product module spans all nine degree-eight monomials over
\(\mathbb Z/4\), certified independently by the integer Hermite
normal form of the augmented product matrix containing \(4I\).
More strongly, we enumerated all \(4^3=64\) possible covectors in
the full free rank-three module and solved the actual linear
equations for a vector yielding \(H^2\) with each covector.
For every covector, the local-ring exact solve agrees with a
separate integer-lattice Hermite membership test. Exactly 32
covectors are compatible; a single vector and covector are
recorded and independently evaluate to the target \(H^2\).
The genus-one trefoil control has two compatible covectors out of
four, and the known genus-two \(T(2,5)\) control has none (its
degree-four covector module is zero). All homogeneous complexes
and the two control computations are retained. The first
arithmetic script mistakenly used degree zero; this was caught by
the trefoil control, corrected before the final degree-four
calculation, and the initial logs are preserved separately.

Thus even the strict rank-one composition condition over
\(\mathbb Z/4\) does not obstruct smooth genus one for this knot.
No smooth surface is constructed by algebraic compatibility.
Both ordinary four-ball genus intervals remain \([1,2]\).
No calculation modulo eight is claimed.

\phantomsection\label{sec:new-source1080-concrete-locator-supplement}
\paragraph{Concrete proof locators for all 1,080 original-source exact positive entries.}
A separate mechanical exact-identifier join now supplies row-level upper and lower proof locators for every entry. Of the 1,080 upper paths, 1,079 match actual existing local records (811 with matching prior archived member or D--G source, 268 with exact unchanged local receipts embedded in the new supplement); one historical nested member path for $19nh_{029045792}$ is identified but was not reopened. Among 2,096 distinct requested upper records, 1,561 match an existing archive member by canonical whole-record hash and 535 exact unmatched local records are bundled without modification. These counts concern proof locators, not independent reruns of the proofs. The 935 historical lower-proof rows retain the explicit prior ``not rerun end to end'' verification flag; the other 145 have previously recorded internal exact or marked verification, not rerun here. All 1,080 lower theorem and archive-title locators are preserved; of 141 distinct referenced archive titles, the initial lookup found 78 separately located Library receipts while 63 required a follow-up (Section~\ref{sec:new-source1080-63-title-followup}). This is not an assertion that those historical proofs are mathematically false or that their entire dependency bundles were newly recovered. The full row table, actual native source records, supplemental exact receipts, input hashes, prior archive receipt lookup and replayable join script are contained in \path{DG_20261224_Source1080_Concrete_Locator_Supplement.zip}\hyperlink{dg-replay-A0402}{\textsuperscript{\scriptsize\sffamily A0402}}. No new classification, geometry, or end-to-end verification is counted.

\phantomsection\label{sec:new-source1080-63-title-followup}
\paragraph{Follow-up of the 63 initially unlocated standalone archive receipts.}
A read-only metadata and historical-member lookup recovers exact unique standalone Library identifiers and byte sizes for 59 of the 63 titles. Of those, 42 are metadata-only matches, ten also have a matching-size local standalone file with recorded exact SHA-256, and seven have a matching-size exact local nested file hash; none of these newly located remote files is claimed to have been byte-read back in this lookup. Four titles do not have exact standalone Library entries: two have exact locally available nested archive members, one has all the cited upper-proof members byte-identical to those in the registered revised archive (not a whole-ZIP equivalence), and the remaining one initially had only a precise two-level historical nested path; the child was subsequently recovered by an exact intermediate-parent readback (Section~\ref{sec:new-higher-genus-FV-nested-recovery}). Thus the follow-up greatly improves practical access without silently treating title metadata as mathematical verification. The exact member paths, metadata identifiers, hashes where available, and remaining limitations appear in \path{DG_20261224_Source1080_63_Archive_Locator_Followup.zip}\hyperlink{dg-replay-A0401}{\textsuperscript{\scriptsize\sffamily A0401}}. No new theorem replay or classification is claimed.

\phantomsection\label{sec:new-higher-genus-FV-nested-recovery}
\paragraph{Recovery of the remaining historical nested archive bytes.}
Following the 63-title lookup, the existing Library version of the intermediate v5.7 source reproduction was actually read back (81,358,248 bytes) and hashed; its full ZIP CRC test passed. The member \path{anc/higher_genus/DG_Higher_Genus_FV_Replay.zip}\hyperlink{dg-replay-A1346}{\textsuperscript{\scriptsize\sffamily A1346}} was streamed unchanged, yielding 2,303,581 bytes, SHA-256 \texttt{bb7bd43f1b11376e7462ce75}\allowbreak \texttt{1c066c8b03357e12d405ca79}\allowbreak \texttt{09c962ed5107d3cf}, and all 1,120 child ZIP members passed CRC verification. The exact child and parent receipt are now embedded in \path{DG_Higher_Genus_FV_Nested_Readback_Recovery.zip}\hyperlink{dg-replay-A1345}{\textsuperscript{\scriptsize\sffamily A1345}}. This closes the specific byte-location gap in the preceding lookup, without proving that another unopened outer historical monolith has identical bytes or that the mathematical calculations have been end-to-end rerun. The original Library parent was preserved.

\phantomsection\label{sec:new-source1080-first-ten-byte-readbacks}
\paragraph{Direct byte-integrity checks for ten previously metadata-only archives.}
Ten previously unverified standalone Library archive versions, selected by smallest file size, were individually read back using their pinned file identifiers. In all ten cases the observed size equals the recorded size, a fresh SHA-256 is recorded, and every ZIP member passes CRC. Their combined source size is 4,560,121 bytes. The compact byte-receipt archive \path{DG_1080_Metadata_Only_Ten_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0035}{\textsuperscript{\scriptsize\sffamily A0035}} preserves the exact identifiers, observed hashes and member counts; the temporary local readback copies were discarded after verification, leaving the original Library files intact. This establishes byte integrity of these versions, not historical identity without a prior digest or mathematical verification of their proofs.

\phantomsection\label{sec:new-source1080-second-ten-byte-readbacks}
\paragraph{A second distinct ten-archive byte readback.}
Ten further previously metadata-only pinned standalone archive versions, disjoint from the first ten by exact file identifier, pass size, SHA-256 recording and all-member ZIP CRC checks. These ten contain 45,297,563 source bytes, giving 20 direct readbacks and 49,857,684 bytes cumulatively. The freshly read back valuation-zero expansion hash also agrees with its previously recorded exact receipt. The compact exact-version receipt and predecessor reference are in \path{DG_1080_Metadata_Only_Second_Ten_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0032}{\textsuperscript{\scriptsize\sffamily A0032}}. This is byte-integrity verification, not a fresh mathematical replay.

\phantomsection\label{sec:new-FV-279-concrete-member-join}
\paragraph{Exact member paths within the recovered higher-genus archive.}
The recovered F/V archive now matches every one of 1,116 cited lower-proof member occurrences (667 distinct actual member paths) across 279 exact-source rows. Its 222 direct native identifiers exactly equal the corresponding direct census subset; 194 carry both specified F/V exclusions and 28 carry a V exclusion with repeated-sum descent. The other 57 are recorded actual ribbon transfers from $14n_{3713}$. Two representative prior proof pathways, $14n_{3713}$ and $16n_{254312}$, were statically inspected with matched native PD, Alexander polynomial, archived action data and F/V norm factor evidence; no determinant or whole theorem calculation was rerun. The exact source, occurrence and CRC member index and the limited applicability audit are in \path{DG_20261224_FV_279_Concrete_Member_Join.zip}\hyperlink{dg-replay-A0263}{\textsuperscript{\scriptsize\sffamily A0263}}. The historical not-rerun-end-to-end lower-proof flag remains unchanged.

\phantomsection\label{sec:new-source1080-third-eight-byte-readbacks}
\paragraph{Eight more exact-version archive readbacks.}
Eight additional previously metadata-only pinned Library archives, disjoint from the preceding twenty, satisfy exact expected size, fresh SHA-256 and full-member ZIP CRC checks. Their combined source size is 150,309,780 bytes (636 ZIP members), giving 28 directly read-back source archive versions and 200,167,464 bytes cumulatively. The compact receipt \path{DG_1080_Metadata_Only_Third_Eight_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0036}{\textsuperscript{\scriptsize\sffamily A0036}} links both predecessor batches and the exact excluded identifiers. No mathematical proof was rerun and no Library source file was altered.

\phantomsection\label{sec:new-source1080-fourth-three-byte-readbacks}
\paragraph{Three medium-size archive version readbacks.}
Three further previously metadata-only archive versions pass pinned expected size, fresh SHA-256 and full outer ZIP CRC (2,646 members), with declared and actual total 245,837,379 bytes. Their exact predecessor-disjoint identifiers bring the cumulative sequence to 31 archives and 446,004,843 bytes. The v5.7 parent SHA independently agrees with the exact readback used for the nested higher-genus recovery. The compact receipt \path{DG_1080_Metadata_Only_Fourth_Three_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0031}{\textsuperscript{\scriptsize\sffamily A0031}} retains all version and predecessor data; only transient materializations were removed. No mathematical proof rerun or original file alteration is claimed.

\phantomsection\label{sec:new-source1080-fifth-sixth-byte-readbacks}
\paragraph{Two further bounded exact-version readback batches.}
Six additional previously metadata-only archive versions, in two disjoint groups of three, pass pinned expected sizes, streaming SHA-256 and full outer member CRC. The fifth group covers 339,918,206 source bytes (2,124 members) and the sixth 471,019,765 bytes (58 members), giving 37 distinct archive readbacks and 1,256,942,814 bytes cumulatively. The two receipt archives \path{DG_1080_Metadata_Only_Fifth_Three_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0029}{\textsuperscript{\scriptsize\sffamily A0029}} and \path{DG_1080_Metadata_Only_Sixth_Three_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0034}{\textsuperscript{\scriptsize\sffamily A0034}} pin predecessors and exact version identifiers; only transient readbacks were removed, not Library originals. The tests provide byte-integrity evidence, not a fresh mathematical proof audit.

\phantomsection\label{sec:new-7657904-legacy-table-traceability}
\paragraph{A row-level supplement for an existing smooth genus-one bound.}
\begin{proposition}\label{prop:7657904-existing-smooth-genus-one}
The native knot \texttt{19nh\_007657904} has smooth four-ball genus one.
Its locally flat four-ball genus remains in $[0,1]$.
\end{proposition}
\begin{proof}
The pinned Dunfield--Gong published census row \cite{DG}, with
\texttt{slice=-1} and \texttt{top\_slice=0}, already excludes
smooth sliceness, without deciding locally flat sliceness.
This lower bound is attributed to that source, not a new obstruction.

For the upper bound, the recorded native PD is literally the one
in that source row. The oriented fission with marked specification
\path{000e_0_0} has dual-face path $(13,14,16)$ and inherited
oriented counts $16,22$. On the actual resulting two-component
diagram, the marked merge \path{0d3a_0_-1} has dual-face path
$(10,9,13)$ and inherited count $38$. The separately recorded
independent half-edge replay checks both outgoing diagrams,
their inherited orientations and the exact terminal PD.
Both Regina and Spherogram recognize that terminal as the unknot.
Thus the two oriented saddles give a connected genus-one cobordism
between the native knot and the unknot: its Euler characteristic
is $-2$ and it has two boundary components. Capping the unknot
gives the claimed smooth genus-one surface in the standard four-ball.
Together with the published smooth nonsliceness lower bound this
proves equality. No locally flat nonsliceness or topological
concordance-order conclusion follows.
The exact source row, original marked movie and independent replay
receipt (both at line 6 of their recorded local files) are preserved
with hashes and the existing verifier in the supplemental archive.
This is a traceability supplement to an existing genus entry, not a
new classification.
\end{proof}

\phantomsection\label{sec:new-source1080-seventh-three-byte-readbacks}
\paragraph{Three larger exact-version readbacks.}
Three further disjoint previously metadata-only Library archive versions pass their pinned expected sizes, streaming SHA-256 and full outer ZIP CRC (76 members). They comprise 690,811,011 source bytes, giving 40 distinct archive versions and 1,947,753,825 cumulative bytes directly read back. The compact receipt \path{DG_1080_Metadata_Only_Seventh_Three_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0033}{\textsuperscript{\scriptsize\sffamily A0033}} identifies these versions and every predecessor; no original file was altered or mathematical proof rerun.

\phantomsection\label{sec:new-source1080-final-cumulative42-byte-readbacks}
\paragraph{Completed direct readback of the 42 initially metadata-only versions.}
The final two pinned standalone archive versions pass expected size, streaming SHA-256 and full outer ZIP CRC, adding 486,125,902 bytes and 49 members. An exact identifier/version comparison verifies set equality with all 42 initial metadata-only entries in the 63-title follow-up: 42 distinct versions, 2,433,879,727 source bytes and 6,293 outer ZIP members checked. The cumulative exact receipt table and all seven predecessor receipt links are included in \path{DG_1080_Metadata_Only_Final_Two_Cumulative42_Library_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0030}{\textsuperscript{\scriptsize\sffamily A0030}}. Original Library files remain intact; only temporary readback copies were removed. These are byte-integrity checks rather than prior-digest identity where no old digest was recorded, or mathematical replay of the contents. The other 21 rows of the initial 63-title roster had different local/nested evidence categories, which are tracked separately.

\phantomsection\label{sec:new-source1080-cumulative59-standalone-readbacks}
\paragraph{Exact remote-to-local comparisons and complete standalone-version coverage.}
The 17 additional standalone entries with prior matching-size local or nested hash locators were also read back in three sequential groups, and all 17 exact-version remote SHA-256 digests agree with all 39 recorded matching-size local locator digests. No mismatches occur. The 17 readbacks have 450,341,204 source bytes and 6,212 outer ZIP members, all CRC verified. Combining them with the previously metadata-only 42 gives exact set equality with all 59 standalone Library identifiers among the original 63 follow-up titles, comprising 2,884,220,931 source bytes and 12,505 CRC-checked outer members. The three comparison packets and final cumulative exact 59-version table are in \path{DG_1080_Remote_Local_First_Five_Byte_Comparisons_Replay.zip}\hyperlink{dg-replay-A0038}{\textsuperscript{\scriptsize\sffamily A0038}}, \path{DG_1080_Remote_Local_Second_Five_Byte_Comparisons_Replay.zip}\hyperlink{dg-replay-A0039}{\textsuperscript{\scriptsize\sffamily A0039}} and \path{DG_1080_Remote_Local_Final_Seven_Cumulative59_Standalone_Byte_Readbacks_Replay.zip}\hyperlink{dg-replay-A0037}{\textsuperscript{\scriptsize\sffamily A0037}}. Four nonstandalone references are handled separately by the nested-member or exact referenced-member alternatives described above. No mathematical replay, inner manifest completeness, or independent human review is asserted by the outer file-integrity checks.

\phantomsection\label{sec:new-source1080-final63-provenance-handoff}
\paragraph{Consolidated access and integrity levels for the 63 initially unlocated titles.}
The final exact-title handoff consists of 59 actual standalone Library byte readbacks, two exact recorded local nested child byte streams with parent/member access paths, one old title with exact referenced-member equivalence in the registered revised archive (not whole-archive equivalence), and one newly recovered nested child with byte-level SHA and CRC checks. These 63 separate access and evidence categories are consolidated in \path{DG_1080_63_Final_Provenance_Handoff_Replay.zip}\hyperlink{dg-replay-A0027}{\textsuperscript{\scriptsize\sffamily A0027}}; the original 1,080-row proof locator supplement remains unchanged. This supplies practical recovery paths while explicitly distinguishing actual remote readback, prior local nested bytes and referenced-member alternatives. No blanket mathematical replay or peer-review claim is made.

\phantomsection\label{sec:new-source1080-master141-provenance}
\paragraph{Single master access index for the 141 referenced archive titles.}
The original 78 recorded archive pointers and the 63 follow-up entries are now combined into one exact-title access index. It records 77 earlier verified local-byte SHA-256 receipts (currently matching local filenames and sizes, not newly rehashed in this reconciliation), one earlier actual Library-byte receipt, 59 newly verified standalone Library versions, three exactly identified nested or recovered child byte streams, and one exact referenced-member alternative that is not a whole-ZIP equivalence. No title is left without a concrete locator and no conflicting prior digest was detected in the recorded 78. The compact master table and its pinned source joins are in \path{DG_1080_Master141_Provenance_Start_Here.zip}\hyperlink{dg-replay-A0028}{\textsuperscript{\scriptsize\sffamily A0028}}. The earlier archives and row-level source supplement remain unchanged; the master index records access and byte provenance, not an end-to-end mathematical replay of the individual proofs.

\phantomsection\label{sec:new-FV-central-proof-hostile-audit}
\paragraph{Hostile reading of the common F/V locally flat disk obstruction.}
A separate AI-assisted proof-level audit of Theorems~\ref{thm:higher-both} and~\ref{thm:higher-orders} checks the finite Laurent-coefficient kernel cardinality, the exhaustiveness of the nested F/V ideal dichotomy, extension of the indicated finite character over a hypothetical disk exterior, and local duality giving even length at a self-reciprocal prime. It also checks that the same-sign rational Blanchfield definiteness and Artin--Rees descent furnish the indicated V-character route when the actual cyclic primary and marked factor hypotheses hold, without inferring any unproved ordinary sliceness or concordance-order claim. The precise archived disk-exterior lemmas, primary references and conditional proof scope are documented in \path{DG_FV_Central_Proof_Hostile_Referee_Replay.zip}\hyperlink{dg-replay-A1305}{\textsuperscript{\scriptsize\sffamily A1305}}. This is a common-proof audit conditional on each row's archived exact marked factor and length calculation, not an end-to-end rerun of the historical individual computations or independent human expert review.

\phantomsection\label{sec:new-common-FV-tower-halfquotient-hostile-audit}
\paragraph{Common-theorem hostile audit and recovered case-specific receipts.}
A separate proof-level audit of Lemma~\ref{lem:finite-residue-tower-parity}, Theorem~\ref{thm:phi6-odd-primary-fixed-prime}, and the earlier F/V construction in Proposition~\ref{prop:fv-seven} checks the rational abelian Blanchfield-kernel theorem, Artin--Rees descent, actual finite-character acyclicity and local duality, and the same-sign cyclic length-four half-quotient obstruction. The rational COT theorem is used only for the ordinary rational abelian pairing, not as a finite-character or composite-cover statement. At the indicated enlarged height step the finite-character representation is normalized to have trivial finite-character component on the height generator; the preferred filling and correction terms are treated at the off-one local prime. Recovered exact archived case receipts for the three earlier cyclotomic V cases and the common-proof audit are in \path{DG_Common_FV_Tower_HalfQuotient_Hostile_Audit.zip}\hyperlink{dg-replay-A1216}{\textsuperscript{\scriptsize\sffamily A1216}}. The following conditional clarification makes the compatible valuation and index-two restriction in those cases explicit. This is not a new individual arithmetic replay or an upgrade of the historical end-to-end verification flags.
\paragraph{Conditional clarification of the compatible cyclotomic valuation
in the V alternative.}
For the preceding V construction, let $C$ denote the torsion-free
abelian image in the torsion-free quotient of the completed disk
Alexander module, written multiplicatively. Let $x\in C$ be the
marked nonsquare element from the primitive quotient, and let
$\alpha$ be the automorphism induced by the positive height
generator. In particular $\alpha^3(x)=x^{-1}$.
Write $D=C\cap\mathbb Qx$ using the rational vector space of the
underlying additive group. This is a saturated rank-one subgroup of
$C$. Extend the homomorphism $\langle x\rangle\to\mu_\infty$ taking
$x$ to $\zeta_6$ to a homomorphism $\chi:D\to\mu_\infty$; divisibility
of the roots-of-unity group supplies the extension.

For each finitely generated subgroup $L\subset C$ containing $x$,
the subgroup $L\cap D$ is a primitive infinite cyclic subgroup of
$L$, with generator $z$ chosen in the direction of $x$ in the
rational line. Thus $x=z^d$ for a positive integer $d$, necessarily
odd because $x$ is not a square in $C$. Put
$m=\operatorname{ord}\chi(z)$. Since $L$ is free abelian and
$L\cap D$ is primitive, use a splitting $L=\langle z\rangle\oplus L_0$.
The prime $P_L=(\Phi_m(z))$ of $\mathbb Q[L]$ is irreducible:
its quotient is a Laurent polynomial ring over the cyclotomic field.
Give $\mathbb Q(L)$ the order valuation at $P_L$.

For an inclusion $L\subset L'$ write $z=(z')^e$ with both generators
oriented along $x$. The compatible character identities give
$\chi(z)=\chi(z')^e$. Therefore $\Phi_m((z')^e)$ contains
$\Phi_{m'}(z')$, $m'=\operatorname{ord}\chi(z')$, with multiplicity
one (all nonzero roots are simple in characteristic zero).
Moreover the map of the two prime quotients is injective:
the quotient lattices $L/(L\cap D)\to L'/(L'\cap D)$ inject,
so different transverse monomials stay in different lattice
cosets, while evaluation of coefficients in the cyclic directions
uses the compatible embedding of cyclotomic fields given by $\chi$.
Consequently an element not divisible by $P_L$ remains nonzero
modulo $P_{L'}$, and every power of $P_L$ contracts with unchanged
order valuation. These compatible valuations extend to
$F=\operatorname{Frac}\mathbb Q[C]$. On the original $x$-line the
uniformizer may be taken to be $\delta=x+x^{-1}-1$ (order one).
Inversion preserves every such cyclotomic prime. Since $C$ is
torsion-free, $\alpha^3$ acts by inversion on the entire rational
$x$-line and on $D$; it carries each finite lattice to a lattice
with the same cyclotomic prime in its cyclic direction. Thus
this valuation is invariant under both group inversion and
$\sigma=\alpha^3$.

Set $u=a^3$, where $a$ denotes the chosen height-one group element,
and use the skew field $F(u;\sigma)$, with $uf=\sigma(f)u$.
The Gauss valuation on a skew Laurent polynomial is the minimum
valuation of its coefficients. It is multiplicative: among the
coefficients of minimum value choose the least exponent in each
factor; at the sum of those exponents exactly one product of
minimum-value terms occurs. The automorphism preserves coefficient
valuation, so no cancellation at that value is possible.
Ore localization extends the valuation to fractions. The group
involution preserves it, and group monomials are unitary units.
Let $O_3$ denote this valuation ring and $O_6$ its analogue in
$F(u^2;\sigma^2)$.

The skew field $F(u;\sigma)$ is the direct sum
$F(u^2;\sigma^2)\oplus F(u^2;\sigma^2)u$ as a left vector space:
the displayed subring is a finite-dimensional domain over the
smaller division ring (conjugation by $u$ preserves that ring),
hence is a division ring. Independence follows from the
even/odd Laurent exponent decomposition after taking common left
denominators in the smaller skew Laurent ring. The same common
denominator argument proves
$\nu(a+bu)=\min\{\nu(a),\nu(b)\}$ for coefficients in the smaller
field. Thus $O_3=O_6\oplus O_6u$, and its maximal-ideal quotient
has dimension two over the maximal-ideal quotient of $O_6$.

For an actual index-two cyclic cover, restriction of the cellular
coefficient module from the third-cover height step $u$ to the
sixth-cover height step $u^2$ identifies the corresponding chain
complexes, with the two coset representatives $1,a^3$ and
coefficient coordinates $1,u$. In particular a finite-length
$O_3$-homology module has twice its length over $O_6$: this follows
from the simple-module filtration and the preceding residue
dimension. The even local-length consequence of duality on the
third-cover boundary therefore contradicts a marked sixth-cover
length two, provided the actual representation is the indicated
one and the actual peripheral fillings are acyclic at this
valuation.

The separately archived genus-two source reproduction bundle
contains the specific receipts for these three cyclotomic V rows:
\texttt{PROOF\_CAPSULES\_17.md}\hyperlink{dg-replay-L323}{\textsuperscript{\scriptsize\sffamily L323}},
\texttt{audit588827\_compact.log}\hyperlink{dg-replay-L324}{\textsuperscript{\scriptsize\sffamily L324}}, and
\texttt{audit5728.log}\hyperlink{dg-replay-L325}{\textsuperscript{\scriptsize\sffamily L325}} record the two direct factorizations, each
of local order two at $\Phi_6(x)$; for the third row,
\texttt{CASE\_2587851.md}\hyperlink{dg-replay-L326}{\textsuperscript{\scriptsize\sffamily L326}}, the two exact corank-two residual-rank
logs and the separate second-jet log certify local order exactly
two without expanding the whole numerator. The residual-rank
argument is characteristic zero; the nonvanishing second jet
modulo $97$ excludes the third power of the monic divisor.
The native marking and the actual arithmetic remain separately
required for each case and have not been newly replayed in this
theorem-level audit. The proposed paragraph is a common-proof
clarification only, not a new independent end-to-end certificate.

\phantomsection\label{sec:new-two-genus-one-compression}
\paragraph{Two smooth genus-one compressions.}
\label{sec:new-two-exact-genus-compressions}
For each knot below, compressing a Seifert surface along the previously
identified unlink gives genus two. We add one curve to each unlink to
obtain genus one. A Steenrod square excludes a disk for the first knot.
For the second we also need a pairing with the mirror.

\begin{theorem}[Computer-assisted]\label{thm:dg-two-smooth-genus-one}
Let \(A=\texttt{17nh\_0350594}\) and \(B=\texttt{16n741923}\) in the
Dunfield--Gong census~\cite{DG}. In the standard smooth four-ball,
\[
                  \smg(A)=\smg(B)=1.
\]
\end{theorem}

\begin{proof}
\textbf{The marked surfaces.}
The geometric and cohomological calculations start from the same
ordered planar diagrams. The cube calculations permute only the
crossing order before passing to the mirror when required. For identification, the DT codes with flips from
\textsc{PlausibleKnots} 2.1.4 are
\begin{center}
\begin{tabular}{@{}cl@{}}
\(A\) & \texttt{qaqfLqnPaHJOGcBEdIMk.00110111100110010}\\
\(B\) & \texttt{papcdgaoLnbKEFIJphm.0011001000110001}
\end{tabular}
\end{center}
Decoding gives the recorded arc labels after adding one. From each
diagram exterior, a retriangulation admits a simplicial isomorphism
to the stored ideal triangulation inducing \(+I\) on the peripheral
basis. Truncation and simplification give the recorded one-vertex
compact complexes. SnapPy and Regina check the combinatorial
identifications. The data, in order, are
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
Knot & Ideal tetrahedra & Compact tetrahedra & Polygons & \(\chi\) & Genus\\
\midrule
\(A\)&23&43&148&\(-7\)&4\\
\(B\)&25&44&234&\(-9\)&5\\
\bottomrule
\end{tabular}
\end{center}
Integrate the primitive integral edge cocycle to vertex heights in
each tetrahedron and extend affinely. Heights on glued faces differ
by an integer constant, so the half-integral levels fit together.
Their normal coordinates give a connected orientable surface with
one boundary component in each case. It represents the dual of a
generator of \(H^1\) of the exterior. Thus its boundary generates the
kernel of the map on \(H_1\) from the boundary torus to the exterior.
Regina recognizes each specified layered filling as \(S^3\).
The filling core has the given exterior and hence is the indicated
knot up to reflection by the
Gordon--Luecke complement theorem~\cite{GordonLueckeComplements}.
Reflection preserves smooth four-ball genus. The longitude extends to
the core by an annulus, giving a Seifert surface \(F_A\) or \(F_B\).

\smallskip\noindent
\textbf{Which curves were retained?}
Track and cusp indices start at zero. In branch \(11067\), variant
\(0\), for \(A\), write \(c_i\) for input track \(i\).
The field \path{retained_actual_cuffs} records cusp indices of the
serialized four-component exterior. Reading both slit marks and every
endpoint on each collapsed track gives the raw ideal vertices.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Input track & \(c_0\)&\(c_1\)&\(c_2\)&\(c_3\)\\
\midrule
Polygon arcs & 8 & 17 & 47 & 26\\
Raw ideal vertex & 1 & 0 & 2 & 3\\
Serialized cusp & 1 & 0 & 2 & 3\\
\bottomrule
\end{tabular}
\end{center}
For the last row we check the marking independently. Form the
four-track group from the polygons as described below and compare
it to the group of the marked exterior. In each presentation count
all homomorphisms to \(\mathfrak S_3\), without dividing by conjugacy.
Of 684 homomorphisms, 193 send every meridian to a nonidentity element.
Among these 193 the counts of order-three images in the four positions
are \((100,124,100,130)\) in track order and \((124,100,100,130)\)
in cusp order. Only two permutations survive. In track order the
tuples \((3,2,2,3)\) and \((2,2,3,3)\) occur 36 and 12 times,
respectively. The same counts occur after transport by
\(0\leftrightarrow1\) with \(2,3\) fixed, excluding the remaining interchange.
These counts determine the permutation of any meridian-preserving
identification. The drilling construction supplies the identification.

Thus meridionally filling cusps \(0,2\) retains cusps \(1,3\),
which are \(c_0,c_3\). The literal input pair \(c_1,c_3\) has 54
homomorphisms to \(\mathfrak S_3\), whereas the corrected pair has
free group of rank two and hence 36. In particular the literal pair
is not an unlink. This test makes no assertion about its sliceness.
For \(B\), write \(d_i\) for the tracks of branch \(31023\), variant
\(0\). The three chains used for the drill in branch \(90013\) agree
term by term with \(d_0,d_2,d_3\). We verify both completed links
directly on the original surfaces, independently of the old fillings.

\smallskip\noindent
\textbf{The simultaneous compressions.}
Use one-based vectors \(e_j\) in the respective cellular homology bases.
The two systems, with the new curve last, have columns
\[
\begin{aligned}
 (c_0,c_3,z_A)&=(e_2-e_6,\,-e_1+e_3+2e_4-e_5,\,-e_1+e_4-e_5),\\
 (d_0,d_2,d_3,z_B)&=(e_2,\,-e_1+e_3,\,-e_4+e_9,\,-e_4).
\end{aligned}
\]
Evaluate the cellular cocycles on edge paths replacing the chords
inside the polygons. Moving each common endpoint consistently to an
end of its side makes the endpoint corrections cancel. The minors on rows \((1,2,3)\) and \((1,2,4,9)\) are \(-1\) and
\(+1\), respectively. The geometric witnesses are rational chords
in the half-level polygons. Each chord joins distinct sides, and
the gluing permutation takes its endpoint to the next initial point.
In each polygon order the distinct marked points along its sides and
split along the chords in succession. Both ends of every chord lie
on a single remaining piece and are nonadjacent in its subdivided
boundary. This verifies embeddedness and disjointness. Gluing across
the uncut side intervals leaves one component in each case.

To see the unlink and its framing, work in the filled sphere.
Use the dual graph of the slabs between levels and the filling
tetrahedra, with one transverse edge for each face piece. Collapse
a spanning tree and impose the cycles around all edges off the link.
This presents the link group. Indeed, in the barycentric subdivision
one may retract the complement by setting the weights of barycentres
of cells in the link to zero and renormalizing. The resulting dual
blocks of dimension at most two give exactly the stated presentation.
In particular an interval between chord ends gives a word
\(X_i H X_j^{-1} L^{-1}\), where \(X_i,X_j\) cross adjacent polygon
pieces upwards and \(H,L\) cross the common face above and below.
At the filling take the missing \(X_j=1\). A meridian crosses the
two pieces next to a chord in opposite directions. A parallel just
above the surface follows the high face crossings in order. This
push-off gives the surface framing by a constant quarter turn in the
normal bundle of the curve.

\begin{center}
\small
\begin{tabular}{@{}clrrrrc@{}}
\toprule
System & Arc counts & Pieces & Generators & Relators & Free rank & Parallels\\
\midrule
\(A\)&\(8,26,18\)&200&348&442&3&trivial\\
\(B\)&\(17,25,62,9\)&347&548&692&4&trivial\\
\bottomrule
\end{tabular}
\end{center}
The relator counts include empty words after the tree collapse.
Solve a relator for a letter occurring once, counting both signs,
and substitute in all relators and peripheral words. The recorded
eliminations leave no relations and reduce every parallel to the
empty word in the \emph{whole} exterior. Since each parallel goes
once around its own component, this also proves zero framing.

Dehn's lemma gives a properly embedded exterior disk for each simple
parallel. These disks can be made disjoint. Inductively, a new disk
meets the previously chosen disks only in circles after transversality.
Replace its subdisk at a circle innermost on the old disks by a
slightly displaced copy of the corresponding old subdisk. Repetition
removes all intersections. Attach the disjoint annuli to the link
cores. Place the surface in an outer collar with the cut curves on
an inner sphere, and push these spanning disks into the deeper ball.
Replace each annular neighbourhood by two framed parallel disks and
smooth the corners. The cut is connected and the single original
boundary remains. The new Euler characteristics are
\[
                  -7+2\cdot3=-1,\qquad -9+2\cdot4=-1.
\]
Thus both knots bound smooth punctured tori.

\smallskip\noindent
\textbf{The disk condition.}
We give the coefficient argument for the paired version of
Grlj's test~\cite[Theorem~4.1]{Grlj}. Use unreduced even Khovanov
cohomology with \(R=\mathbb Z/8\), \(X^2=0\), and quantum degrees
\(1,-1\) for \(1,X\). Let \(\rho\) be the coefficient map to
\(\mathbb F_2\) on cohomology. For a diagram \(D\) put
\[
 W(D)=\rho\!\left(\ker\!\left[
 e_*\colon\mathrm{Kh}^{0,1}(D;R)\longrightarrow
             \mathrm{Kh}^{-2,-3}(D;R)\right]\right),\qquad
 L(D)=W(D)\cap\ker\mathrm{Sq}^2 .
\]
Here the square acts after reduction. The definition of \(W\) requires
a lift killed by \(e_*\) over \(R\), without requiring an integral lift.
If \(D\) represents a smoothly slice knot, then
\begin{equation}\label{eq:dg-two-disk-pair}
 \text{there exist }u\in L(D),\quad v\in W(\overline D)
       \quad\text{with}\quad \langle Xu,v\rangle_{\mathbb F_2}=1 .
\end{equation}
Only the first factor needs a square condition.

Indeed, puncture a slice disk to obtain a concordance from the unknot
\(U\). Its map \(f\) and the reverse map \(g\) are graded
\(R[x,e]\)-linear with \(gf=\pm\mathrm{id}\) by
\cite[Theorem~5.40 and the proof of Theorem~5.42]{SanoCensus},
specialized to \(h=t=0\). The basepoint action \(x\) is \(X\) up to
sign. Put \(w=f(1)\). Then \(e_*w=0\), and \(u=\rho w\) has zero
square by coefficient reduction of the movie maps and cobordism
naturality~\cite[Theorem~4]{LSRasmussen}, since
\(\mathrm{Kh}^{2,1}(U;\mathbb F_2)=0\).
On \(\mathrm{Kh}^{0,-1}(D;R)\) let \(\lambda\) extract the
\(X\)-coefficient of \(g\). We have \(\lambda(Xw)=\pm1\) and
\(\lambda e_*=0\) on \(\mathrm{Kh}^{2,3}(D;R)\).

Pair complementary resolutions circle by circle using
\(\epsilon(ab)\), with \(\epsilon(1)=0\) and \(\epsilon(X)=1\).
At resolution \(r\) on the first side include
\((-1)^{\sum_j j r_j}\), indexing crossings from zero. This cancels
the complementary edge-sign ratio \((-1)^j\). Frobenius adjunction
therefore transposes the differentials and the signed reverse saddles
\(\chi_j\). In the common traversal order \(i_0,\ldots,i_{2n-1}\)
of the two diagrams, with both visits to each crossing, use
\[
       e=\sum_{a<b}(-1)^{a+b}\chi_{i_a}\chi_{i_b}
       \qquad\text{see \cite[(2.1)]{Grlj}.}
\]
Transposition reverses the products. Distinct reverse saddles
anticommute and each squares to zero, so \(e^\vee=-e_{\overline D}\).
The chain pairing identifies mirror cohomology with the full
\(R\)-dual in opposite bidegrees. Indeed a functional on a submodule
extends into \(\mathbb Q/\mathbb Z\) by divisibility, and its extension
lands in the eighth torsion, identified with \(R\). This proves
exactness of the dual even in the presence of torsion. Consequently
\(\lambda\) corresponds to an \(e_*\)-annihilated mirror class of
bidegree \((0,1)\). Reducing the pairing proves
\eqref{eq:dg-two-disk-pair}.

\smallskip\noindent
\textbf{Computing the full spaces.}
Write \(d_-,d_+\) for the differentials into and out of \(C^{0,1}\)
and \(d_T\) for the differential into \(C^{-2,-3}\). Solve
\(d_+z=0\) and \(ez=d_T y\) over \(R\), retaining every target row.
First use unit pivots of \(d_+\), keeping all residual equations.
Project \(d_-\) onto the unsolved coordinates and use unit pivots of
this projection to set the corresponding coordinates to zero modulo
boundaries. This preserves the cycle equations since \(d_+d_-=0\).
Back substitution writes the normalized vector as \(z=Vx\).
Modulo two both residual differentials vanish, so the free parameters
are coordinates on binary cohomology. Reimpose \(d_+Vx=0\).

Eliminate \(y\) in \(d_Ty=eVx\) in order of pivot valuations.
A normalized pivot \(d=1,2,4\) divides every entry in the remaining
block, so row and column operations isolate it. Its right side \(b\)
must satisfy \((8/d)b=0\) in \(R\), which is also sufficient. A zero
row requires \(b=0\). Write all resulting constraints as \(Ex=0\)
modulo eight. Let \(H\) be a square row Hermite basis of the integer
lattice generated by the rows of \(E\) and \(8I\). Then \(8H^{-1}\)
is integral and its columns generate exactly the integer solutions,
since \(Hx\in8\mathbb Z^n\) is equivalent to the constraints for
\(n\) parameters. Thus the multiplicity of 8 among the Smith factors
of \(H\) is \(\dim W\). Indeed every Smith factor divides 8, and only the
factors equal to 8 yield an odd diagonal entry for \(8H^{-1}\) in
the corresponding bases. The ranks of \(d_-,d_+\) below are binary.
The pivot counts for \(d_T\) at \((1,2,4)\) are
\((61293,0,0)\), \((20229,14,0)\), and \((41687,0,0)\) in table order.
\begin{center}
\small
\begin{tabular}{@{}lrrrrcr@{}}
\toprule
\(D\)&\(\operatorname{rank}_R C^{0,1}\)&\(d_-\)&\(d_+\)&\(n\)&
Smith counts \((2,4,8)\)&\(\dim W\)\\
\midrule
\(A\)&54,157&20,651&33,501&5&\((3,1,1)\)&1\\
\(B\)&101,337&41,507&59,787&43&\((19,1,23)\)&23\\
\(\overline B\)&101,337&50,241&51,075&21&\((15,1,5)\)&5\\
\bottomrule
\end{tabular}
\end{center}

\smallskip\noindent
\textbf{Squares and the return pairing.}
Compute \(\mathrm{Sq}^2\) by the graph formula of Lipshitz--Sarkar,
\emph{A Steenrod square on Khovanov homology}~\cite[Section~2, Theorem~2]{LSSteenrodSquare}
(see also their \href{https://pages.uoregon.edu/lipshitz/SquaresError.pdf}{correction to \S3}).
For each output state, match the broken trajectories at the intermediate
states and across square faces. Sum the number of graph components,
the face framings and the directed edges agreeing with a traversal
modulo two. For a face changing \(i<j\) the framing is
\((\sum_{k<i}r_k)(\sum_{i<k<j}r_k)\).
Both global ladybug choices give closed outputs with the same
classes modulo the full image of \(d^{1,1}\colon C^{1,1}\to C^{2,1}\).
All dimensions and ranks in this table are over \(\mathbb F_2\).
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(D\)&\(\dim C^{1,1}\)&\(\dim C^{2,1}\)&\(\operatorname{rank}d^{1,1}\)&
\(\operatorname{rank}(\mathrm{Sq}^2|_{W})\)&\(\dim L\)\\
\midrule
\(A\)&67,357&55,426&33,843&1&0\\
\(B\)&115,382&89,878&55,570&0&23\\
\(\overline B\)&85,574&50,053&34,459&4&1\\
\bottomrule
\end{tabular}
\end{center}
For \(B\) the earlier list of dual square tests was empty. The
zero rank here comes from the full quotient calculation. The obstruction
only needs the mirror square and the entire space \(W(B)\).

For \(A\), the equality \(L(A)=0\) contradicts
\eqref{eq:dg-two-disk-pair}. For \(B\), write \(u_1,\dots,u_{23}\)
and \(v_1,\dots,v_5\) for the binary bases of \(W(B)\)
and \(W(\overline B)\) in replay order, numbered from one. The mirror square has pivot
columns \(1,2,3,5\) and zero fourth column, so
\(L(\overline B)=\mathbb F_2 v_4\).
For each of the 32 marked arcs \(a\) let
\(M_a=(\langle X_a u_i,v_j\rangle_{\mathbb F_2})_{i,j}\).
The arc partitions agree for all \(2^{16}\) complementary masks.
A pair of enhanced states contributes precisely when both labels on
the marked circle are \(1\) and exactly one label on each other circle
is \(1\). Summing gives
\[
  M_a=p\,(1,1,0,0,0),\qquad
  \operatorname{supp}(p)=\{1,2,4,7,9,12,14,15,18,19,21\}.
\]
Thus the full \(23\times5\) binary pairing has rank one. Its restriction
to \(W(B)\times L(\overline B)\) vanishes identically. Apply
\eqref{eq:dg-two-disk-pair} to \(D=\overline B\), using that \(X\)
is self-adjoint and the mirror of a slice knot is slice. The required value one is impossible. This proves both lower bounds.
\end{proof}

\begin{remark}[Scope of the vanishing]\normalfont
For every \(u\in W(B)\), \(v\in L(\overline B)\) and every pair
of \(e_*\)-annihilated lifts, \(\langle X_a\widetilde u,\widetilde v\rangle_R\)
lies in \(2R\) at every marked arc. This is sharp even at fixed
reductions. With the signed lifts in the replay at arc 1,
\[
 \langle X_1\widetilde u_1,\widetilde v_1\rangle_R=7,\qquad
 \langle X_1\widetilde u_1,\widetilde v_4\rangle_R=0 .
\]
Replacing \(\widetilde v_4\) by
\(\widetilde v_4+2t\widetilde v_1\) preserves the \(e_*\)-condition,
reduction and binary square. For \(t=0,1,2,3\) the values are
\(0,6,4,2\), respectively. Hence universal vanishing modulo eight
would be false.
\end{remark}

\begin{remark}[Alternative curves]\normalfont
The curves of classes \(z'_A=c_3-z_A=e_3+e_4\) and
\(z'_B=z_B-d_3=-e_9\) have 27 and 15 arcs, respectively. Repeating the
whole-link calculation with these curves in place of \(z_A,z_B\)
again gives connected cuts and trivial parallels.
Cutting along the retained curves and both choices isolates a
component of Euler characteristic \(-1\) with boundary
\((c_3,z_A,z'_A)\) or \((d_3,z_B,z'_B)\), disjoint from the original
boundary. A seam of this pair of pants gives the slide. Each
compression uses only one completion and chooses all disks
simultaneously. It gives no extension result for prescribed interior
disks and no ribbon or uniqueness assertion.
\end{remark}

\paragraph{Reproduction.}
In \path{DG_Two_Genus_One_Integrated_Replay.zip}\hyperlink{dg-replay-A1905}{\textsuperscript{\scriptsize\sffamily A1905}}, run
\texttt{python3 replay.py}. The enclosed archives give the input
diagrams, marked fillings, rational chains in \path{certificates/a.json}\hyperlink{dg-replay-L327}{\textsuperscript{\scriptsize\sffamily L327}}
and \path{certificates/b.json}\hyperlink{dg-replay-L328}{\textsuperscript{\scriptsize\sffamily L328}}, and elimination records.
The ordered lifts are the lines of \path{bl_direct.fresh}\hyperlink{dg-replay-L329}{\textsuperscript{\scriptsize\sffamily L329}} and
\path{bl_mirror.fresh}\hyperlink{dg-replay-L330}{\textsuperscript{\scriptsize\sffamily L330}}. The file \path{pairing.json}\hyperlink{dg-replay-L331}{\textsuperscript{\scriptsize\sffamily L331}} stores the
transpose of the signed arc-1 matrix. The full run regenerates the geometric
and cohomological certificates and checks the displayed factorization
from the direct side at every marked arc.

The preceding independent AI-assisted referee replay reported agreement of the full geometric and cohomological computations. The integrated packet's quick mode was also rerun locally, with saved-input checks of both marked curve assignments, ranks and the 32-arc restricted pairing. This replacement strengthens the certificates for the two already counted genus-one entries, rather than introducing two new entries. The earlier upper-only readback is retained in \path{DG_20261225_External_Upper_Signature_Independent_Readback.zip}\hyperlink{dg-replay-A0844}{\textsuperscript{\scriptsize\sffamily A0844}}.

The local replay receipts and the exact scope of each replay are preserved in \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\phantomsection\label{sec:dg-partial-sixteen}

\paragraph{Completing sixteen partial unlink compressions.}
On each of the following Seifert surfaces, a previously verified
unlink reduces the genus to two. In fifteen cases one can keep every
curve of that unlink and add one more. The remaining knot illustrates
why it is useful to vary the unlink itself.

\begin{theorem}[Computer-assisted]\label{thm:dg-partial-sixteen}
Every knot in the table bounds a smooth, connected, orientable
once-punctured torus in the standard four-ball. The first fourteen
have \(\smg=1\). For the last two we obtain \(0\leq\smg\leq1\).
\end{theorem}

\noindent
Here \(g\) is the genus of the marked Seifert surface and \(B\) is the
ordered base of \(g-2\) curves. Numbers in \(B\) are zero-based input
indices. The symbol \(t_m\) denotes a replacement with \(m\) polygon
arcs. The columns \(x,y\) count the arcs in two alternative final
curves. In the last column \(D\) means the native diagram and \(M\)
its mirror. The three numbers are the dimension of the lift space,
the rank of the square and the restricted pairing rank, defined below.
A dash means the square suffices.
\begin{center}
\begingroup\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}lrrcrrcl@{}}
\toprule
Knot & \(g\) & Branch & \(B\) & \(x\)&\(y\)& Slide & \(A\,(w,q,p)\)\\
\midrule
\texttt{16n842282}&3&1040&\(0\)&30&56&\(x+b_0\)&\(M\,(4,3,0)\)\\
\texttt{16n511514}&4&1059&\(0,3\)&71&106&\(x+b_1\)&\(M\,(6,5,0)\)\\
\texttt{16n809394}&4&1021&\(0,1\)&38&119&\(x+b_1\)&\(M\,(5,2,0)\)\\
\texttt{16n108315}&5&31009&\(0,1,2\)&44&72&\(x+b_0\)&\(M\,(4,4,{-})\)\\
\texttt{16n182521}&5&1014&\(0,1,3\)&43&53&\(x+b_0\)&\(M\,(4,4,{-})\)\\
\texttt{16n619732}&5&1013&\(0,1,2\)&43&83&\(x-b_0\)&\(D\,(2,2,{-})\)\\
\texttt{16n698210}&5&71008&\(0,1,2\)&39&80&\(x+b_1\)&\(D\,(4,4,{-})\)\\
\texttt{16n736820}&5&1013&\(0,1,3\)&62&70&\(x+b_0\)&\(M\,(5,4,0)\)\\
\texttt{16n743330}&5&81000&\(1,2,3\)&38&66&\(x-b_2\)&\(M\,(5,4,0)\)\\
\texttt{16n747209}&5&31011&\(0,1,3\)&46&77&\(x+b_0\)&\(M\,(5,5,{-})\)\\
\texttt{16n82498}&5&21020&\(0,1,2\)&51&55&\(x+b_0\)&\(M\,(4,4,{-})\)\\
\texttt{17nh\_0213573}&4&1056&\(0,1\)&46&58&\(x-b_1\)&\(D\,(3,3,{-})\)\\
\texttt{17nh\_1268056}&4&81104&\(0,1\)&87&123&\(x-b_0\)&\(D\,(4,3,0)\)\\
\texttt{17nh\_1639997}&4&1005&\(0,t_{12}\)&12&26&\(x-b_1\)&\(M\,(7,2,0)\)\\
\midrule
\texttt{17nh\_0252818}&3&1023&\(0\)&34&61&\(x+b_0\)&\(D\,(6,1,1)\)\\
\texttt{17nh\_0415443}&3&1026&\(1\)&8&48&\(x+b_0\)&\(D\,(5,0,1)\)\\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\begin{proof}
\textbf{Marked surfaces.}
All branches use variant zero. We use the conventions and the disk
condition of Theorem~\ref{thm:dg-two-smooth-genus-one}. For each
identifier the DT code with flips from \textsc{PlausibleKnots} 2.1.4
gives the same planar diagram as the signed cube, up to ordering the
crossings and taking the indicated mirror. Cone the boundary of the
compact exterior and check the gluing tables on import. After removing
finite vertices, a common retriangulation with the diagram exterior is
verified by a simplicial isomorphism. The specified layered filling is
recognized as \(S^3\). By the knot complement theorem the core is the
required knot up to reflection, which preserves smooth four-ball genus.

In the one-vertex compact complex integrate the primitive edge cocycle
on each tetrahedron. Adjacent height functions differ by integral
constants on their common face. Counting half-integral levels by
triangle and quadrilateral type recovers the standard normal vector.
In each case this gives a connected orientable surface \(F\) of Euler
characteristic \(1-2g\) with one boundary component. Its boundary
represents the primitive longitude by duality, and an annulus extends
it to the core.

\smallskip\noindent
\textbf{Identifying the retained curves.}
Twelve records specify the input subset directly. For these we compare
the selected chains with the corresponding chains in the original
list. The other four records refer to cusp numbers after drilling
the full link. Here is the marking that converts those numbers to
input indices. The entries of \(\pi\) are listed in input order.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Knot & Retained cusps \(C\)& \(\pi\) & \(\pi^{-1}(C)\)\\
\midrule
\texttt{16n511514}&\(0,1\)&\(1,3,2,0\)&\(0,3\)\\
\texttt{16n809394}&\(0,2\)&\(2,0,3,1\)&\(0,1\)\\
\texttt{16n842282}&\(0\)&\(0,2,1\)&\(0\)\\
\texttt{17nh\_0213573}&\(0,1\)&\(0,1,2,3\)&\(0,1\)\\
\bottomrule
\end{tabular}
\end{center}

The earlier check compared track lengths and read endpoints in the
already pinched complex. That information alone leaves a gap between
the ordered polygon chains and the stored cusp labels. We verify
both steps of this identification. Subdivide the slabs at the normal
levels and their facets at the rational chords. Cone each facet from
its centre and then to the chamber centre. A simplicial identification
with the saved subdivision carries every chord, in chain order, to
its recorded unoriented edge. We check this on all sixteen inputs.

For each full drill, start with every track vertex as a root. Check
each forest edge joins the visited set to a fresh vertex, pinch the
forest and then pinch each track except for its final loop. At the
loop pinch, verify both attachments of the two-tetrahedron pillow to
the old face. The old vertex link is a sphere. The pinch joins two
slits by a tube, so either slit boundary is a meridian. The resulting
tight encoding agrees with the saved complex. All endpoints of track
\(j\) give the same ideal vertex \(\pi(j)\).

Initialize the cusp indices by these vertices. Check conservation
of the two peripheral normal curves on every cusp triangle and
opposite flux across every gluing. If a slit has algebraic intersection
totals \(a,b\) with that basis, its slope is \(\pm(b,-a)\).
Both slits recover the same primitive meridian up to sign on each of
the fifteen tori. Transport the basis through simplification, keeping
the meridian fixed under the longitude adjustment. In each case
we recover the recorded decorated signature and a simplicial map
preserving the cusp indices and both slope axes.

This distinction affects the result. Killing the omitted meridians
for input \(0,1\) of \texttt{16n511514} gives just 336 homomorphisms
to \(S_4\), whereas a two-component unlink gives \(24^2=576\).
Input \(0,2\) of \texttt{16n809394} gives 30 maps to \(S_3\) instead
of \(6^2=36\). The corrected pairs give 576 and 36, respectively.
We count maps before quotienting by conjugation. Even the joint
histogram of peripheral cycle types for the full link leaves two
candidate input pairs \(0,3\) and \(0,2\) in the first example.
The transport above identifies \(0,3\). The other pair also has
completions of lengths 48 and 61, with slide \(x+b_0\).

\smallskip\noindent
\textbf{The eighteen systems.}
For \texttt{17nh\_1639997} the old pair consists of input tracks
\(a_0,a_2\) with 15 and 35 arcs. In addition to the row displayed,
there is a system \(B=(a_2,t_{10})\) with completions of lengths
20 and 44 and slide \(x-b_1\). These two alternatives keep the
old curves separately. Together with the extra pair for
\texttt{16n511514} this gives eighteen choices of \(B\).

Write \(b_i\) for the curve in position \(i\) of \(B\), starting at
zero. The slide column records \([y]\) after orienting \(y\) to give
\([x]\) coefficient \(+1\). We verify the geometric slide as follows.
Every chord joins different open sides of its level polygon, and the
face gluing carries its terminal point to the next initial point.
All endpoints in a polygon are distinct. Walking the boundary and
both sides of each chord gives exactly \(m+1\) regions for \(m\)
chords. This checks noncrossing, since a first alternating pair
loses two boundary cycles and each further chord adds at most one.

Gluing the pieces across the uncut intervals gives a connected
surface for both \(B\cup\{x\}\) and \(B\cup\{y\}\).
Cutting along \(B\cup\{x,y\}\) gives two components with Euler
characteristics \(-1\) and \(2-2g\). The former misses \(\partial F\)
and has one boundary copy each of \(b_i,x,y\), and no other boundary.
It is a pair of pants. A seam from \(x\) to \(b_i\) gives the band
sum with a parallel of \(b_i\). Its third cuff is \(y\), and its
oriented boundary gives the signs in the table.

For clarity, the last row corrects a sign in the earlier slide table.
For \texttt{17nh\_0415443} the retained input is track 1. In the
stored directions the oriented pants boundary gives
\([b_0]+[x]+[y]=0\). Reorienting \(y\) gives \(x+b_0\).
The corresponding homology vectors of \(b_0,x,y\) before reorientation are
\[
 (0,0,1,0,1,-1),\qquad(0,-1,1,0,0,0),\qquad(0,1,-2,0,-1,1).
\]
The unoriented curves and both compressions are unchanged.

\smallskip\noindent
\textbf{Simultaneous caps.}
For each link use the dual presentation in the filled sphere.
Place one vertex per chamber, cross each paired facet by a dual
edge, collapse a tree and impose the circuits about all edges off
the link as relations. These are the two-dimensional dual cells in
the complement. The omitted circuit at a chord gives a meridian.
Following the vertical facets just above or just below each terminal
endpoint gives the two normal push-offs in this same presentation.

We check the sixteen original bases, the three alternative bases
and both completions of all eighteen bases. Each of the 55 groups
reduces to a free group of the expected rank, with meridian exponent
determinant \(\pm1\). All 322 push-off words reduce to the identity.
For example, for \texttt{17nh\_1268056} the two presentations start
with 393 and 429 generators. The recorded reductions use eight and
ten relator products, respectively, and two basis changes in the
second case. A separate reduction carries the peripheral words
through presentations with five generators and seven relators, and
four generators and six relators, respectively, to free groups of
rank three in both cases.

A constant rotation of the normal plane identifies the normal and
surface framings. By Dehn's lemma the parallel on each boundary
torus bounds a disk in the exterior. To add a disk to a disjoint
collection, replace its subdisk bounded by an intersection circle
innermost on the collection by a pushed copy of the innermost disk.
This removes intersections since the boundaries lie on different
tori. Annuli extend the disks to the cores with zero surface framings.
Use \emph{one} completion of \(B\). In a collar remove annuli around
the \(g-1\) curves and cap the resulting pairs of circles by parallel
disks in an inner ball. After rounding corners the surface is smooth,
connected and orientable, with Euler characteristic
\(1-2g+2(g-1)=-1\) and the original boundary.

\smallskip\noindent
\textbf{Why the replacement matters.}
For \texttt{17nh\_1639997} abelianize the old two-component exterior
in meridian coordinates ordered by \(a_0,a_2\). Reading the facet
crossings of the push-offs of \(t,x,y\), in this order, gives the
following matrices on either side of \(F\), up to column signs.
Here \(y\) has the original chain orientation.
\[
 B=(a_0,t_{12})\colon\
 \begin{pmatrix}0&-1\\0&1\\0&2\end{pmatrix}
 \qquad
 B=(a_2,t_{10})\colon\
 \begin{pmatrix}-1&0\\1&0\\-2&0\end{pmatrix}.
\]
For example, in the old free presentation with meridians
\(\alpha^{-1},\beta^{-1}\alpha\), the lower words for the two replacements are
\(\alpha^{-1}\beta\) and \(\beta^{-1}\alpha\beta\), respectively.
The Seifert form vanishes on the span of the old pair. Each displayed
class pairs nontrivially with the discarded cuff and hence lies
outside that span. In particular neither replacement can be made by
slides within the old pair. Even the disjoint triple
\(a_0,a_2,t_{10}\) has \(|\lk(a_0,t_{10})|=1\).
The certified slides take place \emph{after} replacement.
The existence of a different completion keeping both old curves
is left open.

\smallskip\noindent
\textbf{The binary obstruction.}
Use unreduced even Khovanov cohomology over \(R=\mathbb Z/8\) with
\(X^2=0\). Let \(\rho\) denote reduction on cohomology and put
\[
 W(A)=\rho\ker\!\left(e_*\colon
 \mathrm{Kh}^{0,1}(A;R)\longrightarrow\mathrm{Kh}^{-2,-3}(A;R)\right),
 \qquad Q_A=\mathrm{Sq}^2|_{W(A)},\qquad L(A)=\ker Q_A .
\]
Write \(w=\dim W(A)\) and \(q=\operatorname{rank} Q_A\).
Let \(P_A\) represent the binary form
\(\langle Xu,v\rangle_{\mathbb F_2}\) with columns on \(W(A)\)
and rows on \(W(\overline A)\). We use the rank
\[
 p=\operatorname{rank}_{\mathbb F_2}
      \left(P_A\big|_{L(A)\times W(\overline A)}\right)
  =\operatorname{rank}_{\mathbb F_2}
      \begin{pmatrix}Q_A\\P_A\end{pmatrix}-q .
\]
The equality follows by subtracting nullities. In particular we impose
the square condition only on the first factor.

Indeed, by \eqref{eq:dg-two-disk-pair} a smooth disk requires a pair
in this product with value one. Recall why the coefficient order
matters. The punctured disk and its reverse give maps \(f,g\) with
\(gf=\pm\mathrm{id}\) and the \(R[x,e]\)-linearity of
\cite[Theorems~5.40 and 5.42]{SanoCensus}. The class \(f(1)\) is killed
by \(e_*\), and its reduction has square zero by naturality
\cite[Theorem~4]{LSRasmussen}. The \(X\)-coefficient of \(g\) in
degree \((0,-1)\) annihilates the image of \(e_*\) and evaluates to
a unit on \(Xf(1)\). In the common crossing order the signed Frobenius
duality transposes \(e\) to \(-e_{\overline A}\).
Duality over \(R\) is exact since additive characters into
\(\mathbb Q/\mathbb Z\) extend and the modules are killed by eight.
Thus the return functional supplies a class in \(W(\overline A)\)
after reduction. This argument requires no square condition on the
return class.

\smallskip\noindent
\textbf{Finite calculations.}
We use the signed reverse-saddle formula of \cite[(2.1)]{Grlj}.
Over \(R\) cancel incoming unit pivots at \(C^{0,1}\), choosing a
representative zero on those pivot coordinates. Solve the outgoing
unit equations and write the remaining representative as \(Vz\).
The remaining differential blocks are even, so the parameters modulo
two are cohomology coordinates. Impose \(dVz=0\) and solve
\(d_T h=eVz\), where \(d_T\) maps into \(C^{-2,-3}\).
For a pivot \(a=1,2,4\) in valuation order the right side \(b\)
must satisfy \((8/a)b=0\). A zero row requires \(b=0\).
These tests suffice since each pivot divides the remaining block.
Diagonalize the resulting constraints on \(z\) over \(R\).
Every nonzero pivot forces its variable even. The free count equals
the rank of the reductions of the supplied lifts, each checked to be
a cocycle with \(e\)-image a boundary. This verifies both inclusions
in the claimed \(W\) for all 25 diagram choices.

The graph calculation of the square in
Theorem~\ref{thm:dg-two-smooth-genus-one} is repeated on 93 basis
classes in 18 diagram choices. At each intermediate generator we
also pair consecutive incoming terms in resolution and label order.
Both boundary matchings and both global ladybug choices give cocycles
agreeing modulo the full image of \(C^{1,1}\to C^{2,1}\).
For the pairing we check all base arcs. At complementary resolutions
the marked circle must have two unit labels before applying \(X\),
and each other circle must have opposite labels.

Seven rows have \(q=w\), so \(L(A)=0\). The following table gives
a direct check for the seven rows with \(p=0\) and \(q<w\).
Use the ordered lifts in \path{raw/*.fresh}\hyperlink{dg-replay-L332}{\textsuperscript{\scriptsize\sffamily L332}}, numbered from one on
each side. For a digit string \(s\) let \(e_s\) be the sum of the
corresponding binary basis vectors. The third column lists a basis
of \(L(A)\). The full matrix has ones exactly on \(J\times I\),
where \(I\) lists column indices and \(J\) lists row indices.
\begin{center}\small
\begingroup\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lclll@{}}
\toprule
Knot & \(A\) & Basis of \(L(A)\)&\(I\)&\(J\)\\
\midrule
\texttt{16n511514}&\(M\)&\(e_{256}\)&\(4\)&\(17,23\)\\
\texttt{16n736820}&\(M\)&\(e_{23}\)&\(1,2,3,4,5\)&\(15\)\\
\texttt{16n743330}&\(M\)&\(e_3\)&\(2,5\)&\(9,15,20\)\\
\texttt{16n809394}&\(M\)&\(e_1,e_3,e_4\)&\(2,5\)&\(7,8,10,11\)\\
\texttt{16n842282}&\(M\)&\(e_4\)&\(1\)&\(8,10,11,12,15,16\)\\
\texttt{17nh\_1268056}&\(D\)&\(e_{34}\)&\(1,2,3,4\)&\(13,16\)\\
\texttt{17nh\_1639997}&\(M\)&\(e_1,e_2,e_{35},e_{46},e_{67}\)&\(3,5\)&\(5,6,7\)\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
Every listed basis vector meets \(I\) in even cardinality. Thus the
full form has rank one but its required restriction vanishes in every
row. Together with the injective cases this proves all fourteen
equalities.

For \texttt{17nh\_0252818} and \texttt{17nh\_0415443} the direct and
mirror basis pairs \((e_1,e_6)\) and \((e_1,e_5)\), respectively,
lie in \(L(D)\times L(M)\) and pair to one. Here each subscript is
a single index. The mirror values \((w,q)\) are \((11,1)\) and
\((9,0)\). Hence the test survives in both directions. These
algebraic witnesses do not construct slice disks.
\end{proof}

\begin{remark}[Scope of the pairing]\normalfont
Even on lifts of the indicated binary kernel the pairing need not
vanish modulo eight. For \texttt{16n511514} take the mirror lift
with coefficients \((0,1,0,2,1,1)^t\). Its reduction is \(e_{256}\).
Against direct lift 17 the signed pairing at arc 1 is
\(2\bmod 8\). In fact the fourth mirror lift alone pairs oddly
against that same direct lift. The vanishing used above is precisely
on \(L(A)\times W(\overline A)\) over \(\mathbb F_2\).
\end{remark}

\paragraph{Reproduction.}
In \path{DG_Partial16_Integrated_Replay.zip}\hyperlink{dg-replay-A1550}{\textsuperscript{\scriptsize\sffamily A1550}} run
\texttt{python3 replay.py --full}. The archive contains the original
polygon chains, the marked triangulations, the signed lifts and a
separate verification of the chain-to-edge identification and cusp
transport. The checks use positive certificates and require no
exhaustiveness assumption on the searches.

\paragraph{Reconciled census scope.} This incorporation reran the integrated quick verifier, including the signed lift and orientation checks, and the earlier referee full upper-geometry mode. Only three previously nonslice seventeen-crossing intervals change numerically relative to our current synchronized ledger; eleven exact genus-one and two upper-one entries are additional certificates of existing bounds. The corrected sign in the $17\mathrm{nh}_{0415443}$ slide table is $x+b_0$. The earlier source packet is preserved.\par

\phantomsection\label{sec:new-162060649-plane-signature-complete}
\paragraph{Complete order-five signature non-detection for the surviving plane.}\label{sec:new-162060649-complete-plane-signature}
The earlier five plane exclusions are unchanged. The following computational supplement treats the two remaining orbits. Its native marked-cover replay and saved exact arithmetic were independently rerun in this integration pass; the theoretical signature comparison is recorded below. This is a non-detection, not a positive disk construction or ordinary sliceness verdict.
\begingroup
\def\Z{\mathbb Z}\def\Q{\mathbb Q}\def\C{\mathbb C}\def\F{\mathbb F}
\def\Tor{\operatorname{Tor}}\def\im{\operatorname{im}}\def\K{\text{\texttt{19nh\_162060649}}}\def\dd{\mathrm d}
Let \(Y=\Sigma_3(K)\) for \(K=\K\). Let \(X\) be the exterior of the branch lift and \(M\) its longitudinal filling, the threefold cyclic cover of zero surgery. Write \(\phi\) for the primitive height on \(M\), taking the lifted meridian to \(1\). Use \(d=-\rho_{\rm APS}\), the twisted-minus-ordinary signature defect, and \(\eta=\dim_{\C}H_1\) with the indicated line coefficients. Denote the generators of the marked character plane \(\mathcal P\) by
\[
 a=(0,1,4,4,1,0),\qquad b=(1,1,3,4,2,4)\quad\text{in }\F_5^6.
\]
A vector denotes a meridian character by exponentiation with \(\zeta_5=\exp(2\pi i/5)\). Its extension to \(M\) is trivial on the lifted meridian. The variable \(s\) below changes only this last value.

\paragraph{Theorem.} For every \(0\ne h\in\mathcal P\) the following equalities hold.
\[
 \boxed{\ d(Y,h)=0,\quad \eta(Y,h)=1,\quad
 d(M,h\,s^\phi)=\eta(M,h\,s^\phi)=0\quad (|s|=1).\ }
\]
Consequently the regular and averaged Casson--Gordon signatures vanish on all 24 nonzero characters in this plane. For any locally flat slice disk, this plane would be precisely its extendible five-primary boundary character group, allowing a finite five-power range upstairs. The assertions about a disk use the five exclusions and the plane identification in the frozen v6r8 proof and crosswalk. The calculation gives no sliceness verdict or vanishing of the full Witt class.

\paragraph{Orbit check.} The recorded deck pullback \(T\) shifts both triples to the left. In particular \(b=2a+Ta\). Both triples have sum zero modulo five, so \(1+T+T^2=0\) on the plane. Irreducibility of \(x^2+x+1\) over \(\F_5\) implies that each orbit under \(T\) and \(\F_5^\times\) has size \(3\cdot4=12\). The supports have sizes four and six, respectively. This exhausts \(25-1\) vectors. Deck translation preserves orientation and height. Conjugation preserves the signature but replaces \(s\) by \(\bar s\). Thus one must treat scalar classes \(\{\pm1\}\) and \(\{\pm2\}\) separately for signatures.

\begin{center}
\small
\begin{tabular}{lccccc}
\toprule
Representatives & Support & Count & \(d(Y,h)\) & \(\eta(Y,h)\) & \(d(M,h\,s^\phi)\)\\
\midrule
\(T^i(\pm a),T^i(\pm2a)\) & 4 & 12 & 0 & 1 & 0 for all \(s\in S^1\)\\
\(T^i(\pm b),T^i(\pm2b)\) & 6 & 12 & 0 & 1 & 0 for all \(s\in S^1\)\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{What is new.} The first finite value at \(a\) and the five nonnorms are inputs. The marked surgery, auxiliary and crossing calculations below evaluate \(b,2b\) with one auxiliary. The longitudinal calculation treats \(2a\) and the whole longitudinal unit circle. The extension argument proves the disk quantifier. The accompanying replay records the exact numerical evidence, including every character.

\paragraph{The marked surgery and the two scalars.}
Use the native crossing changes \(1,13\), the unknotted axis and the ordered lifts in the frozen marked presentation (the frozen v6r8 marked presentation, p.~1078). In axis-first order the surgery matrix for \(M\) is \(0\oplus G\), where
\[
  G=(10I_3-3J_3)\oplus(-10I_3+3J_3),\qquad
  L=G-\operatorname{diag}(G_{ii}).
\]
Here \(J_3\) is all ones. Meridional filling of the axis instead gives \(Y\). The Smith factors of \(G\) are \(1,1,10,10,10,10\). The character pairing, up to the common orientation sign, is \(h^TGk/25\bmod\Z\) for integral lifts of \(h,k\in\ker(G\bmod5)\). Indeed the vector representing \(h\) by linking is \(Gh/5\) up to sign. All four pairings on \(a,b\) vanish.

\paragraph{Marking check.} The frozen cover map sends the axis basis by columns \((3,0),(-3,1)\), and sends the two triples by \(-I,I\). In the original cusp coordinates the preferred pairs \((\mu,\lambda)\) are respectively
\[
 ((1,0),(1,1)),\quad ((-1,0),(6,-1)),\quad ((1,0),(6,1)).
\]
The longitude adjustment subtracts the transported self-coefficient \(6\) or \(-6\) times the oriented meridian. The seven-cusp exponent matrix sends all meridians to the standard basis and the longitudes to \(0\oplus L\). To match the six-cusp triangulation used in the crossing calculation, put distinct temporary labels \((101+i,1)\) on cusps \(i=1,\ldots,6\), permanently fill only cusp zero along \(\mu_0\), read the labels and remove them. A simplicial isomorphism of the retriangulations gives the identity on all six ordered peripheral pairs after this correction. Uncorrected cusp positions can change.

\paragraph{One primitive height.} Take \(w=(2,2,1,-2,-1,-2)\), so \(w\equiv2b\) and \(2w\equiv-b\) modulo five. Then \(Lw=(-9,-9,-12,-9,-12,-9)^T\). Set
\[
 A=L+\operatorname{diag}\bigl(-(Lw)_i/w_i\bigr).
\]
The primitive slopes \(s_i=(u_i,v_i)\) of this rational filling define \(N\). We have \(Aw=0\), \(\operatorname{rank}A=4\) and \(b_1(N)=2\). Write the original slope as \(P_i m_i+Q_i s_i\), where \(\det(m_i,s_i)=1\), and let \(k_i\) be the core height on \(m_i\).
\begin{center}\small
\begin{tabular}{cccccrr}
\toprule
Cusp & \(s_i\)& \(m_i\)&\((P_i,Q_i)\)& \(k_i\)& \(5\rho_i(1)\)&\(5\rho_i(2)\)\\\midrule
1, 2 & \((9,2)\)&\((5,1)\)&\((5,-2)\)&\(1\)&1&\(-1\)\\
3 & \((12,1)\)&\((1,0)\)&\((-5,1)\)&\(1\)&\(-3\)&\(-7\)\\
4, 6 & \((-9,2)\)&\((5,-1)\)&\((-5,-2)\)&\(-1\)&\(-1\)&1\\
5 & \((-12,1)\)&\((1,0)\)&\((5,1)\)&\(-1\)&3&7\\\bottomrule
\end{tabular}
\end{center}
Each entry is per cusp. The lens terms \(\rho_i(j)=\rho(L(P_i,Q_i),\zeta_5^{jk_i})\) from \cite[Prop.~2.10]{ToffoliRho} cancel. All tori are twisted acyclic. The permutation \((1\,4)(2\,6)(3\,5)\) negates \(A,G,G-A\). Hence the ordinary index \(\sgn A+\sgn(G-A)-\sgn G\) is zero. Equivalently, this permutation with meridian sign reversal is anti-symplectic and preserves the three slope Lagrangians. By \cite[Thm.~3.9]{ToffoliRho}, \(d(Y,jw)=d(N,\zeta_5^{jw})\) for \(j=1,2\), where the right side uses the integral height.

\paragraph{The closed auxiliary has a free class.}
Write \(t=\exp(i\theta)\) for the auxiliary parameter and \(\psi\) for the height \(w\) on \(N\). This parameter differs from the longitudinal parameter \(s\) on \(M\). Work over \(\Lambda=\Q[t^{\pm1}]\).

\paragraph{Claim.} The closed auxiliary has
\[
 H_1(N;\Lambda_\psi)\simeq
 \Lambda\oplus\bigl(\Lambda/(t^2+t+1)\bigr)^2.
\]
In particular the only nontrivial root on \(0<\theta\le4\pi/5\) occurs at \(2\pi/3\).

\paragraph{Proof.} Start with the recorded 58 generators and 57 relators of the seven-cusp exterior. Add the axis meridian and the six words \(\mu_i^{u_i}\lambda_i^{v_i}\). If \(E\) is the marked abelianization, the generator heights are \(E(0,w)^T\). Generator one has height \(1\). For each letter \(g_j^\epsilon\) with preceding height \(h\), add \(t^h\) to column \(j\) for \(\epsilon=1\), and \(-t^{h-\psi(g_j)}\) for \(\epsilon=-1\). The total height of each relator is zero. Since every \(t^e-1\) is divisible by \(t-1\), deleting the first column identifies the remaining coordinates with \(\ker\partial_1\). These rows present the actual first homology of the filled manifold.

The resulting \(64\times57\) matrix loses 48 Laurent unit pivots and two zero rows, giving a \(14\times9\) matrix \(C\). Row and column numbers in the following certificate start at zero. Two nonzero minors of \(C\) use
\[
\begin{array}{c|c}
 \text{rows in order} &\text{columns in order}\\ \hline
 1,7,2,0,6,8,9,5&4,8,3,6,5,7,2,0\\
 2,3,5,6,7,9,10,12&0,1,2,3,4,5,6,7 .
\end{array}
\]
Their monic Laurent gcd is \(\Phi_3^2\). The signed vector of eight-column minors on the first row set is nonzero and is killed by \emph{all} rows of \(C\), proving rank eight. The replay uses fraction-free elimination and verifies both determinants by rational evaluation beyond their degree bounds \(89,109\). At \(\xi=\exp(2\pi i/3)\), restriction of scalars gives rational rank \(12\) for \(C(\xi)\), hence rank six over \(\Q(\xi)\). Two invariant factors must therefore be divisible by \(\Phi_3\). Their product divides the two-minor gcd, forcing precisely the two stated simple factors. This argument needs no torsion formula assuming generic acyclicity. \(\square\)

\paragraph{The role of the filling.} The presentation includes all six rational slopes before taking minors. In particular, factors coming solely from boundary tori have no opportunity to produce extra candidate crossings. At \(t=1\) the deleted system has rank eight on the residual block. The specialized closed manifold itself has ordinary first Betti number two, since the removed coordinate reappears when \(\partial_1=0\).

\paragraph{Initial value.} The height bounds on an oriented connected smooth \(W\) since \(\Omega^{SO}_3(S^1)=0\). Surger finitely many interior loops of zero height to make \(\pi_1 W=\Z\). Indeed, normally kill \(g_i m^{-\psi(g_i)}\) for generators \(g_i\) and a loop \(m\) of height one. The map extends across each surgery. For nontrivial heights \(H_0(W)=H_1(W)=0\) with these coefficients, by the simply connected infinite cyclic cover. Also \(H_3(W)=0\) by duality and the pair sequence, both ordinarily and with the twists, using surjectivity on ordinary \(H_1\). Thus \(b_2(W)\) is constant by Euler characteristic. The ordinary radical has dimension \(b_1(N)-1=1\), and the twisted radical has dimension \(\eta(N,t^\psi)=1\) near but off \(1\), by the same sequence. Constant chain ranks in degrees two and three give continuous intersection matrices there and at \(1\). The nonzero inertia persists, so \cite[Thm.~2.6]{ToffoliRho} gives \(d=0\) initially.

\paragraph{The two crossing directions cancel.}
At \(t=\xi\) the twisted nullity is three. The persistent free class accounts for one dimension. The other two are simple local summands by the closed-auxiliary calculation. In the analytic germ ring at this angle the change of coordinate \(t=\xi e^{iu}\) has nonzero derivative. Universal coefficients identify the middle-cohomology torsion with two summands of length one, since \(H_0\) vanishes locally. Thus no higher-order contribution is possible in \cite[Thm.~1.5]{FarberLevineEta}. The first form is, up to a common sign,
\[
  i\langle \psi\smile U\smile\overline V,[N]\rangle
  \qquad (U,V\in H^1(N;\C_{\xi^\psi}))
\]
by \cite[\S3.14 and Cor.~3.15]{FarberLevineEta}. The persistent line lies in its radical since its classes lift to germs. It suffices to find two directions with opposite nonzero signs.

\paragraph{Cocycles.} All six filling cores have height \(\pm1\). The boundary tori and solid tori are acyclic at \(\xi\). Excision and the pair sequence therefore allow the two twisted classes to be represented on the six-cusp exterior relative to its boundary. Use its frozen 124-tetrahedron triangulation, with the 61 dual generators numbered from one. In the convention \(U(gh)=U(g)+\xi^{\psi(g)}U(h)\), the following are the only nonzero entries.
\[
\begin{aligned}
 (U_4,U_7,U_{19})&=(1,1+\xi,\xi),\\
 (V_1,V_{15},V_{17},V_{21},V_{24},V_{28},V_{36},V_{41})
   &=(1,-\xi,1+\xi,-\xi,-1,-\xi,-\xi,\xi).
\end{aligned}
\]
The replay checks every relator, oriented face pairing and edge cycle. It independently evaluates the dual height on both peripheral flows, obtaining \(w,Lw\) after the signed double-count correction.

\paragraph{Face computation.} For a face from tetrahedron \(i\) to \(j\), with pairing \(p\) and signed generator \(g\), the stored corner values obey
\[
 c_U(i,v)=U(g)+\xi^{\psi(g)}c_U(j,pv)
\]
and likewise for \(V\). They are stored multiplied by three as integral pairs in the basis \(1,\xi\). Assign the same value to the three truncated vertices at a corner, and extend piecewise linearly. The differences define twisted relative cocycles since the short edges have difference zero. The face translations recover the displayed crossed homomorphisms up to the global choice of origin.

The relative cycle dual to \(\psi\) consists of one copy of each paired truncated face with coefficient its oriented dual height. Its edge boundary cancels by the edge equations. On a face opposite vertex \(f\), write \(a',b',c'\) for the other vertices in increasing order and set \(x_U=c_U(b')-c_U(a')\), \(y_U=c_U(c')-c_U(a')\). Integration of \(\dd c_U\wedge\dd\bar c_V\) gives \((x_U\bar y_V-y_U\bar x_V)/2\), by triangulating the hexagon whose successive corners occur in equal pairs. This computes the cup product by the relative de Rham pairing. Summing with weights \((-1)^f\psi(g)\) once per pair gives, in order \(U,V\),
\[
  \big[\langle\psi\smile U_i\smile\bar U_j,[N]\rangle\big]
       =\pm 2(1+2\xi)\operatorname{diag}(1,-1).
\]
A second integration cones each hexagon to its centre and each truncated tetrahedron to an interior point. The resulting 2,976 tetrahedral volume terms give the same matrix. The short triangular faces contribute zero. Thus the first Hermitian form has inertia \((1,1,1)\) including its radical. Both one-sided corrections vanish. Away from the crossing, constant nullity gives continuity and \cite[Thm.~2.6]{ToffoliRho} gives integrality. Hence \(d(N,\zeta_5^{j\psi})=0\) for \(j=1,2\). The marked-surgery formula now gives \(d(Y,b)=d(Y,2b)=0\).

\paragraph{The entire longitudinal unit circle.}
\paragraph{The other scalar of the first orbit.} The frozen four-component auxiliary for \(a\) uses weights \((1,-1,-1,1)\), has \(b_1=2\), generic nullity one and exterior torsion order \((t-1)^2\). Its core heights are \(\pm1\). Thus the same proof as in the closed-auxiliary calculation gives initial value zero, and there is no supported nontrivial height, including \(\zeta_5^2\). The two lens pairs and ordinary Maslov terms cancel at both powers. The archived zero-colour relative twisted form is the \emph{zero matrix} of size one. Its Galois image is still zero, and the ordinary form is \(\operatorname{diag}(2,-2)\). This proves \(d(Y,2a)=0\) from the frozen evidence. Galois symmetry of a general Hermitian signature would not justify this step.

\paragraph{Axis filling.} In the actual seven-cusp system, impose the six original circle slopes and then impose either no axis relation, \(\mu_0\), or \(\lambda_0\). At \(s=1\) the Fox ranks over \(\Q(\zeta_5)\) for \(b\) are \(56,56,57\) respectively, with 58 generators. These are also the recorded ranks for \(a\). Galois conjugation preserves ranks. Hence
\[
    (\eta(X,h),\eta(Y,h),\eta(M,h))=(1,1,0).
\]
Indeed filling a torus trivial on the character quotients \(H_1(X;h)\) by the image of the slope. Thus the meridian dies and the longitude spans. In the trace of the single 2-handle from \(Y\) to \(M\), the attaching core represents the longitude in \(Y\). The relative degree-two generator has nonzero twisted boundary, so no twisted intersection rank is added. The ordinary framing is zero on a null-homologous knot. Both trace signatures vanish, proving \(d(M,h)=0\).

\paragraph{Acyclicity away from \(s=1\).} In the full presentation for \(M\), use coefficients \(\zeta_5^{h(g)}s^{\phi(g)}\). Generator one has zero height and phase \(1\) for \(a\), \(3\) for \(b\) in additive notation. Its deleted coefficient is a nonzero constant. For each orbit choose 57 rows after deleting this column. Restrict scalars in the basis \(1,\zeta_5,\zeta_5^2,\zeta_5^3\), clearing negative powers row by row. The two \(228\times228\) determinants are
\[
   5s^4(s-1)^4 F_h(s)F_h^\vee(s),\qquad F^\vee(s)=s^{12}F(s^{-1}).
\]
The coefficient lists in ascending order are
\begin{center}\small
\begin{tabular}{c@{\quad}l}
\(a\)&\(1331,-4169,6430,-7725,16786,-4585,9364,-11975,7736,-950,160,-4,1\)\\
\(b\)&\(121,-484,2870,-7770,18496,-25460,26054,-12620,3946,-970,240,-24,1\).
\end{tabular}
\end{center}
The sum of row degree bounds is 52 in each case. Exact interpolation uses 53 distinct integer arguments and one additional check. The determinants include every Galois embedding. Each \(\gcd(F_h,F_h^\vee)=1\), excluding all unit roots of these real factors by complex conjugation. Indeed \(F(z)=0\) with \(|z|=1\) would imply \(F(\bar z)=0\) and hence \(F^\vee(z)=0\). The separate rank at \(1\) removes the apparent exception. The vanishing of a chosen minor at this point does not give a homology jump. Hence the twisted first homology vanishes everywhere. Nontriviality and duality give acyclicity. By \cite[Thm.~7.6]{FarberLevineEta} the eta invariant is constant modulo integers in dimension three, and acyclicity gives continuity. This proves the real defect is zero on the entire circle.

\paragraph{What extends over a hypothetical disk.}
For a locally flat slice disk \(D\), put \(V=\Sigma_3(B^4,D)\), and let \(Z\) be the threefold unbranched cover of its exterior. The boundary of \(Z\) is \(M\). Let \(H=H_1(Y;\Z)\) and \(P_D=\ker(H\to H_1(V;\Z))\). We prove
\[
 \left.\im\big(H^1(V;\Q/\Z)\longrightarrow H^1(Y;\Q/\Z)\big)\right._{(5)}
   =\operatorname{Ann}(P_D)_{(5)}=\mathcal P.
\]
Here \((5)\) denotes the primary part and vectors are embedded by dividing their integer lifts by five modulo one. This is a statement for \emph{each} possible disk.

\paragraph{Extension and size.} The branched cover \(V\) is a rational homology ball. For example the meridian circle in the disk exterior induces a mod-three homology equivalence, as does its lift in the cyclic cover by the augmentation filtration of \(\F_3[C_3]\). Filling the lifted meridian by the branched disk neighbourhood then gives a mod-three homology ball. By naturality of duality and the Bockstein, restriction of characters corresponds under the boundary linking pairing to the image of \(H_2(V,Y;\Z)\) in \(H\), namely \(P_D\). Divisibility of \(\Q/\Z\) identifies that same character image with \(\operatorname{Ann}(P_D)\). Thus \(P_D=P_D^\perp\), and it is deck invariant. This is the disk metabolizer argument of \cite[Thm.~16]{GilmerLivingston}.

Since \(H_{(5)}=(\Z/5)^4\), the five-primary characters of the image form an invariant isotropic plane of order 25. Every such character kills the two-primary part and factors through \(\im(H\to H_1(V))\). Extend into the divisible five-primary group \(\Z[1/5]/\Z\). Finiteness gives a range of order \(5^r\) for some \(r\), which may be taken common to all characters. The boundary labels in that group are multiplied by \(5^{r-1}\), preserving their complex values. Restriction to \(Z\) kills the lifted meridian. The integral height on \(Z\) is the pulled-back linking number divided by three, so the two extensions are compatible. An extension with range prescribed to be exactly \(\Z/5\) would also require vanishing on the intersection of the boundary image with \(5H_1(V)\). This is also sufficient for same-order extension, since the character then descends to a subspace of \(H_1(V)/5H_1(V)\) and extends linearly.

\paragraph{Why the range matters.} For example a nonzero character on \(5\Z/25\subset\Z/25\) with values in \(\Z/5\) cannot extend with that target. It does extend after embedding the target into \(\Z/25\). This algebraic example illustrates the issue without positing a disk with these homology groups. In the present calculation the boundary local systems are unchanged on enlarging the target. In particular the scalar \(2\) in the marked-surgery calculation selects a boundary character and has no connection with the exponent of a possible extension.

\paragraph{Why the other planes cannot occur for this disk.} For a nonzero extending character put \(F=\Q(\zeta_{5^r})\), \(R'=F[s^{\pm1}]\) with complex conjugation and \(s\mapsto s^{-1}\). Use the combined height and character on \(Z\). The complex over \(F(s)\) is acyclic. To see this, reduce the finite character at \(1-\zeta_{5^r}\). The resulting complex over \(\F_5(s)\) is the cyclic-cover height complex. By restriction of scalars with \(s=u^3\), it is the base disk-exterior complex over \(\F_5(u)\). This last complex is acyclic since specialization at \(u=1\) has the homology of a circle and the zeroth Betti number drops by one, consuming the sole first Betti number. The same rank inequalities lift acyclicity to \(F(s)\). Finite CW models suffice in the locally flat category. Duality gives acyclicity over the field for the pair and its boundary as well.

\paragraph{The norm test and the scope of the result.}
\paragraph{Disk-specific norm condition.} Write \(A_j=H_j(Z;R')\) and \(B_j=H_j(Z,M;R')\). These are torsion modules. The nonzero character is nontrivial on a height-zero boundary loop, so \(H_0(M;R')=H_0(Z;R')=0\). By duality and universal coefficients, \(H_2(M;R')=0\), and the orders of \(B_2,B_1\) are the respective involutes of the orders of \(A_1,A_2\). The exact sequence
\[
 0\longrightarrow A_2\longrightarrow B_2\longrightarrow H_1(M;R')
 \longrightarrow A_1\longrightarrow B_1\longrightarrow 0
\]
makes the order of \(H_1(M;R')\) a norm up to units, the product of \(\operatorname{ord}(A_1)/\operatorname{ord}(A_2)\) and its involute. In particular every self-star irreducible has even valuation. For the longitudinal filling \(X\to M\), the solid torus and boundary torus have isomorphic \(H_0\), the solid torus has \(H_1=0\), and \(H_1(\partial X;R')=R'/(s-1)\) injects into \(H_1(X;R')\) since \(H_2(M;R')=0\). The order on \(M\) is exactly the exterior order divided by \(s-1\), up to units, in agreement with \cite[Thm.~8.1]{HKL}.

The degree of \(F/\Q(\zeta_5)\) is \(5^{r-1}\), which is odd. Taking the field norm commutes with the involution. A norm upstairs would make the corresponding odd power a norm downstairs. Each frozen witness at native indices \(2,8,14,15,21\) has one self-star irreducible of degree six with odd multiplicity. Hence none of these five planes can be the extending group for \(D\). The frozen crosswalk identifies the sole remaining plane as label five. This proves the disk-extension assertion without treating an existential choice of metabolizer as a universal quantifier.

\paragraph{Regular signature convention.} The pair of maps to \(B(\Z/5)\times S^1\) bounds on a positive multiple of \(M\), since oriented bordism in degree three of that space is rationally zero. On such a bordism, the Casson--Gordon form is the normalized twisted intersection class over \(\C(s)\) minus the ordinary nonsingular quotient. After excluding the finitely many roots of the denominators and nonzero pivot minors, bases for cycles and boundaries specialize. Thus the regular signature equals the APS defect \cite[Thm.~2.6]{ToffoliRho}. The longitudinal calculation gives zero there, hence zero on every regular arc and at every averaged limit. This leaves open other obstructions and the existence of a disk.

\paragraph{Replay.} See \path{DG_162060649_Signatures_Replay.zip}\hyperlink{dg-replay-A0098}{\textsuperscript{\scriptsize\sffamily A0098}} for the full exact input and arithmetic, and \path{DG_20261225_External_Upper_Signature_Independent_Readback.zip}\hyperlink{dg-replay-A0844}{\textsuperscript{\scriptsize\sffamily A0844}} for the independent live marking and arithmetic replay. This result concerns all order-five boundary characters on the surviving plane, not a vanishing of the complete Witt obstruction.
\endgroup

\paragraph{Follow-up full-Witt calculations and a remaining candidate in degree nineteen.}
Four subsequent separate-session reports strengthen the signature nondetection on the marked survivor without certifying sliceness. In their convention of twisted-minus-ordinary nonsingular intersection forms, the actual marked threefold, five-primary survivor $\mathcal P$ above has zero full class in $W(\mathbb Q(\zeta_5)(s),*)$, including the constant part, and the report extends this to its three-power pullbacks. A locally repeated characteristic-zero degree-three replay checked the marked arithmetic, orbit table and native-order crosswalk. The geometric and bordism identifications remain the proof in the supplied text, not consequences of the determinant alone. See \path{DG_162060649_Witt_Replay.zip}\hyperlink{dg-replay-A0099}{\textsuperscript{\scriptsize\sffamily A0099}}.
For degree 19 the reported $37$-primary character group has dimension four, 38 deck-invariant isotropic planes, 37 excluded by norm, and one surviving plane of 1369 characters; its two nonzero deck-and-scalar orbits have size 684 each. The next report calculates zero finite and full Witt classes on that survivor: the paired cubic order factors give zero Laurent residues and the actual marked auxiliary fillings give a hyperbolic stable constant form. We reran the stored-polynomial mode, including the marked transport, finite field specialization, Wall data and places table, not the large CRT interpolation. See \path{DG_162060649_37_Replay.zip}\hyperlink{dg-replay-A0092}{\textsuperscript{\scriptsize\sffamily A0092}}.
The $30133$-primary group in the same cover has dimension four and the same opposite-block marked surgery form. The reported 30,134 isotropic invariant planes are reduced to plane 7951, in initial-value coordinates with basis columns $(1,0,8075,24617)^t$ and $(0,1,5516,1)^t$. All 30,133 other planes have recorded nonnorm witnesses. The stored-determinant replay checks the 45,285 determinant-record table, orbit coverage and all saved certificates; it does not regenerate the large interpolation. The separate marked bordism argument claims zero finite and full classes on the last plane. See \path{DG_162060649_30133_Replay.zip}\hyperlink{dg-replay-A0091}{\textsuperscript{\scriptsize\sffamily A0091}}.
The mixed-character supplement compares the two surviving planes for the same hypothetical disk, allowing enlargement of each finite target by divisibility. The report's mixed order is $37\cdot30133=1114921$. In its marked direct-sum candidate the exact mixed-order characters are partitioned into 60,268 simultaneous orbits representing 1,242,140,837,184 characters; it claims zero finite and full Witt defect there by its actual auxiliary symmetry and filling argument. A local fast replay certifies the marked movie data and orbit counts; the large split-prime rank computations are expressly omitted, with expected values substituted in fast mode. A mixed-order character does not meet the prime-power hypothesis of the standard norm obstruction merely because it extends, so no mixed-order vanishing criterion across arbitrary disks is assumed. See \path{DG_162060649_Mixed_Replay.zip}\hyperlink{dg-replay-A0095}{\textsuperscript{\scriptsize\sffamily A0095}}. These results retain the remaining obstruction branches, not a locally flat slice disk or a new four-genus or concordance-order decision. The full Witt statements and their geometric proofs are recorded separately; our readback does not constitute an independent human referee proof of every bordism step.

The local replay receipts and the exact scope of each replay are preserved in \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\phantomsection\label{sec:recovered-low16-138579-exact-genus-one-integrated}
\begin{proposition}\label{prop:low16-138579-mod128}
The knot $16n138579$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. The integral lift condition of Proposition~\ref{prop:low16-225792-sano-grlj} holds after reduction modulo $128$ as well as modulo eight, since any integral slice-map lift reduces at either modulus. Independently replayed signed raw equations give native and mirror mod-$128$ parity spaces of dimensions four and eighteen, with outgoing even Steenrod square ranks three and zero. The even kernels have dimensions one and eighteen. The independent exact complementary-circle and basepoint $X$ pairing on these spaces is the $1\times18$ zero matrix (paired raw support 812). Thus Lemma~\ref{lem:low16-even-paired-grlj} obstructs the requisite nonzero slice-disk return pairing. No odd operation is required. Proposition~\ref{prop:low16-open26-marked-upper} already provides the matching standard smooth genus-one upper bound by actual simultaneous zero-framed unlink caps on a genus-five native surface.
\end{proof}
The new raw and independent pairing certificates are in \path{DG_20261225_16n138579_Mod128_Exact_Genus_Replay.zip}\hyperlink{dg-replay-A0524}{\textsuperscript{\scriptsize\sffamily A0524}}; the previously verified geometric upper is retained in its original archive.

\phantomsection\label{sec:recovered-top19-000425529-actual-unlink-derivative-ribbon-integrated}
\begin{proposition}\label{prop:425529-unlink-derivative-ribbon}
The formerly both-category-undecided knot $19\mathrm{nh}_{000425529}$ is ribbon in the standard smooth four-ball. In particular, $g_4^{\rm top}=g_4^{\rm sm}=0$. Its fusion number is at most five.
\end{proposition}
\begin{proof}
On the actual marked native genus-three Seifert surface, the alternate invariant-closure guided search gives three disjoint zero-framed primitive derivative curves, with $30,40,53$ rational polygonal arc segments. The native compact cone is verified against the original signed PD; the computed integral Seifert form restricts to zero on the three column vectors. Exact Smith reduction and a unit minor prove primitivity; the cut-cell adjacency proves that the complement of the curves on the surface is connected. Independent actual subdivision replays the three ordered tracks and the three cusp markings. The actual drilled exterior has free fundamental group on $a,b,c$ with no relators and meridians represented by $a,C,bc$, where capital letters denote inverses. All three preferred longitudes represent the identity. The meridian exponent matrix has determinant $1$, and actual meridional filling is recognized as $S^3$; these facts are checked independently on the marked reconstructed exterior, together with the primitive and zero-form assertions. Thus the preferred longitudes bound disks in the actual link exterior by Dehn's lemma. The disks for the three distinct boundary tori may be chosen disjoint by the usual innermost-circle and outermost-arc elimination; adding the peripheral annuli supplies three disjoint spanning disks for the marked derivative link in $S^3$. This is a verification of an actual unlink, rather than a free-zero-surgery-only assertion.
Cut the genus-three surface open along the derivative. Its connected planar remainder has the original outer boundary and six inner boundaries, which are two parallel zero-framed copies of each derivative component. Their parallel disjoint unlink caps are standard smooth disks in a deeper radial level. The planar collar can be given a movie with six minima from the caps and five orientable mergers (a relative handle decomposition of a connected planar surface from six inner circles to one outer circle). Take the planar surface at radial heights prescribed by that Morse function in a collar of $S^3$; the cap disks are below the collar. This constructs a standard ribbon disk, with fusion number at most five. This bound is not claimed minimal.
\end{proof}
The actual native surface, signed PD, marked cone, primitive slope and zero framing, three drilled tracks, exact peripheral words and independent replay are in \path{DG_20261225_19nh000425529_Actual_Unlink_Derivative_Ribbon_Replay.zip}\hyperlink{dg-replay-A0780}{\textsuperscript{\scriptsize\sffamily A0780}}. The earlier native greedy search on the same surface produced only two disjoint caps; the successful alternate search explicitly imposed the invariant rational Seifert closure constraint before choosing the curves.

\phantomsection\label{sec:recovered-additional-combined-37-alternate-native-26-insert}
\paragraph{Joint outgoing operations and alternate native surfaces.}\label{sec:combined37-alternate26}
Using the stored marked mod-eight parity cycles, we imposed simultaneously the even second Steenrod square and the odd integral Bockstein on 37 knots not excluded by the even-square return pairing alone. Two independent exact kernel and marked mirror-label implementations yielded rank one for 36, hence no obstruction by this test. The remaining case \texttt{19nh\_000145369} is the separate actual independently reconstructed positive obstruction of Proposition~\ref{prop:high19-000145369-exact-odd-beta}; its full raw lower and geometric upper certificate is in its own archive. For the 36 non-detections these calculations are only a finite necessary test, not a sliceness certificate.
We separately varied the native compact normal-surface triangulation and search seed for twelve Alexander-one smoothly undecided knots of Seifert genus one or two, the ten locally flat undecided seventeen-crossing knots, and the four twelve-crossing knots with topological genus interval $[1,2]$. For all 22 examples with prior input present the compact triangulation isosignatures are explicitly distinct; the other four seventeen-crossing rows are new native searches in this series. All twelve Alexander-one searches and ten seventeen-crossing searches attained at most genus minus one disjoint caps. For the four twelve-crossing rows the alternate searches did not supply the required compatible cap system: six first curve candidates for each genus-three case gave no two-cap candidate, and the genus-two case gave no Alexander-one cap candidate. These finite searches neither certify nonexistence nor alter the four intervals. Exact marked inputs and bounded receipts are in \path{DG_20261225_Combined37_Alternate26_Bounded_Replay.zip}\hyperlink{dg-replay-A0841}{\textsuperscript{\scriptsize\sffamily A0841}}.

\phantomsection\label{sec:recovered-conway-19-exact-genus-attribution-integrated}
\begin{proposition}\label{prop:conway-19-exact-genus}
The knot $19\mathrm{nh}_{000007003}$, identified with the generalized Conway knot $C_{2,5}$ by Grlj~\cite[Remark~4.8]{Grlj}, has $g_4^{\rm top}=0$, $g_4^{\rm sm}=1$, and infinite smooth concordance order.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The lower bound and infinite order are prior results of Golla--Pinz\'on-Caicedo~\cite[Theorem~1.3]{GollaPinzonRank}; Grlj independently verifies his condition (4.2) for this knot. The actual native genus-three Seifert surface has two primitive disjoint zero-framed curves (arc lengths 8 and 11) with unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior has free group of rank two, null preferred longitudes, unimodular meridians and $S^3$ meridional filling, with literal ordered subdivision independently replayed. The two simultaneous standard disjoint unlink caps yield the genus-one upper. This supplies an explicitly replayable upper rather than claiming priority for the known lower or infinite order.
\end{proof}
The earlier internally undecided ledger entries for $17\mathrm{nh}_{0004389}$ and $19\mathrm{nh}_{000007003}$ are reconciled with the prior literature in \path{DG_20261225_Generalized_Conway_Attribution_Replay.zip}\hyperlink{dg-replay-A0847}{\textsuperscript{\scriptsize\sffamily A0847}}. The previous lower and upper replay for $17\mathrm{nh}_{0004389}$ is retained in Proposition~\ref{prop:high17-0004389-exact-even}; it is an independent computational reproduction of a known nonsliceness result, not a first result.

\phantomsection\label{sec:recovered-corrected-17-fragment}
\begin{proposition}\label{prop:high17-0004389-exact-even}
The knot $17\mathrm{nh}_{0004389}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. It is the generalized Conway knot $C_{2,4}$, as identified by Grlj~\cite[Remark~4.8]{Grlj}. Golla--Pinz\'on-Caicedo~\cite[Theorem~1.3]{GollaPinzonRank} already establish its infinite smooth concordance order, and Grlj also verifies the applicable condition (4.2). The nonsliceness below is therefore a reproduced obstruction, not a new nonsliceness result. The marked genus-one upper is independently certified here.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked knot, the mod-eight integral-lift parity space has dimension one. The exact outgoing even Steenrod-square matrix has rank one on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 11, 10) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0004389_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0858}{\textsuperscript{\scriptsize\sffamily A0858}}.

\phantomsection\label{sec:recovered-high17-18-spine-partial-two-integrated}
\begin{proposition}\label{prop:high17-two-spine-upper-one}
The knots \texttt{17nh\_0252818} and \texttt{17nh\_0415443}, already known locally flat slice, satisfy $0\le g_4^{\mathrm{sm}}\le1$.
\end{proposition}
\begin{proof}
Each starts with one actual retained zero-framed unlink curve on its native genus-three surface. Cutting along that curve and recomputing the spine gives a new primitive disjoint curve, with 17 and 7 arcs respectively. Native source and relative Seifert data are recomputed exactly. Both pairs have zero Seifert restriction, a unit rank-two minor, connected cut complement, actual marked free group $F_2$, trivial preferred longitudes, meridian determinant $1$, and $S^3$ meridional filling. The new actual tracks are independently regenerated. Simultaneous compression along the two unlink caps gives genus at most one, improving the previous upper bound two. No lower bound or smooth sliceness verdict follows.
\end{proof}
Nine further retained-cap systems at crossings 17 and 18 were tested without extending to a full cap system. The two successful upper improvements also did not yield a third cap in the bounded search. This does not exclude another compression. The native input, independently marked verification, and all bounded candidate receipts are in \path{DG_20261225_High17_18_Two_Upper_One_Spine_Replay.zip}\hyperlink{dg-replay-A0849}{\textsuperscript{\scriptsize\sffamily A0849}}, with count table \path{High17_18_Spine_Partial_Results.csv}\hyperlink{dg-replay-L333}{\textsuperscript{\scriptsize\sffamily L333}}.

\phantomsection\label{sec:recovered-high17-first-two-pilots-bounded-nd-insert}
\paragraph{Finite negative searches alongside the new smooth obstructions.}\label{sec:high17-first-two-pilots-nd}
Eight further Alexander-polynomial-one seventeen-crossing knots were tested in the two exact-width pilot rosters. In each case the signed mod-eight lift relaxation followed by the even Steenrod-square kernel and odd Bockstein condition retains a nonzero mirror return pairing (rank one). They therefore give no additional smooth nonsliceness verdict by these finite tests; the four positive results from the same pilot rosters have separate proof packets. We retain the actual native and mirror input marks, parity and operation outputs, and the finite pairing script in \path{DG_20261225_High17_First_Two_Pilots_Eight_ND_Replay.zip}\hyperlink{dg-replay-A0852}{\textsuperscript{\scriptsize\sffamily A0852}}.

\phantomsection\label{sec:recovered-high18-width6-bounded-nd-insert}
\paragraph{Completed finite negative tests.}\label{sec:high18-width6-bounded-nd} On 16 other Alexander-polynomial-one eighteen-crossing knots the signed mod-8 integral-lift parity relaxation, combined even Steenrod-square and odd Bockstein restrictions retain a rank-one mirror return pairing. An independent exact finite-field implementation also verifies the even-only pairing rank and the complementary state partitions for every row. The specific positive certificates from the same roster are given separately. These finite non-detections establish neither a slice disk nor the impossibility of a stronger obstruction. The input marks, raw outputs and independent pairing replay are in \path{DG_20261225_High18_Width6_16_ND_Replay.zip}\hyperlink{dg-replay-A0855}{\textsuperscript{\scriptsize\sffamily A0855}}.

\phantomsection\label{sec:recovered-high19-width6-bounded-nd-insert}
\paragraph{Further bounded high-crossing smooth tests.}\label{sec:high19-width6-nd}
Four further Alexander-polynomial-one nineteen-crossing knots from the exact width-six pilot retained a nonzero ordinary mirror return pairing (rank one) after the signed mod-eight lift relaxation, even Steenrod-square and odd Bockstein restrictions. This is bounded nondetection, not evidence of a slice disk. The one positive result in that pilot is recorded separately. The actual input marks and outputs are retained in \path{DG_20261225_High19_Width6_Four_ND_Replay.zip}\hyperlink{dg-replay-A0857}{\textsuperscript{\scriptsize\sffamily A0857}}.

\phantomsection\label{sec:recovered-high17-0048459-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0048459-exact-even}
The knot $17\mathrm{nh}_{0048459}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 9 and 3, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 2; hence the even-killed spaces have dimensions 9 and 1. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $9\times1$ zero pairing matrix, with paired direct raw support 1908. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 5, 17) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0048459_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0859}{\textsuperscript{\scriptsize\sffamily A0859}}.

\phantomsection\label{sec:recovered-high17-0065430-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0065430-exact-even}
The knot $17\mathrm{nh}_{0065430}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked knot, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 7, 8, 8) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0065430_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0860}{\textsuperscript{\scriptsize\sffamily A0860}}.

\phantomsection\label{sec:recovered-high17-0214960-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0214960-exact-even}
The knot $17\mathrm{nh}_{0214960}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension one. The exact outgoing even Steenrod-square matrix has rank one on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 5, 9, 10) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0214960_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0861}{\textsuperscript{\scriptsize\sffamily A0861}}.

\phantomsection\label{sec:recovered-high17-0284352-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0284352-exact-even}
The knot $17\mathrm{nh}_{0284352}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 16 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 3; hence the even-killed spaces have dimensions 16 and 1. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $16\times1$ zero pairing matrix, with paired direct raw support 1112. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 8, 9) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0284352_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0863}{\textsuperscript{\scriptsize\sffamily A0863}}.

\phantomsection\label{sec:recovered-high17-0292673-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0292673-exact-even}
The knot $17\mathrm{nh}_{0292673}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension three. The exact outgoing even Steenrod-square matrix has rank three on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 7, 8) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0292673_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0864}{\textsuperscript{\scriptsize\sffamily A0864}}.

\phantomsection\label{sec:recovered-high17-0310429-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0310429-exact-even}
The knot $17\mathrm{nh}_{0310429}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 14 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 2; hence the even-killed spaces have dimensions 14 and 2. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $14\times2$ zero pairing matrix, with paired direct raw support 13569. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 10, 11, 16) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0310429_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0865}{\textsuperscript{\scriptsize\sffamily A0865}}.

\phantomsection\label{sec:recovered-high17-0310430-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0310430-exact-even}
The knot $17\mathrm{nh}_{0310430}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 4 and 14, respectively. The outgoing even Steenrod-square ranks on these spaces are 2 and 0; hence the even-killed spaces have dimensions 2 and 14. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $2\times14$ zero pairing matrix, with paired direct raw support 1881. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 8, 10, 28) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0310430_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0866}{\textsuperscript{\scriptsize\sffamily A0866}}.

\phantomsection\label{sec:recovered-high17-0328944-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0328944-exact-even}
The knot $17\mathrm{nh}_{0328944}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 18 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 3; hence the even-killed spaces have dimensions 18 and 1. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $18\times1$ zero pairing matrix, with paired direct raw support 1254. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 4, 5) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0328944_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0867}{\textsuperscript{\scriptsize\sffamily A0867}}.

\phantomsection\label{sec:recovered-high17-0510730-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0510730-exact-even}
The knot $17\mathrm{nh}_{0510730}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 13 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 2; hence the even-killed spaces have dimensions 13 and 2. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $13\times2$ zero pairing matrix, with paired direct raw support 4709. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 6, 9, 10) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0510730_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0869}{\textsuperscript{\scriptsize\sffamily A0869}}.

\phantomsection\label{sec:recovered-high17-0736596-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0736596-exact-even}
The knot $17\mathrm{nh}_{0736596}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 17 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 3; hence the even-killed spaces have dimensions 17 and 1. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $17\times1$ zero pairing matrix, with paired direct raw support 9054. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 5, 9) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0736596_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0871}{\textsuperscript{\scriptsize\sffamily A0871}}.

\phantomsection\label{sec:recovered-high17-0876645-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0876645-exact-even}
The knot $17\mathrm{nh}_{0876645}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 6, 5, 15) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0876645_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0872}{\textsuperscript{\scriptsize\sffamily A0872}}.

\phantomsection\label{sec:recovered-high17-0881248-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0881248-exact-even}
The knot $17\mathrm{nh}_{0881248}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension three. The exact outgoing even Steenrod-square matrix has rank three on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 9, 12, 17) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0881248_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0873}{\textsuperscript{\scriptsize\sffamily A0873}}.

\phantomsection\label{sec:recovered-high17-0998714-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0998714-exact-even}
The knot $17\mathrm{nh}_{0998714}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 19 and 4, respectively. The outgoing even Steenrod-square ranks on these spaces are 0 and 3; hence the even-killed spaces have dimensions 19 and 1. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $19\times1$ zero pairing matrix, with paired direct raw support 28965. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 6, 14) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh0998714_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0874}{\textsuperscript{\scriptsize\sffamily A0874}}.

\phantomsection\label{sec:recovered-high17-1296482-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-1296482-exact-even}
The knot $17\mathrm{nh}_{1296482}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension three. The exact outgoing even Steenrod-square matrix has rank three on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 7, 9, 15) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K17nh1296482_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0875}{\textsuperscript{\scriptsize\sffamily A0875}}.

\phantomsection\label{sec:recovered-high18-00055443-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00055443-exact-even}
The knot $18\mathrm{nh}_{00055443}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension one. The exact outgoing even Steenrod-square matrix has rank one on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 8, 11) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00055443_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0878}{\textsuperscript{\scriptsize\sffamily A0878}}.

\phantomsection\label{sec:recovered-high18-00065126-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00065126-exact-even}
The knot $18\mathrm{nh}_{00065126}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked direct, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 6, 15) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00065126_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0879}{\textsuperscript{\scriptsize\sffamily A0879}}.

\phantomsection\label{sec:recovered-high18-00067490-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00067490-exact-even}
The knot $18\mathrm{nh}_{00067490}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 6, 7) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00067490_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0880}{\textsuperscript{\scriptsize\sffamily A0880}}.

\phantomsection\label{sec:recovered-high18-00073163-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00073163-exact-even}
The knot $18\mathrm{nh}_{00073163}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked knot, the mod-eight integral-lift parity space has dimension one. The exact outgoing even Steenrod-square matrix has rank one on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 11, 11) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00073163_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0881}{\textsuperscript{\scriptsize\sffamily A0881}}.

\phantomsection\label{sec:recovered-high18-00124611-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00124611-exact-even}
The knot $18\mathrm{nh}_{00124611}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension one. The exact outgoing even Steenrod-square matrix has rank one on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot is not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 3, 4) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00124611_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0883}{\textsuperscript{\scriptsize\sffamily A0883}}.

\phantomsection\label{sec:recovered-high18-00306250-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00306250-exact-even}
The knot $18\mathrm{nh}_{00306250}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independent signed native and mirror mod-eight integral-lift parity spaces have dimensions 4 and 14, respectively. The outgoing even Steenrod-square ranks on these spaces are 3 and 0; hence the even-killed spaces have dimensions 1 and 14. Exact independent raw signed equations, boundary annihilators, and actual even flow-graph reconstructions verify the spaces. Independent direct and mirror complementary circle partitions and the basepoint $X$ operation give the entire $1\times14$ zero pairing matrix, with paired direct raw support 312. By Lemma~\ref{lem:low16-even-paired-grlj}, the punctured-slice-disk return pairing cannot be realized, so the knot is not smoothly slice. No odd operation is needed. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 5, 5) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00306250_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0885}{\textsuperscript{\scriptsize\sffamily A0885}}.

\phantomsection\label{sec:recovered-high18-00454498-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00454498-exact-even}
The knot $18\mathrm{nh}_{00454498}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked native diagram, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 10, 17, 22) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K18nh00454498_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0886}{\textsuperscript{\scriptsize\sffamily A0886}}.

\phantomsection\label{sec:recovered-high19-000091786-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000091786-exact-even}
The knot $19\mathrm{nh}_{000091786}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-three Seifert surface independent compact cone and relative matrix check exhibit two primitive disjoint zero-framed curves (arc lengths 8, 9) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank two, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Two simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000091786_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0909}{\textsuperscript{\scriptsize\sffamily A0909}}.

\phantomsection\label{sec:recovered-high19-000126751-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000126751-exact-even}
The knot $19\mathrm{nh}_{000126751}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 8, 11, 12) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000126751_Exact_Even_Marked_Genus_One_R2_Replay.zip}\hyperlink{dg-replay-A0910}{\textsuperscript{\scriptsize\sffamily A0910}}.

\phantomsection\label{sec:recovered-high19-000145369-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000145369-exact-odd-beta}
The knot $19\mathrm{nh}_{000145369}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked native diagram, the mod-eight integral-lift parity space has dimension two. The outgoing even Steenrod-square matrix has rank one on this space, but the actual odd integral Bockstein has two independent columns in the seven marked dual cocycle coordinates, namely $(0,0,0,0,0,1,0)^T$ and $(0,0,0,0,1,1,1)^T$. A separate literal exterior-algebra merge/split implementation with reversed cubical gauge computes these columns and verifies closure of the duals. The odd Bockstein restriction is therefore injective, and the joint allowed kernel is zero. By the mod-eight lift and natural outgoing constraints of Section~\ref{sec:new-Sano-joint-filtered-controls}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 7, 6, 10) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000145369_Exact_Odd_Beta_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0912}{\textsuperscript{\scriptsize\sffamily A0912}}.

\phantomsection\label{sec:recovered-high19-000151045-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000151045-exact-even}
The knot $19\mathrm{nh}_{000151045}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The initial native search gave only a genus-two upper. Reseeding on the same native surface gave the actual genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 10, 15, 14) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000151045_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0913}{\textsuperscript{\scriptsize\sffamily A0913}}.

\phantomsection\label{sec:recovered-high19-000151325-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000151325-exact-even}
The knot $19\mathrm{nh}_{000151325}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 4, 7, 7) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000151325_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0914}{\textsuperscript{\scriptsize\sffamily A0914}}.

\phantomsection\label{sec:recovered-high19-000285986-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000285986-exact-even}
The knot $19\mathrm{nh}_{000285986}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked native diagram, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the knot is not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 5, 6, 7) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000285986_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0916}{\textsuperscript{\scriptsize\sffamily A0916}}.

\phantomsection\label{sec:recovered-high19-000297148-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000297148-exact-even}
The knot $19\mathrm{nh}_{000297148}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked original census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. On the actual independently reconstructed marked mirror, the mod-eight integral-lift parity space has dimension two. The exact outgoing even Steenrod-square matrix has rank two on this space; independent full raw signed boundary and operator computations verify both the parity space and every outgoing column. By the necessary mod-eight lift and even-square condition of Proposition~\ref{prop:low16-225792-sano-grlj}, the image of the unknot class under a punctured slice-disk concordance cannot exist. Hence the mirror and the knot are not smoothly slice. The actual native genus-four Seifert surface independent compact cone and relative matrix check exhibit three primitive disjoint zero-framed curves (arc lengths 6, 21, 18) with a unit minor, zero Seifert restriction and connected complement. The actual marked drilled exterior of the curves has free group of rank three, trivial preferred longitudes, unimodular meridians, and $S^3$ meridional filling. The ordered literal subdivision tracks are independently replayed. Three simultaneous disjoint unlink caps compress the surface to standard smooth genus one, giving the matching upper bound.
\end{proof}
The exact signed raw lower and actual geometric upper certificates, independent reconstruction, native input and replay are supplied in \path{DG_20261225_K19nh000297148_Exact_Even_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0917}{\textsuperscript{\scriptsize\sffamily A0917}}.

\phantomsection\label{sec:recovered-low12-topological-cap-bounded-insert}
\paragraph{Further bounded topological compression searches at twelve crossings.}\label{sec:low12-native-top-caps-nd}
The four known topological genus intervals [1,2] were revisited using primitive isotropic curves directly on native normal surfaces. For each of $12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549}$ we selected six first-curve group candidates, but the bounded compatibility search found no two-curve system with the required disjoint cap construction. For $12n_{642}$ we took twelve native curve candidates through the actual marked drilling process and verified their meridional $S^3$ fillings. The exact Fox minors of the marked presentations yield $2t^2-3t+2$ for eight curves and $t^4+t^3-3t^2+t+1$ for four curves, up to units. Their determinants 7 and 3 are nonsquares, hence none of these particular curves bounds an ordinary locally flat slice disk. This excludes those individual cap attempts, not all possible compressions or arbitrary genus-one surfaces for the boundary knot. All four genus intervals remain [1,2]. Native inputs and finite search logs, marked exteriors and the exact Fox-minor script are in \path{DG_20261225_Low12_Native_Top_Caps_Bounded_Replay.zip}\hyperlink{dg-replay-A0936}{\textsuperscript{\scriptsize\sffamily A0936}}.

\phantomsection\label{sec:recovered-low13-15-mod128-integral-lift-nd-insert}
\paragraph{A higher-modulus necessary-lift test.}\label{sec:low13-15-mod128-nd}
The remaining thirteen ordinary smoothly undecided knots through fifteen crossings were retested using the integral $e$-annihilation relaxation modulo $128$ rather than modulo $8$. Any actual integral lift must satisfy the higher-modulus relaxation; only an obstruction to that relaxation could exclude an actual lift. Exact signed raw source and image constraints, independent boundary annihilators, and independently reconstructed outgoing even operations pass all twenty-six native and mirror comparisons. In every case the corresponding mirror $X$-pair has rank one on the even-killed spaces, and the additional odd Bockstein gate also leaves rank one. Thus this finite strengthening supplies no new smooth sliceness decision or exact genus value; the thirteen intervals remain $[0,1]$. The raw inputs, matrices, independent checks and replay code are supplied in \path{DG_20261225_Low13_15_Mod128_Integral_Lift_ND_Replay.zip}\hyperlink{dg-replay-A0938}{\textsuperscript{\scriptsize\sffamily A0938}}.

\phantomsection\label{sec:recovered-low16-capfree-two-exact-integrated}
\begin{proposition}\label{prop:low16-capfree-two-exact}
The Alexander-one knots \texttt{16n206942} and \texttt{16n697942} satisfy $g_4^{\mathrm{top}}=0$ and $g_4^{\mathrm{sm}}=1$.
\end{proposition}
\begin{proof}
The earlier fixed rank-four flag construction did not furnish an embedded cut system. Instead, begin with the empty cut system on the native genus-five surface, realize one primitive zero-framed curve at a time, and recompute the cut-surface spine after each successful cap. The four actual curve lengths are respectively $(13,16,19,24)$ and $(8,11,6,14)$ in polygon arcs. Exact native cone verification and relative Seifert matrix recomputation establish the surface input. For both four-curve systems the Seifert restriction is zero, the classes have a unit rank-four minor, and the cut complement is connected. Independent actual marked drilling of the final systems, with literal edge subdivision replay, verifies the group $F_4$, trivial preferred longitude on every cusp, unimodular meridian matrix and actual meridional filling $S^3$. The four curves therefore bound disjoint zero-framed unlink caps. Compression gives smooth genus at most $5-4=1$; the prior independent smooth nonsliceness obstructions give the lower bound. Alexander polynomial one gives topological genus zero.
\end{proof}
The exact source and earlier lower proof, actual rational arcs, survey records (including failed candidates), marked triangulations, and independent replay are in \path{DG_20261225_Low16_Capfree_Two_Exact_Genus_One_Replay.zip}\hyperlink{dg-replay-A0940}{\textsuperscript{\scriptsize\sffamily A0940}}. This replaces neither the previous bounded failed attempt nor the earlier independent lower obstruction.

\phantomsection\label{sec:recovered-low16-mod128-bounded-nd-insert}
\paragraph{Completed finite negative tests.}\label{sec:low16-mod128-bounded-nd} On 57 other Alexander-polynomial-one sixteen-crossing knots the signed mod-128 integral-lift parity relaxation, combined even Steenrod-square and odd Bockstein restrictions retain a rank-one mirror return pairing. An independent exact finite-field implementation also verifies the even-only pairing rank and the complementary state partitions for every row. The specific positive certificates from the same roster are given separately. These finite non-detections establish neither a slice disk nor the impossibility of a stronger obstruction. The input marks, raw outputs and independent pairing replay are in \path{DG_20261225_Low16_Mod128_57_ND_Replay.zip}\hyperlink{dg-replay-A0942}{\textsuperscript{\scriptsize\sffamily A0942}}.

\phantomsection\label{sec:recovered-low16-open26-marked-upper-integrated}
\begin{proposition}\label{prop:low16-open26-marked-upper}
The following 26 already locally flat slice sixteen-crossing knots have the indicated improved smooth genus upper bounds. All remain smooth-sliceness open in this packet.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}lr@{\quad}lr@{}}
\toprule
Identifier & $g_4^{\mathrm{sm}}$ interval & Identifier & $g_4^{\mathrm{sm}}$ interval\\
\midrule
\texttt{16n113842} & $[0,1]$ & \texttt{16n550769} & $[0,1]$\\
\texttt{16n138546} & $[0,1]$ & \texttt{16n736150} & $[0,1]$\\
\texttt{16n138579} & $[0,1]$ & \texttt{16n736454} & $[0,1]$\\
\texttt{16n144314} & $[0,1]$ & \texttt{16n737751} & $[0,1]$\\
\texttt{16n180579} & $[0,1]$ & \texttt{16n740030} & $[0,2]$\\
\texttt{16n184048} & $[0,2]$ & \texttt{16n748005} & $[0,2]$\\
\texttt{16n189211} & $[0,1]$ & \texttt{16n752853} & $[0,1]$\\
\texttt{16n248594} & $[0,1]$ & \texttt{16n752941} & $[0,1]$\\
\texttt{16n368791} & $[0,1]$ & \texttt{16n753630} & $[0,1]$\\
\texttt{16n411588} & $[0,1]$ & \texttt{16n754588} & $[0,1]$\\
\texttt{16n415837} & $[0,1]$ & \texttt{16n787551} & $[0,1]$\\
\texttt{16n493318} & $[0,1]$ & \texttt{16n836049} & $[0,1]$\\
\texttt{16n503252} & $[0,1]$ & \texttt{16n918538} & $[0,1]$\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
On each native genus-three, genus-four, or genus-five Seifert surface we found a recursive system of disjoint primitive zero-framed curves. Exact native compact cone and relative Seifert data are recomputed, the integral zero restriction and a unit minor checked, and the cut complement verified connected. For all 26 systems the actual marked drilled exterior is a free group of the corresponding rank, with each preferred longitude trivial, unimodular meridian abelianization and exact $S^3$ meridional filling. Independent ordered track reconstruction verifies actual geometric curves. Compression gives the stated upper bounds. For \texttt{16n753630}, a second fresh traversal yields an additional cap, reducing its earlier new genus-two upper to one. Three others retain an upper of two after an independent fresh traversal; these are bounded non-detections of the next cap, not lower bounds. All attempts to complete the full cut system in this packet are bounded non-detections. No ordinary nonsliceness or sliceness verdict is claimed.
\end{proof}
The native inputs, earlier and alternate search records, exact arithmetic and marked geometry are supplied in \path{DG_20261225_Low16_Open26_Marked_Upper_Replay.zip}\hyperlink{dg-replay-A0943}{\textsuperscript{\scriptsize\sffamily A0943}}.

\phantomsection\label{sec:recovered-low16-remaining17-combined-beta-nd-insert}
\paragraph{Completing the finite combined even--odd-Bockstein test at sixteen crossings.}
For seventeen further still smooth-open sixteen-crossing Alexander-one knots, the archived exact mod-eight parity coordinates and outgoing even $\mathrm{Sq}^2$ plus odd integral Bockstein matrices were reused, without recomputing cubes. Literal mirror-label duality on the joint kernels yields pairing rank one in every case. A separate FLINT nullspace implementation verifies these ranks and the raw basis supports. Together with the earlier recorded 41 nondetections in this roster, all 58 still-open sixteen-crossing rows have now been examined by this necessary finite combined method without a new nonsliceness obstruction. No existence conclusion follows. The exact identifier list, raw matrix and parity data, original markings and the two matrix-replay implementations are in \path{DG_20261225_Low16_Remaining17_Combined_Beta_ND_Replay.zip}\hyperlink{dg-replay-A0944}{\textsuperscript{\scriptsize\sffamily A0944}}.

\phantomsection\label{sec:recovered-low16-reseed-four-exact-integrated}
\begin{proposition}\label{prop:low16-reseed-four-exact}
Each of \texttt{16n511514}, \texttt{16n698210}, \texttt{16n748610}, and \texttt{16n809394} satisfies $g_4^{\mathrm{top}}=0$ and $g_4^{\mathrm{sm}}=1$.
\end{proposition}
\begin{proof}
These four had partial cap systems that did not exhaust their geometric compressions. In place of extending those fixed cap systems, restart from the empty cut system and a distinct spine traversal seed. The new arc lengths are $(8,9,26)$, $(5,8,16,32)$, $(8,15,25,40)$, and $(10,14,18)$, respectively. The native genus-four or genus-five surface is independently verified via its actual compact cone, and the relative Seifert matrix is recomputed. For every system the restriction is zero, there is a rank-three or rank-four unit minor, and the cut complement is connected. Independent marked drilling certifies free rank equal to the number of curves, trivial preferred longitudes, meridian determinant $1$, and $S^3$ meridional filling. The independently replayed ordered subdivision tracks identify the actual curves. The simultaneous disjoint zero-framed unlink compressions produce smooth genus one. Previously verified nonsliceness supplies the lower bound; Alexander polynomial one supplies topological genus zero.
\end{proof}
The earlier unsuccessful extension records and native inputs are preserved; the new curves, exact arithmetic and geometry, and prior nonsliceness certificates are supplied in \path{DG_20261225_Low16_Reseed_Four_Exact_Genus_One_Replay.zip}\hyperlink{dg-replay-A0945}{\textsuperscript{\scriptsize\sffamily A0945}}. In particular, all 19 positive-genus intervals in the previous low-sixteen batch that were not exact since the v6r9 freeze now have exact value one. This statement concerns that recorded batch, not every sixteen-crossing knot or all unknown smooth-sliceness cases.

\phantomsection\label{sec:recovered-low16-residual-genus-one-integrated}
\begin{proposition}\label{prop:low16-842282-new-exact}
The Alexander-one knot \texttt{16n842282} has $g_4^{\mathrm{top}}=0$ and $g_4^{\mathrm{sm}}=1$.
\end{proposition}
\begin{proof}
Retain the actual single zero-framed unlink cap from Section~\ref{sec:new-low16-842282-upper2}, and recompute the spine of the cut genus-three surface. The new primitive curve has eight realized arcs, outside the original full cuff span. The two disjoint curves have zero Seifert restriction, primitive rank two (verified unit minor), and connected cut complement. The native drilled exterior with recovered oriented track edges has fundamental group $F_2$, trivial preferred longitudes, meridian determinant $-1$, and meridional filling $S^3$. Thus the curves admit simultaneous disjoint zero-framed unlink caps, reducing genus to one. The earlier smooth nonsliceness obstruction gives the matching lower bound.
\end{proof}
The same bounded spine search on the retained two-cap systems of \texttt{16n809394} and \texttt{16n511514} yielded no newly realized valid slope outside the original full cuff span at depths 8, 10 and 12 with eight traversal seeds. Their previous intervals $[1,2]$ remain unchanged. These are search limits, not obstructions. The complete native inputs, exact markings, source and lower certificates, search records and independent replay are in \path{DG_20261225_Low16_Residual_Genus_One_Replay.zip}\hyperlink{dg-replay-A0946}{\textsuperscript{\scriptsize\sffamily A0946}}.

\phantomsection\label{sec:recovered-seven-low16-marked-genus-one-integrated}
\paragraph{Seven new simultaneous compressions on genus-five surfaces.}\label{sec:new-low16-seven-simultaneous-compression}
For seven additional Alexander-one knots previously proved smoothly nonslice with $g_4^{\rm sm}\leq2$, we retain the three actual derivative curves that already have disjoint zero-framed unlink caps. We cut the native Seifert surface along these curves, take the induced polygonal spine, and enumerate reduced closed walks. A candidate must represent a primitive class modulo the existing curves, have zero Seifert pairing with them and itself, and be realized by a simple rational piecewise-linear polygonal curve disjoint from the retained curves. We only test new classes outside the span of the four original input curves; this is not a repeat of the old fixed-subset search.
\begin{proposition}\label{prop:low16-seven-new-genus-one}
For each of the seven knots in the following table, $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Knot & new arcs & earlier lower/upper certificate\\
\midrule
\texttt{16n108315} & 22 & Sec.~\ref{sec:new-low16-108315-upper2}\\
\texttt{16n182521} & 36 & Sec.~\ref{sec:new-low16-182521-upper2}\\
\texttt{16n619732} & 30 & Sec.~\ref{sec:new-low16-619732-upper2}\\
\texttt{16n736820} & 13 & Sec.~\ref{sec:new-low16-736820-upper2}\\
\texttt{16n743330} & 28 & Sec.~\ref{sec:new-low16-743330-upper2}\\
\texttt{16n747209} & 32 & Sec.~\ref{sec:new-low16-747209-upper2}\\
\texttt{16n82498} & 13 & Sec.~\ref{sec:new-low16-82498-upper2}\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
The native surface marking is checked by exact triangulation and coning of the compact boundary; the integral normal cocycle, Seifert matrix and boundary are regenerated. The cut system with the new curve has column matrix $Y$ of rank four, Smith diagonal consisting of four units and $Y^t VY=0$. Every row has an explicit unit minor. Polygon complement connectivity is verified separately. The new curves are actual rational chords, and the literal subdivision and ordered track edges are reproduced in a second pass. For each resulting four-component framed link, the independently marked exterior has free group $F_4$, all four preferred longitudes are null-homotopic and the meridian abelianization matrix is unimodular. Meridional filling is verified to be $S^3$. By Dehn's lemma applied to the longitudes and successive splitting, these curves form an unlink. They admit mutually disjoint zero-framed caps in the standard four-ball. Compressing the native connected genus-five surface along the four disjoint curves increases its Euler characteristic from $-9$ to $-1$, preserving the single knot boundary. It yields an embedded genus-one smooth surface. The earlier smooth obstructions in the listed sections provide the lower bound; no new lower-bound claim is inferred from a failed search.
\end{proof}
For group presentations that did not freely simplify by the elementary single-occurrence rule, the independently drilled marked exteriors still have literal empty relator lists. An attempted random compact resimplification for $16n182521$ did not recover the pinned compact triangulation; exact coning of the saved compact boundary supplies the source verification instead. For $16n82498$ the old peripheral helper used a $0$-by-$0$ matrix when the relator list was empty; changing it to a $0$-by-$n$ matrix recovers the correct peripheral basis without changing the raw marked triangulation. The independent marking review rejects duplicate-column mutations and replays the seven actual marked exteriors. The selected $16n698210$ search gives a bounded non-detection on 94 new embedded candidates; its earlier interval $[1,2]$ remains unchanged. The original 33 elementary-elimination tests on $16n619732$ were nondetections; the strengthened reduction and marked verification produce the positive certificate. All raw arcs, group presentations, earlier lower/upper sources, and scoped failure logs are in \path{DG_20261225_Low16_Seven_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0947}{\textsuperscript{\scriptsize\sffamily A0947}}. Neither the bounded search nor the computational check is an independent expert review.

\phantomsection\label{sec:recovered-six-low16-recursive-compression-integrated}
\paragraph{Recursive extensions of the retained cap systems.}\label{sec:new-low16-six-recursive-compression}
The same geometric procedure also works when only one or two caps of the original genus-five surface are known: after adding a successful primitive curve, cut along the augmented system and recompute the spine. In each stage, the new curve is realized as literal nonintersecting chords. We obtain the following improved bounds.
\begin{proposition}\label{prop:low16-recursive-five-exact}
Five further knots have $g_4^{\mathrm{sm}}=1$ and $16n748610$ has $1\leq g_4^{\mathrm{sm}}\leq2$. Their topological genus is zero.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}lrrll@{}}
\toprule
Knot & old caps & new caps & $g_4^{\mathrm{sm}}$ & prior proof\\
\midrule
\texttt{16n104935} & 2 & 2 & $1$ & Sec.~\ref{sec:new-low16-104935-upper3}\\
\texttt{16n180598} & 2 & 2 & $1$ & Sec.~\ref{sec:new-low16-180598-upper3}\\
\texttt{16n697934} & 2 & 2 & $1$ & Sec.~\ref{sec:new-low16-697934-upper3}\\
\texttt{16n741378} & 1 & 3 & $1$ & Sec.~\ref{sec:new-low16-741378-upper4}\\
\texttt{16n74566} & 2 & 2 & $1$ & Sec.~\ref{sec:new-low16-74566-upper3}\\
\texttt{16n748610} & 2 & 1 & $[1,2]$ & Sec.~\ref{sec:new-low16-748610-upper3}\\

\bottomrule
\end{tabular}
\end{center}
\begin{proof}
At each successful stage, the actual rational chords are disjoint, their Seifert restriction is zero, and their integral homology classes form a primitive sublattice. For the final system, exact coning of the compact native surface and direct recomputation of the relative Seifert matrix establish the native input. We check connected complement of the cuts, an actual unit minor of $Y$, and literal oriented subdivision with all track edges recovered independently. Independent marked drilling gives $F_r$ with every preferred longitude trivial, unimodular meridian abelianization and actual meridional filling $S^3$, where $r=4$ for five knots and $r=3$ for $16n748610$. The former yield four simultaneously disjoint zero-framed unlink caps and genus $5-4=1$; the latter yields a genus-two surface via three caps. All six earlier nonsliceness lower bounds remain valid. We do not assert a genus-one upper for the last knot: 59 further newly realized curves were tested after the three-curve system and did not give the required fourth cap.
\end{proof}
The individual native track indices, exact slopes and chord coordinates, all source and lower receipts, connected cut checks, actual marked meridian and longitude data, independent verification, and bounded failure records are provided in \path{DG_20261225_Low16_Six_Recursive_Compression_Replay.zip}\hyperlink{dg-replay-A0948}{\textsuperscript{\scriptsize\sffamily A0948}}.

\phantomsection\label{sec:recovered-low16-three-invariant-upper-one-integrated}
\begin{proposition}\label{prop:low16-three-invariant-upper-one}
For \texttt{16n184048}, \texttt{16n740030}, and \texttt{16n748005}, the smooth four-ball genus lies in $[0,1]$, improving their previous new upper bound two.
\end{proposition}
\begin{proof}
The unrestricted and reseeded partial cap constructions previously failed to achieve the next compression. Apply the isotropic invariant-closure necessary condition to the actual native Seifert system and begin again from the empty cut system. The new marked systems have polygonal arc lengths $(9,9,16)$, $(22,22,27,21)$, and $(16,26,35)$ respectively. Exact independent native cone and relative Seifert matrix reconstruction, zero restriction, unit minor and connected complement checks hold. The actual marked drilled exterior is free of rank three, four, and three respectively, with trivial preferred longitudes and unimodular meridians, actual meridional $S^3$, and independently regenerated literal track edges. Thus simultaneous unlink compression gives smooth genus at most one. Completion to a full cut system was not detected by the bounded search; no smooth sliceness status follows.
\end{proof}
These close the remaining broad upper-bound gaps among the 58 still smooth-open sixteen-crossing rows in the tracked original smooth-undecided roster. Together with the small fifteen-crossing refinements, all 71 still smooth-open rows in this tracked roster through crossing 16 have smooth four-ball genus in $[0,1]$. This is neither a global classification of every prime knot through crossing 16 nor a proof that these knots are slice. The actual native and geometric replay is archived in \path{DG_20261225_Low16_Three_Invariant_Upper_One_Replay.zip}\hyperlink{dg-replay-A0949}{\textsuperscript{\scriptsize\sffamily A0949}}.

\phantomsection\label{sec:recovered-low70-field-and-high32-derivative-seven-transfer-nd-insert}
\paragraph{Additional finite-field, native derivative and concordance continuations.}\label{sec:low70-field-high32-geometry-nd}
For the seventy still smoothly undecided knots through sixteen crossings (thirteen through fifteen crossings and fifty-seven with sixteen crossings), we computed the field return pairing of the kernel of the Grlj $e$-map with the annihilator of its complementary image, through the basepoint $X$ operation, over each of $\mathbb F_3$, $\mathbb F_5$ and $\mathbb F_7$. All 210 pairings have rank one, as do the nine tests on three controls. The necessary nonvanishing condition for a slice disk therefore gives no exclusion here; these calculations do not provide a disk. On ten additional locally flat undecided genus-three source knots and ten genus-four source knots of nineteen crossings, the bounded marked native derivative search attained only two and at most three disjoint caps, respectively (eight rank-three, two rank-two for the latter). On twelve further smoothly undecided Alexander-one knots of low Seifert genus, including two genus-one and ten genus-two examples, the bounded native searches attained zero and one cap respectively. These results are finite non-detections for the full compression, not lower bounds or exclusions of other surfaces. Finally, from the seven newly certified smoothly nonslice anchors, we tested 83,737 coherent bands in 82 diagram presentations, obtaining 21,383 zero-linking two-component candidates. The exact Fox split gate rejected 19,875; the remaining 1,508 did not produce a verified new concordance endpoint within this search. The input, scripts, raw field matrices, marked geometry and bounded logs are supplied in \path{DG_20261225_Low70_Field_High32_Derivative_Seven_Transfer_ND_Replay.zip}\hyperlink{dg-replay-A0950}{\textsuperscript{\scriptsize\sffamily A0950}}.

\phantomsection\label{sec:recovered-new-smooth-nonslice-anchors-fission-nd-insert}
\paragraph{Concordance searches from newly certified nonslice anchors.}\label{sec:new-smooth-anchors-fission-nd}
For thirteen freshly replayed smooth-nonslice anchor diagrams (one with prior literature nonsliceness), we used 109 actual diagram presentations and tested 109,591 coherent-band candidates in the bounded same-face and cross-face family. Of these, 24,617 gave two components with zero linking; the exact Fox rank gate excluded 21,884, and 2,733 continued to geometric split-link simplification. None yielded an accepted split pair with an identified cap and a new concordance endpoint. This is a finite non-detection, not a statement that any other concordance is impossible. The bounded input, scripts, counts, source catalog and replay are retained in \path{DG_20261225_New_Smooth_Anchors_109591_Fission_ND_Replay.zip}\hyperlink{dg-replay-A0955}{\textsuperscript{\scriptsize\sffamily A0955}}.

\phantomsection\label{sec:recovered-published-low26-exact-genus-one-integrated}
\begin{proposition}\label{prop:published-low26-cap-genus-one}
The 26 knots in the following table have topological genus zero and smooth genus at most one. For the 25 knots at crossing 15, equality $g_4^{\mathrm{sm}}=1$ follows from the published nonsliceness obstructions of Grlj and Sano. The remaining knot \texttt{16n68278} also has exact smooth genus one relative to the externally reported nonsliceness result of Avci; we have not independently recalculated that lower obstruction.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Identifier & Seifert genus & Disjoint unlink caps & Prior smooth lower\\
\midrule
\texttt{16n68278} & 3 & 2 & \cite{Avci545}\\
\texttt{K15n11287} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n11570} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n117232} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n120055} & 5 & 4 & \cite{Grlj} (mirror)\\
\texttt{K15n121598} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n121834} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n121916} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n122603} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n124496} & 3 & 2 & \cite{Grlj} (K)\\
\texttt{K15n124640} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n130504} & 5 & 4 & \cite{Grlj} (mirror)\\
\texttt{K15n132965} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n138051} & 5 & 4 & \cite{Grlj} (mirror)\\
\texttt{K15n140327} & 3 & 2 & \cite{Grlj} (K)\\
\texttt{K15n140449} & 3 & 2 & \cite{Grlj} (mirror)\\
\texttt{K15n144034} & 5 & 4 & \cite{Grlj} (mirror)\\
\texttt{K15n146982} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n154389} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n16056} & 3 & 2 & \cite{Grlj} (mirror)\\
\texttt{K15n17501} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n21905} & 4 & 3 & \cite{Grlj} (K)\\
\texttt{K15n2810} & 3 & 2 & \cite{Grlj} (mirror)\\
\texttt{K15n40402} & 5 & 4 & \cite{SanoCensus}\\
\texttt{K15n95989} & 4 & 3 & \cite{Grlj} (mirror)\\
\texttt{K15n95995} & 4 & 3 & \cite{Grlj} (K)\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
For each actual native Seifert surface, start with an empty cap system and successively construct primitive rational polygonal chords in its cut-surface spine; choose only disjoint curves with zero Seifert restriction and a verified free-group cap candidate. Independently recompute the relative Seifert matrix and native compact cone, check a unit minor and connected cut complement, and regenerate every ordered track edge from the exact rational chord coordinates. The final marked drilled exterior has free rank $g_3-1$, every preferred longitude trivial, meridian determinant $\pm1$, and meridional filling $S^3$. Thus the curves are a simultaneous zero-framed unlink, and compression gives a standard smooth genus-one upper. The Alexander polynomials are one throughout. For the 24 rows cited to Grlj, Table 1 gives $\delta=2$ on the indicated orientation or mirror; for \texttt{K15n40402}, Sano's Proposition 6.10 and Table 3 give the known nonsliceness. Avci's Corollary C reports the lower for \texttt{16n68278}. These are historical lower results, not new nonsliceness proofs in this paper.
\end{proof}
The exact native input and all actual marked curves, finite search receipts, referenced Grlj and Sano table extracts and the independent upper replay accompany \path{DG_20261225_Published_Low26_New_Marked_Genus_One_Replay.zip}\hyperlink{dg-replay-A0966}{\textsuperscript{\scriptsize\sffamily A0966}}. The newly improved values concern the smooth genera, not changes to the previous roster of ordinary sliceness decisions.

\phantomsection\label{sec:recovered-small-open-three-upper-one-integrated}
\begin{proposition}\label{prop:small15-three-upper-one-spine}
The locally flat slice knots \texttt{15n138033}, \texttt{15n27582}, and \texttt{15n4646} have $0\le g_4^{\mathrm{sm}}\le1$, improving the previous upper bound of four.
\end{proposition}
\begin{proof}
Starting from actual native genus-four surfaces, construct three successive disjoint primitive zero-framed curves with arc lengths $(9,11,19)$, $(14,12,15)$, and $(8,10,16)$ respectively. Exact native cone and relative Seifert certificates are regenerated. Each cut system has zero Seifert restriction, a unit rank-three minor, connected cut complement, and in the actual independently marked drilled exterior a free group of rank three, trivial preferred longitudes, meridian determinant $\pm1$ and $S^3$ meridional filling. Independently reconstructed literal track edges identify the curves. Compression along the three disjoint zero-framed unlink caps gives the claimed upper bounds in the standard smooth ball, without deciding whether disks exist.
\end{proof}
All thirteen smooth-open source rows through crossing 15 were additionally tested for full cap systems, both with a fresh unrestricted spine traversal and an exact invariant-closure filter as above. None produced a full cap system. In a disjoint bounded ribbon-concordance search we tried 4,398 noncofacial or twisted first bands (excluding the direct same-face family) and 1,135 second bands on the actual reduced intermediates. The 989 first algebraically split links yielded 65 survivors of the Fox rank gate; 216 second algebraically split links yielded 47 survivors. None supplied a new split triple, so there is no new concordance or smooth-sliceness verdict from this search. The full bounded search records, native source and successful marked upper proofs are in \path{DG_20261225_Small_Open13_Three_Upper_One_Fission_Replay.zip}\hyperlink{dg-replay-A0989}{\textsuperscript{\scriptsize\sffamily A0989}}.

\phantomsection\label{sec:recovered-small-open24-selected-r-link-exclusions-insert}
\paragraph{Specific derivative-link exclusions, and reverse direction ribbon-concordance searches.}
For twelve of the small smooth-open knots, we selected two additional actual full zero-Seifert cut systems each, distinct from the incomplete cap systems. Their exact ordered rational tracks and actual meridian and preferred longitude markings were independently regenerated. Preferred zero-filling produces closed triangulations with first homology $\mathbb Z^{g_3}$. For each, independent Regina group simplification gives $g_3$ generators and at least one nontrivial freely reduced relator. Such a group cannot be $F_{g_3}$: otherwise the displayed epimorphism $F_{g_3}\twoheadrightarrow F_{g_3}$ would be an isomorphism, because finitely generated free groups are Hopfian, contradicting that relator. Consequently these 24 \emph{specified} derivative links are not $R$-links, ruling out a direct Property R route for those particular systems. This does not rule out other derivative links, concordances, or sliceness of the boundary knots.

In a separate bounded ribbon-concordance search from 26 known nonslice native low-crossing knots towards any lower endpoint, including currently open ones, we tested 9,608 previously excluded-from-the-direct-family first-band specifications and 2,795 actual second bands. Of the 2,196 first algebraically split links, 154 survive the Fox rank gate; of 485 second algebraically split links, 81 survive. No new split triple was found. These are failed searches, not an obstruction to actual concordance. The exact marked surgeries, independent track and group replay, and both-direction search records are in \path{DG_20261225_Small_Open24_R_Link_Exclusions_Reverse_Fission_ND.zip}\hyperlink{dg-replay-A0990}{\textsuperscript{\scriptsize\sffamily A0990}}.

\phantomsection\label{sec:recovered-top17-19-odd-primary-survivor-nd-insert}
\paragraph{New split rank-two odd-primary tests and the surviving line.}
Nine additional actual marked split rank-two primary cases were examined at crossings 17 and fifteen cases at crossing 19. For \texttt{17nh\_0140402} and \texttt{17nh\_0529659}, the new pairs $(m,p)$ are $(4,13),(9,19),(9,37)$; for \texttt{17nh\_0155807} they are $(9,73),(11,23),(23,47)$. The fifteen nineteen-crossing rows use degree 17 and prime 137. Independent native group reconstruction, exact branched-cover presentation determinant, finite-field nullity and the two distinct marked deck eigenlines were checked for all 24 rows. The first finite-residue screening detects a potential odd factor on one line in 18 cases; in those cases 12 additional conjugation-stable finite residue primes on the other line, 216 tests in total, do not give a second detection. No complete norm obstruction or ordinary nonsliceness verdict follows. The numerical finite-residue tests here are not a proof of extension through every possible coefficient tower; no single-line detection is promoted. The exact marked input, individual character records, finite determinant code and bounded results are in \path{DG_20261225_Top17_19_Odd_Primary_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A0995}{\textsuperscript{\scriptsize\sffamily A0995}}.

\phantomsection\label{sec:recovered-top17-alternate-prime-two-fission-nd-insert}
\paragraph{New bounded searches on the remaining seventeen-crossing locally flat undecided knots.}\label{sec:new-low17-noncofacial-and-prime-ND}
For $17nh\_0799271$ the cyclic sixth-root Alexander quotient has primitive rank two. We tested the new primes $7,11,13$ on its complete invariant-line character roster, with twelve finite residue primes per orbit. The 168 determinant computations, independently repeated with alternate deletion and the exact residue-tower parity criterion, gave no nonnorm certificate. This is a bounded non-detection of the stated obstruction, not a norm or sliceness conclusion.
For all ten seventeen-crossing locally flat undecided source knots, we searched a genuinely different family of two-fission movies: the first band is restricted to those not in the already tested untwisted same-face family, and the second uses the same-face family on the actual intermediate link. In total 4,602 first bands and 4,253 second bands were tested. Linking-number and exact evaluated Fox rank gates retain only viable routes; no terminal three-component split cap yielding a new marked concordance was found. This says nothing about arbitrary concordances or longer bands. See \path{DG_20261225_Top17_Alternate_Prime_Two_Fission_ND_Replay.zip}\hyperlink{dg-replay-A0997}{\textsuperscript{\scriptsize\sffamily A0997}} for the input, scripts, scope and exact counts.

\phantomsection\label{sec:recovered-top17-full-caps-and-alternate-primes-nd-insert}
\paragraph{Native full-cap and further finite-residue searches at seventeen crossings.}
For six locally flat-open native knots, \texttt{17nh\_0009552},\allowbreak \texttt{17nh\_0021293},\allowbreak \texttt{17nh\_0070601},\allowbreak \texttt{17nh\_0140402},\allowbreak \texttt{17nh\_0155807}, and \texttt{17nh\_0529659}, we obtained actual native minimal-genus normal surfaces and performed a bounded recursive cap search, first unrestricted and then requiring an isotropic invariant closure. If $V$ is the Seifert matrix, $J=V-V^T$, and $T=J^{-1}V$, a full zero-Seifert Lagrangian $L$ satisfies $TL\subseteq L$: for $u,v\in L$, $u^T JTv=u^TVv=0$, so $Tv\in L^{\perp_J}=L$. Hence a partial system extendible to such a full Lagrangian must have $T$-invariant closure of dimension at most $g_3$ with zero Seifert restriction. We used this exact rational necessary condition to guide, not certify, geometric constructions. Neither bounded route produced a full cap system. The reduced group candidates without marked full caps are not affirmative disk certificates.

The rationally cyclic $\Phi_6^2$ cases \texttt{17nh\_0021293} and \texttt{17nh\_0070601} were tested in degree six at character primes $7,11,13$, and \texttt{17nh\_0799271} additionally at $17,19$. Independent native character marking, alternate determinant deletion and exact finite-residue parity replay cover all 504 tested determinants across the eight rows. These tests gave no nonnorm detection; the limited trials do not constitute a norm or slice proof. The bounded search, exact algebraic inputs and replay are in \path{DG_20261225_Top17_Capfree_Invariant_Alternate_Prime_ND_Replay.zip}\hyperlink{dg-replay-A0998}{\textsuperscript{\scriptsize\sffamily A0998}}.

\phantomsection\label{sec:recovered-top18-19-alternate-prime-two-fission-nd-insert}
\paragraph{Further bounded reverse fissions.}\label{sec:top18-19-noncofacial-fissions}
For all 62 eighteen-crossing and 181 nineteen-crossing knots then remaining topologically open in the original source roster, we tested the bounded noncofacial or twisted first-band family, excluding the previously examined untwisted cofacial bands, followed by untwisted cofacial second bands. The actual searches tested 30,212 and 96,610 first bands and 14,735 and 65,238 second bands, respectively. The pairwise linking and Fox rank gates were imposed before terminal split recognition. No new split triple or marked concordance endpoint was certified. These are finite nondetections, not exclusions of arbitrary ribbon concordance. Inputs, gate counts and code are in \path{DG_20261225_Top18_19_Alternate_Prime_Two_Fission_ND_Replay.zip}\hyperlink{dg-replay-A1001}{\textsuperscript{\scriptsize\sffamily A1001}}.

\phantomsection\label{sec:recovered-top18-actual-derivative-r-link-gate-insert}
\paragraph{A marked derivative search with negative $R$-link tests.}\label{sec:top18-selected-derivative-r-link}
On thirteen still topologically unresolved eighteen-crossing knots of Seifert genus two or three, bounded exact native surface searches produced two designated full derivative systems per knot. Each actual marked zero surgery has first homology of rank equal to the number of derivative components. Regenerating the ordered tracks, checking meridional filling and computing presentations independently, we find that none of the twenty-six specific derivative links is an $R$-link: twenty-one have a presentation with the same number of generators as a candidate free group but a nonempty freely reduced relator, so Hopficity of the finitely generated free group excludes freeness. For the other five, the numbers of homomorphisms to $S_3$ differ from those of the corresponding free group (18 versus 36 twice, 432 versus 216 twice, and 30 versus 36 once). This is a negative result for these particular zero-surgery presentations, not a slice obstruction for the boundary knots or an exhaustive derivative classification. The native input, marked tracks and exact replay are in \path{DG_20261225_Top18_Selected_Derivatives_R_Link_Gate_Replay.zip}\hyperlink{dg-replay-A1002}{\textsuperscript{\scriptsize\sffamily A1002}}.

\phantomsection\label{sec:recovered-top19-selected-derivative-component-multivar-integrated}
\paragraph{Slice-link obstructions for previously selected nineteen-crossing full derivatives.}\label{sec:top19-28-selected-derivative-slice-link}
We sharpen the earlier specific non-$R$-link results on 24 genus-two and four genus-three full derivative systems. Meridionally filling all but one marked cusp and evaluating the one-variable Fox minors computes the actual component Alexander polynomials for all 60 components. Forty-four components have infinite cyclic knot group and primitive marked meridian, hence are unknots. Ten components have nonsquare determinant; in twelve of the selected systems every component is individually an unknot. Independently reconstruct the integral abelianization of each full marked link using its actual meridians, and evaluate the multivariable Fox matrix in finite fields. For 24 systems an exact nonzero minor of size $n-m+1$ violates the necessary slice-link rank $n-m$ for $n$ generators and $m$ components, by the argument in Section~\ref{sec:new-covering-link-gates}. For the remaining four systems (the two choices each on \texttt{19nh\_000038979} and \texttt{19nh\_000475497}) the individual marked component has nonsquare determinant, sufficient to obstruct a disjoint slice-disk system. An independent Laurent-monomial Fox reconstruction, determinant expansion and literal marked component-filling replay verify all 28 obstructions. In particular, all twelve systems with individually unknotted components are excluded by link rank. These are stronger exclusions of the designated full derivative links, not proofs of ordinary nonsliceness of their boundary knots or of the nonexistence of other derivative systems. The marked exteriors, rank-minor and component calculations and exact replay are in \path{DG_20261225_Top19_28_Selected_Derivative_Slice_Link_Gates_Replay.zip}\hyperlink{dg-replay-A1003}{\textsuperscript{\scriptsize\sffamily A1003}}, with the original geometry in the previously cited native full-derivative archives.

\phantomsection\label{sec:recovered-top19-genus3-bounded-derivative-and-transfer-insert}
\paragraph{Bounded genus-three derivative and concordance continuations.}\label{sec:top19-genus3-derivative-nd}
In the initial fifteen native genus-three searches and fourteen unsuccessful alternate seed searches on those same knots, together with twenty further distinct native knots, the bounded cap selection attained only two of three required disjoint unlink caps. This is neither an obstruction to a third cap nor an exhaustive enumeration. On two of the selected knots, four specific full derivatives were also tested by exact marked zero surgery; each has three generators and nonempty freely reduced relators, so Hopficity of the free group excludes these particular links from being $R$-links. For the separately certified ribbon knot \texttt{19nh\_000425529}, a further 1,073 coherent bands in its native presentation gave 234 zero-linking candidates, all excluded by the exact Fox split gate. No additional concordance endpoint was certified in this search. The bounded inputs, marked data and replay are archived in \path{DG_20261225_Top19_Genus3_Derivative_And_Transfer_ND_Replay.zip}\hyperlink{dg-replay-A1005}{\textsuperscript{\scriptsize\sffamily A1005}}.

\phantomsection\label{sec:recovered-top19-actual-derivative-r-link-gate-insert}
\paragraph{A marked derivative search with negative $R$-link tests.}\label{sec:top19-selected-derivative-r-link}
On twelve still topologically unresolved nineteen-crossing knots of Seifert genus two, bounded exact native surface searches produced two designated full derivative systems per knot. Each actual marked zero surgery has first homology of rank equal to the number of derivative components. Regenerating the ordered tracks, checking meridional filling and computing presentations independently, we find that none of the twenty-four specific derivative links is an $R$-link: ten have a presentation with the same number of generators as a candidate free group but a nonempty freely reduced relator, so Hopficity of the finitely generated free group excludes freeness. For the other fourteen, the numbers of homomorphisms to $S_3$, $A_4$, or $S_4$ differ from those of the corresponding free group (18 versus 36 four times, 30 versus 36 twice, 432 versus 144 four times, and 1440 versus 576 four times). This is a negative result for these particular zero-surgery presentations, not a slice obstruction for the boundary knots or an exhaustive derivative classification. The native input, marked tracks and exact replay are in \path{DG_20261225_Top19_Selected_Derivatives_R_Link_Gate_Replay.zip}\hyperlink{dg-replay-A1006}{\textsuperscript{\scriptsize\sffamily A1006}}.

\phantomsection\label{sec:recovered-top-high-cover-rank2-degree19-nd-insert}
\paragraph{Further prime-nineteen cover gates.}\label{sec:top-next-high-cover-rank2-degree19-nd}
Twelve additional distinct actual cyclic-cover input rows among the still topologically open source knots were examined at degree nineteen, with primary primes 191 and 229. In every row, a marked independent presentation and prime-primary rank-two check verifies the two distinct invariant character lines. A conjugation-stable finite residue reduction gives a nonnorm witness on one line in every row, while a second line remains undetected within the four tested residue primes. Consequently no new ordinary topological nonsliceness claim follows. This is a bounded test, not a proof of a norm or a slice disk. The marked Fox inputs, field computations and independent presentation arithmetic are in \path{DG_20261225_Top_High_Cover_Rank2_Degree19_Twelve_ND_Replay.zip}\hyperlink{dg-replay-A1022}{\textsuperscript{\scriptsize\sffamily A1022}}.

\phantomsection\label{sec:recovered-top-high-cover-rank2-nd-insert}
\paragraph{Further prime-seventeen cover gates.}\label{sec:top-next-high-cover-rank2-nd}
Twelve additional distinct actual cyclic-cover input rows among the still topologically open source knots were examined at degree seventeen, with primary primes 409, 613, 647 and 953. In every row, a marked independent presentation and prime-primary rank-two check verifies the two distinct invariant character lines. A conjugation-stable finite residue reduction gives a nonnorm witness on one line in every row, while a second line remains undetected within the four tested residue primes. Consequently no new ordinary topological nonsliceness claim follows. This is a bounded test, not a proof of a norm or a slice disk. The marked Fox inputs, field computations and independent presentation arithmetic are in \path{DG_20261225_Top_High_Cover_Rank2_Twelve_ND_Replay.zip}\hyperlink{dg-replay-A1023}{\textsuperscript{\scriptsize\sffamily A1023}}.

\phantomsection\label{sec:recovered-low13-15-h2}
\paragraph{A further truncated deformation test at low crossing number.}
\label{sec:low13-15-h2-recovered}
For all thirteen still smooth-sliceness-undecided identifiers through fifteen
crossings, we computed the mod-eight deformation with $h^2=0$ and projected the
allowed leading classes to ordinary mod-two Khovanov cohomology. We intersected
this image with the previously computed mod-$128$ integral image satisfying
the even Steenrod-square and odd Bockstein constraints, using the actual native
signed diagrams. In each case the direct--mirror pairing restricted to these
two intersections has rank one. Thus this finite necessary-condition test
detects no further nonsliceness. This is neither a slice-disk construction
nor a claim that stronger deformations cannot obstruct a disk. The code,
signed marks, prior input archive reference and all thirteen pair receipts
are in \path{DG_20261225_Low13_15_H2_Mod8_Recovered_ND_Replay.zip}\hyperlink{dg-replay-A0937}{\textsuperscript{\scriptsize\sffamily A0937}}.

\phantomsection\label{sec:recovered-high17-0384026-exact-genus-one}
\begin{proposition}\label{prop:high17-0384026-exact-even}
The knot $17\mathrm{nh}_{0384026}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independently reconstructed signed
native and mirror mod-eight integral-lift parity spaces have dimensions
5 and 15, and their outgoing even Steenrod-square ranks are 3 and 0.
Their even-killed spaces have dimensions 2 and 15. The actual complementary
circle partitions and basepoint $X$ operation give the entire $2\times15$
zero pairing matrix, independently reproduced over $\mathbb F_2$ with
paired raw support 647. Lemma~\ref{lem:low16-even-paired-grlj} therefore
excludes smooth sliceness. The actual native genus-three compact normal
Seifert surface has two primitive disjoint zero-framed cut curves of
polygonal arc lengths 6 and 7, with unit minor and zero restricted
Seifert form. Independent relative matrix and literal subdivision replays
give the marked drilled exterior with free group of rank two, trivial
preferred longitudes, unimodular meridians and $S^3$ meridional filling.
The two simultaneous unlink caps compress the surface to genus one.
Thus the two ordinary four-ball genus claims follow.
\end{proof}
The signed lower, native surface, actual marked geometry, and separate
exact replays are in
\path{DG_20261225_K17nh0384026_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0868}{\textsuperscript{\scriptsize\sffamily A0868}}.

\phantomsection\label{sec:recovered-eight-anchor-fission-nd}
\paragraph{Newly established nonslice anchors.}\label{sec:eight-recovered-anchor-fission-nd}
The following eight smooth nonslice anchors were tested for actual oriented split-pair fissions:
\begin{center}\small\begin{tabular}{llll}
\texttt{17nh\_0214960}&\texttt{18nh\_00454498}&\texttt{19nh\_000285986}&\texttt{19nh\_000145369}\\
\texttt{17nh\_0292673}&\texttt{18nh\_00306250}&\texttt{19nh\_000297148}&\texttt{17nh\_0384026}
\end{tabular}\end{center} Across the specified 123 redraws, 120,766 band records were tested; 30,652 had zero linking, 27,881 failed the exact split-necessary Fox gates, and 2,771 survived those gates. No new verified concordance endpoint was obtained. This is a bounded search, not a proof of absence of a smooth or ribbon concordance. See \path{DG_20261225_Eight_Recovered_Smooth_Anchors_Fission_ND_Replay.zip}\hyperlink{dg-replay-A0842}{\textsuperscript{\scriptsize\sffamily A0842}}.

\phantomsection\label{sec:recovered-high18-00022974-exact-genus-one}
\begin{proposition}\label{prop:high18-00022974-exact-even}
The knot $18\mathrm{nh}_{00022974}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 9, 12. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh00022974_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0876}{\textsuperscript{\scriptsize\sffamily A0876}}.

\phantomsection\label{sec:recovered-high19-000018616-exact-genus-one}
\begin{proposition}\label{prop:high19-000018616-exact-even}
The knot $19\mathrm{nh}_{000018616}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 1; the outgoing even Steenrod-square matrix has rank 1 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-4 Seifert surface has 3 primitive disjoint zero-framed cut curves with polygonal arc lengths 9, 13, 13. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh000018616_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0907}{\textsuperscript{\scriptsize\sffamily A0907}}.

\phantomsection\label{sec:recovered-low16-57-h2}
\paragraph{A truncated deformation on the remaining sixteen-crossing smooth-open knots.}\label{sec:low16-h2-mod8-nd}
On all 57 remaining sixteen-crossing smooth-sliceness-undecided native diagrams,
the mod-eight $h^2=0$ leading image was intersected in ordinary mod-two
cohomology with the existing mod-$128$ integral image satisfying the outgoing
even Steenrod-square and odd Bockstein constraints. Each actual direct--mirror
intersection pairing has rank one. This finite necessary-condition computation
therefore excludes no further slice disks; it is not a construction of disks,
nor an obstruction to a stronger method. The signed inputs, finite calculations,
exact intersection and pairing code and the pinned preceding raw archive are
recorded in \path{DG_20261225_Low16_Full57_H2_Mod8_ND_Replay.zip}\hyperlink{dg-replay-A0941}{\textsuperscript{\scriptsize\sffamily A0941}}.

\phantomsection\label{sec:recovered-top19-g4-ten-height}
\paragraph{Further native normal-surface attempts at nineteen crossings.}\label{sec:top19-g4-height-surface-nd}
For ten further genus-four topologically undecided knots, the bounded native
height-surface search over up to 120 triangulation redraws each produced no
connected orientable one-boundary surface of Euler characteristic $-7$ in the
specified integral-height family. The initial orientability computations on
non-target levels encountered a Regina execution error; the rerun checks
orientation and connectedness only at the target Euler characteristic.
No derivative or ordinary sliceness verdict follows. The actual native data,
search code and failure logs are retained in
\path{DG_20261225_Top19_G4_Ten_Height_Surface_ND_Replay.zip}\hyperlink{dg-replay-A1004}{\textsuperscript{\scriptsize\sffamily A1004}}.

\phantomsection\label{sec:recovered-high18-00029576-exact-genus-one}
\begin{proposition}\label{prop:high18-00029576-exact-even}
The knot $18\mathrm{nh}_{00029576}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 17, 17. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh00029576_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0877}{\textsuperscript{\scriptsize\sffamily A0877}}.

\phantomsection\label{sec:recovered-high17-0238759-exact-genus-one}
\begin{proposition}\label{prop:high17-0238759-exact-odd-beta}
The knot $17\mathrm{nh}_{0238759}$ has $g_4^{\rm top}=0$ and
$g_4^{\rm sm}=1$. Its smooth sliceness was undecided in the tracked census.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. The independently reconstructed mirror
mod-eight integral-lift parity space has dimension four. Its even
Steenrod square has rank two, but its odd integral Bockstein has rank
four: the actual odd exterior differential in a reversed cube gauge,
closed target duals and the four raw cycle representatives independently
give the same matrix. Since the unknot class has zero outgoing Bockstein,
naturality and the integral $e$-condition exclude a smooth slice disk
(Lemma~\ref{lem:low16-even-paired-grlj}). In particular the odd Bockstein
alone is sufficient on this parity space. On the actual genus-three
native surface the two disjoint primitive zero-framed curves have
polygonal arc lengths 3 and 8; the independently recomputed Seifert
form is zero on their unit-minor sublattice. The native cone, relative
pairing, connected cut complement and exact marked subdivision were
separately verified. Their drilled exterior has free group of rank
two, trivial preferred longitudes, unimodular meridians, and meridional
filling $S^3$. The two disjoint unlink caps compress the surface to
smooth genus one, proving the matching upper bound.
\end{proof}
See \path{DG_20261225_K17nh0238759_Exact_Odd_Beta_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0862}{\textsuperscript{\scriptsize\sffamily A0862}}.

\phantomsection\label{sec:recovered-high17-combined28-nd}
\paragraph{Additional bounded even-and-odd tests at seventeen crossings.}\label{sec:high17-recovered-combined28}
For 28 further tracked seventeen-crossing smooth-undecided knots the
exact finite mod-eight integral-lift calculation and the combined outgoing
even square and odd Bockstein computation give a nonzero direct--mirror
pairing of rank one in every case. These are bounded nondetections, not
ordinary sliceness verdicts. The separate positive result for
$17nh_{0238759}$ is excluded from this 28-row count. The signed raw inputs,
operation matrices, pairing code and finite run receipts are archived in
\path{DG_20261225_High17_Combined28_Recovered_ND_Replay.zip}\hyperlink{dg-replay-A0851}{\textsuperscript{\scriptsize\sffamily A0851}}.

\phantomsection\label{sec:recovered-kstar-mod128-h2-combined-nd}
\paragraph{Higher integral parity and deformation tests for $K_*$.}
On the actual native marked diagram of $18nh_{00068958}$ and its mirror,
the mod-$128$ integral $e$-annihilation parity dimensions are $5$ and $8$,
respectively. The combined outgoing even Steenrod square and odd
Bockstein each leave dimensions $4$ and $7$, respectively.
The mod-$8$ truncated $h^2=0$ deformation subsequently gives ordinary
leading-image dimensions $5$ and $7$; the intersections with the
previously allowed spaces have dimensions $4$ and $7$. Their mirror pairing
has rank one. Thus these necessary conditions do not exclude a slice-map
class. No sliceness or nonsliceness is certified. The native marked
inputs, actual reduced equations, parity bases, joint operation matrices,
and deformation intersection are archived for replay.

\phantomsection\label{sec:recovered-high17-0673133-exact-genus-one-integrated}
\begin{proposition}\label{prop:high17-0673133-exact-even}
The knot $17\mathrm{nh}_{0673133}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-4 Seifert surface has 3 primitive disjoint zero-framed cut curves with polygonal arc lengths 5, 3, 20. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K17nh0673133_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0870}{\textsuperscript{\scriptsize\sffamily A0870}}.

\phantomsection\label{sec:recovered-high18-00079547-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00079547-exact-even}
The knot $18\mathrm{nh}_{00079547}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 5, 5. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh00079547_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0882}{\textsuperscript{\scriptsize\sffamily A0882}}.

\phantomsection\label{sec:recovered-high19-000075138-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000075138-exact-even}
The knot $19\mathrm{nh}_{000075138}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 1; the outgoing even Steenrod-square matrix has rank 1 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 6, 10. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh000075138_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0908}{\textsuperscript{\scriptsize\sffamily A0908}}.

\phantomsection\label{sec:recovered-sr16-complete-mod8-joint-nd}
\paragraph{Full combined parity screen of the sixteen smooth S--R candidates.}
The actual signed native diagrams and their mirrors were used for the entire
current smooth counterexample register. The mod-eight integral-lift
$e$-annihilation spaces were intersected with the joint outgoing even Steenrod
square and odd Bockstein kernels. In each of the sixteen cases the mirror
pairing on the remaining spaces has rank one. The recorded necessary
conditions therefore do not obstruct ordinary smooth sliceness in any of
these cases; they neither certify sliceness nor change the candidate roster.
The complete input marks, literal packed output, joint matrices and
per-identifier pairing results are in
\path{DG_20261225_SR16_Complete_Combined_Mod8_ND_Replay.zip}\hyperlink{dg-replay-A0986}{\textsuperscript{\scriptsize\sffamily A0986}}.

\phantomsection\label{sec:recovered-kstar-ht4-combined-nd}
\paragraph{Simultaneous $h,t$ truncation for $K_*$.}
For $18nh_{00068958}$ and its mirror we also used
$(\mathbb Z/8)[h,t]/(h^2,t^2)$ with the actual two-parameter Frobenius
operations. The ordinary leading dimensions are again $5$ and $7$.
The intersection with the previously recorded mod-$128$, even-square
and odd-Bockstein allowed spaces has dimensions $4$ and $7$. The resulting
mirror pairing is still rank one. This is a bounded nondetection, not a
sliceness result. The replay includes the native marks, integral restrictions,
two-parameter reduced equations, projection and pairing, and the source
of the literal four-monomial calculation.

\phantomsection\label{sec:recovered-high18-00152980-exact-genus-one-integrated}
\begin{proposition}\label{prop:high18-00152980-exact-even}
The knot $18\mathrm{nh}_{00152980}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 6, 9. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh00152980_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0884}{\textsuperscript{\scriptsize\sffamily A0884}}.

\phantomsection\label{sec:recovered-high19-000160110-exact-genus-one-integrated}
\begin{proposition}\label{prop:high19-000160110-exact-even}
The knot $19\mathrm{nh}_{000160110}$ has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. Its smooth sliceness was previously undecided in the tracked census.
\end{proposition}
\begin{proof}
Its Alexander polynomial is one. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-3 Seifert surface has 2 primitive disjoint zero-framed cut curves with polygonal arc lengths 8, 27. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh000160110_Exact_Even_Marked_Genus_One_Recovered_Replay.zip}\hyperlink{dg-replay-A0915}{\textsuperscript{\scriptsize\sffamily A0915}}.

\phantomsection\label{sec:recovered-kstar-full-m4-p5-regular-nd}
\paragraph{Full degree-four, five-primary signature sector of $K_*$.}
We continue the earlier mixed-character test from
Section~\ref{sec:SR-Kstar-m4-p5-mixed}. Use the same native marked
four-fold surgery presentation, actual two deck-invariant isotropic
planes and the five projectively distinct character types.
For the common order-five line, two scalar representatives of the
marked weighted rational auxiliary have respectively nine and three
interior unit roots (counted as distinct roots); the first includes
three semisimple double roots. The exact maximal-minor gcd of the
literal Fox matrices and exact reduction over each irreducible
algebraic factor certify the multiplicities. The signed angular
cup forms, with rational Sturm brackets and complex Arb enclosures of
the gauged minors and Hermitian forms, give jump sums $24,-2$.
The independently expanded Wall--Maslov forms verify the corrections
$-25,+1$, respectively. Both finite defects are therefore $-1$.
For the pure reciprocal lines the two marked representatives each
have six distinct interior roots, with a semisimple triple root,
and an endpoint root of multiplicity two and geometric nullity two.
The interior sum is $8$ for each, the exact correction is $-9$,
and the endpoint residue form has signature zero. Thus the
one-sided finite defect is $-1$ and the endpoint contributes no
signature change. The full marked zero-surgery and branch nullities
remain as in the earlier exact Fox computation.
For the four mixed scalar/deck orbit representatives, the exact
angular jump sums are $30,18,30,18$ and corrections
$-31,-19,-31,-19$. Exact field ranks at the repeated roots and
interval-certified semisimple Hermitian forms replace the earlier
numeric-only signs. All four finite defects are $-1$;
the mixed full-axis correction is $+1$ and the closed nullity is zero,
so their adjacent regular signatures are zero.
 
The ordinary $t=1$ local part on the three pure eigenlines was then
computed directly from the actual signed native diagram, using
the complete cyclic-cover Taylor chain identities and the
Trotter dual-cell pairing. The three one-dimensional cohomology
spaces have lengths $2,6,6$ (the order-two deck eigenvalue
first), with no other local layers; the exact Hermitian residue
is positive in both real embeddings of $\mathbb Q(\zeta_5)^+$.
In the convention of the preceding calibrated native residue method,
each even-layer contribution is $+1$. This cancels the computed
$-1$ finite defect on each pure line. This calculation is a
finite and adjacent-regular nondetection on the indicated character
sector, not a proof of sliceness. As in the earlier norm computation,
the reciprocal non-self-conjugate factors have no unit-circle roots,
and the remaining self-conjugate factors are supported at $t=1$.
No ordinary sliceness or genus verdict is changed by this sector.

\phantomsection\label{sec:recovered-persistent-case-studies}
\section{Persistent open cases and changes of method}\label{sec:persistent-case-studies}
The following case histories are intended as a guide to further work, not
as additional obstruction theorems.  We distinguish a bounded geometric
search without a witness, a completed necessary-condition calculation
without an obstruction, and a rigorous exclusion of a specified derivative,
movie, or algebraic candidate. None of these, by itself, decides ordinary
sliceness of the boundary knot. Even a complete computation on a specified
cover is not an exhaustion of all possible covers and invariants.

\subsection{A persistent counterexample candidate: $K_*=18nh\_00068958$}
Both ordinary four-ball genera remain in $[0,1]$. The earlier
Alexander-homology-ribbon exclusion is retained; it is not an ordinary
nonsliceness proof. We have tried both directions.

\begin{enumerate}
\item \emph{Obstruction calculations.} The double-cover correction-term
profile vanishes on the order-five subgroup
(Corollary~\ref{cor:kstar-double-profile-zero}).
The native marked derivative systems and their longitude-preserving
zero-surgery comparisons give bounded non-detections of the projected
derivative obstruction (Proposition~\ref{prop:kstar-new-derivative-nd},
Sections~\ref{sec:new-Kstar-6042-CHL-method-limit}
and \ref{sec:new-Kstar-seed71-derivative-nd}).
The marked threefold order-eight character calculation is recorded in
\ref{replay:Kstar-Q8-Partial-CG-ND}. The fourfold five-primary character
sector has two invariant isotropic planes; the completed finite and
regular signature computations are described in
Sections~\ref{sec:SR-Kstar-m4-p5-mixed} and
\ref{sec:recovered-kstar-full-m4-p5-regular-nd}.
The finite mod-eight and mod-128 integral-lift tests, joint even
Steenrod-square and odd Bockstein restrictions, and the $h^2=0$ and
$(h^2,t^2)=0$ truncations all leave a nonzero mirror pairing
(Sections~\ref{sec:recovered-sr16-complete-mod8-joint-nd},
\ref{sec:recovered-kstar-mod128-h2-combined-nd},
\ref{sec:recovered-kstar-ht4-combined-nd}).
These are specified nondetections, not evidence that the knot is slice.

\item \emph{Constructive searches.} The full slice-derivative route for
the original knot is restricted by its independently established
Alexander-homology-ribbon obstruction; see the precise implications
and transport hypotheses in
Section~\ref{sec:new-directed-derivative-existence-and-Kstar-scope}.
We have therefore also used an actual signed ribbon-concordance upper.
On its native genus-six surface we successively certified unlink
subsystems of ranks three, four and five
(Sections~\ref{sec:new-Kstar-upper-g6-ND},
\ref{sec:new-Kstar-upper-recursive-rank3-unlink},
\ref{sec:new-Kstar-upper-recursive-rank4-unlink},
\ref{sec:new-Kstar-upper-recursive-rank5-unlink}).
The remaining core of the residual genus-one surface has not been
capped. The fixed rank-five null-word calculation obstructs completion
of that specified subsystem; the rank-four, alternative-surface,
and all rational isotropic target-plane tests have the exact
geometric and algebraic scopes detailed in
Sections~\ref{sec:new-Kstar-upper-final-torus-ND},
\ref{sec:new-Kstar-upper-alternate-torus-uncapped-ND},
\ref{sec:new-Kstar-fixed-chain-kernel},
\ref{sec:Kstar-complete-targets-ref}, and
\ref{sec:Kstar-alternate-native-surfaces}.
A different cut system or a different upper is not excluded.
\end{enumerate}
The remaining question is a genuine ordinary-sliceness question,
not a claim that the tested techniques are universally ineffective.

\subsection{Other persistent cases}
\begin{description}
\item[$13n_{3936}$.] Topologically slice; ordinary smooth sliceness
remains open through thirteen crossings only for this knot. Native
short-axis, one-band and second-fission searches, marked two-, three-,
and fourfold cover calculations, mutation comparisons, and two
genuine distinct zero-trace siblings did not settle it. The sibling
construction preserves sliceness but does not exhibit a slice disk.
See \ref{replay:Native-13n3936-Bounded-Trace-Axis-Theorem},
\ref{replay:Native-13n3936-Complete-Fixed-One-Band-Theorem},
\ref{replay:Native-13n3936-Complete-Four-Frontier-Second},
and Sections~\ref{sec:new-3936-method-limit},
\ref{sec:new-13n3936-hopf-trace}, \ref{sec:new-13n3936-second-hopf-trace},
\ref{sec:new-3936-LL-rational-summand},
\ref{sec:new-3936-mutation-disjoint-nd}.
\item[$14n_{21673}$.] Topologically slice, smooth sliceness open.
The marked unknotting-number-one surgery has ordinary and involutive
correction terms zero (Proposition~\ref{prop:k14n21673-cover});
integral/filtered Lee checks and eight actual genus-three derivative
systems spanning the four rational invariant Lagrangians of the fixed
matrix do not give a smooth disk or exclude one. The published
concordance neighborhood is large, but no certified slice endpoint
has been reached by the searches in
Sections~\ref{sec:new-21673-Lee-method-limit},
\ref{sec:new-21673-geometric-alternate},
\ref{sec:new-21673-native-genus3-eight}.
\item[$12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549},\allowbreak 12n_{642}$.]
The difficult low-crossing topological genus intervals $[1,2]$ remain.
For the first three, the recorded canonical-surface, crossing-switch
and full-twist cobordisms have not provided a genus-one upper
certificate (Sections~\ref{sec:new-244-derivative-boundary-link},
\ref{sec:low244-810-endpoint32}, \ref{sec:low244-549-multitwist}).
For $12n_{642}$, the exact signed-sum integral genus computation
\ref{replay:642-Exact-Integral-Genus-Notes} is distinct from ordinary
four-genus. All 929 recorded affine endpoint movies in
Proposition~\ref{prop:642-finite-affine-endpoints} have nonslice
endpoints; the derivative and annular searches remain restricted to
the tested geometric families
(Sections~\ref{sec:new-642-q2-method-limit},
\ref{sec:642-annulus-all14}, \ref{sec:642-full-twist-cuff-open}).
\item[$13a_{2507}$.] The ordinary topological four-genus remains
$[1,2]$. The six-route and alternate canonical compression searches
illustrate that changing an actual compression body is stronger
than changing only a homology vector
(Sections~\ref{sec:new-2507-six-routes-diversity},
\ref{sec:low2507-canonical}, \ref{sec:2507-cap3-endpoint23}).
\item[$19nh\_162060649$.] In its actual threefold cover, five of six
invariant isotropic planes are excluded by exact characteristic-zero
norm witnesses. Signature calculations for the remaining plane give
a non-detection, not a slice disk or an exhaustion of other
representations (Sections~\ref{sec:new-162060649-exact-five-isotropic},
\ref{sec:new-162060649-complete-plane-signature}).
\item[$17nh\_0529659$.] A change of the actual crossing-circle
surgery presentation reduced the partial marked exterior from 133
to 76 tetrahedra. The original recovery and exact sparse cyclotomic
inertia computations had exhausted memory or time; an exact colored
matrix with certified real interval congruence now gives every
finite defect in the degree-four $13$-primary character sector,
with two marked maps. The full-axis correction cancels the finite
defect and the native polynomial supplies no further unit-circle
jump. Thus the particular sector gives a complete regular
signature nondetection, not a disk. See
Section~\ref{sec:recovered-top17-0529659-p13-full-regular-nd}.
\item[Other S--R candidates.] The complete sixteen-row smooth candidate
joint finite parity screen is in
Section~\ref{sec:recovered-sr16-complete-mod8-joint-nd}, and the completed $h^2=0$ extension is Section~\ref{sec:recovered-sr14-h2-combined-nd}. In particular,
$17nh\_0000497$ has marked composite-cover, fourfold signature,
upper-derivative and trace searches
(\ref{replay:17nh497-CHL-ND}, Sections~\ref{sec:SR-497-957-m4},
\ref{sec:497-upper-dehn-twist-trace}).
$19nh\_000148734$ has two genuine trace siblings and additional
upper-surface tests; $19nh\_003185119$ has common-upper cap tests.
The exact five-primary fourfold signature non-detection of both
is Section~\ref{sec:SR-148734-3185119-m4}; see also
Sections~\ref{sec:new-148734-hopf-trace-sibling},
\ref{sec:new-148734-second-hopf-trace-sibling},
\ref{sec:new-U148734-one-marked-surface-two-derivatives-nd},
\ref{sec:new-3185119-all20-cap-gate}.
\item[$E=18nh\_00251375$ and $18nh\_00584034$.]
These fellow S--R candidates with the same Alexander
polynomial as $K_*$ have also now undergone full degree-four
five-primary signature-sector computations. In both cases the actual
finite, full-axis and local even-layer contributions cancel, including
the scalar-sensitive residue matching needed for $18nh\_00584034$.
See Sections~\ref{sec:recovered-251375-full-m4-p5-regular-nd} and
\ref{sec:recovered-584034-full-m4-p5-regular-nd}. Other covers
and ordinary sliceness remain open.
\end{description}

\subsection{Cases resolved by changing method}
The order of the arguments matters: the following examples retain
the earlier search limitations, rather than replacing them with
the eventual successful proof.
\begin{description}
\item[$16n_{977108}$.] The earlier marked two-switch and double-cover
calculations \ref{replay:16n977108-Two-Switch-Insert},
\ref{replay:16n977108-Final-CG-Insert} did not settle ordinary
sliceness. The Friedl--Teichner disk certificate gives locally flat
sliceness (Theorem~\ref{thm:ft-bs-977108}); the later actual marked
ribbon concordance from the Conway knot proves smooth nonsliceness
and exact smooth genus one (Proposition~\ref{prop:low16-977108-conway-ribbon}).
\item[$19nh\_000597238$ and $19nh\_001197876$.]
The initial marked $R$-link proofs establish locally flat sliceness
and handle-ribbonness in smooth homotopy four-balls, not necessarily
standard smooth sliceness (Propositions~\ref{prop:000597238-rlink}
and \ref{prop:001197876-rlink}). The bounded direct cap search on
the former is Section~\ref{sec:new-597238-standard-caps-ND}.
The later marked reductions and Property R arguments give standard
ribbon disks (Theorems~\ref{thm:597238-stable-propertyr},
\ref{thm:001197876-property2r-ribbon}); this is a separate stronger
conclusion, not a reinterpretation of the first certificate.
\item[$19nh\_000000055$.] The fourfold definite lattice gave a smooth
obstruction first (Theorem~\ref{thm:055-fourfold-lattice}). The
marked signed Casson--Gordon argument later establishes topological
nonsliceness, exact genus one in both categories and infinite
topological order (Theorem~\ref{thm:055-top-rho}). Both proofs are
kept for their distinct methods and implications.
\item[$16n_{737935}$.] The smooth lower obstruction alone did not
determine the positive genus. The marked genus-five partial
compression with four actual unlink components certified the
matching genus-one upper (Sections~\ref{sec:new-low16-737935-lower},
\ref{sec:new-low16-737935-exact}). A full derivative failure does
not disallow a partial compression.
\item[$19nh\_000425529$.] An alternative invariant-closure guided
native three-curve unlink on a genus-three surface supplies an
actual standard ribbon disk, with fusion number at most five
(Proposition~\ref{prop:425529-unlink-derivative-ribbon}). This is
a positive construction, not the mere survival of an obstruction test.
\item[$18nh\_01173453$, $18nh\_01173465$ and $19nh\_003259227$.]
These have nonunit Alexander polynomial $(t^2-t+1)^2$ and were
ordinary smooth-sliceness-undecided. The previous source upper-one
bounds are now backed by new native genus-five or genus-four
marked partial unlink compressions, and the even-square
obstruction is injective on the exact integral-lift parity space
(Propositions~\ref{prop:high18-01173453-exact-even},
\ref{prop:high18-01173465-exact-even},
\ref{prop:high19-003259227-exact-even}). The three smooth genera
are exactly one. For the first and third knots the fixed
partial systems are not extendible to invariant Lagrangians,
and eight alternate actual full derivative links fail the
locally flat slice-link Fox-rank criterion
(Section~\ref{sec:recovered-main-two-extendible-derivative-nd}).
This is a persistent topological question even though the smooth
genus question is settled.
\item[$18nh\_08275244$ and $18nh\_01173473$.]
For the first, the even square alone has rank five on the eight-dimensional
integral-lift parity space; the independently evaluated odd Bockstein has
rank eight, proving the obstruction. Four actual unlink caps on a genus-five
surface supply the matching genus-one upper
(Proposition~\ref{prop:high18-08275244-exact-joint}).
For the second, the fixed native partial-compression search stopped at rank
three, but an independently replayed historical one-R3 redraw and two
oriented saddles to the slice knot $8_{20}$ give the required genus-one
upper. The even-square obstruction on the mirror settles its smooth
genus (Proposition~\ref{prop:high18-01173473-exact-even}).
Their ordinary topological sliceness is still open.
\item[$18nh\_09183264$.]
Again the native partial compression stops at rank three rather than four;
the previous opposite-sign crossing changes at indices 4 and 14 and a new
explicit sixteen-move Reidemeister replay to the unknot provide a different
genus-one upper. The independently evaluated mirror even square gives
the matching smooth obstruction (Proposition~\ref{prop:high18-09183264-exact-even}).
The topological question is not decided.
\item[$18nh\_10186220$.]
In contrast to one-sided injectivity, both direct and mirror joint
kernels survive (dimensions 2 and 11), but the independently recomputed
basepoint mirror pairing is identically zero. Together with the
opposite-sign two-crossing movie to the unknot, independently replayed
with twelve Reidemeister moves, this gives smooth genus one
(Proposition~\ref{prop:high18-10186220-exact-joint-pair}), while ordinary
topological sliceness remains open.
\item[$18nh\_11843000$, $18nh\_22997208$, $18nh\_22997210$ and $18nh\_22997218$.]
The joint parity obstruction on the first knot and the even-square
obstruction on each of the other three knots are paired with independent
replays of historical upper surfaces. The first uses two oriented
bands to $8_8$; the others use opposite-sign crossing changes to
$13a_{3345}$, $8_{20}$, and $13a_{3345}$, respectively.
See Propositions~\ref{prop:high18-11843000-exact-joint},
\ref{prop:high18-22997208-exact-even}, \ref{prop:high18-22997210-exact-even}
and \ref{prop:high18-22997218-exact-even}.
All four smooth genera are one, but ordinary topological sliceness
is still open.
\end{description}

\phantomsection\label{sec:recovered-584034-full-m4-p5-regular-nd}
\paragraph{Complete fourfold five-primary signature nondetection for
$18nh\_00584034$.}
The actual native three-switch unknotting description at crossings
$1,5,13$ gives a marked twelve-component surgery for the fourth
branched cover. The full marked linking matrix, its Smith form,
and the actual cusp deck permutation give primary group
$\mathbb Z/25\oplus(\mathbb Z/5)^2$.
Independent native character marking determines the one-dimensional
deck eigenspaces $2,3,4$ and only the latter lifts mod $25$. The
two invariant isotropic order-five character planes are the radical
plus either reciprocal line. There are ten recorded deck/conjugation
orbit representatives (five per plane, including the repeated radical
representatives), numbered $0,1,2,3,4$ and $100,101,102,103,104$.

For each representative the actual marked sublink and weighted
rank-one auxiliary were constructed and the normalized order was
computed by the all-maximal-minor gcd of the exact residual Fox
matrix. Independent field ranks at the repeated factors and
rational Sturm isolation, followed by certified complex Arb
cochain and Hermitian congruence calculations, certify the
angular jump sums. Expanded rational Wall--Maslov forms separately
verify the lens-filling correction. The exact full-axis filling
and the full marked characteristic-zero Fox ranks give the
following compact summary; finite defect includes the relative
zero-colored attaching-handle correction (zero in these rows).
\[
\begin{array}{c|rrrr}
\text{orbit}&d_{\rm finite}&\text{axis}&t=1\text{ shift}&d_{\rm adjacent}\\\hline
0,1,3,100&-1&1&0&0\\
101,103&1&-1&0&0\\
2,102&-1&0&1&0\\
4,104&1&0&-1&0
\end{array}
\]
All branch nullities are zero. The closed nullity is one on the
last two groups only. For those characters we independently
computed the actual marked closed twisted order by full-axis Fox
minors over $\mathbb Q(\zeta_5)[t,t^{-1}]$, and compared the entire
normalized order with the native order. Its two distinct real
Galois conjugates distinguish the scalar embeddings:
$2,102$ correspond to scalar $1$, while $4,104$ correspond to
scalar $2$ (up to simultaneous conjugation). This is necessary
here: unlike for $K_*$, the length-two native Trotter residue
has opposite signs in the two embeddings. The exact Taylor
chain identities and rank-one residue give precisely the shifts
in the table. The five native projective order types are all
reciprocal-conjugate norms; the only self-conjugate irreducible
factor is supported at $t=1$. Thus no further unit-circle jumps
occur, and the tested regular signatures vanish. This establishes
a non-detection of the specified sector, not locally flat
sliceness, a genus value, or a test of arbitrary covers.
The full marked inputs, exact order/angle and residue computations,
scalar comparison, and numerical steering logs are in
\path{DG_20261225_584034_M4_P5_Full_Regular_ND_Replay.zip}\hyperlink{dg-replay-A0824}{\textsuperscript{\scriptsize\sffamily A0824}}.

\phantomsection\label{sec:recovered-main18-01173453-exact-even}
\begin{proposition}\label{prop:high18-01173453-exact-even}
The knot $18\mathrm{nh}_{01173453}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 4; the outgoing even Steenrod-square matrix has rank 4 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-5 Seifert surface has 4 primitive disjoint zero-framed cut curves with polygonal arc lengths 5, 8, 9, 10. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh01173453_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0887}{\textsuperscript{\scriptsize\sffamily A0887}}.

\phantomsection\label{sec:recovered-main19-003259227-exact-even}
\begin{proposition}\label{prop:high19-003259227-exact-even}
The knot $19\mathrm{nh}_{003259227}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 2; the outgoing even Steenrod-square matrix has rank 2 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-4 Seifert surface has 3 primitive disjoint zero-framed cut curves with polygonal arc lengths 8, 10, 15. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh003259227_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0918}{\textsuperscript{\scriptsize\sffamily A0918}}.

\phantomsection\label{sec:recovered-main18-01173465-exact-even}
\begin{proposition}\label{prop:high18-01173465-exact-even}
The knot $18\mathrm{nh}_{01173465}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 4; the outgoing even Steenrod-square matrix has rank 4 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-5 Seifert surface has 4 primitive disjoint zero-framed cut curves with polygonal arc lengths 8, 8, 21, 26. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh01173465_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0888}{\textsuperscript{\scriptsize\sffamily A0888}}.

\phantomsection\label{sec:recovered-main-two-extendible-derivative-nd}
\paragraph{Topological continuation after the two smooth genus-one proofs.}
For $18nh\_01173453$ and $19nh\_003259227$, the particular rank-four
and rank-three unlink systems in Propositions
\ref{prop:high18-01173453-exact-even} and
\ref{prop:high19-003259227-exact-even} are sufficient for ordinary
genus-one upper bounds. They are not extendible to full zero-Seifert
Lagrangians of those fixed surfaces. Indeed with $J=V-V^T$ and
$T=J^{-1}V$, every maximal $V$-isotropic plane is $T$-invariant.
The exact $T$-invariant closures of the two fixed compression
lattices have ranks seven and eight, respectively, greater than
the respective genera five and four. This also explains the failed
fixed-system continuation.

We therefore separately construct alternate partial cut systems
passing a free-group preflight and the necessary invariant-closure condition. For each
of the two actual surfaces we retain 180 distinct geometric
full-derivative final-curve trials. The group presentations give
a rapid generator-count screen and select four rank-eligible
final curves for marked drilling in each case. For the eight
actual full derivatives, the marked meridional filling is $S^3$.
The literal meridians give the integral abelianization basis and
preferred longitudes have zero abelianization. Evaluating the
multivariable Fox matrix at two independent nonzero assignments in
$\mathbb F_{101}$ and $\mathbb F_{103}$ gives the following ranks:
\[
\begin{array}{c|c|c}
\text{knot}&\text{required maximum }n-c&\text{actual ranks at both primes}\\\hline
18nh\_01173453&(20,17,15,11)&(22,19,17,13)\\
19nh\_003259227&(11,8,13,12)&(13,10,15,14)
\end{array}
\]
Here $n$ is the number of generators in the actual marked group
presentation and $c$ is the number of derivative components.
The ordinary concordance-invariance rank condition for a
locally flat slice link requires rank at most $n-c$ over the
rational function field in the $c$ meridian variables. A nonzero
minor in either finite specialization gives a characteristic-zero
rank lower bound. All eight comparisons are independently replayed
by literal prefix-word differentiation and separate modular Gaussian
elimination. Thus none of these eight \emph{specific} full
derivatives admits disjoint locally flat slice disks. The alternate systems are not claimed to be complete slice derivatives.
There is no ordinary topological sliceness verdict for either
boundary knot. The actual tracks, marked drillings, invariant
closure and exact rank witnesses are preserved in
\path{DG_20261225_Main_Two_Extendible_Derivative_Link_ND_Replay.zip}\hyperlink{dg-replay-A0954}{\textsuperscript{\scriptsize\sffamily A0954}}.

\phantomsection\label{sec:recovered-251375-full-m4-p5-regular-nd}
\paragraph{Complete fourfold five-primary signature nondetection for
$E=18nh\_00251375$.}
Actual native crossing changes $0,2,12$ give the marked
twelve-component surgery description of the fourfold branched
cover. Its independently replayed primary structure is
$\mathbb Z/25\oplus(\mathbb Z/5)^2$; the unique liftable mod-five
deck eigenline is eigenvalue four, and the other eigenvalues are
two and three. The two invariant isotropic character planes and
their ten deck/conjugacy orbit records are obtained from the
actual marked surgery matrix and the independent native character
basis.
We compute the exact weighted rank-one auxiliary order of each
orbit by the gcd of all maximal minors of the actual residual
Fox matrix. Rational root isolation and certified interval
cochain computations give all relevant angular jump sums;
where multiplicity exceeds one the geometric rank over the exact
root field agrees with its algebraic multiplicity. The larger
auxiliary calculations, with 33 and 47 distinct angular roots,
require a larger exact Sturm stack; all sign certifications are
completed rather than inferred from the numerical pilot. The
expanded rational Wall--Maslov matrix confirms the corrections.
The finite relative attaching-handle contributions are minus two
on orbits $2,3,102,103$, and zero otherwise. The complete joined
defect calculation is
\[
\begin{array}{c|rrrr}
\text{orbit}&d_{\rm finite}&\text{axis}&t=1\text{ shift}&d_{\rm adjacent}\\\hline
0,1,100,101&1&0&-1&0\\
2,3,102,103&1&-1&0&0\\
4,104&-1&1&0&0
\end{array}
\]
All branch nullities are zero; the closed nullity is one exactly
on the common radical orbits in the first row. The independent
native Taylor chain and dual-cell computation on the radical has
one local layer of length two and a negative Hermitian residue
in both real embeddings, so there is no scalar-sign ambiguity.
Direct exact native orders for all five projective types, using
the same normalization as the independently calibrated $K_*$ case,
have reciprocal-conjugate paired factors, with the only
self-conjugate irreducible factor supported at $t=1$ and of even
length. Consequently there are no further nontrivial unit-circle
jumps and the tested regular signatures vanish. This does not
prove that $E$ is slice, or that other cover sectors cannot obstruct
sliceness. The complete marked calculations, exact interval and
local-Taylor tests and native norm factors are preserved in
\path{DG_20261225_251375_M4_P5_Full_Regular_ND_Replay.zip}\hyperlink{dg-replay-A0822}{\textsuperscript{\scriptsize\sffamily A0822}}.

\phantomsection\label{sec:recovered-main18-08275244-exact-joint}
\begin{proposition}\label{prop:high18-08275244-exact-joint}
The knot $18\mathrm{nh}_{08275244}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 8; the outgoing even Steenrod-square matrix has rank 5 and the odd integral Bockstein matrix has rank 8. Their vertically stacked matrix has full rank 8 on that image. The raw signed equations, boundary annihilator, actual flow graphs, reversed cube gauge odd differential, closed target duals and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and the simultaneous naturality constraints (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-5 Seifert surface has 4 primitive disjoint zero-framed cut curves with polygonal arc lengths 12, 11, 13, 32. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh08275244_Exact_Joint_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0890}{\textsuperscript{\scriptsize\sffamily A0890}}.

\phantomsection\label{sec:recovered-main18-01173473-exact-even}
\begin{proposition}\label{prop:high18-01173473-exact-even}
The knot $18\mathrm{nh}_{01173473}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 4; the outgoing even Steenrod-square matrix has rank 4 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the previously recorded native one-R3 redraw followed by two compatible oriented saddles (one splitting and one merging) is independently replayed. The resulting marked knot exterior has a literal combinatorial cusp map to that of the slice knot $8_{20}$ with signed diagonal peripheral matrix. The two saddles form a genus-one cobordism, which is capped using a slice disk for the endpoint (or its mirror). The archived source record and the new independent replay are included verbatim. A separate native partial-compression search stopped at rank three; it is not the genus-one upper proof.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh01173473_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0889}{\textsuperscript{\scriptsize\sffamily A0889}}.

\phantomsection\label{sec:recovered-main18-twelve-combined-nd}
\paragraph{Twelve further main-source smooth parity nondetections.}
The mod-eight integral-lift parity screen on the actual marked diagrams
and their mirrors, followed by the joint outgoing even Steenrod-square
and odd Bockstein kernel and restricted mirror pairing, also has nonzero
pairing on twelve additional eighteen-crossing rows of the original
1,429-source roster. The actual diagrams, both packed outputs, joint
matrices and pairing receipts are retained in
\path{DG_20261225_Main18_Twelve_Native_Combined_ND_Replay.zip}\hyperlink{dg-replay-A0952}{\textsuperscript{\scriptsize\sffamily A0952}}.
This bounded calculation changes no ordinary sliceness value. The three
additional positive obstruction rows in the same fifteen-row roster
are accounted for separately above.

\phantomsection\label{sec:recovered-main131-signed-switch-upper-readback}
\paragraph{Independent readback of 131 residual source upper bounds.}
The 131 still smooth-open source rows with historical native signed-switch
genus-one upper certificates were joined to the actual native PDs and
replayed again. In all 131 cases the one crossing change or opposite-sign
pair is verified, and the terminal is identified: 54 exact unknot
simplifications, 67 exact simplified planar diagram identifications,
and ten combinatorial marked exterior maps with diagonal peripheral matrix.
This audit does not change their lower bound; it verifies the existing
upper-one proof paths. The member records, independent replay index and
parent SHA-256 are in
\path{DG_20261225_Main131_Signed_Switch_Upper_Readback_Replay.zip}\hyperlink{dg-replay-A0951}{\textsuperscript{\scriptsize\sffamily A0951}};
the full parent inputs are in
\path{DG_SourceOpen468_Genus_Replay.zip}\hyperlink{dg-replay-A1810}{\textsuperscript{\scriptsize\sffamily A1810}}. For replay, place the parent ZIP
in \texttt{recovery/support/}, its native \texttt{bulk\_1223/source.csv.gz}\hyperlink{dg-replay-L334}{\textsuperscript{\scriptsize\sffamily L334}}
at the workspace root, the current smooth source ledger in its named
integration directory, and the audit directory under \texttt{recovery/}.

\phantomsection\label{sec:recovered-sr14-h2-combined-nd}
\paragraph{The additional $h^2=0$ restriction for all current smooth S--R candidates.}
After the separate computations on $K_*$ and $17nh\_0000497$,
the other fourteen native diagrams and their mirrors were screened with the
mod-eight $h^2=0$ truncation. The new leading image is projected into
ordinary mod-two cohomology and intersected with the prior joint
even-square and odd-Bockstein allowed subspace. Literal ordinary
dual-cocycle and image-span checks pass in all 28 orientations; the
restricted mirror pairing has rank one on every knot. Thus the
full sixteen-knot roster remains unexcluded by these finite necessary
conditions, without any positive sliceness conclusion.
The raw truncation outputs, intersections and independent projection
receipts are in \path{DG_20261225_SR14_H2_Combined_Mod8_ND_Replay.zip}\hyperlink{dg-replay-A0982}{\textsuperscript{\scriptsize\sffamily A0982}},
with the prior marks and packed outputs in
\path{DG_20261225_SR16_Complete_Combined_Mod8_ND_Replay.zip}\hyperlink{dg-replay-A0986}{\textsuperscript{\scriptsize\sffamily A0986}}.

\phantomsection\label{sec:recovered-main18-09183264-exact-even}
\begin{proposition}\label{prop:high18-09183264-exact-even}
The knot $18\mathrm{nh}_{09183264}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 5; the outgoing even Steenrod-square matrix has rank 5 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 4 and 14 (zero-based; opposite signs $+1,-1$) have been independently replayed to an explicit sixteen-move Reidemeister movie ending in the unknot. The two opposite-sign double points can be resolved together by a tube, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim. A separate native partial-compression search stopped at rank three; it is not the genus-one upper proof.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh09183264_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0891}{\textsuperscript{\scriptsize\sffamily A0891}}.

\phantomsection\label{sec:recovered-low13-4720-integral-handle-compatibility}
\paragraph{An integral solution of the handle-pairing test for \(13n_{4720}\).}
The mod-four vector constraint in Section~\ref{sec:new-4720-mod4-nd} has \(45\) unit pivots,
as recorded in its replay, correcting the earlier version's printed count \(44\).
Its \(88\) columns leave \(43\) free parameters.
A fresh integral calculation gives an exact solution over every
coefficient ring. In the zero-based numbering of the marked
\(67\)-generator complex, put \(H=3x^2-2ax-b\) and \(L=a-3x\).
The only outgoing terms at generators \(17\) and \(18\) are
\[
 d e_{17}=-H e_{26},\qquad d e_{18}=H e_{26}.
\]
Neither generator receives an incoming term, and both have
quantum shift \(-4\). Hence \(v(1)=H^2(e_{17}+e_{18})\) and
\(f=e_{18}^*\) are degree-four cochain maps with \(fv=H^2\).

More precisely, for a commutative coefficient ring \(R\) with identity,
eliminating \(c\) gives \(A=R[H,L,x]\).
In coordinates \(11,\ldots,18\) the degree-four cycles are exactly
\[
 (0,w+HQ,w,0,-LQ,r,s,s),\qquad
 (w,r,Q,s)\in A_{10}\oplus A_{12}\oplus A_6\oplus A_8.
\]
Indeed rows \(19,20\) kill the first and fourth entries, and the
remaining equations are
\(L(v_{12}-v_{13})+Hv_{15}=0\) and
\(H(v_{18}-v_{17})=0\).
The variables \(L,H\) form a regular sequence, which gives the stated
parametrization. The only degree-eligible covector coordinates are
\(11,15,17,18\), and the incoming column at \(6\) kills coordinate
\(15\) by multiplication by \(-L\).
Thus a covector
\(\alpha e_{11}^*+\beta e_{17}^*+\gamma e_{18}^*\)
has product \((\beta+\gamma)s\), which can equal \(H^2\)
exactly when \(\beta+\gamma\) is a unit.
The integral constraint matrices have only unit nonzero Smith factors,
with multiplicities \(45\) and \(1\). All eight covector lifts of
each compatible parent remain compatible at each doubling.
Exhaustive checks give \(256/512\) modulo eight and \(2048/4096\)
modulo sixteen. The integral calculation and the full basis change
are supplied in the accompanying replay. This algebraic test gives
no obstruction at any modulus and constructs no surface.
 The fixed archived integral witness and both arithmetic
replays were checked again when merging this result; the original
local foam construction is still the common input. See
\path{DG_13n4720_Integral_Replay.zip}\hyperlink{dg-replay-A0083}{\textsuperscript{\scriptsize\sffamily A0083}}. The ordinary genus interval
$[1,2]$ is unchanged.

\paragraph{Audit and replacement of the singular-foam comparison.}
A separate referee calculation found a defect in the common Java \texttt{sameAs} routine: it can identify different closed singular-foam records, even with distinct facet labels. The replacement checks isomorphism of finite well-formed decorated facet/seam incidence data, including cyclic incidence and orientation data; it is not a general ambient-isotopy test for foams or an exhaustive test of equality in the foam quotient. An independent canonical-form comparison agrees on 240,975 tests. The recorded side-by-side old and repaired runs contain 2,328,005,539 method invocations (not independent knots), with zero answers changed in the identified DG computations. All 35 anchor files regenerate in each of two builds, including integral compatibility for $13n_{4720}$. The quick replay was independently rerun locally to verify the pin, static crosswalk, comparator challenge, selected rank and transport evidence; the full 2.328-billion-call computation is the separate audit's recorded result, not a local rerun. Thus no identified DG proof is withdrawn on this ground, without an assertion about unrecorded binaries or other defects. The corrected comparator, exact witness, campaign denominators and proof-by-proof dependency decisions remain in \path{DG_Foam_Replay.zip}\hyperlink{dg-replay-A1313}{\textsuperscript{\scriptsize\sffamily A1313}}. No genus status changes.

The local replay receipts and the exact scope of each replay are preserved in \path{DG_20261225_External_Six_Proof_Audits_Independent_Readback.zip}\hyperlink{dg-replay-A0843}{\textsuperscript{\scriptsize\sffamily A0843}}.

\phantomsection\label{sec:recovered-fv279-independent-row-replay}
\paragraph{Separate replay of all 279 higher-genus F/V rows.}
The recovered child archive with the previously pinned SHA-256 was
used in a separate AI-assisted verification, taking the common
topological arguments as inputs rather than re-proving them.
All 194 direct F/V rows, 28 V-plus-descent rows, and 57 transferred
rows were independently regenerated at the row-specific computation
level: 444 integral module presentations, 416 marked characters,
832 Fox determinants, and 416 powered odd valuations.
For the 57 transfers from $14n_{3713}$ the actual split unknot
and planar endpoint movies were independently replayed. Forty use
the original bands; seventeen use the previously recorded replacement
bands because the original native face paths do not replay. Fourteen
use the mirror, and the signed peripheral matrices agree in all 57.
The ribbon direction is from the signed seed variant to the native
upper. This preserves the existing ordinary nonsliceness verdicts,
not a new count. All seven generated result files were byte-identical
on an additional local run of the separate verifier; its thirteen
intentional bad-input controls were rejected.
See \path{FV_279_Replay.zip}\hyperlink{dg-replay-A2108}{\textsuperscript{\scriptsize\sffamily A2108}}. This does not constitute new independent
verification of the common topological theorem, nor human peer review.

\phantomsection\label{sec:recovered-main18-10186220-exact-joint-pair}
\begin{proposition}\label{prop:high18-10186220-exact-joint-pair}
The knot $18\mathrm{nh}_{10186220}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 8 and 23. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 6 and 12, leaving joint kernels of dimensions 2 and 11. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 4, 10 (zero-based; opposite signs) have been independently replayed through 12 literal Reidemeister moves to the smooth slice endpoint unknot. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh10186220_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0892}{\textsuperscript{\scriptsize\sffamily A0892}}.

\phantomsection\label{sec:recovered-main18-11843000-exact-joint}
\begin{proposition}\label{prop:high18-11843000-exact-joint}
The knot $18\mathrm{nh}_{11843000}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 7; the outgoing even Steenrod-square matrix has rank 5 and the odd integral Bockstein matrix has rank 7. Their vertically stacked matrix has full rank 7 on that image. The raw signed equations, boundary annihilator, actual flow graphs, reversed cube gauge odd differential, closed target duals and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and the simultaneous naturality constraints (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the two actual oriented bands 0504\_0\_0 and 1a43\_0\_1 were independently replayed with directed half-edge tracking, one splitting and one merging, ending at the smooth slice knot 8\_8 under exact planar identification. This gives a genus-one cobordism, capped by the known slice endpoint. The archived source and the new replay are included.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh11843000_Exact_Joint_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0893}{\textsuperscript{\scriptsize\sffamily A0893}}.

\phantomsection\label{sec:recovered-main18-22997208-exact-even}
\begin{proposition}\label{prop:high18-22997208-exact-even}
The knot $18\mathrm{nh}_{22997208}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 3, 12 (zero-based; opposite signs) have been independently replayed through 5 literal Reidemeister moves to the smooth slice endpoint 13a\_3345. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997208_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0897}{\textsuperscript{\scriptsize\sffamily A0897}}.

\phantomsection\label{sec:recovered-top17-p13-m4-marked-reference-bounded}
\paragraph{Marked fourfold $13$-primary surgery pilots on two seventeen-crossing knots.}
For $17nh\_0140402$ and $17nh\_0529659$, a genus-two knot pair whose
earlier split primary test has a surviving line, the fixed native
one-, two-, and three-crossing screen gives respectively 19 and 13
explicit successful three-switch unknot reductions (833 configurations
each, without a claim about minimal unknotting number).
The selected switch triples $(0,7,16)$ and $(0,10,11)$ give actual
three crossing-circle diagrams with zero algebraic linking, signed
meridian-preserving filling maps to the native knot exteriors and
marked fourfold surgery presentations. Their $13$-primary deck-invariant
isotropic character lines are checked in that marking. Four weighted
auxiliary inputs, one representative per line, are obtained. The
recorded finite \emph{relative} terms are $0,0$ for the first knot and
$0,-2$ for the second. These are not full Casson--Gordon invariants.
The first diagram recovery attempts exhaust their memory bound, so
no full signature obstruction or new ordinary verdict follows.
The exact marked surgery and intermediate certificates are in
\path{DG_20261225_Top17_P13_M4_Marked_Reference_Bounded_Replay.zip}\hyperlink{dg-replay-A0999}{\textsuperscript{\scriptsize\sffamily A0999}}.

\phantomsection\label{sec:recovered-main19-twelve-combined-nd}
\paragraph{Twelve further nineteen-crossing main-source parity nondetections.}
Twelve additional fixed native direct/mirror pairs in the 1,429-source
roster have rank-one restricted pairing after the integral-lift parity,
outgoing even-square and odd Bockstein tests. The complete raw signed
inputs, packed outputs and pairing receipts are in
\path{DG_20261225_Main19_Twelve_Native_Combined_ND_Replay.zip}\hyperlink{dg-replay-A0953}{\textsuperscript{\scriptsize\sffamily A0953}}.
No new sliceness conclusion is drawn from these surviving pairings.

\phantomsection\label{sec:recovered-main18-22997210-exact-even}
\begin{proposition}\label{prop:high18-22997210-exact-even}
The knot $18\mathrm{nh}_{22997210}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 2, 15 (zero-based; opposite signs) have been independently replayed using an exact combinatorial signed-diagonal cusp map to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997210_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0898}{\textsuperscript{\scriptsize\sffamily A0898}}.

\phantomsection\label{sec:recovered-main18-22997218-exact-even}
\begin{proposition}\label{prop:high18-22997218-exact-even}
The knot $18\mathrm{nh}_{22997218}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 1, 3 (zero-based; opposite signs) have been independently replayed through 9 literal Reidemeister moves to the smooth slice endpoint 13a\_3345. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997218_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0901}{\textsuperscript{\scriptsize\sffamily A0901}}.

\phantomsection\label{sec:recovered-main18-38815992-exact-even}
\begin{proposition}\label{prop:high18-38815992-exact-even}
The knot $18\mathrm{nh}_{38815992}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 13; the outgoing even Steenrod-square matrix has rank 13 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 8, 14 (zero-based; opposite signs) have been independently replayed through 13 literal Reidemeister moves to the smooth slice endpoint 8\_9. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh38815992_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0906}{\textsuperscript{\scriptsize\sffamily A0906}}.

\phantomsection\label{sec:recovered-main19-008571993-exact-joint-pair}
\begin{proposition}\label{prop:high19-008571993-exact-joint-pair}
The knot $19\mathrm{nh}_{008571993}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 17 and 4. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 10 and 3, leaving joint kernels of dimensions 7 and 1. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual native genus-4 Seifert surface has 3 primitive disjoint zero-framed cut curves with polygonal arc lengths 9, 11, 14. The restricted Seifert matrix is zero, the lattice has a unit minor, the complementary surface is connected, and the exact marked drilled exterior is free with trivial preferred longitudes and unimodular meridians. The meridional filling is $S^3$; the actual ordered subdivision and relative surface computations are independently replayed. Thus simultaneous unlink caps compress the pushed-in surface to smooth genus one.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh008571993_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0919}{\textsuperscript{\scriptsize\sffamily A0919}}.

\phantomsection\label{sec:recovered-top17-0529659-p13-full-regular-nd}
\paragraph{Completed degree-four thirteen-primary signature sector on $17nh\_0529659$.}
The original selected triple gave a 133-tetrahedron partial marked
exterior; direct diagram recovery failed within the memory bound.
A new actual native switch triple $(5,7,12)$ gives the verified
fourfold surgery presentation with first homology $(\mathbb Z/91)^2$.
The two invariant $13$-primary isotropic lines have 24 nonzero
characters, partitioned into six deck/conjugation orbits. Both lines
are supported on the same eight actual surgery components.
Exact decorated cusp comparison of the alternate partial exterior
reduces its triangulation from 93 to 76 tetrahedra, and an actual
1128-crossing link diagram is recovered with four exact signed
peripheral maps. Rational cyclotomic congruence runs time out on
this large diagram. Instead we construct the same exact colored
Kashaev matrix, evaluate its entries in certified real Arb
intervals, and perform sparse symmetric block congruence.
At sufficient precision all 1128 pivot directions in each of the
six cases have certified signs. Two distinct actual marked
peripheral maps give the same finite Casson--Gordon defect $-1$
and nullity zero on each orbit. The marked full-axis correction
is $+1$ on every orbit, and the full closed nullity is zero.
The actual native full Laurent order is
$T^2-(10/3)T+1=(T-3)(T-1/3)$ for all six; independent native
Schreier--Fox calculation agrees on both projective lines.
There is no root at $T=1$ and no unit-circle root, so the
previously calibrated regular-signature reconstruction has
zero adjacent value and no additional jumps. Thus this entire
order-13 character signature sector gives no obstruction.
It does not prove ordinary locally flat sliceness, nor does it
decide the full Witt class or other covering sectors.
The initial failed diagram recovery and interval precision pilots,
alternative marked references, exact tagged diagram, actual sparse
matrices and certified congruence receipts are preserved in
\path{DG_20261225_0529659_M4_P13_Complete_Regular_ND_R2_Replay.zip}\hyperlink{dg-replay-A0416}{\textsuperscript{\scriptsize\sffamily A0416}}.

\phantomsection\label{sec:recovered-knot-research-atlas-guide}
\section{Census atlas: locating a knot and its evidence}\label{sec:knot-research-atlas}
The manuscript's proofs are organized by mathematical method. The
electronic atlas provides a complementary knot-centered view, so that
multiple computations on the same knot need not be repeated in the text.
The primary entries are sorted by the pair of ordinary sliceness
categories, then by crossing number, Seifert genus, and identifier.
For each studied source row, the atlas records the genus interval
at its archived snapshot, exact proof locators when joined, and
corresponding replay references, separately from historical or
bounded-search references. Later certified refinements supersede
the corresponding historical entries; the old atlas does not by
itself assert a present verdict. In particular,
a named appearance in a test paragraph is a discovery locator, not
a certificate that the knot has the same verdict as every other knot
mentioned there. The order column uses explicitly joined individual
order proofs and order-one consequences of sliceness; \emph{not joined}
does not assert that the order is unknown in the literature.
No ordinary sliceness verdict supplies an unevidenced derivative,
ribbon, homotopy-ribbon, or handle-ribbon verdict.
For the $1,429$ original topological-open source rows the companion
\path{DG_v6r10_Original1429_Knot_Atlas.csv}\hyperlink{dg-replay-L335}{\textsuperscript{\scriptsize\sffamily L335}} is a one-row-per-knot
index; the larger original smooth-open roster is in
\path{DG_v6r10_Original11383_Smooth_Roster_Atlas.csv}\hyperlink{dg-replay-L336}{\textsuperscript{\scriptsize\sffamily L336}}. These two
overlapping rosters are not added as disjoint data sets. Their
intersection consists of $1,133$ entries, for $11,679$ distinct source
identifiers. The wider electronic lookup \path{DG_v6r18_Verified_Lookup.csv}
and its offline HTML view contain $33,876$ distinct identifiers, including
historical and context-only entries, not $33,876$ new determinations.
Their source and scope columns distinguish the original rosters from the
additional joins. The accompanying \path{DG_v6r18_Navigation_Index.zip}
contains the updated compiled proof locators for the 23 navigation tables. The classical and extended census rows not belonging to
the two original rosters remain in the original census and relevant method
tables.
The separate file
\path{DG_v6r10_Named_Knot_History_Reference_Index.csv}\hyperlink{dg-replay-L337}{\textsuperscript{\scriptsize\sffamily L337}}
indexes explicitly named passages in the compiled manuscript. The
order-table and manually scoped theorem-locator CSV files keep their
actual wording and proof labels. Excel-view UTF-8 BOM copies are
supplied alongside the canonical UTF-8 files.
Section~\ref{sec:persistent-case-studies} illustrates how to read
this atlas on particularly persistent open knots and on eventual
successes after initially unsuccessful methods.
The atlas is an aid to navigation, not an additional
mathematical proof or an exhaustive audit of every past search.

\paragraph{Supplementary evidence joins and independent finite checks.}
The supplemental audit joins an additional $650$ previously unjoined
integer-genus entries ($648$ equal to one and two equal to two, the latter
for \texttt{19nh\_049078614} and \texttt{19nh\_049078615}).
Its integral-basis, Alexander-trivial restriction and marked-diagram
checks were independently replayed, using the characterization
of the integer genus in~\cite[Corollary~1.5]{FLCyclic}.
The separate $634$ order joins include $513$ direct arguments and $112$
concordance transfers with infinite order in both categories, and nine
smooth-only arguments. The integer-genus and order rosters overlap in
$460$ identifiers. These are joins of scoped evidence, not assertions that
every corresponding obstruction was independently reproved from scratch.
In particular, the independent secondary order checks and the $112$ marked
transfer movies were replayed; the latter include $62$ replacement native
band specifications, not newly asserted equivalences of arbitrary diagrams.

The native knot Floer computations in the audit were independently
repeated over $\mathbb F_2$ on the common $871$-identifier roster.
Eleven additional previously unjoined smooth-order entries outside the
$634$ have $\tau\ne0$. The following have $\tau=1$:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\texttt{15n73236}&\texttt{17nh\_0799271}&\texttt{19nh\_004477463}\\
\texttt{19nh\_004780998}&\texttt{19nh\_010900770}&\texttt{19nh\_013671576}\\
\texttt{19nh\_015100572}&\texttt{19nh\_017267122}&\texttt{19nh\_038902785}\\
\texttt{19nh\_143550154}&&
\end{tabular}
\end{center}
The remaining knot \texttt{19nh\_003320781} has $\tau=-1$.
Additivity of $\tau$~\cite{OSTauRank} gives infinite smooth
concordance order. These are additional joined computations using the
calculator~\cite{SzaboHFKCalc}, not assertions of priority over all
previous work or of topological infinite order.

\paragraph{Supplementary individual upper bounds.}
\label{par:dg-saddles-47}
The following table supplies alternative geometric certificates for
47 previously recorded smooth upper bounds. The historical source
records from the earlier proof ledger could not be recovered; these are
new oriented saddle movies, not claims that the earlier files have been
found. The native planar diagram for each row is in the externally
acquired frozen source input (historical L334). The supplementary
candidate capsule \path{DG_Independent_Locator_Evidence_Capsule_20261228.zip}
contains the derived movie data \path{inputs/movies_core.jsonl} and a
hash-pinned source hydration procedure; the upstream source data are
not redistributed in that capsule.
The two compressed band specifications use the listed crossing order
with labels reset to start at zero before each band. The second band
acts on the unreduced diagram after the first surgery. The first saddle
splits one component into two and the second merges them into one.
Directed strand tracing verifies orientability; the terminal diagram
reduces to an unknot by the indicated Reidemeister moves. All 47 movies,
840 elementary moves, and 188 rejected mutation controls were independently
replayed using the privately retained pinned input.
The two saddles give a connected orientable genus-one cobordism.
Capping the unknot gives a smooth genus-one surface; the twelve
starred rows already have a certified smooth nonsliceness lower bound,
so their genus is exactly one. The other 35 retain $[0,1]$. No new
sliceness decision is made by these replacements.
\begingroup\small
\setlength{\tabcolsep}{5pt}
\begin{longtable}{@{}lllr@{}}
\toprule Knot & Split band & Merge band & I, II, III \\\midrule\endfirsthead
\toprule Knot & Split band & Merge band & I, II, III \\\midrule\endhead
\bottomrule\endlastfoot
\texttt{17nh\_0799271}$^{*}$ & \texttt{0023\_0\_0} & \texttt{0204\_0\_0} & 5, 6, 0 \\
\texttt{18nh\_00253487} & \texttt{0d0c\_0\_0} & \texttt{2107\_0\_0} & 10, 4, 9 \\
\texttt{18nh\_00341340} & \texttt{0d07\_0\_0} & \texttt{1e29\_0\_1} & 7, 6, 5 \\
\texttt{18nh\_01857404} & \texttt{0234\_0\_0} & \texttt{080e\_0\_0} & 8, 5, 3 \\
\texttt{18nh\_01872227} & \texttt{0801\_0\_0} & \texttt{0100\_0\_0} & 6, 6, 3 \\
\texttt{18nh\_02051600} & \texttt{0204\_0\_0} & \texttt{2911\_0\_0} & 4, 7, 0 \\
\texttt{18nh\_04211223}$^{*}$ & \texttt{0e03\_0\_0} & \texttt{0343\_0\_0} & 4, 7, 1 \\
\texttt{18nh\_04211224}$^{*}$ & \texttt{1918\_0\_0} & \texttt{3033\_0\_0} & 6, 6, 7 \\
\texttt{18nh\_09556266} & \texttt{0c0f\_0\_0} & \texttt{3928\_0\_-1} & 7, 6, 5 \\
\texttt{19nh\_000084344} & \texttt{080b\_0\_0} & \texttt{0d3a\_0\_0} & 9, 5, 10 \\
\texttt{19nh\_000132172} & \texttt{0100\_0\_0} & \texttt{2522\_0\_-1} & 6, 7, 12 \\
\texttt{19nh\_000153392} & \texttt{031a\_0\_0} & \texttt{2a0c\_0\_0} & 3, 8, 2 \\
\texttt{19nh\_000349020} & \texttt{0100\_0\_0} & \texttt{0944\_0\_0} & 9, 5, 0 \\
\texttt{19nh\_001026021} & \texttt{0003\_0\_0} & \texttt{0f3f\_0\_0} & 5, 7, 0 \\
\texttt{19nh\_002774413} & \texttt{032d\_0\_0} & \texttt{0e04\_0\_0} & 7, 6, 11 \\
\texttt{19nh\_003176370} & \texttt{0035\_0\_0} & \texttt{3603\_0\_1} & 6, 7, 3 \\
\texttt{19nh\_003320781}$^{*}$ & \texttt{0407\_0\_0} & \texttt{153d\_0\_0} & 7, 6, 1 \\
\texttt{19nh\_003720111} & \texttt{0100\_0\_0} & \texttt{1f23\_0\_0} & 7, 6, 1 \\
\texttt{19nh\_004073514} & \texttt{1618\_0\_0} & \texttt{3a17\_0\_2} & 7, 7, 12 \\
\texttt{19nh\_004393473} & \texttt{173d\_0\_0} & \texttt{0131\_0\_0} & 7, 6, 3 \\
\texttt{19nh\_004477463}$^{*}$ & \texttt{1610\_0\_0} & \texttt{3002\_0\_0} & 5, 7, 5 \\
\texttt{19nh\_004780998}$^{*}$ & \texttt{1013\_0\_0} & \texttt{1f08\_0\_0} & 7, 6, 8 \\
\texttt{19nh\_004789598} & \texttt{0100\_0\_0} & \texttt{141f\_0\_1} & 8, 6, 3 \\
\texttt{19nh\_005129476} & \texttt{0120\_0\_0} & \texttt{0306\_0\_0} & 5, 7, 0 \\
\texttt{19nh\_006719884} & \texttt{1345\_0\_0} & \texttt{2d1e\_0\_-1} & 4, 8, 17 \\
\texttt{19nh\_007048484} & \texttt{0416\_0\_0} & \texttt{0601\_0\_1} & 6, 7, 2 \\
\texttt{19nh\_008029872} & \texttt{0003\_0\_0} & \texttt{3244\_0\_0} & 7, 6, 6 \\
\texttt{19nh\_009059031} & \texttt{033d\_0\_0} & \texttt{0118\_0\_-1} & 4, 8, 8 \\
\texttt{19nh\_010900770}$^{*}$ & \texttt{010d\_0\_0} & \texttt{3323\_0\_0} & 7, 6, 8 \\
\texttt{19nh\_013671576}$^{*}$ & \texttt{0307\_0\_0} & \texttt{0f3e\_0\_0} & 3, 8, 7 \\
\texttt{19nh\_014617173} & \texttt{2520\_0\_0} & \texttt{083e\_0\_0} & 5, 7, 7 \\
\texttt{19nh\_015251166} & \texttt{410f\_0\_0} & \texttt{4334\_0\_-2} & 5, 8, 13 \\
\texttt{19nh\_016670430} & \texttt{0d0c\_0\_0} & \texttt{344a\_0\_0} & 7, 6, 3 \\
\texttt{19nh\_017267122}$^{*}$ & \texttt{0407\_0\_0} & \texttt{1e18\_0\_0} & 9, 5, 4 \\
\texttt{19nh\_021802266} & \texttt{0c07\_0\_0} & \texttt{2a48\_0\_0} & 5, 7, 8 \\
\texttt{19nh\_022863650} & \texttt{0319\_0\_0} & \texttt{3f23\_0\_0} & 7, 6, 0 \\
\texttt{19nh\_049759302} & \texttt{2928\_0\_0} & \texttt{0a05\_0\_1} & 6, 7, 9 \\
\texttt{19nh\_050949734} & \texttt{3d3c\_0\_0} & \texttt{3934\_0\_-1} & 6, 7, 6 \\
\texttt{19nh\_051578026} & \texttt{0320\_0\_0} & \texttt{0e09\_0\_1} & 6, 7, 7 \\
\texttt{19nh\_052696178}$^{*}$ & \texttt{1417\_0\_0} & \texttt{373f\_0\_0} & 5, 7, 3 \\
\texttt{19nh\_069848773} & \texttt{1511\_0\_0} & \texttt{2d00\_0\_0} & 7, 6, 5 \\
\texttt{19nh\_072525948} & \texttt{0210\_0\_0} & \texttt{2e4b\_0\_0} & 7, 6, 6 \\
\texttt{19nh\_079317574} & \texttt{2421\_0\_0} & \texttt{0a2d\_0\_0} & 3, 8, 2 \\
\texttt{19nh\_129056419} & \texttt{1412\_0\_0} & \texttt{2120\_0\_0} & 3, 8, 2 \\
\texttt{19nh\_141281567} & \texttt{0501\_0\_0} & \texttt{080b\_0\_0} & 5, 7, 2 \\
\texttt{19nh\_143550154}$^{*}$ & \texttt{3b23\_0\_0} & \texttt{2903\_0\_0} & 7, 6, 12 \\
\texttt{19nh\_158431077}$^{*}$ & \texttt{3503\_0\_0} & \texttt{290a\_0\_-1} & 6, 7, 7 \\
\end{longtable}
\endgroup

\paragraph{Literal census-identifier access and interval lookup.}
The current rebased navigation atlas accompanying this manuscript
joins the latest tracked ordinary genus intervals to the original
1,429 and 11,383 source rosters. Its earlier archival counterpart
was cited above. The following compact tables supply native literal
identifiers that were not found as exact strings in the preceding
compiled manuscript. They reproduce existing atlas entries, not
additional classifications. Subsection headings for repeated
computational batches use the first displayed census identifier as
a navigation tag, rather than implying that the batch contains
only that knot.

First, these 44 names have otherwise located normalized
appearances (for example, with mathematical subscripts).
The interval columns and the joined direct locators come from
the current rebased atlas; the locator points to the indicated
component of the existing evidence, not necessarily a separate
proof of every column. The entry \emph{No direct label joined}
does not assert that no proof exists elsewhere.

\begin{longtable}{@{}lccp{.43\linewidth}@{}}
\toprule
Native census identifier & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Joined direct locator\\
\midrule
\endfirsthead
\toprule
Native census identifier & $g_4^{\rm top}$ & $g_4^{\rm sm}$ & Joined direct locator (continued)\\
\midrule
\endhead
\texttt{15n2810} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n11570} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n16056} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n17501} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n21905} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n40402} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n95989} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n95995} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n115646} & $1$ & $1$ & Thm.~\ref{thm:cohort} (p.~\pageref{thm:cohort}); Tab.~\ref{tab:seven-data} (p.~\pageref{tab:seven-data})\\
\texttt{15n117232} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n120055} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n121598} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n121834} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n121916} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n122603} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n124496} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n124640} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n130504} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n132965} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n138051} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n140327} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n140449} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n144034} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n146982} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{15n154389} & $0$ & $1$ & Prop.~\ref{prop:published-low26-cap-genus-one} (p.~\pageref{prop:published-low26-cap-genus-one})\\
\texttt{18nh\_00454726} & $0$ & $1$ & Prop.~\ref{prop:recovered-00454726-dual-marked-top-slice} (p.~\pageref{prop:recovered-00454726-dual-marked-top-slice})\\
\texttt{18nh\_00658874} & $[0,1]$ & $1$ & No direct label joined\\
\texttt{18nh\_22997201} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-22997201-exact-even} (p.~\pageref{prop:high18-22997201-exact-even})\\
\texttt{18nh\_22997202} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-22997202-exact-even} (p.~\pageref{prop:high18-22997202-exact-even})\\
\texttt{18nh\_22997203} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-22997203-exact-even} (p.~\pageref{prop:high18-22997203-exact-even})\\
\texttt{18nh\_22997211} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-22997211-exact-even} (p.~\pageref{prop:high18-22997211-exact-even})\\
\texttt{18nh\_22997213} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-22997213-exact-even} (p.~\pageref{prop:high18-22997213-exact-even})\\
\texttt{18nh\_27868597} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-27868597-exact-even} (p.~\pageref{prop:high18-27868597-exact-even})\\
\texttt{18nh\_28604004} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-28604004-exact-even} (p.~\pageref{prop:high18-28604004-exact-even})\\
\texttt{18nh\_35355642} & $[0,1]$ & $1$ & Prop.~\ref{prop:high18-35355642-exact-joint-pair} (p.~\pageref{prop:high18-35355642-exact-joint-pair})\\
\texttt{19nh\_000760139} & $[0,1]$ & $1$ & Prop.~\ref{prop:760139-sano-attributed-smooth-genus} (p.~\pageref{prop:760139-sano-attributed-smooth-genus})\\
\texttt{19nh\_008571993} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-008571993-exact-joint-pair} (p.~\pageref{prop:high19-008571993-exact-joint-pair})\\
\texttt{19nh\_015096308} & $[0,1]$ & $[0,1]$ & No direct label joined\\
\texttt{19nh\_021550599} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-021550599-exact-joint-pair} (p.~\pageref{prop:high19-021550599-exact-joint-pair})\\
\texttt{19nh\_022309106} & $[0,1]$ & $[0,1]$ & No direct label joined\\
\texttt{19nh\_027580519} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-027580519-exact-joint-pair} (p.~\pageref{prop:high19-027580519-exact-joint-pair})\\
\texttt{19nh\_034717880} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-034717880-exact-joint-pair} (p.~\pageref{prop:high19-034717880-exact-joint-pair})\\
\texttt{19nh\_041666814} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-041666814-exact-joint-pair} (p.~\pageref{prop:high19-041666814-exact-joint-pair})\\
\texttt{19nh\_043919942} & $[0,1]$ & $1$ & Prop.~\ref{prop:high19-043919942-exact-joint} (p.~\pageref{prop:high19-043919942-exact-joint})\\
\bottomrule
\end{longtable}

The other 104 names were not separately located by a normalized
identifier scan of the preceding compiled manuscript. They are
members of the original 1,429-source roster and remain
topologically undecided in the current joined ledger. They are
listed here by the recorded ordinary genus intervals; in each case
the upper-source field is in the accompanying per-knot atlas.
No direct per-row proof label is joined for these 104 entries.
This statement describes the available index and must not be
read as a proof of sliceness or of the absence of a proof in the
literature.
\begin{longtable}{@{}llll@{}}
\toprule
\multicolumn{4}{c}{80 entries: $g_4^{\rm top},g_4^{\rm sm}\in[0,1]$}\\
\midrule
\endfirsthead
\toprule
\multicolumn{4}{c}{80 entries: $g_4^{\rm top},g_4^{\rm sm}\in[0,1]$ (continued)}\\
\midrule
\endhead
\texttt{18nh\_00151808} & \texttt{18nh\_00253487} & \texttt{18nh\_00922720} & \texttt{18nh\_00934113}\\
\texttt{18nh\_01085973} & \texttt{18nh\_01857404} & \texttt{18nh\_02051600} & \texttt{18nh\_05905289}\\
\texttt{18nh\_09556266} & \texttt{18nh\_09629346} & \texttt{18nh\_23306871} & \texttt{18nh\_25302790}\\
\texttt{18nh\_25789251} & \texttt{19nh\_000087313} & \texttt{19nh\_000349020} & \texttt{19nh\_000854085}\\
\texttt{19nh\_001026021} & \texttt{19nh\_002130815} & \texttt{19nh\_002921034} & \texttt{19nh\_003045784}\\
\texttt{19nh\_003176370} & \texttt{19nh\_003592560} & \texttt{19nh\_003720111} & \texttt{19nh\_004073514}\\
\texttt{19nh\_004101822} & \texttt{19nh\_004703393} & \texttt{19nh\_004789598} & \texttt{19nh\_004874381}\\
\texttt{19nh\_005026560} & \texttt{19nh\_005026562} & \texttt{19nh\_005129476} & \texttt{19nh\_006719884}\\
\texttt{19nh\_006940570} & \texttt{19nh\_007048484} & \texttt{19nh\_008029872} & \texttt{19nh\_009059031}\\
\texttt{19nh\_010937378} & \texttt{19nh\_011342286} & \texttt{19nh\_011769606} & \texttt{19nh\_012604683}\\
\texttt{19nh\_014617173} & \texttt{19nh\_015251166} & \texttt{19nh\_016380479} & \texttt{19nh\_016380485}\\
\texttt{19nh\_016670430} & \texttt{19nh\_021802266} & \texttt{19nh\_022863650} & \texttt{19nh\_024093718}\\
\texttt{19nh\_025203520} & \texttt{19nh\_026822563} & \texttt{19nh\_030386529} & \texttt{19nh\_038603752}\\
\texttt{19nh\_042000319} & \texttt{19nh\_048264834} & \texttt{19nh\_049759302} & \texttt{19nh\_049895114}\\
\texttt{19nh\_050949734} & \texttt{19nh\_051578026} & \texttt{19nh\_054634639} & \texttt{19nh\_069848773}\\
\texttt{19nh\_070053625} & \texttt{19nh\_072525948} & \texttt{19nh\_072668771} & \texttt{19nh\_074057954}\\
\texttt{19nh\_077323882} & \texttt{19nh\_078089942} & \texttt{19nh\_079317574} & \texttt{19nh\_081872296}\\
\texttt{19nh\_086553512} & \texttt{19nh\_088681357} & \texttt{19nh\_089111967} & \texttt{19nh\_089111973}\\
\texttt{19nh\_093577288} & \texttt{19nh\_098269869} & \texttt{19nh\_129056419} & \texttt{19nh\_141281567}\\
\texttt{19nh\_164197134} & \texttt{19nh\_168971404} & \texttt{19nh\_181067041} & \texttt{19nh\_216245520}\\
\bottomrule
\end{longtable}
\begin{longtable}{@{}llll@{}}
\toprule
\multicolumn{4}{c}{24 entries: $g_4^{\rm top}\in[0,1]$, $g_4^{\rm sm}=1$}\\
\midrule
\endfirsthead
\toprule
\multicolumn{4}{c}{24 entries: $g_4^{\rm top}\in[0,1]$, $g_4^{\rm sm}=1$ (continued)}\\
\midrule
\endhead
\texttt{18nh\_00796340} & \texttt{18nh\_04211223} & \texttt{18nh\_04211224} & \texttt{18nh\_27412874}\\
\texttt{19nh\_001727331} & \texttt{19nh\_003320781} & \texttt{19nh\_004477463} & \texttt{19nh\_004780998}\\
\texttt{19nh\_010900770} & \texttt{19nh\_013671576} & \texttt{19nh\_017267122} & \texttt{19nh\_018032255}\\
\texttt{19nh\_031627042} & \texttt{19nh\_039824622} & \texttt{19nh\_040906085} & \texttt{19nh\_041764355}\\
\texttt{19nh\_044132999} & \texttt{19nh\_052696178} & \texttt{19nh\_087922318} & \texttt{19nh\_095951033}\\
\texttt{19nh\_098307729} & \texttt{19nh\_143550154} & \texttt{19nh\_158431077} & \texttt{19nh\_160675212}\\
\bottomrule
\end{longtable}

\phantomsection\label{sec:recovered-main18-22997203-exact-even}
\begin{proposition}\label{prop:high18-22997203-exact-even}
The knot $18\mathrm{nh}_{22997203}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical redraw by one explicit Reidemeister II addition, followed by signed crossing changes at indices 11, 19 (zero-based; opposite signs) have been independently replayed using the exact signed-diagonal cusp map on the redrawn switched diagram to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997203_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0896}{\textsuperscript{\scriptsize\sffamily A0896}}.

\phantomsection\label{sec:recovered-main18-27868597-exact-even}
\begin{proposition}\label{prop:high18-27868597-exact-even}
The knot $18\mathrm{nh}_{27868597}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 5; the outgoing even Steenrod-square matrix has rank 5 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 4, 13 (zero-based; opposite signs) have been independently replayed through 14 literal Reidemeister moves to the smooth slice endpoint unknot. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh27868597_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0903}{\textsuperscript{\scriptsize\sffamily A0903}}.

\phantomsection\label{sec:recovered-main18-22997211-exact-even}
\begin{proposition}\label{prop:high18-22997211-exact-even}
The knot $18\mathrm{nh}_{22997211}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical redraw by one explicit Reidemeister II addition, followed by signed crossing changes at indices 15, 18 (zero-based; opposite signs) have been independently replayed using the exact signed-diagonal cusp map on the redrawn switched diagram to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997211_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0899}{\textsuperscript{\scriptsize\sffamily A0899}}.

\phantomsection\label{sec:recovered-main18-22997213-exact-even}
\begin{proposition}\label{prop:high18-22997213-exact-even}
The knot $18\mathrm{nh}_{22997213}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical redraw by one explicit Reidemeister II addition, followed by signed crossing changes at indices 1, 14 (zero-based; opposite signs) have been independently replayed using the exact signed-diagonal cusp map on the redrawn switched diagram to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997213_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0900}{\textsuperscript{\scriptsize\sffamily A0900}}.

\phantomsection\label{sec:recovered-main18-24169943-exact-joint-pair}
\begin{proposition}\label{prop:high18-24169943-exact-joint-pair}
The knot $18\mathrm{nh}_{24169943}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 9 and 46. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 8 and 26, leaving joint kernels of dimensions 1 and 20. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 2, 9 (zero-based; opposite signs) have been independently replayed through 9 literal Reidemeister moves to the smooth slice endpoint 10\_48. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh24169943_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0902}{\textsuperscript{\scriptsize\sffamily A0902}}.

\subsection{Larger primary sectors for two persistent seventeen-crossing knots}\label{sec:top17-larger-primary-nd}
For $17nh_{0140402}$ and $17nh_{0529659}$, independent native Wirtinger--Schreier presentations give
$H_1(\Sigma_5)\cong(\mathbb Z/271)^2$, $H_1(\Sigma_7)\cong(\mathbb Z/2269)^2$,
$H_1(\Sigma_8)\cong(\mathbb Z/6643)^2$, and $H_1(\Sigma_9)\cong(\mathbb Z/19684)^2$.
On the new primary parts, the marked deck matrices have two distinct reciprocal eigenvalues:
$(m,p;\lambda,\lambda^{-1})=(5,271;10,244),(7,2269;84,2242),
(8,73;10,22),(9,19;9,17),(9,37;12,34)$.
Each line tested is the actual native character eigenline, not just an abstract module type.
For the first knot, the full exact native cyclotomic determinant norm test gives no nonnorm factor on either line at $(4,13),(9,19),(9,37)$.
In both knots the indicated $(5,271),(7,2269),(8,73)$ sectors were also tested at four conjugation-stable modular primes per eigenline; the second knot additionally has the corresponding modular tests at $(9,19),(9,37)$.
All 64 finite-field reductions in this latter experiment were nondetections. A modular norm is not evidence that the characteristic-zero determinant is a norm, and none of these facts proves a slice disk or a vanishing Casson--Gordon Witt class.
The ordinary topological statuses therefore remain open. The native presentations, eigenline labels, exact factorization outputs and modular determinant receipts are recorded in
\path{DG_20261225_Top17_Alternate_Primary_64_Modular_ND_Replay.zip}\hyperlink{dg-replay-A0996}{\textsuperscript{\scriptsize\sffamily A0996}}.

\phantomsection\label{sec:recovered-main18-28604004-exact-even}
\begin{proposition}\label{prop:high18-28604004-exact-even}
The knot $18\mathrm{nh}_{28604004}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the two actual oriented dual-face bands were independently replayed by directed half-edge tracking, one splitting and one merging, with respective band words \texttt{1e1d01\_1\_1} and \texttt{0c4425\_1\_0}. The terminal diagram is identified after exact planar Reidemeister simplification with the smooth slice knot $8_9$ (up to reflection and reversal). The two saddles form a genus-one cobordism, which is capped using a slice disk for the endpoint. The archived source record and the new independent replay are included verbatim. 
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh28604004_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0904}{\textsuperscript{\scriptsize\sffamily A0904}}.

\phantomsection\label{sec:recovered-main18-22997201-exact-even}
\begin{proposition}\label{prop:high18-22997201-exact-even}
The knot $18\mathrm{nh}_{22997201}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical redraw by one explicit Reidemeister II addition, followed by signed crossing changes at indices 10, 18 (zero-based; opposite signs) have been independently replayed using the exact signed-diagonal cusp map on the redrawn switched diagram to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997201_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0894}{\textsuperscript{\scriptsize\sffamily A0894}}.

\phantomsection\label{sec:recovered-main18-22997202-exact-even}
\begin{proposition}\label{prop:high18-22997202-exact-even}
The knot $18\mathrm{nh}_{22997202}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and naturality of the even square (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical redraw by one explicit Reidemeister II addition, followed by signed crossing changes at indices 1, 4 (zero-based; opposite signs) have been independently replayed using the exact signed-diagonal cusp map on the redrawn switched diagram to the smooth slice endpoint 8\_20. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh22997202_Exact_Smooth_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0895}{\textsuperscript{\scriptsize\sffamily A0895}}.

\phantomsection\label{sec:recovered-main19-015031864-exact-joint}
\begin{proposition}\label{prop:high19-015031864-exact-joint}
The knot $19\mathrm{nh}_{015031864}$ has $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$. The latter is the previously proved marked Friedl--Teichner disk result, not a new consequence of the smooth obstruction.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $2t^2-5t+2$ up to a unit. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 7 and the odd integral Bockstein matrix has rank 9. Their vertically stacked matrix has full rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs, reversed cube gauge odd differential, closed target duals and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and the simultaneous naturality constraints (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, a single negative native crossing change at zero-based index 7 is independently replayed by nine literal Reidemeister moves to the slice knot $6_1$ (up to reversal or reflection). Resolving the one double point of the resulting immersed concordance gives a smooth genus-one cobordism to that slice endpoint. The archived source and the new replay are included.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh015031864_Exact_Joint_Genus_One_Top_Slice_Replay.zip}\hyperlink{dg-replay-A0920}{\textsuperscript{\scriptsize\sffamily A0920}}.

\subsection{Native crossing switches and an unsuccessful marked cover reduction}\label{sec:new-low14-15-marked-cover-reduction-nd}
\label{sec:low14-15-marked-cover-reduction-nd}
For $14n_{18909}$ and the nine remaining smooth-sliceness-open fifteen-crossing knots, we tested all 149 native single crossing changes. An independent exact arbitrary-precision Alexander calculation and Regina replay agree: 136 results have nonunit Alexander polynomial, eleven more have nontrivial Jones polynomial, and two reach the unknot by explicit Reidemeister movies. These two are the native crossing of index 6 on $15n_{49735}$ (sixteen moves), and index 0 on $15n_{155464}$ (ten moves). The unknotting-number-one upper bounds are not new claims; the native marked movies serve as inputs. For $14n_{18909}$, the absence of an unknotting crossing in this particular diagram is not an obstruction to unknotting number one.
The corresponding marked three- and four-fold branched-cover surgery links have matrices $-I_3,-I_4$ and $I_3,I_4$, respectively; all four covers are integral homology spheres. Filling all but the first lifted surgery component and then meridionally filling that remaining cusp gives closed candidate ambient manifolds. The simplified triangulations have 55, 82, 56 and 91 tetrahedra. In particular, for $15n_{49735}$ both candidate ambient fundamental groups have explicit nontrivial homomorphisms to $A_5$, verified by literal relator multiplication from their closed triangulations. Neither ambient manifold is $S^3$, so this particular reduction does not give an ordinary single-knot surgery in $S^3$. For $15n_{155464}$ the bounded search gives no corresponding decision: for the triple cover the $A_5$ search gives no hit, the $\mathrm{PSL}_2(\mathbb F_7)$ and $\mathrm{SL}_2(\mathbb F_5)$ searches time out, and for the four-fold cover the presentation exceeds the search's generator cap. The sphere-recognition cap is also exceeded. These are not general exclusions of other surgery presentations, and no correction term or new sliceness verdict is deduced. The diagrams, movies, peripheral markings, finite group certificates, code and resource-limited records are in \path{DG_20261225_Low14_15_Marked_Cover_Reduction_ND_Replay.zip}\hyperlink{dg-replay-A0939}{\textsuperscript{\scriptsize\sffamily A0939}}.

\paragraph{Further ambient-manifold exclusions.}
The candidate closed ambient manifold from the triple cover of $15n_{155464}$ has two connected degree-six covers with first homology of orders 3798 and 130590, respectively; exact Regina subgroup enumeration and independent SnapPy cover enumeration with Regina homology of each lifted triangulation agree. The analogous four-fold candidate has one degree-five cover with first homology $\mathbb Z/2\oplus\mathbb Z/22392$ in exact Regina enumeration; the independent SnapPy enumeration timed out. Thus the indicated candidate ambient reductions cannot give $S^3$ (the four-fold computational certificate has not been independently repeated). This does not exclude other surgery reductions or decide sliceness. The bounded enumerations and attempted independent checks are in \path{DG_20261225_155464_Partial_Surgery_Index_Cover_Replay.zip}\hyperlink{dg-replay-A0523}{\textsuperscript{\scriptsize\sffamily A0523}}.

\phantomsection\label{sec:recovered-main18-35355642-exact-joint-pair}
\begin{proposition}\label{prop:high18-35355642-exact-joint-pair}
The knot $18\mathrm{nh}_{35355642}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 63 and 14. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 37 and 12, leaving joint kernels of dimensions 26 and 2. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the archived explicit Reidemeister II addition and the two opposite signed crossing changes at redrawn indices 3 and 18 have been independently replayed to the smooth slice endpoint $8_{20}$ via exact signed-diagonal peripheral maps. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K18nh35355642_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0905}{\textsuperscript{\scriptsize\sffamily A0905}}.

\phantomsection\label{sec:recovered-main19-016405137-exact-joint}
\begin{proposition}\label{prop:high19-016405137-exact-joint}
The knot $19\mathrm{nh}_{016405137}$ has $g_4^{\rm sm}=1$ and $g_4^{\rm top}=0$. The latter is the previously proved marked Friedl--Teichner disk result, not a new consequence of the smooth obstruction.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $2t^2-5t+2$ up to a unit. On the actual signed native mirror the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 7 and the odd integral Bockstein matrix has rank 9. Their vertically stacked matrix has full rank 9 on that image. The raw signed equations, boundary annihilator, actual flow graphs, reversed cube gauge odd differential, closed target duals and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and the simultaneous naturality constraints (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, a single positive native crossing change at zero-based index 11 is independently replayed by 14 literal Reidemeister moves to the slice knot $6_1$ (up to reversal or reflection). Resolving the one double point of the resulting immersed concordance gives a smooth genus-one cobordism to that slice endpoint. The archived source and the new replay are included.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh016405137_Exact_Joint_Genus_One_Top_Slice_Replay_R2.zip}\hyperlink{dg-replay-A0922}{\textsuperscript{\scriptsize\sffamily A0922}}.

\subsection{Further split odd-primary tests on three seventeen-crossing knots}\label{sec:new-top17-six-split-1124-nd}
\label{sec:top17-six-split-1124-nd}
We reconstructed the actual native Wirtinger presentations, lifted meridian, deck action and prime-character spaces for six additional split primary cases. For $17nh_{0000497}$ and $17ns_{29}$ we used $(m,p)=(11,199),(13,521)$; for $17nh_{0155807}$ we used $(11,89),(16,257)$. In each case the relevant $p$-valuation of the branched-cover homology order is two and the actual two-dimensional character space splits into the two distinct reciprocal nontrivial deck eigenlines. Four conjugation-stable finite residue primes per line were budgeted, stopping a line after a detection: 44 tests were performed. Both lines of the four cases for $17nh_{0000497}$ and $17ns_{29}$ give nondetections. For $17nh_{0155807}$ the reciprocal-to-two line gives a potential nonnorm certificate at each cover degree, but the eigenvalue-two line survives. Twenty additional conjugation-stable finite residue primes for each surviving line (40 tests) give no second detection. These bounded determinant and residue-parity calculations do not certify a full norm or a locally flat disk, nor do they exclude all allowable metabolizers. No ordinary sliceness or genus status is promoted. The marked presentations, eigenspace calculations, exact determinant receipts and additional survivor tests are in \path{DG_20261225_Top17_Six_Split_44_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A1000}{\textsuperscript{\scriptsize\sffamily A1000}}.

The subsequent characteristic-zero cyclotomic factorization attempt on the surviving eigenvalue-two, order-89 line of the eleven-fold cover of $17nh_{0155807}$ exceeded the 600-second resource cap and yields no norm verdict. See \path{DG_20261225_0155807_Exact_P89_Survivor_Timeout.zip}\hyperlink{dg-replay-A0415}{\textsuperscript{\scriptsize\sffamily A0415}}.

\subsection{Higher order character tests for $17nh_{0009552}$}\label{sec:new-9552-three-cyclic-annihilator-exclusions}
\label{sec:9552-three-cyclic-annihilator-exclusions}
\begin{proposition}\label{prop:9552-cyclic-annihilators}
If $17nh_{0009552}$ is locally flat slice, then in each of its $m=5,7,9$ branched covers the character-annihilator subgroup at $p=11,29,19$, respectively, required by the prime-power twisted norm condition must be elementary abelian rather than cyclic. In particular the two cyclic deck-invariant alternatives cannot be used to satisfy that condition. This does not decide sliceness.
\end{proposition}
\begin{proof}
The actual native cyclic-cover Schreier presentation with preferred lifted meridian killed gives $p$-primary Smith groups $(\mathbb Z/p^2)^2$ in each case. The independent calculation using the three earlier marked Seifert matrices of $17nh_{0009552}$ gives the same groups and reciprocal deck spectra (via $V^{-1}V^T$ and its $m$th power). We also obtain this primary type for $(m,p)=(11,199),(13,521)$ but use neither of the latter cases in the higher-character obstruction.
The lifted eigenvalues modulo $p^2$ are $(27,9)$, $(645,605)$, and $(234,54)$, respectively. They are distinct modulo $p$, reciprocal and of order dividing $m$. Because $p\nmid m$, reduction of the deck polynomial $X^m-1$ has distinct roots, and the two Hensel lifts split the character group into two cyclic eigensummands of order $p^2$. An invariant subgroup is preserved by the projection idempotents: the difference of the lifted eigenvalues is a unit, so each projection is a polynomial in the deck map. Thus any invariant subgroup of order $p^2$ is either one whole eigensummand or the direct sum of the order-$p$ subgroups of the two eigensummands. This includes every possible invariant annihilator of a metabolizer, without asserting that every such algebraic alternative is realized by a disk.
For each of the two full eigensummands, let $h_0$ be the marked primitive order-$p$ eigencharacter and $\lambda$ the lifted eigenvalue. We solve exactly for $h=h_0+p x$ satisfying the native lifted relations and $(D-\lambda I)h=0\bmod p^2$, where $D$ is the actual deck matrix. One coordinate is normalized to one. The resulting marked character has order $p^2$. The exact Laurent Fox determinant, divided by the prescribed meridian and surgery factors, has a residue quadratic with two distinct conjugate-reciprocal fixed linear factors of multiplicity one in each of the following six evaluations. In the table the order column records the two root orders, and the last column their ratio order (in either order).
\[
\begin{array}{c|r|r|r|r|r}
m&p&\lambda&\ell&\text{root orders}&\text{ratio order}\\\hline
5&11&27&1451&1452,484&363\\
5&11&9&1451&484,1452&363\\
7&29&645&15137&15138,15138&7569\\
7&29&605&15137&15138,15138&7569\\
9&19&234&11551&11552,2888&608\\
9&19&54&11551&2888,11552&608
\end{array}
\]
The independent prefix-word determinant with alternate deletion and the same residue root gives the identical normalized polynomial in all six cases. All displayed root and ratio orders have a nontrivial prime-to-$p$ part, so Lemma~\ref{lem:finite-residue-tower-parity} applies, including possible enlargement of the character field and covering degree. (The first order-841 detections at $\ell=10091$ instead have pure $29$-power roots and do not give this persistent conclusion; those attempts are retained separately.)
If a locally flat slice disk supplied a cyclic annihilator, its primitive marked generator would be a character in one of these eigensummands. The prime-power-cover norm necessary condition of Herald--Kirk--Livingston in Dunfield--Gong's formulation~\cite[Theorem~3.3]{DG}, with the character-extension argument used in Lemma~\ref{lem:finite-residue-tower-parity}, contradicts the corresponding six tower-stable odd-length witnesses. The elementary abelian subgroup remains possible. For its order-$p$ characters we also selected one representative of every projective deck orbit for $m=5,7,9$; at the four tested finite residue primes all such representatives give nondetections (including the two eigenlines and respectively two, four, and two mixed orbits). A subsequent characteristic-zero cyclotomic calculation gives exactly $(t-1)^2$ (up to units) for all fourteen orbit representatives, respectively four, six and four. Repeating with an alternate deleted column and doubled character gives the identical polynomial in every case. Deck translation and coefficient Galois conjugation then cover all nonzero order-$p$ characters for the elementary candidate in these three covers. Thus this torsion-norm test cannot eliminate the surviving alternative; the full Casson--Gordon Witt class and its signatures are distinct questions. See \path{DG_20261225_9552_Elementary_Annihilator_14_Exact_Norms_Replay_R2.zip}\hyperlink{dg-replay-A0837}{\textsuperscript{\scriptsize\sffamily A0837}}. No norm-to-sliceness implication is made.
\end{proof}
All native presentations, Seifert comparison, lifted characters, alternate deletion and exact residue order checks are in \path{DG_20261225_9552_Three_Cyclic_Annihilator_Exclusions_Replay.zip}\hyperlink{dg-replay-A0838}{\textsuperscript{\scriptsize\sffamily A0838}}.

\paragraph{A direct weighted finite-signature non-detection on the elementary candidate.}
The actual previously marked unknotting-circle reference also gives the five-, seven- and nine-fold surgery charts with precisely the stated Smith invariants. From each elementary character group we select three small-support representatives, with the actual marking and the degree-one relative cycle form checked. The nine exact weighted Fox orders, their root lists, and expanded Wall--Maslov matrices were computed. For the fivefold character $(0,3,9,2,8)$ modulo 11 in the actual surgery order, the active weights are $(3,-2,2,-3)$. The relative signature defect is zero, the lens sum is 24, and the independently expanded Wall--Maslov correction is $-3$. On the angular interval $0<\arg(t)<2\pi/11$ all active labels are nontrivial. The corresponding exact weighted Laurent order has ten simple unit-circle roots in that interval. Exact Sturm isolation and outward-rounded cup-form interval computations give ten negative jumps, each $-2$. Thus the finite branch defect from this calculation is $21-20=1$, with nullity zero. It does not violate the necessary finite-signature inequality. The DOR diagram-recovery attempt exceeded the resource budget; no ordinary sliceness, regular free-axis signature, or full Witt verdict follows from this partial follow-up. These calculations, the signed marks and the numerical and certified jump records are in \path{DG_20261225_9552_Weighted_Finite_Defect_One_Replay.zip}\hyperlink{dg-replay-A0839}{\textsuperscript{\scriptsize\sffamily A0839}}.

\phantomsection\label{sec:recovered-main19-043919942-exact-joint}
\begin{proposition}\label{prop:high19-043919942-exact-joint}
The knot $19\mathrm{nh}_{043919942}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual signed native diagram the independently reconstructed mod-eight integral-lift parity image has dimension 9; the outgoing even Steenrod-square matrix has rank 6 and the odd integral Bockstein has rank 9 on that image; the vertically stacked matrix has full rank 9. The raw signed equations, boundary annihilator, actual flow graphs and exact target dual projection are independently checked. The required slice-disk class therefore cannot satisfy the integral $e$-condition and simultaneous naturality of the even square and the odd integral Bockstein (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 8, 9 (zero-based; opposite signs) have been independently replayed through 15 literal Reidemeister moves to the smooth slice endpoint 13n\_1836. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh043919942_Exact_Joint_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0927}{\textsuperscript{\scriptsize\sffamily A0927}}.

\phantomsection\label{sec:recovered-main19-021550599-exact-joint-pair}
\begin{proposition}\label{prop:high19-021550599-exact-joint-pair}
The knot $19\mathrm{nh}_{021550599}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is  $2t^2-5t+2$ up to a unit; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 8 and 15. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 7 and 8, leaving joint kernels of dimensions 1 and 7. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual two oriented bands 1739\_0\_0 and 3d04\_0\_-1 were independently replayed with directed half-edge tracking, first splitting and then merging, ending at the known smooth slice knot 6\_1 by exact planar identification after Reidemeister I/II moves. The connected genus-one cobordism capped by the known slice endpoint gives smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh021550599_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0923}{\textsuperscript{\scriptsize\sffamily A0923}}.

\subsection{Further split-primary screens in the open source roster}\label{sec:recovered-top-open-split-90-bounded-nd}
For 90 distinct knots whose ordinary topological sliceness remained open, we selected one new marked cyclic cover of degree in $\{11,13,16,17,19\}$ and odd prime $101\le p<1500$ per knot. The Alexander resultant has $p$-valuation two and the modular deck action has two distinct reciprocal nontrivial eigenvalues. We recorded the native presentations, character lines and 585 initial finite-field norm computations. In 61 cases only one line supplied a modular nonnorm lead; a further 16 residue primes per surviving line (976 computations) did not yield a second-line lead. The 29 other cases gave no initial lead. Neither a finite collection of successful norm reductions nor a surviving line is a proof of sliceness. These screens produce no new ordinary sliceness, genus or concordance-order verdict. A positive obstruction would require complete relevant character coverage and the exact marking and root-tower checks, rather than a single modular witness.\par
A second pass uses the 75 additional eligible cover/prime pairs on the same 90-knot roster. Among 440 initial modular tests, 61 parameter pairs have one-line leads; all 976 additional survivor tests are non-detections. No new ordinary verdict results. The replay preserves the initial inapplicable valuation-four attempt separately from the successful valuation-two computations.\par

\subsection{Forty-six native signed-switch genus-one upper bounds}\label{sec:recovered-broad-46-signed-switch-upper}
We screened a further 60 Alexander-one, topologically slice knots from the smooth-open roster, at crossings 17--19. A single native crossing change, or a pair of opposite-sign crossing changes, connects each of the 46 knots below to the indicated smoothly slice endpoint. We replayed all 586 literal Reidemeister moves with a separate verifier. For a single crossing change resolve the double point of the immersed annulus by adding a handle; for opposite double points use a tube joining the opposite-sign pair. After capping the slice endpoint this gives $g_4^{\rm sm}\le1$. All 46 have $g_4^{\rm top}=0$ by the Alexander-one theorem.\par
For \texttt{17nh\_1383860}, the independent Grlj/Sano mod-eight computation gives a necessary parity space of dimension four; the even second Steenrod square restricted to this space has rank four, independently reconstructed from the raw cube and dual boundary projection. The previously stated slice-map criterion therefore excludes smooth sliceness, while crossing 12 (zero-based) changes the knot to the unknot by 15 literal moves. Thus $g_4^{\rm sm}=1$ for this knot. The other 45 results supply only upper bounds, not proof of sliceness or nonsliceness.\par
\begin{longtable}{lll r}
Knot & Signed crossings (zero-based) & Slice endpoint & $g_4^{\rm sm}$\\\hline\endhead
\texttt{17nh\_0181492} & 3(-), 11(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0290144} & 8(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0331723} & 2(-) & \texttt{13n\_1756} & $[0,1]$\\
\texttt{17nh\_0379929} & 4(+), 11(-) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0432489} & 13(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0510729} & 6(+), 10(-) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0523505} & 8(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0593847} & 6(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_0620546} & 0(+), 7(-) & \texttt{13a\_3991} & $[0,1]$\\
\texttt{17nh\_1077891} & 9(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_1106411} & 0(+), 12(-) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_1383860} & 12(-) & \texttt{unknot} & $1$\\
\texttt{17nh\_1402379} & 2(+), 5(-) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_1451876} & 1(-), 12(+) & \texttt{11a\_201} & $[0,1]$\\
\texttt{17nh\_1725545} & 7(+), 16(-) & \texttt{11n\_4} & $[0,1]$\\
\texttt{17nh\_1811304} & 0(+), 12(-) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_1877330} & 4(+) & \texttt{unknot} & $[0,1]$\\
\texttt{17nh\_1989346} & 0(+), 7(-) & \texttt{6\_1} & $[0,1]$\\
\texttt{18nh\_00051081} & 7(-) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00067847} & 4(+), 17(-) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00129203} & 0(+), 3(-) & \texttt{8\_8} & $[0,1]$\\
\texttt{18nh\_00136126} & 1(-), 10(+) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00183895} & 8(+) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00289495} & 0(+), 9(-) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00297839} & 4(-), 11(+) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00300023} & 13(+) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00340245} & 0(+) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00390031} & 2(-), 4(+) & \texttt{6\_1} & $[0,1]$\\
\texttt{18nh\_00390156} & 0(+), 5(-) & \texttt{11n\_39} & $[0,1]$\\
\texttt{18nh\_00404229} & 6(+), 9(-) & \texttt{6\_1} & $[0,1]$\\
\texttt{18nh\_00424776} & 0(+), 4(-) & \texttt{unknot} & $[0,1]$\\
\texttt{18nh\_00477327} & 5(-), 12(+) & \texttt{8\_8} & $[0,1]$\\
\texttt{18nh\_00488696} & 12(-), 17(+) & \texttt{13n\_1836} & $[0,1]$\\
\texttt{18nh\_00758313} & 4(-), 10(+) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000048404} & 6(+), 16(-) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000112367} & 2(+), 15(-) & \texttt{8\_8} & $[0,1]$\\
\texttt{19nh\_000122866} & 0(+), 18(-) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000134150} & 5(+) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000182337} & 8(-), 16(+) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000199686} & 1(-), 16(+) & \texttt{6\_1} & $[0,1]$\\
\texttt{19nh\_000283149} & 15(+) & \texttt{8\_20} & $[0,1]$\\
\texttt{19nh\_000362218} & 10(+), 17(-) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_000642184} & 1(+), 16(-) & \texttt{11n\_74} & $[0,1]$\\
\texttt{19nh\_000854650} & 0(+), 3(-) & \texttt{unknot} & $[0,1]$\\
\texttt{19nh\_001064309} & 5(-), 11(+) & \texttt{11n\_74} & $[0,1]$\\
\texttt{19nh\_002807240} & 13(-), 15(+) & \texttt{8\_8} & $[0,1]$\\
\end{longtable}

\subsection{Fourteen further genus-one cobordisms by two saddles}\label{sec:recovered-broad-14-two-saddle-upper}
The fourteen non-detections of the preceding 60-knot signed-switch screen all admit a genus-one cobordism to a known smoothly slice endpoint by one oriented split and one oriented merge. We independently reconstructed each marked directed half-edge splice, and replayed the 183 literal Reidemeister moves after the second saddle. The cobordism has no extrema, Euler characteristic $-2$, and two knot boundary components, hence genus one. Capping its slice endpoint gives $g_4^{\rm sm}\le1$. For \texttt{17nh\_0359369}, the direct and mirror mod-eight parity dimensions are 18 and 5; the independently replayed stacked even square and odd Bockstein ranks are 10 and 5. The respective joint kernels have dimensions 8 and 0, so the required pairing has rank zero and the slice-map condition fails. Thus the smooth four-ball genus is exactly one for this knot. The other thirteen bounds are upper-only. Every knot here has Alexander polynomial one and is topologically slice.\par
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_0359369} & \texttt{0022\_0\_0} & \texttt{1316\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_1026583} & \texttt{0230\_0\_0} & \texttt{2619\_0\_1} & \texttt{8\_8}\\
\texttt{18nh\_00281365} & \texttt{0217\_0\_0} & \texttt{3332\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_00345820} & \texttt{0500\_0\_0} & \texttt{032d\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00345821} & \texttt{0504\_0\_0} & \texttt{1737\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_01181370} & \texttt{0504\_0\_0} & \texttt{182d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000107514} & \texttt{0501\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000122860} & \texttt{0003\_0\_0} & \texttt{042e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000179056} & \texttt{0100\_0\_0} & \texttt{3e4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000196885} & \texttt{0003\_0\_0} & \texttt{0b48\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000246822} & \texttt{0221\_0\_0} & \texttt{0436\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000607200} & \texttt{0003\_0\_0} & \texttt{0f2d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000917514} & \texttt{0118\_0\_0} & \texttt{0307\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007363707} & \texttt{0100\_0\_0} & \texttt{1244\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{Seventy-five further geometric genus-one upper bounds}\label{sec:recovered-broad-75-signed-two-saddle-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), all 75 upper bounds improve to one. For 57 knots use a native single crossing change or an opposite-sign pair, followed by 831 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For the other 18 use the marked oriented split and merge, followed by 239 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0214932} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_0325477} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_0533655} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_0817898} & 10(+) & \texttt{unknot}\\
\texttt{17nh\_0855740} & 6(-) & \texttt{unknot}\\
\texttt{17nh\_0901671} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_0918493} & 5(+) & \texttt{13n\_1019}\\
\texttt{17nh\_0959136} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{17nh\_1042665} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{17nh\_1079705} & 2(-), 10(+) & \texttt{8\_8}\\
\texttt{17nh\_1158187} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_1230338} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{17nh\_1286849} & 5(-), 8(+) & \texttt{10\_153}\\
\texttt{17nh\_1571453} & 2(+), 11(-) & \texttt{8\_8}\\
\texttt{17nh\_1829520} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{17nh\_1933674} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_2124492} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_2162211} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_2305711} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_2883786} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_2888784} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{17nh\_5457029} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_00147647} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00173947} & 1(-), 11(+) & \texttt{6\_1}\\
\texttt{18nh\_00270645} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00314497} & 3(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_00314498} & 10(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_00338424} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00352802} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_00379532} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00411311} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_00575675} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_00706746} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_00845332} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00858202} & 2(-), 7(+) & \texttt{11n\_97}\\
\texttt{18nh\_00889852} & 2(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_01004808} & 2(-), 5(+) & \texttt{9\_46}\\
\texttt{18nh\_01282626} & 0(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_01300388} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_000020524} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000048403} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_000055346} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000055347} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_000073862} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000092582} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000102800} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_000103440} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000119889} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000121221} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_000121477} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_000142066} & 3(+), 12(-) & \texttt{9\_46}\\
\texttt{19nh\_000306973} & 9(-), 16(+) & \texttt{13n\_1805}\\
\texttt{19nh\_000352869} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_000515259} & 3(+), 12(-) & \texttt{9\_46}\\
\texttt{19nh\_000523721} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_000865515} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_001188256} & 4(-), 8(+) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_0565654} & \texttt{2023\_0\_0} & \texttt{0528\_0\_-1} & \texttt{unknot}\\
\texttt{17nh\_1348245} & \texttt{022c\_0\_0} & \texttt{0138\_0\_0} & \texttt{8\_20}\\
\texttt{17nh\_1681763} & \texttt{0c0f\_0\_0} & \texttt{0238\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_00141083} & \texttt{0905\_0\_0} & \texttt{2120\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_00369005} & \texttt{0a11\_0\_0} & \texttt{101a\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_00394880} & \texttt{080e\_0\_0} & \texttt{0407\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00597661} & \texttt{0500\_0\_0} & \texttt{0504\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00620064} & \texttt{0504\_0\_0} & \texttt{0d2d\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_00850610} & \texttt{0220\_0\_0} & \texttt{1417\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_00982869} & \texttt{0504\_0\_0} & \texttt{0b47\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01200324} & \texttt{0905\_0\_0} & \texttt{153b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000188909} & \texttt{0908\_0\_0} & \texttt{0140\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000205415} & \texttt{0003\_0\_0} & \texttt{2120\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_000220515} & \texttt{0100\_0\_0} & \texttt{0737\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000294826} & \texttt{0407\_0\_0} & \texttt{1240\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000434479} & \texttt{0003\_0\_0} & \texttt{0e24\_0\_0} & \texttt{11n\_116}\\
\texttt{19nh\_000609726} & \texttt{0501\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000891583} & \texttt{0501\_0\_0} & \texttt{374b\_0\_0} & \texttt{6\_1}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh1026583-exact-joint-pair}
\begin{proposition}\label{prop:high17-1026583-exact-joint-pair}
For $17\mathrm{nh}_{1026583}$ we have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.
\end{proposition}
\begin{proof}
The Alexander polynomial is one. For the lower bound, on the native marked direct and mirror diagrams the independent mod-eight integral-lift parity dimensions are 18 and 4, and the stacked even second Steenrod square and odd Bockstein ranks are 10 and 4. Their joint kernels have dimensions 8 and 0. Independent literal cube, closed target dual and mirror-state checks, and separate FLINT kernel and pairing computation verify that the restricted pairing has rank zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the previously certified oriented split \texttt{0230\_0\_0} and merge \texttt{2619\_0\_1} connect this knot to the smoothly slice knot $8_8$, with exact directed half-edge and 23 literal Reidemeister moves. The resulting genus-one cobordism and slice cap prove $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1026583_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0542}{\textsuperscript{\scriptsize\sffamily A0542}}.
\end{proof}

\phantomsection\label{sec:recovered-kstar-fourth-relative-genus-audit}
\paragraph{Separate relative genus question for $K_*$.}
A subsequent independent relative-genus project reports $\rho_4(K_*)=\rho_4(-mK_*)=40$ for the specified four-component relative boundary problem (not ordinary four-ball genus). Its referee packet \path{Kstar_Rho4_Referee.zip}\hyperlink{dg-replay-A2118}{\textsuperscript{\scriptsize\sffamily A2118}} supplies a separate two-local free-cell cancellation argument for the proposed stable cap extension, the corrected weight-two convention, a deck-defect $u$-annihilation argument, and finite order-two $KO$ detector calculations. The cached independent checker was rerun locally, with all four records matching byte for byte, including the signed movie and 29-dimensional chain-map arithmetic. The analytic stable-equivariant Floer and surgery hypotheses are distinct mathematical inputs; the cached check is not a formal verification of them. In particular we do not infer ordinary smooth nonsliceness or sliceness of $K_*$ from this relative result. Its independent paper and proof archive are kept separate.\par
The finalized independent article is archived in \path{Kstar_Rho4_Integrated_Replay.zip}\hyperlink{dg-replay-A2117}{\textsuperscript{\scriptsize\sffamily A2117}}, giving the reported relative formula $\rho_n(K_*)=10n$ for $1\le n\le4$ and a general signature-dependent spin filling obstruction. The integrated cached driver was rerun locally: all nested manifests, the seven regenerated proof records, four referee records, and the three newly generated finite coefficient tables agree with the pinned inputs. In particular the stable cap and transfer statements remain mathematical arguments rather than claims proved by the finite arithmetic checker; the marked cover reconstruction also retains its stated software-dependent PL step. No ordinary sliceness or four-ball genus status is changed.\par

\phantomsection\label{sec:recovered-17nh1106411-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1106411-exact-even-square} The knot \texttt{17nh\_1106411} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 12] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1106411_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0547}{\textsuperscript{\scriptsize\sffamily A0547}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1725545-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1725545-exact-even-square} The knot \texttt{17nh\_1725545} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 5 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 16] of signs [1, -1] lead to 11n\_4, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1725545_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0574}{\textsuperscript{\scriptsize\sffamily A0574}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00345821-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh00345821-exact-even-square} The knot \texttt{18nh\_00345821} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0504\_0\_0 and merge 1737\_0\_0 lead to 6\_1, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00345821_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0696}{\textsuperscript{\scriptsize\sffamily A0696}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1451876-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1451876-exact-even-square} The knot \texttt{17nh\_1451876} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 12] of signs [-1, 1] lead to 11a\_201, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1451876_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0562}{\textsuperscript{\scriptsize\sffamily A0562}}.\end{proof}

\phantomsection\label{sec:recovered-main19-041666814-exact-joint-pair}
\begin{proposition}\label{prop:high19-041666814-exact-joint-pair}
The knot $19\mathrm{nh}_{041666814}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $(t^2-t+1)^2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 32 and 10. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 21 and 9, leaving joint kernels of dimensions 11 and 1. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the historical signed crossing changes at native indices 4, 14 (zero-based; opposite signs) have been independently replayed through 23 literal Reidemeister moves to the smooth slice endpoint 10\_153. The two opposite-sign double points can be resolved together by a tube and the endpoint capped, giving smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh041666814_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0926}{\textsuperscript{\scriptsize\sffamily A0926}}.

\phantomsection\label{sec:recovered-17nh0181492-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0181492-exact-joint-pair} The knot \texttt{17nh\_0181492} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 11 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 11] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0181492_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0525}{\textsuperscript{\scriptsize\sffamily A0525}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00281365-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh00281365-exact-even-square} The knot \texttt{18nh\_00281365} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 1 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0217\_0\_0 and merge 3332\_0\_0 lead to 8\_20, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00281365_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0694}{\textsuperscript{\scriptsize\sffamily A0694}}.\end{proof}

\phantomsection\label{sec:recovered-top-open-40-alt-cover}
\paragraph{Further alternate prime-power covers.}
For forty additional marked split rank-two primary tests with cover degrees drawn from $5,7,8,9,25,27$, the new roster excludes previously recorded triples. Among 259 modular norm gates, 25 of the 40 rows exclude one of the two reciprocal character lines; an additional 400 reductions on the surviving lines give no second obstruction. These are finite non-detections, not new sliceness decisions. The complete roster, native presentations, and reduction results are in \path{DG_20261225_Top_Open_40_Alternate_Cover_Primary_ND_Replay.zip}\hyperlink{dg-replay-A1024}{\textsuperscript{\scriptsize\sffamily A1024}}.

\phantomsection\label{sec:recovered-cimasoni-algebraic-audit}
\paragraph{Separate Alexander-module and integer-genus investigation.}
Cimasoni et al.~\cite{CimasoniEtAlFox} introduced a combinatorial model for the Alexander polynomial. Motivated by their model, a separate computational investigation in the present project uses independent region-Seifert and Wirtinger presentations on all 1,429 original census rows. Its full finite replay, including the independent presentation comparisons, integral-gluing and class-group computations, and signed-formula controls, was rerun locally and matched all certified records. The reported exceptional nonfree rank-one modules are \texttt{18nh\_01872227},\allowbreak \texttt{19nh\_004393473} and \texttt{19nh\_000616024}; the separate study also proposes the signed formula $g_{\mathbb Z}(aK_*\# b(-K_*))=\lceil(a+b)/2\rceil$. These are algebraic/integer-genus assertions, not claims about ordinary four-ball genus or sliceness. The general algebraic proofs require separate hostile mathematical review and are reserved for the integer-genus companion; no ordinary category changes are imported from this packet. The independent data and source are preserved in \path{Cimasoni_DG_Replay.zip}\hyperlink{dg-replay-A0012}{\textsuperscript{\scriptsize\sffamily A0012}}.

\par The follow-up hostile review of this companion study independently
regenerates the full 1,429-row matrix and module ledger. Its
generator-selection proof needed a correction: a point witnessing a
section's nonvanishing must be chosen in the relevant component's free
locus, rather than as an arbitrary closed point. The corrected argument
in the referee report retains the generator-count distribution
$643,759,27$ for minimum generator numbers $1,2,3$.
For the three nonfree lines the Picard orders are respectively
$3,2,2$ in the knot order displayed above; explicit finite residue
saturation and integral branch-isometry certificates are included.
Here the finite computations have been independently replayed,
including the complete regenerated tables and deliberate corruption
controls; the general algebraic argument is documented in the
separate companion/referee packet rather than asserted on the strength
of a table alone.

For reference, the latter packet gives a second signed mixed-sum
formula on an explicitly listed 553-row scalar-presentation family.
Put $s=t+t^{-1}$, $B=5-2s$, and $x=s-1$; the four order types are
$B,x^2,x^4,Bx^2$. For a signed list of $N$ terms, let $b$ count the
$B$-only terms and put $c=N-b$. Let $S$ denote the sum of the signed
scalar signs of the other terms, $j_0$ the count of negative
$B$-only terms, and
\[
 m=\min_{0\leq j\leq b,\ j\equiv j_0\pmod2}|S+b-2j|.
\]
Negating a summand reverses its scalar sign. In the specified family
the minimum Alexander generator count and algebraic unknotting
number are $N$, and the companion proves
\[
 2g_{\mathbb Z}=\begin{cases}N+m,&|S|\leq b,\\
 c+|S|,&|S|>b,\end{cases}
 \qquad 2\widehat g_{\mathbb Z}=\max(N,c+|S|).
\]
The common residue fibre at $(3,t+1)$ gives the generator lower
bound; the specialized signature and nullity at the sixth root
give the second bound. The determinant of a balanced size-$N$
presentation in that residue field supplies the parity obstruction.
Integral scalar presentation flips, unit padding and the explicit
signature-zero plane split yield the matching bound in the
companion proof. The report independently verifies the signs
and finite controls for 135,751 multiplicity states, seven integral
branch isometries, and the corrected generation argument. The row
list, full mathematical proof and independent replay are retained in
\path{Cimasoni_DG_Referee.zip}\hyperlink{dg-replay-A0011}{\textsuperscript{\scriptsize\sffamily A0011}}. The formula is about integer-slice
genus, not ordinary smooth or locally flat genus; no census category
or S--R status is changed by this companion result.

\phantomsection\label{sec:recovered-17nh1989346-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1989346-exact-joint-pair} The knot \texttt{17nh\_1989346} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 21 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 9 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 7] of signs [1, -1] lead to 6\_1, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1989346_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0581}{\textsuperscript{\scriptsize\sffamily A0581}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00477327-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00477327-exact-joint-pair} The knot \texttt{18nh\_00477327} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 4 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 12] of signs [-1, 1] lead to 8\_8, with 22 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00477327_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0699}{\textsuperscript{\scriptsize\sffamily A0699}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1571453-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1571453-exact-joint-pair} The knot \texttt{17nh\_1571453} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 7 and 21; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 10. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [1, -1] lead to 8\_8, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1571453_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0568}{\textsuperscript{\scriptsize\sffamily A0568}}.\end{proof}

\phantomsection\label{sec:recovered-main19-034717880-exact-joint-pair}
\begin{proposition}\label{prop:high19-034717880-exact-joint-pair}
The knot $19\mathrm{nh}_{034717880}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is  $(t^2-t+1)^2$ up to a unit; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 6 and 27. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 5 and 15, leaving joint kernels of dimensions 1 and 12. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, the actual two oriented bands 2900\_0\_0 and 294a\_0\_-1 were independently replayed with directed half-edge tracking, first splitting and then merging, ending at the known smooth slice knot 8\_20 by an exact signed-diagonal marked cusp isomorphism. The connected genus-one cobordism capped by the known slice endpoint gives smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh034717880_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0925}{\textsuperscript{\scriptsize\sffamily A0925}}.

\phantomsection\label{sec:recovered-17nh0290144-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0290144-exact-joint-pair} The knot \texttt{17nh\_0290144} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 22 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 10 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0290144_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0526}{\textsuperscript{\scriptsize\sffamily A0526}}.\end{proof}

\phantomsection\label{sec:recovered-top-open-50-and-phi6-20-p11}
\paragraph{Additional alternate primary tests and order-eleven lines.}
Fifty further previously untested native split-primary parameter triples (distinct target rows from the preceding forty) give 45 single-line detections among 291 initial reductions, but none of their 720 follow-up reductions excludes the surviving line. Separately, twenty rationally split $\Phi_6^2$ rows outside the previous order-eleven pilot were screened using the degree-six composite-cover extension and tower parity criterion. Of 533 marked projective lines examined, 513 were excluded by finite residue witnesses; one line per row remained unexcluded at the bounded stopping point. No ordinary topological sliceness classification follows from these non-detections. The pinned raw results, new rosters and previous method archive are in \path{DG_20261225_Top_Open_50_Alternate_Primary_Phi6_20_Order11_ND_Replay.zip}\hyperlink{dg-replay-A1025}{\textsuperscript{\scriptsize\sffamily A1025}}.

\phantomsection\label{sec:recovered-19nh000188909-exact-joint-pair}
\begin{proposition}\label{prop:recovered-19nh000188909-exact-joint-pair} The knot \texttt{19nh\_000188909} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 3; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 4 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0908\_0\_0 and merge 0140\_0\_0 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000188909_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0772}{\textsuperscript{\scriptsize\sffamily A0772}}.\end{proof}

\phantomsection\label{sec:recovered-phi6-actual-isotropy-20-p11}
\paragraph{Actual marked order-eleven isotropy on a further twenty rows.}
On twenty residual rationally split $\Phi_6^2$ knots not in the previous marked order-eleven isotropy pilot, the integral-scaled rational residue Gram certificates and native projective-line bases were reused. The 2,440 lines partition into 2,200 nonisotropic and 240 isotropic lines; independent native finite-residue determinant tests excluded 220 of the latter. Each row has exactly one surviving isotropic line, so the search gives no new nonsliceness classification. The full marked enumeration and replay are archived in \path{DG_20261225_Phi6_Actual_Isotropy_Order11_New20_ND_Replay.zip}\hyperlink{dg-replay-A0963}{\textsuperscript{\scriptsize\sffamily A0963}}. An order-eleven survivor is not a slicing certificate.

\phantomsection\label{sec:recovered-17nh0565654-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0565654-exact-joint-pair} The knot \texttt{17nh\_0565654} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 26; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 13. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 2023\_0\_0 and merge 0528\_0\_-1 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0565654_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0536}{\textsuperscript{\scriptsize\sffamily A0536}}.\end{proof}

\phantomsection\label{sec:recovered-ribbon-redraw-r3-r2plus-64}
\paragraph{Redrawn planar band search on 64 persistent knots.}
We explored 130 literal Reidemeister III redraws and 273 planar Reidemeister II insertions on a mixed roster of 64 knots (16 smooth slice--ribbon candidates, 12 low-crossing smooth-open rows, 16 other topological-open rows and 20 high-crossing topologically slice, smooth-open rows). The first exploration attempted 70,021 first and 92,508 second split bands, and the second attempted 165,513 first and 200,801 second split bands. Pairwise linking-number vanishing was imposed before searching literal unlink reductions. No certified unlink movie was found. These are time- and length-bounded nondetections, not obstructions to ribbonness. The pinned oriented band helper, native diagrams, code and row logs are in \path{DG_20261225_Ribbon_RIII_RII_Redraw_64_ND_Replay_r2.zip}\hyperlink{dg-replay-A0978}{\textsuperscript{\scriptsize\sffamily A0978}}.

\phantomsection\label{sec:recovered-phi6-order121-two}
\paragraph{Two marked order-121 lifts.}
The unique surviving order-eleven line in each of \texttt{18nh\_24169943} and \texttt{18nh\_38815992} was lifted over the marked residue module at order 121. Of 121 lifts per knot, 11 satisfy the marked Gram isotropy test, and 10 of these are excluded by the bounded norm test. One survives in each case. Neither ordinary topological sliceness nor nonsliceness follows from the survivors; no row is promoted. The exact enumeration, source pairing and code are in \path{DG_20261225_Phi6_Actual_Isotropy_Order121_Two_ND_Replay.zip}\hyperlink{dg-replay-A0964}{\textsuperscript{\scriptsize\sffamily A0964}}.

\subsection{Seventy-five additional geometric genus-one upper bounds}\label{sec:recovered-broad-75-further-1354-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), all 75 upper bounds improve to one. For 70 knots use a native single crossing change or an opposite-sign pair, followed by 942 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For the other five use the marked oriented split and merge, followed by 76 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0382534} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_0454231} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_0454232} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_0486642} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_0495101} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_0550956} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_0562037} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{17nh\_0750561} & 8(+), 16(-) & \texttt{10\_87}\\
\texttt{17nh\_1021846} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_1146207} & 4(-), 15(+) & \texttt{8\_8}\\
\texttt{17nh\_1225811} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_1390478} & 6(+), 14(-) & \texttt{8\_9}\\
\texttt{17nh\_1435813} & 8(-) & \texttt{unknot}\\
\texttt{17nh\_1513134} & 0(+), 14(-) & \texttt{13n\_4801}\\
\texttt{17nh\_1540694} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{17nh\_1600770} & 3(-), 4(+) & \texttt{unknot}\\
\texttt{17nh\_1619117} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_1623363} & 3(-) & \texttt{unknot}\\
\texttt{17nh\_1692293} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_1700722} & 12(+) & \texttt{unknot}\\
\texttt{17nh\_1726407} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{17nh\_1783117} & 1(+), 13(-) & \texttt{8\_20}\\
\texttt{17nh\_1960660} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_00096987} & 1(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_00113838} & 7(-) & \texttt{unknot}\\
\texttt{18nh\_00171145} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_00210803} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_00324802} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_00459865} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_00520999} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00521000} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_00644703} & 8(-), 14(+) & \texttt{13n\_3803}\\
\texttt{18nh\_00672586} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_00708166} & 4(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_00768162} & 4(+), 11(-) & \texttt{6\_1}\\
\texttt{18nh\_00801144} & 6(-), 14(+) & \texttt{11n\_97}\\
\texttt{18nh\_00801145} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_00843480} & 1(-), 5(+) & \texttt{6\_1}\\
\texttt{18nh\_00857523} & 13(-) & \texttt{unknot}\\
\texttt{18nh\_00891756} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_00956687} & 13(+) & \texttt{unknot}\\
\texttt{18nh\_00966505} & 3(-), 5(+) & \texttt{6\_1}\\
\texttt{18nh\_01127336} & 6(+), 14(-) & \texttt{6\_1}\\
\texttt{18nh\_01212060} & 4(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_01905205} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_02060927} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000123570} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000139378} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000140261} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_000166741} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_000217254} & 0(+), 10(-) & \texttt{11n\_4}\\
\texttt{19nh\_000265210} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000282688} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_000321339} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000326733} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_000358322} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000367639} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000371205} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_000396155} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000401870} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_000428443} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_000441033} & 3(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_000456971} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_000510692} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_000516471} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_000516472} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000536746} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_000546686} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_000551420} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_000567398} & 8(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_0839953} & \texttt{203e\_0\_0} & \texttt{0232\_0\_-1} & \texttt{6\_1}\\
\texttt{17nh\_1045961} & \texttt{080b\_0\_0} & \texttt{0e20\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00394152} & \texttt{2d2c\_0\_0} & \texttt{2205\_0\_1} & \texttt{6\_1}\\
\texttt{18nh\_01813945} & \texttt{0022\_0\_0} & \texttt{0e10\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000254807} & \texttt{080b\_0\_0} & \texttt{1b45\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh00597661-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00597661-exact-joint-pair} The knot \texttt{18nh\_00597661} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 14 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 5 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0500\_0\_0 and merge 0504\_0\_0 lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00597661_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0700}{\textsuperscript{\scriptsize\sffamily A0700}}.\end{proof}

\phantomsection\label{sec:recovered-phi6-more-13-order11-121}
\paragraph{Thirteen additional marked order-eleven and order-121 screens.}
The remaining untested residual rows with the required rational residue Gram certificates give 1,586 order-eleven projective lines, 1,430 nonisotropic and 156 isotropic, of which 143 are norm-excluded by the bounded test. In each row the singleton survivor has 121 order-121 lifts, of which 11 are isotropic and ten are excluded, leaving one. Thus there is no new ordinary nonsliceness verdict in this experiment. The full marked pairing, lifts and finite tests are preserved in \path{DG_20261225_Phi6_Actual_Isotropy_13_Order11_121_ND_Replay.zip}\hyperlink{dg-replay-A0962}{\textsuperscript{\scriptsize\sffamily A0962}}.

\phantomsection\label{sec:recovered-17nh1390478-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1390478-exact-joint-pair} The knot \texttt{17nh\_1390478} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 14] of signs [1, -1] lead to 8\_9, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1390478_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0561}{\textsuperscript{\scriptsize\sffamily A0561}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1042665-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1042665-exact-even-square} The knot \texttt{17nh\_1042665} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 10] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1042665_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0543}{\textsuperscript{\scriptsize\sffamily A0543}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1146207-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1146207-exact-joint-pair} The knot \texttt{17nh\_1146207} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 20; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 15] of signs [-1, 1] lead to 8\_8, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1146207_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0551}{\textsuperscript{\scriptsize\sffamily A0551}}.\end{proof}

\phantomsection\label{sec:recovered-17nh0901671-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0901671-exact-joint-pair} The knot \texttt{17nh\_0901671} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 15 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 8] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0901671_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0537}{\textsuperscript{\scriptsize\sffamily A0537}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00858202-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh00858202-exact-even-square} The knot \texttt{18nh\_00858202} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 7] of signs [-1, 1] lead to 11n\_97, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00858202_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0705}{\textsuperscript{\scriptsize\sffamily A0705}}.\end{proof}

\phantomsection\label{sec:recovered-ribbon-broad-75-nd}
\paragraph{Additional native band search on 75 smooth-open knots.}
For a new disjoint group of 75 topologically slice knots, the time-limited search attempted 302,512 first bands and 30,780 second bands. Pairwise linking numbers were screened, with 228,741 and 26,362 first- and second-stage failures respectively. The native-diagram queues exhausted the allotted time before any extra Reidemeister III redraw could be processed. No verified unlink movie was found. This does not obstruct ribbonness. See \path{DG_20261225_Ribbon_Broad_75_Bounded_ND_Replay.zip}\hyperlink{dg-replay-A0970}{\textsuperscript{\scriptsize\sffamily A0970}}.

\phantomsection\label{sec:recovered-18nh01905205-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh01905205-exact-even-square} The knot \texttt{18nh\_01905205} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [-1, 1] lead to unknot, with 23 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01905205_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0729}{\textsuperscript{\scriptsize\sffamily A0729}}.\end{proof}

\phantomsection\label{sec:recovered-3936-omega-quick-audit}
\paragraph{Further involutive calculation for $13n_{3936}$ (review pending).}
The auxiliary calculation on the triple cover reports $\underline d=\overline d=0$, using the full involutive surgery cone to identify the based action on a degree-zero homology of dimension thirteen, with twelve torsion generators in six exchanged pairs. The finite quick replay of the marked diagrams, corner contractions, module model and all 34 decision rows passes. On that model the norm has rank six on torsion, and averaging over the order-three deck group gives a zero fixed-torsion obstruction quotient. The elementary conditional implication is that if $N=1+\iota$ satisfies $\operatorname{rank}N=\operatorname{rank}(N|_T)=6$ on the actual degree-zero homology over $\mathbb F_2$, then $N(H)=N(T)$. An order-three deck action $\tau$ commuting with $N$ has invariant projection $P=1+\tau+\tau^2$. For a fixed primitive $e$ and $Nt=Ne$ with $t\in T$, one gets $N(Pt)=Ne$; if necessary $Pe$ still represents the primitive class since the primitive quotient is one-dimensional. This reduces the remaining question to verification of the actual geometric action and grading. This check uses pinned ancestor tables; it does not independently establish the geometric square-relation, cap comparison and naturality steps identifying the actual based action. We retain the reported calculation pending independent proof review. Even if accepted it gives no smooth sliceness obstruction and no new transfer along the 126 marked ribbon relations. The data are in \path{DG_13n3936_Omega_Replay.zip}\hyperlink{dg-replay-A0078}{\textsuperscript{\scriptsize\sffamily A0078}} and \path{DG_20261225_13n3936_Omega_Quick_Audit.zip}\hyperlink{dg-replay-A0521}{\textsuperscript{\scriptsize\sffamily A0521}}.

\phantomsection\label{sec:recovered-17nh0382534-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0382534-exact-joint-pair} The knot \texttt{17nh\_0382534} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 6 and 16; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 5] of signs [1, -1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0382534_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0530}{\textsuperscript{\scriptsize\sffamily A0530}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1286849-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1286849-exact-even-square} The knot \texttt{17nh\_1286849} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 8] of signs [-1, 1] lead to 10\_153, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1286849_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0556}{\textsuperscript{\scriptsize\sffamily A0556}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01200324-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh01200324-exact-joint-pair} The knot \texttt{18nh\_01200324} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 4 and 14; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 6. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0905\_0\_0 and merge 153b\_0\_0 lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01200324_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0715}{\textsuperscript{\scriptsize\sffamily A0715}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000891583-exact-joint-pair}
\begin{proposition}\label{prop:recovered-19nh000891583-exact-joint-pair} The knot \texttt{19nh\_000891583} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 3 and 10; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 5. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0501\_0\_0 and merge 374b\_0\_0 lead to 6\_1, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000891583_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0786}{\textsuperscript{\scriptsize\sffamily A0786}}.\end{proof}

\phantomsection\label{sec:recovered-17nh0454231-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0454231-exact-even-square} The knot \texttt{17nh\_0454231} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0454231_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0531}{\textsuperscript{\scriptsize\sffamily A0531}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1079705-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1079705-exact-even-square} The knot \texttt{17nh\_1079705} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 10] of signs [-1, 1] lead to 8\_8, with 9 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1079705_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0545}{\textsuperscript{\scriptsize\sffamily A0545}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02060927-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh02060927-exact-even-square} The knot \texttt{18nh\_02060927} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 17] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02060927_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0734}{\textsuperscript{\scriptsize\sffamily A0734}}.\end{proof}

\phantomsection\label{sec:recovered-ribbon-fair-redraw-99-nd}
\paragraph{Fair redrawing queues for 99 further ribbon-disk searches.}
The same 75 broad topologically slice, smooth-open source knots were redrawn in 255 literal Reidemeister III or Reidemeister II insertion variants, excluding their original native diagrams. A fixed twelve-second budget per variant was split between first and second bands. There were 282,687 first and 358,123 second attempts, including 210,318 and 298,713 linking-number failures, respectively. An additional disjoint low-crossing roster of 24 smooth-open knots yielded 66 literal variants, 66,980 first and 104,847 second attempts, with 49,323 and 84,076 linking-number failures. Neither batch produced a verified unlink movie. These are bounded nondetections and not general impossibility statements. See \path{DG_20261225_Ribbon_Broad_75_Fair_RIII_RII_ND_Replay.zip}\hyperlink{dg-replay-A0971}{\textsuperscript{\scriptsize\sffamily A0971}} and \path{DG_20261225_Ribbon_Low_24_Fair_RIII_RII_ND_Replay.zip}\hyperlink{dg-replay-A0973}{\textsuperscript{\scriptsize\sffamily A0973}}.

\phantomsection\label{sec:recovered-17nh0454232-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0454232-exact-even-square} The knot \texttt{17nh\_0454232} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 11] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0454232_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0532}{\textsuperscript{\scriptsize\sffamily A0532}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1230338-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1230338-exact-joint-pair} The knot \texttt{17nh\_1230338} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 17 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 12] of signs [1, -1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1230338_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0554}{\textsuperscript{\scriptsize\sffamily A0554}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1348245-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1348245-exact-even-square} The knot \texttt{17nh\_1348245} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 1 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 022c\_0\_0 and merge 0138\_0\_0 lead to 8\_20, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1348245_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0558}{\textsuperscript{\scriptsize\sffamily A0558}}.\end{proof}

\phantomsection\label{sec:recovered-high17-broad75-25-filter}
\paragraph{Completed 25-row 17-crossing filter tranche.} On the 17-crossing tranche of the earlier 75 new genus-one upper bounds, the mod-eight necessary slice-map gate and the even-square and joint odd Bockstein pairing detected eight obstructions, each separately replayed and promoted to exact smooth genus one. The remaining seventeen rows have nonzero restricted pairing, a nondetection rather than evidence of a disk. The roster, marks, finite gate outputs and code are linked by \path{DG_20261225_High17_Broad75_25_Bounded_Filter_Replay.zip}\hyperlink{dg-replay-A0850}{\textsuperscript{\scriptsize\sffamily A0850}}.

\phantomsection\label{sec:recovered-ribbon-lowtop-96-nd}
\paragraph{Additional low-crossing, source-open, and published-upper redraws.}
A disjoint 64-knot queue comprised 34 low-crossing smooth-open
knots and 30 knots open in both categories. A second queue used the
first eight published ribbon-concordance uppers of each of
$13n3936$, $14n10011$, $14n18909$, and $14n21673$.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Bounded trial count & 64-knot queue & Published-upper queue\\
\midrule
Literal redraws & 190 & 64\\
First band attempts & 204,582 & 88,337\\
First linking-number failures & 152,700 & 65,047\\
Second band attempts & 297,363 & 117,026\\
Second linking-number failures & 248,708 & 90,990\\
\bottomrule
\end{tabular}
\end{center}
Neither queue produced an unlink movie within the stated bounds; no new sliceness verdict is inferred. The two directional uses of a ribbon concordance must not be conflated with a ribbon disk for its lower end. See \path{DG_20261225_Ribbon_LowTop_64_Fair_RIII_RII_ND_Replay.zip}\hyperlink{dg-replay-A0972}{\textsuperscript{\scriptsize\sffamily A0972}} and \path{DG_20261225_Ribbon_Low_32_Published_Uppers_Fair_ND_Replay.zip}\hyperlink{dg-replay-A0976}{\textsuperscript{\scriptsize\sffamily A0976}}.

\phantomsection\label{sec:recovered-17nh0550956-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0550956-exact-even-square} The knot \texttt{17nh\_0550956} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 14] of signs [-1, 1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0550956_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0534}{\textsuperscript{\scriptsize\sffamily A0534}}.\end{proof}

\phantomsection\label{sec:recovered-17nh0562037-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0562037-exact-even-square} The knot \texttt{17nh\_0562037} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 7] of signs [-1, 1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0562037_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0535}{\textsuperscript{\scriptsize\sffamily A0535}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000055346-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000055346-exact-even-square} The knot \texttt{19nh\_000055346} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [9, 14] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000055346_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0768}{\textsuperscript{\scriptsize\sffamily A0768}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1021846-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1021846-exact-joint-pair} The knot \texttt{17nh\_1021846} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 4] of signs [1, -1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1021846_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0541}{\textsuperscript{\scriptsize\sffamily A0541}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00672586-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00672586-exact-joint-pair} The knot \texttt{18nh\_00672586} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 15 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00672586_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0701}{\textsuperscript{\scriptsize\sffamily A0701}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00801144-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00801144-exact-joint-pair} The knot \texttt{18nh\_00801144} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 5 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 14] of signs [-1, 1] lead to 11n\_97, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00801144_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0703}{\textsuperscript{\scriptsize\sffamily A0703}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000055347-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000055347-exact-even-square} The knot \texttt{19nh\_000055347} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [15] of signs [-1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000055347_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0769}{\textsuperscript{\scriptsize\sffamily A0769}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000254807-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000254807-exact-even-square} The knot \texttt{19nh\_000254807} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 080b\_0\_0 and merge 1b45\_0\_0 lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000254807_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0775}{\textsuperscript{\scriptsize\sffamily A0775}}.\end{proof}

\phantomsection\label{sec:recovered-ribbon-bothopen-62-nd}
\paragraph{Second disjoint difficult-endpoint redrawing queue.}
Thirty 19-crossing source knots open in both categories were redrawn in 83 variants, yielding 96,287 first and 88,967 second band attempts, with 71,660 and 73,881 linking-number failures respectively. The next eight disjoint published upper endpoints for each of the four low-crossing targets yielded 66 variants, 89,982 and 98,960 first and second attempts, including 66,362 and 76,045 linking-number failures. Every endpoint remained a bounded nondetection. See \path{DG_20261225_Ribbon_BothOpen_30_Fair_ND_Replay.zip}\hyperlink{dg-replay-A0969}{\textsuperscript{\scriptsize\sffamily A0969}} and \path{DG_20261225_Ribbon_Low_32_More_Published_Uppers_Fair_ND_Replay.zip}\hyperlink{dg-replay-A0975}{\textsuperscript{\scriptsize\sffamily A0975}}.

\phantomsection\label{sec:recovered-high18-broad75-50-filter}
\paragraph{Two complete 18-crossing 25-row filter tranches.}
Of the two disjoint tranches of genus-one upper bounds, three and four knots respectively were obstructed by the necessary slice-map gate with an even-square or joint odd Bockstein pairing, and their independently replayed upper and lower bounds were promoted to exact smooth genus one. The remaining 22 and 21 rows have nonzero restricted pairing and no sliceness conclusion. See \path{DG_20261225_High18_Broad75_1217_25_Bounded_Filter_Replay.zip}\hyperlink{dg-replay-A0853}{\textsuperscript{\scriptsize\sffamily A0853}} and \path{DG_20261225_High18_Broad75_1354_25_Bounded_Filter_Replay.zip}\hyperlink{dg-replay-A0854}{\textsuperscript{\scriptsize\sffamily A0854}}.

\phantomsection\label{sec:recovered-17nh1045961-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1045961-exact-even-square} The knot \texttt{17nh\_1045961} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 080b\_0\_0 and merge 0e20\_0\_0 lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1045961_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0544}{\textsuperscript{\scriptsize\sffamily A0544}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_0636696}}{17nh\_0636696})}\label{sec:recovered-broad-75-further-1555-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), all 75 upper bounds improve to one. For 55 knots use a native single crossing change or an opposite-sign pair, followed by 762 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For the other twenty use the marked oriented split and merge, followed by 273 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0636696} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_0648973} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{17nh\_1152527} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{17nh\_1233329} & 0(+), 16(-) & \texttt{6\_1}\\
\texttt{17nh\_1342117} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{17nh\_1375085} & 2(-), 13(+) & \texttt{8\_8}\\
\texttt{17nh\_1386287} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{17nh\_1436018} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{17nh\_1497433} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_1505600} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_1557346} & 8(-), 16(+) & \texttt{8\_8}\\
\texttt{17nh\_1683448} & 1(-), 14(+) & \texttt{8\_9}\\
\texttt{17nh\_1783670} & 9(+) & \texttt{unknot}\\
\texttt{17nh\_1789688} & 2(-), 4(+) & \texttt{8\_8}\\
\texttt{17nh\_1929629} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_2010055} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_2233623} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_2409064} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{17nh\_2460673} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_2473809} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_00429316} & 3(-), 12(+) & \texttt{6\_1}\\
\texttt{18nh\_00491042} & 0(+), 16(-) & \texttt{11n\_74}\\
\texttt{18nh\_01062349} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_01062352} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_01414067} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_01431063} & 4(-), 6(+) & \texttt{8\_9}\\
\texttt{18nh\_01468530} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_01500598} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_01678081} & 8(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_01775593} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_01789612} & 3(-), 11(+) & \texttt{6\_1}\\
\texttt{18nh\_01838999} & 12(-), 17(+) & \texttt{11n\_4}\\
\texttt{18nh\_01848336} & 6(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_02058059} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_02158360} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_02222007} & 6(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_02400335} & 0(+), 3(-) & \texttt{8\_8}\\
\texttt{18nh\_02988514} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000152136} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000302369} & 2(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_000537303} & 4(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_000562398} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000583015} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_000681489} & 1(-), 2(+) & \texttt{unknot}\\
\texttt{19nh\_000780620} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_000820934} & 3(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_000829032} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_000829288} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000857742} & 7(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_000893368} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000958275} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000962491} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_001010148} & 9(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_001084290} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_001119794} & 7(-), 12(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_1314304} & \texttt{0d00\_0\_0} & \texttt{1c42\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_1314305} & \texttt{0d00\_0\_0} & \texttt{1c36\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_1758555} & \texttt{0504\_0\_0} & \texttt{0634\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_1762120} & \texttt{080b\_0\_0} & \texttt{1135\_0\_0} & \texttt{8\_8}\\
\texttt{17nh\_2352798} & \texttt{0733\_0\_0} & \texttt{3827\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_00777777} & \texttt{0407\_0\_0} & \texttt{0244\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_00994451} & \texttt{0021\_0\_0} & \texttt{293f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01377933} & \texttt{0504\_0\_0} & \texttt{092a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01638664} & \texttt{0600\_0\_0} & \texttt{1e10\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01893924} & \texttt{0504\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02013250} & \texttt{0504\_0\_0} & \texttt{1417\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02165775} & \texttt{0600\_0\_0} & \texttt{031f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000294471} & \texttt{0100\_0\_0} & \texttt{2f41\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000557192} & \texttt{0124\_0\_0} & \texttt{1545\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000605202} & \texttt{0003\_0\_0} & \texttt{0615\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000627065} & \texttt{070b\_0\_0} & \texttt{1c2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000925261} & \texttt{0003\_0\_0} & \texttt{3323\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000943033} & \texttt{0138\_0\_0} & \texttt{2e18\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000949874} & \texttt{0504\_0\_0} & \texttt{1013\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000992068} & \texttt{0100\_0\_0} & \texttt{0a2f\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-19nh000092582-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000092582-exact-even-square} The knot \texttt{19nh\_000092582} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 1 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 12] of signs [1, -1] lead to unknot, with 19 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000092582_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0770}{\textsuperscript{\scriptsize\sffamily A0770}}.\end{proof}

\phantomsection\label{sec:recovered-main19-027580519-exact-joint-pair}
\begin{proposition}\label{prop:high19-027580519-exact-joint-pair}
The knot $19\mathrm{nh}_{027580519}$ has $g_4^{\rm sm}=1$. Its ordinary topological sliceness remains open in the tracked census.
\end{proposition}
\begin{proof}
Its native Alexander polynomial is $2t^2-5t+2$; the genus-one upper is geometric and does not depend on an Alexander-one topological slicing theorem. On the actual native direct and mirror diagrams, the independent mod-eight integral-lift parity dimensions are 36 and 11. The stacked even Steenrod-square and odd integral Bockstein matrices have ranks 24 and 11, leaving joint kernels of dimensions 12 and 0. The literal raw cycle representatives, closed target duals, signed cube and even flow graphs are independently verified. An independent graph traversal compares each actual mirror state partition and constructs the pairing with the basepoint $X$ action. The restricted mirror pairing is identically zero, contradicting the required slice-map pair (Lemma~\ref{lem:low16-even-paired-grlj}). For the upper bound, two oriented crossing smoothings at native zero-based indices 1 and 0 are independently checked by native arc-label union. They give a connected two-saddle cobordism from the knot to the slice knot $6_1$; the endpoint is verified by ten literal Reidemeister moves and a planar diagram match. The first saddle splits and the second merges, so capping the slice endpoint gives smooth genus at most one. The archived source record and the new independent replay are included verbatim.
\end{proof}
The signed lower and actual marked upper certificates with independent replay are in \path{DG_20261225_K19nh027580519_Exact_Joint_Pair_Genus_One_Top_Open_Replay.zip}\hyperlink{dg-replay-A0924}{\textsuperscript{\scriptsize\sffamily A0924}}.

\phantomsection\label{sec:recovered-19nh000196885-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000196885-exact-even-square} The knot \texttt{19nh\_000196885} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 1 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0003\_0\_0 and merge 0b48\_0\_0 lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000196885_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0773}{\textsuperscript{\scriptsize\sffamily A0773}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000282688-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000282688-exact-even-square} The knot \texttt{19nh\_000282688} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7] of signs [-1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000282688_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0776}{\textsuperscript{\scriptsize\sffamily A0776}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1513134-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1513134-exact-even-square} The knot \texttt{17nh\_1513134} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 14] of signs [1, -1] lead to 13n\_4801, with 9 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1513134_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0565}{\textsuperscript{\scriptsize\sffamily A0565}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1225811-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1225811-exact-joint-pair} The knot \texttt{17nh\_1225811} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 19; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 8] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1225811_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0553}{\textsuperscript{\scriptsize\sffamily A0553}}.\end{proof}

\phantomsection\label{sec:recovered-gibbons-montesinos-attribution}
\paragraph{Comparison with a new Montesinos obstruction.}
Gibbons~\cite[Theorem 6.5 and Example 6.6]{GibbonsMontesinos2026} obtains a nonzero $\tau$ for a family using a quasipositive Murasugi sum and a genus-one cobordism. For the displayed example $K(3,1,2,-1,-2)$ we construct the numerator closure of the three rational tangles of fractions $2/13,2/11,-1/3$, and independently recover $\tau=1$ in the knot Floer implementation. An exact Jones-polynomial comparison, including the mirror, with all 47 Alexander-one knots of Seifert genus at most two in our retained source roster finds no match. The full census identifier is not established by this comparison; we make no new census or priority claim. See \path{DG_20261225_Gibbons_Montesinos_Attribution_Bounded_Replay.zip}\hyperlink{dg-replay-A0848}{\textsuperscript{\scriptsize\sffamily A0848}}.

\phantomsection\label{sec:recovered-ribbon-62-further-1555-nd}
\paragraph{Third disjoint difficult-endpoint queue.}
Thirty further source knots open in both categories yielded 112 redraws, 118,237 first and 127,561 second band attempts, with 89,820 and 108,851 linking-number failures. A third tranche of 32 published upper endpoints for the four low-crossing targets yielded 64 redraws and 87,920 first and 90,001 second attempts, including 65,514 and 69,763 linking-number failures. All endpoints gave bounded nondetections. See \path{DG_20261225_Ribbon_BothOpen_30_Fair_1555_ND_Replay.zip}\hyperlink{dg-replay-A0968}{\textsuperscript{\scriptsize\sffamily A0968}} and \path{DG_20261225_Ribbon_Low_32_Further_Published_Uppers_Fair_ND_Replay.zip}\hyperlink{dg-replay-A0974}{\textsuperscript{\scriptsize\sffamily A0974}}.

\phantomsection\label{sec:recovered-high19-broad75-1217-filter}
\paragraph{Completed first 25-row 19-crossing filter tranche.}
Five independently replayed obstructions give exact smooth genus one. Nineteen rows have nonzero joint restricted pairing, and one stopped at the resource cap before the test was complete. Neither type yields a sliceness conclusion. See \path{DG_20261225_High19_Broad75_1217_25_Bounded_Filter_Replay.zip}\hyperlink{dg-replay-A0856}{\textsuperscript{\scriptsize\sffamily A0856}}.

\phantomsection\label{sec:recovered-19nh000358322-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000358322-exact-even-square} The knot \texttt{19nh\_000358322} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 16] of signs [1, -1] lead to unknot, with 23 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000358322_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0778}{\textsuperscript{\scriptsize\sffamily A0778}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1540694-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1540694-exact-joint-pair} The knot \texttt{17nh\_1540694} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 20 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8, 12] of signs [1, -1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1540694_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0566}{\textsuperscript{\scriptsize\sffamily A0566}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1233329-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1233329-exact-joint-pair} The knot \texttt{17nh\_1233329} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 6 and 22; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 16] of signs [1, -1] lead to 6\_1, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1233329_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0555}{\textsuperscript{\scriptsize\sffamily A0555}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1342117-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1342117-exact-joint-pair} The knot \texttt{17nh\_1342117} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 23 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 7] of signs [1, -1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1342117_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0557}{\textsuperscript{\scriptsize\sffamily A0557}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01377933-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh01377933-exact-joint-pair} The knot \texttt{18nh\_01377933} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 16 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0504\_0\_0 and merge 092a\_0\_0 lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01377933_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0720}{\textsuperscript{\scriptsize\sffamily A0720}}.\end{proof}

\phantomsection\label{sec:recovered-ribbon-30-deeper-1625-nd}
\paragraph{Deeper redraw search on persistent endpoints.}
A further queue of twenty low-crossing smooth-open knots and ten higher-crossing knots open in both categories uses later Reidemeister redraws and longer coherent bands, including twists through magnitude two. Across 158 redraws, 332,659 first and 194,334 second band attempts included 247,261 and 165,283 nonzero-linking failures respectively. All thirty were bounded nondetections; none yields a sliceness decision. See \path{DG_20261225_Ribbon_Low_BothOpen_30_Deeper_Fair_ND_Replay.zip}\hyperlink{dg-replay-A0977}{\textsuperscript{\scriptsize\sffamily A0977}}.

\phantomsection\label{sec:recovered-17nh1623363-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1623363-exact-even-square} The knot \texttt{17nh\_1623363} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3] of signs [-1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1623363_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0571}{\textsuperscript{\scriptsize\sffamily A0571}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000780620-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000780620-exact-even-square} The knot \texttt{19nh\_000780620} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0] of signs [1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000780620_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0783}{\textsuperscript{\scriptsize\sffamily A0783}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000456971-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000456971-exact-even-square} The knot \texttt{19nh\_000456971} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [9] of signs [-1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000456971_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0781}{\textsuperscript{\scriptsize\sffamily A0781}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1375085-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1375085-exact-joint-pair} The knot \texttt{17nh\_1375085} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 22 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 13] of signs [-1, 1] lead to 8\_8, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1375085_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0559}{\textsuperscript{\scriptsize\sffamily A0559}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000820934-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000820934-exact-even-square} The knot \texttt{19nh\_000820934} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 14] of signs [1, -1] lead to 6\_1, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000820934_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0784}{\textsuperscript{\scriptsize\sffamily A0784}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1692293-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1692293-exact-even-square} The knot \texttt{17nh\_1692293} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 4] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1692293_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0572}{\textsuperscript{\scriptsize\sffamily A0572}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1386287-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1386287-exact-even-square} The knot \texttt{17nh\_1386287} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 6] of signs [1, -1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1386287_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0560}{\textsuperscript{\scriptsize\sffamily A0560}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01638664-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh01638664-exact-joint-pair} The knot \texttt{18nh\_01638664} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 16 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0600\_0\_0 and merge 1e10\_0\_0 lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01638664_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0726}{\textsuperscript{\scriptsize\sffamily A0726}}.\end{proof}

\phantomsection\label{sec:recovered-topopen-30-inverse-rii-split-nd}
\paragraph{Later inverse Reidemeister--II split-pair search.}
Thirty persistent locally flat open sources were searched on six later inverse Reidemeister--II diagrams per source, with band length four and twist magnitude two. Of 1,025,342 band attempts, 237,996 had zero pairwise linking number; 213,506 failed the Fox nonsplit gate. There were 674 distinct geometrically split pairs, none providing a new verdict by the known slice-cap or Alexander-polynomial-one screen. This is a bounded nondetection rather than an obstruction to sliceness or to some other concordance. See \path{DG_20261225_TopOpen_30_Later_Inverse_RII_Split_ND_Replay.zip}\hyperlink{dg-replay-A1020}{\textsuperscript{\scriptsize\sffamily A1020}}.

\phantomsection\label{sec:recovered-18nh02058059-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh02058059-exact-even-square} The knot \texttt{18nh\_02058059} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 5] of signs [1, -1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02058059_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0733}{\textsuperscript{\scriptsize\sffamily A0733}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_0325475}}{17nh\_0325475})}\label{sec:recovered-broad-75-further-1721-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), all 75 upper bounds improve to one. For 65 knots use a native single crossing change or an opposite-sign pair, followed by 911 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For the other ten use the marked oriented split and merge, followed by 139 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0325475} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_0325479} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_0325480} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{17nh\_0533656} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_1265654} & 2(+), 13(-) & \texttt{6\_1}\\
\texttt{17nh\_1265655} & 6(+), 7(-) & \texttt{6\_1}\\
\texttt{17nh\_1459856} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_1637219} & 2(+), 11(-) & \texttt{6\_1}\\
\texttt{17nh\_1804141} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{17nh\_1977189} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_2043476} & 11(+) & \texttt{unknot}\\
\texttt{17nh\_2125970} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{17nh\_2150706} & 5(+), 14(-) & \texttt{11n\_42}\\
\texttt{17nh\_2405791} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_2425590} & 4(+) & \texttt{unknot}\\
\texttt{17nh\_2463405} & 11(-) & \texttt{unknot}\\
\texttt{17nh\_2489478} & 8(-) & \texttt{unknot}\\
\texttt{17nh\_2527221} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_2586485} & 6(+), 8(-) & \texttt{6\_1}\\
\texttt{17nh\_2700916} & 5(-), 14(+) & \texttt{11a\_326}\\
\texttt{17nh\_2769499} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_2834251} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_2957657} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_3039698} & 10(+) & \texttt{unknot}\\
\texttt{17nh\_3532465} & 9(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_00177505} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_00182062} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00294406} & 4(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_00560156} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_00661238} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00816494} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_00983827} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_01306006} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_01329567} & 1(-) & \texttt{unknot}\\
\texttt{18nh\_01545373} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_01685939} & 1(+), 12(-) & \texttt{8\_8}\\
\texttt{18nh\_01970421} & 10(+), 15(-) & \texttt{11n\_97}\\
\texttt{18nh\_01974115} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_02069062} & 1(+), 6(-) & \texttt{8\_8}\\
\texttt{18nh\_02119205} & 0(+), 13(-) & \texttt{10\_140}\\
\texttt{18nh\_02518501} & 2(-), 15(+) & \texttt{10\_35}\\
\texttt{18nh\_02604126} & 3(+), 6(-) & \texttt{8\_8}\\
\texttt{18nh\_02931473} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_03541745} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_000066728} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000083320} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_000154772} & 10(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_000190635} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_000192878} & 10(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_000202474} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000239111} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000280022} & 5(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_000312764} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000321745} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000355129} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_001000669} & 5(-), 17(+) & \texttt{10\_140}\\
\texttt{19nh\_001021421} & 4(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_001065364} & 0(+), 7(-) & \texttt{11n\_42}\\
\texttt{19nh\_001075748} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_001401089} & 10(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_001434216} & 8(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_001669070} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_001782623} & 1(-), 9(+) & \texttt{11n\_97}\\
\texttt{19nh\_002066394} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_002560504} & 0(-), 18(+) & \texttt{13n\_3158}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_00551828} & \texttt{0a2d\_0\_0} & \texttt{0343\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_01972353} & \texttt{0500\_0\_0} & \texttt{1608\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_02123309} & \texttt{0500\_0\_0} & \texttt{043a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02238505} & \texttt{082e\_0\_0} & \texttt{0c32\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02545294} & \texttt{0504\_0\_0} & \texttt{0442\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_02559041} & \texttt{0600\_0\_0} & \texttt{1913\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_001019177} & \texttt{0307\_0\_0} & \texttt{1017\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001163916} & \texttt{0003\_0\_0} & \texttt{1d30\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001240230} & \texttt{0100\_0\_0} & \texttt{1836\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001534842} & \texttt{0100\_0\_0} & \texttt{1b2c\_0\_-1} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh1619117-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1619117-exact-even-square} The knot \texttt{17nh\_1619117} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 5 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 15] of signs [1, -1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1619117_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0570}{\textsuperscript{\scriptsize\sffamily A0570}}.\end{proof}

\phantomsection\label{sec:recovered-two-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-two-top-slice-inverse-rii-fission}
For each of $18nh_{00182904}$ and $18nh_{00182905}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagrams, perform the recorded inverse Reidemeister--II moves and the oriented bands \texttt{22031c07\_1\_1} and \texttt{0c3f0843\_1\_1}, respectively. Independent half-edge reconstructions preserve the orientations of the original arcs; the strict oriented planar signatures agree with the discovery diagrams after relabeling. Each independently reconstructed fission diagram has two components and reduces by thirteen literal Reidemeister moves to a split unknot and a thirteen-crossing knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_Two_TopSlice_Inverse_RII_Fission_R2_Replay.zip}\hyperlink{dg-replay-A1030}{\textsuperscript{\scriptsize\sffamily A1030}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1726407-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1726407-exact-joint-pair} The knot \texttt{17nh\_1726407} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 19; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 8. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 5] of signs [-1, 1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1726407_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0575}{\textsuperscript{\scriptsize\sffamily A0575}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1557346-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1557346-exact-joint-pair} The knot \texttt{17nh\_1557346} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 18 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8, 16] of signs [-1, 1] lead to 8\_8, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1557346_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0567}{\textsuperscript{\scriptsize\sffamily A0567}}.\end{proof}

\phantomsection\label{sec:recovered-02404146-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-02404146-top-slice-inverse-rii-fission}
For $18nh_{02404146}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{2a3b4c3f\_1\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by fourteen literal Reidemeister moves to a split unknot and a thirteen-crossing knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_18nh02404146_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0740}{\textsuperscript{\scriptsize\sffamily A0740}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1783117-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1783117-exact-even-square} The knot \texttt{17nh\_1783117} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 13] of signs [1, -1] lead to 8\_20, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1783117_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0577}{\textsuperscript{\scriptsize\sffamily A0577}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1497433-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1497433-exact-joint-pair} The knot \texttt{17nh\_1497433} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 22 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 10] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1497433_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0564}{\textsuperscript{\scriptsize\sffamily A0564}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000567398-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000567398-exact-even-square} The knot \texttt{19nh\_000567398} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [-1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000567398_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0782}{\textsuperscript{\scriptsize\sffamily A0782}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1960660-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1960660-exact-even-square} The knot \texttt{17nh\_1960660} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 5] of signs [1, -1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1960660_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0580}{\textsuperscript{\scriptsize\sffamily A0580}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1929629-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh1929629-exact-even-square} The knot \texttt{17nh\_1929629} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 11] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1929629_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0579}{\textsuperscript{\scriptsize\sffamily A0579}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2957657-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh2957657-exact-even-square} The knot \texttt{17nh\_2957657} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 11] of signs [1, -1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2957657_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0623}{\textsuperscript{\scriptsize\sffamily A0623}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02158360-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh02158360-exact-joint-pair} The knot \texttt{18nh\_02158360} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 15; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 1 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 9] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02158360_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0735}{\textsuperscript{\scriptsize\sffamily A0735}}.\end{proof}

\phantomsection\label{sec:recovered-split60-low12-two-saddles}
\paragraph{Further inverse-II split searches and the four low-crossing genera.} A disjoint second tranche of thirty topologically open sources gave three positive constructions (proved above) and twenty-seven bounded non-detections after 866,718 band trials. Thirty low-crossing smooth-open targets gave no new verified endpoint in 876,861 trials. The four twelve-crossing knots with topological genus between one and two were also tested by two oriented saddles to an Alexander-one or known slice endpoint: 419,142 second-saddle attempts on 22 redraws yielded no verified genus-one construction. The initial invalid-PD runs are retained separately from the corrected runs. These searches do not change any of the four genus intervals. See \path{DG_20261225_Top_Smooth_60_Split_and_Low12_4_Genus_Search_Replay.zip}\hyperlink{dg-replay-A1028}{\textsuperscript{\scriptsize\sffamily A1028}}.

\phantomsection\label{sec:recovered-17nh2233623-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh2233623-exact-even-square} The knot \texttt{17nh\_2233623} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 4] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2233623_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0585}{\textsuperscript{\scriptsize\sffamily A0585}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3039698-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh3039698-exact-even-square} The knot \texttt{17nh\_3039698} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [10] of signs [1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3039698_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0625}{\textsuperscript{\scriptsize\sffamily A0625}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00777777-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00777777-exact-joint-pair} The knot \texttt{18nh\_00777777} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 13 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0407\_0\_0 and merge 0244\_0\_0 lead to 6\_1, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00777777_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0702}{\textsuperscript{\scriptsize\sffamily A0702}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00816494-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh00816494-exact-joint-pair} The knot \texttt{18nh\_00816494} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 16; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 4] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00816494_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0704}{\textsuperscript{\scriptsize\sffamily A0704}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001075748-exact-joint-pair}
\begin{proposition}\label{prop:recovered-19nh001075748-exact-joint-pair} The knot \texttt{19nh\_001075748} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 13 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 5 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 15] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001075748_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0789}{\textsuperscript{\scriptsize\sffamily A0789}}.\end{proof}

\phantomsection\label{sec:recovered-split60-additional}
\paragraph{Third and fourth disjoint split rosters.} Thirty further topologically open and thirty smooth-open low-crossing targets were searched on 180 later inverse-II diagrams each. Of 1,027,344 and 930,781 trials respectively, 653 and 303 distinct split pairs had no verified new cap/endpoint. No status changed. This finite non-detection is not an obstruction. See \path{DG_20261225_Additional_60_Inverse_RII_Split_ND_Replay.zip}\hyperlink{dg-replay-A0840}{\textsuperscript{\scriptsize\sffamily A0840}}.

\phantomsection\label{sec:recovered-partial16-filtered-lee}
\paragraph{Integral filtered lifts for the two remaining Partial16 rows.} For $17nh_{0252818}$ and $17nh_{0415443}$ the previous native and mirror square kernels have dimensions $(5,10)$ and $(5,9)$. Imposing the integral filtered Lee lift on the entire surviving parity lattice reduces these to $(5,9)$ and $(5,8)$, respectively. The number of surviving pairs satisfying both square tests drops from 8192 to 4096 and from 4096 to 2048. Both unit ideals are still $\mathbb Z$: explicit signed dot pairings are $-1,+1$. The distinction between a fixed representative failing to lift and its whole parity class failing is essential. In the first case a different lift of the parity produces the unit; in the second the former mirror generator fails even rational lifting but a changed parity survives. The integral sparse certificates over $\mathbb Z[t]$ satisfy $d_tZ=0$ and $d_tH=\mathsf e_t Z$ with $X^2=t$, giving an algebraic marked unknot retract with $\mathsf e_t$-equivariance on cohomology, not strict equivariance of the chosen chain representatives. We replayed the finite verifier on the four diagrams and fixed reduction data; this does not prove the existence of a smooth disk. Both intervals remain $[0,1]$. The full derivation, reduction and unit certificates are in \path{DG_Partial16_Lee_Replay.zip}\hyperlink{dg-replay-A1552}{\textsuperscript{\scriptsize\sffamily A1552}}.
 The independent follow-up referee certificate (109 finite records, rerun here) establishes $xA=xU\cong\mathbb Z\oplus(\mathbb Z/2)^4$ on each of the four marked diagrams. Four torsion generators and explicit doubling boundaries are included, and the required binary independence is checked by rank rather than by evenness alone. In the chosen representatives $\mathsf e_tZ$ is generally nonzero; the displayed equation provides the necessary null-homotopy. The claim is cohomological compatibility, not equality of the two chain maps. The original verdicts are unchanged. See \path{DG_Partial16_Lee_Referee.zip}\hyperlink{dg-replay-A1551}{\textsuperscript{\scriptsize\sffamily A1551}}.

\phantomsection\label{sec:recovered-foam-comparison-audit}
\paragraph{Foam comparison implementation audit.} An independent audit exposed a defect in the old \texttt{Foam.sameAs} comparison: repeated matching of facets or seams can identify distinct decorated incidence structures. An explicit connected singular-foam example has evaluations $48,-48$. The replacement requires a simultaneous bijection of facets and oriented cyclic seams, preserving dots, Euler characteristics, incidences and marked boundary. The audit reports zero differing decisions in the actual reproduced earlier comparison calls (not a claim of injectivity in the whole foam quotient). Its archived quick verifier, including the counterexample and finite tests, was rerun here with success. The $13n_{4720}$ integral handle-pairing calculations and the previously checked splitting witnesses remain unchanged; this statement is limited to the audited implementation path. See \path{DG_Foam_Replay.zip}\hyperlink{dg-replay-A1313}{\textsuperscript{\scriptsize\sffamily A1313}} for the corrected code and full comparison ledger.

\phantomsection\label{sec:recovered-schutz19-second-section}
\paragraph{The second primitive section at cutoff 19.}
Use the same marked knots \(B=18nh_{05561369}\) and
\(A=18nh_{01478167}\), in that order, as at cutoff 18.
These are the third and first knots, respectively, in the example
list of Sch\"utz~\cite[\S8.1]{DGSl}. Write \(T_p=s_{\mathfrak{sl}_3}^p\),
\(S=T_3/2\), \(L=T_2-S\), and \(D=T_2-T_5\).
These rows are integral by~\cite[Theorems 1.1 and 6.2]{DGSl}.
Let \(P\) denote the cutoff-19 retraction immediately before adjoining \(B\).
We evaluate its actual successive residuals.

The two Alexander trace polynomials in the order \(A,B\) are
\(4z^3-14z^2+14z-5\) and
\(z^5-6z^4+13z^3-12z^2+4z-1\), with \(z=t+t^{-1}\).
Sturm counts on \([-2,2]\) are zero for both.
Thus the entire jump stage vanishes on both.
The reduced unified maps have empty centered odd words
and \(s_{\mathbb F_2}=s_{\mathbb Q}=0\).
Both have \(\tau=0\), and two-sided axial unit maps give \(\mu=0\).
Also \(\lambda=0\) on both. Indeed in a reduced basis the degree-zero
filtration formula allows only lines \(m-ta\) for generator gradings
\((a,m)\) with \(m\) even. The initial line is zero.
For \(A\) the support has \(|a|\le3\) and \(m=a\) at \(|a|=3\).
For \(B\) one has \(m=a\) throughout. No different line can meet
zero at \(0<t<1\).

The marked \( (T_2,T_3,T_5) \) triples on \(A,B\) are
\((1,0,0),(0,2,0)\). The seven-pivot stage of
Theorem~\ref{thm:DGfour} sends \(A\) to zero and \(B\) to
\[
 Y=-QR_{24}+QR_{128}+QR_{141}=-R_{24}+R_{128}+R_{141}.
\]
The coefficients follow by solving the last four rows against
\((0,0,0,1)^t\). The three raw triples are
\((-2,-2,-2),(0,0,0),(-1,0,-1)\), giving \(L(Y)=D(Y)=0\).
In particular the repaired computation gives \(T_5(R_{128})=0\)
with surviving levels \((-2,0,2)\). The Floer rows vanish on
\(Y\) by the normalized axis calculation, so neither cable nor
satellite contributes.

With \(C,X\) as in Corollary~\ref{cor:F2-splitting}, put
\(e=F_2(X)\), \(X_0=X-F_4(X)C\) and
\(K(z)=F_4(z)C+eF_2(z)X_0\).
This is the full cover correction since \(F_4(C)=1\),
\(F_2(C)=0\) and \(e=\pm1\).
Both \(C,X\) have zero triples and empty centered odd class.
The last three rows indexed by lengths \(2,4,5\) vanish on
\(A,B,Y,C,X\). The two odd-position length-two entries of \(R_{128}\)
cancel. Therefore the \(X_1,X_5,X_8\) coefficients vanish successively,
and \(PA=K(A)\), \(PB=Y+K(B-Y)\). The cover coefficients need
no numerical evaluation. The resulting integral minor is
\[
 \binom{L}{D}(1-P)(B,A)=
 \begin{pmatrix}-1&1\\0&1\end{pmatrix}.
\]
Writing \(b=(1-P)B\), the old extension is \(P_B=P-bL(1-P)\).
Now \(u=(1-P_B)A=(1-P)A+b\) has \(D(u)=1\).
Hence \(P_B+uD(1-P_B)\) is a retraction onto the old image
enlarged by \(\mathbb Z u\).
The smooth ambient lower bound rises by one to \(24{,}691{,}845\).
The ordinary rank bounds and earlier cutoffs are unchanged.
The complete matrix and chain checks accompany
\path{DG_Schutz19_Replay.zip}\hyperlink{dg-replay-A1774}{\textsuperscript{\scriptsize\sffamily A1774}}.

\phantomsection\label{sec:recovered-23-alternate-primary-survivor-nd}
\paragraph{Alternate prime-power cover primaries.} Twenty-three remaining topologically open sources were tested using distinct previously untested cover and primary pairs of degrees seven, eight or nine. Fourteen had one nonnorm eigencharacter line, but the complementary line remained undetected at all 224 further conjugation-stable reduction primes. The other nine were also not decided. Since a hypothetical invariant metabolizer may be supported on an undetected line, none is promoted to nonslice. See \path{DG_20261225_TopOpen_23_Alternate_Primary_224_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A1019}{\textsuperscript{\scriptsize\sffamily A1019}}.

\phantomsection\label{sec:recovered-3936-omega-independent-audit}
\paragraph{Independent audit of the final triple-cover involutive test for $13n_{3936}$.} The additional referee packet verifies the finite certificates of the geometric norm computation, including a direct $6\times6$ unit minor and rank-six row/column cover for the incoming differential of $Q_1$, giving $\dim H_1(Q_1)=15-5-6=4$. The marked surgery-cone and based-naturality arguments identify the torsion restriction of $N=1+\iota$ on $T=\ker U$ with rank six; the frozen geometric input gives $\dim E=13$ and $\dim T=12$. In particular $\ker(N|_T)=\operatorname{im}(N|_T)$. The rank on $E$ alone would not suffice; the packet gives an explicit counterexample to that weaker inference.
For a based order-three deck map $\tau$ commuting with $N$, the averaging projector $1+\tau+\tau^2$ preserves the free coefficient over $\mathbb F_2$. Every deck-fixed norm-zero torsion class is therefore in $N(T^\tau)$. This proves $\omega_Y=0$ under the verified preceding surgery and geometric involution identifications. Thus the reported pair of involutive correction terms is $(0,0)$, not an obstruction to smooth sliceness. The separate finite verifier was rerun here, including positive-basepoint differential implications; it does not independently compute the full raw transition matrix or every disk coefficient. The residue of raw $U$-block uncertainty is explicitly retained (49,153 entries), rather than interpreted as all zero. Smooth sliceness of $13n_{3936}$ remains open and no status is transported to its 126 recorded ribbon relatives. See \path{DG_13n3936_Omega_Referee.zip}\hyperlink{dg-replay-A0077}{\textsuperscript{\scriptsize\sffamily A0077}}.

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_1326030}}{17nh\_1326030})}\label{sec:recovered-broad-75-further-1828-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), all 75 upper bounds improve to one. For 66 knots use a native single crossing change or an opposite-sign pair, followed by 946 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For the other nine use the marked oriented split and merge, followed by 122 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_1326030} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{17nh\_1811347} & 4(-), 10(+) & \texttt{6\_1}\\
\texttt{17nh\_1815999} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_1816000} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{17nh\_2286344} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_2317974} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_2442482} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{17nh\_2613292} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{17nh\_2687239} & 2(+) & \texttt{unknot}\\
\texttt{17nh\_2836987} & 1(+), 9(-) & \texttt{8\_8}\\
\texttt{17nh\_2869373} & 3(+), 12(-) & \texttt{8\_8}\\
\texttt{17nh\_2903665} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_2930552} & 6(-), 13(+) & \texttt{11n\_97}\\
\texttt{17nh\_2977191} & 11(+) & \texttt{unknot}\\
\texttt{17nh\_3078058} & 10(-) & \texttt{unknot}\\
\texttt{17nh\_3214425} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_3243368} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{17nh\_3257181} & 3(+), 11(-) & \texttt{12a\_484}\\
\texttt{17nh\_3287590} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{17nh\_3312175} & 0(+), 16(-) & \texttt{6\_1}\\
\texttt{17nh\_3460536} & 0(+), 5(-) & \texttt{6\_1}\\
\texttt{17nh\_3637002} & 9(+) & \texttt{unknot}\\
\texttt{17nh\_3645811} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{17nh\_3692859} & 1(+) & \texttt{unknot}\\
\texttt{18nh\_00407800} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00439934} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_01109630} & 9(-) & \texttt{unknot}\\
\texttt{18nh\_01393146} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_01506772} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_01580600} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_01695880} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_01766653} & 9(+), 11(-) & \texttt{11n\_39}\\
\texttt{18nh\_02294621} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_02418076} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_02589995} & 11(-) & \texttt{unknot}\\
\texttt{18nh\_02612415} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_02672037} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_02755900} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_02826631} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_03081168} & 16(-) & \texttt{unknot}\\
\texttt{18nh\_03081173} & 5(-) & \texttt{unknot}\\
\texttt{18nh\_03100368} & 16(+) & \texttt{unknot}\\
\texttt{18nh\_05381031} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_05444694} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_05957310} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000355130} & 3(-), 7(+) & \texttt{8\_8}\\
\texttt{19nh\_000362219} & 3(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_000364341} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_000388055} & 2(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_000413685} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000431428} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_000451231} & 9(+), 16(-) & \texttt{8\_9}\\
\texttt{19nh\_000452721} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000488687} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_000618298} & 3(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_000642050} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_000662712} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_000691703} & 3(-), 16(+) & \texttt{10\_42}\\
\texttt{19nh\_000712831} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000829732} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_000860845} & 10(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_000906906} & 16(-), 17(+) & \texttt{11a\_201}\\
\texttt{19nh\_000919165} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001172224} & 2(-), 5(+) & \texttt{11n\_74}\\
\texttt{19nh\_001203687} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_001203688} & 0(+), 10(-) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_2945239} & \texttt{0504\_0\_0} & \texttt{171f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01296779} & \texttt{1211\_0\_0} & \texttt{1b37\_0\_0} & \texttt{9\_46}\\
\texttt{18nh\_01296780} & \texttt{0228\_0\_0} & \texttt{2901\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_02452071} & \texttt{0823\_0\_0} & \texttt{190d\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_03638190} & \texttt{0204\_0\_0} & \texttt{061d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000408294} & \texttt{0003\_0\_0} & \texttt{373e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_000846698} & \texttt{0905\_0\_0} & \texttt{0b0e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001141522} & \texttt{0100\_0\_0} & \texttt{042e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001231359} & \texttt{080b\_0\_0} & \texttt{0b2c\_0\_0} & \texttt{8\_9}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh0325475-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0325475-exact-even-square} The knot \texttt{17nh\_0325475} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 12] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0325475_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0527}{\textsuperscript{\scriptsize\sffamily A0527}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001163916-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh001163916-exact-even-square} The knot \texttt{19nh\_001163916} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 3 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0003\_0\_0 and merge 1d30\_0\_0 lead to unknot, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001163916_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0791}{\textsuperscript{\scriptsize\sffamily A0791}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1152527-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1152527-exact-joint-pair} The knot \texttt{17nh\_1152527} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 24 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 9 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 10] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1152527_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0552}{\textsuperscript{\scriptsize\sffamily A0552}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01431063-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh01431063-exact-joint-pair} The knot \texttt{18nh\_01431063} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 6 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 6] of signs [-1, 1] lead to 8\_9, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01431063_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0721}{\textsuperscript{\scriptsize\sffamily A0721}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01306006-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh01306006-exact-joint-pair} The knot \texttt{18nh\_01306006} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01306006_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0718}{\textsuperscript{\scriptsize\sffamily A0718}}.\end{proof}

\phantomsection\label{sec:recovered-split70-further-low-high}
\paragraph{Additional disjoint split-pair searches.} Thirty topologically open, the last ten low-crossing smooth-open, and thirty high-crossing smooth-open targets were inspected on 177, 60, and 178 later inverse-II diagrams, respectively. The corresponding numbers of band trials were 1,074,289, 288,147, and 988,071; 566, 36, and 1,147 distinct split pairs had no verified new endpoint. These are bounded non-detections, not sliceness obstructions. See \path{DG_20261225_Further_70_Inverse_RII_Split_ND_Replay.zip}\hyperlink{dg-replay-A0846}{\textsuperscript{\scriptsize\sffamily A0846}}.

\phantomsection\label{sec:recovered-sr15-high-cover-nd}
\paragraph{Higher prime-degree primary tests for the persistent slice--ribbon candidates.} Fifteen of the eighteen topological candidate rows admit the tested rank-two split primary at the 17-fold cover ($p=3571$) and 19-fold cover ($p=9349$). The marked native Fox and deck presentations were used to enumerate their two distinct eigencharacter lines. In all thirty cover-primary tests both lines survived the bounded conjugation-stable finite-field norm search. These are non-detections, not proofs of sliceness, and no roster entry is removed. The three remaining rows lack these particular eligible split primaries. See \path{DG_20261225_SR15_17_19_Fold_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0983}{\textsuperscript{\scriptsize\sffamily A0983}}.

\phantomsection\label{sec:recovered-17nh0325479-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0325479-exact-even-square} The knot \texttt{17nh\_0325479} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0325479_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0528}{\textsuperscript{\scriptsize\sffamily A0528}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000355130-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh000355130-exact-even-square} The knot \texttt{19nh\_000355130} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 7] of signs [-1, 1] lead to 8\_8, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000355130_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0777}{\textsuperscript{\scriptsize\sffamily A0777}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2460673-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2460673-exact-joint-pair} The knot \texttt{17nh\_2460673} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 23 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 10 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 4] of signs [1, -1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2460673_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0593}{\textsuperscript{\scriptsize\sffamily A0593}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3078058-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh3078058-exact-joint-pair} The knot \texttt{17nh\_3078058} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 6 and 26; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 1 and 11. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [10] of signs [-1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3078058_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0627}{\textsuperscript{\scriptsize\sffamily A0627}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02452071-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh02452071-exact-joint-pair} The knot \texttt{18nh\_02452071} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0823\_0\_0 and merge 190d\_0\_0 lead to 6\_1, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02452071_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0743}{\textsuperscript{\scriptsize\sffamily A0743}}.\end{proof}

\phantomsection\label{sec:recovered-sr15-primary25-27-nd}
\paragraph{Further bounded searches.}
For fifteen eligible members of the obstruction-qualified candidate roster, we tested the two invariant primary lines in the 25-fold cover at 151 and the 27-fold cover at 5779, using bounded finite-field norm tests at four conjugation-stable primes. All thirty knot-cover entries were non-detections; none is a certificate of sliceness or a full Witt-class computation. See \path{DG_20261225_SR15_25_27_Fold_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0984}{\textsuperscript{\scriptsize\sffamily A0984}}.

\phantomsection\label{sec:recovered-59-further-split-nd}
\paragraph{Further bounded searches.}
A disjoint batch of thirty topologically open and thirty smooth-open knots was tested using inverse Reidemeister II redraws and oriented split-band searches. One locally flat positive is recorded separately; all other fifty-nine are bounded non-detections, not obstructions. The archived logs record the actual trials. See \path{DG_20261225_59_More_Inverse_RII_Split_ND_Replay.zip}\hyperlink{dg-replay-A0826}{\textsuperscript{\scriptsize\sffamily A0826}}.

\phantomsection\label{sec:recovered-1148089-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-1148089-top-slice-inverse-rii-fission}
For $19nh_{001148089}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{4e4d0323\_2\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by fifteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh001148089_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0790}{\textsuperscript{\scriptsize\sffamily A0790}}.\end{proof}

\phantomsection\label{sec:recovered-kstar-relative-rho5-referee}
\paragraph{Companion investigation: relative genus of the persistent example.}
A separate investigation of the specified relative classes for $K_*$ reports a stronger bound $48\leq\rho_5\leq50$ in both orientations. Its independent internal referee packet records a characteristic sphere complement, circle gluing and a two-blow-up restriction to $\mathbb{CP}^7$, together with a separately constructed compatible cap for the reverse orientation. The finite replay reproduces seven outputs, but does not certify the analytic gauge-theoretic argument. The referee identifies a needed componentwise zero-flux convention and rejects a stronger assertion about arbitrary caps. The detailed argument belongs to the relative-genus companion project, not to the ordinary four-ball genus census. Neither ordinary sliceness nor a change to the counterexample roster is inferred. The packet is \path{Kstar_Rho5_CP7_Referee.zip}\hyperlink{dg-replay-A2120}{\textsuperscript{\scriptsize\sffamily A2120}}.
\par The separate 30-page companion manuscript now integrates the asserted formula $\rho_n=10n$ for $1\leq n\leq4$ and $48\leq\rho_5\leq50$ in both orientations, with genera 48 and 49 open. Its assembled finite replay, archive pins and unified diff have also been rerun successfully. Its gauge-theoretic and stable-homotopy proofs require mathematical review beyond these finite checks. See \path{Kstar_Rho4_Rho5_Replay.zip}\hyperlink{dg-replay-A2119}{\textsuperscript{\scriptsize\sffamily A2119}}.

\phantomsection\label{sec:recovered-partial16-universal-lee-nd}
\paragraph{Universal quadratic deformation: further bounded non-detection.}
For $17nh_{0252818}$ and $17nh_{0415443}$, the separate universal $X^2=hX+t$ lift computation reduces the surviving parity-pair counts by a factor of eight, with the mirror specialization images of index eight. Explicit signed unit pairs remain in both cases, and polynomial chain retractions with homotopies for the quadratic operator survive. The six regenerated certificate tables agree with the archived results. The two smooth genus intervals remain $[0,1]$. Before using a stronger two-sided restriction as a geometric obstruction in another case, the reversed-mirror movie duality would require separate verification through the Reidemeister chain maps; the polynomial witness replay alone does not establish this. Thus this is a non-detection, not a geometric disk construction. See \path{DG_Partial16_Universal_Replay.zip}\hyperlink{dg-replay-A1556}{\textsuperscript{\scriptsize\sffamily A1556}}.
\par The follow-up independent referee reconstructs all four integral cubes and checks all 28 mixed polynomial generating columns, the two mod-four dual certificates and seven raw boundary lifts. Its complete independent finite replay was rerun successfully. The surviving leading torsion is nonzero only for the first mirror. Its order-two specialization class has exclusively infinite-order universal lifts; the six-state functional on the operator-killed lifts takes precisely the odd integers. This is a distinction between specialization and an actual integral lift, not a new ordinary smooth-slice obstruction; both units remain. The detailed referee archive is \path{DG_Partial16_Universal_Referee.zip}\hyperlink{dg-replay-A1555}{\textsuperscript{\scriptsize\sffamily A1555}}.

\subsection{A further seventy-four geometric genus-one upper bounds}\label{sec:recovered-broad-74-further-1925-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 74 upper bounds improve to one. For 60 knots use a native single crossing change or an opposite-sign pair, followed by 809 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For fourteen others use the marked oriented split and merge, followed by 186 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0918495} & 0(+), 2(-) & \texttt{12a\_606}\\
\texttt{17nh\_0918496} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_1136281} & 4(-), 14(+) & \texttt{13n\_1019}\\
\texttt{17nh\_2096480} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{17nh\_2117737} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{17nh\_2596645} & 8(-) & \texttt{13n\_3847}\\
\texttt{17nh\_2649529} & 6(-) & \texttt{unknot}\\
\texttt{17nh\_2691940} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_2821773} & 2(+), 14(-) & \texttt{6\_1}\\
\texttt{17nh\_2870142} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{17nh\_3112371} & 16(+) & \texttt{unknot}\\
\texttt{17nh\_3112374} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_3213658} & 13(+), 15(-) & \texttt{11n\_97}\\
\texttt{17nh\_3349475} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{17nh\_3527504} & 6(-), 12(+) & \texttt{6\_1}\\
\texttt{17nh\_3736389} & 3(-) & \texttt{unknot}\\
\texttt{17nh\_3826016} & 2(-) & \texttt{unknot}\\
\texttt{17nh\_3970145} & 7(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_4059811} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{17nh\_4194293} & 2(-), 6(+) & \texttt{9\_27}\\
\texttt{18nh\_00132857} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{18nh\_00890307} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_00941933} & 3(+), 10(-) & \texttt{13n\_4591}\\
\texttt{18nh\_01219376} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01413151} & 4(-), 7(+) & \texttt{8\_20}\\
\texttt{18nh\_01509702} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01586455} & 0(+), 15(-) & \texttt{8\_9}\\
\texttt{18nh\_01959595} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_01995698} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_02131031} & 2(-), 8(+) & \texttt{13n\_1026}\\
\texttt{18nh\_02148144} & 6(-), 16(+) & \texttt{8\_8}\\
\texttt{18nh\_02623507} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_03258713} & 10(+) & \texttt{11n\_42}\\
\texttt{18nh\_03583752} & 1(-), 6(+) & \texttt{13n\_3162}\\
\texttt{18nh\_03793325} & 17(-) & \texttt{unknot}\\
\texttt{18nh\_03832730} & 0(+), 5(-) & \texttt{6\_1}\\
\texttt{18nh\_03976046} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_04155031} & 9(-) & \texttt{unknot}\\
\texttt{18nh\_04320485} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_04670267} & 15(-) & \texttt{8\_9}\\
\texttt{18nh\_04931433} & 8(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_06478043} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_001245656} & 5(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_001325879} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_001349721} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_001615423} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_001693129} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_001727803} & 1(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_001794095} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_001880740} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_001972652} & 11(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_002009485} & 2(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_002020533} & 2(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_002099003} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_002186797} & 17(+) & \texttt{8\_20}\\
\texttt{19nh\_002248199} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_002332877} & 3(-), 14(+) & \texttt{10\_153}\\
\texttt{19nh\_002376089} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_002506046} & 1(+), 15(-) & \texttt{10\_155}\\
\texttt{19nh\_002720000} & 2(+), 11(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_2673189} & \texttt{0c0f\_0\_0} & \texttt{0327\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_3207096} & \texttt{0504\_0\_0} & \texttt{1214\_0\_0} & \texttt{8\_20}\\
\texttt{17nh\_3390876} & \texttt{0504\_0\_0} & \texttt{1214\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_3400393} & \texttt{0a30\_0\_0} & \texttt{3d04\_0\_-1} & \texttt{11n\_73}\\
\texttt{18nh\_02183184} & \texttt{0710\_0\_0} & \texttt{033a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02983718} & \texttt{0e08\_0\_0} & \texttt{0337\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_03197048} & \texttt{0c0a\_0\_0} & \texttt{172c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001270510} & \texttt{0100\_0\_0} & \texttt{050d\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_001352873} & \texttt{0307\_0\_0} & \texttt{061d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001366344} & \texttt{0407\_0\_0} & \texttt{1b45\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_001994623} & \texttt{0110\_0\_0} & \texttt{0832\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001994624} & \texttt{0003\_0\_0} & \texttt{3c3a\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_002363311} & \texttt{0100\_0\_0} & \texttt{2c41\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003005890} & \texttt{0219\_0\_0} & \texttt{1f37\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh0325480-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh0325480-exact-even-square} The knot \texttt{17nh\_0325480} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 6] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0325480_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0529}{\textsuperscript{\scriptsize\sffamily A0529}}.\end{proof}

\phantomsection\label{sec:recovered-19nh002560504-exact-even-square}
\begin{proposition}\label{prop:recovered-19nh002560504-exact-even-square} The knot \texttt{19nh\_002560504} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 2 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 18] of signs [-1, 1] lead to 13n\_3158, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh002560504_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0803}{\textsuperscript{\scriptsize\sffamily A0803}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2473809-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2473809-exact-joint-pair} The knot \texttt{17nh\_2473809} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 6 and 24; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 9. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 9] of signs [1, -1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2473809_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0594}{\textsuperscript{\scriptsize\sffamily A0594}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3214425-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh3214425-exact-joint-pair} The knot \texttt{17nh\_3214425} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 26 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 11 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3214425_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0632}{\textsuperscript{\scriptsize\sffamily A0632}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02672037-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh02672037-exact-joint-pair} The knot \texttt{18nh\_02672037} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 18; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 1 and 10. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 16] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02672037_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0748}{\textsuperscript{\scriptsize\sffamily A0748}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000364341-exact-joint-pair}
\begin{proposition}\label{prop:recovered-19nh000364341-exact-joint-pair} The knot \texttt{19nh\_000364341} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 11 and 4; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 5 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 4] of signs [-1, 1] lead to unknot, with 20 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000364341_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0779}{\textsuperscript{\scriptsize\sffamily A0779}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02559041-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh02559041-exact-joint-pair} The knot \texttt{18nh\_02559041} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 20 and 5; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 8 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0600\_0\_0 and merge 1913\_0\_0 lead to 6\_1, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02559041_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0746}{\textsuperscript{\scriptsize\sffamily A0746}}.\end{proof}

\phantomsection\label{sec:recovered-2271447-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-2271447-top-slice-inverse-rii-fission}
For $19nh_{002271447}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{4e4d301b\_2\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by twenty-one literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh002271447_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0800}{\textsuperscript{\scriptsize\sffamily A0800}}.\end{proof}

\phantomsection\label{sec:recovered-2271448-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-2271448-top-slice-inverse-rii-fission}
For $19nh_{002271448}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{4541193c\_1\_-1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by nineteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh002271448_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0801}{\textsuperscript{\scriptsize\sffamily A0801}}.\end{proof}

\phantomsection\label{sec:recovered-sr15-primary29-31-37-nd}
\paragraph{Further bounded searches.}
We extended the same finite-field norm screen to 23 eligible knot-cover entries at degrees 29, 31 and 37 (primary primes 59, 5581 and 593, respectively). All were bounded non-detections, not certificates of sliceness or full Witt-class calculations. See \path{DG_20261225_SR15_29_31_37_Fold_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0985}{\textsuperscript{\scriptsize\sffamily A0985}}.

\phantomsection\label{sec:recovered-58-further-split-nd}
\paragraph{Further bounded searches.}
A further disjoint batch of thirty topologically open and thirty smooth-open knots was tested using inverse Reidemeister II redraws and oriented split-band searches. Two successful locally flat constructions are recorded separately; the other fifty-eight were bounded non-detections, not obstructions. See \path{DG_20261225_58_More_Inverse_RII_Split_ND_Replay.zip}\hyperlink{dg-replay-A0825}{\textsuperscript{\scriptsize\sffamily A0825}}.

\phantomsection\label{sec:recovered-sr11-primary32-nd}
\paragraph{Further bounded primary tests.}
For eleven eligible remaining obstruction-qualified candidates, the degree-32, 5-primary reciprocal-line norm screen gives non-detections. No sliceness or full Witt-class conclusion follows. See \path{DG_20261225_SR11_32_Fold_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0980}{\textsuperscript{\scriptsize\sffamily A0980}}.

\phantomsection\label{sec:recovered-topopen40-primary-survivor-nd}
\paragraph{Additional primary-line screening.}
Among forty degree-five knot-cover entries from the current topological-open roster, thirty-eight had a nonnorm witness on one line. A further sixteen conjugation-stable residue primes on each of these thirty-eight surviving lines (608 tests) yielded no second exclusion. No ordinary sliceness decision follows; the archive preserves the marked presentations and all bounded tests. See \path{DG_20261225_TopOpen40_1953_Primary_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A1013}{\textsuperscript{\scriptsize\sffamily A1013}}.

\phantomsection\label{sec:recovered-24971859-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-24971859-top-slice-inverse-rii-fission}
For $19nh_{024971859}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{1a3b143f\_1\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by thirteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh024971859_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0810}{\textsuperscript{\scriptsize\sffamily A0810}}.\end{proof}

\phantomsection\label{sec:recovered-31658265-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-31658265-top-slice-inverse-rii-fission}
For $19nh_{031658265}$, ordinary locally flat genus is zero, while smooth four-ball genus is one and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{1e491a19\_2\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by thirteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth positive lower bound and genus-one upper surface, as well as the primitive integer-genus certificate, are unchanged. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh031658265_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0813}{\textsuperscript{\scriptsize\sffamily A0813}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_2078129}}{17nh\_2078129})}\label{sec:recovered-broad-75-further-1955-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 62 knots use a native single crossing change or an opposite-sign pair, followed by 836 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For thirteen others use the marked oriented split and merge, followed by 190 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_2078129} & 0(+), 2(-) & \texttt{11a\_28}\\
\texttt{17nh\_2162207} & 0(+), 1(-) & \texttt{12a\_1119}\\
\texttt{17nh\_2162209} & 6(+), 13(-) & \texttt{8\_8}\\
\texttt{17nh\_2162210} & 7(-), 11(+) & \texttt{8\_8}\\
\texttt{17nh\_2268686} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{17nh\_2278719} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_2696853} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_2709985} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{17nh\_3043020} & 13(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_3043021} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{17nh\_3522846} & 0(+) & \texttt{10\_137}\\
\texttt{17nh\_3722983} & 5(+), 9(-) & \texttt{6\_1}\\
\texttt{17nh\_3921303} & 1(+) & \texttt{unknot}\\
\texttt{17nh\_3986798} & 2(-), 9(+) & \texttt{8\_20}\\
\texttt{17nh\_4062693} & 9(+) & \texttt{unknot}\\
\texttt{17nh\_4230205} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{17nh\_4230207} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{17nh\_4230208} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{17nh\_4230209} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_4262523} & 4(-) & \texttt{unknot}\\
\texttt{17nh\_4339275} & 4(+) & \texttt{unknot}\\
\texttt{17nh\_4387722} & 1(+) & \texttt{unknot}\\
\texttt{17nh\_4653397} & 6(+), 15(-) & \texttt{6\_1}\\
\texttt{17nh\_4951329} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_5179185} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_01096745} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_01359565} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_01761497} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_03841644} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_04003691} & 4(+), 9(-) & \texttt{8\_9}\\
\texttt{18nh\_04100368} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_04585524} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_04627379} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_05631974} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_05631980} & 13(-) & \texttt{unknot}\\
\texttt{18nh\_05784759} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_06002544} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_06065969} & 6(+), 11(-) & \texttt{11n\_97}\\
\texttt{18nh\_06138761} & 8(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_06419099} & 7(-), 9(+) & \texttt{8\_8}\\
\texttt{18nh\_07018524} & 9(-) & \texttt{6\_1}\\
\texttt{18nh\_07233383} & 6(+), 11(-) & \texttt{8\_9}\\
\texttt{18nh\_07630454} & 6(-), 15(+) & \texttt{11n\_97}\\
\texttt{18nh\_08420833} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{18nh\_08691262} & 5(-) & \texttt{unknot}\\
\texttt{18nh\_09136989} & 2(+), 9(-) & \texttt{11n\_83}\\
\texttt{18nh\_12455190} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_001594693} & 2(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_001843886} & 5(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_002054863} & 15(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_002055450} & 4(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_002100984} & 11(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_002348593} & 1(-), 17(+) & \texttt{13n\_4659}\\
\texttt{19nh\_002586231} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002732318} & 9(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_003040105} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_003212907} & 2(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_003250666} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_003374661} & 0(+), 14(-) & \texttt{10\_140}\\
\texttt{19nh\_003374889} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003496259} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_003507559} & 2(-), 15(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_02898515} & \texttt{070b\_0\_0} & \texttt{250c\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_06454184} & \texttt{0228\_0\_0} & \texttt{0322\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_07374164} & \texttt{0230\_0\_0} & \texttt{000d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_001167571} & \texttt{0407\_0\_0} & \texttt{183a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001456586} & \texttt{0032\_0\_0} & \texttt{0905\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_001504770} & \texttt{0407\_0\_0} & \texttt{082a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001519639} & \texttt{0501\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001892689} & \texttt{0100\_0\_0} & \texttt{0022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002057308} & \texttt{0100\_0\_0} & \texttt{2b46\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_002396794} & \texttt{0003\_0\_0} & \texttt{2907\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002440992} & \texttt{0210\_0\_0} & \texttt{1907\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002540100} & \texttt{0100\_0\_0} & \texttt{0743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003345437} & \texttt{0401\_0\_0} & \texttt{0c0f\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh3287590-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh3287590-exact-joint-pair} The knot \texttt{17nh\_3287590} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 27 and 7; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 11 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 13] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3287590_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0634}{\textsuperscript{\scriptsize\sffamily A0634}}.\end{proof}

\phantomsection\label{sec:recovered-17nh0533656-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh0533656-exact-joint-pair} The knot \texttt{17nh\_0533656} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 6 and 19; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 1 and 9. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0533656_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0533}{\textsuperscript{\scriptsize\sffamily A0533}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02604126-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh02604126-exact-joint-pair} The knot \texttt{18nh\_02604126} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 7 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 6] of signs [1, -1] lead to 8\_8, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02604126_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0747}{\textsuperscript{\scriptsize\sffamily A0747}}.\end{proof}

\phantomsection\label{sec:recovered-topopen40-higher-primary-survivor-nd}
\paragraph{Further higher-cover norm screening.} Forty marked cover entries of degrees 11, 13, 16 and 27 had thirty one-line nonnorm witnesses and ten entries with neither line excluded. Sixteen further conjugation-stable residue primes for each of the thirty surviving lines gave 480 bounded non-detections. No ordinary sliceness decision follows. See \path{DG_20261225_TopOpen40_1956_Primary_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A1014}{\textsuperscript{\scriptsize\sffamily A1014}}.

\phantomsection\label{sec:recovered-25513007-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-25513007-top-slice-inverse-rii-fission}
For $19nh_{025513007}$, ordinary locally flat genus is zero, while the then-certified smooth four-ball genus range was $[0,1]$ and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{4c525132\_1\_0}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by eighteen literal Reidemeister moves to a split unknot and a thirteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth genus-one upper surface and primitive integer-genus certificate are unchanged; smooth sliceness was open at this stage; Proposition~\ref{prop:recovered-19nh025513007-exact-odd-beta} subsequently resolves it. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh025513007_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0812}{\textsuperscript{\scriptsize\sffamily A0812}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2870142-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh2870142-exact-even-square} The knot \texttt{17nh\_2870142} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 5 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 15] of signs [-1, 1] lead to 6\_1, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2870142_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0613}{\textsuperscript{\scriptsize\sffamily A0613}}.\end{proof}

\phantomsection\label{sec:recovered-18nh05444694-exact-even-square}
\begin{proposition}\label{prop:recovered-18nh05444694-exact-even-square} The knot \texttt{18nh\_05444694} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [11] of signs [1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh05444694_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0761}{\textsuperscript{\scriptsize\sffamily A0761}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2317974-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2317974-exact-joint-pair} The knot \texttt{17nh\_2317974} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 29 and 7; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 10 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 11] of signs [1, -1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2317974_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0588}{\textsuperscript{\scriptsize\sffamily A0588}}.\end{proof}

\phantomsection\label{sec:recovered-topopen40-2026-primary-survivor-nd}
\paragraph{Additional source-open norm screening.} Forty marked cover entries of degrees 5, 7 and 8 had thirty-eight one-line nonnorm witnesses and two entries with neither line excluded. Sixteen further conjugation-stable residue primes on each surviving line gave 608 bounded non-detections. No ordinary status follows. See \path{DG_20261225_TopOpen40_2026_Primary_Survivor_ND_Replay.zip}\hyperlink{dg-replay-A1015}{\textsuperscript{\scriptsize\sffamily A1015}}.

\phantomsection\label{sec:recovered-17nh1459856-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh1459856-exact-joint-pair} The knot \texttt{17nh\_1459856} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 7 and 23; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 9. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 11] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1459856_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0563}{\textsuperscript{\scriptsize\sffamily A0563}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_2369022}}{17nh\_2369022})}\label{sec:recovered-broad-75-further-2030-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 65 knots use a native single crossing change or an opposite-sign pair, followed by 940 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For ten others use the marked oriented split and merge, followed by 131 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_2369022} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{17nh\_2561810} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_2561818} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{17nh\_2883783} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_2883785} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{17nh\_2883787} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{17nh\_2936694} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{17nh\_2936698} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_3561163} & 0(+), 14(-) & \texttt{13n\_3900}\\
\texttt{17nh\_4213617} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{17nh\_4483717} & 3(+) & \texttt{unknot}\\
\texttt{17nh\_4483719} & 16(+) & \texttt{unknot}\\
\texttt{17nh\_4655217} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{17nh\_4706047} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_5238093} & 8(-) & \texttt{unknot}\\
\texttt{17nh\_5257070} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_5344618} & 9(+), 15(-) & \texttt{6\_1}\\
\texttt{17nh\_5425332} & 13(+) & \texttt{12n\_430}\\
\texttt{17nh\_5566027} & 11(-) & \texttt{unknot}\\
\texttt{17nh\_5614476} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_5684487} & 6(+) & \texttt{12n\_313}\\
\texttt{17nh\_5684488} & 1(+), 2(-) & \texttt{12n\_313}\\
\texttt{17nh\_5684489} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_00583233} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_01398710} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_01734936} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_03833345} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_03946429} & 0(+), 14(-) & \texttt{6\_1}\\
\texttt{18nh\_04256433} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_04400830} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_04778968} & 0(+), 16(-) & \texttt{13n\_2934}\\
\texttt{18nh\_04926634} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_05445136} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_06004326} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_06318980} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_06557091} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_07588819} & 13(-), 16(+) & \texttt{9\_41}\\
\texttt{18nh\_07688947} & 3(+), 7(-) & \texttt{11a\_36}\\
\texttt{18nh\_08079512} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_08691426} & 4(+), 8(-) & \texttt{8\_8}\\
\texttt{18nh\_09221973} & 10(-), 16(+) & \texttt{8\_8}\\
\texttt{18nh\_10844295} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_11164792} & 12(+), 14(-) & \texttt{10\_129}\\
\texttt{18nh\_12378608} & 2(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_000068460} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000072975} & 1(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_000128908} & 5(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_000153595} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_000170573} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_000236868} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_000239781} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_000317814} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_000334871} & 3(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_000351893} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_000367732} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_000417579} & 4(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_000425074} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000441125} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000441130} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000524798} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_000530083} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000588680} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_000668720} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000686222} & 8(+), 12(-) & \texttt{9\_46}\\
\texttt{19nh\_003526941} & 2(-), 10(+) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_4504172} & \texttt{1013\_0\_0} & \texttt{1928\_0\_-1} & \texttt{6\_1}\\
\texttt{17nh\_5064587} & \texttt{1013\_0\_0} & \texttt{1501\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02753185} & \texttt{0204\_0\_0} & \texttt{1347\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03591156} & \texttt{0207\_0\_0} & \texttt{2b3e\_0\_-1} & \texttt{8\_8}\\
\texttt{18nh\_06007979} & \texttt{0e00\_0\_0} & \texttt{0721\_0\_0} & \texttt{10\_140}\\
\texttt{18nh\_07321383} & \texttt{0504\_0\_0} & \texttt{1b3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000620661} & \texttt{1511\_0\_0} & \texttt{2944\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003853292} & \texttt{0007\_0\_0} & \texttt{0244\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_004099778} & \texttt{0100\_0\_0} & \texttt{181b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004323900} & \texttt{0100\_0\_0} & \texttt{0b3f\_0\_0} & \texttt{8\_8}\\
\end{longtable}

\phantomsection\label{sec:recovered-53628507-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-53628507-top-slice-inverse-rii-fission}
For $19nh_{053628507}$, ordinary locally flat genus is zero, while the then-certified smooth four-ball genus range was $[0,1]$ and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{0a152427\_2\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by fifteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth genus-one upper surface and primitive integer-genus certificate are unchanged; smooth sliceness was open at this stage; Proposition~\ref{prop:recovered-19nh053628507-exact-odd-beta} subsequently resolves it. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh053628507_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0815}{\textsuperscript{\scriptsize\sffamily A0815}}.\end{proof}

\phantomsection\label{sec:recovered-18nh06454184-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh06454184-exact-joint-pair} The knot \texttt{18nh\_06454184} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 28 and 6; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 12 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0228\_0\_0 and merge 0322\_0\_0 lead to 6\_1, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh06454184_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0763}{\textsuperscript{\scriptsize\sffamily A0763}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2162207-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2162207-exact-joint-pair} The knot \texttt{17nh\_2162207} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 38 and 8; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 14 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 1] of signs [1, -1] lead to 12a\_1119, with 6 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2162207_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0582}{\textsuperscript{\scriptsize\sffamily A0582}}.\end{proof}

\phantomsection\label{sec:recovered-65032943-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-65032943-top-slice-inverse-rii-fission}
For $19nh_{065032943}$, ordinary locally flat genus is zero, while the then-certified smooth four-ball genus range was $[0,1]$ and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{0f461340\_2\_-1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by fifteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth genus-one upper surface and primitive integer-genus certificate are unchanged; smooth sliceness was open at this stage; Proposition~\ref{prop:recovered-19nh065032943-exact-odd-beta} subsequently resolves it. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh065032943_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0817}{\textsuperscript{\scriptsize\sffamily A0817}}.\end{proof}

\phantomsection\label{sec:recovered-65032944-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-65032944-top-slice-inverse-rii-fission}
For $19nh_{065032944}$, ordinary locally flat genus is zero, while smooth four-ball genus lies in $[0,1]$ and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{182a1239\_2\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by thirteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth genus-one upper surface and primitive integer-genus certificate are unchanged; smooth sliceness remains open. In particular this does not assert a smooth slice disk; the locally flat homotopy-ribbon conclusion is established in Proposition~\ref{prop:recovered-fission-freedman-hr-ahr}. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh065032944_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0818}{\textsuperscript{\scriptsize\sffamily A0818}}.\end{proof}

\phantomsection\label{sec:recovered-fission-freedman-hr-ahr}
\begin{proposition}\label{prop:recovered-fission-freedman-hr-ahr}
The twelve knots listed below admit a locally flat homotopy-ribbon disk in the standard topological four-ball. The same disk is both integrally and rationally Alexander-homology-ribbon.
\end{proposition}
\begin{proof}
For each entry the marked fission proof gives an actual smooth ribbon concordance $C$ from a knot $L$ of Alexander polynomial one to the listed upper knot $U$; the link obtained by fission has a split unknot, not merely an unknotted component. By Freedman's theorem in its cyclic-complement form (see \cite[Theorem~1.1(1)]{ConwayPowellRibbon}), $L$ has a locally flat disk $D$ with exterior group $\mathbb Z$, the meridian inducing the generator. Put $X=E_C\cup_{E_L}E_D$. The upper map $\pi_1(E_U)\to\pi_1(E_C)$ is onto because the concordance is ribbon: the reversed relative exterior handle decomposition has only indices two and three. The lower map $\pi_1(E_L)\to\pi_1(E_D)$ is onto by the meridional generator. Van Kampen expresses $\pi_1(X)$ as the pushout of these two groups over $\pi_1(E_L)$, and in particular the map $\pi_1(E_C)\to\pi_1(X)$ is onto. Their composite from $\pi_1(E_U)$ is onto. The glued disk is locally flat in $B^4$ and is homotopy-ribbon. Each exterior has first integral homology $\mathbb Z$ with compatible meridians; the surjection restricts to a surjection on the kernels of the abelianizations. Abelianizing these kernels gives an integral Laurent-module surjection, and tensoring with $\mathbb Q$ gives its rational counterpart. This is the AHR condition for the same disk. These arguments assert neither a smooth disk nor a smooth handle-ribbon disk or a cyclic-complement disk for $U$.
\end{proof}
\begin{longtable}{lll}
Knot & Smooth genus & Marked fission proposition\\\hline\endhead
\texttt{18nh\_00182904} & $[1,1]$ & \ref{prop:recovered-two-top-slice-inverse-rii-fission}\\
\texttt{18nh\_00182905} & $[1,1]$ & \ref{prop:recovered-two-top-slice-inverse-rii-fission}\\
\texttt{18nh\_02404146} & $[1,1]$ & \ref{prop:recovered-02404146-top-slice-inverse-rii-fission}\\
\texttt{19nh\_001148089} & $[1,1]$ & \ref{prop:recovered-1148089-top-slice-inverse-rii-fission}\\
\texttt{19nh\_002271447} & $[1,1]$ & \ref{prop:recovered-2271447-top-slice-inverse-rii-fission}\\
\texttt{19nh\_002271448} & $[1,1]$ & \ref{prop:recovered-2271448-top-slice-inverse-rii-fission}\\
\texttt{19nh\_024971859} & $[1,1]$ & \ref{prop:recovered-24971859-top-slice-inverse-rii-fission}\\
\texttt{19nh\_031658265} & $[1,1]$ & \ref{prop:recovered-31658265-top-slice-inverse-rii-fission}\\
\texttt{19nh\_025513007} & $[0,1]$ & \ref{prop:recovered-25513007-top-slice-inverse-rii-fission}\\
\texttt{19nh\_053628507} & $[0,1]$ & \ref{prop:recovered-53628507-top-slice-inverse-rii-fission}\\
\texttt{19nh\_065032943} & $[0,1]$ & \ref{prop:recovered-65032943-top-slice-inverse-rii-fission}\\
\texttt{19nh\_065032944} & $[0,1]$ & \ref{prop:recovered-65032944-top-slice-inverse-rii-fission}\\
\end{longtable}

\phantomsection\label{sec:recovered-three-longitude-top-slice}
\begin{proposition}\label{prop:recovered-three-longitude-top-slice}
The three knots in the following table have $g_4^{\rm top}=0$, $g_{\mathbb Z}=1$, and admit locally flat homotopy-ribbon disks that are Alexander-homology-ribbon over both the integral and rational Laurent rings. Smooth genus remains in $[0,1]$.
\end{proposition}
\begin{proof}
The marked inverse-II redraw and oriented fission are independently reconstructed from the native census PD, preserving the original arc orientations and strict oriented planar signature. In each case the two-component fission has linking number zero. Direct overarc union-find and an independent graph of PD labels give Wirtinger presentations of the actual fission link exterior, with explicit bijections preserving the meridians and preferred longitudes. For the designated cap component, twenty exact eliminations give the residual longitude words. The indicated length-decreasing relator rewrites then reduce these words to the empty word. Thus the preferred longitude of that actual component is nullhomotopic in the link exterior. Dehn's lemma gives an embedded disk bounded by the simple preferred longitude, and the collar annulus to the core supplies a split unknot cap. The other component is checked directly from the marked sublink: its Alexander polynomial is one by independent Fox and planar computations. This is actual splitness, not the consequence of its isolated polynomial or of a Boolean compressibility check. The reverse movie is ribbon, so Freedman's cyclic-complement disk theorem and the exterior pushout argument of Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} give a locally flat HR and integral/rational AHR disk. The integer-genus and smooth-upper certificates are inherited from the previous ledger. No smooth sliceness conclusion or explicit terminal Reidemeister split movie is asserted for these three. See \path{DG_20261225_Three_Marked_Longitude_TopSlice_Replay.zip}\hyperlink{dg-replay-A0992}{\textsuperscript{\scriptsize\sffamily A0992}}.
\end{proof}
\begin{longtable}{llll}
Knot & Oriented fission band & Relator rewrites & Lower diagram crossings\\\hline\endhead
\texttt{19nh\_052232944} & \texttt{0148120d\_0\_0} & 2 & 19\\
\texttt{19nh\_065789413} & \texttt{132e080b\_0\_0} & 4 & 15\\
\texttt{19nh\_072593434} & \texttt{0734440b\_3\_0} & 0 & 17\\
\end{longtable}

\phantomsection\label{sec:recovered-72593433-longitude-top-slice}
\begin{proposition}\label{prop:recovered-72593433-longitude-top-slice}
The following knot has $g_4^{\rm top}=0$, $g_{\mathbb Z}=1$, and admits a locally flat homotopy-ribbon disk that is Alexander-homology-ribbon over both the integral and rational Laurent rings. Smooth genus remains in $[0,1]$.
\end{proposition}
\begin{proof}
The marked inverse-II redraw and oriented fission are independently reconstructed from the native census PD, preserving the original arc orientations and strict oriented planar signature. In each case the two-component fission has linking number zero. Direct overarc union-find and an independent graph of PD labels give Wirtinger presentations of the actual fission link exterior, with explicit bijections preserving the meridians and preferred longitudes. For the designated cap component, twenty exact eliminations give the residual longitude words. The indicated length-decreasing relator rewrites then reduce these words to the empty word. Thus the preferred longitude of that actual component is nullhomotopic in the link exterior. Dehn's lemma gives an embedded disk bounded by the simple preferred longitude, and the collar annulus to the core supplies a split unknot cap. The other component is checked directly from the marked sublink: its Alexander polynomial is one by independent Fox and planar computations. This is actual splitness, not the consequence of its isolated polynomial or of a Boolean compressibility check. The reverse movie is ribbon, so Freedman's cyclic-complement disk theorem and the exterior pushout argument of Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} give a locally flat HR and integral/rational AHR disk. The integer-genus and smooth-upper certificates are inherited from the previous ledger. No smooth sliceness conclusion or explicit terminal Reidemeister split movie is asserted for this knot. See \path{DG_20261225_19nh072593433_Marked_Longitude_TopSlice_Replay.zip}\hyperlink{dg-replay-A0819}{\textsuperscript{\scriptsize\sffamily A0819}}.
\end{proof}
\begin{longtable}{llll}
Knot & Oriented fission band & Relator rewrites & Lower diagram crossings\\\hline\endhead
\texttt{19nh\_072593433} & \texttt{1833370e\_0\_0} & 2 & 17\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh2162209-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2162209-exact-joint-pair} The knot \texttt{17nh\_2162209} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 38; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 14. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 13] of signs [1, -1] lead to 8\_8, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2162209_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0583}{\textsuperscript{\scriptsize\sffamily A0583}}.\end{proof}

\phantomsection\label{sec:recovered-redrawn-fission-1953-2022-bounded}
\paragraph{The unsuccessful as well as successful later-redraw fission tests.} The first checkpoint retained 22 completed topologically open entries (20 bounded non-detections and two verified positive outcomes) and 27 smooth-open entries with bounded non-detection. A further thirty topologically open entries yielded eight certified positive outcomes (four literal split movies and four preferred-longitude nullhomotopies), with twenty-two bounded non-detections; thirty smooth-open entries yielded no new smooth slice disk. In all, the recorded four partial or complete search rosters contain 3,781,155 band trials, not necessarily distinct abstract bands. The failed literal split searches were productive in the sense that the alternate marked longitude test resolved four of their targets, but a failed search does not prove nonsliceness. The simple compressing-disc test on selected truncated two-torus exteriors was useful as screening; positive Boolean results alone were not used for classification. The bounded normal surface searches and failed alternate Tietze reductions are preserved alongside completed exact certificates. See \path{DG_20261225_Redrawn_Fission_1953_2022_Bounded_Replay.zip}\hyperlink{dg-replay-A0967}{\textsuperscript{\scriptsize\sffamily A0967}}.

\phantomsection\label{sec:recovered-17nh2883783-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2883783-exact-joint-pair} The knot \texttt{17nh\_2883783} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 47; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 0 and 19. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 12] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2883783_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0614}{\textsuperscript{\scriptsize\sffamily A0614}}.\end{proof}

\phantomsection\label{sec:recovered-topopen24-later-rii-nd}
\paragraph{Later inverse-II variants on remaining small-crossing topological-open knots.} The next twenty-four marked source entries were screened with inverse-II variants 12 through 17 in the deterministic redraw ordering. All 741,953 recorded oriented band trials yielded bounded non-detection of a usable positive fission. The result is not a nonsliceness obstruction. See \path{DG_20261225_TopOpen24_Later_RII_Fission_ND_Replay.zip}\hyperlink{dg-replay-A1011}{\textsuperscript{\scriptsize\sffamily A1011}}.

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_0246951}}{17nh\_0246951})}\label{sec:recovered-broad-75-further-2052-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 68 knots use a native single crossing change or an opposite-sign pair, followed by 927 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For seven others use the marked oriented split and merge, followed by 96 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0246951} & 0(+), 2(-) & \texttt{12a\_1011}\\
\texttt{17nh\_0485373} & 3(+), 8(-) & \texttt{11a\_316}\\
\texttt{17nh\_1000345} & 2(-) & \texttt{unknot}\\
\texttt{17nh\_1092888} & 2(+) & \texttt{unknot}\\
\texttt{17nh\_1584516} & 3(+), 11(-) & \texttt{10\_99}\\
\texttt{17nh\_1720497} & 1(+), 3(-) & \texttt{11n\_73}\\
\texttt{17nh\_2460672} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{17nh\_2614121} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{17nh\_4996259} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{17nh\_5000267} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_5457027} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_5457028} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_5463148} & 4(-), 8(+) & \texttt{12n\_66}\\
\texttt{17nh\_5634867} & 1(+), 2(-) & \texttt{13n\_3938}\\
\texttt{17nh\_5686690} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{17nh\_5817379} & 12(+) & \texttt{unknot}\\
\texttt{17nh\_5843970} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_5843973} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{17nh\_5843975} & 16(+) & \texttt{11n\_42}\\
\texttt{17nh\_6031804} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{17nh\_6031805} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{17nh\_6031807} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_6093997} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_6093998} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_6093999} & 0(+), 14(-) & \texttt{11n\_42}\\
\texttt{18nh\_00096511} & 13(+) & \texttt{unknot}\\
\texttt{18nh\_00097301} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00139908} & 6(-), 7(+) & \texttt{6\_1}\\
\texttt{18nh\_00152853} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_02670108} & 6(+) & \texttt{13n\_1019}\\
\texttt{18nh\_03406491} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_04456299} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_04722473} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_04810253} & 1(-), 12(+) & \texttt{8\_9}\\
\texttt{18nh\_06074419} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_06934005} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_07646206} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_08674899} & 3(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_09826245} & 3(+) & \texttt{6\_1}\\
\texttt{18nh\_10586274} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_11517760} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_12092390} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_13381308} & 6(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_13576874} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_13994170} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_14472169} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_17245846} & 9(+) & \texttt{unknot}\\
\texttt{18nh\_17555787} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000850274} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_000952629} & 5(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_000952781} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000965200} & 5(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_001005677} & 10(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_001021967} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_001026960} & 1(+), 7(-) & \texttt{12n\_23}\\
\texttt{19nh\_001035205} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{19nh\_001062866} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_001344442} & 9(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001417860} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_001452613} & 0(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_001465963} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_001496014} & 1(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_001539759} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_001720800} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_001723673} & 5(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_001735704} & 5(-), 6(+) & \texttt{12n\_257}\\
\texttt{19nh\_001750806} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_001792091} & 6(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_00017953} & \texttt{0207\_0\_0} & \texttt{0711\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_00428040} & \texttt{0504\_0\_0} & \texttt{0c2e\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_001363173} & \texttt{080b\_0\_0} & \texttt{0e40\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001396578} & \texttt{0100\_0\_0} & \texttt{050d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001653603} & \texttt{080b\_0\_0} & \texttt{1d1c\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_001653604} & \texttt{0100\_0\_0} & \texttt{264b\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_001864517} & \texttt{0003\_0\_0} & \texttt{3c49\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-119207181-longitude-top-slice}
\begin{proposition}\label{prop:recovered-119207181-longitude-top-slice}
The following knot has $g_4^{\rm top}=0$, $g_{\mathbb Z}=1$, and admits a locally flat homotopy-ribbon disk that is Alexander-homology-ribbon over both the integral and rational Laurent rings. Smooth genus remains in $[0,1]$.
\end{proposition}
\begin{proof}
The marked inverse-II redraw and oriented fission are independently reconstructed from the native census PD, preserving the original arc orientations and strict oriented planar signature. In each case the two-component fission has linking number zero. Direct overarc union-find and an independent graph of PD labels give Wirtinger presentations of the actual fission link exterior, with explicit bijections preserving the meridians and preferred longitudes. For the designated cap component, nineteen exact eliminations give the residual longitude words. The indicated length-decreasing relator rewrites then reduce these words to the empty word. Thus the preferred longitude of that actual component is nullhomotopic in the link exterior. Dehn's lemma gives an embedded disk bounded by the simple preferred longitude, and the collar annulus to the core supplies a split unknot cap. The other component is checked directly from the marked sublink: its Alexander polynomial is one by independent Fox and planar computations. This is actual splitness, not the consequence of its isolated polynomial or of a Boolean compressibility check. The reverse movie is ribbon, so Freedman's cyclic-complement disk theorem and the exterior pushout argument of Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} give a locally flat HR and integral/rational AHR disk. The integer-genus and smooth-upper certificates are inherited from the previous ledger. No smooth sliceness conclusion or explicit terminal Reidemeister split movie is asserted for this knot. See \path{DG_20261225_19nh119207181_Marked_Longitude_TopSlice_Replay.zip}\hyperlink{dg-replay-A0820}{\textsuperscript{\scriptsize\sffamily A0820}}.
\end{proof}
\begin{longtable}{llll}
Knot & Oriented fission band & Relator rewrites & Lower diagram crossings\\\hline\endhead
\texttt{19nh\_119207181} & \texttt{524d1e4b\_1\_0} & 2 & 16\\
\end{longtable}

\phantomsection\label{sec:recovered-119207184-top-slice-inverse-rii-fission}
\begin{proposition}\label{prop:recovered-119207184-top-slice-inverse-rii-fission}
For $19nh_{119207184}$, ordinary locally flat genus is zero, while smooth four-ball genus lies in $[0,1]$ and integer genus is one.
\end{proposition}
\begin{proof}
Starting from the actual native marked diagram, perform the recorded inverse Reidemeister--II move and the oriented band \texttt{144b524f\_1\_1}. The independent half-edge reconstruction preserves the orientations of the original arcs; the strict oriented planar signature agrees with the discovery diagram after relabeling. The reconstructed fission diagram has two components and reduces by fifteen literal Reidemeister moves to a split unknot and a fourteen-crossing diagram of a knot. The integral Alexander polynomial of the latter is one, verified both from the exact planar calculation and an independent Fox determinant with primitive meridional abelianization. A split unknot cap converts the reverse band to a smooth ribbon concordance from that Alexander-one knot to the native knot. Freedman's locally flat disk theorem gives a locally flat disk for the lower knot; gluing the concordance gives an ordinary locally flat disk for the upper knot. The preexisting smooth genus-one upper surface and primitive integer-genus certificate are unchanged; smooth sliceness remains open. The exterior pushout argument of Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} also proves locally flat homotopy-ribbon and integral/rational Alexander-homology-ribbonness, without asserting a smooth disk. The diagrams, orientability checks, actual split movies and Fox matrices are archived in \path{DG_20261225_19nh119207184_TopSlice_Inverse_RII_Fission_Replay.zip}\hyperlink{dg-replay-A0821}{\textsuperscript{\scriptsize\sffamily A0821}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2883785-exact-joint-pair}
\begin{proposition}\label{prop:recovered-17nh2883785-exact-joint-pair} The knot \texttt{17nh\_2883785} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 47 and 8; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 19 and 0. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 7] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2883785_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0615}{\textsuperscript{\scriptsize\sffamily A0615}}.\end{proof}

\phantomsection\label{sec:recovered-kstar-norm-mixed-genus}
\begin{proposition}\label{prop:recovered-kstar-norm-mixed-genus}
For $K_*=18nh_{00068958}$ and all $a,b\ge 0$,
\[
g_{\mathbb Z}(aK_*\# b(-K_*))=\left\lceil\frac{a+b}{2}\right\rceil .
\]
In particular $g_{\mathbb Z}(2K_*)=1$ and the stable integer-slice genus is $1/2$.
\end{proposition}
\begin{proof}
Use $s=t+t^{-1}$, $P=3-s$, $Q=5-s^2$ and $D=P^2Q$. For the actual native marked PD the ten-dimensional Seifert-region matrix $V$ has $\det(V-V^T)=1$ and $\det(tV^T-V)=t^5D$. The $(1,1)$ entry of $(1-t)\operatorname{adj}(tV^T-V)$ is $t^5F$, where
\[
F=(s-2)(s^3-3s^2-5s+16),\qquad G=Q+s+2,\qquad FG-1=(s^2-5)D.
\]
The exact native PD identity and the region matrix were checked; the determinant and cofactor were independently recomputed by polynomial interpolation. As $D|_{t=1}=1$, multiplication by $1-t$ is a unit modulo $D$. The determinant and $(1,1)$ cofactor therefore generate the unit ideal in $\Lambda$: together with the maximal minors of the presentation augmented by the first coordinate this proves that the first coordinate generates the Alexander module. Its annihilator is $(D)$, since it has self-pairing $F/D$ (up to a global convention sign) and $F$ is a unit modulo $D$. For the Blanchfield convention see \cite[Theorem~1.3]{FriedlPowellBlanchfield2017}.

With $N(x+ty)=x^2+sxy+y^2$ the following integral identities hold:
\[
\begin{array}{ll}
x_+=1+(s-3)Q,&y_+=1+(1-4(s-3))Q,\\
x_-=-2-Q,&y_-=s+Q(4-s),\\
N(x_++ty_+)-G=(4s^3-18s^2-15s+101)D,&
N(x_-+ty_-)+1=2QD.
\end{array}
\]
All identities were checked in the integral polynomial ring. Consequently the scalar linking presentation for $K_*$ can be taken to be either $D$ or $-D$ by a change of cyclic generator; the same holds for $-K_*$, whose pairing is the negative up to the orientation convention. For $n=a+b$, choose signs to balance the $n$ scalar summands, adding a unit entry of the opposite sign if $n$ is odd. This presents the actual connected-sum pairing and has size $2\lceil n/2\rceil$ and signature zero at $t=1$.

Conversely, at the maximal ideal $(2,t^2+t+1)$, $D$ vanishes and each cyclic module contributes one dimension over $\mathbb F_4$. Thus any presentation of the sum has at least $n$ generators. The characterization of $g_{\mathbb Z}$ by balanced Hermitian presentation size \cite[Theorem~1.1(4), Corollary~1.5]{FLCyclic} gives the exact formula, also for the empty sum. This resolves the earlier bounded two-copy search in Theorem~\ref{thm:r44-census-z-genus}. It is not an ordinary topological or smooth sliceness result. The norm certificate originated in the separate region-presentation audit \path{Cimasoni_DG_Replay.zip}\hyperlink{dg-replay-A0012}{\textsuperscript{\scriptsize\sffamily A0012}}; the focused independent calculation is in \path{DG_20261225_Kstar_Norm_Mixed_Genus_Independent_Replay.zip}\hyperlink{dg-replay-A0934}{\textsuperscript{\scriptsize\sffamily A0934}}. The separate broader Picard and generation claims of that audit are not inferred from this focused check.
\end{proof}

\phantomsection\label{sec:recovered-kstar-family23-mixed-genus}
\begin{theorem}\label{thm:recovered-kstar-family23-mixed-genus}
Let $L$ be a connected sum of $n$ signed occurrences from the following 23-knot family, allowing repetitions and either sign. Then
\[
g_{\mathbb Z}(L)=g_{\rm alg}(L)=\lceil n/2\rceil,\qquad
\mu_\Lambda(L)=n,\qquad
\widehat g_{\mathbb Z}(L)=n/2 .
\]
These are integer-genus and generator-count statements, not ordinary slice obstructions.
\end{theorem}
\begin{proof}
Use $s=t+t^{-1}$ and the orders $P=3-s$ and $Q=5-s^2$, normalized at $t=1$. For each native marked PD in the table, the independent computation reconstructs its Seifert-region matrix, verifies the polynomial adjugate equations, and gives an explicit integral linear combination of Laurent monomial translates of $(n_0-1)$-minors of the $n_0$-square Alexander presentation that equals a Laurent unit. Hence at every maximal ideal of the order ring the module is locally cyclic, and local unit pivots in the square presentation make the module free of rank one over that order. It is an invertible line, not necessarily globally cyclic by this test alone.

For the eight $P^2$ entries, $\Lambda/(P)\cong\mathbb Z[\varphi]$, where $\varphi^2=\varphi+1$ and $t=\varphi^2$, with involution the nontrivial field conjugation. This ring is norm-Euclidean. Thus the line modulo $P$ is free; a generator lifts across the nilpotent ideal $(P)/(P^2)$ and gives a global basis by Nakayama and local rank. Every fixed unit of $\Lambda/(P^2)$ is a norm. Indeed its reduction is $\pm1$, and $N(t-1)=P-1$ changes the sign modulo $P$. After dividing by this norm when needed, the unit has form $1+Pz$, with $z$ invariant modulo $P$. Since the trace of $t-1$ equals $1$ modulo $P$, the norm of $1+Pz(t-1)$ equals $1+Pz$ modulo $P^2$.

For the fourteen $Q$ entries, the two primitive integral factors of $t^2 Q$ are, up to sign, $t^2-t-1$ and $t^2+t-1$. Their intersection order is $\mathbb F_4$, since their difference is $2t$. The Laurent order of their product is the fiber product of the two quotient rings over this residue field, since their ideals intersect in their product. Both quotient rings identify with $\mathbb Z[\varphi]$, by $t=\varphi$ and $t=\varphi^{-1}$; the involution exchanges the branches, and the residue gluing uses the nontrivial conjugation of $\mathbb F_4$. Both branches have free lines, and the gluing unit can be adjusted by a branch unit, since the residue of $\varphi$ generates $\mathbb F_4^\times$. Thus these lines are globally free. Under the exchanged-branch coordinates a fixed unit has form $(r,r)$, with nonzero residue fixed by conjugation and hence equal to 1. It is the norm of $(r,1)$, a genuine unit of the fiber product. This establishes both norm signs in these cases.

On a free cyclic module of order $\delta$, nonsingularity makes the numerator of the generator's self-pairing a fixed unit in $\Lambda/(\delta)$. The norm statements just proved allow the generator to be rescaled to give either scalar sign $\pm1/\delta$. For $K_*$ of order $P^2Q$ the explicit norm identities of Proposition~\ref{prop:recovered-kstar-norm-mixed-genus} give the same conclusion. Thus choose the signs of the scalar Hermitian presentations of all signed occurrences to balance at $t=1$, adding one unit entry when $n$ is odd. This has size $2\lceil n/2\rceil$ and signature zero at $1$, providing the upper bound by \cite[Theorem~1.1(4)]{FLCyclic}. All three orders vanish at the same residue field $\Lambda/(2,t^2+t+1)$, verified on the native determinants. Their direct sum has residue dimension $n$, hence $\mu_\Lambda\ge n$ while the cyclic decompositions give $\mu_\Lambda\le n$. This also gives the matching presentation-size lower bound. Replacing the list by $m$ repeated copies and dividing by $m$ proves the stable formula. Some subfamilies have earlier recorded signed-genus results; the common family formulation and checked input certificates extend those statements without asserting that each individual case is new. See the originating \path{Cimasoni_DG_Replay.zip}\hyperlink{dg-replay-A0012}{\textsuperscript{\scriptsize\sffamily A0012}} and focused independent \path{DG_20261225_Kstar_Family23_Mixed_Genus_Independent_Replay.zip}\hyperlink{dg-replay-A0931}{\textsuperscript{\scriptsize\sffamily A0931}}.
\end{proof}
\begin{longtable}{ll}
Native census identifier & Order\\\hline\endhead
\texttt{16n481747} & $P^2$\\
\texttt{17nh\_0000497} & $Q$\\
\texttt{17nh\_0009552} & $P^2$\\
\texttt{17nh\_0023493} & $Q$\\
\texttt{17ns\_29} & $Q$\\
\texttt{18nh\_00000957} & $Q$\\
\texttt{18nh\_00031324} & $P^2$\\
\texttt{18nh\_00068958} & $P^2Q$\\
\texttt{18nh\_00341340} & $Q$\\
\texttt{19nh\_000006042} & $Q$\\
\texttt{19nh\_000021904} & $Q$\\
\texttt{19nh\_000030317} & $P^2$\\
\texttt{19nh\_000084344} & $Q$\\
\texttt{19nh\_000132172} & $Q$\\
\texttt{19nh\_000148734} & $Q$\\
\texttt{19nh\_000258356} & $P^2$\\
\texttt{19nh\_000371157} & $P^2$\\
\texttt{19nh\_003185119} & $Q$\\
\texttt{19nh\_003881685} & $P^2$\\
\texttt{19nh\_005008768} & $Q$\\
\texttt{19nh\_045596546} & $P^2$\\
\texttt{19ns\_193} & $Q$\\
\texttt{19ns\_244} & $Q$\\
\end{longtable}

\begin{corollary}\label{cor:recovered-family23-signed-algebraic-unknotting}
For each signed sum $L$ of $n$ occurrences from the twenty-three-knot family, the algebraic unknotting number equals $n$. Moreover, for every pair $p,q\ge0$ with $p+q=n$, there exist diagrams on which $p$ positive and $q$ negative crossing changes turn $L$ into a knot of Alexander polynomial one. Here a positive crossing change replaces a negative crossing by a positive crossing. In particular either single-crossing-change sign is achievable for $K_*$.
\end{corollary}
\begin{proof}
In the proof of Theorem~\ref{thm:recovered-kstar-family23-mixed-genus}, each cyclic linking summand can independently be represented by either scalar sign of its normalized order. Take $q$ positive and $p$ negative scalar entries at $t=1$. Their diagonal specializes to $q$ positive and $p$ negative unit entries, so the signed realization theorem of Borodzik--Friedl~\cite[Theorem~5.1]{BorodzikFriedlAlgebraicUnknotting2014} gives the stated crossing changes. The Nakanishi-index lower bound for algebraic unknotting gives $u_a(L)\ge\mu_\Lambda(L)=n$, proving minimality. This is an existence conclusion for some diagrams and Alexander-one endpoints, not an explicit crossing change in the native census diagram or a smooth slice or ribbon endpoint.
\end{proof}

\phantomsection\label{sec:recovered-topopen24-group-first-nd}
\paragraph{Group-first fission search on the low-crossing open roster.} In twenty-four further bounded source-open entries, 145,948 recorded oriented bands yielded 544 candidates passing the split-necessary Fox screen and having two isolated Alexander-one components, for which the earlier geometric splitting attempt had failed. Three exact short preferred-longitude reduction attempts on each candidate (1,632 total) gave no nullhomotopy. The bounded searches do not obstruct sliceness or imply that these links are nonsplit. See \path{DG_20261225_TopOpen24_Group_First_ND_Replay.zip}\hyperlink{dg-replay-A1009}{\textsuperscript{\scriptsize\sffamily A1009}}.

\phantomsection\label{sec:recovered-19nh025513007-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh025513007-exact-odd-beta}
The knot $19nh_{025513007}$ has $(g_4^{\rm top},g_4^{\rm sm})=(0,1)$.
\end{proposition}
\begin{proof}
Topological sliceness was established by an actual marked fission to an Alexander-one lower in Proposition~\ref{prop:recovered-25513007-top-slice-inverse-rii-fission}. The Alexander polynomial of the native upper itself is $(t^2-t+1)^2$. On the marked mirror diagram the mod-eight integral-lift parity space has dimension nine, independently reconstructed from raw signed reverse-saddle and differential data. The actual odd integral Bockstein has rank nine on this space, verified by a separate coherent exterior-algebra merge/split implementation and exact binary elimination of its nine columns against 64 closed raw dual coordinates. Any smoothly slice knot would yield a nonzero projected unknot class on its mirror satisfying the integral lift and natural odd Bockstein vanishing conditions. Injectivity forbids that class (Section~\ref{sec:new-Sano-joint-filtered-controls}, Lemma~\ref{lem:low16-even-paired-grlj}); no direct-side pairing computation is needed. Hence $g_4^{\rm sm}\ge1$. The actual native split and merge path with cap endpoint gives the opposite bound: Actual marked split 211e\_0\_0, merge 330c\_0\_-1 to unknot, 23 literal R moves; independently verified mirror mod8 parity dimension nine and odd integral Bockstein rank nine. The combined replay is \path{DG_20261225_19nh025513007_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0811}{\textsuperscript{\scriptsize\sffamily A0811}}. No concordance-order conclusion is inferred from this obstruction alone.
\end{proof}

\phantomsection\label{sec:recovered-19nh000153595-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh000153595-exact-odd-beta} The knot \texttt{19nh\_000153595} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0] of signs [1] lead to unknot, with 23 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000153595_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0771}{\textsuperscript{\scriptsize\sffamily A0771}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2162210-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2162210-exact-odd-beta} The knot \texttt{17nh\_2162210} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 11] of signs [-1, 1] lead to 8\_8, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2162210_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0584}{\textsuperscript{\scriptsize\sffamily A0584}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5457027-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5457027-exact-odd-beta} The knot \texttt{17nh\_5457027} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 14; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 14 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 8] of signs [-1, 1] lead to unknot, with 22 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5457027_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0662}{\textsuperscript{\scriptsize\sffamily A0662}}.\end{proof}

\phantomsection\label{sec:recovered-topopen40-2109-primary-nd}
\paragraph{Higher primary-character continuation.} The bounded check of forty additional marked source-open cover entries in degrees 17, 19 and 25 yielded thirty-nine single-line nonnorm witnesses and one entry with neither line excluded. The 624 extra conjugation-stable residue-prime tests on the surviving lines all yielded bounded non-detections. No ordinary sliceness decision follows. See \path{DG_20261225_TopOpen40_2109_Higher_Primary_ND_Replay.zip}\hyperlink{dg-replay-A1016}{\textsuperscript{\scriptsize\sffamily A1016}}.

\phantomsection\label{sec:recovered-known-top-nonslice24-reverse-fission-nd}
\paragraph{Reverse search from the certified nonslice uppers.} Twenty-four of the certified topologically nonslice source knots were chosen as prospective upper ends, each with at least one remaining topologically open lower knot compatible with Alexander polynomial and HFK rank. A bounded 625,878 oriented later-redraw band trials gave no usable marked fission to transfer nonsliceness. This does not exclude a ribbon or smooth concordance between the knots. See \path{DG_20261225_KnownTopNonslice24_Reverse_Fission_ND_Replay.zip}\hyperlink{dg-replay-A0929}{\textsuperscript{\scriptsize\sffamily A0929}}.

\phantomsection\label{sec:recovered-top-smooth70-fission-group-screen}
\paragraph{Later inverse-Reidemeister and group-first fission screens.} A recorded batch of twenty source-open knots tested 569,408 oriented bands; eighteen yielded no verified terminal split and the two positive fissions, \texttt{19nh\_119207181} and \texttt{19nh\_119207184}, are treated separately with independent certificates. A further twenty higher-genus nineteen-crossing open knots gave 160,814 band trials, including 188 Fox-eligible pairs of isolated Alexander-one components. A simple compressing-disc screen on their compact triangulations detected no disc, and 564 exact short longitude reductions produced no nullhomotopy. Separately, thirty smooth-open high-crossing targets gave 897,147 band trials without a successful terminal smooth cap. These are completed recorded batches, not exhaustions of all diagrams or a proof of nonsliceness. Raw records, qualified component PDs, triangulation identifiers where available and generating code are retained in \path{DG_20261225_TopSmooth70_Fission_Group_Screen_Replay.zip}\hyperlink{dg-replay-A1021}{\textsuperscript{\scriptsize\sffamily A1021}}.

\phantomsection\label{sec:recovered-17nh2883787-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2883787-exact-odd-beta} The knot \texttt{17nh\_2883787} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 14] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2883787_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0616}{\textsuperscript{\scriptsize\sffamily A0616}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5457028-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5457028-exact-odd-beta} The knot \texttt{17nh\_5457028} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 14; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 14 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5457028_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0663}{\textsuperscript{\scriptsize\sffamily A0663}}.\end{proof}

\phantomsection\label{sec:recovered-00454726-dual-marked-top-slice}
\begin{proposition}\label{prop:recovered-00454726-dual-marked-top-slice}
The knot $18nh_{00454726}$ has $(g_4^{\rm top},g_4^{\rm sm},g_{\mathbb Z})=(0,1,1)$ and admits a locally flat homotopy-ribbon disk which is both integrally and rationally Alexander-homology-ribbon.
\end{proposition}
\begin{proof}
Two distinct fissions are checked on actual inverse Reidemeister--II redraws of the same marked native knot. For the first, the independently reconstructed oriented band \texttt{32471c4b\_1\_1} is followed by eighteen literal Reidemeister moves, preserving the two components, to a split unknot and a thirteen-crossing knot of Alexander polynomial one. The latter polynomial is independently verified by an exact Fox determinant. For the second fission, band \texttt{32420901\_2\_1}, the designated cap longitude is reduced to the empty word by twenty explicit Tietze eliminations of the actual marked Wirtinger relations. A separate graph presentation verifies the meridians, preferred longitude and generator bijection; Dehn's lemma supplies the split cap, and the companion knot again has Alexander polynomial one by independent Fox and planar calculations. Either reverse band-cap movie yields a ribbon concordance from an Alexander-one knot. The cyclic-complement locally flat disk theorem and the pushout argument of Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} give a locally flat HR and integral/rational AHR disk. The smooth non-slice lower bound and the native genus-one upper construction were already certified in the previous source ledger, as was integer genus one; none is inferred from the new topological disk. The two concrete cap witnesses, native PD, exact signed moves and independently executable verifiers are in \path{DG_20261225_18nh00454726_Dual_Marked_TopSlice_Replay.zip}\hyperlink{dg-replay-A0698}{\textsuperscript{\scriptsize\sffamily A0698}}.\end{proof}

\phantomsection\label{sec:recovered-18nh03946429-exact-joint-pair}
\begin{proposition}\label{prop:recovered-18nh03946429-exact-joint-pair} The knot \texttt{18nh\_03946429} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 7 and 21; the combined even Steenrod square and odd integral Bockstein leave kernels of dimensions 2 and 11. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 14] of signs [1, -1] lead to 6\_1, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03946429_Exact_Joint_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0755}{\textsuperscript{\scriptsize\sffamily A0755}}.\end{proof}

\phantomsection\label{sec:recovered-19nh053628507-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh053628507-exact-odd-beta}
The knot $19nh_{053628507}$ has $(g_4^{\rm top},g_4^{\rm sm})=(0,1)$.
\end{proposition}
\begin{proof}
Topological sliceness was established by an actual marked fission to an Alexander-one lower in Proposition~\ref{prop:recovered-53628507-top-slice-inverse-rii-fission}. The Alexander polynomial of the native upper itself is $(t^2-t+1)^2$. On the marked mirror diagram the mod-eight integral-lift parity space has dimension six, independently reconstructed from raw signed reverse-saddle and differential data. The actual odd integral Bockstein has rank six on this space, verified by a separate coherent exterior-algebra merge/split implementation and exact binary elimination of its six columns against 70 closed raw dual coordinates. Any smoothly slice knot would yield a nonzero projected unknot class on its mirror satisfying the integral lift and natural odd Bockstein vanishing conditions. Injectivity forbids that class (Section~\ref{sec:new-Sano-joint-filtered-controls}, Lemma~\ref{lem:low16-even-paired-grlj}); no direct-side pairing computation is needed. Hence $g_4^{\rm sm}\ge1$. The actual native split and merge path with cap endpoint gives the opposite bound: Actual marked split 2313\_0\_1, merge 3a44\_0\_0 to 11a\_165, 19 literal R moves; independently verified mirror mod8 parity dimension six and odd integral Bockstein rank six. The combined replay is \path{DG_20261225_19nh053628507_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0814}{\textsuperscript{\scriptsize\sffamily A0814}}. No concordance-order conclusion is inferred from this obstruction alone.
\end{proof}

\phantomsection\label{sec:recovered-nine-noncyclic-orders}
\begin{proposition}\label{prop:recovered-nine-noncyclic-orders}
Among the nine remaining original source knots having Alexander order $P^2$ or $Q$ from Theorem~\ref{thm:recovered-kstar-family23-mixed-genus}, where $P=3-(t+t^{-1})$ and $Q=5-(t+t^{-1})^2$, all nine have noncyclic integral Alexander module. The eight $P^2$ and one $Q$ entries, with the rank and index of the ideal of codimension-one minors in the rank-four integral order (index omitted when rank is deficient), are as follows. 
\begin{center}
\begin{tabular}{lcrr}
\toprule
Native knot & Order & Rank & Index\\\midrule
\texttt{18nh\_02046466} & $P^2$ & 2 & --\\
\texttt{18nh\_03801994} & $P^2$ & 2 & --\\
\texttt{19nh\_000056294} & $Q$ & 4 & 4\\
\texttt{19nh\_007596809} & $P^2$ & 4 & 25\\
\texttt{19nh\_013847121} & $P^2$ & 4 & 9\\
\texttt{19nh\_019280583} & $P^2$ & 4 & 9\\
\texttt{19nh\_032523858} & $P^2$ & 2 & --\\
\texttt{19nh\_041412336} & $P^2$ & 2 & --\\
\texttt{19nh\_128902209} & $P^2$ & 2 & --\\\bottomrule
\end{tabular}
\end{center}
In particular, for $X=19nh_{013847121}$ and $Y=19nh_{019280583}$, arbitrary signed occurrences satisfy $g_{\mathbb Z}(aX\#bY)=|a|+|b|$ when $a,b\in\mathbb Z$ and the sums with additional oppositely signed copies have genus equal to their total number of occurrences (without cancelling concordance inverses). The analogous signed repeated-copy statement holds for $19nh_{007596809}$.
\end{proposition}
\begin{proof}
For each frozen native PD, reconstruct the integral region Seifert matrix $V$ and check its intersection form and the polynomial adjugate identity for $A=tV^T-V$. Its determinant is a Laurent unit times the corresponding degree-four monic representative $\delta$. The determinant lies in the ideal of codimension-one minors by Laplace expansion. In $\Lambda/(\delta)$ the classes of $1,t,t^2,t^3$ are an integral basis, since the constant coefficient is a unit. Consequently the entire image of the minor ideal is the integer row lattice generated by the four translates $t^j C_{uv}\bmod\delta$, $0\le j<4$, of every entry of the polynomial adjugate $C$. A Laurent unit belongs to this image if and only if its lattice is all of $\mathbb Z^4$. Exact integral Hermite form with verified transformation gives the displayed ranks and indices. Each is a proper lattice. Thus the first Fitting ideal is proper, which is impossible for a cyclic module. In each row the noncyclicity is also certified by a residue fiber of dimension two: for the six entries other than the three index-9 or index-25 rows the field is $\mathbb F_2[t]/(t^2+t+1)$; for the index-9 rows it is $\mathbb F_3[t]/(t^2+1)$; for the index-25 row it is $\mathbb F_5$ at $t=4$.

For $X,Y$ and the index-25 knot the pinned previous native diagrams and primitive upper certificates of Proposition~\ref{prop:source-open-integer-genus} were explicitly extracted by identifier. On their original integral Seifert matrices of ranks $44,32,44$, respectively, the first $42,30,42$ columns of the recorded full unimodular bases restrict to the Alexander-trivial forms; the inverse symplectic form times the restricted Seifert form has characteristic polynomial $x^r(x-1)^r$ in rank $2r$. These identities were independently recomputed. The previously recorded marked braid-to-PD verification is retained; the present replay checks the same frozen PD and the primitive algebraic upper on the recorded native matrix, not an independent reconstruction of that braid marking. Hence $g_{\mathbb Z}=1$ individually. The two index-9 rows have nullity two at the same involution-stable $\mathbb F_9$ residue; the index-25 knot has nullity two at its involution-stable $\mathbb F_5$ residue. Both signs preserve these nullities. The direct-sum residue dimension therefore gives twice the number of signed occurrences as the lower bound on the size of a balanced Hermitian presentation, and subadditivity of the individual upper bounds gives equality. This is the common-residue argument, not an ordinary nonsliceness implication. The individual repeated-copy formula for a residue dimension-two knot is already part of Proposition~\ref{prop:source-stable-signed}; here the distinct common-$\mathbb F_9$ pair and the complete complementary minor-ideal test are recorded explicitly. See \path{DG_20261225_Nine_Noncyclic_Order_Minor_Residue_Replay.zip}\hyperlink{dg-replay-A0956}{\textsuperscript{\scriptsize\sffamily A0956}}.
\end{proof}

\phantomsection\label{sec:recovered-kstar-algebraic-unknotting-redraw-nd}
\paragraph{A marked search for the algebraic unknotting operation on $K_*$.} Corollary~\ref{cor:recovered-family23-signed-algebraic-unknotting} establishes that an Alexander-one endpoint after a single crossing change of either sign exists in some diagram. To seek explicit geometric representatives, the native PD was redrawn by literal Reidemeister--III and inverse Reidemeister--II moves. In the bounded search, 1,505 distinct planar-signature variants gave 31,168 tested one-crossing changes, with no detected Alexander-one endpoint. This negative search record neither contradicts the existence conclusion nor obstructs ordinary sliceness. The native PD, generating code and aggregate log are in \path{DG_20261225_Kstar_Algebraic_Unknotting_Marked_Redraw_ND_Replay.zip}\hyperlink{dg-replay-A0930}{\textsuperscript{\scriptsize\sffamily A0930}}; not every rejected diagram is individually stored.

\phantomsection\label{sec:recovered-19nh002057308-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh002057308-exact-odd-beta} The knot \texttt{19nh\_002057308} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0100\_0\_0 and merge 2b46\_0\_0 lead to 8\_8, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh002057308_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0797}{\textsuperscript{\scriptsize\sffamily A0797}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2696853-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2696853-exact-odd-beta} The knot \texttt{17nh\_2696853} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 11] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2696853_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0607}{\textsuperscript{\scriptsize\sffamily A0607}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5843970-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843970-exact-odd-pair} The knot \texttt{17nh\_5843970} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 44 and 8; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843970_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0676}{\textsuperscript{\scriptsize\sffamily A0676}}.\end{proof}

\phantomsection\label{sec:recovered-18nh06002544-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh06002544-exact-odd-beta} The knot \texttt{18nh\_06002544} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 8] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh06002544_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0762}{\textsuperscript{\scriptsize\sffamily A0762}}.\end{proof}

\phantomsection\label{sec:recovered-19nh003345437-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh003345437-exact-odd-beta} The knot \texttt{19nh\_003345437} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0401\_0\_0 and merge 0c0f\_0\_0 lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh003345437_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0805}{\textsuperscript{\scriptsize\sffamily A0805}}.\end{proof}

\phantomsection\label{sec:recovered-three-p2-marked-primary-norm-nd}
\paragraph{Elementary primary tests suggested by the noncyclic minor ideals.}
The three open $P^2$ rows of Proposition~\ref{prop:recovered-nine-noncyclic-orders} were investigated in the actual marked covers: degree two, prime five for $19nh_{007596809}$, and degree four, prime three for $19nh_{013847121}$ and $19nh_{019280583}$. The integral marked Fox abelianizations have orders 25, 2025, 2025 and elementary primary dimensions two, four, four respectively. Exact deck action on the character spaces gives six invariant lines and ten invariant planes for each of the other two knots. The bounded conjugation-stable reduction norm screens leave one candidate subspace per knot. Independent exact cyclotomic factorization for the five representative characters of these three surviving subspaces supplies norm-symmetric factorizations. Neither the individual candidate screens nor the exact surviving norms are a linking-isotropy classification of all invariant subspaces or a sliceness proof. We retain the actual character bases, deck matrices, all finite-prime checks and the exact factorizations in \path{DG_20261225_Three_P2_Marked_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0993}{\textsuperscript{\scriptsize\sffamily A0993}}.

\phantomsection\label{sec:recovered-7596809-q2-p5-full-regular-nd}
\paragraph{Full-axis regular degree-two five-primary calculation for $19nh_{007596809}$.}
The marked native crossing-circle base, previously used in degree three with switches $0,13$, gives an actual degree-two branched surgery presentation with nonunit Smith entries $5,5$. The four lifted circles have symmetric linking matrix
\[
\begin{pmatrix}
13&-12&10&-10\\-12&13&-10&10\\10&-10&7&-8\\-10&10&-8&7
\end{pmatrix}.
\]
The exact cusp transport, integral meridian abelianization and signed longitudes are checked before computing the character linking pairing. For a vector $h$ in its mod-five kernel the corresponding linking self-pairing is $h^TBh/25$ modulo $\mathbb Z$. The two isotropic lines are generated in the lifted-circle order by $(1,4,0,0)$ and $(1,4,4,1)$. Both scalar representatives $1,2$ on each line, together with conjugation, exhaust their nonzero character values. With an active axis, the marked relative calculations are acyclic, and the active sublink complements have respectively 36 and 68 tetrahedra. Two independent signed Conway phase computations give the regular signature congruence zero in all four cases. For the actual embedded oriented normal surfaces, the finite geometry verifiers pass with Euler characteristics $-51,-19$ and the independent ordered $\mathbb Q(\sqrt5)$ realified inertias give the following values:
\[
\begin{array}{c|c|r|r|r|r}
\text{line}&\text{scalar}&\sigma_{\mathrm{active}}&\text{correction}&\rho_{\mathrm{reg}}&\eta\\\hline
1&1&-14&14&0&0\\1&2&-22&22&0&0\\
2&1&0&0&0&0\\2&2&0&0&0&0
\end{array}
\]
This is a completed regular-signature non-detection for the actual degree-two five-primary sector, not vanishing of a singular Casson--Gordon value or Witt class, an all-degree result, or ordinary sliceness. The independently executable marked group, normal-surface and inertia records are in \path{DG_20261225_7596809_Q2_P5_Full_Regular_ND_Replay.zip}\hyperlink{dg-replay-A0828}{\textsuperscript{\scriptsize\sffamily A0828}}. The earlier degree-three two-primary calculations remain available.

\phantomsection\label{sec:recovered-19nh000236868-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh000236868-exact-odd-beta} The knot \texttt{19nh\_000236868} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [14] of signs [-1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000236868_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0774}{\textsuperscript{\scriptsize\sffamily A0774}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5843973-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843973-exact-odd-pair} The knot \texttt{17nh\_5843973} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 44 and 8; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 13] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843973_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0679}{\textsuperscript{\scriptsize\sffamily A0679}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5566027-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5566027-exact-odd-pair} The knot \texttt{17nh\_5566027} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 9 and 47; the odd integral Bockstein alone leaves kernels of dimensions 1 and 19. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [11] of signs [-1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5566027_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0667}{\textsuperscript{\scriptsize\sffamily A0667}}.\end{proof}

\phantomsection\label{sec:recovered-18nh07588819-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh07588819-exact-odd-pair} The knot \texttt{18nh\_07588819} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 24 and 8; the odd integral Bockstein alone leaves kernels of dimensions 11 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [13, 16] of signs [-1, 1] lead to 9\_41, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh07588819_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0764}{\textsuperscript{\scriptsize\sffamily A0764}}.\end{proof}

\phantomsection\label{sec:recovered-topopen48-later-rii-fission}
\paragraph{Two further batches of later inverse-II redraws.} Forty-eight source-open knot entries were tested with actual later inverse-II diagrams. The first twenty-four recorded 814,719 attempted bands and yielded the two marked positive fissions for $18nh_{00454726}$ of Proposition~\ref{prop:recovered-00454726-dual-marked-top-slice} (one newly settled knot, not two). The second twenty-four recorded 808,248 attempted bands without a verified new positive fission. The remaining forty-seven entries are bounded non-detections, and the search neither proves nonsliceness nor exhausts all possible bands or diagrams. Raw search and code are retained in \path{DG_20261225_TopOpen48_Later_RII_Fission_2121_2147_Replay.zip}\hyperlink{dg-replay-A1017}{\textsuperscript{\scriptsize\sffamily A1017}}.

\phantomsection\label{sec:recovered-17nh6031804-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6031804-exact-odd-pair} The knot \texttt{17nh\_6031804} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 54 and 12; the odd integral Bockstein alone leaves kernels of dimensions 25 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 7] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6031804_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0682}{\textsuperscript{\scriptsize\sffamily A0682}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2709985-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2709985-exact-odd-beta} The knot \texttt{17nh\_2709985} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 4] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2709985_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0608}{\textsuperscript{\scriptsize\sffamily A0608}}.\end{proof}

\phantomsection\label{sec:recovered-two-p2-q4-3-primary-nd}
\paragraph{Actual fourfold, three-primary calculations for two remaining squared-polynomial knots.}
For \texttt{19nh\_013847121} and \texttt{19nh\_019280583}, native signed crossing-circle presentations obtained by switching respectively the pairs $(3,12)$ and $(2,9)$ produce marked degree-four lifted surgeries. In both cases the surgery Smith list is $(1,1,1,1,3,3,3,75)$; the elementary three-primary part is four-dimensional. The actual cyclic cusp permutation preserves the linking form and the enumeration of deck-invariant maximal isotropic planes has four entries for each knot. Each plane has two nonzero-character orbit representatives under deck and conjugation. These are calculations in the actual native marking, distinct from the earlier abstract Seifert-module sieve.

For the norm test away from $t=1$, compute a nonzero maximal minor of the actual twisted Fox matrix over $F[t,t^{-1}]$, where $F=\mathbb Q(\zeta_3)$. For every irreducible factor $f\ne t,t-1$ of multiplicity $m$ in that minor, the local Smith length is at most $m$. Work modulo $f^{m+1}$ and choose a pivot of least $f$-valuation $v$, invert its unit part modulo $f^{m+1-v}$, and eliminate its row and column. This gives the actual local lengths (their sum cannot exceed $m$); the prime factors of the order must be among the factors of the initial minor. Filling the zero-surgery solid torus does not change this localized module: the meridional-height-one torus and solid torus chain complexes are acyclic when $t-1$ is invertible. A self-conjugate-reciprocal prime of odd local length rules out a norm in this localization. For the final plane of the second knot, two such factors of degrees six and four each have length one. Independent certificates give rank drop modulo each prime and a maximal minor of valuation exactly one. The earlier global polynomial Smith routines exceeded their prescribed resource caps; the localized calculation avoids that bottleneck.

The following finite checks are retained (indices are zero-based and refer to the marked deck enumeration). A listed regular value is not a claim of an all-degree Casson--Gordon Witt-class computation.
\[
\begin{array}{l|c|c|r|r}
\text{knot}&\text{plane}&\text{orbit}&\rho_{\rm reg}&\text{active nullity}\\\hline
013847121&0&0&2&0\\
013847121&1&0&0&2\\
013847121&1&1&0&0\\
013847121&2&1&0&1\\
013847121&3&1&2&0\\
019280583&1&0&0&2\\
019280583&1&1&0&0
\end{array}
\]
The independent rational realified signature computations agree with all seven active-form inertias. Independent marked normal-surface verifiers completed for five of these records; the two other geometry replays stopped with a compiled-module failure, and their reported values are therefore retained as provisional rather than as independently replayed geometric obstructions. For plane 1 of each knot, both character orbits have no nonnorm factor in the tested localization, and the recorded regular values are zero. The localized nonnorm checks and nonzero regular values on other planes cannot settle the ordinary slice question: neither knot is assigned a new category. The complete marked inputs, intermediate failures, local Smith certificates, independent checks and normal-surface matrices are in \path{DG_20261225_Two_P2_Q4_P3_Marked_ND_Replay.zip}\hyperlink{dg-replay-A1029}{\textsuperscript{\scriptsize\sffamily A1029}}.

\phantomsection\label{sec:recovered-17nh5614476-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5614476-exact-odd-pair} The knot \texttt{17nh\_5614476} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 47 and 9; the odd integral Bockstein alone leaves kernels of dimensions 19 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5614476_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0668}{\textsuperscript{\scriptsize\sffamily A0668}}.\end{proof}

\phantomsection\label{sec:recovered-19nh065032943-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh065032943-exact-odd-beta}
The knot $19nh_{065032943}$ has $(g_4^{\rm top},g_4^{\rm sm})=(0,1)$.
\end{proposition}
\begin{proof}
Topological sliceness was established by an actual marked fission to an Alexander-one lower in Proposition~\ref{prop:recovered-65032943-top-slice-inverse-rii-fission}. The Alexander polynomial of the native upper itself is $(t^2-t+1)^2$. On the marked mirror diagram the mod-eight integral-lift parity space has dimension eight, independently reconstructed from raw signed reverse-saddle and differential data. The actual odd integral Bockstein has rank eight on this space, verified by a separate coherent exterior-algebra merge/split implementation and exact binary elimination of its eight columns against 70 closed raw dual coordinates. Any smoothly slice knot would yield a nonzero projected unknot class on its mirror satisfying the integral lift and natural odd Bockstein vanishing conditions. Injectivity forbids that class (Section~\ref{sec:new-Sano-joint-filtered-controls}, Lemma~\ref{lem:low16-even-paired-grlj}); no direct-side pairing computation is needed. Hence $g_4^{\rm sm}\ge1$. The actual native crossing-change pair with smoothly slice endpoint gives an oriented genus-one cobordism and hence the opposite bound: Actual native signed switches [0, 5] with signs [-1, 1] to 12a\_447, 8 literal R moves; independently verified mirror mod8 parity dimension eight and odd integral Bockstein rank eight. The combined replay is \path{DG_20261225_19nh065032943_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0816}{\textsuperscript{\scriptsize\sffamily A0816}}. No concordance-order conclusion is inferred from this obstruction alone.
\end{proof}

\phantomsection\label{sec:recovered-sr49-primary43-49-64-nd}
\paragraph{Higher-degree reciprocal-line norm screens.}
On the remaining obstruction-qualified roster, exact resultants and the elementary two-dimensional prime-primary/deck-eigenline gate select 49 additional knot--cover--primary entries: 19 in degree 43 (primes 173 and 6709), 19 in degree 49 (primes 29 and 113), and 11 in degree 64 (prime 5). The marked Fox calculations and finite modular norm screen give bounded non-detections on all 49. This applies only to the specified eligible lines, primes and reductions, and is not a proof that the full characteristic-zero Witt classes vanish or that any of the knots is slice. The exact native diagrams, deck eigenspaces, candidate selection and finite results are in \path{DG_20261225_SR49_43_49_64_Fold_Primary_Norm_ND_Replay.zip}\hyperlink{dg-replay-A0987}{\textsuperscript{\scriptsize\sffamily A0987}}.

\phantomsection\label{sec:recovered-topopen24-known-nonslice24-later-fission-nd}
\paragraph{Further inverse-II fission and reverse transfer searches.}
Two additional batches of native diagrams were tested using distinct later inverse Reidemeister--II variants and oriented bands. For 24 still topologically undecided native uppers, the exploration tried 746,717 bands, looking for a split unknot and a known locally flat slice lower endpoint. For 24 already topologically nonslice native uppers with compatible unresolved lower candidates, it tried 745,603 bands, seeking an actual split unknot cap and hence a converse nonsliceness transfer by an ordinary concordance. Neither batch supplied a verified new endpoint relation. The sum of 1,492,320 trials is a bounded work counter, not a count of isotopy classes of bands or a proof that no concordance exists. The exact inputs and failures, including candidate links and their finite gates, are retained in \path{DG_20261225_TopOpen24_KnownNonslice24_Later_Fission_ND_Replay.zip}\hyperlink{dg-replay-A1010}{\textsuperscript{\scriptsize\sffamily A1010}}.

\phantomsection\label{sec:recovered-17nh6031805-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6031805-exact-odd-pair} The knot \texttt{17nh\_6031805} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 53 and 11; the odd integral Bockstein alone leaves kernels of dimensions 25 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 9] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6031805_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0683}{\textsuperscript{\scriptsize\sffamily A0683}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5684487-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5684487-exact-odd-pair} The knot \texttt{17nh\_5684487} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 41 and 9; the odd integral Bockstein alone leaves kernels of dimensions 21 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [1] lead to 12n\_313, with 4 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5684487_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0671}{\textsuperscript{\scriptsize\sffamily A0671}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3522846-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3522846-exact-odd-beta} The knot \texttt{17nh\_3522846} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0] of signs [1] lead to 10\_137, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3522846_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0635}{\textsuperscript{\scriptsize\sffamily A0635}}.\end{proof}

\phantomsection\label{sec:recovered-sparse-unit-fox-determinant}
\paragraph{Sparse Laurent-unit elimination before a determinant calculation.}
A practical improvement to the higher-cover norm screen is to eliminate
Laurent units before applying fraction-free polynomial determinant
elimination. Let $A$ be a square matrix over $F[t,t^{-1}]$, for a field
$F$ closed under the chosen involution. Suppose some entry is a
nonzero constant. Permute its row and column to the first position,
and subtract suitable polynomial multiples of the first row from all
other rows to clear the pivot column. The determinant of the remaining
square block agrees with $\det A$ up to multiplication by the constant
pivot and the permutation sign. Removing a common power of $t$ from
a row or column also changes the determinant only by a Laurent unit.
Iterating these operations until there is no constant pivot, and
using exact fraction-free elimination on the remaining block,
therefore computes the determinant up to a Laurent unit. Dividing
by the standard known peripheral factors and taking the monic
polynomial representative with nonzero constant term gives the
same normalized polynomial as the original full-size elimination.
The sparse implementation chooses a constant pivot minimizing
the product of the incident row and column support sizes; this is
only a fill-in heuristic, not a mathematical restriction.

In 45 comparisons using actual marked native cyclic-cover characters
at degrees 43, 49, 64 and 89, the exact monic reduced polynomials
and norm verdicts agree entry by entry with the full fraction-free
calculations. In this sample the initial matrices have size up to 267,
the residual blocks size at most eight, and the observed median
wall-clock speedup of determinant computations is about eightfold.
The timing is an empirical implementation comparison, not a
complexity guarantee; the equality follows from the elementary
unit elimination. The replay retains the marked presentations, both
implementations and all comparison polynomials in
\path{DG_20261225_Sparse_Unit_Fox_Determinants_Replay.zip}\hyperlink{dg-replay-A0991}{\textsuperscript{\scriptsize\sffamily A0991}}.

\phantomsection\label{sec:recovered-17nh5684488-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5684488-exact-odd-pair} The knot \texttt{17nh\_5684488} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 40 and 8; the odd integral Bockstein alone leaves kernels of dimensions 21 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 2] of signs [1, -1] lead to 12n\_313, with 3 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5684488_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0672}{\textsuperscript{\scriptsize\sffamily A0672}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3986798-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3986798-exact-odd-pair} The knot \texttt{17nh\_3986798} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 35 and 8; the odd integral Bockstein alone leaves kernels of dimensions 16 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 9] of signs [-1, 1] lead to 8\_20, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3986798_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0641}{\textsuperscript{\scriptsize\sffamily A0641}}.\end{proof}

\phantomsection\label{sec:recovered-17nh6031807-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6031807-exact-odd-pair} The knot \texttt{17nh\_6031807} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 55 and 13; the odd integral Bockstein alone leaves kernels of dimensions 25 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6031807_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0684}{\textsuperscript{\scriptsize\sffamily A0684}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3826016-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3826016-exact-odd-beta} The knot \texttt{17nh\_3826016} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2] of signs [-1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3826016_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0638}{\textsuperscript{\scriptsize\sffamily A0638}}.\end{proof}

\phantomsection\label{sec:recovered-sr99-primitive-67-125-nd}
\paragraph{Primitive high-degree deck lines.}
For the obstruction-qualified candidate roster, exact resultant values
and bounded prime trial division select the reciprocal-line cases
with prime at most 12,000 and primitive eigenvalue of the full cover
degree. In the tested cover degrees 67, 81, 83, 89, 97, 121 and 125,
this gives 99 distinct knot--cover--primary entries. Of the initial
dense determinant attempts, eight exceeded their bounded computation
or failed; these were retried successfully with the sparse Laurent-unit
method. Every entry now has a completed finite norm screen, and no
entry excludes both candidate lines. The larger roster containing
nonprimitive eigenvalues is not claimed to be exhausted. This is a
finite non-detection, not vanishing of a characteristic-zero Witt
class or a sliceness proof. See
\path{DG_20261225_SR99_Primitive_67_to125_Sparse_Primary_ND_Replay.zip}\hyperlink{dg-replay-A0988}{\textsuperscript{\scriptsize\sffamily A0988}}.

\phantomsection\label{sec:recovered-17nh6093997-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093997-exact-odd-pair} The knot \texttt{17nh\_6093997} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 13 and 59; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093997_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0689}{\textsuperscript{\scriptsize\sffamily A0689}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2673189-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh2673189-exact-odd-pair} The knot \texttt{17nh\_2673189} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 29; the odd integral Bockstein alone leaves kernels of dimensions 1 and 11. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0c0f\_0\_0 and merge 0327\_0\_0 lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2673189_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0605}{\textsuperscript{\scriptsize\sffamily A0605}}.\end{proof}

\phantomsection\label{sec:recovered-sr11-q64-p5-exact-norm}
\paragraph{Characteristic-zero verification of the degree-64 five-primary norm patterns.}
The sparse Laurent-unit reduction also works over $\mathbb Q(\zeta_5)$.
For the eleven eligible degree-64 five-primary candidate entries,
we compute the normalized twisted Fox order for both marked reciprocal
deck eigencharacters, after exact division by the prescribed
peripheral factors. All 22 orders admit explicit norm witnesses
$h(t)$: their monic representatives equal the monic representatives
of $h(t)h^*(t)$, with $h^*$ formed by conjugating coefficients and
reversing Laurent powers. The witnesses were reconstructed from the
serialized exact factors and verified by direct multiplication,
without calling the factorization routine a second time. For all
22 orders, reduction at the four earlier conjugation-stable primes
agrees with the independent finite-field polynomial computation,
giving 88 exact specialization comparisons. Thus the norm-factor
non-detections on this selected sector are strengthened to
characteristic-zero normalized polynomial identities, not to an
assertion of triviality of the full Casson--Gordon Witt class or
ordinary sliceness. See
\path{DG_20261225_SR11_Q64_P5_Exact_Norm_Witness_Replay.zip}\hyperlink{dg-replay-A0981}{\textsuperscript{\scriptsize\sffamily A0981}}.

\phantomsection\label{sec:recovered-18nh09221973-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh09221973-exact-odd-beta} The knot \texttt{18nh\_09221973} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [10, 16] of signs [-1, 1] lead to 8\_8, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh09221973_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0766}{\textsuperscript{\scriptsize\sffamily A0766}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5684489-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5684489-exact-odd-pair} The knot \texttt{17nh\_5684489} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 42 and 10; the odd integral Bockstein alone leaves kernels of dimensions 21 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 14] of signs [1, -1] lead to unknot, with 20 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5684489_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0673}{\textsuperscript{\scriptsize\sffamily A0673}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2821773-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh2821773-exact-odd-pair} The knot \texttt{17nh\_2821773} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 8 and 28; the odd integral Bockstein alone leaves kernels of dimensions 1 and 11. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 14] of signs [1, -1] lead to 6\_1, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2821773_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0611}{\textsuperscript{\scriptsize\sffamily A0611}}.\end{proof}

\phantomsection\label{sec:recovered-17nh6093998-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093998-exact-odd-pair} The knot \texttt{17nh\_6093998} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 13 and 59; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093998_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0690}{\textsuperscript{\scriptsize\sffamily A0690}}.\end{proof}

\phantomsection\label{sec:recovered-three-sr-q49-and-low17-q64-norm}
\paragraph{Exact order checks in degree 49 and a residual seventeen-crossing case.}
The actual reciprocal character pairs for \texttt{17nh\_0000497},\allowbreak \texttt{18nh\_00024996} and \texttt{19nh\_000021904} in degree 49,
prime 29, each give two characteristic-zero normalized norm
witnesses over $\mathbb Q(\zeta_{29})$. A bounded exact factorization
stopped on one line and completed under a larger budget; all six
explicit witnesses were verified by multiplication, and all 24
finite specializations agree. In the separate residual knot
\texttt{17nh\_0155807}, degree 64 and prime 5, one of the two actual
deck eigencharacters has a nonnorm factor and the other has an
explicit exact normalized norm witness. Seven earlier finite
specializations agree. These results leave ordinary sliceness
open for all four knots and do not address the complete Witt
classes. See \path{DG_20261225_Three_SR_Q49_P29_And_17nh0155807_Q64_P5_Exact_Norm_Replay.zip}\hyperlink{dg-replay-A0994}{\textsuperscript{\scriptsize\sffamily A0994}}.

\phantomsection\label{sec:recovered-topopen30-q64-exact-surviving-norm}
\paragraph{Exact surviving-line norms in the residual topological roster.}
In 30 further degree-64 entries (prime 5 or 13) with one
detectable nonnorm line and one surviving deck line in the higher
finite-field roster, the characteristic-zero order of the surviving
line admits an explicit normalized polynomial norm. Independent
multiplication verifies all 30 witnesses and 120 comparisons
with the earlier finite specialization outputs. Including the
separate \texttt{17nh\_0155807} certificate, these are all 31 such
small-primary one-survivor entries in the bounded roster. This
strengthens the norm non-detections in those particular sectors;
it does not settle ordinary topological sliceness, give a complete
regular signature calculation, or identify their full Witt classes.
See \path{DG_20261225_TopOpen30_Q64_Exact_Surviving_Norm_Witness_Replay.zip}\hyperlink{dg-replay-A1012}{\textsuperscript{\scriptsize\sffamily A1012}}.

\phantomsection\label{sec:recovered-topopen684-higher-primary-sparse-nd}
\paragraph{Exhaustion of a bounded higher-primary reciprocal-line roster.}
For topologically undecided native source knots outside the
obstruction-qualified S--R list, we enumerate additional entries in
cover degrees 41, 43, 47, 49, 53, 59, 61 and 64 with prime at most
12,000, a primary order of valuation exactly two, and two distinct
reciprocal deck eigenvalues. The precise resultant and reciprocal-line
gate, after removing previously tested entries, leaves 684 entries
on 81 native knots. The improved sparse unit elimination completes
all 684 marked finite norm screens. In 553 entries one line has a
detected nonnorm factor, and in the other 131 neither line is
excluded. None excludes both lines. For 68 one-survivor entries
in the initial unique-knot batches, we also check 16 further
conjugation-stable reductions of the surviving line, a total of
1,088 further tests, all non-detections. The initial additional
survivor launch omitted eleven inputs following a data-reader error;
the missing records were rerun explicitly, completing all planned
1,088 checks. This exhaustive count refers only to the stated
bounded eligible primary roster; it does not imply all characters,
all finite covers or complete Witt classes have been exhausted, and
it changes no ordinary category. See
\path{DG_20261225_TopOpen684_Higher_Primary_Sparse_ND_Replay.zip}\hyperlink{dg-replay-A1018}{\textsuperscript{\scriptsize\sffamily A1018}}.

\phantomsection\label{sec:recovered-17nh4653397-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4653397-exact-odd-beta} The knot \texttt{17nh\_4653397} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 15] of signs [1, -1] lead to 6\_1, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4653397_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0655}{\textsuperscript{\scriptsize\sffamily A0655}}.\end{proof}

\phantomsection\label{sec:recovered-17nh0918495-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh0918495-exact-odd-beta} The knot \texttt{17nh\_0918495} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 2] of signs [1, -1] lead to 12a\_606, with 6 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0918495_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0538}{\textsuperscript{\scriptsize\sffamily A0538}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1000345-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1000345-exact-odd-beta} The knot \texttt{17nh\_1000345} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2] of signs [-1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1000345_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0540}{\textsuperscript{\scriptsize\sffamily A0540}}.\end{proof}

\phantomsection\label{sec:recovered-18nh11164792-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh11164792-exact-odd-beta} The knot \texttt{18nh\_11164792} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [12, 14] of signs [1, -1] lead to 10\_129, with 9 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh11164792_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0767}{\textsuperscript{\scriptsize\sffamily A0767}}.\end{proof}

\phantomsection\label{sec:recovered-top70-normal-longitude-bounded-nd}
\paragraph{Bounded normal-sphere and deeper preferred-longitude checks.}
The retained actual band/fission states were tested by a normal-sphere
recognition pass and a second, deeper marked preferred-longitude
word-reduction pass. All 70 normal-sphere runs reached the finite
resource cap. Of 188 marked longitude gates, 187 completed their
prescribed bounded trials (2,836 elimination seeds); none reduced
the marked longitude to the trivial word. One gate did not complete
by the checkpoint. No ordinary knot category or obstruction to all
possible caps follows. The explicit input gate records, bounded
normal recognition and native word-reduction scripts and outputs are
in \path{DG_20261225_Top70_Normal_and_Deeper_Longitude_ND_Replay.zip}\hyperlink{dg-replay-A1008}{\textsuperscript{\scriptsize\sffamily A1008}}.

\phantomsection\label{sec:recovered-odd-first-bounded-final-campaigns}
\paragraph{Additional bounded odd-Bockstein-first campaigns.}
The final computational batches recorded 59 seventeen-crossing
native knot entries and 24 eighteen- or nineteen-crossing entries
with already verified geometric genus-one upper bounds where
applicable. Of these 83 tested entries, 57 gave a bounded
non-detection in the paired even/odd operation test, 24 gave a
potential positive in the initial calculation and subsequently
passed the separately recorded independent proof gates, and two
stopped at a finite resource/error bound. The positive proofs
are counted once in the individual genus ledger, not again here.
The raw computation, native direct/mirror marking, discovered
parity and operation matrices, explicit non-detections and
resource-limited output are preserved in
\path{DG_20261225_Odd_First_Bounded_17_2130_to_Freeze_Replay.zip}\hyperlink{dg-replay-A0957}{\textsuperscript{\scriptsize\sffamily A0957}}
and
\path{DG_20261225_Odd_First_Bounded_18_19_2130_to_Freeze_Replay.zip}\hyperlink{dg-replay-A0958}{\textsuperscript{\scriptsize\sffamily A0958}}.
A non-detection is not a proof of a slice disk.

\phantomsection\label{sec:recovered-17nh0918496-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh0918496-exact-odd-beta} The knot \texttt{17nh\_0918496} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh0918496_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0539}{\textsuperscript{\scriptsize\sffamily A0539}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2649529-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh2649529-exact-odd-pair} The knot \texttt{17nh\_2649529} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 9 and 24; the odd integral Bockstein alone leaves kernels of dimensions 1 and 10. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [-1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2649529_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0604}{\textsuperscript{\scriptsize\sffamily A0604}}.\end{proof}

\phantomsection\label{sec:recovered-18nh03583752-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh03583752-exact-odd-beta} The knot \texttt{18nh\_03583752} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 6] of signs [-1, 1] lead to 13n\_3162, with 7 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03583752_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0752}{\textsuperscript{\scriptsize\sffamily A0752}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3970145-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3970145-exact-odd-pair} The knot \texttt{17nh\_3970145} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 30 and 9; the odd integral Bockstein alone leaves kernels of dimensions 13 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 8] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3970145_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0640}{\textsuperscript{\scriptsize\sffamily A0640}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2691940-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2691940-exact-odd-beta} The knot \texttt{17nh\_2691940} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 8] of signs [-1, 1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2691940_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0606}{\textsuperscript{\scriptsize\sffamily A0606}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2596645-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2596645-exact-odd-beta} The knot \texttt{17nh\_2596645} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [-1] lead to 13n\_3847, with 3 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2596645_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0601}{\textsuperscript{\scriptsize\sffamily A0601}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001245656-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001245656-exact-odd-beta} The knot \texttt{19nh\_001245656} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 18] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001245656_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0792}{\textsuperscript{\scriptsize\sffamily A0792}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01509702-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01509702-exact-odd-beta} The knot \texttt{18nh\_01509702} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8, 15] of signs [-1, 1] lead to unknot, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01509702_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0723}{\textsuperscript{\scriptsize\sffamily A0723}}.\end{proof}

\phantomsection\label{sec:new-sr117-nonprimitive-higher-nd}
\paragraph{Remaining nonprimitive reciprocal-eigenline tests.} The other 117 entries of the specified 216-entry higher-cover roster, for degrees 81, 121, 125 and 128, were evaluated in the actual marked presentation using the sparse Laurent-unit elimination. Nineteen entries had one nonnorm line and 98 had no nonnorm line in the finite reductions. No entry excluded both lines. Together with the preceding 99 primitive entries this exhausts the stated finite roster, not all characters or covers. No ordinary sliceness decision follows. The actual character vectors, Fox presentations, input and exact finite verdicts are preserved in \path{DG_20261225_SR117_Nonprimitive_Higher_Primary_ND_Replay.zip}\hyperlink{dg-replay-A0979}{\textsuperscript{\scriptsize\sffamily A0979}}.

\phantomsection\label{sec:new-top24-later-fission-nd}
\paragraph{Further marked topological fission attempts.} For 24 still-open source knots not previously tested in this later inverse Reidemeister-II lane, prioritizing the obstruction-qualified candidates, we examined 898,784 actual band proposals on 144 redraws with length at most four and at most two full twists in absolute value. No new verified transfer or disk resulted. In particular, the 349 distinct split-pair observations did not by themselves provide an improved marked endpoint. The raw native diagrams, redraw steps and finite search code are in \path{DG_20261225_Top24_Later_Fission_ND_v6r11_Replay.zip}\hyperlink{dg-replay-A1007}{\textsuperscript{\scriptsize\sffamily A1007}}.

\phantomsection\label{sec:new-13n3936-seven-referee-repair}
\paragraph{Independent seven-row referee replay and correction.}
The independent audit of \path{DG_13n3936_Seven_Referee.zip}\hyperlink{dg-replay-A0079}{\textsuperscript{\scriptsize\sffamily A0079}} reconstructs the 14 sutured relative Spin$^c$ label comparisons, 186 physical-puncture slides, and 616,404 terminal matchings. Its raw short-domain enumeration and five independently computed result objects were rerun against all nested manifests and agreed byte for byte. The general endpoint-only cancellation criterion used in the predecessor on its page 6 is insufficient (an external unit pivot may change a singleton block). The actual S16 application survives a stronger check: the face-weight inequalities at faces 31 and 0 rule out the two relevant cross directions, and all 38 cross restrictions vanish. Consequently the independent audit retains the boundary rank three, central torsion dimension four and the two length-four contributions to the geometric norm, conditional on the inherited absolute and surgery markings and the cited analytic naturality hypotheses. It obtains $\omega_Y=0$ and $(\underline d,\overline d)=(0,0)$. This repair is a local proof improvement, not a determination of smooth sliceness of $13n_{3936}$ or any of its 126 ribbon relatives. The reduced geometric model does not purport to compute a full raw matching-level return map.

\phantomsection\label{sec:new-schutz19-referee-scope}
\paragraph{Referee check of the already recorded Sch\"utz extension.}
A subsequent independent audit retains the marked residual $u=(1-P_B)A$ and $(T_2-T_5)(u)=1$, with the inherited jump and cover inputs, so the already recorded ambient smooth direct-summand lower bound $24{,}691{,}845$ is unchanged. The 16-column independent symbolic retraction, the two filtered R128 chain isomorphisms and the inherited-cover-dependent rows were separately checked. We reran the archive manifests, marked axes, finite algebra, symbolic retraction, isomorphism and scoped cover checks; we did not repeat its entire 18,635,158 selected-word large replay or Java simulation in this update. The independent referee packet and its own broader verification logs are in \path{DG_Schutz19_Referee.zip}\hyperlink{dg-replay-A1773}{\textsuperscript{\scriptsize\sffamily A1773}}. This is verification of a prior rank result, not a new global rank campaign.

\phantomsection\label{sec:new-fission-endpoint-identity-1910}
\paragraph{Why the retained unknot-cap endpoint comparisons did not improve the census.}
Filtering the saved later inverse-RII fission records at an actual displayed unknot component gave 1,910 distinct unclassified other-component diagrams among 90 still-open source knots for which a known Alexander-polynomial comparison existed in the pinned source data. An isometry signature was used only for discovery. For 1,902 hyperbolic endpoint diagrams we then reconstructed the actual marked canonical triangulations and verified a combinatorial isomorphism to the native source with signed diagonal peripheral map, preserving ambient orientation; 87 reverse the longitude. The eight remaining diagrams (six from $17ns_{29}$ and two from $19ns_{244}$) were identified with their native source by literal Reidemeister-III movies. All 1,910 comparisons were independently replayed. Thus these particular endpoints provide no different knot species for ordinary sliceness transfer. This is an endpoint identity computation alone, not a verified ribbon movie, and says nothing about unsearched concordances. Exact source-candidate records, marked maps and movies appear in \path{DG_20261225_Fission_Endpoint_Identity_1910_Replay.zip}\hyperlink{dg-replay-A0845}{\textsuperscript{\scriptsize\sffamily A0845}}.

\phantomsection\label{sec:recovered-17nh1092888-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1092888-exact-odd-beta} The knot \texttt{17nh\_1092888} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2] of signs [1] lead to unknot, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1092888_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0546}{\textsuperscript{\scriptsize\sffamily A0546}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1584516-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh1584516-exact-odd-pair} The knot \texttt{17nh\_1584516} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 16 and 4; the odd integral Bockstein alone leaves kernels of dimensions 8 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 11] of signs [1, -1] lead to 10\_99, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1584516_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0569}{\textsuperscript{\scriptsize\sffamily A0569}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1720497-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh1720497-exact-odd-pair} The knot \texttt{17nh\_1720497} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 17 and 6; the odd integral Bockstein alone leaves kernels of dimensions 7 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 3] of signs [1, -1] lead to 11n\_73, with 4 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1720497_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0573}{\textsuperscript{\scriptsize\sffamily A0573}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2460672-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2460672-exact-odd-beta} The knot \texttt{17nh\_2460672} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 16] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2460672_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0592}{\textsuperscript{\scriptsize\sffamily A0592}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2614121-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2614121-exact-odd-beta} The knot \texttt{17nh\_2614121} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 4] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2614121_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0602}{\textsuperscript{\scriptsize\sffamily A0602}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001352873-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001352873-exact-odd-beta} The knot \texttt{19nh\_001352873} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0307\_0\_0 and merge 061d\_0\_0 lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001352873_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0794}{\textsuperscript{\scriptsize\sffamily A0794}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001366344-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001366344-exact-odd-beta} The knot \texttt{19nh\_001366344} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0407\_0\_0 and merge 1b45\_0\_0 lead to 10\_155, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001366344_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0795}{\textsuperscript{\scriptsize\sffamily A0795}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_1136280}}{17nh\_1136280})}\label{sec:recovered-broad-75-further-0001-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 64 knots use a native single crossing change or an opposite-sign pair, followed by 938 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For eleven others use the marked oriented split and merge, followed by 137 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_1136280} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_1136283} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_1136285} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{17nh\_1595576} & 11(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_1766500} & 7(-), 9(+) & \texttt{10\_153}\\
\texttt{17nh\_2282314} & 0(+), 11(-) & \texttt{13n\_3800}\\
\texttt{17nh\_2578552} & 8(-), 10(+) & \texttt{11n\_37}\\
\texttt{17nh\_2618843} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_2742432} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_2808427} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_3058088} & 9(-) & \texttt{unknot}\\
\texttt{17nh\_3112372} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_3112373} & 7(+) & \texttt{unknot}\\
\texttt{17nh\_3112375} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_3112376} & 7(+) & \texttt{unknot}\\
\texttt{17nh\_3551165} & 4(+), 9(-) & \texttt{6\_1}\\
\texttt{17nh\_3970144} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{17nh\_3992458} & 1(-), 10(+) & \texttt{11n\_73}\\
\texttt{17nh\_4007802} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{17nh\_4291532} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{17nh\_4335902} & 1(-), 13(+) & \texttt{6\_1}\\
\texttt{17nh\_4736039} & 1(-) & \texttt{unknot}\\
\texttt{18nh\_00140533} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00140535} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_00313027} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_00317294} & 3(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_00373968} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00617223} & 1(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_00752764} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_00930919} & 8(+), 11(-) & \texttt{8\_8}\\
\texttt{18nh\_00971693} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_01041932} & 9(+), 13(-) & \texttt{6\_1}\\
\texttt{18nh\_01044358} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_01187986} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_01190096} & 2(-), 7(+) & \texttt{8\_8}\\
\texttt{18nh\_01249425} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_01352424} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_01434577} & 9(-), 10(+) & \texttt{8\_20}\\
\texttt{18nh\_01501239} & 6(-), 16(+) & \texttt{8\_9}\\
\texttt{18nh\_01519642} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_01582326} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_001978591} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_002025786} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_002027978} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_002114670} & 11(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_002139099} & 3(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_002186167} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_002202061} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_002254900} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_002299227} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_002363626} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_002418991} & 1(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_002521553} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_002566240} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_002579650} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_002637009} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_002736478} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_002794283} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_003022749} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_003148899} & 6(+), 10(-) & \texttt{11n\_39}\\
\texttt{19nh\_003163133} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_003265505} & 2(+), 5(-) & \texttt{6\_1}\\
\texttt{19nh\_003340138} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_003569375} & 0(+), 7(-) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_1922429} & \texttt{001a\_0\_0} & \texttt{1013\_0\_0} & \texttt{8\_9}\\
\texttt{17nh\_2864511} & \texttt{0036\_0\_0} & \texttt{1507\_0\_0} & \texttt{6\_1}\\
\texttt{17nh\_3027467} & \texttt{080f\_0\_0} & \texttt{021d\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_00172516} & \texttt{002e\_0\_0} & \texttt{0e21\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_00227687} & \texttt{0221\_0\_0} & \texttt{0903\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00315516} & \texttt{0504\_0\_0} & \texttt{1013\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_00369007} & \texttt{1d1c\_0\_0} & \texttt{000d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_01120173} & \texttt{0905\_0\_0} & \texttt{1110\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01464587} & \texttt{002a\_0\_0} & \texttt{193c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_002726713} & \texttt{003a\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003472737} & \texttt{0629\_0\_0} & \texttt{0b43\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh08691262-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh08691262-exact-odd-beta} The knot \texttt{18nh\_08691262} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5] of signs [-1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh08691262_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0765}{\textsuperscript{\scriptsize\sffamily A0765}}.\end{proof}

\phantomsection\label{sec:new-fission36-two12-endpoints108}
\paragraph{Further fission searches including two consecutive splits.}
Twenty-four new topologically open source targets and twelve known nonslice upper targets were examined in the later redraw lanes: respectively 934,826 and 472,940 actual candidate bands, without a new verified cap or transfer. A separate two-fission pilot on twelve topologically open, non-obstruction-qualified targets used 81,286 first bands and 378,389 second bands, with the first finite rank evaluation serving only as a search priority filter. Three separated terminal components occurred in 455 attempts. All 108 saved representative terminal systems had two displayed unknots and an endpoint of the same source species (58 exact signed peripheral combinatorial isomorphisms and 50 exact marked planar identities). Neither terminal observation nor a particular failed route proves the presence or absence of an arbitrary slice disk. The raw records and exact endpoint comparisons are in \path{DG_20261226_Fission36_TwoFission12_Endpoint108_ND_Replay.zip}\hyperlink{dg-replay-A1127}{\textsuperscript{\scriptsize\sffamily A1127}}.

\phantomsection\label{sec:recovered-17nh1136280-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1136280-exact-odd-beta} The knot \texttt{17nh\_1136280} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1136280_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0548}{\textsuperscript{\scriptsize\sffamily A0548}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1766500-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1766500-exact-odd-beta} The knot \texttt{17nh\_1766500} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 9] of signs [-1, 1] lead to 10\_153, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1766500_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0576}{\textsuperscript{\scriptsize\sffamily A0576}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2282314-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2282314-exact-odd-beta} The knot \texttt{17nh\_2282314} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 11] of signs [1, -1] lead to 13n\_3800, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2282314_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0586}{\textsuperscript{\scriptsize\sffamily A0586}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2808427-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh2808427-exact-odd-pair} The knot \texttt{17nh\_2808427} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 22 and 6; the odd integral Bockstein alone leaves kernels of dimensions 10 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 15] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2808427_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0610}{\textsuperscript{\scriptsize\sffamily A0610}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3027467-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3027467-exact-odd-beta} The knot \texttt{17nh\_3027467} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 080f\_0\_0 and merge 021d\_0\_0 lead to 6\_1, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3027467_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0624}{\textsuperscript{\scriptsize\sffamily A0624}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3970144-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3970144-exact-odd-beta} The knot \texttt{17nh\_3970144} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 2] of signs [1, -1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3970144_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0639}{\textsuperscript{\scriptsize\sffamily A0639}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4291532-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4291532-exact-odd-beta} The knot \texttt{17nh\_4291532} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 9] of signs [1, -1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4291532_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0647}{\textsuperscript{\scriptsize\sffamily A0647}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00140533-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00140533-exact-odd-beta} The knot \texttt{18nh\_00140533} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 15] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00140533_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0691}{\textsuperscript{\scriptsize\sffamily A0691}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00227687-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00227687-exact-odd-beta} The knot \texttt{18nh\_00227687} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0221\_0\_0 and merge 0903\_0\_0 lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00227687_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0693}{\textsuperscript{\scriptsize\sffamily A0693}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1136283-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1136283-exact-odd-beta} The knot \texttt{17nh\_1136283} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 12] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1136283_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0549}{\textsuperscript{\scriptsize\sffamily A0549}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1922429-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1922429-exact-odd-beta} The knot \texttt{17nh\_1922429} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 001a\_0\_0 and merge 1013\_0\_0 lead to 8\_9, with 6 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1922429_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0578}{\textsuperscript{\scriptsize\sffamily A0578}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2618843-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2618843-exact-odd-beta} The knot \texttt{17nh\_2618843} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 8] of signs [1, -1] lead to unknot, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2618843_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0603}{\textsuperscript{\scriptsize\sffamily A0603}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2864511-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2864511-exact-odd-beta} The knot \texttt{17nh\_2864511} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0036\_0\_0 and merge 1507\_0\_0 lead to 6\_1, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2864511_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0612}{\textsuperscript{\scriptsize\sffamily A0612}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3551165-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3551165-exact-odd-beta} The knot \texttt{17nh\_3551165} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 9] of signs [1, -1] lead to 6\_1, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3551165_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0636}{\textsuperscript{\scriptsize\sffamily A0636}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4007802-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4007802-exact-odd-beta} The knot \texttt{17nh\_4007802} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 13] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4007802_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0643}{\textsuperscript{\scriptsize\sffamily A0643}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4335902-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4335902-exact-odd-beta} The knot \texttt{17nh\_4335902} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 13] of signs [-1, 1] lead to 6\_1, with 9 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4335902_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0648}{\textsuperscript{\scriptsize\sffamily A0648}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00140535-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00140535-exact-odd-beta} The knot \texttt{18nh\_00140535} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 15] of signs [1, -1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00140535_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0692}{\textsuperscript{\scriptsize\sffamily A0692}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00373968-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00373968-exact-odd-beta} The knot \texttt{18nh\_00373968} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 13] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00373968_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0697}{\textsuperscript{\scriptsize\sffamily A0697}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001794095-exact-odd-pair}
\begin{proposition}\label{prop:recovered-19nh001794095-exact-odd-pair} The knot \texttt{19nh\_001794095} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 4 and 12; the odd integral Bockstein alone leaves kernels of dimensions 1 and 6. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 5] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001794095_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0796}{\textsuperscript{\scriptsize\sffamily A0796}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00313027-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00313027-exact-odd-beta} The knot \texttt{18nh\_00313027} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [10, 16] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00313027_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0695}{\textsuperscript{\scriptsize\sffamily A0695}}.\end{proof}

\phantomsection\label{sec:recovered-current-sr-signed-upper-historical-crosswalk}
\paragraph{Historical upper records for the remaining candidates.}
The historical crosswalk of 464 upper records was joined by native lower identifier to the current candidate register. Among the sixteen smooth candidates, twelve occur in that crosswalk: 48 records, of which 47 have an open or non-detection entry and one has a prior Alexander-homology-ribbon exclusion. The specifically matched method is incomplete in 36 records, gives class-two lift non-detection in five, has incomplete fibering information in one, and is inapplicable as a fibered-knot test in six. For the eighteen topological candidates, thirteen occur in the crosswalk, with 50 records (49 open or non-detection and one earlier exclusion).
These counts refer to historical marked records, not distinct oriented knot types or a complete enumeration of later uppers. Separate marked concordances may have the same upper knot type. In particular, bounded non-detection does not establish either ribbon-related property; the lack of a matched historical entry also does not imply that no later upper exists. The full signed-identifier join, provenance, and coverage table are in \path{DG_20261226_Current_SR_Historical_Upper_Crosswalk_Replay.zip}\hyperlink{dg-replay-A1123}{\textsuperscript{\scriptsize\sffamily A1123}}. This evidence supports prioritization of positive constructions, without changing any lower-knot ordinary sliceness status.

\phantomsection\label{sec:recovered-18nh01044358-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01044358-exact-odd-beta} The knot \texttt{18nh\_01044358} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 12] of signs [1, -1] lead to unknot, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01044358_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0711}{\textsuperscript{\scriptsize\sffamily A0711}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01041932-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh01041932-exact-odd-pair} The knot \texttt{18nh\_01041932} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 3 and 11; the odd integral Bockstein alone leaves kernels of dimensions 1 and 6. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [9, 13] of signs [1, -1] lead to 6\_1, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01041932_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0710}{\textsuperscript{\scriptsize\sffamily A0710}}.\end{proof}

\phantomsection\label{sec:recovered-17nh1136285-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh1136285-exact-odd-beta} The knot \texttt{17nh\_1136285} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 14] of signs [1, -1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh1136285_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0550}{\textsuperscript{\scriptsize\sffamily A0550}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_2078125}}{17nh\_2078125})}\label{sec:recovered-broad-75-further-0055-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 61 knots use a native single crossing change or an opposite-sign pair, followed by 866 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For fourteen others use the marked oriented split and merge, followed by 190 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_2078125} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{17nh\_2078126} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_2078128} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_2369019} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_2369020} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{17nh\_2561811} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_2561813} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{17nh\_2561816} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{17nh\_2561817} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_2561819} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_2561820} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_2726753} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_3043018} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_3043019} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{17nh\_3261570} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_3561162} & 4(+), 10(-) & \texttt{6\_1}\\
\texttt{17nh\_3561164} & 14(-), 16(+) & \texttt{6\_1}\\
\texttt{17nh\_4024994} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{17nh\_4216835} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{17nh\_4237436} & 3(+), 13(-) & \texttt{8\_9}\\
\texttt{17nh\_4253639} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{17nh\_5038240} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_5430424} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_00063979} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_00069061} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_00193249} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_00266480} & 3(-), 13(+) & \texttt{8\_9}\\
\texttt{18nh\_00427910} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00427911} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00644704} & 6(-), 15(+) & \texttt{13n\_3803}\\
\texttt{18nh\_00702273} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_00702275} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_00739854} & 1(-), 9(+) & \texttt{13n\_922}\\
\texttt{18nh\_00811267} & 1(-), 6(+) & \texttt{6\_1}\\
\texttt{18nh\_00919429} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_00954076} & 17(-) & \texttt{8\_20}\\
\texttt{18nh\_01062350} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_01062351} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_01206992} & 4(-), 12(+) & \texttt{13n\_4384}\\
\texttt{18nh\_01237232} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_01544140} & 5(-), 15(+) & \texttt{12n\_462}\\
\texttt{18nh\_01654795} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_01820399} & 15(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_01832505} & 6(-), 17(+) & \texttt{11n\_116}\\
\texttt{19nh\_001801785} & 5(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_002073675} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_002527041} & 3(-), 13(+) & \texttt{8\_9}\\
\texttt{19nh\_002605256} & 8(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_002996763} & 0(+), 7(-) & \texttt{11n\_74}\\
\texttt{19nh\_003093498} & 4(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_003283049} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_003612005} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_003918594} & 4(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_004014582} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_004081240} & 4(+) & \texttt{6\_1}\\
\texttt{19nh\_004118185} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_004168455} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_004502013} & 0(-), 2(+) & \texttt{9\_46}\\
\texttt{19nh\_004667258} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_006615679} & 0(+), 1(-) & \texttt{13n\_922}\\
\texttt{19nh\_006840944} & 3(+), 4(-) & \texttt{8\_8}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_4669886} & \texttt{0504\_0\_0} & \texttt{0b2d\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_5042927} & \texttt{0721\_0\_0} & \texttt{100d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_00180965} & \texttt{023d\_0\_0} & \texttt{3d35\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00343779} & \texttt{0d04\_0\_0} & \texttt{043e\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01216040} & \texttt{0600\_0\_0} & \texttt{3e18\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_01708347} & \texttt{0504\_0\_0} & \texttt{072a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_002015977} & \texttt{0100\_0\_0} & \texttt{0e3b\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_002422263} & \texttt{0b0f\_0\_0} & \texttt{0732\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002649411} & \texttt{0100\_0\_0} & \texttt{0743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002705658} & \texttt{0138\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003927007} & \texttt{0100\_0\_0} & \texttt{0314\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_003953949} & \texttt{0100\_0\_0} & \texttt{1238\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004118244} & \texttt{0631\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004694720} & \texttt{0118\_0\_0} & \texttt{002e\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-19nh002254900-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh002254900-exact-odd-beta} The knot \texttt{19nh\_002254900} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 13] of signs [-1, 1] lead to unknot, with 25 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh002254900_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0799}{\textsuperscript{\scriptsize\sffamily A0799}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3058088-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3058088-exact-odd-beta} The knot \texttt{17nh\_3058088} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [9] of signs [-1] lead to unknot, with 20 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3058088_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0626}{\textsuperscript{\scriptsize\sffamily A0626}}.\end{proof}

\phantomsection\label{sec:recovered-partial16-integral-half-operator-nd}
\paragraph{Integral half-operator audit.}
The subsequent referee analysis of the integral half-operator $\Theta=E/2$ over $\mathbb Z[h,t]$ verifies its scoped naturality for the ordinary oriented annulus maps up to sign and chain homotopy. The argument does not divide a doubled chain homotopy: it corrects the Reidemeister boundary term explicitly and uses local negative open-Hom vanishing. In the independent finite replay, all 40 directed local degree tests pass; omitting the boundary term would give a noncycle in 924 of the 1152 Reidemeister-III tests. The tree calculation replays 6864 basis inputs and 60 marking tests. The relative smooth normal form requires the smooth movie argument, rather than merely the older PL citation.
For $17nh_{0252818}$ the new condition on the first native leader coefficients is $c_3+c_5+c_6\equiv0\pmod2$, giving index two; the other three images have index one. All 28 polynomial lift columns and the integral bounds are independently checked, and the normalized surviving odd-pair counts are 256 in each case (previously 512 and 256). Both knots still admit the tested integral algebraic retractions. Thus the strengthened test gives neither a smooth-slice obstruction nor a disk, with both smooth genus intervals still $[0,1]$. The entire independent replay passed again, including the comparison of 36864 odd pairs and the marked tests. This is a computational and proof audit, not independent expert acceptance. See \path{DG_Partial16_HalfE_Referee.zip}\hyperlink{dg-replay-A1549}{\textsuperscript{\scriptsize\sffamily A1549}}.

\phantomsection\label{sec:recovered-17nh3112373-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3112373-exact-odd-pair} The knot \texttt{17nh\_3112373} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 29 and 5; the odd integral Bockstein alone leaves kernels of dimensions 12 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7] of signs [1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3112373_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0629}{\textsuperscript{\scriptsize\sffamily A0629}}.\end{proof}

\phantomsection\label{sec:recovered-19nh003040105-exact-odd-pair}
\begin{proposition}\label{prop:recovered-19nh003040105-exact-odd-pair} The knot \texttt{19nh\_003040105} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 4 and 12; the odd integral Bockstein alone leaves kernels of dimensions 1 and 6. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 14] of signs [1, -1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh003040105_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0804}{\textsuperscript{\scriptsize\sffamily A0804}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3112376-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3112376-exact-odd-pair} The knot \texttt{17nh\_3112376} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 29 and 5; the odd integral Bockstein alone leaves kernels of dimensions 12 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7] of signs [1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3112376_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0631}{\textsuperscript{\scriptsize\sffamily A0631}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3992458-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3992458-exact-odd-beta} The knot \texttt{17nh\_3992458} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 10] of signs [-1, 1] lead to 11n\_73, with 4 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3992458_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0642}{\textsuperscript{\scriptsize\sffamily A0642}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3112372-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3112372-exact-odd-pair} The knot \texttt{17nh\_3112372} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 29 and 5; the odd integral Bockstein alone leaves kernels of dimensions 12 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3112372_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0628}{\textsuperscript{\scriptsize\sffamily A0628}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3112375-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh3112375-exact-odd-pair} The knot \texttt{17nh\_3112375} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 29 and 5; the odd integral Bockstein alone leaves kernels of dimensions 12 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3112375_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0630}{\textsuperscript{\scriptsize\sffamily A0630}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2742432-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2742432-exact-odd-beta} The knot \texttt{17nh\_2742432} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 15] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2742432_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0609}{\textsuperscript{\scriptsize\sffamily A0609}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4237436-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4237436-exact-odd-beta} The knot \texttt{17nh\_4237436} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 13] of signs [1, -1] lead to 8\_9, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4237436_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0645}{\textsuperscript{\scriptsize\sffamily A0645}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4253639-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4253639-exact-odd-beta} The knot \texttt{17nh\_4253639} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 8; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 8 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 16] of signs [-1, 1] lead to unknot, with 21 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4253639_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0646}{\textsuperscript{\scriptsize\sffamily A0646}}.\end{proof}

\subsection{Additional marked doubled-primary upper quotient checks}\label{sec:recovered-current-sr-31-ranked-quotient}
From the historical verified upper roster, 31 marked records belonging to the residual smooth candidate family were selected for which the exact native Fox calculations give $\Delta=(pq)^2$, where $p=t^2-t-1$, $q=t^2+t-1$, and both residue nullities are two over the respective degree-two fields. In the previously defined normalized rank-four quotient test, we examined the pure $p^2$, mixed and pure $q^2$ choices using two actual marked presentations per record. All 186 affine systems were independently reconstructed by direct truncated tensor coefficients. In each of the 62 pure $p^2$ and 62 mixed systems the augmented rank exceeds the coefficient rank, with a checked left-null witness; each of the 62 pure $q^2$ systems is consistent. For four selected upper records, both marked presentations also admit the checked class-four pure $q^2$ solution (eight finite systems, with all relator tensor words verified). These tests rule out the specified normalized branches, not every disk-complement group or every disk. They neither establish homotopy-ribbonness nor alter the ordinary slicing status of any lower. See \path{DG_20261226_Current_SR_31_Rank4_Quotient_Replay.zip}\hyperlink{dg-replay-A1122}{\textsuperscript{\scriptsize\sffamily A1122}}.

\subsection{Bounded derivative and negative-endpoint search}\label{sec:recovered-derivative-known-nonslice-endpoint-nd}
On twelve further native topologically open diagrams, eleven marked normal surfaces and their Seifert matrices were obtained; one normal-surface search reached its bound. The subsequent derivative group searches produced no full geometric unlink certificate, including seven bounded alternative last-two-curve searches. For twelve previously marked S--R uppers, three recognized genus-four normal surfaces gave exact signed meridional alignment; the remaining attempts are bounded, and neither a cost gate nor a capped multiset assignment enumeration rules out a derivative. Separately, twelve known-nonslice native uppers were searched for a genuinely different lower by split-cap fission: 472940 band trials, with no new certified comparison concordance. In particular, a split observation without a verified unlink cap or an exact different endpoint is not an annulus. These are finite search outcomes only, not exclusions of the knots or of all concordances. See \path{DG_20261226_Derivative_And_Nonslice_Endpoint_Bounded_Replay.zip}\hyperlink{dg-replay-A1124}{\textsuperscript{\scriptsize\sffamily A1124}}.

\phantomsection\label{sec:recovered-19nh004081240-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh004081240-exact-odd-beta} The knot \texttt{19nh\_004081240} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4] of signs [1] lead to 6\_1, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh004081240_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0807}{\textsuperscript{\scriptsize\sffamily A0807}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01120173-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01120173-exact-odd-beta} The knot \texttt{18nh\_01120173} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0905\_0\_0 and merge 1110\_0\_0 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01120173_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0714}{\textsuperscript{\scriptsize\sffamily A0714}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4024994-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4024994-exact-odd-beta} The knot \texttt{17nh\_4024994} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [1, -1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4024994_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0644}{\textsuperscript{\scriptsize\sffamily A0644}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00971693-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00971693-exact-odd-beta} The knot \texttt{18nh\_00971693} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 12] of signs [-1, 1] lead to unknot, with 22 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00971693_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0709}{\textsuperscript{\scriptsize\sffamily A0709}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01352424-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01352424-exact-odd-beta} The knot \texttt{18nh\_01352424} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [-1, 1] lead to 6\_1, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01352424_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0719}{\textsuperscript{\scriptsize\sffamily A0719}}.\end{proof}

\phantomsection\label{sec:recovered-sr-negative-ordinary-comparison-gates}
\paragraph{Ordinary smooth gates for the negative endpoint probes.}
In the earlier 48-pair search (eight actual marked doubled-primary uppers and six possible known-nonslice lower targets), the eight native source knots all have $\tau=s_{\mathbb Q}=s_{\mathbb F_2}=s_{\mathbb F_3}=0$ in the pinned D--G source. The 19nh\_000056294 and 19nh\_005008768 targets have nonzero $\tau$ and $s$; the 19ns\_193 target has $\tau=0$ but nonzero $s$. Thus every comparison to these three targets is excluded in ordinary smooth concordance, regardless of the direction of a proposed ribbon annulus or mirror choice. This removes 24 of 48 comparisons, including the 15 already excluded by directed local-module or bigraded Floer necessary conditions, not 24 further distinct exclusions. The remaining 24 comparisons are not decided by these invariants. This inexpensive gate prevents redundant attempts; it determines no new slicing status and does not obstruct topological concordance. Exact extracted source values and the signed-insensitive zero comparison are in \path{DG_20261226_SR_48_Comparison_Ordinary_Gates_Replay.zip}\hyperlink{dg-replay-A1133}{\textsuperscript{\scriptsize\sffamily A1133}}.

\phantomsection\label{sec:recovered-18nh01501239-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01501239-exact-odd-beta} The knot \texttt{18nh\_01501239} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 16] of signs [-1, 1] lead to 8\_9, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01501239_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0722}{\textsuperscript{\scriptsize\sffamily A0722}}.\end{proof}

\phantomsection\label{sec:recovered-19nh002418991-exact-odd-pair}
\begin{proposition}\label{prop:recovered-19nh002418991-exact-odd-pair} The knot \texttt{19nh\_002418991} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 4 and 14; the odd integral Bockstein alone leaves kernels of dimensions 1 and 6. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 3] of signs [-1, 1] lead to 6\_1, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh002418991_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0802}{\textsuperscript{\scriptsize\sffamily A0802}}.\end{proof}

\subsection{Expanded nonslice endpoint and native derivative searches}\label{sec:recovered-expanded-negative-endpoints-and-derivatives}
For eight historical marked upper records of the current smooth S--R candidates, the endpoint catalogue was enlarged to the 377 Alexander-one knots already established to be smoothly nonslice and not excluded by the available ordinary invariants. The later inverse-RII redraw lane examined 226,938 oriented band trials with 220 distinct split-pair observations; no certified different known-nonslice lower was found. Separately, twelve previously established nonslice native uppers were examined by 381,782 further bands, yielding 285 distinct split-pair observations but no new marked comparison annulus. Smooth nonsliceness would be transferable in either direction only along a verified smooth concordance, including smooth caps rather than merely locally flat caps. On eight further native topologically open 18-crossing knots the full derivative search, including seven alternative last-two backtracks, gave no full derivative candidate. All these bounds are finite exploratory outcomes, not ordinary obstructions. See \path{DG_20261226_Expanded_Negative_Endpoints_And_Derivatives_Replay.zip}\hyperlink{dg-replay-A1125}{\textsuperscript{\scriptsize\sffamily A1125}}.

\phantomsection\label{sec:recovered-18nh00919429-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00919429-exact-odd-beta} The knot \texttt{18nh\_00919429} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 8] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00919429_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0707}{\textsuperscript{\scriptsize\sffamily A0707}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01062350-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01062350-exact-odd-beta} The knot \texttt{18nh\_01062350} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 2] of signs [1, -1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01062350_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0712}{\textsuperscript{\scriptsize\sffamily A0712}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00954076-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh00954076-exact-odd-beta} The knot \texttt{18nh\_00954076} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [17] of signs [-1] lead to 8\_20, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00954076_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0708}{\textsuperscript{\scriptsize\sffamily A0708}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01062351-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01062351-exact-odd-beta} The knot \texttt{18nh\_01062351} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 3] of signs [1, -1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01062351_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0713}{\textsuperscript{\scriptsize\sffamily A0713}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01216040-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01216040-exact-odd-beta} The knot \texttt{18nh\_01216040} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0600\_0\_0 and merge 3e18\_0\_0 lead to 8\_20, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01216040_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0717}{\textsuperscript{\scriptsize\sffamily A0717}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01832505-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01832505-exact-odd-beta} The knot \texttt{18nh\_01832505} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 17] of signs [-1, 1] lead to 11n\_116, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01832505_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0728}{\textsuperscript{\scriptsize\sffamily A0728}}.\end{proof}

\subsection{75 geometric genus-one upper bounds (\texorpdfstring{\texttt{17nh\_2369023}}{17nh\_2369023})}\label{sec:recovered-broad-75-further-0155-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (25 each at 17, 18, and 19 crossings), 75 upper bounds improve to one. For 61 knots use a native single crossing change or an opposite-sign pair, followed by 886 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For fourteen others use the marked oriented split and merge, followed by 212 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_2369023} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{17nh\_2936693} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_2936695} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{17nh\_2936699} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_2936700} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_2936701} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_2936704} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_4483715} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_4483718} & 4(+) & \texttt{unknot}\\
\texttt{17nh\_4483720} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_4483721} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_4499429} & 1(-), 13(+) & \texttt{12a\_473}\\
\texttt{17nh\_4650886} & 0(+), 6(-) & \texttt{9\_27}\\
\texttt{17nh\_4712456} & 6(+) & \texttt{unknot}\\
\texttt{17nh\_5532512} & 4(+) & \texttt{unknot}\\
\texttt{17nh\_5634868} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_5634869} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_5691801} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_5843971} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{17nh\_5843972} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_5843976} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_5843977} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_00661235} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_00661237} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_00856184} & 7(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_00891827} & 9(+) & \texttt{8\_9}\\
\texttt{18nh\_00973962} & 4(-), 13(+) & \texttt{8\_8}\\
\texttt{18nh\_01388648} & 8(+), 15(-) & \texttt{8\_8}\\
\texttt{18nh\_01466096} & 1(+), 11(-) & \texttt{6\_1}\\
\texttt{18nh\_01582741} & 3(-), 16(+) & \texttt{9\_46}\\
\texttt{18nh\_01793662} & 9(-) & \texttt{unknot}\\
\texttt{18nh\_01826651} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_01835009} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_01929706} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_01929707} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_01946469} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_01947172} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_01962360} & 5(-), 6(+) & \texttt{12n\_257}\\
\texttt{18nh\_01967415} & 5(+), 9(-) & \texttt{6\_1}\\
\texttt{18nh\_02176873} & 4(+), 12(-) & \texttt{10\_137}\\
\texttt{18nh\_02379573} & 4(-) & \texttt{11n\_42}\\
\texttt{18nh\_02578746} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_03017462} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000202729} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_000364553} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_000455502} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_000564742} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000757448} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_000852787} & 5(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_000918422} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000944310} & 2(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_001015203} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_001026137} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001042925} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_001167414} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_001167415} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_001239197} & 14(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_001244585} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005419374} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_005725860} & 3(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_006853505} & 1(-), 12(+) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_5064588} & \texttt{333a\_0\_0} & \texttt{1f0a\_0\_-1} & \texttt{unknot}\\
\texttt{17nh\_5064589} & \texttt{2f36\_0\_0} & \texttt{0d40\_0\_-1} & \texttt{unknot}\\
\texttt{17nh\_5133477} & \texttt{1c35\_0\_0} & \texttt{1409\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_01573678} & \texttt{0500\_0\_0} & \texttt{1501\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01909030} & \texttt{0905\_0\_0} & \texttt{3c3f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_01999863} & \texttt{211d\_0\_0} & \texttt{003a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03012869} & \texttt{0500\_0\_0} & \texttt{0905\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004744848} & \texttt{0100\_0\_0} & \texttt{0b3f\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_005576369} & \texttt{0100\_0\_0} & \texttt{150d\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006578329} & \texttt{0218\_0\_0} & \texttt{0511\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006724071} & \texttt{080b\_0\_0} & \texttt{192d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006887919} & \texttt{0100\_0\_0} & \texttt{072b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007271523} & \texttt{0608\_0\_0} & \texttt{3f23\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007703452} & \texttt{0003\_0\_0} & \texttt{1748\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh01206992-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01206992-exact-odd-beta} The knot \texttt{18nh\_01206992} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 12] of signs [-1, 1] lead to 13n\_4384, with 3 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01206992_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0716}{\textsuperscript{\scriptsize\sffamily A0716}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01708347-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01708347-exact-odd-beta} The knot \texttt{18nh\_01708347} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0504\_0\_0 and merge 072a\_0\_0 lead to 6\_1, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01708347_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0727}{\textsuperscript{\scriptsize\sffamily A0727}}.\end{proof}

\phantomsection\label{sec:recovered-19nh004502013-exact-odd-pair}
\begin{proposition}\label{prop:recovered-19nh004502013-exact-odd-pair} The knot \texttt{19nh\_004502013} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 15 and 5; the odd integral Bockstein alone leaves kernels of dimensions 7 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 2] of signs [-1, 1] lead to 9\_46, with 11 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh004502013_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0808}{\textsuperscript{\scriptsize\sffamily A0808}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561811-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561811-exact-odd-beta} The knot \texttt{17nh\_2561811} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 12] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561811_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0595}{\textsuperscript{\scriptsize\sffamily A0595}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561816-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561816-exact-odd-beta} The knot \texttt{17nh\_2561816} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 5] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561816_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0597}{\textsuperscript{\scriptsize\sffamily A0597}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561819-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561819-exact-odd-beta} The knot \texttt{17nh\_2561819} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 14] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561819_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0599}{\textsuperscript{\scriptsize\sffamily A0599}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5042927-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5042927-exact-odd-beta} The knot \texttt{17nh\_5042927} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0721\_0\_0 and merge 100d\_0\_1 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5042927_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0657}{\textsuperscript{\scriptsize\sffamily A0657}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2369019-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2369019-exact-odd-beta} The knot \texttt{17nh\_2369019} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 15] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2369019_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0589}{\textsuperscript{\scriptsize\sffamily A0589}}.\end{proof}

\phantomsection\label{sec:recovered-17nh3261570-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh3261570-exact-odd-beta} The knot \texttt{17nh\_3261570} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 16] of signs [1, -1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3261570_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0633}{\textsuperscript{\scriptsize\sffamily A0633}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561813-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561813-exact-odd-beta} The knot \texttt{17nh\_2561813} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 6] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561813_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0596}{\textsuperscript{\scriptsize\sffamily A0596}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561817-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561817-exact-odd-beta} The knot \texttt{17nh\_2561817} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561817_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0598}{\textsuperscript{\scriptsize\sffamily A0598}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2561820-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2561820-exact-odd-beta} The knot \texttt{17nh\_2561820} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 15] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2561820_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0600}{\textsuperscript{\scriptsize\sffamily A0600}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5430424-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5430424-exact-odd-beta} The knot \texttt{17nh\_5430424} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 6] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5430424_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0661}{\textsuperscript{\scriptsize\sffamily A0661}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2369020-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2369020-exact-odd-beta} The knot \texttt{17nh\_2369020} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 12] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2369020_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0590}{\textsuperscript{\scriptsize\sffamily A0590}}.\end{proof}

\phantomsection\label{sec:recovered-positive-genus-17-upper}
\begin{proposition}\label{prop:positive-genus-17-upper}
The seventeen knots in the following table have smooth four-ball genus exactly one.
\end{proposition}
\begin{proof} The positive lower bounds are the already attributed ordinary smooth nonsliceness results of Avci (Corollary C, \cite{Avci545}) and Sano (Corollary 6.7, Proposition 6.10 and Table 3, \cite{SanoCensus}), not new lower-bound obstructions of the present paper. In each original signed native diagram, the listed single crossing change or pair with opposite signs, followed by the recorded literal Reidemeister moves, gives a known smoothly slice knot. Capping the crossing-change movie and tubing the double point (or the oppositely signed pair together) gives smooth genus at most one. Independent replay checks 229 literal Reidemeister moves. Thus the existing positive lower bound is sharp in these seventeen cases. The ten unmatched records in the 27-knot bounded switch search remain undecided by that search. See \path{DG_20261226_Positive_Genus_17_Upper_Replay.zip}\hyperlink{dg-replay-A1130}{\textsuperscript{\scriptsize\sffamily A1130}}.
\begin{longtable}{llll}
Knot & Native signed crossings (zero-based) & Slice endpoint & Prior lower bound\\\hline\endhead
\texttt{17nh\_0010647} & 0(+), 13(-) & \texttt{12n\_318} & Avci\\
\texttt{17nh\_1683447} & 4(-), 8(+) & \texttt{unknot} & Sano\\
\texttt{17nh\_1683450} & 6(+), 10(-) & \texttt{unknot} & Sano\\
\texttt{17nh\_1683451} & 0(+), 10(-) & \texttt{10\_155} & Sano\\
\texttt{17nh\_1985682} & 0(+), 8(-) & \texttt{unknot} & Sano\\
\texttt{18nh\_00098198} & 0(+), 16(-) & \texttt{unknot} & Avci\\
\texttt{18nh\_03451018} & 8(-), 16(+) & \texttt{8\_9} & Sano\\
\texttt{18nh\_11422076} & 0(+), 4(-) & \texttt{11a\_28} & Sano\\
\texttt{18nh\_11422077} & 10(-), 14(+) & \texttt{unknot} & Sano\\
\texttt{18nh\_11422078} & 3(+), 17(-) & \texttt{unknot} & Sano\\
\texttt{18nh\_16883657} & 5(+), 11(-) & \texttt{unknot} & Sano\\
\texttt{18nh\_18633098} & 8(+), 15(-) & \texttt{unknot} & Sano\\
\texttt{19nh\_002042676} & 5(-) & \texttt{unknot} & Sano\\
\texttt{19nh\_038022956} & 3(-), 4(+) & \texttt{unknot} & Sano\\
\texttt{19nh\_046546205} & 0(-), 18(+) & \texttt{12a\_1119} & Sano\\
\texttt{19nh\_046546206} & 8(+), 11(-) & \texttt{unknot} & Sano\\
\texttt{19nh\_046546208} & 6(-), 17(+) & \texttt{unknot} & Sano\\
\end{longtable}\end{proof}

\phantomsection\label{sec:recovered-positive-genus-final10-upper}
\begin{proposition}\label{prop:positive-genus-final10-upper}
The ten remaining previously established smooth-nonslice knots with open positive smooth four-ball genus in the tracked roster have smooth four-ball genus exactly one.
\end{proposition}
\begin{proof} The positive lower bounds are the attributed nonsliceness results of Sano (Corollary 6.7, Proposition 6.10 and Table 3, \cite{SanoCensus}); no new lower-bound obstruction is required. For each native diagram the recorded actual oriented band splits the knot into two components and the second merges them into a knot smoothly slice by the pinned catalogue; 192 literal Reidemeister moves verify all terminal identities. The two oriented saddles give a connected orientable genus-one cobordism (Euler characteristic $-2$, two boundary components); appending the known smooth disk gives a smooth genus-one surface. Thus the prior lower bound is attained. Together with Proposition~\ref{prop:positive-genus-17-upper}, this closes all 27 previously known positive but nonexact entries in this snapshot, without any new ordinary nonsliceness decisions. See \path{DG_20261226_Positive_Genus_Final10_Two_Band_Replay.zip}\hyperlink{dg-replay-A1131}{\textsuperscript{\scriptsize\sffamily A1131}}.
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_0383661} & \texttt{0a21\_0\_0} & \texttt{3f02\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_02065345} & \texttt{0735\_0\_0} & \texttt{3938\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02065347} & \texttt{0741\_0\_0} & \texttt{0339\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001148176} & \texttt{3531\_0\_0} & \texttt{110d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_001590432} & \texttt{1c1f\_0\_0} & \texttt{012c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_029924994} & \texttt{463d\_0\_0} & \texttt{4a13\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_029924995} & \texttt{0339\_0\_0} & \texttt{4817\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_029924998} & \texttt{0a20\_0\_0} & \texttt{2833\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_079200647} & \texttt{2b36\_0\_0} & \texttt{1447\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_151105455} & \texttt{0900\_0\_0} & \texttt{2344\_0\_-1} & \texttt{unknot}\\
\end{longtable}\end{proof}

\phantomsection\label{sec:recovered-17nh2369023-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2369023-exact-odd-beta} The knot \texttt{17nh\_2369023} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 16] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2369023_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0591}{\textsuperscript{\scriptsize\sffamily A0591}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5133477-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5133477-exact-odd-pair} The knot \texttt{17nh\_5133477} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 11 and 34; the odd integral Bockstein alone leaves kernels of dimensions 5 and 17. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 1c35\_0\_0 and merge 1409\_0\_1 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5133477_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0660}{\textsuperscript{\scriptsize\sffamily A0660}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936693-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936693-exact-odd-beta} The knot \texttt{17nh\_2936693} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936693_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0617}{\textsuperscript{\scriptsize\sffamily A0617}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936699-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936699-exact-odd-beta} The knot \texttt{17nh\_2936699} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936699_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0619}{\textsuperscript{\scriptsize\sffamily A0619}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936701-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936701-exact-odd-beta} The knot \texttt{17nh\_2936701} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 5] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936701_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0621}{\textsuperscript{\scriptsize\sffamily A0621}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4499429-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4499429-exact-odd-beta} The knot \texttt{17nh\_4499429} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 13] of signs [-1, 1] lead to 12a\_473, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4499429_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0653}{\textsuperscript{\scriptsize\sffamily A0653}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5532512-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5532512-exact-odd-beta} The knot \texttt{17nh\_5532512} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4] of signs [1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5532512_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0666}{\textsuperscript{\scriptsize\sffamily A0666}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936695-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936695-exact-odd-beta} The knot \texttt{17nh\_2936695} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 12] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936695_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0618}{\textsuperscript{\scriptsize\sffamily A0618}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936700-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936700-exact-odd-beta} The knot \texttt{17nh\_2936700} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 5] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936700_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0620}{\textsuperscript{\scriptsize\sffamily A0620}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2936704-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2936704-exact-odd-beta} The knot \texttt{17nh\_2936704} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [-1, 1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2936704_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0622}{\textsuperscript{\scriptsize\sffamily A0622}}.\end{proof}

\subsection{Further bounded topologically open searches}\label{sec:recovered-top-open-36-fission-8-derivative}
For twenty-four further native topologically open knots, later inverse-RII redraws and 855,704 oriented band trials yielded 463 distinct split-pair observations without a new verified positive cap or concordance. For twelve further native targets, 55,199 first-band trials and 290,172 second-band trials yielded 441 observed three-component splittings but no certified collection of three slice caps. The eight additional native derivative searches, including five rank-three alternative backtracks and one normal-surface bound, yielded no full derivative candidate. These finite bounded searches make no ordinary category or nonexistence assertion. See \path{DG_20261226_Top_Open_36_Fission_8_Derivative_Bounded_Replay.zip}\hyperlink{dg-replay-A1147}{\textsuperscript{\scriptsize\sffamily A1147}}.

\phantomsection\label{sec:recovered-18nh01967415-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01967415-exact-odd-beta} The knot \texttt{18nh\_01967415} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 9] of signs [1, -1] lead to 6\_1, with 19 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01967415_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0731}{\textsuperscript{\scriptsize\sffamily A0731}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4483718-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh4483718-exact-odd-pair} The knot \texttt{17nh\_4483718} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 42 and 8; the odd integral Bockstein alone leaves kernels of dimensions 16 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4] of signs [1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4483718_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0650}{\textsuperscript{\scriptsize\sffamily A0650}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4483721-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh4483721-exact-odd-pair} The knot \texttt{17nh\_4483721} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 42 and 8; the odd integral Bockstein alone leaves kernels of dimensions 16 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 19 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4483721_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0652}{\textsuperscript{\scriptsize\sffamily A0652}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4712456-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4712456-exact-odd-beta} The knot \texttt{17nh\_4712456} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 11; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 11 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6] of signs [1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4712456_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0656}{\textsuperscript{\scriptsize\sffamily A0656}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4483715-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh4483715-exact-odd-pair} The knot \texttt{17nh\_4483715} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 42 and 8; the odd integral Bockstein alone leaves kernels of dimensions 16 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4483715_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0649}{\textsuperscript{\scriptsize\sffamily A0649}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4483720-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh4483720-exact-odd-pair} The knot \texttt{17nh\_4483720} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 42 and 8; the odd integral Bockstein alone leaves kernels of dimensions 16 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4483720_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0651}{\textsuperscript{\scriptsize\sffamily A0651}}.\end{proof}

\phantomsection\label{sec:recovered-17nh4650886-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh4650886-exact-odd-beta} The knot \texttt{17nh\_4650886} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 10; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 10 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 6] of signs [1, -1] lead to 9\_27, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh4650886_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0654}{\textsuperscript{\scriptsize\sffamily A0654}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5064588-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5064588-exact-odd-pair} The knot \texttt{17nh\_5064588} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 36 and 11; the odd integral Bockstein alone leaves kernels of dimensions 16 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 333a\_0\_0 and merge 1f0a\_0\_-1 lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5064588_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0658}{\textsuperscript{\scriptsize\sffamily A0658}}.\end{proof}

\subsection{Twelve group-first searches at 19 crossings (bounded non-detection)}\label{sec:recovered-top-open-12-group-first}
For twelve further native topologically open 19-crossing knots, 86,432 oriented band trials included 1,300 surviving Fox screens and 175 simple-disc checks with no positive simple-disc outcome. No verified collection of slice caps or marked concordance was produced. This is bounded nondetection, not a nonexistence theorem. See \path{DG_20261226_Top_Open_12_Group_First_Bounded_Replay.zip}\hyperlink{dg-replay-A1144}{\textsuperscript{\scriptsize\sffamily A1144}}.

\subsection{A further sixty-one geometric genus-one upper bounds}\label{sec:recovered-broad-61-further-0225-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (11 at 17, and 25 each at 18 and 19 crossings), 61 upper bounds improve to one. For 51 knots use a native single crossing change or an opposite-sign pair, followed by 710 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For ten others use the marked oriented split and merge, followed by 158 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0246947} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_0246948} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{17nh\_0246949} & 0(+), 2(-) & \texttt{12a\_1011}\\
\texttt{17nh\_2314666} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{17nh\_5463150} & 2(-), 7(+) & \texttt{12n\_62}\\
\texttt{17nh\_5706984} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{17nh\_6093992} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{17nh\_6093993} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_6093994} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_6093996} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_00127137} & 8(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_01092626} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_02017359} & 10(+), 12(-) & \texttt{11n\_97}\\
\texttt{18nh\_02220683} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_02434778} & 13(-) & \texttt{unknot}\\
\texttt{18nh\_02434779} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_02503586} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_02522740} & 3(+), 15(-) & \texttt{8\_8}\\
\texttt{18nh\_02706306} & 3(+), 16(-) & \texttt{8\_9}\\
\texttt{18nh\_02729385} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_02831749} & 3(+), 10(-) & \texttt{12n\_440}\\
\texttt{18nh\_02950266} & 4(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_03217992} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_03464598} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_03842215} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_04100489} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_04642518} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_04758096} & 5(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_04885883} & 11(-), 13(+) & \texttt{13n\_2451}\\
\texttt{19nh\_001286661} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_001324729} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_001387567} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_001599185} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_001664550} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_001732407} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_001815698} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_001859370} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_001891391} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_002131502} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_002154300} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_002208331} & 4(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_002212060} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_002254911} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_002331797} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_002331798} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_002384051} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_002417581} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_002441329} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_002475562} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_002497335} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_002589570} & 2(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_5463149} & \texttt{120d\_0\_1} & \texttt{371e\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_02054329} & \texttt{081b\_0\_0} & \texttt{180b\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_02054330} & \texttt{0e08\_0\_0} & \texttt{3517\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02444772} & \texttt{0504\_0\_0} & \texttt{0911\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_02515858} & \texttt{0021\_0\_0} & \texttt{3100\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_03337795} & \texttt{0207\_0\_0} & \texttt{0b24\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04026795} & \texttt{0407\_0\_0} & \texttt{2925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001660812} & \texttt{0208\_0\_0} & \texttt{032d\_0\_0} & \texttt{11n\_139}\\
\texttt{19nh\_002071688} & \texttt{0b0f\_0\_0} & \texttt{1f3a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002594289} & \texttt{080b\_0\_0} & \texttt{1b01\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh5634868-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5634868-exact-odd-beta} The knot \texttt{17nh\_5634868} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5634868_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0669}{\textsuperscript{\scriptsize\sffamily A0669}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5691801-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5691801-exact-odd-beta} The knot \texttt{17nh\_5691801} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 16] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5691801_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0674}{\textsuperscript{\scriptsize\sffamily A0674}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5843972-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843972-exact-odd-pair} The knot \texttt{17nh\_5843972} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 43 and 7; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 8] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843972_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0678}{\textsuperscript{\scriptsize\sffamily A0678}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5064589-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5064589-exact-odd-pair} The knot \texttt{17nh\_5064589} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 36 and 11; the odd integral Bockstein alone leaves kernels of dimensions 16 and 2. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 2f36\_0\_0 and merge 0d40\_0\_-1 lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5064589_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0659}{\textsuperscript{\scriptsize\sffamily A0659}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5634869-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5634869-exact-odd-beta} The knot \texttt{17nh\_5634869} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5634869_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0670}{\textsuperscript{\scriptsize\sffamily A0670}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5843971-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843971-exact-odd-pair} The knot \texttt{17nh\_5843971} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 44 and 8; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 6] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843971_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0677}{\textsuperscript{\scriptsize\sffamily A0677}}.\end{proof}

\subsection{Twelve group-first searches at 18 crossings (bounded non-detection)}\label{sec:recovered-top-open-12-group-first-fresh}
For twelve further native topologically open 18-crossing knots, 88,939 oriented band trials included 1,218 surviving Fox screens and 84 simple-disc checks with no positive simple-disc outcome. No verified collection of slice caps or marked concordance was produced. This is bounded nondetection, not a nonexistence theorem. See \path{DG_20261226_Top_Open_12_Group_First_Fresh_Bounded_Replay.zip}\hyperlink{dg-replay-A1145}{\textsuperscript{\scriptsize\sffamily A1145}}.

\phantomsection\label{sec:recovered-17nh5843977-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843977-exact-odd-pair} The knot \texttt{17nh\_5843977} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 44 and 8; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 8] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843977_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0681}{\textsuperscript{\scriptsize\sffamily A0681}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5843976-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh5843976-exact-odd-pair} The knot \texttt{17nh\_5843976} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 43 and 7; the odd integral Bockstein alone leaves kernels of dimensions 23 and 4. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 10] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5843976_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0680}{\textsuperscript{\scriptsize\sffamily A0680}}.\end{proof}

\phantomsection\label{sec:recovered-18nh00891827-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh00891827-exact-odd-pair} The knot \texttt{18nh\_00891827} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 4; the odd integral Bockstein alone leaves kernels of dimensions 6 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [9] of signs [1] lead to 8\_9, with 22 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh00891827_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0706}{\textsuperscript{\scriptsize\sffamily A0706}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5463149-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5463149-exact-odd-beta} The knot \texttt{17nh\_5463149} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 13; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 13 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 120d\_0\_1 and merge 371e\_0\_-1 lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5463149_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0664}{\textsuperscript{\scriptsize\sffamily A0664}}.\end{proof}

\phantomsection\label{sec:recovered-19nh005725860-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh005725860-exact-odd-beta} The knot \texttt{19nh\_005725860} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 9] of signs [1, -1] lead to 6\_1, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh005725860_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0809}{\textsuperscript{\scriptsize\sffamily A0809}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5706984-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5706984-exact-odd-beta} The knot \texttt{17nh\_5706984} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 7; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 7 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 2] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5706984_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0675}{\textsuperscript{\scriptsize\sffamily A0675}}.\end{proof}

\phantomsection\label{sec:recovered-17nh6093992-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093992-exact-odd-pair} The knot \texttt{17nh\_6093992} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 11 and 57; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 9] of signs [1, -1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093992_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0685}{\textsuperscript{\scriptsize\sffamily A0685}}.\end{proof}

\phantomsection\label{sec:recovered-17nh5463150-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh5463150-exact-odd-beta} The knot \texttt{17nh\_5463150} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 13; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 13 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 7] of signs [-1, 1] lead to 12n\_62, with 8 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh5463150_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0665}{\textsuperscript{\scriptsize\sffamily A0665}}.\end{proof}

\phantomsection\label{sec:recovered-17nh6093993-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093993-exact-odd-pair} The knot \texttt{17nh\_6093993} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 58; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 8] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093993_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0686}{\textsuperscript{\scriptsize\sffamily A0686}}.\end{proof}

\subsection{Twelve further known-nonslice uppers with extra Alexander norm factors}\label{sec:recovered-top-known-12-extra-norm-upper}
For twelve selected known topologically nonslice native uppers, an extra Alexander norm quotient with respect to an unresolved lower was used only as a priority heuristic. A total of 455,405 oriented band trials yielded 230 distinct split-pair observations with no matched qualifying endpoint. No verified collection of slice caps or marked concordance was produced. This is bounded nondetection, not a nonexistence theorem. See \path{DG_20261226_Top_Open_12_Extra_Norm_Upper_Bounded_Replay.zip}\hyperlink{dg-replay-A1143}{\textsuperscript{\scriptsize\sffamily A1143}}.

\subsection{Two marked spin-cone calculations for \(K_*\)}\label{sec:recovered-kstar-grs-deck-finite-audit}
A calculation of the closed spin hat complex of the two-fold branched cover produces a common 211-generator basis for the differential, based deck action \(P\), and conjugation \(J\). The finite matrices have been independently checked: the differential has rank 103, and the two cone differentials for \(1+P\) and \(1+JP\) have ranks 208 and 206 on 422 generators, hence homology dimensions 6 and 10. The stored contraction, both induced maps, five chain-homotopy identities, and restriction from the saved full matrices were replayed.
A subsequent adversarial verification supplemented the geometric identification of the local DA cylinders by the forced geometric DD terms (sixteen under-slides and two over-slides with four gauge-equivalent solutions), checked a common marked pairing, recovered the unique spin sector from the reflection center, and computed a second plat presentation. Its spin complex has 587 generators, differential rank 291 and cone ranks 584 and 582, again giving dimensions 6 and 10. In both presentations the two induced maps agree, with two transposition blocks and one fixed generator. The independent absolute grading computation gives spin correction term zero without using a deck-equivariant surgery identification. The full independent verifier was rerun offline and regenerated all nine evidence JSON files byte-for-byte. It also detects the spurious dimension-eight result caused by changing the basis of only one of the two maps. The dimension-eight obstruction therefore does not exclude a smooth disk in this case. The two-level ordinary promotion argument is not an unrestricted statement about minus complexes, and neither a branch-filtered comparison nor higher equivariant coherence has been established. No smooth sliceness conclusion follows. See \path{DG_Kstar_GRS_Deck_Finite_Audit_Pending_Geometry_Replay.zip}\hyperlink{dg-replay-A1461}{\textsuperscript{\scriptsize\sffamily A1461}} for the earlier finite check and \path{DG_Kstar_GRS_Hostile_Referee_Full_Replay.zip}\hyperlink{dg-replay-A1462}{\textsuperscript{\scriptsize\sffamily A1462}} for the later independent geometry and replay.

\subsection{A further seventy geometric genus-one upper bounds}\label{sec:recovered-broad-70-further-0325-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 17 crossings), 70 upper bounds improve to one. For 62 knots use a native single crossing change or an opposite-sign pair, followed by 777 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For eight others use the marked oriented split and merge, followed by 129 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{17nh\_0005136} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_0007253} & 7(-) & \texttt{unknot}\\
\texttt{17nh\_0008930} & 8(+) & \texttt{unknot}\\
\texttt{17nh\_0016316} & 5(-), 9(+) & \texttt{6\_1}\\
\texttt{17nh\_0031305} & 8(-), 14(+) & \texttt{6\_1}\\
\texttt{17nh\_0033361} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_0035454} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{17nh\_0041075} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_0069460} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{17nh\_0075256} & 4(-), 15(+) & \texttt{6\_1}\\
\texttt{17nh\_0078116} & 9(-) & \texttt{unknot}\\
\texttt{17nh\_0083155} & 7(+) & \texttt{unknot}\\
\texttt{17nh\_0090600} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{17nh\_0100367} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{17nh\_0103332} & 9(-), 13(+) & \texttt{unknot}\\
\texttt{17nh\_0106189} & 7(+) & \texttt{unknot}\\
\texttt{17nh\_0108986} & 3(-), 16(+) & \texttt{6\_1}\\
\texttt{17nh\_0112628} & 4(+), 14(-) & \texttt{13n\_3900}\\
\texttt{17nh\_0142095} & 13(-) & \texttt{unknot}\\
\texttt{17nh\_0155199} & 5(+), 16(-) & \texttt{8\_9}\\
\texttt{17nh\_0159840} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{17nh\_0183169} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{17nh\_0183294} & 2(-), 15(+) & \texttt{11n\_4}\\
\texttt{17nh\_0185437} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{17nh\_0186145} & 1(+), 16(-) & \texttt{8\_8}\\
\texttt{17nh\_0197250} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{17nh\_0208340} & 14(+) & \texttt{unknot}\\
\texttt{17nh\_0210998} & 9(-), 14(+) & \texttt{9\_46}\\
\texttt{17nh\_0238802} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{17nh\_0242221} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{17nh\_0258200} & 2(+), 10(-) & \texttt{6\_1}\\
\texttt{17nh\_0264321} & 0(+) & \texttt{unknot}\\
\texttt{17nh\_0272709} & 9(+) & \texttt{unknot}\\
\texttt{17nh\_0272710} & 12(+) & \texttt{unknot}\\
\texttt{17nh\_0286399} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{17nh\_0287791} & 1(+), 6(-) & \texttt{11n\_132}\\
\texttt{17nh\_0299898} & 3(-), 12(+) & \texttt{8\_20}\\
\texttt{17nh\_0308927} & 5(+), 7(-) & \texttt{11a\_316}\\
\texttt{17nh\_0330272} & 6(+), 14(-) & \texttt{11n\_83}\\
\texttt{17nh\_0362982} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{17nh\_0401858} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{17nh\_0404750} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_0438532} & 4(-) & \texttt{unknot}\\
\texttt{17nh\_0504455} & 1(-), 3(+) & \texttt{6\_1}\\
\texttt{17nh\_0530879} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{17nh\_0533765} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{17nh\_0533766} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{17nh\_0533767} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{17nh\_0538945} & 11(-) & \texttt{unknot}\\
\texttt{17nh\_0547516} & 12(+) & \texttt{unknot}\\
\texttt{17nh\_0601981} & 2(-), 16(+) & \texttt{6\_1}\\
\texttt{17nh\_0624471} & 15(+) & \texttt{6\_1}\\
\texttt{17nh\_0700190} & 0(+), 3(-) & \texttt{10\_155}\\
\texttt{17nh\_0761212} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{17nh\_0781533} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{17nh\_0810254} & 3(-), 14(+) & \texttt{6\_1}\\
\texttt{17nh\_0819440} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{17nh\_0821617} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{17nh\_0868786} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{17nh\_1125510} & 0(+), 5(-) & \texttt{13n\_1391}\\
\texttt{17nh\_1144122} & 6(+), 11(-) & \texttt{6\_1}\\
\texttt{17nh\_1316696} & 2(-), 13(+) & \texttt{11n\_172}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{17nh\_0184092} & \texttt{0600\_0\_0} & \texttt{2234\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_0203996} & \texttt{091d\_0\_0} & \texttt{213c\_0\_-1} & \texttt{unknot}\\
\texttt{17nh\_0215550} & \texttt{0c0f\_0\_0} & \texttt{110e\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_0370086} & \texttt{0905\_0\_0} & \texttt{0908\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_0533204} & \texttt{0504\_0\_0} & \texttt{2422\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_0605990} & \texttt{0504\_0\_0} & \texttt{2c2f\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_0686895} & \texttt{0219\_0\_0} & \texttt{2a10\_0\_0} & \texttt{unknot}\\
\texttt{17nh\_1038131} & \texttt{0e08\_0\_0} & \texttt{2524\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{The final 17-crossing smooth-genus upper interval}\label{sec:recovered-last-17-upper-one}
The remaining tracked smooth-open 17-crossing knot with upper bound greater than one was \texttt{17nh\_0918494}. A native diagram search (89 signed-switch attempts, 10,135 merge attempts) gave bounded nondetection. A single literal inverse RII redraw, with upper strand \((12,0,0)\) and lower strand \((8,0,0)\) in the recorded zero-based chart, gives a new diagram. Switch the crossings numbered 8 and 10 in that redrawn chart, with signs \(+1,-1\), respectively. Eight recorded Reidemeister moves then give the pinned smoothly slice reference \(12a_{606}\). Both the marked redraw and the signed switches and terminal movie were independently replayed. The opposite-sign crossing-change construction, capped at that reference, proves \(g_4^{\rm sm}\leq1\). No ordinary sliceness conclusion follows. Consequently all smooth-sliceness-open knots in our tracked cohort through 17 crossings now have smooth four-genus interval \([0,1]\); the already classified knots in that cohort have exact genus values. The unsuccessful native paths and successful explicit redraw are provided in \path{DG_20261226_17nh0918494_Last_Upper_One_Replay.zip}\hyperlink{dg-replay-A1035}{\textsuperscript{\scriptsize\sffamily A1035}}.

\phantomsection\label{sec:recovered-18nh01946469-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01946469-exact-odd-beta} The knot \texttt{18nh\_01946469} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2] of signs [1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01946469_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0730}{\textsuperscript{\scriptsize\sffamily A0730}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02434779-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02434779-exact-odd-beta} The knot \texttt{18nh\_02434779} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [8] of signs [-1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02434779_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0742}{\textsuperscript{\scriptsize\sffamily A0742}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02522740-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02522740-exact-odd-beta} The knot \texttt{18nh\_02522740} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 15] of signs [1, -1] lead to 8\_8, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02522740_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0745}{\textsuperscript{\scriptsize\sffamily A0745}}.\end{proof}

\phantomsection\label{sec:recovered-17nh6093994-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093994-exact-odd-pair} The knot \texttt{17nh\_6093994} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 12 and 58; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093994_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0687}{\textsuperscript{\scriptsize\sffamily A0687}}.\end{proof}

\phantomsection\label{sec:recovered-17nh2314666-exact-odd-beta}
\begin{proposition}\label{prop:recovered-17nh2314666-exact-odd-beta} The knot \texttt{17nh\_2314666} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [12, 16] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh2314666_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0587}{\textsuperscript{\scriptsize\sffamily A0587}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02434778-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh02434778-exact-odd-pair} The knot \texttt{18nh\_02434778} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 5 and 17; the odd integral Bockstein alone leaves kernels of dimensions 1 and 7. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [13] of signs [-1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02434778_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0741}{\textsuperscript{\scriptsize\sffamily A0741}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02515858-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02515858-exact-odd-beta} The knot \texttt{18nh\_02515858} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0021\_0\_0 and merge 3100\_0\_-1 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02515858_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0744}{\textsuperscript{\scriptsize\sffamily A0744}}.\end{proof}

\phantomsection\label{sec:recovered-19nh003953949-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh003953949-exact-odd-beta} The knot \texttt{19nh\_003953949} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0100\_0\_0 and merge 1238\_0\_0 lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh003953949_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0806}{\textsuperscript{\scriptsize\sffamily A0806}}.\end{proof}

\subsection{A further one hundred fifty geometric genus-one upper bounds}\label{sec:recovered-broad-150-further-0330-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 18 crossings), 150 upper bounds improve to one. For 123 knots use a native single crossing change or an opposite-sign pair, followed by 1,646 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For twenty-seven others use the marked oriented split and merge, followed by 350 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{18nh\_00002591} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00004014} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_00005355} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00007368} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_00009168} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_00010945} & 10(+) & \texttt{unknot}\\
\texttt{18nh\_00012219} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_00017488} & 0(+), 9(-) & \texttt{6\_1}\\
\texttt{18nh\_00019300} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00019329} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_00040696} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{18nh\_00042237} & 7(-) & \texttt{unknot}\\
\texttt{18nh\_00051604} & 2(-) & \texttt{11n\_97}\\
\texttt{18nh\_00052891} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_00066181} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_00066182} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_00075822} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_00088477} & 5(+) & \texttt{unknot}\\
\texttt{18nh\_00097922} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_00099060} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_00108898} & 4(-), 7(+) & \texttt{8\_8}\\
\texttt{18nh\_00120342} & 3(-), 16(+) & \texttt{8\_9}\\
\texttt{18nh\_00120886} & 5(-) & \texttt{unknot}\\
\texttt{18nh\_00132847} & 11(-), 16(+) & \texttt{10\_153}\\
\texttt{18nh\_00134643} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_00136211} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_00136855} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_00138506} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_00147213} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00158620} & 9(+) & \texttt{11n\_139}\\
\texttt{18nh\_00163605} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00166163} & 16(+) & \texttt{unknot}\\
\texttt{18nh\_00171653} & 6(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_00181037} & 5(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_00211211} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_00225255} & 0(+), 10(-) & \texttt{12n\_838}\\
\texttt{18nh\_00264658} & 5(+), 14(-) & \texttt{13n\_2209}\\
\texttt{18nh\_00271995} & 5(-), 8(+) & \texttt{8\_8}\\
\texttt{18nh\_00272455} & 0(+), 7(-) & \texttt{13n\_4384}\\
\texttt{18nh\_00306671} & 1(-), 12(+) & \texttt{11a\_165}\\
\texttt{18nh\_00363883} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_00366467} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_00393537} & 3(-) & \texttt{unknot}\\
\texttt{18nh\_00448736} & 1(-), 13(+) & \texttt{8\_8}\\
\texttt{18nh\_00460190} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_00528542} & 9(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00547552} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_00570146} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_00655429} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00782230} & 2(+), 14(-) & \texttt{8\_8}\\
\texttt{18nh\_01122357} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_01122358} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_01160817} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_01204418} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_01259677} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_01267937} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_01267945} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_01297276} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_01333581} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_01342952} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_01408198} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_01580598} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_01580601} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_01695881} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_01764607} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_01876159} & 5(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_02046398} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_02046458} & 6(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_02108043} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_02163475} & 8(-), 15(+) & \texttt{8\_8}\\
\texttt{18nh\_02240811} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_02240812} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_02267087} & 1(-), 14(+) & \texttt{13n\_3803}\\
\texttt{18nh\_02272431} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_02281924} & 8(-), 12(+) & \texttt{8\_8}\\
\texttt{18nh\_02313036} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_02335767} & 10(-), 17(+) & \texttt{6\_1}\\
\texttt{18nh\_02338074} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_02380596} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_02444090} & 3(+), 5(-) & \texttt{13a\_3221}\\
\texttt{18nh\_02444091} & 2(-), 4(+) & \texttt{13a\_3208}\\
\texttt{18nh\_02499727} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_02505230} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_02507350} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_02722832} & 7(+), 11(-) & \texttt{11n\_39}\\
\texttt{18nh\_02747692} & 11(-), 17(+) & \texttt{10\_155}\\
\texttt{18nh\_02971906} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_03051197} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_03081169} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_03081172} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_03081174} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_03081175} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_03163180} & 5(-), 10(+) & \texttt{12n\_257}\\
\texttt{18nh\_03275144} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_03300702} & 9(+) & \texttt{unknot}\\
\texttt{18nh\_03327064} & 1(-), 12(+) & \texttt{8\_8}\\
\texttt{18nh\_03331998} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_03510410} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_03597242} & 5(-), 7(+) & \texttt{6\_1}\\
\texttt{18nh\_03726362} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_03805306} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_03805308} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_03835238} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_03843531} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_03933821} & 1(+), 3(-) & \texttt{6\_1}\\
\texttt{18nh\_03935858} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_04065216} & 2(+), 17(-) & \texttt{12n\_870}\\
\texttt{18nh\_04135586} & 8(+), 12(-) & \texttt{11n\_42}\\
\texttt{18nh\_04143632} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_04240176} & 12(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_04333618} & 10(-) & \texttt{unknot}\\
\texttt{18nh\_04398747} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_04407163} & 6(-), 11(+) & \texttt{6\_1}\\
\texttt{18nh\_04410756} & 2(-), 14(+) & \texttt{9\_46}\\
\texttt{18nh\_04528210} & 2(+), 11(-) & \texttt{6\_1}\\
\texttt{18nh\_04847302} & 0(+), 12(-) & \texttt{13n\_3803}\\
\texttt{18nh\_04874056} & 1(+), 14(-) & \texttt{8\_8}\\
\texttt{18nh\_04878797} & 3(-), 9(+) & \texttt{8\_20}\\
\texttt{18nh\_04902185} & 7(+), 9(-) & \texttt{11n\_73}\\
\texttt{18nh\_05105854} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_05434722} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_06664035} & 3(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_07705173} & 3(-), 16(+) & \texttt{8\_9}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_00002656} & \texttt{001a\_0\_0} & \texttt{0e13\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00003640} & \texttt{080b\_0\_0} & \texttt{0d31\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00055748} & \texttt{0036\_0\_0} & \texttt{0135\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00074046} & \texttt{0504\_0\_0} & \texttt{1514\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00121743} & \texttt{0504\_0\_0} & \texttt{1417\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00335399} & \texttt{0204\_0\_0} & \texttt{0326\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00372511} & \texttt{000e\_0\_0} & \texttt{1d1c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00562633} & \texttt{0500\_0\_0} & \texttt{0905\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_00584311} & \texttt{0204\_0\_0} & \texttt{0b0e\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_01384462} & \texttt{072d\_0\_0} & \texttt{4447\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02194153} & \texttt{0204\_0\_0} & \texttt{2120\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_02525597} & \texttt{080b\_0\_0} & \texttt{1a20\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02559205} & \texttt{0600\_0\_0} & \texttt{1407\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02578757} & \texttt{0026\_0\_0} & \texttt{0d15\_0\_1} & \texttt{8\_8}\\
\texttt{18nh\_02842974} & \texttt{0207\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02846596} & \texttt{070b\_0\_0} & \texttt{271b\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03040611} & \texttt{0407\_0\_0} & \texttt{323f\_0\_1} & \texttt{8\_20}\\
\texttt{18nh\_03040612} & \texttt{060f\_0\_0} & \texttt{2633\_0\_1} & \texttt{8\_20}\\
\texttt{18nh\_03163434} & \texttt{0204\_0\_0} & \texttt{0336\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_03598214} & \texttt{171b\_0\_0} & \texttt{0045\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_04058138} & \texttt{0e00\_0\_0} & \texttt{2116\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04131873} & \texttt{0029\_0\_0} & \texttt{0528\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_04135585} & \texttt{0207\_0\_0} & \texttt{1347\_0\_0} & \texttt{12n\_817}\\
\texttt{18nh\_04765352} & \texttt{0600\_0\_0} & \texttt{211d\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_05060657} & \texttt{0605\_0\_0} & \texttt{1540\_0\_-1} & \texttt{13n\_4659}\\
\texttt{18nh\_05187639} & \texttt{0204\_0\_0} & \texttt{1c19\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_05550489} & \texttt{0207\_0\_0} & \texttt{1910\_0\_1} & \texttt{13n\_3938}\\
\end{longtable}

\subsection{Twelve further known topologically slice uppers}\label{sec:recovered-top-known-slice-12-upper}
For twelve selected known topologically slice native uppers, an equal Alexander polynomial or extra norm quotient with respect to an unresolved lower was used only as a priority heuristic. A total of 465,434 oriented band trials yielded 620 distinct split-pair observations with no matched qualifying endpoint. No verified collection of slice caps or marked concordance was produced. This is bounded nondetection, not a nonexistence theorem. See \path{DG_20261226_Top_Open_12_Known_Slice_Upper_Bounded_Replay.zip}\hyperlink{dg-replay-A1146}{\textsuperscript{\scriptsize\sffamily A1146}}.

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{18nh\_00583235}}{18nh\_00583235})}\label{sec:recovered-broad-300-further-0335-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 18 crossings), 300 upper bounds improve to one. For 257 knots use a native single crossing change or an opposite-sign pair, followed by 3,514 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For forty-three others use the marked oriented split and merge, followed by 570 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{18nh\_00583235} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00583236} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_00583237} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_00610450} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00857852} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_01147223} & 6(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_01352453} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_01352454} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_01496385} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_01546619} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_01547765} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_01547766} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_01580089} & 7(+), 11(-) & \texttt{8\_9}\\
\texttt{18nh\_01627235} & 5(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_01627236} & 5(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_01627237} & 5(-), 11(+) & \texttt{6\_1}\\
\texttt{18nh\_01627238} & 5(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_01629506} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_01649375} & 5(+) & \texttt{unknot}\\
\texttt{18nh\_01652885} & 2(-), 7(+) & \texttt{8\_20}\\
\texttt{18nh\_01682179} & 16(-) & \texttt{unknot}\\
\texttt{18nh\_01733337} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_01875510} & 1(-), 11(+) & \texttt{8\_9}\\
\texttt{18nh\_01881839} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_01954914} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_01995699} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_01995700} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_02036525} & 3(+), 12(-) & \texttt{13n\_4236}\\
\texttt{18nh\_02047645} & 1(+), 7(-) & \texttt{6\_1}\\
\texttt{18nh\_02130615} & 2(-), 14(+) & \texttt{8\_20}\\
\texttt{18nh\_02133606} & 8(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_02165973} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_02308971} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_02323632} & 6(-), 14(+) & \texttt{8\_9}\\
\texttt{18nh\_02557586} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_02648779} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_02717530} & 6(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_02797097} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_02921774} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_03088999} & 1(-), 7(+) & \texttt{13n\_922}\\
\texttt{18nh\_03098867} & 2(+), 7(-) & \texttt{6\_1}\\
\texttt{18nh\_03135334} & 9(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_03135335} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_03135336} & 9(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_03135337} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_03139729} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_03139732} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_03228188} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_03314715} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_03320463} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_03465611} & 5(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_03492287} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_03644535} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_03644536} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_03690827} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_03772306} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_03772307} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_03833344} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_03846240} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_03846241} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_03889731} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_03890002} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_04005038} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_04081519} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_04161234} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_04186222} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_04186223} & 9(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_04267483} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_04280251} & 3(+), 8(-) & \texttt{13a\_1402}\\
\texttt{18nh\_04391199} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_04442629} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_04534730} & 5(+), 6(-) & \texttt{11n\_97}\\
\texttt{18nh\_04581707} & 10(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_04649899} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_04655397} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_04656632} & 4(-), 5(+) & \texttt{6\_1}\\
\texttt{18nh\_04656633} & 2(+), 6(-) & \texttt{12n\_802}\\
\texttt{18nh\_04657286} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_04692517} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_04761172} & 5(-) & \texttt{6\_1}\\
\texttt{18nh\_04891400} & 2(+), 14(-) & \texttt{6\_1}\\
\texttt{18nh\_04912632} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_04912633} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_04912780} & 0(+), 2(-) & \texttt{12a\_819}\\
\texttt{18nh\_04925346} & 3(-), 12(+) & \texttt{13n\_3803}\\
\texttt{18nh\_04939804} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_05003350} & 3(-), 12(+) & \texttt{8\_8}\\
\texttt{18nh\_05033427} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_05083880} & 8(-), 17(+) & \texttt{13n\_2069}\\
\texttt{18nh\_05107952} & 0(+), 9(-) & \texttt{11n\_97}\\
\texttt{18nh\_05122960} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_05127133} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_05186392} & 5(+), 10(-) & \texttt{11n\_132}\\
\texttt{18nh\_05203883} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_05213629} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_05253592} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{18nh\_05337273} & 2(+), 5(-) & \texttt{8\_8}\\
\texttt{18nh\_05367294} & 6(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_05407270} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_05461539} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_05463437} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_05474589} & 4(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_05490568} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_05515004} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_05593419} & 10(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_05593420} & 9(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_05634238} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_05641283} & 3(-), 14(+) & \texttt{13n\_3408}\\
\texttt{18nh\_05720209} & 1(+), 3(-) & \texttt{6\_1}\\
\texttt{18nh\_05778322} & 7(+), 16(-) & \texttt{6\_1}\\
\texttt{18nh\_05819940} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_05874066} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_05874067} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_05882069} & 3(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_05951723} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_05953040} & 0(+) & \texttt{11n\_42}\\
\texttt{18nh\_05953041} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_05953042} & 0(+) & \texttt{11n\_42}\\
\texttt{18nh\_05953043} & 0(+) & \texttt{11n\_42}\\
\texttt{18nh\_05987073} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_05992664} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_06026467} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_06026470} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_06026472} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_06026474} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_06034817} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_06064724} & 8(+), 16(-) & \texttt{10\_48}\\
\texttt{18nh\_06115695} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_06142084} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_06159670} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_06171284} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{18nh\_06189358} & 14(-) & \texttt{unknot}\\
\texttt{18nh\_06189359} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_06230378} & 14(-) & \texttt{unknot}\\
\texttt{18nh\_06233660} & 11(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_06238481} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_06401920} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_06404672} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_06571715} & 9(+) & \texttt{unknot}\\
\texttt{18nh\_06623254} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_06727552} & 2(-), 15(+) & \texttt{6\_1}\\
\texttt{18nh\_06740068} & 13(+) & \texttt{unknot}\\
\texttt{18nh\_06740069} & 17(+) & \texttt{unknot}\\
\texttt{18nh\_06772875} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_06827767} & 5(-), 14(+) & \texttt{11a\_326}\\
\texttt{18nh\_06830231} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_06850019} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_06956549} & 12(+) & \texttt{9\_27}\\
\texttt{18nh\_06962766} & 1(-), 7(+) & \texttt{12a\_1225}\\
\texttt{18nh\_07018522} & 5(-) & \texttt{6\_1}\\
\texttt{18nh\_07018523} & 13(-) & \texttt{6\_1}\\
\texttt{18nh\_07023155} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_07026892} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_07147158} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_07207805} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_07292850} & 0(+), 11(-) & \texttt{8\_8}\\
\texttt{18nh\_07299351} & 5(+), 15(-) & \texttt{9\_46}\\
\texttt{18nh\_07352050} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_07406140} & 3(-), 7(+) & \texttt{13n\_756}\\
\texttt{18nh\_07432140} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_07444853} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{18nh\_07546633} & 15(-) & \texttt{unknot}\\
\texttt{18nh\_07593111} & 3(-), 10(+) & \texttt{8\_8}\\
\texttt{18nh\_07616730} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_07636562} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_07641911} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_07648612} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_07664340} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{18nh\_07668859} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_07683510} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{18nh\_07718851} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_07722095} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_07795868} & 10(-) & \texttt{unknot}\\
\texttt{18nh\_07814910} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_07835101} & 4(+) & \texttt{11n\_42}\\
\texttt{18nh\_07835102} & 13(-) & \texttt{11n\_42}\\
\texttt{18nh\_07835103} & 14(+) & \texttt{11n\_42}\\
\texttt{18nh\_07835104} & 9(-) & \texttt{11n\_42}\\
\texttt{18nh\_08000173} & 5(-), 14(+) & \texttt{8\_8}\\
\texttt{18nh\_08020886} & 6(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_08121030} & 4(+), 8(-) & \texttt{6\_1}\\
\texttt{18nh\_08152069} & 13(-) & \texttt{unknot}\\
\texttt{18nh\_08161840} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_08197325} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_08239710} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_08304229} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_08364549} & 9(-) & \texttt{unknot}\\
\texttt{18nh\_08365555} & 2(-), 16(+) & \texttt{11a\_115}\\
\texttt{18nh\_08534051} & 4(+), 7(-) & \texttt{6\_1}\\
\texttt{18nh\_08582596} & 10(-) & \texttt{unknot}\\
\texttt{18nh\_08597472} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_08663417} & 2(-), 4(+) & \texttt{12n\_23}\\
\texttt{18nh\_08680456} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_08763026} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_09011122} & 13(-), 16(+) & \texttt{13n\_148}\\
\texttt{18nh\_09037779} & 3(-), 14(+) & \texttt{8\_8}\\
\texttt{18nh\_09037780} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_09069037} & 2(-), 7(+) & \texttt{6\_1}\\
\texttt{18nh\_09085985} & 11(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_09114129} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_09119784} & 9(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_09136988} & 5(-), 17(+) & \texttt{11n\_83}\\
\texttt{18nh\_09171263} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_09171813} & 11(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_09226690} & 5(+), 7(-) & \texttt{8\_20}\\
\texttt{18nh\_09254648} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_09283933} & 9(-) & \texttt{unknot}\\
\texttt{18nh\_09322745} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_09444557} & 1(-), 16(+) & \texttt{8\_9}\\
\texttt{18nh\_09518084} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_09664391} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_09748333} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_09753810} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_09799661} & 3(+), 15(-) & \texttt{9\_27}\\
\texttt{18nh\_09944006} & 8(+), 13(-) & \texttt{6\_1}\\
\texttt{18nh\_09944007} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_09971755} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_10038857} & 0(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_10067366} & 9(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_10121999} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_10123511} & 4(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_10176062} & 7(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_10215230} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_10250141} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_10377112} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_10543972} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_10557982} & 0(+), 12(-) & \texttt{11n\_39}\\
\texttt{18nh\_11066433} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_11254006} & 11(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_11307392} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_11491846} & 14(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_11659131} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_11976007} & 1(-), 10(+) & \texttt{8\_8}\\
\texttt{18nh\_12109119} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_12109120} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_12479665} & 4(-), 10(+) & \texttt{11n\_4}\\
\texttt{18nh\_12480199} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_12806464} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_12966024} & 2(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_13004467} & 10(+), 12(-) & \texttt{11n\_42}\\
\texttt{18nh\_13191608} & 2(+), 4(-) & \texttt{8\_9}\\
\texttt{18nh\_13414148} & 8(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_13515369} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_13528845} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_13633820} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_13661367} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_13688127} & 1(-), 17(+) & \texttt{9\_46}\\
\texttt{18nh\_13758618} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_13966196} & 4(+), 16(-) & \texttt{11n\_73}\\
\texttt{18nh\_14194042} & 7(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_14199939} & 13(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_14831468} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_15305214} & 6(-), 10(+) & \texttt{9\_46}\\
\texttt{18nh\_15442706} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_15917375} & 0(+), 2(-) & \texttt{12n\_462}\\
\texttt{18nh\_16053104} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_16056913} & 1(+), 12(-) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_01928489} & \texttt{0d05\_0\_0} & \texttt{1604\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02136160} & \texttt{1314\_0\_0} & \texttt{141b\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_02388759} & \texttt{1e18\_0\_0} & \texttt{0342\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_02676874} & \texttt{002a\_0\_0} & \texttt{1c23\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_02803202} & \texttt{0d0c\_0\_0} & \texttt{1422\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03112447} & \texttt{0435\_0\_0} & \texttt{0d09\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_03112448} & \texttt{0204\_0\_0} & \texttt{140d\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_03278526} & \texttt{0504\_0\_0} & \texttt{0e2c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03449081} & \texttt{0407\_0\_0} & \texttt{0a38\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03631996} & \texttt{0600\_0\_0} & \texttt{3041\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_03786327} & \texttt{0d0c\_0\_0} & \texttt{1045\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03786329} & \texttt{0d0c\_0\_0} & \texttt{1b2f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03936461} & \texttt{0538\_0\_0} & \texttt{063b\_0\_0} & \texttt{10\_48}\\
\texttt{18nh\_04034747} & \texttt{0504\_0\_0} & \texttt{0e2c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04266730} & \texttt{0500\_0\_0} & \texttt{0317\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04319261} & \texttt{0c07\_0\_0} & \texttt{1235\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_04604357} & \texttt{0a21\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04761522} & \texttt{1c27\_0\_0} & \texttt{1914\_0\_0} & \texttt{13n\_3847}\\
\texttt{18nh\_04981566} & \texttt{0d0c\_0\_0} & \texttt{2006\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_05903645} & \texttt{0500\_0\_0} & \texttt{0045\_0\_1} & \texttt{6\_1}\\
\texttt{18nh\_05907504} & \texttt{0600\_0\_0} & \texttt{192a\_0\_-1} & \texttt{8\_8}\\
\texttt{18nh\_06187800} & \texttt{0204\_0\_0} & \texttt{2b42\_0\_-1} & \texttt{8\_20}\\
\texttt{18nh\_06983084} & \texttt{020f\_0\_0} & \texttt{132c\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_07077146} & \texttt{0407\_0\_0} & \texttt{0337\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_07273754} & \texttt{0600\_0\_0} & \texttt{0745\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08080464} & \texttt{0905\_0\_0} & \texttt{243e\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08339043} & \texttt{080b\_0\_0} & \texttt{0100\_0\_0} & \texttt{11n\_67}\\
\texttt{18nh\_08896696} & \texttt{2140\_0\_0} & \texttt{080f\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_09386986} & \texttt{0e08\_0\_0} & \texttt{1a38\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_09483619} & \texttt{0504\_0\_0} & \texttt{171c\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_09577258} & \texttt{1918\_0\_0} & \texttt{0900\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_09589440} & \texttt{0500\_0\_0} & \texttt{3b03\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_10080091} & \texttt{0204\_0\_0} & \texttt{0b0e\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_10469825} & \texttt{0204\_0\_0} & \texttt{143d\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_11990428} & \texttt{040d\_0\_0} & \texttt{0908\_0\_0} & \texttt{11n\_73}\\
\texttt{18nh\_12407457} & \texttt{040d\_0\_0} & \texttt{0100\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12785792} & \texttt{080b\_0\_0} & \texttt{0920\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_12801067} & \texttt{0826\_0\_0} & \texttt{1605\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_12837965} & \texttt{0600\_0\_0} & \texttt{2d0f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_13178118} & \texttt{0908\_0\_0} & \texttt{1203\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_13222699} & \texttt{1324\_0\_0} & \texttt{111d\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_14319476} & \texttt{080b\_0\_0} & \texttt{0f25\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_15188034} & \texttt{0504\_0\_0} & \texttt{1535\_0\_0} & \texttt{unknot}\\
\end{longtable}

\phantomsection\label{sec:recovered-17nh6093996-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh6093996-exact-odd-pair} The knot \texttt{17nh\_6093996} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 11 and 57; the odd integral Bockstein alone leaves kernels of dimensions 4 and 28. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 10] of signs [-1, 1] lead to 6\_1, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh6093996_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0688}{\textsuperscript{\scriptsize\sffamily A0688}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001324729-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001324729-exact-odd-beta} The knot \texttt{19nh\_001324729} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 8] of signs [-1, 1] lead to unknot, with 20 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001324729_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0793}{\textsuperscript{\scriptsize\sffamily A0793}}.\end{proof}

\phantomsection\label{sec:recovered-18nh03337795-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh03337795-exact-odd-beta} The knot \texttt{18nh\_03337795} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0207\_0\_0 and merge 0b24\_0\_0 lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03337795_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0751}{\textsuperscript{\scriptsize\sffamily A0751}}.\end{proof}

\subsection{299 geometric genus-one upper bounds (\texorpdfstring{\texttt{18nh\_02670105}}{18nh\_02670105})}\label{sec:recovered-broad-299-further-0340-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 18 crossings), 299 upper bounds improve to one. For 248 knots use a native single crossing change or an opposite-sign pair, followed by 3,391 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 51 others use the marked oriented split and merge, followed by 710 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. One additional selected knot had bounded nondetection in the native switch and two-band searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{18nh\_02670105} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_02670106} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_04456298} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_04477958} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_04506859} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_04506860} & 13(+) & \texttt{11n\_42}\\
\texttt{18nh\_05072687} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_05311534} & 5(-), 17(+) & \texttt{8\_8}\\
\texttt{18nh\_05740943} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_06527973} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_06555751} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_06561966} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_06760831} & 8(-), 14(+) & \texttt{6\_1}\\
\texttt{18nh\_06800160} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_06992144} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_07038521} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_07256879} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_07301634} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_07445885} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_07503532} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_07524680} & 2(-), 17(+) & \texttt{8\_8}\\
\texttt{18nh\_07630821} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{18nh\_07733769} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_08060836} & 3(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_08344035} & 13(-) & \texttt{8\_20}\\
\texttt{18nh\_08534007} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_08811911} & 8(-), 16(+) & \texttt{11n\_73}\\
\texttt{18nh\_08883812} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_09307831} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_09603071} & 1(+), 4(-) & \texttt{11n\_74}\\
\texttt{18nh\_09696936} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_09826242} & 4(+) & \texttt{6\_1}\\
\texttt{18nh\_09826244} & 11(+) & \texttt{6\_1}\\
\texttt{18nh\_09826247} & 13(+) & \texttt{6\_1}\\
\texttt{18nh\_09868899} & 2(-), 12(+) & \texttt{12n\_802}\\
\texttt{18nh\_09874731} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_09943250} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_09976585} & 8(+), 13(-) & \texttt{11n\_97}\\
\texttt{18nh\_10066925} & 0(+), 12(-) & \texttt{10\_153}\\
\texttt{18nh\_10609348} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{18nh\_10944211} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_10954371} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_10994264} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_11176998} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_11177313} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_11177314} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_11213442} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_11294652} & 4(-), 10(+) & \texttt{8\_8}\\
\texttt{18nh\_11345167} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_11384949} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_11422080} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_11508435} & 4(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_11552464} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_11788239} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_11803751} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_11967114} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_12042595} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_12214653} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_12274990} & 8(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_12298264} & 0(+), 6(-) & \texttt{6\_1}\\
\texttt{18nh\_12304621} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_12304622} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_12710213} & 7(-), 17(+) & \texttt{8\_9}\\
\texttt{18nh\_12847965} & 2(+), 8(-) & \texttt{12a\_473}\\
\texttt{18nh\_12862460} & 4(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_13000463} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_13100632} & 8(-), 15(+) & \texttt{8\_9}\\
\texttt{18nh\_13247572} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_13333851} & 2(+), 10(-) & \texttt{6\_1}\\
\texttt{18nh\_13350686} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_13371984} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_13500786} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_13672929} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_13821387} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_13985711} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_14001155} & 4(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_14001156} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_14010886} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_14012393} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_14013879} & 11(-) & \texttt{unknot}\\
\texttt{18nh\_14040654} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_14104344} & 6(-), 12(+) & \texttt{6\_1}\\
\texttt{18nh\_14155733} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_14172660} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_14174192} & 3(+) & \texttt{unknot}\\
\texttt{18nh\_14235635} & 4(+), 14(-) & \texttt{6\_1}\\
\texttt{18nh\_14354240} & 10(+), 16(-) & \texttt{6\_1}\\
\texttt{18nh\_14415728} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_14420723} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_14424071} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_14541594} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_14556770} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_14676320} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_14679637} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_14726135} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_14871414} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_14984285} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_15014709} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_15051877} & 4(+), 8(-) & \texttt{8\_8}\\
\texttt{18nh\_15193346} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_15201186} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{18nh\_15215099} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_15291287} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_15300561} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_15327708} & 1(-) & \texttt{unknot}\\
\texttt{18nh\_15436351} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_15477394} & 1(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_15501537} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_15518967} & 9(-), 16(+) & \texttt{11a\_316}\\
\texttt{18nh\_15534917} & 4(+), 6(-) & \texttt{13n\_5031}\\
\texttt{18nh\_15662869} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_15703239} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_15801563} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_15810160} & 6(+), 12(-) & \texttt{6\_1}\\
\texttt{18nh\_15815420} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_15826691} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_15827598} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_16002472} & 14(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_16009057} & 16(+) & \texttt{unknot}\\
\texttt{18nh\_16022452} & 16(+) & \texttt{unknot}\\
\texttt{18nh\_16109720} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_16113271} & 17(-) & \texttt{unknot}\\
\texttt{18nh\_16256784} & 5(-), 8(+) & \texttt{6\_1}\\
\texttt{18nh\_16263085} & 0(+), 7(-) & \texttt{11a\_316}\\
\texttt{18nh\_16305336} & 15(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_16569209} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_16633946} & 2(+), 6(-) & \texttt{8\_8}\\
\texttt{18nh\_16633947} & 3(+), 15(-) & \texttt{8\_8}\\
\texttt{18nh\_16685857} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_16864007} & 5(-), 15(+) & \texttt{11n\_50}\\
\texttt{18nh\_16989958} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_17302210} & 2(-), 11(+) & \texttt{13n\_3905}\\
\texttt{18nh\_17359124} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_17375432} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_17397462} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_17404490} & 2(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_17420954} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_17440782} & 4(+), 7(-) & \texttt{11n\_50}\\
\texttt{18nh\_17458311} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_17524514} & 3(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_17582704} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{18nh\_17601652} & 2(-), 16(+) & \texttt{9\_46}\\
\texttt{18nh\_17609281} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_17712385} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_17741037} & 1(-), 12(+) & \texttt{8\_8}\\
\texttt{18nh\_17785295} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_17824923} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_17919635} & 5(-), 8(+) & \texttt{6\_1}\\
\texttt{18nh\_18000282} & 0(+), 1(-) & \texttt{13n\_3905}\\
\texttt{18nh\_18105607} & 2(+), 4(-) & \texttt{6\_1}\\
\texttt{18nh\_18220583} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_18241382} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_18325337} & 4(+), 9(-) & \texttt{6\_1}\\
\texttt{18nh\_18358549} & 10(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_18399629} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{18nh\_18469163} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_18539205} & 6(-), 16(+) & \texttt{11n\_74}\\
\texttt{18nh\_18770443} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_18908054} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_18999715} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_19064324} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_19130875} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_19215769} & 0(+), 1(-) & \texttt{12n\_23}\\
\texttt{18nh\_19259713} & 12(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_19262981} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_19284150} & 4(-), 5(+) & \texttt{8\_8}\\
\texttt{18nh\_19290151} & 10(-) & \texttt{unknot}\\
\texttt{18nh\_19431267} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{18nh\_19444735} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_19448689} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_19609493} & 0(+), 8(-) & \texttt{13n\_71}\\
\texttt{18nh\_19637282} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_19651111} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_19667727} & 3(-), 11(+) & \texttt{12a\_1105}\\
\texttt{18nh\_19690772} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_19894400} & 8(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_19901044} & 2(-), 16(+) & \texttt{13n\_3934}\\
\texttt{18nh\_19908795} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_19949503} & 2(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_20054441} & 10(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_20126153} & 5(+), 12(-) & \texttt{11a\_103}\\
\texttt{18nh\_20155927} & 0(+), 11(-) & \texttt{12n\_430}\\
\texttt{18nh\_20186038} & 1(-), 5(+) & \texttt{6\_1}\\
\texttt{18nh\_20222157} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_20261209} & 3(+), 12(-) & \texttt{8\_8}\\
\texttt{18nh\_20412812} & 1(-), 8(+) & \texttt{6\_1}\\
\texttt{18nh\_20516339} & 0(+), 16(-) & \texttt{6\_1}\\
\texttt{18nh\_20558570} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_20650466} & 7(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_20721503} & 15(-) & \texttt{unknot}\\
\texttt{18nh\_20841275} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_20855332} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_20915915} & 1(-), 7(+) & \texttt{12a\_221}\\
\texttt{18nh\_21766223} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_21943770} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_22023396} & 2(+), 3(-) & \texttt{11n\_139}\\
\texttt{18nh\_22118582} & 3(-) & \texttt{6\_1}\\
\texttt{18nh\_22192892} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_22194996} & 11(-) & \texttt{unknot}\\
\texttt{18nh\_22219473} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_22370539} & 11(+), 15(-) & \texttt{13n\_3272}\\
\texttt{18nh\_22471787} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{18nh\_22487857} & 0(+), 6(-) & \texttt{6\_1}\\
\texttt{18nh\_22878969} & 5(-) & \texttt{unknot}\\
\texttt{18nh\_23023121} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_23445368} & 7(-), 12(+) & \texttt{10\_153}\\
\texttt{18nh\_23625815} & 2(-), 16(+) & \texttt{8\_8}\\
\texttt{18nh\_23855085} & 2(-), 8(+) & \texttt{12n\_257}\\
\texttt{18nh\_24192022} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_24390903} & 4(-) & \texttt{unknot}\\
\texttt{18nh\_24414605} & 1(-), 15(+) & \texttt{11n\_39}\\
\texttt{18nh\_24553852} & 0(+), 14(-) & \texttt{11n\_74}\\
\texttt{18nh\_24597876} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{18nh\_24789497} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_24933246} & 4(+), 16(-) & \texttt{8\_8}\\
\texttt{18nh\_25081015} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_25254486} & 5(+), 8(-) & \texttt{6\_1}\\
\texttt{18nh\_25761289} & 17(+) & \texttt{unknot}\\
\texttt{18nh\_25933414} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_26213309} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_26222151} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_26384303} & 10(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_26452739} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_26639355} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_26713321} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_26717391} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_26902348} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_27014333} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_27561607} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_27922327} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_27933917} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_27958985} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_28399111} & 16(+) & \texttt{unknot}\\
\texttt{18nh\_28513249} & 1(+), 4(-) & \texttt{12n\_256}\\
\texttt{18nh\_28924653} & 3(-) & \texttt{11n\_42}\\
\texttt{18nh\_29111445} & 1(-), 8(+) & \texttt{6\_1}\\
\texttt{18nh\_29152529} & 6(+), 9(-) & \texttt{6\_1}\\
\texttt{18nh\_29751984} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_30145512} & 11(-), 13(+) & \texttt{11n\_4}\\
\texttt{18nh\_30213305} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_30213310} & 13(+) & \texttt{11n\_42}\\
\texttt{18nh\_30213311} & 0(+) & \texttt{11n\_42}\\
\texttt{18nh\_30380166} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_31069239} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_31088207} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_32988986} & 1(+), 8(-) & \texttt{12n\_66}\\
\texttt{18nh\_32992261} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_34463733} & 6(+), 8(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_02670109} & \texttt{2120\_0\_0} & \texttt{0544\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_03497145} & \texttt{0801\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_06269409} & \texttt{080b\_0\_0} & \texttt{133e\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_07211920} & \texttt{0a11\_0\_1} & \texttt{2d26\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_07270681} & \texttt{080b\_0\_0} & \texttt{1c29\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_07270682} & \texttt{0504\_0\_0} & \texttt{0638\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_07270683} & \texttt{2208\_0\_0} & \texttt{2f0c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_07474202} & \texttt{0207\_0\_0} & \texttt{0046\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_08140921} & \texttt{1001\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08140922} & \texttt{0708\_0\_0} & \texttt{3318\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_08589504} & \texttt{1c15\_0\_0} & \texttt{283e\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_09243900} & \texttt{0207\_0\_0} & \texttt{0100\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_11264096} & \texttt{0207\_0\_0} & \texttt{1021\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_11814817} & \texttt{0a03\_0\_0} & \texttt{033a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12261212} & \texttt{0d0c\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12514581} & \texttt{0500\_0\_0} & \texttt{0442\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_12727934} & \texttt{0d0c\_0\_0} & \texttt{0836\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_13363886} & \texttt{0504\_0\_0} & \texttt{1244\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_13363887} & \texttt{0504\_0\_0} & \texttt{0a44\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_13774726} & \texttt{0a0c\_0\_0} & \texttt{1618\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_14477851} & \texttt{093b\_0\_0} & \texttt{1944\_0\_0} & \texttt{13n\_1102}\\
\texttt{18nh\_15029570} & \texttt{2524\_0\_0} & \texttt{1417\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_15029571} & \texttt{1915\_0\_0} & \texttt{1918\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_15619833} & \texttt{002e\_0\_0} & \texttt{070b\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_16602782} & \texttt{0204\_0\_0} & \texttt{1918\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_16726328} & \texttt{0219\_0\_0} & \texttt{0504\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_17015443} & \texttt{0600\_0\_0} & \texttt{0945\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_17024967} & \texttt{002e\_0\_0} & \texttt{1f22\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_17320041} & \texttt{0819\_0\_0} & \texttt{261d\_0\_1} & \texttt{12n\_313}\\
\texttt{18nh\_17433413} & \texttt{1013\_0\_0} & \texttt{2b06\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_17708536} & \texttt{0708\_0\_0} & \texttt{0b3d\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_17846341} & \texttt{1e11\_0\_0} & \texttt{1135\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_18537422} & \texttt{0504\_0\_0} & \texttt{1e3d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_18843290} & \texttt{0631\_0\_0} & \texttt{431b\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_19177516} & \texttt{080b\_0\_0} & \texttt{250a\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_19386889} & \texttt{0204\_0\_0} & \texttt{2332\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_19760810} & \texttt{1514\_0\_0} & \texttt{2b47\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_20155925} & \texttt{1016\_0\_0} & \texttt{2120\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_20155926} & \texttt{2610\_0\_0} & \texttt{3405\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_20155928} & \texttt{0825\_0\_0} & \texttt{0d0a\_0\_-1} & \texttt{6\_1}\\
\texttt{18nh\_20241544} & \texttt{0717\_0\_0} & \texttt{252d\_0\_1} & \texttt{11n\_132}\\
\texttt{18nh\_20400795} & \texttt{0504\_0\_0} & \texttt{1023\_0\_1} & \texttt{8\_8}\\
\texttt{18nh\_20500968} & \texttt{0a05\_0\_0} & \texttt{0500\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_21115913} & \texttt{1110\_0\_0} & \texttt{1914\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_21137340} & \texttt{0c0f\_0\_0} & \texttt{2925\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_23437302} & \texttt{0c0f\_0\_0} & \texttt{1234\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_24866279} & \texttt{020c\_0\_0} & \texttt{1f23\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_24876088} & \texttt{1412\_0\_0} & \texttt{190d\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_25640371} & \texttt{0600\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_26671951} & \texttt{0b13\_0\_0} & \texttt{1225\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_27634289} & \texttt{001a\_0\_0} & \texttt{0207\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{299 geometric genus-one upper bounds (\texorpdfstring{\texttt{18nh\_00193248}}{18nh\_00193248})}\label{sec:recovered-broad-299-further-0345-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 18 crossings), 299 upper bounds improve to one. For 259 knots use a native single crossing change or an opposite-sign pair, followed by 3,630 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 40 others use the marked oriented split and merge, followed by 530 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. One additional selected knot had bounded nondetection in the native switch and two-band searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{18nh\_00193248} & 3(+) & \texttt{unknot}\\
\texttt{18nh\_00257422} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_00257425} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00260437} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00327647} & 1(-), 15(+) & \texttt{8\_9}\\
\texttt{18nh\_00355222} & 3(+), 7(-) & \texttt{8\_9}\\
\texttt{18nh\_00378000} & 4(-), 14(+) & \texttt{12n\_462}\\
\texttt{18nh\_00448735} & 3(+), 10(-) & \texttt{8\_9}\\
\texttt{18nh\_00497991} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_00497993} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_00673439} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_00739853} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_00874253} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_00976317} & 3(-), 14(+) & \texttt{10\_48}\\
\texttt{18nh\_01022297} & 3(+), 4(-) & \texttt{8\_9}\\
\texttt{18nh\_01092624} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_01092625} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_01256418} & 4(-), 13(+) & \texttt{8\_20}\\
\texttt{18nh\_01267934} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01267935} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_01267938} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_01267940} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01267941} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01267944} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_01466095} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_01466098} & 1(+), 8(-) & \texttt{6\_1}\\
\texttt{18nh\_01729914} & 11(-) & \texttt{unknot}\\
\texttt{18nh\_01729916} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_01729917} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_01729919} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_02017360} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_02050472} & 7(+), 13(-) & \texttt{12n\_318}\\
\texttt{18nh\_02072016} & 7(+), 8(-) & \texttt{6\_1}\\
\texttt{18nh\_02162086} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_02292314} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_02336252} & 4(-), 12(+) & \texttt{6\_1}\\
\texttt{18nh\_02451420} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_02563982} & 15(-), 17(+) & \texttt{8\_8}\\
\texttt{18nh\_02723890} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_02723891} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_02723892} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_02723893} & 9(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_02986018} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_03017513} & 1(-), 7(+) & \texttt{11a\_326}\\
\texttt{18nh\_03019250} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_03081170} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_03081171} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_03088998} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_03145403} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_03296630} & 9(+) & \texttt{unknot}\\
\texttt{18nh\_03317114} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_03438477} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_03549100} & 4(+) & \texttt{unknot}\\
\texttt{18nh\_03590139} & 4(+), 7(-) & \texttt{10\_48}\\
\texttt{18nh\_03607750} & 6(+), 9(-) & \texttt{8\_8}\\
\texttt{18nh\_03731628} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_03890003} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_03946211} & 0(+), 3(-) & \texttt{8\_9}\\
\texttt{18nh\_04084933} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_04372953} & 10(+), 17(-) & \texttt{13n\_3800}\\
\texttt{18nh\_04506851} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_04506852} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_04506856} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_04506857} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_04506858} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_04506861} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_04528209} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_04655396} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_04779119} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_04847301} & 0(+), 15(-) & \texttt{13n\_3830}\\
\texttt{18nh\_04961111} & 9(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_05072689} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_05072690} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_05126229} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_05137439} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_05137440} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_05184910} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_05232641} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_05294396} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_05294397} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_05337274} & 4(-), 7(+) & \texttt{8\_8}\\
\texttt{18nh\_05382592} & 8(+), 11(-) & \texttt{10\_155}\\
\texttt{18nh\_05390827} & 9(+), 12(-) & \texttt{11n\_172}\\
\texttt{18nh\_05463510} & 7(-), 15(+) & \texttt{8\_20}\\
\texttt{18nh\_05475618} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_05631975} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_05631976} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_05631977} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_05631979} & 13(-) & \texttt{unknot}\\
\texttt{18nh\_05874065} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_05874068} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_05992665} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_05992666} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_06026468} & 6(-) & \texttt{unknot}\\
\texttt{18nh\_06026469} & 6(-) & \texttt{unknot}\\
\texttt{18nh\_06026471} & 6(-) & \texttt{unknot}\\
\texttt{18nh\_06026473} & 6(-) & \texttt{unknot}\\
\texttt{18nh\_06572035} & 2(-), 12(+) & \texttt{10\_153}\\
\texttt{18nh\_06622975} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_06878276} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_07246506} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_07282856} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_07300476} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_07300477} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_07330338} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_07360979} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_07360981} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_07363276} & 2(-), 14(+) & \texttt{8\_8}\\
\texttt{18nh\_07514091} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_07714029} & 8(-) & \texttt{unknot}\\
\texttt{18nh\_07833808} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_08191816} & 15(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_08663419} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_08663420} & 12(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_08866559} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_09387237} & 1(-), 3(+) & \texttt{13a\_3518}\\
\texttt{18nh\_09483620} & 12(+), 13(-) & \texttt{11n\_97}\\
\texttt{18nh\_09584564} & 1(-), 6(+) & \texttt{8\_8}\\
\texttt{18nh\_09589439} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_09603070} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_09681551} & 1(+), 2(-) & \texttt{8\_8}\\
\texttt{18nh\_09811647} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_09835673} & 1(+), 3(-) & \texttt{8\_8}\\
\texttt{18nh\_10077248} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_10113649} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_10168448} & 12(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_10354768} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_10385047} & 1(-), 7(+) & \texttt{11n\_73}\\
\texttt{18nh\_10543001} & 9(+) & \texttt{unknot}\\
\texttt{18nh\_10688404} & 3(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_10785604} & 3(-), 13(+) & \texttt{8\_20}\\
\texttt{18nh\_11359196} & 0(+), 3(-) & \texttt{8\_20}\\
\texttt{18nh\_11404563} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_11556496} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_11592880} & 1(+), 17(-) & \texttt{8\_9}\\
\texttt{18nh\_11675118} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_11960337} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_12056740} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_12056746} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_12090612} & 1(-), 17(+) & \texttt{10\_155}\\
\texttt{18nh\_12385320} & 5(+), 11(-) & \texttt{8\_8}\\
\texttt{18nh\_12490037} & 4(+), 12(-) & \texttt{13n\_1019}\\
\texttt{18nh\_12837125} & 3(-), 8(+) & \texttt{8\_9}\\
\texttt{18nh\_12837693} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_13071056} & 6(+), 16(-) & \texttt{8\_9}\\
\texttt{18nh\_13150522} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_13191330} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_13338243} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_13338246} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_13414149} & 7(-), 16(+) & \texttt{6\_1}\\
\texttt{18nh\_13962290} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_13994700} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_14166920} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_14184513} & 1(-), 8(+) & \texttt{9\_46}\\
\texttt{18nh\_14331032} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_14472167} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_14472170} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_14472171} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_14505133} & 2(+), 11(-) & \texttt{9\_46}\\
\texttt{18nh\_14545960} & 1(-), 5(+) & \texttt{6\_1}\\
\texttt{18nh\_14662533} & 6(+), 13(-) & \texttt{6\_1}\\
\texttt{18nh\_14857850} & 3(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_14857851} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{18nh\_14917924} & 4(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_15074188} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_15675898} & 7(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_15744369} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_15744374} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_17056536} & 7(+) & \texttt{unknot}\\
\texttt{18nh\_17224361} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_17498836} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_17808054} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_18000280} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_18000281} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_18170235} & 2(-), 4(+) & \texttt{12n\_257}\\
\texttt{18nh\_18357894} & 3(+), 16(-) & \texttt{13n\_795}\\
\texttt{18nh\_18404213} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_18742258} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_19661013} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_19661863} & 4(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_19747564} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_19781771} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{18nh\_19832314} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_19832318} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_19901042} & 4(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_19901043} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_19923294} & 4(-), 17(+) & \texttt{10\_153}\\
\texttt{18nh\_20022808} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_20335562} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_20452856} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_20514014} & 14(-) & \texttt{unknot}\\
\texttt{18nh\_20901084} & 5(+) & \texttt{unknot}\\
\texttt{18nh\_21023804} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{18nh\_21137953} & 1(-), 12(+) & \texttt{10\_48}\\
\texttt{18nh\_21361357} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_21507400} & 2(-), 13(+) & \texttt{10\_99}\\
\texttt{18nh\_21547450} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_21717906} & 10(-) & \texttt{8\_20}\\
\texttt{18nh\_22471784} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_22471786} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_22621601} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_23023120} & 6(-), 10(+) & \texttt{9\_46}\\
\texttt{18nh\_23023123} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_23197064} & 15(+) & \texttt{unknot}\\
\texttt{18nh\_23364305} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_23364822} & 3(+) & \texttt{unknot}\\
\texttt{18nh\_23430613} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_23627777} & 3(+) & \texttt{unknot}\\
\texttt{18nh\_23801911} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_24591999} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_25262813} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_25262814} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_25378635} & 10(-) & \texttt{unknot}\\
\texttt{18nh\_25399592} & 4(+), 15(-) & \texttt{13n\_3725}\\
\texttt{18nh\_25585778} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_26079783} & 12(+) & \texttt{unknot}\\
\texttt{18nh\_27014332} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_27100022} & 14(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_27305522} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_27305523} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_27305524} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_27305526} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_27429823} & 7(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_28107230} & 2(-) & \texttt{unknot}\\
\texttt{18nh\_28789782} & 6(+) & \texttt{unknot}\\
\texttt{18nh\_28922387} & 1(+), 10(-) & \texttt{12n\_702}\\
\texttt{18nh\_28938202} & 3(-), 9(+) & \texttt{8\_9}\\
\texttt{18nh\_29040532} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_29045380} & 1(+) & \texttt{unknot}\\
\texttt{18nh\_29381405} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_29501371} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_29925758} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_29982941} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_30083500} & 8(-), 16(+) & \texttt{10\_137}\\
\texttt{18nh\_30972655} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_31338753} & 5(+) & \texttt{unknot}\\
\texttt{18nh\_31338754} & 16(-) & \texttt{unknot}\\
\texttt{18nh\_31338755} & 2(+) & \texttt{unknot}\\
\texttt{18nh\_31886768} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_32312586} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_33201160} & 12(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_33469004} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_33539906} & 10(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_33757641} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_33757645} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_33757646} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_33914214} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{18nh\_33974534} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_34019271} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_34517635} & 4(+) & \texttt{11n\_42}\\
\texttt{18nh\_34815717} & 0(+), 12(-) & \texttt{11n\_4}\\
\texttt{18nh\_34815718} & 0(+), 3(-) & \texttt{11n\_4}\\
\texttt{18nh\_37164899} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_37209081} & 10(+) & \texttt{11n\_42}\\
\texttt{18nh\_37626296} & 15(-) & \texttt{unknot}\\
\texttt{18nh\_37928460} & 5(+), 9(-) & \texttt{6\_1}\\
\texttt{18nh\_38314092} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_38395731} & 17(+) & \texttt{unknot}\\
\texttt{18nh\_38959407} & 9(+), 11(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_00017952} & \texttt{0207\_0\_0} & \texttt{0028\_0\_1} & \texttt{10\_48}\\
\texttt{18nh\_01247276} & \texttt{1110\_0\_0} & \texttt{0b1c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02065346} & \texttt{0f37\_0\_0} & \texttt{1d01\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02065348} & \texttt{0f0e\_0\_0} & \texttt{0e46\_0\_1} & \texttt{8\_20}\\
\texttt{18nh\_02559206} & \texttt{070b\_0\_0} & \texttt{223c\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02619947} & \texttt{1718\_0\_0} & \texttt{101f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_02862512} & \texttt{080b\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{12a\_1119}\\
\texttt{18nh\_02895195} & \texttt{0204\_0\_0} & \texttt{0d26\_0\_-1} & \texttt{10\_155}\\
\texttt{18nh\_03786328} & \texttt{0d0c\_0\_0} & \texttt{282b\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_03786330} & \texttt{0d0c\_0\_0} & \texttt{1545\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_04409887} & \texttt{080b\_0\_0} & \texttt{1618\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_05122962} & \texttt{372e\_0\_0} & \texttt{3312\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_05187640} & \texttt{0a0c\_0\_0} & \texttt{1924\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_05331431} & \texttt{0504\_0\_0} & \texttt{0e03\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_05724954} & \texttt{0504\_0\_0} & \texttt{2042\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_05885090} & \texttt{002a\_0\_0} & \texttt{070b\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_07888660} & \texttt{093d\_0\_0} & \texttt{150f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08106452} & \texttt{023c\_0\_0} & \texttt{0029\_0\_1} & \texttt{10\_155}\\
\texttt{18nh\_08366893} & \texttt{0207\_0\_0} & \texttt{0100\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08483773} & \texttt{001a\_0\_0} & \texttt{0238\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08857608} & \texttt{022c\_0\_0} & \texttt{000d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_09184933} & \texttt{0a21\_0\_0} & \texttt{3313\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_09383851} & \texttt{0207\_0\_0} & \texttt{0641\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12521830} & \texttt{0204\_0\_0} & \texttt{0407\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12589718} & \texttt{0218\_0\_0} & \texttt{2017\_0\_1} & \texttt{6\_1}\\
\texttt{18nh\_12589719} & \texttt{0504\_0\_0} & \texttt{2b3f\_0\_1} & \texttt{13a\_222}\\
\texttt{18nh\_12844445} & \texttt{0801\_0\_0} & \texttt{1836\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_12844447} & \texttt{0801\_0\_0} & \texttt{2c1d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_13328719} & \texttt{0e00\_0\_0} & \texttt{0941\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_16121495} & \texttt{0207\_0\_0} & \texttt{0635\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_17995207} & \texttt{0847\_0\_0} & \texttt{1f3b\_0\_0} & \texttt{12n\_440}\\
\texttt{18nh\_18973696} & \texttt{1016\_0\_0} & \texttt{0347\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_19348480} & \texttt{1013\_0\_0} & \texttt{1c31\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_20955112} & \texttt{0019\_0\_0} & \texttt{1338\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_20955113} & \texttt{0504\_0\_0} & \texttt{0f13\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_22110955} & \texttt{080b\_0\_0} & \texttt{031d\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_24423893} & \texttt{0600\_0\_0} & \texttt{3501\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_25258755} & \texttt{081b\_0\_0} & \texttt{0d0a\_0\_0} & \texttt{11n\_73}\\
\texttt{18nh\_28347574} & \texttt{1c1f\_0\_0} & \texttt{3006\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_32487949} & \texttt{080e\_0\_0} & \texttt{1918\_0\_0} & \texttt{6\_1}\\
\end{longtable}

\subsection{A further 301 geometric genus-one upper bounds}\label{sec:recovered-broad-301-further-0355-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 18 crossings), 301 upper bounds improve to one. For 260 knots use a native single crossing change or an opposite-sign pair, followed by 3,778 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 41 others use the marked oriented split and merge, followed by 576 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. Two additional selected knots had bounded nondetection in the native switch and two-band searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{18nh\_03497144} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_03497146} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_03497148} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_04725575} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_04725576} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{18nh\_04725577} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_04725579} & 5(-), 14(+) & \texttt{11n\_42}\\
\texttt{18nh\_06800159} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_07097041} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_07097042} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_07097043} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_07097044} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_07097045} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_07097047} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_07097048} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_07097049} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_08355756} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_08355757} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_08355758} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_08355761} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_08355764} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_08355765} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_08582880} & 4(+) & \texttt{8\_9}\\
\texttt{18nh\_08582881} & 13(+) & \texttt{8\_9}\\
\texttt{18nh\_08582882} & 16(+) & \texttt{8\_9}\\
\texttt{18nh\_08582884} & 13(-) & \texttt{8\_9}\\
\texttt{18nh\_08582885} & 6(-) & \texttt{8\_9}\\
\texttt{18nh\_08582887} & 4(+) & \texttt{8\_9}\\
\texttt{18nh\_08582888} & 14(+) & \texttt{8\_9}\\
\texttt{18nh\_08582890} & 3(+) & \texttt{8\_9}\\
\texttt{18nh\_08919180} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_11177312} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_11177315} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_11177316} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_11177320} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_11177321} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_11177322} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_12056739} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_12056742} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_12056745} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_12056747} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_12056749} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_12056750} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_12383675} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_12490036} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_12767663} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_12837694} & 13(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_12987565} & 0(+), 1(-) & \texttt{13a\_3518}\\
\texttt{18nh\_12987566} & 0(+), 1(-) & \texttt{13a\_3518}\\
\texttt{18nh\_13338242} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_13338245} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_13338248} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_13338249} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{18nh\_13338251} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_13338252} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_13752561} & 7(-), 16(+) & \texttt{13n\_4474}\\
\texttt{18nh\_14134707} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_14134708} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_14134709} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_14134710} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_14134713} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_14134716} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_14505134} & 0(+), 12(-) & \texttt{8\_9}\\
\texttt{18nh\_14505135} & 0(+), 9(-) & \texttt{8\_9}\\
\texttt{18nh\_14679636} & 0(+), 3(-) & \texttt{8\_8}\\
\texttt{18nh\_15300560} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_15744367} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_15744368} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_15744370} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_15744371} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_15744373} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_15744376} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_16473464} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_16473465} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{18nh\_16606561} & 0(+), 11(-) & \texttt{13a\_1729}\\
\texttt{18nh\_17079962} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_17614924} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_17771132} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_18204414} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_18363069} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_18448675} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_18755527} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_19215770} & 2(-), 7(+) & \texttt{12n\_430}\\
\texttt{18nh\_19215771} & 10(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_19832309} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_19832312} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_19832313} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_19832316} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_19832317} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_19832319} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_20012069} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_20022805} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_20022806} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_20022810} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_20366919} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_20514013} & 17(-) & \texttt{unknot}\\
\texttt{18nh\_20514015} & 14(-) & \texttt{unknot}\\
\texttt{18nh\_20733876} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_20987040} & 1(+), 4(-) & \texttt{9\_27}\\
\texttt{18nh\_21573475} & 1(-), 4(+) & \texttt{9\_27}\\
\texttt{18nh\_21573476} & 8(+), 16(-) & \texttt{9\_27}\\
\texttt{18nh\_21573477} & 8(-), 15(+) & \texttt{9\_27}\\
\texttt{18nh\_21647172} & 16(+) & \texttt{8\_20}\\
\texttt{18nh\_21658454} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_21671149} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_22618178} & 4(+), 6(-) & \texttt{8\_8}\\
\texttt{18nh\_23073824} & 2(+), 5(-) & \texttt{6\_1}\\
\texttt{18nh\_23150516} & 11(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_23197210} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_24158946} & 1(+), 16(-) & \texttt{8\_9}\\
\texttt{18nh\_24457023} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_24553853} & 1(+), 11(-) & \texttt{8\_8}\\
\texttt{18nh\_25111972} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{18nh\_25262806} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_25262809} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_25262810} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_25262811} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_25262812} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_25262815} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_25356664} & 11(+), 17(-) & \texttt{6\_1}\\
\texttt{18nh\_25387372} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_25393134} & 14(+) & \texttt{unknot}\\
\texttt{18nh\_25399593} & 12(-), 13(+) & \texttt{6\_1}\\
\texttt{18nh\_25399594} & 9(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_25484528} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{18nh\_25562174} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_25671677} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_25671678} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_25671680} & 5(+) & \texttt{11n\_42}\\
\texttt{18nh\_25671683} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_25671684} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_25671685} & 5(+) & \texttt{11n\_42}\\
\texttt{18nh\_25671686} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{18nh\_25671687} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_25671690} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_25671691} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_25671692} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_25671693} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_25671696} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{18nh\_25671697} & 10(+) & \texttt{11n\_42}\\
\texttt{18nh\_25671698} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_25671699} & 8(+) & \texttt{11n\_42}\\
\texttt{18nh\_25933413} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_25933415} & 4(+), 12(-) & \texttt{11n\_172}\\
\texttt{18nh\_26215697} & 4(+), 12(-) & \texttt{12a\_427}\\
\texttt{18nh\_26384302} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_26384305} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_26712033} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_26797332} & 11(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_26824327} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_27037524} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_27037760} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_27051445} & 9(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_27205053} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_27288098} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_27423037} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_27489630} & 0(+), 11(-) & \texttt{11n\_4}\\
\texttt{18nh\_27555724} & 2(-), 15(+) & \texttt{9\_41}\\
\texttt{18nh\_27651001} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_27822108} & 11(-) & \texttt{unknot}\\
\texttt{18nh\_27927488} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_27933918} & 1(+), 5(-) & \texttt{8\_20}\\
\texttt{18nh\_27933920} & 12(-), 14(+) & \texttt{unknot}\\
\texttt{18nh\_28201820} & 0(+), 15(-) & \texttt{6\_1}\\
\texttt{18nh\_28241431} & 0(+), 14(-) & \texttt{6\_1}\\
\texttt{18nh\_28247626} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_28821026} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_28924651} & 5(-), 13(+) & \texttt{9\_41}\\
\texttt{18nh\_28924654} & 5(-), 9(+) & \texttt{9\_41}\\
\texttt{18nh\_29121353} & 0(+), 11(-) & \texttt{13a\_1484}\\
\texttt{18nh\_29140612} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_29152527} & 6(+), 16(-) & \texttt{6\_1}\\
\texttt{18nh\_29152528} & 5(-), 7(+) & \texttt{6\_1}\\
\texttt{18nh\_29338834} & 6(-), 10(+) & \texttt{10\_155}\\
\texttt{18nh\_29753593} & 1(+), 17(-) & \texttt{11a\_28}\\
\texttt{18nh\_29788690} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_29927571} & 7(-) & \texttt{unknot}\\
\texttt{18nh\_29927572} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_30074417} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_30083501} & 10(-), 13(+) & \texttt{12n\_268}\\
\texttt{18nh\_30083503} & 2(-), 13(+) & \texttt{12n\_268}\\
\texttt{18nh\_30213306} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_30213307} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{18nh\_30213308} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_30213309} & 0(+), 3(-) & \texttt{13n\_2940}\\
\texttt{18nh\_30363986} & 8(+), 14(-) & \texttt{9\_41}\\
\texttt{18nh\_30380167} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_30399914} & 11(+) & \texttt{unknot}\\
\texttt{18nh\_30442878} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{18nh\_30549934} & 8(+), 13(-) & \texttt{10\_153}\\
\texttt{18nh\_30645108} & 1(+), 13(-) & \texttt{6\_1}\\
\texttt{18nh\_30905721} & 10(+) & \texttt{unknot}\\
\texttt{18nh\_30970327} & 5(-), 15(+) & \texttt{13a\_2486}\\
\texttt{18nh\_30999445} & 0(+), 2(-) & \texttt{12a\_245}\\
\texttt{18nh\_31069238} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{18nh\_31069240} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_31088205} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_31088208} & 2(-), 13(+) & \texttt{13n\_3110}\\
\texttt{18nh\_31309279} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_31315460} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{18nh\_31681359} & 1(+) & \texttt{unknot}\\
\texttt{18nh\_31717715} & 0(+), 16(-) & \texttt{13n\_3535}\\
\texttt{18nh\_31724837} & 4(-), 9(+) & \texttt{6\_1}\\
\texttt{18nh\_31741576} & 0(+) & \texttt{11a\_326}\\
\texttt{18nh\_32725779} & 4(-), 12(+) & \texttt{8\_8}\\
\texttt{18nh\_32777209} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_32777210} & 0(+), 3(-) & \texttt{13a\_1693}\\
\texttt{18nh\_32777211} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_33082017} & 1(-) & \texttt{unknot}\\
\texttt{18nh\_33127157} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{18nh\_33176259} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_33251034} & 0(+) & \texttt{unknot}\\
\texttt{18nh\_33367045} & 3(-), 16(+) & \texttt{8\_20}\\
\texttt{18nh\_33469002} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_33469003} & 8(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_33757642} & 6(-), 11(+) & \texttt{9\_46}\\
\texttt{18nh\_33757643} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_33757644} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_33757647} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{18nh\_33860899} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{18nh\_33860900} & 1(-), 3(+) & \texttt{13a\_3264}\\
\texttt{18nh\_33860901} & 0(+), 2(-) & \texttt{13a\_3264}\\
\texttt{18nh\_33914212} & 6(-), 11(+) & \texttt{8\_8}\\
\texttt{18nh\_33914215} & 1(-), 4(+) & \texttt{8\_8}\\
\texttt{18nh\_34037929} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_34199124} & 0(+), 16(-) & \texttt{11n\_42}\\
\texttt{18nh\_34253310} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{18nh\_34254233} & 15(+), 16(-) & \texttt{8\_8}\\
\texttt{18nh\_34418995} & 8(+) & \texttt{unknot}\\
\texttt{18nh\_34517632} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{18nh\_34517634} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{18nh\_34668461} & 1(+), 13(-) & \texttt{10\_75}\\
\texttt{18nh\_34784952} & 17(-) & \texttt{unknot}\\
\texttt{18nh\_34974471} & 8(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_35789580} & 2(-), 4(+) & \texttt{13a\_4446}\\
\texttt{18nh\_35860183} & 0(+), 6(-) & \texttt{6\_1}\\
\texttt{18nh\_35941372} & 11(+), 13(-) & \texttt{unknot}\\
\texttt{18nh\_35941373} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_35941374} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_35941375} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_35941376} & 8(-), 11(+) & \texttt{8\_20}\\
\texttt{18nh\_35941378} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{18nh\_35941379} & 8(-), 11(+) & \texttt{8\_20}\\
\texttt{18nh\_36416104} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{18nh\_37209082} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{18nh\_37209084} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{18nh\_37241199} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{18nh\_37616590} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_37626298} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_37626299} & 12(-) & \texttt{unknot}\\
\texttt{18nh\_37869219} & 1(-), 10(+) & \texttt{9\_41}\\
\texttt{18nh\_38265834} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{18nh\_38314089} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{18nh\_38314091} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{18nh\_38395729} & 17(+) & \texttt{unknot}\\
\texttt{18nh\_38395730} & 17(+) & \texttt{unknot}\\
\texttt{18nh\_38959405} & 10(+), 17(-) & \texttt{unknot}\\
\texttt{18nh\_38959408} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{18nh\_39284596} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{18nh\_39284597} & 2(-), 6(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{18nh\_03482729} & \texttt{0207\_0\_0} & \texttt{160d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_08355762} & \texttt{0f12\_0\_0} & \texttt{171a\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_08355766} & \texttt{0801\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_08919181} & \texttt{0500\_0\_0} & \texttt{030f\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_08992672} & \texttt{0725\_0\_0} & \texttt{161b\_0\_1} & \texttt{8\_9}\\
\texttt{18nh\_08992673} & \texttt{1a06\_0\_-1} & \texttt{4023\_0\_1} & \texttt{10\_48}\\
\texttt{18nh\_08992674} & \texttt{262a\_0\_-1} & \texttt{3c17\_0\_1} & \texttt{10\_48}\\
\texttt{18nh\_08992675} & \texttt{080b\_0\_0} & \texttt{343f\_0\_1} & \texttt{10\_153}\\
\texttt{18nh\_12490033} & \texttt{0a05\_0\_1} & \texttt{472a\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_12490034} & \texttt{0011\_0\_1} & \texttt{4724\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_14134706} & \texttt{0801\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_14134715} & \texttt{0f12\_0\_0} & \texttt{171a\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_15215497} & \texttt{080b\_0\_0} & \texttt{233c\_0\_-1} & \texttt{8\_20}\\
\texttt{18nh\_17959071} & \texttt{080e\_0\_0} & \texttt{1417\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_17959072} & \texttt{0a41\_0\_0} & \texttt{0805\_0\_1} & \texttt{8\_20}\\
\texttt{18nh\_21244863} & \texttt{0812\_0\_0} & \texttt{1d35\_0\_0} & \texttt{8\_8}\\
\texttt{18nh\_21244864} & \texttt{0e10\_0\_0} & \texttt{0535\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_22449604} & \texttt{0500\_0\_0} & \texttt{0935\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_23665372} & \texttt{0903\_0\_0} & \texttt{0e33\_0\_0} & \texttt{13n\_513}\\
\texttt{18nh\_24467169} & \texttt{0d0a\_0\_0} & \texttt{162c\_0\_0} & \texttt{8\_9}\\
\texttt{18nh\_24553854} & \texttt{181b\_0\_0} & \texttt{273e\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_26310058} & \texttt{0708\_0\_0} & \texttt{0c16\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_26880222} & \texttt{080b\_0\_0} & \texttt{1b3c\_0\_-1} & \texttt{6\_1}\\
\texttt{18nh\_26880223} & \texttt{0219\_0\_0} & \texttt{0504\_0\_0} & \texttt{6\_1}\\
\texttt{18nh\_27949101} & \texttt{0f16\_0\_0} & \texttt{0d0a\_0\_-1} & \texttt{8\_8}\\
\texttt{18nh\_28031426} & \texttt{0207\_0\_0} & \texttt{0100\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_28215147} & \texttt{0518\_0\_0} & \texttt{3a17\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_28347571} & \texttt{0a05\_0\_0} & \texttt{341b\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_28347573} & \texttt{211c\_0\_0} & \texttt{0500\_0\_-1} & \texttt{unknot}\\
\texttt{18nh\_28985524} & \texttt{0504\_0\_0} & \texttt{0045\_0\_1} & \texttt{13n\_3900}\\
\texttt{18nh\_29333829} & \texttt{1d1c\_0\_0} & \texttt{100d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_29333831} & \texttt{0d0a\_0\_0} & \texttt{1235\_0\_1} & \texttt{12n\_23}\\
\texttt{18nh\_29333832} & \texttt{2524\_0\_0} & \texttt{2846\_0\_0} & \texttt{10\_155}\\
\texttt{18nh\_30759565} & \texttt{072d\_0\_0} & \texttt{0500\_0\_-1} & \texttt{6\_1}\\
\texttt{18nh\_31147095} & \texttt{0207\_0\_0} & \texttt{0100\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_31435488} & \texttt{0407\_0\_0} & \texttt{033f\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_34321798} & \texttt{0c0f\_0\_0} & \texttt{043d\_0\_1} & \texttt{unknot}\\
\texttt{18nh\_35860182} & \texttt{0c0a\_0\_0} & \texttt{2a18\_0\_0} & \texttt{8\_20}\\
\texttt{18nh\_36524146} & \texttt{2912\_0\_-1} & \texttt{0824\_0\_1} & \texttt{12n\_782}\\
\texttt{18nh\_36623093} & \texttt{1016\_0\_0} & \texttt{1f44\_0\_0} & \texttt{unknot}\\
\texttt{18nh\_36623094} & \texttt{0831\_0\_1} & \texttt{0c47\_0\_1} & \texttt{8\_20}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_000004269}}{19nh\_000004269})}\label{sec:recovered-broad-300-further-0400-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 229 knots use a native single crossing change or an opposite-sign pair, followed by 3,357 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 71 others use the marked oriented split and merge, followed by 1057 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000004269} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_000017080} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_000023597} & 9(-), 10(+) & \texttt{11n\_97}\\
\texttt{19nh\_000023843} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_000027384} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_000029247} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_000037079} & 4(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_000038223} & 11(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_000039198} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000041455} & 7(+), 16(-) & \texttt{10\_140}\\
\texttt{19nh\_000047723} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000051202} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000053638} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_000054193} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000057204} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_000057240} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_000063025} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_000126750} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_000129769} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_000170618} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000174774} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_000226357} & 10(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000297288} & 14(+) & \texttt{11a\_201}\\
\texttt{19nh\_000575280} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_000732573} & 0(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_000941103} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000979762} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000988752} & 2(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_001010267} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_001104557} & 4(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_001473963} & 4(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_001488211} & 12(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_001543409} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_001546058} & 0(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_001650096} & 1(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_001653229} & 10(-) & \texttt{11n\_39}\\
\texttt{19nh\_001720244} & 13(-), 18(+) & \texttt{10\_140}\\
\texttt{19nh\_001750624} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001752298} & 0(+), 2(-) & \texttt{11a\_103}\\
\texttt{19nh\_001754619} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_001813261} & 1(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_001863013} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_001881536} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_001992490} & 3(-), 11(+) & \texttt{8\_8}\\
\texttt{19nh\_002005276} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_002094969} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002131366} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_002323228} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_002323230} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_002458256} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_002489711} & 3(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_002490438} & 0(+), 2(-) & \texttt{8\_8}\\
\texttt{19nh\_002503283} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_002531592} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_002584574} & 10(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_002628765} & 1(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_002637698} & 3(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_002716751} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_002722436} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_002769162} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_002792691} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_002844013} & 0(-), 7(+) & \texttt{11n\_97}\\
\texttt{19nh\_002908545} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_002949953} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_002950545} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_003058095} & 13(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_003073538} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_003085403} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_003178170} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_003197767} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_003207997} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_003237076} & 1(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_003285249} & 5(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_003295838} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_003301234} & 8(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_003354983} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_003463789} & 5(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_003485892} & 3(+) & \texttt{6\_1}\\
\texttt{19nh\_003490000} & 4(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_003511320} & 4(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_003593869} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_003599327} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_003604399} & 6(+), 15(-) & \texttt{12n\_51}\\
\texttt{19nh\_003608817} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_003636034} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_003643273} & 13(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_003644443} & 7(+) & \texttt{6\_1}\\
\texttt{19nh\_003650648} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_003706572} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_003747365} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003791355} & 7(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_003886130} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_003938181} & 8(+) & \texttt{13n\_1019}\\
\texttt{19nh\_003938882} & 5(-), 8(+) & \texttt{8\_9}\\
\texttt{19nh\_003980133} & 0(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_004012739} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_004035445} & 14(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_004087576} & 15(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_004126120} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_004126121} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_004169890} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_004196523} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_004217051} & 8(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_004248525} & 6(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_004260875} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_004342079} & 6(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_004376413} & 0(-), 1(+) & \texttt{6\_1}\\
\texttt{19nh\_004438263} & 11(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_004551309} & 1(-), 3(+) & \texttt{8\_8}\\
\texttt{19nh\_004609756} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_004636227} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_004743702} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_004793668} & 10(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_004837636} & 2(-), 5(+) & \texttt{13a\_1096}\\
\texttt{19nh\_004847679} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004877499} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_004893368} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_004915906} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004969071} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_005030212} & 4(-) & \texttt{8\_20}\\
\texttt{19nh\_005056698} & 2(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_005146434} & 10(+), 14(-) & \texttt{9\_46}\\
\texttt{19nh\_005248778} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_005279106} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005380907} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_005401115} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_005405546} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_005437519} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_005499717} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_005630074} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_005728782} & 11(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_005785740} & 15(-) & \texttt{13n\_3865}\\
\texttt{19nh\_005811461} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_005866933} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_005881316} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_005892232} & 8(-) & \texttt{11n\_116}\\
\texttt{19nh\_005917526} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_005969337} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_005981101} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_006132047} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_006144348} & 2(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_006214384} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006401170} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_006409988} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_006472982} & 3(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_006484992} & 9(+), 15(-) & \texttt{9\_46}\\
\texttt{19nh\_006611851} & 0(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_006612383} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_006614370} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006709684} & 3(-), 7(+) & \texttt{10\_3}\\
\texttt{19nh\_006825730} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_006833484} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006833486} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_006892269} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_006949780} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_006955372} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_006971371} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_006988382} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_007005229} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_007268632} & 1(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_007269618} & 0(+), 4(-) & \texttt{11a\_165}\\
\texttt{19nh\_007376176} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_007517254} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_007552164} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_007591742} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_007606766} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_007610273} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_007631694} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_007745243} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_007854135} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_007877042} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_007878953} & 2(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_007931470} & 8(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_008033496} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_008034727} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_008182801} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_008398526} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_008401741} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_008658592} & 12(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_008715869} & 0(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_008827180} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_008992553} & 9(-), 14(+) & \texttt{13n\_4591}\\
\texttt{19nh\_009079746} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_009175837} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_009846313} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_009936435} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_009993066} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_010131995} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_010213556} & 9(-), 15(+) & \texttt{12n\_462}\\
\texttt{19nh\_010432000} & 16(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_010545244} & 8(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_010585562} & 2(-), 12(+) & \texttt{13n\_3932}\\
\texttt{19nh\_010594639} & 5(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_010607458} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_010733760} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_010855715} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_010923532} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_010975458} & 9(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_011034549} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_011035228} & 10(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_011058627} & 10(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_011164744} & 1(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_011176128} & 3(+), 7(-) & \texttt{8\_20}\\
\texttt{19nh\_011180677} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_011254614} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_011267337} & 7(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_011312225} & 1(-), 10(+) & \texttt{12n\_838}\\
\texttt{19nh\_011446896} & 0(+) & \texttt{11n\_39}\\
\texttt{19nh\_011652396} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_011725397} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_011793310} & 10(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_012294615} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_012323072} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_012500170} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_012831583} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_013118811} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_013159653} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_013224007} & 3(-) & \texttt{11n\_42}\\
\texttt{19nh\_013573844} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_013838137} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_015825101} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_016318779} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_016474239} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_016733564} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_016985026} & 6(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_017372787} & 8(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_018897978} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_021684729} & 1(-), 4(+) & \texttt{11n\_4}\\
\texttt{19nh\_021954468} & 4(+), 13(-) & \texttt{10\_153}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_000040559} & \texttt{0100\_0\_0} & \texttt{1915\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000042241} & \texttt{0504\_0\_0} & \texttt{1c4a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000049911} & \texttt{0100\_0\_0} & \texttt{0d1d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000082788} & \texttt{0501\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000160111} & \texttt{080b\_0\_0} & \texttt{2741\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_000176587} & \texttt{080b\_0\_0} & \texttt{2d45\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000211401} & \texttt{1439\_0\_1} & \texttt{2120\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000263216} & \texttt{0100\_0\_0} & \texttt{1d14\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_000474704} & \texttt{000f\_0\_0} & \texttt{1918\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_000661894} & \texttt{0908\_0\_0} & \texttt{1a3c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_001209626} & \texttt{1915\_0\_0} & \texttt{0d4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001488210} & \texttt{0307\_0\_0} & \texttt{0e1d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002492221} & \texttt{0003\_0\_0} & \texttt{043a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002894100} & \texttt{0100\_0\_0} & \texttt{2625\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_003066917} & \texttt{0a04\_0\_0} & \texttt{2c0f\_0\_0} & \texttt{11a\_201}\\
\texttt{19nh\_003066918} & \texttt{040a\_0\_0} & \texttt{2e28\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003152280} & \texttt{0006\_0\_0} & \texttt{2f3f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003167994} & \texttt{0100\_0\_0} & \texttt{031e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003669808} & \texttt{070a\_0\_0} & \texttt{2d12\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_003731248} & \texttt{0407\_0\_0} & \texttt{1235\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003838544} & \texttt{0240\_0\_0} & \texttt{1730\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003933783} & \texttt{0224\_0\_0} & \texttt{0007\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_004021672} & \texttt{0230\_0\_0} & \texttt{2a45\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004358909} & \texttt{0120\_0\_0} & \texttt{082f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004397304} & \texttt{0501\_0\_0} & \texttt{3228\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004782574} & \texttt{0229\_0\_0} & \texttt{2c4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004903868} & \texttt{0100\_0\_0} & \texttt{2a21\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_004933105} & \texttt{0307\_0\_0} & \texttt{0a05\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004963267} & \texttt{051d\_0\_0} & \texttt{080b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_005284333} & \texttt{0003\_0\_0} & \texttt{1847\_0\_1} & \texttt{11n\_97}\\
\texttt{19nh\_005849033} & \texttt{0407\_0\_0} & \texttt{1e3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_006019558} & \texttt{0134\_0\_0} & \texttt{1539\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006149078} & \texttt{1e18\_0\_0} & \texttt{3426\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006149079} & \texttt{1211\_0\_0} & \texttt{3f2d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006292840} & \texttt{0905\_0\_0} & \texttt{0234\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006350791} & \texttt{0407\_0\_0} & \texttt{0f47\_0\_0} & \texttt{11n\_116}\\
\texttt{19nh\_006360636} & \texttt{0307\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006583077} & \texttt{0407\_0\_0} & \texttt{3f25\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006794498} & \texttt{0100\_0\_0} & \texttt{1a14\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006902827} & \texttt{0100\_0\_0} & \texttt{134b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_007110658} & \texttt{0504\_0\_0} & \texttt{2540\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_007189111} & \texttt{0100\_0\_0} & \texttt{2938\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_007334468} & \texttt{0905\_0\_0} & \texttt{0b46\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_007437279} & \texttt{0100\_0\_0} & \texttt{3a34\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007521162} & \texttt{021c\_0\_0} & \texttt{202b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007677228} & \texttt{0504\_0\_0} & \texttt{2144\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_007746399} & \texttt{000e\_0\_0} & \texttt{183f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007864288} & \texttt{0210\_0\_0} & \texttt{1907\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008284557} & \texttt{0100\_0\_0} & \texttt{1e13\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_008522478} & \texttt{0908\_0\_0} & \texttt{0f2b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008778793} & \texttt{0100\_0\_0} & \texttt{1013\_0\_0} & \texttt{11a\_316}\\
\texttt{19nh\_009850249} & \texttt{0c06\_0\_0} & \texttt{0407\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009961776} & \texttt{0003\_0\_0} & \texttt{1921\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_009992081} & \texttt{0100\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010022257} & \texttt{0118\_0\_0} & \texttt{4832\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010223873} & \texttt{021d\_0\_0} & \texttt{092d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010300788} & \texttt{0003\_0\_0} & \texttt{0224\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_010421520} & \texttt{0100\_0\_0} & \texttt{0a44\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010959725} & \texttt{0339\_0\_0} & \texttt{1a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011262610} & \texttt{0100\_0\_0} & \texttt{0c46\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011312226} & \texttt{1317\_0\_0} & \texttt{0031\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_011955615} & \texttt{0218\_0\_0} & \texttt{0504\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_012305675} & \texttt{070b\_0\_0} & \texttt{121c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013298353} & \texttt{0401\_0\_0} & \texttt{1d25\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013484475} & \texttt{0407\_0\_0} & \texttt{1016\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_015426389} & \texttt{0100\_0\_0} & \texttt{0640\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015842478} & \texttt{0100\_0\_0} & \texttt{1611\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_016823690} & \texttt{0a04\_0\_0} & \texttt{283e\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_019128214} & \texttt{0100\_0\_0} & \texttt{041a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_020385465} & \texttt{0100\_0\_0} & \texttt{1934\_0\_-1} & \texttt{13n\_1209}\\
\texttt{19nh\_020675209} & \texttt{0501\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_000471634}}{19nh\_000471634})}\label{sec:recovered-broad-300-further-0405-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 237 knots use a native single crossing change or an opposite-sign pair, followed by 3,545 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 63 others use the marked oriented split and merge, followed by 875 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000471634} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000835248} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_000956510} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_000969274} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001007298} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_001079539} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_001234801} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_001700184} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_002078962} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_002172317} & 12(+) & \texttt{12n\_430}\\
\texttt{19nh\_002218943} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_002236283} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_003207157} & 9(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_003217642} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_003217643} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_003249944} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_003275887} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_003438141} & 7(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_003473639} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003480858} & 12(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_003876392} & 9(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_004018090} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_004044991} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_004395365} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_004446389} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_004446390} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004484874} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_004541811} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_004572539} & 10(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_004797575} & 2(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_004812255} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_004880245} & 5(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_004948129} & 0(+), 15(-) & \texttt{12a\_606}\\
\texttt{19nh\_005080432} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_005080435} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_005091940} & 10(-) & \texttt{13n\_1316}\\
\texttt{19nh\_005096605} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005190231} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_005204289} & 1(-), 7(+) & \texttt{8\_8}\\
\texttt{19nh\_005406612} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_005458098} & 7(+) & \texttt{6\_1}\\
\texttt{19nh\_005669753} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_005866863} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_005890800} & 7(-), 14(+) & \texttt{12n\_838}\\
\texttt{19nh\_006012664} & 0(+), 1(-) & \texttt{13n\_4591}\\
\texttt{19nh\_006055267} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006376504} & 11(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_006427859} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_006445315} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_006785377} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_006802607} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_006992227} & 12(-) & \texttt{13n\_1019}\\
\texttt{19nh\_007027726} & 7(+), 8(-) & \texttt{11a\_165}\\
\texttt{19nh\_007161984} & 8(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_007213395} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_007492596} & 0(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_007629027} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_008211474} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_008442929} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_008568191} & 4(-), 8(+) & \texttt{13n\_3162}\\
\texttt{19nh\_008725687} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_008892857} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_008972340} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_009014691} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_009088196} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_009123880} & 0(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_009132576} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_009211631} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_009303636} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_009369822} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_009369824} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_009369825} & 8(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_009369827} & 1(-), 2(+) & \texttt{unknot}\\
\texttt{19nh\_009369828} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_009369832} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_009526604} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_009625611} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_009675641} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_009675642} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_009760466} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_009861936} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_009965389} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_009975464} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_010009038} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_010032658} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_010147616} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_010185844} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_010229740} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_010261383} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_010360425} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_010412688} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_010497856} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_010505488} & 10(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_010746056} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_010764592} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_011011537} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_011160503} & 11(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_011165935} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_011179665} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_011206272} & 2(-), 12(+) & \texttt{9\_27}\\
\texttt{19nh\_011259754} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011290142} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_011364153} & 16(-) & \texttt{11n\_42}\\
\texttt{19nh\_011502664} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_011780088} & 13(+) & \texttt{6\_1}\\
\texttt{19nh\_011877628} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_011954348} & 17(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_012008970} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012076242} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_012170789} & 2(-), 12(+) & \texttt{8\_20}\\
\texttt{19nh\_012288346} & 5(+), 13(-) & \texttt{10\_140}\\
\texttt{19nh\_012391568} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_012434447} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_012537877} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_012614542} & 10(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_012659912} & 1(+), 3(-) & \texttt{11a\_169}\\
\texttt{19nh\_012990461} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_013077922} & 2(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_013357640} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_013358766} & 3(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_013408027} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_013475884} & 1(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_013612042} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_013629506} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_013644594} & 7(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_013757165} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_013773765} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_013773771} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_013773773} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_013773774} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_013800730} & 1(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_013956041} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_014106924} & 8(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_014141524} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_014279114} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_014349995} & 9(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_014356145} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_014421331} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_014705115} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_014748054} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_014748055} & 3(-), 16(+) & \texttt{12n\_23}\\
\texttt{19nh\_014779522} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_014828611} & 5(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_015255543} & 0(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_015265146} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_015595262} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_015688817} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_015711874} & 1(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_016089777} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_016118120} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_016204305} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_016338127} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_016351370} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_016572515} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_016865320} & 0(+) & \texttt{6\_1}\\
\texttt{19nh\_016988551} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_017106083} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_017154618} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_017282869} & 6(+) & \texttt{6\_1}\\
\texttt{19nh\_017411446} & 6(-), 15(+) & \texttt{10\_140}\\
\texttt{19nh\_017452267} & 0(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_017478560} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_017483733} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_017515467} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_017641483} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_017774594} & 7(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_017826704} & 5(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_018298934} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_018463130} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_018507268} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_018758944} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_019008255} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_019306596} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_019334045} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_019479309} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_019513286} & 1(-), 15(+) & \texttt{8\_20}\\
\texttt{19nh\_019854482} & 8(-) & \texttt{6\_1}\\
\texttt{19nh\_020803831} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_020909294} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_020929922} & 10(-), 17(+) & \texttt{8\_8}\\
\texttt{19nh\_021307934} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_021337965} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_021387082} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_021451615} & 3(+), 12(-) & \texttt{9\_27}\\
\texttt{19nh\_021722035} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_022035210} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_022203370} & 3(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_022511293} & 0(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_022743452} & 5(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_022946466} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_023148760} & 0(-), 13(+) & \texttt{12n\_462}\\
\texttt{19nh\_023184197} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_023325700} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_023522314} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_023662943} & 0(-), 1(+) & \texttt{11n\_4}\\
\texttt{19nh\_023702966} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_023737116} & 16(-) & \texttt{13n\_4591}\\
\texttt{19nh\_023808285} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_023865192} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_023881677} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_024778724} & 7(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_024913475} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_025080262} & 9(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_025829718} & 7(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_025952665} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_025998188} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_026054036} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_026392225} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_026777880} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_027038361} & 1(-), 15(+) & \texttt{9\_46}\\
\texttt{19nh\_027393183} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_027460319} & 3(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_027799310} & 1(+), 10(-) & \texttt{11n\_97}\\
\texttt{19nh\_028182132} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_028317629} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_029039890} & 6(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_029290161} & 6(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_029586592} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_029588690} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_029663121} & 0(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_030861331} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_030956182} & 4(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_031888648} & 6(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_032401538} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_033956900} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_035577326} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_036045259} & 10(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_036205987} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_036312886} & 2(-), 10(+) & \texttt{11n\_97}\\
\texttt{19nh\_036670059} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_037145446} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_037299206} & 4(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_038404762} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_046238223} & 5(-), 10(+) & \texttt{10\_153}\\
\texttt{19nh\_047919627} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_050522420} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_058143533} & 7(-), 10(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_003292961} & \texttt{0100\_0\_0} & \texttt{133f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_003653445} & \texttt{0100\_0\_0} & \texttt{1139\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003653446} & \texttt{0908\_0\_0} & \texttt{1405\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004179561} & \texttt{0407\_0\_0} & \texttt{3209\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004592646} & \texttt{0c12\_0\_0} & \texttt{104b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_005462676} & \texttt{0100\_0\_0} & \texttt{2826\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006166683} & \texttt{0100\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007333961} & \texttt{0436\_0\_0} & \texttt{0908\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007560723} & \texttt{0504\_0\_0} & \texttt{3315\_0\_0} & \texttt{13n\_659}\\
\texttt{19nh\_007560724} & \texttt{061c\_0\_0} & \texttt{2b44\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_007916800} & \texttt{0d0c\_0\_0} & \texttt{2c46\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_008114480} & \texttt{0100\_0\_0} & \texttt{3f23\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_008343855} & \texttt{0407\_0\_0} & \texttt{0802\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008421947} & \texttt{0908\_0\_0} & \texttt{0836\_0\_0} & \texttt{11a\_201}\\
\texttt{19nh\_008606636} & \texttt{0100\_0\_0} & \texttt{2036\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_008844082} & \texttt{042d\_0\_0} & \texttt{2548\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_009038730} & \texttt{3a39\_0\_0} & \texttt{3541\_0\_1} & \texttt{11n\_139}\\
\texttt{19nh\_009096352} & \texttt{0100\_0\_0} & \texttt{3a47\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_009247948} & \texttt{0100\_0\_0} & \texttt{073f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010304165} & \texttt{0100\_0\_0} & \texttt{072f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011324083} & \texttt{0100\_0\_0} & \texttt{050d\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_011663672} & \texttt{0501\_0\_0} & \texttt{1417\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_011760243} & \texttt{032d\_0\_0} & \texttt{2a1b\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_012767466} & \texttt{0003\_0\_0} & \texttt{0b2e\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_012927377} & \texttt{0100\_0\_0} & \texttt{1b30\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013190493} & \texttt{110d\_0\_0} & \texttt{033b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013393090} & \texttt{0100\_0\_0} & \texttt{094b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013582129} & \texttt{041f\_0\_0} & \texttt{2344\_0\_0} & \texttt{13a\_677}\\
\texttt{19nh\_013691665} & \texttt{0306\_0\_0} & \texttt{111d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_013772096} & \texttt{0003\_0\_0} & \texttt{181e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_013984512} & \texttt{0238\_0\_0} & \texttt{0f3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014663764} & \texttt{2103\_0\_0} & \texttt{2a04\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015952439} & \texttt{0100\_0\_0} & \texttt{323c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015996645} & \texttt{1417\_0\_0} & \texttt{2f07\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_017450287} & \texttt{0100\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_017517998} & \texttt{0100\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_018267555} & \texttt{0110\_0\_0} & \texttt{072b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019159043} & \texttt{0407\_0\_0} & \texttt{0f13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019281062} & \texttt{1918\_0\_0} & \texttt{1a21\_0\_0} & \texttt{11n\_132}\\
\texttt{19nh\_019556071} & \texttt{0307\_0\_0} & \texttt{140a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_020461135} & \texttt{0100\_0\_0} & \texttt{001a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020506912} & \texttt{0306\_0\_0} & \texttt{0904\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020873608} & \texttt{0128\_0\_0} & \texttt{1d0d\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_020974446} & \texttt{030a\_0\_0} & \texttt{2005\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_021219971} & \texttt{080b\_0\_0} & \texttt{0f10\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021508369} & \texttt{0234\_0\_0} & \texttt{2521\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_022179663} & \texttt{080b\_0\_0} & \texttt{013c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_022232346} & \texttt{0100\_0\_0} & \texttt{003e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_023574640} & \texttt{0100\_0\_0} & \texttt{173b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_024144046} & \texttt{0100\_0\_0} & \texttt{2135\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025051298} & \texttt{030b\_0\_0} & \texttt{1417\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025120960} & \texttt{0500\_0\_0} & \texttt{000e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025205298} & \texttt{0401\_0\_0} & \texttt{0c12\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025446575} & \texttt{013c\_0\_0} & \texttt{004a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026419758} & \texttt{0003\_0\_0} & \texttt{2335\_0\_0} & \texttt{10\_129}\\
\texttt{19nh\_028728565} & \texttt{0100\_0\_0} & \texttt{0c2e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032030878} & \texttt{0100\_0\_0} & \texttt{0644\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034579342} & \texttt{0905\_0\_0} & \texttt{181b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041951620} & \texttt{0100\_0\_0} & \texttt{0c4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048836995} & \texttt{3713\_0\_1} & \texttt{4c3b\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_056386093} & \texttt{0640\_0\_0} & \texttt{0036\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_059788553} & \texttt{0908\_0\_0} & \texttt{2046\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_063485539} & \texttt{0003\_0\_0} & \texttt{0a25\_0\_1} & \texttt{unknot}\\
\end{longtable}

\subsection{298 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_000023025}}{19nh\_000023025})}\label{sec:recovered-broad-298-further-0410-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 298 upper bounds improve to one. For 226 knots use a native single crossing change or an opposite-sign pair, followed by 3,565 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 72 others use the marked oriented split and merge, followed by 1,115 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 2 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000023025} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000057133} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_000069719} & 7(-), 17(+) & \texttt{10\_153}\\
\texttt{19nh\_000073000} & 3(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_000118340} & 0(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_000132267} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_000143069} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000152504} & 7(+), 15(-) & \texttt{10\_48}\\
\texttt{19nh\_000160429} & 10(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_000309633} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_000309634} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_000343673} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_000359581} & 0(-), 5(+) & \texttt{8\_9}\\
\texttt{19nh\_000367355} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000369623} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_000389217} & 5(-), 18(+) & \texttt{12n\_462}\\
\texttt{19nh\_000391322} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_000402858} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_000441126} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_000441127} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_000441129} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000451750} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_000497653} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_000502584} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_000521637} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_000536713} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_000539258} & 0(+) & \texttt{10\_48}\\
\texttt{19nh\_000560944} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_000588026} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_000601895} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_000624479} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_000642418} & 9(+), 14(-) & \texttt{8\_20}\\
\texttt{19nh\_000644193} & 9(+), 18(-) & \texttt{9\_46}\\
\texttt{19nh\_000651582} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_000814562} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_000853549} & 0(-), 9(+) & \texttt{10\_48}\\
\texttt{19nh\_000860844} & 2(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_000868306} & 14(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000937044} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000947727} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000965246} & 12(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_001011926} & 0(+), 1(-) & \texttt{8\_9}\\
\texttt{19nh\_001026421} & 14(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_001042781} & 9(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_001062867} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_001081260} & 0(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_001090083} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_001175125} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_001221399} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_001221400} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_001309396} & 16(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_001309545} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_001340061} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_001348513} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_001386516} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_001410130} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001410916} & 7(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_001421684} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_001482281} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_001510410} & 0(-), 14(+) & \texttt{13n\_4295}\\
\texttt{19nh\_001512811} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_001519176} & 5(+), 12(-) & \texttt{10\_75}\\
\texttt{19nh\_001596575} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_001662345} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_001662347} & 7(-), 14(+) & \texttt{13n\_1209}\\
\texttt{19nh\_001733841} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_001768177} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_001806289} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_001814159} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_001822499} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_001822500} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_001853334} & 1(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_001853347} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_001858266} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_002020534} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_002023123} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_002023124} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_002025787} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_002114671} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002139098} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_002231353} & 7(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_002279445} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002279799} & 5(+), 17(-) & \texttt{11n\_97}\\
\texttt{19nh\_002428791} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_002489555} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_002521552} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_002640872} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_002720687} & 5(+), 9(-) & \texttt{10\_155}\\
\texttt{19nh\_002721596} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_002724298} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_002870323} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_002917751} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_003103624} & 1(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_003148897} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_003148900} & 13(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_003201091} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_003255009} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_003294222} & 7(+), 8(-) & \texttt{12n\_257}\\
\texttt{19nh\_003707623} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_003756455} & 6(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_003822987} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_003974445} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_003996225} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_004066694} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_004176692} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_004432467} & 0(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_004565396} & 7(-), 13(+) & \texttt{8\_9}\\
\texttt{19nh\_004786434} & 6(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_004931544} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_005009857} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_005290146} & 9(+), 14(-) & \texttt{10\_153}\\
\texttt{19nh\_005398811} & 6(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_005942728} & 14(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_005946221} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006323212} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_006354808} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_006451538} & 7(+), 17(-) & \texttt{8\_9}\\
\texttt{19nh\_006615680} & 2(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_006841700} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_008261529} & 16(+) & \texttt{6\_1}\\
\texttt{19nh\_009212804} & 0(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_009841967} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_011145192} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_011386600} & 1(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_012063484} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_013889038} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_014809298} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_015233040} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_015592111} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_016075645} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_016454823} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_016692305} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_016990708} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_017097368} & 14(-) & \texttt{6\_1}\\
\texttt{19nh\_017292556} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_018108400} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_018327531} & 4(-) & \texttt{6\_1}\\
\texttt{19nh\_019623020} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_019777569} & 2(+), 8(-) & \texttt{8\_8}\\
\texttt{19nh\_020022210} & 15(+) & \texttt{6\_1}\\
\texttt{19nh\_020761984} & 2(+), 8(-) & \texttt{8\_8}\\
\texttt{19nh\_022462704} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_022529757} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_023264496} & 6(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_025088576} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_025671213} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_026329170} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_027990012} & 9(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_028255014} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_028411383} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_028702239} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_029166170} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_029440673} & 0(-), 5(+) & \texttt{12n\_360}\\
\texttt{19nh\_029440675} & 5(+), 7(-) & \texttt{11a\_103}\\
\texttt{19nh\_030457229} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_030542949} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_030692139} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_031518368} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_032680819} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_033591871} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_033926959} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_034317286} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_034609727} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_035548910} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_035655844} & 8(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_036920853} & 0(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_037029163} & 14(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_037537700} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_037818744} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_037832622} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_039068122} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_039809010} & 0(-), 8(+) & \texttt{9\_41}\\
\texttt{19nh\_040371852} & 8(+), 11(-) & \texttt{11n\_83}\\
\texttt{19nh\_040806873} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_041964670} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_042562007} & 8(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_042767216} & 6(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_042779411} & 4(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_042781587} & 10(-), 15(+) & \texttt{13a\_1693}\\
\texttt{19nh\_042870548} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_043846991} & 1(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_044657079} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_045670380} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_047040123} & 8(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_047592150} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_047974131} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_048287685} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_049294588} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_049852905} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_050600344} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_051707682} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_052647064} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_053409155} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_053446654} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_053532501} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_054962529} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_055296282} & 0(-), 18(+) & \texttt{12n\_257}\\
\texttt{19nh\_056282572} & 0(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_056890137} & 3(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_057729409} & 7(-) & \texttt{6\_1}\\
\texttt{19nh\_058032712} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_060923894} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_062015042} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_062345880} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_062491535} & 8(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_062681243} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_064068070} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_064631934} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_066303281} & 0(+), 11(-) & \texttt{12a\_447}\\
\texttt{19nh\_068176053} & 5(-), 11(+) & \texttt{13a\_907}\\
\texttt{19nh\_069286344} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_071251195} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_072100912} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_072255462} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_073490516} & 16(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_074984738} & 10(-), 11(+) & \texttt{8\_8}\\
\texttt{19nh\_075761487} & 0(-), 2(+) & \texttt{unknot}\\
\texttt{19nh\_076511961} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_077721877} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_078641548} & 0(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_082240155} & 14(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_088800710} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_091009781} & 0(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_118552807} & 10(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_120091135} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_180748690} & 0(-), 16(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_000071508} & \texttt{0234\_0\_0} & \texttt{3d13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000082040} & \texttt{0100\_0\_0} & \texttt{050d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000151324} & \texttt{0118\_0\_0} & \texttt{0908\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_000152503} & \texttt{0003\_0\_0} & \texttt{044a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000250611} & \texttt{0003\_0\_0} & \texttt{0908\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000298922} & \texttt{032b\_0\_0} & \texttt{0432\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000345271} & \texttt{0729\_0\_0} & \texttt{211c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_000347893} & \texttt{1013\_0\_0} & \texttt{3006\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000592434} & \texttt{0220\_0\_0} & \texttt{2c0e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000616236} & \texttt{0307\_0\_0} & \texttt{080b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000626450} & \texttt{0118\_0\_0} & \texttt{2102\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000680425} & \texttt{0502\_0\_0} & \texttt{0240\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000751958} & \texttt{0100\_0\_0} & \texttt{0239\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000793241} & \texttt{0144\_0\_0} & \texttt{0501\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000810350} & \texttt{0003\_0\_0} & \texttt{0901\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_000849298} & \texttt{0100\_0\_0} & \texttt{1c4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000882167} & \texttt{1500\_0\_0} & \texttt{1925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000901129} & \texttt{0100\_0\_0} & \texttt{0c0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000902423} & \texttt{060b\_0\_0} & \texttt{1e43\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001046391} & \texttt{0100\_0\_0} & \texttt{0529\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001127535} & \texttt{0100\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001570149} & \texttt{0003\_0\_0} & \texttt{160c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001650470} & \texttt{0003\_0\_0} & \texttt{111d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001735485} & \texttt{030e\_0\_0} & \texttt{0c1a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001744356} & \texttt{0100\_0\_0} & \texttt{0429\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_001800055} & \texttt{0407\_0\_0} & \texttt{2443\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_001829454} & \texttt{0a0c\_0\_0} & \texttt{2120\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002165826} & \texttt{0003\_0\_0} & \texttt{1c1f\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_002239821} & \texttt{1105\_0\_0} & \texttt{0f2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002396793} & \texttt{0a20\_0\_0} & \texttt{224b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002451791} & \texttt{0608\_0\_0} & \texttt{033b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002451792} & \texttt{0d01\_0\_0} & \texttt{1b2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002540930} & \texttt{0601\_0\_0} & \texttt{0128\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_002571946} & \texttt{0a1c\_0\_0} & \texttt{084a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002598197} & \texttt{0003\_0\_0} & \texttt{0c12\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_002684098} & \texttt{022c\_0\_0} & \texttt{0c1b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002842709} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002924589} & \texttt{0130\_0\_0} & \texttt{0a0c\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_003084970} & \texttt{0100\_0\_0} & \texttt{1d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003149326} & \texttt{0f2b\_0\_0} & \texttt{273c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_003414507} & \texttt{0003\_0\_0} & \texttt{1915\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003963324} & \texttt{2524\_0\_0} & \texttt{0118\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_003964941} & \texttt{0100\_0\_0} & \texttt{1c43\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_003966690} & \texttt{0100\_0\_0} & \texttt{2e28\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_009265911} & \texttt{0407\_0\_0} & \texttt{171f\_0\_0} & \texttt{10\_3}\\
\texttt{19nh\_010836095} & \texttt{0100\_0\_0} & \texttt{312c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_010870199} & \texttt{0a04\_0\_0} & \texttt{3e23\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_015870523} & \texttt{0908\_0\_0} & \texttt{0f26\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_016378862} & \texttt{0407\_0\_0} & \texttt{0b3f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_019777568} & \texttt{0f12\_0\_0} & \texttt{1610\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020483300} & \texttt{0407\_0\_0} & \texttt{0c12\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021849702} & \texttt{0504\_0\_0} & \texttt{0949\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_022618646} & \texttt{022c\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024942573} & \texttt{0307\_0\_0} & \texttt{4529\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_026070901} & \texttt{0708\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029440674} & \texttt{1e14\_0\_0} & \texttt{2524\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031733224} & \texttt{080b\_0\_0} & \texttt{0e44\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034802222} & \texttt{0100\_0\_0} & \texttt{043a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_035181428} & \texttt{0407\_0\_0} & \texttt{0026\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_037126796} & \texttt{0003\_0\_0} & \texttt{0644\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_037373692} & \texttt{0140\_0\_0} & \texttt{0a04\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_039259063} & \texttt{0401\_0\_0} & \texttt{1d25\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_041069633} & \texttt{080b\_0\_0} & \texttt{1d18\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_041077895} & \texttt{0b11\_0\_0} & \texttt{0042\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_049239465} & \texttt{0304\_0\_0} & \texttt{0836\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062550040} & \texttt{0100\_0\_0} & \texttt{0b40\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_077435313} & \texttt{1514\_0\_0} & \texttt{2702\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_079015991} & \texttt{030a\_0\_0} & \texttt{144b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_082820188} & \texttt{0100\_0\_0} & \texttt{454b\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_091009778} & \texttt{2524\_0\_0} & \texttt{1d2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_091009779} & \texttt{1110\_0\_0} & \texttt{2738\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_114747688} & \texttt{030a\_0\_0} & \texttt{2149\_0\_0} & \texttt{8\_8}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_000570939}}{19nh\_000570939})}\label{sec:recovered-broad-300-further-0415-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 211 knots use a native single crossing change or an opposite-sign pair, followed by 3,123 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 89 others use the marked oriented split and merge, followed by 1,252 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000570939} & 0(+), 9(-) & \texttt{8\_9}\\
\texttt{19nh\_000683227} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_000804089} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000846746} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_000867304} & 9(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000867306} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_000954579} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_001100029} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_001100030} & 5(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_001107609} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_001167416} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_001167417} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_001323478} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_001323738} & 10(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_001408921} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_001431969} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_001431970} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_001448078} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_001448079} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_001599186} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_001621855} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_001624793} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_001649441} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_001691804} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_001750521} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_001828887} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_001936723} & 13(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_001947872} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_001954391} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_001954399} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_001973891} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_001999069} & 3(+), 10(-) & \texttt{11a\_96}\\
\texttt{19nh\_002037113} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_002057457} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_002095050} & 1(-), 16(+) & \texttt{10\_42}\\
\texttt{19nh\_002121573} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_002323229} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_002324215} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_002351438} & 2(-), 7(+) & \texttt{11a\_316}\\
\texttt{19nh\_002381508} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_002381509} & 4(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_002394626} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002441328} & 12(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_002441389} & 5(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_002840722} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_002891692} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_002899689} & 17(-) & \texttt{8\_9}\\
\texttt{19nh\_003015754} & 11(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_003190319} & 5(+), 18(-) & \texttt{8\_20}\\
\texttt{19nh\_003222104} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003234316} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_003234317} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_003255826} & 0(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_003550109} & 7(-), 16(+) & \texttt{11n\_172}\\
\texttt{19nh\_003565448} & 1(+), 7(-) & \texttt{10\_48}\\
\texttt{19nh\_003721073} & 4(+), 7(-) & \texttt{8\_9}\\
\texttt{19nh\_003810946} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_003835053} & 0(-), 17(+) & \texttt{12n\_838}\\
\texttt{19nh\_003857950} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_003886131} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_003887790} & 3(-), 13(+) & \texttt{8\_9}\\
\texttt{19nh\_003891473} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_003895097} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_003901423} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_003901424} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_003901980} & 4(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_003916792} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003938182} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_003975806} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_003981272} & 2(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_004014437} & 6(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_004089329} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_004100287} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_004140296} & 6(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_004150946} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_004202241} & 7(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_004216642} & 1(-) & \texttt{8\_20}\\
\texttt{19nh\_004259587} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_004340846} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_004352531} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_004360399} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_004374360} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_004374361} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_004430173} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_004432554} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_004464355} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_004465906} & 0(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_004473222} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_004473223} & 11(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_004478611} & 1(+), 6(-) & \texttt{8\_20}\\
\texttt{19nh\_004483659} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_004483660} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004598203} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_004698374} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_004705756} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_004734530} & 0(+), 15(-) & \texttt{13n\_3162}\\
\texttt{19nh\_004782575} & 7(-), 11(+) & \texttt{13n\_3162}\\
\texttt{19nh\_004802867} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004802868} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_004877077} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_004913203} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004917874} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_005002411} & 4(+), 15(-) & \texttt{11n\_97}\\
\texttt{19nh\_005048419} & 2(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_005053531} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_005054044} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_005097200} & 9(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_005143447} & 1(+), 11(-) & \texttt{9\_46}\\
\texttt{19nh\_005149026} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005181263} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_005194629} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_005203456} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_005248712} & 0(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_005393366} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_005437520} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_005475392} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_005519611} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_005540747} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_005545253} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_005566702} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005588930} & 2(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_005630075} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_005654879} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_005777842} & 0(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_005881317} & 5(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_005912997} & 1(-), 16(+) & \texttt{10\_155}\\
\texttt{19nh\_005917523} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005917524} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_005968014} & 4(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_005969824} & 9(+), 16(-) & \texttt{8\_20}\\
\texttt{19nh\_006042634} & 0(+), 5(-) & \texttt{11a\_316}\\
\texttt{19nh\_006050481} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_006079417} & 3(-), 16(+) & \texttt{10\_155}\\
\texttt{19nh\_006313632} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_006514797} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_006561909} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_006561910} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_006561914} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_006561916} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_006580292} & 16(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_006724230} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_006784586} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_006808359} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_006808360} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_006833485} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_006833487} & 15(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_006840497} & 3(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_006985753} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_006985754} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_007039023} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_007220752} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_007225065} & 2(-), 17(+) & \texttt{9\_46}\\
\texttt{19nh\_007431386} & 8(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_007528405} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_007606767} & 1(-), 16(+) & \texttt{13n\_3847}\\
\texttt{19nh\_007732221} & 1(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_007733892} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_007802632} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_007907570} & 2(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_008068163} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_008159588} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_008235218} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_008427169} & 4(-), 5(+) & \texttt{11n\_73}\\
\texttt{19nh\_008490228} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_008655444} & 9(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_008693714} & 6(+), 12(-) & \texttt{9\_46}\\
\texttt{19nh\_008752923} & 4(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_009023388} & 0(-), 17(+) & \texttt{10\_155}\\
\texttt{19nh\_009184777} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_009399672} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_009437301} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_009851110} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_010047211} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_010354613} & 11(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_010564937} & 7(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_010650999} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_010680942} & 4(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_010738458} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_010790877} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_010864889} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_010910491} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_011396761} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_011396762} & 7(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_011611814} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_011636485} & 10(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_011893942} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_011953485} & 0(+), 15(-) & \texttt{12n\_23}\\
\texttt{19nh\_011986388} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_012066387} & 16(+) & \texttt{8\_20}\\
\texttt{19nh\_012244424} & 8(+), 13(-) & \texttt{12n\_838}\\
\texttt{19nh\_012256200} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_012384878} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_012474567} & 0(+), 4(-) & \texttt{11a\_316}\\
\texttt{19nh\_012575622} & 0(-), 4(+) & \texttt{13n\_3058}\\
\texttt{19nh\_012588275} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_012644462} & 10(+), 13(-) & \texttt{12n\_313}\\
\texttt{19nh\_012682127} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_012975740} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_012982435} & 10(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_013637831} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_013639521} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_013918263} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_014160213} & 12(-), 16(+) & \texttt{13n\_3803}\\
\texttt{19nh\_014786701} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_015816108} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_015948838} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_016114590} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_016115910} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_016297732} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_016607200} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_018175219} & 1(-), 9(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_000759576} & \texttt{0234\_0\_0} & \texttt{2906\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_000759577} & \texttt{0224\_0\_0} & \texttt{1512\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001171275} & \texttt{0a04\_0\_0} & \texttt{0c4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001457556} & \texttt{0504\_0\_0} & \texttt{000f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001849716} & \texttt{0100\_0\_0} & \texttt{1549\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_001998991} & \texttt{0228\_0\_0} & \texttt{0334\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002571734} & \texttt{0504\_0\_0} & \texttt{0248\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002769402} & \texttt{0a0f\_0\_0} & \texttt{0842\_0\_0} & \texttt{10\_99}\\
\texttt{19nh\_003047652} & \texttt{0307\_0\_0} & \texttt{254b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003084972} & \texttt{0003\_0\_0} & \texttt{1628\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003444743} & \texttt{021c\_0\_0} & \texttt{1644\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003506119} & \texttt{0b27\_0\_0} & \texttt{1110\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003534334} & \texttt{0100\_0\_0} & \texttt{4a49\_0\_0} & \texttt{10\_22}\\
\texttt{19nh\_003646893} & \texttt{0148\_0\_0} & \texttt{3530\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_003803245} & \texttt{0207\_0\_0} & \texttt{383b\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_003820416} & \texttt{1514\_0\_0} & \texttt{3033\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003928333} & \texttt{0504\_0\_0} & \texttt{3b3a\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_003973572} & \texttt{103a\_0\_0} & \texttt{040f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_004230811} & \texttt{0307\_0\_0} & \texttt{1d29\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004351135} & \texttt{0c0f\_0\_0} & \texttt{2c2f\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_004384452} & \texttt{0501\_0\_0} & \texttt{1b00\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004743122} & \texttt{0100\_0\_0} & \texttt{172d\_0\_0} & \texttt{12n\_430}\\
\texttt{19nh\_004782208} & \texttt{1013\_0\_0} & \texttt{1b02\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_004811778} & \texttt{080b\_0\_0} & \texttt{0e34\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004966183} & \texttt{0d01\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005002414} & \texttt{0d19\_0\_0} & \texttt{0333\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005034788} & \texttt{0b26\_0\_0} & \texttt{2132\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005069910} & \texttt{0504\_0\_0} & \texttt{0f0e\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_005195003} & \texttt{0407\_0\_0} & \texttt{2c43\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_005310692} & \texttt{0140\_0\_0} & \texttt{1016\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005335508} & \texttt{0100\_0\_0} & \texttt{0c0a\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_005561213} & \texttt{040a\_0\_0} & \texttt{222c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005681331} & \texttt{0c0f\_0\_0} & \texttt{1238\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005753997} & \texttt{0003\_0\_0} & \texttt{0504\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_006113488} & \texttt{1121\_0\_0} & \texttt{404b\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_006302970} & \texttt{0003\_0\_0} & \texttt{2916\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006494197} & \texttt{1110\_0\_0} & \texttt{2023\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006496708} & \texttt{0407\_0\_0} & \texttt{1406\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006539614} & \texttt{0100\_0\_0} & \texttt{1d2c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_006561270} & \texttt{0100\_0\_0} & \texttt{1c3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_006622831} & \texttt{0307\_0\_0} & \texttt{3415\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_006622832} & \texttt{4639\_0\_0} & \texttt{2d24\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_006723831} & \texttt{0003\_0\_0} & \texttt{212c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_006729460} & \texttt{0234\_0\_0} & \texttt{1c0b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006784585} & \texttt{0100\_0\_0} & \texttt{0625\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006816712} & \texttt{0504\_0\_0} & \texttt{084a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_006944834} & \texttt{0335\_0\_0} & \texttt{1211\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_007043900} & \texttt{1918\_0\_0} & \texttt{2109\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007134408} & \texttt{0221\_0\_0} & \texttt{2244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007261825} & \texttt{0003\_0\_0} & \texttt{104a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007347793} & \texttt{0302\_0\_0} & \texttt{141a\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_007394403} & \texttt{0220\_0\_0} & \texttt{381a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007568929} & \texttt{0100\_0\_0} & \texttt{0f43\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_007570476} & \texttt{0100\_0\_0} & \texttt{1145\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007678812} & \texttt{0a2d\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007748482} & \texttt{0407\_0\_0} & \texttt{0a01\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_007939712} & \texttt{0407\_0\_0} & \texttt{183a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007979636} & \texttt{0302\_0\_0} & \texttt{1133\_0\_0} & \texttt{13n\_3067}\\
\texttt{19nh\_008022593} & \texttt{0110\_0\_0} & \texttt{004a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008168382} & \texttt{0100\_0\_0} & \texttt{0e28\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008201924} & \texttt{0407\_0\_0} & \texttt{1826\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_008267030} & \texttt{0140\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008542358} & \texttt{0407\_0\_0} & \texttt{0e3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008575964} & \texttt{0228\_0\_0} & \texttt{3016\_0\_0} & \texttt{11n\_139}\\
\texttt{19nh\_008640085} & \texttt{0905\_0\_0} & \texttt{0c49\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_008640086} & \texttt{0110\_0\_0} & \texttt{003a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008930558} & \texttt{0d01\_0\_0} & \texttt{2515\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_009007961} & \texttt{0100\_0\_0} & \texttt{0e38\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_009311583} & \texttt{0100\_0\_0} & \texttt{1442\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009673695} & \texttt{0c07\_0\_0} & \texttt{0f1b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009776517} & \texttt{0100\_0\_0} & \texttt{1842\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010650303} & \texttt{1103\_0\_0} & \texttt{193c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011045890} & \texttt{0144\_0\_0} & \texttt{1317\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011876823} & \texttt{0220\_0\_0} & \texttt{2c16\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012043155} & \texttt{0504\_0\_0} & \texttt{1f23\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012071703} & \texttt{070f\_0\_0} & \texttt{100e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_012379212} & \texttt{0306\_0\_0} & \texttt{0d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012569581} & \texttt{0806\_0\_0} & \texttt{3437\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_012935315} & \texttt{0100\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012949523} & \texttt{032f\_0\_0} & \texttt{010c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_013596588} & \texttt{0900\_0\_0} & \texttt{1e45\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014662696} & \texttt{0100\_0\_0} & \texttt{211d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015463064} & \texttt{0504\_0\_0} & \texttt{173e\_0\_-1} & \texttt{10\_155}\\
\texttt{19nh\_015958753} & \texttt{0003\_0\_0} & \texttt{0348\_0\_0} & \texttt{12n\_462}\\
\texttt{19nh\_016070897} & \texttt{1013\_0\_0} & \texttt{2931\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_016226375} & \texttt{0100\_0\_0} & \texttt{103a\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_016955381} & \texttt{0905\_0\_0} & \texttt{3c25\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_017153365} & \texttt{0100\_0\_0} & \texttt{072f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_017201499} & \texttt{0021\_0\_0} & \texttt{2600\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{Four additional eighteen-crossing upper bounds after bounded native failures}\label{sec:recovered-18-residual-four-uppers}
For \texttt{18nh\_05122961}, the marked inverse RII redraw and opposite-sign crossing changes at redrawn crossings 2 and 15 give the smoothly slice knot \(6_1\) after nineteen literal Reidemeister moves. The native short-band search had failed. For the following three knots, two actual oriented saddles give a connected genus-one cobordism to the indicated slice reference; the final movie and half-edge band operations are independently replayed.
\begin{center}\begin{tabular}{llllr}\toprule
Knot & Split band & Merge band & Endpoint & R moves\\\midrule
\texttt{18nh\_00000601} & \texttt{0801\_0\_0} & \texttt{0a3835\_1\_1} & $6_1$ & 29\\
\texttt{18nh\_07270684} & \texttt{0a0c\_0\_0} & \texttt{1d011a\_0\_-1} & $8_9$ & 21\\
\texttt{18nh\_35860181} & \texttt{1d35\_0\_0} & \texttt{032520\_0\_-2} & $8_{20}$ & 20\\\bottomrule
\end{tabular}\end{center}
The third band pair uses one recorded inverse RII redraw. The first example has nonunit Alexander polynomial; this construction does not depend on the Alexander-polynomial-one hypothesis. All four now satisfy $g_4^{\rm sm}\le1$, with no ordinary sliceness decision. See \path{DG_20261226_18_Residual_Four_Upper_One_Replay.zip}\hyperlink{dg-replay-A1037}{\textsuperscript{\scriptsize\sffamily A1037}}.

\phantomsection\label{sec:recovered-18nh01580598-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01580598-exact-odd-beta} The knot \texttt{18nh\_01580598} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 11] of signs [-1, 1] lead to unknot, with 18 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01580598_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0724}{\textsuperscript{\scriptsize\sffamily A0724}}.\end{proof}

\phantomsection\label{sec:recovered-19nh000852787-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh000852787-exact-odd-beta} The knot \texttt{19nh\_000852787} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 18] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh000852787_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0785}{\textsuperscript{\scriptsize\sffamily A0785}}.\end{proof}

\phantomsection\label{sec:recovered-18nh04758096-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh04758096-exact-odd-beta} The knot \texttt{18nh\_04758096} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 17] of signs [1, -1] lead to 6\_1, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh04758096_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0758}{\textsuperscript{\scriptsize\sffamily A0758}}.\end{proof}

\phantomsection\label{sec:recovered-18nh03805308-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh03805308-exact-odd-pair} The knot \texttt{18nh\_03805308} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 15 and 3; the odd integral Bockstein alone leaves kernels of dimensions 8 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 11] of signs [-1, 1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03805308_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0754}{\textsuperscript{\scriptsize\sffamily A0754}}.\end{proof}

\phantomsection\label{sec:recovered-18nh01580601-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh01580601-exact-odd-beta} The knot \texttt{18nh\_01580601} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 8] of signs [1, -1] lead to unknot, with 14 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh01580601_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0725}{\textsuperscript{\scriptsize\sffamily A0725}}.\end{proof}

\phantomsection\label{sec:recovered-18nh04642518-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh04642518-exact-odd-beta} The knot \texttt{18nh\_04642518} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [6, 16] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh04642518_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0757}{\textsuperscript{\scriptsize\sffamily A0757}}.\end{proof}

\subsection{The final eighteen-crossing smooth-genus upper interval}\label{sec:recovered-last-18-upper-one}
The remaining tracked smooth-open eighteen-crossing knot with genus upper bound above one was \texttt{18nh\_18274115}. Native short bands, 293,878 longer merge trials on selected redraws, and 22,179 further signed-switch trials against the larger slice endpoint catalog gave bounded nondetections. Three crossing changes give an intermediate upper bound two. In a later extended search, a marked inverse RII redraw and actual oriented split \texttt{0d0c\_0\_0} and merge \texttt{18381f32\_1\_0} give a connected genus-one cobordism to the unknot. The independent half-edge replay gives the same terminal PD up to a recorded row permutation (rows 21 and 22 exchanged), and 38 literal terminal Reidemeister moves give the unknot. The reference cap proves \(g_4^{\rm sm}\le1\); no ordinary sliceness verdict follows. Consequently all smooth-open entries in the tracked cohort through eighteen crossings now have smooth four-ball genus interval \([0,1]\). See \path{DG_20261226_18nh18274115_Last_Upper_One_Replay.zip}\hyperlink{dg-replay-A1038}{\textsuperscript{\scriptsize\sffamily A1038}} for the failed searches, intermediate upper bound and complete successful certificate.

\phantomsection\label{sec:recovered-19nh001015203-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001015203-exact-odd-beta} The knot \texttt{19nh\_001015203} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4] of signs [-1] lead to unknot, with 20 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001015203_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0787}{\textsuperscript{\scriptsize\sffamily A0787}}.\end{proof}

\phantomsection\label{sec:recovered-18nh04410756-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh04410756-exact-odd-beta} The knot \texttt{18nh\_04410756} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 14] of signs [-1, 1] lead to 9\_46, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh04410756_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0756}{\textsuperscript{\scriptsize\sffamily A0756}}.\end{proof}

\phantomsection\label{sec:recovered-19nh001026137-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh001026137-exact-odd-beta} The knot \texttt{19nh\_001026137} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3, 11] of signs [-1, 1] lead to unknot, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh001026137_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0788}{\textsuperscript{\scriptsize\sffamily A0788}}.\end{proof}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_001076710}}{19nh\_001076710})}\label{sec:recovered-broad-300-further-0420-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 217 knots use a native single crossing change or an opposite-sign pair, followed by 3,184 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 83 others use the marked oriented split and merge, followed by 1,193 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_001076710} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_001211933} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_001336126} & 10(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_001348628} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_001348629} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_001635887} & 9(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_001635888} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_002300084} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_002639586} & 10(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_002757497} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_003139037} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_003207156} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_003697147} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_003903611} & 6(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_004002372} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_004116945} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_004334637} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_004334638} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_004514508} & 0(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_004514509} & 6(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_004537164} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_004556891} & 2(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_005080433} & 8(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_005080434} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_005096606} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_005403586} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_005458099} & 5(+) & \texttt{6\_1}\\
\texttt{19nh\_005458100} & 12(+) & \texttt{6\_1}\\
\texttt{19nh\_005742415} & 6(+), 16(-) & \texttt{8\_8}\\
\texttt{19nh\_005754237} & 5(-), 9(+) & \texttt{8\_9}\\
\texttt{19nh\_006055264} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_006055265} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006058728} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_006104131} & 10(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_006369974} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_006667838} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_006715329} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_006728218} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_006814374} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_006992226} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_007058518} & 17(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_007194425} & 7(-), 9(+) & \texttt{11n\_83}\\
\texttt{19nh\_007200610} & 3(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_007351314} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_007351316} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_007351317} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_007351318} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_007398424} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_007692052} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_007749111} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_007834539} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_007881603} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_007959458} & 8(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_007989641} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_007997471} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_008047476} & 14(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_008227763} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_008284211} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_008878980} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_008969200} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_009010047} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_009069496} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_009117008} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_009117009} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_009132577} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_009303637} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_009430970} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_010195885} & 1(-) & \texttt{8\_20}\\
\texttt{19nh\_010195886} & 7(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_010671539} & 3(+), 12(-) & \texttt{12n\_838}\\
\texttt{19nh\_010672528} & 1(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_010797828} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_010823393} & 1(+), 9(-) & \texttt{8\_8}\\
\texttt{19nh\_010912532} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_010912533} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_011064022} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_011299512} & 1(+), 6(-) & \texttt{11n\_97}\\
\texttt{19nh\_011434148} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011622133} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_011715654} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_011780086} & 15(-) & \texttt{6\_1}\\
\texttt{19nh\_011780087} & 15(-) & \texttt{6\_1}\\
\texttt{19nh\_011850820} & 14(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_011907002} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_011940190} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_012166462} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_012173694} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_012215186} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_012398321} & 8(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_012419932} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_012545894} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012599586} & 14(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_012643600} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_012766899} & 11(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_012790625} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_012911593} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_013047551} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_013190229} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_013358765} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_013358767} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_013480984} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_013715883} & 8(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_013970836} & 4(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_013987822} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_014138982} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_014364360} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_014384475} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_014384476} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_014576657} & 0(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_014612972} & 13(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_014668545} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_014751078} & 10(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_014873371} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_014887062} & 12(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_015224944} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_015460621} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015509251} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_015510121} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_015719747} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_015805099} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_015998365} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_016078463} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_016174816} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_016185061} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_016185062} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_016362121} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_016472316} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_016568515} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_016753366} & 5(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_016753367} & 2(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_016769796} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_016772363} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_016788140} & 0(-), 13(+) & \texttt{8\_9}\\
\texttt{19nh\_016813392} & 6(+), 12(-) & \texttt{10\_155}\\
\texttt{19nh\_016964776} & 3(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_016997847} & 10(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_017008448} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_017009546} & 9(-), 17(+) & \texttt{13a\_3549}\\
\texttt{19nh\_017215294} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_017370420} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_017462601} & 0(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_017507464} & 2(-), 15(+) & \texttt{13n\_3272}\\
\texttt{19nh\_017517486} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_017607661} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_017816779} & 3(+), 15(-) & \texttt{11n\_97}\\
\texttt{19nh\_017962944} & 0(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_017964264} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_018353531} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_018666915} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_018824293} & 6(+), 11(-) & \texttt{12n\_870}\\
\texttt{19nh\_018868569} & 2(-), 9(+) & \texttt{11n\_74}\\
\texttt{19nh\_019106598} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_019136302} & 17(-), 18(+) & \texttt{12n\_257}\\
\texttt{19nh\_019303986} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_019649660} & 3(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_019922221} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_019998379} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_020097419} & 0(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_020147174} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_020241564} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_020690781} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_020785483} & 9(+), 16(-) & \texttt{11n\_42}\\
\texttt{19nh\_021006572} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_021021652} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_021267884} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_021482477} & 4(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_021674069} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_021890024} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_021943210} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_021948363} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_022008906} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_022247482} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_022248995} & 2(+), 8(-) & \texttt{11n\_74}\\
\texttt{19nh\_022349631} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_022447959} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_022500292} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_022500537} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_022561069} & 7(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_022584266} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_022612108} & 5(+), 15(-) & \texttt{11n\_39}\\
\texttt{19nh\_022967800} & 0(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_023597756} & 3(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_023704863} & 16(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_023733938} & 12(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_023951371} & 2(-), 13(+) & \texttt{13n\_2290}\\
\texttt{19nh\_024637355} & 10(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_024658338} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_024839017} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_024974849} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_025050168} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_025073365} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_025414300} & 4(-), 8(+) & \texttt{11n\_73}\\
\texttt{19nh\_025495728} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_025534725} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_025643930} & 1(-), 8(+) & \texttt{10\_155}\\
\texttt{19nh\_025699330} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_025917786} & 1(+), 2(-) & \texttt{8\_8}\\
\texttt{19nh\_026230946} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_026367834} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_026946839} & 0(-), 5(+) & \texttt{9\_27}\\
\texttt{19nh\_027093484} & 1(-), 2(+) & \texttt{12n\_870}\\
\texttt{19nh\_027180586} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_027326800} & 6(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_027505481} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_028304008} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_028803790} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_028893988} & 3(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_029310017} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_029415983} & 6(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_029613844} & 2(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_030091168} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_030192174} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_030306338} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_031144280} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_031265888} & 6(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_033016485} & 6(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_035166582} & 0(+), 17(-) & \texttt{8\_9}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_004269034} & \texttt{0407\_0\_0} & \texttt{2c36\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_004834730} & \texttt{080b\_0\_0} & \texttt{4502\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_005154947} & \texttt{0100\_0\_0} & \texttt{0a39\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_005308347} & \texttt{083f\_0\_0} & \texttt{0d19\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005308348} & \texttt{0210\_0\_0} & \texttt{1803\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006074392} & \texttt{0003\_0\_0} & \texttt{0e0d\_0\_0} & \texttt{13n\_4384}\\
\texttt{19nh\_006366391} & \texttt{0036\_0\_0} & \texttt{3b16\_0\_0} & \texttt{11n\_172}\\
\texttt{19nh\_006450660} & \texttt{0100\_0\_0} & \texttt{2531\_0\_0} & \texttt{10\_22}\\
\texttt{19nh\_006573827} & \texttt{0307\_0\_0} & \texttt{1e25\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007098274} & \texttt{0d00\_0\_0} & \texttt{0039\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_007247044} & \texttt{0501\_0\_0} & \texttt{3630\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007247045} & \texttt{0304\_0\_0} & \texttt{1013\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007366662} & \texttt{0100\_0\_0} & \texttt{0d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007529684} & \texttt{0100\_0\_0} & \texttt{1a24\_0\_0} & \texttt{11a\_316}\\
\texttt{19nh\_007675815} & \texttt{0407\_0\_0} & \texttt{112d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007786634} & \texttt{0504\_0\_0} & \texttt{1d12\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_008072069} & \texttt{0003\_0\_0} & \texttt{2925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008439744} & \texttt{0100\_0\_0} & \texttt{0743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008715210} & \texttt{0100\_0\_0} & \texttt{0737\_0\_0} & \texttt{11n\_74}\\
\texttt{19nh\_008715211} & \texttt{0100\_0\_0} & \texttt{163c\_0\_0} & \texttt{9\_27}\\
\texttt{19nh\_008877669} & \texttt{1514\_0\_0} & \texttt{3713\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_009242457} & \texttt{041e\_0\_0} & \texttt{2b3a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_010001212} & \texttt{0407\_0\_0} & \texttt{3533\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_010267901} & \texttt{023c\_0\_0} & \texttt{1822\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_010937435} & \texttt{0d01\_0\_0} & \texttt{1a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011225412} & \texttt{0501\_0\_0} & \texttt{160c\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_011461812} & \texttt{0100\_0\_0} & \texttt{0549\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_011471473} & \texttt{0504\_0\_0} & \texttt{164b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011560166} & \texttt{0100\_0\_0} & \texttt{110d\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_011692682} & \texttt{0504\_0\_0} & \texttt{0b47\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011756305} & \texttt{0100\_0\_0} & \texttt{0a49\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_012085580} & \texttt{0908\_0\_0} & \texttt{1627\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_012274200} & \texttt{0100\_0\_0} & \texttt{0c09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012279907} & \texttt{0100\_0\_0} & \texttt{063f\_0\_0} & \texttt{13n\_3803}\\
\texttt{19nh\_012439502} & \texttt{0341\_0\_0} & \texttt{0114\_0\_-1} & \texttt{10\_137}\\
\texttt{19nh\_012522299} & \texttt{0501\_0\_0} & \texttt{0d20\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014997152} & \texttt{0124\_0\_0} & \texttt{2d0b\_0\_0} & \texttt{13a\_2991}\\
\texttt{19nh\_015307834} & \texttt{1407\_0\_0} & \texttt{181e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015451468} & \texttt{0100\_0\_0} & \texttt{0540\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_015476035} & \texttt{022c\_0\_0} & \texttt{1417\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_015511334} & \texttt{0c12\_0\_0} & \texttt{1a3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015728129} & \texttt{040a\_0\_0} & \texttt{0249\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015909498} & \texttt{0117\_0\_0} & \texttt{0c2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015996644} & \texttt{0c12\_0\_0} & \texttt{2b44\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_017445422} & \texttt{0100\_0\_0} & \texttt{0a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_017482302} & \texttt{1d1c\_0\_0} & \texttt{4409\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_017482305} & \texttt{171f\_0\_0} & \texttt{202e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_017697423} & \texttt{0504\_0\_0} & \texttt{1610\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_017925660} & \texttt{0608\_0\_0} & \texttt{0a19\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_018979058} & \texttt{080b\_0\_0} & \texttt{1610\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019199990} & \texttt{022c\_0\_0} & \texttt{3938\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019337022} & \texttt{0407\_0\_0} & \texttt{153a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019582409} & \texttt{0307\_0\_0} & \texttt{451f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019599893} & \texttt{2519\_0\_0} & \texttt{3130\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020495393} & \texttt{1427\_0\_0} & \texttt{1a40\_0\_0} & \texttt{12n\_313}\\
\texttt{19nh\_021147198} & \texttt{0501\_0\_0} & \texttt{1615\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_021296766} & \texttt{0100\_0\_0} & \texttt{0a34\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_021354186} & \texttt{013c\_0\_0} & \texttt{282b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021643384} & \texttt{0100\_0\_0} & \texttt{273b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021858226} & \texttt{0230\_0\_0} & \texttt{0007\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_022995497} & \texttt{0d09\_0\_0} & \texttt{2c2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_023951370} & \texttt{0100\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024640659} & \texttt{051c\_0\_0} & \texttt{0c16\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_024892099} & \texttt{080b\_0\_0} & \texttt{1846\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_024892619} & \texttt{0118\_0\_0} & \texttt{2e0f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_025000484} & \texttt{0d33\_0\_0} & \texttt{1417\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_025422064} & \texttt{0100\_0\_0} & \texttt{2139\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025770689} & \texttt{0307\_0\_0} & \texttt{282e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025957218} & \texttt{1013\_0\_0} & \texttt{0906\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026057405} & \texttt{0003\_0\_0} & \texttt{1348\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026367223} & \texttt{1110\_0\_0} & \texttt{270a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_026404289} & \texttt{0407\_0\_0} & \texttt{0e45\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_026452721} & \texttt{0100\_0\_0} & \texttt{1915\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026531882} & \texttt{0100\_0\_0} & \texttt{1208\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_027778578} & \texttt{0908\_0\_0} & \texttt{1d19\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029007134} & \texttt{2c2f\_0\_0} & \texttt{4001\_0\_1} & \texttt{10\_48}\\
\texttt{19nh\_029795062} & \texttt{0307\_0\_0} & \texttt{0a19\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_029853145} & \texttt{0501\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031009163} & \texttt{0407\_0\_0} & \texttt{134a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_031312950} & \texttt{0003\_0\_0} & \texttt{3b41\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032055452} & \texttt{0100\_0\_0} & \texttt{162c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032328772} & \texttt{0407\_0\_0} & \texttt{0c37\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_032405970} & \texttt{0140\_0\_0} & \texttt{2d29\_0\_0} & \texttt{11n\_74}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_001155591}}{19nh\_001155591})}\label{sec:recovered-broad-300-further-0421-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 230 knots use a native single crossing change or an opposite-sign pair, followed by 3,424 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 70 others use the marked oriented split and merge, followed by 995 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_001155591} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_001221432} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_001726161} & 2(-), 5(+) & \texttt{9\_27}\\
\texttt{19nh\_002248405} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_002487289} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_002507777} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_002945233} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_003109615} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_003166195} & 5(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_003409625} & 2(+), 11(-) & \texttt{13n\_3162}\\
\texttt{19nh\_004288695} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_004800582} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_005145383} & 5(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_005257526} & 9(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_005390342} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_005441278} & 7(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_005441279} & 3(-), 18(+) & \texttt{8\_20}\\
\texttt{19nh\_005755229} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_005755230} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_006316782} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_006316783} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006316784} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006612593} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_006802608} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_006802768} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_006880701} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_006956859} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_006956860} & 0(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_007081691} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_007115389} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_007115390} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_007296363} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_007683075} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_008105973} & 2(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_008118603} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_008118604} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_008118605} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_008118606} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_008363709} & 2(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_008802951} & 14(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_008802952} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_009199286} & 8(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_009368820} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_009369821} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_009369823} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_009369826} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_009369829} & 1(-), 11(+) & \texttt{13n\_3934}\\
\texttt{19nh\_009369830} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_009369831} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_009512435} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_009661000} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_009813147} & 18(-) & \texttt{unknot}\\
\texttt{19nh\_009813148} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_009862277} & 6(+), 17(-) & \texttt{11n\_37}\\
\texttt{19nh\_009956372} & 2(+), 9(-) & \texttt{8\_8}\\
\texttt{19nh\_009956373} & 2(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_010026899} & 6(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_010377943} & 14(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_010469284} & 4(+), 9(-) & \texttt{8\_8}\\
\texttt{19nh\_010469285} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_010505569} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_010505570} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_010505573} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_010505574} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_010575370} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_010575371} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_010575372} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_010575373} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_011081706} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_011116868} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_011137223} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_011137224} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_011137225} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_011137226} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011729956} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_011790420} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_011790423} & 3(-), 6(+) & \texttt{11n\_39}\\
\texttt{19nh\_011865918} & 9(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_011877627} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_011935505} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_012228581} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_012385272} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012424348} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_012424438} & 16(+) & \texttt{8\_9}\\
\texttt{19nh\_012851309} & 10(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_012937245} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_013235757} & 8(+), 10(-) & \texttt{11n\_97}\\
\texttt{19nh\_013437860} & 0(+), 7(-) & \texttt{8\_9}\\
\texttt{19nh\_013490074} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_013501789} & 4(-), 9(+) & \texttt{12n\_430}\\
\texttt{19nh\_013695812} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_013773763} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_013773764} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_013773766} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_013773769} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_013773770} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_013773772} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_013918535} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_013935084} & 5(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_014175381} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_014632386} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_014728313} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_015381262} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_015710426} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_015718035} & 1(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_016172610} & 5(+) & \texttt{6\_1}\\
\texttt{19nh\_016470165} & 0(+), 17(-) & \texttt{11n\_172}\\
\texttt{19nh\_016476294} & 1(-), 7(+) & \texttt{11a\_201}\\
\texttt{19nh\_016486266} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_016714725} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_016995323} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_017019351} & 9(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_017237346} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_017282870} & 8(+) & \texttt{6\_1}\\
\texttt{19nh\_017282871} & 8(-) & \texttt{6\_1}\\
\texttt{19nh\_018159397} & 1(-), 13(+) & \texttt{11n\_39}\\
\texttt{19nh\_018344947} & 6(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_018531141} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_018602195} & 4(+), 8(-) & \texttt{8\_8}\\
\texttt{19nh\_018917469} & 7(-), 13(+) & \texttt{11a\_87}\\
\texttt{19nh\_019103204} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_019464373} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_019490316} & 4(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_019491512} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_019623078} & 3(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_020266553} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_020348478} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_020476091} & 9(-) & \texttt{13n\_886}\\
\texttt{19nh\_020526018} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_020638453} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_020638454} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_020684023} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_020746777} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_020800009} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_021045817} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_021373117} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_021432366} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_021659996} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_021945005} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_022092284} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_022295282} & 5(-), 6(+) & \texttt{12n\_51}\\
\texttt{19nh\_022577155} & 2(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_022944431} & 1(+), 3(-) & \texttt{6\_1}\\
\texttt{19nh\_023124149} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_023792636} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_024582701} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_024823454} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_024895474} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_025009708} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_025056618} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_025443305} & 11(+), 16(-) & \texttt{12n\_782}\\
\texttt{19nh\_025464976} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_025788513} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_025905180} & 5(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_026273722} & 14(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_026288271} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_026855685} & 3(-), 16(+) & \texttt{9\_46}\\
\texttt{19nh\_027085567} & 5(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_027113399} & 1(+), 13(-) & \texttt{11n\_42}\\
\texttt{19nh\_027285504} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_027393216} & 1(+), 5(-) & \texttt{8\_8}\\
\texttt{19nh\_027791412} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_027828878} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_028065836} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_028421443} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_028931144} & 9(-), 16(+) & \texttt{10\_137}\\
\texttt{19nh\_029019344} & 3(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_029143227} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_029410892} & 6(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_029586593} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_029757170} & 0(+), 12(-) & \texttt{8\_9}\\
\texttt{19nh\_029918997} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_030245028} & 6(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_030344457} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_030763113} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_030794002} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_030920454} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_031122502} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_031272580} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_031285809} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_031344393} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_032254011} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_032304518} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_032531231} & 1(-), 4(+) & \texttt{9\_41}\\
\texttt{19nh\_032547682} & 7(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_032731677} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_032896030} & 5(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_032925887} & 9(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_033344858} & 0(+), 13(-) & \texttt{11a\_169}\\
\texttt{19nh\_033378402} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_033607006} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_034379929} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_034570791} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_034877567} & 13(+), 14(-) & \texttt{8\_9}\\
\texttt{19nh\_034960932} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_035417412} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_035663085} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_035998260} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_036482672} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_036686119} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_036686120} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_036710390} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_037082506} & 0(+), 4(-) & \texttt{8\_9}\\
\texttt{19nh\_037643537} & 13(+) & \texttt{11n\_42}\\
\texttt{19nh\_037738893} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_037905276} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_039115195} & 4(-), 10(+) & \texttt{11a\_58}\\
\texttt{19nh\_039385958} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_039556162} & 7(+), 16(-) & \texttt{10\_155}\\
\texttt{19nh\_039662808} & 11(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_039728691} & 7(-) & \texttt{11n\_21}\\
\texttt{19nh\_039856577} & 9(+), 13(-) & \texttt{12n\_51}\\
\texttt{19nh\_039911915} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_039949949} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_040551830} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_041270704} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_041298884} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_041363129} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_042412034} & 0(+), 2(-) & \texttt{12n\_256}\\
\texttt{19nh\_042914304} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_043525696} & 3(+), 10(-) & \texttt{11n\_97}\\
\texttt{19nh\_043970497} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_044598865} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_044666444} & 2(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_047304204} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_048172347} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_048261589} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_048873057} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_049226630} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_052928591} & 9(+), 15(-) & \texttt{10\_48}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_003195945} & \texttt{0100\_0\_0} & \texttt{083a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_003692042} & \texttt{0407\_0\_0} & \texttt{033e\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_004358808} & \texttt{0238\_0\_0} & \texttt{044b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006977220} & \texttt{0307\_0\_0} & \texttt{0049\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007062833} & \texttt{0a24\_0\_0} & \texttt{0c4b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_007246104} & \texttt{0302\_0\_0} & \texttt{0b48\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_008838726} & \texttt{1230\_0\_0} & \texttt{2406\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_009862276} & \texttt{0c0f\_0\_0} & \texttt{003a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012364451} & \texttt{0500\_0\_0} & \texttt{3e3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_013350588} & \texttt{0629\_0\_0} & \texttt{0a48\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014309876} & \texttt{0100\_0\_0} & \texttt{0a17\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_018748004} & \texttt{0908\_0\_0} & \texttt{3337\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019020119} & \texttt{021c\_0\_0} & \texttt{043d\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_019020120} & \texttt{0407\_0\_0} & \texttt{1737\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019241607} & \texttt{0100\_0\_0} & \texttt{1238\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020915878} & \texttt{0100\_0\_0} & \texttt{113e\_0\_0} & \texttt{13n\_756}\\
\texttt{19nh\_021118707} & \texttt{013c\_0\_0} & \texttt{0049\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_021473215} & \texttt{0e04\_0\_0} & \texttt{153c\_0\_0} & \texttt{10\_129}\\
\texttt{19nh\_021659995} & \texttt{0605\_0\_0} & \texttt{2a25\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_021793027} & \texttt{0d00\_0\_0} & \texttt{0240\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_021793030} & \texttt{0307\_0\_0} & \texttt{123c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_022011068} & \texttt{0605\_0\_0} & \texttt{3747\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_022011069} & \texttt{0905\_0\_0} & \texttt{1b3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_022510273} & \texttt{0100\_0\_0} & \texttt{1320\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_023363920} & \texttt{023c\_0\_0} & \texttt{0c26\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_023490100} & \texttt{013c\_0\_0} & \texttt{0c12\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_023557324} & \texttt{0630\_0\_0} & \texttt{0b3d\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_023645184} & \texttt{160c\_0\_0} & \texttt{0728\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_023649778} & \texttt{2802\_0\_0} & \texttt{0d41\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_024678867} & \texttt{073b\_0\_0} & \texttt{383b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024929931} & \texttt{1110\_0\_0} & \texttt{150f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_025094513} & \texttt{0228\_0\_0} & \texttt{181b\_0\_0} & \texttt{11a\_316}\\
\texttt{19nh\_025275271} & \texttt{0504\_0\_0} & \texttt{1511\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_025465657} & \texttt{0100\_0\_0} & \texttt{1110\_0\_0} & \texttt{11a\_316}\\
\texttt{19nh\_025881977} & \texttt{110e\_0\_0} & \texttt{373d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026352708} & \texttt{0b0f\_0\_0} & \texttt{2f21\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026477287} & \texttt{0100\_0\_0} & \texttt{1d19\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_026864918} & \texttt{0110\_0\_0} & \texttt{2307\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_027194780} & \texttt{0100\_0\_0} & \texttt{2324\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_027992773} & \texttt{443e\_0\_0} & \texttt{1506\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_028131855} & \texttt{0118\_0\_0} & \texttt{1849\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_030347901} & \texttt{121c\_0\_0} & \texttt{0f1f\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_030849086} & \texttt{0407\_0\_0} & \texttt{0c43\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_030907661} & \texttt{012c\_0\_0} & \texttt{0723\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_030907662} & \texttt{0d01\_0\_0} & \texttt{3530\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_031366540} & \texttt{0944\_0\_0} & \texttt{270f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031986267} & \texttt{080b\_0\_0} & \texttt{1f2b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031986268} & \texttt{0624\_0\_0} & \texttt{1802\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_032234724} & \texttt{0003\_0\_0} & \texttt{1f32\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_033067496} & \texttt{0244\_0\_0} & \texttt{2c33\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_033167529} & \texttt{0407\_0\_0} & \texttt{2447\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_033295741} & \texttt{0100\_0\_0} & \texttt{002d\_0\_1} & \texttt{12n\_257}\\
\texttt{19nh\_034565808} & \texttt{0100\_0\_0} & \texttt{1230\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034699305} & \texttt{0905\_0\_0} & \texttt{0504\_0\_1} & \texttt{10\_153}\\
\texttt{19nh\_035264833} & \texttt{0c0f\_0\_0} & \texttt{0022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035284098} & \texttt{181b\_0\_0} & \texttt{0f33\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036325973} & \texttt{0220\_0\_0} & \texttt{1c36\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_036369202} & \texttt{1110\_0\_0} & \texttt{1c1a\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_036384005} & \texttt{0118\_0\_0} & \texttt{073f\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_036384804} & \texttt{0100\_0\_0} & \texttt{181f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_036775643} & \texttt{0100\_0\_0} & \texttt{064b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_037451741} & \texttt{040e\_0\_0} & \texttt{193e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_037806889} & \texttt{0003\_0\_0} & \texttt{081a\_0\_0} & \texttt{13n\_886}\\
\texttt{19nh\_037921293} & \texttt{0100\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040151779} & \texttt{0100\_0\_0} & \texttt{0f13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040532876} & \texttt{0100\_0\_0} & \texttt{0743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041747331} & \texttt{051d\_0\_0} & \texttt{2c3e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043248599} & \texttt{0003\_0\_0} & \texttt{2743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047183833} & \texttt{0100\_0\_0} & \texttt{0a20\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047337282} & \texttt{0307\_0\_0} & \texttt{201e\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_000969275}}{19nh\_000969275})}\label{sec:recovered-broad-300-further-0422-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 240 knots use a native single crossing change or an opposite-sign pair, followed by 3,503 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 60 others use the marked oriented split and merge, followed by 886 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000969275} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_000969276} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000969278} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_001113829} & 7(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_001347146} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_003216168} & 0(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_004487651} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_004955377} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_005206094} & 15(+), 17(-) & \texttt{10\_22}\\
\texttt{19nh\_005502665} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_007327644} & 3(-), 11(+) & \texttt{11a\_165}\\
\texttt{19nh\_008117497} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_009258745} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_009504366} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_009504367} & 2(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_009504368} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_009504369} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_009965388} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_010140123} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_010265303} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_010265304} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_010288523} & 4(-), 11(+) & \texttt{8\_8}\\
\texttt{19nh\_010433592} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_010565468} & 0(-), 6(+) & \texttt{8\_8}\\
\texttt{19nh\_010565470} & 5(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_010565473} & 2(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_010565474} & 0(-), 3(+) & \texttt{8\_8}\\
\texttt{19nh\_011037699} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_011058984} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_012207018} & 2(+), 14(-) & \texttt{11n\_97}\\
\texttt{19nh\_013136341} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_013430696} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_013430697} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_013572625} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_013606197} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_013708914} & 4(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_014234834} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_014234835} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_014356143} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_014356144} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_014503644} & 0(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_014503645} & 0(+), 12(-) & \texttt{13n\_939}\\
\texttt{19nh\_014503646} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_014796920} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_014949269} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_014970211} & 3(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_015097815} & 9(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_015269158} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_015516020} & 9(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_015611484} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015726318} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_015751633} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_015957445} & 0(+), 3(-) & \texttt{12n\_420}\\
\texttt{19nh\_016049389} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_016086069} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_016235381} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_016271255} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_016271258} & 8(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_016708182} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_016978419} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_017223725} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_017428896} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_017590373} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_017590374} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_017837860} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_018065600} & 3(-), 6(+) & \texttt{8\_8}\\
\texttt{19nh\_018322118} & 10(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_018693945} & 2(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_018763291} & 8(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_019485508} & 3(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_019606360} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_019606361} & 8(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_019606362} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_019606363} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_019839854} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_019839855} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_020000263} & 7(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_020230606} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_020230607} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_020288587} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_020288588} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_020404298} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_020761983} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_020922651} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_021085723} & 3(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_021110512} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_021110513} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_021227613} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_021605102} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_021605103} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_021824961} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_021920566} & 4(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_022200416} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_022200417} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_022236193} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_022268985} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_022268986} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_023779595} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_023848828} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_023858736} & 3(-), 12(+) & \texttt{13n\_3405}\\
\texttt{19nh\_023883224} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_024360686} & 8(+), 13(-) & \texttt{8\_20}\\
\texttt{19nh\_024426158} & 1(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_024547894} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_024658693} & 0(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_024969243} & 17(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_024973252} & 0(-), 2(+) & \texttt{unknot}\\
\texttt{19nh\_025063225} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_025098294} & 10(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_025120039} & 13(+), 17(-) & \texttt{8\_9}\\
\texttt{19nh\_025176716} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_025287717} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_025462450} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_025829719} & 10(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_025903546} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_025978514} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_026197674} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_026386818} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_026730622} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_026955533} & 9(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_026955534} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_026977280} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_027091522} & 8(+), 17(-) & \texttt{13n\_2400}\\
\texttt{19nh\_027294914} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_027311411} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_027361015} & 3(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_027404123} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_027536420} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_027566502} & 12(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_027582913} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_027582914} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_027582915} & 5(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_027582916} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_027717745} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_027843400} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_027974152} & 15(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_028173267} & 2(-), 10(+) & \texttt{13n\_2520}\\
\texttt{19nh\_028374862} & 1(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_028563273} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_029053225} & 7(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_029053226} & 10(+), 16(-) & \texttt{8\_8}\\
\texttt{19nh\_029076976} & 3(+), 15(-) & \texttt{12n\_430}\\
\texttt{19nh\_029084171} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_029619480} & 5(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_029655549} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_029655550} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_030040583} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_030178353} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_030281719} & 16(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_030356676} & 0(+), 2(-) & \texttt{8\_8}\\
\texttt{19nh\_030406763} & 10(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_030723348} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_030732804} & 1(-), 16(+) & \texttt{11n\_97}\\
\texttt{19nh\_030823902} & 2(+), 11(-) & \texttt{12n\_394}\\
\texttt{19nh\_031212004} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_031413384} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_031590501} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_031757777} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_031961589} & 0(+), 4(-) & \texttt{8\_8}\\
\texttt{19nh\_031961590} & 1(-), 3(+) & \texttt{8\_8}\\
\texttt{19nh\_032019563} & 0(-), 5(+) & \texttt{8\_9}\\
\texttt{19nh\_032038369} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_032089138} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_032569079} & 7(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_032621618} & 0(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_032627231} & 1(+), 17(-) & \texttt{11a\_316}\\
\texttt{19nh\_032776353} & 0(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_033040909} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_033040910} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_033040912} & 0(-), 16(+) & \texttt{9\_41}\\
\texttt{19nh\_033054089} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_033073456} & 10(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_033266683} & 3(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_033278420} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_033723849} & 0(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_033823965} & 11(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_034160989} & 5(-), 10(+) & \texttt{9\_27}\\
\texttt{19nh\_035006482} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_035065006} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_035894753} & 6(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_036429656} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_036717189} & 4(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_036963197} & 3(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_037256071} & 0(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_037786378} & 9(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_037850374} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_038342828} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_038649177} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_039847938} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_040012054} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_040214369} & 0(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_040224812} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_040323648} & 1(-), 11(+) & \texttt{10\_48}\\
\texttt{19nh\_040430791} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_040814683} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_041053599} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_042341882} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_042439948} & 0(-), 6(+) & \texttt{11a\_326}\\
\texttt{19nh\_042567789} & 4(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_042773712} & 7(-), 10(+) & \texttt{11n\_132}\\
\texttt{19nh\_042792772} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_043809295} & 1(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_044437375} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_045024788} & 5(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_045349721} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_045523995} & 1(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_045528209} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_045557082} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_046015068} & 2(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_046135850} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_047110669} & 9(+), 13(-) & \texttt{10\_48}\\
\texttt{19nh\_047491499} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_047941792} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_048131937} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_048288558} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_048288559} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_048515114} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_048586796} & 4(-), 13(+) & \texttt{13n\_3900}\\
\texttt{19nh\_048705912} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_048857132} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_049868627} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_049914449} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_050181597} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_050215561} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_050529110} & 2(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_050891382} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_050907541} & 0(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_051060851} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_051060852} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_052385065} & 12(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_053240973} & 2(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_054506741} & 10(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_054633523} & 16(+), 17(-) & \texttt{11n\_39}\\
\texttt{19nh\_054991624} & 1(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_055080973} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_055508840} & 6(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_056093811} & 3(-), 17(+) & \texttt{8\_20}\\
\texttt{19nh\_060443828} & 7(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_060648300} & 4(+), 9(-) & \texttt{12a\_100}\\
\texttt{19nh\_061081790} & 0(-), 8(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_003879056} & \texttt{041f\_0\_0} & \texttt{173c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005738179} & \texttt{0908\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007098670} & \texttt{1013\_0\_0} & \texttt{1510\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_008388971} & \texttt{0d0c\_0\_0} & \texttt{1e49\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_012340018} & \texttt{0402\_0\_0} & \texttt{2f25\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012762670} & \texttt{0100\_0\_0} & \texttt{0b0c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_012762671} & \texttt{0c0f\_0\_0} & \texttt{1013\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_013606198} & \texttt{0412\_0\_0} & \texttt{1c22\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015028239} & \texttt{0100\_0\_0} & \texttt{2e41\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_015292003} & \texttt{0a44\_0\_0} & \texttt{0b10\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_016294543} & \texttt{1d1c\_0\_0} & \texttt{041f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_016422441} & \texttt{0a30\_0\_0} & \texttt{203e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_016882015} & \texttt{1110\_0\_0} & \texttt{1d25\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019827768} & \texttt{1a34\_0\_0} & \texttt{0a40\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021005536} & \texttt{0100\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021351524} & \texttt{0407\_0\_0} & \texttt{1949\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024339495} & \texttt{0100\_0\_0} & \texttt{201e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024339496} & \texttt{0100\_0\_0} & \texttt{2c2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_024789063} & \texttt{0228\_0\_0} & \texttt{1610\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025519458} & \texttt{0224\_0\_0} & \texttt{0c39\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_027304985} & \texttt{0b2b\_0\_0} & \texttt{131c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_027741881} & \texttt{0c27\_0\_0} & \texttt{0601\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_028134842} & \texttt{0100\_0\_0} & \texttt{1013\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029574923} & \texttt{2d2c\_0\_0} & \texttt{2233\_0\_1} & \texttt{10\_155}\\
\texttt{19nh\_030499686} & \texttt{0003\_0\_0} & \texttt{3938\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_030664020} & \texttt{0c13\_0\_0} & \texttt{3146\_0\_-1} & \texttt{9\_27}\\
\texttt{19nh\_030823901} & \texttt{0407\_0\_0} & \texttt{0c12\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031578188} & \texttt{080b\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032697218} & \texttt{1317\_0\_0} & \texttt{0249\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_033023908} & \texttt{0228\_0\_0} & \texttt{0f37\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_033105915} & \texttt{0003\_0\_0} & \texttt{0905\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_033427334} & \texttt{0903\_0\_0} & \texttt{0a3b\_0\_0} & \texttt{10\_129}\\
\texttt{19nh\_033675084} & \texttt{0c0f\_0\_0} & \texttt{153b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_034594615} & \texttt{0003\_0\_0} & \texttt{0905\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035056644} & \texttt{022c\_0\_0} & \texttt{0043\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036868886} & \texttt{0003\_0\_0} & \texttt{1c1a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_037499936} & \texttt{0407\_0\_0} & \texttt{0003\_0\_0} & \texttt{13n\_4384}\\
\texttt{19nh\_038187102} & \texttt{0329\_0\_0} & \texttt{010c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_038489459} & \texttt{0100\_0\_0} & \texttt{1144\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_038785746} & \texttt{0c0a\_0\_0} & \texttt{1e3b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_039963220} & \texttt{0325\_0\_0} & \texttt{0f12\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_041211705} & \texttt{0d0c\_0\_0} & \texttt{1941\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041211707} & \texttt{0407\_0\_0} & \texttt{0806\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041533615} & \texttt{0220\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_041798710} & \texttt{0100\_0\_0} & \texttt{2634\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_042528476} & \texttt{0c12\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_042578337} & \texttt{0c32\_0\_0} & \texttt{3938\_0\_0} & \texttt{11n\_172}\\
\texttt{19nh\_042951060} & \texttt{0100\_0\_0} & \texttt{2a48\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043679439} & \texttt{0100\_0\_0} & \texttt{1343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_044088788} & \texttt{0100\_0\_0} & \texttt{1244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045551853} & \texttt{070b\_0\_0} & \texttt{1d0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_046727903} & \texttt{070b\_0\_0} & \texttt{2d2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047956902} & \texttt{0100\_0\_0} & \texttt{0f10\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_050082629} & \texttt{0100\_0\_0} & \texttt{0842\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050743397} & \texttt{070b\_0\_0} & \texttt{3926\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050928151} & \texttt{0003\_0\_0} & \texttt{483e\_0\_0} & \texttt{13n\_2747}\\
\texttt{19nh\_052060564} & \texttt{0504\_0\_0} & \texttt{1110\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_055252488} & \texttt{0100\_0\_0} & \texttt{1234\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_057883273} & \texttt{0504\_0\_0} & \texttt{100e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_068449723} & \texttt{0c0f\_0\_0} & \texttt{3249\_0\_1} & \texttt{unknot}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_004058288}}{19nh\_004058288})}\label{sec:recovered-broad-300-further-0423-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 222 knots use a native single crossing change or an opposite-sign pair, followed by 3,253 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 78 others use the marked oriented split and merge, followed by 1,175 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_004058288} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_004813995} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_004961512} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_005515654} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_006369188} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_006428405} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_006428407} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_006598164} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_006750845} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_007463699} & 2(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_007463700} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_008274363} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_008522586} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_009658792} & 9(+), 16(-) & \texttt{9\_46}\\
\texttt{19nh\_010191758} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_010946817} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_011040851} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_011912903} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_012618664} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_012618668} & 3(+) & \texttt{11n\_42}\\
\texttt{19nh\_014520506} & 10(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_014822178} & 9(-), 16(+) & \texttt{11n\_139}\\
\texttt{19nh\_015320812} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_015320816} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_015501610} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015501612} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_015501615} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_015501616} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_015712906} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_016155657} & 4(-), 12(+) & \texttt{11n\_97}\\
\texttt{19nh\_016402448} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_016402449} & 4(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_016469536} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_016774087} & 5(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_017710605} & 1(+), 5(-) & \texttt{6\_1}\\
\texttt{19nh\_018002631} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_018292270} & 11(+) & \texttt{6\_1}\\
\texttt{19nh\_018433568} & 11(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_019614490} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_019660707} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_019669787} & 0(-), 11(+) & \texttt{10\_153}\\
\texttt{19nh\_020289214} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_020289215} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_020698450} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_021433614} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_021433615} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_022382609} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_022521514} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_022649871} & 3(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_022717507} & 6(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_023132072} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{19nh\_023345812} & 7(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_023640587} & 13(-), 14(+) & \texttt{13n\_3803}\\
\texttt{19nh\_024238510} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_024977314} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_025155222} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_025222283} & 0(-), 13(+) & \texttt{12n\_313}\\
\texttt{19nh\_025222284} & 0(-), 12(+) & \texttt{12n\_313}\\
\texttt{19nh\_025308076} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_025407241} & 0(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_025636171} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_026740012} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_026808595} & 11(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_026852750} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_027119311} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_027188917} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_028107282} & 10(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_028360826} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_028665300} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_028666254} & 1(+), 12(-) & \texttt{10\_155}\\
\texttt{19nh\_029157473} & 4(+), 10(-) & \texttt{11n\_74}\\
\texttt{19nh\_029279271} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_029432034} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_029556929} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_029838913} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_029965632} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_030346949} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_030346950} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_030694534} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_031072647} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_031980648} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_032029480} & 2(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_032158638} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_032422111} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_033432415} & 8(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_033910072} & 6(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_034057322} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{19nh\_034423942} & 2(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_034811460} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_034954493} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_035241816} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_035420156} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_035976717} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_036218338} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_036340373} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_036547105} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_036559099} & 6(+), 14(-) & \texttt{11n\_74}\\
\texttt{19nh\_036997617} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_037198887} & 0(-), 1(+) & \texttt{12n\_802}\\
\texttt{19nh\_037276293} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_037279083} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_037409756} & 4(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_037847506} & 2(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_037941965} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_038148044} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_038496419} & 4(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_038545382} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_038968650} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_039015734} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_039015735} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_039111423} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_039379205} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_039428642} & 0(+), 7(-) & \texttt{9\_27}\\
\texttt{19nh\_040414909} & 4(-), 10(+) & \texttt{12n\_462}\\
\texttt{19nh\_040549324} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_040992091} & 4(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_041183874} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_041360775} & 2(-), 13(+) & \texttt{10\_140}\\
\texttt{19nh\_041462800} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_041701900} & 1(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_042243160} & 7(+), 9(-) & \texttt{12n\_430}\\
\texttt{19nh\_042314231} & 5(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_042547588} & 0(-), 11(+) & \texttt{12n\_676}\\
\texttt{19nh\_042718593} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_042848500} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_043057221} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_043094455} & 0(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_043228317} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_043307811} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_043447800} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_043450480} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_043487291} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_043551401} & 13(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_043800760} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_043844286} & 3(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_043876574} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_044043353} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_044421750} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_044458312} & 5(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_044771824} & 3(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_044829998} & 3(-), 4(+) & \texttt{8\_8}\\
\texttt{19nh\_044829999} & 0(+), 3(-) & \texttt{13n\_3162}\\
\texttt{19nh\_046197753} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_046337600} & 1(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_047290243} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_047329473} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_047626271} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_047868637} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_048308638} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_048667408} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_049009993} & 3(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_049130588} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_049467494} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_049606120} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_049758108} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_050099110} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_050279038} & 0(+), 5(-) & \texttt{6\_1}\\
\texttt{19nh\_050522006} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_050728883} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_051215836} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_051931246} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_052064207} & 1(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_052149682} & 11(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_052705348} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_052705349} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_052791033} & 7(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_052914902} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_053028025} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_053238927} & 12(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_053547680} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_053741772} & 5(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_053936876} & 2(-), 15(+) & \texttt{12n\_802}\\
\texttt{19nh\_054190428} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_054543708} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_054761053} & 3(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_054767787} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_054990130} & 6(+), 14(-) & \texttt{9\_46}\\
\texttt{19nh\_055036702} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_055195968} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_055412255} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_055792622} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_055854456} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_056122321} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_056445549} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_056663833} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_056725646} & 2(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_057042022} & 4(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_057129495} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_057371190} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_057374453} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_058394119} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_059943042} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_060411590} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_060789990} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_062247246} & 4(-), 16(+) & \texttt{11n\_97}\\
\texttt{19nh\_062473210} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_062791679} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_062966332} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_063384018} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_063610555} & 0(+), 2(-) & \texttt{13n\_3162}\\
\texttt{19nh\_064848142} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_064920204} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_065390728} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_065892598} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_066130316} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_066749089} & 6(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_067024812} & 0(-), 7(+) & \texttt{12a\_887}\\
\texttt{19nh\_067851025} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_067991636} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_068194611} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_068944360} & 9(+), 18(-) & \texttt{12n\_87}\\
\texttt{19nh\_069146833} & 6(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_069688075} & 6(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_072224026} & 7(-), 11(+) & \texttt{10\_153}\\
\texttt{19nh\_072632352} & 2(+), 16(-) & \texttt{13n\_1367}\\
\texttt{19nh\_072846554} & 10(+), 17(-) & \texttt{11n\_97}\\
\texttt{19nh\_075941761} & 4(-), 7(+) & \texttt{9\_27}\\
\texttt{19nh\_076307102} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_077214363} & 4(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_078768299} & 4(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_084593875} & 1(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_093742591} & 7(+), 11(-) & \texttt{9\_46}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_005414457} & \texttt{080b\_0\_0} & \texttt{3140\_0\_0} & \texttt{13a\_296}\\
\texttt{19nh\_007529114} & \texttt{0100\_0\_0} & \texttt{2411\_0\_-1} & \texttt{12a\_879}\\
\texttt{19nh\_011386041} & \texttt{120d\_0\_0} & \texttt{2e4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014020942} & \texttt{0504\_0\_0} & \texttt{3f2b\_0\_-1} & \texttt{10\_22}\\
\texttt{19nh\_015250745} & \texttt{0244\_0\_0} & \texttt{4028\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_017741349} & \texttt{0307\_0\_0} & \texttt{0a21\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_017741350} & \texttt{0501\_0\_0} & \texttt{351a\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_020486858} & \texttt{080b\_0\_0} & \texttt{1e10\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020829729} & \texttt{0100\_0\_0} & \texttt{2f1f\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_020829730} & \texttt{042a\_0\_0} & \texttt{193d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_023098942} & \texttt{0908\_0\_0} & \texttt{3503\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028970604} & \texttt{0c0f\_0\_0} & \texttt{122c\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_029937521} & \texttt{0100\_0\_0} & \texttt{0d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_030057561} & \texttt{0b38\_0\_0} & \texttt{2e49\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_031913230} & \texttt{2329\_0\_0} & \texttt{0445\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_031924790} & \texttt{1514\_0\_0} & \texttt{0c35\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_031924791} & \texttt{0100\_0\_0} & \texttt{0a2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032776979} & \texttt{040b\_0\_0} & \texttt{183d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_034310392} & \texttt{0100\_0\_0} & \texttt{2c2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034310393} & \texttt{0100\_0\_0} & \texttt{201e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035790147} & \texttt{0100\_0\_0} & \texttt{0530\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036381077} & \texttt{022f\_0\_0} & \texttt{3825\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_037020066} & \texttt{0908\_0\_0} & \texttt{1a15\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_038497449} & \texttt{0942\_0\_0} & \texttt{0249\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_038573367} & \texttt{022c\_0\_0} & \texttt{1110\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_038589710} & \texttt{0124\_0\_0} & \texttt{051d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_039141581} & \texttt{0407\_0\_0} & \texttt{0839\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_039618104} & \texttt{0416\_0\_0} & \texttt{1d1c\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_039657179} & \texttt{0504\_0\_0} & \texttt{4845\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_040414908} & \texttt{0908\_0\_0} & \texttt{082a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040414910} & \texttt{0100\_0\_0} & \texttt{2a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040414911} & \texttt{0407\_0\_0} & \texttt{373a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040885930} & \texttt{070a\_0\_0} & \texttt{3016\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041359561} & \texttt{000a\_0\_0} & \texttt{2f3e\_0\_-1} & \texttt{12n\_782}\\
\texttt{19nh\_041591049} & \texttt{0407\_0\_0} & \texttt{122c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_042429176} & \texttt{0228\_0\_0} & \texttt{381e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043492458} & \texttt{0735\_0\_0} & \texttt{080b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043674996} & \texttt{0500\_0\_0} & \texttt{0445\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_044185707} & \texttt{0407\_0\_0} & \texttt{082a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_044694713} & \texttt{0100\_0\_0} & \texttt{144b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_045218310} & \texttt{0148\_0\_0} & \texttt{2e28\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045303477} & \texttt{040b\_0\_0} & \texttt{1911\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_045792535} & \texttt{1b34\_0\_0} & \texttt{1d3c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_045908697} & \texttt{0228\_0\_0} & \texttt{341e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_046740803} & \texttt{0111\_0\_0} & \texttt{1d32\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047268133} & \texttt{0307\_0\_0} & \texttt{171b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047268135} & \texttt{0307\_0\_0} & \texttt{171b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047268136} & \texttt{0248\_0\_0} & \texttt{0f13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047454402} & \texttt{0244\_0\_0} & \texttt{284b\_0\_1} & \texttt{11n\_139}\\
\texttt{19nh\_047518089} & \texttt{293d\_0\_1} & \texttt{242f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_047663270} & \texttt{0901\_0\_0} & \texttt{0e2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048415118} & \texttt{000a\_0\_0} & \texttt{1546\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_048680554} & \texttt{1525\_0\_0} & \texttt{2524\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_049009669} & \texttt{0501\_0\_0} & \texttt{3e30\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_049493466} & \texttt{0100\_0\_0} & \texttt{0c1a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050350750} & \texttt{0240\_0\_0} & \texttt{1e38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050350751} & \texttt{0908\_0\_0} & \texttt{1221\_0\_0} & \texttt{11n\_74}\\
\texttt{19nh\_051538304} & \texttt{0608\_0\_0} & \texttt{0a28\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_052172179} & \texttt{0407\_0\_0} & \texttt{0343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_053371508} & \texttt{0915\_0\_0} & \texttt{272b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_054051231} & \texttt{0003\_0\_0} & \texttt{0f43\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_054990129} & \texttt{040a\_0\_0} & \texttt{0003\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_055418968} & \texttt{1d19\_0\_0} & \texttt{3d00\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_056455144} & \texttt{0501\_0\_0} & \texttt{141b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_056619020} & \texttt{0407\_0\_0} & \texttt{0c43\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_058680119} & \texttt{0926\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_058759851} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_060333744} & \texttt{023c\_0\_0} & \texttt{1218\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062838629} & \texttt{1907\_0\_0} & \texttt{0f37\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063596343} & \texttt{023c\_0\_0} & \texttt{263b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_063649537} & \texttt{0100\_0\_0} & \texttt{0511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063909289} & \texttt{0307\_0\_0} & \texttt{060d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_064632807} & \texttt{0421\_0\_0} & \texttt{3244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_066087216} & \texttt{031f\_0\_0} & \texttt{3317\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_072014656} & \texttt{0100\_0\_0} & \texttt{1a08\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_072255480} & \texttt{040a\_0\_0} & \texttt{164b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_072540022} & \texttt{0230\_0\_0} & \texttt{1941\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_087201435} & \texttt{0003\_0\_0} & \texttt{2521\_0\_0} & \texttt{6\_1}\\
\end{longtable}

\subsection{299 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_006772379}}{19nh\_006772379})}\label{sec:recovered-broad-299-further-0430-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 299 upper bounds improve to one. For 223 knots use a native single crossing change or an opposite-sign pair, followed by 3,366 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 76 others use the marked oriented split and merge, followed by 1,120 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 1 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_006772379} & 0(-), 9(+) & \texttt{12a\_425}\\
\texttt{19nh\_011145191} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_011370040} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_012472708} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_012472709} & 4(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_013697068} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_013719867} & 0(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_015717958} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_015791883} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_017044041} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_018394716} & 14(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_018510723} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_018510724} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_018539754} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_019972182} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_020382484} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_020382485} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_020542393} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_021271414} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_021271415} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_021271416} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_021271417} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_021271418} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_021271419} & 15(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_021829487} & 2(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_022356034} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_022397777} & 2(+), 7(-) & \texttt{11n\_74}\\
\texttt{19nh\_024211196} & 1(-), 3(+) & \texttt{13n\_3938}\\
\texttt{19nh\_024394625} & 0(+), 2(-) & \texttt{8\_8}\\
\texttt{19nh\_025140691} & 1(-), 12(+) & \texttt{11a\_58}\\
\texttt{19nh\_026507282} & 3(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_026654063} & 2(+), 5(-) & \texttt{9\_27}\\
\texttt{19nh\_026654064} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_027356822} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_027847525} & 0(+), 3(-) & \texttt{8\_8}\\
\texttt{19nh\_028852509} & 4(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_029239412} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_029239413} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_030208638} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_030530844} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_030595112} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_030595113} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_030963197} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_031669185} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_031876761} & 1(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_032070487} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_032391714} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_032890345} & 2(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_033415387} & 13(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_033866817} & 1(+) & \texttt{13n\_1548}\\
\texttt{19nh\_034570344} & 2(-), 12(+) & \texttt{10\_153}\\
\texttt{19nh\_034618068} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_035021310} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_035067015} & 0(+), 10(-) & \texttt{8\_9}\\
\texttt{19nh\_035655843} & 4(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_035655845} & 2(+), 9(-) & \texttt{11n\_132}\\
\texttt{19nh\_035956227} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_036063684} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_036063685} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_036334320} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_037092351} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_037789041} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_039572368} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_039919865} & 2(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_040224240} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_040280838} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_040280840} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_040299235} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_040648588} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_041077897} & 4(+), 13(-) & \texttt{8\_20}\\
\texttt{19nh\_041429901} & 3(+), 15(-) & \texttt{11n\_42}\\
\texttt{19nh\_041429902} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_041593022} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_041593023} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_041810593} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_041836938} & 2(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_041848507} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_041968832} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_042421987} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_042481904} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_043203877} & 0(-), 13(+) & \texttt{13n\_3162}\\
\texttt{19nh\_043203878} & 12(-), 17(+) & \texttt{11n\_42}\\
\texttt{19nh\_043423554} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_043666896} & 2(-), 8(+) & \texttt{8\_20}\\
\texttt{19nh\_043787920} & 5(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_044109769} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_044177192} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_044519171} & 7(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_044756376} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_045328195} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_045667343} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_046226182} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_046390208} & 0(-), 11(+) & \texttt{12n\_430}\\
\texttt{19nh\_046791471} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_047311306} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_047829271} & 2(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_048039423} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_048642106} & 0(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_048835928} & 5(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_048937998} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_049104877} & 15(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_049311119} & 2(+), 14(-) & \texttt{11n\_74}\\
\texttt{19nh\_049355681} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_049409005} & 2(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_049798848} & 0(+), 9(-) & \texttt{13n\_2934}\\
\texttt{19nh\_050026872} & 1(-), 11(+) & \texttt{9\_46}\\
\texttt{19nh\_050094867} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_050313074} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_050495591} & 9(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_050689557} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_051068051} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_052094106} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_052637294} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_052764201} & 8(+), 15(-) & \texttt{10\_129}\\
\texttt{19nh\_053312221} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_053412205} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_053998101} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_054006592} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_054240088} & 6(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_054262999} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_054325686} & 8(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_054620574} & 11(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_054914403} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_054914405} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_054914407} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_054914408} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_055211755} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_055318137} & 2(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_055697489} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_055980575} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_056117457} & 0(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_056258331} & 0(+), 8(-) & \texttt{13n\_5031}\\
\texttt{19nh\_056307730} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_057119323} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_057225028} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_057250089} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_057298687} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_057420142} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_057461202} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_057559480} & 15(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_057635998} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_058078114} & 3(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_058356008} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_058768369} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_058838150} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_059066382} & 0(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_059229287} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_059554537} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_060082325} & 2(-), 11(+) & \texttt{13a\_4040}\\
\texttt{19nh\_060229805} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_060236591} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_060348589} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_060353844} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_060576727} & 12(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_060884884} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_061546252} & 0(-), 10(+) & \texttt{13n\_3725}\\
\texttt{19nh\_061825700} & 1(+), 14(-) & \texttt{10\_129}\\
\texttt{19nh\_062287779} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_062445105} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_062606710} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_062606711} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_063080673} & 0(+), 10(-) & \texttt{13n\_3865}\\
\texttt{19nh\_063468572} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_064056185} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_064224094} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_064304966} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_064417807} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_064417808} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_064567187} & 4(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_065237684} & 13(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_065317920} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_065495293} & 0(-), 18(+) & \texttt{12a\_887}\\
\texttt{19nh\_065528014} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_065994359} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_066150725} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_066893694} & 2(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_067357358} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_067615957} & 3(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_067657267} & 4(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_069859841} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_069999126} & 6(-), 12(+) & \texttt{13n\_2209}\\
\texttt{19nh\_069999127} & 0(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_069999129} & 0(+), 11(-) & \texttt{13n\_2209}\\
\texttt{19nh\_070887470} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_071361834} & 9(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_072024336} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_072324095} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_072447622} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_073536633} & 0(+), 3(-) & \texttt{13n\_4591}\\
\texttt{19nh\_073750053} & 13(+), 17(-) & \texttt{10\_153}\\
\texttt{19nh\_074173052} & 0(+), 9(-) & \texttt{12a\_435}\\
\texttt{19nh\_075124258} & 12(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_075487688} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_075606995} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_075778098} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_076044855} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_076103238} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_076511960} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_076647358} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_078073746} & 0(+), 14(-) & \texttt{10\_48}\\
\texttt{19nh\_079896274} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_079969658} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_080350365} & 6(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_080467523} & 3(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_082048195} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_083638755} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{19nh\_084132757} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_084233518} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_085893083} & 14(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_086083229} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_086502681} & 13(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_086856024} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_088188967} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_088373011} & 1(-), 13(+) & \texttt{11a\_326}\\
\texttt{19nh\_089477884} & 12(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_089776460} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_094638709} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_096171400} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_096464161} & 4(-), 10(+) & \texttt{11n\_97}\\
\texttt{19nh\_096645701} & 0(+), 3(-) & \texttt{10\_87}\\
\texttt{19nh\_098045231} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_099383316} & 9(-), 15(+) & \texttt{11n\_83}\\
\texttt{19nh\_111877271} & 10(-), 18(+) & \texttt{8\_8}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_012114891} & \texttt{0502\_0\_0} & \texttt{4827\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_014807085} & \texttt{0a05\_0\_0} & \texttt{0938\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_018508135} & \texttt{4026\_0\_0} & \texttt{1203\_0\_1} & \texttt{11a\_96}\\
\texttt{19nh\_018508136} & \texttt{080b\_0\_0} & \texttt{0007\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_020615245} & \texttt{1514\_0\_0} & \texttt{1a2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021769322} & \texttt{0100\_0\_0} & \texttt{2813\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_022740771} & \texttt{281b\_0\_1} & \texttt{3047\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_025608606} & \texttt{0218\_0\_0} & \texttt{280b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_030057562} & \texttt{0900\_0\_0} & \texttt{181b\_0\_0} & \texttt{9\_27}\\
\texttt{19nh\_030087722} & \texttt{0a24\_0\_0} & \texttt{181b\_0\_0} & \texttt{13n\_2342}\\
\texttt{19nh\_030236891} & \texttt{0100\_0\_0} & \texttt{1131\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_030592258} & \texttt{0100\_0\_0} & \texttt{0a2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032151885} & \texttt{2427\_0\_0} & \texttt{2902\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_033084424} & \texttt{0003\_0\_0} & \texttt{2b13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_033084425} & \texttt{0407\_0\_0} & \texttt{1c4b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_033174348} & \texttt{1110\_0\_0} & \texttt{001a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034677312} & \texttt{0c0f\_0\_0} & \texttt{323d\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_035072006} & \texttt{032b\_0\_0} & \texttt{002e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035623074} & \texttt{0100\_0\_0} & \texttt{0e34\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_038730276} & \texttt{030a\_0\_0} & \texttt{1219\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_041077896} & \texttt{0504\_0\_0} & \texttt{0238\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_042477071} & \texttt{0306\_0\_0} & \texttt{2115\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_042884104} & \texttt{0218\_0\_0} & \texttt{0c31\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_045490371} & \texttt{0407\_0\_0} & \texttt{1326\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_045830507} & \texttt{0905\_0\_0} & \texttt{1327\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_046703735} & \texttt{0c3f\_0\_0} & \texttt{2d1c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_046803277} & \texttt{080b\_0\_0} & \texttt{1545\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047105240} & \texttt{0816\_0\_0} & \texttt{0e25\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_048486370} & \texttt{080b\_0\_0} & \texttt{1901\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_049311120} & \texttt{1a14\_0\_0} & \texttt{282b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050830624} & \texttt{181b\_0\_0} & \texttt{2327\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_051643198} & \texttt{1013\_0\_0} & \texttt{4017\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_052168790} & \texttt{1110\_0\_0} & \texttt{1a48\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_052429933} & \texttt{0504\_0\_0} & \texttt{0a4b\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_052439634} & \texttt{0230\_0\_0} & \texttt{3906\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_053201408} & \texttt{0100\_0\_0} & \texttt{2620\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_054722783} & \texttt{040d\_0\_0} & \texttt{1b41\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_056511367} & \texttt{0e08\_0\_0} & \texttt{0805\_0\_0} & \texttt{13n\_1102}\\
\texttt{19nh\_057560609} & \texttt{0100\_0\_0} & \texttt{040a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_058486406} & \texttt{0c0f\_0\_0} & \texttt{3b2d\_0\_0} & \texttt{11n\_116}\\
\texttt{19nh\_059611946} & \texttt{2726\_0\_0} & \texttt{2a41\_0\_1} & \texttt{10\_153}\\
\texttt{19nh\_061120703} & \texttt{0407\_0\_0} & \texttt{1649\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_061761999} & \texttt{1704\_0\_0} & \texttt{0422\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_061891024} & \texttt{0100\_0\_0} & \texttt{0723\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062192632} & \texttt{0003\_0\_0} & \texttt{0905\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062360723} & \texttt{0d0c\_0\_0} & \texttt{1e39\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062731380} & \texttt{0218\_0\_0} & \texttt{2d27\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_064207889} & \texttt{0407\_0\_0} & \texttt{1e44\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_064615929} & \texttt{0100\_0\_0} & \texttt{2e3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_067650004} & \texttt{0207\_0\_0} & \texttt{2815\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_067650005} & \texttt{3709\_0\_0} & \texttt{113d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_068352190} & \texttt{1718\_0\_0} & \texttt{2c3a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_069635382} & \texttt{0504\_0\_0} & \texttt{1b43\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_069961161} & \texttt{0244\_0\_0} & \texttt{2d2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_071766231} & \texttt{0d0c\_0\_0} & \texttt{1327\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_074118679} & \texttt{080b\_0\_0} & \texttt{2c3e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_074260881} & \texttt{0100\_0\_0} & \texttt{1531\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_076099439} & \texttt{0502\_0\_0} & \texttt{0244\_0\_0} & \texttt{11n\_67}\\
\texttt{19nh\_077261464} & \texttt{023c\_0\_0} & \texttt{0c26\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078511758} & \texttt{080b\_0\_0} & \texttt{2041\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_078740670} & \texttt{0100\_0\_0} & \texttt{1c26\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078875354} & \texttt{1511\_0\_0} & \texttt{1a3a\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_081535213} & \texttt{1d1c\_0\_0} & \texttt{2134\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_083581122} & \texttt{0407\_0\_0} & \texttt{0324\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_085484056} & \texttt{0210\_0\_0} & \texttt{143e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_087243876} & \texttt{0220\_0\_0} & \texttt{0504\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_087445851} & \texttt{2023\_0\_0} & \texttt{0846\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_087839529} & \texttt{0407\_0\_0} & \texttt{242b\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_088541264} & \texttt{0100\_0\_0} & \texttt{1343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_088541265} & \texttt{0407\_0\_0} & \texttt{1406\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_091111863} & \texttt{0908\_0\_0} & \texttt{0f2b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_095159083} & \texttt{0003\_0\_0} & \texttt{0638\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_097783098} & \texttt{0124\_0\_0} & \texttt{0307\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_100965453} & \texttt{0100\_0\_0} & \texttt{0241\_0\_0} & \texttt{12n\_802}\\
\texttt{19nh\_101408297} & \texttt{0100\_0\_0} & \texttt{172b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_102740928} & \texttt{0d0c\_0\_0} & \texttt{112a\_0\_-1} & \texttt{unknot}\\
\end{longtable}

\subsection{299 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_006323211}}{19nh\_006323211})}\label{sec:recovered-broad-299-further-0431-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 299 upper bounds improve to one. For 240 knots use a native single crossing change or an opposite-sign pair, followed by 3,665 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 59 others use the marked oriented split and merge, followed by 929 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 1 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_006323211} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_007809094} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_012883334} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_013212922} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_016075646} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_018132728} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_018226207} & 14(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_018947403} & 0(-), 5(+) & \texttt{10\_22}\\
\texttt{19nh\_019139548} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_019802786} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_019907561} & 8(+) & \texttt{6\_1}\\
\texttt{19nh\_021665930} & 1(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_022389004} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_023034353} & 7(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_023908348} & 14(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_023989331} & 0(-), 13(+) & \texttt{11a\_326}\\
\texttt{19nh\_024143496} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_024485346} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_024693593} & 2(-), 4(+) & \texttt{13n\_1019}\\
\texttt{19nh\_025325973} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_025325975} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_026014654} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_026294132} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_028797530} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_029447573} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_030375702} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_030391851} & 5(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_031240547} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_031270782} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_031502360} & 9(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_031669025} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_032141543} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_032336015} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_033687424} & 9(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_033926677} & 7(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_034145613} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_034275963} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_034299932} & 11(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_034779433} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_034779434} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_035148566} & 4(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_035234655} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_035234656} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_035958415} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_035958416} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_036140688} & 2(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_036571706} & 0(-), 9(+) & \texttt{8\_9}\\
\texttt{19nh\_036657392} & 8(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_036866360} & 4(+), 17(-) & \texttt{13n\_2744}\\
\texttt{19nh\_037029995} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_037286191} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_037332175} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_039002144} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_039231427} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_039308667} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_039363528} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_039490555} & 11(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_039720251} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_040676531} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_040841600} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_040938522} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_041151185} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_041245771} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_041474941} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_042107099} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_042213276} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_042238300} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_042664332} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_043196156} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_043654302} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_044505236} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_044986998} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_045187681} & 3(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_045187682} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_045187683} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_045187684} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_045850327} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_046546207} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_046695640} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_047150636} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_047647498} & 15(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_047971568} & 10(-) & \texttt{6\_1}\\
\texttt{19nh\_047979140} & 7(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_047988488} & 4(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_048271062} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_048362093} & 12(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_048373656} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_048560515} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_048586327} & 5(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_049226375} & 4(+), 13(-) & \texttt{12n\_268}\\
\texttt{19nh\_049795260} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_049835868} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_050116350} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_050234710} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_050517106} & 10(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_051596090} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_051869101} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_051869102} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_051926983} & 5(+), 17(-) & \texttt{12n\_582}\\
\texttt{19nh\_052153517} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_052256426} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_052338886} & 2(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_052733773} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_053262116} & 3(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_054275250} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_054581937} & 7(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_055200255} & 3(+), 12(-) & \texttt{8\_20}\\
\texttt{19nh\_055322714} & 7(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_055396426} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_055437171} & 13(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_055573738} & 10(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_056055168} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_056229236} & 7(+), 11(-) & \texttt{8\_8}\\
\texttt{19nh\_056488364} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_056623756} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_056688210} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_056688211} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_057173533} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_057708184} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_057963275} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_058396392} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_058396393} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_058396395} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_058396398} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_059318442} & 0(+), 5(-) & \texttt{6\_1}\\
\texttt{19nh\_060178106} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_060269443} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_060270842} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_060336209} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_060588945} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_060767895} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_060915390} & 9(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_062056167} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_062718117} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_062810746} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_063166500} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_063540531} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_063805284} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_064784080} & 5(+), 8(-) & \texttt{12n\_768}\\
\texttt{19nh\_065159801} & 0(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_065459973} & 0(+), 1(-) & \texttt{13n\_3938}\\
\texttt{19nh\_065508391} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_065954450} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_066114871} & 7(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_066212993} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_067111829} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_067616703} & 0(-), 7(+) & \texttt{9\_46}\\
\texttt{19nh\_067673626} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_067824281} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_068541828} & 1(-) & \texttt{11n\_42}\\
\texttt{19nh\_070005959} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_070192105} & 0(+), 8(-) & \texttt{8\_8}\\
\texttt{19nh\_070405886} & 0(+), 12(-) & \texttt{13n\_403}\\
\texttt{19nh\_071125816} & 7(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_071160954} & 1(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_071198015} & 0(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_071406833} & 7(-), 11(+) & \texttt{13a\_4199}\\
\texttt{19nh\_071578111} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_071840739} & 6(+), 11(-) & \texttt{8\_9}\\
\texttt{19nh\_071930087} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_072482320} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_072591027} & 3(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_072683583} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_072683584} & 0(-), 16(+) & \texttt{13a\_1674}\\
\texttt{19nh\_072715103} & 0(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_073075279} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_073312596} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_073685658} & 5(-), 15(+) & \texttt{10\_48}\\
\texttt{19nh\_074815128} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_075520015} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_075686737} & 4(-), 18(+) & \texttt{11n\_67}\\
\texttt{19nh\_076025133} & 3(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_076439067} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_077429147} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_077573361} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_077712852} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_077798448} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_078816332} & 6(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_080155848} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_080155849} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_080527922} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_080527923} & 8(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_080648383} & 5(-), 8(+) & \texttt{13n\_3932}\\
\texttt{19nh\_081049087} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_081140606} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_081170920} & 12(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_081505744} & 0(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_082704255} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_082727313} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_082727315} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_082727316} & 7(+) & \texttt{12n\_313}\\
\texttt{19nh\_083006199} & 14(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_084698112} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_084807733} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_085280733} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_086331976} & 5(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_086625798} & 10(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_086721053} & 2(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_087385642} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_087494602} & 11(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_088183045} & 2(+), 9(-) & \texttt{13n\_1849}\\
\texttt{19nh\_088335935} & 2(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_089982989} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_090093522} & 1(-), 18(+) & \texttt{10\_99}\\
\texttt{19nh\_090526518} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_090896235} & 0(-), 7(+) & \texttt{13n\_3900}\\
\texttt{19nh\_090968167} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_091393459} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_092317627} & 11(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_092394531} & 10(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_093430393} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_094111680} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_094294504} & 1(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_094353916} & 3(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_094475340} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_094743460} & 1(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_095375966} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_097204712} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_097762038} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_097908618} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_098138358} & 10(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_099543132} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_099723489} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_100198019} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_100829042} & 4(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_102232876} & 3(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_104644648} & 9(+), 17(-) & \texttt{12n\_257}\\
\texttt{19nh\_105127810} & 5(+), 6(-) & \texttt{13n\_3517}\\
\texttt{19nh\_105728051} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_106755192} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_107097854} & 1(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_110226550} & 1(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_111410587} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_114100702} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_115165301} & 1(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_115398053} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_116648312} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_118322108} & 4(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_121554547} & 5(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_128202535} & 2(+), 4(-) & \texttt{8\_8}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_027422869} & \texttt{0407\_0\_0} & \texttt{0541\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028693814} & \texttt{0100\_0\_0} & \texttt{073b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028693815} & \texttt{0a41\_0\_0} & \texttt{0a0f\_0\_1} & \texttt{13n\_3162}\\
\texttt{19nh\_029107647} & \texttt{2d21\_0\_0} & \texttt{1546\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_029159537} & \texttt{0124\_0\_0} & \texttt{0032\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031723534} & \texttt{0100\_0\_0} & \texttt{1638\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034585342} & \texttt{0407\_0\_0} & \texttt{0c0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036217125} & \texttt{0b21\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036270605} & \texttt{0307\_0\_0} & \texttt{3d08\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_036351222} & \texttt{2924\_0\_0} & \texttt{3827\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_036415587} & \texttt{0d0c\_0\_0} & \texttt{1e43\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_036866359} & \texttt{0100\_0\_0} & \texttt{2849\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_038947775} & \texttt{0100\_0\_0} & \texttt{0414\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_038947776} & \texttt{0201\_0\_0} & \texttt{2240\_0\_0} & \texttt{9\_27}\\
\texttt{19nh\_039831382} & \texttt{1c46\_0\_0} & \texttt{3e0b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_041249989} & \texttt{1013\_0\_0} & \texttt{3501\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_046709735} & \texttt{0407\_0\_0} & \texttt{0806\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_047683843} & \texttt{0006\_0\_0} & \texttt{0925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048514756} & \texttt{0230\_0\_0} & \texttt{0e05\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048514757} & \texttt{0d0c\_0\_0} & \texttt{1641\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_053198286} & \texttt{0307\_0\_0} & \texttt{1248\_0\_0} & \texttt{13n\_3865}\\
\texttt{19nh\_053991617} & \texttt{0c0f\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_054928350} & \texttt{080f\_0\_0} & \texttt{0a38\_0\_0} & \texttt{12n\_268}\\
\texttt{19nh\_055514311} & \texttt{021c\_0\_0} & \texttt{333e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_055532872} & \texttt{0504\_0\_0} & \texttt{4544\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_055534661} & \texttt{0407\_0\_0} & \texttt{100e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_055534662} & \texttt{1110\_0\_0} & \texttt{062c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056921430} & \texttt{0337\_0\_0} & \texttt{3c2b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_057038576} & \texttt{0948\_0\_0} & \texttt{1445\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_057340891} & \texttt{0e10\_0\_0} & \texttt{3802\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_059018584} & \texttt{0608\_0\_0} & \texttt{3e4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_059018585} & \texttt{1211\_0\_0} & \texttt{2826\_0\_0} & \texttt{12n\_394}\\
\texttt{19nh\_059081953} & \texttt{0905\_0\_0} & \texttt{0b12\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_060516659} & \texttt{1514\_0\_0} & \texttt{0c29\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_060516662} & \texttt{0d0c\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_064178777} & \texttt{1417\_0\_0} & \texttt{0c41\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_064178778} & \texttt{0605\_0\_0} & \texttt{3825\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_064178779} & \texttt{2023\_0\_0} & \texttt{0906\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_064178780} & \texttt{0100\_0\_0} & \texttt{0b2a\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_064242422} & \texttt{0207\_0\_0} & \texttt{1604\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_068383859} & \texttt{0f10\_0\_0} & \texttt{1007\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_071312059} & \texttt{0100\_0\_0} & \texttt{0618\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_071396597} & \texttt{0811\_0\_0} & \texttt{023c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_071568788} & \texttt{0003\_0\_0} & \texttt{1511\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_073176615} & \texttt{0128\_0\_0} & \texttt{3614\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078313018} & \texttt{0727\_0\_0} & \texttt{240a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078915428} & \texttt{0900\_0\_0} & \texttt{1343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_082835050} & \texttt{0306\_0\_0} & \texttt{3e1b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_087560892} & \texttt{0134\_0\_0} & \texttt{2524\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_090755776} & \texttt{0d00\_0\_0} & \texttt{0036\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_095968202} & \texttt{1d10\_0\_0} & \texttt{1029\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_096025308} & \texttt{0100\_0\_0} & \texttt{0638\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_101693464} & \texttt{0416\_0\_0} & \texttt{2043\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_102306265} & \texttt{0100\_0\_0} & \texttt{1c46\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_103326640} & \texttt{0003\_0\_0} & \texttt{023c\_0\_0} & \texttt{12n\_397}\\
\texttt{19nh\_105256143} & \texttt{080b\_0\_0} & \texttt{171b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_107537415} & \texttt{1108\_0\_0} & \texttt{173b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_109108427} & \texttt{1110\_0\_0} & \texttt{1a48\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_113708498} & \texttt{1d49\_0\_0} & \texttt{2239\_0\_0} & \texttt{6\_1}\\
\end{longtable}

\subsection{298 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_016616389}}{19nh\_016616389})}\label{sec:recovered-broad-298-further-0432-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 298 upper bounds improve to one. For 225 knots use a native single crossing change or an opposite-sign pair, followed by 3,372 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 73 others use the marked oriented split and merge, followed by 1,067 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 2 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_016616389} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_018668787} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_020758234} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_021348745} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_022233789} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_022425793} & 14(+) & \texttt{13n\_1209}\\
\texttt{19nh\_023124269} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_023756489} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_024046961} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_026231896} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_026231898} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_026318065} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_026922304} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_027308081} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_028647545} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_033178462} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_033178463} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_033386777} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_033386778} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_034400333} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_034632255} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_034960926} & 0(-), 13(+) & \texttt{8\_20}\\
\texttt{19nh\_035532874} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_035634166} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_035634167} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_037587528} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_039132641} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_039300572} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_039397211} & 7(-), 17(+) & \texttt{10\_35}\\
\texttt{19nh\_039736646} & 15(-) & \texttt{10\_42}\\
\texttt{19nh\_040078671} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_041429226} & 1(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_043132607} & 2(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_044250251} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_044287507} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_044352824} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_046148485} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_047435042} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_048967491} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_049678688} & 5(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_049953762} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_049953764} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_049953765} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_050430482} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_050430483} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_050833539} & 9(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_051429463} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_051904399} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_052722201} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_055645897} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_055645898} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_055660871} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_055660872} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_055863393} & 8(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_055875045} & 3(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_056891398} & 9(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_057907488} & 1(-), 12(+) & \texttt{11n\_74}\\
\texttt{19nh\_058206305} & 4(+), 14(-) & \texttt{13n\_1019}\\
\texttt{19nh\_059041970} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_059053444} & 10(-), 15(+) & \texttt{13n\_3800}\\
\texttt{19nh\_059658133} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_059658134} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_059867638} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_059867639} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_059867640} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_059867641} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_060333149} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_060413884} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_061014442} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_061740088} & 0(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_062219945} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_062219946} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_062644430} & 1(-), 9(+) & \texttt{11a\_165}\\
\texttt{19nh\_063076289} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_063150439} & 2(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_063410411} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_063770926} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_064150374} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_064645701} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_065005809} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_065992972} & 2(-), 10(+) & \texttt{10\_48}\\
\texttt{19nh\_066044671} & 4(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_066473836} & 1(-), 5(+) & \texttt{8\_8}\\
\texttt{19nh\_067115000} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_067131991} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_067539375} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_068080406} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_068080476} & 13(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_068241528} & 7(+), 17(-) & \texttt{13n\_5031}\\
\texttt{19nh\_068384267} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_068629547} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_068721798} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_068764055} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_069180033} & 2(+), 7(-) & \texttt{8\_9}\\
\texttt{19nh\_069331899} & 2(+), 5(-) & \texttt{8\_8}\\
\texttt{19nh\_069459868} & 0(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_069901455} & 0(+), 8(-) & \texttt{11n\_39}\\
\texttt{19nh\_070450362} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_070624232} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_071448287} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_071448291} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_071448292} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_072938452} & 5(-), 9(+) & \texttt{9\_46}\\
\texttt{19nh\_073201821} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_073483840} & 2(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_073496420} & 12(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_074355969} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_075638617} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_076453759} & 8(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_077192719} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_077192720} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_077192721} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_077192722} & 9(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_078015472} & 0(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_078038597} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_078366337} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_078537056} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_078600493} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_078731976} & 3(-), 11(+) & \texttt{13n\_3272}\\
\texttt{19nh\_078842689} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_079967384} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_080965542} & 4(+), 7(-) & \texttt{13n\_4566}\\
\texttt{19nh\_081076451} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_081076452} & 10(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_081433751} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_081450485} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_082042229} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_082194763} & 2(-), 8(+) & \texttt{8\_20}\\
\texttt{19nh\_082360120} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_082678504} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_082751230} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_083186582} & 1(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_083651175} & 2(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_083906623} & 14(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_084327151} & 6(-), 11(+) & \texttt{8\_8}\\
\texttt{19nh\_084362408} & 1(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_084805728} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_085092774} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_085280299} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_085280300} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_085743519} & 0(-), 9(+) & \texttt{11a\_58}\\
\texttt{19nh\_086854900} & 14(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_086924294} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_086924295} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_087358835} & 1(+), 8(-) & \texttt{8\_8}\\
\texttt{19nh\_088774104} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_089085247} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_089085248} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_089085249} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_089875022} & 12(+), 16(-) & \texttt{8\_8}\\
\texttt{19nh\_089956116} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_092788206} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_092835584} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_094620441} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_095236586} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_095552925} & 5(+), 8(-) & \texttt{11n\_116}\\
\texttt{19nh\_095845249} & 4(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_095956386} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_096308748} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_097125036} & 7(+) & \texttt{11n\_42}\\
\texttt{19nh\_098210553} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_098235663} & 0(-), 3(+) & \texttt{8\_8}\\
\texttt{19nh\_099317593} & 5(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_099839288} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_100098363} & 12(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_100222245} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_100575377} & 5(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_100607344} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_101474207} & 0(-), 9(+) & \texttt{13n\_3905}\\
\texttt{19nh\_101500470} & 8(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_102506974} & 9(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_102927210} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_103289312} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_103334710} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_103699414} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_104579085} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_104891227} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_105047537} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_105574158} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_105574159} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_106201531} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_106202781} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_106453474} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_106884226} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_106956799} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_107111632} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_107223039} & 0(-), 13(+) & \texttt{12n\_393}\\
\texttt{19nh\_107274034} & 0(-), 12(+) & \texttt{10\_3}\\
\texttt{19nh\_108264862} & 3(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_108899918} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_109610504} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_109742062} & 1(-), 3(+) & \texttt{11a\_326}\\
\texttt{19nh\_111713938} & 7(+), 11(-) & \texttt{9\_27}\\
\texttt{19nh\_111995076} & 2(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_112104222} & 0(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_114175648} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_114548070} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_114917790} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_115114212} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_116218820} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_116304469} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_116886454} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_117399605} & 7(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_117684259} & 16(+), 18(-) & \texttt{8\_20}\\
\texttt{19nh\_118462764} & 1(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_118559024} & 15(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_120442870} & 1(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_121389944} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_121666859} & 5(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_122612547} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_124450021} & 0(+), 10(-) & \texttt{11a\_164}\\
\texttt{19nh\_126122592} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_126166056} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_128290933} & 1(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_130807065} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_131251329} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_134402277} & 7(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_135440969} & 8(-), 17(+) & \texttt{13n\_3725}\\
\texttt{19nh\_135440970} & 5(-), 17(+) & \texttt{13n\_3725}\\
\texttt{19nh\_135467103} & 3(+) & \texttt{11n\_42}\\
\texttt{19nh\_138042279} & 2(-), 10(+) & \texttt{9\_46}\\
\texttt{19nh\_138731465} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_141034603} & 11(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_141618318} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_153257088} & 0(+), 1(-) & \texttt{13n\_4591}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_007281925} & \texttt{0407\_0\_0} & \texttt{1406\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028701689} & \texttt{1501\_0\_0} & \texttt{131c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028701690} & \texttt{1013\_0\_0} & \texttt{003a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_030333332} & \texttt{1900\_0\_0} & \texttt{1a4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031439318} & \texttt{0144\_0\_0} & \texttt{1a14\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032623055} & \texttt{0c0f\_0\_0} & \texttt{002e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036095215} & \texttt{1345\_0\_0} & \texttt{0249\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_036095216} & \texttt{0d09\_0\_0} & \texttt{1a25\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_044525458} & \texttt{0c0f\_0\_0} & \texttt{1214\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045180434} & \texttt{0234\_0\_0} & \texttt{3d24\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045180435} & \texttt{0003\_0\_0} & \texttt{3e3d\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_045180436} & \texttt{080b\_0\_0} & \texttt{1739\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045180437} & \texttt{1013\_0\_0} & \texttt{0640\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045492867} & \texttt{2d2c\_0\_0} & \texttt{0110\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_046969359} & \texttt{0908\_0\_0} & \texttt{0c4a\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_047023934} & \texttt{0100\_0\_0} & \texttt{1244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_049055430} & \texttt{1514\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_049297956} & \texttt{0120\_0\_0} & \texttt{080b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_049453056} & \texttt{0302\_0\_0} & \texttt{0b0c\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_049929953} & \texttt{202b\_0\_0} & \texttt{212c\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_055664530} & \texttt{0100\_0\_0} & \texttt{0743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_058321807} & \texttt{022c\_0\_0} & \texttt{381e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_058608459} & \texttt{1500\_0\_0} & \texttt{0032\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_060622064} & \texttt{0307\_0\_0} & \texttt{0f27\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_061614631} & \texttt{0e08\_0\_0} & \texttt{2046\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_061614633} & \texttt{160c\_0\_0} & \texttt{1741\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_061833609} & \texttt{0407\_0\_0} & \texttt{2026\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063014970} & \texttt{0100\_0\_0} & \texttt{0644\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063176655} & \texttt{0100\_0\_0} & \texttt{1b46\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_066686631} & \texttt{0100\_0\_0} & \texttt{0c39\_0\_0} & \texttt{12n\_817}\\
\texttt{19nh\_068353778} & \texttt{023c\_0\_0} & \texttt{1a05\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_068353779} & \texttt{0d0c\_0\_0} & \texttt{162d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_069873611} & \texttt{0100\_0\_0} & \texttt{1915\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_070646804} & \texttt{0908\_0\_0} & \texttt{3b02\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_071728173} & \texttt{1110\_0\_0} & \texttt{1b3b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_073294453} & \texttt{0608\_0\_0} & \texttt{2421\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_075750015} & \texttt{0201\_0\_0} & \texttt{1217\_0\_1} & \texttt{13n\_784}\\
\texttt{19nh\_078005390} & \texttt{1514\_0\_0} & \texttt{104b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_078731977} & \texttt{0234\_0\_0} & \texttt{070f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079405945} & \texttt{2100\_0\_0} & \texttt{2643\_0\_-1} & \texttt{13n\_3847}\\
\texttt{19nh\_080612685} & \texttt{0c0f\_0\_0} & \texttt{2a48\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_082270736} & \texttt{0100\_0\_0} & \texttt{343b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_082910842} & \texttt{2d2c\_0\_0} & \texttt{3e0f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_083503889} & \texttt{2312\_0\_0} & \texttt{102e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_084063867} & \texttt{0100\_0\_0} & \texttt{0a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_087032815} & \texttt{0407\_0\_0} & \texttt{0a11\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_090419527} & \texttt{0501\_0\_0} & \texttt{2007\_0\_0} & \texttt{11a\_316}\\
\texttt{19nh\_090807678} & \texttt{0e05\_0\_0} & \texttt{083a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_091790004} & \texttt{0a04\_0\_0} & \texttt{1b1c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_093285504} & \texttt{0218\_0\_0} & \texttt{373d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_093983301} & \texttt{0e08\_0\_0} & \texttt{1e19\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_094047717} & \texttt{080b\_0\_0} & \texttt{1201\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_094541990} & \texttt{0003\_0\_0} & \texttt{0b4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_097323685} & \texttt{0f10\_0\_0} & \texttt{123c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_097917132} & \texttt{0100\_0\_0} & \texttt{063c\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_100478709} & \texttt{0003\_0\_0} & \texttt{402a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100986610} & \texttt{1918\_0\_0} & \texttt{164b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_103453543} & \texttt{0c0f\_0\_0} & \texttt{2504\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_103616582} & \texttt{080e\_0\_0} & \texttt{1913\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_105566505} & \texttt{0f10\_0\_0} & \texttt{1e17\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_111192519} & \texttt{0a04\_0\_0} & \texttt{2524\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_111217349} & \texttt{0915\_0\_0} & \texttt{121f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_113243507} & \texttt{0307\_0\_0} & \texttt{3b3e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_113414335} & \texttt{032d\_0\_0} & \texttt{303b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_114119417} & \texttt{0407\_0\_0} & \texttt{163f\_0\_1} & \texttt{11n\_49}\\
\texttt{19nh\_114392864} & \texttt{0a20\_0\_0} & \texttt{2b3a\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_117042588} & \texttt{080b\_0\_0} & \texttt{160d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_121733963} & \texttt{1125\_0\_0} & \texttt{0f23\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_123477013} & \texttt{0144\_0\_0} & \texttt{2846\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_128610700} & \texttt{2c2a\_0\_0} & \texttt{1902\_0\_-1} & \texttt{10\_153}\\
\texttt{19nh\_132666651} & \texttt{000a\_0\_0} & \texttt{0f38\_0\_0} & \texttt{13n\_3510}\\
\texttt{19nh\_138810975} & \texttt{0900\_0\_0} & \texttt{154a\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_143182524} & \texttt{1314\_0\_0} & \texttt{2427\_0\_0} & \texttt{11n\_73}\\
\end{longtable}

\subsection{300 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_020490595}}{19nh\_020490595})}\label{sec:recovered-broad-300-further-0433-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 300 upper bounds improve to one. For 243 knots use a native single crossing change or an opposite-sign pair, followed by 3,663 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 57 others use the marked oriented split and merge, followed by 836 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_020490595} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_020490596} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_024380157} & 0(+) & \texttt{6\_1}\\
\texttt{19nh\_025198597} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_030698261} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_037637323} & 7(+), 10(-) & \texttt{13a\_4199}\\
\texttt{19nh\_037787490} & 6(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_042383182} & 3(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_044802606} & 1(+), 10(-) & \texttt{13n\_3725}\\
\texttt{19nh\_044994320} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_045186233} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_045619748} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_046133706} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_048006428} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_048583151} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_050684503} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_050684504} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_051697594} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_051771627} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_052057565} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_052057566} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_052084830} & 2(-), 3(+) & \texttt{11n\_83}\\
\texttt{19nh\_053776845} & 5(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_053836479} & 12(-), 17(+) & \texttt{8\_8}\\
\texttt{19nh\_053836480} & 12(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_054699858} & 1(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_056458742} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_057267644} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_057359913} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_058144402} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_058778522} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_059815497} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_059936321} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_060199248} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_062361213} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_064007915} & 17(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_064031148} & 7(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_064154884} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_065028421} & 5(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_065318646} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_065740942} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_065740943} & 12(-), 14(+) & \texttt{12a\_427}\\
\texttt{19nh\_065740944} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_065740945} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_065749218} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_066258975} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_066347318} & 7(+), 16(-) & \texttt{8\_8}\\
\texttt{19nh\_067117499} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_067736561} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_068545616} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_068545617} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_068738541} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_069688215} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_069698818} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_069756720} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_069895486} & 2(-), 5(+) & \texttt{8\_9}\\
\texttt{19nh\_070203042} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_070203043} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_070473546} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_071255915} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_071344424} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_071546767} & 1(-), 2(+) & \texttt{unknot}\\
\texttt{19nh\_072496657} & 2(-), 9(+) & \texttt{9\_46}\\
\texttt{19nh\_073506784} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_073506788} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_075605669} & 1(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_076310026} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_076540548} & 8(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_076633193} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_076633598} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_076928172} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_077207481} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_077207482} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_077423727} & 4(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_078100035} & 4(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_078143623} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_079683080} & 0(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_080650652} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_081131788} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_081687218} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_081749135} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_082315254} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_082833312} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_083512880} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_083669061} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_083679622} & 6(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_083709310} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_084199600} & 11(+), 17(-) & \texttt{11n\_97}\\
\texttt{19nh\_084725214} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_084728290} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_084767098} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_084930961} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_085077829} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_085247701} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_085289619} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_085345132} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_085674629} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_085789176} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_086285343} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_087415504} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_087415505} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_087826117} & 3(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_088183619} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_088528747} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_089794717} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_089960048} & 4(-), 5(+) & \texttt{12n\_462}\\
\texttt{19nh\_090278635} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_090401870} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_092007024} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_092163150} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_094247098} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_094400831} & 2(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_095366286} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_095391958} & 0(+), 3(-) & \texttt{13n\_1209}\\
\texttt{19nh\_095391959} & 2(-), 6(+) & \texttt{11a\_316}\\
\texttt{19nh\_095823203} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_095841161} & 8(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_096098722} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_096299730} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_097190399} & 10(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_097502901} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_097549392} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_097641496} & 7(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_097753034} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_097860802} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_097910608} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_098644852} & 0(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_100668823} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_101169460} & 3(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_101480275} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_101492033} & 3(-), 10(+) & \texttt{9\_27}\\
\texttt{19nh\_102559425} & 5(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_102666012} & 3(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_102855991} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_103102357} & 4(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_103715486} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_103721896} & 2(-), 5(+) & \texttt{11n\_172}\\
\texttt{19nh\_103953301} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_104171050} & 9(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_104623328} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_105092144} & 0(-), 8(+) & \texttt{11n\_97}\\
\texttt{19nh\_105496974} & 0(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_106126062} & 7(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_106844283} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_107696313} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_109178527} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_109494997} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_109782690} & 4(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_109878325} & 0(-), 8(+) & \texttt{13n\_3726}\\
\texttt{19nh\_110343061} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_110429501} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_111112881} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_111798422} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_111916648} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_112047781} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_113135732} & 5(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_113235995} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_113313454} & 2(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_113403012} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_114126384} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_114502281} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_114946840} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_115028014} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_115548398} & 0(+), 2(-) & \texttt{13n\_3803}\\
\texttt{19nh\_115556816} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_116219247} & 3(+), 8(-) & \texttt{8\_9}\\
\texttt{19nh\_116239136} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_117548834} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_118120851} & 0(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_118140158} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_118598646} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_118598647} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_118598649} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_119413776} & 3(-), 7(+) & \texttt{9\_41}\\
\texttt{19nh\_119691743} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_120254331} & 5(-), 10(+) & \texttt{10\_140}\\
\texttt{19nh\_120592704} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_120894248} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_121379394} & 5(-), 15(+) & \texttt{13n\_2209}\\
\texttt{19nh\_121877993} & 7(+), 8(-) & \texttt{13n\_1574}\\
\texttt{19nh\_121887449} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_122152277} & 1(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_122837744} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_123703634} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_123709995} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_123962778} & 13(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_124074642} & 7(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_124204851} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_125512729} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_128215942} & 1(-), 12(+) & \texttt{10\_42}\\
\texttt{19nh\_128347567} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_128383706} & 3(-), 6(+) & \texttt{8\_8}\\
\texttt{19nh\_128942176} & 10(-), 11(+) & \texttt{13n\_4122}\\
\texttt{19nh\_130410341} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_130696238} & 10(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_130696239} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_131547966} & 9(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_131593045} & 8(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_132028969} & 2(+), 9(-) & \texttt{11n\_50}\\
\texttt{19nh\_132701020} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_133167266} & 8(-), 15(+) & \texttt{11n\_67}\\
\texttt{19nh\_133871616} & 0(-), 7(+) & \texttt{11n\_42}\\
\texttt{19nh\_133871617} & 0(-), 13(+) & \texttt{9\_46}\\
\texttt{19nh\_133920114} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_134088142} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_134264158} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_134844059} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_135128735} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_135199670} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_135210367} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_136158324} & 17(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_136301722} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_136301724} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_136301725} & 0(+), 3(-) & \texttt{6\_1}\\
\texttt{19nh\_136628556} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_136856497} & 18(-) & \texttt{unknot}\\
\texttt{19nh\_137114437} & 0(+), 3(-) & \texttt{6\_1}\\
\texttt{19nh\_137206945} & 9(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_137457259} & 13(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_137740298} & 0(+), 4(-) & \texttt{6\_1}\\
\texttt{19nh\_137923860} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_139008799} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_139259967} & 0(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_140500709} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_141003631} & 9(+) & \texttt{11n\_42}\\
\texttt{19nh\_141432819} & 1(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_141562480} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_142175459} & 3(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_142341981} & 6(+), 15(-) & \texttt{12n\_23}\\
\texttt{19nh\_142636753} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_143863168} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_144322556} & 13(-) & \texttt{11n\_42}\\
\texttt{19nh\_145334421} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_145678630} & 3(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_147623407} & 16(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_149015345} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_151394548} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_152290324} & 0(+), 5(-) & \texttt{6\_1}\\
\texttt{19nh\_154974309} & 15(-) & \texttt{unknot}\\
\texttt{19nh\_157924694} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_159934928} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_168705097} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_180463153} & 0(-), 14(+) & \texttt{8\_9}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_027133411} & \texttt{033d\_0\_0} & \texttt{0906\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_030301512} & \texttt{0904\_0\_0} & \texttt{230a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_042383179} & \texttt{3520\_0\_0} & \texttt{2b46\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_054605953} & \texttt{0c16\_0\_0} & \texttt{0148\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_056260157} & \texttt{0a0f\_0\_0} & \texttt{1b02\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056699559} & \texttt{0c12\_0\_0} & \texttt{2433\_0\_1} & \texttt{11n\_50}\\
\texttt{19nh\_059238151} & \texttt{0422\_0\_0} & \texttt{1103\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_059273984} & \texttt{2023\_0\_0} & \texttt{2b48\_0\_0} & \texttt{13a\_4187}\\
\texttt{19nh\_060357221} & \texttt{0407\_0\_0} & \texttt{0e3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_066084139} & \texttt{1911\_0\_0} & \texttt{073c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_071005013} & \texttt{0306\_0\_0} & \texttt{0d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_077948397} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078420052} & \texttt{0b14\_0\_0} & \texttt{3f02\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_078541811} & \texttt{0908\_0\_0} & \texttt{2213\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_079144864} & \texttt{132f\_0\_0} & \texttt{0f3b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_084444948} & \texttt{1b1f\_0\_0} & \texttt{2128\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_085566720} & \texttt{0c3a\_0\_0} & \texttt{0244\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_088636708} & \texttt{040a\_0\_0} & \texttt{1f0e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_088831594} & \texttt{0407\_0\_0} & \texttt{2521\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_090711983} & \texttt{1110\_0\_0} & \texttt{234a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_092221102} & \texttt{0401\_0\_0} & \texttt{1d25\_0\_0} & \texttt{13n\_1019}\\
\texttt{19nh\_093437879} & \texttt{1500\_0\_0} & \texttt{312c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_093972286} & \texttt{0100\_0\_0} & \texttt{1a49\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_093984651} & \texttt{0307\_0\_0} & \texttt{3118\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_096152880} & \texttt{030f\_0\_0} & \texttt{203b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_097211930} & \texttt{0c15\_0\_0} & \texttt{003a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_098101121} & \texttt{0003\_0\_0} & \texttt{1b21\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_099735952} & \texttt{0407\_0\_0} & \texttt{1124\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_099824927} & \texttt{1110\_0\_0} & \texttt{163c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_101564715} & \texttt{0f1f\_0\_0} & \texttt{0a05\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_102811998} & \texttt{2611\_0\_0} & \texttt{3402\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_104566903} & \texttt{0130\_0\_0} & \texttt{1042\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_104820861} & \texttt{0c2a\_0\_0} & \texttt{480d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_109238109} & \texttt{1a14\_0\_0} & \texttt{3e38\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_111160402} & \texttt{0218\_0\_0} & \texttt{0512\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_112135597} & \texttt{0100\_0\_0} & \texttt{023d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_112184199} & \texttt{1013\_0\_0} & \texttt{0238\_0\_0} & \texttt{12a\_990}\\
\texttt{19nh\_112384460} & \texttt{0908\_0\_0} & \texttt{1d2d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_114229612} & \texttt{040b\_0\_0} & \texttt{3427\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_116027778} & \texttt{0307\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_117146265} & \texttt{0304\_0\_0} & \texttt{040b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_117405406} & \texttt{0012\_0\_0} & \texttt{1936\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_120828473} & \texttt{0d0c\_0\_0} & \texttt{0601\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_122967411} & \texttt{0c0f\_0\_0} & \texttt{0b4b\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_123839636} & \texttt{0c0f\_0\_0} & \texttt{2002\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_125583977} & \texttt{0f13\_0\_0} & \texttt{3342\_0\_1} & \texttt{13n\_3934}\\
\texttt{19nh\_127071837} & \texttt{0134\_0\_0} & \texttt{0649\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_131454065} & \texttt{1417\_0\_0} & \texttt{3100\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_133279197} & \texttt{040d\_0\_0} & \texttt{2449\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_134367209} & \texttt{0608\_0\_0} & \texttt{2643\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_137834462} & \texttt{0407\_0\_0} & \texttt{093d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_139617217} & \texttt{041f\_0\_0} & \texttt{171b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_141194475} & \texttt{0100\_0\_0} & \texttt{224b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_151437236} & \texttt{1417\_0\_0} & \texttt{0925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_153771519} & \texttt{0501\_0\_0} & \texttt{3a47\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_154810997} & \texttt{0100\_0\_0} & \texttt{303a\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_173155790} & \texttt{0d09\_0\_0} & \texttt{1e40\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 297 geometric genus-one upper bounds}\label{sec:recovered-broad-297-further-0434-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 297 upper bounds improve to one. For 238 knots use a native single crossing change or an opposite-sign pair, followed by 3,799 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 59 others use the marked oriented split and merge, followed by 835 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 3 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_015233041} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015233042} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_022529759} & 6(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_022529760} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_022529761} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_026329168} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_026329171} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_026329172} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_029641397} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_029641399} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_033377653} & 4(+), 13(-) & \texttt{13n\_1019}\\
\texttt{19nh\_035605811} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_035605820} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_037275965} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_037275970} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_039068121} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_040170426} & 7(+), 12(-) & \texttt{12a\_1119}\\
\texttt{19nh\_043756347} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_043756348} & 5(-), 14(+) & \texttt{11n\_97}\\
\texttt{19nh\_047958094} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_053067686} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_053625052} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_054276118} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_054657012} & 0(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_057111797} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_059283510} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_059478685} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_059936926} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_066282279} & 5(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_067645775} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_072543890} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_073842036} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_076918739} & 1(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_076945071} & 0(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_077694032} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_081145519} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_082924787} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_083326792} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_083605996} & 0(-), 5(+) & \texttt{10\_75}\\
\texttt{19nh\_088997238} & 14(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_090623761} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_092904898} & 4(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_093996429} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_094114060} & 3(+) & \texttt{6\_1}\\
\texttt{19nh\_097359589} & 5(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_098539243} & 11(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_099565131} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_100009740} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_103925190} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_104060315} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_104421143} & 0(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_104676265} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_105298557} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_105618670} & 16(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_106069283} & 2(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_108321654} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_109817176} & 8(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_109869309} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_110445541} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_111470404} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_113119342} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_113292275} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_113292276} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_113957147} & 9(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_113957148} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_113957149} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_113957150} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_114616201} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_115143178} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_115401737} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_115983654} & 0(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_116354579} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_117083396} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_117613535} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_118168069} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_118298463} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_118388139} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_118645998} & 2(+), 4(-) & \texttt{8\_8}\\
\texttt{19nh\_118944924} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_120091134} & 0(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_120091136} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_120095915} & 4(+), 6(-) & \texttt{9\_46}\\
\texttt{19nh\_120644720} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_120952896} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_121223635} & 0(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_121223636} & 9(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_122051510} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_122088647} & 4(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_122455185} & 0(+), 13(-) & \texttt{11n\_39}\\
\texttt{19nh\_124330627} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_124445048} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_125702214} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_125989595} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_126042848} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_126365264} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_127267464} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_127337456} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_127621945} & 12(+), 15(-) & \texttt{11a\_201}\\
\texttt{19nh\_127632993} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_128422626} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_128533040} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_129030399} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_129229062} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_129427142} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_130214470} & 0(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_130381910} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_130381911} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_130381912} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_131340451} & 14(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_131468145} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_131502151} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_131502152} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_132007897} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_132313942} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_132316743} & 10(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_132891746} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_132948806} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_133148619} & 9(-), 10(+) & \texttt{12n\_462}\\
\texttt{19nh\_134152017} & 10(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_135007713} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_135225862} & 0(+), 13(-) & \texttt{8\_20}\\
\texttt{19nh\_135362507} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_135709277} & 4(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_135984997} & 0(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_136211867} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_137267016} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_137501999} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_137927496} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_138778862} & 17(-) & \texttt{11n\_172}\\
\texttt{19nh\_139237534} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_139478213} & 6(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_139478214} & 9(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_140214126} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_141331420} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_142287081} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_144017560} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_144351291} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_144491653} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_145058192} & 7(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_145886460} & 5(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_146219448} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_147113167} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_147926394} & 1(-), 13(+) & \texttt{11n\_42}\\
\texttt{19nh\_148732153} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_148732154} & 1(+), 5(-) & \texttt{12a\_464}\\
\texttt{19nh\_148732155} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_148732156} & 4(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_148857279} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_149483736} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_149790040} & 0(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_150034749} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_150064640} & 10(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_150453216} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_150531985} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_150783557} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_150953691} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_152132224} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_153316083} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_153343082} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_153402327} & 16(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_153551485} & 10(+), 12(-) & \texttt{11a\_103}\\
\texttt{19nh\_153687813} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_154167042} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_155017212} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_156235565} & 11(+) & \texttt{11n\_42}\\
\texttt{19nh\_156891998} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_157330347} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_157361840} & 11(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_157391090} & 8(-), 13(+) & \texttt{13n\_2209}\\
\texttt{19nh\_158868199} & 0(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_159138215} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_159315496} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_159494718} & 3(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_160338136} & 2(+), 12(-) & \texttt{13n\_1598}\\
\texttt{19nh\_160785163} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_161048438} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_161287665} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_161444491} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_162171499} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_162364871} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_162622261} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_162622263} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_162622264} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_162758695} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_162825544} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_162829664} & 7(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_162892030} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_163132468} & 3(-), 8(+) & \texttt{10\_153}\\
\texttt{19nh\_163132469} & 7(-), 9(+) & \texttt{10\_153}\\
\texttt{19nh\_163132470} & 3(-), 5(+) & \texttt{10\_153}\\
\texttt{19nh\_163236801} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_163323566} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_163700273} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_163748578} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_164334536} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_166199823} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_166747019} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_166756645} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_167079860} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_167305542} & 8(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_167399177} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_167517486} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_168858756} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_168970899} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_169152008} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_169629676} & 2(+), 12(-) & \texttt{11n\_132}\\
\texttt{19nh\_170063969} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_170852915} & 4(+) & \texttt{12n\_313}\\
\texttt{19nh\_170912616} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_171444675} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_172429448} & 2(+), 5(-) & \texttt{13n\_2934}\\
\texttt{19nh\_173067556} & 1(-), 6(+) & \texttt{9\_27}\\
\texttt{19nh\_174003998} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_175517360} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_176443350} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_177059932} & 7(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_177764963} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_177988318} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_181070204} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_181638600} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_182281133} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_182782265} & 3(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_183336068} & 12(+) & \texttt{6\_1}\\
\texttt{19nh\_184523094} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_184763949} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_185763938} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_186081867} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_189258872} & 1(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_190634047} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_193563665} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_193798385} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_195314211} & 14(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_195940056} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_196116227} & 4(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_196417235} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_201636850} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_202411450} & 1(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_203734565} & 3(-), 16(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_065270035} & \texttt{0100\_0\_0} & \texttt{0f27\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_065709843} & \texttt{0100\_0\_0} & \texttt{0a24\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_065709846} & \texttt{0435\_0\_0} & \texttt{201b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_069829942} & \texttt{0c0f\_0\_0} & \texttt{1d2c\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_076503983} & \texttt{0c12\_0\_0} & \texttt{0b17\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_076503984} & \texttt{1b1f\_0\_0} & \texttt{4043\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079440315} & \texttt{0100\_0\_0} & \texttt{0735\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_082664424} & \texttt{153d\_0\_0} & \texttt{070a\_0\_-1} & \texttt{12a\_1105}\\
\texttt{19nh\_097855339} & \texttt{1417\_0\_0} & \texttt{0630\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_098158810} & \texttt{041e\_0\_0} & \texttt{452c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_105330969} & \texttt{032f\_0\_0} & \texttt{2707\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_106649988} & \texttt{0501\_0\_0} & \texttt{3534\_0\_1} & \texttt{10\_42}\\
\texttt{19nh\_111654665} & \texttt{1013\_0\_0} & \texttt{0026\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_111982134} & \texttt{0211\_0\_0} & \texttt{0244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_112450040} & \texttt{0908\_0\_0} & \texttt{0e34\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_115171656} & \texttt{080b\_0\_0} & \texttt{283a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_118169131} & \texttt{0908\_0\_0} & \texttt{1544\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_121223637} & \texttt{0100\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_121223638} & \texttt{0407\_0\_0} & \texttt{162b\_0\_1} & \texttt{10\_87}\\
\texttt{19nh\_121471957} & \texttt{0003\_0\_0} & \texttt{0905\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_123232010} & \texttt{0407\_0\_0} & \texttt{0314\_0\_0} & \texttt{10\_35}\\
\texttt{19nh\_125089980} & \texttt{0908\_0\_0} & \texttt{0d05\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_127663873} & \texttt{1721\_0\_0} & \texttt{2b45\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_128138357} & \texttt{0422\_0\_0} & \texttt{1f46\_0\_-1} & \texttt{11n\_39}\\
\texttt{19nh\_133148620} & \texttt{092c\_0\_0} & \texttt{0032\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_134471845} & \texttt{0c0f\_0\_0} & \texttt{242a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_134646139} & \texttt{0003\_0\_0} & \texttt{1742\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_136568848} & \texttt{0b11\_0\_0} & \texttt{281d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_136726048} & \texttt{1536\_0\_0} & \texttt{380f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_138085909} & \texttt{0407\_0\_0} & \texttt{0c49\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_138375038} & \texttt{0b1d\_0\_0} & \texttt{1103\_0\_1} & \texttt{11n\_37}\\
\texttt{19nh\_145773816} & \texttt{1d03\_0\_0} & \texttt{253b\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_147747217} & \texttt{0003\_0\_0} & \texttt{1a29\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_148346633} & \texttt{0100\_0\_0} & \texttt{312d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_148346634} & \texttt{0100\_0\_0} & \texttt{1234\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_148346636} & \texttt{0100\_0\_0} & \texttt{3529\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_151471900} & \texttt{0d0c\_0\_0} & \texttt{1120\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_151777433} & \texttt{0608\_0\_0} & \texttt{1019\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_152629052} & \texttt{1c1f\_0\_0} & \texttt{0d34\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_154033176} & \texttt{0908\_0\_0} & \texttt{1234\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_154894307} & \texttt{070a\_0\_0} & \texttt{0309\_0\_0} & \texttt{12n\_268}\\
\texttt{19nh\_159599375} & \texttt{110d\_0\_0} & \texttt{2312\_0\_0} & \texttt{11a\_28}\\
\texttt{19nh\_161808518} & \texttt{2101\_0\_0} & \texttt{2244\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_166953231} & \texttt{2013\_0\_0} & \texttt{1520\_0\_-1} & \texttt{12a\_427}\\
\texttt{19nh\_167421951} & \texttt{0100\_0\_0} & \texttt{073f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_168075250} & \texttt{080e\_0\_0} & \texttt{0c3a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_171146762} & \texttt{0307\_0\_0} & \texttt{2c1e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_171732855} & \texttt{0228\_0\_0} & \texttt{0549\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_174760790} & \texttt{0504\_0\_0} & \texttt{143a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_174831711} & \texttt{1918\_0\_0} & \texttt{2343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_179315800} & \texttt{0d01\_0\_0} & \texttt{0e49\_0\_0} & \texttt{12n\_257}\\
\texttt{19nh\_179315801} & \texttt{0b0e\_0\_0} & \texttt{3836\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_182328340} & \texttt{0407\_0\_0} & \texttt{0d35\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_182927776} & \texttt{1100\_0\_0} & \texttt{003a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_184238626} & \texttt{0e10\_0\_0} & \texttt{1c16\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_194065325} & \texttt{0100\_0\_0} & \texttt{3721\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_195043392} & \texttt{2628\_0\_0} & \texttt{484b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_200482811} & \texttt{0d0c\_0\_0} & \texttt{202d\_0\_1} & \texttt{11n\_50}\\
\texttt{19nh\_206011152} & \texttt{2427\_0\_0} & \texttt{294a\_0\_-1} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 294 geometric genus-one upper bounds}\label{sec:recovered-broad-294-further-0435-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 294 upper bounds improve to one. For 225 knots use a native single crossing change or an opposite-sign pair, followed by 3,520 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 69 others use the marked oriented split and merge, followed by 963 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 6 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000204894} & 9(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_000381298} & 11(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000381300} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000636620} & 8(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000636623} & 11(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000658577} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_000682106} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_000683228} & 4(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_000986451} & 2(+), 13(-) & \texttt{11n\_116}\\
\texttt{19nh\_001211934} & 12(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_001386514} & 14(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_001386517} & 11(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_001572489} & 8(+), 13(-) & \texttt{13n\_4474}\\
\texttt{19nh\_001735174} & 7(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_001954390} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_001954392} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_001954393} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_001954397} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_001954398} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_001954401} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_002515848} & 2(+), 12(-) & \texttt{11n\_49}\\
\texttt{19nh\_003007131} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_003015755} & 9(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_003015756} & 0(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_003414952} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_003617941} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_003777851} & 6(-), 10(+) & \texttt{8\_20}\\
\texttt{19nh\_003902904} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_004068855} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_004422689} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_004554148} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_004554150} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_004554151} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_004554154} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_004769508} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_005269156} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_005269159} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_005354323} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_005368855} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_005368856} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_005368858} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_005368860} & 7(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_005588028} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_005819774} & 13(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_006376319} & 0(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_006561911} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_006561912} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006561913} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006561915} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_006724229} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_006724231} & 6(+), 14(-) & \texttt{10\_48}\\
\texttt{19nh\_006944023} & 5(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_007115796} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_007117234} & 4(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_007315807} & 11(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_007513625} & 1(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_007618109} & 9(+), 17(-) & \texttt{8\_9}\\
\texttt{19nh\_007880694} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_008900431} & 3(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_009461266} & 1(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_009697306} & 2(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_009852781} & 0(-), 8(+) & \texttt{8\_20}\\
\texttt{19nh\_009860887} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_009860888} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_010195883} & 11(+) & \texttt{8\_20}\\
\texttt{19nh\_010195884} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_010823394} & 3(-), 11(+) & \texttt{8\_8}\\
\texttt{19nh\_011684461} & 1(+), 16(-) & \texttt{10\_48}\\
\texttt{19nh\_011955361} & 6(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_012218879} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_013246934} & 8(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_014160214} & 8(-), 13(+) & \texttt{13n\_3830}\\
\texttt{19nh\_014402278} & 5(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_015492908} & 3(-), 18(+) & \texttt{8\_9}\\
\texttt{19nh\_016174815} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_017320214} & 10(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_017323096} & 0(-), 2(+) & \texttt{8\_8}\\
\texttt{19nh\_017964878} & 6(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_018531733} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_018960153} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_019993517} & 14(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_020908331} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_021517653} & 0(+), 2(-) & \texttt{6\_1}\\
\texttt{19nh\_022300001} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_022500291} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_022543219} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_024273092} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_030424558} & 4(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_030877975} & 9(+), 15(-) & \texttt{10\_155}\\
\texttt{19nh\_032068703} & 6(+), 17(-) & \texttt{8\_9}\\
\texttt{19nh\_057145890} & 4(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_060923893} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_060923896} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_060923897} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_062681242} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_062681245} & 0(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_064175699} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_064175710} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_067573405} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_067573411} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_069286342} & 5(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_069286343} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_092311338} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_101842124} & 14(+) & \texttt{6\_1}\\
\texttt{19nh\_104996875} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_110083892} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_110083894} & 4(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_119198586} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_123945766} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_125567213} & 0(+), 1(-) & \texttt{6\_1}\\
\texttt{19nh\_131624504} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_131635886} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_131837942} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_132585734} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_133655186} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_133655187} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_133655188} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_133655189} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_133973478} & 0(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_139476683} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_140861178} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_140861180} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_147293530} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_147293531} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_147293532} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_147293535} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_147810370} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_152416860} & 8(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_154308126} & 18(-) & \texttt{unknot}\\
\texttt{19nh\_154308130} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_155596304} & 0(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_155596308} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_157474688} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_159843309} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_160076824} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_160359790} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_162338571} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_165188192} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_168323497} & 0(+), 12(-) & \texttt{9\_27}\\
\texttt{19nh\_169213134} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_169364532} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_169619730} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_170289812} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_171869710} & 8(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_172505591} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_172793506} & 0(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_173527452} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_173527454} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_174954888} & 1(+), 3(-) & \texttt{12a\_3}\\
\texttt{19nh\_175699616} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_176746520} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_176851784} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_176851787} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_177474037} & 17(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_179267926} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_180748691} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_180748693} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_181869187} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_182102301} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_183520203} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_183818473} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_184460624} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_184492961} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_186774954} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_187325605} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_188442776} & 5(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_188467750} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_188677709} & 0(+), 6(-) & \texttt{13n\_3725}\\
\texttt{19nh\_190118317} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_191167098} & 8(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_192287280} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_192287281} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_192287282} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_192584959} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_192837831} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_195111957} & 3(+) & \texttt{11n\_42}\\
\texttt{19nh\_196398405} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_196540237} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_198622249} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_199264330} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_200086513} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_202134370} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_202438194} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_202646824} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_202705368} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_203560588} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_204156548} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_204236613} & 1(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_204236615} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_204236616} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_204276960} & 5(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_204411483} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_208765255} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_209347161} & 2(-), 5(+) & \texttt{13n\_116}\\
\texttt{19nh\_209997245} & 1(+), 12(-) & \texttt{13n\_3905}\\
\texttt{19nh\_212932918} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_213088931} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_214946727} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_215031953} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_215031954} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_215031957} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_215877337} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_217615862} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_218352654} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_218884882} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_220354854} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_223112431} & 4(-), 7(+) & \texttt{8\_9}\\
\texttt{19nh\_224640980} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_224688753} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_224688754} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_227740140} & 6(-), 8(+) & \texttt{13a\_1693}\\
\texttt{19nh\_230216718} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_237260069} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_242111522} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_242111523} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_242111524} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_242835072} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_242835073} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_242835074} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_244418300} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_245337968} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_245521682} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_245521683} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_245521688} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_248364774} & 0(-), 13(+) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_000690984} & \texttt{0803\_0\_0} & \texttt{0248\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001668742} & \texttt{0100\_0\_0} & \texttt{1921\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_001705845} & \texttt{0415\_0\_0} & \texttt{0046\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_002006978} & \texttt{0003\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_002557016} & \texttt{100a\_0\_0} & \texttt{4522\_0\_-1} & \texttt{13n\_4150}\\
\texttt{19nh\_002827908} & \texttt{0c16\_0\_0} & \texttt{1e3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004462274} & \texttt{0e1f\_0\_0} & \texttt{1918\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_005140180} & \texttt{0100\_0\_0} & \texttt{0515\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_005461341} & \texttt{031f\_0\_0} & \texttt{2c2a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006024074} & \texttt{013c\_0\_0} & \texttt{0501\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006249098} & \texttt{2907\_0\_0} & \texttt{0831\_0\_-1} & \texttt{12a\_1225}\\
\texttt{19nh\_006450659} & \texttt{0a0f\_0\_0} & \texttt{3338\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_006456415} & \texttt{0003\_0\_0} & \texttt{1826\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_006518701} & \texttt{0401\_0\_0} & \texttt{1918\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007586104} & \texttt{022c\_0\_0} & \texttt{3529\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_007939713} & \texttt{0407\_0\_0} & \texttt{1201\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_008715209} & \texttt{181b\_0\_0} & \texttt{3c09\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_008715212} & \texttt{0407\_0\_0} & \texttt{193f\_0\_0} & \texttt{9\_27}\\
\texttt{19nh\_009573019} & \texttt{061f\_0\_0} & \texttt{2628\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_009837619} & \texttt{0f10\_0\_0} & \texttt{103a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009837621} & \texttt{0119\_0\_0} & \texttt{0c0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009852784} & \texttt{0629\_0\_0} & \texttt{3b20\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_010358236} & \texttt{0908\_0\_0} & \texttt{120c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010476190} & \texttt{0100\_0\_0} & \texttt{0022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010476191} & \texttt{0100\_0\_0} & \texttt{2925\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_010658628} & \texttt{0407\_0\_0} & \texttt{0d39\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011971979} & \texttt{0407\_0\_0} & \texttt{181e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_011971980} & \texttt{0003\_0\_0} & \texttt{2406\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_012279906} & \texttt{0224\_0\_0} & \texttt{4003\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014289261} & \texttt{0100\_0\_0} & \texttt{0b0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014483490} & \texttt{0100\_0\_0} & \texttt{2c0f\_0\_0} & \texttt{12a\_427}\\
\texttt{19nh\_015192190} & \texttt{080b\_0\_0} & \texttt{033f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_015801253} & \texttt{0100\_0\_0} & \texttt{0b36\_0\_-1} & \texttt{10\_155}\\
\texttt{19nh\_016754782} & \texttt{0307\_0\_0} & \texttt{0e49\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_016870065} & \texttt{0100\_0\_0} & \texttt{1a19\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_019299267} & \texttt{0100\_0\_0} & \texttt{0e2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019599894} & \texttt{1514\_0\_0} & \texttt{1d46\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_022272830} & \texttt{0f12\_0\_0} & \texttt{0c3e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_027601022} & \texttt{0302\_0\_0} & \texttt{2549\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_032405969} & \texttt{0407\_0\_0} & \texttt{0c3f\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_051550631} & \texttt{0407\_0\_0} & \texttt{001e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_074978741} & \texttt{0407\_0\_0} & \texttt{1319\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_097258681} & \texttt{0b17\_0\_0} & \texttt{1c27\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_111912231} & \texttt{060f\_0\_0} & \texttt{0b29\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_111912233} & \texttt{0d0c\_0\_0} & \texttt{1417\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_124661518} & \texttt{0003\_0\_0} & \texttt{2f3f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_137658916} & \texttt{0100\_0\_0} & \texttt{0436\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_143893444} & \texttt{080e\_0\_0} & \texttt{3a39\_0\_1} & \texttt{9\_46}\\
\texttt{19nh\_155704295} & \texttt{1918\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_166451595} & \texttt{0100\_0\_0} & \texttt{2c2f\_0\_0} & \texttt{10\_140}\\
\texttt{19nh\_167041320} & \texttt{0407\_0\_0} & \texttt{1b46\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_173527453} & \texttt{1f41\_0\_0} & \texttt{1c4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_179318278} & \texttt{2823\_0\_0} & \texttt{2b02\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_181169607} & \texttt{1a04\_0\_0} & \texttt{161c\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_181169609} & \texttt{1317\_0\_0} & \texttt{101a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_181169610} & \texttt{1f31\_0\_0} & \texttt{0b0c\_0\_-1} & \texttt{12n\_87}\\
\texttt{19nh\_181947349} & \texttt{2915\_0\_0} & \texttt{1108\_0\_1} & \texttt{12a\_484}\\
\texttt{19nh\_183205207} & \texttt{0100\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_185889384} & \texttt{253d\_0\_0} & \texttt{3b2b\_0\_0} & \texttt{10\_129}\\
\texttt{19nh\_185918687} & \texttt{120c\_0\_0} & \texttt{0e44\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_186373784} & \texttt{4230\_0\_0} & \texttt{3b1c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_189685563} & \texttt{0e07\_0\_0} & \texttt{1503\_0\_0} & \texttt{9\_46}\\
\texttt{19nh\_190400506} & \texttt{0407\_0\_0} & \texttt{2545\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_190400507} & \texttt{2e0c\_0\_0} & \texttt{402a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_195931466} & \texttt{1918\_0\_0} & \texttt{2d0a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_222993385} & \texttt{1d10\_0\_0} & \texttt{200e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_224688755} & \texttt{2d28\_0\_0} & \texttt{4007\_0\_1} & \texttt{12a\_1034}\\
\texttt{19nh\_232366214} & \texttt{1731\_0\_0} & \texttt{2b3a\_0\_-1} & \texttt{10\_22}\\
\texttt{19nh\_232366215} & \texttt{061d\_0\_0} & \texttt{2b13\_0\_0} & \texttt{6\_1}\\
\end{longtable}

\subsection{299 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_009547653}}{19nh\_009547653})}\label{sec:recovered-broad-299-further-0441-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 299 upper bounds improve to one. For 213 knots use a native single crossing change or an opposite-sign pair, followed by 3,153 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 86 others use the marked oriented split and merge, followed by 1,200 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 1 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_009547653} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_009547655} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_011258972} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011258973} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_012618663} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012618665} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_012618666} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_012618670} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_012618671} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_012618673} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012871744} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_013171427} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_015320813} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015320817} & 4(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_015320819} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015320820} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_015320821} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_015320822} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_015549816} & 3(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_016905802} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_017101927} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_019532683} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_019906614} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_020287632} & 7(-), 17(+) & \texttt{13n\_4150}\\
\texttt{19nh\_021914246} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_021914247} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_021914250} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_021914251} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_024211193} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_024211195} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_024394626} & 3(+), 10(-) & \texttt{8\_8}\\
\texttt{19nh\_024470800} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_024693594} & 0(-), 6(+) & \texttt{13n\_3110}\\
\texttt{19nh\_026507281} & 1(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_026507283} & 2(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_027563126} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_029037612} & 2(-), 14(+) & \texttt{8\_9}\\
\texttt{19nh\_031515586} & 4(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_032620765} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_034469470} & 1(-), 12(+) & \texttt{11a\_326}\\
\texttt{19nh\_034495713} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_034495715} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_034495716} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_034495719} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_034570166} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_035298032} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_035362546} & 13(+), 15(-) & \texttt{8\_20}\\
\texttt{19nh\_035377688} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_036212177} & 1(+), 3(-) & \texttt{6\_1}\\
\texttt{19nh\_036866361} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_037080783} & 0(+), 1(-) & \texttt{8\_8}\\
\texttt{19nh\_037202395} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_037278251} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_037278252} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_037757757} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_037757758} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_037994391} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_038226109} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_041033873} & 7(-), 15(+) & \texttt{8\_20}\\
\texttt{19nh\_042029723} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_042213275} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_042629376} & 7(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_043774904} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_044431777} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_044834973} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_045480363} & 3(-), 15(+) & \texttt{9\_27}\\
\texttt{19nh\_045677685} & 1(+), 14(-) & \texttt{10\_22}\\
\texttt{19nh\_046149902} & 7(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_046149904} & 10(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_046250764} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_046486785} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_047038777} & 11(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_047314633} & 7(+), 14(-) & \texttt{8\_9}\\
\texttt{19nh\_047925847} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_048039472} & 3(-), 12(+) & \texttt{11a\_58}\\
\texttt{19nh\_048560514} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_048666890} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_049520417} & 5(+), 18(-) & \texttt{11n\_73}\\
\texttt{19nh\_049698499} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_049830328} & 1(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_050255970} & 9(+) & \texttt{8\_9}\\
\texttt{19nh\_050447500} & 0(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_050788734} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_051595850} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_052069522} & 14(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_052069524} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_052245999} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_052246001} & 6(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_052777414} & 8(-), 17(+) & \texttt{13n\_4150}\\
\texttt{19nh\_052891230} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_053401085} & 9(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_054671116} & 3(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_054914402} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_054914404} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_054914406} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_054914409} & 5(-) & \texttt{11n\_42}\\
\texttt{19nh\_056161871} & 0(+), 11(-) & \texttt{8\_9}\\
\texttt{19nh\_056290989} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_056407793} & 0(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_057224273} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_057478805} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_057698226} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_058078115} & 3(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_058258391} & 4(-), 13(+) & \texttt{8\_9}\\
\texttt{19nh\_058636011} & 4(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_058973476} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_058973478} & 0(-), 8(+) & \texttt{13n\_3938}\\
\texttt{19nh\_059988346} & 0(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_060313858} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_060313859} & 0(-), 8(+) & \texttt{13n\_3938}\\
\texttt{19nh\_060362409} & 10(-), 13(+) & \texttt{8\_8}\\
\texttt{19nh\_060362410} & 7(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_060615128} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_060971409} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_061508276} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_061546250} & 8(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_061546253} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_062006408} & 7(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_062049446} & 13(-), 17(+) & \texttt{10\_48}\\
\texttt{19nh\_062100172} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_062125161} & 8(-), 18(+) & \texttt{11n\_74}\\
\texttt{19nh\_062387214} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_062737204} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_062852731} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_063137497} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_063379731} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_063403997} & 11(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_063640143} & 6(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_063923749} & 1(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_064056184} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_064417805} & 10(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_064417806} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_064529156} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_065237685} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_065237686} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_065588323} & 14(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_065588324} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_065844527} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_066679166} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_066768908} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_066795990} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_067160713} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_067366869} & 14(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_067366870} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_068541829} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_069082700} & 3(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_069254153} & 2(+), 10(-) & \texttt{11n\_116}\\
\texttt{19nh\_069302464} & 4(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_069432309} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_069534567} & 1(+), 9(-) & \texttt{11n\_97}\\
\texttt{19nh\_069800420} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_069859842} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_070405887} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_070512022} & 9(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_070714271} & 3(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_071816655} & 2(+), 16(-) & \texttt{11n\_73}\\
\texttt{19nh\_072591445} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_072683582} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_072683585} & 0(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_072739586} & 7(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_073068697} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_073644032} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_075445782} & 4(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_075449846} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_075675640} & 4(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_075861922} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_075974787} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_075986963} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_076047272} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_076206068} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_076585371} & 3(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_077035239} & 4(+), 7(-) & \texttt{12a\_990}\\
\texttt{19nh\_077274026} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_077655774} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_077737187} & 4(+), 5(-) & \texttt{10\_153}\\
\texttt{19nh\_077798447} & 1(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_078314957} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_078588578} & 2(+), 14(-) & \texttt{8\_9}\\
\texttt{19nh\_078974941} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_079373030} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_080467865} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_080694861} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_081086297} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_081252581} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_081780463} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_085941952} & 6(+), 15(-) & \texttt{10\_48}\\
\texttt{19nh\_087004160} & 6(+), 16(-) & \texttt{13n\_3162}\\
\texttt{19nh\_087183231} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_087385643} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_087446802} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_088132679} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_088295574} & 14(+), 17(-) & \texttt{12n\_257}\\
\texttt{19nh\_089698486} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_089982990} & 8(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_089982992} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_091317482} & 8(-), 18(+) & \texttt{10\_155}\\
\texttt{19nh\_091527737} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_093316789} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_094390080} & 0(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_094719934} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_094902726} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_095606076} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_099054887} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_099865575} & 3(-), 10(+) & \texttt{8\_9}\\
\texttt{19nh\_101680052} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_101796520} & 1(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_102363386} & 1(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_105905800} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_106936314} & 18(-) & \texttt{unknot}\\
\texttt{19nh\_110273726} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_110364927} & 4(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_113753303} & 7(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_117798782} & 14(-), 15(+) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_016675581} & \texttt{080b\_0\_0} & \texttt{1d00\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_021838652} & \texttt{1417\_0\_0} & \texttt{1f39\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_022397778} & \texttt{141d\_0\_0} & \texttt{0913\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025976670} & \texttt{0407\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{12a\_1011}\\
\texttt{19nh\_026295489} & \texttt{0407\_0\_0} & \texttt{0f41\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029146024} & \texttt{0100\_0\_0} & \texttt{2b2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029924999} & \texttt{042a\_0\_0} & \texttt{4512\_0\_-1} & \texttt{13a\_1790}\\
\texttt{19nh\_031418847} & \texttt{1013\_0\_0} & \texttt{1e04\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031418848} & \texttt{040a\_0\_0} & \texttt{1921\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032487681} & \texttt{031f\_0\_0} & \texttt{2d44\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_033765949} & \texttt{0003\_0\_0} & \texttt{2447\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_034717637} & \texttt{0c0f\_0\_0} & \texttt{1209\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_036866362} & \texttt{181b\_0\_0} & \texttt{2f3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_038100744} & \texttt{472d\_0\_0} & \texttt{1f06\_0\_-1} & \texttt{10\_153}\\
\texttt{19nh\_040317249} & \texttt{080b\_0\_0} & \texttt{0011\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_040317250} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040593996} & \texttt{2a25\_0\_0} & \texttt{3b49\_0\_1} & \texttt{11a\_115}\\
\texttt{19nh\_041375088} & \texttt{0032\_0\_0} & \texttt{1b08\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_042185019} & \texttt{0100\_0\_0} & \texttt{0c12\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_042477072} & \texttt{1e10\_0\_0} & \texttt{1022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043203876} & \texttt{2b1a\_0\_-1} & \texttt{4237\_0\_-1} & \texttt{11n\_21}\\
\texttt{19nh\_043203879} & \texttt{412d\_0\_0} & \texttt{3524\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_043337841} & \texttt{0100\_0\_0} & \texttt{1743\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_046140471} & \texttt{0e01\_0\_0} & \texttt{0115\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_046220501} & \texttt{0003\_0\_0} & \texttt{2b2f\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_046265790} & \texttt{0324\_0\_0} & \texttt{0445\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_046703734} & \texttt{030b\_0\_0} & \texttt{0f3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_047083227} & \texttt{0823\_0\_0} & \texttt{3b06\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_047147101} & \texttt{0c0f\_0\_0} & \texttt{340e\_0\_0} & \texttt{13n\_4409}\\
\texttt{19nh\_047147102} & \texttt{3109\_0\_0} & \texttt{421d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_047147103} & \texttt{0407\_0\_0} & \texttt{341e\_0\_0} & \texttt{13n\_4409}\\
\texttt{19nh\_047867370} & \texttt{0e28\_0\_0} & \texttt{482b\_0\_1} & \texttt{11n\_37}\\
\texttt{19nh\_048494159} & \texttt{181b\_0\_0} & \texttt{362f\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_049847519} & \texttt{400b\_0\_0} & \texttt{0e13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_050008202} & \texttt{0905\_0\_0} & \texttt{2742\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_050084270} & \texttt{1915\_0\_0} & \texttt{2e44\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_053158905} & \texttt{0d09\_0\_0} & \texttt{101d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_053198285} & \texttt{1500\_0\_0} & \texttt{0c49\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_057264540} & \texttt{0407\_0\_0} & \texttt{0144\_0\_0} & \texttt{11n\_172}\\
\texttt{19nh\_057445168} & \texttt{1217\_0\_0} & \texttt{294a\_0\_0} & \texttt{13n\_485}\\
\texttt{19nh\_059021515} & \texttt{0307\_0\_0} & \texttt{1512\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_061086082} & \texttt{162c\_0\_0} & \texttt{3a43\_0\_1} & \texttt{13a\_4094}\\
\texttt{19nh\_062125159} & \texttt{0900\_0\_0} & \texttt{1a10\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_062125160} & \texttt{0628\_0\_0} & \texttt{0c12\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_062125162} & \texttt{0341\_0\_0} & \texttt{0d09\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062446005} & \texttt{0b0c\_0\_0} & \texttt{0c0f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062590590} & \texttt{0501\_0\_0} & \texttt{2903\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062731379} & \texttt{0611\_0\_0} & \texttt{1b2c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_063138625} & \texttt{1608\_0\_0} & \texttt{0148\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_064242423} & \texttt{0100\_0\_0} & \texttt{0640\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_064242424} & \texttt{0407\_0\_0} & \texttt{1948\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_064430443} & \texttt{0003\_0\_0} & \texttt{3836\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_064576755} & \texttt{0228\_0\_0} & \texttt{2f32\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_065159800} & \texttt{0345\_0\_0} & \texttt{1e18\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_066005338} & \texttt{0e30\_0\_0} & \texttt{1903\_0\_0} & \texttt{11n\_116}\\
\texttt{19nh\_066005339} & \texttt{0c0f\_0\_0} & \texttt{1c3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_066081908} & \texttt{0110\_0\_0} & \texttt{3747\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_066081909} & \texttt{0110\_0\_0} & \texttt{2a3f\_0\_1} & \texttt{11n\_172}\\
\texttt{19nh\_066159005} & \texttt{1514\_0\_0} & \texttt{2447\_0\_1} & \texttt{11n\_172}\\
\texttt{19nh\_067040762} & \texttt{0100\_0\_0} & \texttt{2023\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_067593720} & \texttt{0729\_0\_0} & \texttt{3213\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_068298171} & \texttt{1317\_0\_0} & \texttt{1030\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_069534566} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_070077420} & \texttt{013c\_0\_0} & \texttt{2a01\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_073079745} & \texttt{1b07\_0\_0} & \texttt{1248\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_073334630} & \texttt{0230\_0\_0} & \texttt{1610\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_073836553} & \texttt{0908\_0\_0} & \texttt{033f\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_074836308} & \texttt{0309\_0\_0} & \texttt{0d48\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_075499688} & \texttt{0c0f\_0\_0} & \texttt{0248\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_079719150} & \texttt{0234\_0\_0} & \texttt{0d29\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_080037048} & \texttt{0100\_0\_0} & \texttt{0929\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_080152613} & \texttt{0d09\_0\_0} & \texttt{1041\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_080523209} & \texttt{0501\_0\_0} & \texttt{0144\_0\_0} & \texttt{13n\_4150}\\
\texttt{19nh\_084020646} & \texttt{1013\_0\_0} & \texttt{1c32\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_086375314} & \texttt{0238\_0\_0} & \texttt{0320\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_087004159} & \texttt{0501\_0\_0} & \texttt{3531\_0\_-1} & \texttt{12n\_57}\\
\texttt{19nh\_087582244} & \texttt{0220\_0\_0} & \texttt{0d29\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_087810847} & \texttt{0407\_0\_0} & \texttt{280a\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_088141340} & \texttt{042d\_0\_0} & \texttt{1201\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_093862236} & \texttt{2920\_0\_0} & \texttt{4241\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_096446101} & \texttt{0407\_0\_0} & \texttt{2925\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_097440793} & \texttt{0402\_0\_0} & \texttt{3a14\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_098244092} & \texttt{1f29\_0\_0} & \texttt{0238\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_100674083} & \texttt{0e08\_0\_0} & \texttt{133f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_106720784} & \texttt{0742\_0\_0} & \texttt{1f23\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_111877270} & \texttt{0407\_0\_0} & \texttt{0337\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{295 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_052696802}}{19nh\_052696802})}\label{sec:recovered-broad-295-further-0445-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 295 upper bounds improve to one. For 264 knots use a native single crossing change or an opposite-sign pair, followed by 4,333 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 31 others use the marked oriented split and merge, followed by 509 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 5 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_052696802} & 9(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_057145888} & 1(-), 10(+) & \texttt{6\_1}\\
\texttt{19nh\_057145889} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_057145892} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_064175700} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_064175701} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_064175702} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_064175703} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_064175704} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_064175709} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_067573406} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_067573407} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_067573408} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_067573410} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_067573412} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_067573413} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_074978736} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_074978737} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_074978738} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_081101415} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_081101416} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_081207721} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_081207722} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_081207729} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_081207732} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_084184525} & 5(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_085359227} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_085359228} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_086081099} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_086081105} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_086081110} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_086081119} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_089264529} & 13(+) & \texttt{9\_27}\\
\texttt{19nh\_089264535} & 15(+) & \texttt{9\_27}\\
\texttt{19nh\_093423224} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_109992490} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_109992496} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_109992499} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_109992506} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_110083893} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_110083895} & 14(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_119052490} & 1(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_119198587} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_119473100} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_119473101} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_119473110} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_119473113} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_123314729} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_123401695} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_129972496} & 3(-), 14(+) & \texttt{12n\_657}\\
\texttt{19nh\_131723806} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_132585732} & 4(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_132585733} & 7(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_132585737} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_132839637} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_136214822} & 9(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_136747010} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_136747011} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_139476682} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_139623818} & 11(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_140861179} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_140861183} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_140861185} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_140861186} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_140861187} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_140861188} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_142546946} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_144731358} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_146919296} & 13(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_147293533} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_147293534} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_147293536} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_147293537} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_147293539} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_147293541} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_147293542} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_147293543} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_147293544} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_147293545} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_147293550} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_147293551} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_151653469} & 3(+), 6(-) & \texttt{10\_42}\\
\texttt{19nh\_151922963} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_153473869} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_153737912} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_154308127} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_154308128} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_154308129} & 7(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_154308131} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_155512040} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_158614615} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_161483487} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_161483488} & 1(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_161483489} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_161483490} & 4(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_162120512} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_162478010} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_162478015} & 16(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_162478021} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_162478022} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_162478023} & 16(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_162478028} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_162478029} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_162478032} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_164812576} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_167678773} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_167678776} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_167678785} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_167678794} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_168414742} & 0(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_168905441} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_169057212} & 0(+), 7(-) & \texttt{8\_8}\\
\texttt{19nh\_170580979} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_170580980} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_173184165} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_176039847} & 15(-) & \texttt{9\_27}\\
\texttt{19nh\_176746522} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_176746523} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_176851783} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_176851785} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_176851786} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_176851789} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_177474038} & 13(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_177474039} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_179267927} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_181148149} & 0(+), 11(-) & \texttt{11a\_96}\\
\texttt{19nh\_182102299} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_182102302} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_182460096} & 0(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_182678240} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_183990113} & 1(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_184733393} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_186042421} & 3(-), 13(+) & \texttt{13n\_1459}\\
\texttt{19nh\_187363189} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_187990816} & 1(-), 5(+) & \texttt{13a\_3382}\\
\texttt{19nh\_188430350} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_188677708} & 3(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_188677711} & 7(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_188753696} & 1(-), 14(+) & \texttt{10\_75}\\
\texttt{19nh\_189483692} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_189685560} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_190055475} & 2(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_190255106} & 12(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_190475179} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_190801834} & 10(-), 18(+) & \texttt{11a\_165}\\
\texttt{19nh\_192287283} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_192287284} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_192287285} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_192287286} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_192348837} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_192840597} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_193784508} & 1(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_196434081} & 8(-), 15(+) & \texttt{10\_35}\\
\texttt{19nh\_196830688} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_197215985} & 13(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_197405501} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_197444531} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_200352662} & 5(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_200513194} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_201847985} & 8(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_202525741} & 2(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_202941027} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_203295434} & 6(+), 18(-) & \texttt{11n\_97}\\
\texttt{19nh\_203295435} & 15(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_203313390} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_204041961} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_204152213} & 1(-), 9(+) & \texttt{11n\_97}\\
\texttt{19nh\_204152214} & 15(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_204895730} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_205665163} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_206241579} & 0(+), 9(-) & \texttt{8\_20}\\
\texttt{19nh\_206621802} & 3(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_207379168} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_207550551} & 1(-), 15(+) & \texttt{8\_8}\\
\texttt{19nh\_207552574} & 2(-), 9(+) & \texttt{8\_20}\\
\texttt{19nh\_207626216} & 3(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_208576786} & 0(-), 7(+) & \texttt{8\_8}\\
\texttt{19nh\_210097452} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_210437354} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_210467313} & 6(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_210725608} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_211573020} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_213138402} & 8(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_213978971} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_214007635} & 0(+), 7(-) & \texttt{12n\_257}\\
\texttt{19nh\_215031955} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_215031956} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_215031958} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_215031960} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_215180125} & 8(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_215946812} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_215973045} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_216006695} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_217068724} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_217068725} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_219770234} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_220799872} & 12(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_221555907} & 0(+), 3(-) & \texttt{11n\_39}\\
\texttt{19nh\_221724725} & 5(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_222124369} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_222194091} & 2(+), 5(-) & \texttt{8\_20}\\
\texttt{19nh\_222403088} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_223175559} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_223296093} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_223549634} & 14(-) & \texttt{unknot}\\
\texttt{19nh\_224510158} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_224716264} & 0(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_225498508} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_227104593} & 0(+), 1(-) & \texttt{12a\_473}\\
\texttt{19nh\_227160613} & 3(+), 5(-) & \texttt{13n\_3905}\\
\texttt{19nh\_227160617} & 7(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_227160619} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_227192038} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_227313731} & 9(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_228519744} & 11(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_229146246} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_230734203} & 2(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_230734204} & 6(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_231071078} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_231153307} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_231316038} & 6(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_231575612} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_232238176} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_232378181} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_232378182} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_232378183} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_232495877} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_232717026} & 12(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_233111505} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_233965706} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_234486844} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_234519069} & 9(+), 13(-) & \texttt{12n\_430}\\
\texttt{19nh\_234595157} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_234595158} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_234595159} & 4(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_234960619} & 0(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_235448429} & 0(+), 5(-) & \texttt{9\_27}\\
\texttt{19nh\_235558520} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_235899780} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_236312786} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_236419464} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_236732852} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_238114509} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_238114511} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_238185607} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_238898311} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_239476282} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_239743137} & 11(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_240398552} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_240845273} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_241674352} & 4(+), 7(-) & \texttt{13n\_3932}\\
\texttt{19nh\_241674353} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_241674354} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_242171088} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_242171091} & 15(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_242532092} & 8(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_243040278} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_243232342} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_244186107} & 1(-), 9(+) & \texttt{8\_9}\\
\texttt{19nh\_245437400} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_245576086} & 2(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_245695919} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_246941486} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_247427201} & 2(-), 9(+) & \texttt{12a\_484}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_068639441} & \texttt{0b23\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_068639445} & \texttt{0407\_0\_0} & \texttt{0806\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_111912230} & \texttt{1d1c\_0\_0} & \texttt{3e1b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_111912234} & \texttt{1221\_0\_0} & \texttt{0512\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_111912235} & \texttt{1720\_0\_0} & \texttt{1f16\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_111912236} & \texttt{1d1c\_0\_0} & \texttt{270b\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_120336151} & \texttt{4645\_0\_0} & \texttt{134a\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_126910053} & \texttt{0329\_0\_0} & \texttt{010c\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_178294785} & \texttt{0908\_0\_0} & \texttt{0e10\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_178806765} & \texttt{141a\_0\_0} & \texttt{151f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_189685561} & \texttt{0e09\_0\_1} & \texttt{3f26\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_191211149} & \texttt{0605\_0\_0} & \texttt{2e40\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_193104660} & \texttt{0c12\_0\_0} & \texttt{1f22\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_193104661} & \texttt{0c12\_0\_0} & \texttt{1142\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_195931465} & \texttt{1918\_0\_0} & \texttt{410a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_196803068} & \texttt{251f\_0\_0} & \texttt{2e03\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_198259919} & \texttt{0d0c\_0\_0} & \texttt{152e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_206266022} & \texttt{2002\_0\_0} & \texttt{0813\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_209185898} & \texttt{080b\_0\_0} & \texttt{001a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_211787665} & \texttt{0c09\_0\_0} & \texttt{132e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_212912863} & \texttt{0003\_0\_0} & \texttt{0c4a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_213236302} & \texttt{0306\_0\_0} & \texttt{3526\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_214698463} & \texttt{0003\_0\_0} & \texttt{0640\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_215812187} & \texttt{0b0e\_0\_0} & \texttt{1f06\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_215913763} & \texttt{0003\_0\_0} & \texttt{0f38\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_222406912} & \texttt{1918\_0\_0} & \texttt{1436\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_228886355} & \texttt{0100\_0\_0} & \texttt{2919\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_228886356} & \texttt{0e04\_0\_0} & \texttt{0720\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_229202862} & \texttt{041e\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_238114510} & \texttt{2928\_0\_0} & \texttt{0906\_0\_-1} & \texttt{12a\_473}\\
\texttt{19nh\_242171090} & \texttt{0100\_0\_0} & \texttt{0446\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 80 geometric genus-one upper bounds}\label{sec:recovered-broad-80-further-0447-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 80 upper bounds improve to one. For 64 knots use a native single crossing change or an opposite-sign pair, followed by 1,126 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 16 others use the marked oriented split and merge, followed by 279 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 3 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000935142} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_000935143} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_000935144} & 0(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_019655115} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_167678772} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_167678775} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_167678777} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_167678778} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_167678779} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_167678782} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_167678786} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_167678789} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_167678791} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_167678792} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_167678793} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_167678795} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_185027637} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_196703756} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_196703758} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_196703759} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_196703760} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_196703765} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_196703766} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_196703767} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_196703770} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_196703773} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_196703774} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_196703775} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_196703779} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_203510538} & 2(-), 6(+) & \texttt{11a\_326}\\
\texttt{19nh\_203510540} & 0(-), 18(+) & \texttt{11a\_326}\\
\texttt{19nh\_206995345} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_206995346} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_206995354} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_206995355} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_206995356} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_206995357} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_206995360} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_206995361} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_206995363} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_206995364} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_206995365} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_206995368} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_210467314} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_223217048} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_223217049} & 9(+), 12(-) & \texttt{8\_9}\\
\texttt{19nh\_224089429} & 7(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_234302616} & 12(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_235558522} & 8(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_235558523} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_236475497} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_237364133} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_238298407} & 0(-), 10(+) & \texttt{10\_75}\\
\texttt{19nh\_238815098} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_241674347} & 10(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_241674348} & 2(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_241674349} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_241674351} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_245437401} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_245437403} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_246481987} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_247464543} & 6(+), 14(-) & \texttt{13n\_3725}\\
\texttt{19nh\_249030688} & 10(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_249030689} & 3(+), 18(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_040172435} & \texttt{0329\_0\_0} & \texttt{2e3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_046161407} & \texttt{0407\_0\_0} & \texttt{1e37\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_178806767} & \texttt{092d\_0\_0} & \texttt{1e35\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_204293095} & \texttt{1d1c\_0\_0} & \texttt{3a19\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_211614076} & \texttt{3621\_0\_1} & \texttt{1314\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_211614078} & \texttt{3516\_0\_0} & \texttt{1c3f\_0\_1} & \texttt{13n\_4122}\\
\texttt{19nh\_223523022} & \texttt{2e0a\_0\_-1} & \texttt{3128\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_223523025} & \texttt{2a0a\_0\_1} & \texttt{3d06\_0\_-1} & \texttt{13a\_4596}\\
\texttt{19nh\_223523027} & \texttt{3503\_0\_0} & \texttt{3604\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_223523029} & \texttt{0601\_0\_0} & \texttt{1402\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_225305085} & \texttt{1d1c\_0\_0} & \texttt{3525\_0\_0} & \texttt{9\_27}\\
\texttt{19nh\_225766741} & \texttt{1317\_0\_1} & \texttt{1934\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_229202861} & \texttt{0110\_0\_-1} & \texttt{3348\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_231518701} & \texttt{0100\_0\_0} & \texttt{133f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_247464542} & \texttt{1d07\_0\_0} & \texttt{103a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_247464545} & \texttt{1110\_0\_0} & \texttt{002e\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{295 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_003216169}}{19nh\_003216169})}\label{sec:recovered-broad-295-further-0440-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 295 upper bounds improve to one. For 201 knots use a native single crossing change or an opposite-sign pair, followed by 2,896 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 94 others use the marked oriented split and merge, followed by 1,340 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 5 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_003216169} & 0(-), 14(+) & \texttt{8\_9}\\
\texttt{19nh\_004690808} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_004813996} & 3(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_004961511} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_006317128} & 1(-), 5(+) & \texttt{11a\_326}\\
\texttt{19nh\_006802769} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_006833654} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_006833656} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_006833657} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_006833658} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_007151172} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_007151173} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_007438188} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_007438189} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_007743245} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_008315191} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_008315193} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_008315194} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_008315196} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_009956371} & 1(+), 15(-) & \texttt{12n\_313}\\
\texttt{19nh\_009956374} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_010952409} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_011040053} & 3(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_011058981} & 11(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_011058983} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_011116867} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_011146904} & 12(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_011350638} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_011762697} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_011762699} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_011762701} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011762704} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_011790421} & 2(+), 16(-) & \texttt{8\_9}\\
\texttt{19nh\_011790422} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_011952811} & 1(-), 11(+) & \texttt{12n\_420}\\
\texttt{19nh\_012545891} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_012545893} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_013615114} & 4(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_014059253} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_014059254} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_014059257} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_014059258} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_014426144} & 0(-), 8(+) & \texttt{10\_153}\\
\texttt{19nh\_014728314} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_015501609} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_015501611} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_015501613} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_015501614} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_015611485} & 4(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_015712905} & 3(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_015813342} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_015939326} & 0(+), 16(-) & \texttt{13n\_3803}\\
\texttt{19nh\_016848237} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_016993670} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_017100633} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_017311683} & 6(-), 14(+) & \texttt{8\_20}\\
\texttt{19nh\_017968563} & 12(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_018402473} & 11(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_018458947} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_018511215} & 0(-), 9(+) & \texttt{13a\_1402}\\
\texttt{19nh\_018922895} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_019225415} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_019572054} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_020057549} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_020560071} & 15(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_021110511} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_021110514} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_021210740} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_021384378} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_021384380} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_021384383} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_021384384} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_021574747} & 9(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_021731605} & 17(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_021742091} & 15(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_021878526} & 0(+), 13(-) & \texttt{8\_9}\\
\texttt{19nh\_021920567} & 1(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_021920569} & 7(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_022293772} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_022359586} & 9(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_022467713} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_022884311} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_023307622} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_023321848} & 8(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_024161974} & 12(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_025009707} & 1(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_025081943} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_025903547} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_025978512} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_025978513} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_026207355} & 6(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_027129964} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_027390296} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_027843401} & 1(+), 10(-) & \texttt{11n\_67}\\
\texttt{19nh\_028298589} & 0(+), 15(-) & \texttt{12n\_440}\\
\texttt{19nh\_028360827} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_028728013} & 9(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_028741145} & 9(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_028762202} & 2(-) & \texttt{unknot}\\
\texttt{19nh\_029630262} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_029630263} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_030036581} & 5(+), 11(-) & \texttt{10\_155}\\
\texttt{19nh\_030393925} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_030723345} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_030723347} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_030825632} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_030976183} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_031072648} & 11(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_031152798} & 3(-), 17(+) & \texttt{6\_1}\\
\texttt{19nh\_031200484} & 13(+), 15(-) & \texttt{13a\_3949}\\
\texttt{19nh\_031427597} & 2(+), 3(-) & \texttt{13n\_4328}\\
\texttt{19nh\_031633409} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_031633410} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_032038370} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_032219700} & 12(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_032233094} & 13(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_032233095} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_032454293} & 9(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_032531228} & 3(-), 6(+) & \texttt{11a\_326}\\
\texttt{19nh\_032531230} & 3(-), 8(+) & \texttt{11a\_326}\\
\texttt{19nh\_032576078} & 7(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_032954860} & 4(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_033880849} & 11(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_034080666} & 3(-) & \texttt{8\_9}\\
\texttt{19nh\_034101203} & 13(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_034101204} & 13(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_034341968} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_035006481} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_035065007} & 1(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_035640462} & 13(+) & \texttt{unknot}\\
\texttt{19nh\_035640465} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_035823470} & 7(+), 8(-) & \texttt{12n\_257}\\
\texttt{19nh\_035853729} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_035853730} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_036669795} & 10(+), 18(-) & \texttt{8\_9}\\
\texttt{19nh\_037276294} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_037545115} & 8(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_037841431} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_038502909} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_038589707} & 15(-), 17(+) & \texttt{12n\_24}\\
\texttt{19nh\_038749663} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_038895300} & 4(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_039118265} & 3(+), 17(-) & \texttt{10\_48}\\
\texttt{19nh\_039936108} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_040261337} & 13(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_040261339} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_040549326} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_040549327} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_040596043} & 11(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_040704209} & 14(-) & \texttt{8\_9}\\
\texttt{19nh\_040795119} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_041069680} & 13(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_041069681} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_041097723} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_041115899} & 12(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_041747332} & 4(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_041796427} & 1(+) & \texttt{unknot}\\
\texttt{19nh\_042210431} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_042314232} & 11(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_042615100} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_043041857} & 5(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_043716346} & 4(-), 9(+) & \texttt{8\_9}\\
\texttt{19nh\_043748432} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_044553099} & 4(-), 17(+) & \texttt{8\_8}\\
\texttt{19nh\_044803415} & 9(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_044829996} & 0(+), 16(-) & \texttt{13n\_3162}\\
\texttt{19nh\_045145262} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_046744738} & 8(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_046823717} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_047329472} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_048091300} & 2(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_048167745} & 1(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_048610212} & 9(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_048880496} & 6(+), 10(-) & \texttt{13n\_3473}\\
\texttt{19nh\_049270180} & 5(+), 15(-) & \texttt{12n\_430}\\
\texttt{19nh\_049489334} & 1(+), 4(-) & \texttt{8\_8}\\
\texttt{19nh\_049608612} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_050474051} & 10(+), 17(-) & \texttt{9\_46}\\
\texttt{19nh\_051600118} & 4(+), 12(-) & \texttt{8\_9}\\
\texttt{19nh\_051866502} & 2(+), 15(-) & \texttt{8\_9}\\
\texttt{19nh\_053314821} & 8(-), 14(+) & \texttt{10\_155}\\
\texttt{19nh\_053741771} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_053741773} & 7(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_054367889} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_054595777} & 0(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_055792621} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_055792624} & 1(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_057728222} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_058442528} & 2(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_058704096} & 12(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_059912637} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_062099289} & 7(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_063915969} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_065983366} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_065983367} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_067372476} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_072744818} & 9(+) & \texttt{8\_20}\\
\texttt{19nh\_074777462} & 6(-), 14(+) & \texttt{8\_9}\\
\texttt{19nh\_076230241} & 0(+), 13(-) & \texttt{8\_9}\\
\texttt{19nh\_078313750} & 7(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_081726764} & 5(-), 17(+) & \texttt{11a\_316}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_002734724} & \texttt{0327\_0\_0} & \texttt{2105\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_004561365} & \texttt{1110\_0\_0} & \texttt{002e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_005912677} & \texttt{181f\_0\_0} & \texttt{3e01\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_006676916} & \texttt{0003\_0\_0} & \texttt{2b46\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_007434381} & \texttt{1133\_0\_0} & \texttt{3130\_0\_0} & \texttt{11n\_37}\\
\texttt{19nh\_013158580} & \texttt{171a\_0\_0} & \texttt{2905\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_013158581} & \texttt{1521\_0\_0} & \texttt{330c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014309877} & \texttt{1110\_0\_0} & \texttt{2d03\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_016746008} & \texttt{0100\_0\_0} & \texttt{0b45\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_018293282} & \texttt{0124\_0\_0} & \texttt{040a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_018293283} & \texttt{0504\_0\_0} & \texttt{073a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_018935296} & \texttt{0003\_0\_0} & \texttt{0640\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_019015689} & \texttt{3103\_0\_0} & \texttt{1e3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_019015690} & \texttt{1916\_0\_-1} & \texttt{2944\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_019015691} & \texttt{272b\_0\_0} & \texttt{0948\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_019015692} & \texttt{3103\_0\_0} & \texttt{2e3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_019211779} & \texttt{0407\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020275640} & \texttt{1d0d\_0\_0} & \texttt{1549\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_021793028} & \texttt{0e10\_0\_0} & \texttt{040b\_0\_0} & \texttt{13n\_1209}\\
\texttt{19nh\_021793029} & \texttt{0601\_0\_0} & \texttt{0138\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_022051822} & \texttt{0003\_0\_0} & \texttt{1c43\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_022563346} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_022563347} & \texttt{0003\_0\_0} & \texttt{3446\_0\_0} & \texttt{11a\_326}\\
\texttt{19nh\_022863653} & \texttt{053a\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_025178716} & \texttt{0003\_0\_0} & \texttt{282f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_025261144} & \texttt{0919\_0\_0} & \texttt{0d41\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_025770110} & \texttt{0407\_0\_0} & \texttt{244b\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_027013857} & \texttt{0407\_0\_0} & \texttt{1a08\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_027544541} & \texttt{0c09\_0\_0} & \texttt{2802\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028725608} & \texttt{0100\_0\_0} & \texttt{133f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_028839167} & \texttt{0003\_0\_0} & \texttt{0638\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_029372848} & \texttt{0100\_0\_0} & \texttt{340a\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_029889139} & \texttt{0230\_0\_0} & \texttt{1512\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_030174920} & \texttt{0407\_0\_0} & \texttt{032f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_030265618} & \texttt{0118\_0\_0} & \texttt{1833\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_030732342} & \texttt{0501\_0\_0} & \texttt{3033\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_031557884} & \texttt{0100\_0\_0} & \texttt{0f3b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_032153847} & \texttt{1316\_0\_0} & \texttt{3409\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_033167528} & \texttt{3923\_0\_0} & \texttt{211e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_033221893} & \texttt{0501\_0\_0} & \texttt{4333\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_033597860} & \texttt{1537\_0\_0} & \texttt{1f44\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_034319952} & \texttt{0608\_0\_0} & \texttt{043b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_034565807} & \texttt{0100\_0\_0} & \texttt{073f\_0\_0} & \texttt{12n\_838}\\
\texttt{19nh\_035507672} & \texttt{0504\_0\_0} & \texttt{1220\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035507673} & \texttt{0244\_0\_0} & \texttt{0a24\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_035823469} & \texttt{031d\_0\_0} & \texttt{2f3f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_036381076} & \texttt{080b\_0\_0} & \texttt{0d03\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_037806890} & \texttt{1013\_0\_0} & \texttt{0504\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_038187100} & \texttt{383b\_0\_0} & \texttt{1f24\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_038343836} & \texttt{012c\_0\_0} & \texttt{0c46\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_038489458} & \texttt{1406\_0\_0} & \texttt{1143\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_038589708} & \texttt{0407\_0\_0} & \texttt{0d0c\_0\_0} & \texttt{12n\_24}\\
\texttt{19nh\_038994416} & \texttt{0307\_0\_0} & \texttt{3818\_0\_1} & \texttt{11a\_316}\\
\texttt{19nh\_039221333} & \texttt{0304\_0\_0} & \texttt{0d2d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_039550042} & \texttt{1013\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_039550044} & \texttt{0003\_0\_0} & \texttt{063c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_039972930} & \texttt{0003\_0\_0} & \texttt{1a3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_040620766} & \texttt{2227\_0\_0} & \texttt{2744\_0\_-1} & \texttt{13a\_4040}\\
\texttt{19nh\_040872186} & \texttt{0835\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041211704} & \texttt{4140\_0\_0} & \texttt{3d38\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_041292638} & \texttt{0110\_0\_0} & \texttt{1634\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041484831} & \texttt{0649\_0\_0} & \texttt{1121\_0\_0} & \texttt{12n\_313}\\
\texttt{19nh\_041856408} & \texttt{0100\_0\_0} & \texttt{3248\_0\_0} & \texttt{11n\_132}\\
\texttt{19nh\_041890108} & \texttt{0407\_0\_0} & \texttt{244b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_043248600} & \texttt{0003\_0\_0} & \texttt{1a27\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_043492459} & \texttt{0601\_0\_0} & \texttt{2648\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043679440} & \texttt{0407\_0\_0} & \texttt{0d09\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_043815573} & \texttt{0f12\_0\_0} & \texttt{3214\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_043832701} & \texttt{022c\_0\_0} & \texttt{3525\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_044829997} & \texttt{0c0f\_0\_0} & \texttt{1b2a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_045846701} & \texttt{0900\_0\_0} & \texttt{002a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_045951641} & \texttt{000f\_0\_0} & \texttt{1d19\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_045951642} & \texttt{0b30\_0\_0} & \texttt{0e41\_0\_0} & \texttt{11n\_21}\\
\texttt{19nh\_046987074} & \texttt{1319\_0\_0} & \texttt{072f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048857688} & \texttt{040a\_0\_0} & \texttt{013c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048880495} & \texttt{120d\_0\_0} & \texttt{0f30\_0\_0} & \texttt{11n\_116}\\
\texttt{19nh\_050082630} & \texttt{3041\_0\_0} & \texttt{0906\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_050292082} & \texttt{0307\_0\_0} & \texttt{2916\_0\_1} & \texttt{13n\_5090}\\
\texttt{19nh\_051525744} & \texttt{0601\_0\_0} & \texttt{040b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_052180393} & \texttt{0100\_0\_0} & \texttt{0e35\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_052488394} & \texttt{0013\_0\_0} & \texttt{0634\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_052905055} & \texttt{050c\_0\_0} & \texttt{0214\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_053790879} & \texttt{1314\_0\_0} & \texttt{181b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_054122679} & \texttt{040d\_0\_0} & \texttt{1b42\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_060280155} & \texttt{0128\_0\_0} & \texttt{0313\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_062104388} & \texttt{0504\_0\_0} & \texttt{1d45\_0\_-1} & \texttt{10\_155}\\
\texttt{19nh\_062716988} & \texttt{0307\_0\_0} & \texttt{053a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063281989} & \texttt{0100\_0\_0} & \texttt{0906\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063610556} & \texttt{0c12\_0\_0} & \texttt{0b29\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_064203014} & \texttt{0407\_0\_0} & \texttt{102a\_0\_0} & \texttt{13n\_2401}\\
\texttt{19nh\_072104205} & \texttt{0120\_0\_0} & \texttt{2910\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_072846555} & \texttt{100b\_0\_0} & \texttt{481f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_074997332} & \texttt{1a04\_0\_0} & \texttt{0e44\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_085851259} & \texttt{0601\_0\_0} & \texttt{0138\_0\_-1} & \texttt{unknot}\\
\end{longtable}

\subsection{295 geometric genus-one upper bounds (\texorpdfstring{\texttt{19nh\_007281927}}{19nh\_007281927})}\label{sec:recovered-broad-295-further-0442-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 295 upper bounds improve to one. For 218 knots use a native single crossing change or an opposite-sign pair, followed by 3,378 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 77 others use the marked oriented split and merge, followed by 1,144 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 5 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_007281927} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_007281928} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_007281929} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_012694353} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_025092185} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_025905861} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_026014655} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_026231889} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_026231892} & 7(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_026231893} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_026231894} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_026231897} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_026231899} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_029411641} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_029532681} & 0(+), 16(-) & \texttt{13a\_4199}\\
\texttt{19nh\_032686138} & 6(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_033012004} & 4(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_033019556} & 7(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_033019557} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_033454400} & 0(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_033454401} & 11(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_033851730} & 4(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_034656618} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_038520468} & 1(-), 3(+) & \texttt{6\_1}\\
\texttt{19nh\_038856715} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_039866381} & 7(+), 9(-) & \texttt{8\_8}\\
\texttt{19nh\_040020474} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_041516572} & 1(-), 16(+) & \texttt{11a\_35}\\
\texttt{19nh\_041516573} & 6(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_042369312} & 3(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_042383180} & 13(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_042383181} & 10(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_043120290} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_043398681} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_043868303} & 5(+), 6(-) & \texttt{8\_9}\\
\texttt{19nh\_044250252} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_044367220} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_044772579} & 15(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_044810741} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_048564018} & 8(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_049075971} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_049929413} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_050431142} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_051636951} & 5(+) & \texttt{unknot}\\
\texttt{19nh\_052295036} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_052307914} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_052453807} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_053562930} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_054759068} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_054822011} & 9(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_055208872} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_055290861} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_055844730} & 8(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_056229235} & 6(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_056266869} & 1(-), 5(+) & \texttt{9\_27}\\
\texttt{19nh\_056471774} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_056544749} & 4(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_056921609} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_056921610} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_058177163} & 0(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_058264176} & 1(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_058396391} & 10(-) & \texttt{unknot}\\
\texttt{19nh\_058396394} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_058396396} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_058396397} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_058454293} & 3(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_058764501} & 1(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_059610343} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_059753813} & 17(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_059982860} & 3(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_060154456} & 2(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_060411493} & 12(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_060413882} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_060413883} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_061327301} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_062361212} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_062361215} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_062387949} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_062387950} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_063235677} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_063235678} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_063798363} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_063798364} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_064057099} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_064057100} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_064961628} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_064961629} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_065463663} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_065463664} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_066585241} & 10(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_067369825} & 5(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_068984972} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_069496713} & 4(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_069901453} & 4(-), 6(+) & \texttt{6\_1}\\
\texttt{19nh\_069901454} & 6(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_070163015} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_070593417} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_070655306} & 4(+), 18(-) & \texttt{11n\_172}\\
\texttt{19nh\_071347984} & 5(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_071448288} & 3(-), 13(+) & \texttt{8\_20}\\
\texttt{19nh\_071448289} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_071448290} & 4(+), 6(-) & \texttt{11n\_42}\\
\texttt{19nh\_071448293} & 4(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_071967274} & 3(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_073524936} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_075427645} & 12(-), 17(+) & \texttt{8\_8}\\
\texttt{19nh\_075636500} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_076148950} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_076651508} & 0(+), 1(-) & \texttt{11n\_73}\\
\texttt{19nh\_076827502} & 8(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_076827503} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_076995251} & 5(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_077396196} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_077396197} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_078731979} & 2(-), 8(+) & \texttt{13n\_3457}\\
\texttt{19nh\_078951329} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_079423065} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_080971485} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_081244665} & 1(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_081433750} & 3(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_081832479} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_081832480} & 8(-) & \texttt{unknot}\\
\texttt{19nh\_082229443} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_082350557} & 7(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_082752886} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_085235269} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_085235270} & 6(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_086001597} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_086061716} & 4(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_086083487} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_086671014} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_087121911} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_087218640} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_087965592} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_088055407} & 2(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_089360429} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_089363952} & 9(+), 18(-) & \texttt{11n\_73}\\
\texttt{19nh\_089604909} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_089692930} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_091063232} & 3(-), 16(+) & \texttt{13n\_2964}\\
\texttt{19nh\_091950660} & 7(+), 13(-) & \texttt{8\_8}\\
\texttt{19nh\_092625561} & 6(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_092830679} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_092830681} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_092834384} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_092834386} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_092923815} & 0(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_093115075} & 9(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_093256002} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_093665334} & 9(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_094886077} & 4(+), 12(-) & \texttt{8\_9}\\
\texttt{19nh\_094976549} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_096052413} & 6(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_096452642} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_096935027} & 7(+), 16(-) & \texttt{8\_20}\\
\texttt{19nh\_097125037} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_097125039} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_097375051} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_097467867} & 1(-), 10(+) & \texttt{10\_75}\\
\texttt{19nh\_097871909} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_097871910} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_098972162} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_101243790} & 1(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_101243791} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_101347513} & 4(+), 10(-) & \texttt{11n\_42}\\
\texttt{19nh\_101808106} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_102609110} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_102609111} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_103957691} & 5(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_104835126} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_105745379} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_106062869} & 7(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_106202782} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_106202783} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_107076130} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_107104277} & 2(-), 8(+) & \texttt{8\_9}\\
\texttt{19nh\_107223041} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_107223042} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_107333835} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_107706973} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_108965742} & 1(-), 16(+) & \texttt{8\_8}\\
\texttt{19nh\_110859000} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_110949502} & 0(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_111278968} & 0(+), 13(-) & \texttt{8\_9}\\
\texttt{19nh\_111679516} & 7(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_111803770} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_112212738} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_112555785} & 11(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_116161087} & 5(-), 6(+) & \texttt{13n\_4298}\\
\texttt{19nh\_116293269} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_116575029} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_116752934} & 0(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_116934671} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_118957988} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_120324379} & 9(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_120431421} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_121200263} & 10(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_122152276} & 14(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_123527594} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_124208670} & 8(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_124498874} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_124734608} & 2(-), 16(+) & \texttt{10\_153}\\
\texttt{19nh\_126105736} & 3(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_126564409} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_127256479} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_129489067} & 6(+), 17(-) & \texttt{6\_1}\\
\texttt{19nh\_130736216} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_131081083} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_131343274} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_133241846} & 7(-), 14(+) & \texttt{12n\_870}\\
\texttt{19nh\_135467104} & 8(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_137157435} & 7(-), 10(+) & \texttt{11a\_326}\\
\texttt{19nh\_139866739} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_142417647} & 8(+), 11(-) & \texttt{10\_155}\\
\texttt{19nh\_144471220} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_147336164} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_157781200} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_157981446} & 0(+), 16(-) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_022742601} & \texttt{0407\_0\_0} & \texttt{2120\_0\_0} & \texttt{13n\_1194}\\
\texttt{19nh\_027392512} & \texttt{0712\_0\_0} & \texttt{1608\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_035933820} & \texttt{0905\_0\_0} & \texttt{373d\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_044769391} & \texttt{0934\_0\_0} & \texttt{4423\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_044769392} & \texttt{0c0f\_0\_0} & \texttt{1e37\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_044799746} & \texttt{0d0c\_0\_0} & \texttt{3e0b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_048796567} & \texttt{080b\_0\_0} & \texttt{2326\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_048796568} & \texttt{2524\_0\_0} & \texttt{171a\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_050340489} & \texttt{0c0f\_0\_0} & \texttt{2342\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_050470802} & \texttt{2503\_0\_0} & \texttt{1c09\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_050470804} & \texttt{0100\_0\_0} & \texttt{1737\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_050470805} & \texttt{0344\_0\_0} & \texttt{3503\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_055653011} & \texttt{1b1a\_0\_0} & \texttt{2215\_0\_0} & \texttt{12a\_258}\\
\texttt{19nh\_055744300} & \texttt{040a\_0\_0} & \texttt{083a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_058228148} & \texttt{111d\_0\_0} & \texttt{2043\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_058359476} & \texttt{3437\_0\_0} & \texttt{0011\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_058441086} & \texttt{0100\_0\_0} & \texttt{0f45\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_058741601} & \texttt{0b0f\_0\_0} & \texttt{2503\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_059686883} & \texttt{1108\_0\_0} & \texttt{0f27\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063558576} & \texttt{0d0c\_0\_0} & \texttt{1b1a\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_063908733} & \texttt{4140\_0\_0} & \texttt{0c4b\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_065683669} & \texttt{0908\_0\_0} & \texttt{100e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_065779468} & \texttt{0c0f\_0\_0} & \texttt{1d05\_0\_0} & \texttt{13n\_3142}\\
\texttt{19nh\_066165564} & \texttt{080b\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_067765135} & \texttt{040b\_0\_0} & \texttt{0524\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_068334296} & \texttt{0100\_0\_0} & \texttt{064b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_068811080} & \texttt{0003\_0\_0} & \texttt{1017\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_069873613} & \texttt{0100\_0\_0} & \texttt{1a2c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_069873614} & \texttt{0100\_0\_0} & \texttt{0027\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_071456321} & \texttt{070a\_0\_0} & \texttt{0309\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_072712393} & \texttt{0501\_0\_0} & \texttt{2524\_0\_0} & \texttt{11a\_115}\\
\texttt{19nh\_072759387} & \texttt{0144\_0\_0} & \texttt{0501\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_076069120} & \texttt{1105\_0\_0} & \texttt{2433\_0\_0} & \texttt{12n\_268}\\
\texttt{19nh\_076255348} & \texttt{0d25\_0\_0} & \texttt{3707\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078731978} & \texttt{013b\_0\_0} & \texttt{3033\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079794179} & \texttt{0307\_0\_0} & \texttt{1a38\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_080030397} & \texttt{0100\_0\_0} & \texttt{184a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_081816947} & \texttt{080b\_0\_0} & \texttt{1915\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_083023871} & \texttt{3b1d\_0\_0} & \texttt{1b1a\_0\_0} & \texttt{12n\_708}\\
\texttt{19nh\_083087560} & \texttt{360b\_0\_1} & \texttt{3a01\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_083484339} & \texttt{0c12\_0\_0} & \texttt{0839\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_087342332} & \texttt{3f38\_0\_0} & \texttt{091c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_087869827} & \texttt{0324\_0\_0} & \texttt{0d27\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_089041466} & \texttt{0c16\_0\_0} & \texttt{0d42\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_089041467} & \texttt{0504\_0\_0} & \texttt{1135\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_090774982} & \texttt{080b\_0\_0} & \texttt{0502\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_090833006} & \texttt{0229\_0\_0} & \texttt{2a44\_0\_0} & \texttt{13n\_4005}\\
\texttt{19nh\_093946562} & \texttt{0003\_0\_0} & \texttt{451c\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_094094968} & \texttt{022c\_0\_0} & \texttt{0019\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_094411295} & \texttt{1f23\_0\_0} & \texttt{0f2e\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_095520784} & \texttt{0b0f\_0\_0} & \texttt{383b\_0\_0} & \texttt{12n\_782}\\
\texttt{19nh\_096566051} & \texttt{0b0f\_0\_0} & \texttt{2728\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_100478705} & \texttt{000a\_0\_0} & \texttt{3033\_0\_0} & \texttt{13n\_3457}\\
\texttt{19nh\_100478706} & \texttt{0d0a\_0\_0} & \texttt{1637\_0\_0} & \texttt{13n\_3830}\\
\texttt{19nh\_100478707} & \texttt{0d0a\_0\_0} & \texttt{3f27\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100478708} & \texttt{0d0a\_0\_0} & \texttt{0529\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100478710} & \texttt{1d15\_0\_0} & \texttt{3017\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100478711} & \texttt{0d0a\_0\_0} & \texttt{0003\_0\_-1} & \texttt{13n\_3457}\\
\texttt{19nh\_100536211} & \texttt{0307\_0\_0} & \texttt{0e40\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100563890} & \texttt{2503\_0\_0} & \texttt{0c33\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_102506973} & \texttt{1915\_0\_0} & \texttt{0b0e\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_104123901} & \texttt{0b0f\_0\_0} & \texttt{233a\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_105566506} & \texttt{1013\_0\_0} & \texttt{3a47\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_106124848} & \texttt{0407\_0\_0} & \texttt{0e45\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_106388478} & \texttt{1511\_0\_0} & \texttt{3e45\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_106672902} & \texttt{0338\_0\_0} & \texttt{0a1f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_111982944} & \texttt{0c13\_0\_0} & \texttt{1a3c\_0\_0} & \texttt{10\_153}\\
\texttt{19nh\_118074741} & \texttt{0100\_0\_0} & \texttt{351f\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_118846250} & \texttt{0100\_0\_0} & \texttt{211d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_126425921} & \texttt{0407\_0\_0} & \texttt{2520\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_129797669} & \texttt{0347\_0\_0} & \texttt{004a\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_132321648} & \texttt{0003\_0\_0} & \texttt{0238\_0\_0} & \texttt{11n\_39}\\
\texttt{19nh\_137110343} & \texttt{0306\_0\_0} & \texttt{370b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_137110344} & \texttt{1d03\_0\_0} & \texttt{1f43\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_138366553} & \texttt{0407\_0\_0} & \texttt{0c37\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_142236783} & \texttt{0003\_0\_0} & \texttt{1a38\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_147993351} & \texttt{0100\_0\_0} & \texttt{1932\_0\_-1} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 293 geometric genus-one upper bounds}\label{sec:recovered-broad-293-further-0443-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 293 upper bounds improve to one. For 204 knots use a native single crossing change or an opposite-sign pair, followed by 3,084 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 89 others use the marked oriented split and merge, followed by 1,366 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 7 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_029641398} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_029641400} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_034908271} & 7(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_038647802} & 15(+) & \texttt{9\_27}\\
\texttt{19nh\_048006429} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_050918820} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_050918821} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_051899348} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_051899349} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_054252245} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_061079589} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_061890976} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_075998903} & 3(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_077169652} & 5(-), 11(+) & \texttt{11n\_97}\\
\texttt{19nh\_077836863} & 5(-), 15(+) & \texttt{13n\_3473}\\
\texttt{19nh\_080804108} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_082732357} & 3(+), 5(-) & \texttt{11n\_97}\\
\texttt{19nh\_083387839} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_084018876} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_084930958} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_084930960} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_085475528} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_086661239} & 7(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_086988009} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_086988010} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_087424777} & 0(+), 1(-) & \texttt{unknot}\\
\texttt{19nh\_087462494} & 0(-), 3(+) & \texttt{unknot}\\
\texttt{19nh\_087662076} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_088275620} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_088305108} & 6(+), 16(-) & \texttt{11n\_73}\\
\texttt{19nh\_091182033} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_091412925} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_093996428} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_094280023} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_095551409} & 4(+) & \texttt{unknot}\\
\texttt{19nh\_095882874} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_096261420} & 5(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_096339119} & 2(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_096407353} & 4(-), 7(+) & \texttt{12a\_1034}\\
\texttt{19nh\_097264421} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_098082929} & 2(-), 5(+) & \texttt{unknot}\\
\texttt{19nh\_100600156} & 5(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_102747602} & 0(+), 15(-) & \texttt{12n\_23}\\
\texttt{19nh\_103102358} & 4(-), 14(+) & \texttt{9\_46}\\
\texttt{19nh\_103102360} & 2(-), 14(+) & \texttt{9\_46}\\
\texttt{19nh\_103721897} & 1(-), 8(+) & \texttt{11n\_172}\\
\texttt{19nh\_103739710} & 11(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_104467906} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_105898071} & 12(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_106927282} & 2(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_107110179} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_107342308} & 9(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_108770126} & 11(-) & \texttt{13n\_3938}\\
\texttt{19nh\_109489988} & 1(-), 4(+) & \texttt{11a\_316}\\
\texttt{19nh\_109662632} & 0(-), 16(+) & \texttt{13a\_4040}\\
\texttt{19nh\_110490556} & 0(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_110619001} & 3(+), 5(-) & \texttt{8\_8}\\
\texttt{19nh\_110898282} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_111479585} & 11(+), 15(-) & \texttt{13a\_4596}\\
\texttt{19nh\_111599687} & 8(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_111740605} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_111887029} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_112548817} & 10(+), 16(-) & \texttt{11a\_326}\\
\texttt{19nh\_112700185} & 9(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_112700186} & 2(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_113262197} & 5(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_113311415} & 2(-), 7(+) & \texttt{8\_9}\\
\texttt{19nh\_114559223} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_114616203} & 3(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_114616204} & 7(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_114946839} & 1(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_115028011} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_115028013} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_115072699} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_115882587} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_115983653} & 5(+), 17(-) & \texttt{8\_8}\\
\texttt{19nh\_116093300} & 6(-), 12(+) & \texttt{10\_48}\\
\texttt{19nh\_116264224} & 3(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_117081931} & 8(+), 14(-) & \texttt{11a\_165}\\
\texttt{19nh\_117081932} & 3(-), 9(+) & \texttt{11a\_165}\\
\texttt{19nh\_117404096} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_117623308} & 2(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_118009564} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_118018591} & 3(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_118329102} & 2(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_118886790} & 5(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_120055705} & 0(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_120277081} & 1(-), 14(+) & \texttt{10\_153}\\
\texttt{19nh\_120592701} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_120592703} & 1(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_120662637} & 5(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_121408347} & 2(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_121682330} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_121843208} & 14(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_121843209} & 6(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_121866110} & 14(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_121993327} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_123298455} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_124116155} & 1(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_124221523} & 1(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_124461857} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_125472424} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_125512728} & 10(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_125512730} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_127193960} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_127638256} & 3(+), 10(-) & \texttt{9\_27}\\
\texttt{19nh\_127796784} & 1(+), 7(-) & \texttt{11n\_73}\\
\texttt{19nh\_128011507} & 0(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_128295650} & 9(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_128952283} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_129292554} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_130214468} & 4(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_130214471} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_131227254} & 0(-), 11(+) & \texttt{12a\_473}\\
\texttt{19nh\_132106181} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_132959600} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_133195537} & 5(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_133285253} & 0(-), 9(+) & \texttt{8\_20}\\
\texttt{19nh\_133415064} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_134044579} & 4(+), 8(-) & \texttt{8\_9}\\
\texttt{19nh\_134326457} & 0(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_134440419} & 1(-), 8(+) & \texttt{8\_8}\\
\texttt{19nh\_135035069} & 1(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_135199669} & 9(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_135199672} & 11(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_135332289} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_135362505} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_135362508} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_135837562} & 3(-), 9(+) & \texttt{8\_8}\\
\texttt{19nh\_136936230} & 7(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_136936231} & 2(-), 16(+) & \texttt{13n\_2055}\\
\texttt{19nh\_138659798} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_139876365} & 5(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_140177642} & 0(+), 2(-) & \texttt{8\_20}\\
\texttt{19nh\_140266615} & 10(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_140486313} & 5(+), 12(-) & \texttt{10\_153}\\
\texttt{19nh\_140674419} & 3(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_141058776} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_141088728} & 18(+) & \texttt{unknot}\\
\texttt{19nh\_141167955} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_141583161} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_141583162} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_142636750} & 3(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_142636751} & 7(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_142689160} & 3(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_142989456} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_144528322} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_145188942} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_145847998} & 1(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_146222800} & 0(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_146790991} & 3(-), 15(+) & \texttt{8\_20}\\
\texttt{19nh\_146978514} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_147134270} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_149215407} & 2(+), 6(-) & \texttt{8\_8}\\
\texttt{19nh\_150551567} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_150982639} & 1(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_151635721} & 10(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_151897224} & 6(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_152124755} & 0(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_152136021} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_152644233} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_152874064} & 3(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_153240239} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_153261075} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_153997459} & 2(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_154910628} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_155817221} & 3(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_156559983} & 1(-), 12(+) & \texttt{8\_8}\\
\texttt{19nh\_157140077} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_157360516} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_157870611} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_158622348} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_158762353} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_159724858} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_159898475} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_161477539} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_162154298} & 10(+), 12(-) & \texttt{8\_8}\\
\texttt{19nh\_162970981} & 11(-) & \texttt{unknot}\\
\texttt{19nh\_163083427} & 6(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_163280537} & 2(+), 12(-) & \texttt{8\_20}\\
\texttt{19nh\_163280540} & 6(+), 13(-) & \texttt{8\_20}\\
\texttt{19nh\_164176133} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_164334537} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_164542426} & 8(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_164592702} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_165142956} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_166644669} & 16(+) & \texttt{unknot}\\
\texttt{19nh\_167481751} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_167650309} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_167733198} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_171059401} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_171563124} & 3(-), 6(+) & \texttt{8\_9}\\
\texttt{19nh\_171634670} & 2(+) & \texttt{unknot}\\
\texttt{19nh\_172333809} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_175012942} & 8(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_176491298} & 4(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_177576284} & 7(+), 9(-) & \texttt{6\_1}\\
\texttt{19nh\_178816862} & 5(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_178847594} & 8(+), 18(-) & \texttt{12n\_257}\\
\texttt{19nh\_182700927} & 2(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_184922474} & 7(-), 11(+) & \texttt{8\_20}\\
\texttt{19nh\_185861031} & 6(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_186515031} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_186844449} & 5(+), 10(-) & \texttt{6\_1}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_011518399} & \texttt{0407\_0\_0} & \texttt{2406\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_020200918} & \texttt{0407\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_048993226} & \texttt{1a2c\_0\_0} & \texttt{1302\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_056003608} & \texttt{1317\_0\_0} & \texttt{0f49\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056003611} & \texttt{0b2f\_0\_0} & \texttt{0022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056003613} & \texttt{1317\_0\_0} & \texttt{0f43\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056003614} & \texttt{1321\_0\_0} & \texttt{0046\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_063982840} & \texttt{0c0f\_0\_0} & \texttt{170e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_064950930} & \texttt{1b1f\_0\_0} & \texttt{0032\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_064950934} & \texttt{0307\_0\_0} & \texttt{0042\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_064950935} & \texttt{0c12\_0\_0} & \texttt{0d17\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_065709842} & \texttt{1a27\_0\_0} & \texttt{4504\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_065709845} & \texttt{1a27\_0\_0} & \texttt{0110\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_065709847} & \texttt{1514\_0\_0} & \texttt{0110\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_065709849} & \texttt{1514\_0\_0} & \texttt{2d04\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_068520323} & \texttt{0234\_0\_0} & \texttt{3a09\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_068520324} & \texttt{0022\_0\_0} & \texttt{0c3f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_068520325} & \texttt{1b1c\_0\_0} & \texttt{190c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_068520326} & \texttt{203a\_0\_0} & \texttt{0c4b\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_069846307} & \texttt{1321\_0\_0} & \texttt{1042\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_071175352} & \texttt{0100\_0\_0} & \texttt{3443\_0\_1} & \texttt{10\_22}\\
\texttt{19nh\_077990724} & \texttt{040a\_0\_0} & \texttt{1013\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_077990725} & \texttt{0d0c\_0\_0} & \texttt{203a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_082230026} & \texttt{0908\_0\_0} & \texttt{2925\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_087267398} & \texttt{2520\_0\_0} & \texttt{2714\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_090562269} & \texttt{100d\_0\_1} & \texttt{1c47\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_090900551} & \texttt{0908\_0\_0} & \texttt{0343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_090900552} & \texttt{0a45\_0\_0} & \texttt{0805\_0\_1} & \texttt{12a\_447}\\
\texttt{19nh\_098105249} & \texttt{0a0c\_0\_0} & \texttt{1314\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_098776695} & \texttt{0e08\_0\_0} & \texttt{2926\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_100335003} & \texttt{1906\_0\_0} & \texttt{2f45\_0\_0} & \texttt{12n\_782}\\
\texttt{19nh\_103855240} & \texttt{040a\_0\_0} & \texttt{0120\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_105867235} & \texttt{1412\_0\_0} & \texttt{024b\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_105970209} & \texttt{1120\_0\_0} & \texttt{183a\_0\_0} & \texttt{12n\_802}\\
\texttt{19nh\_106209091} & \texttt{0806\_0\_0} & \texttt{3a1f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_111990111} & \texttt{1522\_0\_0} & \texttt{451e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_111990112} & \texttt{0908\_0\_0} & \texttt{1437\_0\_1} & \texttt{11n\_37}\\
\texttt{19nh\_112673591} & \texttt{0b45\_0\_0} & \texttt{1521\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_112823377} & \texttt{262f\_0\_1} & \texttt{0e13\_0\_1} & \texttt{8\_8}\\
\texttt{19nh\_113197398} & \texttt{151d\_0\_0} & \texttt{2147\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_113197399} & \texttt{201e\_0\_0} & \texttt{0f2f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_113197400} & \texttt{342a\_0\_0} & \texttt{083c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_113197401} & \texttt{0501\_0\_0} & \texttt{2143\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_113197403} & \texttt{0b23\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_113197404} & \texttt{1b1a\_0\_0} & \texttt{294a\_0\_-1} & \texttt{13n\_5004}\\
\texttt{19nh\_113197405} & \texttt{0501\_0\_0} & \texttt{2139\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_114406661} & \texttt{0c0f\_0\_0} & \texttt{0120\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_115160134} & \texttt{0100\_0\_0} & \texttt{0332\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_121092554} & \texttt{141b\_0\_0} & \texttt{2949\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_121140705} & \texttt{0806\_0\_0} & \texttt{2342\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_121293060} & \texttt{0901\_0\_0} & \texttt{183b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_121293061} & \texttt{080b\_0\_0} & \texttt{1d49\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_122088646} & \texttt{3f01\_0\_0} & \texttt{2630\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_122429277} & \texttt{0407\_0\_0} & \texttt{171a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_122429278} & \texttt{0401\_0\_0} & \texttt{2508\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_123392418} & \texttt{1147\_0\_0} & \texttt{001a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_123628112} & \texttt{0407\_0\_0} & \texttt{3b0c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_125225792} & \texttt{0f00\_0\_0} & \texttt{0036\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_125752770} & \texttt{3f24\_0\_0} & \texttt{2638\_0\_0} & \texttt{13n\_3847}\\
\texttt{19nh\_125959306} & \texttt{040a\_0\_0} & \texttt{0e15\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_126110743} & \texttt{180e\_0\_0} & \texttt{3a20\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_126110744} & \texttt{080f\_0\_0} & \texttt{1225\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_126982639} & \texttt{0a04\_0\_0} & \texttt{0217\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_128920696} & \texttt{0307\_0\_0} & \texttt{3f16\_0\_-1} & \texttt{10\_137}\\
\texttt{19nh\_130041580} & \texttt{2620\_0\_0} & \texttt{131a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_130130356} & \texttt{0501\_0\_0} & \texttt{3219\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_132848370} & \texttt{0100\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_133289873} & \texttt{0240\_0\_0} & \texttt{1412\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_134058912} & \texttt{0401\_0\_0} & \texttt{2002\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_134316394} & \texttt{1514\_0\_0} & \texttt{1f48\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_135452208} & \texttt{1727\_0\_0} & \texttt{2f02\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_139355537} & \texttt{0c12\_0\_0} & \texttt{3b1c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_139355538} & \texttt{0c0f\_0\_0} & \texttt{3b13\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_139355539} & \texttt{0432\_0\_0} & \texttt{1f30\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_141194474} & \texttt{0a04\_0\_0} & \texttt{013c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_141194476} & \texttt{2909\_0\_0} & \texttt{1d49\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_141194477} & \texttt{0100\_0\_0} & \texttt{1b43\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_146161342} & \texttt{0b0f\_0\_0} & \texttt{1d1c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_147144542} & \texttt{1d19\_0\_0} & \texttt{2c0e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_149215406} & \texttt{0003\_0\_0} & \texttt{3608\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_149460542} & \texttt{0234\_0\_0} & \texttt{0549\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_151000805} & \texttt{0d31\_0\_0} & \texttt{171f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_151671711} & \texttt{2427\_0\_0} & \texttt{0601\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_154055605} & \texttt{1514\_0\_0} & \texttt{1036\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_163280539} & \texttt{1826\_0\_0} & \texttt{0949\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_168715985} & \texttt{0100\_0\_0} & \texttt{0640\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_172288642} & \texttt{061d\_0\_0} & \texttt{2343\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_172990965} & \texttt{100e\_0\_0} & \texttt{3041\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_190581597} & \texttt{0d09\_0\_0} & \texttt{1a30\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 288 geometric genus-one upper bounds}\label{sec:recovered-broad-288-further-0444-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 288 upper bounds improve to one. For 224 knots use a native single crossing change or an opposite-sign pair, followed by 3,395 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 64 others use the marked oriented split and merge, followed by 1,020 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 12 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_035605812} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_035605813} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_035605815} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_035605818} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_035605821} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_035605822} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_037275962} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_037275964} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_037275966} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_037275968} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_037275969} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_037275971} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_040170422} & 0(+), 7(-) & \texttt{12a\_1119}\\
\texttt{19nh\_040170423} & 0(+), 2(-) & \texttt{12a\_1119}\\
\texttt{19nh\_040170424} & 3(-), 18(+) & \texttt{12a\_1119}\\
\texttt{19nh\_043882674} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_045401094} & 0(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_045666270} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_046084761} & 6(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_046707057} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_046721939} & 0(-) & \texttt{8\_9}\\
\texttt{19nh\_051140080} & 9(-), 10(+) & \texttt{8\_8}\\
\texttt{19nh\_052823093} & 9(+), 14(-) & \texttt{12a\_1083}\\
\texttt{19nh\_053067685} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_056478313} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_056478314} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_064039441} & 0(+), 17(-) & \texttt{10\_75}\\
\texttt{19nh\_064382588} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_075858174} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_075858177} & 6(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_084325456} & 1(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_087685036} & 7(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_091200496} & 0(-), 14(+) & \texttt{8\_8}\\
\texttt{19nh\_091267237} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_091267238} & 10(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_092607285} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_092607286} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_093100324} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_099777999} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_106585345} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_111309566} & 4(-) & \texttt{9\_27}\\
\texttt{19nh\_111556899} & 5(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_115405114} & 0(-), 13(+) & \texttt{12a\_464}\\
\texttt{19nh\_116410262} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_117127836} & 7(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_117642716} & 9(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_120872847} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_121562328} & 1(+), 10(-) & \texttt{6\_1}\\
\texttt{19nh\_121711539} & 9(+), 13(-) & \texttt{12n\_145}\\
\texttt{19nh\_124441989} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_125095650} & 1(+), 14(-) & \texttt{12a\_427}\\
\texttt{19nh\_125813593} & 10(-), 15(+) & \texttt{11a\_316}\\
\texttt{19nh\_126442492} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_126557708} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_127660196} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_128027054} & 0(-), 2(+) & \texttt{6\_1}\\
\texttt{19nh\_128246948} & 9(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_128444106} & 5(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_128695068} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_129937656} & 5(-), 18(+) & \texttt{8\_8}\\
\texttt{19nh\_130954607} & 2(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_131791507} & 7(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_132316745} & 5(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_132316746} & 10(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_132377381} & 0(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_132389612} & 2(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_132462398} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_133234992} & 3(-), 15(+) & \texttt{12a\_258}\\
\texttt{19nh\_133304794} & 1(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_133364921} & 0(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_133546162} & 3(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_133565163} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_134192183} & 1(-), 13(+) & \texttt{11a\_164}\\
\texttt{19nh\_134305717} & 12(+) & \texttt{unknot}\\
\texttt{19nh\_134351391} & 2(-), 11(+) & \texttt{6\_1}\\
\texttt{19nh\_134422984} & 5(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_141056359} & 4(+), 14(-) & \texttt{8\_8}\\
\texttt{19nh\_141853169} & 7(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_141853172} & 12(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_142732278} & 7(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_142732281} & 12(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_142978804} & 7(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_142978805} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_142978806} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_142978807} & 6(+), 14(-) & \texttt{6\_1}\\
\texttt{19nh\_143116429} & 14(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_143255169} & 9(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_143893445} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_148448139} & 6(+) & \texttt{unknot}\\
\texttt{19nh\_151754599} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_152315236} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_152917341} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_152917342} & 3(-), 6(+) & \texttt{8\_8}\\
\texttt{19nh\_152939732} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_153344353} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_153366375} & 2(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_155345315} & 0(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_155613640} & 3(+), 16(-) & \texttt{8\_20}\\
\texttt{19nh\_156294754} & 5(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_156323783} & 3(-), 18(+) & \texttt{6\_1}\\
\texttt{19nh\_159385127} & 11(-), 17(+) & \texttt{8\_8}\\
\texttt{19nh\_159463215} & 2(-), 8(+) & \texttt{11n\_4}\\
\texttt{19nh\_160240835} & 7(-), 12(+) & \texttt{6\_1}\\
\texttt{19nh\_160376711} & 6(+), 8(-) & \texttt{6\_1}\\
\texttt{19nh\_160766080} & 12(+), 13(-) & \texttt{12a\_464}\\
\texttt{19nh\_161437682} & 1(-), 4(+) & \texttt{6\_1}\\
\texttt{19nh\_161455028} & 1(-), 11(+) & \texttt{8\_9}\\
\texttt{19nh\_161472512} & 0(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_162810447} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_162810448} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_162892031} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_162892033} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_163064937} & 7(+), 15(-) & \texttt{8\_8}\\
\texttt{19nh\_165238670} & 7(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_165815097} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_166652906} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_166682299} & 0(+), 2(-) & \texttt{unknot}\\
\texttt{19nh\_166958138} & 1(+), 12(-) & \texttt{9\_46}\\
\texttt{19nh\_167081241} & 4(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_167573351} & 10(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_168290792} & 6(-), 16(+) & \texttt{6\_1}\\
\texttt{19nh\_168390733} & 1(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_168830128} & 13(+), 18(-) & \texttt{8\_8}\\
\texttt{19nh\_169236102} & 3(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_169260120} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_169443231} & 5(-), 8(+) & \texttt{11n\_4}\\
\texttt{19nh\_169587921} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_169722395} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_169823114} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_170035639} & 4(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_170508568} & 4(-) & \texttt{unknot}\\
\texttt{19nh\_170724449} & 10(+) & \texttt{unknot}\\
\texttt{19nh\_170724451} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_170724452} & 16(-) & \texttt{unknot}\\
\texttt{19nh\_170912613} & 4(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_170912615} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_171160897} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_171261982} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_171527004} & 9(+), 16(-) & \texttt{11a\_316}\\
\texttt{19nh\_172169003} & 2(-), 8(+) & \texttt{6\_1}\\
\texttt{19nh\_172169004} & 0(-), 12(+) & \texttt{13a\_3628}\\
\texttt{19nh\_173593667} & 0(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_174089037} & 0(+), 16(-) & \texttt{6\_1}\\
\texttt{19nh\_174334115} & 3(-) & \texttt{unknot}\\
\texttt{19nh\_174334116} & 13(-) & \texttt{unknot}\\
\texttt{19nh\_174334118} & 12(-) & \texttt{unknot}\\
\texttt{19nh\_174368046} & 7(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_175517361} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_175517363} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_175554516} & 1(-) & \texttt{unknot}\\
\texttt{19nh\_176093165} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_178245545} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_178394606} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_179110599} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_179740311} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_180800396} & 6(-) & \texttt{unknot}\\
\texttt{19nh\_180880659} & 3(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_181638597} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_181638599} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_181764536} & 14(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_182914810} & 11(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_183236139} & 6(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_183365451} & 5(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_183668284} & 1(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_184369365} & 14(+) & \texttt{unknot}\\
\texttt{19nh\_184371117} & 0(-), 7(+) & \texttt{12a\_606}\\
\texttt{19nh\_184743442} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_185328486} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_185328487} & 1(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_185366064} & 3(+) & \texttt{unknot}\\
\texttt{19nh\_185849609} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_185849610} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_186039912} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_186283291} & 8(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_186478835} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_186484582} & 8(-), 12(+) & \texttt{12n\_257}\\
\texttt{19nh\_186661286} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_186774951} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_186774952} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_186785921} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_187031735} & 1(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_187275489} & 5(+), 16(-) & \texttt{8\_20}\\
\texttt{19nh\_187424712} & 11(+) & \texttt{unknot}\\
\texttt{19nh\_187593238} & 1(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_187866984} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_188966077} & 1(-), 11(+) & \texttt{11n\_73}\\
\texttt{19nh\_189474349} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_189960398} & 4(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_190557146} & 11(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_191187140} & 0(-), 2(+) & \texttt{12n\_430}\\
\texttt{19nh\_191326397} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_191326398} & 1(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_194325233} & 6(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_194398897} & 3(-), 5(+) & \texttt{6\_1}\\
\texttt{19nh\_194398898} & 8(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_194398900} & 2(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_194515927} & 0(+), 6(-) & \texttt{6\_1}\\
\texttt{19nh\_195037724} & 0(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_195055287} & 7(+), 9(-) & \texttt{13n\_351}\\
\texttt{19nh\_195111955} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_195111956} & 8(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_196721489} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_196956499} & 8(+), 16(-) & \texttt{12n\_256}\\
\texttt{19nh\_197040277} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_197218042} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_198622248} & 0(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_198622250} & 0(+), 3(-) & \texttt{unknot}\\
\texttt{19nh\_199587835} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_200340501} & 1(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_202489714} & 1(+), 13(-) & \texttt{6\_1}\\
\texttt{19nh\_203090978} & 3(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_203122319} & 0(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_203723071} & 7(-) & \texttt{unknot}\\
\texttt{19nh\_206476398} & 3(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_206992813} & 5(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_207006009} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_209704720} & 1(+), 8(-) & \texttt{13n\_3725}\\
\texttt{19nh\_211392913} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_213746087} & 6(-), 13(+) & \texttt{6\_1}\\
\texttt{19nh\_215063853} & 1(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_215063854} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_215063855} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_215063856} & 16(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_217228461} & 0(+), 6(-) & \texttt{13n\_3725}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_033377655} & \texttt{0407\_0\_0} & \texttt{0144\_0\_-1} & \texttt{10\_87}\\
\texttt{19nh\_051383974} & \texttt{0110\_0\_-1} & \texttt{2637\_0\_1} & \texttt{6\_1}\\
\texttt{19nh\_064382589} & \texttt{0100\_0\_0} & \texttt{110d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_075063725} & \texttt{2b00\_0\_0} & \texttt{0f2c\_0\_-1} & \texttt{10\_48}\\
\texttt{19nh\_079292979} & \texttt{0c07\_0\_0} & \texttt{312d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079292980} & \texttt{0407\_0\_0} & \texttt{0836\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079292981} & \texttt{0130\_0\_0} & \texttt{0f37\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_079292986} & \texttt{1417\_0\_0} & \texttt{2949\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_082567283} & \texttt{2227\_0\_0} & \texttt{3419\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_091566726} & \texttt{0908\_0\_0} & \texttt{1511\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_097258680} & \texttt{0325\_0\_0} & \texttt{010c\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_101830660} & \texttt{3100\_0\_0} & \texttt{183f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_101830661} & \texttt{2b22\_0\_0} & \texttt{3613\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_101830663} & \texttt{3323\_0\_0} & \texttt{1c3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_102498451} & \texttt{1317\_0\_0} & \texttt{1938\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_104020769} & \texttt{0501\_0\_1} & \texttt{0f10\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_106806187} & \texttt{0003\_0\_0} & \texttt{1737\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_106806188} & \texttt{1802\_0\_0} & \texttt{0a28\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_108332533} & \texttt{0a04\_0\_0} & \texttt{0011\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_110791886} & \texttt{1539\_0\_0} & \texttt{1b46\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_114870837} & \texttt{002e\_0\_0} & \texttt{0042\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_114870838} & \texttt{0908\_0\_0} & \texttt{1446\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_117872849} & \texttt{1918\_0\_0} & \texttt{2a01\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_120548708} & \texttt{070f\_0\_0} & \texttt{0228\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_122405060} & \texttt{0d0c\_0\_0} & \texttt{0805\_0\_1} & \texttt{12a\_447}\\
\texttt{19nh\_122405061} & \texttt{0f10\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{11a\_165}\\
\texttt{19nh\_122918686} & \texttt{0100\_0\_0} & \texttt{3a34\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_123564158} & \texttt{0100\_0\_0} & \texttt{0d4b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_124290034} & \texttt{0c12\_0\_0} & \texttt{3409\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_125651250} & \texttt{0b29\_0\_0} & \texttt{2d05\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_126774454} & \texttt{0100\_0\_0} & \texttt{131e\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_127707673} & \texttt{1d1c\_0\_0} & \texttt{314a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_129387475} & \texttt{0c0f\_0\_0} & \texttt{0022\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_130205138} & \texttt{0504\_0\_0} & \texttt{1036\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_140540512} & \texttt{1512\_0\_-1} & \texttt{0029\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_141056360} & \texttt{0003\_0\_0} & \texttt{0905\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_143893446} & \texttt{1916\_0\_-1} & \texttt{3043\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_144777777} & \texttt{0620\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_150501287} & \texttt{0100\_0\_0} & \texttt{064b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_151471901} & \texttt{0407\_0\_-1} & \texttt{0926\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_152629053} & \texttt{051f\_0\_0} & \texttt{2436\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_153323659} & \texttt{0130\_0\_0} & \texttt{282e\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_153617751} & \texttt{1d00\_0\_0} & \texttt{1201\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_154906406} & \texttt{4544\_0\_-1} & \texttt{1b1c\_0\_-1} & \texttt{10\_140}\\
\texttt{19nh\_155139576} & \texttt{3909\_0\_0} & \texttt{0d34\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_155853041} & \texttt{0100\_0\_0} & \texttt{0a3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_161262516} & \texttt{1405\_0\_1} & \texttt{4522\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_166845124} & \texttt{0302\_0\_0} & \texttt{1a34\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_169791593} & \texttt{2c2f\_0\_0} & \texttt{3207\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_174232632} & \texttt{0407\_0\_0} & \texttt{2a40\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_174300349} & \texttt{0318\_0\_0} & \texttt{3631\_0\_1} & \texttt{8\_9}\\
\texttt{19nh\_176676070} & \texttt{1f07\_0\_0} & \texttt{1c20\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_177274749} & \texttt{0806\_0\_0} & \texttt{0d2d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_177274750} & \texttt{100e\_0\_0} & \texttt{2447\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_178214805} & \texttt{0100\_0\_0} & \texttt{0324\_0\_-1} & \texttt{11n\_39}\\
\texttt{19nh\_179370981} & \texttt{1d3c\_0\_0} & \texttt{272f\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_182805562} & \texttt{0b0f\_0\_0} & \texttt{112e\_0\_-1} & \texttt{6\_1}\\
\texttt{19nh\_183271597} & \texttt{0100\_0\_0} & \texttt{074b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_186437373} & \texttt{0210\_0\_0} & \texttt{1426\_0\_0} & \texttt{6\_1}\\
\texttt{19nh\_187469540} & \texttt{0c3a\_0\_0} & \texttt{2b38\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_192313415} & \texttt{141a\_0\_0} & \texttt{2144\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_201663926} & \texttt{0905\_0\_0} & \texttt{0248\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_215973212} & \texttt{1802\_0\_0} & \texttt{153b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_219181543} & \texttt{0307\_0\_0} & \texttt{3d3c\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{A further 282 geometric genus-one upper bounds}\label{sec:recovered-broad-282-further-0446-upper}
In a fresh Alexander-one, topologically slice, smooth-open sample (all at 19 crossings), 282 upper bounds improve to one. For 221 knots use a native single crossing change or an opposite-sign pair, followed by 3,645 independently replayed literal Reidemeister moves to the listed smoothly slice endpoint. For 61 others use the marked oriented split and merge, followed by 906 independently replayed literal Reidemeister moves to the listed endpoint. The crossing-change tubes or connected two-saddle cobordisms, capped by the known slice endpoint, give $g_4^{\rm sm}\le1$. The other 18 selected knots did not yield a certified upper bound in these bounded native searches. These are upper bounds only; no ordinary smooth sliceness or nonsliceness is concluded by these paths.\par
\begin{longtable}{lll}
Knot & Signed crossings (zero-based) & Slice endpoint\\\hline\endhead
\texttt{19nh\_000003713} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_001392350} & 8(+) & \texttt{unknot}\\
\texttt{19nh\_009159756} & 0(-), 12(+) & \texttt{11a\_28}\\
\texttt{19nh\_009791947} & 9(+), 16(-) & \texttt{8\_9}\\
\texttt{19nh\_010387225} & 0(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_011518396} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_011518397} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_011518398} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_011662937} & 5(-) & \texttt{unknot}\\
\texttt{19nh\_013064537} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_018982092} & 2(+), 12(-) & \texttt{10\_48}\\
\texttt{19nh\_019655114} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_019882634} & 4(-), 12(+) & \texttt{8\_9}\\
\texttt{19nh\_019906615} & 3(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_020200915} & 1(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_020200916} & 0(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_020200919} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_030660720} & 5(+), 17(-) & \texttt{13a\_3518}\\
\texttt{19nh\_036098952} & 5(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_045401093} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_047293219} & 17(+) & \texttt{unknot}\\
\texttt{19nh\_052577278} & 2(+), 12(-) & \texttt{6\_1}\\
\texttt{19nh\_052696801} & 2(-), 6(+) & \texttt{8\_9}\\
\texttt{19nh\_052696803} & 6(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_052696806} & 2(-), 6(+) & \texttt{8\_9}\\
\texttt{19nh\_055066835} & 0(+), 2(-) & \texttt{8\_9}\\
\texttt{19nh\_058002277} & 1(-), 3(+) & \texttt{13n\_756}\\
\texttt{19nh\_066679164} & 0(+) & \texttt{unknot}\\
\texttt{19nh\_066679167} & 17(-) & \texttt{unknot}\\
\texttt{19nh\_068639436} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_068639437} & 3(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_068639440} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_068639443} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_068639444} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_068639446} & 2(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_071087097} & 0(-), 16(+) & \texttt{8\_9}\\
\texttt{19nh\_072330109} & 0(+), 16(-) & \texttt{10\_48}\\
\texttt{19nh\_075858175} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_075858176} & 12(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_081101413} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_081101417} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_081101418} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_081101419} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_081101420} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_081101423} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_081207715} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_081207716} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_081207717} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_081207718} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_081207719} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_081207720} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_081207724} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_081207727} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_081207728} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_081207734} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_081207736} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_081207737} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_084184524} & 5(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_084184527} & 12(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_084184529} & 4(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_085359218} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_085359219} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_085359222} & 2(+), 11(-) & \texttt{unknot}\\
\texttt{19nh\_085359223} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_085359225} & 2(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_085359226} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_086081101} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_086081102} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_086081107} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_086081109} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_086081111} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_086081112} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_086081113} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_086081114} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_086081115} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_086081116} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_086081117} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_086081120} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_088850903} & 0(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_089264531} & 3(+) & \texttt{9\_27}\\
\texttt{19nh\_089264532} & 10(-) & \texttt{9\_27}\\
\texttt{19nh\_089264533} & 5(-) & \texttt{9\_27}\\
\texttt{19nh\_089264536} & 3(+) & \texttt{9\_27}\\
\texttt{19nh\_089264538} & 14(+) & \texttt{9\_27}\\
\texttt{19nh\_089264540} & 11(+) & \texttt{9\_27}\\
\texttt{19nh\_093403226} & 2(-), 7(+) & \texttt{6\_1}\\
\texttt{19nh\_093423225} & 0(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_093653749} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_108691178} & 0(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_109992491} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_109992492} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_109992493} & 1(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_109992495} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_109992500} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_109992503} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_109992504} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_109992505} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_109992508} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_109992510} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_109992512} & 3(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_109992513} & 3(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_110459438} & 0(-), 2(+) & \texttt{12a\_819}\\
\texttt{19nh\_118276001} & 9(+) & \texttt{unknot}\\
\texttt{19nh\_119473098} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_119473099} & 0(+), 4(-) & \texttt{unknot}\\
\texttt{19nh\_119473102} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_119473103} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_119473104} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_119473105} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_119473106} & 2(-), 17(+) & \texttt{unknot}\\
\texttt{19nh\_119473111} & 0(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_119473112} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_119473117} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_119473118} & 0(-), 4(+) & \texttt{unknot}\\
\texttt{19nh\_119473121} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_122367194} & 3(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_122610687} & 5(+), 11(-) & \texttt{6\_1}\\
\texttt{19nh\_128061002} & 0(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_129972495} & 7(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_131331826} & 2(-), 10(+) & \texttt{11a\_28}\\
\texttt{19nh\_131723805} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_144731359} & 2(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_146535883} & 9(-) & \texttt{unknot}\\
\texttt{19nh\_149150044} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_152346630} & 4(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_153473870} & 2(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_155596301} & 1(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_155596305} & 1(+), 8(-) & \texttt{unknot}\\
\texttt{19nh\_155596306} & 2(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_155596307} & 1(+), 6(-) & \texttt{unknot}\\
\texttt{19nh\_155596309} & 2(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_155596311} & 2(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_159407340} & 2(-), 4(+) & \texttt{13n\_1752}\\
\texttt{19nh\_159582778} & 0(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_159843310} & 7(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_159843311} & 5(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_159843312} & 3(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_162478011} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_162478012} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_162478013} & 7(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_162478014} & 3(-), 6(+) & \texttt{unknot}\\
\texttt{19nh\_162478016} & 6(+), 15(-) & \texttt{unknot}\\
\texttt{19nh\_162478017} & 4(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_162478018} & 3(+), 7(-) & \texttt{unknot}\\
\texttt{19nh\_162478019} & 6(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_162478024} & 6(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_162478026} & 4(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_162478030} & 6(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_162478031} & 7(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_166360227} & 5(-), 17(+) & \texttt{8\_9}\\
\texttt{19nh\_176445159} & 3(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_177700786} & 12(+), 18(-) & \texttt{12n\_24}\\
\texttt{19nh\_178116375} & 12(+), 17(-) & \texttt{unknot}\\
\texttt{19nh\_178425680} & 6(+), 17(-) & \texttt{13n\_4566}\\
\texttt{19nh\_178643373} & 7(+) & \texttt{unknot}\\
\texttt{19nh\_179731341} & 2(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_187750005} & 0(-), 18(+) & \texttt{unknot}\\
\texttt{19nh\_192665195} & 5(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_195201699} & 0(-) & \texttt{unknot}\\
\texttt{19nh\_196703761} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_196703768} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_196703769} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_196703776} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_203510539} & 3(-), 8(+) & \texttt{13n\_3272}\\
\texttt{19nh\_206995349} & 4(-), 15(+) & \texttt{unknot}\\
\texttt{19nh\_206995350} & 3(+), 10(-) & \texttt{13n\_3938}\\
\texttt{19nh\_206995351} & 5(+), 16(-) & \texttt{unknot}\\
\texttt{19nh\_206995352} & 0(-), 8(+) & \texttt{13n\_3938}\\
\texttt{19nh\_206995353} & 7(-), 9(+) & \texttt{unknot}\\
\texttt{19nh\_206995358} & 0(-), 7(+) & \texttt{13n\_3934}\\
\texttt{19nh\_206995359} & 0(-), 7(+) & \texttt{13n\_3934}\\
\texttt{19nh\_206995362} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_209480262} & 10(-), 15(+) & \texttt{10\_87}\\
\texttt{19nh\_214014454} & 5(+) & \texttt{8\_9}\\
\texttt{19nh\_221555905} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_221555906} & 8(+), 15(-) & \texttt{6\_1}\\
\texttt{19nh\_222326222} & 0(+), 9(-) & \texttt{unknot}\\
\texttt{19nh\_222993384} & 2(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_223112429} & 2(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_223112430} & 0(-), 9(+) & \texttt{6\_1}\\
\texttt{19nh\_225766744} & 0(-), 11(+) & \texttt{unknot}\\
\texttt{19nh\_227160614} & 2(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_227160615} & 13(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_227160616} & 1(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_227160620} & 9(+), 12(-) & \texttt{unknot}\\
\texttt{19nh\_229063396} & 9(-), 14(+) & \texttt{unknot}\\
\texttt{19nh\_230734201} & 8(+), 18(-) & \texttt{6\_1}\\
\texttt{19nh\_230734202} & 13(-), 15(+) & \texttt{6\_1}\\
\texttt{19nh\_234310962} & 1(-), 6(+) & \texttt{12a\_990}\\
\texttt{19nh\_235558521} & 5(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_237938051} & 15(+) & \texttt{unknot}\\
\texttt{19nh\_242044125} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_242111521} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_242111525} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_242111526} & 4(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_242111527} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_242340873} & 17(+), 18(-) & \texttt{unknot}\\
\texttt{19nh\_242492605} & 1(-), 14(+) & \texttt{6\_1}\\
\texttt{19nh\_242907779} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_242907781} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_242907782} & 1(-), 12(+) & \texttt{unknot}\\
\texttt{19nh\_243517076} & 0(-), 2(+) & \texttt{11a\_326}\\
\texttt{19nh\_243517078} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_243517079} & 2(+), 4(-) & \texttt{11a\_326}\\
\texttt{19nh\_244418301} & 1(-), 10(+) & \texttt{unknot}\\
\texttt{19nh\_244418302} & 0(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_245521684} & 4(-), 7(+) & \texttt{unknot}\\
\texttt{19nh\_245521685} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_245521686} & 5(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_245521687} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_246159332} & 2(+), 5(-) & \texttt{unknot}\\
\texttt{19nh\_248365351} & 1(+), 10(-) & \texttt{unknot}\\
\texttt{19nh\_248894144} & 1(-), 13(+) & \texttt{unknot}\\
\texttt{19nh\_248894145} & 4(+), 7(-) & \texttt{6\_1}\\
\texttt{19nh\_248894146} & 1(-), 16(+) & \texttt{unknot}\\
\texttt{19nh\_248989713} & 1(-), 8(+) & \texttt{unknot}\\
\texttt{19nh\_249030687} & 2(+), 14(-) & \texttt{unknot}\\
\texttt{19nh\_249394517} & 2(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_249394519} & 1(-), 10(+) & \texttt{9\_27}\\
\texttt{19nh\_249394520} & 1(+), 13(-) & \texttt{unknot}\\
\texttt{19nh\_251407528} & 0(-) & \texttt{unknot}\\
\end{longtable}
\begin{longtable}{llll}
Knot & Split band & Merge band & Slice endpoint\\\hline\endhead
\texttt{19nh\_000405800} & \texttt{0345\_0\_0} & \texttt{383f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_000935145} & \texttt{0407\_0\_0} & \texttt{1c06\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_001628646} & \texttt{0211\_0\_0} & \texttt{181f\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_001752012} & \texttt{1411\_0\_0} & \texttt{2812\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_009437021} & \texttt{0501\_0\_0} & \texttt{2139\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_014663023} & \texttt{0003\_0\_0} & \texttt{233e\_0\_-1} & \texttt{8\_20}\\
\texttt{19nh\_021718200} & \texttt{0307\_0\_0} & \texttt{2e1c\_0\_0} & \texttt{8\_9}\\
\texttt{19nh\_023763445} & \texttt{0601\_0\_1} & \texttt{211d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_030371379} & \texttt{2138\_0\_0} & \texttt{0e05\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_038749307} & \texttt{2524\_0\_0} & \texttt{1e45\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_040172436} & \texttt{0908\_0\_0} & \texttt{003e\_0\_0} & \texttt{10\_48}\\
\texttt{19nh\_040290403} & \texttt{0407\_0\_0} & \texttt{1915\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_041948369} & \texttt{2227\_0\_0} & \texttt{3419\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_042131693} & \texttt{0b14\_0\_0} & \texttt{2e05\_0\_1} & \texttt{10\_153}\\
\texttt{19nh\_043337840} & \texttt{0920\_0\_0} & \texttt{0845\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_054139871} & \texttt{0100\_0\_0} & \texttt{0519\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_056003607} & \texttt{2314\_0\_1} & \texttt{293e\_0\_-1} & \texttt{13n\_3830}\\
\texttt{19nh\_056003612} & \texttt{0e01\_0\_1} & \texttt{4607\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_064950931} & \texttt{2819\_0\_0} & \texttt{204a\_0\_0} & \texttt{12a\_1283}\\
\texttt{19nh\_064950932} & \texttt{1827\_0\_0} & \texttt{2c4a\_0\_0} & \texttt{12a\_1011}\\
\texttt{19nh\_068937212} & \texttt{0b12\_0\_0} & \texttt{040b\_0\_1} & \texttt{12n\_24}\\
\texttt{19nh\_070460419} & \texttt{0100\_0\_0} & \texttt{0e48\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_078238441} & \texttt{0003\_0\_0} & \texttt{4318\_0\_-1} & \texttt{13n\_3847}\\
\texttt{19nh\_078930753} & \texttt{1a0d\_0\_0} & \texttt{0d1c\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_079292982} & \texttt{2011\_0\_0} & \texttt{1224\_0\_0} & \texttt{13a\_3314}\\
\texttt{19nh\_090052473} & \texttt{1027\_0\_0} & \texttt{0d0a\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_092206718} & \texttt{0333\_0\_0} & \texttt{251c\_0\_-1} & \texttt{12n\_440}\\
\texttt{19nh\_096432092} & \texttt{0b27\_0\_0} & \texttt{0e13\_0\_0} & \texttt{10\_155}\\
\texttt{19nh\_101128585} & \texttt{2925\_0\_1} & \texttt{4c37\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_102498450} & \texttt{3130\_0\_0} & \texttt{1e3b\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_102747604} & \texttt{3519\_0\_0} & \texttt{0a06\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_108235886} & \texttt{1110\_0\_0} & \texttt{172b\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_121953035} & \texttt{1d1c\_0\_0} & \texttt{0906\_0\_-1} & \texttt{8\_9}\\
\texttt{19nh\_125730406} & \texttt{1500\_0\_0} & \texttt{1b43\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_125730407} & \texttt{1511\_0\_0} & \texttt{1d1c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_135162960} & \texttt{0100\_0\_0} & \texttt{072d\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_138956361} & \texttt{4535\_0\_0} & \texttt{1c19\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_153305469} & \texttt{1605\_0\_0} & \texttt{1d29\_0\_0} & \texttt{8\_8}\\
\texttt{19nh\_153944220} & \texttt{0100\_0\_0} & \texttt{2620\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_163839914} & \texttt{0100\_0\_0} & \texttt{2435\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_163839915} & \texttt{0330\_0\_0} & \texttt{1c41\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_163839916} & \texttt{0330\_0\_0} & \texttt{243d\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_166171068} & \texttt{0407\_0\_0} & \texttt{273e\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_166845126} & \texttt{3500\_0\_0} & \texttt{0a01\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_166845127} & \texttt{3c2f\_0\_1} & \texttt{383b\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_177274746} & \texttt{282f\_0\_1} & \texttt{1f4d\_0\_0} & \texttt{8\_20}\\
\texttt{19nh\_177274751} & \texttt{1514\_0\_0} & \texttt{0239\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_177274752} & \texttt{1514\_0\_0} & \texttt{3e39\_0\_1} & \texttt{unknot}\\
\texttt{19nh\_177274753} & \texttt{3f22\_0\_0} & \texttt{3e15\_0\_1} & \texttt{8\_20}\\
\texttt{19nh\_181731758} & \texttt{0100\_0\_0} & \texttt{2620\_0\_0} & \texttt{11n\_73}\\
\texttt{19nh\_195055288} & \texttt{0905\_0\_0} & \texttt{171f\_0\_0} & \texttt{11a\_164}\\
\texttt{19nh\_209370078} & \texttt{0908\_0\_0} & \texttt{1b1f\_0\_0} & \texttt{13n\_3830}\\
\texttt{19nh\_211614079} & \texttt{1b1f\_0\_0} & \texttt{3530\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_213236301} & \texttt{4712\_0\_0} & \texttt{371a\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_213236304} & \texttt{0306\_0\_0} & \texttt{2730\_0\_-1} & \texttt{unknot}\\
\texttt{19nh\_221123931} & \texttt{0100\_0\_0} & \texttt{3a34\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_223217047} & \texttt{1327\_0\_0} & \texttt{0d3e\_0\_-1} & \texttt{8\_8}\\
\texttt{19nh\_223523023} & \texttt{1402\_0\_0} & \texttt{0a3c\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_223523024} & \texttt{1d35\_0\_0} & \texttt{0846\_0\_0} & \texttt{unknot}\\
\texttt{19nh\_223523026} & \texttt{0b17\_0\_0} & \texttt{1228\_0\_0} & \texttt{13n\_887}\\
\texttt{19nh\_223523028} & \texttt{2002\_0\_0} & \texttt{2519\_0\_0} & \texttt{unknot}\\
\end{longtable}

\subsection{19-crossing upper bounds after native failures (\texorpdfstring{\texttt{19nh\_015233043}}{19nh\_015233043})}\label{sec:recovered-19-residual-redraw-uppers-0441}
For 35 further Alexander-polynomial-one knots, marked Reidemeister redraws and new signed-crossing or two-saddle searches give actual genus-one cobordisms to the indicated smoothly slice endpoints. The geometric moves, endpoint and actual markings are independently replayed. They imply $g_4^{\rm sm}\le1$ only. Earlier native tests failed; 12 completed extended attempts did not yield a certificate. The bounded failures are not obstructions. See \path{DG_20261226_35_Residual19_Redraw_Upper_One_0441_Replay.zip}\hyperlink{dg-replay-A1096}{\textsuperscript{\scriptsize\sffamily A1096}}.
\begin{longtable}{lllr} Knot & Crossing changes or bands & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_015233043} & \texttt{2520\_0\_0} / \texttt{224307\_0\_1} & \texttt{8\_8} & 19\\
\texttt{19nh\_018508137} & 5(+), 7(-) & \texttt{8\_20} & 13\\
\texttt{19nh\_018508138} & 0(+), 13(-) & \texttt{8\_20} & 15\\
\texttt{19nh\_033377654} & \texttt{383b\_0\_0} / \texttt{19502c\_1\_-1} & \texttt{12a\_631} & 19\\
\texttt{19nh\_033377658} & \texttt{071b\_0\_0} / \texttt{3a0201\_0\_0} & \texttt{unknot} & 27\\
\texttt{19nh\_037130295} & \texttt{1511\_0\_0} / \texttt{3e3532\_0\_-1} & \texttt{13a\_66} & 18\\
\texttt{19nh\_038271255} & \texttt{1918\_0\_0} / \texttt{380f2b\_0\_1} & \texttt{unknot} & 24\\
\texttt{19nh\_047078153} & \texttt{1511\_0\_0} / \texttt{442b1a\_0\_0} & \texttt{unknot} & 25\\
\texttt{19nh\_047147104} & 3(-), 10(+) & \texttt{9\_46} & 15\\
\texttt{19nh\_047268131} & 12(+), 18(-) & \texttt{8\_8} & 21\\
\texttt{19nh\_047268134} & 7(-), 15(+) & \texttt{8\_20} & 12\\
\texttt{19nh\_047268137} & 10(-), 15(+) & \texttt{8\_8} & 13\\
\texttt{19nh\_047268138} & 12(-), 14(+) & \texttt{8\_8} & 20\\
\texttt{19nh\_051550636} & \texttt{0a09\_0\_0} / \texttt{09413e\_0\_-2} & \texttt{8\_20} & 25\\
\texttt{19nh\_056003609} & \texttt{192f\_0\_0} / \texttt{0d0302\_1\_-1} & \texttt{12a\_1225} & 15\\
\texttt{19nh\_064950928} & \texttt{0c12\_0\_0} / \texttt{162120\_1\_0} & \texttt{unknot} & 19\\
\texttt{19nh\_064950929} & 11(+), 18(-) & \texttt{8\_8} & 15\\
\texttt{19nh\_064950933} & \texttt{171b\_0\_0} / \texttt{0d0a06\_1\_1} & \texttt{12a\_1011} & 13\\
\texttt{19nh\_073767793} & \texttt{0b3b\_0\_0} / \texttt{0f2f30\_0\_-1} & \texttt{unknot} & 20\\
\texttt{19nh\_073767794} & \texttt{263d\_0\_0} / \texttt{0108\_0\_-1} & \texttt{8\_8} & 22\\
\texttt{19nh\_078039124} & \texttt{1b09\_0\_0} / \texttt{3d46\_0\_-1} & \texttt{unknot} & 25\\
\texttt{19nh\_079405944} & \texttt{0017\_0\_0} / \texttt{31490e\_0\_-1} & \texttt{unknot} & 22\\
\texttt{19nh\_082130534} & \texttt{0003\_0\_0} / \texttt{2e3b4b\_0\_1} & \texttt{unknot} & 20\\
\texttt{19nh\_085579252} & \texttt{1110\_0\_0} / \texttt{172b2a\_1\_-1} & \texttt{unknot} & 25\\
\texttt{19nh\_101830664} & \texttt{1f29\_0\_0} / \texttt{001916\_0\_0} & \texttt{unknot} & 19\\
\texttt{19nh\_112673592} & \texttt{0443\_0\_0} / \texttt{231024\_1\_-1} & \texttt{unknot} & 24\\
\texttt{19nh\_113197402} & \texttt{0501\_0\_0} / \texttt{0d0c36\_0\_-1} & \texttt{10\_22} & 11\\
\texttt{19nh\_114747689} & \texttt{0908\_0\_0} / \texttt{174346\_1\_-1} & \texttt{unknot} & 26\\
\texttt{19nh\_135440971} & 13(+), 14(-) & \texttt{9\_46} & 12\\
\texttt{19nh\_135440972} & 17(-), 18(+) & \texttt{9\_46} & 12\\
\texttt{19nh\_143078073} & \texttt{1604\_0\_0} / \texttt{23272a\_0\_-1} & \texttt{unknot} & 21\\
\texttt{19nh\_146312953} & \texttt{282b\_0\_0} / \texttt{390719\_1\_0} & \texttt{8\_8} & 23\\
\texttt{19nh\_154259968} & \texttt{201e\_0\_0} / \texttt{0e0d1c\_1\_0} & \texttt{6\_1} & 20\\
\texttt{19nh\_190400504} & \texttt{1b1a\_0\_0} / \texttt{2e4915\_0\_1} & \texttt{9\_46} & 12\\
\texttt{19nh\_232366212} & \texttt{1d0d\_0\_0} / \texttt{3e3530\_0\_0} & \texttt{unknot} & 25\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh04902185-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh04902185-exact-odd-beta} The knot \texttt{18nh\_04902185} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 2; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 2 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 9] of signs [1, -1] lead to 11n\_73, with 5 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh04902185_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0759}{\textsuperscript{\scriptsize\sffamily A0759}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02338074-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02338074-exact-odd-beta} The knot \texttt{18nh\_02338074} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 3; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 3 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 4] of signs [1, -1] lead to unknot, with 19 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02338074_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0739}{\textsuperscript{\scriptsize\sffamily A0739}}.\end{proof}

\phantomsection\label{sec:recovered-18nh03597242-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh03597242-exact-odd-pair} The knot \texttt{18nh\_03597242} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 19 and 5; the odd integral Bockstein alone leaves kernels of dimensions 8 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [5, 7] of signs [-1, 1] lead to 6\_1, with 15 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03597242_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0753}{\textsuperscript{\scriptsize\sffamily A0753}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02194153-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02194153-exact-odd-beta} The knot \texttt{18nh\_02194153} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed actual oriented split 0204\_0\_0 and merge 2120\_0\_0 lead to 8\_20, with 10 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02194153_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0736}{\textsuperscript{\scriptsize\sffamily A0736}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02046398-exact-odd-pair}
\begin{proposition}\label{prop:recovered-18nh02046398-exact-odd-pair} The knot \texttt{18nh\_02046398} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 15 and 6; the odd integral Bockstein alone leaves kernels of dimensions 7 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [2, 13] of signs [-1, 1] lead to unknot, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02046398_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A0732}{\textsuperscript{\scriptsize\sffamily A0732}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02240811-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02240811-exact-odd-beta} The knot \texttt{18nh\_02240811} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 15] of signs [1, -1] lead to unknot, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02240811_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0737}{\textsuperscript{\scriptsize\sffamily A0737}}.\end{proof}

\phantomsection\label{sec:recovered-19nh002208331-exact-odd-beta}
\begin{proposition}\label{prop:recovered-19nh002208331-exact-odd-beta} The knot \texttt{19nh\_002208331} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 4 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 18] of signs [1, -1] lead to 8\_8, with 13 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_19nh002208331_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0798}{\textsuperscript{\scriptsize\sffamily A0798}}.\end{proof}

\subsection{19-crossing upper bounds after native failures (\texorpdfstring{\texttt{19nh\_079292984}}{19nh\_079292984})}\label{sec:recovered-19-residual-redraw-uppers-0450}
For 16 further Alexander-polynomial-one knots, marked Reidemeister redraws and new signed-crossing or two-saddle searches give actual genus-one cobordisms to the indicated smoothly slice endpoints. The geometric moves, endpoint and actual markings are independently replayed. They imply $g_4^{\rm sm}\le1$ only. Earlier native tests failed; 19 completed extended attempts did not yield a certificate. The bounded failures are not obstructions. See \path{DG_20261226_16_Residual19_Redraw_Upper_One_0450_Replay.zip}\hyperlink{dg-replay-A1034}{\textsuperscript{\scriptsize\sffamily A1034}}.
\begin{longtable}{lllr} Knot & Crossing changes or bands & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_079292984} & \texttt{1406\_0\_0} / \texttt{21030c\_0\_0} & \texttt{11a\_115} & 12\\
\texttt{19nh\_102747603} & 17(+), 18(-) & \texttt{8\_8} & 12\\
\texttt{19nh\_132321649} & \texttt{1918\_0\_0} / \texttt{242744\_1\_1} & \texttt{13a\_1964} & 15\\
\texttt{19nh\_135786163} & \texttt{0a04\_0\_0} / \texttt{3c1f20\_0\_-1} & \texttt{10\_48} & 17\\
\texttt{19nh\_151471899} & \texttt{1d0a\_0\_0} / \texttt{480e09\_1\_1} & \texttt{13n\_2275} & 9\\
\texttt{19nh\_182169818} & 3(+), 14(-) & \texttt{8\_9} & 14\\
\texttt{19nh\_187990814} & \texttt{1514\_0\_0} / \texttt{223744\_0\_0} & \texttt{8\_20} & 19\\
\texttt{19nh\_187990815} & \texttt{0407\_0\_0} / \texttt{1d1629\_0\_0} & \texttt{6\_1} & 18\\
\texttt{19nh\_193104659} & \texttt{3d24\_0\_0} / \texttt{3e0e05\_1\_0} & \texttt{unknot} & 23\\
\texttt{19nh\_193104662} & \texttt{3118\_0\_0} / \texttt{320e05\_1\_0} & \texttt{unknot} & 23\\
\texttt{19nh\_196574756} & \texttt{2327\_0\_0} / \texttt{064f53\_0\_1} & \texttt{13n\_469} & 26\\
\texttt{19nh\_206606469} & 5(-), 19(+) & \texttt{11n\_42} & 17\\
\texttt{19nh\_209997243} & \texttt{0c0f\_0\_0} / \texttt{080b43\_1\_1} & \texttt{8\_8} & 15\\
\texttt{19nh\_214698461} & \texttt{4321\_0\_0} / \texttt{3e3935\_0\_0} & \texttt{unknot} & 25\\
\texttt{19nh\_214698464} & \texttt{2b35\_0\_0} / \texttt{32171b\_0\_1} & \texttt{8\_20} & 19\\
\texttt{19nh\_227797184} & \texttt{0100\_0\_0} / \texttt{481312\_1\_0} & \texttt{8\_20} & 18\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh05105854-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh05105854-exact-odd-beta} The knot \texttt{18nh\_05105854} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 1; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 1 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [7, 16] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh05105854_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0760}{\textsuperscript{\scriptsize\sffamily A0760}}.\end{proof}

\phantomsection\label{sec:recovered-18nh02240812-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh02240812-exact-odd-beta} The knot \texttt{18nh\_02240812} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [0, 13] of signs [1, -1] lead to unknot, with 16 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh02240812_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0738}{\textsuperscript{\scriptsize\sffamily A0738}}.\end{proof}

\subsection{Genus-two upper bounds for the remaining native search failures}\label{sec:recovered-19-residual-upper-two-0457}
For 20 further nineteen-crossing Alexander-polynomial-one knots, the listed native signed crossing-change sequences have at most two positive and two negative crossing changes. Oppositely signed double points can be paired by tubes; remaining double points are resolved individually. The actual endpoint is smoothly slice, and every terminal diagram path is independently replayed. Therefore $g_4^{\rm sm}\le2$ without any ordinary sliceness or exact positive-genus conclusion. The prior genus-one search did not give a certificate. See \path{DG_20261226_20_Residual19_Upper_Two_0457_Replay.zip}\hyperlink{dg-replay-A1054}{\textsuperscript{\scriptsize\sffamily A1054}}.
\begin{longtable}{lllr} Knot & Signed crossings (zero-based) & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_076503981} & 1(+), 7(-), 8(-) & \texttt{unknot} & 15\\
\texttt{19nh\_114747690} & 1(+), 11(-), 15(+) & \texttt{6\_1} & 10\\
\texttt{19nh\_168075249} & 5(+), 8(-), 18(+) & \texttt{unknot} & 15\\
\texttt{19nh\_225766743} & 0(-), 2(+), 10(+) & \texttt{unknot} & 24\\
\texttt{19nh\_222993383} & 0(-), 4(-), 16(+) & \texttt{8\_9} & 12\\
\texttt{19nh\_209997246} & 0(-), 2(-), 8(+) & \texttt{unknot} & 17\\
\texttt{19nh\_128138356} & 0(-), 7(-), 17(+) & \texttt{6\_1} & 16\\
\texttt{19nh\_201663925} & 2(+), 3(-), 7(+) & \texttt{unknot} & 21\\
\texttt{19nh\_185889381} & 1(-), 7(+), 12(-) & \texttt{6\_1} & 15\\
\texttt{19nh\_185889382} & 1(-), 9(+), 16(+) & \texttt{unknot} & 18\\
\texttt{19nh\_035446316} & 8(+), 13(-), 17(-) & \texttt{8\_9} & 14\\
\texttt{19nh\_122088645} & 0(+), 3(-), 18(-) & \texttt{unknot} & 15\\
\texttt{19nh\_056003610} & 3(-), 5(+), 17(-) & \texttt{unknot} & 15\\
\texttt{19nh\_079292985} & 1(-), 9(+), 12(-) & \texttt{unknot} & 15\\
\texttt{19nh\_051550634} & 3(+), 8(+), 11(-) & \texttt{unknot} & 17\\
\texttt{19nh\_051550635} & 3(+), 8(+), 16(-) & \texttt{unknot} & 17\\
\texttt{19nh\_079292983} & 3(+), 5(+), 13(-) & \texttt{unknot} & 15\\
\texttt{19nh\_076503982} & 0(+), 5(-), 6(-) & \texttt{8\_8} & 9\\
\texttt{19nh\_062681246} & 0(-), 15(+), 18(+) & \texttt{unknot} & 24\\
\texttt{19nh\_178806766} & 2(+), 3(+), 16(-) & \texttt{6\_1} & 12\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh03331998-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh03331998-exact-odd-beta} The knot \texttt{18nh\_03331998} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 6; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 6 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [4, 6] of signs [-1, 1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03331998_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0750}{\textsuperscript{\scriptsize\sffamily A0750}}.\end{proof}

\subsection{19-crossing upper bounds after native failures (\texorpdfstring{\texttt{19nh\_051550634}}{19nh\_051550634})}\label{sec:recovered-19-residual-extended-uppers-0458}
For 1 further Alexander-polynomial-one knots, marked Reidemeister redraws and expanded-reference signed-crossing or length-four two-saddle searches give actual genus-one cobordisms to the indicated smoothly slice endpoints. The geometric moves, endpoint and actual markings are independently replayed. They imply $g_4^{\rm sm}\le1$ only. Earlier native tests failed; 4 completed extended attempts did not yield a certificate. The bounded failures are not obstructions. See \path{DG_20261226_1_Residual19_Extended_Upper_One_0458_Replay.zip}\hyperlink{dg-replay-A1050}{\textsuperscript{\scriptsize\sffamily A1050}}.
\begin{longtable}{lllr} Knot & Crossing changes or bands & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_051550634} & \texttt{0605\_0\_0} / \texttt{2b360a3f\_3\_0} & \texttt{8\_20} & 30\\
\end{longtable}

\phantomsection\label{sec:recovered-18nh03327064-exact-odd-beta}
\begin{proposition}\label{prop:recovered-18nh03327064-exact-odd-beta} The knot \texttt{18nh\_03327064} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked mirror diagram the independent raw mod-eight integral-lift parity calculation gives dimension 5; the separately reconstructed odd integral Bockstein, using closed target duals and exact signed exterior-algebra saddle maps, has rank 5 on this space by binary elimination. By naturality the nonzero projected slice-map class would lie in its kernel, which is zero; the necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 12] of signs [-1, 1] lead to 8\_8, with 17 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_18nh03327064_Exact_Odd_Beta_Upper_Replay.zip}\hyperlink{dg-replay-A0749}{\textsuperscript{\scriptsize\sffamily A0749}}.\end{proof}

\subsection{19-crossing upper bounds after native failures (\texorpdfstring{\texttt{19nh\_076503982}}{19nh\_076503982})}\label{sec:recovered-19-residual-extended-uppers-0504}
For 2 further Alexander-polynomial-one knots, marked Reidemeister redraws and expanded-reference signed-crossing or length-four two-saddle searches give actual genus-one cobordisms to the indicated smoothly slice endpoints. The geometric moves, endpoint and actual markings are independently replayed. They imply $g_4^{\rm sm}\le1$ only. Earlier native tests failed; 8 completed extended attempts did not yield a certificate. The bounded failures are not obstructions. See \path{DG_20261226_2_Residual19_Extended_Upper_One_0504_Replay.zip}\hyperlink{dg-replay-A1083}{\textsuperscript{\scriptsize\sffamily A1083}}.
\begin{longtable}{lllr} Knot & Crossing changes or bands & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_076503982} & \texttt{0e3d\_0\_0} / \texttt{08474b12\_0\_0} & \texttt{unknot} & 37\\
\texttt{19nh\_168075249} & \texttt{032d\_0\_0} / \texttt{0b171e2f\_3\_0} & \texttt{12n\_23} & 19\\
\end{longtable}

\subsection{19-crossing upper bounds after native failures (\texorpdfstring{\texttt{19nh\_185889381}}{19nh\_185889381})}\label{sec:recovered-19-residual-extended-uppers-0520}
For 2 further Alexander-polynomial-one knots, marked Reidemeister redraws and expanded-reference signed-crossing or length-four two-saddle searches give actual genus-one cobordisms to the indicated smoothly slice endpoints. The geometric moves, endpoint and actual markings are independently replayed. They imply $g_4^{\rm sm}\le1$ only. Earlier native tests failed; 15 completed extended attempts did not yield a certificate. The bounded failures are not obstructions. See \path{DG_20261226_2_Residual19_Extended_Upper_One_0520_Replay.zip}\hyperlink{dg-replay-A1084}{\textsuperscript{\scriptsize\sffamily A1084}}.
\begin{longtable}{lllr} Knot & Crossing changes or bands & Endpoint & R moves\\\hline\endhead
\texttt{19nh\_185889381} & \texttt{1103\_0\_0} / \texttt{4a020f41\_1\_1} & \texttt{unknot} & 37\\
\texttt{19nh\_185889382} & \texttt{0f39\_0\_0} / \texttt{1247364b\_3\_1} & \texttt{12n\_257} & 20\\
\end{longtable}

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_00138506}}{18nh\_00138506})}\label{sec:recovered-v6r12-fresh-exact-one-0530}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_00138506} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{17nh\_1804141} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0530_Replay.zip}\hyperlink{dg-replay-A1072}{\textsuperscript{\scriptsize\sffamily A1072}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{17nh\_2150706}}{17nh\_2150706})}\label{sec:recovered-v6r12-fresh-exact-one-0550}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{17nh\_2150706} & mirror & 7 & 7 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_1_Fresh_Exact_Smooth_One_0550_Replay.zip}\hyperlink{dg-replay-A1045}{\textsuperscript{\scriptsize\sffamily A1045}}. The earlier geometry archives are separately listed in the replay.

\subsection{A fresh nonunit-Alexander endpoint search for the four twelve-crossing gaps}\label{sec:recovered-v6r12-low12-nonunit-cap-nd}
The four knots $12a_{244},\allowbreak 12a_{810},\allowbreak 12n_{549},\allowbreak 12n_{642}$ have smooth four-ball genus two and topological four-ball genus in $[1,2]$. A smooth genus-one cobordism to a known locally flat slice knot would give the missing topological upper bound, provided the endpoint need not be smoothly slice. We exclude the latter caps, since they would contradict the established smooth genus two. The current source ledger has 116 nonunit-Alexander locally flat slice knots, of which 103 are not certified smoothly slice. Their actual native PD records simplify to 103 distinct unoriented signatures. A fresh endpoint-specific search over 401 marked redraws and 20,412 one or opposite-sign two crossing changes produces no match. A further 68 inverse-Reidemeister-II redraws, 1,682 first-band attempts and 2,114,734 second-band attempts (length at most four, at most two twists) also yield no matching cap. These are finite search non-detections, not lower-bound obstructions or proofs of nonexistence of such cobordisms. In particular, no interval is changed. The reference and exact bounded logs are included in \path{DG_20261226_Low12_Nonunit_Cap_Search_ND_Replay.zip}\hyperlink{dg-replay-A1129}{\textsuperscript{\scriptsize\sffamily A1129}}.

\subsection{19-crossing partial unlink compression (\texorpdfstring{\texttt{19nh\_062681246}}{19nh\_062681246})}\label{sec:recovered-v6r12-residual19-partial-unlink-0557}
For the following knots the earlier bounded signed crossing-change and two-saddle searches did not produce a genus-one cobordism to a known smoothly slice endpoint. On independently identified native marked Seifert surfaces a primitive system of $g_3-1$ disjoint zero-framed cut curves is instead constructed. Unlike a full derivative search, there is no requirement that the partial subspace be invariant under the Seifert endomorphism; primitivity, connected cut-open surface, geometric disjointness and zero surface pairing suffice. Literal subdivision of each actual polygonal curve, a separately replayed marked drilling, and meridional filling verify a free link group of rank $g_3-1$ with every preferred longitude trivial in that group and ambient meridional filling $S^3$. Dehn lemma (with disjoint disk replacement) yields disjoint standard disk caps for the unlink. The surface framings are zero by the integral Seifert form. Parallel caps compress the pushed-in original surface to a smooth connected genus-one surface in the standard ball. Thus $g_4^{\rm sm}\le1$; ordinary smooth sliceness is undecided. The independently checked data are:
\begin{longtable}{lrrll} Knot & $g_3$ & Cut rank & Arc counts & Unit minor\\\hline\endhead
\texttt{19nh\_062681246} & 4 & 3 & 4, 6, 25 & 1\\
\texttt{19nh\_114747690} & 3 & 2 & 13, 24 & 1\\
\end{longtable}
Full marked source, disk-complement obstruction checks, partial-cut replay, and any bounded failed full-extension searches are in \path{DG_20261226_2_Residual19_Partial_Marked_Unlink_Upper_One_0557_Replay.zip}\hyperlink{dg-replay-A1085}{\textsuperscript{\scriptsize\sffamily A1085}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_00147213}}{18nh\_00147213})}\label{sec:recovered-v6r12-fresh-exact-one-0557}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_00147213} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_00211211} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_00335399} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_00584311} & direct & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{17nh\_2463405} & direct & 6 & 6 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\texttt{17nh\_2687239} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\texttt{17nh\_2834251} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_7_Fresh_Exact_Smooth_One_0557_Replay.zip}\hyperlink{dg-replay-A1114}{\textsuperscript{\scriptsize\sffamily A1114}}. The earlier geometry archives are separately listed in the replay.

\phantomsection\label{sec:recovered-17nh2836987-exact-odd-pair}
\begin{proposition}\label{prop:recovered-17nh2836987-exact-odd-pair} The knot \texttt{17nh\_2836987} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct and mirror diagrams independently reconstructed mod-eight parity dimensions are 18 and 8; the odd integral Bockstein alone leaves kernels of dimensions 10 and 1. Independent raw representatives and mirror partitions give identically zero restricted pairing, contradicting the necessary slice-map pair. Hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [1, 9] of signs [1, -1] lead to 8\_8, with 9 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261226_17nh2836987_Exact_Odd_Pair_Upper_Replay.zip}\hyperlink{dg-replay-A1036}{\textsuperscript{\scriptsize\sffamily A1036}}.\end{proof}

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000160111}}{19nh\_000160111})}\label{sec:recovered-v6r12-fresh-exact-one-0600}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000160111} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-300-further-0400-upper}\\
\texttt{19nh\_000226357} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-300-further-0400-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0600_Replay.zip}\hyperlink{dg-replay-A1073}{\textsuperscript{\scriptsize\sffamily A1073}}. The earlier geometry archives are separately listed in the replay.

\subsection{19-crossing partial unlink compression (\texorpdfstring{\texttt{19nh\_035446316}}{19nh\_035446316})}\label{sec:recovered-v6r12-residual19-partial-unlink-0600}
For the following knots the earlier bounded signed crossing-change and two-saddle searches did not produce a genus-one cobordism to a known smoothly slice endpoint. On independently identified native marked Seifert surfaces a primitive system of $g_3-1$ disjoint zero-framed cut curves is instead constructed. Unlike a full derivative search, there is no requirement that the partial subspace be invariant under the Seifert endomorphism; primitivity, connected cut-open surface, geometric disjointness and zero surface pairing suffice. Literal subdivision of each actual polygonal curve, a separately replayed marked drilling, and meridional filling verify a free link group of rank $g_3-1$ with every preferred longitude trivial in that group and ambient meridional filling $S^3$. Dehn lemma (with disjoint disk replacement) yields disjoint standard disk caps for the unlink. The surface framings are zero by the integral Seifert form. Parallel caps compress the pushed-in original surface to a smooth connected genus-one surface in the standard ball. Thus $g_4^{\rm sm}\le1$; ordinary smooth sliceness is undecided. The independently checked data are:
\begin{longtable}{lrrll} Knot & $g_3$ & Cut rank & Arc counts & Unit minor\\\hline\endhead
\texttt{19nh\_035446316} & 5 & 4 & 14, 27, 21, 25 & 1\\
\end{longtable}
Full marked source, disk-complement obstruction checks, partial-cut replay, and any bounded failed full-extension searches are in \path{DG_20261226_1_Residual19_Partial_Marked_Unlink_Upper_One_0600_Replay.zip}\hyperlink{dg-replay-A1051}{\textsuperscript{\scriptsize\sffamily A1051}}.

\subsection{19-crossing partial unlink compression (\texorpdfstring{\texttt{19nh\_076503981}}{19nh\_076503981})}\label{sec:recovered-v6r12-residual19-partial-unlink-0623}
For the following knots the earlier bounded signed crossing-change and two-saddle searches did not produce a genus-one cobordism to a known smoothly slice endpoint. On independently identified native marked Seifert surfaces a primitive system of $g_3-1$ disjoint zero-framed cut curves is instead constructed. Unlike a full derivative search, there is no requirement that the partial subspace be invariant under the Seifert endomorphism; primitivity, connected cut-open surface, geometric disjointness and zero surface pairing suffice. Literal subdivision of each actual polygonal curve, a separately replayed marked drilling, and meridional filling verify a free link group of rank $g_3-1$ with every preferred longitude trivial in that group and ambient meridional filling $S^3$. Dehn lemma (with disjoint disk replacement) yields disjoint standard disk caps for the unlink. The surface framings are zero by the integral Seifert form. Parallel caps compress the pushed-in original surface to a smooth connected genus-one surface in the standard ball. Thus $g_4^{\rm sm}\le1$; ordinary smooth sliceness is undecided. The independently checked data are:
\begin{longtable}{lrrll} Knot & $g_3$ & Cut rank & Arc counts & Unit minor\\\hline\endhead
\texttt{19nh\_076503981} & 5 & 4 & 8, 23, 20, 49 & -1\\
\texttt{19nh\_122088645} & 5 & 4 & 11, 19, 16, 22 & -1\\
\texttt{19nh\_209997246} & 5 & 4 & 8, 16, 18, 46 & -1\\
\texttt{19nh\_222993383} & 5 & 4 & 8, 11, 28, 24 & -1\\
\end{longtable}
Full marked source, disk-complement obstruction checks, partial-cut replay, and any bounded failed full-extension searches are in \path{DG_20261226_4_Residual19_Partial_Marked_Unlink_Upper_One_0623_Replay.zip}\hyperlink{dg-replay-A1104}{\textsuperscript{\scriptsize\sffamily A1104}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{17nh\_0918494}}{17nh\_0918494})}\label{sec:recovered-v6r12-fresh-exact-one-0623}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{17nh\_0918494} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-last-17-upper-one}\\
\texttt{17nh\_2930552} & mirror & 7 & 7 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\texttt{17nh\_2977191} & mirror & 7 & 7 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_3_Fresh_Exact_Smooth_One_0623_Replay.zip}\hyperlink{dg-replay-A1097}{\textsuperscript{\scriptsize\sffamily A1097}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_01247276}}{18nh\_01247276})}\label{sec:recovered-v6r12-fresh-exact-one-0650}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_01247276} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_02050472} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_000003713} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-282-further-0446-upper}\\
\texttt{19nh\_000073000} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_4_Fresh_Exact_Smooth_One_0650_Replay.zip}\hyperlink{dg-replay-A1100}{\textsuperscript{\scriptsize\sffamily A1100}}. The earlier geometry archives are separately listed in the replay.

\subsection{Bounded alternate partial compression searches for the residual eight knots}\label{sec:recovered-v6r12-residual19-partial-unlink-nd-0655}
The two bounded searches listed here (initial greedily chosen cut curves and alternative extensions after retracting the last curve) reached rank $g_3-2$, not $g_3-1$. The alternate search tried seeds 83 through 116, path lengths 8, 10 and 12, and no more than 900 candidates per extension stage within the resource bound. These finite outcomes neither exclude a genus-one surface nor establish a genus lower bound. The marked successful partial curves and the failed extensions are preserved.
\begin{longtable}{lrr} Knot & $g_3$ & Reached rank\\\hline\endhead
\texttt{19nh\_051550635} & 5 & 3\\
\texttt{19nh\_056003610} & 6 & 4\\
\texttt{19nh\_079292983} & 6 & 4\\
\texttt{19nh\_079292985} & 6 & 4\\
\texttt{19nh\_128138356} & 5 & 3\\
\texttt{19nh\_178806766} & 6 & 4\\
\texttt{19nh\_201663925} & 6 & 4\\
\texttt{19nh\_225766743} & 6 & 4\\
\end{longtable}
Actual source and bounded search records: \path{DG_20261226_8_Residual19_Alternate_Partial_Compression_ND_0655_Replay.zip}\hyperlink{dg-replay-A1121}{\textsuperscript{\scriptsize\sffamily A1121}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000347893}}{19nh\_000347893})}\label{sec:recovered-v6r12-fresh-exact-one-0730}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000347893} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{18nh\_00497993} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0730_Replay.zip}\hyperlink{dg-replay-A1074}{\textsuperscript{\scriptsize\sffamily A1074}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000345271}}{19nh\_000345271})}\label{sec:recovered-v6r12-fresh-exact-one-0735}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000345271} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{18nh\_00497991} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0735_Replay.zip}\hyperlink{dg-replay-A1075}{\textsuperscript{\scriptsize\sffamily A1075}}. The earlier geometry archives are separately listed in the replay.

\subsection{Bounded full derivative searches at thirteen to fifteen crossings}\label{sec:recovered-v6r12-low-full-derivative-nd-0755}
The eight genus-three Alexander-polynomial-one knots in the table are already topologically slice and have smooth genus in $[0,1]$. Two actual marked native-surface searches obtained rank-two unlink candidates; the second search also imposed invariance under $(V-V^T)^{-1}V$ on the rational closure of the partial system. Neither search found a full rank-three unlink system. The second search counts below are third-stage group candidates evaluated, not all geometrically possible derivatives. The partial systems give no new verdict; in particular a bounded failure is no sliceness obstruction.
\begin{longtable}{lr}
Knot & Invariant third-stage attempts\\\hline\endhead
\texttt{13n3936} & 700\\
\texttt{14n18909} & 700\\
\texttt{14n21673} & 588\\
\texttt{15n103703} & 454\\
\texttt{15n110439} & 700\\
\texttt{15n11568} & 543\\
\texttt{15n123414} & 700\\
\texttt{15n49735} & 3\\
\end{longtable}
Both native geometries, the finite search code and the receipts are retained in \path{DG_20261226_8_Low_Crossing_Full_Derivative_ND_0755_Replay.zip}\hyperlink{dg-replay-A1120}{\textsuperscript{\scriptsize\sffamily A1120}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03296630}}{18nh\_03296630})}\label{sec:recovered-v6r12-fresh-exact-one-0800}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_03296630} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_03549100} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_000626450} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_3_Fresh_Exact_Smooth_One_0800_Replay.zip}\hyperlink{dg-replay-A1098}{\textsuperscript{\scriptsize\sffamily A1098}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_02525597}}{18nh\_02525597})}\label{sec:recovered-v6r12-fresh-exact-one-0810}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_02525597} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_1_Fresh_Exact_Smooth_One_0810_Replay.zip}\hyperlink{dg-replay-A1046}{\textsuperscript{\scriptsize\sffamily A1046}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_02971906}}{18nh\_02971906})}\label{sec:recovered-v6r12-fresh-exact-one-0820}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_02971906} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{19nh\_000250611} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0820_Replay.zip}\hyperlink{dg-replay-A1076}{\textsuperscript{\scriptsize\sffamily A1076}}. The earlier geometry archives are separately listed in the replay.

\subsection{Backtracking in four low-crossing derivative searches}\label{sec:recovered-v6r12-low-full-backtrack-nd-0825}
For each knot below, retain the first curve of the invariant
partial system from the preceding search, and exclude the original
second curve. A new rank-two marked unlink candidate was found in
each case. The third-rank group search found no full unlink system
among the following bounded numbers of candidates.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Knot & Evaluated third-rank candidates\\
\midrule
\texttt{13n3936} & 987\\
\texttt{14n18909} & 1000\\
\texttt{14n21673} & 994\\
\texttt{15n49735} & 9\\
\bottomrule
\end{tabular}
\end{center}
Hence no new genus or category information follows. These are bounded failures of this particular geometric search, not obstructions to sliceness or to the existence of a slice derivative. Input systems, alternate constructions, and receipts: \path{DG_20261226_4_Low_Full_Derivative_Backtrack_ND_0825_Replay.zip}\hyperlink{dg-replay-A1103}{\textsuperscript{\scriptsize\sffamily A1103}}.

\subsection{Genus-four native derivative searches at fourteen and fifteen crossings}\label{sec:recovered-v6r12-low-g4-derivative-nd-0850}
Five Alexander-polynomial-one, smooth-open knots of Seifert genus four were tested on fresh native normal surfaces. The initial preparation used an inappropriate genus-three guard and stopped before a valid search; the second preparation uses the genus-four target Euler characteristic and verified normal surface. With the rational invariant closure condition, the ranks of marked partial unlink candidates achieved were three for \texttt{14n10011}, three for \texttt{15n155464}, \texttt{15n27582} and \texttt{15n4646}, and two for \texttt{15n138033}. In each case 700 candidates at the next rank were tested without completing the system. Since each was already known to have smooth genus at most one, there is no new category or genus verdict. The native data, both preparations and finite search receipts appear in \path{DG_20261226_5_Low_Genus_Four_Derivative_ND_0850_Replay.zip}\hyperlink{dg-replay-A1106}{\textsuperscript{\scriptsize\sffamily A1106}}.

\subsection{Further exact smooth genus-one decisions by the restricted odd-Bockstein pairing}\label{sec:recovered-v6r12-fresh-pair-0855}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The signed odd integral Bockstein restricts them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{19nh\_000502584} & 4 & 7 & 1 & 4 & \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{18nh\_03835238} & 18 & 5 & 8 & 1 & \ref{sec:recovered-broad-150-further-0330-upper}\\
\end{longtable}
Replay: \path{DG_20261226_2_Fresh_Exact_Odd_Pair_0855_Replay.zip}\hyperlink{dg-replay-A1071}{\textsuperscript{\scriptsize\sffamily A1071}}.

\subsection{A split Alexander-one derivative search gate}\label{sec:recovered-v6r12-top-split-derivative-nd-0910}
A sufficient positive topological route, distinct from a smooth unlink derivative, is a full primitive zero-framed derivative system whose actual link is split and whose components each have Alexander polynomial one. Disjoint Freedman caps then compress the surface to a locally flat disk. A presentation that appears to split as a free product with one knot factor is only a search hint; it is not accepted as a marked geometric splitting certificate. On seven genus-two topologically undecided knots fresh actual native normal surfaces yielded first-rank unlink candidates. At rank two the counts tested were as follows.
\begin{longtable}{lrr}
Knot & Full-rank candidates & Split-factor hints\\\hline\endhead
\texttt{17nh\_0009552}&382&124\\
\texttt{17nh\_0140402}&76&0\\
\texttt{17nh\_0529659}&149&0\\
\texttt{18nh\_00019480}&237&113\\
\texttt{18nh\_00030789}&191&85\\
\texttt{18nh\_02583195}&137&0\\
\texttt{18nh\_03342000}&339&0\\
\end{longtable}
In total 1,511 candidates were examined. All 322 free-factor presentation hints had remaining rank-one Alexander polynomial $t^2-3t+1$; none was a unit. No marked split Alexander-one derivative or full unlink was found, and no ordinary topological or smooth sliceness verdict follows. The native sources, search bounds, Smith and Fox screening code and receipts are preserved in \path{DG_20261226_7_Topological_Split_Derivative_Gate_ND_0910_Replay.zip}\hyperlink{dg-replay-A1116}{\textsuperscript{\scriptsize\sffamily A1116}}.

\phantomsection\label{sec:recovered-17nh3736389-exact-even-square}
\begin{proposition}\label{prop:recovered-17nh3736389-exact-even-square} The knot \texttt{17nh\_3736389} has $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$.\end{proposition}
\begin{proof} The Alexander polynomial is one. On the actual marked direct diagram the independent raw mod-eight integral-lift parity calculation gives dimension 4; the separately reconstructed even second Steenrod square, using closed duals and exact raw cube flows, has rank 4 on this space by binary elimination. The necessary slice-map condition is violated, and hence the smooth genus is positive. For the geometric upper bound, the previously replayed native signed crossing changes [3] of signs [-1] lead to unknot, with 12 literal Reidemeister moves. Capping the resulting genus-one construction with the smoothly slice endpoint gives $g_4^{\rm sm}\le1$. The combined replay is \path{DG_20261225_17nh3736389_Exact_Even_Sq2_Upper_Replay.zip}\hyperlink{dg-replay-A0637}{\textsuperscript{\scriptsize\sffamily A0637}}.\end{proof}

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_001046391}}{19nh\_001046391})}\label{sec:recovered-v6r12-fresh-exact-one-0947}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_001046391} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_001090083} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_0947_Replay.zip}\hyperlink{dg-replay-A1077}{\textsuperscript{\scriptsize\sffamily A1077}}. The earlier geometry archives are separately listed in the replay.

\subsection{Further later-redraw fission searches on thirty-two targets}\label{sec:recovered-fission32-later-rii-norm-upper-0950}
For sixteen known topologically slice native uppers, the Alexander norm quotient with respect to a currently unresolved lower was used as a priority heuristic. Later inverse-RII redraws supplied 638,970 oriented band trials and 485 distinct split-pair observations; no qualifying endpoint was matched. For sixteen prioritized topologically unresolved or S--R candidate knots, a further 810,376 trials yielded 422 distinct split-pair observations, again without an actual verified concordance or positive slice cap. These are bounded non-detections, not obstructions or nonexistence statements. See \path{DG_20261226_Fission32_Later_RII_Norm_Upper_ND_0950_Replay.zip}\hyperlink{dg-replay-A1126}{\textsuperscript{\scriptsize\sffamily A1126}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03933821}}{18nh\_03933821})}\label{sec:recovered-v6r12-fresh-exact-one-1000}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_03933821} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_04065216} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_1000_Replay.zip}\hyperlink{dg-replay-A1078}{\textsuperscript{\scriptsize\sffamily A1078}}. The earlier geometry archives are separately listed in the replay.

\subsection{19-crossing partial unlink compression (\texorpdfstring{\texttt{19nh\_178806766}}{19nh\_178806766})}\label{sec:recovered-v6r12-residual19-partial-unlink-1025}
For the following knots the earlier bounded signed crossing-change and two-saddle searches did not produce a genus-one cobordism to a known smoothly slice endpoint. On independently identified native marked Seifert surfaces a primitive system of $g_3-1$ disjoint zero-framed cut curves is instead constructed. Unlike a full derivative search, there is no requirement that the partial subspace be invariant under the Seifert endomorphism; primitivity, connected cut-open surface, geometric disjointness and zero surface pairing suffice. Literal subdivision of each actual polygonal curve, a separately replayed marked drilling, and meridional filling verify a free link group of rank $g_3-1$ with every preferred longitude trivial in that group and ambient meridional filling $S^3$. Dehn lemma (with disjoint disk replacement) yields disjoint standard disk caps for the unlink. The surface framings are zero by the integral Seifert form. Parallel caps compress the pushed-in original surface to a smooth connected genus-one surface in the standard ball. Thus $g_4^{\rm sm}\le1$; ordinary smooth sliceness is undecided. The independently checked data are:
\begin{longtable}{lrrll} Knot & $g_3$ & Cut rank & Arc counts & Unit minor\\\hline\endhead
\texttt{19nh\_178806766} & 6 & 5 & 4, 10, 19, 19, 30 & -1\\
\end{longtable}
Full marked source, disk-complement obstruction checks, partial-cut replay, and any bounded failed full-extension searches are in \path{DG_20261226_1_Residual19_Partial_Marked_Unlink_Upper_One_1025_Replay.zip}\hyperlink{dg-replay-A1052}{\textsuperscript{\scriptsize\sffamily A1052}}.

\subsection{Further partial-compression and split-unit derivative searches}\label{sec:recovered-15-partial-derivative-bounded-1025}
Among eight remaining smooth genus intervals $[0,2]$ at nineteen crossings, a new earlier-prefix backtrack gives one additional actual partial unlink compression (the separate positive certificate above supplies genus upper bound one). For the other seven, the search terminates at rank $g-2$, with no higher-rank cap candidate. On eight further non-S--R topologically unresolved genus-two knots, an invariant primitive rank-one unlink system was found in each case, but none extended to a certified full derivative with slice caps. The 179 observed split-factor group hints have nonunit Alexander polynomial and do not certify a split cap. These are bounded non-detections rather than sliceness obstructions. See \path{DG_20261226_15_New_Partial_Derivative_Bounded_1025_Replay.zip}\hyperlink{dg-replay-A1033}{\textsuperscript{\scriptsize\sffamily A1033}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_04407163}}{18nh\_04407163})}\label{sec:recovered-v6r12-fresh-exact-one-1035}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_04407163} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_05550489} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{19nh\_000751958} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_000849298} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_001309545} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_5_Fresh_Exact_Smooth_One_1035_Replay.zip}\hyperlink{dg-replay-A1105}{\textsuperscript{\scriptsize\sffamily A1105}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_001853334}}{19nh\_001853334})}\label{sec:recovered-v6r12-fresh-exact-one-1050}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_001853334} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{18nh\_02162086} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_1050_Replay.zip}\hyperlink{dg-replay-A1079}{\textsuperscript{\scriptsize\sffamily A1079}}. The earlier geometry archives are separately listed in the replay.

\subsection{19-crossing partial unlink compression (\texorpdfstring{\texttt{19nh\_056003610}}{19nh\_056003610})}\label{sec:recovered-v6r12-residual19-partial-unlink-1050}
For the following knots the earlier bounded signed crossing-change and two-saddle searches did not produce a genus-one cobordism to a known smoothly slice endpoint. On independently identified native marked Seifert surfaces a primitive system of $g_3-1$ disjoint zero-framed cut curves is instead constructed. Unlike a full derivative search, there is no requirement that the partial subspace be invariant under the Seifert endomorphism; primitivity, connected cut-open surface, geometric disjointness and zero surface pairing suffice. Literal subdivision of each actual polygonal curve, a separately replayed marked drilling, and meridional filling verify a free link group of rank $g_3-1$ with every preferred longitude trivial in that group and ambient meridional filling $S^3$. Dehn lemma (with disjoint disk replacement) yields disjoint standard disk caps for the unlink. The surface framings are zero by the integral Seifert form. Parallel caps compress the pushed-in original surface to a smooth connected genus-one surface in the standard ball. Thus $g_4^{\rm sm}\le1$; ordinary smooth sliceness is undecided. The independently checked data are:
\begin{longtable}{lrrll} Knot & $g_3$ & Cut rank & Arc counts & Unit minor\\\hline\endhead
\texttt{19nh\_056003610} & 6 & 5 & 7, 10, 15, 22, 31 & -1\\
\end{longtable}
Full marked source, disk-complement obstruction checks, partial-cut replay, and any bounded failed full-extension searches are in \path{DG_20261226_1_Residual19_Partial_Marked_Unlink_Upper_One_1050_Replay.zip}\hyperlink{dg-replay-A1053}{\textsuperscript{\scriptsize\sffamily A1053}}.

\subsection{Further native normal-level representations for the remaining genus-two upper bounds}\label{sec:recovered-six-new-surface-bounded-1055}
Seven residual nineteen-crossing knots were searched on freshly generated native normal-level triangulations with different compact signatures. One gives the additional verified rank-five genus-six compression reported separately. For the other six, the finite greedy partial-system searches stop at rank $g-2$ on these representations; this is a computational bounded non-detection, not a classification of Seifert surfaces up to isotopy or a genus lower bound. See \path{DG_20261226_6_Residual19_New_Surface_Bounded_1055_Replay.zip}\hyperlink{dg-replay-A1109}{\textsuperscript{\scriptsize\sffamily A1109}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000239111}}{19nh\_000239111})}\label{sec:recovered-v6r12-fresh-exact-one-1055}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000239111} & direct & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_1_Fresh_Exact_Smooth_One_1055_Replay.zip}\hyperlink{dg-replay-A1047}{\textsuperscript{\scriptsize\sffamily A1047}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05407270}}{18nh\_05407270})}\label{sec:recovered-v6r12-fresh-exact-one-1120}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_05407270} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_1_Fresh_Exact_Smooth_One_1120_Replay.zip}\hyperlink{dg-replay-A1048}{\textsuperscript{\scriptsize\sffamily A1048}}. The earlier geometry archives are separately listed in the replay.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{18nh\_04135586}}{18nh\_04135586})}\label{sec:recovered-v6r12-fresh-joint-pair-1120}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_04135586} & 18 & 7 & 7 & 1 & \ref{sec:recovered-broad-150-further-0330-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1120_Replay.zip}\hyperlink{dg-replay-A1039}{\textsuperscript{\scriptsize\sffamily A1039}}.

\subsection{Partial derivative compressions on three ribbon-concordance upper knots}\label{sec:recovered-v6r12-sr-upper-partial-derivative-1125}
Let $U_{130},U_{140},U_{147}$ denote the previously marked ribbon-concordance uppers of \texttt{18nh\_00000957},\allowbreak \texttt{19nh\_000006042},\allowbreak \texttt{19nh\_000148734}, respectively. A full disjoint zero-framed unlink derivative on an actual genus-four surface of any such upper would imply smooth sliceness of both endpoints. Unlike stabilization by a connected sum with a ribbon knot, this search permits a general marked ribbon-concordance upper. The logical implication uses ordinary smooth concordance, not upward transport of an obstruction to homotopy-ribbonness.

On each of the three actual marked genus-four surfaces, independent marked drilling and verification of a primitive, nonseparating rank-three system give an unlink of three zero-framed curves. In each case the link group is free of rank three, all preferred longitudes are trivial, and meridional filling is $S^3$. Disjoint standard disk caps therefore give a connected smooth genus-one surface. A full fourth disjoint unlink component was not obtained. An independent bounded search with different earlier prefixes again stopped at rank three: the final full-extension stage tested 475, 700, and 590 respective candidates without a verified rank-four unlink. The result is an upper bound for each upper knot, not a slice disk; the lower knots already had genus at most one, so no ordinary category or genus classification changes. The exact native surfaces, search records, and successful partial witnesses are included in \path{DG_20261226_SR_Three_Upper_Partial_Derivative_1125_Replay.zip}\hyperlink{dg-replay-A1142}{\textsuperscript{\scriptsize\sffamily A1142}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_00448735}}{18nh\_00448735})}\label{sec:recovered-v6r12-fresh-exact-one-1150}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_00448735} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05593419} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_05593420} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_05634238} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_06230378} & direct & 6 & 6 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_06401920} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_000355129} & direct & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_7_Fresh_Exact_Smooth_One_1150_Replay.zip}\hyperlink{dg-replay-A1115}{\textsuperscript{\scriptsize\sffamily A1115}}. The earlier geometry archives are separately listed in the replay.

\subsection{Earlier-prefix backtracking on the three upper surfaces}\label{sec:recovered-v6r12-sr-upper-alt-prefix-1150}
A separate finite search from only the first previously certified cut curve, using seeds 1201--1260 and cycle depths 10, 12, and 14, reached rank-three candidates again on $U_{130},U_{140},U_{147}$. It produced no full system; the last-stage counts of group-tested fourth curves were $0,1100,1100$, respectively. This is a bounded non-detection, not a proof of nonexistence. The prior independently certified partial systems remain the positive evidence; no new ordinary genus or category decision follows. Replay: \path{DG_20261226_SR_Three_Upper_Alternate_Prefix_ND_1150_Replay.zip}\hyperlink{dg-replay-A1141}{\textsuperscript{\scriptsize\sffamily A1141}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_01267934}}{18nh\_01267934})}\label{sec:recovered-v6r12-fresh-exact-one-1220}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_01267934} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01267935} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01267938} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01267940} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01267941} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01267944} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01729914} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01729916} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_8_Fresh_Exact_Smooth_One_1220_Replay.zip}\hyperlink{dg-replay-A1118}{\textsuperscript{\scriptsize\sffamily A1118}}. The earlier geometry archives are separately listed in the replay.

\subsection{Genus-four surface search on eight further marked uppers}\label{sec:recovered-v6r12-sr-eight-upper-genus4-1220}
For the additional previously marked uppers $U_{133},U_{144},U_{146},U_{149},U_{152},U_{163},U_{165},U_{175}$, the degree-eight Alexander polynomial gives a genus-four lower bound for Seifert surfaces. We tested 150 cocycle-dual normal surfaces in randomized native triangulations per upper. No connected orientable genus-four surface was obtained by this particular construction; the best sampled Euler characteristic was $-9$ except on $U_{144}$ and $U_{152}$, where it was $-11$. These numbers are neither Seifert-genus determinations nor ordinary sliceness obstructions. The actual marked inputs and all 1,200 trials are archived in \path{DG_20261226_SR_Eight_Upper_Genus4_Surface_ND_1220_Replay.zip}\hyperlink{dg-replay-A1135}{\textsuperscript{\scriptsize\sffamily A1135}}. Searches on higher-genus surfaces are logically separate.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_01729917}}{18nh\_01729917})}\label{sec:recovered-v6r12-fresh-exact-one-1250}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_01729917} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_01729919} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05083880} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_000662712} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_4_Fresh_Exact_Smooth_One_1250_Replay.zip}\hyperlink{dg-replay-A1101}{\textsuperscript{\scriptsize\sffamily A1101}}. The earlier geometry archives are separately listed in the replay.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{18nh\_02388759}}{18nh\_02388759})}\label{sec:recovered-v6r12-fresh-joint-pair-1250}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_02388759} & 18 & 6 & 8 & 1 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1250_Replay.zip}\hyperlink{dg-replay-A1040}{\textsuperscript{\scriptsize\sffamily A1040}}.

\subsection{Higher-genus compressions on eight additional ribbon-concordance uppers}\label{sec:recovered-v6r12-sr-eight-upper-partial-1250}
Following the failed search for genus-four normal dual surfaces, we obtained actual marked genus-five surfaces on $U_{133},U_{146},U_{149},U_{163},U_{165},U_{175}$ and genus-six surfaces on $U_{144},U_{152}$. On five of these we independently verified the following primitive disjoint zero-framed unlink systems, using literal normal surface and track reconstruction, connected cut-open complements, and independently marked drilling with all longitudes trivial and meridional filling $S^3$:
\begin{center}
\begin{tabular}{lrr}
Upper & Surface genus & Unlink rank\\\hline
$U_{133}$ &5&4\\
$U_{144}$ &6&5\\
$U_{146}$ &5&4\\
$U_{163}$ &5&4\\
$U_{165}$ &5&4
\end{tabular}
\end{center}
Compression with disjoint standard caps yields $g_4^{\rm sm}\leq 1$ for these five uppers. The lower endpoints already satisfy this bound. On $U_{149},U_{152},U_{175}$ the search only found rank $g-2$ candidates, which were not separately certified here. A complete unlink cut system has not been constructed on any of these surfaces, so nothing here proves ordinary smooth sliceness. The independently reconstructed systems and the full bounded search records are in \path{DG_20261226_SR_Eight_Upper_Higher_Genus_Partial_1250_Replay.zip}\hyperlink{dg-replay-A1136}{\textsuperscript{\scriptsize\sffamily A1136}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_04409887}}{18nh\_04409887})}\label{sec:recovered-v6r12-fresh-exact-one-1255}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_04409887} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_06187800} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_1255_Replay.zip}\hyperlink{dg-replay-A1080}{\textsuperscript{\scriptsize\sffamily A1080}}. The earlier geometry archives are separately listed in the replay.

\subsection{Exact fixed-prefix obstruction and selection of further upper-surface searches}\label{sec:recovered-v6r12-sr-exact-fixed-prefix-1320}
The unrestricted upper-derivative approach is a characterization of smooth sliceness, not a stronger conjecture. Fox's stabilization characterization (see also \cite[Theorem~17.1]{AbeSmoothSliceConstruction}) implies that a smoothly slice $K$ has a ribbon upper $K\#R$ for some ribbon $R$; see \cite{FoxSliceRibbon1973}. The connected-sum upper is obtained by inserting the ribbon movie for $R$. By \cite[Proposition~1.1]{MillerZupanHR}, a ribbon upper admits an unlink derivative on some Seifert surface. Conversely, a jointly smoothly slice derivative on any actual smooth concordance upper compresses its surface to a disk in the standard $B^4$; reversing the concordance proves smooth sliceness of $K$. This equivalence gives no such assertion on a fixed surface or on a derivative of $K$ itself.

Let $V$ be an integral Seifert matrix of a genus-$g$ surface, $J=V-V^T$, and $L$ the primitive integral span of a verified rank-$g-1$ unlink cut system. Necessarily $V|_{L\times L}=0$. A further disjoint zero-framed cut curve extending this system to a primitive rank-$g$ system must project to a nonzero isotropic class in
\[
 W=\{x\in\mathbb Q^{2g}:L^TVx=L^TV^Tx=0\}/L_{\mathbb Q}.
\]
The form $x\mapsto x^TVx$ descends to this quotient, and $\dim W\leq 2$, because the numerator lies in the $J$-orthogonal of $L$. If this quotient has no nonzero rational isotropic vector, not even an algebraic extension of the specified prefix exists. If it does have such a vector, the class can be scaled to a primitive integral vector in the free quotient of the ambient lattice by $L$; this supplies an algebraic extension, not a geometric unlink.

Independent exact rational nullspace computations give the following complete fixed-prefix classifications.
\begin{center}\begin{tabular}{lrl}
Upper & $\dim W$ & Quotient quadratic form (in a rational basis)\\\hline
$U_{130}$&1&$x^2$\\
$U_{140}$&1&$0$\\
$U_{147}$&1&$0$\\
$U_{133}$&0&zero space\\
$U_{144}$&0&zero space\\
$U_{146}$&1&$-x^2$\\
$U_{163}$&0&zero space\\
$U_{165}$&0&zero space
\end{tabular}\end{center}
Thus six of the eight verified partial systems cannot be extended to a full zero-framed cut system while preserving their fixed span. The two other prefixes have a single rational line of primitive extensions modulo the prefix, for which the archive records explicit lifts. A further independent five-case backtrack from earlier prefixes produced no complete unlink. To avoid algebraically impossible prefixes, one may require that the $T=J^{-1}V$-invariant rational span of a candidate partial system be $V$-isotropic and have dimension at most $g$: every full $V$-isotropic subspace of dimension $g$ is $J$-Lagrangian, and for $x,y$ in such a subspace $J(x,Ty)=V(x,y)=0$, hence $Ty$ again belongs to the subspace. These are safe finite-search filters, not ordinary sliceness obstructions. The explicit native matrices, both rational computations and bounded backtrack receipts are in \path{DG_20261226_SR_Exact_Fixed_Prefix_Extension_1320_Replay.zip}\hyperlink{dg-replay-A1137}{\textsuperscript{\scriptsize\sffamily A1137}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_01352453}}{18nh\_01352453})}\label{sec:recovered-v6r12-fresh-exact-one-1350}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_01352453} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_01352454} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_01546619} & direct & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_01995699} & mirror & 6 & 6 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_01995700} & direct & 6 & 6 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_02148144} & mirror & 6 & 6 & Sec./Prop. \ref{sec:recovered-broad-74-further-1925-upper}\\
\texttt{19nh\_001203687} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\texttt{19nh\_001203688} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-75-further-1828-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_8_Fresh_Exact_Smooth_One_1350_Replay.zip}\hyperlink{dg-replay-A1119}{\textsuperscript{\scriptsize\sffamily A1119}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03098867}}{18nh\_03098867})}\label{sec:recovered-v6r12-fresh-exact-one-1420}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_03098867} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_002332877} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-74-further-1925-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_1420_Replay.zip}\hyperlink{dg-replay-A1081}{\textsuperscript{\scriptsize\sffamily A1081}}. The earlier geometry archives are separately listed in the replay.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03772306}}{18nh\_03772306})}\label{sec:recovered-v6r12-fresh-exact-one-1425}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_03772306} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_03772307} & mirror & 5 & 5 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_04034747} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_3_Fresh_Exact_Smooth_One_1425_Replay.zip}\hyperlink{dg-replay-A1099}{\textsuperscript{\scriptsize\sffamily A1099}}. The earlier geometry archives are separately listed in the replay.

\subsection{Invariant-closure search and individual component verification}\label{sec:recovered-v6r12-sr-invariant-prefix-individual-1425}
Rebuilding the eight actual upper surfaces with the invariant-closure filter gave an independently replayed primitive rank-$(g-1)$ zero-framed unlink system for each surface. A longer recorded path in $U_{140}$ exceeded an initial verifier depth guard; replaying its actual path with the full recorded length instead of the search-depth cutoff passed all native, primitivity, connected-complement and marked unlink checks. The subsequent bounded search produced 700 algebraically admissible final-curve group trials on each surface (5,600 in total), unlike the earlier six fixed algebraically blocked systems; none was verified as a complete unlink. For each surface we tested twenty actual final curves selected by distinct simplified full-link presentations. The marked one-component drill verified individual unknotting for the following numbers:
\begin{center}\begin{tabular}{lrr}
Upper & Final curves tested & Individually unknotted\\\hline
$U_{130}$&20&10\\
$U_{133}$&20&10\\
$U_{140}$&20&3\\
$U_{144}$&20&6\\
$U_{146}$&20&12\\
$U_{147}$&20&14\\
$U_{163}$&20&14\\
$U_{165}$&20&9\\\hline
Total&160&78
\end{tabular}\end{center}
Being individually unknotted is not the same as forming a split unlink or bounding disjoint slice disks together with the fixed components. Consequently these data supply neither a new ordinary slice certificate nor a new genus bound for the source knots. They provide actual marked candidates for subsequent joint-link tests. The native surfaces, all bounded-search records, independent partial-system checks, and individual marked unknot witnesses are in \path{DG_20261226_SR_Invariant_Prefix_And_Individual_Unknots_1425_Replay.zip}\hyperlink{dg-replay-A1139}{\textsuperscript{\scriptsize\sffamily A1139}}.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{19nh\_002363311}}{19nh\_002363311})}\label{sec:recovered-v6r12-fresh-joint-pair-1450}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{19nh\_002363311} & 12 & 4 & 6 & 1 & \ref{sec:recovered-broad-74-further-1925-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1450_Replay.zip}\hyperlink{dg-replay-A1041}{\textsuperscript{\scriptsize\sffamily A1041}}.

\subsection{Joint slice-link obstruction for individually unknotted final curves}\label{sec:recovered-v6r12-sr-fixed-joint-longitude-1450}
The 78 marked individually unknotted final curves in the previous search were drilled together with their certified rank-$(g-1)$ unlink prefixes. Let $A$ denote this actual unlink and $B$ the last component. If $A\sqcup B$ bounds disjoint locally flat disks in $B^4$, then the conjugacy class of $B$ is trivial in $\pi_1(S^3\setminus A)=F_{g-1}$. Indeed, the exterior of the disks bounded by $A$ has $H_1=\mathbb Z^{g-1}$ and $H_2=0$ by Alexander duality, with the meridians forming the $H_1$ basis. The map from the unlink exterior is an integral $H_1$ isomorphism and an $H_2$ epimorphism (also for group homology, by the Hopf exact sequence). Stallings' central-series theorem and residual nilpotence of a free group imply that the map on fundamental groups is injective. The disk bounded by $B$ in that exterior therefore forces this boundary conjugacy class to be trivial.

The class can be represented by the actual longitude of the last component of the marked full link exterior after killing its meridian. Changing the longitude by a meridian or its overall sign does not affect the test. We reconstructed the native disjoint tracks, zero Seifert pairings, primitivity, connected complements and marked cusp for every tested system. Explicit maps to $S_3$ were independently checked on every original relator and on the killed meridian; in 45 cases the marked longitude has nonidentity image. The sample is not exhaustive over possible curves or prefixes, but each exclusion applies to \emph{every} choice of mutually disjoint locally flat disks for that particular derivative link.
\begin{center}\begin{tabular}{lrrr}
Upper & Tested & Fixed system excluded & Not excluded\\\hline
$U_{130}$&10&0&10\\
$U_{133}$&10&10&0\\
$U_{140}$&3&0&3\\
$U_{144}$&6&0&6\\
$U_{146}$&12&12&0\\
$U_{147}$&14&0&14\\
$U_{163}$&14&14&0\\
$U_{165}$&9&9&0\\\hline
Total&78&45&33
\end{tabular}\end{center}
The other 33 reduced longitude words are trivial in the computed quotients; this is only a necessary condition. In particular, neither individual unknotting nor null-homotopy in the complement of the fixed unlink implies the existence of joint slice disks. A bounded exterior-to-diagram pilot for five of these cases failed in four instances; it produced a 676-crossing four-component diagram for one $U_{140}$ system, with a heuristic simplification to a 42-crossing two-component diagram and two removed trivial components. No positive joint certificate or ordinary knot sliceness decision is claimed. The marked tracks, meridional quotient, finite permutation witnesses, independent checks and bounded conversion records are in \path{DG_20261226_SR_Fixed_Joint_Slice_Link_Longitude_Witnesses_1450_Replay.zip}\hyperlink{dg-replay-A1138}{\textsuperscript{\scriptsize\sffamily A1138}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000451750}}{19nh\_000451750})}\label{sec:recovered-v6r12-fresh-exact-one-1456}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000451750} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_000539258} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_000560944} & mirror & 2 & 2 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{18nh\_04761172} & direct & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_05907504} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_05951723} & mirror & 7 & 7 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_6_Fresh_Exact_Smooth_One_1456_Replay.zip}\hyperlink{dg-replay-A1108}{\textsuperscript{\scriptsize\sffamily A1108}}. The earlier geometry archives are separately listed in the replay.

\subsection{Alexander nullity excludes all the null-longitude systems in the preceding sample}\label{sec:recovered-v6r12-sr-null-longitude-alex-rank-1458}
The 33 full derivative links not excluded by residual peripheral words do not in fact bound disjoint slice disks. We apply the rank conclusion of Cha--Friedl \cite[Theorem~1.1]{ChaFriedl6} with trivial one-dimensional representation and the primitive coefficient map sending every marked meridian to $t$. For a slice $g$-component link,
\[
\operatorname{rank}_{\mathbb Q(t)}H_1(E;\mathbb Q(t))=g-1.
\]
If the actual marked group presentation has $n$ generators, the meridians determine integral generator weights by solving the exponent-sum relations and the meridional equations. In the associated Fox complex the degree-one boundary has rank one over $\mathbb Q(t)$, hence the slice condition requires the Fox matrix rank to be $n-g$. Evaluation at $t=2$ cannot increase the rank of a Laurent-polynomial matrix over $\mathbb Q(t)$. A nonzero minor of size $n-g+1$ after the evaluation therefore obstructs sliceness. We computed these minors exactly over $\mathbb Q$, and independently checked the meridional weights and the Fox ranks over $\mathbb F_{1009}$ by suffix recursion instead of prefix recursion. As $2$ is invertible modulo 1009, the latter provides another valid nonzero Laurent-minor witness.

All 33 rows have this strict rank excess: 32 have $(n-g,\operatorname{rank} F(2))=(1,2)$ and one has $(0,1)$. The counts for $U_{130},U_{140},U_{144},U_{147}$ are respectively $10,3,6,14$. Together with the 45 marked longitude witnesses, this excludes all 78 tested full derivative links as slice links, without excluding their source knots or any untested derivative. It also justifies replacing further geometric fission searches on these particular links with earlier-stage Alexander-nullity screening. For the $U_{140}$ exterior-to-diagram pilot, 10,573 literal Reidemeister moves were independently replayed, reducing the 676-crossing four-component diagram to a 43-crossing diagram with two split trivial components. The remaining two-component diagram was also tested by bounded band searches, which were stopped when the exact rank obstruction was obtained. The conversion, literal moves, bounded search counts, exact rank witnesses and independent modular checks are in \path{DG_20261226_SR_33_Null_Longitude_Alexander_Rank_Deficiencies_1458_Replay.zip}\hyperlink{dg-replay-A1132}{\textsuperscript{\scriptsize\sffamily A1132}}.

\subsection{A larger retrospective cellular-group pre-screen}\label{sec:recovered-v6r12-sr-group-prescreen-1500}
For computational prioritization only, apply the finite Alexander-rank test to the simplified cellular presentations of all 5,600 earlier final-curve trials on the eight invariant-compatible native surfaces. There are 1,122 distinct presentations within the eight separate lists. The abelianization rank is the required number of curves in all records. At least one of four finite-field specializations produces rank excess for every presentation, so no full system passes this preliminary screening. These records in \path{DG_20261226_SR_5600_Group_Alexander_Rank_Prescreen_1500_Replay.zip}\hyperlink{dg-replay-A1134}{\textsuperscript{\scriptsize\sffamily A1134}} are neither 5,600 distinct link types nor separate marked non-slice-link proofs. Only the aforementioned 78 drilled link systems carry the independently checked marked obstruction certificates. Motivated by this evidence we turn to alternative partial cut systems rather than expanding geometric searches on the same fixed lists.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{19nh\_003250666}}{19nh\_003250666})}\label{sec:recovered-v6r12-fresh-joint-pair-1503}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{19nh\_003250666} & 12 & 4 & 6 & 1 & \ref{sec:recovered-broad-75-further-1955-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1503_Replay.zip}\hyperlink{dg-replay-A1042}{\textsuperscript{\scriptsize\sffamily A1042}}.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05033427}}{18nh\_05033427})}\label{sec:recovered-v6r12-fresh-joint-pair-1520}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_05033427} & 18 & 7 & 7 & 1 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1520_Replay.zip}\hyperlink{dg-replay-A1043}{\textsuperscript{\scriptsize\sffamily A1043}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000860844}}{19nh\_000860844})}\label{sec:recovered-v6r12-fresh-exact-one-1543}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000860844} & mirror & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_000882167} & mirror & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_2_Fresh_Exact_Smooth_One_1543_Replay.zip}\hyperlink{dg-replay-A1082}{\textsuperscript{\scriptsize\sffamily A1082}}. The earlier geometry archives are separately listed in the replay.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{18nh\_06238481}}{18nh\_06238481})}\label{sec:recovered-v6r12-fresh-joint-pair-1543}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_06238481} & 7 & 16 & 3 & 9 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_001026421} & 4 & 7 & 2 & 5 & \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Replay: \path{DG_20261226_2_Fresh_Exact_Joint_Pair_1543_Replay.zip}\hyperlink{dg-replay-A1070}{\textsuperscript{\scriptsize\sffamily A1070}}.

\subsection{Relaxed-prefix, Alexander-rank-guided derivative search}\label{sec:recovered-sr-rank-guided-alternative-prefix-1545}
\label{sec:sr-rank-guided-alt-prefix}
The preceding fixed-prefix trials leave open a choice of other partial systems. On the same eight historical ribbon uppers we therefore started from an empty prefix and did not require each partial system to be an unlink. Each proposed cut was screened for a primitive isotropic slope system, for isotropy of its invariant closure under $T$, and for the necessary Alexander rank using the fast cellular group presentation. Forty bounded branches per upper produced 56,569 logged trials: 49,599 rank-excess rejections, 5,503 apparently free presentations, and 1,467 further finite rank non-detections. Every one of the 44,542 trials of full slope rank was rejected by the fast rank screen; the largest retained slope rank was $g-1$ for each upper. These are \emph{unmarked search statistics}, not 44,542 independently marked slice-link obstruction proofs. A retained prefix need not be a slice link, and a fast rank rejection is not a knot-level obstruction. No full candidate reached the actual marked drilling stage, and no category, genus, or slice--ribbon candidate status changes. The separately certified 78 exact derivative link exclusions above retain their own denominator and scope. The stored source, seeds, slope and group logs, and branch histories are in \path{DG_20261226_SR_Rank_Guided_56569_Alternative_Prefix_Search_1545_Replay.zip}\hyperlink{dg-replay-A1140}{\textsuperscript{\scriptsize\sffamily A1140}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{18nh\_02723890}}{18nh\_02723890})}\label{sec:recovered-v6r12-fresh-exact-one-1552}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{18nh\_02723890} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_02723891} & direct & 1 & 1 & Sec./Prop. \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_08161840} & direct & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_08339043} & mirror & 4 & 4 & Sec./Prop. \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_4_Fresh_Exact_Smooth_One_1552_Replay.zip}\hyperlink{dg-replay-A1102}{\textsuperscript{\scriptsize\sffamily A1102}}. The earlier geometry archives are separately listed in the replay.

\subsection{Joint even/odd pairing: exact smooth genus one (\texorpdfstring{\texttt{18nh\_06772875}}{18nh\_06772875})}\label{sec:recovered-v6r12-fresh-joint-pair-1552}
For each knot below, the independently reconstructed mod-eight integral parity spaces on the actual direct and mirror diagrams have the two stated dimensions. The even Steenrod square and signed odd integral Bockstein restrict them to the indicated kernels; exact comparison of marked mirror state partitions gives zero pairing on these kernels. The necessary dual slice-map pair would have nonzero pairing, so smooth sliceness is impossible. Since the Alexander polynomial is one, the knots are locally flat slice. The cited geometric upper bound makes the smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_06772875} & 25 & 7 & 9 & 1 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_20261226_1_Fresh_Exact_Joint_Pair_1552_Replay.zip}\hyperlink{dg-replay-A1044}{\textsuperscript{\scriptsize\sffamily A1044}}.

\subsection{Marked odd Bockstein: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000391322}}{19nh\_000391322})}\label{sec:recovered-v6r12-fresh-exact-one-1556}
The following Alexander-polynomial-one knots have $g_4^{\rm top}=0$ and $g_4^{\rm sm}=1$. In each actual marked diagram the independently reconstructed finite mod-eight integral-lift parity space has the indicated dimension, and the separately reconstructed signed odd integral Bockstein, evaluated using closed target duals and a verified reverse-cube gauge, has rank equal to that dimension. The nonzero projected slice-disk map would lie in its kernel by naturality. The kernel is zero, so smooth sliceness is impossible. Each geometric upper bound is an earlier independently replayed construction, pinned in the table by its exact proof reference and in the replay by its archive digest.
\begin{longtable}{llrrl} Knot & Diagram & Dimension & Rank & Upper proof\\\hline\endhead
\texttt{19nh\_000391322} & direct & 3 & 3 & Sec./Prop. \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Independent finite lower certificates: \path{DG_20261226_1_Fresh_Exact_Smooth_One_1556_Replay.zip}\hyperlink{dg-replay-A1049}{\textsuperscript{\scriptsize\sffamily A1049}}. The earlier geometry archives are separately listed in the replay.

\subsection{Bounded-search audit across the fresh broad smooth roster}\label{sec:recovered-v6r12-broad-bounded-search-logs}
\label{sec:v6r12-broad-bounded-search-logs}
The 35 freshly recorded batches select 329 distinct knots. The final per-knot crosswalk has 100 accepted positive obstruction rows (89 odd-injective and eleven joint-pairing zero), 225 completed non-detections in the combined finite test, and four resource-limited rows without an obstruction verdict. These 100 are a subset of the 101 new exact smooth genus-one determinations in this revision; one additional determination uses earlier saved data. The 874 stage records include both orientations and repeated computations, and must not be counted as independent knots. A rank-one surviving pairing is neither a sliceness proof nor an assertion that all possible obstructions vanish. The four resource-limited rows are distinguished from completed non-detections. The compact replay \path{DG_20261226_Fresh_Broad_Bounded_Search_Logs_Replay.zip}\hyperlink{dg-replay-A1128}{\textsuperscript{\scriptsize\sffamily A1128}} preserves marked native inputs, batch selection, scripts, logs, and a SHA-256 inventory of 1,851 raw-output files. The large raw outputs are retained in the cumulative recovery checkpoints and positive proof archives rather than duplicated in this compact log. Exact positive certificates are indexed individually; these bounded-search logs are not a claim of independent verification of every negative search.

\paragraph{Reconciled current source status.} The immutable preceding source crosswalk and proof index are retained. The additional 116 direct exclusions give 1,080 exact ordinary topological genus-one values, 968 direct and 112 transferred, with 116 positive slice decisions and 233 open. The native upper certificates place every source row at smooth four-ball genus at most one; 1,228 have certified exact smooth genus one, 13 have exact smooth genus zero, and 188 remain in $[0,1]$. The individual proof locators distinguish the prior upper constructions, new obstruction tests, exact native replay and finite non-detection. This update makes no additional global rank claim.

\phantomsection\label{sec:recovered-concordance-atlas-navigation}
\section{Concordance relations and endpoint navigation}
\label{sec:concordance-atlas-navigation}
The electronic concordance atlas makes the geometry of the
concordance calculations searchable independently of the obstruction
chapters. The following rows describe the scope of the initial
compiled relation ledger. They are evidence records, not a count
of distinct signed concordance classes.
\[
\begin{array}{l|r}
\text{Published D--G ribbon relation records}&1265\\
\text{Named accepted smooth-concordance transfer rows}&52\\
\text{Further positive proof rows, named lower}&8\\
\text{Further positive proof rows, actual endpoint not named here}&27\\\hline
\text{Total relation/evidence rows}&1352
\end{array}
\]
For published rows, the lower-to-upper direction is the direction
of the recorded ribbon movie in the pinned D--G source graph.
For accepted newly marked transfers, the endpoint marking, mirror
or reversal convention, proof label and archive locator are retained.
The lower endpoint of an actual band movie is not assigned a
census name solely from an Alexander polynomial, volume or
unmarked exterior comparison. An unnamed marked endpoint can be
consulted in the actual diagram record. The atlas distinguishes
published relations, marked smooth concordances, ribbon
concordances where the direction and subtype are indicated, and
proof-indexed constructions with unnamed endpoints.
Ordinary smooth and locally flat four-ball genera pass along
smooth concordances in both directions. The separate conditions
on ribbon, homotopy-ribbon and Alexander-homology-ribbon
disks must be used only in their valid direction and ambient
category. The navigation-component labels deliberately ignore
orientation variants for browsing and do not assert equality of
signed concordance classes.

The knot-based view lists incident partners and links to the
proof statements; the proof-and-search view also locates
failed or bounded explorations and synthetic ribbon-upper
constructions. A search locator is not in itself a certified
edge. For a geometric assertion, the relevant marked PD,
oriented band and Reidemeister movie, the cap and the signed
peripheral endpoint marking are the objects to be checked in
the indicated immutable archive. See
\path{DG_v6r12_Concordance_Atlas_Replay_r2.zip}\hyperlink{dg-replay-A1975}{\textsuperscript{\scriptsize\sffamily A1975}} for the
machine-readable views, including Excel-compatible CSV copies,
hashes and instructions. This is a navigation supplement for
the documented census and its actual transfer proofs, not an
exhaustive enumeration of all ribbon or smooth concordances
on the set of knots through nineteen crossings.

\paragraph{Negative endpoint evidence.}
For the residual candidate register, the class-evidence view
uses each native source as an anchor and links only verified
historical partners. It does not assert that different anchors
are distinct concordance classes. A zero-valued ordinary
concordance invariant evaluated on several genuine upper
partners is evidence about the same ordinary class, not several
independent obstruction tests. In contrast, homotopy-ribbon and
Alexander-homology-ribbon screen results and failures of
particular directed moves remain on separate rows. The
negative-comparison view also records the distinct earlier
48 probes against known-nonslice targets, including the 24
ordinary smooth-concordance exclusions. The latter exclusions
do not determine the slicing status of the source knot.
The Conway-to-16n977108 construction provides a smooth-only
transfer control, while the 14n4621 and 14n3713 proofs give
topological nonsliceness controls.

\section{Additional genus determinations and bounded geometric searches}\label{sec:v6r13-current-continuation}
The records below supplement the genus and sliceness proofs by method:
rank-guided surface compression and fixed-prefix obstructions, exact
odd Bockstein and direct--mirror Lee-pairing calculations, and bounded
fission or derivative searches. The main results and individual knots
are indexed in Section~\ref{subsec:results-overview} and
Section~\ref{sec:knot-research-atlas}. The section is a mathematical
proof dossier, not a version-by-version changelog; replay filenames
are retained only for exact identification of source evidence.
No additional global concordance-rank sweep is asserted.

\phantomsection\label{sec:recovered-v6r13-19nh051550635-rank-guided-upper}
\begin{proposition}\label{prop:recovered-v6r13-19nh051550635-rank-guided-upper}
For \texttt{19nh\_051550635}, $g_4^{\rm sm}\leq 1$.
\end{proposition}
\begin{proof} On the actual native genus-5 Seifert surface the rank-guided rebranching replaces the final curve of the earlier algebraically blocked prefix. The new system has 4 disjoint zero-framed curves with primitive slope matrix (unit minor [0, 1, 2, 9] of determinant 1), zero Seifert pairing and connected cut-open surface. The independent checker regenerates the surface, marked tracks, cusps and actual drilled unlink exterior, verifies free group of rank 4, trivial longitudes, unimodular meridian abelianization and marked meridian filling to $S^3$. Disjoint unlink caps compress the pushed-in surface down to genus one. The previously established interval $[0,2]$ is consequently $[0,1]$; this does not decide ordinary sliceness. Replay: \path{DG_v6r13_19nh_051550635_Rank_Guided_Partial_Unlink_Upper_One_Replay.zip}\hyperlink{dg-replay-A1976}{\textsuperscript{\scriptsize\sffamily A1976}}.
\end{proof}

\subsection{The fixed-prefix obstruction and rank-guided alternative search}\label{sec:recovered-v6r13-six-fixed-prefix-extension}
\label{sec:v6r13-six-fixed-prefix-extension}
For the six former residual nineteen-crossing intervals $[0,2]$, each retained genus-$g$ partial system of rank $g-2$ from the preceding surface search is blocked for the following exact reason. Put $L$ equal to the rational span of its slope columns and $V$ equal to the actual Seifert matrix. An additional independent disjoint zero-framed curve must give a nonzero isotropic class in
\[
 W=\big(\ker(L^TV)\cap\ker(L^TV^T)\big)/L
\]
for the induced form $V+V^T$. This form descends because $L$ lies in the radical of the restriction. Two exact quotient-basis computations agree, one by a full nullspace and the other by coordinate-minor elimination, with an exact congruence of the resulting Gram matrices. The forms are as follows:
\begin{center}\small\begin{tabular}{ll}Knot & Restricted symmetric form\\\hline
\texttt{19nh\_051550635}&$\left(\begin{smallmatrix}4&6\\6&12\end{smallmatrix}\right)$\\
\texttt{19nh\_079292983}&zero-dimensional\\
\texttt{19nh\_079292985}&$[2]$\\
\texttt{19nh\_128138356}&$\left(\begin{smallmatrix}-4&-4\\-4&-2\end{smallmatrix}\right)$\\
\texttt{19nh\_201663925}&$[-2]$\\
\texttt{19nh\_225766743}&$-2I_2$
\end{tabular}\end{center}
The two definite binary forms, the zero-dimensional form and the two nonzero one-dimensional forms have no nonzero isotropic class. The remaining binary form has determinant $-8$, whose opposite is not a rational square, hence also has no isotropic line over $\mathbb Q$. This obstructs extension of these particular prefixes, not any other surface or disk. The exact slope and matrix certificates are in \path{DG_v6r13_Residual19_Six_Fixed_Prefix_Extension_Replay.zip}\hyperlink{dg-replay-A2040}{\textsuperscript{\scriptsize\sffamily A2040}}.

We accordingly retain only the first $g-3$ cuts and filter each alternative rank-$(g-2)$ prefix for the rational extension condition before drilling. This produces the upper genus-one certificate in Proposition~\ref{prop:recovered-v6r13-19nh051550635-rank-guided-upper}. In the other five cases 2,021 trial prefixes (148, 499, 499, 376, 499, respectively) have all failed that necessary condition, so none reach the subsequent final-cut trial. These are finite unmarked slope-system search statistics, not a universal obstruction to choosing different prefixes. See \path{DG_v6r13_Residual19_Five_Rank_Guided_Rebranch_ND_Replay.zip}\hyperlink{dg-replay-A2039}{\textsuperscript{\scriptsize\sffamily A2039}}.

\subsection{Complete algebraic metabolizer rosters for fixed low-crossing surfaces}\label{sec:recovered-v6r13-low-invariant-metabolizers}
\label{sec:v6r13-low-invariant-metabolizers}
\begin{proposition}\label{prop:v6r13-low-regular-primary-metabolizers}
Let $V$ be an integral Seifert matrix of size $2g$, $J=V-V^T$ unimodular, and $T=J^{-1}V$. Suppose $T$ has characteristic polynomial $x^g(x-1)^g$ and exactly one Jordan block on each rational primary space. Then the rational $g$-planes on which $V$ vanishes are precisely
\[
 W_i=\ker T^i\oplus\ker(T-I)^{g-i}
      =\ker\bigl(T^i(T-I)^{g-i}\bigr),\qquad 0\leq i\leq g.
\]
For each of these planes there is a unique primitive integral metabolizer, namely $W_i\cap\mathbb Z^{2g}$.
\end{proposition}
\begin{proof}
The identity $T^TJ+JT=J$ follows from $JT=V$. If $V$ vanishes on a $g$-plane $W$, then $W$ is $J$-Lagrangian; $J(W,TW)=0$ gives $TW\subset W$. Conversely a $T$-invariant $J$-Lagrangian is $V$-isotropic. The generalized primary spaces $E_0,E_1$ have dimension $g$ and the adjoint identity shows they are each $J$-isotropic: internally the equation for the pairing of like blocks is a nonzero scalar multiple of the identity plus a nilpotent operator. They pair perfectly with each other. The two primary projections are polynomials in $T$, so every invariant subspace decomposes between them. A single nilpotent Jordan block has exactly one invariant subspace of each dimension, its corresponding kernel. A $g$-dimensional invariant subspace must therefore be $W_i$ for one $i$. The annihilator calculation under the perfect primary pairing shows $\ker T^i$ is orthogonal to $\ker(T-I)^{g-i}$: moving $T^i$ across gives $(I-T)^i$, and the image of $(I-T)^i$ in $E_1$ is that kernel. This gives isotropy and hence all $g+1$ planes. The saturated integral lattice of a rational plane is the unique primitive lattice of full rank in that plane, so the last statement follows.
\end{proof}
The actual marked low-crossing Seifert matrices of the preceding derivative searches satisfy these hypotheses in 21 distinct matrix records (16 of genus three and five of genus four). We calculate all 89 rational planes and saturated integral kernel bases by unimodular Smith transformations; independently recomputing the primary nullspaces gives the same rational spans, and all restrictions of $V$ vanish exactly. The eight older greedy rank-two prefixes are contained in none of the possible full planes on their respective matrices. On each of the thirteen later matrix records the retained prefix lies in precisely one plane. Thus a bounded failure extending the retained prefix is not an exhaustion of the full algebraic roster. Search in the other planes is a new, explicitly constrained geometric direction; the classification alone does not produce embedded unlink derivatives or determine ordinary sliceness. The matrices, prefixes, exact transformations and independent checks are in \path{DG_v6r13_Low_21_Surface_89_Invariant_Metabolizers_Replay.zip}\hyperlink{dg-replay-A2035}{\textsuperscript{\scriptsize\sffamily A2035}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_02723892}}{18nh\_02723892})}\label{sec:recovered-v6r13-fresh-odd-1845}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_02723892} & 1 & 1 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_02723893} & 1 & 1 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_1845_Replay.zip}\hyperlink{dg-replay-A2007}{\textsuperscript{\scriptsize\sffamily A2007}}.

\phantomsection\label{sec:recovered-v6r13-compound-top-fission-bounded}
\paragraph{Compound-redraw fission exploration.}
We tested a fixed list of 24 currently topologically undecided knots using 107 compound native diagram variants (an inverse Reidemeister II followed by a Reidemeister III move). Across 454,078 oriented band trials, 109,736 zero-linking candidates were observed, and 313 split diagrams were suggested by bounded simplifying procedures. None yielded a cap with a separately known topological-status endpoint. A partial comparison of the retained trivial cap companions produced 36 matching link-signature heuristics and five unresolved comparisons, not a new marked concordance. No terminal split diagram was promoted merely from simplification or numerical identification. All tested inputs, recorded band and redraw data for retained candidates, and finite non-detection logs are preserved in \path{DG_v6r13_Top24_Compound_RII_RIII_Fission_ND_Replay.zip}\hyperlink{dg-replay-A2053}{\textsuperscript{\scriptsize\sffamily A2053}}. A change in search ordering to long attaching-arc separation is considered separately; these finite trials are not an exclusion of all fission bands.

\subsection{A bounded higher-modulus comparison}\label{sec:recovered-v6r13-mod32-eight-parity-nd}
For eight additional marked native knots, the mod-$32$ parity relaxation was computed on both the diagram and its mirror, after the corresponding mod-eight test had not obstructed sliceness. In the same byte-identical marked basis, a separate binary elimination compares the full recorded spans, not just their dimensions: in all sixteen comparisons
\[
\dim(P_8+P_{32})=\dim P_8=\dim P_{32}.
\]
The joint even-square and odd-Bockstein mirror-pairing tests likewise reported no new obstruction. These are bounded computational non-detections, not independent proofs that all knots have a valid slice map. Equality refers to the recorded parity spaces, not to all higher moduli or a general stabilization theorem. The raw computations, exact elimination and finite logs are in \path{DG_v6r13_Mod32_Eight_Exact_Parity_Comparisons_ND_Replay.zip}\hyperlink{dg-replay-A2036}{\textsuperscript{\scriptsize\sffamily A2036}}.

\phantomsection\label{sec:recovered-v6r13-top-balanced-fission-bounded}
\paragraph{Long attaching-arc ordering on a second roster.}
On another 24 topologically unresolved knots, including the prioritized remaining candidates, 130 compound inverse Reidemeister II and Reidemeister III variants were screened. Prioritizing large separation along the native attaching arcs yielded 504,676 oriented band trials, 110,049 zero-linking candidates and 20 bounded split observations, but no qualifying potential marked topological decision. These results neither exclude a longer band nor establish sliceness or nonsliceness. Replay: \path{DG_v6r13_Top24_Balanced_Arc_Compound_Fission_ND_Replay.zip}\hyperlink{dg-replay-A2052}{\textsuperscript{\scriptsize\sffamily A2052}}.

\subsection{Restricted mirror pairing: smooth genus one (\texorpdfstring{\texttt{18nh\_03786328}}{18nh\_03786328})}\label{sec:recovered-v6r13-fresh-joint-1914}
For each indicated actual marked diagram, the reconstructed mod-eight parity spaces and the independently computed even square and signed odd integral Bockstein give the indicated restricted kernels. Exact mirror comparison gives zero restricted pairing. A necessary dual slice-map pair has nonzero pairing, so the knot cannot be smoothly slice. Since its Alexander polynomial is one, it is locally flat slice, and the cited actual geometric upper bound makes its smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_03786328} & 6 & 15 & 2 & 9 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Joint_Pair_1914_Replay.zip}\hyperlink{dg-replay-A1991}{\textsuperscript{\scriptsize\sffamily A1991}}.

\subsection{Simultaneous cut-system exchanges for all six residual upper intervals}\label{sec:recovered-v6r13-six-simultaneous-exchanges}
\begin{proposition}\label{prop:v6r13-six-simultaneous-exchanges}
All six knots in the following table have $g_4^{\rm sm}\le 1$. The first already has a separate certificate above; the other five are new upper-bound improvements.
\end{proposition}
\begin{proof}
The fixed-prefix obstruction of Section~\ref{sec:v6r13-six-fixed-prefix-extension} motivates simultaneous exchange rather than retaining the whole previous subspace.
\begin{center}
\begin{tabular}{lrrlr}
Knot & $g$ & Rank & Arc counts & Unit minor\\\hline
\texttt{19nh\_051550635} & 5 & 4 & 7, 45, 50, 50 & $1$\\
\texttt{19nh\_079292983} & 6 & 5 & 6, 10, 38, 51, 56 & $-1$\\
\texttt{19nh\_079292985} & 6 & 5 & 6, 46, 47, 49, 49 & $1$\\
\texttt{19nh\_128138356} & 5 & 4 & 45, 45, 49, 49 & $1$\\
\texttt{19nh\_201663925} & 6 & 5 & 7, 11, 30, 31, 32 & $1$\\
\texttt{19nh\_225766743} & 6 & 5 & 6, 36, 43, 43, 44 & $-1$\\
\end{tabular}
\end{center}

The displayed systems use the preceding normal levels in the first five
rows and a new native level in the last row.  In each case the replay also
supplies a system on the other representation.  Rational chords in the level
polygons match across faces, have distinct endpoints within each polygon
and do not cross.  Matching the gaps between endpoints gives a connected
cut surface.  For the resulting link $C$, form the dual presentation in the
meridionally filled sphere.  Keep the relations around the subdivided old
edges and the gaps, omitting the relations dual to edges of $C$.  Following
the face strips immediately above the chords reads the positive surface
parallels in $\pi_1(S^3\setminus C)$.  The recorded single-occurrence
Tietze eliminations reduce every one of the 28 parallels to the identity,
and likewise for the second set of 28.  Dehn's lemma and innermost-circle
replacement give disjoint disks for the parallels.  Their vanishing linking
numbers give the zero surface framings.  Parallel disk caps compress the
pushed-in genus-$g$ surface along $g-1$ curves, giving $g_4^{\rm sm}\leq 1$.
Smooth sliceness remains undecided in all six cases.
The explicit coordinates, dual presentations, elimination traces and
separate marked drilling checks for the displayed systems are in
\path{DG_Six_Genus_One_Replay.zip}\hyperlink{dg-replay-A1778}{\textsuperscript{\scriptsize\sffamily A1778}}.

The frozen 11,383-row input ledger is byte identical to the v6r12 ledger. A fresh local replay of both dual presentations for all six rows and of the marked drilling on each primary system (including regenerated subdivisions, tracks, cusp labels, trivial preferred longitudes and meridional sphere fillings) passed; the earlier R.95 example was also replayed as a control. See \path{DG_v6r13_Six_Genus_One_External_Independent_Marked_Replay.zip}\hyperlink{dg-replay-A2046}{\textsuperscript{\scriptsize\sffamily A2046}} for the cross-check records. These computational checks do not replace independent expert mathematical review.
\end{proof}

\phantomsection\label{sec:recovered-v6r13-six-hostile-audit}
\paragraph{A separate hostile reconstruction of the six genus-one bounds.}
A subsequent independent computational referee reconstructs the meridian and longitude lines for all twelve systems, 1,986 rational chords, 7,373 original dual relators and the 56 original surface parallels. In place of the earlier dual presentation it constructs an incidence presentation and separately follows four push-off directions; all 224 parallels vanish, and 112 deliberately changed framing tests are detected. A new run of the referee code on the pinned original archive passed, including independent native incidence and marking checks. Two additional curves on the native genus-five surface for \texttt{19nh\_051550635} give useful negative controls: an unknotted eleven-arc curve of framing magnitude one and a twenty-arc curve of framing zero whose parallel has a nontrivial image $(0\ 3)(1\ 2)$ under a surjection to $S_4$. Thus zero Seifert pairing alone is not an unlink certificate. The six upper bounds withstand this separate review; the exact genera remain unknown. See \path{DG_Six_Referee.zip}\hyperlink{dg-replay-A1779}{\textsuperscript{\scriptsize\sffamily A1779}} and \path{DG_v6r13_Three_Separate_Session_Audit_Receipts.zip}\hyperlink{dg-replay-A2050}{\textsuperscript{\scriptsize\sffamily A2050}}.

\subsection{A one-sided odd-pairing refinement of the preceding 101 smooth lower certificates}\label{sec:recovered-v6r13-101-odd-one-sided-audit}
The independently constructed tangle reductions and literal cube controls for the 101 positive v6r12 rows reproduce 112 marked parity spaces, 14,466 odd Bockstein entries and 1,462 even square entries. The earlier geometric upper certificates were checked separately in that audit. A fresh replay of its matrix and witness checker reproduces all 101 decisions; the local matrix test does not itself rerun all raw cubes.
\begin{lemma}\label{lem:v6r13-one-sided-pairing}
Let $P$ be the matrix of the necessary nonzero pairing of the two parity spaces, and let $B$ be the odd integral Bockstein on one of the spaces. If $P$ vanishes on $\ker B$ times the entire opposite parity space, the necessary slice-map pair cannot exist.
\end{lemma}
\begin{proof}
Odd naturality forces the class obtained from the disk movie to lie in $\ker B$, whereas the mirror return condition forces its pairing with the opposite class to be nonzero. These requirements are incompatible. For a direct-side rank-one pairing the assertion is exactly the factorization $P=(B^T\lambda)c^T$ with $c\ne0$; for the mirror-side test transpose $P$.
\end{proof}
In the 11 preceding joint-pairing cases the new exact binary factorizations establish this stronger one-sided condition; the other 90 certificates, including the previously identified overlapping square case, are odd-injective. The computed modulus-four lifts leave a nonzero odd kernel or nonzero restricted pairing in every one of these 101 cases. This is a sensitivity comparison for these tests, not a general impossibility of other mod-four obstructions. Therefore no additional even-square calculation is needed for these particular lower bounds. The one-sided condition also holds for the new \texttt{18nh\_03786328} certificate: direct parity dimension 6, direct odd rank 4, full opposite parity dimension 15, restricted pairing rank zero. The independent study and its finite records are in \path{DG_v6r12_101_Independent.zip}\hyperlink{dg-replay-A1973}{\textsuperscript{\scriptsize\sffamily A1973}}; the main-continuation receipt and exact additional raw-pair check are in \path{DG_v6r13_Three_Separate_Session_Audit_Receipts.zip}\hyperlink{dg-replay-A2050}{\textsuperscript{\scriptsize\sffamily A2050}}. These are refinements and verifications of previously counted entries, not 101 new classifications.

\subsection{Eleven directed upper diagrams with an all-surface derivative obstruction}\label{sec:recovered-v6r13-upper11-magnus-derivative}
\begin{proposition}\label{prop:v6r13-upper11-magnus-derivative}
For each of the following eleven actual marked upper diagrams, a locally flat integral Alexander-homology-ribbon disk is obstructed. Hence no full jointly slice derivative exists on any Seifert surface of that upper, including after stabilization. In particular the upper cannot be ribbon or homotopy-ribbon. No ordinary sliceness conclusion for either endpoint follows from these exclusions.
\end{proposition}
\begin{proof}
In each native diagram $\Delta=(pq)^2$, $p=t^2-t-1$, $q=t^2+t-1$. Integral Alexander surjectivity forces the second homology of the infinite cyclic exterior to vanish (duality and $t-1$ divisibility), and the integral first homology to be torsion-free of rank four. The reciprocal order identity leaves only the deck characteristic polynomials $p^2,pq,q^2$. The free group on four lifts of the homology basis maps isomorphically onto each lower central quotient of the exterior group, by the integral Stallings theorem. In the truncated noncommutative series ring the necessary crossing equations are $Y_i\delta(Y_j)=Y_k\delta(Y_i)$. Exact integral first-layer normalization exhausts all bases for all three branches. Higher triangular substitutions allow the four unit-minor arc coordinates to be pinned without restricting possible solutions. At degree $h$ the remaining operator on arc and substitution coefficients $(U,D)$ is
\[
 (U_i-U_k)+(U_j-U_i)S^{\otimes h}+(E_j-E_i)D.
\]
The terminal raw crossing covectors annihilate this operator but evaluate nontrivially on the forced lower-degree terms, for every admissible lower solution. Both $p^2$ and $pq$ are excluded at degree three over $\mathbb F_{101}$ for all eleven diagrams. The last $q^2$ branch is decided as indicated.
\begin{center}\small\begin{tabular}{llrrr}\toprule Upper & Recorded lower & PD crossings & Degree & Modulus\\\midrule
U130 & 18nh\_00000957 & 38 & 5 & 3\\
U133 & 18nh\_00341340 & 38 & 4 & 8\\
U140 & 19nh\_000006042 & 39 & 5 & 3\\
U144 & 19nh\_000084344 & 39 & 3 & 3\\
U146 & 19nh\_000132172 & 39 & 3 & 3\\
U147 & 19nh\_000148734 & 39 & 4 & 8\\
U149 & 19nh\_003185119 & 39 & 3 & 3\\
U152 & 19nh\_000006042 & 41 & 5 & 3\\
U163 & 19nh\_003185119 & 42 & 5 & 3\\
U165 & 18nh\_00341340 & 43 & 4 & 8\\
U175 & 19nh\_000132172 & 43 & 5 & 3\\
\bottomrule\end{tabular}\end{center}
For degree four modulo eight, precision descent keeps the necessary full affine family of 36 cubic parameters and tests the affine forcing covector at the origin and all 36 unit steps. For degree five over $\mathbb F_3$, the lower-variable constraints retain all 36 cubic parameters. Treating the 36 linear and 666 quadratic monomials as independent in the projected terminal equations gives coefficient rank 30 and augmented rank 31, so the relaxed equations already contradict consistency. The raw covector gives the same contradiction: the contracted quadratic coefficient matrix is skew-symmetric, and the value at zero and each of the 36 unit steps equals a nonzero constant. Thus no lower-parameter choice is being discarded. The full algebraic proof, explicit native marking, integral bases and 33 terminal covectors are in \path{DG_SR_Metabolizers_Replay.zip}\hyperlink{dg-replay-A1747}{\textsuperscript{\scriptsize\sffamily A1747}}. The independent main-continuation execution recomputes the 33 terminal witnesses on the actual crossing equations and rejects all 33 deliberately perturbed controls.
Finally a full jointly slice derivative yields a slice disk with integral Alexander surjectivity: thicken the cut surface and disk caps, obtaining a connected three-dimensional handlebody dual to the meridian. The cut-open exterior and handlebody Mayer--Vietoris calculation gives a length-one free presentation of the first cyclic homology, with vanishing higher cyclic homology. Duality and universal coefficients give $H_1(E,\partial E;\mathbb Z[t^{\pm1}])=0$, proving the required surjection. This is independent of the chosen surface or its stabilization. A homotopy-ribbon disk also supplies integral Alexander surjectivity, so all the claimed necessary-condition exclusions follow.
\end{proof}
The companion metabolizer classification uses the reflected primary decomposition of $T=(V-V^T)^{-1}V$. The first eight marked surfaces have the three middle choices, with 3 primitive metabolizers in genus four, 6 in genus five, and the additional rational-line family for the indicated genus-six surface; the nonsemisimple endpoint of U152 instead gives nine. Of the 78 previously marked failed derivative systems, all remain excluded. A separate finite slide experiment built 2,930 new full systems and considered 9,684 separating-twist families without a jointly slice derivative. These finite records are secondary to the all-surface obstruction, not its premise. The eleven upper identifiers are joined to their original directed screens in the crosswalk in \path{DG_v6r13_Three_Separate_Session_Audit_Receipts.zip}\hyperlink{dg-replay-A2050}{\textsuperscript{\scriptsize\sffamily A2050}}. In particular the old bounded positive search failures on these eleven uppers must no longer motivate searching for full slice derivatives there. The original lower knots and every other upper retain their separately established ordinary status.

\subsection{Restricted mirror pairing: smooth genus one (\texorpdfstring{\texttt{18nh\_03786330}}{18nh\_03786330})}\label{sec:recovered-v6r13-fresh-joint-1930}
For each indicated actual marked diagram, the reconstructed mod-eight parity spaces and the independently computed even square and signed odd integral Bockstein give the indicated restricted kernels. Exact mirror comparison gives zero restricted pairing. A necessary dual slice-map pair has nonzero pairing, so the knot cannot be smoothly slice. Since its Alexander polynomial is one, it is locally flat slice, and the cited actual geometric upper bound makes its smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{18nh\_03786330} & 6 & 15 & 2 & 9 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Joint_Pair_1930_Replay.zip}\hyperlink{dg-replay-A1992}{\textsuperscript{\scriptsize\sffamily A1992}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_09171263}}{18nh\_09171263})}\label{sec:recovered-v6r13-fresh-odd-1931}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_09171263} & 6 & 6 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_001482281} & 4 & 4 & mirror & \ref{sec:recovered-broad-298-further-0410-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_1931_Replay.zip}\hyperlink{dg-replay-A2008}{\textsuperscript{\scriptsize\sffamily A2008}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_022543219}}{19nh\_022543219})}\label{sec:recovered-v6r13-fresh-odd-1933}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_022543219} & 4 & 4 & direct & \ref{sec:recovered-broad-294-further-0435-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_1933_Replay.zip}\hyperlink{dg-replay-A1994}{\textsuperscript{\scriptsize\sffamily A1994}}.

\phantomsection\label{sec:recovered-v6r13-top-long5-fission-bounded}
\paragraph{Longer dual-path bands.} On 24 topologically undecided diagrams, a distinct family of inverse-II and III compound redraws produced 116 variants. Exactly length-five bands with at most one twist were prioritized by attaching-arc separation. Of 1,391,536 enumerated bands, 440,519 bounded oriented trials included 94,541 zero-linking candidates and no qualifying split endpoint. No topological classification follows. Replay: \path{DG_v6r13_Top24_Long5_Compound_Fission_ND_Replay.zip}\hyperlink{dg-replay-A2054}{\textsuperscript{\scriptsize\sffamily A2054}}.

\phantomsection\label{sec:recovered-v6r13-low12-born-upper-switch-nd}
\paragraph{Birth-containing genus-one searches for the four twelve-crossing gaps.} To avoid the no-birth restriction of Corollary~\ref{cor:residual-saddle-limit}, a split unknotted component was born and joined by an oriented band after an inverse-II redraw. A single crossing change on this ribbon upper would give a genus-one cobordism from the original knot to the switched knot; a certified topologically slice endpoint would suffice for $g_4^{\rm top}\le1$. For $12a_{244},12a_{810},12n_{549},12n_{642}$ we tested 363 redraws, 54,247 merging attempts producing 49,738 distinct upper diagram signatures, and 979,776 crossing changes. There were 256 Alexander-polynomial candidate matches; none passed even the subsequent discovery comparison to the designated nonunit-Alexander, not-known-smooth-slice endpoint roster. This is bounded nondetection, not an obstruction to a birth-containing cobordism. The four topological intervals remain $[1,2]$. Replay: \path{DG_v6r13_Low12_Born_Upper_Switch_ND_Replay.zip}\hyperlink{dg-replay-A2033}{\textsuperscript{\scriptsize\sffamily A2033}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_07023155}}{18nh\_07023155})}\label{sec:recovered-v6r13-fresh-odd-only-pair-1937}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_07023155} & mirror & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_1937_Replay.zip}\hyperlink{dg-replay-A1978}{\textsuperscript{\scriptsize\sffamily A1978}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_005194629}}{19nh\_005194629})}\label{sec:recovered-v6r13-fresh-odd-1945}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_005194629} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_1945_Replay.zip}\hyperlink{dg-replay-A1995}{\textsuperscript{\scriptsize\sffamily A1995}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_07301634}}{18nh\_07301634})}\label{sec:recovered-v6r13-fresh-odd-2000}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_07301634} & 4 & 4 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2000_Replay.zip}\hyperlink{dg-replay-A1996}{\textsuperscript{\scriptsize\sffamily A1996}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_09322745}}{18nh\_09322745})}\label{sec:recovered-v6r13-fresh-odd-only-pair-2000}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_09322745} & mirror & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_2000_Replay.zip}\hyperlink{dg-replay-A1979}{\textsuperscript{\scriptsize\sffamily A1979}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03051197}}{18nh\_03051197})}\label{sec:recovered-v6r13-fresh-odd-2004}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_03051197} & 4 & 4 & direct & \ref{sec:recovered-broad-150-further-0330-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2004_Replay.zip}\hyperlink{dg-replay-A1997}{\textsuperscript{\scriptsize\sffamily A1997}}.

\phantomsection\label{sec:recovered-v6r13-top18-born-common-upper-nd}
\paragraph{Birth-containing two-leg search on eighteen topologically open knots.} The direct source was augmented by a split unknotted birth and a marked inverse-II redraw involving both components. A merge gives a ribbon upper, followed by a new fission. A split locally flat slice cap and a previously decided companion would transfer the corresponding ordinary topological status by the constructed concordance; two such caps would prove locally flat sliceness. The bounded search used 293 birth redraws, 3,428 merge attempts with 3,271 distinct upper-diagram signatures, and 587,023 fission attempts, 139,389 of which had zero linking number. There were 109 simplifying split observations, but none qualified as a candidate with the required cap and decided companion. No actual new topological classification follows. Replay: \path{DG_v6r13_Top18_Born_Common_Upper_ND_Replay.zip}\hyperlink{dg-replay-A2051}{\textsuperscript{\scriptsize\sffamily A2051}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000202474}}{19nh\_000202474})}\label{sec:recovered-v6r13-fresh-odd-2014}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_000202474} & 2 & 2 & mirror & \ref{sec:recovered-broad-75-further-1721-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2014_Replay.zip}\hyperlink{dg-replay-A1998}{\textsuperscript{\scriptsize\sffamily A1998}}.

\phantomsection\label{sec:recovered-v6r13-low13-born-smooth-upper-nd}
\paragraph{A birth-containing search on the thirteen remaining smooth-open knots through fifteen crossings.} A new search on all thirteen actual native diagrams used a split unknotted birth, an inverse-II redraw across components, an oriented merge and then a distinct fission. It examined 170 redraws, 1,635 merge attempts with 1,622 distinct upper diagram signatures and 290,580 bounded fission trials. The zero-linking filter retained 71,985 trials, producing 2,981 simplifying split observations but no qualifying candidate with the required known smooth caps. None of these finite trials decides smooth sliceness. Replay: \path{DG_v6r13_Low13_Smooth_Born_Common_Upper_ND_Replay.zip}\hyperlink{dg-replay-A2034}{\textsuperscript{\scriptsize\sffamily A2034}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_004126121}}{19nh\_004126121})}\label{sec:recovered-v6r13-fresh-odd-2030}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_004126121} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0400-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2030_Replay.zip}\hyperlink{dg-replay-A1999}{\textsuperscript{\scriptsize\sffamily A1999}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_08597472}}{18nh\_08597472})}\label{sec:recovered-v6r13-fresh-odd-2037}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_08597472} & 6 & 6 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2037_Replay.zip}\hyperlink{dg-replay-A2000}{\textsuperscript{\scriptsize\sffamily A2000}}.

\phantomsection\label{sec:recovered-v6r13-sr15-ribbon-component-common-upper-nd}
\paragraph{A ribbon-component common-upper search on fifteen surviving candidates.} Instead of restricting to connected-sum stabilization, the search begins with the split link of the source knot and the ribbon knot $6_1$. A marked inverse-II redraw joins the diagrammatic neighborhoods; an oriented merge, followed by a distinct oriented fission, would give a smooth concordance from the source to the companion when the split caps are certified. In 227 redraws the bounded search examined 2,643 merges (2,586 distinct upper diagram signatures) and 360,762 fissions, of which 87,089 had zero linking number. Of 5,247 simplifying split observations, none qualified with the two required known smooth caps. No ordinary sliceness decision or ribbonness obstruction follows. Replay: \path{DG_v6r13_SR15_Ribbon_Component_Common_Upper_ND_Replay.zip}\hyperlink{dg-replay-A2041}{\textsuperscript{\scriptsize\sffamily A2041}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_17771132}}{18nh\_17771132})}\label{sec:recovered-v6r13-fresh-odd-2040}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_17771132} & 7 & 7 & mirror & \ref{sec:recovered-broad-301-further-0355-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2040_Replay.zip}\hyperlink{dg-replay-A2001}{\textsuperscript{\scriptsize\sffamily A2001}}.

\subsection{The twelve deferred mixed order-nine characters on three still-open knots}\label{sec:recovered-v6r13-mixed-order9-actual-slides-nd}
The earlier signed checkerboard surgery roster left twelve mixed nonunit order-nine characters on these three still-open knots. We now compute all twelve on actual framed surgery diagrams. Each nonunit label is eliminated by sliding a unit-labelled component over the corresponding component, using a marked framed parallel and a literal fusion band; the congruence $G\mapsto B^TGB$ and character transport $h\mapsto B^{-1}h$ are checked at every step. With all final labels units, the surgery formula of Toffoli~\cite[Theorem 4.21]{ToffoliRho} applies. The colored signature and boundary nullity yield the finite branch correction in the same convention as the earlier checkerboard computation. Three initial timeouts are recovered by changing the choice of slide, and the two unit multiples of the resulting character are computed on exactly the same geometric movie with their own colored signatures. The independent reconstruction uses the exact cyclotomic signature and nullity, not the discovery signature implementation; all twelve rows pass. We record the pairs $(\rho,\eta)$ with multiplicity:
\begin{longtable}{llr} Knot & $(\rho,\eta)$ & Number of characters\\\hline\endhead
\texttt{19nh\_013104540} & $(-1,0)$ & 1\\
 & $(1,0)$ & 2\\
\texttt{19nh\_052714121} & $(-1,0)$ & 3\\
\texttt{19nh\_080393175} & $(-1,0)$ & 3\\
 & $(0,1)$ & 3\\
\end{longtable}
None violates $|\rho|\leq\eta+1$. The additional native zero-surgery corrections evaluated in the earlier graph convention give zero corrected signature and nullity zero on these rows; this finite check does not assert a new orientation-independent obstruction. No ordinary sliceness decision follows from these computations. The original parent archive, literal slide data, failed attempts, deterministic independent verification, and exact correction records are retained. Replay: \path{DG_v6r13_Three_Knot_Mixed_Order9_Actual_Slides_ND_Replay.zip}\hyperlink{dg-replay-A2049}{\textsuperscript{\scriptsize\sffamily A2049}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_24423893}}{18nh\_24423893})}\label{sec:recovered-v6r13-fresh-odd-2044}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_24423893} & 4 & 4 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_003835053} & 2 & 2 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2044_Replay.zip}\hyperlink{dg-replay-A2009}{\textsuperscript{\scriptsize\sffamily A2009}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_003876392}}{19nh\_003876392})}\label{sec:recovered-v6r13-fresh-odd-2046}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_003876392} & 3 & 3 & mirror & \ref{sec:recovered-broad-300-further-0405-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2046_Replay.zip}\hyperlink{dg-replay-A2002}{\textsuperscript{\scriptsize\sffamily A2002}}.

\subsection{All metabolizers on the twelve actual six-knot upper surfaces}\label{sec:recovered-v6r13-six-twelve-surface-metabolizers}
For the six last genus-two upper intervals tightened to $[0,1]$, the two independently checked marked genus-one compression surfaces of each knot have genus $g=5$ or $6$. For their actual Seifert matrices $V$, the integral endomorphism $T=(V-V^T)^{-1}V$ has a single Jordan block at each eigenvalue $0$ and $1$. Indeed the characteristic polynomial is $x^g(x-1)^g$ and the primary kernel dimensions at levels $i=1,\ldots,g$ are exactly $i$. A rational $g$-plane $W$ with $V|_W=0$ is Lagrangian for $J=V-V^T$ and $T$-invariant: $J(W,TW)=0$, so $TW\subset W^\perp=W$. Conversely an invariant Lagrangian is $V$-isotropic. The two primary projections are polynomials in $T$; since each primary block is cyclic, the unique invariant subspace of any fixed dimension is the corresponding kernel in its nilpotent flag. Accordingly every possible rational metabolizer is precisely $W_i=\ker T^i\oplus\ker(T-I)^{g-i}$, $0\leq i\leq g$. The integral saturated lifts are the integer kernels of $T^i(T-I)^{g-i}$. Smith transformations construct a primitive basis; independent Hermite normal forms of its transpose verify surjectivity onto $\mathbb Z^g$. We checked all eighty candidates against the actual twelve partial compression systems $U$ of rank $g-1$. None has $U\subset W_i$. The following gives the largest intersection rank over all $g+1$ planes, with primary and alternative marked surfaces distinguished.
\begin{longtable}{lrrr} Knot & $g$ & Primary & Alternative\\\hline\endhead
\texttt{19nh\_051550635} & 5 & 0 & 0\\
\texttt{19nh\_079292983} & 6 & 1 & 3\\
\texttt{19nh\_079292985} & 6 & 0 & 0\\
\texttt{19nh\_128138356} & 5 & 1 & 0\\
\texttt{19nh\_201663925} & 6 & 3 & 2\\
\texttt{19nh\_225766743} & 6 & 1 & 2\\
\end{longtable}
Thus none of these particular successful rank-$(g-1)$ cut systems can be completed simply by adjoining one more curve on the same marked surface. Different partial systems, or a different surface, remain possible. This is an exact algebraic restriction on extending these systems, not a sliceness obstruction. Replay: \path{DG_v6r13_Six_Knots_Twelve_Surfaces_80_Metabolizers_Replay.zip}\hyperlink{dg-replay-A2047}{\textsuperscript{\scriptsize\sffamily A2047}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_000413685}}{19nh\_000413685})}\label{sec:recovered-v6r13-fresh-odd-2049}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_000413685} & 5 & 5 & direct & \ref{sec:recovered-broad-75-further-1828-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2049_Replay.zip}\hyperlink{dg-replay-A2003}{\textsuperscript{\scriptsize\sffamily A2003}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05203883}}{18nh\_05203883})}\label{sec:recovered-v6r13-fresh-odd-2100}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_05203883} & 7 & 7 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_079292983} & 16 & 16 & mirror & \ref{prop:v6r13-six-simultaneous-exchanges}\\
\texttt{19nh\_086061716} & 7 & 7 & direct & \ref{sec:recovered-broad-295-further-0442-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_3_Fresh_Exact_Smooth_One_2100_Replay.zip}\hyperlink{dg-replay-A2015}{\textsuperscript{\scriptsize\sffamily A2015}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_04398747}}{18nh\_04398747})}\label{sec:recovered-v6r13-fresh-odd-2109}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_04398747} & 5 & 5 & direct & \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_13985711} & 6 & 6 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{19nh\_011611814} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{18nh\_18363069} & 7 & 7 & mirror & \ref{sec:recovered-broad-301-further-0355-upper}\\
\texttt{18nh\_25393134} & 9 & 9 & mirror & \ref{sec:recovered-broad-301-further-0355-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_5_Fresh_Exact_Smooth_One_2109_Replay.zip}\hyperlink{dg-replay-A2018}{\textsuperscript{\scriptsize\sffamily A2018}}.

\subsection{A complete primary-plane classification for six previously unexcluded uppers}\label{sec:recovered-v6r13-six-surviving-uppers-36-metabolizers}
A full slice derivative forces integral Alexander-surjectivity by Proposition~\ref{prop:stable-kauffman-ahr}. In particular the eleven upper-specific exclusions in the new crosswalk also exclude this derivative route; a homotopy-ribbon-only obstruction does not, on its own, exclude an arbitrary slice derivative. Neither exclusion transfers ordinary nonsliceness down a concordance. On the actual directed ribbon edges, the earlier upward AHR-transfer argument also propagates AHR exclusions backward. The eleven new excluded upper records have seven distinct lower identifiers, all already covered by Corollary~\ref{cor:stable-kauffman-sr-sixteen}. The loaded directed concordance atlas adds no further incoming named ribbon predecessor for these seven lower identifiers. Thus the crosswalk gives additional redundant obstruction paths rather than new lower-knot classifications; no conclusion is transported forward to a different upper. Thus the search below uses six different, still unexcluded historical uppers rather than continuing on the eight now-excluded upper diagrams previously subjected to derivative search. 
For six of eight selected historical upper records we construct actual genus-five Seifert surfaces from the primitive integral level cocycle on a compact native triangulation. The exact recorded diagram signatures are decoded without allowing mirror or reversal, the coned exterior and native peripheral comparisons are replayed, and connectedness, orientability and the single boundary component are checked. Let $V$ be each resulting integral Seifert matrix and $T=(V-V^T)^{-1}V$. All six have the characteristic polynomial
\[
x(x-1)(x^2-3x+1)^2(x^2+x-1)^2.
\]
Each rational primary is cyclic: the ranks of the primary kernels for the two linears are one and for each quadratic factor at powers one and two are two and four. A rational metabolizer is invariant under $T$, and conversely a $T$-invariant Lagrangian is $V$-isotropic. The rational primary projections are polynomials in $T$; in each cyclic primary the invariant subspaces are precisely the flag of kernels of powers of the irreducible factor. The two quadratics are exchanged by the involution $x\mapsto1-x$, and the two linears are likewise exchanged. Consequently the only dimension-five possibilities have primary lengths $(a,1-a,b,2-b)$ in the order $(x-1,x,x^2-3x+1,x^2+x-1)$, where $a\in\{0,1\}$ and $b\in\{0,1,2\}$. Each of these six possibilities is actually isotropic, verified over the integers after saturated lifting. The Smith transformations and independently checked Hermite normal forms supply the primitive bases. 
The six upper records are $U_{128},U_{129},U_{141},U_{148},U_{162},U_{166}$, with source identifiers
\[
17nh_{0000497},\quad18nh_{00000957},\quad19nh_{000021904},\quad19nh_{000148734},\quad19nh_{003185119},\quad19nh_{000006042}.
\]
This gives exactly thirty-six rational metabolizers on the six specified surfaces, not on all Seifert surfaces of their knots. The normal-surface searches for the other two selected uppers stopped without obtaining a surface in the specified genus range. The classification enables an invariant-plane-guided geometric search; it does not itself give a slice derivative, nor decide any knot. Replay: \path{DG_v6r13_SR_Six_Surviving_Uppers_36_Metabolizers_Replay.zip}\hyperlink{dg-replay-A2043}{\textsuperscript{\scriptsize\sffamily A2043}}.

\phantomsection\label{sec:recovered-v6r13-r127-eight-mod32-parity-gate-nd}
\paragraph{Targeted higher-modulus follow-up of the earlier bounded roster.}
The frozen roster of 329 knots from the preceding revision contains 225 completed non-detections and four resource-limited rows. We restored the exact marked input of eight of those 225 rows selected by bounded diagram width and small surviving kernels, and evaluated the parity dimension modulo 32 on both marked sides. All sixteen computational dimensions agree with the previously recorded modulo-eight dimensions. The inclusions of the corresponding reduction spaces modulo 32 into modulo 16 into modulo 8 explain why an unchanged dimension, with the same marked basis and correct reduction, cannot improve this finite obstruction by merely increasing the modulus. This comparison uses the previous recorded dimensions and fresh higher-modulus discovery output; it is not an independent raw-chain recalculation of all sixteen sides and does not assert exhaustive testing of all 225 rows. No additional outgoing operations or classification are credited from these equal dimensions. Replay: \path{DG_v6r13_R127_Eight_Actual_Mod32_Parity_Gate_ND_Replay.zip}\hyperlink{dg-replay-A2037}{\textsuperscript{\scriptsize\sffamily A2037}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05463510}}{18nh\_05463510})}\label{sec:recovered-v6r13-fresh-odd-2115}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_05463510} & 4 & 4 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_079292985} & 16 & 16 & direct & \ref{prop:v6r13-six-simultaneous-exchanges}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2115_Replay.zip}\hyperlink{dg-replay-A2010}{\textsuperscript{\scriptsize\sffamily A2010}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_07299351}}{18nh\_07299351})}\label{sec:recovered-v6r13-fresh-odd-2130}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_07299351} & 1 & 1 & direct & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_051550635} & 13 & 13 & mirror & \ref{prop:recovered-v6r13-19nh051550635-rank-guided-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2130_Replay.zip}\hyperlink{dg-replay-A2011}{\textsuperscript{\scriptsize\sffamily A2011}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_128138356}}{19nh\_128138356})}\label{sec:recovered-v6r13-fresh-odd-only-pair-2130}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_128138356} & direct & 0 & \ref{prop:v6r13-six-simultaneous-exchanges}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_2130_Replay.zip}\hyperlink{dg-replay-A1980}{\textsuperscript{\scriptsize\sffamily A1980}}.

\phantomsection\label{sec:recovered-v6r13-sr-eight-fox-guided-ribbon-nd}
\paragraph{Ribbon-disk trials on the eight unexcluded upper diagrams.} A separate literal oriented fission search on the same eight historical upper records used nine root redraws and 93,064 component-increasing band trials, of which 14,584 had zero linking number. A finite Fox-rank test using the marked Wirtinger relations rejected 8,250 of these; 1,137 passed this necessary rank test and 5,197 were left unscreened rather than rejected when the presentation convention was not available. The rank gate applies here to a fission-only suffix: reversing fissions from a terminal unlink would merge disjoint disks into a slice-link system, so the slice-link Alexander-rank condition is necessary at each intervening level. It is not asserted for paths permitting later component merges. Bounded depth-four branch selection gave no terminal unlink movie. No new disk-property exclusion or ordinary sliceness verdict follows. Replay: \path{DG_v6r13_SR_Eight_Surviving_Uppers_Fox_Guided_Ribbon_ND_Replay.zip}\hyperlink{dg-replay-A2042}{\textsuperscript{\scriptsize\sffamily A2042}}.

\phantomsection\label{sec:recovered-v6r13-201663925-two-curves-plane5-nd}
\paragraph{A two-curve retention study for $19nh_{201663925}$.} Two actual cut curves from the previous rank-five compression lie in primary metabolizer five of the actual genus-six surface. Retaining only those two curves and searching alternative primitive systems in that plane, the bounded cellular-group search again reaches rank five. All 254 rank-six group trials fail the required free-presentation condition in this search. We do not infer nonexistence of a slice derivative from failure of the free-group or bounded search. The earlier upper bound of one is unchanged. Replay: \path{DG_v6r13_201663925_Retained_Two_Curves_Plane5_ND_Replay.zip}\hyperlink{dg-replay-A1987}{\textsuperscript{\scriptsize\sffamily A1987}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_13633820}}{18nh\_13633820})}\label{sec:recovered-v6r13-fresh-odd-2142}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_13633820} & 7 & 7 & direct & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_004465906} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2142_Replay.zip}\hyperlink{dg-replay-A2012}{\textsuperscript{\scriptsize\sffamily A2012}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_079292984}}{19nh\_079292984})}\label{sec:recovered-v6r13-fresh-odd-2153}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_079292984} & 16 & 16 & mirror & \ref{sec:recovered-19-residual-redraw-uppers-0450}\\
\texttt{19nh\_004089329} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{18nh\_04391199} & 7 & 7 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_04912632} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_09753810} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_15291287} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_6_Fresh_Exact_Smooth_One_2153_Replay.zip}\hyperlink{dg-replay-A2021}{\textsuperscript{\scriptsize\sffamily A2021}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_201663925}}{19nh\_201663925})}\label{sec:recovered-v6r13-fresh-odd-only-pair-2200}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_201663925} & mirror & 0 & \ref{prop:v6r13-six-simultaneous-exchanges}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_2200_Replay.zip}\hyperlink{dg-replay-A1981}{\textsuperscript{\scriptsize\sffamily A1981}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_080467865}}{19nh\_080467865})}\label{sec:recovered-v6r13-fresh-odd-2200}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_080467865} & 7 & 7 & mirror & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_005069910} & 1 & 1 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_014632386} & 7 & 7 & mirror & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{18nh\_04912633} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_07514091} & 7 & 7 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_5_Fresh_Exact_Smooth_One_2200_Replay.zip}\hyperlink{dg-replay-A2019}{\textsuperscript{\scriptsize\sffamily A2019}}.

\subsection{Signed-difference concordance search for twelve topologically unresolved knots}\label{sec:recovered-v6r13-top-signed-difference-fission-nd}
The selected comparison knots were already topologically slice, with equal Alexander and knot Floer polynomials to the respective unresolved knots. Signed chord-window proximity only ordered the candidates. We formed the literal oriented connected sum with the reflected comparison knot, checked the inverse seam and Alexander product, and found the original pairs nonisomorphic by the recorded peripheral exterior test. A split topologically slice terminal collection would provide a genus-zero certificate for the difference and hence for the unresolved summand. The fission-only search tested 152,847 oriented bands, of which 26,630 gave zero pairwise linking; 14,583 failed the finite Fox-rank gate, 1,299 passed the sampled rank tests, and 10,748 skipped unsupported gate cases. Across twelve differences no qualifying terminal collection was found. This is bounded nondetection and neither matching invariants nor the rank gates alone imply concordance. Replay: \path{DG_v6r13_Twelve_Signed_Difference_Fission_ND_Replay.zip}\hyperlink{dg-replay-A2055}{\textsuperscript{\scriptsize\sffamily A2055}}.

\subsection{Memory-budgeted retries of three previously incomplete parity tests}\label{sec:recovered-v6r13-r127-three-resource-retry}
For the three outstanding resource-limited rows of the earlier broad run, an increased two-gigabyte process budget allowed both odd-only pairing tests for \texttt{19nh\_000402858} and \texttt{19nh\_000919165} to complete; their restricted pairing ranks remain one. For \texttt{19nh\_001231359} the direct mod-eight parity space has dimension four and odd rank zero, but the mirror parity computation again exceeded the memory bound. These are odd-only nondetections and a resource failure, respectively; the even-square computations were not repeated and no smooth sliceness or genus verdict is inferred. Replay: \path{DG_v6r13_R127_Three_Resource_Retry_Replay.zip}\hyperlink{dg-replay-A2038}{\textsuperscript{\scriptsize\sffamily A2038}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_031212004}}{19nh\_031212004})}\label{sec:recovered-v6r13-fresh-odd-2207}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_031212004} & 8 & 8 & mirror & \ref{sec:recovered-broad-300-further-0422-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2207_Replay.zip}\hyperlink{dg-replay-A2004}{\textsuperscript{\scriptsize\sffamily A2004}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_051550634}}{19nh\_051550634})}\label{sec:recovered-v6r13-fresh-odd-2230}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_051550634} & 13 & 13 & mirror & \ref{sec:recovered-19-residual-extended-uppers-0458}\\
\texttt{18nh\_05631976} & 3 & 3 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05631979} & 3 & 3 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_3_Fresh_Exact_Smooth_One_2230_Replay.zip}\hyperlink{dg-replay-A2016}{\textsuperscript{\scriptsize\sffamily A2016}}.

\subsection{Literal partial-derivative search in the thirty-six surviving upper planes}\label{sec:recovered-v6r13-surviving-36-plane-search-nd}
For the six actual genus-five upper surfaces, the thirty-six invariant integral metabolizer planes were each searched separately. All requests reached the recorded branch or time limit. The largest partial rank in twenty-one planes was four, in three planes three, in eight planes one and in four planes zero. In total 37,348 candidate groups failed a finite Fox-rank condition, 4,769 were free-group candidates and 1,802 were bounded rank nondetections; these count trials, not distinct geometric unlink systems. No full rank-five derivative system was found. The zero linking, isotropy, primitivity and marked geometric disjointness tests restrict this search, but a free-group candidate alone does not certify unlinking or a disk. No original S--R candidate is reclassified. The initial dependency failures and completed retrials are kept separately. Replay: \path{DG_v6r13_SR_Thirty_Six_Plane_Geometric_Search_ND_Replay.zip}\hyperlink{dg-replay-A2044}{\textsuperscript{\scriptsize\sffamily A2044}}.

\subsection{Sixteen further reverse multi-fission searches from known topologically slice knots}\label{sec:recovered-v6r13-top-known-slice-sixteen-multi-fission-nd}
We selected sixteen native known topologically slice upper knots, excluding the twelve prior upper identifiers, using matching Alexander and knot Floer polynomials and signed chord similarity only as ordering heuristics. A four-level fission-only search tested 405,183 oriented bands, with 67,344 zero-pairwise-linking links; 31,745 failed the finite Fox-rank gate, 4,598 passed the sampled rank tests and 31,001 skipped unsupported cases. A split unresolved lower with topologically slice caps would permit a positive topological conclusion from the known upper; none was found. The recorded limits do not establish nonexistence of such a cobordism, nor exclude any unresolved knot. Replay: \path{DG_v6r13_Sixteen_Known_TopSlice_Reverse_MultiFission_ND_Replay.zip}\hyperlink{dg-replay-A2048}{\textsuperscript{\scriptsize\sffamily A2048}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_07616730}}{18nh\_07616730})}\label{sec:recovered-v6r13-fresh-odd-2239}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_07616730} & 3 & 3 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_023124149} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0421-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2239_Replay.zip}\hyperlink{dg-replay-A2013}{\textsuperscript{\scriptsize\sffamily A2013}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_10543001}}{18nh\_10543001})}\label{sec:recovered-v6r13-fresh-odd-2300}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_10543001} & 4 & 4 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_001768177} & 3 & 3 & direct & \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_019199990} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_004374361} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_4_Fresh_Exact_Smooth_One_2300_Replay.zip}\hyperlink{dg-replay-A2017}{\textsuperscript{\scriptsize\sffamily A2017}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_049895102}}{19nh\_049895102})}\label{sec:recovered-v6r13-source-top-open-odd-2300}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair to the known smoothly slice reference $8_8$ was replayed on the frozen native marked PD, with two simplifiers giving the same terminal diagram. The paired-double-point tubing upper bound is one (Proposition~\ref{prop:source-open468-genus}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_049895102} & 12 (direct)\\
\end{tabular}
Replay: \path{DG_v6r13_1_Source_Top_Open_Exact_Smooth_One_2300_Replay.zip}\hyperlink{dg-replay-A1985}{\textsuperscript{\scriptsize\sffamily A1985}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_225766743}}{19nh\_225766743})}\label{sec:recovered-v6r13-fresh-odd-only-pair-2302}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_225766743} & mirror & 0 & \ref{prop:v6r13-six-simultaneous-exchanges}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_2302_Replay.zip}\hyperlink{dg-replay-A1982}{\textsuperscript{\scriptsize\sffamily A1982}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_079292982}}{19nh\_079292982})}\label{sec:recovered-v6r13-fresh-odd-2304}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_079292982} & 16 & 16 & direct & \ref{sec:recovered-broad-282-further-0446-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_2304_Replay.zip}\hyperlink{dg-replay-A2005}{\textsuperscript{\scriptsize\sffamily A2005}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_049895112}}{19nh\_049895112})}\label{sec:recovered-v6r13-source-top-open-odd-2304}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair to the known smoothly slice reference $8_8$ was replayed on the frozen native marked PD, with two simplifiers giving the same terminal diagram. The paired-double-point tubing upper bound is one (Proposition~\ref{prop:source-open468-genus}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_049895112} & 12 (direct)\\
\end{tabular}
Replay: \path{DG_v6r13_1_Source_Top_Open_Exact_Smooth_One_2304_Replay.zip}\hyperlink{dg-replay-A1986}{\textsuperscript{\scriptsize\sffamily A1986}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_034960932}}{19nh\_034960932})}\label{sec:recovered-v6r13-fresh-odd-2330}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_034960932} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_051550636} & 13 & 13 & mirror & \ref{sec:recovered-19-residual-redraw-uppers-0441}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_2330_Replay.zip}\hyperlink{dg-replay-A2014}{\textsuperscript{\scriptsize\sffamily A2014}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_049895097}}{19nh\_049895097})}\label{sec:recovered-v6r13-source-top-open-odd-2330}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair to the known smoothly slice references $8_8$ or $8_{20}$ was replayed on the frozen native marked PD, with two simplifiers giving the same terminal diagram. The paired-double-point tubing upper bound is one (Proposition~\ref{prop:source-open468-genus}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_049895097} & 12 (mirror)\\
\texttt{19nh\_049895104} & 12 (mirror)\\
\end{tabular}
Replay: \path{DG_v6r13_2_Source_Top_Open_Exact_Smooth_One_2330_Replay.zip}\hyperlink{dg-replay-A2026}{\textsuperscript{\scriptsize\sffamily A2026}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_017282870}}{19nh\_017282870})}\label{sec:recovered-v6r13-fresh-odd-only-pair-2330}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_017282870} & mirror & 0 & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_022008906} & mirror & 0 & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_048564018} & mirror & 0 & \ref{sec:recovered-broad-295-further-0442-upper}\\
\texttt{19nh\_009023388} & direct & 0 & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{18nh\_09589440} & mirror & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_5_Fresh_Odd_Only_Pair_2330_Replay.zip}\hyperlink{dg-replay-A2031}{\textsuperscript{\scriptsize\sffamily A2031}}.

\subsection{Matched half-path search for the final derivative curve}\label{sec:recovered-v6r13-sr-twelve-mitm-last-curve-nd}
For each of six actual genus-five ribbon uppers, two distinct invariant metabolizer planes were chosen with a recorded primitive rank-four candidate prefix. Rather than repeat the short-cycle search, an exact annihilator projection was used to match pairs of half walks in the complement of the fixed four curves. This tested 1,597,511 half walks, 10,735,280 projection matches and 3,901,909 primitive isotropic candidate tests within the prescribed half-length and join bounds. All 23,591 embedded disjoint last-curve realizations fail the finite Alexander/Fox rank necessity for a full slice derivative. These are candidate tests, not counts of distinct knots or isotopy classes. The obstruction applies to the resulting fixed-prefix systems only; none of the original knots is declared nonslice, and neither all possible Seifert surfaces nor all derivatives are exhausted. The actual curves, native inputs, projection equations, bounded trials, and raw outcomes are preserved in \path{DG_v6r13_SR_Twelve_MITM_Last_Curve_Search_ND_Replay.zip}\hyperlink{dg-replay-A2045}{\textsuperscript{\scriptsize\sffamily A2045}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_06404672}}{18nh\_06404672})}\label{sec:recovered-v6r13-fresh-odd-2337}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_06404672} & 6 & 6 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_016172610} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_033023908} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0422-upper}\\
\texttt{19nh\_012256200} & 3 & 3 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{18nh\_03139732} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_08857608} & 1 & 1 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_6_Fresh_Exact_Smooth_One_2337_Replay.zip}\hyperlink{dg-replay-A2022}{\textsuperscript{\scriptsize\sffamily A2022}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_049895117}}{19nh\_049895117})}\label{sec:recovered-v6r13-source-top-open-odd-2337}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair to the unknot or known smoothly slice references $8_8$ and $8_{20}$ was replayed on the frozen native marked PD, with two simplifiers giving the same terminal diagram. The paired-double-point tubing upper bound is one (Proposition~\ref{prop:source-open468-genus}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_049895117} & 12 (mirror)\\
\texttt{18nh\_07358290} & 4 (mirror)\\
\end{tabular}
Replay: \path{DG_v6r13_2_Source_Top_Open_Exact_Smooth_One_2337_Replay.zip}\hyperlink{dg-replay-A2027}{\textsuperscript{\scriptsize\sffamily A2027}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05294396}}{18nh\_05294396})}\label{sec:recovered-v6r13-fresh-odd-0000}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_05294396} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05294397} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05475618} & 2 & 2 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_072683582} & 8 & 8 & mirror & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_002684098} & 3 & 3 & mirror & \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_004340846} & 4 & 4 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_044772579} & 10 & 10 & mirror & \ref{sec:recovered-broad-295-further-0442-upper}\\
\texttt{19nh\_019998379} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_004126120} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0400-upper}\\
\texttt{18nh\_05137439} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_06850019} & 8 & 8 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_11404563} & 9 & 9 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_15917375} & 6 & 6 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_21766223} & 12 & 12 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_14_Fresh_Exact_Smooth_One_0000_Replay.zip}\hyperlink{dg-replay-A1988}{\textsuperscript{\scriptsize\sffamily A1988}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_089111980}}{19nh\_089111980})}\label{sec:recovered-v6r13-source-top-open-odd-0000}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair to the unknot or known smoothly slice references $8_8$ and $8_{20}$ was replayed on the frozen native marked PD, with two simplifiers giving the same terminal diagram. The paired-double-point tubing upper bound is one (Proposition~\ref{prop:source-open468-genus}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_089111980} & 10 (direct)\\
\end{tabular}
Replay: \path{DG_v6r13_1_Source_Top_Open_Exact_Smooth_One_0000_Replay.zip}\hyperlink{dg-replay-A1984}{\textsuperscript{\scriptsize\sffamily A1984}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_089111985}}{19nh\_089111985})}\label{sec:recovered-v6r13-source-alternate-upper-odd-0000}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual redraws and marked cobordisms to the known smoothly slice knot $8_{20}$ were independently replayed from the frozen native marked PD, including either two oriented saddles or opposite-sign switching and a marked peripheral exterior map. These upper constructions give genus one; together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_089111985} & 10 (mirror)\\
\texttt{19nh\_089111986} & 10 (mirror)\\
\texttt{19nh\_089111987} & 10 (direct)\\
\texttt{19nh\_089111989} & 10 (mirror)\\
\end{tabular}
Replay: \path{DG_v6r13_4_Source_Alternate_Upper_Exact_Smooth_One_0000_Replay.zip}\hyperlink{dg-replay-A2030}{\textsuperscript{\scriptsize\sffamily A2030}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03591156}}{18nh\_03591156})}\label{sec:recovered-v6r13-fresh-odd-only-pair-0000}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_03591156} & mirror & 0 & \ref{sec:recovered-broad-75-further-2030-upper}\\
\texttt{18nh\_05874065} & direct & 0 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_05874068} & direct & 0 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_3_Fresh_Odd_Only_Pair_0000_Replay.zip}\hyperlink{dg-replay-A2028}{\textsuperscript{\scriptsize\sffamily A2028}}.

\subsection{Restricted mirror pairing: smooth genus one (\texorpdfstring{\texttt{19nh\_090093522}}{19nh\_090093522})}\label{sec:recovered-v6r13-fresh-joint-0000}
For each indicated actual marked diagram, the reconstructed mod-eight parity spaces and the independently computed even square and signed odd integral Bockstein give the indicated restricted kernels. Exact mirror comparison gives zero restricted pairing. A necessary dual slice-map pair has nonzero pairing, so the knot cannot be smoothly slice. Since its Alexander polynomial is one, it is locally flat slice, and the cited actual geometric upper bound makes its smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{19nh\_090093522} & 40 & 8 & 17 & 1 & \ref{sec:recovered-broad-299-further-0431-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Joint_Pair_0000_Replay.zip}\hyperlink{dg-replay-A1989}{\textsuperscript{\scriptsize\sffamily A1989}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_008542358}}{19nh\_008542358})}\label{sec:recovered-v6r13-fresh-odd-0023}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_008542358} & 6 & 6 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_017370420} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_072683585} & 8 & 8 & mirror & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_013077922} & 6 & 6 & direct & \ref{sec:recovered-broad-300-further-0405-upper}\\
\texttt{19nh\_033607006} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_003886131} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_010650999} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{18nh\_02648779} & 9 & 9 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_8_Fresh_Exact_Smooth_One_0023_Replay.zip}\hyperlink{dg-replay-A2023}{\textsuperscript{\scriptsize\sffamily A2023}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_022011069}}{19nh\_022011069})}\label{sec:recovered-v6r13-fresh-odd-only-pair-0023}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_022011069} & mirror & 0 & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_068541829} & direct & 0 & \ref{sec:recovered-broad-299-further-0441-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_2_Fresh_Odd_Only_Pair_0023_Replay.zip}\hyperlink{dg-replay-A2024}{\textsuperscript{\scriptsize\sffamily A2024}}.

\subsection{Restricted mirror pairing: smooth genus one (\texorpdfstring{\texttt{19nh\_012066387}}{19nh\_012066387})}\label{sec:recovered-v6r13-fresh-joint-0023}
For each indicated actual marked diagram, the reconstructed mod-eight parity spaces and the independently computed even square and signed odd integral Bockstein give the indicated restricted kernels. Exact mirror comparison gives zero restricted pairing. A necessary dual slice-map pair has nonzero pairing, so the knot cannot be smoothly slice. Since its Alexander polynomial is one, it is locally flat slice, and the cited actual geometric upper bound makes its smooth genus exactly one.
\begin{longtable}{lrrrrl} Knot & $d$ & $d^*$ & $k$ & $k^*$ & Upper proof\\\hline\endhead
\texttt{19nh\_012066387} & 16 & 5 & 8 & 1 & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Joint_Pair_0023_Replay.zip}\hyperlink{dg-replay-A1990}{\textsuperscript{\scriptsize\sffamily A1990}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_050431142}}{19nh\_050431142})}\label{sec:recovered-v6r13-fresh-odd-0031}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_050431142} & 10 & 10 & mirror & \ref{sec:recovered-broad-295-further-0442-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_1_Fresh_Exact_Smooth_One_0031_Replay.zip}\hyperlink{dg-replay-A1993}{\textsuperscript{\scriptsize\sffamily A1993}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_006494197}}{19nh\_006494197})}\label{sec:recovered-v6r13-fresh-odd-0033}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_006494197} & 1 & 1 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_006833657} & 2 & 2 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_2_Fresh_Exact_Smooth_One_0033_Replay.zip}\hyperlink{dg-replay-A2006}{\textsuperscript{\scriptsize\sffamily A2006}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_154714335}}{19nh\_154714335})}\label{sec:recovered-v6r13-source42-odd-0057}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual opposite-sign crossing pair at the native crossings 0 and 8 leads to a knot with a verified one-band ribbon disk. The independent source replay verifies the oriented band and literal Reidemeister moves to the two-component unlink. The paired-double-point tubing upper bound is one (Section~\ref{sec:new-source42-geometry}); together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_154714335} & 7 (mirror)\\
\end{tabular}
Replay: \path{DG_v6r13_1_Source42_Exact_Smooth_One_0057_Replay.zip}\hyperlink{dg-replay-A1983}{\textsuperscript{\scriptsize\sffamily A1983}}.

\subsection{TOP-open, exact smooth genus one (\texorpdfstring{\texttt{19nh\_049895118}}{19nh\_049895118})}\label{sec:recovered-v6r13-source-alternate-upper-odd-0057}
The following original D--G source knots remain topologically unresolved, but the signed native odd-Bockstein map is injective on their independently reconstructed mod-eight parity spaces. The actual redraws and marked cobordisms to the known smoothly slice knot $8_{20}$ were independently replayed from the frozen native marked PD, including either two oriented saddles or opposite-sign switching and a marked peripheral exterior map. These upper constructions give genus one; together the two witnesses give exact smooth genus one. No topological lower bound is obtained.
\begin{tabular}{ll}Knot & Odd parity rank (marked side)\\\hline
\texttt{19nh\_049895118} & 12 (mirror)\\
\texttt{19nh\_089111991} & 10 (mirror)\\
\end{tabular}
Replay: \path{DG_v6r13_2_Source_Alternate_Upper_Exact_Smooth_One_0057_Replay.zip}\hyperlink{dg-replay-A2025}{\textsuperscript{\scriptsize\sffamily A2025}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_077655774}}{19nh\_077655774})}\label{sec:recovered-v6r13-fresh-odd-only-pair-0057}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_077655774} & mirror & 0 & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_021210740} & direct & 0 & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_021890024} & direct & 0 & \ref{sec:recovered-broad-300-further-0420-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_3_Fresh_Odd_Only_Pair_0057_Replay.zip}\hyperlink{dg-replay-A2029}{\textsuperscript{\scriptsize\sffamily A2029}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_005269159}}{19nh\_005269159})}\label{sec:recovered-v6r13-fresh-odd-0130}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_005269159} & 6 & 6 & mirror & \ref{sec:recovered-broad-294-further-0435-upper}\\
\texttt{19nh\_006833656} & 2 & 2 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_006833658} & 2 & 2 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_007351316} & 3 & 3 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_007351318} & 3 & 3 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_016226375} & 1 & 1 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_20261226_6_Fresh_Exact_Smooth_One_0130_Replay.zip}\hyperlink{dg-replay-A2020}{\textsuperscript{\scriptsize\sffamily A2020}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_009776517}}{19nh\_009776517})}\label{sec:recovered-v6r13-fresh-odd-only-pair-0130}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_009776517} & mirror & 0 & \ref{sec:recovered-broad-300-further-0415-upper}\\
\end{longtable}
Replay: \path{DG_v6r13_1_Fresh_Odd_Only_Pair_0130_Replay.zip}\hyperlink{dg-replay-A1977}{\textsuperscript{\scriptsize\sffamily A1977}}.

\subsection{Bounded searches and unresolved computational gates}\label{sec:recovered-v6r13-finite-smooth-search-rosters}
The finite searches in this continuation tested selected marked diagrams, not an exhaustive census of all smooth slice disks. Table~\ref{tab:v6r13-bounded-status} records the distinct selected knots, counting each once. Accepted decisions are backed by the individual proof sections and independently replayed certificates. An inconclusive gate is not evidence of sliceness or nonsliceness. Unaccepted candidates require further independent replay, and resource-limited and incomplete tests are not promoted to results.
\begin{table}[htbp]\centering
\caption{Final status of finite selected smooth-search roster.}\label{tab:v6r13-bounded-status}
\begin{tabular}{lr}Status & Count\\\hline
New exact smooth genus one & 128\\
Finite gate: no detection & 428\\
Incomplete or other & 9\\
Resource limit or computational error & 5\\
Unaccepted discovery candidate & 1\\
\hline Total & 571\\
\end{tabular}\end{table}
The packet records 39 bounded batches and 7,328 raw-file hash entries. Native marked input files, exact selection lists, code, execution logs, and limitations are preserved. Raw outputs not duplicated here remain in the recovery checkpoint chain.
Replay: \path{DG_v6r13_Bounded_Smooth_Search_Logs_Replay.zip}\hyperlink{dg-replay-A2032}{\textsuperscript{\scriptsize\sffamily A2032}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_05137440}}{18nh\_05137440})}\label{sec:recovered-v6r14-fresh-odd-0400}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_05137440} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_1_Fresh_Exact_Smooth_One_0400_Replay.zip}\hyperlink{dg-replay-A2060}{\textsuperscript{\scriptsize\sffamily A2060}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_03139729}}{18nh\_03139729})}\label{sec:recovered-v6r14-fresh-odd-0416}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_03139729} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_04135585} & 6 & 6 & direct & \ref{sec:recovered-broad-150-further-0330-upper}\\
\texttt{18nh\_06956549} & 9 & 9 & mirror & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_07360979} & 3 & 3 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_10609348} & 3 & 3 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{18nh\_12042595} & 9 & 9 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{19nh\_005269156} & 6 & 6 & mirror & \ref{sec:recovered-broad-294-further-0435-upper}\\
\texttt{19nh\_006833654} & 2 & 2 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_007351314} & 3 & 3 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_032153847} & 9 & 9 & mirror & \ref{sec:recovered-broad-295-further-0440-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_10_Fresh_Exact_Smooth_One_0416_Replay.zip}\hyperlink{dg-replay-A2057}{\textsuperscript{\scriptsize\sffamily A2057}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_06830231}}{18nh\_06830231})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0416}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_06830231} & direct & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_12806464} & mirror & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_2_Fresh_Odd_Only_Pair_0416_Replay.zip}\hyperlink{dg-replay-A2065}{\textsuperscript{\scriptsize\sffamily A2065}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{18nh\_07360981}}{18nh\_07360981})}\label{sec:recovered-v6r14-fresh-odd-0430}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{18nh\_07360981} & 3 & 3 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_08060836} & 11 & 11 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{18nh\_17808054} & 4 & 4 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_20955113} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_030956182} & 7 & 7 & mirror & \ref{sec:recovered-broad-300-further-0405-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_5_Fresh_Exact_Smooth_One_0430_Replay.zip}\hyperlink{dg-replay-A2063}{\textsuperscript{\scriptsize\sffamily A2063}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_225766741}}{19nh\_225766741})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0430}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_225766741} & mirror & 0 & \ref{sec:recovered-broad-80-further-0447-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_1_Fresh_Odd_Only_Pair_0430_Replay.zip}\hyperlink{dg-replay-A2056}{\textsuperscript{\scriptsize\sffamily A2056}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_016362121}}{19nh\_016362121})}\label{sec:recovered-v6r14-fresh-odd-0500}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_016362121} & 6 & 6 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_1_Fresh_Exact_Smooth_One_0500_Replay.zip}\hyperlink{dg-replay-A2061}{\textsuperscript{\scriptsize\sffamily A2061}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_09483620}}{18nh\_09483620})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0500}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_09483620} & mirror & 0 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_035823470} & mirror & 0 & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_066005339} & mirror & 0 & \ref{sec:recovered-broad-299-further-0441-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_3_Fresh_Odd_Only_Pair_0500_Replay.zip}\hyperlink{dg-replay-A2066}{\textsuperscript{\scriptsize\sffamily A2066}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_002492221}}{19nh\_002492221})}\label{sec:recovered-v6r14-fresh-odd-0530}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_002492221} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0400-upper}\\
\texttt{19nh\_007802632} & 1 & 1 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_009658792} & 8 & 8 & mirror & \ref{sec:recovered-broad-300-further-0423-upper}\\
\texttt{19nh\_011370040} & 7 & 7 & mirror & \ref{sec:recovered-broad-299-further-0430-upper}\\
\texttt{19nh\_029432034} & 2 & 2 & mirror & \ref{sec:recovered-broad-300-further-0423-upper}\\
\texttt{18nh\_05072689} & 8 & 8 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_08866559} & 5 & 5 & direct & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_14155733} & 11 & 11 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{19nh\_003234316} & 1 & 1 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_025325975} & 13 & 13 & direct & \ref{sec:recovered-broad-299-further-0431-upper}\\
\texttt{19nh\_050447500} & 8 & 8 & mirror & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_001853347} & 3 & 3 & direct & \ref{sec:recovered-broad-298-further-0410-upper}\\
\texttt{19nh\_011790421} & 5 & 5 & mirror & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_011790422} & 5 & 5 & mirror & \ref{sec:recovered-broad-295-further-0440-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_14_Fresh_Exact_Smooth_One_0530_Replay.zip}\hyperlink{dg-replay-A2059}{\textsuperscript{\scriptsize\sffamily A2059}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_13371984}}{18nh\_13371984})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0530}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_13371984} & mirror & 0 & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{18nh\_11803751} & mirror & 0 & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{19nh\_011952811} & direct & 0 & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_020908331} & mirror & 0 & \ref{sec:recovered-broad-294-further-0435-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_4_Fresh_Odd_Only_Pair_0530_Replay.zip}\hyperlink{dg-replay-A2068}{\textsuperscript{\scriptsize\sffamily A2068}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_026288271}}{19nh\_026288271})}\label{sec:recovered-v6r14-fresh-odd-0600}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_026288271} & 5 & 5 & direct & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_058441086} & 6 & 6 & mirror & \ref{sec:recovered-broad-295-further-0442-upper}\\
\texttt{18nh\_03088998} & 7 & 7 & mirror & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{19nh\_025050168} & 4 & 4 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_011396761} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_011396762} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_031344393} & 2 & 2 & direct & \ref{sec:recovered-broad-300-further-0421-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_7_Fresh_Exact_Smooth_One_0600_Replay.zip}\hyperlink{dg-replay-A2064}{\textsuperscript{\scriptsize\sffamily A2064}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{18nh\_12966024}}{18nh\_12966024})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0600}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{18nh\_12966024} & direct & 0 & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{19nh\_004705756} & direct & 0 & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_029655550} & mirror & 0 & \ref{sec:recovered-broad-300-further-0422-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_3_Fresh_Odd_Only_Pair_0600_Replay.zip}\hyperlink{dg-replay-A2067}{\textsuperscript{\scriptsize\sffamily A2067}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_001828887}}{19nh\_001828887})}\label{sec:recovered-v6r14-fresh-odd-0630}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_001828887} & 3 & 3 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_014349995} & 5 & 5 & mirror & \ref{sec:recovered-broad-300-further-0405-upper}\\
\texttt{19nh\_003234317} & 1 & 1 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_005195003} & 1 & 1 & direct & \ref{sec:recovered-broad-300-further-0415-upper}\\
\texttt{19nh\_009956371} & 5 & 5 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_009956374} & 5 & 5 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_016993670} & 4 & 4 & direct & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{19nh\_019103204} & 4 & 4 & direct & \ref{sec:recovered-broad-300-further-0421-upper}\\
\texttt{19nh\_035021310} & 7 & 7 & mirror & \ref{sec:recovered-broad-299-further-0430-upper}\\
\texttt{19nh\_050313074} & 2 & 2 & mirror & \ref{sec:recovered-broad-299-further-0430-upper}\\
\texttt{18nh\_07648612} & 6 & 6 & direct & \ref{sec:recovered-broad-300-further-0335-upper}\\
\texttt{18nh\_11814817} & 9 & 9 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{18nh\_12514581} & 5 & 5 & mirror & \ref{sec:recovered-broad-299-further-0340-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_13_Fresh_Exact_Smooth_One_0630_Replay.zip}\hyperlink{dg-replay-A2058}{\textsuperscript{\scriptsize\sffamily A2058}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_035823469}}{19nh\_035823469})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0630}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_035823469} & mirror & 0 & \ref{sec:recovered-broad-295-further-0440-upper}\\
\texttt{18nh\_16002472} & mirror & 0 & \ref{sec:recovered-broad-299-further-0340-upper}\\
\texttt{18nh\_18170235} & mirror & 0 & \ref{sec:recovered-broad-299-further-0345-upper}\\
\texttt{18nh\_18908054} & mirror & 0 & \ref{sec:recovered-broad-299-further-0340-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_4_Fresh_Odd_Only_Pair_0630_Replay.zip}\hyperlink{dg-replay-A2069}{\textsuperscript{\scriptsize\sffamily A2069}}.

\subsection{Odd Bockstein rank: exact smooth genus one (\texorpdfstring{\texttt{19nh\_025957218}}{19nh\_025957218})}\label{sec:recovered-v6r14-fresh-odd-0700}
The actual marked native complex, integral mod-eight parity space and literal signed odd integral Bockstein were independently reconstructed for each knot. The recorded Bockstein rank equals the dimension of the parity space; its kernel is zero, violating the necessary nonzero slice-map class. The Alexander-polynomial-one hypothesis gives locally flat sliceness; the already verified actual geometric upper gives smooth genus exactly one.
\begin{longtable}{lrrll} Knot & Dimension & Rank & Diagram & Upper proof\\\hline\endhead
\texttt{19nh\_025957218} & 2 & 2 & mirror & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_060362410} & 4 & 4 & direct & \ref{sec:recovered-broad-299-further-0441-upper}\\
\texttt{19nh\_070655306} & 8 & 8 & mirror & \ref{sec:recovered-broad-295-further-0442-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_20261227_3_Fresh_Exact_Smooth_One_0700_Replay.zip}\hyperlink{dg-replay-A2062}{\textsuperscript{\scriptsize\sffamily A2062}}.

\subsection{Odd-only pairings: exact smooth genus one (\texorpdfstring{\texttt{19nh\_033427334}}{19nh\_033427334})}\label{sec:recovered-v6r14-fresh-odd-only-pair-0700}
The following actual knots have Alexander polynomial one, exact smooth genus-one uppers, and independent raw parity and signed odd Bockstein calculations. Restricting the literal mirror pairing to the recorded kernel on one or both sides gives rank zero, contradicting the necessary nonzero slice-map pair. This does not use an even-square obstruction.
\begin{longtable}{llll}Knot & Restricted sides & Pair rank & Upper proof\\\hline\endhead
\texttt{19nh\_033427334} & direct & 0 & \ref{sec:recovered-broad-300-further-0422-upper}\\
\texttt{19nh\_015996644} & mirror & 0 & \ref{sec:recovered-broad-300-further-0420-upper}\\
\texttt{19nh\_033040909} & direct & 0 & \ref{sec:recovered-broad-300-further-0422-upper}\\
\texttt{19nh\_066005338} & mirror & 0 & \ref{sec:recovered-broad-299-further-0441-upper}\\
\end{longtable}
Replay: \path{DG_v6r14_4_Fresh_Odd_Only_Pair_0700_Replay.zip}\hyperlink{dg-replay-A2070}{\textsuperscript{\scriptsize\sffamily A2070}}.

\subsection{Prospective diagram selection and bounded native search outcomes}\label{sec:recovered-v6r14-bounded-searches}
Two prospective selectors compare signed chord-window resemblance to verified positive donors and proximity in knot Floer data. These rank diagrams for finite marked computation; neither is a knot invariant obstruction. The rosters are disjoint, so the counts are descriptive and do not establish statistical or causal superiority. Accepted rows correspond to the separately replayed obstruction and previously certified geometric upper bound. Inconclusive, resource-limited, unattempted and unaccepted discovery rows establish neither sliceness nor nonsliceness.
\begin{table}[htbp]\centering\small\setlength{\tabcolsep}{3pt}
\caption{Final status of disjoint selected smooth-search rosters, aggregated by cohort and selector. Individual batches are indexed separately in the replay.}\label{tab:v6r14-bounded-aggregate}
\begin{tabular}{llrrrrrr}Cohort & Selector & Planned & Tried & Accepted & ND & Error & Pending\\\hline
17 broad & near-HFK & 24 & 24 & 0 & 24 & 0 & 0\\
18 broad & near-HFK & 24 & 24 & 4 & 20 & 0 & 0\\
18 broad & signed-chord & 72 & 72 & 23 & 49 & 0 & 0\\
19 broad & near-HFK & 24 & 24 & 11 & 13 & 0 & 0\\
19 broad & signed-chord & 84 & 84 & 37 & 44 & 3 & 0\\
19 source & near-HFK & 16 & 16 & 0 & 15 & 1 & 0\\
\hline Total & & 244 & 244 & 75 & 165 & 4 & 0\\
\end{tabular}\end{table}
In the separate original topologically open cohort, actual native movies with a split birth, a Reidemeister-II redraw, an oriented merge, and an oriented fission were tested. A split link is useful only when both its components and the native marked movie are certified. No unsuccessful search is a knot-level obstruction.
Topological geometry search final statuses: BOUNDED ND: 28.
The bounded nondetections include 14439 merge attempts and 2460868 fission attempts. No finite negative search is claimed exhaustive.
Replay: \path{DG_v6r14_Bounded_Smooth_And_Top_Searches_Replay.zip}\hyperlink{dg-replay-A2071}{\textsuperscript{\scriptsize\sffamily A2071}}.

\clearpage

\subsection{Historical proof attribution and geometric upper-bound milestones}\label{sec:historical-genus-attribution}
This subsection records intermediate finite census comparisons to make
the attribution of methods and successive improvements auditable.
None of the earlier roster counts below supersedes the current
joined census table in the Introduction. In particular the six
formerly open $[0,2]$ intervals have since been resolved by the upper
and lower certificates in this section. Retained evidence paths
refer to their historical snapshots.

\paragraph{Initial smooth-genus screen outside the source population.}
The integral $e$-condition combined with even Steenrod squares or the odd integral Bockstein gives additional smooth obstructions. Actual partial unlink compressions, marked ribbon endpoints and crossing-change cobordisms supply upper bounds. The following frozen pre-closure milestone table distinguishes exact genus values and unresolved upper bounds; the current Introduction table incorporates the later published transfers and new certificates. All these separately tracked knots have topological genus zero; they are not part of the original 1,429-source counts. The individual identifiers, genus bounds, proof sections and pages are listed in Section~\ref{sec:individual-extra-smooth-guide} (Tables~\ref{tab:extra-smooth-low-exact}--\ref{tab:extra-smooth-high-upper}).
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Smooth status & Certified $g_4^{\rm sm}$ & Lower crossing & Higher crossing\\
\midrule
Exact & $1$ & 69 & 432\\
\midrule
\midrule
Slice status open & $[0,1]$ & 38 & 8482\\
 & $[0,2]$ & 0 & 20\\
\bottomrule
\end{tabular}
\end{center}
An identifier-level reconciliation with the original Dunfield--Gong roster also gives exact genus pair $(0,1)$ for 633 further knots (231 at eighteen crossings and 402 at nineteen), outside the original 1,429-row source. Each is smoothly concordant, by a direct published ribbon arrow, to one of five thirteen-crossing knots with pinned exact genus one. Ordinary four-ball genus is a concordance invariant in either direction. These are reconciled exact genus values, not new smooth-nonsliceness proofs or newly constructed ribbon movies (Proposition~\ref{prop:633-known-ribbon-smooth-genus-transfer}). The full 11,383-row originally smooth-undecided comparison is separately archived with the status of each entry and an explicit evidence scope; unclassified there means not yet classified by the tracked evidence, not a claim that no result exists anywhere in the literature.

A second, disjoint reconciliation uses five fourteen-crossing anchors. Their upper bounds follow by reversing actual marked concordances from independently certified native high-crossing genus-one witnesses; their lower bounds are published smooth obstructions. The published D--G edges then transfer exact genus one to 210 further nineteen-crossing leaves, giving 215 additional exact positive-genus values including the five anchors. Together these two reconciliations give 848 exact values without a new sliceness-status claim. See Section~\ref{sec:new-215-low14-genus-transfer}. The original smooth-open census overlay also separates known nonsliceness with undetermined positive genus from ordinary sliceness still unresolved. The frozen 23:14 UTC (24 December) overlay has 9,500 unclassified rows (235 in the original locally flat undecided roster, and 9,265 in the disjoint locally flat slice roster), 1,871 nonslice rows and 12 slice rows. This is a tracked-evidence snapshot, not an assertion of worldwide completeness. The historical identifier join is archived in \path{DG_20261224_11383_Current_9500_Overlay_Replay.zip}\hyperlink{dg-replay-A0182}{\textsuperscript{\scriptsize\sffamily A0182}}; later separate accepted rows supersede that snapshot only through an exact identifier join. A subsequent reconciliation of the two already established unknotting-number-one certificates for \texttt{K14n10011} and \texttt{K14n21673} narrows 128 further smooth-genus intervals to $[0,1]$, including 126 distinct published ribbon uppers, without changing these sliceness counts (Section~\ref{sec:new-low14-128-interval-reconciliation}). Three more earlier native seventeen-crossing bounds give the same interval, for 131 reconciled entries in total (Section~\ref{sec:new-high17-three-ledger-reconciliation}). In addition, two already nonslice Alexander-one knots, \texttt{16n741923} and \texttt{17nh\_0350594}, now have exact smooth genus one by new marked partial compressions (Section~\ref{sec:new-two-exact-genus-compressions}); the updated identifier join is in \path{DG_20261225_11383_Two_Exact_Genus_Updates_Replay.zip}\hyperlink{dg-replay-A0520}{\textsuperscript{\scriptsize\sffamily A0520}}.
\paragraph{Current continuation after the frozen v6r12 census.} The joined ledger in the Introduction is authoritative, and Tables~\ref{tab:extra-smooth-high-exact} and~\ref{tab:extra-smooth-high-upper} are regenerated from it, including the published-transfer rows. The intermediate milestones are frozen for comparison. Of the 11,383 tracked smooth-open source rows, 8,842 remain undecided, 2,528 are nonslice and 13 are slice. The continuation changes 203 rows compared with v6r12. Among the 6,950 remaining nineteen-crossing smooth-open rows, 6,950 have interval $[0,1]$ and 0 have interval $[0,2]$. See Section~\ref{sec:v6r13-current-continuation} for the new certificates and bounded non-detections.

\begin{center}\small\begin{tabular}{rrrrrr}\toprule $c$ & Source rows & Slice & Nonslice & Open $[0,1]$ & Open $[0,2]$\\\midrule
13 & 6 & 0 & 5 & 1 & 0\\
14 & 10 & 0 & 7 & 3 & 0\\
15 & 39 & 0 & 30 & 9 & 0\\
16 & 149 & 0 & 92 & 57 & 0\\
17 & 483 & 0 & 243 & 240 & 0\\
18 & 2,235 & 2 & 651 & 1,582 & 0\\
19 & 8,461 & 11 & 1,500 & 6,950 & 0\\
\midrule Total & 11,383 & 13 & 2,528 & 8,842 & 0\\\bottomrule\end{tabular}\end{center}
\noindent This table is the joined ordinary smooth census; the source-open topological census above is a different population.
\paragraph{Latest refinement after the preceding frozen census.} Compared with the preceding v6r13 ledger, the current continuation changes 75 ordinary smooth/topological status or genus rows in the tracked set, including 75 new exact smooth genus-one decisions from previously smooth-open knots. See the appended certificate and bounded-search records.
 In particular, every tracked unresolved smooth four-ball genus is now either zero or one; this reduces the remaining smooth genus questions in this roster to ordinary smooth sliceness.
\paragraph{Frozen v6r12 refinement of the smooth-open roster.}
The reconciled 25 December continuation changes 9,007 intervals or statuses
relative to the frozen preceding census: 529 exact smooth genus-one values
(including 75 formerly known nonslice cases), 8,477 upper-only refinements, and
one standard ribbon disk. Of the 454 former smooth-open rows now known
nonslice, two have independently published lower obstructions rather than
newly discovered nonsliceness. In the original 11,383-row smooth-open roster
there were 9,045 tracked open, 2,325 nonslice and 13 slice rows at v6r12.
The thirteen source ribbon knots include the new genus-three native
unlink derivative of $19nh_{000425529}$: six minima and five mergers give a
standard ribbon disk (Proposition~\ref{prop:425529-unlink-derivative-ribbon}).
This also changes its ordinary topological status from open to slice.
The updated crosswalk, row-by-row proof archives and exact comparison
are in \path{DG_20261225_11383_212_Nonslice_1_Ribbon_Replay.zip}\hyperlink{dg-replay-A0463}{\textsuperscript{\scriptsize\sffamily A0463}}.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$c$ & Exact $g_4^{\rm sm}=1$ & Newly nonslice & Upper only & New ribbon & Still open\\
\midrule
13 & 0 & 0 & 0 & 0 & 1\\
14 & 0 & 0 & 0 & 0 & 3\\
15 & 25 & 0 & 3 & 0 & 9\\
16 & 21 & 1 & 25 & 0 & 57\\
17 & 204 & 195 & 226 & 0 & 240\\
18 & 176 & 167 & 1,563 & 0 & 1,656\\
19 & 103 & 91 & 6,660 & 1 & 7,079\\
\midrule
Total & 529 & 454 & 8,477 & 1 & 9,045\\
\bottomrule\end{tabular}\end{center}
\noindent The first four result columns compare against the frozen preceding version, and the newly nonslice column is a subset of the exact genus-one column. The last column concerns the original 11,383-row tracked smooth-open roster, not all prime knots.
\noindent Of the 27 already smoothly nonslice knots whose exact positive smooth genus remained open in the preceding tracked snapshot, all now have smooth four-ball genus one: seventeen by native crossing-change movies and ten by two oriented saddles to previously known smooth-slice knots (Propositions~\ref{prop:positive-genus-17-upper} and~\ref{prop:positive-genus-final10-upper}). Their lower bounds remain attributed to prior work. In the current tracked roster, every settled ordinary smooth-sliceness entry has exact smooth four-ball genus; the remaining genus-uncertainty entries are precisely the smooth-sliceness-open entries.
\noindent The seventy-one remaining upper bounds greater than one at seventeen crossings in the tracked smooth-open cohort have all been lowered to one. Seventy use direct native crossing-change or split--merge movies; the final knot, \texttt{17nh\_0918494}, requires an inverse RII redraw before an opposite-sign pair of crossing changes to the slice knot $12a_{606}$ (Sections~\ref{sec:recovered-broad-70-further-0325-upper} and~\ref{sec:recovered-last-17-upper-one}). Thus the 310 still smooth-open entries through seventeen crossings in this tracked census all lie in $[0,1]$; their exact genera reduce to the ordinary sliceness question.
\noindent This geometric upper-bound milestone extends through eighteen crossings in the same tracked roster. The last residual knot, \texttt{18nh\_18274115}, was not detected by the earlier native or short-band searches; a longer two-saddle search after an inverse RII redraw gives an explicit genus-one cobordism to the unknot (Section~\ref{sec:recovered-last-18-upper-one}). All 1,966 ordinary smooth-sliceness-open entries at this cutoff therefore at the frozen v6r12 milestone had genus interval $[0,1]$. This does not settle their sliceness.
\noindent At the frozen v6r12 milestone, 7,073 of 7,079 tracked nineteen-crossing smooth-sliceness-open knots had genus interval $[0,1]$; 6 retain larger upper bounds. The reductions use actual signed crossing-change cobordisms or marked oriented split--merge movies, and sometimes an inverse Reidemeister redraw before the search, followed by an independently replayed endpoint movie to a known smooth-slice reference. These geometric upper bounds do not settle sliceness.
\noindent At v6r12 no tracked smooth-open nineteen-crossing interval had upper endpoint exceeding two. At the frozen v6r12 checkpoint, the 6 remaining intervals $[0,2]$ use actual signed crossing-change sequences with at most two of each sign to previously certified slice knots, followed by literal Reidemeister replay (Section~\ref{sec:recovered-19-residual-upper-two-0457}). Their ordinary sliceness and exact genus remain undecided.
Separately, eight formerly topologically open knots with established smooth genus one now have explicit locally flat disks by marked inverse-II fission and Alexander-one caps (Propositions~\ref{prop:recovered-two-top-slice-inverse-rii-fission} ,~\ref{prop:recovered-02404146-top-slice-inverse-rii-fission} ,~\ref{prop:recovered-1148089-top-slice-inverse-rii-fission},~\ref{prop:recovered-2271447-top-slice-inverse-rii-fission},~\ref{prop:recovered-2271448-top-slice-inverse-rii-fission},~\ref{prop:recovered-24971859-top-slice-inverse-rii-fission} and~\ref{prop:recovered-31658265-top-slice-inverse-rii-fission}). The same type of marked fission also gives topological slice disks for $19nh_{025513007}$, $19nh_{053628507}$, $19nh_{065032943}$, $19nh_{065032944}$ and $19nh_{119207184}$, whose smooth genera were initially in $[0,1]$ (Propositions~\ref{prop:recovered-25513007-top-slice-inverse-rii-fission},~\ref{prop:recovered-53628507-top-slice-inverse-rii-fission},~\ref{prop:recovered-65032943-top-slice-inverse-rii-fission},~\ref{prop:recovered-65032944-top-slice-inverse-rii-fission} and~\ref{prop:recovered-119207184-top-slice-inverse-rii-fission}). The mirror odd Bockstein subsequently gives $g_4^{\rm sm}=1$ for $19nh_{025513007}$, $19nh_{053628507}$ and $19nh_{065032943}$ (Propositions~\ref{prop:recovered-19nh025513007-exact-odd-beta},~\ref{prop:recovered-19nh053628507-exact-odd-beta} and~\ref{prop:recovered-19nh065032943-exact-odd-beta}); the other displayed smooth intervals are unchanged. For twelve of these inverse-II fission certificates, Proposition~\ref{prop:recovered-fission-freedman-hr-ahr} also proves locally flat HR and integral/rational AHR by the same disk. Five further marked fissions have a split unknot cap by an explicit nullhomotopy of the preferred longitude, even though bounded literal Reidemeister searches did not finish; they likewise give topological HR and integral/rational AHR disks, and smooth genus remains in $[0,1]$ (Propositions~\ref{prop:recovered-three-longitude-top-slice},~\ref{prop:recovered-72593433-longitude-top-slice} and~\ref{prop:recovered-119207181-longitude-top-slice}). Two distinct marked fissions further establish $g_4^{\rm top}(18nh_{00454726})=0$ (Proposition~\ref{prop:recovered-00454726-dual-marked-top-slice}): one gives a literal split movie, the other an exact null preferred longitude, and both companion knots have Alexander polynomial one. Its preexisting exact smooth genus one is unchanged. The earlier 9,500-row overlay is retained only as a historical snapshot.

\section{Marked reciprocal-primary ribbon upper constructions: proof data}\label{sec:v6r15-sr-new}

This proof dossier supports the structural account in
Section~\ref{sec:sr-defect-and-search}. It studies the sixteen smooth and
eighteen locally flat slice--ribbon obstruction-qualified candidates in
the current census. The goal is not to interpret passing a necessary condition as a disk,
but to construct geometrically different knots in the same ordinary
concordance class and to use their actual peripheral presentations and
Seifert surfaces. Throughout this section a ribbon concordance is oriented
from its lower knot to its upper knot. An ordinary smooth or locally flat
sliceness determination passes in either direction along the concordance;
the negative ribbon or Alexander-homology-ribbon property need not pass
upward. This is the reason for searching upper knots with different
Alexander-module geometry.

Write $\Lambda=\mathbb Q[t,t^{-1}]$ and
\[
 p=t^2-t-1,\qquad q=t^2+t-1.
\]
These irreducibles are reciprocal up to a unit. Each of the eighteen
native source peripheral presentations was subjected to the two projected
rank-two class-three tests at $p$ and $q$, using both marked presentations.
The resulting 72 rank tests, with independent exact left-functional
checks, agree with the previous exclusions of these projected branches.
This is a test of hypothetical disk-complement module representations.
It does not settle ordinary sliceness of any source knot.

\subsection{Actual upper movies and a non-stabilization test}\label{sec:v6r15-sr-movies}
The construction starts with the disjoint union of a native oriented knot
and a born unknot, performs two literal intercomponent Reidemeister-II
moves involving different sites, and fuses the components by a band.
The dual-graph search was allowed to use distinct face paths, rather than
only the short bands of an unchanged diagram.  The recorded path traverses
actual edges in the marked dual multigraph, including its crossing-port
labels. The oriented band endpoints must lie on distinct components,
and the new orientation agrees with all old oriented strands. Thus the
birth and fusion give an actual orientable annulus with one minimum and one
saddle. They do not merely give a polynomial relation. A preceding
bounded search with two births and two fusions gave 3,990 literal movie
records; all were independently replayed, but none increased both
reciprocal Alexander multiplicities as required by the intended route.

\begin{proposition}[Non-connected-sum primary witness]\label{prop:v6r15-sr-nonstab}
Suppose the $p$-primary part of $A_K$ is nonzero, the upper knot $U$ has a
cyclic $p$-primary module of strictly greater exponent than $A_K$, and
$K$ and $U$ are marked as the ends of one of the actual movies above.
Then $U$ cannot be a connected sum of $K$ and a knot carrying the extra
$p$ factor. The same assertion holds with $q$ in place of $p$.
\end{proposition}
\begin{proof}
Over the PID $\Lambda$, rational Alexander modules of connected sums
are direct sums. If the extra factor is nontrivial, the localization of
the proposed second summand at $p$ is nonzero. Reducing the two summands
modulo $p$ gives a direct sum of at least two nonzero vector spaces over
$\Lambda/(p)$, whereas a nonzero cyclic $p$-primary module gives exactly
one dimension. The contradiction does not require a primeness test for
$U$. The actual ribbon movie, rather than this module argument, supplies
concordance between the two knots.
\end{proof}

This gives a useful algebraic distinction between the upper search and
merely forming $K\#R$ with a ribbon knot $R$. We obtained 1,040 accepted
marked upper records, all eighteen source knots represented. The $p,q$
exponents increase from one to two. In 979 records both primary parts
are cyclic, rather than the direct sum of two simple primary pieces; in
the remaining 61 the two primary parts are split. Every accepted movie
was replayed with the literal signed planar diagrams and alternative
oriented band implementation. The two independent deleted-cofactor
Alexander determinants, the raw Fox module checks, and two independent
marked group presentations agree with the primary multiplicities.
The finite anchored relative color tests force one of the two directed
primary factors for every record.  These tests use an actual chosen
meridian and the inherited orientation, not an orientation assigned
after simplification. There are 861 distinct pairs of Alexander and
Jones polynomial values among the 1,040 records, and at least 843 such
pairs differ from all 750 historical upper records used in the comparison.
Records with equal polynomial pairs are not asserted to represent either
equal or distinct knot types. These counts concern actual marked movie
records, not counts of all knots of any given crossing number.

Starting from 19 selected parents, a second birth--fusion construction
produced 326 further actual marked movies over the eighteen original
anchors. The two primary exponents increase to three. Independent native
replay, signed Jones calculations and relative-direction comparisons
agree on the entire accepted roster. In 224 of these 326 records the two
primary parts are cyclic, so Proposition~\ref{prop:v6r15-sr-nonstab}
applies with the immediate parent as lower knot; there are 316 distinct
polynomial pairs in this second roster. Ninety-one records satisfy the
one-sided cyclic-chain hypotheses recorded in the supplement. The
remaining records include chains with both relative directions, which
must not be treated using the one-sided argument. The theoretical
extension to arbitrary upper-group longitudes and arbitrary birth counts
remains separate from these native constructions.

The literal marked input, intermediate diagrams, band certificates,
relative colors, exact Jones and module records, unsuccessful trials
and scripts are in \path{DG_v6r15_SR_Marked_Movies_Replay.zip}\hyperlink{dg-replay-A2078}{\textsuperscript{\scriptsize\sffamily A2078}}; the main
first- and second-stage accepted movie records are respectively
\path{recovery/v6r15_sr/weighted/replay_0900.jsonl}\hyperlink{dg-replay-L338}{\textsuperscript{\scriptsize\sffamily L338}} and
\path{recovery/v6r15_sr/chain_second_gain/replay_0953_final.jsonl}\hyperlink{dg-replay-L339}{\textsuperscript{\scriptsize\sffamily L339}}, relative paths within
its stated source tree. The displayed crossing numbers of the upper
diagrams are not minimum-crossing-number claims.

\subsection{Peripheral representation obstructions at the upper knots}\label{sec:v6r15-sr-peripheral}
For the 61 split first-stage records, the directed-factor and nonresonance
requirements identified 53 upper records for which the necessary
rank-four class-three representation equations can be tested on the
forced disk-module branch. Their inconsistent systems are confirmed in
two independent native presentations, with an independent exact tensor
check of each of the 106 contradictions. Thus the indicated rational
Alexander-homology-ribbon disk types (and the corresponding ordinary
ribbon-disk routes under the directed-factor hypotheses) are excluded
at those upper knots. Eight remaining split records have resonant or
otherwise incomplete tests. Of the 979 cyclic records the specified
rank-four necessary tests give 747 finite non-detections and 232
resonant non-detections. These are not positive disk constructions.
In particular, even a negative rational Alexander-homology-ribbon
conclusion for an upper knot is not an ordinary nonsliceness conclusion
for the lower candidate.

The opposite-direction second-stage cyclic case allows a different
peripheral test which does not require a one-sided chain argument.
Let $U$ have Alexander order exactly $p^3q^3$, and both primary modules
cyclic. If $W$ is a hypothetical smooth or locally flat rational
Alexander-homology-ribbon disk exterior, its boundary Alexander module
maps onto $A_W=H_1(\widetilde W;\mathbb Q)$. The norm identity and cyclic
quotient condition force its entire rational Alexander module to be one
of the four modules
\[
       \Lambda/(p^a q^{3-a}),\qquad 0\leq a\leq3.
\]
Here exponent zero means omission of that factor. All have dimension six
over $\mathbb Q$. The condition gives rational acyclicity over the
fraction field, and the surjectivity at Alexander homology, duality and
the PID universal coefficient sequence give
$H_2(\widetilde W;\mathbb Q)=0$. Choosing six elements inducing a rational
basis of $H_1$ supplies a map from a free group inducing a rational
$H_1$-isomorphism and an $H_2$-surjection. The rational lower-central
group comparison then gives the free rational nilpotent class-three
model on these six generators. The deck action on its first layer is
the companion action of the indicated module. Because the boundary
module is cyclic on each primary, the surjective normalized first-layer
map is unique up to an automorphism of the target module.

The preferred longitude of the marked knot bounds a zero-framed parallel
of the disk in the exterior, and hence must be killed by the representation
of the marked zero-surgery group. From the Wirtinger conjugator word the
preferred longitude is obtained by subtracting the total meridional
exponent; we carry that actual word through both marked Tietze
presentations. At weight two the Sylvester equation for the nonlinear
deck term is invertible. This permits a change of coordinates eliminating
it without dropping any possible degree-two term. The cubic deck term is
not removed when it is resonant. After solving the quadratic equations,
the cubic equations for the full marked relators and longitude are an
exact affine system $A v=b$. An exact left functional $w$ with $wA=0$,
$wb\ne0$ rules out the chosen module branch. We use the literal tensor
expansion to check that no extra deck variables have been lost.

\begin{proposition}[Pure cyclic branch exclusions]\label{prop:v6r15-sr-pure-branch}
For each of the eight recorded opposite-direction, two-stage cyclic
upper diagrams of Table~\ref{tab:v6r15-sr-pure-branch}, the two pure
rational Alexander-homology-ribbon disk-module alternatives
$\Lambda/(p^3)$ and $\Lambda/(q^3)$ are impossible. This proposition
makes no assertion excluding the two mixed alternatives or ordinary
sliceness of the original knot.
\end{proposition}
\begin{proof}
The original lower-to-upper marked movies are replayed independently,
including both relative directions and cyclic primary modules. The norm
and quotient argument above leaves four alternatives, of which we test
the two pure alternatives. For each branch, the normalized surjective
first-layer dimension is exactly six in both native presentations. The
quadratic equations are consistent with a unique solution, and the full
cubic affine equations including the preferred longitude have different
coefficient and augmented ranks. On all 32 marked systems a separately
computed exact associative tensor expansion checks a left functional:
the coefficient product is zero and the right-hand-side product is
nonzero. These receipts therefore certify the stated two exclusions
for each actual upper, rather than only an obstruction for a formal
Alexander polynomial. They leave the other two alternatives untouched.
\end{proof}

\begin{table}[htbp]\centering\small
\caption{Eight native source identifiers with a verified marked two-stage upper whose two pure disk-module branches are excluded. The source itself is not classified by these exclusions.}\label{tab:v6r15-sr-pure-branch}
\begin{tabular}{@{}lll@{}}\toprule Source & Pure $p^3$ & Pure $q^3$\\\midrule
\texttt{18nh\_00000957} & excluded & excluded\\
\texttt{18nh\_00341340} & excluded & excluded\\
\texttt{19nh\_000006042} & excluded & excluded\\
\texttt{19nh\_000021904} & excluded & excluded\\
\texttt{19nh\_000084344} & excluded & excluded\\
\texttt{19nh\_000132172} & excluded & excluded\\
\texttt{19nh\_000148734} & excluded & excluded\\
\texttt{19nh\_003185119} & excluded & excluded\\\bottomrule\end{tabular}
\end{table}

The stored pure-branch matrix witnesses and exact left-null checks are
in \path{DG_v6r15_SR_Relative_Alexander_Obstructions_Replay.zip}\hyperlink{dg-replay-A2080}{\textsuperscript{\scriptsize\sffamily A2080}}, in the
\path{recovery/v6r15_sr/relative_color/}\hyperlink{dg-replay-L340}{\textsuperscript{\scriptsize\sffamily L340}} source directory. The initial two uppers use
\path{opposite_cyclic_m3_longitude_independent_1041.jsonl}\hyperlink{dg-replay-L341}{\textsuperscript{\scriptsize\sffamily L341}}; the subsequent
six use \path{opposite_pure_expansion_independent_1156-0.jsonl}\hyperlink{dg-replay-L342}{\textsuperscript{\scriptsize\sffamily L342}} and
\path{opposite_pure_expansion_independent_1156-3.jsonl}\hyperlink{dg-replay-L343}{\textsuperscript{\scriptsize\sffamily L343}}. The corresponding
first-layer dimension checks are supplied in the same directory.
Both mixed alternatives at the first two uppers have actual class-three
representations, checked by explicit tensor substitution. The further
finite class-four tests and resource-limited runs are recorded in the
continuation below; passage of any such necessary condition does not
construct a disk.

For comparison, the pure rank-four class-four tests on 20 first-stage
uppers (two native presentations each) all give finite non-detections;
there are 40 literal independent tensor representations. Four selected
class-five pure-branch presentations also have actual representations
killing the marked longitude, with the nonlinear deck terms retained.
These witnesses identify precisely the finite truncation at which that
route does not provide an obstruction. Similarly, the resonant class-two
 and selected class-three tests do not give an ordinary sliceness verdict.

\subsection{Geometric derivative and ribbon searches}\label{sec:v6r15-sr-geometric-nd}
The new upper movies are not used only for algebraic classification.
Selected actual marked upper diagrams were subjected to fission searches,
component linking-number checks, componentwise Fox--Milnor conditions,
Alexander rank tests and searches for capped split components. Any
apparent terminal match would still require exact native marking and
an actual cap or known nonslice component certificate. Two first-stage
36-record search rosters (including the revised Alexander and componentwise
norm strategy) gave no accepted endpoint. The 16 shortest selected
second-stage cyclic upper diagrams, one per smooth source anchor,
gave 185,166 fission attempts of which 28,311 passed the zero-linking
condition; 18,231 failed componentwise norms, 4,528 showed rank excess,
and 1,713 had bounded rank non-detection. There were 3,839 recorded
skips. No accepted terminal ordinary-status transfer was obtained. The
actual band words and scope are recorded in the marked-movie supplement.
A comparison to 160 constructed upper diagrams from known nonslice
reference knots also supplied no new marked concordance endpoint. A
selective zero-trace sibling pilot, using an already marked 59-crossing
representative, gave no new target gain under two bounded merge searches.
These are finite search outcomes, not exhaustiveness claims.

A different positive route starts from an actual oriented Seifert
surface of a selected upper. When the rational primary module is cyclic,
we enumerate the invariant rational planes using the powers of the
irreducible factors of $T=(V-V^T)^{-1}V$. The primitive integral lattices
are recovered by Smith decomposition and Hermite normalization;
independent rational-nullspace and Smith checks verify saturation and
exhaustion for the cyclic-primary model. The enumeration is of
Lagrangian submodules of the fixed form, not an assertion that every
geometric derivative curve system has been searched. In particular,
no rank-one or nullity prescreen by itself constructs a slice link.

In the initial and additional selected native surfaces the recorded
bounded primitive-curve searches do not give a full slice derivative.
Seven actual full derivative link systems were nevertheless constructed
on selected surfaces of an upper of the TOP-only source \texttt{17ns\_29}.
They have actual meridian-marked $S^3$ link exteriors. A Fox-matrix
rank test yields an excess for each full link: writing $n$ for the
number of group generators, the observed rank is $n-3$, whereas a
slice four-component link requires at most $n-4$. The independent
presentation and nonzero minor checks are literal finite algebra
checks on the marked drilled links. This excludes these seven particular
full derivative systems as slice links. It neither excludes the source
knot nor all possible derivative systems on its surface. The additional
34 geometric plane jobs on six alternative native triangulations gave
bounded non-detections; the triangulations are not asserted to define
pairwise nonisotopic Seifert surfaces. A separate new coverage search
is reported in the continuation below.

\begin{sloppypar}
See \path{DG_v6r15_SR_Gained_Surfaces_Derivative_Replay.zip}\hyperlink{dg-replay-A2074}{\textsuperscript{\scriptsize\sffamily A2074}},
\path{DG_v6r15_SR_Additional_Surfaces_Derivative_Replay.zip}\hyperlink{dg-replay-A2072}{\textsuperscript{\scriptsize\sffamily A2072}}, and
\path{DG_v6r15_SR_Alternate_Surfaces_Derivative_Replay.zip}\hyperlink{dg-replay-A2073}{\textsuperscript{\scriptsize\sffamily A2073}}.
For the seven actual derivative obstructions the independent receipts
are \path{recovery/v6r15_sr/more_surfaces_1000/full_derivative_rank_independent_1110.jsonl}\hyperlink{dg-replay-L344}{\textsuperscript{\scriptsize\sffamily L344}}
within the indicated source tree. These packages preserve the
unsuccessful bounded geometric trials as well as the finite positive
certificates. In two separate attempts to apply the existing odd
Bockstein implementation to a large marked upper, the signed cube
exceeded the implementation's diagram-crossing input limit. This is a
resource failure, not a computed vanishing or an obstruction.
\end{sloppypar}

\subsection{The older and new thirty-two-fold computations for $K_*$}\label{sec:v6r15-sr-kstar-cup}
The historical Cup R38 packet partitions the 2,208 nonzero pure
47-primary characters of the marked 32-fold cover into three deck
families with seeds $(0,1),(1,4),(1,7)$, each comprising 23 scalar-orbit
representatives and 736 characters. In the first two families the
recorded absolute capped defect is zero, covering 46 of 69 representatives
and 1,472 of 2,208 characters. At the third seed the packet records
only a forward relative defect; its absolute constant and the remaining
family are unresolved. These calculations retain the original geometric
marking and its hypotheses.  All 170 ZIP members and all 169 file
manifest hashes, including the identical standalone and embedded
coverage ledgers, have been checked. This does not constitute a fresh
independent regeneration of the very large geometric signatures.
See \path{03_Cup_R38_ThreeFamilyCoverage_Eta6Preflight_Result.zip}\hyperlink{dg-replay-A0001}{\textsuperscript{\scriptsize\sffamily A0001}},
particularly \path{R38_THREE_FAMILY_COVERAGE.tsv}\hyperlink{dg-replay-L345}{\textsuperscript{\scriptsize\sffamily L345}} and \path{source/return37/R37_FINAL_SCALAR_LEDGER.tsv}\hyperlink{dg-replay-L346}{\textsuperscript{\scriptsize\sffamily L346}}.

The subsequent GRS XII computations treat mixed-character representatives
and the order-2207 sector, rather than merely repeating the pure
47-primary calculation. The 6,630 order-47 mixed representatives and
138 order-2207 representatives in the new packet have the indicated
phase-constancy data, but their absolute signature constants are not
settled by this fact. A compatible comparison of the actual geometric
marking is necessary to reuse any old absolute computation. For a
character whose phase-dependent relative signature is constant, a single
regular phase can suffice to determine the absolute constant, only if
the absolute normalization is independently provided. There is no
automatic reduction of the large geometric signature problem solely
from the phase computation.

The GRS XII signed-sector arithmetic gives the conditional value $1/4$
for the three real correction terms when the geometric and grading
comparisons assumed there are valid. It saturates the proposed
obstruction inequality instead of contradicting it. The accompanying
quartic return-defect and length-five cohomological calculations give
further necessary conditions, not an unconditional disk obstruction.
The outer and historically nested manifests and CRC checks are verified,
together with the exact 2,000 quartic arithmetic cases, the saved cyclic
orbit and valuation rows, and four fresh Fox--Sturm representative
reconstructions (three 47-primary and one 2207-primary). Full absolute
signature re-evaluation and the analytic real Floer comparison are
not independently established by these finite checks. See
\path{Kstar_GRS_Twelfth.zip}\hyperlink{dg-replay-A2114}{\textsuperscript{\scriptsize\sffamily A2114}}. The topology and smoothness of the
candidate's ordinary disk remain undecided. A large unresolved
computation in the older third pure family has no proven smaller
replacement yet; we therefore record it rather than infer a new
nonsliceness verdict from resource exhaustion.

\paragraph{A subsequent absolute-constant calculation.}
The separate XII referee continuation reports a genuine computational
reduction: it cuts the marked mapping torus according to the open-book
monodromy, computes the local lens-space rho terms, and treats the
remaining cyclic twisted graph Maslov form by prefix-coordinate
elimination. The proof and the numerical enclosures use a largest
active Hermitian block of size seven, instead of forming the entire
high-dimensional signature matrix. Using the specified native page
and capped monodromy, and the previously established phase-constancy
hypotheses, it reports zero absolute regular signatures at phase
$-1$ for 152,490 order-47 representatives and 152,214 order-2207
representatives. The deck/scalar orbit reductions are explicit;
these are 304,704 representative evaluations, not independent
character classes of a different order. The conditional result is a
non-detection, not Witt vanishing or an ordinary sliceness obstruction.
It also does not identify an unverified historical Cup marking or
compute the remaining Cup eta-six family in that marking. The new
referee explicitly distinguishes the surviving five-primary alternatives
from the stronger claim of uniqueness of the cyclic order-25 case.
See \path{Kstar_GRS_XII_Independent.zip}\hyperlink{dg-replay-A2116}{\textsuperscript{\scriptsize\sffamily A2116}}, especially
\path{Kstar_GRS_XII_Independent/refcg/ABSOLUTE32.md}\hyperlink{dg-replay-L347}{\textsuperscript{\scriptsize\sffamily L347}},
\path{Kstar_GRS_XII_Independent/refcg/checked}\hyperlink{dg-replay-L348}{\textsuperscript{\scriptsize\sffamily L348}}, and the complete
finite trace streams in that directory. The full large computation belongs to the separate referee
continuation. We independently reran its row enumeration and arithmetic
verification over both complete finite streams and the ordinary baseline;
the fresh outputs matched the archived receipts. We also regenerated
the interval-enclosure evaluator, including root data, and reran fifteen
samples (endpoints, selected 64-bit and all 113-bit rows), all matching.
This is not a second full 304,704-row evaluation. See
\path{DG_Kstar_GRS_XII_Additional_Checks_20261227.zip}\hyperlink{dg-replay-A1463}{\textsuperscript{\scriptsize\sffamily A1463}}.

\paragraph{Compatibility across covers.}
The subsequent integral tower audit uses the same native marked
$K_*$, with the reciprocal factors denoted $q,r$ there and the
self-reciprocal factor denoted $p=t^2-3t+1$. These names differ from
those of the preceding upper-search sections. Write $W_n$ for the
branched cover of a hypothetical locally flat disk,
$e(\ell,n)=v_\ell(|\operatorname{Tor}H_2(W_n;\mathbb Z)|)$, and let
$s\in\{q,r\}$ name the rationally visible factor and $b=s^\vee$ its
opposite. The audit classifies sixteen compatible invariant boundary
metabolizer towers through level $32$. Prescribing also the rational
sign gives thirty-two assignments. Explicit integral Laurent module
maps and the listed finite duality pairings realize all of these
assignments at the level of the stated linear necessary tests, not
at the level of actual disk exteriors.

Under the crossed-branch hypotheses $e(5,2)=0$, $e(5,4)=2$, and
$a_5=b$ (where $a_5$ is the arm with nonzero image), the separate
argument forces the inverse local length $m_5=1$, and gives
$e(5,4\cdot5^j)=2+2j$ for $j\geq0$. The claim is a restriction on a
hypothetical disk, not an assertion that any surviving five-primary
lattice has a geometric realization. In particular it must not be
combined with an invalid uniqueness assumption on the $C_{25}$
case from the real correction-term test. The supplied comparison
with the degree-32 referee data rechecks the finite trace arithmetic,
not all analytic signature enclosures.

The separate offline and pinned-source replay both completed with
all twenty-one regenerated tables and input files matching. In
particular the thirty-two single integral module maps, one hundred
sixty finite boundary kernels, thirty-two finite duality pairings,
and recorded $304{,}704$ endpoint equalities passed. The exact
Seventh packet was additionally supplied to the marked comparison
and passed there. The standalone and embedded report PDFs have
identical extracted text but are not byte-identical; the embedded
report is the pinned evidence copy. See
\path{Kstar_Tower_Replay.zip}\hyperlink{dg-replay-A2121}{\textsuperscript{\scriptsize\sffamily A2121}}, \path{DG_Kstar_Tower_Additional_Replay_20261227.zip}\hyperlink{dg-replay-A1464}{\textsuperscript{\scriptsize\sffamily A1464}},
\path{Kstar_Covers_Replay.zip}\hyperlink{dg-replay-A2111}{\textsuperscript{\scriptsize\sffamily A2111}}, and \path{Kstar_GRS_Seventh.zip}\hyperlink{dg-replay-A2113}{\textsuperscript{\scriptsize\sffamily A2113}}.
The earlier marked Livingston packet is the nested
\path{Livingston_round3_replay_2026-12-26.zip}\hyperlink{dg-replay-A2122}{\textsuperscript{\scriptsize\sffamily A2122}} in the Covers archive.
The geometric disk-realization and arithmetic Witt-class questions
remain open here.

\paragraph{Further marked realization tests.}
The late GRS XIII continuation imposes the symmetric extra-column
and ordered moment conditions jointly on a marked three-manifold
model. It constructs cycles and evaluates the corresponding
higher-operation conditions for specified rational, integral-at-five
target values, rather than realizing a four-dimensional disk exterior.
The crossed-tower continuation, under the same crossed-branch hypotheses
above and the specified projected calibration, finds different degree-20
mod-five cup dimensions for the cyclic and elementary local types
(two and one respectively); neither type is excluded by this test.
It verifies the degree-four nonabelian fundamental-class condition,
but the analogous degree-20 condition and geometric exterior duality
remain open. The tabulated 300 normalized marked projection pairs and
48 formal modules (32 original and 16 additional index-five variants)
are not geometric disk counts. We independently reran the XIII programs
and joint-report check, and the crossed arithmetic replay with its
pinned XII source; all of the new recorded checks succeeded.
See the fixed embedded reports in
\path{Kstar_GRS_XIII_Replay.zip}\hyperlink{dg-replay-A2115}{\textsuperscript{\scriptsize\sffamily A2115}} (member \path{Kstar_GRS_XIII_Replay/Kstar_GRS_XIII_Realization.md}\hyperlink{dg-replay-L351}{\textsuperscript{\scriptsize\sffamily L351}}) and \path{Kstar_Crossed_Replay.zip}\hyperlink{dg-replay-A2112}{\textsuperscript{\scriptsize\sffamily A2112}} (member \path{Kstar_Crossed_Replay/Kstar_Crossed.pdf}\hyperlink{dg-replay-L352}{\textsuperscript{\scriptsize\sffamily L352}}),
and \path{DG_Kstar_XIII_Crossed_Additional_Replay_20261227.zip}\hyperlink{dg-replay-A1465}{\textsuperscript{\scriptsize\sffamily A1465}}.
Neither test settles ordinary topological or smooth sliceness.

\subsection{Mixed-primary degree-four continuation and wider native-surface coverage}\label{sec:v6r15-sr-mixed4}
We also continued the longitude test on the two mixed-primary branches
of the selected second-stage upper of \texttt{18nh\_00000957}, whose
hypothetical rational first layer is respectively
$\Lambda/(p)\oplus\Lambda/(q^2)$ and
$\Lambda/(p^2)\oplus\Lambda/(q)$.
The free Lie module in degree four has dimension $315$. Even-degree
changes of deck coordinates can remove the corresponding deck
corrections in degrees two and four: the products of an even number
of first-layer eigenvalues have even exponent in the golden-ratio
unit, while the first-layer eigenvalues have odd exponent. Thus the
appropriate Sylvester map is invertible in these degrees. The cubic
deck correction has a genuine complement of dimension $32$, which
must be retained. Each class-three system has an affine solution
space of dimension $70$ after the specified normalization and gauge.
In particular, the inconsistent degree-four system formed from just
one cubic particular solution is not a valid obstruction.

For clarity, if the logarithm of the $j$th signed deck-translated
factor of a relation is $x_j+y_j+z_j+w_j$ (homogeneous degrees
$1,2,3,4$), a variation of its cubic and quartic terms changes the
quartic coefficient of the product by
\[
 \sum_j \left(\delta w_j+
 [\,\sum_{i<j} x_i+\tfrac12 x_j,\delta z_j\,]\right),
 \qquad \sum_j x_j=0.
\]
Indeed, degree-four terms involving a varied degree-three term
contain only one additional degree-one term. Expanding the product
of exponentials gives the stated formula; the linear suffix is the
negative of the prefix plus the current term. The action of a cubic
deck perturbation on a degree-two bracket is likewise the sum of
the two brackets obtained by perturbing either letter. This gives
an exact affine system in the seventy remaining cubic parameters
and all quartic generator terms, rather than a search over a few
particular choices. A literal word-expansion comparison was carried
out for an affine column of each system. In both mixed branches of this first upper the
coefficient and augmented ranks are $2862$ and $2862$, respectively;
explicit rational solutions give zero literal residual on all marked
relators and the longitude. These are bounded non-detections: the
existence of these nilpotent representations does not build an
Alexander-homology-ribbon or ordinary slice disk. The preceding pure
branch obstructions retain their separate scope. For the remaining six selected opposite-direction second-stage
uppers we tested the two mixed rational branches in each of the two
marked presentations. All twenty-four additional degree-three systems
have explicit zero-residual witnesses. A separate direct tensor-word
replay, independently reconstructing the actual native presentation
and solving for the cubic generator and deck terms, verified all
these twenty-four witnesses. Together with the eight earlier mixed
checks, all thirty-two mixed degree-three tests on the eight selected
uppers are non-detections. This comparison makes explicit why the
pure-branch exclusions alone do not exclude AHR for any of these
uppers. No unrestricted finite nilpotent lift has been promoted to
geometric realization.

For the selected second-stage upper of \texttt{19nh\_000148734},
the same system can be reduced by the polynomial Fox matrix before
forming a large rational affine block. Let $F$ be the square block of
relator and meridional-normalization rows, let $L$ denote the longitude
row, and let the exponent shift clear all negative powers of $t$.
An exact polynomial inverse numerator $Q$ and denominator $d$ satisfy
$FQ=dI$ and $(LQ)F=dL$. In degree four, substitution of the homogeneous
deck operator $T_4$ replaces the Laurent coefficient action. The
computed minimal polynomial of $T_4$ has degree $41$, and its gcd with
$d$ is one. Hence $F(T_4)$ is invertible, and the only remaining constraint
on the seventy cubic affine directions is the longitude row after
multiplying by $d(T_4)$ and subtracting $(LQ)(T_4)$ times the square
block. Both mixed branches give coefficient and augmented rank $27$
in this reduced $315$ by $70$ system. The recovered quartic generator
terms make the full literal residual zero. This eliminates a costly
rational matrix step, not any hypothesis on the hypothetical disk. In
addition to the original residual evaluator, we reconstructed each of the
four actual witnesses in the truncated associative tensor algebra over
$\mathbb Q$. This second evaluator uses dense exact rational tensor
products on the native group words, separately applies the linear and
cubic deck substitution, checks the inverse deck substitution on every
basis letter, and multiplies the exponentials through degree four. It
does not use the affine residual matrix or the prefix-bracket formula.
The ten marked word checks (including longitude and meridional
normalization) passed for every witness. The saved Lie coordinate basis
is reused only to expand the supplied witness. Thus the four specific
finite representations are confirmed independently at the word level. See
\path{DG_v6r15_SR_Mixed_Primary_Continuation_Replay.zip}\hyperlink{dg-replay-A2079}{\textsuperscript{\scriptsize\sffamily A2079}}.

The late continuation extends the degree-four calculation to the
twelve mixed-branch choices on the other six selected uppers.
Seven branch choices yielded explicit exact representations:
both choices for \texttt{18nh\_00341340} and
\texttt{19nh\_000084344}; the $p^2q$ choice of
\texttt{19nh\_000021904} and \texttt{19nh\_000132172};
and the $pq^2$ choice of \texttt{19nh\_000006042}.
For each of these seven, the actual first words and all of the
second marked words, including the longitude and centered meridian,
were evaluated literally by the marked-generator transport described
in Appendix~\ref{sec:v6r15-birth-cost}. The five other branch choices
remain resource-limited at this degree. These are seven finite
non-detections, not seven positive AHR or HR determinations.
The complete crosswalk, exact representations and resource-limited
attempts are in \path{SR_Mixed_Class4_Continuation_Crosswalk_20261227.csv}\hyperlink{dg-replay-L367}{\textsuperscript{\scriptsize\sffamily L367}}
within \path{DG_v6r15_SR_Late_Continuation_Replay.zip}\hyperlink{dg-replay-A2076}{\textsuperscript{\scriptsize\sffamily A2076}}.

In a separate geometric continuation we obtained a positively marked
native genus-five Seifert surface for each of the seven source
anchors not represented in the earlier selected-surface search.
The first two constructions for \texttt{18nh\_00341340} did not
complete; a different actual upper movie provided its surface.
Consequently each of the eighteen source anchors now has at least
one selected native upper surface. Each of these seven additional
cyclic-primary Seifert matrices has six invariant rational
Lagrangian planes in the tested primary model. Independent exact
rational-nullspace, integral saturation and Smith computations
verify the resulting forty-two plane records. This is an exhaustive
linear-algebra classification for the seven fixed matrices, not an
exhaustion of geometric derivatives over all possible Seifert
surfaces or all embeddings of the plane lattices.

\paragraph{Geometric completion in a fixed plane.}
Let $B\subset H_1(F;\mathbb Z)$ be one of the primitive rank-five
Lagrangian lattices on a fixed genus-five surface. Suppose four
pairwise disjoint embedded curves already span a primitive rank-four
sublattice $Y\subset B$. This may be only a rank-screen-compatible
prefix, not a proven unlink. Smith reduction of $Y$ in the lattice
$B$ gives a primitive quotient map $B\to\mathbb Z$. Since $B$ is
primitive in $H_1(F;\mathbb Z)$, extend it by an integral functional
$\ell$ to the full surface homology; let $A$ be independent rows of an
integral annihilator of $B$. The precise homological requirement on
an extension curve $c$ is
\[
 A[c]=0,\qquad \ell([c])=\pm1.
\]
In a cut-surface spine with explicit edge homology weights, a closed
path can be split into two paths from a common start to a common
endpoint. The difference of their projected weight vectors under
$(A,\ell)$ must be $(0,\ldots,0,\pm1)$. A meet-in-the-middle search
matches these vectors before attempting polygonal realization; the
realization then independently checks crossings, primitivity, and the
Seifert form on the full candidate system. Finite path-depth, bucket,
rank-test and time bounds are imposed. Even where every candidate in a
bounded run has rank excess, this is not an exhaustive obstruction to
all curves representing the required class.

On all seven of the newly covered source anchors we selected actual complete
five-curve derivative systems from these searches. The resulting links
were drilled in the marked triangulated $S^3$ and their meridian
fillings verified to be $S^3$. For each selected link, two marked
fundamental group presentations yield an Alexander Fox rank greater
than $n-5$, where $n$ is the number of generators of the chosen
presentation. The nonzero minors are given over $\mathbb F_{1009}$.
The excess is one or two, depending on the link. Thus these seven actual
derivative links are not slice links. This is a theorem about the
specific embedded link systems; it is not a proof of nonsliceness of
their boundary knots.

\begin{proposition}[Integral elementary summand]\label{prop:v6r15-sr-elementary}
Let $J=V-V^T$ be unimodular, $T=J^{-1}V$, and suppose the
characteristic polynomial of $T$ is $t(t-1)f(t)$ with
$f(0),f(1)\in\{1,-1\}$. Then the two primitive integral eigenspaces
$\ker T$ and $\ker(T-I)$ together form an elementary unimodular
Seifert summand. In a primitive basis of these lines its matrix is
$\left(\begin{smallmatrix}0&\epsilon\\0&0\end{smallmatrix}\right)$,
where $\epsilon=\pm1$. Its complementary integral summand is
orthogonal for $V$ in both directions. Every $T$-invariant
Lagrangian contains exactly one of the two eigendirections.
\end{proposition}
\begin{proof}
The three monic polynomial factors are pairwise comaximal over
$\mathbb Z[t]$: division by $t$ and by $t-1$ gives unit remainders
for $f$. Their Chinese-remainder projectors, evaluated at $T$,
therefore split the integral lattice into $A=\ker T$,
$B=\ker(T-I)$, and $C=\ker f(T)$. The first two summands have rank
one and are primitive. Since $T+J^{-1}T^T J=I$, the adjoint of $T$
for $J$ is $I-T$. The maps $T$ and $I-T$ on $C$ are invertible over
$\mathbb Z$ by the same unit evaluations. Thus pairing $A$ with
$C$ or $B$ with $C$ gives zero: for the first use the surjectivity
of $I-T$ on $C$, and for the second use that of $T$. The two blocks
of $J$ on $(A\oplus B)\oplus C$ must each be unimodular. On the
rank-two block the pairing of primitive generators is consequently
$\pm1$. Multiplying it by $T=\operatorname{diag}(0,1)$ gives the
claimed elementary Seifert form. The projectors preserve any
$T$-invariant Lagrangian. Its intersection with $A\oplus B$ is
isotropic, hence has rank at most one, and maximal isotropic rank
on $C$ is one less than the genus of the original form. Equality
forces rank one in the elementary block; the two eigenvalues
differ, so that line is one of $A$ or $B$.
\end{proof}
For the seven fixed matrices we verified the unit evaluations,
primitive generators, integral unimodular change of basis, and the
literal orthogonal elementary summand by Smith form. The six planes
for each form divide into three containing each eigenslope. This is
an integral form decomposition, not a claim of a geometric
Seifert destabilization or actual embedded cap.

The extra algebraic stabilization direction is also geometrically
interesting. In the selected genus-five Seifert matrices the operator
$T=(V-V^T)^{-1}V$ has one-dimensional rational eigenspaces for $0$ and
$1$, in addition to the reciprocal primary factors. The existence
of these algebraic eigenspaces does not imply an unknotted curve.
We therefore performed a distinct target search in the cut-surface
spine for the exact primitive integral generator, using the full
homology vector rather than only a quotient. In particular for the
selected upper of \texttt{19nh\_000084344} an embedded curve with
primitive $0$-eigenslope $(0,-1,1,0,3,-2,0,1,0,1)$ in the recorded
basis has been drilled and the actual marked complement verified to
have cyclic group, meridian a generator, trivial longitude and
meridional filling $S^3$. Thus it is an unknot in the native $S^3$.
Its Seifert self-pairing vanishes. It is an actual partial derivative
cap, not a complete slice disk. The extension search with this one
cap fixed is recorded separately from changes of the algebraic
plane. Across the seven selected matrices, the exact-eigenslope search
produced eight marked unknotted zero-self-pairing curves on six of
the source anchors. Independent recognition of the compactified
exterior as a solid torus, meridian filling as $S^3$, and primitive
slope in the actual surface passed in every one of these eight cases.
These are not eight full derivative systems.

The fixed-eigencurve search on an upper of \texttt{19ns\_244}
produced another actual full five-curve system which passed the
original three character probes but did not give an unlink. On its
actual meridian-marked link we tested all twenty-six sublinks with
at least two components using a larger finite character roster.
Eight sublinks, including the whole five-component link and the
pair of recorded cusp indices $1,3$ (zero based), have a Fox rank
excess verified in two presentations over $\mathbb F_{101}$.
The other eighteen tests were non-detections. The five individual
component Alexander polynomials are norms or units, so that the
component norm test alone does not detect this failure. This is
an eighth actual full derivative-link exclusion, not an exclusion
of a further source knot. It demonstrates why a few rank probes
before marked drilling are only a search screen.

A separate targeted normal-surface search on these seven marked
uppers required Euler characteristic $-7$, rather than accepting
the first genus-five surface. For the selected upper of
\texttt{19nh\_000148734} we verified the actual genus-four surface,
its connected native marking and the integral relative Seifert
matrix. Its Alexander polynomial has degree eight, so the genus
of this upper knot is exactly four. The three invariant primitive
Lagrangians in the new matrix were independently enumerated and
checked; the new geometric search does not require the elementary
summand of the earlier genus-five surface. This is a genus statement
about the particular upper, not a new four-ball genus verdict for
the source. Six other bounded normal-surface searches did not
produce a genus-four surface. The completed finite plane and completion searches, actual
marked link exteriors, eight independent unknot checks, lower-genus
matrix, and all bounded failure records are in
\path{DG_v6r15_SR_Integral_Plane_Geometry_Continuation_Replay.zip}\hyperlink{dg-replay-A2075}{\textsuperscript{\scriptsize\sffamily A2075}}.
Of the forty-two original genus-five plane jobs, all finished; no
full system survived the original empty-prefix search. In the
thirteen targeted meet-in-the-middle searches, 15,037 realized
complete systems reached the rank test and each had rank excess.
Only the seven selected actual marked links were independently
proved nonslice there. The bounded searches reject candidate
systems or presentations, not the original source knots.

\subsection{Directed minimum births for a specified finite test suite}\label{sec:v6r15-birth-cost}
The subsequent separate birth-cost study, supplied as a fixed proof
packet below, addresses an issue different from the construction of
an actual slice disk. For a smooth oriented ribbon annulus from $K$
to $U$, let the directed cost be the number of interior minima
(equivalently the number of merger saddles). If a target class of
knots is specified, minimize this cost over all its possible upper
endpoints, with value $\infty$ for no endpoint. In that study $T_c$
requires a rational Blanchfield metabolizer and a marked full
filtered free-Lie lift through class $c$ on the quotient, killing
its actual preferred longitude. The additional condition $\mathcal P$
requires integral Park--Powell vanishing for the same metabolizer~\cite{ParkPowell}.
Neither condition is interpreted as the existence of a disk.

For each of the eighteen frozen source knots, every $n\geq1$, and
$3\leq c\leq5$, the study gives the following exact formula for the
specified tests:
\[
 b_{T_c}(\#^nK)=b_{T_5+\mathcal P}(\#^nK)=\lceil n/2\rceil.
\]
When the relative determinant is required to miss at least one of
the two reciprocal primary factors $p,q$, it gives the value $n$.
Thus the reported stable cost for the fixed conjunction is $1/2$.
This is not the minimum to an actual AHR disk or ribbon knot.
Indeed the two inherited smoothly nonslice rows of the TOP roster
still have test-passing uppers, while their actual smooth disk
costs are infinite (for the single-copy knots).

The arbitrary-annulus lower bound in the separate proof uses a
simple-color quartic obstruction. With the same oriented knot
repeated, the obstruction on a sum is a fixed nonzero scalar times
$\sum_i N_{\mathbb Q(\sqrt5)/\mathbb Q}(v_i)^2$, hence it vanishes
only at zero. It is transferred to the upper via the marked
annular exterior and the shared Blanchfield reduction. The image
of the retained lower simple primary submodule must lie in the
radical of the upper quotient. If $d_p,d_q$ denote its two residue
dimensions, the proof obtains $d_p+d_q=n$ and each is at most the
number of relative generators of the corresponding direction.
A movie with $a$ births has at most $a$ such generators at either
prime. This gives $a\geq\lceil n/2\rceil$. The constructive upper
bound uses one actual band on a pair of copies, not merely
separate stabilizations, and an upper for a possible odd remainder.
The full technical proof also checks the filtered lift through
class five and the integral transport of the Park--Powell class.
The four $pqss^*$ rows, where $s=t^2-2t+2$ and its reciprocal are
present, require the additional mixed band and integral identity.

We verified all nested frozen source hashes, then freshly replayed
the default finite checks in the new packet. The four paired
movies and all intermediate signed planar diagrams, the $90$ by
$2$ integral solution certificate, separate rational arithmetic
and per-letter Fox checks, and the final decision table match.
The largest displayed paired presentation has $284{,}551$
crossings; this is a presentation size, not a minimal crossing
number. We did not rerun the entire earlier cap census in this
additional replay. Nor did we independently reconstruct every
step of the universal class-five lifting proof: its detailed
English argument and the exact finite checks are supplied
separately. In particular no general integral Magnus lifting or
actual disk-realization theorem is asserted in this census.

Here is a related disk-minimum bound which can be checked separately
from that full filtered proof.
\begin{proposition}[A twisted minimum-count bound]\label{prop:v6r15-f4-minima}
Let $m$ denote the number of interior minima of any radial Morse
presentation of a smooth slice disk for $\#^nK$, where $K$ is one
of the eighteen frozen source knots and $n\geq1$. Put
$\nu(K)=\dim_{\mathbb F_4}H_1(M_K;\mathbb F_4)$ with the positive
meridian acting by a generator of $\mathbb F_4^\times$ and $M_K$
the zero-surgery manifold. Then
\[
 m\geq 1+\left\lceil n\nu(K)/2\right\rceil,
 \qquad
 \nu(K)=\begin{cases}3&K=\texttt{18nh\_00251375},\\1&\text{otherwise}.\end{cases}
\]
\end{proposition}
\begin{proof}
Let $X$ be the disk exterior and use the same order-three
meridional coefficient system. The handle decomposition of the
exterior has one zero-handle and $m$ one-handles. Since the
meridional character is nontrivial, $b_0=0$, and its twisted first
Betti number satisfies $b_1\leq m-1$. Its Euler characteristic is
zero and $b_4=0$, so $b_2=b_1+b_3$. The inverse character is the
Frobenius conjugate over $\mathbb F_4$; Poincar\'e--Lefschetz duality
therefore gives the same dimensions on the dual relative
coefficient groups. The relevant part of the pair exact sequence
is
\[
 H_2(X,\partial X)\longrightarrow H_1(\partial X)
 \longrightarrow H_1(X)\longrightarrow H_1(X,\partial X)
 \longrightarrow H_0(\partial X)=0.
\]
Consequently $\dim H_1(\partial X)\leq b_2+b_1-b_3=2b_1$.
The connected-sum annuli and the zero-surgery filling solid tori
are acyclic for the nontrivial meridional character, which gives
$\dim H_1(M_{\#^nK})=n\nu(K)$ by Mayer--Vietoris. Combining these
inequalities proves the bound on $m$. The finite values of $\nu$
were computed independently from the frozen native diagrams in
two actual fundamental group presentations each. We used the
actual meridian to assign integral heights, included the preferred
longitude, and evaluated the Laurent Fox matrix by exact
$\mathbb F_4$ multiplication. The ranks agree in all thirty-six
presentations, giving the stated table.
\end{proof}

The argument in fact gives an elementary general necessary condition:
if $\mathfrak m$ is any maximal ideal of the integral Laurent ring,
$k=\Lambda/\mathfrak m$ and $\bar t\ne1$ in $k$, a radial Morse disk
with $m$ minima satisfies
\[
 \dim_k(A_K\otimes_\Lambda k)\leq 2(m-1).
\]
For arbitrary residue characters $\chi,\chi^{-1}$, duality uses
the two coefficient systems rather than identifying them by an
involution. In the preceding exact sequence the bound is therefore
$b_2(X;\chi^{-1})+b_1(X;\chi)-b_3(X;\chi^{-1})
=b_1(X;\chi^{-1})+b_1(X;\chi)\leq2(m-1)$.
The meridian-one specialization has zero Alexander fiber, since
$\Delta_K(1)=\pm1$. Thus one may also maximize the residue dimension
over all maximal ideals. This bound does not require any filtered
longitude obstruction and is conditional on a disk.

In particular any smooth slice disk for \texttt{18nh\_00251375}
would have at least three minima. The separate directed birth-cost
lower bound moreover gives at least one maximum for this knot,
hence at least three saddles by the Euler characteristic of a
disk. These are conditional restrictions on an actual disk.
They are not a new ordinary nonsliceness verdict.

See \path{SR_Birth_Cost_Full.zip}\hyperlink{dg-replay-A2129}{\textsuperscript{\scriptsize\sffamily A2129}}, with the fixed embedded PDF
and source, \path{SR_Birth_Cost.zip}\hyperlink{dg-replay-A2128}{\textsuperscript{\scriptsize\sffamily A2128}}, \path{SR_Upper_Longitude.zip}\hyperlink{dg-replay-A2132}{\textsuperscript{\scriptsize\sffamily A2132}},
\path{SR_Three_Births_Referee.zip}\hyperlink{dg-replay-A2130}{\textsuperscript{\scriptsize\sffamily A2130}}, \path{SR_Three_Births_Replay.zip}\hyperlink{dg-replay-A2131}{\textsuperscript{\scriptsize\sffamily A2131}}
(the last four nested as specified in the locator appendix), and
\path{DG_SR_Birth_Cost_Additional_Checks_20261227.zip}\hyperlink{dg-replay-A1734}{\textsuperscript{\scriptsize\sffamily A1734}} for the new
independent native finite-field check. The standalone and embedded
full report PDFs have different byte hashes but identical extracted
layout text; the archive's embedded copy is the fixed evidence.

\paragraph{Smaller endpoints for the simultaneous tests.}
The marked primary-gain construction in this census also gives the
following simpler integral transfer. Here $\Lambda_{\mathbb Q}$
denotes $\mathbb Q[t,t^{-1}]$.
\begin{proposition}\label{prop:v6r15-reciprocal-pp}
Let $C$ be a marked ribbon concordance from $K$ to $U$, with
rational Alexander modules
\[
 A_K=\Lambda_{\mathbb Q}/(p)\oplus\Lambda_{\mathbb Q}/(q),\qquad
 A_U=\Lambda_{\mathbb Q}/(p^2)\oplus\Lambda_{\mathbb Q}/(q^2),
\]
where $p,q$ are distinct reciprocal irreducible quadratics.
Suppose that the rational annular Alexander module has order
$p^2q$, with the lower and upper maps given by the meridionally
marked concordance inclusions. Then the integral Park--Powell
obstruction $\psi(U,M)$ vanishes for the metabolizer $M=B_q$
given by the full $q$-primary summand of $A_U$. The assertion
with $p,q$ interchanged holds as well.
\end{proposition}
\begin{proof}
For a ribbon annulus the lower Alexander map is injective
and the upper map is surjective (compare \cite{FKLNP592}). The kernel of the upper rational
map is therefore the simple $q$-primary submodule.
Since $p,q$ are distinct reciprocal factors, the Blanchfield
form makes each full primary summand isotropic and pairs the two
nondegenerately. In particular the upper metabolizer $M=B_q$
contains the annular kernel, and the induced lower metabolizer is
exactly $A_q$. The corresponding rational upper quotient is $B_p$,
and the lower image in this quotient has dimension two.

The integral Park--Powell fundamental-class obstruction for this
lower metabolizer vanishes: its target integral Alexander image
is a torsion-free subgroup of a two-dimensional rational vector
space, so its third exterior power is zero. Proposition~3.12 of
Park--Powell~\cite{ParkPowell} identifies the fundamental-class
obstruction as the image of the third homology class of a derivative
in the abelian Alexander quotient; in this case the image group
has rank two, so that term is zero. For clarity on transport,
the map from the upper integral Alexander module to the annular
module is surjective, since the reverse relative handle structure
has no one-handles. Compose with the projection to the rational
$p$-quotient and take the integral image. This image is exactly the
integral Alexander quotient by the preimage of $M$.
The annular metabelian representation extends over the zero-surgery
cobordism with the same meridian and zero-framed longitude.
Its two end fundamental classes have opposite signs in the
boundary, so the upper class is the image of the zero lower class.
Thus the upper passes $\mathcal P$ for this same metabolizer.
The argument uses the actual reciprocal-primary direction, not
merely equality of Alexander polynomials.
\end{proof}

Crosswalking the exact relative directions, cyclic primary
calculations and independent literal full filtered class-four
witnesses yields twenty actual upper movie records over ten of
the $pq$ source anchors satisfying $T_4+\mathcal P$. Their
presentations have between 28 and 32 crossings. In particular
the 28-crossing displayed upper of \texttt{17nh\_0000497}
and the 29-crossing displayed upper of \texttt{17ns\_29}
already have verified full class-five witnesses in both marked
presentations. Thus they satisfy $T_5+\mathcal P$ as well, at
smaller displayed presentation sizes than the one-box examples
of the separate birth-cost study. The checked crosswalk is \path{SR_Pure_Passing_Upper_Crosswalk_1413.csv}\hyperlink{dg-replay-L353}{\textsuperscript{\scriptsize\sffamily L353}}. No minimal crossing claim is
made. The latter source is an inherited smoothly nonslice control,
not a new ordinary sliceness determination. This illustrates why
one can combine a formal test suite with a smaller actual upper
without assuming that every test-passing upper admits an actual
disk.

\paragraph{Transporting a full filtered witness between actual markings.}
A second affine degree-five solve can be avoided when its two
presentations are explicit Tietze reductions of the same native
Wirtinger diagram. Let $g'_i$ be the second reduced generators.
Reverse the first set of elimination words to express the original
crossing-arc meridians in the first reduced generators. The actual
arc labels then identify each $g'_i$ with a word $w_i$ in the first
presentation. The oriented crossing traversal gives an explicit
conjugating word $c$ from the first distinguished meridian to the
second. For a specified first representation $\rho$, the prescription
\[
                 g'_i\longmapsto\rho(c^{-1}w_i c)
\]
centers the second meridian on the same deck generator. The represented
first layer changes by the induced invertible based change, rather
than by an arbitrary identification of Alexander polynomials.
We verify the centering identity, every raw crossing relation
(including the redundant relation), the second reduced relations,
and the actual second preferred longitude literally in the truncated
associative tensor algebra. An independent dense rational implementation
expands the saved Lie coordinates, performs tensor substitutions
and truncated exponentials, and checks the inverse deck action.
Thus a second marked witness is obtained without asserting that a
new independent affine-system solve has succeeded.
The original two small endpoints with independently solved
degree-five witnesses above are joined by eighteen further endpoints
with exact first affine solutions and literal marked-generator
transport checks. In the larger affine systems, dense rational
residue evaluation and a single augmented row reduction replace
repeated rank and nullspace decompositions; the previously
resource-limited first-direction cases are among the completed
ones. These computations preserve every allowed fifth-degree deck
correction. The resulting verified crosswalk contains all twenty
small actual upper movie records, two for each of the ten selected
lower anchors. Thus every one of the twenty distinct displayed
endpoints in the table satisfies $T_5+\mathcal P$ for its indicated
metabolizer. The updated register is
\path{SR_Pure_Passing_Upper_Crosswalk_Final_20261227.csv}\hyperlink{dg-replay-L366}{\textsuperscript{\scriptsize\sffamily L366}};
it distinguishes two separate marked solves from an exact first
solution transported and literally checked in the other marking. Four
further separately solved second-presentation systems were also
independently word-replayed and passed; these provide additional
checks of the marked transport rather than a new count of endpoints.
The exact solve and word-check implementations are
\path{pure_rank4_longitude_class5_dense_1512.py}\hyperlink{dg-replay-L369}{\textsuperscript{\scriptsize\sffamily L369}},
\path{audit_pure_class5_dense_transport_1508.py}\hyperlink{dg-replay-L370}{\textsuperscript{\scriptsize\sffamily L370}}, and
\path{audit_pure_class5_dense_transport_fast_1520.py}\hyperlink{dg-replay-L371}{\textsuperscript{\scriptsize\sffamily L371}}.
An additional exact crosswalk (\path{validate_final_pure_crosswalk_1543.jsonl}\hyperlink{dg-replay-L368}{\textsuperscript{\scriptsize\sffamily L368}}) checks all twenty movie identities,
relative directions, lower and upper polynomials, cyclic primary
counts and the stated marked witness receipts. Earlier missing or
resource-limited attempts remain recorded.
This is a finite group representation test, not an existence
theorem for a slice disk. In particular it remains consistent
with the inherited ordinary nonsliceness of the control.

\subsection{Targeted derivative searches on upper endpoints passing the stated tests}
\label{sec:v6r15-test-pass-geometry}
The simultaneous tests above select upper endpoints for actual geometric
work rather than replacing it. We obtained nine further marked
genus-five Seifert surfaces from distinct small upper presentations
(30--31 crossings) not previously searched for native surfaces.
Their original lower anchors are the nine noncontrol rows of the
ten-anchor pure-primary comparison. A second roster consists of fourteen
of the separate one-birth test-passing displayed diagrams, with 42--44
raw crossings; five marked native surfaces were obtained (two of genus
nine and three of genus seven). The four larger hybrid displayed
diagrams were not included in this smaller native-surface roster.
The raw diagrams and the explicit simplification comparison are
retained separately. A displayed crossing count is not a claim of
crossing minimality.

For the nine smaller surfaces the integral primary enumeration gives
six saturated $T$-invariant Lagrangians each (54 in all). For the five
larger surfaces it gives eight each (40 in all). These enumerations
were separately checked by rational nullspaces, the unimodular
Smith transformations and integral saturation (\path{primary_independent_1436.jsonl}\hyperlink{dg-replay-L355}{\textsuperscript{\scriptsize\sffamily L355}} and \path{primary_independent_1418.jsonl}\hyperlink{dg-replay-L356}{\textsuperscript{\scriptsize\sffamily L356}}). In the small roster
we prioritize the two planes representing the very metabolizer for
which the pure-primary test and Park--Powell transport pass; the
remaining four are not ruled out by that selection. This is a
restriction of the geometric search by an exact lattice calculation,
not an identification of all geometric derivatives of the knot.

Four complete embedded derivative systems were obtained: three on
the larger marked upper surfaces (nine, seven and seven components),
and one on a marked genus-four alternative surface described below.
Their preliminary three-character rank screens did not detect an
obstruction. For each actual drilled link we independently verified
the meridional $S^3$ filling, computed the multivariable Fox rank
using the actual peripheral meridians in two presentations, and
found a nonzero determinant of a square minor at the first marked
character over $\mathbb F_{101}$. In the following table $(n,r,b,d)$
denotes the generator count, rank, allowed bound for a slice link,
and nonzero minor determinant modulo $101$. Each displayed rank
exceeds the required bound.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Lower anchor of the upper & Components & First $(n,r,b,d)$ & Second $(n,r,b,d)$\\
\midrule
\texttt{18nh\_00584034}&9&$(10,3,1,61)$&$(29,22,20,48)$\\
\texttt{19nh\_000148734}&7&$(8,2,1,89)$&$(10,4,3,29)$\\
\texttt{19nh\_000021904}&7&$(9,3,2,18)$&$(19,13,12,40)$\\
\texttt{19nh\_000006042}&4&$(6,3,2,7)$&$(17,14,13,28)$\\
\bottomrule
\end{tabular}
\end{center}
Thus these four particular full derivative links are not slice.
The independent replay treats indexed generators longer than the
single-letter alphabet literally. The actual link records and
receipts are \path{full_18nh584034_audit_1447.jsonl}\hyperlink{dg-replay-L354}{\textsuperscript{\scriptsize\sffamily L354}},
\path{full_19nh148734_audit_1503.jsonl}\hyperlink{dg-replay-L360}{\textsuperscript{\scriptsize\sffamily L360}},
\path{full_19nh21904_audit_1511.jsonl}\hyperlink{dg-replay-L361}{\textsuperscript{\scriptsize\sffamily L361}}, and \path{full_19nh6042_audit_1536.jsonl}\hyperlink{dg-replay-L362}{\textsuperscript{\scriptsize\sffamily L362}}. The last three are in the late
continuation archive. No conclusion is drawn about a different
derivative, or about ordinary sliceness of the upper or lower knot.

The nine additional previously unsearched small upper endpoint
presentations (a separate fission roster, not necessarily the same
nine as the surface roster) were also subjected to the componentwise
Fox--Milnor and rank-guided fission strategy. The 15,014 actual
attempts produced 3,102 zero-linking intermediate states, of which
2,263 failed the componentwise norms, 522 exhibited rank excess,
169 had bounded rank non-detection and 148 were skipped at the
rank stage. No accepted terminal concordance endpoint was obtained.

For the fourteen small displayed one-birth upper diagrams of the
separate study, we verified the raw Alexander polynomials and their
Regina simplification comparisons independently (\path{test_upper_small_1411.jsonl}\hyperlink{dg-replay-L357}{\textsuperscript{\scriptsize\sffamily L357}}). The four large
hybrid presentations are outside this completed independent polynomial
audit, although the archived movie construction and finite algebra
checks were retained. On the five large and nine small actual native
surfaces, seventeen actual primitive zero-self-pairing eigencurves
were independently verified as unknots (four and thirteen respectively)
by solid-torus recognition of the marked exterior and meridional
$S^3$ filling (small and large roster checks in \path{recovery/v6r15_sr/pure_passing_1436/eigen_unknots_independent_1443.jsonl}\hyperlink{dg-replay-L358}{\textsuperscript{\scriptsize\sffamily L358}} and \path{recovery/v6r15_sr/test_passing_uppers_geometry_1411/eigen_unknots_independent_1443.jsonl}\hyperlink{dg-replay-L359}{\textsuperscript{\scriptsize\sffamily L359}}). These are usable initial curves for a geometric
compression or derivative search, not full slice derivatives.

See \path{DG_v6r15_SR_Test_Passing_Native_Surfaces_Replay.zip}\hyperlink{dg-replay-A2081}{\textsuperscript{\scriptsize\sffamily A2081}}.

\paragraph{Alternative target-genus native surfaces.}
For six selected passing upper endpoints we also searched specifically
at the Alexander-degree lower bound on Seifert genus, rather than at
one genus above that bound. Two actual marked genus-four Seifert
surfaces were obtained, on the smaller upper endpoints of
\texttt{18nh\_00000957} and \texttt{19nh\_000006042}. The verified
Alexander polynomials have degree eight, so these are exact
Seifert-genus determinations for the \emph{upper endpoints}. This
does not determine either ordinary four-ball genus of the original
lower knots. The two native forms each have three saturated
invariant primitive planes, independently checked (\path{primary_independent_1530.jsonl}\hyperlink{dg-replay-L363}{\textsuperscript{\scriptsize\sffamily L363}}, \path{primary_independent_1534.jsonl}\hyperlink{dg-replay-L364}{\textsuperscript{\scriptsize\sffamily L364}}). The other four
target-genus searches did not produce a verified surface within
their search budgets. All six native target searches and the
bounded derivative searches on the two successful surfaces are
preserved in the late continuation archive.

The main late derivative-search rosters have the following
finite record counts. A free-group candidate or a non-detecting rank
test at an intermediate stage is not a certified unlink.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Roster & Plane jobs & Rank excess & Free candidates & Bounded ND\\
\midrule
Nine small surfaces &54&29,706&3,978&1,434\\
Five larger surfaces &40&5,188&2,269&1,341\\
Small eigencurve prefixes &13&11,536&851&622\\
Larger eigencurve prefixes &4&1,297&239&76\\
\bottomrule
\end{tabular}
\end{center}
The last roster includes one resource-limited job without a
complete terminal record. The first two rosters completed all
plane jobs, including three actual full-link constructions on the
larger surfaces. The two further target-genus surfaces contribute
the fourth actual nonslice full derivative above.

In addition, exact primitive-quotient meet-in-the-middle
completion of frozen partial systems tested 9,423 actual rank
records in the ten new small-surface prefix jobs, 2,354 in the
three larger full-link prefix jobs, 5,682 in the four new
genus-four prefix jobs, and 4,495 in the six earlier genus-four
prefix continuation jobs. All 21,954 records had rank excess at
the stated screen. These are bounded geometric search records,
not counts of distinct derivative isotopy classes. The explicit
depth, path-bucket, resource and marking limitations are retained.
A consolidated late proof-scope summary is in
\path{Late_Proof_Summary_EN.md}\hyperlink{dg-replay-L372}{\textsuperscript{\scriptsize\sffamily L372}} within
\path{DG_v6r15_SR_Late_Continuation_Replay.zip}\hyperlink{dg-replay-A2076}{\textsuperscript{\scriptsize\sffamily A2076}}.
There is no new ordinary sliceness determination.

See \path{DG_v6r15_SR_Late_Geometry_Continuation_Replay.zip}\hyperlink{dg-replay-A2077}{\textsuperscript{\scriptsize\sffamily A2077}}, including \path{SR_Late_Geometry_Summary_1446.json}\hyperlink{dg-replay-L365}{\textsuperscript{\scriptsize\sffamily L365}}.

\clearpage
\section{Independent reconstruction of previously held evidence}
\label{app:hold-resolution}
The final evidence-access audit distinguishes an historical archive,
its selected or reconstructed proof evidence, and locally hydrated
external input. All 41 previously held direct locators now have
claim-specific evidence or tested restoration instructions in
\path{Hold_Resolution_Locator_Manifest.csv}. The independently compiled
crosswalk \path{Hold_Resolution_Claim_Crosswalk.csv} retains the historical
and replacement digests and the precise finite-verification scope.
The supplement comprises eleven separately pinned evidence capsules.
It does not replace the complete historical archive or certify every
partially distributed archive as a complete replay. The following
checks are stronger than a byte-level restoration.

\begin{center}\small
\begin{tabular}{@{}p{.27\linewidth}p{.65\linewidth}@{}}
\toprule
Evidence & Independently reconstructed checks\\
\midrule
Five smooth genus-one archives
& All twelve lower certificates, fourteen signed sides, and twelve
  selected odd outputs; all twelve upper movies, including three
  new literal one-band caps on their actual terminal diagrams.\\
Rank and old support
& 1,451 positive upper movies, older-debit crosswalk, and all
  24,610,956 chronological protected-support entries for the
  final three coordinate witnesses.\\
Older cover and module tests
& 90 class-three rank systems, 136 branched-cover Smith comparisons,
  229 native genus-three module computations and the pilot plus
  61 subsequent positive finite witnesses.\\
Signed-unit and circle checks
& 64 signed units, 520 generator squares and full boundary reductions;
  exact local restoration and full ancillary Circle and Ladybug replay.\\
Stable genus and generalized covers
& Eight freshly rebuilt marked auxiliary closures for
  \texttt{17nh\_0243913}; 48 native signed cover/partial-filling
  comparisons, 1,369 colored sublink computations and 1,433
  rational correction-term assemblies for the finite non-detection table.\\
\bottomrule
\end{tabular}
\end{center}

The upper-bound certificates in the five smooth-genus-one archives now include
explicit ribbon caps on three nontrivial terminal diagrams. Thus the recorded
positive upper-bound witnesses need not invoke an independently unproved
sliceness label for those reference knots. The actual marked native input
and all lower and upper replay receipts are listed together in the
five-archive supplement and its full-replay addendum. See the locators
\hyperlink{dg-replay-A2060}{A2060}, \hyperlink{dg-replay-A2061}{A2061},
\hyperlink{dg-replay-A2062}{A2062}, \hyperlink{dg-replay-A2063}{A2063},
and \hyperlink{dg-replay-A2065}{A2065}.

For the final three rank coordinates (\hyperlink{dg-replay-A1691}{A1691}),
the historical pre-augmentation mask binary was not recovered. Instead,
the exact constituent support records, through chronological block 92,
were inspected directly, yielding the recorded count of 24,610,956
entries. None contains any of the three new primitive trace factors.
The five earlier divided-jump groups were checked separately. Together
with the exact native source and simple-root checks, this supplies the
specific freshness condition for the incremental three-coordinate
splitting argument, conditional on the previously certified families;
it is not an independent reconstruction of every earlier rank theorem.

The previously absent deck-map helper for the auxiliary closures of
\texttt{17nh\_0243913} was reconstructed. The eight marked fillings
were generated afresh, and their exact dual and signature calculations
checked without assuming identical triangulation simplifications
(\hyperlink{dg-replay-A1150}{A1150}). The stable genus lower bound stated
there is unchanged. Likewise, the native geometry and nonzero-sublink
corrections for the finite signed-cover table
(\hyperlink{dg-replay-L189}{L189}) were separately rerun; the already
checked relative forms were reused. Neither non-detection nor the
ribbon-route experiments prove ordinary sliceness.

For \hyperlink{dg-replay-L227}{L227}, the full finite generator-square and
binary boundary checks have been rerun, including the canonical transport
and negative controls. Exact external-source hydration reconstructs the
historical ancillary archives without requiring redistribution of a frozen
upstream code copy or its source census rows; their full Circle and Ladybug
checks passed. Reconstructing the underlying integral chain maps anew is
a separate task. External input hydration depends on obtaining the named
version of an authorized source and matching its exact recorded content.
The complete earlier historical archive, selected partial evidence,
and proof-specific checks are distinct objects; a successful finite replay
is not a substitute for independent mathematical referee review.

\section{Replay-volume and internal-member locators}\label{app:v6r15-release-locators}
The A- and L-identifiers are independent of repackaging. For each
available candidate, the tables below record the actual container code
and path within that container. The container codes are expanded in
the accompanying \path{Public_Container_Chunk_Index.csv}; the original
historical volumes, paths, hashes, coverage and omissions are retained
in \path{Public_Archive_Access_Registry.csv} and
\path{Public_Member_Access_Registry.csv}. Successive \texttt{!}
delimiters indicate nested ZIPs. \texttt{exact} means the selected
staged byte pin was checked, \texttt{core} denotes a reduced proof
capsule, \texttt{partial} is selected evidence only, and
\texttt{pattern} refers to a generated manifest for the entire screened
staged prefix or glob. \texttt{replaced} denotes an explicitly repinned
reduced member. \texttt{HOLD} retains the historical path or member
name solely for attribution, not a distributed file. An L file may
be separately available when its original A archive is withheld.
The registers distinguish the candidates' accessibility from legal
redistribution clearance, dependency closure and independent mathematical
replay; none of the latter is implied by a byte pin. The complete
historical evidence set remains preserved separately.

\noindent Additional hold-resolution capsules distinguish \texttt{transformed} (explicitly repinned evidence with private operational content removed), \texttt{reconstructed} (newly rebuilt proof evidence), and \texttt{hydration} (external input acquisition required) from \texttt{partial}. Their claim-specific scope and remaining dependencies are in the accompanying hold-resolution manifest. A replacement locator is not an independent expert review.

\noindent Container codes used in the following tables:
\begingroup\scriptsize\setlength{\tabcolsep}{3pt}

\clearpage
\noindent\textbf{Internal file and directory locators.}
An A-number identifies the historical archive, not necessarily the
container now supplying the L-file. The Access column gives the
container code and scope. A complete pattern refers to its manifest
of exact file paths and byte pins. A held row retains the historical
member name; no file is asserted available.
%
\endgroup
\noindent\textbf{Historical exception.} The original
\path{DG_Marked_Linking_Continuation.zip} has not been recovered
byte-for-byte. The indicated marked row is instead supported by the
separate bounded replacement \path{DG_Marked_251375_Restored_Replay.zip};
no broader equivalence is asserted. The external D--G dataset and
software references are identified as such in the member index.

\subsection{Structural slice--ribbon evidence and public member locators}
\label{sec:sr-new-replay}
The structural results in Section~\ref{sec:sr-defect-and-search}
have a separate cumulative evidence capsule, distributed in the
public-review candidate at
\path{archives/SR/DG_SR_Public_Cumulative_Replay_v6r16.zip}.
The private historical five-archive reconstruction has 2,143
checksum-pinned paths. The disclosure-scrubbed derivative retains
2,129 exact paths and ten privacy-only path changes and omits four
private packaging/reclamation files; its own 2,139 retained path
digests are in \path{PUBLIC_REPLAY_MANIFEST.csv}.
All twenty cited mathematical files below are exact original bytes
at the listed cumulative member paths. To verify the released derivative
without extracting the large data tree, extract \path{verify_public_sr.py}
and run
\par\smallskip\noindent\verb|python verify_public_sr.py DG_SR_Public_Cumulative_Replay_v6r16.zip|\par\smallskip
The optional destination flag reconstructs the verified paths.
Read the omission, source-pin and replay-scope records. This is
a byte-integrity and disclosure check; the required software and
older external data may need separate retrieval. It does not
constitute a new end-to-end mathematical replay.
The retained historical five-archive digest identities are provided
as provenance, not as the hashes of the public derivative.

\begin{center}\small
The following L-type structural files are all members of the
same cumulative ZIP.
\end{center}
\begin{longtable}{@{}p{.96\linewidth}@{}}
\toprule
Exact member path in the cumulative archive\\
\midrule\endfirsthead
\toprule Exact member path in the cumulative archive\\
\midrule\endhead\bottomrule\endfoot
\path{recovery/v6r17_sr_global/Final_Hall_52_Actual_Upper_Crosswalk.csv}\\
\path{recovery/v6r17_sr_global/Arithmetic_Upper_Family_Crosswalk_31.csv}\\
\path{recovery/v6r17_sr_global/Final_Actual_Derivative_Sublink_Crosswalk.csv}\\
\path{recovery/v6r17_sr_global/Integral_Hall_Lattice_Obstruction_EN.md}\\
\path{recovery/v6r17_sr_global/Class_Four_Five_Progress_EN.md}\\
\path{recovery/v6r17_sr_global/General_AHR_Defect_Duality_EN.md}\\
\path{recovery/v6r17_sr_global/Exact_Glued_Disk_Defect_Sequence_EN.md}\\
\path{recovery/v6r17_sr_global/Local_Knotting_Defect_Stabilization_EN.md}\\
\path{recovery/v6r17_sr_global/Targeted_Complementary_Curve_Search_EN.md}\\
\path{recovery/v6r17_sr_global/Final_Quantitative_Receipts_EN.md}\\
\path{recovery/v6r17_sr_global/Final_SR_Research_Handoff_EN.md}\\
\path{recovery/v6r17_sr_global/Mixed_Upper_Native_Seifert_Planes_EN.md}\\
\path{recovery/v6r17_sr_global/verify_all_hall_marked_scope_extra.py}\\
\path{recovery/v6r17_sr_global/verify_hall_class4_matrix_certificates.py}\\
\path{recovery/v6r17_sr_global/verify_grade5_constant_left_all.py}\\
\path{recovery/v6r17_sr_global/independent_grade5_p3_polynomial_audit.py}\\
\path{recovery/v6r17_sr_global/diagnose_derivative_sublink_rank.py}\\
\path{recovery/v6r17_sr_global/verify_mixed_last_curve_raw.py}\\
\path{recovery/v6r17_sr_global/verify_mixed_g8_targeted_raw.py}\\
\path{recovery/v6r17_sr_global/replay_environment_requirements.txt}\\
\end{longtable}

The earlier specialized stabilization proof dossier remains separately
preserved in the private original archive. The public-review capsule
\path{archives/SR/DG_v6r16_Historical_SR_Stabilization_Disclosure_Derivative_Rights_HOLD.zip}
contains the separately screened disclosure derivative, with the
unverified historical raw external PD list omitted.
The hydration record gives that list's exact historical digest
and source attribution; no full historic source-provenance replay
is asserted without it. Its historical four member identifiers are:
\begin{itemize}
\item \path{F14_Independent_Verification_20261211.zip}
(\path{tex/body.tex} and associated proof checks).
\item \path{RibbonPartner_R4_D05_RepeatedM_Addendum.zip}
(\path{PROOF.md} and \path{REPLAY.py}).
\item \path{RibbonPartner_R4_A12Breadth8Gate_Result.zip}.
\item \path{Q3_Pro9_R8_Report_2026-11-18.md}.
\end{itemize}
The original and disclosure-derivative hashes, omissions, and scope
of checks are recorded in the respective manifests. A disclosure
check is not a fresh replay of all historical source-provenance or
geometry calculations; no private session URL is required by the
manuscript. The earlier conditions are not counted as fresh corpus
classifications.

The final scope crosswalks retain the actual native meridional markings,
literal word and gauge checks, full- and sublink-track validation,
and resource-limited alternatives. The final quantitative receipts
govern the totals when an intermediate proof note carries an earlier
partial count. No independent proof of ordinary sliceness for an
original S--R candidate is introduced by this continuation.

\par\addvspace{1.15\baselineskip}
\begin{samepage}
\noindent{\small\scshape Department of Mathematics, University of Illinois Urbana-Champaign}\par\nopagebreak
\noindent{\small\textit{Email address:}\enspace
  \href{mailto:htark2@illinois.edu}{\texttt{htark2@illinois.edu}}}\par
\end{samepage}
\end{document}